\documentclass[11pt,leqno]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}
\usepackage{textcomp}
\usepackage[french,german,english]{babel}
\frenchsetup{StandardLayout=true}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Richard Dedekind, Ideals, Fields and Modules. Writings 1863–1905. Original text with an AI translation into English},
pdfsubject={The writings in which Dedekind made the theory of ideals, fields and modules, with his forewords to Dirichlet's lectures and his memories of Gauss, in German and French with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Richard Dedekind; with Heinrich Weber (Theorie der algebraischen Functionen, 1882)},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Dedekind-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{de}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{de,en}
\csdef{L@de@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Dedekind}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Dedekind}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}Year\hfil\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 6pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PlacePrint}[5]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3}{#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother
\input{dedekind}
\UnitName{de}{VW63}{1863\enspace Vorwort zur ersten Auflage}
\UnitName{de}{G64}{1864\enspace Anzeige der ersten Auflage}
\UnitName{de}{VW71}{1871a\enspace Vorwort zur zweiten Auflage}
\UnitName{de}{V71}{1871b\enspace Supplement X, §§ 159–170}
\UnitName{de}{G71}{1871c\enspace Anzeige der zweiten Auflage}
\UnitName{de}{F76}{1876\enspace Nombres entiers algébriques}
\UnitName{de}{O77}{1877\enspace Ideal-Classen in den Ordnungen}
\UnitName{de}{A78}{1878\enspace Ideale und höhere Congruenzen}
\UnitName{de}{VW79}{1880a\enspace Vorwort zur dritten Auflage}
\UnitName{de}{V79}{1879\enspace Supplement XI, §§ 170–173}
\UnitName{de}{K79}{about 1879\enspace Ein gestrichener Beweis}
\UnitName{de}{H80}{1880b\enspace Nombres complexes idéaux}
\UnitName{de}{S80}{1880c\enspace Réponse à Sylvester}
\UnitName{de}{W82}{1882a\enspace Algebraische Functionen}
\UnitName{de}{D82}{1882b\enspace Discriminanten endlicher Körper}
\UnitName{de}{K91}{1891\enspace Brief an Minkowski}
\UnitName{de}{G92}{1892a\enspace Ein arithmetischer Satz von Gauß}
\UnitName{de}{J92}{1892b\enspace Gleichungen mit rationalen Coefficienten}
\UnitName{de}{VW94}{1893\enspace Vorwort zur vierten Auflage}
\UnitName{de}{V94}{1894a\enspace Supplement XI}
\UnitName{de}{N94}{1894b\enspace Zur Theorie der Ideale}
\UnitName{de}{N95a}{1895a\enspace Begründung der Idealtheorie}
\UnitName{de}{N95b}{1895b\enspace Erweiterung eines Symbols}
\UnitName{de}{G97}{1897a\enspace Theiler, die Normaltheiler sind}
\UnitName{de}{Z97}{1897b\enspace Zerlegungen von Zahlen}
\UnitName{de}{M00}{1900a\enspace Dualgruppe aus drei Moduln}
\UnitName{de}{C00}{1900b\enspace Reine kubische Zahlkörper}
\UnitName{de}{P01}{1901a\enspace Permutationen der algebraischen Zahlen}
\UnitName{de}{N91}{after 1901\enspace Zusatz zur Abhandlung von 1901}
\UnitName{de}{L01}{1901b\enspace Gauss in seiner Vorlesung}
\UnitName{de}{T05}{1905\enspace Trilineare Formen und Komposition}
\UnitName{de}{U58}{1855–1858\enspace Gruppen-Studien}
\UnitName{de}{N38}{XXXVIII\enspace Einklassige Körper}
\UnitName{de}{N39}{XXXIX\enspace Quaternionkörper}
\UnitName{de}{N40}{XL\enspace Theorie der Ideale, Kreiskörper}
\UnitName{de}{N41}{XLI\enspace Gruppencharaktere von Zahlklassen}
\UnitName{de}{N42}{XLII\enspace Grundideale von Kreiskörpern}
\UnitName{de}{N43}{XLIII\enspace Untersuchung der Gruppe X}
\UnitName{de}{N44}{XLIV\enspace Ideale in Normalkörpern}
\UnitName{en}{VW63}{1863\enspace Foreword to the First Edition}
\UnitName{en}{G64}{1864\enspace Announcement of the First Edition}
\UnitName{en}{VW71}{1871a\enspace Foreword to the Second Edition}
\UnitName{en}{V71}{1871b\enspace Supplement X, §§ 159–170}
\UnitName{en}{G71}{1871c\enspace Announcement of the Second Edition}
\UnitName{en}{F76}{1876\enspace Algebraic Integers}
\UnitName{en}{O77}{1877\enspace Ideal Classes in the Orders}
\UnitName{en}{A78}{1878\enspace Ideals and Higher Congruences}
\UnitName{en}{VW79}{1880a\enspace Foreword to the Third Edition}
\UnitName{en}{V79}{1879\enspace Supplement XI, §§ 170–173}
\UnitName{en}{K79}{about 1879\enspace A Proof He Struck Out}
\UnitName{en}{H80}{1880b\enspace Ideal Complex Numbers}
\UnitName{en}{S80}{1880c\enspace Reply to Sylvester}
\UnitName{en}{W82}{1882a\enspace Algebraic Functions}
\UnitName{en}{D82}{1882b\enspace Discriminants}
\UnitName{en}{K91}{1891\enspace Letter to Minkowski}
\UnitName{en}{G92}{1892a\enspace An Arithmetical Theorem of Gauss}
\UnitName{en}{J92}{1892b\enspace Equations with Rational Coefficients}
\UnitName{en}{VW94}{1893\enspace Foreword to the Fourth Edition}
\UnitName{en}{V94}{1894a\enspace Supplement XI}
\UnitName{en}{N94}{1894b\enspace On the Theory of Ideals}
\UnitName{en}{N95a}{1895a\enspace The Foundation of Ideal Theory}
\UnitName{en}{N95b}{1895b\enspace Extension of a Symbol}
\UnitName{en}{G97}{1897a\enspace Divisors That Are Normal}
\UnitName{en}{Z97}{1897b\enspace Decompositions of Numbers}
\UnitName{en}{M00}{1900a\enspace The Dual Group of Three Modules}
\UnitName{en}{C00}{1900b\enspace Pure Cubic Number Fields}
\UnitName{en}{P01}{1901a\enspace Permutations of the Algebraic Numbers}
\UnitName{en}{N91}{after 1901\enspace Addition to the Paper of 1901}
\UnitName{en}{L01}{1901b\enspace Gauss in His Lectures}
\UnitName{en}{T05}{1905\enspace Trilinear Forms and Composition}
\UnitName{en}{U58}{1855–1858\enspace Studies of Groups}
\UnitName{en}{N38}{XXXVIII\enspace Fields with One Class}
\UnitName{en}{N39}{XXXIX\enspace Quaternion Fields}
\UnitName{en}{N40}{XL\enspace Ideals in Cyclotomic Fields}
\UnitName{en}{N41}{XLI\enspace Group Characters of Number Classes}
\UnitName{en}{N42}{XLII\enspace Fundamental Ideals of Cyclotomic Fields}
\UnitName{en}{N43}{XLIII\enspace The Group X}
\UnitName{en}{N44}{XLIV\enspace Ideals in Normal Fields}

\begin{document}
\shorthandoff{"}
\Drop{cover}{0}{Richard Dedekind}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1863 to 1905}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Richard Dedekind}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Ideale, Körper, Moduln\par}
\vskip 1.5mm
\noindent{\Large\itshape\color{Ink}Ideals, Fields and Modules\par}
\vskip 4.5mm
\noindent{\large\color{Ink}Schriften 1863--1905, after the first printings\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large In 1871 Dedekind put a theory of his own at the end of Dirichlet's lectures on number theory. It speaks of \emph{fields}, of \emph{modules} and of \emph{ideals}, and it restores the unique factorization that is lost when the whole numbers are extended. For more than twenty years he told it again and again, each time in a new way: in French in 1876 and 1877, in the next edition of the lectures in 1879, with Heinrich Weber for the algebraic functions of Riemann in 1882, and in its last form in 1894. These accounts stand here whole, except that of 1879, of which there are four sections. With them go the papers that grew out of the theory, on discriminants, on groups, on cubic fields, and on the \emph{Dualgruppen} that are now called lattices, and his forewords, his own announcements, notes from his papers and his memories of Gauss as a lecturer.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 7pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{de-1}{Original text, AI-transcribed}{German and French, after the first printings}
\ReadingChoice{en-1}{English translation}{AI translation of all the pieces}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents: the pieces year by year}\par\smallskip
\Go{en-G71}{What he wanted, in his own words (1871)}\par\smallskip
\Go{en-F76}{The memoir on algebraic integers (1876)}\par\smallskip
\Go{en-W82}{Algebraic functions, with Weber (1882)}\par\smallskip
\Go{en-V94}{The whole theory of ideals (1894)}\par\smallskip
\Go{en-L01}{Gauss in his lectures (1901)}\par
\end{minipage}\hfill
\begin{minipage}[t]{.46\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the first printings}\par\smallskip
\Go{after}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same section in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The pieces in the order of the years}
\THead
\URow{VW63}{1863}{Vorwort des Herausgebers zu Dirichlets \emph{Vorlesungen über Zahlentheorie}}{The Editor's Foreword to Dirichlet's \emph{Vorlesungen über Zahlentheorie}}{\emph{Vorlesungen über Zahlentheorie} von P.~G.~Lejeune Dirichlet, edited by R.~Dedekind (Braunschweig: Vieweg, 1863), pp.~V–VI}
\URow{G64}{1864}{Anzeige der ersten Auflage}{Announcement of the First Edition}{\emph{Göttingische gelehrte Anzeigen}, 27 January 1864, pp.~121–124}
\URow{VW71}{1871a}{Vorwort zur zweiten Auflage}{Foreword to the Second Edition}{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, second edition (Braunschweig: Vieweg, 1871), title page and pp.~VII–X}
\URow{V71}{1871b}{Supplement X, §§ 159–170: die erste Darstellung der Idealtheorie}{Supplement X, §§ 159–170: the First Account of the Theory of Ideals}{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, second edition (Braunschweig: Vieweg, 1871), pp.~423–497}
\URow{G71}{1871c}{Anzeige der zweiten Auflage}{Announcement of the Second Edition}{\emph{Göttingische gelehrte Anzeigen}, 20 September 1871, pp.~1481–1494}
\URow{F76}{1876}{Sur la théorie des nombres entiers algébriques}{On the Theory of Algebraic Integers}{\emph{Bulletin des sciences mathématiques et astronomiques} 11 (1876), pp.~278–288, and (2) 1 (1877), first part, pp.~17–41, 69–92, 144–164, 207–248}
\URow{O77}{1877}{Über die Anzahl der Ideal-Classen in den verschiedenen Ordnungen eines endlichen Körpers}{On the Number of Ideal Classes in the Different Orders of a Field of Finite Degree}{\emph{Festschrift zur Saecularfeier des Geburtstages von Carl Friedrich Gauss} (Braunschweig: Vieweg, 1877), pp.~1–55}
\URow{A78}{1878}{Über den Zusammenhang zwischen der Theorie der Ideale und der Theorie der höheren Congruenzen}{On the Connection between the Theory of Ideals and the Theory of Higher Congruences}{\emph{Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen} 23 (1878), pp.~3–37}
\URow{VW79}{1880a}{Vorwort zur dritten Auflage}{Foreword to the Third Edition}{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, third edition (Braunschweig: Vieweg, 1879), title page, dedication and pp.~VII–VIII; the foreword is dated 11 November 1880}
\URow{V79}{1879}{Supplement XI, §§ 170–173: Multiplication der Ideale}{Supplement XI, §§ 170–173: Multiplication of Ideals}{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, third edition (Braunschweig: Vieweg, 1879), pp.~515–530}
\URow{K79}{about 1879}{Ein Satz mit Beweis, für die dritte Auflage bestimmt}{A Theorem and Its Proof, Meant for the Third Edition}{From his papers; first printed in the \emph{Gesammelte mathematische Werke} III (Braunschweig: Vieweg, 1932), pp.~303–304}
\URow{H80}{1880b}{Sur la théorie des nombres complexes idéaux}{On the Theory of Ideal Complex Numbers}{\emph{Comptes rendus hebdomadaires des séances de l'Académie des sciences} 90 (1880), pp.~1205–1207}
\URow{S80}{1880c}{Réponse à une remarque de M. Sylvester concernant les Leçons sur la théorie des nombres de Dirichlet}{Reply to a Remark of Mr. Sylvester on Dirichlet's Lectures on the Theory of Numbers}{\emph{Comptes rendus hebdomadaires des séances de l'Académie des sciences} 91 (1880), pp.~154–156}
\URow{W82}{1882a}{Theorie der algebraischen Functionen einer Veränderlichen}{Theory of Algebraic Functions of One Variable}{With Heinrich Weber. \emph{Journal für die reine und angewandte Mathematik} 92 (1882), pp.~181–290}
\URow{D82}{1882b}{Über die Discriminanten endlicher Körper}{On the Discriminants of Fields of Finite Degree}{\emph{Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen} 29 (1882), pp.~1–56}
\URow{K91}{1891}{Brief an Hermann Minkowski, mit Beweisen}{Letter to Hermann Minkowski, with Proofs}{From his papers; first printed in the \emph{Gesammelte mathematische Werke} III (Braunschweig: Vieweg, 1932), pp.~461–463}
\URow{G92}{1892a}{Über einen arithmetischen Satz von Gauß}{On an Arithmetical Theorem of Gauss}{\emph{Mitteilungen der Deutschen mathematischen Gesellschaft in Prag} (1892), pp.~1–11; here after the \emph{Gesammelte mathematische Werke} II (1931), pp.~28–38}
\URow{J92}{1892b}{Ueber Gleichungen mit rationalen Coefficienten}{On Equations with Rational Coefficients}{\emph{Jahresbericht der Deutschen Mathematiker-Vereinigung} 1 (1892), pp.~33–35}
\URow{VW94}{1893}{Vorwort zur vierten Auflage}{Foreword to the Fourth Edition}{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, fourth edition (Braunschweig: Vieweg, 1894), title page and pp.~V–VIII; the foreword is dated 30 September 1893}
\URow{V94}{1894a}{Supplement XI. Ueber die Theorie der ganzen algebraischen Zahlen}{Supplement XI. On the Theory of the Algebraic Integers}{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, fourth edition (Braunschweig: Vieweg, 1894), pp.~434–657}
\URow{N94}{1894b}{Zur Theorie der Ideale}{On the Theory of Ideals}{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen}, mathematisch-physikalische Klasse (1894), pp.~272–277}
\URow{N95a}{1895a}{Ueber die Begründung der Idealtheorie}{On the Foundation of Ideal Theory}{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen}, mathematisch-physikalische Klasse (1895), pp.~106–113}
\URow{N95b}{1895b}{Ueber eine Erweiterung des Symbols \((\mathfrak{a},\mathfrak{b})\) in der Theorie der Moduln}{On an Extension of the Symbol \((\mathfrak{a},\mathfrak{b})\) in the Theory of Modules}{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen}, mathematisch-physikalische Klasse (1895), pp.~183–208}
\URow{G97}{1897a}{Ueber Gruppen, deren sämmtliche Theiler Normaltheiler sind}{On Groups All of Whose Divisors Are Normal Divisors}{\emph{Mathematische Annalen} 48 (1897), pp.~548–561}
\URow{Z97}{1897b}{Über Zerlegungen von Zahlen durch ihre größten gemeinsamen Teiler}{On Decompositions of Numbers by Their Greatest Common Divisors}{\emph{Festschrift der Herzoglichen Technischen Hochschule zu Braunschweig} (1897), pp.~1–40; here after the \emph{Gesammelte mathematische Werke} II (1931), pp.~103–147}
\URow{M00}{1900a}{Ueber die von drei Moduln erzeugte Dualgruppe}{On the Dual Group Generated by Three Modules}{\emph{Mathematische Annalen} 53 (1900), pp.~371–403}
\URow{C00}{1900b}{Ueber die Anzahl der Idealklassen in reinen kubischen Zahlkörpern}{On the Number of Ideal Classes in Pure Cubic Number Fields}{\emph{Journal für die reine und angewandte Mathematik} 121 (1900), pp.~40–123}
\URow{P01}{1901a}{Ueber die Permutationen des Körpers aller algebraischen Zahlen}{On the Permutations of the Field of All Algebraic Numbers}{\emph{Festschrift zur Feier des hundertfünfzigjährigen Bestehens der Königlichen Gesellschaft der Wissenschaften zu Göttingen}, Abhandlungen der mathematisch-physikalischen Klasse (Berlin: Weidmann, 1901), pp.~1–17}
\URow{N91}{after 1901}{Zusatz zu der Abhandlung über die Permutationen}{Addition to the Paper on the Permutations}{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), p.~291}
\URow{L01}{1901b}{Gauss in seiner Vorlesung über die Methode der kleinsten Quadrate}{Gauss Lecturing on the Method of Least Squares}{\emph{Festschrift zur Feier des hundertfünfzigjährigen Bestehens der Königlichen Gesellschaft der Wissenschaften zu Göttingen}, Beiträge zur Gelehrtengeschichte Göttingens (Berlin: Weidmann, 1901), pp.~45–59}
\URow{T05}{1905}{Über binäre trilineare Formen und die Komposition der binären quadratischen Formen}{On Binary Trilinear Forms and the Composition of Binary Quadratic Forms}{\emph{Journal für die reine und angewandte Mathematik} 129 (1905), pp.~1–34}
\URow{U58}{1855–1858}{Aus den Gruppen-Studien (1855--1858)}{From the Studies on Groups (1855–1858)}{From his papers; first printed in the \emph{Gesammelte mathematische Werke} III (Braunschweig: Vieweg, 1932), pp.~439–445}
\URow{N38}{XXXVIII}{Charakteristische Eigenschaft einklassiger Körper \(\Omega\)}{Characteristic Property of Fields \(\Omega\) with One Ideal Class}{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~373–375}
\URow{N39}{XXXIX}{Konstruktion von Quaternionkörpern}{Construction of Quaternion Fields}{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~376–382}
\URow{N40}{XL}{Zur Theorie der Ideale (Göttingen 1894). Anwendung auf die Kreiskörper}{On the Theory of Ideals (Göttingen 1894). Application to the Cyclotomic Fields}{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~385–387}
\URow{N41}{XLI}{Gruppencharaktere von Zahlklassen in endlichen Körpern}{Group Characters of Number Classes in Fields of Finite Degree}{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~389–400}
\URow{N42}{XLII}{Grundideale von Kreiskörpern}{Fundamental Ideals of Cyclotomic Fields}{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~401–409}
\URow{N43}{XLIII}{Untersuchung der Gruppe \(X\)}{Study of the Group \(X\)}{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~410–411}
\URow{N44}{XLIV}{Ideale in Normalkörpern}{Ideals in Normal Fields}{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~412–413}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{de}{en}{Original}{English}
\bookmark[dest=Dedekind-de-1,level=0]{AI-transcribed original text}
\selectlanguage{german}\frenchspacing
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{VW63}{1}{1863. Vorwort zur ersten Auflage}{1}
\Source{\emph{Vorlesungen über Zahlentheorie} von P.~G.~Lejeune Dirichlet, edited by R.~Dedekind (Braunschweig: Vieweg, 1863), pp.~V–VI}
\NFolio{VW63}{V}\ChapTitle{VORWORT DES HERAUSGEBERS.}
\noindent Gleich nach dem Tode \Name{Dirichlet}'s wurde ich mehrfach aufgefordert, die von ihm gehaltenen Universitäts-Vorlesungen, welche so ausserordentlich viel zur Verbreitung der Bekanntschaft mit neueren und feineren Theilen der Mathematik beigetragen haben, in möglichst getreuer Form zu veröffentlichen; ich glaubte dieser Aufforderung um so eher nachkommen zu können, als ich in den Jahren 1855 bis 1858 die wichtigsten dieser Vorlesungen in Göttingen gehört und ausserdem vielfach Gelegenheit gehabt hatte, im persönlichen Verkehr \Name{Dirichlet}'s Gründe für die von ihm befolgte Methode des Vortrags kennen zu lernen. Nachdem auch die Verwandten \Name{Dirichlet}'s mich dazu ermächtigt haben, so übergebe ich dem mathematischen Publicum hiermit eine Ausarbeitung der Vorlesung über Zahlentheorie, bei welcher im Wesentlichen der im Winter 1856 bis 1857 von \Name{Dirichlet} befolgte Gang eingehalten ist; er selbst fasste damals den Gedanken einer Herausgabe dieser Vorlesungen, und da er seinen \NFolio{VW63}{VI}Vortrag nie schriftlich ausgearbeitet hatte, so diente ihm ein von mir geschriebenes, allerdings nur die Hauptmomente der Beweise enthaltendes Heft dazu, einen ungefähren Ueberschlag über die Ausdehnung der einzelnen Abschnitte zu machen. In öfter wiederkehrenden Gesprächen über diesen Plan äusserte er die Absicht, bei der Veröffentlichung manche Abschnitte hinzufügen zu wollen, die in einem Lehrbuch nicht fehlen dürften, die aber in jener Wintervorlesung aus Mangel an Zeit übergangen werden mussten. Bei der jetzigen Herausgabe ist daher im Wesentlichen zwar das eben erwähnte Heft zu Grunde gelegt, aber ich habe theils nach älteren Heften, theils nach \Name{Dirichlet}'schen Abhandlungen, endlich auch ganz nach eigenem Ermessen Zusätze von nicht unbedeutender Ausdehnung gemacht, welche ich hier anführen zu müssen glaube, um für sie die Verantwortlichkeit zu übernehmen; sie sind in den Paragraphen 105 bis 110, 121 bis 144 und in den unmittelbar unter den Text gesetzten Anmerkungen enthalten.

Es ist meine Absicht, diesem ersten Bande, dessen Vollendung durch andere Arbeiten sich bis jetzt verzögert hat, zunächst einen zweiten weniger umfangreichen nachfolgen zu lassen, in welchem die Vorlesung über die im umgekehrten Verhältniss des Quadrats der Entfernung wirkenden Kräfte wiedergegeben werden soll.

Braunschweig, im October 1863.

\Right{\textbf{R. \Name{Dedekind}.}}
\selectlanguage{german}\frenchspacing
\UnitStart{G64}{1}{1864. Anzeige der ersten Auflage}{1}
\Source{\emph{Göttingische gelehrte Anzeigen}, 27 January 1864, pp.~121–124}
\ChapTitle{\Ours{Anzeige der ersten Auflage}}
\NFolio{G64}{121}\Center{Vorlesungen über Zahlentheorie von P. G. \Name{Lejeune-Dirichlet}. Herausgegeben von R. \Name{Dedekind}. Braunschweig, Friedr. Vieweg und Sohn. 1863.}
Der unterzeichnete Herausgeber besuchte als Privatdocent an der Universität Göttingen im Winter 1856--1857 eine Vorlesung Dirichlet's über Zahlentheorie, welche, obwohl mit den Elementen beginnend, hauptsächlich der Theorie der quadratischen Formen gewidmet war und dieselbe vollständiger als in früheren Jahren behandelte. Die täglich nach der Vorlesung von ihm aufgeschriebenen kurzen Notizen, welche fast nur die Hauptmomente der Beweise enthielten und selbstverständlich durchaus nicht zur Publication bestimmt waren, wurden von Dirichlet durchgesehen, welcher damals mit dem Gedanken einer Herausgabe dieser Vorlesung umging und sich auf diese Weise einen Ueberblick über die Ausdehnung der einzelnen Theile zu verschaffen suchte; es ist bekannt, dass er selbst seine Vorlesungen nie schriftlich ausarbeitete. \NFolio{G64}{122}Da die Mannichfaltigkeit der Methoden, welche zum Beweise eines und desselben Satzes dienen, einen Hauptreiz der Zahlentheorie bildet, und die Elemente in jener Vorlesung überhaupt nur kurz behandelt werden konnten, so lag es nicht im Sinne Dirichlet's, sich bei der Herausgabe eines Lehrbuchs der Zahlentheorie auf den Inhalt dieser Vorlesung zu beschränken, sondern er äusserte die Absicht, manche Vervollständigungen hinzufügen zu wollen, durch welche das Werk sich zu einem abgerundeten Ganzen gestalten sollte. Als die Hoffnung, ein solches Werk zu besitzen, durch den zu frühen Tod Dirichlet's vereitelt war, unternahm es nach mehrfacher Aufforderung der Unterzeichnete, mit Zugrundelegung des oben erwähnten Heftes, aber mit Rücksicht auf Vervollständigungen der genannten Art, Dirichlet's Vorlesungen in möglichst getreuer Form wiederherzustellen und zu veröffentlichen. Das vorliegende Werk ist das Resultat seiner mehrjährigen Arbeit.

Was die äussere Form betrifft, so schien es nothwendig, durch Eintheilung in Abschnitte und Paragraphen den Ueberblick zu erleichtern; der erste Abschnitt handelt von der Theilbarkeit, der zweite von der Congruenz der Zahlen, der dritte von den quadratischen Resten; in dem vierten sind die Elemente der Theorie der binären quadratischen Formen dargestellt, und der fünfte enthält die zuerst von Dirichlet gegebene Auflösung des Problems, die Anzahl der Classen zu bestimmen, in welche die binären quadratischen Formen von gegebener Determinante zerfallen. Neben der eigentlichen Hauptvorlesung hielt Dirichlet eine Supplementar-Vorlesung, in welcher einige wichtige, andern Gebieten angehörige Hülfssätze bewiesen wurden; diese Trennung \NFolio{G64}{123}ist beibehalten, um den für den Anfänger ohnehin nicht so leicht zu fassenden Gedankengang des fünften Abschnitts nicht zu unterbrechen; der Inhalt dieser Nebenvorlesung ist in den drei ersten Supplementen wiedergegeben. Die folgenden Supplemente (IV--IX) sind Zusätze, durch welche der Herausgeber das Gebiet des behandelten Stoffes in dem obigen Sinn abzurunden versucht hat. Unter diesen bilden die Supplemente IV, VI, VIII im Wesentlichen nur Reproductionen von bekannten Dirichlet'schen Abhandlungen; die übrigen sind ohne ein solches Vorbild ausgearbeitet, behandeln aber ebenfalls fast ausschliesslich schon bekannte Gegenstände. Ebenso sind die letzten Paragraphen (105--110) des fünften Abschnitts lediglich zur Vervollständigung hinzugefügt; auch in den vorhergehenden Abschnitten ist manches Einzelne enthalten, was der Herausgeber theils aus ältern Vorlesungsheften entlehnt, theils nach eigenem Ermessen hinzugesetzt hat; doch verlohnt es sich nicht der Mühe, Alles aufzuzählen.

Gänzlich ausgeschlossen ist die Lehre von der Composition der Formen, weil die einzige hierauf unmittelbar bezügliche Abhandlung Dirichlet's (De formarum binariarum secundi gradus compositione. 1841\Sic{d058}) nur den ersten Fundamentalsatz behandelt, weshalb der Herausgeber befürchten musste, bei einer vollständigen Darstellung dieser Theorie sich zu weit von dem ursprünglichen Zweck der ganzen Herausgabe zu entfernen.

Die Ausarbeitung der ersten Abschnitte ist absichtlich ausführlicher gehalten als die der spätern, um den Anfänger allmälich mehr und mehr auf seine eigenen Kräfte anzuweisen, und namentlich hat der Herausgeber geglaubt, in \NFolio{G64}{124}den von ihm hinzugefügten Theilen sich bedeutend kürzer fassen zu dürfen.

\Right{R. Dedekind.}
\selectlanguage{german}\frenchspacing
\UnitStart{VW71}{1}{1871a. Vorwort zur zweiten Auflage}{1}
\Source{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, second edition (Braunschweig: Vieweg, 1871), title page and pp.~VII–X}
\NFolio{VW71}{0}\Center{Vorlesungen über Zahlentheorie von P. G. Lejeune Dirichlet.}
\Center{Herausgegeben und mit Zusätzen versehen von R. Dedekind, Professor der höheren Mathematik am Collegium Carolinum zu Braunschweig.}
\Center{Zweite umgearbeitete und vermehrte Auflage. Braunschweig, Druck und Verlag von Friedrich Vieweg und Sohn. 1871.}
\NFolio{VW71}{VII}\ChapTitle{VORWORT ZUR ZWEITEN AUFLAGE.}
\noindent Diese neue Auflage unterscheidet sich von der ersten hauptsächlich dadurch, dass sie um das zehnte Supplement bereichert ist, welches von der Composition der Formen handelt. Dieser Gegenstand war bei der ersten Auflage gänzlich ausgeschlossen geblieben, weil die einzige Abhandlung \Name{Dirichlet}'s, welche sich unmittelbar hierauf bezieht, nur den ersten Fundamentalsatz behandelt, weshalb ich befürchten musste, bei einer vollständigen Darstellung dieser Theorie mich zu weit von dem ursprünglichen Zwecke der Herausgabe zu entfernen. Obwohl ich nun diese Gefahr auch jetzt durchaus nicht verkenne, so habe ich mich doch aus vielen Gründen entschlossen, das zehnte Supplement hinzuzufügen und dadurch mehrfachen an mich gerichteten Aufforderungen nach besten Kräften zu entsprechen, hauptsächlich, weil trotz des ungemeinen Interesses und der steigenden Wichtigkeit dieser Theorie noch immer kein Versuch gemacht ist, die grossen Schwierigkeiten hinwegzuräumen, welche beim Eindringen \NFolio{VW71}{VIII}in dieselbe sich dem Anfänger entgegenstellen, und weil die übrigen Abschnitte des Werkes ganz vorzüglich geeignet sind, einen solchen Versuch zu erleichtern. Bei der wirklichen Ausführung dieses Entschlusses habe ich mich nicht auf die Begründung der ersten Elemente beschränkt, sondern es für nothwendig gehalten, den grössten Theil der in der fünften Section der \emph{Disquisitiones Arithmeticae} enthaltenen Untersuchungen möglichst kurz und einfach zur Darstellung zu bringen. Endlich habe ich in dieses Supplement eine allgemeine Theorie der \emph{Ideale} aufgenommen, um auf den Hauptgegenstand des ganzen Buches von einem höheren Standpuncte aus ein neues Licht zu werfen; hierbei habe ich mich freilich auf die Darstellung der Grundlagen beschränken müssen, doch hoffe ich, dass das Streben nach charakteristischen Grundbegriffen, welches in anderen Theilen der Mathematik mit so schönen Erfolgen gekrönt ist, mir nicht ganz missglückt sein möge. Die Untersuchungen in diesem von \Name{Kummer} geschaffenen Gebiete, welche \Name{Kronecker} vor vierzehn Jahren angestellt hat, sind bis jetzt nicht veröffentlicht, und ich vermag nach den damaligen brieflichen Mittheilungen dieses ausgezeichneten Mathematikers nicht zu beurtheilen, in welchen Beziehungen seine Principien zu den meinigen stehen. Der Aufbau der Theorie in \Go{de-V71-s163}{§. 163} befriedigt mich selbst zwar noch nicht vollständig; allein es ist mir erst nach sehr langem Nachdenken geglückt, ihm diese Form zu geben, während ich vor etwa zehn Jahren von der Theorie der höheren Congruenzen in Verbindung mit den Principien von \Name{Galois} zu einer ganz anderen Begründungsart gelangt war, welche einige \NFolio{VW71}{IX}Berührungspuncte mit der Theorie der idealen Zahlen von \Name{Selling} hat, mir aber jetzt weniger naturgemäss erscheint. Eine ausführlichere Darstellung der an den Begriff eines \emph{Körpers} (\Go{de-V71-s159}{§. 159}) sich anschliessenden algebraischen Principien, welche hier nur beiläufig angedeutet werden konnten, verspare ich mir für eine andere Gelegenheit.

Es ist natürlich, dass die Hinzufügung des zehnten Supplementes einige Rückwirkung auf die früheren Abschnitte ausgeübt hat; doch braucht man nicht zu besorgen, dass ich mich durch solche Abänderungen der ersten Auflage im Plan und in der Haltung der Darstellung von der eigentlichen Grundlage, den Vorlesungen \Name{Dirichlet}'s, weiter entfernt habe. Um einem etwaigen Vorwurfe dieser Art von vornherein zu begegnen, wiederhole ich hier (aus den Göttinger Gelehrten Anzeigen vom 27. Januar 1864), dass auch die erste Auflage sich nicht auf ein in den Vorlesungen selbst nachgeschriebenes Heft, sondern nur auf Notizen stützt, welche ich aus der Erinnerung und grösstentheils in äusserst kurzer Form verfasst habe; als ich diese Vorlesungen als Privatdocent in Göttingen hörte, war ich mit dem Stoffe hinreichend vertraut, und mein Hauptzweck bestand darin, den überaus eindringlichen Vortrag \Name{Dirichlet}'s vollständig auf mich wirken zu lassen. Bei der Herausgabe der ersten Auflage, welche erst nach einer Reihe von Jahren erfolgte, wurde es nothwendig, diese Notizen ganz neu auszuarbeiten und auch durch eigene Zuthaten (z. B. §. 2, wenn ich nicht irre) zu ergänzen, die unmöglich alle erwähnt werden konnten. Aber damals sowohl wie jetzt \NFolio{VW71}{X}ist es mein eifrigstes Streben gewesen, \Name{Dirichlet}'s Vortrag mit grösster Treue wiederzugeben. Volle Freiheit habe ich mir dagegen bei den eigenen Zusätzen gestattet; gänzlich umgearbeitet sind z. B. die §§. 105 bis 110, 143, 144, und manches Neue ist theils im Text, theils in Form von Noten hinzugefügt.

Endlich habe ich mich bemüht, überall, wo es mir möglich war, auf die Quellen zu verweisen, um den Leser zum Studium der Originalwerke zu veranlassen und in ihm ein Bild von den Fortschritten der Wissenschaft zu erwecken, deren ebenso tiefe wie erhabene Wahrheiten einen Schatz bilden, welcher die unvergängliche Frucht eines wahrhaft edelen Wettkampfes der europäischen Völker ist.

Braunschweig, 1. März 1871.

\Right{\textbf{R. \Name{Dedekind}.}}
\selectlanguage{german}\frenchspacing
\UnitStart{V71}{1}{1871b. Supplement X, §§ 159–170}{1}
\Source{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, second edition (Braunschweig: Vieweg, 1871), pp.~423–497}
\ChapTitle{\Ours{Aus dem zehnten Supplement, §§ 159–170}}
\NFolio{V71}{423}\Head{\SecMark{V71-s159}{§ 159}§. 159.}
Die Theorie der binären quadratischen Formen, ihrer Aequivalenz und Composition bildet nur einen speciellen Fall von der Theorie derjenigen homogenen Formen \(n\)ten Grades mit \(n\) Veränderlichen, welche sich in lineare Factoren mit algebraischen \NFolio{V71}{424}Coefficienten zerlegen lassen. Diese Formen sind zuerst von \Name{Lagrange}\Fn{\emph{Sur la solution des problèmes indéterminés du second degré.} §. VI. Mém. de l'Ac. de Berlin. T. XXIII, 1769. (Œuvres de L. T. II, 1868, p. 375.) --- \emph{Additions aux Élémens d'Algèbre par L. Euler.} §. IX.} betrachtet; später hat \Name{Dirichlet}\Fn{Vergl. Anm. zu §. 141.} sich vielfach mit diesem Gegenstande beschäftigt, aber er hat von seinen weit gehenden Untersuchungen nur diejenige veröffentlicht, welche die Transformationen solcher Formen in sich selbst (vergl. §§. 61, 62) oder, was dasselbe ist, die Theorie der Einheiten für die entsprechenden algebraischen Zahlen behandelt; endlich hat \Name{Kummer}\Fn{Vergl. Anm. zu §. 16.} durch die Schöpfung der idealen Zahlen einen neuen Weg betreten, welcher nicht nur zu einer sehr bequemen Ausdrucksweise, sondern auch zu einer tieferen Einsicht in die wahre Natur der algebraischen Zahlen führt. Indem wir versuchen, den Leser in diese neuen Ideen einzuführen, stellen wir uns auf einen etwas höheren Standpunct und beginnen damit, einen Begriff einzuführen, welcher wohl geeignet scheint, als Grundlage für die höhere Algebra und die mit ihr zusammenhängenden Theile der Zahlentheorie zu dienen.

I. Unter einem \emph{Körper} wollen wir jedes System von unendlich vielen reellen oder complexen Zahlen verstehen, welches in sich so abgeschlossen und vollständig ist, dass die Addition, Subtraction, Multiplication und Division von je zwei dieser Zahlen immer wieder eine Zahl desselben Systems hervorbringt. Der einfachste Körper wird durch alle rationalen, der grösste Körper durch alle Zahlen gebildet. Wir nennen einen Körper \(A\) einen \emph{Divisor} des Körpers \(M\), diesen ein \emph{Multiplum} von jenem, wenn alle in \(A\) enthaltenen Zahlen sich auch in \(M\) vorfinden; man findet leicht, dass der Körper der rationalen Zahlen ein Divisor von jedem andern Körper ist. Der Inbegriff aller Zahlen, welche gleichzeitig in zwei Körpern \(A\), \(B\) enthalten sind, bildet wieder einen Körper \(D\), welcher der \emph{grösste} gemeinschaftliche Divisor der beiden Körper \(A\), \(B\) genannt werden kann, weil offenbar jeder gemeinschaftliche Divisor von \(A\) und \(B\) nothwendig ein Divisor von \(D\) ist; ebenso existirt immer ein Körper \(M\), welcher das \emph{kleinste} gemeinschaftliche Multiplum von \(A\) und \(B\) heissen soll, weil er ein Divisor von jedem andern gemeinschaftlichen Multiplum der beiden Körper ist. Entspricht ferner einer jeden Zahl \(a\) des Körpers \(A\) eine Zahl \(b=\varphi(a)\) \NFolio{V71}{425}in der Weise, dass \(\varphi(a+a')=\varphi(a)+\varphi(a')\), und \(\varphi(aa')=\varphi(a)\varphi(a')\) ist, so bilden die Zahlen \(b\) (falls sie nicht sämmtlich verschwinden) ebenfalls einen Körper \(B=\varphi(A)\), welcher \emph{mit \(A\) conjugirt} ist und durch die \emph{Substitution} \(\varphi\) aus \(A\) hervorgeht; dann ist rückwärts auch \(A=\psi(B)\) mit \(B\) conjugirt. Zwei mit einem dritten conjugirte Körper sind auch mit einander conjugirt, und jeder Körper ist mit sich selbst conjugirt. Correspondirende Zahlen in zwei conjugirten Körpern \(A\) und \(B\), wie \(a\) und \(b=\varphi(a)\), sollen \emph{conjugirte Zahlen} heissen.

Die einfachsten Körper sind diejenigen, welche nur eine \emph{endliche} Anzahl von Divisoren besitzen. Nennt man \(m\) bestimmte Zahlen \(\alpha_1\), \(\alpha_2\ldots\alpha_m\) \emph{von einander abhängig} oder \emph{unabhängig}, je nachdem die Gleichung \(x_1\alpha_1+x_2\alpha_2+\cdots+x_m\alpha_m=0\) in rationalen Zahlen \(x_1\), \(x_2\ldots x_m\), die nicht sämmtlich verschwinden, lösbar ist oder nicht, so findet man durch sehr einfache Betrachtungen, auf die wir aber hier nicht eingehen wollen, dass aus einem Körper \(\Omega\) von der angegebenen Art\Fn{Ersetzt man die rationalen Zahlen überall durch Zahlen eines Körpers \(R\), so gelten die nachfolgenden Betrachtungen auch für einen Körper \(\Omega\), welcher nur eine endliche Anzahl solcher Divisoren besitzt, die zugleich Multipla von \(R\) sind.} nur eine \emph{endliche} Anzahl \(n\) von unabhängigen Zahlen \(\omega_1\), \(\omega_2\ldots\omega_n\) sich auswählen lässt, dass also jede Zahl \(\omega\) des Körpers stets und nur auf eine einzige Art durch die Form
\[\omega=h_1\omega_1+h_2\omega_2+\cdots+h_n\omega_n=\sum h_\iota\omega_\iota\tag{1}\]
darstellbar ist, wo \(h_1\), \(h_2\ldots h_n\) \emph{rationale Zahlen} bedeuten. Wir wollen die Zahl \(n\) den \emph{Grad}, ferner den Complex der \(n\) unabhängigen Zahlen \(\omega_\iota\) eine \emph{Basis des Körpers} \(\Omega\), und die \(n\) Zahlen \(h_\iota\) die dieser Basis entsprechenden \emph{Coordinaten der Zahl} \(\omega\) nennen; offenbar bilden je \(n\) Zahlen von der Form (1) wieder eine solche Basis, wenn die aus den entsprechenden \(n^2\) Coordinaten gebildete Determinante von Null verschieden ist; einer solchen \emph{Transformation} der Basis durch eine lineare Substitution entspricht eine Transformation der Coordinaten durch die sogenannte \emph{transponirte} Substitution.

Die Forderung, dass die Zahlen \(\omega\) des Körpers \(\Omega\) durch Addition und Subtraction sich reproduciren sollen, wird durch ihre gemeinsame Form (1) schon erfüllt; für die Reproduction durch Multiplication ist ferner erforderlich und hinreichend, dass jedes \NFolio{V71}{426}Product \(\omega_\iota\omega_{\iota'}\) wieder in der Form (1) enthalten ist; diese Bedingungen, deren Anzahl \(=\frac{1}{2}n(n+1)\) ist, lassen sich am einfachsten zusammenfassen, indem man die Coordinaten \(h_\iota\) als \emph{veränderlich} ansieht und
\[\omega^2=2\sum H_\iota\omega_\iota\tag{2}\]
setzt, wo nun \(H_1\), \(H_2\ldots H_n\) bestimmte, \emph{mit rationalen Coefficienten} behaftete, ganze homogene quadratische Functionen der Coordinaten bedeuten. Durch diese \(n\) Functionen \(H_\iota\), auf deren analytische Eigenschaften wir unten zurückkommen werden, ist die Constitution des Körpers \(\Omega\) vollständig bestimmt, und es lässt sich zunächst zeigen, dass die Zahlen von der Form (1) auch durch Division sich wieder erzeugen. Durch totale Differentiation von (2) erhält man
\[\omega d\omega=\sum dH_\iota\omega_\iota;\tag{3}\]
legt man den Coordinaten \(h_\iota\) und ihren Differentialen \(dh_\iota\) beliebige rationale Werthe bei, so ist durch die vorstehende Gleichung das Product aus zwei beliebigen Zahlen \(\omega\) und \(d\omega\) des Körpers \(\Omega\) auf die Form (1) zurückgeführt. Speciell ergiebt sich aus (3)
\[\omega\omega_r=\sum\frac{\partial H_\iota}{\partial h_r}\omega_\iota;\tag{4}\]
legt man nun den Coordinaten \(h_\iota\) beliebige rationale Werthe bei, welche aber nicht sämmtlich verschwinden, so kann auch der entsprechende Werth der Functional-Determinante
\[H=\sum\pm\frac{\partial H_1}{\partial h_1}\frac{\partial H_2}{\partial h_2}\cdots\frac{\partial H_n}{\partial h_n}\tag{5}\]
nicht verschwinden; denn sonst liessen sich bekanntlich \(n\) rationale Zahlen \(dh_\iota\), die nicht sämmtlich verschwinden, so bestimmen, dass für jeden Index \(r\)
\[dH_r=\sum\frac{\partial H_r}{\partial h_\iota}dh_\iota=0,\]
und folglich auch \(\omega d\omega=0\) würde, während doch keine der beiden Zahlen \(\omega\) und \(d\omega\) verschwindet. Hieraus folgt weiter durch Umkehrung der \(n\) Gleichungen (4), dass die \(n\) Quotienten \(\omega_\iota:\omega\) wieder Zahlen von der Form (1) sind; dasselbe gilt daher auch von jedem Quotienten \(\alpha:\omega\), wo \(\alpha\) irgend eine Zahl von der Form (1) bedeutet. Mithin bilden alle Zahlen von der Form (1) wirklich einen Körper.

Durch Elimination der \(n\) Zahlen \(\omega_\iota\) aus den \(n\) Gleichungen (4) ergiebt sich die Gleichung
\NFolio{V71}{427}\[\begin{vmatrix}\frac{\partial H_1}{\partial h_1}-\omega, & \frac{\partial H_2}{\partial h_1} & \cdots & \frac{\partial H_n}{\partial h_1}\\ \frac{\partial H_1}{\partial h_2}, & \frac{\partial H_2}{\partial h_2}-\omega & \cdots & \frac{\partial H_n}{\partial h_2}\\ \hdotsfor{4}\\ \frac{\partial H_1}{\partial h_n}, & \frac{\partial H_2}{\partial h_n} & \cdots & \frac{\partial H_n}{\partial h_n}-\omega\end{vmatrix}=0\tag{6}\]
mithin ist jede Zahl \(\omega\) des Körpers \(\Omega\) die Wurzel einer (von der Wahl der Basis unabhängigen) Gleichung \(n\)ten Grades mit rationalen Coefficienten, also eine \emph{algebraische Zahl}, und es lässt sich leicht zeigen, dass in dem Körper \(\Omega\) auch Zahlen existiren, welche keiner Gleichung mit rationalen Coefficienten von niedrigerem als dem \(n\)ten Grade genügen, für welche also die vorstehende Gleichung \emph{irreductibel} ist\Fn{Der Beweis dieser Behauptung kann z. B. auf das folgende Lemma gestützt werden:\NPar Genügt eine homogene lineare Function \(\omega=\sum h_\iota\omega_\iota\) der \(n\) Variabeln \(h_\iota\) einer Identität von der Form \[A\omega^m+A_1\omega^{m-1}+\cdots+A_m=0,\tag{1}\] wo \(A\), \(A_1\ldots A_m\) ganze Functionen der Variabeln \(h_\iota\) mit \emph{rationalen} Coefficienten bedeuten, die nicht sämmtlich identisch verschwinden, und ist der Grad \(m\) \emph{kleiner} als die Anzahl \(n\) der Variabeln, so sind die \(n\) Grössen \(\omega_\iota\) von einander \emph{abhängig}.\NPar Durch totale Differentiation der Identität (1) ergiebt sich zunächst \[Md\omega+\omega^m dA+\omega^{m-1}dA_1+\cdots+dA_m=0,\tag{2}\] wo zur Abkürzung \[M=mA\omega^{m-1}+(m-1)A_1\omega^{m-2}+\cdots+A_{m-1}\] gesetzt ist. Man kann nun offenbar annehmen, dass keine solche Identität (1) von noch niedrigerm Grade als \(m\) existirt, dass also das Product \(AM\) nicht identisch verschwindet; nun lege man, was stets möglich ist, den Variabeln \(h_\iota\) solche rationale Werthe bei, für welche \(AM\) einen von Null verschiedenen Werth erhält; hierauf kann man, weil \(m<n\) ist, den \(n\) Differentialen \(dh_\iota\) solche rationale Werthe beilegen, welche den \(m\) homogenen linearen Gleichungen \[AdA_1=A_1dA, AdA_2=A_2dA\ldots AdA_m=A_mdA\] genügen und nicht sämmtlich verschwinden; multiplicirt man nun (1) mit \(dA\), (2) mit \(A\), und subtrahirt, so folgt \(AMd\omega=0\), also auch \(d\omega=\sum dh_\iota\omega_\iota=0\), was zu beweisen war.\NPar Hieraus folgt zunächst, dass, wenn die Grössen \(\omega_\iota\) und \(\omega\) wieder ihre alte Bedeutung erhalten, die aus den Coordinaten der \(n\) Grössen 1, \(\omega\), \(\omega^2\ldots\omega^{n-1}\) gebildete Determinante \(D\), welche eine homogene Function der Variabeln \(h_\iota\) vom Grade \(1/2n(n-1)\) ist, nicht identisch verschwinden kann, weil sonst \(\omega\) einer Identität von der obigen Form (1) und von niedrigerem Grade als \(n\) genügte, und folglich die Grössen \(\omega_\iota\) von einander abhängig wären. Giebt man nun den Coordinaten \(h_\iota\) solche rationale Werthe, für welche \(D\) einen von Null verschiedenen Werth erhält, so folgt unmittelbar, dass die entsprechende Zahl \(\omega\) des Körpers \(\Omega\) die Wurzel einer irreductibeln Gleichung \(n\)ten Grades ist.\NPar Jeder Lösung der Gleichung \(D=0\) in rationalen Zahlen \(h_\iota\) entspricht eine Zahl \(\omega\), welche einem Divisor des Körpers \(\Omega\) von niedrigerem als dem \(n\)ten Grade angehört; der Grad eines solchen Divisors ist immer ein Divisor von \(n\).}. Bedeutet \(\theta\) eine solche Zahl, so bilden \NFolio{V71}{428}offenbar die Potenzen 1, \(\theta\), \(\theta^2\ldots\theta^{n-1}\) ebenfalls eine Basis des Körpers \(\Omega\), und \(\Omega\) ist das System aller Zahlen, welche sich durch beliebige Wiederholung der vier arithmetischen Grundoperationen aus \(\theta\) ableiten lassen. Substituirt man nun für \(\theta\) der Reihe nach alle Wurzeln derselben irreductibelen Gleichung, so entstehen ebensoviele entsprechende Körper\Sic{d106} welche offenbar mit \(\Omega\) und folglich auch mit einander conjugirt sind, und es liesse sich leicht zeigen, dass ausser diesen Körpern kein anderer mit \(\Omega\) conjugirt ist. Dabei bemerken wir aber, um Missverständnissen vorzubeugen, dass diese \(n\) Körper, was ihren gesammten Zahleninhalt anbetrifft, sehr wohl theilweise oder auch sämmtlich identisch sein können, obgleich sie durch \(n\) \emph{verschiedene} Substitutionen aus einem von ihnen hervorgehen\Fn{Durch die weitere Verfolgung dieses Gegenstandes gelangt man unmittelbar zu den von \Name{Galois} in die Algebra eingeführten Principien (\emph{Sur les conditions de résolubilité des équations par radicaux}; Journ. de Math. p. p. Liouville. T. XI. 1846); hierbei ist es zweckmässig, zunächst die einfachen Reciprocitätsgesetze aufzusuchen, welche zwischen irgend zwei solchen Körpern wie \(\Omega\), ihrem grössten gemeinschaftlichen Divisor und ihrem kleinsten gemeinschaftlichen Multiplum herrschen.}.

Da nun vermöge des Begriffes conjugirter Körper die Gleichungen (4) gültig bleiben, wenn die Zahlen des Körpers \(\Omega\) durch die entsprechenden Zahlen eines conjugirten Körpers ersetzt werden, so folgt leicht, dass die sämmtlichen Wurzeln der Gleichung (6) die mit \(\omega\) conjugirten Zahlen sind. Bezeichnet man daher mit \(N(\omega)\) die sogenannte \emph{Norm} der Zahl \(\omega\), d. h. das Product aus allen \(n\) conjugirten Wurzeln, die auch gruppenweise einander gleich sein können, so ist zufolge (6)
\[N(\omega)=H,\tag{7}\]
d. h. die homogene Function \(H\) ist das Product aus \(n\) conjugirten Factoren ersten Grades mit algebraischen Coefficienten. Aus dieser \NFolio{V71}{429}Definition geht unmittelbar der Satz hervor: \emph{die Norm eines Productes ist immer gleich dem Product aus den Normen der Factoren.} Setzt man ferner
\[N(\omega)=\omega\omega',\tag{8}\]
so ist \(\omega'\), weil \(N(\omega)\) als rationale Zahl in \(\Omega\) enthalten ist, ebenfalls eine Zahl des Körpers \(\Omega\), was auch aus (6) hervorgeht, und zwar ist
\[N(\omega')=N(\omega)^{n-1};\tag{9}\]
nennen wir \(\omega'\) die \emph{zu \(\omega\) adjungirte Zahl}\Fn{Dieser Ausdruck wird hier in ganz anderer Bedeutung gebraucht, wie von \Name{Galois}.}, so ist die zu \(\omega'\) adjungirte Zahl \(=\omega N(\omega)^{n-2}\).

Sind \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) beliebige Zahlen des Körpers \(\Omega\), und bedeuten \(\beta_\iota\), \(\gamma_\iota\ldots\lambda_\iota\) die übrigen \((n-1)\) mit \(\alpha_\iota\) conjugirten Zahlen, so setzen wir zur Abkürzung
\[(\sum\pm\alpha_1\beta_2\ldots\lambda_n)^2=\Delta(\alpha_1,\alpha_2\ldots\alpha_n)\tag{10}\]
und nennen dieses Determinantenquadrat die \emph{Discriminante} der \(n\) Zahlen \(\alpha_1\), \(\alpha_2\ldots\alpha_n\); sie ist eine symmetrische Function der \(n\) mit \(\theta\) conjugirten Zahlen und folglich eine \emph{rationale} Zahl, und zwar ist
\[\Delta(\alpha_1,\alpha_2\ldots\alpha_n)=m^2\Delta(\omega_1,\omega_2\ldots\omega_n),\tag{11}\]
wo \(m\) die aus den Coordinaten der Zahlen \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) gebildete Determinante bedeutet; da die Discriminante \(\Delta(1,\theta,\theta^2\ldots\theta^{n-1})\) bekanntlich das Product aller Differenzen zwischen den mit \(\theta\) conjugirten Zahlen und folglich von Null verschieden ist (weil eine irreductibele Gleichung nur ungleiche Wurzeln haben kann), so ist \(\Delta(\alpha_1\ldots\alpha_n)\) stets und nur dann \(=0\), wenn die Zahlen \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) von einander abhängig sind. Endlich ist allgemein
\[\Delta(\omega\alpha_1,\omega\alpha_2\ldots\omega\alpha_n)=N(\omega)^2\Delta(\alpha_1,\alpha_2\ldots\alpha_n).\tag{12}\]

II. Im Vorhergehenden sind die Begriffe und Sätze entwickelt, deren wir in der Folge bedürfen; zur Erläuterung mögen aber hier noch die wichtigsten und nächstliegenden Resultate aus dem grossen Reichthume analytischer Entwicklungen mitgetheilt werden, welche sich an die Betrachtung der Functionen \(H_\iota\) anknüpfen. Zwischen diesen \(n\) Functionen bestehen fundamentale Relationen, welche man erhält, wenn man das Product aus \emph{drei} beliebigen Zahlen des Körpers \(\Omega\) auf alle möglichen Arten bildet (vergl. §§. 1, 2). Bedeutet \(d'\) wieder eine beliebige Variation, so ist zufolge (4)
\NFolio{V71}{430}\[d'\omega\omega_r=\sum d'\left(\frac{\partial H_\iota}{\partial h_r}\right)\omega_\iota;\]
multiplicirt man nun (3) mit \(d'\omega\), und ersetzt die Producte \(d'\omega\omega_\iota\) der vorstehenden Gleichung gemäss durch Summen, so folgt
\[\omega d\omega d'\omega=\sum dH_\iota d'\left(\frac{\partial H_{\iota'}}{\partial h_\iota}\right)\omega_{\iota'};\]
da die linke Seite symmetrisch in Bezug auf \(d\) und \(d'\) ist, und da die \(n\) Zahlen \(\omega_{\iota'}\) unabhängig sind, so ergiebt sich, dass die Functionen \(H_\iota\) den \(n\) Differentialgleichungen
\[\sum dH_\iota d'\left(\frac{\partial H_r}{\partial h_\iota}\right)=\sum d'H_\iota d\left(\frac{\partial H_r}{\partial h_\iota}\right)\tag{13}\]
genügen, wo \(r\) irgend einen der Indices \(1\), \(2\ldots n\) bedeutet. Um die Bedeutung dieser Relationen mehr hervortreten zu lassen, wollen wir sie den folgenden Entwicklungen zu Grunde legen, ohne den Zusammenhang der Functionen \(H_\iota\) mit dem Körper \(\Omega\) zu benutzen.

Zunächst wollen wir zeigen, dass die Functionaldeterminante \(H\), welche zufolge ihrer Definition (5) eine ganze homogene Function \(n\)ten Grades mit rationalen Coefficienten ist, sich durch Multiplication reproducirt; gehen die Formen \(K\) und \(L\) dadurch aus \(H\) hervor, dass die Coordinaten \(h_\iota\) resp. durch \(dh_\iota\) und durch \(dH_\iota\) ersetzt werden, so ist
\[L=HK;\tag{14}\]
denn wenn man die Coordinaten \(h_\iota\) durch \(dh_\iota\) ersetzt, so geht jede homogene lineare Function
\[\frac{\partial H_r}{\partial H_s}\text{ in }d\left(\frac{\partial H_r}{\partial h_s}\right),\text{\Sic{d107}}\]
und folglich \(H\) in
\[K=\sum\pm d\left(\frac{\partial H_1}{\partial h_1}\right)d\left(\frac{\partial H_2}{\partial h_2}\right)\cdots d\left(\frac{\partial H_n}{\partial h_n}\right)\]
über; werden aber die Coordinaten \(h_\iota\) durch die bilinearen Functionen \(dH_\iota\) ersetzt, so geht zufolge (13)
\[\frac{\partial H_r}{\partial h_s}\text{ in }\sum\frac{\partial}{\partial h_s}\left(\frac{\partial H_r}{\partial h_\iota}\right)dH_\iota=\sum\frac{\partial H_\iota}{\partial h_s}d\left(\frac{\partial H_r}{\partial h_\iota}\right),\]
und folglich \(H\) in \(L=HK\) über, was zu beweisen war. Dies ist der schon oben angeführte Satz über die Norm eines Productes.

\NFolio{V71}{431}Bedeutet \(\varphi\) eine willkürliche Function der Coordinaten \(h_\iota\), und definirt man die Variation \(\delta\) dadurch, dass
\[\delta\varphi=\sum\frac{\partial\varphi}{\partial H_\iota}h_\iota,\quad\text{ also }\quad\delta H_\iota=h_\iota\tag{15}\]
wird, so ergiebt sich aus (13), wenn man \(d'\) durch \(\delta\) ersetzt,
\[\sum dH_\iota\delta\left(\frac{\partial H_r}{\partial h_\iota}\right)=\sum h_\iota d\left(\frac{\partial H_r}{\partial h_\iota}\right)=dH_r,\]
weil \(H_r\) eine homogene Function zweiten Grades ist, mithin
\[\delta\left(\frac{\partial H_r}{\partial h_s}\right)=1\text{ oder }=0\tag{16}\]
je nachdem \(r\) und \(s\) gleich oder ungleich sind; hieraus folgt, dass die \(n\) Variationen \(\delta h_\iota\) \emph{constante, rationale Zahlen} sind. Wird ferner die Variation \(\delta'\) durch
\[\delta'\varphi=H\sum\frac{\partial\varphi}{\partial H_\iota}\delta h_\iota,\quad\text{ also }\quad\delta'H_\iota=H\delta h_\iota\tag{17}\]
definirt, so ergiebt sich, wenn man in (13) \(d'\) durch \(\delta'\) ersetzt,
\[\begin{gathered}\sum dH_\iota\delta'\left(\frac{\partial H_r}{\partial h_\iota}\right)=H\sum\delta h_\iota d\left(\frac{\partial H_r}{\partial h_\iota}\right)=Hd\sum\frac{\partial H_r}{\partial h_\iota}\delta h_\iota\\ =Hd\delta H_r=Hdh_r,\end{gathered}\]
folglich
\[\delta'\left(\frac{\partial H_r}{\partial h_s}\right)=H\frac{\partial h_r}{\partial H_s};\tag{18}\]
da nun der Ausdruck rechter Hand der Coefficient des Elementes
\[\frac{\partial H_s}{\partial h_r}\]
in der Determinante \(H\), also eine \emph{ganze homogene Function \((n-1)\)ten Grades} der Coordinaten \(h_\iota\) mit rationalen Coefficienten ist, so gilt dasselbe von den Grössen
\[h_r'=\delta'h_r=H\sum\frac{\partial h_r}{\partial H_\iota}\delta h_\iota,\tag{19}\]
und umgekehrt geht aus (18) hervor, dass die Coefficienten der einzelnen \(n^2\) Elemente in der Determinante \(H\) sich als homogene lineare Functionen der soeben definirten \(n\) Grössen \(h_\iota'\) darstellen lassen. Wir wollen, wenn \(\varphi\) eine beliebige Function der Coordinaten \(h_\iota\) bedeutet, mit \(\varphi'\) dieselbe Function der Grössen \(h_\iota'\) bezeichnen; dann lautet die Gleichung (18)
\NFolio{V71}{432}\[\frac{\partial H_r'}{\partial h_s'}=H\frac{\partial h_r}{\partial H_s},\tag{20}\]
und hieraus folgt zugleich
\[H'=H^{n-1};\quad H\frac{\partial h_s'}{\partial H_r'}=\frac{\partial H_s}{\partial h_r}.\tag{21}\]

Da \(H\) eine Functionaldeterminante ist, so ist bekanntlich\Fn{\emph{Jacobi: De determinantibus functionalibus} §. 9 (Crelle's Journal XXII); in der obigen Form ist auch der Fall berücksichtigt, dass die Differentiale \(dh_\iota\) Functionen von den Veränderlichen \(h_\iota\) sind. Ersetzt man \(d\) durch \(\delta'\), so folgt aus (17) und (19) unmittelbar \[\sum\frac{\partial h_\iota'}{\partial h_\iota}=0.\]}
\[d\log H=\sum\frac{\partial dH_\iota}{\partial H_\iota}-\sum\frac{\partial dh_\iota}{\partial h_\iota},\]
und folglich ergiebt sich unter Berücksichtigung von (13)
\[\begin{gathered}\sum\frac{\partial\log H}{\partial h_\iota}dH_\iota=\sum\frac{\partial}{\partial H_{\iota'}}\left(\frac{\partial H_{\iota'}}{\partial h_\iota}\right)dH_\iota\\ =\sum d\left(\frac{\partial H_{\iota'}}{\partial h_\iota}\right)\frac{\partial H_\iota}{\partial H_{\iota'}}=d\sum\frac{\partial H_\iota}{\partial h_\iota};\end{gathered}\]
führt man daher die \emph{homogene lineare Function}
\[S=\sum\frac{\partial H_\iota}{\partial h_\iota}\tag{22}\]
ein, so ist
\[\sum\frac{\partial\log H}{\partial h_\iota}dH_\iota=dS;\quad\frac{\partial\log H}{\partial h_r}=\frac{\partial S}{\partial H_r},\tag{23}\]
also mit Rücksicht auf (20)
\[\frac{\partial H}{\partial h_r}=H\sum\frac{\partial S}{\partial h_\iota}\frac{\partial h_\iota}{\partial H_r}=\sum\frac{\partial S}{\partial h_\iota}\frac{\partial H_\iota'}{\partial h_r'};\]
man führe daher die \emph{ganze homogene Function zweiten Grades}
\[T=\sum\frac{\partial S}{\partial h_\iota}H_\iota\tag{24}\]
ein, so wird
\[\frac{\partial H}{\partial h_r}=\frac{\partial T'}{\partial h_r'};\quad dH=\sum\frac{\partial T'}{\partial h_\iota'}dh_\iota,\tag{25}\]
mithin sind auch die Derivirten der Form \(H\) darstellbar als homogene lineare Functionen der in (19) definirten Grössen \(h_\iota'\), und rückwärts diese durch jene. Da ferner zufolge (20)
\NFolio{V71}{433}\[\sum\frac{\partial H_\iota'}{\partial h_s'}\frac{\partial H_r}{\partial h_\iota}=H\text{ oder }=0\]
ist, je nachdem \(r\) und \(s\) gleich oder ungleich sind, so folgt durch Multiplication mit \(h_s'\) oder \(dh_s'\) und Summation in Bezug auf \(s\)
\[2\sum H_\iota'\frac{\partial H_r}{\partial h_\iota}=Hh_r';\quad\sum dH_\iota'\frac{\partial H_r}{\partial h_\iota}=Hdh_r'\]
und hieraus durch Differentiation
\[h_r'dH-Hdh_r'=2\sum H_\iota'd\left(\frac{\partial H_r}{\partial h_\iota}\right).\tag{26}\]

Mit Hülfe von (25) und (26) ist man im Stande, auch die Differentiale höherer Ordnung von \(H\) zu bilden; auf diese Weise findet man
\[Hdd'H-dHd'H=2H\sum\frac{\partial H}{\partial h_\iota}dd'h_\iota-2\sum\frac{\partial^2T}{\partial h_\iota\partial h_{\iota'}}H_\iota'dd'H_{\iota'};\tag{27}\]
ausserdem ergiebt sich aus Gleichung (26), welcher man mit Hülfe von (13) auch die Form
\[h_r'dH-Hdh_r'=\sum\frac{\partial H_\iota'}{\partial h_{\iota'}'}\frac{\partial H_r'}{\partial h_\iota'}dh_{\iota'}\]
geben kann, die Functionaldeterminante
\[\sum\pm\frac{\partial h_1'}{\partial h_1}\frac{\partial h_2'}{\partial h_2}\cdots\frac{\partial h_n'}{\partial h_n}=(-1)^{n-1}(n-1)H^{n-2}\tag{28}\]
und folglich aus (25) die Hesse'sche Determinante der Form \(H\), nämlich
\[\sum\pm\frac{\partial^2H}{\partial h_1^2}\cdots\frac{\partial^2H}{\partial h_n^2}=(-1)^{n-1}(n-1)H^{n-2}\sum\pm\frac{\partial^2T}{\partial h_1^2}\cdots\frac{\partial^2T}{\partial h_n^2}.\tag{29}\]

Aus den Gleichungen (16), (22), (24), (25), (26), (27) ergeben sich unmittelbar folgende auf die Variation \(\delta\) bezüglichen Resultate:
\[\begin{gathered}\delta S=n;\quad\delta T=S;\quad h_r'\delta H-H\delta h_r'=2H_r';\\ \delta H=S';\quad\delta'H=\delta H^2-H\delta^2H=2T'.\end{gathered}\tag{30}\]

III. Alle diese Sätze sind abgeleitet aus der Voraussetzung, dass das System der \(n\) ganzen homogenen Functionen \(H_\iota\) vom zweiten Grade den Bedingungen (13) genügt, und dass ihre Functionaldeterminante \(H\) nicht identisch verschwindet; fügt man noch die Voraussetzung hinzu, dass die Coefficienten dieser Functionen \NFolio{V71}{434}rationale Zahlen sind, und dass die Form \(H\) \emph{irreductibel}, d. h. nicht zerlegbar ist in Factoren niedrigeren Grades, deren Coefficienten ebenfalls rationale Zahlen sind, so lässt sich umgekehrt beweisen, dass zu diesem Functionensystem ein algebraischer Zahlkörper \(\Omega\) von der oben betrachteten Art gehört. Der Kürze halber führen wir eine Charakteristik \(\varepsilon\) ein, welche folgenden Sinn hat: ist \(\varphi\) irgend eine Function der Coordinaten \(h_\iota\), und ersetzt man die letzteren durch \(h_\iota-\omega\delta h_\iota\), wo \(\omega\) vorläufig eine \emph{willkürliche} Function bedeutet, so geht \(\varphi\) in eine neue Function über, welche mit \(\varepsilon(\varphi)\) bezeichnet werden soll. Aus dieser Definition folgt sofort
\[d\varepsilon(\varphi)=\varepsilon(d\varphi)-\varepsilon(\delta\varphi)d\omega;\tag{31}\]
unter der Voraussetzung, dass die Differentiale \(dh_\iota\) \emph{constant} sind. Hierauf definire man die Function \(\omega\) als Wurzel der Gleichung \(n\)ten Grades
\[\varepsilon(H)=0,\tag{32}\]
welche zufolge (16) vollständig mit der Gleichung (6) übereinstimmt, so lässt sich beweisen, dass \(\omega\) eine \emph{ganze} (homogene) Function ersten Grades, d. h. dass \(dd'\omega=0\) ist, wenn die Differentiale \(dh_\iota\), \(d'h_\iota\) als constant vorausgesetzt werden. In der That ergiebt sich durch successive Differentiation der Identität (32) nach der in (31) ausgesprochenen Regel
\[\varepsilon(\delta H)d\omega=\varepsilon(dH)\tag{33}\]
und
\[\varepsilon(\delta H)^3dd'\omega=\varepsilon(R),\tag{34}\]
wo zur Abkürzung die homogene Function \((3n-4)\)ten Grades
\[\left\{\begin{gathered}\delta H^2dd'H+\delta^2HdHd'H\\ -\delta HdHd'\delta H-\delta Hd'Hd\delta H\end{gathered}\right\}=R\]
gesetzt ist. Dass diese Function \(R\) durch \(H\) theilbar, in Zeichen, dass \(R\equiv 0\) ist\Fn{Dies gilt allgemein von dem Ausdrucke \[d'Hd'''Hdd''H+dHd''Hd'd'''H-d'''HdHd'd''H-d'Hd''Hdd'''H.\]}, ergiebt sich auf folgende Weise.

Aus (30) folgt
\[h_r'\delta H=2H_r'+H\delta h_r'\equiv 2H_r'\]
ferner
\[h_r'\delta^2H=2\delta H_r'+H\delta^2h_r'\equiv 2\delta H_r'\]
und hieraus durch Elimination von \(h_r'\)
\[\delta^2HH_r'-\delta H\delta H_r'\equiv 0;\] \NFolio{V71}{435}da nun zufolge (27) \(dHd'H-Hdd'H\) eine homogene lineare Function der \(n\) Grössen \(H_\iota'\) ist, so folgt auch, dass
\[\delta^2H(dHd'H-Hdd'H)-\delta H\delta(dHd'H-Hdd'H)\equiv 0\]
ist; die linke Seite unterscheidet sich aber von \(R\) nur um Bestandtheile, welche durch \(H\) theilbar sind. Mithin ist \(R=PH\), wo \(P\) eine ganze Function bedeutet, und folglich \(\varepsilon(R)=\varepsilon(P)\varepsilon(H)=0\). Da sich nun aus den Voraussetzungen über \(H\) beweisen lässt, dass \(\varepsilon(\delta H)\) nicht identisch verschwindet, so folgt aus (34) \(dd'\omega=0\), d. h. die Wurzel \(\omega\) der Gleichung (32) ist eine ganze Function ersten Grades; dass sie zugleich homogen ist, versteht sich von selbst, weil \(H\), \(\delta H\ldots\delta^{n-1}H\) und folglich auch \(\omega\) gleichzeitig mit den Coordinaten \(h_\iota\) verschwinden. Setzt man nun
\[\frac{\partial\omega}{\partial h_\iota}=\omega_\iota,\quad\omega=\sum h_\iota\omega_\iota,\tag{1}\]
so ergiebt sich aus (33), dass
\[\sum\delta h_\iota\omega_\iota=\delta\omega=1\tag{35}\]
und
\[\varepsilon\left(\frac{\partial H}{\partial h_\iota}\right)=\varepsilon(\delta H)\omega_\iota\tag{36}\]
ist. Da ferner zufolge (23)
\[\sum\frac{\partial H}{\partial h_\iota}dH_\iota=HdS\equiv 0\]
und
\[\varepsilon(dH_\iota)=dH_\iota-\omega d\delta H_\iota=dH_\iota-\omega dh_\iota\]
ist, so folgt
\[\begin{aligned}0&=\varepsilon(H)dS=\sum\varepsilon\left(\frac{\partial H}{\partial h_\iota}\right)\varepsilon(dH_\iota)\\ &=\varepsilon(\delta H)\sum\omega_\iota(dH_\iota-\omega dh_\iota),\end{aligned}\]
mithin
\[\omega d\omega=\sum dH_\iota\omega_\iota,\tag{3}\]
also auch
\[\omega^2=2\sum H_\iota\omega_\iota,\tag{2}\]
wodurch wir rückwärts zu unseren ursprünglichen Annahmen zurückgekehrt sind; und man kann auch beweisen --- worauf wir hier nicht eingehen wollen --- dass aus den Voraussetzungen über \(H\) die \emph{Unabhängigkeit} der \(n\) Zahlen \(\omega_\iota\) folgt.

\NFolio{V71}{436}Wir fügen diesen Entwicklungen endlich noch folgende leicht zu beweisende Bemerkungen hinzu. Die ausgeführte Form der Gleichung (32) oder (6) ist folgende
\[0=H-\delta H\frac{\omega}{1}+\delta^2H\frac{\omega^2}{1.2}-\delta^3H\frac{\omega^3}{1.2.3}+\cdots;\tag{37}\]
es ist ferner
\[H=\prod\omega=N(\omega),\tag{7}\]
wo das Productzeichen \(\prod\) sich auf alle \(n\) Wurzeln \(\omega\) bezieht; ebenso findet man (wenn man in (3) \(d\) durch \(\delta'\) ersetzt)
\[H=\omega\omega',\tag{8}\]
wo
\[\omega'=\delta'\omega=\sum h_\iota'\omega_\iota\tag{38}\]
zu \(\omega\) adjungirt ist, und
\[S=\sum\omega,\quad 2T=\sum\omega^2,\tag{39}\]
wo die Summenzeichen sich ebenfalls auf alle \(n\) Wurzeln beziehen. Die quadratische Form \(T\) ist charakteristisch für die Anzahl der reellen Wurzeln; bildet man ferner die Hesse'sche Determinante des Productes \(H=\prod\omega\), so ergiebt sich durch Vergleichung mit (29) die Discriminante
\[\Delta(\omega_1,\omega_2\ldots\omega_n)=\sum\pm\frac{\partial^2T}{\partial h_1^2}\cdots\frac{\partial^2T}{\partial h_n^2},\tag{40}\]
was auch umittelbar\Sic{d108} aus (39) folgt.

\Head{\SecMark{V71-s160}{§ 160}§. 160.}
Der Inbegriff \emph{aller} algebraischen Zahlen bildet offenbar ebenfalls einen Körper\Fn{Dass es ausser den algebraischen noch andere, sogenannte \emph{transcendente} Zahlen giebt, ist meines Wissens zuerst von \Name{Liouville} bewiesen (\emph{Sur des classes très-étendues de quantités dont la valeur n'est ni algébrique, ni même réductible à des irrationnelles algébriques;} Journ. de Math. T. XVI. 1851). Man vermuthet, dass die Ludolph'sche Zahl \(\pi\) eine solche transcendente Zahl ist; allein selbst die als specieller Fall hierin enthaltene Behauptung, dass die Quadratur des Zirkels unmöglich sei, ist bis auf den heutigen Tag noch nicht erwiesen. (Vergl. \emph{Euler: De relatione inter ternas pluresve quantitates instituenda.} §. 10. Opusc. anal. T. II. 1785.)}. Wir wollen nun, indem wir unserem eigentlichen \NFolio{V71}{437}Gegenstande näher treten, eine Zahl \(\alpha\) eine \emph{ganze algebraische Zahl} nennen, wenn sie die Wurzel einer Gleichung ist, deren Coefficienten rationale ganze Zahlen sind, wobei wir ein- für allemal bemerken, dass wir unter den \emph{Coefficienten} einer Function \(m\)ten Grades
\[F(x)=cx^m+c_1x^{m-1}+c_2x^{m-2}+\cdots+c_m\]
oder der Gleichung \(F(x)=0\) stets die \(m\) Quotienten
\[-\frac{c_1}{c},\quad+\frac{c_2}{c}\cdots(-1)^m\frac{c_m}{c}\]
verstehen. Aus dieser Erklärung folgt zunächst, dass eine rationale Zahl stets und nur dann eine ganze algebraische Zahl ist, wenn sie eine ganze Zahl im gewöhnlichen Sinne des Wortes ist (vergl. §. 5, 4.); diese Zahlen wollen wir von jetzt ab \emph{rationale ganze Zahlen}, alle algebraischen ganzen Zahlen aber kurz \emph{ganze Zahlen} nennen. Dieses vorausgeschickt, schreiten wir zum Beweise der folgenden Fundamentalsätze.

1. \emph{Die Summe, die Differenz und das Product zweier ganzen Zahlen \(\alpha\), \(\beta\) sind wieder ganze Zahlen.}

Sind \(a\), \(b\) resp. die Grade der Gleichungen \(\varphi(\alpha)=0\), \(\psi(\beta)=0\), deren Coefficienten rationale ganze Zahlen sind, und bezeichnet man mit \(\omega_1\), \(\omega_2\ldots\omega_n\) die sämmtlichen \(ab\) Producte von der Form \(\alpha^{a'}\beta^{b'}\), wo \(a'\) irgend eine der Zahlen \(0\), \(1\), \(2\ldots(a-1)\), und \(b'\) irgend eine der Zahlen \(0\), \(1\), \(2\ldots(b-1)\) bedeutet, so wird, wenn \(\omega=\alpha+\beta\), oder \(=\alpha-\beta\), oder \(=\alpha\beta\) ist, jedes der \(n\) Producte \(\omega\omega_1\), \(\omega\omega_2\ldots\omega\omega_n\) mit Zuziehung der Gleichungen \(\varphi(\alpha)=0\), \(\psi(\beta)=0\) auf die Form \(r_1\omega_1+r_2\omega_2+\cdots+r_n\omega_n\) gebracht werden können, wo \(r_1\), \(r_2\ldots r_n\) rationale ganze Zahlen sind. Eliminirt man die \(n\) Grössen \(\omega_1\), \(\omega_2\ldots\omega_n\) aus diesen \(n\) Gleichungen, so ergiebt sich für \(\omega\) eine Gleichung vom \(n\)ten Grade (wie (6) in \Go{de-V71-s159}{§. 159}), deren Coefficienten rationale ganze Zahlen sind, was zu beweisen war (vergl. §. 139).

2. Die ganze Zahl \(\alpha\) heisst \emph{theilbar} durch die ganze Zahl \(\beta\), oder ein \emph{Multiplum} von \(\beta\), wenn der Quotient \(\alpha:\beta\) ebenfalls eine ganze Zahl ist; umgekehrt heisst \(\beta\) ein \emph{Divisor} oder \emph{Theiler} von \(\alpha\) (vergl. §. 3). Ebenso setzen wir \(\alpha\equiv\beta\Mod{\gamma}\), wenn \(\alpha-\beta\) durch \(\gamma\) theilbar ist, und nennen \(\alpha\), \(\beta\) \emph{congruent nach dem Modul} \(\gamma\) (vergl. §. 17). Man erkennt sofort (zufolge 1.), dass die Sätze des §. 3 und auch die des §. 17 (mit \emph{vorläufiger} Ausnahme von 6. und 8.; vergl. \Go{de-V71-s164}{§. 164}, 3.) ihre Gültigkeit behalten.

\NFolio{V71}{438}3. \emph{Jede Wurzel \(\omega\) einer Gleichung, deren Coefficienten ganze Zahlen sind, ist ebenfalls eine ganze Zahl.}

Ist \(\omega\) die Wurzel einer Gleichung \(m\)ten Grades \(F(\omega)=0\), deren Coefficienten \(\alpha\), \(\beta\ldots\) ganze Zahlen sind, sind ferner \(a\), \(b\ldots\) resp. die Grade der mit rationalen ganzen Coefficienten behafteten Gleichungen \(\varphi(\alpha)=0\), \(\psi(\beta)=0\ldots\), so führe man die sämmtlichen \(mab\ldots\) Producte \(\omega_1\), \(\omega_2\ldots\omega_n\) von der Form \(\omega^{m'}\alpha^{a'}\beta^{b'}\ldots\) ein, wo die ganzen rationalen Exponenten den Bedingungen \(0\leqq m'<m\), \(0\leqq a'<a\), \(0\leqq b'<b\ldots\) genügen; dann lässt sich vermöge der Gleichungen \(F(\omega)=0\), \(\varphi(\alpha)=0\), \(\psi(\beta)=0\ldots\) jedes der \(n\) Producte \(\omega\omega_1\), \(\omega\omega_2\ldots\omega\omega_n\) wieder in die Form \(r_1\omega_1+r_2\omega_2+\cdots+r_n\omega_n\) bringen, wo \(r_1\), \(r_2\ldots r_n\) rationale ganze Zahlen bedeuten, und hieraus folgt unmittelbar die Richtigkeit des Satzes.

Ist daher z. B. \(\alpha\) eine ganze Zahl, und \(r\) eine beliebige (ganze oder gebrochene) \emph{positive} rationale Zahl, so ist auch \(\alpha^r\) eine ganze Zahl (vergl. §. 5, 4.).

4. Bekanntlich lassen sich die Begriffe der Theilbarkeit und des Vielfachen von den ganzen rationalen Zahlen unmittelbar auf die ganzen rationalen Functionen übertragen, und es giebt einen Algorithmus zur Auffindung des grössten gemeinschaftlichen Divisors \(\varphi(x)\) zweier gegebenen Functionen \(F(x)\), \(f(x)\), welcher demjenigen der Zahlentheorie (§. 4) vollständig analog ist. Sind die Coefficienten von \(F(x)\) und \(f(x)\) sämmtlich in einem Körper \(K\) enthalten, so werden auch die Coefficienten von \(\varphi(x)\) Zahlen des Körpers \(K\) sein, weil sie durch Addition, Multiplication, Subtraction und Division aus den Coefficienten von \(F(x)\) und \(f(x)\) entstehen. Hieraus folgt leicht, dass, wenn \(\alpha\) die Wurzel einer solchen Gleichung \(F(\alpha)=0\) ist, deren Coefficienten Zahlen des Körpers \(K\) sind, nothwendig auch eine solche Gleichung \(\varphi(\alpha)=0\) von \emph{niedrigstem Grade} existiren muss, welche \emph{irreductibel in \(K\)} heissen soll und welche offenbar keine anderen Wurzeln besitzen kann als die Gleichung \(F(\alpha)=0\). Hieraus folgt der Satz:

\emph{Ist \(\alpha\) eine ganze Zahl, und \(K\) ein bestimmter Körper, so sind alle Coefficienten der in \(K\) irreductibelen Gleichung \(\varphi(\alpha)=0\) ganze Zahlen.}

Denn weil \(\alpha\) eine ganze Zahl, also die Wurzel einer Gleichung \(F(\alpha)=0\) ist, deren Coefficienten rationale ganze Zahlen und folglich \NFolio{V71}{439}auch Zahlen des Körpers \(K\) sind (\Go{de-V71-s159}{§. 159}), so kann die in \(K\) irreductibele Gleichung \(\varphi(\alpha)=0\), welcher \(\alpha\) genügt, nur ganze Zahlen zu Wurzeln haben; da aber die Coefficienten einer Gleichung durch Addition und Multiplication aus ihren Wurzeln entstehen, so sind (zufolge 1.) auch die Coefficienten der Gleichung \(\varphi(\alpha)=0\) ganze Zahlen, was zu beweisen war.

Der einfachste Fall, in welchem \(K\) der Körper der rationalen Zahlen ist, findet sich bei \Name{Gauss}\Fn{\emph{D. A.} art. 42.}.

5. \emph{Ist \(\varrho\) irgend eine algebraische Zahl, so giebt es immer unendlich viele (von Null verschiedene) rationale ganze Zahlen \(h\) von der Beschaffenheit, dass \(h\varrho\) eine ganze Zahl wird, und zwar stimmen diese sämmtlichen Zahlen \(h\) mit den sämmtlichen rationalen Vielfachen der kleinsten unter ihnen überein.}

Da \(\varrho\) eine algebraische Zahl, also die Wurzel einer Gleichung von der Form
\[c\varrho^m+c_1\varrho^{m-1}+c_2\varrho^{m-2}+\cdots+c_m=0\]
ist, wo \(c\), \(c_1\), \(c_2\ldots c_m\) rationale ganze Zahlen bedeuten, so ergiebt sich durch Multiplication mit \(c^{m-1}\), dass \(c\varrho\) eine ganze Zahl ist. Sind ferner \(a\varrho\), \(b\varrho\) ganze Zahlen, wo \(a\), \(b\) rationale ganze Zahlen bedeuten, deren grösster gemeinschaftlicher Theiler \(=h\) ist, so folgt leicht (aus 1. und §. 4), dass auch \(h\varrho\) eine ganze Zahl ist. Hieraus ergiebt sich unmittelbar der zu beweisende Satz.

6. Versteht man unter einer \emph{Einheit} eine ganze Zahl \(\varepsilon\), welche in \emph{allen} ganzen Zahlen aufgeht, so ist zunächst erforderlich, dass sie auch in \(1\) aufgeht, dass also \(1=\varepsilon\varepsilon'\), und \(\varepsilon'\) eine ganze Zahl ist; wenn nun
\[\varepsilon^m+c_1\varepsilon^{m-1}+\cdots+c_m=0\]
die im Körper der rationalen Zahlen irreductibele Gleichung ist, welcher \(\varepsilon\) genügt, so muss (zufolge 4.) \(c_m=\pm 1\) sein, weil \(\varepsilon'\) der ebenfalls irreductibelen Gleichung
\[c_m\varepsilon'^m+c_{m-1}\varepsilon'^{m-1}+\cdots+c_1\varepsilon'+1=0\]
genügt; umgekehrt, ist dies der Fall, so geht \(\varepsilon\) in \(1\) und folglich in allen ganzen Zahlen auf, ist also eine Einheit. Die Anzahl der Einheiten ist offenbar unbegrenzt.

Ist \(\alpha\) theilbar durch \(\alpha'\), und sind \(\varepsilon\), \(\varepsilon'\) irgend welche Einheiten, so ist offenbar auch \(\varepsilon\alpha\) durch \(\varepsilon'\alpha'\) theilbar; hinsichtlich der Theilbarkeit verhalten sich daher alle Zahlen \(\varepsilon\alpha\), welche den sämmtlichen \NFolio{V71}{440}Einheiten \(\varepsilon\) entsprechen, genau wie \(\alpha\). Zwei ganze Zahlen, deren Quotient keine Einheit ist, wollen wir \emph{wesentlich verschieden} nennen.

7. Will man nun den Begriff der \emph{Primzahl} so fassen, dass sie ausser sich selbst und den Einheiten keine wesentlich verschiedene Theiler besitzt und auch selbst keine Einheit ist, so erkennt man sofort, dass gar keine solche Zahl existirt; ist nämlich \(\alpha\) eine ganze Zahl, aber keine Einheit, so besitzt sie immer unendlich viele wesentlich verschiedene Divisoren, z. B. die Zahlen \(\sqrt{\alpha}\), \(\sqrt[3]{\alpha}\), \(\sqrt[4]{\alpha}\) u. s. f., welche (zufolge 3.) ganze Zahlen sind.

Dagegen lässt sich der Begriff von \emph{relativen Primzahlen} vollständig definiren, und diese Frage wird uns überhaupt auf den richtigen Weg leiten, welcher bei den ferneren Untersuchungen einzuschlagen ist. Da von einem grössten gemeinschaftlichen Theiler zweier ganzen Zahlen \emph{vorläufig} (vergl. \Go{de-V71-s164}{§. 164}, 3.) nicht gesprochen werden kann, so ist es auch unmöglich, die Definition von relativen Primzahlen so zu fassen, wie sie in der Theorie der rationalen Zahlen aufgestellt wird (§. 5); aber aus dieser Definition ergaben sich mehrere Sätze, deren jeder umgekehrt das Verhalten zweier relativen Primzahlen vollständig charakterisirt, ohne die Kenntniss ihrer sämmtlichen Divisoren vorauszusetzen. Ein solcher Satz ist z. B. der folgende (§. 7): Sind \(a\), \(b\) relative Primzahlen, so ist jede durch \(a\) und \(b\) theilbare Zahl auch durch \(ab\) theilbar. Dieser Satz lässt sich in der That umkehren: Ist jede durch \(a\) und \(b\) theilbare Zahl auch durch \(ab\) theilbar, so sind \(a\), \(b\) relative Primzahlen. Hätten nämlich die beiden Zahlen \(a=ha'\), \(b=hb'\) einen gemeinschaftlichen Theiler \(h>1\), so wäre \(ha'b'\) eine durch \(a\) und \(b\), aber nicht durch \(ab\) theilbare Zahl.

Diese Betrachtung veranlasst uns, folgende für das Gebiet aller ganzen algebraischen Zahlen gültige Erklärung aufzustellen:

\emph{Zwei von Null verschiedene ganze Zahlen \(\alpha\), \(\beta\) heissen relative Primzahlen, wenn jede durch \(\alpha\) und \(\beta\) theilbare Zahl auch durch \(\alpha\beta\) theilbar ist.}

Vor Allem bemerken wir, dass zwei relative Primzahlen im alten Sinne des Wortes, d. h. zwei rationale ganze Zahlen \(a\), \(b\), deren grösster gemeinschaftlicher Divisor \(=1\) ist, auch im neuen Sinne relative Primzahlen bleiben; ist nämlich eine ganze algebraische Zahl \(\gamma\) theilbar durch \(a\) und \(b\), so ist der Quotient \(\varrho=\gamma:ab\) eine algebraische Zahl der Art, dass \(a\varrho\) und \(b\varrho\) ganze Zahlen sind; mithin muss (zufolge 5.) auch \(\varrho\) eine ganze Zahl, also \(\gamma\) theilbar durch \NFolio{V71}{441}\(ab\) sein, was zu beweisen war. Dass ferner umgekehrt zwei relative Primzahlen im neuen Sinne des Wortes, welche zugleich rational sind, auch relative Primzahlen im alten Sinne sind, versteht sich zufolge der der neuen Erklärung vorausgeschickten Erörterung von selbst.

Wir nennen ferner die ganzen Zahlen \(\alpha\), \(\beta\), \(\gamma\), \(\delta\ldots\) kurz relative Primzahlen, wenn jede von ihnen relative Primzahl zu jeder der andern ist (vergl. §. 6); ist dann eine ganze Zahl \(\omega\) durch jede von ihnen theilbar, so ist sie auch durch ihr Product theilbar (vergl. §. 7), weil, wie man leicht findet, auch der folgende Satz (§. 5, 3.) seine Gültigkeit behält: Ist jede der Zahlen \(\alpha'\), \(\beta'\), \(\gamma'\ldots\) relative Primzahl zu jeder der Zahlen \(\alpha''\), \(\beta''\), \(\gamma''\), \(\delta''\ldots\), so sind auch die Producte \(\alpha'\beta'\gamma'\ldots\) und \(\alpha''\beta''\gamma''\delta''\ldots\) relative Primzahlen und umgekehrt.

Aber wie soll man definitiv entscheiden, ob zwei gegebene ganze Zahlen \(\alpha\), \(\beta\) relative Primzahlen sind? Man könnte versuchen, folgenden Weg einzuschlagen. Da \(\alpha^{-1}\) und \(\beta^{-1}\) algebraische Zahlen sind, so giebt es (zufolge 5.) immer zwei kleinste positive ganze rationale Zahlen \(a\), \(b\) von der Art, dass \(a\alpha^{-1}\) und \(b\beta^{-1}\) ganze Zahlen, d. h. dass \(a\), \(b\) resp. durch \(\alpha\), \(\beta\) theilbar werden; zeigt sich nun, dass \(a\), \(b\) relative Primzahlen sind, so sind auch \(\alpha\), \(\beta\) gewiss relative Primzahlen. Aber man muss sich hüten zu glauben, dass auch das Umgekehrte Statt findet, dass also die \emph{kleinsten rationalen Multipla} \(a\), \(b\) von zwei relativen Primzahlen \(\alpha\), \(\beta\) nothwendig selbst relative Primzahlen sein müssen. So z. B. sind in der That die beiden conjugirten Zahlen \(\alpha=2+i\) und \(\beta=2-i\) relative Primzahlen, und doch ist \(a=b=5\). Eine wesentliche Reduction unserer Aufgabe wird aber durch den folgenden Satz bewirkt:

\emph{Wenn zwei ganze Zahlen \(\alpha\), \(\beta\) sich in einem Körper \(K\), dem sie selbst angehören, als relative Primzahlen bewähren, d. h. wenn jede durch \(\alpha\) und \(\beta\) theilbare Zahl des Körpers \(K\) auch durch \(\alpha\beta\) theilbar ist; so sind \(\alpha\), \(\beta\) wirklich relative Primzahlen.}

Ist nämlich \(\omega\) irgend eine durch \(\alpha\) und durch \(\beta\) theilbare ganze Zahl, und ist
\[\omega^m+\gamma_1\omega^{m-1}+\gamma_2\omega^{m-2}+\cdots+\gamma_m=0\]
die in \(K\) irreductibele Gleichung, welcher \(\omega\) genügt, so sind (zufolge 4.) die Zahlen \(\gamma_1\), \(\gamma_2\ldots\gamma_m\) ganze Zahlen des Körpers \(K\); da ferner \NFolio{V71}{442}die ganzen Zahlen \(\alpha'=\omega:\alpha\) und \(\beta'=\omega:\beta\) resp. den in \(K\) irreductibelen Gleichungen
\[\begin{gathered}(\alpha\alpha')^m+\gamma_1(\alpha\alpha')^{m-1}+\cdots+\gamma_m=0\\ (\beta\beta')^m+\gamma_1(\beta\beta')^{m-1}+\cdots+\gamma_m=0\end{gathered}\]
genügen, so sind (zufolge 4.) auch die Quotienten \(\gamma_n:\alpha^n\) und \(\gamma_n:\beta^n\) ganze Zahlen des Körpers \(K\); da ferner nach Voraussetzung jede durch \(\alpha\) und \(\beta\) theilbare Zahl des Körpers \(K\) auch durch \(\alpha\beta\) theilbar ist, so ergiebt sich leicht, dass auch jede durch \(\alpha^n\) und \(\beta^n\) theilbare Zahl \(\gamma_n\) des Körpers \(K\) durch \(\alpha^n\beta^n\) theilbar, also von der Form \(\alpha^n\beta^n\gamma_n'\) ist, wo \(\gamma_n'\) eine ganze Zahl bedeutet; setzt man nun \(\omega=\alpha\beta\omega'\), so genügt \(\omega'\) der Gleichung
\[\omega'^m+\gamma_1'\omega'^{m-1}+\cdots+\gamma_m'=0,\]
deren Coefficienten ganze Zahlen sind; mithin ist \(\omega'\) (zufolge 3.) eine ganze Zahl, d. h. \(\omega\) ist auch theilbar durch \(\alpha\beta\), was zu beweisen war.

Hieraus geht hervor, dass man, um das gegenseitige Verhalten zweier ganzen Zahlen \(\alpha\), \(\beta\) zu untersuchen, nur den kleinsten Körper \(K\) zu bilden braucht, welchem sie beide angehören; und dieser Körper ist, wie man leicht erkennt, immer von der im vorigen Paragraphen betrachteten Beschaffenheit.

\Head{\SecMark{V71-s161}{§ 161}§. 161.}
Um den späteren Verlauf der Darstellung nicht zu unterbrechen, schalten wir hier eine sehr allgemeine Betrachtung ein, welche für die nachfolgenden, sowie für viele andere, unserem Gegenstande fremde Untersuchungen von grossem Nutzen ist.

1. Ein System \(\mathfrak{a}\) von reellen oder complexen Zahlen \(\alpha\), deren \emph{Summen} und \emph{Differenzen} demselben System \(\mathfrak{a}\) angehören, soll ein \emph{Modul} heissen; wenn die Differenz zweier Zahlen \(\omega\), \(\omega'\) in \(\mathfrak{a}\) enthalten ist, so wollen wir sie \emph{congruent nach \(\mathfrak{a}\)} nennen und dies durch die Congruenz
\[\omega\equiv\omega'\Mod{\mathfrak{a}}\]
andeuten. Solche Congruenzen können addirt, subtrahirt und folglich auch mit beliebigen ganzen rationalen Zahlen multiplicirt werden, wie Gleichungen. Da je zwei einer dritten congruente Zahlen \NFolio{V71}{443}auch einander congruent sind, so kann man alle existirenden Zahlen in \emph{Classen} \(\Mod{\mathfrak{a}}\) eintheilen, indem man je zwei congruente Zahlen in dieselbe Classe, je zwei incongruente in zwei verschiedene Classen aufnimmt.

2. Wenn alle Zahlen eines Moduls \(\mathfrak{a}\) auch Zahlen eines Moduls \(\mathfrak{d}\) sind, so heisse \(\mathfrak{a}\) ein \emph{Vielfaches} von \(\mathfrak{d}\), und \(\mathfrak{d}\) ein \emph{Theiler} von \(\mathfrak{a}\); oder wir sagen auch, \(\mathfrak{d}\) gehe in \(\mathfrak{a}\) auf, \(\mathfrak{a}\) sei theilbar durch \(\mathfrak{d}\). Aus jeder Congruenz \(\omega\equiv\omega'\Mod{\mathfrak{a}}\) folgt auch \(\omega\equiv\omega'\Mod{\mathfrak{d}}\). Offenbar \emph{besteht} \(\mathfrak{d}\) aus einer endlichen oder unendlichen Anzahl von Classen \(\Mod{\mathfrak{a}}\).

Sind \(\mathfrak{a}\), \(\mathfrak{b}\) irgend zwei Moduln, so bilden alle die Zahlen, welche gleichzeitig in \(\mathfrak{a}\) und in \(\mathfrak{b}\) enthalten sind, das \emph{kleinste} gemeinschaftliche Vielfache \(\mathfrak{m}\) von \(\mathfrak{a}\) und \(\mathfrak{b}\), weil jedes gemeinschaftliche Vielfache von \(\mathfrak{a}\) und \(\mathfrak{b}\) auch durch den Modul \(\mathfrak{m}\) theilbar ist. Durchläuft \(\alpha\) alle Zahlen des Moduls \(\mathfrak{a}\), \(\beta\) alle Zahlen des Moduls \(\mathfrak{b}\), so bilden die Zahlen \(\alpha+\beta\) den \emph{grössten} gemeinschaftlichen Theiler\Sic{d109} von \(\mathfrak{a}\) und \(\mathfrak{b}\), weil jeder gemeinschaftliche Theiler von \(\mathfrak{a}\) und \(\mathfrak{b}\) auch in dem Modul \(\mathfrak{d}\) aufgeht.

3. Sind \(\omega_1\), \(\omega_2\ldots\omega_n\) gegebene Zahlen, so bilden alle Zahlen von der Form
\[\omega=h_1\omega_1+h_2\omega_2+\cdots+h_n\omega_n,\tag{1}\]
wo \(h_1\), \(h_2\ldots h_n\) alle ganzen rationalen Zahlen durchlaufen, einen \emph{endlichen} Modul \(\mathfrak{o}\), und wir wollen den Complex der \(n\) Zahlen \(\omega_1\), \(\omega_2\ldots\omega_n\), mögen sie abhängig oder unabhängig von einander sein, eine \emph{Basis} des Moduls \(\mathfrak{o}\) nennen. Dann besteht folgender Satz:

\emph{Wenn alle Zahlen \(\omega\) eines endlichen Moduls \(\mathfrak{o}\) durch Multiplication mit rationalen, von Null verschiedenen Zahlen in Zahlen eines Moduls \(\mathfrak{m}\) verwandelt werden können, so enthält \(\mathfrak{o}\) nur eine endliche Anzahl incongruenter Zahlen \(\Mod{\mathfrak{m}}\).}

Da es nämlich \(n\) rationale, von Null verschiedene Zahlen \(r_1\), \(r_2\ldots r_n\) der Art giebt, dass die Producte \(r_1\omega_1\), \(r_2\omega_2\ldots r_n\omega_n\) in \(\mathfrak{m}\) enthalten sind, so giebt es auch eine ganze rationale, von Null verschiedene Zahl \(s\) der Art, dass alle Producte \(s\omega\equiv 0\Mod{\mathfrak{m}}\) sind. Lässt man daher jede der \(n\) ganzen rationalen Zahlen \(h_1\), \(h_2\ldots h_n\) ein vollständiges Restsystem \(\Mod{s}\) durchlaufen, so entstehen \(s^n\) Zahlen \(\omega\) von der Form (1), und jede Zahl des Moduls \(\mathfrak{o}\) ist wenigstens einer derselben congruent \(\Mod{\mathfrak{m}}\); mithin ist die Anzahl der in \(\mathfrak{o}\) enthaltenen, nach \(\mathfrak{m}\) incongruenten Zahlen \emph{höchstens} \(=s^n\), was zu beweisen war.

\NFolio{V71}{444}Allein es ist wichtig, die Anzahl dieser incongruenten Zahlen \emph{genau} zu bestimmen. Zu diesem Zweck betrachten wir das kleinste gemeinschaftliche Vielfache \(\mathfrak{a}\) der beiden Moduln \(\mathfrak{o}\) und \(\mathfrak{m}\); da je zwei nach \(\mathfrak{m}\) congruente Zahlen \(\omega\), \(\omega'\) des Modul\Sic{d110} \(\mathfrak{o}\) auch nach \(\mathfrak{a}\) congruent sind, und umgekehrt, so ist unsere Aufgabe die, die Anzahl der Classen \(\Mod{\mathfrak{a}}\) zu bestimmen, aus welchen \(\mathfrak{o}\) besteht. Wir suchen daher zunächst die allgemeine Form aller in \(\mathfrak{a}\) enthaltenen Zahlen
\[\alpha=k_1\omega_1+k_2\omega_2+\cdots+k_n\omega_n\tag{2}\]
aufzustellen, wo \(k_1\), \(k_2\ldots k_n\) jedenfalls ganze rationale Zahlen bedeuten. Ist nun \(r\) ein bestimmter Index aus der Reihe \(1\), \(2\ldots n\), so giebt es unter allen den Zahlen \(\alpha=\theta_r\), in welchen \(k_{r+1}=0\), \(k_{r+2}=0\ldots k_n=0\) ist, auch solche, in denen \(k_r\) von Null verschieden ist (z. B. \(s\omega_r\)), und unter diesen sei
\[\alpha_r=a_1^{(r)}\omega_1+a_2^{(r)}\omega_2+\cdots+a_r^{(r)}\omega_r\tag{3}\]
eine solche, in welcher \(k_r\) den \emph{kleinsten} positiven Werth \(a_r^{(r)}\) besitzt. Dann leuchtet ein, dass der Werth von \(k_r\) in jeder Zahl \(\theta_r\) durch \(a_r^{(r)}\) theilbar, also von der Form \(a_r^{(r)}x_r\) ist, wo \(x_r\) eine ganze rationale Zahl bedeutet, und dass folglich \(\theta_r-x_r\alpha_r=\theta_{r-1}\) eine Zahl \(\alpha\) ist, in welcher \(k_r\), \(k_{r+1}\ldots k_n\) verschwinden. Hieraus folgt sofort, dass, nachdem man für jeden Index \(r\) eine solche particuläre Zahl \(\alpha_r\) des Moduls \(\mathfrak{a}\) aufgestellt hat\Fn{Das System dieser \(n\) particulären Zahlen wird ein vollständig bestimmtes, wenn man die Bedingung hinzufügt, dass \(0\leqq a_r^{(r')}<a_r^{(r)}\) sein soll, wenn \(r'>r\) ist.}, jede Zahl \(\alpha\) gewiss in die Form
\[\alpha=x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n\tag{4}\]
gebracht werden kann, wo \(x_1\), \(x_2\ldots x_n\) ganze rationale Zahlen bedeuten, aus welchen die in der Form (2) vorkommenden Zahlen \(k_1\), \(k_2\ldots k_n\) durch die Gleichungen
\[k_r=a_r^{(r)}x_r+a_r^{(r+1)}x_{r+1}+\cdots+a_r^{(n)}x_n\tag{5}\]
abgeleitet werden; und umgekehrt sind alle Zahlen \(\alpha\) von der Form (4) in \(\mathfrak{a}\) enthalten.

Ist nun eine Zahl \(\omega\) von der Form (1) gegeben, sind also \(h_1\), \(h_2\ldots h_n\) gegebene rationale ganze Zahlen, so sind \emph{alle} Zahlen \(\omega'\) des Moduls \(\mathfrak{o}\), welche ihr nach \(\mathfrak{m}\) congruent sind, welche also eine Classe \(\Mod{\mathfrak{a}}\) bilden, von der Form
\[\omega'=\omega+\alpha=h_1'\omega_1+h_2'\omega_2+\cdots+h_n'\omega_n,\tag{6}\] \NFolio{V71}{445}wo zufolge (5)
\[h_r'=h_r+a_r^{(r)}x_r+a_r^{(r+1)}x_{r+1}+\cdots+a_r^{(n)}x_n\]
ist, und hieraus folgt, dass man successive die willkürlichen rationalen ganzen Zahlen \(x_n\), \(x_{n-1}\ldots x_2\), \(x_1\) stets und nur auf eine einzige Art so bestimmen kann, dass die \(n\) Zahlen \(h_r'\) den Bedingungen
\[0\leqq h_r'<a_r^{(r)}\tag{7}\]
genügen. In jeder Classe existirt daher ein und nur ein \emph{Repräsentant} \(\omega'\) von der Form (6), welcher diesen Bedingungen (7) genügt; mithin ist die \emph{Anzahl} der verschiedenen Classen \(\Mod{\mathfrak{a}}\), aus welchen der Modul \(\mathfrak{o}\) besteht, gleich dem Producte \(a_1'a_2''\ldots a_n^{(n)}\), d. h. gleich der \emph{Determinante} des Coefficientensystems in den \(n\) particulären Zahlen \(\alpha_r\) von der Form (3), welche eine Basis von \(\mathfrak{a}\) bilden\Fn{Die weitere Entwicklung der allgemeinen Theorie der Moduln würde uns hier zu weit führen (vergl. \Go{de-V71-s163}{§. 163}); wir erwähnen nur noch folgenden Satz: Sind die Basiszahlen eines endlichen Moduls von einander abhängig, so giebt es immer eine aus unabhängigen Zahlen bestehende Basis desselben Moduls. Die eleganteste Methode, die neue Basis aufzufinden, besteht in einer Verallgemeinerung der von \Name{Gauss} angewandten Behandlung der partialen Determinanten (\emph{D. A.} artt. 234, 236, 279).}.

\Head{\SecMark{V71-s162}{§ 162}§. 162.}
Wir beschränken uns von jetzt an auf die Untersuchung der ganzen Zahlen, welche in einem endlichen Körper \(\Omega\) (\Go{de-V71-s159}{§. 159}) enthalten sind.

1. Da jede algebraische Zahl (zufolge \Go{de-V71-s160}{§. 160}, 5.) durch Multiplication mit einer rationalen ganzen von Null verschiedenen Zahl in eine ganze Zahl verwandelt werden kann, so dürfen wir annehmen, dass die Zahlen \(\omega_1\), \(\omega_2\ldots\omega_n\), welche eine Basis des Körpers \(\Omega\) bilden, sämmtlich \emph{ganze} Zahlen sind, und es wird dann (zufolge \Go{de-V71-s160}{§. 160}, 1.) jede Zahl
\[\omega=\sum h_\iota\omega_\iota\tag{1}\]
gewiss eine ganze Zahl sein, wenn ihre Coordinaten \(h_\iota\) rationale ganze Zahlen sind; aber dies lässt sich im Allgemeinen nicht umkehren, d. h. es kann \(\omega\) sehr wohl eine ganze Zahl sein, auch wenn ihre Coordinaten theilweise oder sämmtlich gebrochene Zahlen \NFolio{V71}{446}sind. Dies ist einer der wichtigsten Puncte der Theorie und muss deshalb vor Allem aufgeklärt werden.

Wir schicken zunächst die einleuchtende Bemerkung voraus, dass die Discriminante (\Go{de-V71-s159}{§. 159}, (10)) eines jeden Systems von \(n\) unabhängigen ganzen Zahlen gewiss eine von Null verschiedene rationale und zwar \emph{ganze} Zahl ist, weil sie durch Addition, Subtraction und Multiplication aus lauter ganzen Zahlen gebildet ist. Giebt es nun wirklich in \(\Omega\) eine \emph{ganze} Zahl
\[\beta=\frac{\sum k_\iota\omega_\iota}{s}\tag{2}\]
wo \(s\), \(k_1\), \(k_2\ldots k_n\) ganze rationale Zahlen ohne gemeinschaftlichen Theiler bedeuten, deren erste \(s>1\) ist, so behaupten wir, dass \(s^2\) in der Discriminante \(\Delta(\omega_1,\omega_2\ldots\omega_n)\) aufgeht, und dass man eine neue Basis von ganzen Zahlen \(\beta_1\), \(\beta_2\ldots\beta_n\) aufstellen kann, deren Discriminante absolut genommen \(<\Delta(\omega_1,\omega_2\ldots\omega_n)\) ist.

Um dies zu beweisen, bezeichnen wir mit \(\mathfrak{m}\) den aus allen durch \(s\) theilbaren ganzen Zahlen bestehenden Modul, ebenso mit \(\mathfrak{o}\) das System aller Zahlen \(\omega\) von der Form (1), deren Coordinaten \(h_\iota\) \emph{ganze} Zahlen sind; da jedes Product \(s\omega\) eine Zahl des Moduls \(\mathfrak{m}\) ist, so können wir die allgemeine Untersuchung des vorigen Paragraphen auf unsern Fall anwenden. Alle durch \(s\) theilbaren Zahlen \(\alpha\) des Systems \(\mathfrak{o}\) sind daher von der Form
\[\alpha=\sum x_\iota\alpha_\iota=s\sum x_\iota\beta_\iota,\]
wo die \(n\) Zahlen \(\alpha_\iota=s\beta_\iota\) particuläre Zahlen \(\alpha\), also die \(\beta_\iota\) \emph{ganze} Zahlen des Körpers \(\Omega\), und die \(x_\iota\) willkürliche rationale ganze Zahlen bedeuten.

Da nun alle Zahlen \(s\omega\) auch solche Zahlen \(\alpha\) sind, so kann man
\[\omega_r=\sum b_\iota^{(r)}\beta_\iota,\quad\Delta(\omega_1,\omega_2\ldots\omega_n)=b^2\Delta(\beta_1,\beta_2\ldots\beta_n)\]
setzen, wo die Coefficienten \(b_\iota^{(r)}\) rationale ganze Zahlen sind, und \(b\) die aus ihnen gebildete Determinante bedeutet; durch Umkehrung ergiebt sich, dass die \(n\) Producte \(b\beta_\iota\), mithin auch alle Quotienten \(b\alpha:s\) \emph{Zahlen des Systems} \(\mathfrak{o}\) sind.

Wenden wir dies Resultat auf die obige Voraussetzung (2) an, dass die Zahl \(\beta\) eine ganze Zahl, ihr Zähler \(\sum k_\iota\omega_\iota\) also eine Zahl \(\alpha\) ist, obgleich die Zahlen \(s\), \(k_1\), \(k_2\ldots k_n\) keinen gemeinschaftlichen Theiler haben, so folgt unmittelbar, dass \(b\) \emph{durch \(s\) theilbar} ist, wodurch zugleich die obigen Behauptungen erwiesen sind.

\NFolio{V71}{447}Da nun die Discriminante eines jeden Systems von \(n\) unabhängigen ganzen Zahlen des Körpers \(\Omega\) eine von Null verschiedene ganze rationale Zahl ist, so giebt es unter allen diesen Discriminanten eine solche, deren Werth --- abgesehen vom Vorzeichen --- ein \emph{Minimum} ist, und aus der vorstehenden Untersuchung folgt unmittelbar, dass, wenn eine Basis aus solchen ganzen Zahlen \(\omega_1\), \(\omega_2\ldots\omega_n\) besteht, deren Discriminante diesen Minimumwerth besitzt, die entsprechenden Coordinaten \(h_\iota\) einer jeden \emph{ganzen} Zahl \(\omega\) des Körpers nothwendig \emph{ganze} rationale Zahlen sein müssen. Eine solche Basis \(\omega_1\), \(\omega_2\ldots\omega_n\) wollen wir eine \emph{Grundreihe} des Körpers \(\Omega\) nennen; aus ihr ergeben sich alle anderen Grundreihen desselben Körpers, wenn man \(n\) ganze Zahlen \(\omega\) von der Form (1) so wählt, dass die aus den \(n^2\) zugehörigen Coordinaten gebildete Determinante \(=\pm 1\) wird.

Die wichtigste Rolle spielt aber die Minimaldiscriminante selbst, sowohl hinsichtlich der inneren\Fn{Vergl. \emph{Kronecker: Ueber die algebraisch auflösbaren Gleichungen} (Monatsbericht der Berliner Ak. 14. April 1856).} Constitution des Körpers \(\Omega\), als auch hinsichtlich seiner Verwandtschaft mit anderen Körpern\Fn{Die erste Spur dieser Beziehungen hat sich bei einer schönen Untersuchung von \Name{Kronecker} gezeigt (\emph{Mémoire sur les facteurs irréductibles de l'expression} \(x^n-1\); Journ. de Math., p. p. Liouville; T. XIX. 1854). Um den Charakter dieser Gesetze, deren Entwicklung ich mir auf eine andere Gelegenheit verspare, näher anzudeuten, führe ich nur das einfachste Beispiel an: das kleinste gemeinschaftliche Multiplum zweier von einander verschiedenen quadratischen Körper \(A\), \(B\) ist ein biquadratischer Körper \(K\), der noch einen dritten quadratischen Körper \(C\) zum Divisor hat; die Grundzahl von \(K\) ist gleich dem Product aus den Grundzahlen von \(A\), \(B\), \(C\), und zwar eine Quadratzahl.}; wir wollen daher diese positive oder negative ganze rationale Zahl die \emph{Grundzahl} oder die \emph{Discriminante des Körpers} \(\Omega\) nennen und mit \(\Delta(\Omega)\) bezeichnen; sie ist offenbar zugleich die Grundzahl eines jeden mit \(\Omega\) conjugirten Körpers.

Die Zahlen eines quadratischen Körpers sind z. B. von der Form \(t+u\sqrt{D}\), wo \(t\), \(u\) alle rationalen Zahlen durchlaufen, und \(D\) eine ganze rationale Zahl bedeutet, welche kein Quadrat und auch durch kein Quadrat ausser \(1\) theilbar ist. Ist \(D\equiv 1\Mod{4}\), so bilden die Zahlen \(1\) und \(\frac{1}{2}(1+\sqrt{D})\) eine Grundreihe des Körpers, und seine Grundzahl ist \(=D\); ist dagegen \(D\equiv 2\) oder \(\equiv 3\Mod{4}\), so bilden die Zahlen \(1\) und \(\sqrt{D}\) eine Grundreihe des Körpers, und seine Grundzahl ist \(=4D\).

\NFolio{V71}{448}Ist ferner \(\theta\) eine primitive Wurzel der Gleichung \(\theta^m=1\) (§. 139), wo \(m>2\), so bilden die Zahlen \(1\), \(\theta\), \(\theta^2\ldots\theta^{n-1}\) die Grundreihe eines Körpers vom Grade \(n=\varphi(m)\), dessen Grundzahl
\[\left(\frac{m\sqrt{-1}}{\sqrt[a-1]{a}\sqrt[b-1]{b}\sqrt[c-1]{c}\ldots}\right)^n\]
ist, wo \(a\), \(b\), \(c\ldots\) alle verschiedenen in \(m\) aufgehenden Primzahlen bedeuten. Ist \(m=3\) (oder \(=6\)), so ist dieser Körper ein quadratischer, seine Grundzahl \(=-3\); ist \(m=4\), so ist die Grundzahl des quadratischen Körpers \(=-4\).

2. Aus den vorstehenden Principien ergiebt sich leicht der folgende Fundamentalsatz:

\emph{Ist \(\mu\) eine von Null verschiedene ganze Zahl des Körpers \(\Omega\), so ist die Anzahl der nach dem Modul \(\mu\) incongruenten ganzen Zahlen des Körpers gleich dem absoluten Werth der Norm des Moduls \(\mu\).}

Es sei \(\mathfrak{m}\) das System aller durch \(\mu\) theilbaren ganzen Zahlen (welche sich durch Addition und Subtraction reproduciren), und \(\mathfrak{o}\) das System \emph{aller} ganzen Zahlen des Körpers \(\Omega\), d. h. aller Zahlen \(\omega\) von der Form (1), wo die Zahlen \(\omega_\iota\) eine \emph{Grundreihe} des Körpers bilden, und die Coordinaten \(h_\iota\) beliebige ganze rationale Zahlen bedeuten; da jeder Quotient \(\omega:\mu\) (zufolge \Go{de-V71-s160}{§. 160}, 5.) durch Multiplication mit einer von Null verschiedenen ganzen rationalen Zahl in eine ganze Zahl verwandelt werden kann, so ist die Untersuchung des vorigen Paragraphen auf unsern Fall anwendbar. Mithin sind alle durch \(\mu\) theilbaren Zahlen \(\alpha\) des Systems \(\mathfrak{o}\) von der Form
\[\alpha=\sum x_\iota\alpha_\iota=\mu\sum x_\iota\beta_\iota,\]
wo die \(n\) Zahlen \(\alpha_\iota=\mu\beta_\iota\) particuläre Zahlen \(\alpha\) bedeuten, also die Zahlen \(\beta_\iota\) in \(\mathfrak{o}\) enthalten sind, und die Grössen \(x_\iota\) alle rationalen ganzen Zahlwerthe annehmen dürfen; die Anzahl der \emph{Classen}, in welche das System \(\mathfrak{o}\) in Bezug auf den Modul \(\mu\) zerfällt, ist ferner gleich der aus den Coordinaten der \(n\) Zahlen \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) gebildeten Determinante \(a\). Zugleich ist (nach \Go{de-V71-s159}{§. 159}, (11), (12))
\[\Delta(\alpha_1\ldots\alpha_n)=a^2\Delta(\Omega)=N(\mu)^2\Delta(\beta_1\ldots\beta_n);\]
da nun jede durch \(\mu\) theilbare Zahl \(\alpha=\mu\omega\) des Systems \(\mathfrak{o}\) die Form \(\mu\sum x_\iota\beta_\iota\) besitzt, so ist jede Zahl \(\omega\) des Systems \(\mathfrak{o}\) auch von der Form \(\sum x_\iota\beta_\iota\); mithin bilden die Zahlen \(\beta_\iota\) ebenfalls eine \emph{Grundreihe} \NFolio{V71}{449}des Körpers, und folglich ist \(\Delta(\beta_1\ldots\beta_n)=\Delta(\Omega)\), also \(a=\pm N(\mu)\), was zu beweisen war.

Zugleich leuchtet ein, dass nach der Methode des vorigen Paragraphen ein System von \(a\) incongruenten Repräsentanten der verschiedenen Classen, also ein \emph{vollständiges Restsystem für den Modul} \(\mu\) aufgestellt werden kann\Fn{Bilden die \(n\) Zahlen \(\omega_\iota\) \emph{irgend} eine Basis des Körpers \(\Omega\), und ist \(\mathfrak{o}\) das System aller der Zahlen \(\omega\) von der Form (1), deren Coordinaten \emph{ganze} Zahlen sind, so reproduciren sich die Zahlen des Systems \(\mathfrak{o}\) durch Addition und Subtraction; nimmt man ferner an, dass sie sich auch durch Multiplication reproduciren, woraus zugleich folgt, dass sie \emph{ganze} Zahlen sind, und nennt man zwei solche Zahlen \(\omega\), \(\omega'\) stets und nur dann congruent in Bezug auf eine dritte solche Zahl \(\mu\), wenn der Quotient \((\omega-\omega'):\mu\) wieder eine Zahl des Systems \(\mathfrak{o}\) ist, so ist die Anzahl der in \(\mathfrak{o}\) enthaltenen, nach \(\mu\) incongruenten Zahlen ebenfalls \(=\pm N(\mu)\). Vergl. \Go{de-V71-s165}{§. 165}, 4.}.

3. Will man jetzt zwei gegebene ganze Zahlen \(\theta\), \(\mu\) darauf prüfen, ob sie relative Primzahlen sind, so braucht man offenbar \(\omega\) nur ein vollständiges Restsystem \(\Mod{\mu}\) durchlaufen zu lassen und nachzusehen, wie oft \(\theta\omega\equiv 0\Mod{\mu}\) wird; zeigt sich, dass dies nur dann eintritt, wenn \(\omega\equiv 0\Mod{\mu}\) ist, so ist also jede durch \(\theta\) und \(\mu\) theilbare ganze Zahl \(\theta\omega\) auch theilbar durch \(\theta\mu\), mithin sind \(\theta\), \(\mu\) relative Primzahlen; besitzt aber die Congruenz \(\theta\omega\equiv 0\Mod{\mu}\) auch eine Wurzel \(\omega\), welche nicht \(\equiv 0\Mod{\mu}\) ist, so ist die entsprechende Zahl \(\theta\omega\) durch \(\theta\) und \(\mu\), aber nicht durch \(\theta\mu\) theilbar, mithin sind \(\theta\), \(\mu\) keine relative Primzahlen.

Ist \(\theta\) relative Primzahl zu \(\mu\) (z. B. \(\theta=1\)), so durchläuft \(\theta\omega\) gleichzeitig mit \(\omega\) ein vollständiges Restsystem \(\Mod{\mu}\); folglich hat jede Congruenz \(\theta\omega\equiv\theta'\Mod{\mu}\) immer eine und nur eine Wurzel \(\omega\) (vergl. §. 22); ist ferner \(\psi(\mu)\) die Anzahl aller Classen, deren Zahlen relative Primzahlen zum Modul \(\mu\) sind, so durchläuft \(\theta\omega\) gleichzeitig mit \(\omega\) die Repräsentanten aller dieser Classen, und da das Product dieser Zahlen \(\omega\) auch relative Primzahl zu \(\mu\) ist, so ergiebt sich der Satz
\[\theta^{\psi(\mu)}\equiv 1\Mod{\mu},\]
welcher dem Fermat'schen Satze (§. 19) entspricht.

4. Verfolgt man diese Analogie mit der rationalen Zahlentheorie weiter, so drängt sich immer wieder die Frage nach der Zusammensetzung der Zahlen des Systems \(\mathfrak{o}\) (d. h. der ganzen Zahlen des Körpers \(\Omega\)) aus Factoren auf, welche demselben System \(\mathfrak{o}\) angehören, \NFolio{V71}{450}und es zeigt sich zunächst, dass die unbegrenzte Zerlegbarkeit der ganzen Zahlen, wie sie in dem unendlichen Körper \emph{aller} algebraischen Zahlen auftrat (\Go{de-V71-s160}{§. 160}, 7.), in einem endlichen Körper \(\Omega\) wieder verschwindet. Dafür tritt aber bei unendlich vielen solchen Körpern \(\Omega\) ein höchst eigenthümliches Phänomen auf, das schon früher (§. 16) gelegentlich erwähnt ist\Fn{Das dortige Beispiel passt freilich nicht ganz hierher, insofern die ganzen Zahlen des der Gleichung \(\varrho^2=-11\) entsprechenden quadratischen Körpers nicht durch die Form \(t+u\varrho\), wohl aber durch die Form \(t+u\theta\) erschöpft werden, wo \(2\theta=1+\varrho\) ist; die Zahlen \(3\), \(5\), \(2+\varrho\), \(2-\varrho\) sind in der That zerlegbar: \(3=\theta(1-\theta)\), \(5=(1+\theta)(2-\theta)\), \(2-\varrho=-\theta(1+\theta)\), \(2+\varrho=-(1-\theta)(2-\theta)\); die vier Zahlen \(\theta\), \(1-\theta\), \(1+\theta\), \(2-\theta\) sind Primzahlen in diesem Körper. Die in Rede stehende Erscheinung tritt aber in dem der Gleichung \(\varkappa^2=-5\) entsprechenden quadratischen Körper an dem Beispiel \(3.7=(1+2\varkappa)(1-2\varkappa)\) wirklich auf (vergl. §. 71; die beiden Zahlen \(3\), \(7\) sind durch die Hauptform der Determinante \(-5\) nicht darstellbar).}. Nennt man eine Zahl in \(\mathfrak{o}\) \emph{zerlegbar}, wenn sie das Product aus zwei Zahlen in \(\mathfrak{o}\) ist, welche beide keine Einheiten sind, dagegen \emph{unzerlegbar}, wenn dies nicht der Fall ist, so ist offenbar jede zerlegbare Zahl \(\mu\) darstellbar als Product aus einer \emph{endlichen} Anzahl von unzerlegbaren Zahlen (vergl. §. 8), weil die Norm von \(\mu\) gleich dem Producte aus den Normen der einzelnen Factoren ist (\Go{de-V71-s159}{§. 159}); aber es zeigt sich häufig, dass diese Zerlegung nicht eine vollkommen bestimmte ist, sondern dass mehrere \emph{wesentlich verschiedene} Zerlegungen derselben Zahl in unzerlegbare Factoren existiren (\Go{de-V71-s160}{§. 160}, 6.). Dies widerspricht so sehr dem in der rationalen Zahlentheorie herrschenden Begriffe des Primzahlcharakters (§. 8), dass wir deshalb eine unzerlegbare Zahl als solche noch nicht als Primzahl anerkennen wollen; wir suchen daher für den wahren Primzahlcharakter ein kräftigeres Kriterium als diese unzulängliche Unzerlegbarkeit aufzustellen, ähnlich wie früher bei dem Begriffe der relativen Primzahl (\Go{de-V71-s160}{§. 160}, 7.), indem wir die zu untersuchende Zahl \(\mu\) nicht zerlegen, sondern ihr Verhalten als \emph{Modul} betrachten:

\emph{Eine ganze Zahl \(\mu\), welche keine Einheit ist, soll eine Primzahl heissen, wenn jedes durch \(\mu\) theilbare Product \(\eta\varrho\) wenigstens einen durch \(\mu\) theilbaren Factor \(\eta\) oder \(\varrho\) besitzt.}

Es ergiebt sich dann sofort, dass die höchste in einem Producte aufgehende Potenz einer Primzahl \(\mu\) das Product aus den höchsten in den einzelnen Factoren aufgehenden Potenzen von \(\mu\), \NFolio{V71}{451}und dass jede durch \(\mu\) nicht theilbare Zahl relative Primzahl zu \(\mu\) ist. Man erkennt ferner leicht, dass die kleinste durch \(\mu\) theilbare rationale ganze Zahl \(p\) nothwendig eine Primzahl (im Körper der rationalen Zahlen), und folglich die Norm von \(\mu\) eine Potenz von \(p\), nämlich ein rationaler Divisor von \(N(p)=p^n\) sein muss. Es werden daher gewiss alle Primzahlen \(\mu\) des Körpers \(\Omega\) entdeckt, wenn die Divisoren aller rationalen Primzahlen \(p\) aufgesucht werden.

5. Ist aber \(\mu\) keine Primzahl (und auch keine Einheit), existiren also zwei durch \(\mu\) nicht theilbare Zahlen \(\eta\), \(\varrho\), deren Product \(\eta\varrho\) durch \(\mu\) theilbar ist, so schreiten wir zu einer Zerlegung von \(\mu\) in wirkliche oder \emph{ideale}, d. h. fingirte Factoren. Giebt es nämlich in \(\mathfrak{o}\) einen grössten gemeinschaftlichen Theiler \(\nu\) der beiden Zahlen \(\eta\) und \(\mu=\nu\mu'\), der Art, dass die Quotienten \(\eta:\nu\) und \(\mu:\nu\) relative Primzahlen sind, so ist \(\mu\) in die beiden Factoren \(\nu\) und \(\mu'\) zerlegt, von denen keiner eine Einheit ist, weil weder \(\varrho\) noch \(\eta\) durch \(\mu\) theilbar ist. Der Factor \(\mu'\) ist wesentlich dadurch bestimmt, dass alle Wurzeln \(\alpha'\) der Congruenz \(\eta\alpha'\equiv 0\Mod{\mu}\) durch \(\mu'\) theilbar sind (z. B. auch \(\alpha'=\varrho\)), und dass ebenso jede durch \(\mu'\) theilbare Zahl \(\alpha'\) auch der vorstehenden Congruenz genügt. Umgekehrt, giebt es in \(\mathfrak{o}\) eine Zahl \(\mu'\), welche in allen Wurzeln \(\alpha'\) der Congruenz \(\eta\alpha'\equiv 0\Mod{\mu}\) und nur in diesen aufgeht, so ist auch \(\mu\) theilbar durch \(\mu'\), und der Quotient \(\nu=\mu:\mu'\) ist der grösste gemeinschaftliche Theiler der beiden Zahlen \(\eta\) und \(\mu\).

Aber es kann sehr wohl der Fall eintreten, dass in \(\mathfrak{o}\) keine solche Zahl \(\mu'\) zu finden ist; als nun diese Erscheinung (bei den aus Einheitswurzeln gebildeten Zahlen) \Name{Kummer} entgegentrat, so kam er auf den glücklichen Gedanken, trotzdem eine solche Zahl \(\mu'\) zu fingiren und dieselbe als \emph{ideale Zahl} einzuführen; die \emph{Theilbarkeit} einer Zahl \(\alpha'\) durch diese ideale Zahl \(\mu'\) besteht lediglich darin, dass \(\alpha'\) eine Wurzel der Congruenz \(\eta\alpha'\equiv 0\Mod{\mu}\) ist, und da diese idealen Zahlen in der Folge immer nur als Theiler oder Moduln auftreten, so hat diese Art ihrer Einführung durchaus keine Bedenken. Allein die Befürchtung, dass die unmittelbare Uebertragung der bei den \emph{wirklichen} Zahlen üblichen Benennungen auf die idealen Zahlen im Anfang leicht Misstrauen gegen die Sicherheit der Beweisführung einflössen könnte, veranlasst uns, die Untersuchung dadurch in ein anderes Gewand einzukleiden, dass wir immer ganze \emph{Systeme} von wirklichen Zahlen betrachten.

\NFolio{V71}{452}\Head{\SecMark{V71-s163}{§ 163}§. 163.}
Wir gründen die Theorie der in \(\mathfrak{o}\) enthaltenen Zahlen, d. h. aller ganzen Zahlen des Körpers \(\Omega\), auf den folgenden neuen Begriff.

1. Ein System \(\mathfrak{a}\) von unendlich vielen in \(\mathfrak{o}\) enthaltenen Zahlen soll ein \emph{Ideal} heissen, wenn es den beiden Bedingungen genügt:

I. Die Summe und die Differenz je zweier Zahlen in \(\mathfrak{a}\) sind wieder Zahlen in \(\mathfrak{a}\).

II. Jedes Product aus einer Zahl in \(\mathfrak{a}\) und einer Zahl in \(\mathfrak{o}\) ist wieder eine Zahl in \(\mathfrak{a}\).

Ist \(\alpha\) in \(\mathfrak{a}\) enthalten, so sagen wir, \(\alpha\) sei \emph{theilbar durch} \(\mathfrak{a}\), \(\mathfrak{a}\) \emph{gehe in \(\alpha\) auf}, weil die Ausdrucksweise hierdurch an Leichtigkeit gewinnt. Wir nennen ferner zwei in \(\mathfrak{o}\) enthaltene Zahlen \(\omega\), \(\omega'\), deren Differenz durch \(\mathfrak{a}\) theilbar ist, \emph{congruent nach} \(\mathfrak{a}\) (vergl. \Go{de-V71-s161}{§. 161}), und bezeichnen dies durch die Congruenz \(\omega\equiv\omega'\Mod{\mathfrak{a}}\); solche Congruenzen dürfen (zufolge I.) addirt, subtrahirt und (zufolge II.) multiplicirt werden, wie Gleichungen. Da je zwei einer dritten congruente Zahlen auch einander congruent sind, so kann man alle Zahlen in \emph{Classen} \(\Mod{\mathfrak{a}}\) eintheilen, indem man je zwei congruente Zahlen in dieselbe, je zwei incongruente Zahlen in zwei verschiedene Classen wirft; da nun, wenn \(\mu\) eine von Null verschiedene Zahl in \(\mathfrak{a}\) bedeutet, je zwei nach \(\mu\) congruente Zahlen (zufolge II.) auch nach \(\mathfrak{a}\) congruent sind --- woraus zugleich folgt, dass \(\mathfrak{a}\) aus einer oder mehreren Classen \(\Mod{\mu}\) besteht --- so ist (zufolge \Go{de-V71-s162}{§. 162}, 2.) die Anzahl der Classen \(\Mod{\mathfrak{a}}\), in welche \(\mathfrak{o}\) zerfällt, \emph{endlich}\Fn{Dasselbe ergiebt sich unmittelbar aus \Go{de-V71-s161}{§. 161}; ist nämlich \(\omega\) irgend eine Zahl in \(\mathfrak{o}\), so kann durch Multiplication mit einer von Null verschiedenen ganzen rationalen Zahl der Quotient \(\omega:\mu\) in eine ganze Zahl, also \(\omega\) (zufolge II.) in eine Zahl des Ideals \(\mathfrak{a}\) verwandelt werden.}. Wählt man aus jeder Classe ein Individuum als Repräsentanten, so bilden dieselben ein \emph{vollständiges Restsystem} \(\Mod{\mathfrak{a}}\); die Anzahl dieser Classen oder incongruenten Zahlen soll die \emph{Norm} von \(\mathfrak{a}\) heissen und mit \(N(\mathfrak{a})\) bezeichnet werden.

Ist \(\eta\) eine von Null verschiedene Zahl in \(\mathfrak{o}\), so bilden alle durch \(\eta\) theilbaren Zahlen in \(\mathfrak{o}\) ein Ideal, welches mit \(\mathfrak{i}(\eta)\) bezeichnet werden soll; solche Ideale sind besonders ausgezeichnet und sollen \NFolio{V71}{453}\emph{Hauptideale} heissen; die Norm von \(\mathfrak{i}(\eta)\) ist \(=\pm N(\eta)\); ist \(\eta\) eine Einheit, so ist \(\mathfrak{i}(\eta)=\mathfrak{o}\), und umgekehrt.

2. Wenn alle Zahlen eines Ideals \(\mathfrak{a}\) auch in einem Ideal \(\mathfrak{d}\) enthalten sind, so besteht offenbar \(\mathfrak{d}\) aus einer oder mehreren Classen \(\Mod{\mathfrak{a}}\), und wir wollen sagen, \(\mathfrak{a}\) sei ein \emph{Multiplum von} \(\mathfrak{d}\) oder \emph{theilbar durch} \(\mathfrak{d}\), \(\mathfrak{d}\) sei ein \emph{Theiler von} \(\mathfrak{a}\) oder \emph{gehe in \(\mathfrak{a}\) auf.}

Besteht \(\mathfrak{d}\) aus \(r\) Classen \(\Mod{\mathfrak{a}}\), so ist \(N(\mathfrak{a})=rN(\mathfrak{d})\). Durchläuft nämlich \(\delta\) die Repräsentanten dieser \(r\) Classen, und \(\gamma\) ein vollständiges Restsystem \(\Mod{\mathfrak{d}}\), so bilden die \(rN(\mathfrak{d})\) Zahlen \(\gamma+\delta\) ein vollständiges Restsystem \(\Mod{\mathfrak{a}}\); denn erstens ist jede Zahl in \(\mathfrak{o}\) congruent einer Zahl \(\gamma\Mod{\mathfrak{d}}\), also \(\equiv\gamma+\delta\Mod{\mathfrak{a}}\), und zweitens folgt aus \(\gamma+\delta\equiv\gamma'+\delta'\Mod{\mathfrak{a}}\), wo \(\gamma'\), \(\delta'\) ähnliche Bedeutung haben wie \(\gamma\), \(\delta\), successive \(\gamma+\delta\equiv\gamma'+\delta'\Mod{\mathfrak{d}}\), \(\gamma\equiv\gamma'\Mod{\mathfrak{d}}\), \(\gamma=\gamma'\), also \(\delta\equiv\delta'\Mod{\mathfrak{a}}\), \(\delta=\delta'\), d. h. die sämmtlichen Zahlen \(\gamma+\delta\) sind incongruent \(\Mod{\mathfrak{a}}\).

Ein Ideal besitzt folglich nur eine \emph{endliche} Anzahl von Theilern. Ist \(\mathfrak{m}\) theilbar durch \(\mathfrak{a}\), \(\mathfrak{a}\) durch \(\mathfrak{d}\), so ist auch \(\mathfrak{m}\) durch \(\mathfrak{d}\) theilbar. Das Hauptideal \(\mathfrak{o}\) selbst geht in jedem Ideal auf und ist zugleich das \emph{einzige} Ideal, welches die Zahl \(1\) oder überhaupt Einheiten enthält, und dessen Norm \(=1\) ist.

Das System aller derjenigen Zahlen, welche gleichzeitig in zwei Idealen \(\mathfrak{a}\), \(\mathfrak{b}\) enthalten sind, ist das \emph{kleinste gemeinschaftliche Multiplum} \(\mathfrak{m}\) von \(\mathfrak{a}\), \(\mathfrak{b}\), insofern jedes gemeinschaftliche Multiplum von \(\mathfrak{a}\), \(\mathfrak{b}\) durch das Ideal \(\mathfrak{m}\) theilbar ist. Durchläuft \(\alpha\) alle Zahlen in \(\mathfrak{a}\), \(\beta\) alle Zahlen in \(\mathfrak{b}\), so ist das System aller Zahlen \(\alpha+\beta\) der \emph{grösste gemeinschaftliche Theiler} \(\mathfrak{d}\) der Ideale \(\mathfrak{a}\), \(\mathfrak{b}\), weil jeder gemeinschaftliche Theiler von \(\mathfrak{a}\), \(\mathfrak{b}\) in dem Ideale \(\mathfrak{d}\) aufgeht\Fn{Die Erweiterung dieser Definitionen von \(\mathfrak{m}\) und \(\mathfrak{d}\) für mehr als zwei Ideale \(\mathfrak{a}\), \(\mathfrak{b}\ldots\) liegt auf der Hand.}.

Ist \(r\) die Anzahl der in \(\mathfrak{b}\) enthaltenen Zahlen, welche \(\Mod{\mathfrak{a}}\) incongruent sind, so besteht \(\mathfrak{b}\) aus \(r\) Classen \(\Mod{\mathfrak{m}}\), und \(\mathfrak{d}\) aus \(r\) Classen \(\Mod{\mathfrak{a}}\); also ist \(N(\mathfrak{m})=rN(\mathfrak{b})\), \(N(\mathfrak{a})=rN(\mathfrak{d})\), und \(N(\mathfrak{m})N(\mathfrak{d})=N(\mathfrak{a})N(\mathfrak{b})\).

Ist \(\mathfrak{b}\) ein Hauptideal \(=\mathfrak{i}(\eta)\), so ist die Anzahl \(r\) der in \(\mathfrak{b}\) enthaltenen Zahlen \(\beta=\eta\omega\), welche \(\Mod{\mathfrak{a}}\) incongruent sind, zugleich die Norm des aus allen Wurzeln \(\varrho\) der Congruenz \(\eta\varrho\equiv 0\Mod{\mathfrak{a}}\) bestehenden Ideals \(\mathfrak{r}\), weil zwei Zahlen \(\omega\), \(\omega'\) stets und nur dann congruent \(\Mod{\mathfrak{r}}\) sind, wenn \(\eta\omega\equiv\eta\omega'(\text{mod }\mathfrak{a})\) ist. Mithin ist in diesem Falle \(N(\mathfrak{a})=N(\mathfrak{r})N(\mathfrak{d})\).

\NFolio{V71}{454}3. Ein von \(\mathfrak{o}\) verschiedenes Ideal \(\mathfrak{p}\), welches keinen von \(\mathfrak{o}\) und \(\mathfrak{p}\) verschiedenen Theiler besitzt, soll ein \emph{Primideal} heissen. Dann gilt folgender Satz:

\emph{Ist \(\eta\varrho\equiv 0\Mod{\mathfrak{p}}\), so ist wenigstens eine der beiden Zahlen \(\eta\), \(\varrho\) durch \(\mathfrak{p}\) theilbar.} Ist nämlich \(\eta\) nicht \(\equiv 0\Mod{\mathfrak{p}}\), so bilden die sämmtlichen Wurzeln \(\varrho\) der Congruenz \(\eta\varrho\equiv 0\Mod{\mathfrak{p}}\) offenbar ein in \(\mathfrak{p}\) aufgehendes Ideal, welches, da es die Zahl \(1\) nicht enthält, von \(\mathfrak{o}\) verschieden und folglich mit \(\mathfrak{p}\) identisch ist, was zu beweisen war.

Dieser Satz ist charakteristisch für ein Primideal, da er sich folgendermaassen umkehren lässt: \emph{Enthält jedes durch ein (von \(\mathfrak{o}\) verschiedenes) Ideal \(\mathfrak{p}\) theilbare Product mindestens einen durch \(\mathfrak{p}\) theilbaren Factor, so ist \(\mathfrak{p}\) ein Primideal.} Ist nämlich \(\mathfrak{q}\) ein Theiler des Ideals \(\mathfrak{p}\), aber verschieden von \(\mathfrak{p}\), so giebt es in \(\mathfrak{q}\) eine nicht in \(\mathfrak{p}\) enthaltene Zahl \(\omega\); dann ist (zufolge der Annahme) auch keine der Potenzen \(\omega^2\), \(\omega^3\ldots\) durch \(\mathfrak{p}\) theilbar; da aber nur eine endliche Anzahl von incongruenten Zahlen \(\Mod{\mathfrak{p}}\) existirt, so muss einmal für zwei \emph{verschiedene} Exponenten \(m\) und \(m+s>m\) nothwendig \(\omega^{m+s}\equiv\omega^m\Mod{\mathfrak{p}}\), also das Product \(\omega^m(\omega^s-1)\) durch \(\mathfrak{p}\) theilbar sein; da nun \(\omega^m\) nicht durch \(\mathfrak{p}\) theilbar ist, so muss (zufolge der Annahme) der andere Factor \(\omega^s-1\) durch \(\mathfrak{p}\), und folglich auch durch \(\mathfrak{q}\) theilbar sein; nun ist \(\omega\) und, weil \(s>0\) ist, auch \(\omega^s\equiv 0\Mod{\mathfrak{q}}\), mithin ist auch die Zahl \(1\) in \(\mathfrak{q}\) enthalten, also \(\mathfrak{q}=\mathfrak{o}\), was zu beweisen war.

Nennt man ein von \(\mathfrak{o}\) verschiedenes Ideal \emph{zusammengesetzt}, wenn es kein Primideal ist, so lässt sich dieser Satz auch so aussprechen: \emph{Ist \(\mathfrak{a}\) ein zusammengesetztes Ideal, so giebt es zwei durch \(\mathfrak{a}\) nicht theilbare Zahlen \(\eta\), \(\varrho\), deren Product \(\eta\varrho\) durch \(\mathfrak{a}\) theilbar ist.} Wir beweisen ihn zum zweiten Male auf folgende Art. Es sei \(\mathfrak{e}\) ein von \(\mathfrak{a}\) und \(\mathfrak{o}\) verschiedener Theiler von \(\mathfrak{a}\), so giebt es in \(\mathfrak{e}\) eine durch \(\mathfrak{a}\) nicht theilbare Zahl \(\eta\), und der grösste gemeinschaftliche Theiler \(\mathfrak{d}\) von \(\mathfrak{a}\) und \(\mathfrak{i}(\eta)\) ist theilbar durch \(\mathfrak{e}\), also von \(\mathfrak{o}\) verschieden, mithin ist \(N(\mathfrak{d})>1\). Das aus allen Wurzeln \(\varrho\) der Congruenz \(\eta\varrho\equiv 0\Mod{\mathfrak{a}}\) bestehende Ideal \(\mathfrak{r}\) ist ein Theiler von \(\mathfrak{a}\), und da (zufolge 2.) \(N(\mathfrak{a})=N(\mathfrak{r})N(\mathfrak{d})>N(\mathfrak{r})\) ist, so ist \(\mathfrak{r}\) verschieden von \(\mathfrak{a}\) und enthält folglich eine durch \(\mathfrak{a}\) nicht theilbare Zahl \(\varrho\), was zu beweisen war.

Es leuchtet nun ein, dass die kleinste (von Null verschiedene) rationale Zahl \(p\), welche in einem Primideale \(\mathfrak{p}\) enthalten ist, nothwendig eine \emph{Primzahl} (im rationalen Zahlkörper) sein muss; da \NFolio{V71}{455}ferner \(\mathfrak{p}\) in \(\mathfrak{i}(p)\) aufgeht, so ist \(N(\mathfrak{p})\) ein Theiler von \(N(p)=p^n\), also ebenfalls eine Potenz \(p^f\) der rationalen Primzahl \(p\), und man findet leicht (vergl. \Go{de-V71-s162}{§. 162}, 3.), dass jede in \(\mathfrak{o}\) enthaltene Zahl \(\omega\) der Congruenz
\[\omega^{p^f}\equiv\omega\Mod{\mathfrak{p}}\]
genügt\Fn{Hierauf beruht das Eingreifen der \emph{Theorie der höheren Congruenzen} (vergl. §. 26), welche zur Bestimmung der Primideale dient. Für die Körper vom Grade \(n=\varphi(m)\), welche aus den primitiven Wurzeln \(\theta\) der Gleichung \(\theta^m=1\) entspringen, ist dieselbe zuerst ausgeführt, und zwar von \Name{Kummer}, dem Schöpfer der Theorie der idealen Zahlen; den hierauf bezüglichen Theil seiner Untersuchungen findet man am vollständigsten zusammengestellt in den Abhandlungen: \emph{Mémoire sur la théorie des nombres complexes composés de racines de l'unité et de nombres entiers} (Journ. de Math. p. p. Liouville, T. XVI. 1851). --- \emph{Theorie der idealen Primfactoren der complexen Zahlen, welche aus den Wurzeln der Gleichung \(\omega^n=1\) gebildet sind, wenn \(n\) eine zusammengesetzte Zahl ist} (Abh. der Berliner Ak. 1856). Das Hauptresultat ergiebt sich mit grösster Leichtigkeit aus unserer Theorie und lautet in unserer Ausdrucksweise folgendermassen: Ist \(p\) eine rationale Primzahl und \(m'\) der grösste durch \(p\) nicht theilbare Divisor von \(m=p'm'\), \emph{gehört} ferner \(p\) zum Exponenten \(f\Mod{m'}\), wo \(\varphi(m')=ef\) (§. 28), so ist \(\mathfrak{i}(p)=(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e)^{\varphi(p')}\), wo \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_e\) von einander verschiedene Primideale bedeuten, deren Normen \(=p^f\) sind; wenn \(p'>1\), so ist \(\mathfrak{i}(1-\theta^{m'})=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e\). --- Für complexe Zahlen einer höheren Stufe vergl. \emph{Kummer: Ueber die allgemeinen Reciprocitätsgesetze unter den Resten und Nichtresten der Potenzen, deren Grad eine Primzahl ist} (Abh. der Berliner Ak. 1859). --- Für diejenigen Körper \(\Omega\), deren conjugirte Körper mit \(\Omega\) identisch sind, und welche ich \emph{Galois'sche Körper} nennen möchte, vergl. \emph{Selling: Ueber die idealen Primfactoren der complexen Zahlen, welche aus den Wurzeln einer beliebigen irreductibelen Gleichung rational gebildet sind} (Schlömilch's Zeitschr. für Math. u. Phys. Bd. 10. 1865). --- Ein specieller Fall biquadratischer Körper ist vollständig durchgeführt von \emph{Bachmann: Die Theorie der complexen Zahlen, welche aus zwei Quadratwurzeln zusammengesetzt sind.} 1867. --- Für eine gewisse Classe cubischer Körper vergl. \emph{Eisenstein: Allgemeine Untersuchungen über die Formen dritten Grades mit drei Variabeln, welche der Kreistheilung ihre Entstehung verdanken} (Crelle's Journ. XXVIII).}. Auch hat es keine Schwierigkeit, die allgemeinen Sätze der §§. 26, 27, 29, 30, 31 auf Congruenzen in Bezug auf den Modul \(\mathfrak{p}\) zu übertragen.

\emph{Ist das kleinste gemeinschaftliche Multiplum \(\mathfrak{m}\) der Ideale \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) durch das Primideal \(\mathfrak{p}\) theilbar, so geht \(\mathfrak{p}\) wenigstens in einem der Ideale \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) auf.} Ist nämlich \emph{keins} dieser Ideale durch \(\mathfrak{p}\) theilbar, giebt es also in \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) resp. Zahlen \(\alpha\), \(\beta\), \(\gamma\ldots\), die nicht durch \(\mathfrak{p}\) theilbar sind, so ist das in \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\), also auch in \NFolio{V71}{456}\(\mathfrak{m}\) enthaltene Product \(\alpha\beta\gamma\ldots\) nicht theilbar durch das Primideal \(\mathfrak{p}\), und folglich geht \(\mathfrak{p}\) \emph{nicht} in \(\mathfrak{m}\) auf, was zu beweisen war.

\emph{Ist die Zahl \(\eta\) nicht theilbar durch das Ideal \(\mathfrak{a}\), so giebt es immer eine durch \(\eta\) theilbare Zahl \(\nu\) der Art, dass alle Wurzeln \(\pi\) der Congruenz \(\nu\pi\equiv 0\Mod{\mathfrak{a}}\) ein Primideal bilden.} Alle Wurzeln \(\beta\) der Congruenz \(\eta\beta\equiv 0\Mod{\mathfrak{a}}\) bilden ein in \(\mathfrak{a}\) aufgehendes Ideal \(\mathfrak{b}\), welches von \(\mathfrak{o}\) verschieden ist, weil es die Zahl \(1\) nicht enthält; ist \(\mathfrak{b}\) ein Primideal, so ist der Satz bewiesen. Ist \(\mathfrak{b}\) kein Primideal, giebt es also zwei durch \(\mathfrak{b}\) nicht theilbare Zahlen \(\eta'\), \(\varrho'\), deren Product \(\eta'\varrho'\equiv 0\Mod{\mathfrak{b}}\) ist, so bilden alle Wurzeln \(\gamma\) der Congruenz \(\eta'\gamma\equiv 0\Mod{\mathfrak{b}}\), d. h. der Congruenz \(\eta\eta'\gamma\equiv 0\Mod{\mathfrak{a}}\), ein in \(\mathfrak{b}\) aufgehendes Ideal \(\mathfrak{c}\), und zwar ist (zufolge 2.) \(N(\mathfrak{c})<N(\mathfrak{b})\), weil \(\varrho'\) in \(\mathfrak{c}\), aber nicht in \(\mathfrak{b}\) enthalten ist; ausserdem ist \(\mathfrak{c}\) von \(\mathfrak{o}\) verschieden, weil \(\eta'\) nicht in \(\mathfrak{b}\), und folglich die Zahl \(1\) nicht in \(\mathfrak{c}\) enthalten ist; ist \(\mathfrak{c}\) ein Primideal, so ist der Satz bewiesen. Ist aber \(\mathfrak{c}\) kein Primideal, so kann man in derselben Weise fortfahren; endlich muss in der Reihe der Ideale \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\ldots\), deren Normen immer kleiner werden, aber stets \(>1\) bleiben, ein Primideal \(\mathfrak{p}\) auftreten, welches aus allen Wurzeln \(\pi\) der Congruenz \(\nu\pi\equiv 0\Mod{\mathfrak{a}}\) besteht, wo \(\nu=\eta\eta'\eta''\ldots\) durch \(\eta\) theilbar ist.

4. Ist \(\mu\) eine von Null verschiedene Zahl in \(\mathfrak{o}\) und keine Einheit, so existirt zufolge des zuletzt bewiesenen Satzes (in welchem man \(\eta=1\) nehmen kann) jedenfalls eine Zahl \(\nu\) der Art, dass alle Wurzeln \(\pi\) der Congruenz \(\nu\pi\equiv 0\Mod{\mu}\) ein Primideal \(\mathfrak{p}\) bilden; Primideale, welche aus den sämmtlichen Wurzeln einer solchen Congruenz bestehen, wollen wir vorläufig \emph{einfache} Ideale nennen. Ist nun \(r\) irgend ein ganzer rationaler, nicht negativer Exponent, so bilden alle Wurzeln \(\varrho\) der Congruenz \(\varrho\nu^r\equiv 0\Mod{\mu^r}\) ein Ideal, welches die \(r\)te \emph{Potenz} von \(\mathfrak{p}\) heissen und mit \(\mathfrak{p}^r\) bezeichnet werden soll. Diese Definition ist unabhängig von dem zur Definition von \(\mathfrak{p}\) benutzten Zahlenpaar \(\mu\), \(\nu\); ist nämlich \(\mu'\) irgend eine von Null verschiedene, durch \(\mathfrak{p}\) theilbare Zahl, also \(\nu\mu'=\mu\nu'\), so folgt aus \(\varrho\nu^r\equiv 0\Mod{\mu^r}\) durch Multiplication mit \(\mu'^r\) und Division durch \(\mu^r\) auch \(\varrho\nu'^r\equiv 0\Mod{\mu'^r}\), und umgekehrt. Von der grössten Wichtigkeit sind aber die folgenden Sätze über einfache Ideale \(\mathfrak{p}\):

\emph{Ist \(s\geqq r\), so ist \(\mathfrak{p}^s\) theilbar durch \(\mathfrak{p}^r\).} Ist nämlich \(\sigma\) in \(\mathfrak{p}^s\) enthalten, also \(\sigma\nu^s=\tau\mu^s\), so folgt, dass
\[\left(\frac{\sigma\nu^r}{\mu^r}\right)^s=\tau^r\sigma^{s-r}\] \NFolio{V71}{457}eine ganze Zahl ist; mithin ist (nach \Go{de-V71-s160}{§. 160}, 3.) der jedenfalls dem Körper \(\Omega\) angehörige Quotient \(\sigma\nu^r:\mu^r\) ebenfalls eine \emph{ganze} Zahl, also in \(\mathfrak{o}\) enthalten, weil \(\mathfrak{o}\) \emph{alle} ganzen Zahlen des Körpers \(\Omega\) umfasst\Fn{Sobald diese Bedingung nicht erfüllt ist, verlieren auch die obigen Sätze ihre \emph{allgemeine} Gültigkeit; dies ist von Wichtigkeit für die Erweiterung der Definition der Ideale (vergl. \Go{de-V71-s165}{§. 165}, 4.).}; also ist jede Zahl \(\sigma\) des Ideals \(\mathfrak{p}^s\) auch in \(\mathfrak{p}^r\) enthalten.

\emph{Ist \(\varrho\) eine von Null verschiedene Zahl in \(\mathfrak{o}\), so giebt es immer eine höchste in \(\varrho\) aufgehende Potenz von \(\mathfrak{p}\).} Wäre nämlich für unendlich viele Exponenten \(r\) das Product \(\varrho\nu^r\) theilbar durch \(\mu^r\), so müsste, da nur eine endliche Anzahl incongruenter Zahlen \(\Mod{\varrho}\) existirt, für zwei \emph{verschiedene} solche Exponenten \(r\), \(s\) nothwendig einmal
\[\frac{\varrho\nu^r}{\mu^r}\equiv\frac{\varrho\nu^s}{\mu^s}\Mod{\varrho},\quad\left(\frac{\nu}{\mu}\right)^r=\left(\frac{\nu}{\mu}\right)^s+\omega\]
werden, wo \(\omega\) eine ganze Zahl; hieraus würde aber (nach \Go{de-V71-s160}{§. 160}, 3.) folgen, dass \(\nu\) durch \(\mu\) theilbar wäre, was nicht der Fall ist, weil sonst \(\mathfrak{p}=\mathfrak{o}\) wäre.

\emph{Sind \(\mathfrak{p}^r\), \(\mathfrak{p}^s\) resp. die höchsten in \(\varrho\), \(\sigma\) aufgehenden Potenzen, so ist \(\mathfrak{p}^{r+s}\) die höchste in \(\varrho\sigma\) aufgehende Potenz von \(\mathfrak{p}\).} Denn da \(\varrho\nu^r=\varrho'\mu^r\), \(\sigma\nu^s=\sigma'\mu^s\), und keins der Producte \(\nu\varrho'\), \(\nu\sigma'\) durch \(\mu\) theilbar ist, so folgt \(\varrho\sigma\nu^{r+s}=\varrho'\sigma'\mu^{r+s}\), und \(\nu\varrho'\sigma'\) kann nicht durch \(\mu\) theilbar sein, weil \(\mathfrak{p}\) ein Primideal ist.

Ist \(e\geqq 1\) der Exponent der höchsten in \(\mu\) selbst aufgehenden Potenz von \(\mathfrak{p}\), also \(\mu\nu^e=\varkappa\mu^e\), wo \(\nu\varkappa\) \emph{nicht} theilbar durch \(\mu\), so folgt \(\nu^e=\varkappa\mu^{e-1}\), d. h. der Exponent der höchsten in \(\nu\) aufgehenden Potenz von \(\mathfrak{p}\) ist \(=e-1\). Das Ideal \(\mathfrak{p}^e\) besteht aus den sämmtlichen Wurzeln \(\theta\) der Congruenz \(\varkappa\theta\equiv 0\Mod{\mu}\). Die ganze Zahl \(\lambda=\varkappa\mu:\nu=\sqrt[e]{\mu\varkappa^{e-1}}\) ist durch \(\mathfrak{p}\), aber nicht durch \(\mathfrak{p}^2\) theilbar; mithin ist \(\lambda^r\) durch \(\mathfrak{p}^r\), aber nicht durch \(\mathfrak{p}^{r+1}\) theilbar, woraus beiläufig folgt, dass die Ideale \(\mathfrak{p}^r\) und \(\mathfrak{p}^{r+1}\) wirklich \emph{verschieden} sind. Endlich leuchtet folgender Satz ein:

\emph{Jede Potenz \(\mathfrak{p}^r\) eines einfachen Ideals \(\mathfrak{p}\) ist durch kein von \(\mathfrak{p}\) verschiedenes Primideal theilbar.} Ist nämlich \(\pi\) irgend eine Zahl in \(\mathfrak{p}\), so muss ein in \(\mathfrak{p}^r\) aufgehendes Primideal in \(\pi^r\), also (zufolge 3.) in \(\pi\) selbst, d. h. in \(\mathfrak{p}\) aufgehen und folglich mit \(\mathfrak{p}\) identisch sein.

5. Die Wichtigkeit der einfachen Ideale und ihre Analogie mit den rationalen Primzahlen tritt unmittelbar hervor in dem folgenden Hauptsatz:

\NFolio{V71}{458}\emph{Wenn alle in einer von Null verschiedenen Zahl \(\mu\) aufgehenden Potenzen einfacher Ideale auch in einer Zahl \(\eta\) aufgehen, so ist \(\eta\) durch \(\mu\) theilbar.} Ist \(\eta\) \emph{nicht} theilbar durch \(\mu\), so giebt es (zufolge 3.) eine durch \(\eta\) theilbare Zahl \(\nu\) der Art, dass alle Wurzeln \(\pi\) der Congruenz \(\nu\pi\equiv 0\Mod{\mu}\) ein in \(\mu\) aufgehendes einfaches Ideal \(\mathfrak{p}\) bilden; ist \(\mathfrak{p}^e\) die höchste in \(\mu\) aufgehende Potenz, so ist (nach 4.) \(\mathfrak{p}^{e-1}\) die höchste in \(\nu\) aufgehende Potenz, und da \(\nu\) durch \(\eta\) theilbar ist, so kann \(\eta\) \emph{nicht} durch \(\mathfrak{p}^e\) theilbar sein, was zu beweisen war. Derselbe Satz lässt sich offenbar auch so aussprechen: \emph{Jedes Hauptideal \(\mathfrak{i}(\mu)\) ist das kleinste gemeinschaftliche Multiplum aller in \(\mu\) aufgehenden Potenzen von einfachen Idealen.} Es folgt zunächst:

\emph{Jedes Primideal \(\mathfrak{p}\) ist ein einfaches Ideal.} Es sei \(\mu\) irgend eine von Null verschiedene Zahl in \(\mathfrak{p}\), so muss \(\mathfrak{p}\) (zufolge 3.) in einer der Potenzen einfacher Ideale aufgehen, deren kleinstes gemeinschaftliches Multiplum \(\mathfrak{i}(\mu)\) ist; mithin ist \(\mathfrak{p}\) selbst (zufolge 4.) ein einfaches Ideal. --- Wir sprechen daher künftig nur noch von Primidealen, nicht mehr von einfachen Idealen.

\emph{Wenn alle in einem Ideal \(\mathfrak{m}\) aufgehenden Potenzen von Primidealen auch in einer Zahl \(\eta\) aufgehen, so ist \(\eta\) theilbar durch \(\mathfrak{m}\).} Ist \(\eta\) \emph{nicht} theilbar durch \(\mathfrak{m}\), so giebt es (nach 3.) eine durch \(\eta\) theilbare Zahl \(\nu\) der Art, dass alle Wurzeln \(\pi\) der Congruenz \(\nu\pi\equiv 0\Mod{\mathfrak{m}}\) ein Primideal \(\mathfrak{p}\) bilden; ist \(\mathfrak{p}^e\) die höchste in \(\mathfrak{m}\) aufgehende Potenz von \(\mathfrak{p}\), so giebt es in \(\mathfrak{m}\) eine nicht durch \(\mathfrak{p}^{e+1}\) theilbare Zahl \(\mu\), und das aus allen Wurzeln \(\varrho\) der Congruenz \(\nu\varrho\equiv 0\Mod{\mu}\) bestehende Ideal \(\mathfrak{r}\) ist theilbar durch \(\mathfrak{p}\), weil \(\nu\varrho\equiv 0\Mod{\mathfrak{m}}\) ist. Sind nun \(\mathfrak{p}^e\), \(\mathfrak{p}'^{e'}\), \(\mathfrak{p}''^{e''}\ldots\) die sämmtlichen höchsten in \(\mu\) aufgehenden Potenzen verschiedener Primideale \(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\), so besteht \(\mathfrak{r}\) zufolge des obigen Hauptsatzes aus allen gemeinschaftlichen Wurzeln \(\varrho\) der Congruenzen \(\nu\varrho\equiv 0\Mod{\mathfrak{p}^e}\), \(\nu\varrho\equiv 0\Mod{\mathfrak{p}'^{e'}}\), \(\nu\varrho\equiv 0\Mod{\mathfrak{p}''^{e''}}\) u. s. w., d. h. \(\mathfrak{r}\) ist das kleinste gemeinschaftliche Multiplum der Ideale \(\mathfrak{q}\), \(\mathfrak{q}'\), \(\mathfrak{q}''\ldots\), welche resp. aus den Wurzeln jeder einzelnen dieser Congruenzen bestehen; da nun die Ideale \(\mathfrak{q}'\), \(\mathfrak{q}''\ldots\) als Theiler von \(\mathfrak{p}'^{e'}\), \(\mathfrak{p}''^{e''}\ldots\) nicht durch \(\mathfrak{p}\) theilbar sind, so muss, weil \(\mathfrak{r}\) durch \(\mathfrak{p}\) theilbar ist, auch \(\mathfrak{q}\) (zufolge 3.) durch \(\mathfrak{p}\) theilbar sein; es kann folglich \(\mathfrak{p}^e\) nicht in \(\nu\) aufgehen (weil sonst \(\mathfrak{q}=\mathfrak{o}\), also nicht durch \(\mathfrak{p}\) theilbar wäre), und da \(\nu\) durch \(\eta\) theilbar ist, so kann \(\mathfrak{p}^e\) auch \emph{nicht} in \(\eta\) aufgehen, was zu beweisen war.

Dieser \emph{Fundamentalsatz} lässt sich offenbar auch so aussprechen: \emph{Jedes Ideal ist das kleinste gemeinschaftliche Multiplum aller in ihm aufgehenden Potenzen von Primidealen.} Er entspricht durchaus \NFolio{V71}{459}dem Fundamentalsatze der rationalen Zahlentheorie über die Zusammensetzung der Zahlen aus Primzahlen (§. 8); denn ihm zufolge ist jedes Ideal \(\mathfrak{m}\) \emph{vollständig bestimmt}, sobald die höchsten in \(\mathfrak{m}\) aufgehenden Potenzen \(\mathfrak{p}^e\), \(\mathfrak{p}'^{e'}\), \(\mathfrak{p}''^{e''}\ldots\) von Primidealen gegeben sind; aus ihm ergiebt sich auch ohne Weiteres der folgende Satz: \emph{Ein Ideal \(\mathfrak{m}\) ist stets und nur dann durch ein Ideal \(\mathfrak{d}\) theilbar, wenn alle in \(\mathfrak{d}\) aufgehenden Potenzen von Primidealen auch in \(\mathfrak{m}\) aufgehen.} Dies folgt unmittelbar aus dem Begriffe des kleinsten gemeinschaftlichen Multiplums.

\emph{Ist \(\mathfrak{m}\) das kleinste gemeinschaftliche Multiplum von \(\mathfrak{p}^e\), \(\mathfrak{p}'^{e'}\), \(\mathfrak{p}''^{e''}\ldots\), wo \(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\) von einander verschiedene Primideale bedeuten, so ist \(N(\mathfrak{m})=N(\mathfrak{p})^eN(\mathfrak{p}')^{e'}N(\mathfrak{p}'')^{e''}\ldots\)} Es giebt immer (zufolge 4.) eine durch \(\mathfrak{p}^{e-1}\), aber nicht durch \(\mathfrak{a}=\mathfrak{p}^e\) theilbare Zahl \(\eta\); das aus allen Wurzeln \(\varrho\) der Congruenz \(\eta\varrho\equiv 0\Mod{\mathfrak{a}}\) bestehende Ideal \(\mathfrak{r}\) ist verschieden von \(\mathfrak{o}\) (weil es die Zahl \(1\) nicht enthält) und ein Theiler von \(\mathfrak{p}\) (zufolge 4.), folglich identisch mit \(\mathfrak{p}\); da ferner der grösste gemeinschaftliche Theiler \(\mathfrak{d}\) der Ideale \(\mathfrak{a}=\mathfrak{p}^e\) und \(\mathfrak{i}(\eta)\) zufolge des eben bewiesenen Fundamentalsatzes \(=\mathfrak{p}^{e-1}\) ist, so folgt (aus 2.) \(N(\mathfrak{a})=N(\mathfrak{r})N(\mathfrak{d})\), d. h. \(N(\mathfrak{p}^e)=N(\mathfrak{p})N(\mathfrak{p}^{e-1})\), und hieraus allgemein \(N(\mathfrak{p}^e)=N(\mathfrak{p})^e\). --- Nun ist (zufolge der Definition 2.) das kleinste gemeinschaftliche Multiplum \(\mathfrak{m}\) der Ideale \(\mathfrak{p}^e\), \(\mathfrak{p}'^{e'}\), \(\mathfrak{p}''^{e''}\ldots\) zugleich auch das der Ideale \(\mathfrak{a}=\mathfrak{p}^e\) und \(\mathfrak{b}\), wo \(\mathfrak{b}\) das kleinste gemeinschaftliche Multiplum der Ideale \(\mathfrak{p}'^{e'}\), \(\mathfrak{p}''^{e''}\ldots\) bedeutet; da ferner (zufolge des Fundamentalsatzes) \(\mathfrak{o}\) der grösste gemeinschaftliche Theiler von \(\mathfrak{a}\) und \(\mathfrak{b}\) ist, so folgt (aus 2.) \(N(\mathfrak{m})=N(\mathfrak{a})N(\mathfrak{b})\), d. h. \(N(\mathfrak{m})=N(\mathfrak{p})^eN(\mathfrak{b})\) und hieraus ergiebt sich offenbar der zu beweisende Satz.

6. Multiplicirt man alle Zahlen eines Ideals \(\mathfrak{a}\) mit allen Zahlen eines Ideals \(\mathfrak{b}\), so bilden diese Producte und deren Summen ein durch \(\mathfrak{a}\) und \(\mathfrak{b}\) theilbares Ideal, welches das \emph{Product aus den Factoren \(\mathfrak{a}\) und \(\mathfrak{b}\)} heissen und mit \(\mathfrak{a}\mathfrak{b}\) bezeichnet werden soll. Aus dieser Erklärung leuchtet sofort ein, dass \(\mathfrak{a}\mathfrak{o}=\mathfrak{a}\), \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\), ferner \((\mathfrak{a}\mathfrak{b})\mathfrak{c}=\mathfrak{a}(\mathfrak{b}\mathfrak{c})\) ist (vergl. §§. 1, 2, 147). Zugleich gilt folgender Satz:

\emph{Sind \(\mathfrak{p}^a\), \(\mathfrak{p}^b\) resp. die höchsten in \(\mathfrak{a}\), \(\mathfrak{b}\) aufgehenden Potenzen des Primideals \(\mathfrak{p}\), so ist \(\mathfrak{p}^{a+b}\) die höchste in \(\mathfrak{a}\mathfrak{b}\) aufgehende Potenz von \(\mathfrak{p}\); und es ist \(N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\).}

Aus der Erklärung folgt nämlich unmittelbar (mit Rücksicht auf 4.), dass \(\mathfrak{a}\mathfrak{b}\) durch \(\mathfrak{p}^{a+b}\) theilbar ist; da ferner in \(\mathfrak{a}\) eine durch \(\mathfrak{p}^{a+1}\) nicht theilbare Zahl \(\alpha\), in \(\mathfrak{b}\) eine durch \(\mathfrak{p}^{b+1}\) nicht theilbare \NFolio{V71}{460}Zahl \(\beta\) existirt, so giebt es in \(\mathfrak{a}\mathfrak{b}\) eine durch \(\mathfrak{p}^{a+b+1}\) nicht theilbare Zahl \(\alpha\beta\), womit der erste Theil des Satzes bewiesen ist. Ist also \(\mathfrak{a}\) das kleinste gemeinschaftliche Multiplum der Potenzen \(\mathfrak{p}^a\), \(\mathfrak{p}'^{a'}\), \(\mathfrak{p}''^{a''}\ldots\) der von einander verschiedenen Primideale \(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\), und \(\mathfrak{b}\) das kleinste gemeinschaftliche Multiplum der Potenzen \(\mathfrak{p}^b\), \(\mathfrak{p}'^{b'}\), \(\mathfrak{p}''^{b''}\ldots\), so ist \(\mathfrak{a}\mathfrak{b}\) dasjenige der Potenzen \(\mathfrak{p}^{a+b}\), \(\mathfrak{p}'^{a'+b'}\), \(\mathfrak{p}''^{a''+b''}\ldots\), woraus (mit Rücksicht auf 5.) auch der zweite Theil des Satzes folgt.

Da aus diesem Satze auch \(\mathfrak{p}^a\mathfrak{p}^b=\mathfrak{p}^{a+b}\) folgt, so ist die oben (in 4.) gewählte Ausdrucks- und Bezeichnungsweise gerechtfertigt. Sind ferner \(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\) von einander verschiedene Primideale, so ist \(\mathfrak{p}^a\mathfrak{p}'^{a'}\mathfrak{p}''^{a''}\ldots\) das kleinste gemeinschaftliche Multiplum der Potenzen \(\mathfrak{p}^a\), \(\mathfrak{p}'^{a'}\), \(\mathfrak{p}''^{a''}\ldots\) Auch leuchtet ein, dass der Begriff der Potenz durch die Definition \(\mathfrak{a}^{r+1}=\mathfrak{a}\mathfrak{a}^r\) auf jedes Ideal \(\mathfrak{a}\) ausgedehnt werden kann. Ist endlich \(\mathfrak{a}\) \emph{theilbar} durch \(\mathfrak{d}\), so giebt es immer ein und nur ein Ideal \(\mathfrak{r}\) der Art, dass \(\mathfrak{a}=\mathfrak{r}\mathfrak{d}\) wird; sind nämlich \(\mathfrak{p}^a\), \(\mathfrak{p}^d\) die höchsten resp. in \(\mathfrak{a}\), \(\mathfrak{d}\) aufgehenden Potenzen eines Primideals \(\mathfrak{p}\), so ist \(d\leqq a\), und \(\mathfrak{r}\) ist das Product aus allen Potenzen \(\mathfrak{p}^{a-d}\). Mit Rücksicht hierauf erkennt man leicht, dass die früheren Sätze (in 2.) sich jetzt einfacher aussprechen lassen.

7. Wir nennen nun \(\mathfrak{a}\) und \(\mathfrak{b}\) \emph{relative Primideale}, wenn ihr grösster gemeinschaftlicher Theiler \(=\mathfrak{o}\) ist; ebenso soll \(\eta\) \emph{relative Primzahl zum Ideal} \(\mathfrak{a}\) heissen, wenn \(\mathfrak{a}\) und \(\mathfrak{i}(\eta)\) relative Primideale sind. Es leuchtet dann ein, dass die Sätze der rationalen Zahlentheorie über relative Primzahlen sich leicht auf die Theorie der Ideale übertragen lassen; wir begnügen uns aber hier, folgenden wichtigen Satz zu beweisen (vergl. §. 25):

\emph{Sind \(\mathfrak{a}\), \(\mathfrak{b}\) relative Primideale, und \(\mu\), \(\nu\) zwei gegebene Zahlen, so giebt es immer eine und nur eine Classe von Zahlen \(\eta\Mod{\mathfrak{a}\mathfrak{b}}\), welche den Bedingungen \(\eta\equiv\mu\Mod{\mathfrak{a}}\), \(\eta\equiv\nu\Mod{\mathfrak{b}}\) genügen.} Durchlaufen nämlich \(\mu\), \(\nu\), \(\eta\) vollständige Restsysteme resp. für die drei Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{a}\mathfrak{b}\), so entspricht jeder Zahl \(\eta\) eine und nur eine Combination \(\mu\), \(\nu\) der Art, dass \(\mu\equiv\eta\Mod{\mathfrak{a}}\), \(\nu\equiv\eta\Mod{\mathfrak{b}}\) ist; entspräche ferner zwei verschiedenen Zahlen \(\eta\), \(\eta'\) des Restsystems für den Modul \(\mathfrak{a}\mathfrak{b}\) eine und dieselbe Combination \(\mu\), \(\nu\), so wäre \(\eta-\eta'\) theilbar sowohl durch \(\mathfrak{a}\) als durch \(\mathfrak{b}\), also auch durch \(\mathfrak{a}\mathfrak{b}\) (weil \(\mathfrak{a}\), \(\mathfrak{b}\) relative Primideale sind), mithin wäre \(\eta\equiv\eta'\Mod{\mathfrak{a}\mathfrak{b}}\), was gegen die Voraussetzung streitet. Durchläuft daher \(\eta\) alle seine Werthe, deren Anzahl \(=N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\) ist, so entstehen ebensoviele \emph{verschiedene} Combinationen \(\mu\), \(\nu\); und da genau ebensoviele verschiedene \NFolio{V71}{461}Combinationen \(\mu\), \(\nu\) wirklich existiren, so muss auch umgekehrt jede Combination \(\mu\), \(\nu\) einer Zahl \(\eta\) entsprechen, was zu beweisen war.

Bedeutet \(\psi(\mathfrak{a})\) die Anzahl der \(\Mod{\mathfrak{a}}\) incongruenten relativen Primzahlen zu \(\mathfrak{a}\), so ist \(\psi(\mathfrak{a}\mathfrak{b})=\psi(\mathfrak{a})\psi(\mathfrak{b})\), wenn \(\mathfrak{a}\), \(\mathfrak{b}\) relative Primideale bedeuten. Ist ferner \(\mathfrak{p}\) ein Primideal, und \(e\geqq 1\), so ist \(\psi(\mathfrak{p}^e)=N(\mathfrak{p}^e)-N(\mathfrak{p}^{e-1})=N(\mathfrak{p})^{e-1}(N(\mathfrak{p})-1)\); denn, wenn \(\delta\) alle \(r\) durch \(\mathfrak{p}\) theilbaren und nach dem Modul \(\mathfrak{p}^e\) incongruenten Zahlen, wenn ferner \(\gamma\) ein vollständiges Restsystem \(\Mod{\mathfrak{p}}\) durchläuft, so bilden die Zahlen \(\gamma+\delta\) (zufolge 2.) ein vollständiges Restsystem \(\Mod{\mathfrak{p}^e}\), und es ist \(N(\mathfrak{p}^e)=rN(\mathfrak{p})\), also \(r=N(\mathfrak{p}^{e-1})\); nun ist aber eine solche Zahl \(\gamma+\delta\) stets und nur dann relative Primzahl zu \(\mathfrak{p}^e\), wenn \(\gamma\) nicht \(\equiv 0\Mod{\mathfrak{p}}\) ist, und folglich ist die Anzahl der Zahlen \(\gamma+\delta\), welche relative Primzahlen zu \(\mathfrak{p}^e\) sind, gleich \(r(N(\mathfrak{p})-1)\), was zu beweisen war.

Bedeutet \(\mathfrak{p}\) ein Primideal, so giebt es (zufolge 4.) immer eine Zahl \(\lambda\), welche durch \(\mathfrak{p}\), aber nicht durch \(\mathfrak{p}^2\) theilbar ist, mithin auch eine Zahl \(\lambda^e\), welche durch \(\mathfrak{p}^e\), aber nicht durch \(\mathfrak{p}^{e+1}\) theilbar ist. Sind nun \(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\) von einander verschiedene Primideale, und haben \(\lambda'\), \(\lambda''\ldots\) ähnliche Bedeutung für \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\), wie \(\lambda\) für \(\mathfrak{p}\), so existirt immer, wenn \(e\), \(e'\), \(e''\ldots\) gegebene Exponenten bedeuten, eine Zahl \(\eta\), welche den gleichzeitigen Congruenzen
\[\begin{gathered}\eta\equiv\lambda^e\Mod{\mathfrak{p}^{e+1}},\quad\eta\equiv\lambda'^{e'}\Mod{\mathfrak{p}'^{e'+1}},\\ \eta\equiv\lambda''^{e''}\Mod{\mathfrak{p}''^{e''+1}}\ldots\end{gathered}\]
genügt, weil die Moduln relative Primideale sind. Dann ist offenbar \(\mathfrak{i}(\eta)=\mathfrak{m}\mathfrak{p}^e\mathfrak{p}'^{e'}\mathfrak{p}''^{e''}\ldots\), und das Ideal \(\mathfrak{m}\) ist durch keines der Primideale \(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\)\Sic{d111} theilbar. Hieraus folgt unmittelbar der Satz:

\emph{Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei beliebige Ideale, so giebt es immer ein solches relatives Primideal \(\mathfrak{m}\) zu \(\mathfrak{b}\), dass \(\mathfrak{a}\mathfrak{m}\) ein Hauptideal wird.} Sind nämlich \(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\) alle von einander verschiedenen in \(\mathfrak{a}\mathfrak{b}\) aufgehenden Primideale, und ist \(\mathfrak{a}=\mathfrak{p}^e\mathfrak{p}'^{e'}\mathfrak{p}''^{e''}\ldots\) (wo die Exponenten \(e\), \(e'\), \(e''\ldots\) auch \(=0\) sein können), so giebt es, wie eben gezeigt ist, ein durch \(\mathfrak{a}\) theilbares Hauptideal \(\mathfrak{i}(\eta)=\mathfrak{a}\mathfrak{m}\) der Art, dass \(\mathfrak{b}\) und \(\mathfrak{m}\) relative Primideale sind.

Hieraus folgt auch, dass jedes Ideal \(\mathfrak{a}\), welches kein Hauptideal ist, immer als der grösste gemeinschaftliche Theiler von \emph{zwei} Hauptidealen angesehen werden kann; hat man nämlich nach Belieben ein durch \(\mathfrak{a}\) theilbares Hauptideal \(\mathfrak{i}(\eta')=\mathfrak{a}\mathfrak{b}\) gewählt, so kann man immer ein zweites \(\mathfrak{i}(\eta)=\mathfrak{a}\mathfrak{m}\) so wählen, dass \(\mathfrak{b}\) und \(\mathfrak{m}\) relative \NFolio{V71}{462}Primideale werden; die sämmtlichen Zahlen des Ideals \(\mathfrak{a}\) sind dann von der Form \(\eta\omega+\eta'\omega'\), wo \(\omega\), \(\omega'\) alle Zahlen in \(\mathfrak{o}\) durchlaufen.

\Head{\SecMark{V71-s164}{§ 164}§. 164.}
Wir gehen nun zu einer Eintheilung der Ideale des Körpers \(\Omega\) in \emph{Classen} über, welche auf folgenden Grundlagen beruht.

1. Das System \(E\) aller Hauptideale besitzt folgende fundamentale Eigenschaften\Fn{Diese drei Eigenschaften sind aber nicht charakteristisch für das System \(E\) der Hauptideale, sondern sie kommen auch anderen Systemen zu, für welche dann nothwendig dieselben Gesetze der Classification gelten. Giebt es z. B. in \(\Omega\) keine Einheit, deren Norm \(=-1\) ist, und nimmt man ein Ideal \(\mathfrak{i}(\eta)\) nur dann in das System \(E\) auf, wenn \(N(\eta)\) \emph{positiv} ist, so hat auch dieses System \(E\) dieselben drei Eigenschaften (vergl. \emph{Kronecker: Ueber die Classenanzahl der aus Wurzeln der Einheit gebildeten complexen Zahlen;} Monatsber. d. Berliner Ak. 23. Juli 1863). Ebenso könnte man in \(E\) alle Ideale einer ganzen \emph{Gruppe} von Classen aufnehmen, z. B. alle diejenigen, welche dem Hauptgeschlecht angehören.}.

I. \emph{Jedes Product aus zwei Idealen in \(E\) ist wieder ein Ideal in \(E\).} Denn es ist \(\mathfrak{i}(\eta)\mathfrak{i}(\eta')=\mathfrak{i}(\eta\eta')\).

II. \emph{Sind \(\mathfrak{e}\) und \(\mathfrak{e}\mathfrak{e}'\) Ideale in \(E\), so ist auch \(\mathfrak{e}'\) ein Ideal in \(E\).} Ist nämlich \(\mathfrak{e}=\mathfrak{i}(\eta)\), \(\mathfrak{e}\mathfrak{e}'=\mathfrak{i}(\eta'')\), so ist \(\eta''\) theilbar durch \(\eta\), also \(\eta''=\eta\eta'\), woraus \(\mathfrak{e}'=\mathfrak{i}(\eta')\) folgt.

III. \emph{Ist \(\mathfrak{a}\) ein beliebiges Ideal, so giebt es immer ein Ideal \(\mathfrak{m}\) der Art, dass \(\mathfrak{a}\mathfrak{m}\) ein Ideal in \(E\) wird.} Denn es sei \(\eta\) irgend eine von Null verschiedene Zahl in \(\mathfrak{a}\), so ist das Ideal \(\mathfrak{e}=\mathfrak{i}(\eta)\) theilbar durch \(\mathfrak{a}\), und folglich existirt (nach \Go{de-V71-s163}{§. 163}, 6. oder 7.) ein Ideal \(\mathfrak{m}\), welches der Bedingung \(\mathfrak{a}\mathfrak{m}=\mathfrak{e}\) genügt.

Wir nennen nun zwei Ideale \(\mathfrak{a}\), \(\mathfrak{a}'\) \emph{äquivalent}, wenn ein Ideal \(\mathfrak{m}\) der Art existirt, dass beide Producte \(\mathfrak{a}\mathfrak{m}\), \(\mathfrak{a}'\mathfrak{m}\) dem System \(E\) angehören\Fn{Diese Definition kann offenbar auch durch die folgende ersetzt werden: zwei Ideale \(\mathfrak{a}\), \(\mathfrak{a}'\) heissen äquivalent, wenn es zwei Ideale \(\mathfrak{e}\), \(\mathfrak{e}'\) in \(E\) giebt, welche der Bedingung \(\mathfrak{a}\mathfrak{e}'=\mathfrak{a}'\mathfrak{e}\) genügen.}. Sind ferner \(\mathfrak{a}'\), \(\mathfrak{a}''\) äquivalent, giebt es also ein Ideal \(\mathfrak{m}'\) der Art, dass \(\mathfrak{a}'\mathfrak{m}'\), \(\mathfrak{a}''\mathfrak{m}'\) Ideale in \(E\) sind, so gehören, wenn \(\mathfrak{a}'\mathfrak{m}\mathfrak{m}'=\mathfrak{m}''\) gesetzt wird, auch die Producte \(\mathfrak{a}\mathfrak{m}''=(\mathfrak{a}\mathfrak{m})(\mathfrak{a}'\mathfrak{m}')\) und \(\mathfrak{a}''\mathfrak{m}''=(\mathfrak{a}'\mathfrak{m})(\mathfrak{a}''\mathfrak{m}')\) dem System \(E\) an (zufolge I.), d. h. die \NFolio{V71}{463}dem Ideale \(\mathfrak{a}'\) äquivalenten Ideale \(\mathfrak{a}\), \(\mathfrak{a}''\) sind auch einander äquivalent. Hieraus allein folgt schon die Möglichkeit, alle Ideale in Classen einzutheilen: eine \emph{Classe} ist der Inbegriff aller Ideale, welche einem bestimmten Ideal äquivalent sind.

Das System \(E\) selbst bildet eine solche Classe. Gehören nämlich \(\mathfrak{e}\), \(\mathfrak{e}'\), \(\mathfrak{e}''\) diesem System an, so gilt (zufolge I.) dasselbe von den Producten \(\mathfrak{e}\mathfrak{e}''\), \(\mathfrak{e}'\mathfrak{e}''\), d. h. \(\mathfrak{e}\), \(\mathfrak{e}'\) sind äquivalent und gehören folglich in eine und dieselbe Classe. Sind umgekehrt \(\mathfrak{e}\), \(\mathfrak{e}'\) äquivalent, und gehört \(\mathfrak{e}\) dem System \(E\) an, so gilt dasselbe von \(\mathfrak{e}'\); denn, wenn \(\mathfrak{e}\), \(\mathfrak{e}\mathfrak{e}''\), \(\mathfrak{e}'\mathfrak{e}''\) Ideale in \(E\) sind, so gehört (zufolge II.) auch \(\mathfrak{e}''\), mithin auch \(\mathfrak{e}'\) dem Systeme \(E\) an. Diese Classe \(E\) soll die \emph{Hauptclasse} heissen.

Durchläuft nun \(\mathfrak{a}\) alle Ideale einer Classe \(A\), \(\mathfrak{b}\) alle Ideale einer Classe \(B\), so gehören alle Producte \(\mathfrak{a}\mathfrak{b}\) einer und derselben Classe an, welche \emph{aus \(A\) und \(B\) zusammengesetzt} heissen und mit \(AB\) bezeichnet werden soll; gehören nämlich \(\mathfrak{a}\mathfrak{m}\), \(\mathfrak{a}'\mathfrak{m}\), \(\mathfrak{b}\mathfrak{n}\), \(\mathfrak{b}'\mathfrak{n}\) der Hauptclasse \(E\) an, so gilt (zufolge I.) dasselbe von \((\mathfrak{a}\mathfrak{b})(\mathfrak{m}\mathfrak{n})=(\mathfrak{a}\mathfrak{m})(\mathfrak{b}\mathfrak{n})\) und \((\mathfrak{a}'\mathfrak{b}')(\mathfrak{m}\mathfrak{n})=(\mathfrak{a}'\mathfrak{m})(\mathfrak{b}'\mathfrak{n})\). Offenbar ist \(AB=BA\), \((AB)C=A(BC)\) u. s. w. (vergl. §. 147).

Ist \(\mathfrak{a}\) ein beliebiges Ideal, \(\mathfrak{e}\) ein Ideal in \(E\), so sind \(\mathfrak{a}\) und \(\mathfrak{a}\mathfrak{e}\) äquivalent; gehört nämlich \(\mathfrak{a}\mathfrak{m}\) dem System \(E\) an, so gilt dasselbe von \((\mathfrak{a}\mathfrak{e})\mathfrak{m}=(\mathfrak{a}\mathfrak{m})\mathfrak{e}\). Hieraus folgt \(AE=A\) (vergl. §. 148, 1.).

Da ferner jedes gegebene Ideal \(\mathfrak{a}\) (zufolge III.) durch Multiplication mit einem Ideal \(\mathfrak{m}\) in ein Ideal der Hauptclasse \(E\) verwandelt werden kann, so gehört zu jeder gegebenen Classe \(A\) auch eine \emph{entgegengesetzte} Classe \(M\) (oder \(A^{-1}\)) der Art, dass \(AM=E\) wird, und zwar nur eine einzige, weil aus \(AM'=E\) auch \(AM'M=EM\), d. h. \(M'=M\) folgt. Allgemein ergiebt sich hieraus, dass aus \(AB=AC\) stets \(B=C\) folgt (vergl. §. 148, 2.).

2. Dass nun die Anzahl aller Idealclassen \emph{endlich} ist, beruht auf einer tieferen Eigenschaft des Systems \(E\) aller Hauptideale, welche jetzt zu besprechen ist. Bilden die ganzen Zahlen \(\omega_1\), \(\omega_2\ldots\omega_n\) eine Grundreihe (oder irgend eine Basis) des Körpers \(\Omega\), und setzen wir (wie in \Go{de-V71-s159}{§. 159}) \(\omega=\sum h_\iota\omega_\iota\), \(H=N(\omega)\), so ist \(H\) eine homogene Function \(n\)ten Grades der Coordinaten \(h_\iota\) mit \emph{ganzen} rationalen Coefficienten; bedeutet nun \(s\) die Summe der absoluten Werthe dieser Coefficienten, so besteht folgender Satz:

\emph{Ist \(\mathfrak{a}\) irgend ein Ideal, so giebt es immer ein durch \(\mathfrak{a}\) theilbares Hauptideal, dessen Norm \(\leqq sN(\mathfrak{a})\) ist.} Man gebe jeder der \(n\) Coordinaten \(h_\iota\) alle \((k+1)\) Werthe \(0\), \(1\), \(2\ldots k\), wo \(k\leqq\sqrt[n]{N(\mathfrak{a})}<k+1\); \NFolio{V71}{464}da die Anzahl \((k+1)^n\) der so entstehenden ganzen Zahlen \(\omega\) grösser als \(N(\mathfrak{a})\) ist, so müssen zwei ungleiche von ihnen einander congruent \(\Mod{\mathfrak{a}}\) sein; ihre Differenz \(\eta\) wird dann eine von Null verschiedene, durch \(\mathfrak{a}\) theilbare Zahl, und da die absoluten Werthe ihrer Coordinaten den Werth \(k\) nicht übersteigen, so ist \(N(\eta)\) absolut genommen \(\leqq sk^n\leqq sN(\mathfrak{a})\); das Hauptideal \(\mathfrak{i}(\eta)\) hat daher die geforderte Eigenschaft. Derselbe Satz kann offenbar auch so ausgesprochen werden: \emph{Jedes Ideal \(\mathfrak{a}\) kann in ein Hauptideal verwandelt werden durch Multiplication mit einem Ideal \(\mathfrak{m}\), dessen Norm \(\leqq s\) ist.}

Hierzu tritt folgende Ueberlegung. Durchläuft \(\varrho\) ein vollständiges Restsystem \(\Mod{\mathfrak{m}}\), so nimmt auch \(1+\varrho\) lauter incongruente Werthe an, woraus durch Addition leicht folgt, dass die Zahl \(m=N(\mathfrak{m})\) durch \(\mathfrak{m}\) theilbar, dass also \(\mathfrak{m}\) ein Theiler des Hauptideals \(\mathfrak{i}(m)\) ist. Da nun jedes Ideal nur eine endliche Anzahl von Theilern besitzt (\Go{de-V71-s163}{§. 163}, 2.), so giebt es auch nur eine endliche Anzahl von Idealen \(\mathfrak{m}\), deren Normen einen gegebenen Werth \(m\) besitzen, mithin auch nur eine endliche Anzahl von Idealen \(\mathfrak{m}\), deren Normen einen gegebenen Werth \(s\) nicht übertreffen. Zufolge des vorhergehenden Satzes giebt es daher eine \emph{endliche} Anzahl von Idealen \(\mathfrak{m}\) der Art, dass jedes beliebige Ideal \(\mathfrak{a}\) durch Multiplication mit einem dieser Ideale \(\mathfrak{m}\) in ein Hauptideal verwandelt werden kann; dieser wichtige Zusatz zu der Eigenschaft III. des Systems \(E\) kann offenbar auch so gefasst werden: \emph{Die Anzahl der Idealclassen, d. h. die Anzahl der nicht äquivalenten Ideale ist endlich.}

3. Es leuchtet nun ein, dass alle Sätze über Perioden oder über Gruppen von Classen quadratischer Formen (§. 149) ohne Weiteres auf unsere Idealclassen übertragen werden können. Wir heben hier nur die einzige Folgerung hervor:

\emph{Jedes Ideal kann durch Potenzirung in ein Hauptideal verwandelt werden.} Ist also \(\mathfrak{a}\) ein Ideal, so giebt es immer einen positiven ganzen rationalen Exponenten \(m\) (Divisor der Classenanzahl) der Art, dass \(\mathfrak{a}^m\) ein Hauptideal \(\mathfrak{i}(\eta)\) wird; ist nun \(\alpha\) irgend eine Zahl des Ideals \(\mathfrak{a}\), so ist \(\alpha^m\) theilbar durch \(\eta\), mithin \(\alpha\) theilbar durch die ganze Zahl \(\sqrt[m]{\eta}\) (\Go{de-V71-s160}{§. 160}, 3.). Ist \(\mathfrak{p}^e\) die höchste in \(\mathfrak{a}\) aufgehende Potenz eines Primideals \(\mathfrak{p}\), so ist \(me\) der Exponent der höchsten in \(\eta\) aufgehenden Potenz von \(\mathfrak{p}\); hieraus folgt leicht, dass umgekehrt jede durch \(\sqrt[m]{\eta}\) theilbare Zahl \(\alpha\) in \(\mathfrak{o}\) dem Ideale \(\mathfrak{a}\) angehört; denn da \NFolio{V71}{465}\(\alpha^m\) theilbar durch \(\eta\) ist, so ist, wenn \(\mathfrak{p}^a\) die höchste in \(\alpha\) aufgehende Potenz von \(\mathfrak{p}\) bedeutet, \(ma\geqq me\), also \(a\geqq e\), mithin geht \(\mathfrak{p}^e\) auch in \(\alpha\) auf (\Go{de-V71-s163}{§. 163}, 5.). \emph{Das Ideal \(\mathfrak{a}\) besteht daher aus allen durch \(\sqrt[m]{\eta}\) theilbaren Zahlen in \(\mathfrak{o}\).}

Eine unmittelbare Folgerung aus dem Vorhergehenden ist der wichtige Satz: \emph{Je zwei ganze Zahlen \(\mu\), \(\nu\) besitzen einen grössten gemeinschaftlichen Divisor \(\delta\) der Art, dass die Quotienten \(\mu:\delta\), \(\nu:\delta\) relative Primzahlen werden.} Denn bildet man in irgend einem Körper \(\Omega\), welchem die beiden Zahlen \(\mu\), \(\nu\) angehören, den grössten gemeinschaftlichen Theiler \(\mathfrak{a}\) der beiden Hauptideale \(\mathfrak{i}(\mu)\), \(\mathfrak{i}(\nu)\), so wird, wenn \(\mathfrak{a}^m=\mathfrak{i}(\eta)\) ist, \(\sqrt[m]{\eta}=\delta\) ein solcher grösster gemeinschaftlicher Divisor von \(\mu\), \(\nu\); natürlich giebt es unendlich viele solche Zahlen \(\delta\), welche aber nicht wesentlich verschieden sind (\Go{de-V71-s160}{§. 160}, 6.).

Auf die weitere Entwicklung unserer Theorie der Ideale, wie z. B. auf die Untersuchung des Zusammenhangs zwischen den Idealen zweier verschiedenen Körper müssen wir hier verzichten.

\Head{\SecMark{V71-s165}{§ 165}§. 165.}
Die Theorie der Ideale eines Körpers \(\Omega\) hängt unmittelbar zusammen mit der Theorie der \emph{zerlegbaren Formen}, welche demselben Körper entsprechen; wir beschränken uns hier darauf, diesen Zusammenhang in seinen Grundzügen anzudeuten.

1. Ist \(F\) ein Product aus \(n\) homogenen linearen Functionen \(f_1\), \(f_2\ldots f_n\) von \(n\) Variabeln \(h_1\), \(h_2\ldots h_n\), so wollen wir das Determinantenquadrat
\[\left(\sum\pm\frac{\partial f_1}{\partial h_1}\frac{\partial f_2}{\partial h_2}\cdots\frac{\partial f_n}{\partial h_n}\right)^2=\Delta(F)\]
setzen und die \emph{Determinante} der homogenen zerlegbaren Function \(F\) nennen\Fn{Für quadratische Formen ist diese Determinante das Vierfache von der in §. 53 definirten Determinante.}. Aus
\[\frac{\partial^2\log F}{\partial h_r\partial h_s}=-\sum\frac{\partial\log f_\iota}{\partial h_r}\frac{\partial\log f_\iota}{\partial h_s}\]
folgt die Gleichung
\[F^2\sum\pm\frac{\partial^2\log F}{\partial h_1^2}\cdots\frac{\partial^2\log F}{\partial h_n^2}=(-1)^n\Delta(F),\] \NFolio{V71}{466}welcher man verschiedene andere Formen, z. B. auch die folgende
\[\begin{vmatrix} F & \frac{\partial F}{\partial h_1} & \cdots & \frac{\partial F}{\partial h_n} \\ \frac{\partial F}{\partial h_1} & \frac{\partial^2 F}{\partial h_1^2} & \cdots & \frac{\partial^2 F}{\partial h_1\partial h_n} \\ \hdotsfor{4} \\ \frac{\partial F}{\partial h_n} & \frac{\partial^2 F}{\partial h_n\partial h_1} & \cdots & \frac{\partial^2 F}{\partial h_n^2} \end{vmatrix}=(-1)^nF^{n-1}\Delta(F)\]
geben kann. Besitzt \(F\) lauter ganze rationale Coefficienten, so wollen wir ihren grössten gemeinschaftlichen Theiler \(t\) auch den \emph{Theiler der Form \(F\)} nennen (vergl. §. 61); da sich nun leicht allgemein zeigen lässt, dass der Theiler eines Productes aus beliebigen Formen mit ganzen rationalen Coefficienten gleich dem Producte aus den Theilern der einzelnen Formen ist\Fn{Vergl. \emph{Gauss: D. A.} art. 42.}, so folgt aus der vorstehenden Gleichung, dass \(\Delta(F)\) eine ganze rationale, durch \(t^2\) theilbare Zahl ist.

2. Aus der Definition eines Ideals \(\mathfrak{a}\) (\Go{de-V71-s163}{§. 163}, 1.) ergiebt sich (zufolge \Go{de-V71-s161}{§. 161}), dass die sämmtlichen in ihm enthaltenen Zahlen \(\alpha\) von der Form
\[\alpha=\sum x_\iota\alpha_\iota\tag{1}\]
sind, wo die Zahlen \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) particuläre Zahlen des Ideals \(\mathfrak{a}\) bedeuten, während \(x_1\), \(x_2\ldots x_n\) alle ganzen rationalen Zahlen durchlaufen dürfen. Bilden nun die Zahlen \(\omega_1\), \(\omega_2\ldots\omega_n\) eine bestimmte Grundreihe des Körpers \(\Omega\) (\Go{de-V71-s162}{§. 162}, 1.), so wollen wir die \(n\) Zahlen
\[\alpha_r=\sum a_\iota^{(r)}\omega_\iota,\tag{2}\]
welche eine Basis des Ideals \(\mathfrak{a}\) bilden, in ihrer Aufeinanderfolge immer so wählen, dass ihre Coordinaten \(a_\iota^{(r)}\) eine \emph{positive} Determinante
\[a=\sum\pm a_1'a_2''\ldots a_n^{(n)}=N(\mathfrak{a})\tag{3}\]
besitzen; ferner ist die von der Wahl der Basis unabhängige Discriminante
\[\Delta(\alpha_1,\alpha_2\ldots\alpha_n)=a^2\Delta(\Omega).\tag{4}\]

Damit die Zahlen \(\alpha\) wirklich ein Ideal bilden, ist erforderlich und hinreichend, dass die sämmtlichen Producte \(\alpha_\iota\omega_{\iota'}\) wieder Zahlen in \(\mathfrak{a}\) sind; es wird daher
\NFolio{V71}{467}\[\alpha\omega_r=\sum X_r^{(\iota)}\alpha_\iota=\sum X_r^{(\iota)}a_{\iota'}^{(\iota)}\omega_{\iota'},\tag{5}\]
wo die \(n^2\) Grössen \(X_r^{(\iota)}\) homogene lineare Functionen der Veränderlichen \(x_1\), \(x_2\ldots x_n\) mit ganzen rationalen Coefficienten bedeuten, und hieraus folgt
\[N(\alpha)=aX,\tag{6}\]
wo die Determinante
\[X=\sum\pm X_1'X_2''\ldots X_n^{(n)}\tag{7}\]
eine homogene Form \(n\)ten Grades von \(x_1\), \(x_2\ldots x_n\) bedeutet; ihre Coefficienten sind ganze rationale Zahlen, und man erkennt leicht, dass diese Form \(X\) irreductibel ist, weil sie durch die lineare Function \(\alpha\) und folglich auch durch alle mit \(\alpha\) conjugirten Functionen algebraisch theilbar ist (vergl. \Go{de-V71-s159}{§. 159}). Aus (4) und (6) folgt ihre Determinante
\[\Delta(X)=\Delta(\Omega).\tag{8}\]

Ist ferner \(k\) eine gegebene ganze rationale (von Null verschiedene) Zahl, so kann man den Variabeln \(x_\iota\) stets solche ganze rationale Werthe beilegen, dass \(X\) relative Primzahl zu \(k\) wird. Man kann nämlich \(\mathfrak{a}\) durch Multiplication mit einem Ideal \(\mathfrak{m}\), welches ein relatives Primideal zu \(\mathfrak{i}(k)\) ist, in ein Hauptideal \(\mathfrak{i}(\alpha)=\mathfrak{a}\mathfrak{m}\) verwandeln (\Go{de-V71-s163}{§. 163}, 7.); ist nun \(\mathfrak{p}\) irgend ein in \(\mathfrak{m}\) aufgehendes Primideal, und \(p\) die durch \(\mathfrak{p}\) theilbare rationale Primzahl (\Go{de-V71-s163}{§. 163}, 3.), so kann \(k\) nicht durch \(p\) theilbar sein, und da \(N(\mathfrak{m})\) ein Product aus Potenzen solcher Primzahlen \(p\) ist (\Go{de-V71-s163}{§. 163}, 5.), so ist \(N(\mathfrak{m})\) relative Primzahl zu \(k\). Nun ist \(\alpha\) in \(\mathfrak{a}\) enthalten, also von der Form (1), wo die Grössen \(x_\iota\) bestimmte ganze rationale Werthe haben, und \(N(\alpha)=aX\); da andererseits \(\mathfrak{i}(\alpha)=\mathfrak{a}\mathfrak{m}\), also \(N(\alpha)=\pm aN(\mathfrak{m})\) ist (\Go{de-V71-s163}{§. 163}, 6.), so ergiebt sich, dass \(X=\pm N(\mathfrak{m})\) relative Primzahl zu \(k\) ist, was zu beweisen war (vergl. §. 93). Hieraus folgt von selbst, dass \(X\) eine \emph{ursprüngliche} Form ist, d. h. dass ihre Coefficienten keinen gemeinschaftlichen Theiler haben.

Wenn in dem Körper \(\Omega\) keine Einheit existirt, deren Norm \(=-1\) ist, so wollen wir ein Hauptideal \(\mathfrak{i}(\eta)\) nur dann in die Hauptclasse \(E\) aufnehmen, wenn \(N(\eta)\) positiv ist; ebenso sollen zwei Ideale \(\mathfrak{a}\), \(\mathfrak{a}'\) nur dann äquivalent heissen und in dieselbe Classe aufgenommen werden, wenn beide durch Multiplication mit demselben Ideale \(\mathfrak{m}\) in Ideale der Hauptclasse \(E\) verwandelt werden (vergl. \Go{de-V71-s164}{§. 164}. Anm.). Gehört nun das Ideal \(\mathfrak{a}\) der Classe \(A\) an, so leuchtet ein, dass jeder positive Werth der Form \(X\), welcher \NFolio{V71}{468}ganzen rationalen Werthen \(x_\iota\) entspricht, die Norm eines zur entgegengesetzten Classe \(A^{-1}\) gehörenden Ideals \(\mathfrak{m}\) ist, und dass umgekehrt die Norm eines jeden solchen Ideals \(\mathfrak{m}\) durch die Form \(X\) \emph{dargestellt} werden kann.

Wählt man statt der Basiszahlen \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) des Ideals andere \(\beta_1\), \(\beta_2\ldots\beta_n\), welche aber ebenfalls der Bedingung genügen, dass die aus ihren Coordinaten gebildete Determinante \emph{positiv} ist, so ist
\[\beta_r=\sum c_{r,\iota}\alpha_\iota,\quad\sum\pm c_{1,1}c_{2,2}\ldots c_{n,n}=+1,\tag{9}\]
und die der Basis \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) \emph{entsprechende} Form \(X\) geht durch die Substitution
\[x_r=\sum c_{\iota,r}y_\iota,\tag{10}\]
deren Coefficienten \(c_{\iota,r}\) ganze rationale Zahlen sind, in eine \emph{äquivalente} Form \(Y\) über, welche der neuen Basis entspricht. Umgekehrt: ist \(Y\) eine mit \(X\) äquivalente Form, d. h. geht \(X\) durch eine ganzzahlige Substitution (10), deren Determinante \(=+1\) ist, in \(Y\) über, so giebt es offenbar eine Basis des Ideals \(\mathfrak{a}\), welcher diese Form \(Y\) entspricht. Allen Basen desselben Ideals \(\mathfrak{a}\) entspricht daher eine bestimmte \emph{Formenclasse}, d. h. ein System von Formen \(X\), \(Y\ldots\), der Art, dass je zwei von ihnen einander äquivalent sind, und wir wollen sagen, dass diese Formenclasse dem Ideale \(\mathfrak{a}\) entspricht. Ist ferner \(\eta\) eine ganze Zahl von positiver Norm, so bilden die \(n\) Producte \(\eta\alpha_\iota\) eine Basis des Ideals \(\mathfrak{a}\mathfrak{i}(\eta)\), und hieraus folgt unmittelbar, dass allen mit \(\mathfrak{a}\) äquivalenten Idealen, also einer ganzen Idealclasse, auch dieselbe Formenclasse entspricht. Auf die Frage, wie vielen Idealclassen eine und dieselbe Formenclasse entspricht, gehen wir hier nicht ein.

3. Bilden die Zahlen \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) die Basis eines Ideals \(\mathfrak{a}\), ebenso die Zahlen \(\beta_1\), \(\beta_2\ldots\beta_n\) die Basis eines Ideals \(\mathfrak{b}\), so hängen die Basiszahlen \(\gamma_1\), \(\gamma_2\ldots\gamma_n\) des Productes \(\mathfrak{c}=\mathfrak{a}\mathfrak{b}\) mit denen der Ideale \(\mathfrak{a}\), \(\mathfrak{b}\) durch Gleichungen von der Form
\[\alpha_r\beta_s=\sum p_\iota^{r,s}\gamma_\iota,\quad\gamma_r=\sum q_r^{\iota,\iota'}\alpha_\iota\beta_{\iota'}\tag{11}\]
zusammen, wo die sämmtlichen \(2n^3\) Grössen \(p\) und \(q\) ganze rationale Zahlen bedeuten; durch Substitution erhält man
\[\sum p_r^{\iota,\iota'}q_s^{\iota,\iota'}=1\text{ oder }=0,\tag{12}\]
je nachdem \(r=s\) ist oder nicht. Bezeichnet man mit \(P\) alle aus den Zahlen \(p\) gebildeten Determinanten \(n\)ten Grades, mit \(Q\) die entsprechenden \NFolio{V71}{469}Determinanten aus den Zahlen \(q\), so folgt hieraus nach einem bekannten Satze
\[\sum PQ=1;\tag{13}\]
also haben die Determinanten \(P\) keinen gemeinschaftlichen Theiler. Führt man nun drei Systeme von je \(n\) Variabeln \(x\), \(y\), \(z\) ein, und setzt
\[\alpha=\sum x_\iota\alpha_\iota,\quad\beta=\sum y_\iota\beta_\iota,\quad\gamma=\sum z_\iota\gamma_\iota,\tag{14}\]
so wird
\[N(\alpha)=aX,\quad N(\beta)=bY,\quad N(\gamma)=cZ,\tag{15}\]
wo \(X\), \(Y\), \(Z\) die zu \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) gehörigen Formen bedeuten, und
\[a=N(\mathfrak{a}),\quad b=N(\mathfrak{b}),\quad c=N(\mathfrak{c})=ab\tag{16}\]
ist. Zwischen diesen Formen findet nun folgender Zusammenhang Statt. Setzt man
\[\alpha\beta=\gamma,\tag{17}\]
so werden die Variabeln \(z\) bilineare Functionen von den Variabeln \(x\) und \(y\), nämlich
\[z_r=\sum p_r^{\iota,\iota'}x_\iota y_{\iota'},\tag{18}\]
und da gleichzeitig \(N(\alpha)N(\beta)=N(\gamma)\), d. h.
\[XY=Z\tag{19}\]
wird, so geht die Form \(Z\) durch diese bilineare Substitution in das Product der beiden Formen \(X\), \(Y\) über, und wir wollen sagen, die Form \(Z\) sei aus den beiden Formen \(X\), \(Y\) \emph{zusammengesetzt}. Zwischen diesen Formen und der bilinearen Substitution findet nun ein einfacher Zusammenhang Statt; da nämlich
\[\alpha\beta_r=\sum\frac{\partial z_\iota}{\partial y_r}\gamma_\iota,\quad\beta\alpha_r=\sum\frac{\partial z_\iota}{\partial x_r}\gamma_\iota\tag{20}\]
ist, so erhält man, wenn man \(r\) die Werthe \(1\), \(2\ldots n\) durchlaufen lässt, für \(\Omega\) die \(n\) mit \(\Omega\) conjugirten Körper setzt und die Determinanten nimmt,
\[X=\sum\pm\frac{\partial z_1}{\partial y_1}\cdots\frac{\partial z_n}{\partial y_n},\quad Y=\sum\pm\frac{\partial z_1}{\partial x_1}\cdots\frac{\partial z_n}{\partial x_n};\tag{21}\]
die Formen \(X\), \(Y\) sind daher durch die Substitution (18) völlig bestimmt. Bezeichnet man ferner mit
\[\alpha'=\sum x_\iota'\alpha_\iota\tag{22}\]
die zu \(\alpha\) adjungirte Function (\Go{de-V71-s159}{§. 159}, (8) und (38)), so ist
\[N(\alpha)=aX=\alpha\alpha',\tag{23}\]
und die \(n\) Grössen \(x'\) sind homogene Functionen \((n-1)\)ten Grades von den Variabeln \(x\) mit rationalen Coefficienten. Durch Multiplication mit \(\beta\) ergiebt sich
\NFolio{V71}{470}\[aX\sum y_\iota\beta_\iota=\gamma\alpha';\tag{24}\]
mithin sind die \(n\) Grössen
\[v_\iota=Xy_\iota\tag{25}\]
bilineare Functionen von den Variabeln \(x'\), \(z\) mit rationalen Coefficienten; da ferner
\[a\sum\frac{\partial v_\iota}{\partial x_r'}\beta_\iota=\gamma\alpha_r,\tag{26}\]
so ergiebt sich, wie oben,
\[Z=a^{n-2}\sum\pm\frac{\partial v_1}{\partial x_1'}\cdots\frac{\partial v_n}{\partial x_n'}.\tag{27}\]
Hieraus folgt, dass auch die Form \(Z\) durch die bilineare Substitution (18) vollständig bestimmt ist; denn bezeichnet man mit \(u_\iota^{(r)}\) den Coefficienten des Elementes
\[\frac{\partial z_\iota}{\partial y_r}\text{ in }\sum\pm\frac{\partial z_1}{\partial y_1}\cdots\frac{\partial z_n}{\partial y_n},\]
so ist auch
\[v_r=\sum u_\iota^{(r)}z_\iota,\tag{28}\]
und die \(n^2\) Grössen \(u_\iota^{(r)}\), welche homogene Functionen \((n-1)\)ten Grades der Variabeln \(x\) mit ganzen rationalen Coefficienten sind, lassen sich folglich als homogene \emph{lineare} Functionen der \(n\) Grössen \(x'\) darstellen. Statt der letzteren kann man auch \(n\) solche lineare Functionen von den \(n^2\) Grössen \(u_\iota^{(r)}\) mit ganzen rationalen Coefficienten einführen, durch welche sich umgekehrt auch die \(n^2\) Grössen \(u_\iota^{(r)}\) als lineare Functionen mit ganzen rationalen Coefficienten darstellen lassen. Auf die nähere Untersuchung dieser Eigenschaften der hier auftretenden bilinearen Substitutionen können wir aber nicht mehr eingehen.

4. Die ursprünglichen Formen \(X\), welche den sämmtlichen Idealen des Körpers \(\Omega\) entsprechen und alle dieselbe Determinante \(\Delta(\Omega)\) besitzen, bilden nur einen speciellen Fall der Formen \(H\), welche jeder beliebigen Basis \(\omega_1\), \(\omega_2\ldots\omega_n\) des Körpers \(\Omega\) entsprechen (\Go{de-V71-s159}{§. 159}). Für die Untersuchung dieser Formen ist es zweckmässig, den Begriff eines Ideals so zu erweitern, dass darunter ein System \(\mathfrak{a}\) von ganzen Zahlen \(\alpha\) des Körpers \(\Omega\) verstanden wird, welche sich durch Addition, Subtraction und Multiplication reproduciren, mit der ferneren Bedingung, dass dieses System \(n\) unabhängige Zahlen enthält, oder dass, was dasselbe sagt, jede Zahl des Körpers durch Multiplication mit einer rationalen, von Null verschiedenen \NFolio{V71}{471}Zahl in eine Zahl \(\alpha\) des Systems \(\mathfrak{a}\) verwandelt werden kann. Congruenzen in Bezug auf ein solches Ideal \(\mathfrak{a}\) als Modul können addirt, subtrahirt und mit beliebigen Zahlen des Ideals multiplicirt werden. Von besonderer Wichtigkeit ist aber das System \emph{aller} Zahlen, mit welchen solche Congruenzen multiplicirt werden dürfen, d. h. aller Zahlen, welche durch Multiplication mit allen Zahlen des Ideals \(\mathfrak{a}\) in Zahlen desselben Ideals \(\mathfrak{a}\) verwandelt werden; man erkennt sofort, dass dies System selbst ein Ideal ist, welches die Zahl \(1\) enthält. Dieses Ideal kann die \emph{Ordnung von} \(\mathfrak{a}\) oder auch ein \emph{Einheitsideal} genannt werden, weil für die in ihm enthaltenen Zahlen die von \Name{Dirichlet}\Fn{Vergl. §. 141, Anm.} aufgestellte Theorie der Einheiten gilt, und wir wollen uns im Folgenden auf die Darstellung dieser Dirichlet'schen Principien beschränken, indem wir auf die weitere Entwicklung der allgemeinen Theorie der Ideale verzichten.

\Head{\SecMark{V71-s166}{§ 166}§. 166.}
Wir nehmen im Folgenden an, dass die Basiszahlen \(\omega_1\), \(\omega_2\ldots\omega_n\) des Körpers \(\Omega\) zugleich die Basiszahlen einer \emph{Ordnung} \(\mathfrak{o}\) sind, d. h. dass die Zahl \(1\) und alle Producte \(\omega_\iota\omega_{\iota'}\) \emph{ganze} Coordinaten haben, woraus schon folgt, dass die Basiszahlen selbst ganze Zahlen sind. Die Zahlen in \(\mathfrak{o}\), d. h. alle Zahlen \(\omega=\sum h_\iota\omega_\iota\), deren Coordinaten \(h\) ganze rationale Zahlen sind, haben nun folgende Eigenschaften.

1. \emph{Ist \(\omega\) eine Zahl in \(\mathfrak{o}\), so ist auch die zu ihr adjungirte Zahl \(\omega'\) in \(\mathfrak{o}\) enthalten.}

Da nämlich \(\omega\) einer Gleichung \(n\)ten Grades mit ganzen rationalen Coefficienten genügt, deren letzter \(=N(\omega)=\omega\omega'\) ist, so erhält man durch Division mit \(\omega\) eine Gleichung von der Form
\[\omega'=c+c_1\omega+c_2\omega^2+\cdots,\]
wo \(c\), \(c_1\), \(c_2\ldots\) ganze rationale Zahlen bedeuten; mithin ist \(\omega'\) in \(\mathfrak{o}\) enthalten.

2. Den mit \(\Omega\) conjugirten \(n\) Körpern entsprechen ebensoviele homogene lineare Functionen \(\omega\) der Coordinaten \(h\), und ihr Product \(N(\omega)\) wird, wenn die Coordinaten ganze Zahlen sind, ebenfalls \NFolio{V71}{472}eine ganze rationale Zahl und folglich absolut \(\geqq1\), ausgenommen, wenn alle Coordinaten verschwinden. Die \(n\) mit \(\Omega\) conjugirten Körper enthalten entweder nur reelle Zahlen, oder es treten auch Paare von zwei solchen Körpern auf, dass wenn der eine die imaginäre Zahl \(x+yi\) enthält, die conjugirte Zahl \(x-yi\) sich in dem andern vorfindet. Wir wollen die Anzahl dieser imaginären Paare mit \(n-\nu\), also die Anzahl der reellen Körper mit \(2\nu-n\) bezeichnen; dann ist \(\nu\) die Gesammtanzahl aller reellen Körper und imaginären Paare. Die einem imaginären Paare entsprechenden beiden Functionen \(\omega\) sind von der Form \(u+vi\) und \(u-vi\), wo \(u\) und \(v\) zwei homogene lineare Functionen der Coordinaten bedeuten. Diese \(2(n-\nu)\) Functionen \(u\), \(v\) und die den reellen Körpern entsprechenden \((2\nu-n)\) Functionen \(\omega\) bilden ein System von \(n\) reellen Functionen, die wir gemeinschaftlich mit \(w\) bezeichnen wollen, und deren Functionaldeterminante
\[=(2i)^{\nu-n}\sqrt{\Delta(\omega_1,\omega_2\ldots\omega_n)},\]
also von Null verschieden ist, weil die Zahlen \(\omega_1\), \(\omega_2\ldots\omega_n\) von einander unabhängig sind. Die Variabeln \(h\) sind daher umgekehrt völlig bestimmte lineare Functionen von den Grössen \(w\); durchlaufen nun die letzteren stetig alle reellen Werthe, welche absolut kleiner als eine gegebene Constante sind, so bleiben auch die absoluten Werthe der Grössen \(h\) kleiner als eine entsprechende Constante und folglich wird auf diese Weise nur eine endliche Anzahl von Zahlen der Ordnung \(\mathfrak{o}\) erzeugt, vielleicht gar keine.

Verstehen wir, wie üblich, unter dem Modulus \(M(z)\) einer complexen Grösse \(z=x+yi\) die positive Quadratwurzel aus \((x^2+y^2)\), so können wir dies Resultat auch so aussprechen: \emph{Es giebt in \(\mathfrak{o}\) nur eine endliche Anzahl von Zahlen \(\omega\) der Art, dass die Moduln aller mit \(\omega\) conjugirten Zahlen, also auch die absoluten Werthe der Grössen \(w\) kleiner als eine vorgeschriebene Constante ausfallen.}

3. Wir theilen nun die \(n\) Körper, also auch die \(n\) Functionen \(\omega\) nach Belieben in zwei Reihen, doch so, dass jede dieser Reihen wenigstens eine Function enthält, und dass je zwei Functionen \(u\pm vi\) eines imaginären Paares in eine und dieselbe Reihe fallen (also ist der Fall \(n=1\) auszunehmen, ebenso der Fall \(n=2\) bei negativer Grundzahl). Bedeutet ferner \(c\) den grössten Werth, welchen die Modulsumme \(\sum M(\omega_\iota)\) in irgend einer der \(n\) Functionen \(\omega\) erreicht, so gilt folgender Satz:

\NFolio{V71}{473}\emph{Ist \(a\) ein beliebig kleiner, \(b\) ein beliebig grosser positiver gegebener Werth, so giebt es in \(\mathfrak{o}\) eine solche Zahl \(\omega\), dass \(M(\omega)\) in der ersten Reihe \(<a\), in der zweiten \(>b\), und dass \(N(\omega)\) absolut \(<(3c)^n\) wird.}

Ist \(k\) eine bestimmte positive ganze rationale Zahl, und legt man jeder Coordinate \(h\) einen der \((k+1)\) Werthe \(0\), \(1\), \(2\ldots k\) bei, so wird durchweg \(M(\omega)\leqq ck\), und die \(n\) Werthe \(w\) liegen zwischen den Grenzen \(\pm ck\). Wir betrachten nun zunächst die der \emph{ersten} Reihe angehörigen \(r\) Functionen \(\omega\) oder \(w\); da \(n>r>0\), und \(k>0\) ist, so ist auch
\[(k+1)^{\frac{n}{r}}>k^{\frac{n}{r}}+1,\]
und folglich kann man eine positive ganze rationale Zahl \(m\) so wählen, dass
\[(k+1)^n>m^r>k^n\]
wird; setzt man nun zur Abkürzung
\[d=\frac{2ck}{m}<2ck^{1-\frac{n}{r}},\]
so wird das Gebiet aller zwischen den Grenzen \(\pm ck\) liegenden reellen Werthe durch Einschaltung der \((m-1)\) Zahlen
\[-ck+d,\quad-ck+2d\ldots-ck+(m-1)d\]
in \(m\) Intervalle von gleicher Grösse \(d\) getheilt, wobei man diese \((m-1)\) Zahlen selbst nach Belieben dem einen oder anderen der beiden benachbarten Intervalle zurechnen kann. Da nun jeder der \(r\) Werthe \(w\) aus der ersten Reihe einem und nur einem dieser \(m\) Intervalle angehört, so ist \(m^r\) die Anzahl der verschiedenen denkbaren Fälle, welche die Vertheilung der \(r\) Werthe \(w\) auf diese \(m\) Intervalle darbieten kann. Da ferner, wenn jede der \(n\) Coordinaten \(h\) alle \((k+1)\) Werthe \(0\), \(1\), \(2\ldots k\) durchläuft, \((k+1)^n\) solche Systeme von \(r\) zusammengehörigen Werthen \(w\) entstehen, so müssen, weil \((k+1)^n>m^r\) ist, mindestens zwei \emph{verschiedene} solche Werthsysteme hinsichtlich ihrer Vertheilung auf die \(m\) Intervalle vollständig übereinstimmen, in der Art, dass je zwei Werthe \(w'\), \(w''\), welche eine und dieselbe Function \(w\) in diesen beiden Systemen annimmt, auch einem und demselben Intervall angehören. Wird nun das System der \(r\) Werthe \(w'\) durch die Coordinaten \(h_\iota'\), ferner das System der \(r\) Werthe \(w''\) durch die Coordinaten \(h_\iota''\) hervorgebracht, so entspricht den Coordinaten \(h_\iota=h_\iota'-h_\iota''\) ein System von \NFolio{V71}{474}\(r\) Werthen \(w=w'-w''\), welche absolut den Werth \(d\) nicht übersteigen. Für diese ganzen Coordinaten \(h_\iota\), welche absolut \(\leqq k\) sind und nicht sämmtlich verschwinden, wird daher in der \emph{ersten} Reihe
\[M(\omega)\leqq d\sqrt{2}<3ck^{1-\frac{n}{r}}.\]

Ist ferner \(P\) das Product aus den \(r\) Werthen \(\omega\) der ersten Reihe, und \(N(\omega)=PQ\), so ergiebt sich \(M(P)<(3c)^rk^{r-n}\), \(M(Q)\leqq(ck)^{n-r}\), mithin absolut
\[N(\omega)<(3c)^n.\]

Da endlich \(N(\omega)\) eine von Null verschiedene ganze rationale Zahl ist, so wird \(M(PQ)=M(P)M(Q)\geqq1\), also \(M(Q)>(3c)^{-r}k^{n-r}\); ist nun \(\omega\) eine der \((n-r)\) Functionen der zweiten Reihe, und \(Q=\omega\theta\), so ist \(M(\theta)\leqq(ck)^{n-r-1}\), und folglich wird in der \emph{zweiten} Reihe
\[M(\omega)>(3c)^{1-n}k.\]

Offenbar kann nun, wie klein auch \(a\), und wie gross auch \(b\) sein mag, \(k\) stets so gross gewählt werden, dass \(M(\omega)\) in der ersten Reihe \(<a\), in der zweiten \(>b\) ausfällt, während \(N(\omega)\) absolut \(<(3c)^n\) wird; was zu beweisen war.

4. Aus dem soeben bewiesenen Satze ergiebt sich, indem man dieselbe Eintheilung in zwei Reihen beibehält, dass man eine nie abreissende Kette von aufeinander folgenden, von Null verschiedenen Zahlen \(\omega\) in \(\mathfrak{o}\) aufstellen kann, deren Normen \(<(3c)^n\) sind, und welche ausserdem noch die zweite Eigenschaft besitzen, dass \(M(\omega)\) in der ersten Reihe kleiner, in der zweiten grösser ausfällt, als die Moduln aller \emph{vorhergehenden} Zahlen \(\omega\) und der mit ihnen conjugirten Zahlen; denn bezeichnet man mit \(a\) den kleinsten, mit \(b\) den grössten unter allen Moduln der schon gebildeten Zahlen \(\omega\) und der mit ihnen conjugirten Zahlen, so giebt es zufolge des bewiesenen Satzes immer noch eine Zahl \(\omega\) der Art, dass \(M(\omega)\) in der ersten Reihe \(<a\), in der zweiten \(>b\) ausfällt, während \(N(\omega)\) absolut genommen ebenfalls \(<(3c)^n\) wird; diese neue Zahl \(\omega\) ist daher auch von Null und von allen vorhergehenden Zahlen \(\omega\) verschieden. Wir theilen nun die Zahlen \(\omega\) dieser Kette in Gruppen ein, indem wir zwei von ihnen stets und nur dann in dieselbe Gruppe aufnehmen, wenn sie dieselbe Norm \(m\) besitzen, und wenn ausserdem die Coordinaten ihrer Differenz sämmtlich durch \(m\) theilbar sind; da nun die hier auftretenden Normen \(m\) ganze rationale Zahlen \NFolio{V71}{475}und absolut \(<(3c)^n\) sind, und da die Coordinaten einer Zahl \(\omega\) hinsichtlich ihrer Reste \(\Mod{m}\) höchstens \((\pm m)^n\) verschiedene Fälle darbieten können, so kann in dieser Kette von Zahlen \(\omega\) auch nur eine \emph{endliche} Anzahl verschiedener Gruppen auftreten, und folglich muss bei hinreichender Fortsetzung der nie abbrechenden Kette eine Zahl \(\beta\) in ihr erscheinen, welche mit einer früheren Zahl \(\alpha\) in dieselbe Gruppe fällt. Dann ist also \(N(\alpha)=N(\beta)=\beta\beta'=m\), und \(\alpha=\beta+m\gamma=\beta(1+\gamma\beta')=\beta\varepsilon\), wo \(\beta'\) (zufolge 1.) und \(\gamma\), folglich auch \(\varepsilon=1+\gamma\beta'\) Zahlen in \(\mathfrak{o}\) bedeuten; zugleich ergiebt sich, da \(N(\alpha)=N(\beta)=N(\beta\varepsilon)\) von Null verschieden ist, \(N(\varepsilon)=1\), und aus \(M(\alpha)=M(\beta)M(\varepsilon)\) folgt, dass \(M(\varepsilon)\) in der ersten Reihe \(>1\), in der zweiten \(<1\) ist. Versteht man unter einer \emph{Einheit} im Folgenden stets eine Zahl in \(\mathfrak{o}\), deren Norm \(=+1\) ist, so haben wir daher folgendes Resultat gewonnen:

\emph{Es giebt eine Einheit von der Art, dass die Moduln der mit ihr conjugirten Zahlen in der ersten Reihe \(>1\), in der zweiten \(<1\) sind.}

5. Multiplicirt man je zwei zusammengehörige imaginäre Functionen \(\omega=u\pm vi\) mit einander, so bilden diese \((n-\nu)\) Producte \((u^2+v^2)\) und die \((2\nu-n)\) reellen Functionen \(\omega\) ein System von \(\nu\) reellen, theils quadratischen, theils linearen Functionen \(f'\), \(f''\ldots f^{(\nu)}\) der Coordinaten; nennt man die \emph{reellen} Bestandtheile ihrer Logarithmen kurz die (conjugirten) \emph{Logarithmen von \(\omega\)}, so kann man das eben erhaltene Resultat auch so aussprechen:

\emph{Theilt man die \(\nu\) Functionen \(f\) nach Belieben in zwei Reihen, doch so, dass jede dieser Reihen wenigstens eine Function enthält, so existirt stets eine Einheit \(\varepsilon\), deren Logarithmen \(e'\), \(e''\ldots e^{(\nu)}\) positiv oder negativ sind, je nachdem sie der ersten oder der zweiten Reihe entsprechen.}

Da die Summe der Logarithmen einer Zahl \(\omega\) gleich dem reellen Bestandtheile des Logarithmen von \(N(\omega)\) ist, so ist die Summe der Logarithmen \(e'\), \(e''\ldots e^{(\nu)}\) einer Einheit \(\varepsilon\) stets \(=0\); hat man daher \(\nu\) beliebige Einheiten \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_\nu\), so ist die aus den zugehörigen \(\nu^2\) Logarithmen gebildete Determinante
\[\sum\pm e_1'e_2''\ldots e_\nu^{(\nu)}=0;\]
lässt man aber einen dieser Logarithmen, z. B. den letzten \(e^{(\nu)}\), welcher der Function \(f^{(\nu)}\) entspricht, stets weg, so gilt folgender Fundamentalsatz:

\NFolio{V71}{476}\emph{Es giebt immer ein System \(S\) von \((\nu-1)\) unabhängigen, d. h. solchen Einheiten \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{\nu-1}\), dass die aus ihren Logarithmen gebildete Determinante}
\[L=\sum\pm e_1'e_2''\ldots e_{\nu-1}^{(\nu-1)}\]
\emph{einen positiven, also von Null verschiedenen Werth besitzt.}

Ist nämlich \(\nu=2\), so folgt aus dem obigen Satze, wenn man \(f'\) in die erste, \(f''\) in die zweite Reihe aufnimmt, die Existenz einer Einheit \(\varepsilon\), für welche der Logarithme \(e'\) positiv ausfällt (hiermit ist für den nicht ausgeschlossenen Fall \(n=2\) die Theorie der Einheiten im Wesentlichen absolvirt; vergl. §. 142). Ist aber \(\nu>2\) und \(m<\nu\), und hat man schon \(m-1\) Einheiten \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{m-1}\) aufgestellt, für welche die Determinante
\[\sum\pm e_1'e_2''\ldots e_{m-1}^{(m-1)}\]
einen positiven Werth \(E^{(m)}\) hat, so kann man mit Hülfe desselben Satzes die Existenz einer Einheit \(\varepsilon_m\) beweisen, für welche auch die Determinante
\[\sum\pm e_1'e_2''\ldots e_{m-1}^{(m-1)}e_m^{(m)}\]
positiv ausfällt; ordnet man dieselbe nach den Logarithmen \(e_m'\), \(e_m''\ldots e_m^{(m)}\) der neuen Einheit \(\varepsilon_m\), so nimmt sie die Form
\[E'e_m'+E''e_m''+\cdots+E^{(m-1)}e_m^{(m-1)}+E^{(m)}e_m^{(m)}\]
an, wo \(E^{(m)}\) der Annahme zufolge positiv ist, während die übrigen aus den Logarithmen von \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{m-1}\) gebildeten Determinanten \(E'\), \(E''\ldots E^{(m-1)}\) positiv, negativ oder auch \(=0\) sein können. Nimmt man nun von den Functionen \(f'\), \(f''\ldots f^{(m)}\) alle diejenigen in die erste Reihe auf, denen positive Werthe \(E'\), \(E''\ldots E^{(m)}\) entsprechen, also jedenfalls die Function \(f^{(m)}\), während die übrigen und die Functionen \(f^{(m+1)}\ldots f^{(\nu)}\), also jedenfalls \(f^{(\nu)}\) in die zweite Reihe fallen, so existirt zufolge des obigen Satzes eine Einheit \(\varepsilon_m\), deren Logarithmen \(e_m'\), \(e_m''\ldots e_m^{(\nu)}\) positiv oder negativ ausfallen, je nachdem sie der ersten oder zweiten Reihe entsprechen; mithin enthält das obige Aggregat mindestens ein positives Glied \(E^{(m)}e_m^{(m)}\), und die übrigen Glieder sind nicht negativ, so dass das Aggregat selbst einen positiven Werth erhält, was zu beweisen war. Auf diese Weise kann man offenbar von \(m=2\) bis \(m=\nu-1\) fortschliessen, und erhält zuletzt das in dem Satze ausgesprochene Resultat.

\NFolio{V71}{477}6. Behält man die bisherigen Bezeichnungen bei, und lässt man \(m_1\), \(m_2\ldots m_{\nu-1}\) alle ganzen rationalen Zahlen von \(-\infty\) bis \(+\infty\) durchlaufen, so bilden die entsprechenden Zahlen
\[\eta=\varepsilon_1^{m_1}\varepsilon_2^{m_2}\ldots\varepsilon_{\nu-1}^{m_{\nu-1}}\]
eine Gruppe \((S)\) von unendlich vielen Einheiten, welche sich durch Multiplication und Division reproduciren.

Es fragt sich nun, ob ausser diesen Einheiten \(\eta\) noch andere existiren. Ist \(\varepsilon\) eine beliebige Einheit, deren Logarithmen \(e'\), \(e''\ldots e^{(\nu)}\) sind, so giebt es, weil die Determinante \(L\) von Null verschieden ist, stets ein und nur ein System reeller Grössen \(x_1\), \(x_2\ldots x_{\nu-1}\), welche den \(\nu\) Gleichungen
\[\begin{array}{l} e_1'x_1+e_2'x_2+\cdots+e_{\nu-1}'x_{\nu-1}=e' \\ \hdotsfor{1} \\ e_1^{(\nu)}x_1+e_2^{(\nu)}x_2+\cdots+e_{\nu-1}^{(\nu)}x_{\nu-1}=e^{(\nu)} \end{array}\]
genügen, deren letzte eine Folge der übrigen ist; wir nennen diese Werthe \(x_1\), \(x_2\ldots x_{\nu-1}\) kurz die \emph{Exponenten} der Einheit \(\varepsilon\) in Bezug auf das System \(S\) der \((\nu-1)\) unabhängigen Einheiten \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{\nu-1}\); die Exponenten eines Productes entstehen offenbar durch Addition der entsprechenden Exponenten der Factoren, und die Exponenten einer Einheit \(\eta\) aus der Gruppe \((S)\) sind ganze rationale Zahlen \(m_1\), \(m_2\ldots m_{\nu-1}\). Sind die Exponenten einer Einheit \(\varepsilon\) sämmtlich \(<1\) und nicht negativ, so soll \(\varepsilon\) eine in Bezug auf \(S\) \emph{reducirte} Einheit heissen. Zunächst leuchtet ein, dass es nur eine \emph{endliche} Anzahl solcher reducirten Einheiten giebt; lässt man nämlich in den vorstehenden linearen Ausdrücken linker Hand die Grössen \(x_1\), \(x_2\ldots x_{\nu-1}\) alle reellen Werthe zwischen \(0\) und \(1\) durchlaufen, so bleiben die Werthe dieser linearen Ausdrücke absolut kleiner als eine von den Coefficienten, d. h. von dem System \(S\) abhängige endliche Constante; dasselbe gilt daher von den Logarithmen \(e'\), \(e''\ldots e^{(\nu)}\) einer reducirten Einheit \(\varepsilon\), und folglich sind auch die Moduln aller mit \(\varepsilon\) conjugirten Zahlen kleiner als eine von \(S\) abhängige Constante, woraus (mit Rücksicht auf 2.) die Richtigkeit der obigen Behauptung sich unmittelbar ergiebt.

Jede beliebige Einheit \(\varepsilon\) lässt sich stets und nur auf \Sic{d112}einzige Art als ein Product aus einer reducirten Einheit \(\varrho\) und einer Einheit \(\eta\) aus der Gruppe \((S)\) darstellen. Soll nämlich \(\varepsilon=\varrho\eta\), also \(\varepsilon\eta^{-1}=\varrho\) eine reducirte Einheit sein, so müssen, wenn \(x_1\), \(x_2\ldots x_{\nu-1}\) die Exponenten von \(\varepsilon\) bedeuten, die Exponenten \(m_1\), \NFolio{V71}{478}\(m_2\ldots m_{\nu-1}\) der der Gruppe \((S)\) angehörigen Einheit \(\eta\) solche ganze rationale Zahlen sein, dass die Exponenten von \(\varrho\), also die Zahlen \(x_1-m_1\), \(x_2-m_2\ldots x_{\nu-1}-m_{\nu-1}\) sämmtlich \(<1\) und nicht negativ werden; dies kann immer und nur dadurch erreicht werden, dass man für \(m_1\), \(m_2\ldots m_{\nu-1}\) resp. die grössten in den reellen Werthen \(x_1\), \(x_2\ldots x_{\nu-1}\) enthaltenen ganzen rationalen Zahlen wählt (vergl. §§. 43, 44); also ist \(\eta\) und folglich auch \(\varrho\) vollständig bestimmt.

Ist \(r\) die Anzahl aller von einander verschiedenen reducirten Einheiten \(\varrho\) (unter denen sich auch die Zahl \(1\) befindet), und \(\varepsilon\) irgend eine Einheit, so ist \(\varepsilon^r\) eine der Gruppe \((S)\) angehörige Einheit; durchläuft nämlich \(\varrho\) alle reducirten Einheiten, so ist jedes der \(r\) Producte \(\varepsilon\varrho\) von der Form \(\sigma\eta\), wo \(\sigma\) eine reducirte Einheit, \(\eta\) eine Einheit aus der Gruppe \((S)\) bedeutet, und \(\sigma\) muss ebenfalls alle \(r\) reducirten Einheiten durchlaufen, weil aus \(\varepsilon\varrho=\sigma\eta\) und \(\varepsilon\varrho'=\sigma\eta'\) auch die Gleichung \(\varrho'\eta=\varrho\eta'\) folgen würde, welche, wie oben gezeigt ist, nur dann bestehen kann, wenn \(\varrho=\varrho'\) ist; multiplicirt man nun die \(r\) Gleichungen von der Form \(\varepsilon\varrho=\sigma\eta\), und dividirt durch das Product der \(r\) reducirten Einheiten \(\varrho\) oder \(\sigma\), so folgt, dass \(\varepsilon^r\) ein Product aus \(r\) Einheiten der Gruppe \((S)\), mithin selbst eine Einheit dieser Gruppe ist.

Die Exponenten von \(\varepsilon^r\) sind daher immer ganze rationale Zahlen \(m_1\), \(m_2\ldots m_{\nu-1}\), und folglich sind die Exponenten einer jeden Einheit \(\varepsilon\) stets \emph{rationale} Zahlen mit dem gemeinschaftlichen Nenner \(r\). Sind nun \(\delta_1\), \(\delta_2\ldots\delta_{\nu-1}\) beliebige Einheiten, deren Logarithmen mit \(d\) bezeichnet werden, so folgt, dass die ihnen entsprechende Determinante
\[=\sum\pm d_1'd_2''\ldots d_{\nu-1}^{(\nu-1)}=\frac{mL}{r^{\nu-1}}\]
ist, wo \(m\) die aus den \((\nu-1)^2\) Exponenten der Einheiten \(\delta_1^r\), \(\delta_2^r\ldots\delta_{\nu-1}^r\) gebildete Determinante, also eine \emph{ganze} rationale Zahl bedeutet, welche von Null verschieden ist, wenn \(\delta_1\), \(\delta_2\ldots\delta_{\nu-1}\) ebenfalls ein System von unabhängigen Einheiten bilden. Hieraus ergiebt sich die wichtige Folgerung, dass es unter allen Systemen von \((\nu-1)\) unabhängigen Einheiten ein solches geben muss, für welches die entsprechende Determinante absolut genommen einen \emph{Minimalwerth} annimmt; denn unter allen hier auftretenden ganzen rationalen, von Null verschiedenen Zahlen \(m\) muss es eine absolut kleinste geben. Ein solches System von \((\nu-1)\) unabhängigen Einheiten soll ein \emph{Fundamentalsystem} heissen.

\NFolio{V71}{479}7. Wir wollen nun annehmen, das obige System \(S\) der \((\nu-1)\) unabhängigen Einheiten sei ein solches Fundamentalsystem, also \(L\) der eben erwähnte Minimalwerth, so folgt zunächst, dass die Exponenten \(x_1\), \(x_2\ldots x_{\nu-1}\) einer jeden in Bezug auf \(S\) reducirten Einheit \(\varepsilon\) sämmtlich \(=0\) sind; wäre nämlich z. B. \(x_1\) von Null verschieden, also positiv und \(<1\), so wäre die den \((\nu-1)\) Einheiten \(\varepsilon\), \(\varepsilon_2\ldots\varepsilon_{\nu-1}\) entsprechende Determinante
\[\sum\pm e'e_2''\ldots e_{\nu-1}^{(\nu-1)}=Lx_1\]
von Null verschieden und absolut kleiner als \(L\), was mit unserer Annahme streitet. Da ferner die Exponenten eines Productes zweier Einheiten durch Addition der entsprechenden Exponenten der beiden Factoren entstehen, so sind die Exponenten eines jeden Productes \(\varrho\varrho'=\varrho''\) aus zwei reducirten Einheiten \(\varrho\), \(\varrho'\) sämmtlich \(=0\), d. h. ein solches Product ist wieder eine reducirte Einheit. Hieraus folgt unmittelbar, dass die sämmtlichen \(r\) reducirten Einheiten \(\varrho\) die Wurzeln der Gleichung \(\varrho^r=1\) sind; durchläuft nämlich \(\varrho'\) alle reducirten Einheiten, so gilt dasselbe von \(\varrho''=\varrho\varrho'\); multiplicirt man diese \(r\) Gleichungen, und dividirt durch das Product aller reducirten Einheiten \(\varrho'\) oder \(\varrho''\), so folgt \(\varrho^r=1\). Da endlich schon (in 6.) gezeigt ist, dass jede Einheit \(\varepsilon\) von der Form \(\varrho\eta\) ist, wo \(\varrho\) eine reducirte, und \(\eta\) eine Einheit aus der Gruppe \((S)\) bedeutet, so haben wir hiermit den folgenden grossen Satz von \Name{Dirichlet} bewiesen:

\emph{Bezeichnet \(\nu\) die Gesammtanzahl der reellen und imaginären Paare unter den mit \(\Omega\) conjugirten Körpern, so giebt es in jeder Ordnung \(\mathfrak{o}\) immer \((\nu-1)\) Fundamentaleinheiten von solcher Beschaffenheit, dass, wenn man dieselben beliebig oft in einander multiplicirt und dividirt und dem so gebildeten allgemeinen Product gewisse besondere Einheiten \(\varrho\) in endlicher Anzahl einzeln als Factor zugesellt, alle Einheiten dieser Ordnung und zwar jede nur einmal dargestellt werden; ist \(r\) die Anzahl dieser besonderen Einheiten \(\varrho\), so sind sie die Wurzeln der Gleichung \(\varrho^r=1\).}

\NFolio{V71}{480}\Head{\SecMark{V71-s167}{§ 167}§. 167.}
Der eben bewiesene Satz bildet neben der Theorie der Ideale (\Go{de-V71-s163}{§. 163}) die wichtigste Grundlage für das tiefere Studium der ganzen Zahlen des Körpers \(\Omega\), und er ist unentbehrlich für die wirkliche Bestimmung der Anzahl der Idealclassen nach Dirichlet'schen Principien. Diese geschieht dadurch, dass der Grenzwerth der über alle Ideale \(\mathfrak{a}\) ausgedehnten Summe
\[\sum\frac{s-1}{N(\mathfrak{a})^s}\]
für unendlich kleine positive Werthe von \((s-1)\) auf doppelte Weise ermittelt wird. Einmal muss das System aller Idealnormen \(N(\mathfrak{a})\) genau definirt werden, d. h. es muss von jeder positiven ganzen rationalen Zahl \(m\) festgestellt werden, wie gross die Anzahl \(\tau(m)\) der verschiedenen Ideale \(\mathfrak{a}\) ist, deren Norm \(=m\); die Beantwortung dieser Frage fällt der Theorie der Ideale zu. Die Summe nimmt dann die Form
\[(s-1)\sum\frac{\tau(m)}{m^s}\]
an, wo \(m\) alle positiven ganzen rationalen Zahlen durchlaufen muss\Fn{Hierbei zeigt sich, dass \(\tau(mm')=\tau(m)\tau(m')\) ist, wenn \(m\), \(m'\) relative Primzahlen sind; mithin ist \(\tau(m)\) vollständig bekannt, wenn für jede rationale Primzahl \(p\) die Zerlegung von \(\mathfrak{i}(p)\) in Primideale bekannt ist; die Primzahlen \(p\) zerfallen hiernach in eine endliche Anzahl verschiedener Arten, in der Weise, dass für alle Primzahlen \(p\) gleicher Art die Bestimmung von \(\tau(p^e)\) nach derselben Regel geschieht. Die obige Summe lässt sich daher gewissen Umformungen unterwerfen, welche für \emph{alle} Körper gültig sind; am einfachsten gestalten sich dieselben für Galois'sche Körper.}.

Das andere Mal theilt man die obige Summe in Partialsummen ein, deren jede alle die Glieder enthält, welche den sämmtlichen Idealen \(\mathfrak{a}\) einer und derselben Classe entsprechen, und es sind bei \NFolio{V71}{481}der weiteren Untersuchung hauptsächlich folgende Momente zu berücksichtigen.

Nimmt man, falls in \(\Omega\) keine Einheit von der Norm \(-1\) existirt, ein Ideal \(\mathfrak{i}(\omega)\) nur dann in die Hauptclasse \(E\) auf, wenn \(H=N(\omega)\) \emph{positiv} ist, so braucht man nur alle ganzen Zahlen \(\omega\) von positiver Norm zu betrachten, und es wird, wenn \(\alpha\) eine bestimmte solche Zahl bedeutet, \(\mathfrak{i}(\omega)\) stets und nur dann mit \(\mathfrak{i}(\alpha)\) identisch sein, wenn \(\omega=\varepsilon\alpha\), und \(\varepsilon\) eine Einheit von positiver Norm ist. Abgesehen von dem Falle eines quadratischen imaginären Körpers wird daher jedes Ideal der Hauptclasse unendlich oft auftreten, und es kommt darauf an, \(\omega\) solchen Bedingungen zu unterwerfen, dass jedes Ideal \(\mathfrak{i}(\omega)\) nur einmal oder wenigstens nicht unendlich oft erscheint (vergl. §. 87). Behalten wir die Bezeichnungen des vorhergehenden Paragraphen bei, indem wir annehmen, dass die Ordnung \(\mathfrak{o}\) alle ganzen Zahlen des Körpers umfasst, so kann dies in folgender Weise erreicht werden.

Dividirt man jede der \(\nu\) Functionen \(f'\), \(f''\ldots f^{(\nu)}\), je nachdem sie linear oder quadratisch ist, durch \(\sqrt[n]{H}\) oder durch \(\sqrt[n]{H^2}\), und bezeichnet man mit \(l'\), \(l''\ldots l^{(\nu)}\) die reellen Bestandtheile der Logarithmen dieser \(\nu\) Quotienten, so ist \(l'+l''+\cdots+l^{(\nu)}=0\), und es giebt stets ein und nur ein System von reellen Grössen \(x_1\), \(x_2\ldots x_{\nu-1}\), welche den Gleichungen
\[\begin{array}{l} e_1'x_1+e_2'x_2+\cdots+e_{\nu-1}'x_{\nu-1}=l' \\ \hdotsfor{1} \\ e_1^{(\nu)}x_1+e_2^{(\nu)}x_2+\cdots+e_{\nu-1}^{(\nu)}x_{\nu-1}=l^{(\nu)} \end{array}\]
genügen; nennen wir sie kurz die \emph{Exponenten von} \(\omega\) (vergl. \Go{de-V71-s166}{§. 166}, 6.), so leuchtet ein, dass die Exponenten eines Productes durch Addition der entsprechenden Exponenten der Factoren entstehen. Nennt man ferner \(\omega\) eine \emph{reducirte} Zahl, wenn ihre Exponenten sämmtlich \(<1\) und nicht negativ sind, und lässt man \(\varepsilon\) zunächst nur alle Einheiten \(\eta\) durchlaufen, welche der Gruppe \((S)\) angehören, während \(\alpha\) eine gegebene ganze Zahl bedeutet, so ergiebt sich, dass unter allen Producten \(\omega=\eta\alpha\) eine und nur eine reducirte ganze Zahl, und folglich unter allen Producten \(\omega=\varepsilon\alpha\) genau \(r\) reducirte ganze Zahlen \(\omega\) existiren, wenn \(r\) wieder die Anzahl der in Bezug auf \(S\) reducirten Einheiten bedeutet. Mithin ist die auf die Hauptclasse \(E\) bezügliche Partialsumme gleich
\[\frac{s-1}{r}\sum\frac{1}{N(\omega)^s}=\frac{s-1}{r}\sum\frac{1}{H^s},\] \NFolio{V71}{482}wo \(\omega\) alle reducirten ganzen Zahlen durchlaufen muss, d. h. alle ganzen Zahlen \(\omega=\sum h_\iota\omega_\iota\) von positiver Norm \(H\), deren Exponenten den Bedingungen
\[0\leqq x_1<1,\quad0\leqq x_2<1\ldots0\leqq x_{\nu-1}<1\]
genügen.

Zur Bestimmung des Grenzwerthes \(g\) dieser Partialsumme für unendlich kleine positive Werthe von \((s-1)\) dienen nun die von \Name{Dirichlet} aufgestellten Principien. Bedeutet \(t\) eine über alle Grenzen wachsende positive Grösse, \(T\) die Anzahl der hier auftretenden Normen \(H\), welche nicht grösser als \(t\) sind, und nähert sich der Quotient \(T:t\) einem endlichen Grenzwerth \(k\), so ist (§. 118)
\[g=\frac{k}{r}.\]
Um ferner den Grenzwerth \(k\) des Quotienten \(T:t\) zu ermitteln, muss der von \Name{Dirichlet} benutzte geometrische Satz (§. 120) zu dem folgenden Princip erhoben werden, welches seinen unmittelbaren Grund in dem Begriff eines vielfachen bestimmten Integrals findet: Durchlaufen die \(n\) \emph{stetigen}, reellen Variabeln \(h_\iota\) ein endliches Gebiet \(G\) von \(n\) Dimensionen, und bedeutet \(T'\), wenn \(\delta\) eine beliebig kleine positive Grösse ist, die Anzahl derjenigen dem Gebiete \(G\) angehörigen Werthsysteme der Variabeln \(h_\iota\), für welche die \(n\) Quotienten \(h_\iota:\delta\) \emph{ganze rationale} Zahlen werden, so wird für unendlich kleine Werthe von \(\delta\)
\[\lim(T'\delta^n)=\int dh_1dh_2\ldots dh_n,\]
wo das \(n\)fache Integral über das Gebiet \(G\) auszudehnen ist. Definirt man nun das Gebiet \(G\) durch die obigen Bedingungen für die Exponenten \(x_1\), \(x_2\ldots x_{\nu-1}\) von \(\omega=\sum h_\iota\omega_\iota\) und durch die Bedingung
\[0<H\leqq1,\]
und bedenkt, dass die Exponenten von \(\omega\) nur von den \emph{Verhältnissen} der Variabeln \(h_\iota\) abhängen, während \(H\) eine homogene Function \(n\)ten Grades ist, so leuchtet unmittelbar ein, dass \(T'\) durchaus identisch mit \(T\) ist, sobald
\[\delta=\frac{1}{\sqrt[n]{t}}\]
genommen wird; denn wenn die ganzen rationalen Zahlen \(h_\iota\) durch \(h_\iota\sqrt[n]{t}=h_\iota:\delta\) ersetzt werden, so geht die durch \(T\) reducirte ganze \NFolio{V71}{483}Zahlen \(\omega\) erfüllte Bedingung \(0<H\leqq t\) in \(0<H\leqq1\) über, während die Bedingungen für die Exponenten ungeändert bleiben. Da zugleich \(T'\delta^n=T:t\) ist, so ergiebt sich also, dass der Grenzwerth der auf die Hauptclasse \(E\) bezüglichen Partialsumme
\[g=\frac{1}{r}\int dh_1dh_2\ldots dh_n\]
ist.

Um den Werth dieses Integrals zu erhalten, führe man als neue unabhängige Variabele \(H\), \(x_1\), \(x_2\ldots x_{\nu-1}\) und die zwischen den Grenzen \(0\) und \(2\pi\) liegenden Winkel \(\varphi_1\), \(\varphi_2\ldots\varphi_{n-\nu}\) ein, welche den \((n-\nu)\) mit \(\omega\) conjugirten imaginären Paaren \(u\pm vi\) in der Weise entsprechen, dass
\[u+vi=\sqrt{f}.e^{\varphi i},\quad f=u^2+v^2\]
wird. Jedem System der ursprünglichen Variabeln \(h_\iota\) entspricht ein und nur ein System der neuen Variabeln; umgekehrt aber entsprechen jedem System der neuen Variabeln, wenn \(H\) positiv genommen wird, \(2^{2\nu-n-1}\) verschiedene Systeme der alten Variabeln \(h_\iota\); denn durch die Werthe von \(H\), \(x_1\), \(x_2\ldots x_{\nu-1}\) werden nur die absoluten Werthe der \((2\nu-n)\) reellen mit \(\omega\) conjugirten Functionen bestimmt, und da ihr Product positiv sein muss, so kann man ihnen, mit Ausnahme einer, sowohl das positive wie das negative Vorzeichen geben; nur in dem Falle \(n=2\nu\), wenn gar kein reeller Körper mit \(\Omega\) conjugirt ist, muss diese Anzahl \(2^{2\nu-n-1}\) wieder durch \(1\) ersetzt werden. Geht man ferner von den ursprünglichen Variabeln \(h_\iota\) successive zu den mit \(\omega\) conjugirten oder den \(n\) Functionen \(w\), von diesen zu \(f'\), \(f''\ldots f^{(\nu)}\), \(\varphi_1\), \(\varphi_2\ldots\varphi_{n-\nu}\), von diesen zu den neuen Variabeln über, so findet man leicht, dass die entsprechende Functional-Determinante gleich
\[\frac{L}{i^{\nu-n}\sqrt{\Delta(\Omega)}}=\frac{\sum\pm e_1'e_2''\ldots e_{\nu-1}^{(\nu-1)}}{i^{\nu-n}\sqrt{\Delta(\Omega)}}\]
ist; mithin ist der auf die Hauptclasse \(E\) bezügliche Grenzwerth \(g\) gleich
\[\frac{2^{\nu-1}\pi^{n-\nu}L}{ri^{\nu-n}\sqrt{\Delta(\Omega)}},\]
oder doppelt so gross, falls \(n=2\nu\) ist (wenn zugleich \(n=2\) ist, so ist \(L=1\) zu setzen, und \(r\) bedeutet die Anzahl aller Einheiten).

An dieses Resultat knüpfen wir zunächst folgende Bemerkung. Nimmt man in die erste Partialsumme nicht alle Ideale der Hauptclasse \NFolio{V71}{484}\(E\), sondern nur diejenigen Ideale \(\mathfrak{e}\) auf, welche zugleich durch ein bestimmtes Ideal \(\mathfrak{m}\) theilbar sind, so treten an die Stelle der Basiszahlen \(\omega_1\), \(\omega_2\ldots\omega_n\) von \(\mathfrak{o}\) die Basiszahlen \(\mu_1\), \(\mu_2\ldots\mu_n\) dieses Ideals \(\mathfrak{m}\), während alles Uebrige unverändert bleibt; mithin ist \(\Delta(\Omega)\) durch
\[\Delta(\mu_1,\mu_2\ldots\mu_n)=N(\mathfrak{m})^2\Delta(\Omega)\]
zu ersetzen, und der Grenzwerth dieser auf alle Ideale \(\mathfrak{e}\) bezüglichen Summe ist \(=g:N(\mathfrak{m})\).

Durchläuft nun \(\mathfrak{a}\) alle Ideale einer beliebigen Classe \(A\), so giebt es ein Ideal \(\mathfrak{m}\) der Art, dass alle Producte \(\mathfrak{a}\mathfrak{m}\) Ideale der Hauptclasse \(E\) werden, und da umgekehrt, wenn \(\mathfrak{e}\) ein durch \(\mathfrak{m}\) theilbares Ideal \(\mathfrak{a}\mathfrak{m}\) der Hauptclasse \(E\) ist, \(\mathfrak{a}\) gewiss der Classe \(A\) angehört, so ist
\[\sum\frac{s-1}{N(\mathfrak{a})^s}=N(\mathfrak{m})^s\sum\frac{s-1}{N(\mathfrak{e})^s},\]
und folglich
\[\lim\sum\frac{s-1}{N(\mathfrak{a})^s}=g,\]
d. h. jede auf eine bestimmte Idealclasse bezügliche Partialsumme nähert sich demselben Grenzwerthe \(g\). Bezeichnet man daher mit \(h(\Omega)\) die \emph{Anzahl} aller dieser Idealclassen, so ist der Grenzwerth der Totalsumme gleich \(gh(\Omega)\), und folglich ist
\[h(\Omega)=\frac{ri^{\nu-n}\sqrt{\Delta(\Omega)}}{2^{\nu-1}\pi^{n-\nu}L}\lim\sum\frac{(s-1)\tau(m)}{m^s}\]
oder halb so gross, wenn \(n=2\nu\) ist. Die Bestimmung der Classenanzahl ist hiermit auf die von der Theorie der Ideale zu leistende Bestimmung der Function \(\tau(m)\) zurückgeführt\Fn{Für die aus der Kreistheilung entspringenden Körper führt dieselbe, wie \Name{Kummer} gezeigt hat, zu den Reihen, welche in dem Dirichlet'schen Beweise des Satzes über die arithmetische Progression (Supplement VI) auftreten; vergl. die Anm. zu \Go{de-V71-s163}{§. 163}, 3.}.

\NFolio{V71}{485}\Head{\SecMark{V71-s168}{§ 168}§. 168.}
Wir wollen nun zum Schlusse die vorhergehenden allgemeinen Untersuchungen auf die quadratischen Körper anwenden, um von dem gewonnenen Standpunct aus den Hauptgegenstand dieses Werkes noch einmal zu überblicken.

Ist die ganze rationale Zahl \(D\) keine Quadratzahl und auch durch kein Quadrat (ausser \(1\)) theilbar, so bilden die Zahlen \(t+u\sqrt{D}\), wenn \(t\), \(u\) alle rationalen Zahlen durchlaufen, einen quadratischen Körper, welcher durch die beiden Substitutionen \(\varphi(t+u\sqrt{D})=t\pm u\sqrt{D}\) in sich selbst übergeht. Setzt man \(\theta=\frac{1}{2}(1+\sqrt{D})\) oder \(=\sqrt{D}\), je nachdem \(D\equiv1\Mod{4}\) ist oder nicht, so bilden die Zahlen \(1\), \(\theta\) eine Grundreihe des Körpers, und seine Grundzahl \(\Delta\) ist entsprechend \(=D\) oder \(=4D\). Die quadratische Gleichung, welcher \(\theta\) genügt, sei
\[f(\theta)=\theta^2-b\theta+c=0,\]
so ist \(x+y\theta\) mit \(x+y(b-\theta)\) conjugirt, und
\[\Delta=(2\theta-b)^2=b^2-4c.\]

Ist nun \(\mathfrak{p}\) irgend ein Primideal des Körpers, und \(p\) die durch \(\mathfrak{p}\) theilbare positive rationale Primzahl, so ist \(N(\mathfrak{p})=p^2\) oder \(=p\), je nachdem \(\mathfrak{i}(p)=\mathfrak{p}\) oder ein Product aus zwei Primidealen \(\mathfrak{p}\), \(\mathfrak{p}'\) ist. Im letzteren Falle bilden die Zahlen \(0\), \(1\), \(2\ldots(p-1)\), weil sie incongruent sind, ein vollständiges Restsystem \(\Mod{\mathfrak{p}}\), d. h. jede ganze Zahl des Körpers ist einer rationalen ganzen Zahl congruent; mithin giebt es auch eine rationale ganze Zahl \(t\), welcher \(\theta\) congruent ist, und folglich ist \(f(t)=t^2-bt+c\) eine ganze rationale durch \(\mathfrak{p}\), also auch durch \(p\) theilbare Zahl, d. h.
\[t^2-bt+c\equiv0\Mod{p},\]
oder in der Sprache der Theorie der höheren Congruenzen: die quadratische Function \(f(x)=x^2-bx+c\) ist nach dem Modul \(p\) congruent einem Producte aus zwei Functionen ersten Grades \((x-t)\) und \((x-b+t)\) mit rationalen Coefficienten. Umgekehrt: hat die Congruenz \(f(x)\equiv0\Mod{p}\) eine rationale Wurzel \(x\equiv t\), so ist
\[f(t)=(t-\theta)(t-b+\theta)\equiv0\Mod{p};\] \NFolio{V71}{486}wäre nun \(\mathfrak{i}(p)\) ein Primideal, so müsste wenigstens einer der Factoren \((t-\theta)\), \((t-b+\theta)\) durch \(p\) theilbar sein, was aber nicht der Fall ist, weil die Zahlen \(1\), \(\theta\) eine \emph{Grundreihe} des Körpers bilden; mithin ist \(\mathfrak{i}(p)=\mathfrak{p}\mathfrak{p}'\) ein Product aus zwei Primidealen \(\mathfrak{p}\) und \(\mathfrak{p}'\), deren Normen \(=p\) sind; ist nun \(t-\theta\) durch \(\mathfrak{p}\) theilbar, also \(\mathfrak{i}(t-\theta)=\mathfrak{p}\mathfrak{q}\), so ist \(\mathfrak{q}\) nicht theilbar durch \(\mathfrak{p}'\), weil sonst \((t-\theta)\) durch \(p\) theilbar wäre, und da \(\mathfrak{i}(t-\theta)\mathfrak{i}(t-b+\theta)=\mathfrak{p}\mathfrak{q}\mathfrak{i}(t-b+\theta)\) durch \(\mathfrak{i}(p)=\mathfrak{p}\mathfrak{p}'\) theilbar ist, so muss \((t-b+\theta)\) durch \(\mathfrak{p}'\) theilbar sein; man kann daher
\[\theta\equiv t\Mod{\mathfrak{p}},\quad\theta\equiv b-t\Mod{\mathfrak{p}'}\]
setzen, und \(\mathfrak{p}\), \(\mathfrak{p}'\) \emph{conjugirte} Primideale nennen, weil aus \(x+y\theta\equiv0\Mod{\mathfrak{p}}\) stets \(x+y(b-\theta)\equiv0\Mod{\mathfrak{p}'}\) folgt.

Es fragt sich nun, ob diese beiden Primideale \(\mathfrak{p}\), \(\mathfrak{p}'\) identisch sein können. Dann muss \(\theta\equiv t\equiv b-t\Mod{\mathfrak{p}}\), also \(2t-b\) durch \(\mathfrak{p}\) und folglich auch durch \(p\) theilbar sein, und da \(4f(t)=(2t-b)^2-\Delta\equiv0\Mod{p}\) ist, so muss
\[\Delta\equiv0\Mod{p}\]
sein. Umgekehrt: ist \(p\) eine in der Grundzahl \(\Delta=b^2-4c\) aufgehende rationale Primzahl, so giebt es immer eine ganze rationale\Sic{d113} \(t\), welche den beiden Congruenzen
\[f(t)\equiv0,\quad2t\equiv b\Mod{p}\]
genügt; ist nämlich \(p\) ungerade, so ist \(t\) durch die zweite Congruenz bestimmt, und aus \(4f(t)=(2t-b)^2-\Delta\) folgt \(f(t)\equiv0\); ist aber \(p=2\), also \(b\) gerade, so ist \(t\) durch die erste Congruenz \(f(t)\equiv t^2+c\equiv0\Mod{2}\) bestimmt, nämlich \(t\equiv c\Mod{2}\), und die zweite Congruenz ist ebenfalls erfüllt. Aus der Existenz einer rationalen Wurzel \(t\) der Congruenz \(f(t)\equiv0\) folgt aber, wie oben gezeigt ist, \(\mathfrak{i}(p)=\mathfrak{p}\mathfrak{p}'\), wo \(\mathfrak{p}\) und \(\mathfrak{p}'\) zwei Primideale bedeuten, für welche \(\theta\equiv t\Mod{\mathfrak{p}}\), \(\theta\equiv b-t\Mod{\mathfrak{p}'}\) ist; da nun ausserdem \(t\equiv b-t\Mod{p}\) ist, so folgt, dass \((\theta-t)\) sowohl durch \(\mathfrak{p}\) als auch durch \(\mathfrak{p}'\) theilbar ist; wären nun \(\mathfrak{p}\) und \(\mathfrak{p}'\) verschieden, also relative Primideale, so müsste \((\theta-t)\) auch durch \(\mathfrak{p}\mathfrak{p}'\), d. h. durch \(p\) theilbar sein; da dies nicht der Fall ist, so sind \(\mathfrak{p}\) und \(\mathfrak{p}'\) identisch, also ist \(\mathfrak{i}(p)=\mathfrak{p}^2\). Wir sind mithin zu folgendem Resultat gelangt:

\emph{Geht die rationale Primzahl \(p\) in der Grundzahl \(\Delta\) auf, so ist \(\mathfrak{i}(\mathfrak{p})=\mathfrak{p}^2\)\Sic{d114} das Quadrat eines Primideals \(\mathfrak{p}\); ist \(p\) eine in \(\Delta\) nicht aufgehende Primzahl, so ist \(\mathfrak{i}(p)=\mathfrak{p}\mathfrak{p}'\) ein Product aus zwei} \NFolio{V71}{487}\emph{verschiedenen Primidealen \(\mathfrak{p}\), \(\mathfrak{p}'\), oder \(\mathfrak{i}(p)\) ein Primideal, je nachdem die Congruenz \(f(t)\equiv0\Mod{p}\) eine rationale Wurzel \(t\) besitzt oder nicht.}

Die Zahl \(p=2\) bietet den ersten Fall dar, wenn \(\Delta\equiv0\Mod{4}\), also \(D\equiv2\), \(3\Mod{4}\) ist; ist dagegen \(\Delta=D\equiv1\Mod{4}\), so tritt der zweite oder dritte Fall ein, je nachdem \(c\) gerade oder ungerade, d. h. je nachdem \(D\equiv1\) oder \(\equiv5\Mod{8}\) ist. Hieraus erklärt sich das eigenthümliche Verhalten der Zahl \(2\) in der Theorie der quadratischen Reste (§. 36).

Ist \(p\) eine ungerade, in \(\Delta\) nicht aufgehende rationale Primzahl, so folgt aus \(4f(t)=(2t-b)^2-\Delta\), dass der zweite oder dritte Fall eintritt, je nachdem
\[\left(\frac{\Delta}{p}\right)=\left(\frac{D}{p}\right)=+1\text{ oder }=-1\]
ist. Um alle Fälle am bequemsten zusammenzufassen, führen wir für jede positive ganze rationale Zahl \(m\) eine Charakteristik \((\Delta,m)\) der Art ein, dass
\[(\Delta,mm')=(\Delta,m)(\Delta,m')\]
und, wenn \(p\) eine rationale Primzahl bedeutet,
\[(\Delta,p)=0,\quad=+1,\quad=-1\]
ist, je nachdem \(\mathfrak{i}(p)\) Quadrat eines Primideals, oder ein Product aus zwei verschiedenen Primidealen, oder selbst ein Primideal ist. Bedeutet nun \(\tau(m)\) die Anzahl aller verschiedenen Ideale \(\mathfrak{a}\), deren Normen \(=m\) sind, so ist
\[\tau(p^r)=(\Delta,1)+(\Delta,p)+(\Delta,p^2)+\cdots+(\Delta,p^r),\]
und allgemein
\[\tau(m)=\sum(\Delta,n),\]
wo \(n\) alle Divisoren von \(m\) durchläuft. Hieraus folgt (vergl. §§. 89, 91, 124)
\[\sum\frac{\tau(m)}{m^s}=\sum\frac{1}{m^s}\sum\frac{(\Delta,m)}{m^s},\]
also, wenn \((s-1)\) positiv unendlich klein wird,
\[\lim\sum\frac{s-1}{N(\mathfrak{a})^s}=\lim\sum\frac{(\Delta,m)}{m^s},\]
wo \(m\) nur alle diejenigen positiven ganzen rationalen Zahlen zu durchlaufen braucht, welche relative Primzahlen zu \(\Delta\) sind, oder auch
\NFolio{V71}{488}\[\lim\sum\frac{s-1}{N(\mathfrak{a})^s}=\frac{1}{1-\frac{(\Delta,2)}{2}}\cdot\lim\sum\left(\frac{D}{n}\right)\frac{1}{n^s},\]
wo \(n\) alle relativen Primzahlen zu \(2D\) durchläuft. Substituirt man dies in den allgemeinen Ausdruck des vorigen Paragraphen für die Anzahl der Idealclassen, so findet man, dass dieselbe vollständig übereinstimmt mit der Classenanzahl der (positiven) ursprünglichen Formen der Determinante \(D\), und zwar der zweiten Art, wenn \(D\equiv1\Mod{4}\) ist; der Grund für diese Uebereinstimmung liegt, wie man leicht erkennt, darin, dass jede Formenclasse nur einer einzigen Idealclasse entspricht (vergl. \Go{de-V71-s165}{§. 165}, 2.).

\Head{\SecMark{V71-s169}{§ 169}§. 169.}
Sind \(\alpha\), \(\beta\) zwei von einander unabhängige ganze Zahlen eines quadratischen Körpers \(\Omega\), und durchlaufen die Variabeln \(x\), \(y\) alle ganzen rationalen Zahlen, so bilden die Zahlen
\[\mu=x\alpha+y\beta\tag{1}\]
einen aus lauter ganzen Zahlen bestehenden Modul \(\mathfrak{m}\) (\Go{de-V71-s161}{§. 161}); umgekehrt, wenn ein Modul \(\mathfrak{m}\) aus ganzen Zahlen \(\mu\) des Körpers \(\Omega\) besteht und zwei von einander unabhängige Zahlen enthält, so sind alle Zahlen \(\mu\) von der Form (1), wo \(\alpha\), \(\beta\) zwei particuläre Zahlen des Moduls bedeuten; bilden die Zahlen \(\omega_1\), \(\omega_2\) eine bestimmte Grundreihe des Körpers \(\Omega\), so kann man die Basiszahlen
\[\alpha=p_1\omega_1+p_2\omega_2,\quad\beta=q_1\omega_1+q_2\omega_2\]
immer so wählen, dass \((p_1q_2-q_1p_2)\) positiv ausfällt, und dann mag \(\alpha\) die erste, \(\beta\) die zweite Basiszahl des Moduls \(\mathfrak{m}\) heissen. Nun wird
\[N(\mu)=m(ax^2+bxy+cy^2),\tag{2}\]
wo \(m\) den Theiler der quadratischen Form \(N(\mu)\), also eine positive ganze rationale Zahl bedeutet, während \(a\), \(b\), \(c\) ganze rationale Zahlen ohne gemeinschaftlichen Theiler sind. Setzt man
\[b^2-4ac=d,\tag{3}\]
und bezeichnet mit \(\alpha_1\), \(\beta_1\) die resp. mit \(\alpha\), \(\beta\) conjugirten Zahlen, so ist
\[\alpha\alpha_1=ma,\quad\alpha\beta_1+\beta\alpha_1=mb,\quad\beta\beta_1=mc,\] \NFolio{V71}{489}folglich die Discriminante
\[\Delta(\alpha,\beta)=dm^2.\tag{4}\]

Wählt man statt \(\alpha\), \(\beta\) irgend eine andere Basis desselben Moduls \(\mathfrak{m}\), so leuchtet ein, dass die Zahlen \(m\) und \(d\) unverändert bleiben, und dass die entsprechenden ursprünglichen Formen \(ax^2+bxy+cy^2\) eine Formenclasse bilden; die Zahlen \(m\) und \(d\) können füglich die \emph{Norm} und \emph{Determinante des Moduls} \(\mathfrak{m}\) genannt werden. Ersetzt man die Variabeln \(x\) und \(y\) resp. durch \(\beta\) und \(-\alpha\), so ergiebt sich
\[a\beta^2-b\alpha\beta+c\alpha^2=0,\quad b\beta-2c\alpha=\beta\sqrt{d}.\tag{5}\]

Ist ausserdem
\[g=h\alpha+k\beta\]
die kleinste positive ganze rationale Zahl des Moduls \(\mathfrak{m}\), so sind \(h\), \(k\) relative Primzahlen, und wenn man
\[ah^2+bhk+ck^2=e\]
setzt, so ergiebt sich \(N(g)=g^2=me\); mithin ist \(e\) positiv und geht in \(g^2\) auf. Da \(\alpha\), \(\beta\) ganze Zahlen sind, so findet man ferner leicht, dass \(dg^2\) durch \(e^2\) theilbar sein muss; bedeutet daher \(f^2\) das grösste in \(d\) und \(e\) aufgehende Quadrat, so muss \(fg\) durch \(e\) theilbar sein. Soll ferner \(\mathfrak{m}\) ein Ideal im weiteren Sinne des Wortes sein (\Go{de-V71-s165}{§. 165}, 4.), sollen also \(\alpha^2\), \(\alpha\beta\), \(\beta^2\) ebenfalls in \(\mathfrak{m}\) enthalten sein, so muss \(g\) durch \(e\) theilbar sein; doch werden wir im Folgenden von dieser Voraussetzung absehen.

Suchen wir nun die \emph{Ordnung} \(\mathfrak{n}\) des Moduls \(\mathfrak{m}\), d. h. das System aller Zahlen \(\nu\) von der Art, dass jedes Product \(\mu\nu\) in \(\mathfrak{m}\) enthalten ist (\Go{de-V71-s165}{§. 165}, 4.), so ist erforderlich und hinreichend, dass
\[\alpha\nu=x\alpha+y\beta,\quad\beta\nu=x'\alpha+y'\beta\]
wird, wo \(x\), \(y\), \(x'\), \(y'\) ganze rationale Zahlen bedeuten; hieraus folgt durch Elimination von \(\nu\)
\[y\beta^2-(y'-x)\alpha\beta-x'\alpha^2=0,\]
und hieraus durch Vergleichung mit (5)
\[y=az,\quad y'-x=bz,\quad-x'=cz,\]
wo \(z\) eine ganze rationale Zahl sein muss, weil \(a\), \(b\), \(c\) keinen gemeinschaftlichen Theiler haben. Mithin wird
\[\nu=x+\frac{a\beta}{\alpha}z,\] \NFolio{V71}{490}wo \(x\) und \(z\) willkürliche ganze rationale Zahlen bedeuten. Da aus (5)
\[N(\nu)=x^2+bxz+acz^2\]
folgt, so sind die Norm und Determinante von \(\mathfrak{n}\) resp. \(=1\) und \(d\).

Bezeichnet man ganz allgemein die Anzahl der in einem Modul \(\mathfrak{b}\) enthaltenen Zahlen, welche in Bezug auf einen Modul \(\mathfrak{a}\) incongruent sind, mit \((\mathfrak{b},\mathfrak{a})\), so ergiebt sich aus
\[\begin{gathered} g=h\alpha+k\beta \\ g\frac{a\beta}{\alpha}=-ck\alpha+(ah+bk)\beta \end{gathered}\]
nach leicht zu beweisenden allgemeinen Sätzen\Fn{Vergl. \Go{de-V71-s161}{§. 161}. Anm. --- Ich erwähne hier nur noch Folgendes. Nennt man zwei Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) verwandt, wenn \((\mathfrak{a},\mathfrak{b})\) und \((\mathfrak{b},\mathfrak{a})\) endlich sind, so sind zwei mit \(\mathfrak{a}\) verwandte Moduln \(\mathfrak{b}\), \(\mathfrak{c}\) auch mit einander verwandt, und es ist \[(\mathfrak{a},\mathfrak{b})(\mathfrak{b},\mathfrak{c})(\mathfrak{c},\mathfrak{a})=(\mathfrak{b},\mathfrak{a})(\mathfrak{c},\mathfrak{b})(\mathfrak{a},\mathfrak{c}),\] wovon man sich leicht durch die Betrachtung der kleinsten gemeinschaftlichen Vielfachen und grössten gemeinschaftlichen Theiler überzeugt.}
\[(\mathfrak{n},\mathfrak{m})=\frac{g^2}{u},\quad(\mathfrak{m},\mathfrak{n})=\frac{e}{u},\quad(\mathfrak{n},\mathfrak{m})=m(\mathfrak{m},\mathfrak{n}),\]
wo \(u\) den grössten gemeinschaftlichen Divisor von \(g\) und \(e\) bedeutet. Ist \(\mathfrak{m}\) ein Ideal, also ein Vielfaches von \(\mathfrak{n}\), so ist \((\mathfrak{m},\mathfrak{n})=1\), \((\mathfrak{n},\mathfrak{m})=m\).

\Head{\SecMark{V71-s170}{§ 170}§. 170.}
Sind \(\mathfrak{m}\), \(\mathfrak{m}'\) zwei Moduln von der eben betrachteten Beschaffenheit, deren Zahlen \(\mu\), \(\mu'\) demselben quadratischen Körper \(\Omega\) angehören, so bilden alle Producte \(\mu\mu'\) und deren Summen wieder einen solchen Modul \(\mathfrak{m}''=\mathfrak{m}\mathfrak{m}'\). Uebertragen wir die vorhergehenden Bezeichnungen durch Accentuation von \(\mathfrak{m}\) auf \(\mathfrak{m}'\) und \(\mathfrak{m}''\), so müssen \emph{erstens}, weil alle Producte \(\mu\mu'\) in \(\mathfrak{m}''\) enthalten sind, acht ganze rationale Zahlen \(p\), \(q\ldots p'''\), \(q'''\) existiren, welche den Gleichungen
\[\begin{aligned} \alpha\alpha'&=p\alpha''+q\beta'' \\ \alpha\beta'&=p'\alpha''+q'\beta'' \\ \beta\alpha'&=p''\alpha''+q''\beta'' \\ \beta\beta'&=p'''\alpha''+q'''\beta'' \end{aligned}\tag{1}\] \NFolio{V71}{491}genügen. Setzen wir zur Abkürzung\Fn{Die Bezeichnungen schliessen sich an die an, welche \Name{Gauss} in den artt. 235, 236 der \emph{Disquisitiones Arithmeticae} gewählt hat; die nothwendigen Modificationen sind leicht zu erkennen.} die aus ihnen gebildeten partialen Determinanten
\[\begin{gathered} pq'-qp'=P,\quad pq''-qp''=Q,\quad pq'''-qp'''=R, \\ p''q'''-q''p'''=U,\quad p'q'''-q'p'''=T,\quad p'q''-q'p''=S, \end{gathered}\tag{2}\]
so ist
\[RS=QT-PU,\tag{3}\]
und durch Elimination von \(\alpha''\), \(\beta''\) aus je drei der Gleichungen (1) erhält man
\[\begin{array}{rrrrl} * & U\alpha\beta' & -T\beta\alpha' & +S\beta\beta' & =0 \\ -U\alpha\alpha' & * & +R\beta\alpha' & -Q\beta\beta' & =0 \\ T\alpha\alpha' & -R\alpha\beta' & * & +P\beta\beta' & =0 \\ -S\alpha\alpha' & +Q\alpha\beta' & -P\beta\alpha' & * & =0. \end{array}\tag{4}\]

Eliminirt man \(T\) aus der ersten und dritten, ferner \(U\) aus der ersten und zweiten dieser Gleichungen, so erhält man
\[\begin{gathered} P\beta^2-(R-S)\alpha\beta+U\alpha^2=0, \\ Q\beta'^2-(R+S)\alpha'\beta'+T\alpha'^2=0, \end{gathered}\]
und folglich muss (zufolge (5) in \Go{de-V71-s169}{§. 169})
\[\begin{gathered} P=an',\quad R-S=bn',\quad U=cn', \\ Q=a'n,\quad R+S=b'n,\quad T=c'n \end{gathered}\tag{5}\]
sein, wo \(n\), \(n'\) ganze rationale, von Null verschiedene Zahlen bedeuten (denn \(n'\) muss eine ganze Zahl sein, weil \(a\), \(b\), \(c\) keinen gemeinschaftlichen Theiler haben, und wäre \(n'=0\), also auch \(P=0\), so wären \(\alpha'\), \(\beta'\) zufolge (1) nicht unabhängig von einander); hierdurch nimmt die erste der Gleichungen (4) die Form
\[(b\beta-2c\alpha)\beta'n'=(b'\beta'-2c'\alpha')\beta n\]
an, mithin ist (zufolge (5) in \Go{de-V71-s169}{§. 169})
\[n'\sqrt{d}=n\sqrt{d'},\tag{6}\]
und hiermit sind die vier Gleichungen (4) vollständig befriedigt. Das Product \(dd'\) ist, wie zu erwarten war, eine Quadratzahl.

Da \emph{zweitens} alle Zahlen \(\mu''\) des Moduls \(\mathfrak{m}''\) durch Addition von Producten \(\mu\mu'\) entstehen, so existiren acht ganze rationale Zahlen \(u\), \(v\ldots u'''\), \(v'''\), welche den Bedingungen
\NFolio{V71}{492}\[\begin{aligned} \alpha''&=u\alpha\alpha'+u'\alpha\beta'+u''\beta\alpha'+u'''\beta\beta' \\ \beta''&=v\alpha\alpha'+v'\alpha\beta'+v''\beta\alpha'+v'''\beta\beta' \end{aligned}\tag{7}\]
genügen. Substituirt man hierin die Gleichungen (1), und berücksichtigt, dass die Zahlen \(\alpha''\), \(\beta''\) von einander unabhängig sind, so folgt
\[\begin{aligned} pu+p'u'+p''u''+p'''u'''&=1 \\ qu+q'u'+q''u''+q'''u'''&=0 \end{aligned}\tag{8}\]
und
\[\begin{aligned} pv+p'v'+p''v''+p'''v'''&=0 \\ qv+q'v'+q''v''+q'''v'''&=1. \end{aligned}\tag{9}\]

Bildet man die Determinante aus diesen vier Summen, so erhält man eine Gleichung von der Form
\[PP_1+QQ_1+RR_1+SS_1+TT_1+UU_1=1,\tag{10}\]
wo die Determinanten \(P_1\ldots U_1\) auf dieselbe Weise aus den Zahlen \(u\), \(v\ldots u'''\), \(v'''\) gebildet sind, wie \(P\ldots U\) aus \(p\), \(q\ldots p'''\), \(q'''\), und hieraus folgt, dass die sechs Zahlen (2) keinen gemeinschaftlichen Theiler haben. Dasselbe Resultat erhält man auch auf folgendem Wege; eliminirt man jede der vier Zahlen \(u\), \(u'\), \(u''\), \(u'''\) aus den beiden Gleichungen (8), so folgt
\[\begin{array}{lrrrr} q= & * & -Pu' & -Qu'' & -Ru''' \\ q'= & Pu & * & -Su'' & -Tu''' \\ q''= & Qu & +Su' & * & -Uu''' \\ q'''= & Ru & +Tu' & +Uu'' & * \end{array}\tag{11}\]
ebenso erhält man aus (9) die Gleichungen
\[\begin{array}{lrrrr} p= & * & Pv' & +Qv'' & +Rv''' \\ p'= & -Pv & * & +Sv'' & +Tv''' \\ p''= & -Qv & -Sv' & * & +Uv''' \\ p'''= & -Rv & -Tv' & -Uv'' & * \end{array}\tag{12}\]

Aus (11) folgt, dass jeder gemeinschaftliche Theiler der sechs Determinanten (2) in den vier Zahlen \(q\), \(q'\), \(q''\), \(q'''\), mithin zufolge (9) auch in der Zahl \(1\) aufgeht, was zu beweisen war. Hieraus ergiebt sich leicht mit Rücksicht auf (3), dass auch die sechs Zahlen (5) keinen gemeinschaftlichen Theiler haben; geht nämlich \(e\) in \(P\), \(Q\), \(R-S\), \(R+S\), \(T\), \(U\) auf, so sind die Zahlen \(2R\), \(2S\) ebenfalls theilbar durch \(e\), und die Quotienten \(2R:e\) und \(2S:e\) sind entweder \NFolio{V71}{493}beide gerade oder beide ungerade, weil ihre Summe gerade ist; wären sie nun beide ungerade, so wäre auch ihr Product \(4RS:e^2\) ungerade, was gegen die Gleichung (3) streitet, der zufolge \(RS\) durch \(e^2\) theilbar ist; mithin sind \(R\) und \(S\) durch \(e\) theilbar, und folglich ist \(e=\pm1\). Es ergiebt sich daher, dass \(n\) und \(n'\) \emph{relative Primzahlen} sind.

Durch Elimination der vier Zahlen \(\alpha\), \(\beta\), \(\alpha'\), \(\beta'\) aus den Gleichungen (1) erhält man
\[(p'\alpha''+q'\beta'')(p''\alpha''+q''\beta'')=(p\alpha''+q\beta'')(p'''\alpha''+q'''\beta'')\]
oder
\[L\beta''^2-M\alpha''\beta''+N\alpha''^2=0,\tag{13}\]
wenn man zur Abkürzung
\[\begin{gathered} q'q''-qq'''=L,\quad p'p''-pp'''=N, \\ pq'''+qp'''-p'q''-q'p''=M \end{gathered}\tag{14}\]
setzt. Wir zeigen zunächst, dass diese drei Zahlen durch \(nn'\) theilbar sind; da nämlich zufolge (5)
\[Q\equiv0,\quad S\equiv-R,\quad T\equiv0\Mod{n}\]
ist, so ergiebt sich aus (11) und (12) in Bezug auf denselben Modul
\[\begin{array}{ll} q\equiv-Pu'-Ru''', & p\equiv Pv'+Rv''' \\ q'\equiv Pu+Ru'', & p'\equiv-Pv-Rv'' \\ q''\equiv-Ru'-Uu''', & p''\equiv Rv'+Uv''' \\ q'''\equiv Ru+Uu'', & p'''\equiv-Rv-Uv'' \end{array}\]
und hieraus
\[\begin{gathered} L\equiv(PU-R^2)(u'u''-uu'''),\quad N\equiv(PU-R^2)(v'v''-vv'''), \\ M\equiv(PU-R^2)(u'v''+v'u''-uv'''-vu'''); \end{gathered}\]
nun ist aber zufolge (3) \(PU\equiv R^2\Mod{n}\), folglich sind \(L\), \(M\), \(N\) theilbar durch \(n\); da ferner auf dieselbe Weise sich zeigen lässt, dass sie auch durch \(n'\) theilbar sind, so müssen sie, weil \(n\), \(n'\) relative Primzahlen sind, auch durch \(nn'\) theilbar sein; was zu beweisen war.

Führt man endlich die unabhängigen Variabeln \(x\), \(y\), \(x'\), \(y'\) und die bilinearen Functionen
\[\begin{aligned} x''&=pxx'+p'xy'+p''yx'+p'''yy' \\ y''&=qxx'+q'xy'+q''yx'+q'''yy' \end{aligned}\tag{15}\]
ein, so ergiebt sich durch Elimination von \(xx'\), \(xy'\), \(yx'\), \(yy'\)
\NFolio{V71}{494}\[\begin{array}{lrrrr} py''-qx''= & * & Pxy' & +Qyx' & +Ryy' \\ p'y''-q'x''= & -Pxx' & * & +Syx' & +Tyy' \\ p''y''-q''x''= & -Qxx' & -Sxy' & * & +Uyy' \\ p'''y''-q'''x''= & -Rxx' & -Txy' & -Uyx' & * \end{array}\]
und hieraus folgt
\[\begin{aligned} &(p'y''-q'x'')(p''y''-q''x'')-(py''-qx'')(p'''y''-q'''x'') \\ &=(Px^2+(R-S)xy+Uy^2)(Qx'^2+(R+S)x'y'+Ty'^2), \end{aligned}\tag{16}\]
d. h.
\[\begin{gathered} Lx''^2+Mx''y''+Ny''^2 \\ =nn'(ax^2+bxy+cy^2)(a'x'^2+b'x'y'+c'y'^2). \end{gathered}\tag{17}\]

Da diese Gleichung eine Identität in Bezug auf die Variabeln \(x\), \(y\), \(x'\), \(y'\) wird, sobald \(x''\), \(y''\) durch die Ausdrücke (15) ersetzt werden, so muss, wenn \(enn'\) den grössten gemeinschaftlichen Divisor von \(L\), \(M\), \(N\) bedeutet, \(e\) in allen neun Producten \(aa'\), \(ab'\ldots cc'\) aufgehen; diese letzteren haben aber keinen gemeinschaftlichen Theiler, weil dasselbe sowohl von den Zahlen \(a\), \(b\), \(c\), wie von den Zahlen \(a'\), \(b'\), \(c'\) gilt; mithin ist \(e=1\), also \(nn'\) \emph{der grösste gemeinschaftliche Theiler von \(L\), \(M\), \(N\)}. Nun ist ferner in Folge der bilinearen Substitution (15)
\[x''\alpha''+y''\beta''=(x\alpha+y\beta)(x'\alpha'+y'\beta'),\]
folglich auch
\[N(x''\alpha''+y''\beta'')=N(x\alpha+y\beta)N(x'\alpha'+y'\beta'),\]
also
\[\begin{gathered} m''(a''x''^2+b''x''y''+c''y''^2)= \\ mm'(ax^2+bxy+cy^2)(a'x'^2+b'x'y'+c'y'^2); \end{gathered}\]
mithin ergiebt sich durch Vergleichung mit (17)
\[nn'm''(a''x''^2+b''x''y''+c''y''^2)=mm'(Lx''^2+Mx''y''+Ny''^2);\]
diese Gleichung, welche eine Identität in Bezug auf die Variabeln \(x\), \(y\), \(x'\), \(y'\) wird, sobald \(x''\), \(y''\) durch die Ausdrücke (15) ersetzt werden, muss deshalb auch eine Identität in Bezug auf \(x''\), \(y''\) sein; da ferner \(m\), \(m'\), \(m''\) positiv sind, und die Zahlen \(a''\), \(b''\), \(c''\) keinen gemeinschaftlichen Theiler haben, so ergiebt sich
\[m''=mm'\tag{18}\]
und
\[L=a''nn',\quad M=b''nn',\quad N=c''nn',\tag{19}\] \NFolio{V71}{495}also
\[\begin{gathered} a''x''^2+b''x''y''+c''y''^2 \\ =(ax^2+bxy+cy^2)(a'x'^2+b'x'y'+c'y'^2). \end{gathered}\tag{20}\]

Da endlich aus der Definition der Grössen (2) und (14), oder auch aus (16) sich leicht ergiebt, dass
\[\begin{gathered} M^2-4LN \\ =(R-S)^2-4PU=(R+S)^2-4QT \end{gathered}\]
ist, so folgt hieraus schliesslich
\[d''n^2n'^2=dn'^2=d'n^2,\]
d. h. die Determinante \(d''\) ist der grösste gemeinschaftliche Theiler der beiden Determinanten
\[d=d''n^2,\quad d'=d''n'^2,\tag{21}\]
woraus sich leicht ergiebt, dass die Ordnung \(\mathfrak{n}''\) des Productmoduls \(\mathfrak{m}''=\mathfrak{m}\mathfrak{m}'\) auch das Product \(\mathfrak{n}\mathfrak{n}'\) aus den Ordnungen \(\mathfrak{n}\), \(\mathfrak{n}'\) von \(\mathfrak{m}\), \(\mathfrak{m}'\) ist. Ist ferner \(\mathfrak{m}'\) das System \(\mathfrak{o}\) aller ganzen Zahlen des Körpers \(\Omega\), so wird \(\mathfrak{m}''\) ein Ideal im engeren Sinne des Wortes, nämlich der grösste gemeinschaftliche Theiler der beiden Ideale \(\mathfrak{i}(\alpha)\), \(\mathfrak{i}(\beta)\) oder aller Ideale \(\mathfrak{i}(\mu)\); zugleich ist \(m'=1\), \(m''=m=N(\mathfrak{m}'')\), und \(d'=d''=\Delta(\Omega)\).

Wir stellen uns jetzt noch die Aufgabe, die Zahlen \(\alpha''\), \(\beta''\) zu finden, wenn die Zahlen \(\alpha\), \(\beta\), \(\alpha'\), \(\beta'\), also auch \(a\), \(b\), \(c\), \(\sqrt{d}\), \(a'\), \(b'\), \(c'\), \(\sqrt{d'}\) gegeben sind; die nachfolgende Lösung ist, abgesehen von geringfügigen Aenderungen, der eleganten Methode entlehnt, welche von \Name{Gauss} zu ähnlichem Zweck angewandt ist und sich in hohem Grade verallgemeinern lässt (vergl. \Go{de-V71-s161}{§. 161}, Anm.). Die beiden relativen Primzahlen \(n\), \(n'\) sind durch (6), und folglich die sechs ganzen Zahlen \(P\ldots U\) durch (5) (bis auf einen gemeinschaftlichen Factor \(\pm1\)) aus den Daten vollständig bestimmt, und zwar so, dass sie die Gleichungen (3), (4) befriedigen und keinen gemeinschaftlichen Theiler haben\Fn{Dass \(R\) und \(S\) (zufolge (5)) \emph{ganze} Zahlen werden und keinen gemeinschaftlichen Theiler mit \(P\), \(Q\), \(T\), \(U\) haben, geht unmittelbar aus der Gewissheit hervor, dass der Modul \(\mathfrak{m}''\) und die Basiszahlen \(\alpha''\), \(\beta''\) \emph{existiren}; es lässt sich aber auch sehr leicht aus (5) und (6) beweisen, natürlich unter der Voraussetzung, dass \(dd'\) eine Quadratzahl ist.}. Nun wähle man, durch die Gleichungen (11) geleitet, vier ganze rationale Zahlen \(\mathfrak{Q}\), \(\mathfrak{Q}'\), \(\mathfrak{Q}''\), \(\mathfrak{Q}'''\) willkürlich, nur mit der einzigen Beschränkung, dass die folgenden vier Zahlen
\NFolio{V71}{496}\[\begin{array}{rrrrl} * & P\mathfrak{Q}' & +Q\mathfrak{Q}'' & +R\mathfrak{Q}''' & =rq \\ -P\mathfrak{Q} & * & +S\mathfrak{Q}'' & +T\mathfrak{Q}''' & =rq' \\ -Q\mathfrak{Q} & -S\mathfrak{Q}' & * & +U\mathfrak{Q}''' & =rq'' \\ -R\mathfrak{Q} & -T\mathfrak{Q}' & -U\mathfrak{Q}'' & * & =rq''' \end{array}\tag{22}\]
nicht sämmtlich verschwinden und folglich einen grössten gemeinschaftlichen Divisor \(r\) besitzen; nachdem hierdurch vier ganze Zahlen \(q\), \(q'\), \(q''\), \(q'''\) ohne gemeinschaftlichen Theiler gewonnen sind, wähle man (nach §. 24) vier ganze rationale Zahlen \(v\), \(v'\), \(v''\), \(v'''\) so, dass
\[qv+q'v'+q''v''+q'''v'''=1\tag{23}\]
wird, und bestimme die Zahlen \(p\), \(p'\), \(p''\), \(p'''\) durch die Gleichungen (12); endlich wähle man sechs ganze rationale Zahlen \(P'\), \(Q'\), \(R'\), \(S'\), \(T'\), \(U'\) (nach §. 24) so, dass
\[PP'+QQ'+RR'+SS'+TT'+UU'=1\tag{24}\]
wird, setze hierauf
\[\begin{array}{lrrrr} u= & * & P'q' & +Q'q'' & +R'q''' \\ u'= & -P'q & * & +S'q'' & +T'q''' \\ u''= & -Q'q & -S'q' & * & +U'q''' \\ u'''= & -R'q & -T'q' & -U'q'' & * \end{array}\tag{25}\]
und bestimme die Zahlen \(\alpha''\), \(\beta''\) durch die Gleichungen (7), so bilden dieselben eine Basis des Moduls \(\mathfrak{m}''\), d. h. sie genügen den Gleichungen (1).

Um sich hiervon zu überzeugen, bemerke man zunächst, dass aus (22) mit Rücksicht auf (3) die Relationen
\[\begin{array}{rrrrl} * & Uq' & -Tq'' & +Sq''' & =0 \\ -Uq & * & +Rq'' & -Qq''' & =0 \\ Tq & -Rq' & * & +Pq''' & =0 \\ -Sq & +Qq' & -Pq'' & * & =0 \end{array}\]
folgen; mit Hülfe derselben ergiebt sich aus (12) und (23)
\[\begin{aligned} pq'-qp'&=(Pv'+Qv''+Rv''')q'-(-Pv+Sv''+Tv''')q \\ &=P(qv+q'v')+(Qq'-Sq)v''+(Rq'-Tq)v''' \\ &=P(qv+q'v'+q''v''+q'''v''')=P, \end{aligned}\]
und auf ähnliche Weise erhält man die fünf anderen Gleichungen (2). Mithin folgt die erste der beiden Gleichungen (8), wenn man die Gleichungen (25) mit \(p\), \(p'\), \(p''\), \(p'''\) multiplicirt und mit Rücksicht \NFolio{V71}{497}auf (24) addirt; die zweite Gleichung (8) ergiebt sich unmittelbar aus (25), wenn man mit \(q\), \(q'\), \(q''\), \(q'''\) multiplicirt und addirt. Es gelten daher auch die aus (8) und (2) abgeleiteten Gleichungen (11). Von den Gleichungen (9) findet die zweite zufolge (23) Statt, während die erste sich aus (12) ergiebt, wenn man mit \(v\), \(v'\), \(v''\), \(v'''\) multiplicirt und addirt. Setzt man ferner zur Abkürzung
\[\begin{gathered} uv'-vu'=P_1,\quad uv''-vu''=Q_1,\quad uv'''-vu'''=R_1, \\ u''v'''-v''u'''=U_1,\quad u'v'''-v'u'''=T_1,\quad u'v''-v'u''=S_1, \end{gathered}\]
so ergiebt sich die Gleichung (10) entweder auf die dort angegebene Weise aus (8) und (9), oder auch aus (12), wenn man mit \(u\), \(u'\), \(u''\), \(u'''\) multiplicirt und unter Rücksicht auf (8) addirt. Substituirt man ferner für \(p\), \(q\) ihre Ausdrücke aus (12) und (11), so erhält man
\[\begin{aligned} pu+qv&=PP_1+QQ_1+RR_1 \\ pu'+qv'&=QS_1+RT_1 \\ pu''+qv''&=-PS_1+RU_1 \\ pu'''+qv'''&=-PT_1-QU_1. \end{aligned}\]
Multiplicirt man diese Gleichungen mit \(\alpha\alpha'\), \(\alpha\beta'\), \(\beta\alpha'\), \(\beta\beta'\) und addirt, so folgt aus den Definitionen (7) mit Rücksicht auf (4) und (10) die erste der Gleichungen (1); da die anderen sich auf ganz ähnliche Art ergeben, so bilden die durch die Gleichungen (7) definirten Zahlen \(\alpha''\), \(\beta''\) in der That eine Basis des Productes \(\mathfrak{m}''=\mathfrak{m}\mathfrak{m}'\), was zu beweisen war.

Wir bemerken zum Schluss, dass man für die ersten Basiszahlen \(\alpha\), \(\alpha'\), \(\alpha''\) stets die kleinsten positiven ganzen rationalen Zahlen \(g\), \(g'\), \(g''\) wählen kann, welche in den Moduln \(\mathfrak{m}\), \(\mathfrak{m}'\), \(\mathfrak{m}''\) enthalten sind; dann wird \(q=0\), und die Bestimmung von \(\mathfrak{m}''\) aus \(\mathfrak{m}\) und \(\mathfrak{m}'\) lässt sich auf ein System von Congruenzen reduciren, ähnlich wie in dem speciellen Falle, welcher in den §§. 145, 146 behandelt ist\Fn{Vergl. \emph{Arndt: Auflösung einer Aufgabe in der Composition der quadratischen Formen}. Crelle's Journal LVI.}.

\selectlanguage{german}\frenchspacing
\UnitStart{G71}{1}{1871c. Anzeige der zweiten Auflage}{1}
\Source{\emph{Göttingische gelehrte Anzeigen}, 20 September 1871, pp.~1481–1494}
\ChapTitle{\Ours{Anzeige der zweiten Auflage}}
\NFolio{G71}{1481}\Center{Vorlesungen über Zahlentheorie von P. G. \Name{Lejeune Dirichlet}. Herausgegeben und mit Zusätzen versehen von R. \Name{Dedekind}. Zweite umgearbeitete und vermehrte Auflage. Braunschweig, Friedr. Vieweg und Sohn. 1871.}
Die erste im Jahre 1863 erschienene Auflage dieses Werkes ist von mir in diesen Blättern (27. Januar 1864) angezeigt, und ich kann hinsichtlich der Entstehung und des Inhaltes im Wesentlichen auf meine damaligen Mittheilungen verweisen. Die neue Auflage unterscheidet sich von der ersten durch eine grosse Anzahl von Vervollständigungen, welche theils in Anmerkungen, theils im Texte selbst hinzugefügt sind. Viele Paragraphen sind auch gänzlich umgearbeitet. Diese Veränderungen, welche indessen den wesentlichen Kern des Dirichlet'schen Vortrages nicht berühren, sind hauptsächlich durch den Entschluss hervorgerufen, in einem neuen Anhange, dem zehnten Supplement, die Lehre von der Composition der binären quadratischen Formen darzustellen, welche aus damals erwähnten \NFolio{G71}{1482}Gründen in der ersten Auflage nicht behandelt war. Die umfassende Allgemeinheit, mit welcher Gauss diese Lehre in der fünften Section der Disquisitiones Arithmeticae vorgetragen hat, enthält für den Anfänger bedeutende Schwierigkeiten des Verständnisses; dieser Umstand hat Dirichlet Veranlassung gegeben zur Veröffentlichung der Abhandlung: De formarum binariarum secundi gradus compositione. 1851. Er sagt in der Einleitung zu derselben: De formarum compositione tunc non egi, quod argumentum ab illustrissimo Gauss in »Disquisitionum Arithmeticarum« sectione quinta maxima quidem generalitate sed per calculos tam prolixos tractatum esse constat, ut perpauci compositionis naturam percipere valuerint eo magis quod summus geometra, ut ipse monuit, brevitati consulens theorematum difficiliorum demonstrationes synthetice adornavit, suppressa analysi per quam erant eruta. Quare confidere posse mihi videor, hujus argumenti expositionem novam et plane elementarem artis analyticae cultoribus non fore ingratam. Da in dieser Abhandlung nur der erste Hauptsatz der in Rede stehenden Theorie bewiesen, aber keine Andeutung über den weiteren Verlauf gegeben wird, so habe ich einen etwas abweichenden Weg eingeschlagen, welcher mit dem von Dirichlet darin übereinstimmt, dass nur ein specieller Fall der Composition betrachtet wird. Die §§. 145--149 enthalten die allgemeinen Sätze über die Composition der Formen und Formenclassen. Dieselben werden in den §§. 150, 151 dazu benutzt, das Verhältniss der Classenzahlen für zwei Determinanten zu finden, welche sich wie zwei Quadratzahlen verhalten; es ist dies dieselbe Aufgabe, welche nach Dirichlet'schen Principien \NFolio{G71}{1483}schon in den §§. 97, 99, 100 behandelt ist. In den §§. 152--154 folgt die Composition der Geschlechter und der zweite Beweis von Gauss für den Reciprocitäts-Satz in der Theorie der quadratischen Reste. Die §§. 155--158 enthalten einen Beweis des Satzes von Gauss, dass jede Classe des Hauptgeschlechtes durch Duplication entsteht; derselbe stützt sich auf einen Satz von Lagrange und Legendre über die Auflösung der unbestimmten Gleichungen zweiten Grades mit zwei Unbekannten in rationalen Zahlen.

In den nun noch folgenden Paragraphen habe ich versucht, den Leser in ein höheres Gebiet einzuführen, in welchem Algebra und Zahlentheorie sich auf das Innigste mit einander verbinden. Im Laufe der Vorlesungen über Kreistheilung und höhere Algebra, welche ich zu Göttingen im Winter 1856--1857 vor den Herrn Sommer und Bachmann, im Winter 1857--1858 vor den Herrn Selling und Auwers gehalten habe, drängte sich mir die Ueberzeugung auf, dass das Studium der algebraischen Verwandtschaft der Zahlen am zweckmässigsten auf einen Begriff gegründet wird, welcher unmittelbar an die einfachsten arithmetischen Principien anknüpft. Den damals von mir benutzten Namen »rationales Gebiet« habe ich später mit dem Worte »Körper« vertauscht; ich verstehe darunter ein System von unendlich vielen Zahlen, welches die Eigenschaft besitzt, dass die Summen, Differenzen, Producte und Quotienten von je zwei dieser Zahlen wieder demselben System angehören. Ich nenne einen Körper \(A\) einen Divisor eines Körpers \(M\), diesen ein Multiplum von jenem, wenn alle in \(A\) enthaltenen Zahlen sich auch in \(M\) vorfinden. Je zwei Körper \NFolio{G71}{1484}\(A\), \(B\) besitzen immer ein kleinstes gemeinschaftliches Multiplum, welches mit \(AB\) bezeichnet werden kann, und ebenso einen grössten gemeinschaftlichen Divisor. Wenn jeder Zahl \(a\) eines Körpers \(A\) eine Zahl \(b=\varphi(a)\) in der Weise entspricht, das\Sic{d059} \(\varphi(a+a')=\varphi(a)+\varphi(a')\), und \(\varphi(aa')=\varphi(a)\varphi(a')\) ist, so bilden die Zahlen \(b\) einen mit \(A\) conjugirten Körper \(B=\varphi(A)\), welcher durch die Substitution \(\varphi\) aus \(A\) hervorgeht. Diese Begriffe leiten nach der algebraischen Richtung hin zu den Principien von Galois, nach der zahlentheoretischen Seite hin zu Kummer's Schöpfung der idealen Zahlen.

In \Go{de-V71-s159}{§. 159} sind die allgemeinsten Eigenschaften eines Körpers \(\Omega\) entwickelt, welcher nur eine endliche Anzahl von Divisoren besitzt; in einem solchen giebt es immer eine endliche Anzahl von Zahlen \(\omega_1\), \(\omega_2\ldots\omega_n\) der Art, dass jede beliebige Zahl \(\omega\) des Körpers stets und nur auf eine einzige Art in die Form
\[h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n\]
gebracht werden kann, wo \(h_1\), \(h_2\ldots h_n\) rationale Zahlen bedeuten, die ich die Coordinaten der Zahl \(\omega\) in Bezug auf die Basis \(\omega_1\), \(\omega_2\ldots\omega_n\) nenne; die Zahl \(n\) heisst der Grad des Körpers \(\Omega\). Dann ergiebt sich leicht, dass jede Zahl des Körpers eine algebraische Zahl, nämlich die Wurzel einer Gleichung \(n\)ten Grades ist, deren Coefficienten rationale Zahlen sind, und dass der Körper \(\Omega\) durch \(n\) verschiedene Substitutionen in \(n\) conjugirte Körper übergeht. Das Product aus den \(n\) Werthen, in welche eine bestimmte Zahl \(\omega\) des Körpers durch diese \(n\) Substitutionen \NFolio{G71}{1485}übergeht, heisst die Norm von \(\omega\) und ist eine homogene Function der Coordinaten mit rationalen Coefficienten, also eine rationale Zahl, welche mit \(N(\omega)\) bezeichnet wird. Bildet man ferner, wenn ein System von \(n\) Zahlen \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) des Körpers \(\Omega\) gegeben ist, die Determinante aus den \(n^2\) correspondirenden Zahlen der \(n\) conjugirten Körper, so ist das Quadrat derselben eine rationale Zahl, welche ich die Discriminante der Zahlen \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) nenne und mit \(\Delta(\alpha_1,\alpha_2\ldots\alpha_n)\) bezeichne. Auf die analytischen Entwicklungen einzugehen, welche sich an diese Begriffe anknüpfen, ist hier nicht möglich und auch nicht nöthig; dieselben sind auch in diesem Paragraphen nur soweit mitgetheilt, wie es mir zum besseren Verständniss zweckmässig erschien.

In dem folgenden \Go{de-V71-s160}{§. 160} werden alle algebraischen Zahlen (welche ebenfalls einen Körper bilden) in ganze und gebrochene Zahlen eingetheilt; unter einer ganzen Zahl wird jede Wurzel einer Gleichung verstanden, deren höchster Coefficient \(=1\), und deren übrige Coefficienten rationale und zwar ganze Zahlen sind. Aus diesem Begriffe werden die einfachsten Sätze über die Theilbarkeit, über Einheiten und über relative Primzahlen abgeleitet, von denen später Gebrauch gemacht wird.

Der folgende \Go{de-V71-s161}{§. 161} enthält einen Hülfssatz aus einer Theorie, durch welche der zuerst von Gauss eingeführte Begriff der Congruenz der Zahlen verallgemeinert wird. Unter einem Modul verstehe ich ein System \(\mathfrak{m}\) von Zahlen, deren Summen und Differenzen demselben System angehören, und die Congruenz \(\omega\equiv\omega'\Mod{\mathfrak{m}}\) \NFolio{G71}{1486}soll bedeuten, dass die Differenz \(\omega-\omega'\) eine Zahl des Systems \(\mathfrak{m}\) ist. Dieser Begriff besitzt eine grössere Tragweite, als seine ausserordentliche Einfachheit zu versprechen scheint; doch ist hier nur Das mitgetheilt, was zur Erleichterung der nachfolgenden Darstellung dienen kann.

Nach diesen Vorbereitungen werden im \Go{de-V71-s162}{§. 162} die ganzen Zahlen eines Körpers \(\Omega\) vom \(n\)ten Grade näher untersucht; sie bilden einen Modul \(\mathfrak{o}\), und es wird zunächst gezeigt, dass man stets \(n\) solche ganze Zahlen \(\omega_1\), \(\omega_2\ldots\omega_n\) als Basiszahlen des Körpers wählen kann, für welche jede ganze Zahl
\[\omega=h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n\]
auch ganze Zahlen \(h_1\), \(h_2\ldots h_n\) zu Coordinaten hat. Die Discriminante \(\Delta(\omega_1,\omega_2\ldots\omega_n)\) einer solchen Basis, welche ich eine Grundreihe nenne, hat absolut genommen den möglich kleinsten Werth, und da diese ganze rationale, von Null verschiedene Zahl von besonders wichtiger Bedeutung für den Körper \(\Omega\) ist, so wird sie die Discriminante oder die Grundzahl desselben genannt und mit \(\Delta(\Omega)\) bezeichnet. Sie geht in der Discriminante eines jeden Systems von \(n\) ganzen Zahlen auf, und der Quotient ist ein Quadrat. Ist ferner \(\mu\) eine bestimmte, von Null verschiedene Zahl in \(\mathfrak{o}\), so ist die Anzahl der in \(\mathfrak{o}\) enthaltenen, in Bezug auf \(\mu\) incongruenten Zahlen gleich dem absoluten Werth der Norm \(N(\mu)\). Sodann wird auf eine merkwürdige Erscheinung aufmerksam gemacht, welche zuerst bei den aus der Kreistheilung entspringenden Körpern beobachtet ist; sie besteht darin, dass \NFolio{G71}{1487}eine ganze Zahl, welche nicht weiter in ein Product von ganzen Zahlen zerlegbar ist, durchaus nicht immer die Rolle einer wahren Primzahl spielt. Dies ist der Ausgangspunct für Kummer's Schöpfung der idealen Zahlen gewesen.

Ich versuche nun, in dem folgenden \Go{de-V71-s163}{§. 163} eine neue Theorie aufzustellen, welche alle Körper umfasst; ihr Grundgedanke besteht in Folgendem. Ist \(\mu\) eine von Null verschiedene Zahl in \(\mathfrak{o}\), so hat das System \(\mathfrak{m}\) aller durch \(\mu\) theilbaren Zahlen in \(\mathfrak{o}\) die beiden folgenden Eigenschaften:

I. Die Summe und die Differenz je zweier Zahlen in \(\mathfrak{m}\) sind wieder Zahlen in \(\mathfrak{m}\); d. h. \(\mathfrak{m}\) ist ein Modul.

II. Jedes Product aus einer Zahl in \(\mathfrak{m}\) und einer Zahl in \(\mathfrak{o}\) ist wieder eine Zahl in \(\mathfrak{m}\).

Man kann aber nicht umgekehrt behaupten, dass ein jedes System \(\mathfrak{m}\) von ganzen Zahlen des Körpers, welches die beiden vorstehenden Eigenschaften besitzt, und welches ich von nun an ein Ideal nenne, aus allen durch eine angebbare Zahl \(\mu\) theilbaren Zahlen besteht; wenn dies aber der Fall ist, so nenne ich \(\mathfrak{m}\) ein Hauptideal und bezeichne es durch das Symbol \(\mathfrak{i}(\mu)\). Es werden nun die Eigenschaften aller Ideale des Körpers \(\Omega\) untersucht, und es ergiebt sich folgendes Hauptresultat. Multiplicirt man jede Zahl eines Ideals \(\mathfrak{a}\) mit jeder Zahl eines Ideals \(\mathfrak{b}\), so bilden diese Producte und deren Summen ein Ideal, welches das Product aus den Factoren \(\mathfrak{a}\) und \(\mathfrak{b}\) genannt und mit \(\mathfrak{a}\mathfrak{b}\) bezeichnet wird. Zufolge dieser Erklärung ist \(\mathfrak{a}\mathfrak{o}=\mathfrak{a}\), \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\), \((\mathfrak{a}\mathfrak{b})\mathfrak{c}=\mathfrak{a}(\mathfrak{b}\mathfrak{c})\), und aus \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{c}\) folgt \(\mathfrak{b}=\mathfrak{c}\). Nennt man ein von \(\mathfrak{o}\) verschiedenes Ideal \(\mathfrak{p}\) ein Primideal, wenn es \NFolio{G71}{1488}keinen von \(\mathfrak{o}\) und \(\mathfrak{p}\) verschiedenen Factor besitzt, so lässt sich jedes andere, zusammengesetzte Ideal stets und nur auf eine einzige Art als ein Product von Primidealen darstellen. Versteht man ferner unter der Norm \(N(\mathfrak{a})\) eines Ideals \(\mathfrak{a}\) die Anzahl der in \(\mathfrak{o}\) enthaltenen Zahlen, welche in Bezug auf den Modul \(\mathfrak{a}\) incongruent sind, so ist \(N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\). Auf diese Weise ist die vollständige Analogie mit den Gesetzen der Theilbarkeit in der rationalen Zahlentheorie hergestellt.

Diese ganze Theorie hängt auf das Innigste mit der sogenannten Theorie der höheren Congruenzen zusammen, welche man der Anregung von Gauss und den Arbeiten von Galois, Schönemann und Anderen verdankt; ich bin zuerst durch die Abhandlungen Kummer's über die idealen Zahlen der Kreistheilung und durch das Studium der algebraischen Untersuchungen von Galois veranlasst, mich mit der Theorie der höheren Congruenzen eingehend zu beschäftigen, und ich habe damals auch einen kurzen Abriss dieser Theorie veröffentlicht (Crelle's Journal Bd. 54). Später versuchte ich, mit ihrer Hülfe eine allgemeine Theorie der idealen Zahlen aufzustellen, wurde dann durch andere Arbeiten von der Vollendung derselben abgezogen, bis die Vorarbeiten für die Herausgabe des vorliegenden Werkes mich demselben Gegenstande wieder zuwandten; die erneuten Anstrengungen führten mich auf meine jetzige Theorie der Ideale, welche mir deshalb den Vorzug vor meiner früheren Behandlungsweise zu verdienen scheint, weil sie sich auf viel einfachere Begriffe gründet. Auf den Zusammenhang mit der Theorie der höheren Congruenzen bin ich in meiner Darstellung nicht näher eingegangen, \NFolio{G71}{1489}weil ich befürchtete, den Umfang dieses Anhangs gar zu sehr zu vergrössern. Für diejenigen Leser, welche sich genauer mit diesem Zusammenhang beschäftigen wollen, füge ich hier folgende Bemerkungen hinzu, welche ihnen wohl nützlich sein können.

Bedeutet \(\omega\) eine beliebige Zahl in \(\mathfrak{o}\), und setzt man
\[\Delta(1, \omega, \omega^2 \ldots \omega^{n-1})=D^2\Delta(\Omega),\]
so ist \(D\) immer eine ganze rationale Zahl, nämlich eine homogene Function der Coordinaten vom Grade \(\frac{1}{2}n(n-1)\) mit ganzen rationalen Coefficienten. Ist nun \(p\) eine rationale Primzahl, und giebt es eine Zahl \(\omega\), für welche \(D\) nicht durch \(p\) theilbar wird, so lässt sich die Zerlegung des Hauptideals \(\mathfrak{i}(p)\) in ein Product von Primidealen leicht auf die Theorie der höheren Congruenzen zurückführen. Genügt nämlich \(\omega\) der Gleichung \(n\)ten Grades \(F(\omega)=0\), und ist
\[F(x)\equiv P_1(x)^{e_1}P_2(x)^{e_2}\ldots P_m(x)^{e_m}\Mod{p},\]
wo \(P_1\), \(P_2 \ldots P_m\) von einander verschiedene Primfunctionen der Variabelen \(x\) resp. vom Grade \(f_1\), \(f_2 \ldots f_m\) bedeuten, so ist
\[\mathfrak{i}(p)=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots\mathfrak{p}_m^{e_m},\]
wo \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\) von einander verschiedene Primideale bedeuten, deren Normen resp. \(p^{f_1}\), \(p^{f_2} \ldots p^{f_m}\) sind. Hieraus folgt mit Leichtigkeit der \NFolio{G71}{1490}für algebraische und zahlentheoretische Untersuchungen überaus fruchtbare Satz:

Die Primzahl \(p\) geht stets und nur dann in der Grundzahl \(\Delta(\Omega)\) des Körpers auf, wenn \(p\) durch das Quadrat eines Primideals theilbar ist.

Anfangs hielt ich es für sehr wahrscheinlich, dass für jede bestimmte Primzahl \(p\) auch eine ganze Zahl \(\omega\) existirte, welcher eine durch \(p\) nicht theilbare Zahl \(D\) entspräche; erst als alle meine Versuche, die Existenz einer solchen Zahl \(\omega\) nachzuweisen, fruchtlos blieben, stellte ich mir die Aufgabe, die Unrichtigkeit dieser Vermuthung darzuthun. Wäre sie richtig, so müssten jedesmal, wenn \(p\) durch \(r\) verschiedene Primideale \(\mathfrak{p}\) theilbar ist, deren Normen denselben Werth \(p^f\) haben, auch mindestens \(r\) verschiedene Primfunctionen \(P\) vom Grade \(f\) existiren, und umgekehrt, wenn diese letztere Voraussetzung immer erfüllt wäre, so könnte man auch die Existenz einer Zahl \(\omega\) von der angegebenen Beschaffenheit beweisen. Im einfachsten Fall, wenn \(f=1\), giebt es genau \(p\) verschiedene Primfunctionen ersten Grades; es fragt sich also, ob nicht ein Körper \(\Omega\) existirt, in welchem \(p\) durch mindestens \((p+1)\) verschiedene Primideale theilbar ist, welche alle dieselbe Norm \(p\) besitzen; der Grad des Körpers muss dann mindestens \(=p+1\) sein. Der einfachste Fall wird entstehen, wenn man \(p=2\) nimmt, und man kann fragen: giebt es cubische Körper, in welchen die Zahl \(2\) durch drei verschiedene Primideale theilbar ist? In einem solchen würde \(D\) stets eine gerade Zahl sein. Als Grundreihe eines cubischen Körpers kann man immer die Zahl \(1\) und zwei andere ganze Zahlen \(\alpha\), \(\beta\) wählen, deren Product rational ist. Es wird dann
\NFolio{G71}{1491}\[\begin{aligned}\alpha\alpha&=a'\alpha+b\beta-bb'\\ \beta\beta&=a\alpha+b'\beta-aa'\\ \alpha\beta&=ab,\end{aligned}\]
wo \(a\), \(b\), \(a'\), \(b'\) ganze rationale Zahlen bedeuten, die jedenfalls keinen gemeinschaftlichen Theiler haben, und man findet
\[\begin{gathered}\Delta(\Omega)=\Delta(1,\alpha,\beta)\\ =a'^2b'^2+18aba'b'-4aa'^3-4bb'^3-27a^2b^2.\end{gathered}\]
Setzt man ferner
\[\omega=z+x\alpha+y\beta,\]
wo \(z\), \(x\), \(y\) willkürliche ganze rationale Zahlen bedeuten, so wird
\[\begin{gathered}\omega^2=z^2-bb'x^2-aa'y^2+2abxy\\ +(a'x^2+ay^2+2xz)\alpha+(bx^2+b'y^2+2yz)\beta,\end{gathered}\]
und folglich
\[D=bx^3-a'x^2y+b'xy^2-ay^3\]
unabhängig von \(z\), was wegen der Bedeutung von \(D\) nothwendig erfolgen musste. Obgleich nun \(a\), \(b\), \(a'\), \(b'\) keinen gemeinschaftlichen Theiler haben, so wird dennoch \(D\) stets eine gerade Zahl werden, wenn \(a\) und \(b\) gerade, \(a'\) und \(b'\) ungerade sind. Dann muss also auch die Zahl \(2\) durch drei verschiedene Primideale theilbar sein. Dies bestätigt sich vollständig an dem Beispiel
\[\begin{gathered}a=b=2,\quad a'=-b'=1,\\ \Delta(\Omega)=-503;\end{gathered}\] \NFolio{G71}{1492}es ist
\[\mathfrak{i}(2)=\mathfrak{a}\mathfrak{b}\mathfrak{c},\quad \mathfrak{i}(\alpha)=\mathfrak{a}^2\mathfrak{c},\quad \mathfrak{i}(\beta)=\mathfrak{b}^2\mathfrak{c},\]
wo \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) drei verschiedene Primideale bedeuten.

Ein anderes Beispiel gewinnt man auf folgende Art. In Bezug auf den Modul \(p=2\) giebt es nur eine einzige Primfunction zweiten Grades, nämlich \(x^2+x+1\); wenn daher in einem Körper \(\Omega\) die Zahl 2 durch mindestens zwei verschiedene Primideale theilbar ist, deren Normen \(=p^2=4\), so muss \(D\) stets gerade sein. Offenbar muss der Grad des Körpers mindestens \(=4\) sein, und die erwähnte Erscheinung tritt in der That bei dem biquadratischen Körper ein, welcher aus der Gleichung
\[\alpha^4-\alpha^3+\alpha^2-2\alpha+4=0\]
entspringt; die Zahlen 1, \(\alpha\), \(\beta=2:\alpha\) und \(\gamma=\alpha^2-\alpha\) bilden eine Grundreihe desselben, seine Grundzahl ist \(=13^2.17\).

Es giebt also Körper \(\Omega\), in welchen die sämmtlichen Zahlen \(D\) durch gewisse singuläre Primzahlen \(p\), deren Anzahl natürlich endlich ist, theilbar sind. Ich bemerke aber, dass hierdurch die allgemeine Gültigkeit des oben angeführten Satzes, durch welchen der Charakter der in der Grundzahl \(\Delta(\Omega)\) eines Körpers aufgehenden rationalen Primzahlen definirt wird, keineswegs verloren geht; doch würde es hier viel zu weit führen, wenn ich auf den Beweis dieses wichtigen Satzes oder auf seine tiefere Bedeutung für die Verwandtschaft der Körper eingehen wollte.~---

Nach dieser Abschweifung fahre ich fort, den Inhalt der folgenden Paragraphen kurz anzugeben. \NFolio{G71}{1493}Im \Go{de-V71-s164}{§. 164} werden sämmtliche Ideale des Körpers \(\Omega\) in eine endliche Anzahl von Classen eingetheilt. Zwei Ideale heissen äquivalent, wenn sie beide durch Multiplication mit einem und demselben Ideal in Hauptideale verwandelt werden; eine Idealclasse besteht aus allen Idealen, welche einem bestimmten Ideal äquivalent sind; die Hauptclasse besteht aus den Hauptidealen. Diese Idealclassen gestatten dann eine Composition, in welcher dieselben Gesetze herrschen, wie bei der Composition der Classen der quadratischen Formen.

Im \Go{de-V71-s165}{§. 165} wird der Zusammenhang zwischen der Composition der Idealclassen und der der zerlegbaren homogenen Formen nachgewiesen, welche aus der Betrachtung desselben Körpers \(\Omega\) entspringen.

Der \Go{de-V71-s166}{§. 166} giebt die Dirichlet'sche Theorie der Einheiten in einer etwas verallgemeinerten Form, die sich hier ganz von selbst darbietet, und in \Go{de-V71-s167}{§. 167} wird dieselbe benutzt, um einen Ausdruck für die Anzahl der Idealclassen in der Gestalt einer unendlichen Reihe zu gewinnen, genau wie bei der Bestimmung der Classenanzahl der quadratischen Formen. An dieser Stelle aber breche ich die Durchführung des allgemeinen Problems ab, da meine weiteren Untersuchungen in dieser Richtung noch nicht von hinreichendem Erfolge gekrönt sind, um veröffentlicht werden zu können. Die nun noch folgenden \Go{de-V71-s168}{§§. 168}--170 sollen nur dazu dienen, die vorhergehenden allgemeinen Untersuchungen durch die Anwendung auf das Beispiel der quadratischen Körper zu erläutern.

Bis jetzt scheint die Theorie der idealen Zahlen nur für vier oder fünf Mathematiker Gegenstand ernstlicher Forschung gewesen zu \NFolio{G71}{1494}sein; es ist mein inniger Wunsch, durch die neue Auflage von Dirichlet's Vorlesungen über Zahlentheorie den Zugang zu diesem grossen Gebiete zu erleichtern und wo möglich eine grössere Anzahl von Mathematikern zu veranlassen, ihre Kräfte demselben zuzuwenden, damit neben dem gewaltigen Aufschwunge, welchen die Geometrie und die Theorie der Functionen in neuerer Zeit genommen haben, die Zahlentheorie nicht zurückbleiben möge.

22. Juli 1871.

\Right{R. Dedekind.}
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{F76}{1}{1876. Nombres entiers algébriques}{1}
\Source{\emph{Bulletin des sciences mathématiques et astronomiques} 11 (1876), pp.~278–288, and (2) 1 (1877), first part, pp.~17–41, 69–92, 144–164, 207–248}
\NFolio{F76}{278}\ChapTitle{SUR LA THÉORIE DES NOMBRES ENTIERS ALGÉBRIQUES;}
\Center{\textsc{Par} M. R. DEDEKIND.}
\Head{\SecMark{F76-h255}{INTRODUCTION}INTRODUCTION.}
En réponse à l'invitation que l'on m'a fait l'honneur de m'adresser, je me propose, dans le présent Mémoire, de développer les \emph{principes fondamentaux} de la théorie générale, échappant à toute exception des nombres entiers algébriques, principes que j'ai publiés dans la seconde édition des \emph{Leçons sur la Théorie des nombres} de Dirichlet. Mais, à cause de l'étendue extraordinaire de ce champ de recherches mathématiques, je me bornerai ici à poursuivre un but unique, que je vais essayer de définir clairement par les remarques suivantes.

La théorie de la divisibilité des nombres, qui sert de fondement à l'arithmologie, a déjà été établie par Euclide dans ce qu'elle a d'essentiel; du moins, le théorème capital que tout nombre entier composé peut toujours se mettre, et cela d'une seule manière, sous la forme d'un produit de nombres tous premiers, est une conséquence immédiate de ce théorème démontré par Euclide\Fn{\emph{Éléments}, VII, 32}, qu'un produit de deux nombres ne peut être divisible par un nombre premier que si celui-ci divise au moins l'un des facteurs.

Deux mille ans plus tard, Gauss donna, pour la première fois, une extension à la notion du nombre entier; tandis que, jusqu'à lui, on ne désignait sous ce nom que les nombres \(0\), \(\pm 1\), \(\pm 2\), \(\ldots\), que j'appellerai dans tout ce qui va suivre nombres \emph{entiers rationnels}, Gauss introduisit\Fn{\emph{Theoria residuorum biquadraticorum}, II; 1832.} les nombres \emph{entiers complexes}, de la forme \(a+b\sqrt{-1}\), \(a\) et \(b\) désignant des nombres entiers rationnels quelconques, et il démontra que les lois générales de la divisibilité de ces nombres sont identiques avec celles qui régissent le domaine des nombres entiers rationnels.

La plus haute généralisation de la notion du nombre entier consiste \NFolio{F76}{279}dans ce qui suit. Un nombre \(\theta\) est dit un nombre \emph{algébrique}, lorsqu'il satisfait à une équation
\[\theta^n+a_1\theta^{n-1}+a_2\theta^{n-2}+\ldots+a_{n-1}\theta+a_n=0,\]
de degré fini \(n\) et à coefficients rationnels \(a_1\), \(a_2\), \(\ldots\), \(a_{n-1}\), \(a_n\); il est dit un nombre \emph{entier algébrique}, ou plus brièvement un nombre \emph{entier}, lorsqu'il satisfait à une équation de la forme ci-dessus, dans laquelle les coefficients \(a_1\), \(a_2\), \(\ldots\), \(a_{n-1}\), \(a_n\) sont tous des nombres entiers rationnels. De cette définition il résulte immédiatement que les sommes, les différences et les produits de nombres entiers sont tous aussi des nombres entiers; par suite, un nombre entier \(\alpha\) sera dit \emph{divisible} par un nombre entier \(\beta\), si l'on a \(\alpha=\beta\gamma\), \(\gamma\) étant également un nombre entier. Un nombre entier \(\varepsilon\) s'appellera une \emph{unité}, lorsque tout nombre entier quelconque sera divisible par \(\varepsilon\). Par analogie, on devrait entendre par nombre \emph{premier} un nombre entier \(\alpha\) qui ne serait pas une unité, et qui n'aurait pour diviseurs que les unités \(\varepsilon\) et les produits de la forme \(\varepsilon x\)\Sic{d024}; mais il est facile de reconnaître que, dans le domaine de tous les nombres entiers que nous considérons ici, il n'existe pas de tels nombres premiers, puisque tout nombre entier qui n'est pas une unité peut toujours être mis sous la forme d'un produit de deux facteurs ou plutôt d'un nombre quelconque de facteurs, qui sont tous des nombres entiers, mais non des unités.

Toutefois, l'existence des nombres premiers et l'analogie avec les domaines des nombres entiers rationnels ou complexes commence à se montrer de nouveau, lorsque du domaine de tous les nombres entiers on sépare une partie infiniment petite, de la manière suivante. Si \(\theta\) est un nombre algébrique déterminé, parmi les équations à coefficients rationnels, en nombre infini dont \(\theta\) est racine, il y en a une et une seule,
\[\theta^n+a_1\theta^{n-1}+\ldots+a_{n-1}\theta+a_n=0,\]
qui est de degré moins élevé que toutes les autres, et que l'on nomme à cause de cela \emph{irréductible}. Si \(x_0\), \(x_1\), \(x_2\), \(\ldots\), \(x_{n-1}\) désignent des nombres rationnels pris à volonté, tous les nombres de la forme
\[\varphi(\theta)=x_0+x_1\theta+x_2\theta^2+\ldots+x_{n-1}\theta^{n-1},\]
dont nous représenterons le complexe par \(\Omega\), seront aussi des nombres algébriques, et ils jouiront de la propriété fondamentale \NFolio{F76}{280}que leurs sommes, leurs différences, leurs produits et leurs quotients appartiendront tous aussi au même complexe \(\Omega\); j'appellerai un tel complexe \(\Omega\) \emph{un corps fini du degré \(n\)}. Tous les nombres \(\varphi(\theta)\) appartenant au corps \(\Omega\) se partagent maintenant, conformément à la définition ci-dessus, en deux grandes classes, savoir, en nombres entiers dont nous désignerons le complexe par \(\mathfrak{o}\), et en nombres non entiers ou nombres fractionnaires. \emph{Le problème que nous nous proposons consiste à établir les lois générales de la divisibilité qui régissent un tel système \(\mathfrak{o}\).}

Le système \(\mathfrak{o}\) est évidemment identique avec le système de tous les nombres entiers rationnels, lorsqu'on a \(n=1\), ou avec celui des nombres entiers complexes, lorsqu'on a \(n=2\) et \(\theta=\sqrt{-1}\). Certains phénomènes qui se présentent dans ces deux domaines \(\mathfrak{o}\) spéciaux se reproduisent encore dans tout domaine \(\mathfrak{o}\) de cette nature; il faut observer avant tout que la décomposition illimitée dont il a été question plus haut, et qui règne dans le domaine qui comprend tous les nombres algébriques entiers, ne se rencontre jamais dans un domaine \(\mathfrak{o}\) de l'espèce indiquée, comme on peut aisément s'en assurer par la considération des normes. Si l'on entend, en effet, par \emph{norme} d'un nombre quelconque \(\mu=\varphi(\theta)\), appartenant au corps \(\Omega\), le produit
\[N(\mu)=\mu\mu_1\mu_2\ldots\mu_{n-1},\]
dont les facteurs sont les nombres conjugués
\[\mu=\varphi(\theta),\quad \mu_1=\varphi(\theta_1),\quad \mu_2=\varphi(\theta_2),\quad \ldots,\quad \mu_{n-1}=\varphi(\theta_{n-1}),\]
\(\theta\), \(\theta_1\), \(\theta_2\), \(\ldots\), \(\theta_{n-1}\) désignant toutes les racines de la même équation irréductible du \(n^{\text{ième}}\) degré, \(N(\mu)\) sera toujours, comme on sait, un nombre rationnel, et ne deviendra \(=0\) que si \(\mu=0\); en même temps, on a toujours
\[N(\alpha\beta)=N(\alpha)N(\beta),\]
\(\alpha\) et \(\beta\) étant deux nombres quelconques du corps \(\Omega\). Si maintenant \(\mu\) est un nombre entier et par suite un nombre compris dans \(\mathfrak{o}\), les autres nombres conjugués \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_{n-1}\) seront pareillement des nombres entiers, et par suite \(N(\mu)\) sera un nombre entier rationnel. Cette norme joue un rôle extrêmement important dans la théorie des nombres du domaine \(\mathfrak{o}\); en effet, si deux nombres quelconques \(\alpha\), \(\beta\) de ce domaine sont dits \emph{congrus} ou \emph{incongrus} par rapport \NFolio{F76}{281}à un troisième \(\mu\), pris pour \emph{module}, selon que leur différence \(\pm(\alpha-\beta)\) est ou n'est pas divisible par \(\mu\), on pourra, exactement comme dans la théorie des nombres entiers rationnels ou complexes, partager tous les nombres du système \(\mathfrak{o}\) en \emph{classes de nombres}, de sorte que chaque classe comprenne l'ensemble de tous les nombres qui sont congrus à un nombre déterminé, lequel sera le représentant de cette classe, et une étude plus approfondie nous apprend que le nombre de ces classes (à l'exception du seul cas de \(\mu=0\)) est toujours fini, et de plus égal à la valeur absolue de \(N(\mu)\). Une conséquence immédiate de ce résultat, c'est que \(N(\mu)\) sera toujours \(=\pm 1\) dans le cas, et seulement dans ce cas, où \(\mu\) sera une unité. Si maintenant un nombre du système \(\mathfrak{o}\) est dit \emph{décomposable}, lorsqu'il est le produit de deux nombres de ce système, dont aucun ne soit une unité, il suit évidemment de ce qui précède que tout nombre décomposable peut toujours être représenté comme le produit d'un nombre fini de facteurs \emph{indécomposables}.

Ce résultat correspond encore complétement à la loi qui a lieu dans la théorie des nombres entiers rationnels ou complexes, savoir que tout nombre composé peut être représenté par le produit d'un nombre fini de facteurs premiers; mais en même temps c'est ici le point où l'analogie, observée jusqu'ici, avec l'ancienne théorie menace de se rompre pour toujours. Dans ses recherches sur le domaine des nombres qui appartiennent à la théorie de la division du cercle, et qui correspondent par suite aux équations de la forme \(\theta^m=1\), Kummer a remarqué l'existence d'un phénomène par lequel les nombres de ce domaine se distinguent en général de ceux qu'on a considérés auparavant, d'une manière si complète et si essentielle, qu'il restait à peine un espoir quelconque de conserver les lois simples qui régissent l'ancienne théorie des nombres. En effet, tandis que, dans le domaine des nombres entiers, tant rationnels que complexes, tout nombre composé ne peut se mettre \emph{que d'une seule manière} sous la forme d'un produit de nombres premiers, on reconnaît que, dans les domaines numériques considérés par Kummer, un nombre décomposable peut souvent se représenter \emph{de plusieurs manières, entièrement différentes entre elles}, sous la forme d'un produit de nombres indécomposables, ou, ce qui dans le fond revient au même, on reconnaît que les nombres \emph{indécomposables} ne possèdent pas tous le caractère d'un nombre \emph{premier} proprement dit, lequel consiste en ce qu'un nombre premier ne peut \NFolio{F76}{282}diviser un produit de deux ou de plusieurs facteurs, s'il ne divise au moins un de ces facteurs. Mais plus le succès des recherches ultérieures sur de tels domaines numériques devait sembler désespéré\Fn{Dans le Mémoire: \emph{De numeris complexis qui radicibus unitatis et numeris integri\Sic{d025} realibus constant} (\emph{Vrastislaviæ\Sic{d026}}, 1844, § 8), Kummer dit: « Maxime dolendum videtur, quod hæc numerorum realium virtus, ut in factores primos dissolvi possint qui pro eodem numero semper iidem sint, non eadem est numerorum complexorum, quæ si esset tota hæc doctrina, quæ magnis adhuc difficultatibus laborat, facile absolvi et ad finem perduci posset. »}, plus on doit de reconnaissance aux efforts persévérants de Kummer, qui ont été enfin récompensés par une découverte vraiment grande et féconde. Ce géomètre est parvenu\Fn{\emph{Zur Theorie der complexen Zahlen} (\emph{Journal de Crelle}, t. 35).} à ramener toutes les irrégularités apparentes à des lois rigoureuses, et en considérant les nombres indécomposables, mais dépourvus du caractère de véritables nombres premiers, comme des produits de facteurs premiers \emph{idéaux}, qui n'apparaissent et ne manifestent leur effet que combinés ensemble, et non pas isolés, il a obtenu ce résultat surprenant, que les lois de la divisibilité dans les domaines de nombres étudiés par lui coïncident maintenant complétement avec celles qui régissent le domaine des nombres entiers rationnels. Tout nombre qui n'est pas une unité se comporte, dans toutes les questions de divisibilité, tant dans un rôle actif que dans un rôle passif, ou comme un nombre premier, ou comme un nombre formé par la multiplication de facteurs premiers, existants ou idéaux, complétement déterminés. Deux nombres idéaux, soit premiers, soit composés, qui se changent en deux nombres existants par la combinaison avec un seul et même nombre idéal, sont dits \emph{équivalents}, et tous les nombres idéaux équivalents à un même nombre idéal déterminé forment une \emph{classe de nombres idéaux}; l'ensemble de tous les nombres existants, qui sont considérés comme un cas spécial des nombres idéaux, forme la \emph{classe principale}; à chaque classeprincipale\Sic{d165} correspond un système d'une infinité de \emph{formes} homogènes équivalentes, à \(n\) variables et du degré \(n\), qui sont décomposables en \(n\) facteurs linéaires à coefficients algébriques; le nombre de ces classes est fini, et Kummer est parvenu à étendre à la détermination de ce nombre les principes par lesquels Dirichlet a déterminé le nombre des classes des formes quadratiques binaires.

\NFolio{F76}{283}Le grand succès des recherches de Kummer, dans le domaine de la division du cercle, donnait lieu de présumer que les mêmes lois subsistaient dans \emph{tous} les domaines numériques \(\mathfrak{o}\) de l'espèce la plus générale, dont il a été question plus haut. Dans mes recherches, qui avaient pour but d'amener la question à une solution définitive, j'ai commencé par m'appuyer sur la théorie des congruences d'ordre supérieur, parce que j'avais déjà précédemment remarqué que par l'application de cette théorie les recherches de Kummer pouvaient être considérablement abrégées; mais, bien que ce moyen conduisît jusqu'à un point très-voisin du but de mes efforts, je n'ai pu toutefois réussir par cette voie à soumettre certaines exceptions apparentes aux lois constatées pour les autres cas. Je ne suis parvenu à la théorie générale et sans exceptions, que j'ai publiée pour la première fois au lieu indiqué plus haut, qu'après avoir entièrement abandonné l'ancienne marche plus formelle, et l'avoir remplacée par une autre partant de la conception fondamentale la plus simple, et fixant le regard immédiatement sur le but. Dans cette marche, je n'ai plus besoin d'aucune création nouvelle, comme celle du \emph{nombre idéal} de Kummer, et il suffit complétement de la considération de ce \emph{système de nombres réellement existants}, que j'appelle un \emph{idéal}. La puissance de ce concept reposant sur son extrême simplicité, et mon dessein étant avant tout d'inspirer la confiance en cette notion, je vais essayer de développer la suite des idées qui m'ont conduit à ce concept.

Kummer n'a pas défini les nombres idéaux eux-mêmes, mais seulement la divisibilité par ces nombres. Si un nombre \(\alpha\) possède une certaine propriété \(A\), consistant toujours en ce que \(\alpha\) satisfait à une ou plusieurs congruences, il dit que \(\alpha\) est divisible par un nombre idéal déterminé, correspondant à la propriété \(A\). Bien que cette introduction de nouveaux nombres soit tout à fait légitime, il est toutefois à craindre d'abord que, par le mode d'expression que l'on a choisi, dans lequel on parle de nombres idéaux déterminés et de leurs produits, et aussi par l'analogie présumée avec la théorie des nombres rationnels, on ne soit entraîné à des conclusions précipitées et par là à des démonstrations insuffisantes, et en effet cet écueil n'est pas toujours complétement évité. D'autre part, une définition exacte et qui soit commune à \emph{tous} les nombres idéaux qu'il s'agit d'introduire dans un domaine numérique déterminé \(\mathfrak{o}\), et en même temps une définition générale de leur multiplication paraissent \NFolio{F76}{284}d'autant plus nécessaires, que ces nombres idéaux n'existent nullement dans le domaine numérique considéré \(\mathfrak{o}\). Pour satisfaire à ces exigences, il sera nécessaire et suffisant d'établir une fois pour toutes le caractère commun de toutes les propriétés \(A\), \(B\), \(C\), \(\ldots\), qui toujours, et elles seules, servent à l'introduction de nombres idéaux déterminés, et ensuite d'indiquer généralement comment de deux de ces propriétés \(A\), \(B\), auxquelles correspondent deux nombres idéaux déterminés, on pourra déduire la propriété \(C\) qui doit correspondre au produit de ces deux nombres idéaux\Fn{La légitimité ou plutôt la nécessité de telles exigences, qui devraient toujours s'imposer dans l'introduction ou la création de nouveaux éléments arithmétiques, deviendra encore plus évidente par la comparaison avec l'introduction des nombres \emph{réels irrationnels}, objet dont je me suis occupé dans un écrit spécial (\emph{Stetigkeit und irrationale Zahlen}; Brunswick, 1872). En admettant que l'arithmétique des nombres \emph{rationnels}, dont nous désignerons l'ensemble par \(R\), soit définitivement fondée, il s'agit de savoir de quelle manière on devra introduire les nombres irrationnels, et définir les opérations d'addition, de soustraction, de multiplication et de division à exécuter sur ces nombres. Comme première exigence, je reconnais que l'Arithmétique doit être maintenue exempte de tout mélange d'éléments étrangers, et pour cette raison je rejette la définition d'après laquelle le nombre serait le rapport de deux grandeurs de même espèce; au contraire, la définition ou la création du nombre irrationnel doit être fondée uniquement sur des phénomènes que l'on puisse déjà constater clairement \emph{dans le domaine} \(R\). En second lieu, on devra exiger que tous les nombres réels irrationnels puissent être engendrés à la fois par une commune définition, et non successivement comme racines des équations, comme logarithmes, etc. La définition devra, en troisième lieu, être de nature à permettre aussi une définition parfaitement claire des calculs (addition, etc.) que l'on aura à faire sur les nouveaux nombres. On parvient à tout cela de la manière suivante, que je ne ferai ici qu'indiquer: \NPar 1° J'appelle \emph{section} du domaine \(R\) un partage quelconque de tous les nombres rationnels en deux catégories, tel que chaque nombre de la première catégorie soit algébriquement moindre que chaque nombre de la seconde catégorie. \NPar 2° Tout nombre rationnel déterminé \(a\) \emph{engendre} une section déterminée (ou deux sections, non essentiellement différentes), par cela qu'un nombre rationnel quelconque sera classé dans la première ou dans la seconde catégorie, suivant qu'il sera algébriquement plus petit ou plus grand que \(a\) (tandis que \(a\) lui-même pourra être inscrit à volonté dans l'une où\Sic{d027} dans l'autre des deux catégories). \NPar 3° Il y a une infinité de sections qui \emph{ne peuvent pas} être engendrées par des nombres rationnels, de la manière indiquée: pour toute section de cette espèce, on crée et l'on introduit dans l'arithmétique un nombre \emph{irrationnel} spécial, correspondant à cette section (ou l'engendrant). \NPar 4° Soient \(\alpha\), \(\beta\) deux nombres quelconques réels (rationnels ou irrationnels); il est facile, d'après les sections qu'ils engendrent, de définir si l'on a \(\alpha>\beta\) ou \(\alpha<\beta\); de plus, on peut aisément définir, au moyen de ces deux sections, les quatre sections auxquelles doivent correspondre la somme, la différence, le produit, le quotient des deux nombres \(\alpha\), \(\beta\). Par là sont définies sans aucune obscurité les quatre opérations fondamentales de l'Arithmétique pour deux nombres réels quelconques, et l'on peut \emph{démontrer} réellement des propositions telles, par exemple, que l'égalité \(\sqrt{2}.\sqrt{3}=\sqrt{6}\), ce qui n'a pas encore été fait, que je sache, dans le sens rigoureux du mot. \NPar 5° Les nombres irrationnels ainsi définis forment, réunis aux nombres rationnels, un domaine \(\mathfrak{R}\) sans lacunes et \emph{continu}; toute section de ce domaine \(\mathfrak{R}\) sera produite par un nombre déterminé du même domaine; il est impossible de classer encore de nouveaux nombres dans ce domaine \(\mathfrak{R}\).}.

\NFolio{F76}{285}Ce problème est essentiellement simplifié par les réflexions suivantes. Comme une telle propriété caractéristique \(A\) sert à définir, non un nombre idéal lui-même, mais seulement la divisibilité des nombres contenus dans \(\mathfrak{o}\) par un nombre idéal, on est conduit naturellement à considérer l'ensemble \(\mathfrak{a}\) de \emph{tous} ces nombres \(\alpha\) du domaine \(\mathfrak{o}\) qui sont divisibles par un nombre idéal déterminé; j'appellerai dès maintenant, pour abréger, un tel système \(\mathfrak{a}\) un \emph{idéal}, de sorte que, à tout nombre idéal déterminé, correspond un \emph{idéal} déterminé \(\mathfrak{a}\). Maintenant comme, réciproquement, la propriété \(A\), c'est-à-dire la divisibilité d'un nombre \(\alpha\) par le nombre idéal, consiste uniquement en ce que \(\alpha\) appartient à l'idéal correspondant \(\mathfrak{a}\), on pourra, au lieu des propriétés \(A\), \(B\), \(C\), \(\ldots\), par lesquelles a été définie l'introduction des nombres idéaux, considérer les idéaux correspondants \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), pour établir leur caractère commun et exclusif. En ayant égard actuellement à ce que l'introduction des nombres idéaux n'a pas d'autre but que de ramener les lois de la divisibilité dans le domaine numérique \(\mathfrak{o}\) à une complète conformité avec la théorie des nombres rationnels, il est évidemment nécessaire que les nombres réellement existants dans \(\mathfrak{o}\), et qui toutefois se présentent en première ligne comme facteurs de nombres composés, ne soient considérés que comme un cas particulier des nombres idéaux; si donc \(\mu\) est un nombre déterminé de \(\mathfrak{o}\), le système \(\mathfrak{a}\) de tous les nombres \(\alpha=\mu\omega\) du domaine \(\mathfrak{o}\) divisibles par \(\mu\) aura également le caractère essentiel d'un idéal, et il sera appelé un \emph{idéal principal}; ce système évidemment n'est pas altéré, quand on remplace \(\mu\) par \(\varepsilon\mu\), \(\varepsilon\) désignant une unité quelconque renfermée dans \(\mathfrak{o}\). Maintenant, de la notion de nombre entier établie plus haut résultent immédiatement les deux théorèmes élémentaires suivants sur la divisibilité:

1° Si les deux nombres entiers \(\alpha=\mu\omega\), \(\alpha'=\mu\omega'\) sont divisibles par le nombre entier \(\mu\), leur somme \(\alpha+\alpha'=\mu(\omega+\omega')\) et leur différence \NFolio{F76}{286}\(\alpha-\alpha'=\mu(\omega-\omega')\) seront aussi divisibles par \(\mu\), puisque la somme \(\omega+\omega'\) et la différence \(\omega-\omega'\) de deux nombres entiers \(\omega\), \(\omega'\) sont elles-mêmes aussi des nombres entiers.

2° Si \(\alpha=\mu\omega\) est divisible par \(\mu\), tout nombre \(\alpha\omega'=\mu(\omega\omega')\), divisible par \(\alpha\), sera aussi divisible par \(\mu\), puisque tout produit \(\omega\omega'\) de deux nombres entiers \(\omega\), \(\omega'\) est aussi lui-même un nombre entier.

Si l'on applique ces théorèmes, vrais pour tous les nombres entiers, aux nombres \(\omega\) de notre domaine numérique \(\mathfrak{o}\), en désignant par \(\mu\) un de ces nombres déterminés, et par \(\mathfrak{a}\) l'idéal principal qui lui correspond, on obtiendra les deux propriétés fondamentales suivantes d'un tel système numérique \(\mathfrak{a}\):

I. \emph{Les sommes et les différences de deux nombres quelconques du système \(\mathfrak{a}\) sont toujours des nombres du même système \(\mathfrak{a}\).}

II. \emph{Tout produit d'un nombre du système \(\mathfrak{a}\) par un nombre du système \(\mathfrak{a}\)\Sic{d028} est un nombre du système \(\mathfrak{a}\).}

Maintenant, comme nous poursuivons le but de ramener généralement, par l'introduction des nombres idéaux et d'un mode de langage correspondant, les lois de la divisibilité dans le domaine numérique \(\mathfrak{o}\) à une complète conformité avec celles qui règnent dans le domaine des nombres entiers rationnels, il s'ensuit que les définitions des nombres idéaux et de la divisibilité par ces nombres devront s'énoncer de telle manière que les deux théorèmes élémentaires ci-dessus, 1° et 2°, continuent à subsister lors même que \(\mu\) ne serait pas un nombre existant, mais un nombre idéal, et par suite les deux propriétés I et II appartiendront non-seulement aux idéaux principaux, mais aussi à \emph{tous} les idéaux. Nous avons donc trouvé par là un caractère \emph{commun} à tous les idéaux; à tout nombre existant ou idéal correspond un idéal complétement déterminé \(\mathfrak{a}\), jouissant toujours des deux propriétés I et II.

Mais un fait de la plus haute importance, et dont je n'ai pu démontrer rigoureusement la vérité qu'à la suite de nombreux et vains efforts et après avoir surmonté de grandes difficultés, c'est que, réciproquement, tout système \(\mathfrak{a}\) qui jouit des propriétés I et II est aussi un idéal, c'est-à-dire que \(\mathfrak{a}\) forme l'ensemble de tous les nombres \(\alpha\) du domaine \(\mathfrak{o}\) qui sont divisibles par un nombre existant déterminé, ou par un nombre idéal, indispensable pour compléter la théorie. Les deux propriétés I et II sont donc non-seulement les conditions nécessaires, mais encore les conditions suffisantes \NFolio{F76}{287}pour qu'un système numérique \(\mathfrak{a}\) soit un idéal; toute autre condition à laquelle on voudrait assujettir les systèmes numériques \(\mathfrak{a}\), si elle n'était pas une simple conséquence des propriétés I et II, rendrait impossible l'explication complète de tous les phénomènes de la divisibilité dans le domaine \(\mathfrak{o}\).

Cette constatation m'a conduit naturellement à fonder toute la théorie des nombres du domaine \(\mathfrak{o}\) sur cette définition simple, entièrement délivrée de toute obscurité et de l'admission des nombres idéaux\Fn{Il est naturellement permis, quoique ce ne soit aucunement nécessaire, de faire correspondre à tout \emph{idéal} tel que \(\mathfrak{a}\) un \emph{nombre idéal} qui l'engendre, si ce n'est pas un idéal principal.}:

\emph{Tout système \(\mathfrak{a}\) de nombres entiers du corps \(\Omega\), qui possède les propriétés I et II, est dit} \textsc{un idéal de ce corps}.

La divisibilité d'un nombre \(\alpha\) par un nombre \(\mu\) consiste en ce que \(\alpha\) est un nombre \(\mu\omega\) de l'idéal principal, qui correspond au nombre \(\mu\) et peut être convenablement désigné par \(\mathfrak{o}(\mu)\) ou \(\mathfrak{o}\mu\); et de la propriété II ou du théorème 2°, il résulte qu'en même temps tous les nombres de l'idéal principal \(\mathfrak{o}\alpha\) sont aussi des nombres de l'idéal principal \(\mathfrak{o}\mu\). Réciproquement, il est évident que \(\alpha\) est certainement divisible par \(\mu\), quand tous les nombres de l'idéal \(\mathfrak{o}\alpha\), et par suite aussi \(\alpha\) lui-même, sont contenus dans l'idéal \(\mathfrak{o}\mu\). De là on est conduit à établir la notion suivante de la \emph{divisibilité}, non-seulement pour les idéaux principaux, mais encore pour tous les idéaux:

\emph{Un idéal \(\mathfrak{a}\) est dit} divisible \emph{par un idéal \(\mathfrak{b}\), ou un multiple de \(\mathfrak{b}\), et \(\mathfrak{b}\) un diviseur de \(\mathfrak{a}\), lorsque tous les nombres de l'idéal \(\mathfrak{a}\) sont en même temps contenus dans \(\mathfrak{b}\). Un idéal \(\mathfrak{p}\), différent de \(\mathfrak{o}\), qui n'a aucun diviseur autre que \(\mathfrak{o}\) et \(\mathfrak{p}\), est dit un} idéal premier\FnAgain.

De cette divisibilité des idéaux, \emph{qui comprend évidemment celle des nombres}, il faut d'abord bien séparer la notion suivante de la \emph{multiplication} et des \emph{produits} de deux idéaux:

\emph{Si \(\alpha\) parcourt tous les nombres d'un idéal \(\mathfrak{a}\), et \(\beta\) tous les nombres d'un idéal \(\mathfrak{b}\), tous les produits de la forme \(\alpha\beta\) et toutes les sommes de ces produits formeront un idéal qui s'appellera le produit des idéaux \(\mathfrak{a}\), \(\mathfrak{b}\), et que l'on désignera par \(\mathfrak{a}\mathfrak{b}\)}\Fn{En même temps le nombre idéal correspondant à l'idéal \(\mathfrak{a}\mathfrak{b}\) s'appellerait \emph{divisible} par le nombre idéal correspondant à l'idéal \(\mathfrak{b}\); à un idéal premier correspondrait nn\Sic{d029} nombre idéal \emph{premier}.}.

Or on voit immédiatement, il est vrai, que le produit \(\mathfrak{a}\mathfrak{b}\) est divisible \NFolio{F76}{288}aussi bien par \(\mathfrak{a}\) que par \(\mathfrak{b}\); mais l'établissement complet de la liaison entre les deux notions de la divisibilité et de la multiplication des idéaux réussit seulement après que l'on a vaincu des difficultés caractéristiques, profondément attachées à la nature du sujet; cette liaison s'exprime essentiellement par les deux théorèmes suivants:

\emph{Si l'idéal \(\mathfrak{c}\) est divisible par l'idéal \(\mathfrak{a}\), il existera toujours un idéal \(\mathfrak{b}\), et un seul, tel que le produit \(\mathfrak{a}\mathfrak{b}\) soit identique avec \(\mathfrak{c}\).}

\emph{Tout idéal différent de \(\mathfrak{o}\) ou est un idéal premier, ou peut être représenté, et cela d'une seule manière, sous forme d'un produit d'idéaux tous premiers.}

Dans le présent Mémoire, je me borne à démontrer ces résultats avec une entière rigueur et par voie synthétique. En cela consiste le \emph{fondement} propre de la théorie complète des idéaux et des formes décomposables, laquelle offre aux mathématiciens un champ inépuisable de recherches. De tous les développements ultérieurs, pour lesquels je dois renvoyer à l'exposition faite dans les \emph{Vorlesungen über Zahlentheorie} de Dirichlet et à quelques Mémoires qui paraîtront plus tard, je n'ai inséré dans le Mémoire actuel que le partage des idéaux en \emph{classes}, et la démonstration que le nombre de ces \emph{classes d'idéaux} (ou des classes de formes correspondantes) est fini. La première Section contient seulement les propositions indispensables pour le but présent, extraites d'une théorie auxiliaire, importante aussi pour d'autres recherches, et dont je publierai ailleurs l'exposition complète. La seconde Section, qui a pour but d'éclaircir sur des exemples numériques complétement déterminés les notions générales qui devront être introduites plus tard, pourrait être entièrement supprimée; mais je l'ai conservée parce qu'elle peut être utile pour faciliter l'intelligence des Sections suivantes, où l'on trouvera la théorie des nombres entiers d'un corps fini quelconque développée jusqu'au point indiqué ci-dessus. Pour cela, il suffit d'emprunter seulement les premiers éléments à la théorie générale des corps, théorie dont le développement ultérieur conduirait aisément aux principes algébriques inventés par Galois, lesquels servent à leur tour de base aux recherches plus approfondies dans la théorie des idéaux.

\NFolio{F77a}{17}\Head{\SecMark{F76-h283}{I. THÉORÈMES AUXILIAIRES DE LA THÉORIE DES MODULES}I.}
\Head{THÉORÈMES AUXILIAIRES DE LA THÉORIE DES MODULES.}
Ainsi qu'il ressort de l'\emph{Introduction}, nous aurons dans la suite à considérer très-souvent des systèmes de nombres qui se reproduisent par \emph{addition} et \emph{soustraction}; le développement des propriétés générales de pareils systèmes forme l'objet d'une théorie assez étendue, qui peut aussi être utilisée pour d'autres recherches, tandis que, pour notre but, les premiers éléments de cette théorie sont suffisants. Pour ne pas interrompre plus tard le cours de notre exposition, et en même temps pour faire apercevoir plus clairement la portée des divers concepts sur lesquels s'appuie notre théorie suivante des nombres algébriques entiers, il nous semble à propos d'établir préalablement un petit nombre de théorèmes très-simples, bien qu'ils ne puissent offrir un véritable intérêt que par leurs applications.

\NFolio{F77a}{18}\Head{\SecMark{F76-s1}{§ 1. –- Modules et leur divisibilité}§ 1. --- \emph{Modules et leur divisibilité.}}
1° Un système \(\mathfrak{a}\) de nombres réels ou complexes sera dit un \emph{module} quand toutes les sommes et les différences de ces nombres appartiendront à ce même système \(\mathfrak{a}\).

Si donc \(\alpha\) est un nombre déterminé du module \(\mathfrak{a}\), tous les nombres
\[\begin{aligned} &\alpha+\alpha=2\alpha,\quad 2\alpha+\alpha=3\alpha,\quad \ldots,\\ &\alpha-\alpha=0,\quad 0-\alpha=-\alpha,\quad -\alpha-\alpha=-2\alpha,\quad \ldots, \end{aligned}\]
et, par suite, tous les nombres de la forme \(x\alpha\) appartiendront aussi au module \(\mathfrak{a}\), \(x\) pouvant devenir égal à tous les nombres rationnels entiers, c'est-à-dire à tous les nombres
\[0,\quad \pm 1,\quad \pm 2,\quad \pm 3,\quad \ldots.\]
Un tel système de nombres \(x\alpha\) forme à lui seul un module, que nous désignerons par \([\alpha]\); si, par conséquent, un module contient un nombre \(\alpha\) différent de zéro, il contiendra aussi une infinité de nombres différents les uns des autres. Mais il est évident que le nombre zéro, contenu dans chaque module, forme aussi déjà à lui seul un module.

2° Un module \(\mathfrak{a}\) sera dit \emph{divisible} par le module \(\mathfrak{b}\) ou un \emph{multiple} de \(\mathfrak{b}\), et \(\mathfrak{b}\) un \emph{diviseur} de \(\mathfrak{a}\), quand tous les nombres du module \(\mathfrak{a}\) seront contenus aussi dans le module \(\mathfrak{b}\).

Le module zéro est donc un multiple commun de tous les modules; si, de plus, \(\alpha\) est un nombre déterminé d'un module \(\mathfrak{a}\), le module \([\alpha]\) sera divisible par \(\mathfrak{a}\). Il est, en outre, évident que tout module est divisible par lui-même, et que deux modules \(\mathfrak{a}\), \(\mathfrak{b}\), dont chacun est divisible par l'autre, sont identiques, ce que nous indiquerons toujours par \(\mathfrak{a}=\mathfrak{b}\). Si, de plus, chacun des modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) est divisible par celui qui le suit immédiatement, il est clair que chacun d'eux sera divisible par tous ceux qui le suivront.

3° Soient \(\mathfrak{a}\), \(\mathfrak{b}\) deux modules quelconques; le système \(\mathfrak{m}\) de tous les nombres qui appartiennent à la fois à ces deux modules sera lui-même un module; il sera dit le \emph{plus petit commun multiple} de \(\mathfrak{a}\), \(\mathfrak{b}\), parce que tout multiple commun de \(\mathfrak{a}\), \(\mathfrak{b}\) est divisible par \(\mathfrak{m}\).

Soient, en effet, \(\mu\), \(\mu'\) deux nombres quelconques du système \(\mathfrak{m}\), \NFolio{F77a}{19}et contenus par conséquent aussi bien dans \(\mathfrak{a}\) que dans \(\mathfrak{b}\); chacun des deux nombres \(\mu\pm\mu'\) appartiendra (d'après 1°) aussi bien au module \(\mathfrak{a}\) qu'au module \(\mathfrak{b}\), et partant aussi au système \(\mathfrak{m}\), d'où il s'ensuit que \(\mathfrak{m}\) est un module. Puisque tous les nombres de ce module \(\mathfrak{m}\) sont contenus dans \(\mathfrak{a}\) et aussi dans \(\mathfrak{b}\), \(\mathfrak{m}\) est un multiple commun de \(\mathfrak{a}\), \(\mathfrak{b}\). Si, de plus, le module \(\mathfrak{m}'\) est un multiple commun quelconque de \(\mathfrak{a}\), \(\mathfrak{b}\), et qu'ainsi \(\mathfrak{m}'\) se compose entièrement de nombres contenus à la fois dans \(\mathfrak{a}\) et dans \(\mathfrak{b}\), ces nombres (en vertu de la définition du système \(\mathfrak{m}\)) seront aussi contenus dans \(\mathfrak{m}\), c'est-à-dire que \(\mathfrak{m}'\) est divisible par \(\mathfrak{m}\).

4° Si \(\alpha\) devient successivement égal à tous les nombres d'un module \(\mathfrak{a}\), et de même \(\beta\) à tous les nombres d'un module \(\mathfrak{b}\), le système \(\mathfrak{d}\) de tous les nombres de la forme \(\alpha+\beta\) formera un module; ce module sera dit le \emph{plus grand commun diviseur} de \(\mathfrak{a}\), \(\mathfrak{b}\), parce que tout diviseur commun de \(\mathfrak{a}\), \(\mathfrak{b}\) est aussi un diviseur de \(\mathfrak{d}\).

En effet, deux nombres quelconques \(\delta\), \(\delta'\) du système \(\mathfrak{d}\) pouvant se mettre sous la forme \(\delta=\alpha+\beta\), \(\delta'=\alpha'+\beta'\), où \(\alpha\), \(\alpha'\) appartiennent au module \(\mathfrak{a}\), et \(\beta\), \(\beta'\) au module \(\mathfrak{b}\), on en tire
\[\delta\pm\delta'=(\alpha\pm\alpha')+(\beta\pm\beta');\]
et, puisque les nombres \(\alpha\pm\alpha'\) sont contenus dans \(\mathfrak{a}\) et les nombres \(\beta\pm\beta'\) dans \(\mathfrak{b}\), les nombres \(\delta\pm\delta'\) appartiendront également au système \(\mathfrak{d}\), c'est-à-dire que \(\mathfrak{d}\) est un module. Le nombre zéro étant contenu dans chaque module, tous les nombres \(\alpha=\alpha+0\) du module \(\mathfrak{a}\) et tous les nombres \(\beta=0+\beta\) du module \(\mathfrak{b}\) appartiennent au module \(\mathfrak{d}\), lequel est, par suite, un diviseur commun de \(\mathfrak{a}\) et \(\mathfrak{b}\). Si, de plus, le module \(\mathfrak{d}'\) est un diviseur commun quelconque de \(\mathfrak{a}\), \(\mathfrak{b}\), et qu'ainsi tous les nombres \(\alpha\) et tous les nombres \(\beta\) soient contenus dans \(\mathfrak{d}'\), alors (en vertu de 1°) tous les nombres \(\alpha+\beta\), c'est-à-dire tous les nombres du module \(\mathfrak{d}\), appartiendront aussi au module \(\mathfrak{d}'\); donc \(\mathfrak{d}\) est divisible par \(\mathfrak{d}'\).

Après avoir développé rigoureusement ces démonstrations, nous pourrons nous dispenser de faire voir comment les notions du plus petit commun multiple et du plus grand commun diviseur devront être entendues pour un nombre quelconque (même infini) de modules. Cependant il sera peut-être utile de justifier le mode d'expression choisi, par la remarque suivante: Si \(a\), \(b\) sont deux nombres rationnels entiers déterminés, \(m\) leur plus petit commun \NFolio{F77a}{20}multiple, et \(d\) leur plus grand commun diviseur, il résulte des premiers éléments de la théorie des nombres que \([m]\) sera le plus petit commun multiple, et \([d]\) le plus grand commun diviseur des deux modules \([a]\) et \([b]\). D'ailleurs on reconnaîtra bientôt que les propositions de la théorie des nombres qui se rapportent à ce cas peuvent se déduire réciproquement de la théorie des modules.

\Head{\SecMark{F76-s2}{§ 2. –- Congruences et classes de nombres}§ 2. --- \emph{Congruences et classes de nombres.}}
1° Soit \(\mathfrak{a}\) un module; deux nombres quelconques \(\omega\), \(\omega'\) seront dits \emph{congrus} ou \emph{incongrus} suivant \(\mathfrak{a}\), selon que leur différence \(\pm(\omega-\omega')\) sera contenue ou non dans \(\mathfrak{a}\). La \emph{congruence} des nombres \(\omega\), \(\omega'\) par rapport au module \(\mathfrak{a}\) sera indiquée par la notation
\[\omega\equiv\omega'\Mod{\mathfrak{a}}.\]
On tire de là immédiatement les propositions simples suivantes, dont nous pourrons nous dispenser de donner les démonstrations:

Si \(\omega\equiv\omega'\Mod{\mathfrak{a}}\), et \(\omega'\equiv\omega''\Mod{\mathfrak{a}}\), on aura aussi \(\omega\equiv\omega''\Mod{\mathfrak{a}}\).

Si \(\omega\equiv\omega'\Mod{\mathfrak{a}}\), et que \(x\) soit un nombre rationnel entier quelconque, on aura \(x\omega\equiv x\omega'\Mod{\mathfrak{a}}\).

Si \(\omega\equiv\omega'\Mod{\mathfrak{a}}\), et \(\omega''\equiv\omega'''\Mod{\mathfrak{a}}\), on aura aussi \(\omega\pm\omega''\equiv\omega'\pm\omega'''\Mod{\mathfrak{a}}\).

Si \(\omega\equiv\omega'\Mod{\mathfrak{a}}\), et que le module \(\mathfrak{d}\) soit un diviseur de \(\mathfrak{a}\), on aura aussi \(\omega\equiv\omega'\Mod{\mathfrak{d}}\).

Si \(\omega\equiv\omega'\Mod{\mathfrak{a}}\), et \(\omega\equiv\omega'\Mod{\mathfrak{b}}\), on aura aussi \(\omega\equiv\omega'\Mod{\mathfrak{m}}\), \(\mathfrak{m}\) étant le plus petit commun multiple de \(\mathfrak{a}\), \(\mathfrak{b}\).

2° Le premier des théorèmes précédents conduit à l'introduction de la notion d'une \emph{classe de nombres} relativement au module \(\mathfrak{a}\): nous entendrons par là l'ensemble de tous les nombres, et de ces nombres seulement qui sont congrus à un nombre déterminé et par suite aussi entre eux, suivant \(\mathfrak{a}\). Une telle classe suivant \(\mathfrak{a}\) est donc complétement déterminée quand on donne un seul des nombres qu'elle contient, et tout nombre peut être regardé comme \emph{représentant} d'une classe tout entière. Les nombres du module \(\mathfrak{a}\), par exemple, forment eux-mêmes une pareille classe, représentée par le nombre zéro.

Si maintenant \(\mathfrak{b}\) est un second module, on pourra toujours choisir \NFolio{F77a}{21}dans ce module un nombre fini ou infini de nombres,
\[\beta_1,\quad \beta_2,\quad \beta_3,\quad \ldots,\text{\Sic{d030}}\tag{\(\beta_1\)}\]
de telle manière que tout nombre contenu dans \(\mathfrak{b}\) soit congru suivant le module \(\mathfrak{a}\) à un de ces nombres, et à un seul. Un tel système de nombres \(\beta_r\) du module \(\mathfrak{b}\), qui sont tous incongrus par rapport à \(\mathfrak{a}\), mais qui représentent aussi toutes les classes qui ont des nombres communs avec \(\mathfrak{b}\), je le nommerai \emph{un système complet de représentants du module \(\mathfrak{b}\) suivant le module \(\mathfrak{a}\)}, et le nombre de ces nombres \(\beta_r\) ou des classes qu'ils représentent, lorsqu'il est fini, sera désigné par \((\mathfrak{b},\mathfrak{a})\); si, au contraire, le nombre des représentants \(\beta_r\) est infini, il convient alors d'attribuer au symbole \((\mathfrak{b},\mathfrak{a})\) la valeur zéro. L'examen plus approfondi d'un tel système de représentants \((\beta_r)\) conduit maintenant au théorème suivant:

3° Soient \(\mathfrak{a}\), \(\mathfrak{b}\) deux modules quelconques, \(\mathfrak{m}\) leur plus petit commun multiple, \(\mathfrak{d}\) leur plus grand commun diviseur; tout système complet de représentants du module \(\mathfrak{b}\) par rapport à \(\mathfrak{a}\) sera en même temps un système complet de représentants du module \(\mathfrak{b}\) par rapport à \(\mathfrak{m}\), ainsi que du module \(\mathfrak{d}\) par rapport à \(\mathfrak{a}\), et par suite on aura
\[(\mathfrak{b},\mathfrak{a})=(\mathfrak{b},\mathfrak{m})=(\mathfrak{d},\mathfrak{a}).\]

Il est d'abord évident que deux nombres quelconques \(\beta\), \(\beta'\) du module \(\mathfrak{b}\), congrus suivant \(\mathfrak{a}\), sont congrus suivant \(\mathfrak{m}\), puisque \(\beta-\beta'\) est contenu aussi bien dans \(\mathfrak{a}\) que dans \(\mathfrak{b}\), et, par suite, aussi dans \(\mathfrak{m}\). Maintenant, comme tout nombre \(\beta\) du module \(\mathfrak{b}\) est congru avec un des représentants \(\beta_r\) suivant \(\mathfrak{a}\) et par suite aussi suivant \(\mathfrak{m}\), et que deux quelconques de ces représentants \(\beta_r\), différents entre eux, sont incongrus suivant \(\mathfrak{a}\) et par suite aussi suivant \(\mathfrak{m}\), ces nombres \(\beta_r\) appartenant au module \(\mathfrak{b}\) formeront un système complet de représentants du module \(\mathfrak{b}\) suivant \(\mathfrak{m}\). On démontrera absolument de même la seconde partie: les mêmes nombres \(\beta_r\), puisque \(\mathfrak{b}\) est divisible par \(\mathfrak{d}\), sont contenus dans \(\mathfrak{d}\), et, d'après l'hypothèse, incongrus suivant \(\mathfrak{a}\); et, comme tout nombre \(\delta\) contenu dans \(\mathfrak{d}\) est de la forme \(\alpha+\beta\), \(\alpha\) étant contenu dans \(\mathfrak{a}\) et \(\beta\) dans \(\mathfrak{b}\), on aura
\[\delta=\alpha+\beta\equiv\beta\Mod{\mathfrak{a}};\]
et, comme \(\beta\) et par suite aussi \(\delta\) sont congrus à l'un des nombres \(\beta_r\) suivant \(\mathfrak{a}\), les nombres \(\beta_r\) formeront un système complet de représentants du module \(\mathfrak{d}\) suivant \(\mathfrak{a}\).

\Right{C. Q. F. D.}
\NFolio{F77a}{22}Si \(\mathfrak{b}\) est divisible par \(\mathfrak{a}\), on aura \((\mathfrak{b},\mathfrak{a})=1\), puisque tous les nombres contenus dans \(\mathfrak{b}\) sont \(\equiv 0\Mod{\mathfrak{a}}\); réciproquement, si \((\mathfrak{b},\mathfrak{a})=1\), \(\mathfrak{b}\) sera divisible par \(\mathfrak{a}\), puisque tous les nombres contenus dans \(\mathfrak{b}\) sont congrus entre eux et par suite \(\equiv 0\Mod{\mathfrak{a}}\); on a évidemment en même temps \(\mathfrak{m}=\mathfrak{b}\), \(\mathfrak{d}=\mathfrak{a}\).

4° Si \(\mathfrak{b}\) est un diviseur de \(\mathfrak{a}\) et en même temps un multiple de \(\mathfrak{c}\), si de plus \(\beta_r\) devient successivement égal à tous les représentants de \(\mathfrak{b}\) suivant \(\mathfrak{a}\), et de même \(\gamma_s\) égal à tous les représentants de \(\mathfrak{c}\) suivant \(\mathfrak{b}\), tous les nombres \(\beta_r+\gamma_s\) formeront alors un système complet de représentants du module \(\mathfrak{c}\) suivant \(\mathfrak{a}\), et par suite on aura
\[(\mathfrak{c},\mathfrak{a})=(\mathfrak{c},\mathfrak{b})(\mathfrak{b},\mathfrak{a}).\]

Car, \emph{en premier lieu}, tous ces nombres \(\beta_r+\gamma_s\) appartiennent au module \(\mathfrak{c}\), puisque \(\beta_r\) est contenu dans \(\mathfrak{b}\) et par suite aussi dans \(\mathfrak{c}\), et que \(\gamma_s\) est également contenu dans \(\mathfrak{c}\). \emph{En second lieu}, ils sont tous incongrus suivant \(\mathfrak{a}\); si l'on désigne, en effet, par \(\beta'\), \(\beta''\) des valeurs particulières de \(\beta_r\), et par \(\gamma'\), \(\gamma''\) des valeurs particulières de \(\gamma_s\), alors de l'hypothèse \(\beta'+\gamma'\equiv\beta''+\gamma''\Mod{\mathfrak{a}}\), puisque \(\mathfrak{a}\) est divisible par \(\mathfrak{b}\) et que \(\beta'\equiv\beta''\equiv 0\Mod{\mathfrak{b}}\), il s'ensuivrait d'abord que \(\gamma'\equiv\gamma''\Mod{\mathfrak{b}}\); mais, comme \(\gamma'\), \(\gamma''\) sont des termes particuliers de la série de nombres parcourue par \(\gamma_s\), et que deux quelconques de ces nombres différents entre eux sont en même temps incongrus suivant \(\mathfrak{b}\), il faudra que l'on ait \(\gamma'=\gamma''\), et par conséquent la supposition précédente se changera en \(\beta'\equiv\beta''\Mod{\mathfrak{a}}\); maintenant, comme \(\beta'\), \(\beta''\) sont pareillement des termes particuliers de la série de nombres parcourue par \(\beta_r\), et que deux quelconques de ces nombres différents entre eux sont en même temps incongrus suivant \(\mathfrak{a}\), il faudra que l'on ait \(\beta'=\beta''\), ce qui démontre l'assertion ci-dessus. \emph{En troisième lieu}, il faut faire voir que tout nombre \(\gamma\) contenu dans \(\mathfrak{c}\) est congru à l'un des nombres \(\beta_r+\gamma_s\) suivant \(\mathfrak{a}\); en effet, chaque nombre \(\gamma\) étant congru à l'un des nombres \(\gamma_s\) suivant \(\mathfrak{b}\), on peut poser \(\gamma=\beta+\gamma_s\), \(\beta\) désignant un nombre du module \(\mathfrak{b}\); de plus, chacun de ces nombres \(\beta\) étant congru à l'un des nombres \(\beta_r\) suivant \(\mathfrak{a}\), on peut poser \(\beta=\alpha+\beta_r\), \(\alpha\) désignant un nombre du module \(\mathfrak{a}\); on aura donc
\[\gamma=\beta+\gamma_s=\alpha+\beta_r+\gamma_s\equiv\beta_r+\gamma_s\Mod{\mathfrak{a}}.\]

\Right{C. Q. F. D.}
5° Soient \(\mathfrak{m}\) le plus petit commun multiple, \(\mathfrak{d}\) le plus grand commun \NFolio{F77a}{23}diviseur des deux modules \(\mathfrak{a}\), \(\mathfrak{b}\), et soient \(\varrho\), \(\sigma\) deux nombres donnés; le système des deux congruences
\[\omega\equiv\varrho\Mod{\mathfrak{a}},\quad \omega\equiv\sigma\Mod{\mathfrak{b}}\]
aura toujours une racine commune, lorsqu'on aura, et dans ce cas seulement,
\[\varrho\equiv\sigma\Mod{\mathfrak{d}},\]
et tous les nombres \(\omega\) formeront une classe déterminée de nombres suivant le module \(\mathfrak{m}\).

S'il existe, en effet, un nombre \(\omega\) satisfaisant aux deux congruences, les nombres \(\omega-\varrho\), \(\omega-\sigma\) seront contenus respectivement dans \(\mathfrak{a}\), \(\mathfrak{b}\), et partant contenus tous les deux dans \(\mathfrak{d}\), et par conséquent leur différence \(\varrho-\sigma\) sera contenue également dans \(\mathfrak{d}\), c'est-à-dire que la condition indiquée \(\varrho\equiv\sigma\Mod{\mathfrak{d}}\) est nécessaire; réciproquement, si elle est remplie, il existera (en vertu de la définition de \(\mathfrak{d}\) dans le \Go{de-F76-s1}{§ 1}, 4°) un nombre \(\alpha\) dans \(\mathfrak{a}\) et un nombre \(\beta\) dans \(\mathfrak{b}\), dont la somme \(\alpha+\beta=\varrho-\sigma\), et par suite le nombre \(\omega=\varrho-\alpha=\sigma+\beta\) satisfera aux deux congruences; donc la condition indiquée est aussi suffisante. Si, de plus, \(\omega'\) est un nombre quelconque remplissant les mêmes conditions que \(\omega\), alors \(\omega'-\omega\) sera contenu aussi bien dans \(\mathfrak{a}\) que dans \(\mathfrak{b}\), et par suite aussi dans \(\mathfrak{m}\), c'est-à-dire qu'on aura \(\omega'\equiv\omega\Mod{\mathfrak{m}}\), et réciproquement, tout nombre \(\omega'\) de la classe représentée par \(\omega\) suivant \(\mathfrak{m}\) satisfera aux deux congruences.

\Right{C. Q. F. D.}
\Head{\SecMark{F76-s3}{§ 3. –- Modules finis}§ 3. --- \emph{Modules finis.}}
1° Soient \(\beta_1\), \(\beta_2\), \(\beta_3\), \(\ldots\), \(\beta_n\) des nombres déterminés; tous les nombres de la forme
\[\beta=y_1\beta_1+y_2\beta_2+y_3\beta_3+\ldots+y_n\beta_n,\]
\(y_1\), \(y_2\), \(y_3\), \(\ldots\), \(y_n\) désignant des nombres rationnels entiers arbitraires, constituent évidemment un module, que nous appellerons un module \emph{fini}, et que nous désignerons par \([\beta_1,\penalty300 \beta_2,\penalty300 \beta_3,\penalty300 \ldots,\penalty300 \beta_n]\); le complexe des constantes \(\beta_1\), \(\beta_2\), \(\beta_3\), \(\ldots\), \(\beta_n\) sera dit la \emph{base} du module.

Ce module \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_n]\) est évidemment le plus grand commun \NFolio{F77a}{24}diviseur des \(n\) modules finis \([\beta_1]\), \([\beta_2]\), \(\ldots\), \([\beta_n]\); il serait facile de faire voir que tout multiple d'un module fini est également un module fini; mais je me bornerai ici à démontrer le théorème fondamental suivant, dont on fera plus tard des applications importantes.

2° Si tous les nombres d'un module fini \(\mathfrak{b}=[\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_n]\) peuvent, en les multipliant par des nombres rationnels différents de zéro, être transformés en des nombres d'un module \(\mathfrak{a}\), le plus petit commun multiple \(\mathfrak{m}\) de \(\mathfrak{a}\), \(\mathfrak{b}\) sera un module fini, et l'on pourra choisir un système de \(\frac{1}{2}(n+1)n\) nombres rationnels entiers \(a\), tel que les \(n\) nombres
\[\begin{array}{l} \mu_1=a_1'\beta_1,\\ \mu_2=a_1''\beta_1+a_2''\beta_2,\\ \mu_3=a_1'''\beta_1+a_2'''\beta_2+a_3'''\beta_3,\\ \hdotsfor{1},\\ \mu_n=a_1^{(n)}\beta_1+a_2^{(n)}\beta_2+a_3^{(n)}\beta_3+\ldots+a_n^{(n)}\beta_n \end{array}\]
forment une base de \(\mathfrak{m}\), et que l'on ait en même temps
\[(\mathfrak{b},\mathfrak{a})=(\mathfrak{b},\mathfrak{m})=a_1'a_2''a_3'''\ldots a_n^{(n)}.\]

Par hypothèse, il existe \(n\) fractions, différentes de zéro,
\[\frac{s_1}{t_1},\quad \frac{s_2}{t_2},\quad \frac{s_3}{t_3},\quad \ldots,\quad \frac{s_n}{t_n},\]
dont les numérateurs et les dénominateurs sont des nombres rationnels entiers, tels que les \(n\) produits
\[\frac{s_1}{t_1}\beta_1,\quad \frac{s_2}{t_2}\beta_2,\quad \frac{s_3}{t_3}\beta_3,\quad \ldots,\quad \frac{s_n}{t_n}\beta_n\]
appartiennent au module \(\mathfrak{a}\); maintenant, puisque des nombres quelconques d'un module \(\mathfrak{a}\), lorsqu'on les multiplie par des nombres rationnels entiers \(t_1\), \(t_2\), \(t_3\), \(\ldots\), \(t_n\), se changent toujours en des nombres du même module \(\mathfrak{a}\) (\Go{de-F76-s1}{§ 1}, 1°), pareillement les produits \(s_1\beta_1\), \(s_2\beta_2\), \(s_3\beta_3\), \(\ldots\), \(s_n\beta_n\), et de même, en désignant par \(s\) la valeur absolue du produit \(s_1s_2s_3\ldots s_n\), les nombres \(s\beta_1\), \(s\beta_2\), \(s\beta_3\), \(\ldots\), \(s\beta_n\), par suite aussi tous les produits \(s\beta\) appartiendront au module \(\mathfrak{a}\), \(\beta\) désignant un nombre arbitraire quelconque du module \(\mathfrak{b}\).

\NFolio{F77a}{25}Soit maintenant \(\nu\) un indice déterminé, de la suite \(1\), \(2\), \(\ldots\), \(n\); parmi les nombres du module \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_n]\)\Sic{d031} divisible par \(\mathfrak{b}\), désignons par
\[\mu_\nu'=y_1\beta_1+y_2\beta_2+\ldots+y_\nu\beta_\nu\]
tous ceux qui, comme, par exemple, \(s\beta_\nu\), appartiennent en même temps au module \(\mathfrak{a}\) et par suite aussi au module \(\mathfrak{b}\)\Sic{d032}; parmi ces nombres \(\mu_\nu'\), il doit y avoir au moins un nombre
\[\mu_\nu=a_1^{(\nu)}\beta_1+a_2^{(\nu)}\beta_2+\ldots+a_\nu^{(\nu)}\beta_\nu,\]
dans lequel \(y\)\Sic{d033} prend sa \emph{plus petite} valeur \emph{positive} \(a_\nu^{(\nu)}\). On peut alors faire voir que, dans \emph{tous} les nombres \(\mu_\nu'\), le coefficient \(y_\nu\) est divisible par \(a_\nu^{(\nu)}\); car, puisqu'on peut toujours poser
\[y_\nu=x_\nu a_\nu^{(\nu)}+y_\nu',\]
\(x_\nu\) et \(y_\nu'\) désignant des nombres rationnels entiers, dont le dernier satisfait à la condition\Fn{C'est là-dessus que repose la théorie de la divisibilité des nombres rationnels entiers.}
\[0\leqq y_\nu'<a_\nu^{(\nu)},\]
alors, si l'on pose
\[y_1'=y_1-x_\nu a_1^{(\nu)},\quad y_2'=y_2-x_\nu a_2^{(\nu)},\quad \ldots,\quad y_{\nu-1}'=y_{\nu-1}-x_\nu a_{\nu-1}^{(\nu)},\]
le nombre
\[\mu_\nu'-x_\nu\mu_\nu=y_1'\beta_1+y_2'\beta_2+\ldots+y_{\nu-1}'\beta_{\nu-1}+y_\nu'\beta_\nu\]
appartiendra à la fois au module \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_\nu]\), et aussi au module \(\mathfrak{m}\), parce que \(\mu_\nu'\) et \(\mu_\nu\) sont contenus dans \(\mathfrak{m}\). Mais, puisque (d'après la définition de \(\mu_\nu\)) dans aucun de ces nombres le coefficient de \(\beta_\nu\) n'est moindre que \(a_\nu^{(\nu)}\) et en même temps positif, il faut que l'on ait \(y_\nu'=0\), et partant que \(y_\nu=x_\nu a_\nu^{(\nu)}\) soit divisible par \(a_\nu^{(\nu)}\), ce qu'il s'agissait de montrer; en même temps,
\[\mu_\nu'-x_\nu\mu_\nu=\mu_{\nu-1}'\]
devient un nombre contenu dans \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_{\nu-1}]\) et dans \(\mathfrak{m}\), ou devient égal à zéro, au cas où \(\nu=1\).

\NFolio{F77a}{26}On déduit de là facilement que les \(n\) nombres \(\mu_\nu\), que l'on obtient en posant successivement \(\nu=n\), \(n-1\), \(\ldots\), \(2\), \(1\), jouissent des propriétés énoncées dans le théorème à démontrer; car tout nombre \(\mu\) du module \(\mathfrak{m}\), c'est-à-dire tout nombre \(\mu_n'\) contenu à la fois dans \(\mathfrak{a}\) et dans \(\mathfrak{b}=[\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_n]\), est de la forme
\[\mu=\mu_{n-1}'+x_n\mu_n,\]
où \(x_n\) désigne un nombre rationnel entier, et \(\mu_{n-1}'\) un nombre appartenant aux deux modules \(\mathfrak{a}\) et \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_{n-1}]\), et par suite aussi au module \(\mathfrak{m}\); tout nombre \(\mu_{n-1}'\) de cette nature est de la forme
\[\mu_{n-1}'=\mu_{n-2}'+x_{n-1}\mu_{n-1},\]
où \(x_{n-1}\) désigne un nombre rationnel entier, et \(\mu_{n-2}'\) un nombre appartenant aux deux modules \(\mathfrak{a}\) et \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_{n-2}]\), et ainsi de suite; enfin tout nombre \(\mu_1'\), appartenant aux deux modules \(\mathfrak{a}\) et \([\beta_1]\) est de la forme
\[\mu_1'=x_1\mu_1,\]
où \(x_1\) désigne un nombre rationnel entier. Il est donc démontré que tout nombre \(\mu\) du module \(\mathfrak{m}\) peut être représenté sous la forme
\[\mu=x_1\mu_1+x_2\mu_2+\ldots+x_n\mu_n,\]
\(x_1\), \(x_2\), \(\ldots\), \(x_n\) étant des nombres rationnels entiers; et comme, réciproquement, tout système choisi arbitrairement de nombres rationnels entiers \(x_1\), \(x_2\), \(\ldots\), \(x_n\) produit certainement un nombre \(\mu\) appartenant au module \(\mathfrak{m}\), puisque \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_n\) sont eux-mêmes contenus dans \(\mathfrak{m}\), ces \(n\) nombres \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_n\) formeront une base du module \(\mathfrak{m}\).

Pour démontrer enfin la dernière partie du théorème, nous allons considérer tous les nombres
\[\beta'=z_1'\beta_1+z_2'\beta_2+\ldots+z_n'\beta_n\]
du module \(\mathfrak{b}\), dans lesquels les nombres rationnels entiers \(z_1'\), \(z_2'\), \(\ldots\), \(z_n'\) remplissent les \(n\) conditions
\[0\leqq z_\nu'<a_\nu^{(\nu)},\]
et nous démontrerons que ces nombres \(\beta'\), dont le nombre est évidemment égal à \(a_1'a_2''\ldots a_n^{(n)}\), forment un système complet de représentants \NFolio{F77a}{27}du module \(\mathfrak{b}\) suivant \(\mathfrak{m}\) (ou \(\mathfrak{a}\)). En effet, \emph{premièrement}, tous ces nombres \(\beta'\) appartenant au module \(\mathfrak{b}\) sont incongrus suivant \(\mathfrak{m}\); car soit
\[z_1'\beta_1+\ldots+z_n'\beta_n\equiv z_1''\beta_1+\ldots+z_n''\beta_n\Mod{\mathfrak{a}},\]
les nombres \(z_1''\), \(z_2''\), \(\ldots\), \(z_n''\) remplissant les \(n\) mêmes conditions que les nombres \(z_1'\), \(z_2'\), \(\ldots\), \(z_n'\); si les \(n\) différences
\[z_n'-z_n'',\quad z_{n-1}'-z_{n-1}'',\quad \ldots,\quad z_2'-z_2'',\quad z_1'-z_1''\]
ne s'annulent pas toutes, soit \(z_\nu'-z_\nu''\) la première d'entre elles qui ait une valeur différente de zéro, valeur que, à cause de la symétrie, nous supposerons positive, et qui en outre est \(<a_\nu^{(\nu)}\), puisque les deux nombres \(z_\nu'\) et \(z_\nu''\) sont \(>a_\nu^{(\nu)}\)\Sic{d035}; alors la différence
\[(z_1'-z_1'')\beta_1+\ldots+(z_\nu'-z_\nu'')\beta_\nu\]
serait évidemment un nombre \(\mu_\nu'\), contenu dans \(\mathfrak{a}\) et dans \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_n]\)\Sic{d034}, et dans lequel le coefficient de \(\beta_\nu\) serait positif et \(<a_\nu^{(\nu)}\), ce qui est contraire à la définition du nombre \(\mu_\nu\); donc deux systèmes différents quelconques de \(n\) nombres \(z_1'\), \(z_2'\), \(\ldots\), \(z_n'\), qui satisfont aux conditions ci-dessus, produisent aussi deux nombres \(\beta'\) du module \(\mathfrak{b}\), incongrus suivant \(\mathfrak{a}\). \emph{En second lieu}, il est aisé de voir que tout nombre arbitraire
\[\beta=z_1\beta_1+z_2\beta_2+\ldots+z_n\beta_n\]
du module \(\mathfrak{b}\) est congru suivant \(\mathfrak{a}\) (ou \(\mathfrak{m}\)) à l'un de ces nombres \(\beta'\); car, si \(z_1\), \(z_2\), \(\ldots\), \(z_n\) sont donnés, il est clair que l'on pourra choisir successivement les \(n\) nombres rationnels entiers
\[x_n,\quad x_{n-1},\quad \ldots,\quad x_2,\quad x_1,\]
de manière que les \(n\) nombres
\[\begin{array}{l} z_n'=z_n+a_n^{(n)}x_n,\\ z_{n-1}'=z_{n-1}+a_{n-1}^{(n)}x_n+a_{n-1}^{(n-1)}x_{n-1},\\ \hdotsfor{1},\\ z_2'=z_2+a_2^{(n)}x_n+a_2^{(n-1)}x_{n-1}+\ldots+a_2''x_2,\\ z_1'=z_1+a_1^{(n)}x_n+a_1^{(n-1)}x_{n-1}+\ldots+a_1''x_2+a_1'x_1 \end{array}\]
remplissent les \(n\) conditions ci-dessus \(0\leqq z_\nu'<a_\nu^{(\nu)}\); si l'on pose \NFolio{F77a}{28}maintenant
\[\beta'=z_1'\beta_1+z_2'\beta_2+\ldots+z_n'\beta_n,\]
on aura
\[\beta'=\beta+x_1\mu_1+x_2\mu_2+\ldots+x_n\mu_n,\]
et partant \(\beta\equiv\beta'\Mod{\mathfrak{m}}\).

\Right{C. Q. F. D.}
\Head{\SecMark{F76-s4}{§ 4. –- Systèmes irréductibles}§ 4. --- \emph{Systèmes irréductibles.}}
1° Un système de \(n\) nombres \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) sera dit un \emph{système irréductible}, et ces nombres seront dits \emph{indépendants} entre eux, quand la somme
\[\alpha=x_1\alpha_1+x_2\alpha_2+\ldots+x_n\alpha_n,\]
pour tout système de nombres rationnels entiers (ou fractionnaires) \(x_1\), \(x_2\), \(\ldots\), \(x_n\), qui ne seront pas tous nuls, prendra une valeur différente de zéro; alors deux systèmes différents quelconques de nombres rationnels \(x_1\), \(x_2\), \(\ldots\), \(x_n\) produiront évidemment aussi deux sommes \(\alpha\) inégales. Dans le cas contraire, c'est-à-dire quand il existe un système de nombres rationnels \(x_1\), \(x_2\), \(\ldots\), \(x_n\), qui ne s'annulent pas tous et pour lesquels la somme \(\alpha\) devient égale à zéro, le système des nombres \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) sera dit \emph{réductible}, et ces nombres eux-mêmes seront \emph{dépendants} entre eux. Si l'on veut conserver encore cette terminologie pour le cas de \(n=1\), un nombre unique formera évidemment un système réductible ou un système irréductible, suivant qu'il sera égal à zéro ou non. De la définition précédente découlent aisément les théorèmes suivants, dont le nombre pourrait être extraordinairement accru, sur les \emph{déterminants} de nombres rationnels.

2° Si les \(n\) nombres \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) sont indépendants entre eux, les \(n\) nombres
\[\begin{array}{l} \alpha_1'=c_1'\alpha_1+c_2'\alpha_2+\ldots+c_n'\alpha_n,\\ \alpha_2'=c_1''\alpha_1+c_2''\alpha_2+\ldots+c_n''\alpha_n,\\ \hdotsfor{1},\\ \alpha_n'=c_1^{(n)}\alpha_1+c_2^{(n)}\alpha_2+\ldots+c_n^{(n)}\alpha_n, \end{array}\]
les \(n^2\) coefficients \(c\) désignant des nombres rationnels entiers ou fractionnaires, formeront un système irréductible ou réductible, \NFolio{F77a}{29}suivant que le déterminant
\[C=\sum\pm c_1'c_2''\ldots c_n^{(n)}\]
sera ou non différent de zéro.

Car, si \(x_1\), \(x_2\), \(\ldots\), \(x_n\) désignent des nombres rationnels arbitraires, ne s'annulant pas tous, la somme
\[x_1\alpha_1'+x_2\alpha_2'+\ldots+x_n\alpha_n'=\alpha',\]
puisque \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) sont indépendants entre eux, ne pourra s'annuler que si l'on a à la fois
\[\begin{array}{l} c_1'x_1+c_1''x_2+\ldots+c_1^{(n)}x_n=0,\\ c_2'x_1+c_2''x_2+\ldots+c_2^{(n)}x_n=0,\\ \hdotsfor{1},\\ c_n'x_1+c_n''x_2+\ldots+c_n^{(n)}x_n=0, \end{array}\]
ce qui est impossible lorsque \(C\) a une valeur différente de zéro, et par suite, dans ce cas, les nombres \(\alpha_1'\), \(\alpha_2'\), \(\ldots\), \(\alpha_n'\) sont indépendants entre eux. Mais, si l'on a \(C=0\), il existera toujours un système de nombres rationnels \(x_1\), \(x_2\), \(\ldots\), \(x_n\) qui satisferont aux équations précédentes, sans toutefois être tous nuls; cela se voit immédiatement, lorsque tous les \(n^2\) coefficients \(c\) s'annulent; s'il n'en est pas ainsi, alors, parmi ceux des déterminants mineurs de \(C\) qui ne s'annulent pas, il y en aura un, par exemple le déterminant
\[\sum\pm c_1'c_2''\ldots c_r^{(r)},\]
qui sera du degré \emph{le plus élevé} \(r<n\), de sorte que tous les déterminants mineurs de degré plus élevé s'annulent; dans ce cas, comme on sait, les \(n-r\) dernières des équations ci-dessus seront des conséquences identiques des \(r\) précédentes, et l'on pourra donner à celles-ci la forme
\[\begin{array}{l} x_1=p_{r+1}'x_{r+1}+\ldots+p_n'x_n,\\ \hdotsfor{1},\\ x_r=p_{r+1}^{(r)}x_{r+1}+\ldots+p_n^{(r)}x_n, \end{array}\]
où les \(r(n-r)\) coefficients \(p\) sont des nombres rationnels; en attribuant maintenant aux quantités \(x_{r+1}\), \(\ldots\), \(x_n\), au nombre de \(n-r\geqq 1\), des valeurs rationnelles arbitraires, pourvu seulement qu'elles ne soient pas toutes nulles, les quantités \(x_1\), \(\ldots\), \(x_r\) prendront \NFolio{F77a}{30}également des valeurs rationnelles, et l'on aura par suite un système de \(n\) nombres rationnels \(x_1\), \(x_2\), \(\ldots\), \(x_n\), qui ne s'annuleront pas tous, et pour lesquels la somme \(\alpha'\) sera égale à zéro; donc, dans ce cas, les \(n\) nombres \(\alpha_1'\), \(\alpha_2'\), \(\ldots\), \(\alpha_n'\) seront dépendants entre eux.

\Right{C. Q. F. D.}
3° Si les \(n\) nombres indépendants entre eux \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\), d'une part, et d'autre part les \(n\) nombres \(\alpha_1'\), \(\alpha_2'\), \(\ldots\), \(\alpha_n'\) forment les uns et les autres une base d'un seul et même module \(\mathfrak{a}\), on aura alors
\[\alpha_\nu'=c_1^{(\nu)}\alpha_1+c_2^{(\nu)}\alpha_2+\ldots+c_n^{(\nu)}\alpha_n,\]
où les \(n^2\) coefficients \(c\) désignent des nombres rationnels entiers, dont le déterminant \(=\pm 1\), et par suite les nombres \(\alpha_1'\), \(\alpha_2'\), \(\ldots\), \(\alpha_n'\) seront aussi indépendants entre eux.

En effet, puisque les nombres \(\alpha_\nu'\) sont contenus dans le module \(\mathfrak{a}=[\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_n]\), il existera dans tous les cas \(n\) équations de la forme précédente, dans lesquelles les coefficients \(c\) seront des nombres rationnels entiers. Puisque réciproquement les \(n\) nombres \(\alpha_\nu\) sont contenus dans le module \(\mathfrak{a}=[\alpha_1',\penalty300 \alpha_2',\penalty300 \ldots,\penalty300 \alpha_n']\), il existera aussi \(n\) équations de la forme
\[\alpha_\nu=e_1^{(\nu)}\alpha_1'+e_2^{(\nu)}\alpha_2'+\ldots+e_n^{(\nu)}\alpha_n',\]
à coefficients \(e\) pareillement rationnels et entiers. En y substituant les \(n\) premières équations pour les \(n\) nombres \(\alpha_\nu'\), et considérant que les \(n\) nombres \(\alpha_\nu\) forment un système irréductible, il s'ensuit que la somme
\[e_1^{(\nu)}c_{\nu'}'+e_2^{(\nu)}c_{\nu'}''+\ldots+e_n^{(\nu)}c_{\nu'}^{(n)}=1\text{ ou }=0,\]
selon que les indices \(\nu\), \(\nu'\) seront égaux ou inégaux. Donc le produit de déterminants
\[\sum\pm c_1'c_2''\ldots c_n^{(n)}.\sum\pm e_1'e_2''\ldots e_n^{(n)}=1,\]
et par suite, puisque les deux facteurs sont des nombres rationnels entiers,
\[\sum\pm c_1'c_2''\ldots c_n^{(n)}=\sum e_1'e_2''\ldots e_n^{(n)}=\pm 1.\text{\Sic{d036}}\]

\Right{C. Q. F. D.}
Réciproquement, il est clair que \([\alpha_1',\penalty300 \alpha_2',\penalty300 \ldots,\penalty300 \alpha_n']=[\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_n]\), \NFolio{F77a}{31}quand il existe \(n\) équations de la forme
\[\alpha_\nu'=c_1^{(\nu)}\alpha_1+\ldots+c_n^{(\nu)}\alpha_n,\]
où les coefficients \(c\) sont des nombres rationnels entiers, dont le déterminant \(=\pm 1\).

4° Si les \(n\) nombres indépendants entre eux \(\beta_1\), \(\ldots\), \(\beta_n\) forment la base d'un module \(\mathfrak{b}\), et que de ces nombres dépendent les \(n\) nombres \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) de la base d'un module \(\mathfrak{a}\), au moyen de \(n\) équations de la forme
\[\alpha_\nu=b_1^{(\nu)}\beta_1+\ldots+b_n^{(\nu)}\beta_n,\]
les coefficients \(b\) désignant des nombres rationnels entiers, dont le déterminant \(B\) est différent de zéro, le nombre des classes sera
\[(\mathfrak{b},\mathfrak{a})=\pm B.\]

En effet, puisque chacun des nombres \(\beta_1\), \(\ldots\), \(\beta_n\), et par suite tout nombre \(\beta\) du module \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_n]\) peut, en le multipliant par le nombre rationnel \(B\) différent de zéro, être changé en un nombre du module \(\mathfrak{a}\), qui est divisible par \(\mathfrak{b}\), et qui par suite aussi est le plus petit commun multiple de \(\mathfrak{a}\) et \(\mathfrak{b}\), \(\mathfrak{a}\) possédera (d'après le \Go{de-F76-s3}{§ 3}, 2°) \(n\) nombres de base de la forme
\[\alpha_\nu'=a_1^{(\nu)}\beta_1+a_2^{(\nu)}\beta_2+\ldots+a_\nu^{(\nu)}\beta_\nu,\]
où les coefficients \(a\) sont des nombres rationnels entiers et choisis, de telle manière que l'on ait
\[(\mathfrak{b},\mathfrak{a})=a_1'a_2''\ldots a_n^{(n)}=\sum\pm a_1'a_2''\ldots a_n^{(n)}.\]
Comme, de plus, les \(n\) nombres \(\alpha_1\), \(\ldots\), \(\alpha_n\) forment également une base du module \(\mathfrak{a}\), et que (d'après 2°) chacun de ces deux systèmes de \(n\) nombres est irréductible, puisqu'on a supposé que le système \(\beta_1\), \(\ldots\), \(\beta_n\) l'était, on aura alors (d'après 3°) \(n\) équations de la forme
\[\alpha_\nu'=c_1^{(\nu)}\alpha_1+\ldots+c_n^{(\nu)}\alpha_n,\]
ayant des coefficients rationnels entiers \(c\), dont le déterminant
\[\sum\pm c_1'c_2''\ldots c_n^{(n)}=\pm 1.\]
En y substituant, à la place des nombres \(\alpha_1\), \(\ldots\), \(\alpha_n\), leurs expressions ci-dessus au moyen des \(n\) nombres indépendants entre eux \NFolio{F77a}{32}\(\beta_1\), \(\ldots\), \(\beta_n\), on voit, par la comparaison avec les expressions précédentes des nombres \(\alpha_\nu'\) au moyen des mêmes nombres \(\beta_1\), \(\ldots\), \(\beta_n\), que
\[a_{\nu'}^{(\nu)}=c_1^{(\nu)}b_{\nu'}'+c_2^{(\nu)}b_{\nu'}''+\ldots+c_n^{(\nu)}b_{\nu'}^{(n)},\]
et par suite
\[\sum\pm a_1'\ldots a_n^{(n)}=\sum\pm c_1'\ldots c_n^{(n)}.\sum\pm b_1'\ldots b_n^{(n)};\]
on a donc bien \((\mathfrak{b},\mathfrak{a})=\pm B\).

\Right{C. Q. F. D.}
Ce théorème important peut aisément (et de la manière la plus simple au moyen du théorème suivant) s'étendre au cas plus général où les coefficients \(b\) sont des nombres rationnels \emph{fractionnaires}; on obtient ainsi ce théorème
\[(\mathfrak{b},\mathfrak{a})=\pm B(\mathfrak{a},\mathfrak{b}),\]
et chacun des deux nombres de classes \((\mathfrak{a},\mathfrak{b})\) et \((\mathfrak{b},\mathfrak{a})\) peut se déterminer d'après une règle simple, au moyen du déterminant \(B\) et de tous ses déterminants mineurs.

5° Si, parmi les \(m\) nombres \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_m\), qui forment une base du module \(\mathfrak{a}\), il n'y en a que \(n\) qui soient indépendants entre eux, il existera une base du même module \(\mathfrak{a}\) composée de \(n\) nombres indépendants entre eux \(\alpha_1'\), \(\alpha_2'\), \(\ldots\), \(\alpha_n'\).

L'hypothèse de ce théorème sera évidemment toujours vérifiée, quand tous les \(m\) nombres \(\alpha_1\), \(\ldots\), \(\alpha_m\) seront représentés au moyen de \(n\) nombres indépendants entre eux \(\omega_1\), \(\ldots\), \(\omega_n\), sous la forme
\[\alpha_\mu=r_1^{(\mu)}\omega_1+r_2^{(\mu)}\omega_2+\ldots+r_n^{(\mu)}\omega_n,\]
le système de coefficients
\[\left\{\begin{array}{llll} r_1', & r_2', & \ldots, & r_n',\\ r_1'', & r_2'', & \ldots, & r_n'',\\ \ldots & \ldots & \ldots, & \ldots,\\ r_1^{(m)}, & r_2^{(m)}, & \ldots, & r_n^{(m)} \end{array}\right.\tag{\(r\)}\]
se composant uniquement de nombres rationnels, et l'un au moins des déterminants partiels \(R\) du degré \(n\), que l'on peut former avec ce système et qui sont au nombre de
\[\frac{m(m-1)\ldots(m-n+1)}{1.2\ldots n},\] \NFolio{F77a}{33}ayant une valeur différente de zéro, puisque sans cela \(n\) quelconques des \(m\) nombres \(\alpha_\mu\) seraient dépendants entre eux. Réciproquement, il résulte de l'hypothèse du théorème que les \(m\) nombres \(\alpha_\mu\) pourront toujours être représentés au moyen de \(n\) nombres \(\omega_\nu\) indépendants entre eux; car, si l'on choisit pour ces derniers, par exemple, les \(n\) nombres, parmi les \(m\) nombres \(\alpha_\mu\) qui forment réellement un système irréductible, alors, puisque les \(n+1\) nombres \(\alpha_\mu\), \(\omega_1\), \(\ldots\), \(\omega_n\) sont dépendants entre eux, il existera, pour chaque indice \(\mu\), une équation correspondante, de la forme
\[x_0\alpha_\mu+x_1\omega_1+x_2\omega_2+\ldots+x_n\omega_n=0,\]
dont les coefficients \(x\) sont rationnels et ne s'évanouissent pas tous; comme, de plus, les nombres \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) sont indépendants entre eux, \(x_0\) devra différer de zéro, et par suite \(\alpha_\mu\) pourra être représenté de la manière indiquée, au moyen des \(n\) nombres \(\omega_\nu\); comme enfin parmi les \(m\) nombres \(\alpha_\mu\) se trouvent aussi les \(n\) nombres \(\omega_\nu\), l'un au moins des déterminants \(R\) sera différent de zéro.

Je vais partir, en conséquence, de l'hypothèse que les \(m\) nombres \(\alpha_\mu\) sont représentés de la manière indiquée au moyen de \(n\) nombres \(\omega_\nu\) indépendants entre eux, et je vais démontrer que, de quelque manière que l'on choisisse ces nombres \(\omega_\nu\), il existera toujours \(n\) nombres \(\alpha_\nu'\) de la forme
\[\alpha_\nu'=c_1^{(\nu)}\omega_1+c_2^{(\nu)}\omega_2+\ldots+c_\nu^{(\nu)}\omega_\nu,\]
à coefficients rationnels \(c\), qui formeront une base du même module \(\mathfrak{a}=[\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_m]\). Pour cela, je remarque d'abord qu'évidemment on peut toujours choisir un nombre rationnel, entier et positif \(k\), de telle manière que tous les \(mn\) produits \(kr_\nu^{(\mu)}\) deviennent des nombres entiers; si l'on pose maintenant
\[\omega_1=k\beta_1,\quad \omega_2=k\beta_2,\quad \ldots,\quad \omega_n=k\beta_n,\]
et que l'on exprime les nombres \(\alpha_\mu\) au moyen des nombres \(\beta_\nu\), il en résultera que le module \(\mathfrak{a}=[\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_m]\) est divisible par le module \(\mathfrak{b}=[\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_n]\), et par suite qu'il est le plus petit commun multiple de \(\mathfrak{a}\), \(\mathfrak{b}\). Comme, de plus, les \(n\) nombres \(\beta_\nu\), étant multipliés par \(k\), se changent dans les \(n\) nombres \(\omega_\nu\), et que ceux-ci, étant multipliés par un déterminant \(R\) différent de zéro, se changent \NFolio{F77a}{34}en des nombres de la forme
\[x_1\alpha_1+x_2\alpha_2+\ldots+x_m\alpha_m,\]
les coefficients \(x\) désignant des nombres rationnels entiers ou fractionnaires, il est clair que tout nombre \(\beta\) du module \(\mathfrak{b}\), multiplié par un nombre rationnel différent de zéro, peut se changer lui-même en un nombre du module \(\mathfrak{a}\), et il résulte de là (d'après le \Go{de-F76-s3}{§ 3}, 2°) que le plus petit commun multiple \(\mathfrak{a}\) des deux modules \(\mathfrak{a}\), \(\mathfrak{b}\) possède une base composée de \(n\) nombres de la forme
\[\alpha_\nu'=a_1^{(\nu)}\beta_1+a_2^{(\nu)}\beta_2+\ldots+a_\nu^{(\nu)}\beta_\nu,\]
les coefficients \(a\) désignant des nombres rationnels entiers, et le produit \(a_1'a_2''\ldots a_n^{(n)}\) étant différent de zéro. Si l'on y exprime de nouveau les \(n\) nombres \(\beta_\nu\) au moyen des \(n\) nombres \(\omega_\nu\), on en conclut la vérité de l'assertion ci-dessus, ce qui démontre en même temps le théorème.

6° A la démonstration précédente j'ajouterai encore les remarques suivantes. Comme les \(m\) nombres \(\alpha_\mu\) forment, aussi bien que les \(n\) nombres \(\alpha_\nu'\), une base du même module \(\mathfrak{a}\), il existera \(m\) équations de la forme
\[\alpha_\mu=p_1^{(\mu)}\alpha_1'+p_2^{(\mu)}\alpha_2'+\ldots+p_n^{(\mu)}\alpha_n',\]
et \(n\) équations de la forme
\[\alpha_\nu'=q_\nu'\alpha_1+q_\nu''\alpha_2+\ldots+q_\nu^{(m)}\alpha_m,\]
où les \(2mn\) coefficients \(p\) et \(q\) sont tous des nombres rationnels \emph{entiers}; en substituant les premières expressions dans les secondes, et considérant que les \(n\) nombres \(\alpha_\nu'\) sont indépendants entre eux, on en déduit que la somme
\[q_\nu'p_{\nu'}'+q_\nu''p_{\nu'}''+\ldots+q_\nu^{(m)}p_{\nu'}^{(m)}=1\text{ ou }=0,\]
suivant que les deux indices \(\nu\), \(\nu'\), contenus dans la série \(1\), \(2\), \(\ldots\), \(n\), sont égaux ou inégaux. En désignant donc par \(P\) respectivement tous les déterminants partiels du \(n^{\text{ième}}\) degré formés avec le système de coefficients \((p)\), et par \(Q\) les déterminants correspondants formés de la même manière avec le système de coefficients \((q)\), on sait que la somme
\[\sum PQ,\] \NFolio{F77a}{35}étendue à toutes les combinaisons différentes de \(n\) indices supérieurs, est égale à l'unité, et, par suite, tous les déterminants \(P\) n'ont point de commun diviseur; et réciproquement, cette propriété des déterminants \(P\) est essentielle pour que les \(n\) nombres \(\alpha_\nu'\), aussi bien que les \(m\) nombres
\[\alpha_\mu=p_1^{(\mu)}\alpha_1'+\ldots+p_n^{(\mu)}\alpha_n',\]
forment des bases du même module \(\mathfrak{a}\).

Un système de coefficients, tel que \((p)\), n'est évidemment qu'un cas particulier du système de coefficients précédent \((r)\). Maintenant, les \(n\) nombres \(\alpha_\nu'\) pouvant également se représenter sous la forme
\[\alpha_\nu'=e_1^{(\nu)}\omega_1+e_2^{(\nu)}\omega_2+\ldots+e_n^{(\nu)}\omega_n,\]
à \(n^2\) coefficients rationnels \(e\), dont le déterminant
\[E=\sum\pm e_1'e_2''\ldots e_n^{(n)}\]
est différent de zéro, il vient
\[r_\nu^{(\mu)}=p_1^{(\mu)}e_\nu'+p_2^{(\mu)}e_\nu''+\ldots+p_n^{(\mu)}e_\nu^{(n)},\]
et, par suite, deux déterminants correspondants quelconques \(R\), \(P\), formés avec les systèmes de coefficients \((r)\), \((p)\), ont entre eux la relation
\[R=PE.\]

Le problème de trouver, au moyen d'un système donné \((r)\), tous les systèmes \((p)\) correspondants peut se résoudre de la manière la plus compréhensive et la plus élégante par la généralisation d'une méthode appliquée par Gauss\Fn{\emph{Disquisitiones arithmeticæ}, art. 234, 236, 279.} dans des cas spéciaux, et dans laquelle on utilise les relations identiques qui ont lieu entre les déterminants partiels; cependant cela nous conduirait ici beaucoup trop loin, et je me contenterai d'avoir démontré l'\emph{existence} d'un tel système \((p)\), duquel, comme on le voit immédiatement (d'après 3°), on peut tirer tous les autres systèmes \((p)\) par la composition avec tous les systèmes possibles de \(n^2\) nombres rationnels entiers dont le déterminant \(=\pm 1\).

Dans la pratique, c'est-à-dire dans tous les cas où l'on donne \NFolio{F77a}{36}numériquement les coefficients \(r\), que l'on peut, sans diminuer la généralité, supposer être des nombres \emph{entiers}, on arrivera au but, de la manière la plus prompte, par un enchaînement de transformations élémentaires, en s'appuyant sur cette proposition évidente, qu'un module \([\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_m]\) n'est pas altéré quand on remplace, par exemple, le nombre \(\alpha_1\) par \(\alpha_1+x\alpha_2\), \(x\) étant un nombre rationnel entier quelconque. Les déterminants partiels \(R^0\), correspondants à toutes les combinaisons de \(n\) nombres de la nouvelle base
\[\alpha_1^0=\alpha_1+x\alpha_2,\quad \alpha_2^0=\alpha_2,\quad \alpha_3^0=\alpha_3,\quad \ldots,\quad \alpha_m^0=\alpha_m,\]
et au nouveau système de coefficients \((r^0)\), coïncideront en partie avec les déterminants \(R\) correspondants à l'ancienne base
\[\alpha_1=\alpha_1^0-x\alpha_2^0,\quad \alpha_2=\alpha_2^0,\quad \alpha_3=\alpha_3^0,\quad \ldots,\quad \alpha_m=\alpha_m^0;\]
ils seront en partie de la forme \(R_1^0=R_1+xR_2\), et de là on déduit facilement que le plus grand commun diviseur \(E\) des déterminants \(R\) est en même temps celui des déterminants \(R^0\); donc les déterminants \(R^0\) ne peuvent pas non plus s'annuler tous à la fois. De ces transformations de la base du module \(\mathfrak{a}\), on fera maintenant l'usage suivant:

Les \(m\) coefficients \(r_n^{(\mu)}\) du nombre \(\omega_n\) ne peuvent pas s'annuler tous, car alors tous les déterminants \(R\) seraient nuls. Si maintenant \emph{deux} au moins de ces coefficients, par exemple \(r_n'\) et \(r_n''\), sont différents de zéro, et si l'on a, en valeur absolue, \(r_n'\geqq r_n''\), on pourra choisir le nombre rationnel entier \(x\) de manière que l'on ait, en valeur absolue, \(r_n'+xr_n''<r_n''\)\Fn{C'est encore ici le même principe qui sert de fondement à la théorie des nombres rationnels entiers.}; on obtient alors, par la transformation élémentaire ci-dessus, une nouvelle base, dans laquelle tous les \(m\) coefficients \(r_n^{(\mu)}\), à l'exception du premier \(r_n'\), sont restés invariables, et ce coefficient unique est remplacé par un autre de \emph{moindre} valeur. Par une répétition successive de ce procédé, on arrivera donc nécessairement à une base, dans laquelle tous les \(m\) coefficients de \(\omega_n\), à l'exception d'un seul, seront nuls. Désignons le nombre de la base, dans lequel entre ce coefficient \(a_n^{(n)}\) différent \NFolio{F77a}{37}de zéro, par
\[\alpha_n'=a_1^{(n)}\omega_1+a_2^{(n)}\omega_2+\ldots+a_n^{(n)}\omega_n,\]
et conservons-le invariable dans toutes les transformations suivantes de la base. Les déterminants partiels correspondants à la base actuelle ou s'évanouissent, ou sont de la forme \(Sa_n^{(n)}\), \(S\) étant un déterminant partiel du \((n-1)^{\text{ième}}\) degré qui correspond à une combinaison arbitraire de \(n-1\) des \(m-1\) nombres de la base autres que \(\alpha_n'\), et qui est formé avec les \((n-1)^2\) coefficients correspondants de \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_{n-1}\). Les déterminants \(S\) ne pouvant pas s'annuler tous, on procédera maintenant, avec ces \(m-1\) nombres de la base actuelle, par rapport à \(\omega_{n-1}\), comme on l'a fait tout à l'heure avec les \(m\) nombres \(\alpha_\mu\) de la base primitive, par rapport à \(\omega_n\), et, si l'on continue toujours ces transformations, on finira par obtenir une base de \(\mathfrak{a}\), composée de \(n\) nombres \(\alpha_1'\), \(\alpha_2'\), \(\ldots\), \(\alpha_{n-1}'\), \(\alpha_n'\), de la forme
\[\alpha_\nu'=a_1^{(\nu)}\omega_1+a_2^{(\nu)}\omega_2+\ldots+a_\nu^{(\nu)}\omega_\nu,\]
et de \(m-n=s\) nombres \(\alpha_1''\), \(\alpha_2''\), \(\ldots\), \(\alpha_s''\), qui s'annuleront tous, et par suite pourront être supprimés; les \(n\) coefficients \(a_\nu^{(\nu)}\) différents de zéro pourront être choisis positifs, puisque \(\alpha_\nu'\) peut être remplacé, sans altération du module, par \(-\alpha_\nu'\), et leur produit \(a_1'a_2''\ldots a_n^{(n)}\) est évidemment le plus grand commun diviseur \(E\) de tous les déterminants partiels \(R\).

Par là nous obtenons une seconde démonstration de l'important théorème (5°), et il est évident en même temps que, par la composition des transformations successives et par leur inversion, on trouve aussi bien le système de coefficients \((p)\) qu'un système de coefficients \((q)\). En effet, on obtient d'abord de cette manière \(m\) équations de la forme
\[\alpha_\mu=\sum^{\nu}p_\nu^{(\mu)}\alpha_\nu'+\sum^{\sigma}h_\sigma^{(\mu)}\alpha_\sigma'',\]
ou, les \(s\) nombres \(\alpha_\sigma''\) étant nuls,
\[\alpha_\mu=\sum^{\nu}p_\nu^{(\mu)}\alpha_\nu';\]
et, comme le déterminant de chacune des substitutions ou transformations \NFolio{F77a}{38}est égal à \(1\), alors le déterminant du \(m^{\text{ième}}\) degré
\[\begin{vmatrix} p_1' & \ldots & p_n', & h_1' & \ldots & h_s'\\ \ldots & \ldots & \ldots, & \ldots & \ldots & \ldots\\ p_1^{(m)} & \ldots & p_n^{(m)}, & h_1^{(m)} & \ldots & h_s^{(m)} \end{vmatrix}=\sum PH=1,\]
les quantités \(H\) étant les déterminants du \(s^{\text{ième}}\) degré complémentaires des déterminants \(P\), et formés avec le système de coefficients \((h)\). Par inversion, on obtient le déterminant adjoint
\[\begin{vmatrix} q_1' & \ldots & q_n', & k_1' & \ldots & k_s'\\ \ldots & \ldots & \ldots & \ldots & \ldots & \ldots\\ q_1^{(m)} & \ldots & q_n^{(m)}, & k_1^{(m)} & \ldots & k_s^{(m)} \end{vmatrix}=\sum QK=1,\]
\(K\) désignant le déterminant complémentaire de \(Q\); et, si \(P\), \(Q\) sont deux déterminants correspondants, on a, comme on sait, \(H=Q\), \(K=P\); en même temps on obtient \(n\) équations de la forme
\[\alpha_\nu'=\sum^{\mu}q_\nu^{(\mu)}\alpha_\mu\]
et \(s\) équations de la forme
\[\alpha_\sigma''=\sum^{\mu}k_\nu^{(\mu)}\alpha_\mu=0.\text{\Sic{d037}}\]
Ces dernières équations expriment de nouveau sous une autre forme la supposition primitive, que \(n\) seulement des \(m\) nombres \(\alpha_\mu\) sont indépendants entre eux, et l'on aurait pu fonder toute cette étude sur un pareil système de \(s\) équations.

On peut généralement abréger le calcul lui-même, en opérant à la fois plusieurs transformations élémentaires. Soit, par exemple, \(m=4\), \(n=2\), d'où \(s=2\), et
\[\alpha_1=21\omega_1,\quad \alpha_2=7\omega_1+7\omega_2,\quad \alpha_3=9\omega_2-3\omega_2,\quad \alpha_4=8\omega_1+2\omega_2,\text{\Sic{d038}}\]
partant
\[\left\{\begin{array}{llll} r_1'=21, & r_1''=7, & r_1'''=9, & r_1^{\text{IV}}=8,\\ r_2'=0, & r_2''=7, & r_2'''=-3, & r_2^{\text{IV}}=2; \end{array}\right.\tag{\(r\)}\] \NFolio{F77a}{39}on obtient les six déterminants partiels
\[\left\{\begin{array}{lll} R_{1,2}=147, & R_{1,3}=-63, & R_{1,4}=42,\\ R_{3,4}=42, & R_{2,4}=-42, & R_{2,3}=-84, \end{array}\right.\tag{\(R\)}\]
où l'on a posé, pour abréger
\[r_1^{(\mu)}r_2^{(\mu')}-r_1^{(\mu')}r_2^{(\mu)}=R_{\mu,\mu'};\]
entre ces déterminants on a la relation identique
\[R_{1,2}R_{3,4}-R_{1,3}R_{2,4}+R_{1,4}R_{2,3}=0.\]
Comme maintenant \(\omega_2\) a dans \(\alpha_4\) le plus petit coefficient différent de zéro, on formera la nouvelle base
\[\begin{array}{ll} \beta_1=\alpha_1=21\omega_1, & \beta_2=\alpha_2-3\alpha_4=-17\omega_1+\omega_2,\\ \beta_3=\alpha_3+2\alpha_4=25\omega_1+\omega_2, & \beta_4=\alpha_4=8\omega_1+2\omega_2, \end{array}\]
d'où s'ensuit, inversement,
\[\alpha_1=\beta_1,\quad \alpha_2=\beta_2+3\beta_4,\quad \alpha_3=\beta_3-2\beta_4,\quad \alpha_4=\beta_4.\]
Maintenant, comme \(\omega_2\), par exemple, dans \(\beta_2\) a le plus petit coefficient \(1\) différent de zéro, on formera la troisième base
\[\begin{array}{ll} \gamma_1=\beta_1=21\omega_1, & \gamma_2=\beta_2=-17\omega_1+\omega_2,\\ \gamma_3=-\beta_2+\beta_3=42\omega_1, & \gamma_4=-2\beta_2+\beta_4=42\omega_1, \end{array}\]
d'où s'ensuit, inversement,
\[\beta_1=\gamma_1,\quad \beta_2=\gamma_2,\quad \beta_3=\gamma_2+\gamma_3,\quad \beta_4=2\gamma_2+\gamma_4.\]
Actuellement \(\gamma_2\) étant le seul nombre dans lequel \(\omega_2\) a un coefficient différent de zéro, et \(\gamma_1\) étant, parmi les trois autres nombres, celui dans lequel \(\omega_1\) a le plus petit coefficient \(21\), on formera la quatrième base
\[\begin{array}{ll} \delta_1=\gamma_1=21\omega_1, & \delta_2=\gamma_2=-17\omega_1+\omega_2,\\ \delta_3=-2\gamma_1+\gamma_3=0, & \delta_4=-2\gamma_1+\gamma_4=0, \end{array}\]
d'où l'on tire, inversement,
\[\gamma_1=\delta_1,\quad \gamma_2=\delta_2,\quad \gamma_3=2\delta_1+\delta_3,\quad \gamma_4=2\delta_1+\delta_4.\]
Comme \(\delta_3=\delta_4=0\), la transformation est terminée, et les substitutions \NFolio{F77a}{40}successives donnent
\[\begin{array}{rcrrrrcrr} \alpha_1&=&\delta_1&&&&=&\delta_1,&\\ \alpha_2&=&6\delta_1&+7\delta_2&&+3\delta_4&=&6\delta_1&+7\delta_2,\\ \alpha_3&=&-2\delta_1&-3\delta_2&+\delta_3&-2\delta_4&=&-2\delta_1&-3\delta_2,\\ \alpha_4&=&2\delta_1&+2\delta_2&&+\delta_4&=&2\delta_1&+2\delta_2, \end{array}\]
et inversement
\[\begin{array}{rcrrrrcl} \delta_1&=&\alpha_1&&&&=&21\omega_1,\\ \delta_2&=&&\alpha_2&&-3\alpha_4&=&-17\omega_1+\omega_2,\\ \delta_3&=&-2\alpha_1&-\alpha_2&+\alpha_3&+5\alpha_4&=&0,\\ \delta_4&=&-2\alpha_1&-2\alpha_2&&+7\alpha_4&=&0. \end{array}\]
Comme \(\delta_1\), \(\delta_2\), \(\delta_3\), \(\delta_4\) sont les quantités qui, dans la théorie générale, ont été désignées par \(\alpha_1'\), \(\alpha_2'\), \(\alpha_1''\), \(\alpha_2''\), on aura
\[\left\{\begin{array}{llll} p_1'=1, & p_1''=6, & p_1'''=-2, & p_1^{\text{IV}}=2,\\ p_2'=0, & p_2''=7, & p_2'''=-3, & p_2^{\text{IV}}=2; \end{array}\right.\tag{\(p\)}\]
on obtient donc, pour les déterminants proportionnels aux \(R\),
\[\left\{\begin{array}{lll} P_{1,2}=7, & P_{1,3}=-3, & P_{1,4}=2,\\ P_{3,4}=2, & P_{2,4}=-2, & P_{2,3}=-4; \end{array}\right.\tag{\(P\)}\]
on a de même
\[\left\{\begin{array}{llll} q_1=1, & q_1''=0, & q_1'''=0, & q_1^{\text{IV}}=0,\\ q_2'=0, & q_2''=1, & q_2'''=0, & q_2^{\text{IV}}=-3, \end{array}\right.\text{\Sic{d039}}\tag{\(q\)}\]
et
\[\left\{\begin{array}{lll} Q_{1,2}=1, & Q_{1,3}=0, & Q_{1,4}=-3,\\ Q_{3,4}=0, & Q_{2,4}=0, & Q_{2,3}=0. \end{array}\right.\tag{\(Q\)}\]
Ensuite, des systèmes de coefficients
\[\left\{\begin{array}{llll} h_1'=0, & h_1''=0, & h_1'''=1, & h_1^{\text{IV}}=0,\\ h_2'=0, & h_2''=3, & h_2'''=-2, & h_2^{\text{IV}}=1, \end{array}\right.\tag{\(h\)}\]
et
\[\left\{\begin{array}{llll} k_1'=-2, & k_1''=-1, & k_1'''=1, & k_1^{\text{IV}}=5,\\ k_2'=-2, & k_2''=-2, & k_2'''=0, & k_2^{\text{IV}}=7, \end{array}\right.\tag{\(k\)}\] \NFolio{F77a}{41}on tire les déterminants \(H_{\mu,\mu'}=Q_{\mu,\mu'}\) et \(K_{\mu,\mu'}=P_{\mu,\mu'}\), qui sont respectivement complémentaires de \(P_{\mu,\mu'}\) et \(Q_{\mu,\mu'}\),
\[\left\{\begin{array}{lll} H_{1,2}=h_1'''h_2^{\text{IV}}-h_1^{\text{IV}}h_2''', & H_{1,3}=h_1^{\text{IV}}h_2''-h_1''h_2^{\text{IV}}, & H_{1,4}=h_1''h_2'''-h_1'''h_2'',\\ H_{3,4}=h_1'h_2''-h_1''h_2', & H_{2,4}=h_1'''h_2'-h_1'h_2''', & H_{2,3}=h_1'h_2^{\text{IV}}-h_1^{\text{IV}}h_2', \end{array}\right.\tag{\(H\)}\]
\[\left\{\begin{array}{lll} K_{1,2}=k_1'''k_2^{\text{IV}}-k_1^{\text{IV}}k_2''', & K_{1,3}=k_1^{\text{IV}}k_2''-k_1''k_2^{\text{IV}}, & K_{1,4}=k_1''k_2'''-k_1'''k_2'',\\ K_{3,4}=k_1'k_2''-k_1''k_2', & K_{2,4}=k_1'''k_2'-k_1'k_2''', & K_{2,3}=k_2'k_2^{\text{IV}}-k_1^{\text{IV}}k_2', \end{array}\right.\text{\Sic{d040}}\tag{\(K\)}\]
et ainsi l'exemple se trouve complétement traité.

Pour conclure, je remarquerai que l'application au cas de \(n=1\) conduit au théorème fondamental sur le plus grand commun diviseur d'un nombre quelconque de nombres rationnels entiers, théorème sur lequel repose toute la théorie de divisibilité de ces nombres.

\ShortRule
Les recherches dans cette première Section ont été exposées sous la forme spéciale qui répond à notre but; mais il est clair qu'elles ne cessent en rien d'être vraies, quand les lettres grecques désignent, non plus des \emph{nombres}, mais des éléments quelconques, objets de l'étude que l'on poursuit, dont deux quelconques \(\alpha\), \(\beta\), par une opération commutative et uniformément inversible (composition), tenant la place de l'addition, produiront un élément déterminé \(\gamma=\alpha+\beta\) de la même espèce; les modules \(\mathfrak{a}\) se changent en \emph{groupes} d'éléments, dont les résultats (les \emph{composés}) appartiennent toujours au même groupe; les coefficients rationnels entiers indiquent combien de fois un élément contribue à la génération d'un autre.

\NFolio{F77b}{69}\Head{\SecMark{F76-h350}{II. LE GERME DE LA THÉORIE DES IDÉAUX}II.}
\Head{LE GERME DE LA THÉORIE DES IDÉAUX.}
Dans cette Section, je me propose, comme je l'ai déjà indiqué dans l'\emph{Introduction}, d'expliquer sur un exemple déterminé la nature du phénomène qui a conduit Kummer à la création des \emph{nombres idéaux}, et j'utiliserai le même exemple pour éclaircir le concept d'\emph{idéal} introduit par moi, et celui de la multiplication des idéaux.

\Head{\SecMark{F76-s5}{§ 5. –- Les nombres rationnels entiers}§ 5. --- \emph{Les nombres rationnels entiers.}}
La théorie des nombres s'occupe d'abord exclusivement du système des nombres rationnels entiers \(0\), \(\pm 1\), \(\pm 2\), \(\pm 3\), \(\ldots\), et il sera bon de remémorer ici en peu de mots les lois importantes qui régissent ce domaine. Avant tout, il faut rappeler que ces nombres se reproduisent par addition, soustraction et multiplication, c'est-à-dire que les sommes, les différences et les produits de deux nombres quelconques de ce domaine appartiennent au même domaine. La théorie de la \emph{divisibilité} considère de préférence la combinaison des nombres par multiplication; le nombre \(a\) est dit divisible par le nombre \(b\), lorsque \(a=bc\), \(c\) étant également un nombre rationnel entier. Le nombre \(0\) est divisible par un nombre quelconque; les deux unités \(\pm 1\) divisent tous les nombres, et elles sont les seuls nombres qui jouissent de cette propriété. Si \(a\) est divisible par \(b\), \(\pm a\) sera aussi divisible par \(\pm b\), et nous pourrons, par conséquent, nous restreindre à la considération des nombres positifs. Tout nombre positif, différent de l'unité, est ou un nombre \emph{premier}, c'est-à-dire un nombre divisible seulement par lui-même et par l'unité, ou un nombre \emph{composé}; dans ce dernier cas, on \NFolio{F77b}{70}pourra toujours le mettre sous la forme d'un produit de nombres premiers, et, ce qui est le plus important, on ne le pourra que d'une seule manière, c'est-à-dire que le système de tous les nombres premiers qui entrent comme facteurs dans ce produit est complétement déterminé, ainsi que le nombre de fois qu'un nombre premier désigné entre comme facteur. Cette propriété repose essentiellement sur ce théorème, qu'un produit de deux facteurs n'est divisible par un nombre premier que lorsque celui-ci divise au moins un des deux facteurs.

La manière la plus simple de démontrer ces propositions fondamentales de la théorie des nombres est fondée sur la considération du procédé enseigné déjà par Euclide, et qui sert à trouver le plus grand commun diviseur de deux nombres\Fn{\emph{Voir}, par exemple, les \emph{Vorlesungen über Zahlentheorie} de Dirichlet.}. Cette opération a, comme on sait, pour base l'application répétée de ce théorème, que, si \(m\) désigne un nombre positif, un nombre quelconque \(z\) pourra toujours être mis sous la forme \(qm+r\), \(q\) et \(r\) désignant aussi des nombres entiers, dont le second est \emph{moindre} que \(m\); car il résulte de là que l'opération devra s'arrêter après un nombre fini de divisions.

La notion de la \emph{congruence} des nombres a été introduite par Gauss\Fn{\emph{Disquisitiones arithmeticæ}, art. 1.}; deux nombres \(z\), \(z'\) sont dits \emph{congrus} par rapport au module \(m\), ce qu'on exprime par la notation
\[z\equiv z'\Mod{m},\]
lorsque la différence \(z-z'\) est divisible par \(m\); dans le cas contraire, \(z\) et \(z'\) sont dits \emph{incongrus} par rapport à \(m\). Si l'on range les nombres, pris deux à deux dans la même classe\Fn{Le mot \emph{classe} semble avoir été employé par Gauss pour la première fois dans ce sens à propos des nombres \emph{complexes}. (\emph{Theoria residuorum biquadraticorum}, II, art. 42.)} de nombres ou dans deux classes différentes suivant qu'ils sont congrus ou incongrus par rapport à \(m\), on conclut aisément du théorème rappelé plus haut que le nombre de ces classes est fini, et qu'il est égal à la valeur absolue du module \(m\). C'est ce qui résulte évidemment aussi des études de la Section précédente; car la définition de la \NFolio{F77b}{71}congruence établie dans la Section I contient celle de Gauss comme cas particulier. Le système \(\mathfrak{o}\) de tous les nombres entiers rationnels est identique avec le module fini \([1]\), et de même le système \(\mathfrak{m}\) de tous les nombres divisibles par \(m\) est identique avec \([m]\); la congruence de deux nombres par rapport au nombre \(m\) coïncide avec sa congruence par rapport au système \(\mathfrak{m}\); donc (d'après \Go{de-F76-s3}{§ 3}, 2°, ou \Go{de-F76-s4}{§ 4}, 4°), le nombre des classes est \(=(\mathfrak{o},\mathfrak{m})=\pm m\).

\Head{\SecMark{F76-s6}{§ 6. –- Les nombres complexes entiers de Gauss}§ 6. --- \emph{Les nombres complexes entiers de Gauss.}}
Le premier et le plus grand pas vers la généralisation de ces notions a été fait par Gauss, dans son second Mémoire sur les résidus biquadratiques, lorsqu'il les a transportées au domaine des nombres complexes entiers \(x+yi\), \(x\) et \(y\) désignant des nombres rationnels entiers quelconques, et \(i\) étant \(=\sqrt{-1}\), c'est-à-dire une racine de l'équation quadratique irréductible \(i^2+1=0\). Les nombres de ce domaine se reproduisent encore par addition, soustraction et multiplication, et l'on peut par conséquent définir pour ces nombres la notion de divisibilité de la même manière que pour les nombres rationnels. On peut établir très-simplement, comme Dirichlet l'a montré d'une manière très-élégante\Fn{\emph{Recherches sur les formes quadratiques à coefficients et à indéterminées complexes.} (\emph{Journal de Crelle}, t. 24.)}, que les propositions générales sur la composition des nombres au moyen de nombres premiers subsisteront encore dans ce nouveau domaine, en s'appuyant sur la remarque suivante. Si l'on entend par la \emph{norme} \(N(w)\) d'un nombre \(w=u+vi\), \(u\) et \(v\) désignant des nombres rationnels quelconques, le produit \(u^2+v^2\) des deux nombres conjugués \(u+vi\) et \(u-vi\), la norme d'un produit sera égale au produit des normes des facteurs, et en outre il est clair que, \(w\) étant donné, on pourra toujours choisir un nombre complexe \emph{entier} \(q\), de telle sorte que l'on ait \(N(w-q)\leqq\frac{1}{2}\); en désignant maintenant par \(z\) et \(m\) deux nombres complexes entiers quelconques, dont le second soit différent de zéro, il en résulte, si l'on prend \(w=\frac{z}{m}\), que l'on pourra toujours poser \(z=qm+r\), \(q\) et \(r\) étant des nombres complexes \NFolio{F77b}{72}entiers, et cela de telle manière que l'on ait \(N(r)<N(m)\). On pourra donc, absolument comme pour les nombres rationnels, trouver par un nombre fini de divisions le plus grand commun diviseur de deux nombres complexes entiers quelconques, et les démonstrations des lois générales de la divisibilité des nombres rationnels entiers pourront s'appliquer presque mot pour mot au domaine des nombres complexes entiers. Il y a quatre unités, \(\pm 1\), \(\pm i\), c'est-à-dire quatre nombres qui divisent tous les nombres, et dont la norme est, par suite, \(=1\). Tout autre nombre différent de zéro est dit un nombre composé, lorsqu'il peut être représenté par le produit de deux facteurs dont aucun n'est une unité; dans le cas contraire, le nombre est dit un nombre premier, et un tel nombre ne peut diviser un produit s'il ne divise au moins l'un des facteurs. Tout nombre composé peut toujours, et d'une seule manière, être mis sous la forme d'un produit de nombres premiers, les quatre nombres premiers associés \(\pm q\), \(\pm qi\) ne comptant naturellement que comme les représentants d'un seul et même nombre premier \(q\). L'ensemble de tous les nombres premiers \(q\) du domaine des nombres complexes entiers se compose:

1° De tous les nombres premiers rationnels qui (pris positivement) sont de la forme \(4n+3\);

2° Du nombre \(1+i\), qui divise le nombre premier rationnel \(2=(1+i)(1-i)=-i(1+i)^2\);

3° Des couples de deux facteurs \(a+bi\) et \(a-bi\), contenus dans tout nombre premier rationnel \(p\) de la forme \(4n+1\), et dont la norme \(a^2+b^2=p\).

L'existence des nombres premiers \(a\pm bi\), cités en dernier lieu, laquelle résulte immédiatement du célèbre théorème de Fermat contenu dans l'équation \(p=a^2+b^2\), et entraîne réciproquement ce théorème comme conséquence, se déduit ici sans le secours de ce théorème, avec une merveilleuse facilité, et ce n'est là qu'un premier exemple de la puissance extraordinaire des principes auxquels nous parviendrons par la plus grande généralisation de l'idée de nombre entier.

La congruence des nombres complexes entiers par rapport à un nombre donné de même nature \(m\) peut aussi se définir absolument de la même manière que dans la théorie de\Sic{d041} nombres rationnels; les nombres \(z\), \(z'\) sont dits congrus par rapport à \(m\), et l'on pose \(z\equiv z'\) \NFolio{F77b}{73}\(\Mod{m}\) lorsque la différence \(z-z'\) est divisible par \(m\). Si l'on range les nombres, pris deux à deux, dans la même classe ou dans deux classes différentes, suivant qu'ils sont congrus ou incongrus par rapport à \(m\), le nombre total des classes différentes sera fini, et \(=N(m)\). C'est ce qui résulte très-facilement des recherches de la première Section; car le système \(\mathfrak{o}\) de tous les nombres complexes entiers \(x+yi\) forme un module fini \([1,i]\), et pareillement le système \(\mathfrak{m}\) de tous les nombres \(m(x+yi)\) divisibles par \(m\) forme le module \([m,mi]\), dont la base est liée avec celle de \(\mathfrak{o}\) par deux équations de la forme
\[m=a.1+b.i,\quad mi=-b.1+a.i;\]
par suite, on a (\Go{de-F76-s4}{§ 4}, 4°)
\[(\mathfrak{o},\mathfrak{m})=\begin{vmatrix}a&b\\-b&a\end{vmatrix}=N(m).\]

\Head{\SecMark{F76-s7}{§ 7. –- Le domaine o des nombres x+y-5}§ 7. --- \emph{Le domaine \(\mathfrak{o}\) des nombres \(x+y\sqrt{-5}\).}}
Il y a encore d'autres domaines numériques qui peuvent se traiter absolument de la même manière. Désignons, par exemple, par \(\theta\) une racine de l'une des cinq équations
\[\begin{gathered}\theta^2+\theta+1=0,\quad \theta^2+\theta+2=0,\\ \theta^2+2=0,\quad \theta^2-2=0,\quad \theta^2-3=0,\end{gathered}\]
et faisons prendre à \(x\), \(y\) toutes les valeurs rationnelles et entières; les nombres \(x+y\theta\) formeront un domaine numérique correspondant. Dans chacun de ces domaines, comme il est aisé de s'en assurer, on peut trouver le plus grand commun diviseur de deux nombres par un nombre fini de divisions, et il s'ensuit de là immédiatement que les lois générales de la divisibilité coïncident avec celles qui ont lieu pour les nombres rationnels, bien que, dans les deux derniers exemples, apparaisse cette circonstance, que le nombre des unités est infini.

Cette méthode, au contraire, n'est plus applicable au domaine \(\mathfrak{o}\) des nombres entiers
\[\omega=x+y\theta,\] \NFolio{F77b}{74}où \(\theta\) est une racine de l'équation
\[\theta^2+5=0,\]
\(x\), \(y\) prenant encore toutes les valeurs rationnelles et entières. Ici l'on rencontre déjà le phénomène qui a suggéré à Kummer la création des nombres idéaux, et que nous allons maintenant décrire en détail sur quelques exemples.

Les nombres \(\omega\) du domaine \(\mathfrak{o}\), dont il sera exclusivement question dans ce qui va suivre, se reproduisent encore par addition, soustraction et multiplication, et nous définirons, par suite, exactement comme dans ce qui précède, les notions de divisibilité et de congruence des nombres. Si l'on appelle, de plus, norme \(N(\omega)\) d'un nombre \(\omega=x+y\theta\) le produit \(x^2+5y^2\) des deux nombres conjugués \(x\pm y\theta\), la norme d'un produit sera égale au produit des normes de tous les facteurs; et si \(\mu\) est un nombre déterminé, différent de zéro, on en conclut, absolument comme ci-dessus, que \(N(\mu)\) exprime combien il y a de nombres non congrus par rapport à \(\mu\). Si \(\mu\) est une unité, et partant divise tous les nombres, il faut que l'on ait \(N(\mu)=1\), d'où \(\mu=\pm 1\).

Nous appellerons \emph{décomposable} un nombre (différent de zéro et de \(\pm 1\)), lorsqu'il sera le produit de deux facteurs dont aucun ne sera une unité; dans le cas contraire, le nombre sera dit \emph{indécomposable}. Alors il résulte bien du théorème sur la norme d'un produit que tout nombre décomposable peut être mis sous la forme d'un nombre fini de facteurs indécomposables; mais dans une infinité de cas il se présente ici un phénomène tout nouveau, savoir, qu'un seul et même nombre est susceptible de plusieurs représentations de cette sorte, essentiellement différentes entre elles. Les exemples les plus simples de ces cas sont les suivants. Il est aisé de se convaincre que chacun des quinze nombres suivants:
\[\begin{gathered}a=2,\quad b=3,\quad c=7;\\ \begin{array}{llll}b_1=-2+\theta,&b_2=-2-\theta;&c_1=2+3\theta,&c_2=2-3\theta;\\ d_1=1+\theta,&d_2=1-\theta;&e_1=3+\theta,&e_2=3-\theta;\\ f_1=-1+2\theta,&f_2=-1-2\theta;&g_1=4+\theta,&g_2=4-\theta\end{array}\end{gathered}\]
est indécomposable. En effet, pour qu'un nombre premier rationnel \(p\) soit décomposable et, par suite, de la forme \(\omega\omega'\), il faut que \NFolio{F77b}{75}\(N(p)=p^2=N(\omega)N(\omega')\), et comme \(\omega\), \(\omega'\) ne sont pas des unités, on devra avoir \(p=N(\omega)=N(\omega')\), c'est-à-dire que \(p\) devra pouvoir se représenter par la forme quadratique binaire \(x^2+5y^2\). Or les trois nombres premiers \(2\), \(3\), \(7\), comme on le voit par la théorie de ces formes\Fn{\emph{Voir} \Name{Dirichlet}, \emph{Vorlesungen über Zahlentheorie}, § 71.}, ou encore par un petit nombre d'essais directs, ne peuvent pas se représenter de cette manière; ils sont donc indécomposables. Il est aisé de démontrer la même chose, et d'une manière semblable, pour les douze autres nombres, dont les normes sont les produits de deux de ces trois nombres premiers. Mais, malgré l'indécomposabilité de ces quinze nombres, il existe entre leurs produits de nombreuses relations, qui toutes peuvent se déduire des suivantes:
\[ab=d_1d_2,\quad b^2=b_1b_2,\quad ab_1=d_1^2,\tag{1}\]
\[ac=e_1e_2,\quad c^2=c_1c_2,\quad ac_1=e_1^2,\tag{2}\]
\[bc=f_1f_2=g_1g_2,\quad af_1=d_1e_1,\quad ag_1=d_1e_2.\tag{3}\]
Dans chacune de ces dix\Sic{d175} relations, un même nombre est représenté de deux ou trois manières \emph{différentes} sous la forme d'un produit de deux nombres indécomposables; on voit donc qu'un nombre indécomposable peut très-bien diviser un produit, sans toutefois diviser l'un ou l'autre des facteurs; un tel nombre indécomposable ne possède donc pas la propriété qui, dans la théorie des nombres rationnels, est tout à fait caractéristique pour un \emph{nombre premier}.

Imaginons pour un instant que les quinze nombres précédents soient des nombres \emph{rationnels} entiers; alors, d'après les lois générales de la divisibilité, on déduirait aisément des relations (1) une décomposition de la forme
\[\begin{array}{lll}a=\mu\alpha^2,&d_1=\mu\alpha\beta_1,&d_2=\mu\alpha\beta_2,\\ b=\mu\beta_1\beta_2,&b_1=\mu\beta_1^2,&b_2=\mu\beta_2^2,\end{array}\]
et de même, des relations (2) une décomposition de la forme
\[\begin{array}{lll}a=\mu'\alpha'^2,&e_1=\mu'\alpha'\gamma_1,&e_2=\mu'\alpha'\gamma_2,\\ c=\mu'\gamma_1\gamma_2,&c_1=\mu'\gamma_1^2,&c_2=\mu'\gamma_2^2,\end{array}\]
où toutes les lettres grecques désignent des nombres rationnels entiers, et il en résulterait immédiatement, en vertu de l'équation \NFolio{F77b}{76}\(\mu\alpha^2=\mu'\alpha'^2\), que les quatre nombres \(f_1\), \(f_2\), \(g_1\), \(g_2\), qui entrent dans les relations (3), seraient également des nombres \emph{entiers}. Ces décompositions se simplifient si l'on introduit, en outre, l'hypothèse que \(a\) est un nombre premier avec \(b\) et avec \(c\); car on tire de là \(\mu=\mu'=1\), \(\alpha=\alpha'\), et l'on obtient les quinze nombres, exprimés comme il suit, au moyen des cinq nombres \(\alpha\), \(\beta_1\), \(\beta_2\), \(\gamma_1\), \(\gamma_2\),
\[\left\{\begin{gathered}a=\alpha^2,\quad b=\beta_1\beta_2,\quad c=\gamma_1\gamma_2;\\ \begin{array}{llll}b_1=\beta_1^2,&b_2=\beta_2^2;&c_1=\gamma_1^2,&c_2=\gamma_2^2;\\ d_1=\alpha\beta_1,&d_2=\alpha\beta_2;&e_1=\alpha\gamma_1,&e_2=\alpha\gamma_2;\\ f_1=\beta_1\gamma_1,&f_2=\beta_2\gamma_2;&g_1=\beta_1\gamma_2,&g_2=\beta_2\gamma_1.\end{array}\end{gathered}\right.\tag{4}\]

Quoique maintenant nos quinze nombres soient en réalité indécomposables, ils se comportent cependant, chose remarquable, dans toutes les questions de divisibilité relatives au domaine \(\mathfrak{o}\), absolument comme s'ils étaient composés, de la manière indiquée ci-dessus, au moyen de cinq \emph{nombres premiers} \(\alpha\), \(\beta_1\), \(\beta_2\), \(\gamma_1\), \(\gamma_2\), différents les uns des autres. Je vais exposer tout à l'heure en détail ce qu'il faut entendre par cette relation des nombres.

\Head{\SecMark{F76-s8}{§ 8. –- Rôle du nombre 2 dans le domaine o}§ 8. --- \emph{Rôle du nombre \(2\) dans le domaine \(\mathfrak{o}\).}}
Dans ce dessein, je remarque avant tout que, dans la théorie des nombres rationnels entiers, on peut reconnaître complétement la constitution essentielle d'un nombre, sans en \emph{effectuer la décomposition} en facteurs premiers, en observant seulement la manière dont il se comporte comme \emph{diviseur}. Si l'on sait, par exemple, qu'un nombre positif \(a\) ne divise un produit de deux carrés que si l'un au moins de ces carrés est divisible par \(a\), on en conclut avec certitude que \(a\) est égal à \(1\), ou qu'il est un nombre premier ou le carré d'un nombre premier. Il est pareillement certain qu'un nombre \(a\) doit contenir au moins un facteur carré, outre l'unité, lorsqu'on peut démontrer l'existence d'un nombre non divisible par \(a\), et dont le carré est divisible par \(a\). Si l'on peut donc constater, pour un nombre \(a\), l'un et l'autre de ces deux caractères, on en conclut d'une manière sûre que \(a\) est le \emph{carré d'un nombre premier}.

Nous allons maintenant examiner, dans ce sens, comment se comporte le nombre \(2\) dans notre domaine \(\mathfrak{o}\) des nombres \(\omega=x+y\theta\) \NFolio{F77b}{77}Comme deux nombres conjugués quelconques sont congrus par rapport au module \(2\), on aura
\[\omega^2\equiv N(\omega)\Mod{2},\]
et par suite aussi \(\omega^2\omega'^2\equiv N(\omega)N(\omega')\Mod{2}\); maintenant, pour que le nombre \(2\) divise le produit \(\omega^2\omega'^2\), et par suite aussi le produit des deux nombres \emph{rationnels} \(N(\omega)\), \(N(\omega')\), il faut que l'une au moins de ces normes, et par suite aussi que l'un au moins des deux carrés \(\omega^2\), \(\omega'^2\) soient divisibles par \(2\). Si de plus on choisit pour \(x\), \(y\) deux nombres impairs quelconques, on obtient un nombre \(\omega=x+y\theta\) non divisible par \(2\), et dont le carré est divisible par \(2\). En ayant égard aux remarques précédentes sur les nombres rationnels, nous dirons donc que le nombre \(2\) se comporte dans notre domaine \(\mathfrak{o}\) comme s'il était le carré d'un nombre premier \(\alpha\).

Bien qu'un tel nombre premier \(\alpha\) n'existe nullement dans le domaine \(\mathfrak{o}\), nous n'en introduirons pas moins, comme l'a fait Kummer avec grand succès dans des circonstances semblables, un pareil nombre \(\alpha\) sous le nom de \emph{nombre idéal}, et nous nous laisserons d'abord conduire par l'analogie avec la théorie des nombres rationnels, pour définir avec précision la présence du nombre \(\alpha\) dans les nombres \emph{existants} quelconques \(\omega\) du domaine \(\mathfrak{o}\). Or, quand un nombre rationnel \(a\) est déjà reconnu comme étant le carré d'un nombre premier rationnel \(\alpha\), on peut aisément, \emph{sans même avoir à faire intervenir \(\alpha\)}, juger si \(\alpha\) est contenu et combien de fois il est contenu comme facteur dans un nombre rationnel entier quelconque \(z\); car il est clair que \(z\) est divisible par \(\alpha^n\) toutes les fois, et alors seulement, que \(z^2\) est divisible par \(a^n\). Nous étendrons donc ce critérium au cas qui nous occupe, et nous dirons qu'un nombre \(\omega\) du domaine \(\mathfrak{o}\) est \emph{divisible} par la \(n^{\text{ième}}\) \emph{puissance \(\alpha^n\)} du nombre premier idéal \(\alpha\), lorsque \(\omega^2\) sera divisible par \(2^n\). Le \emph{succès} fera voir que cette définition est très-heureusement\Fn{\emph{Heureusement}, car, par exemple, la tentative de déterminer d'une manière analogue le rôle du nombre \(2\) dans le domaine des nombres \(x+y\sqrt{-3}\) aurait complétement échoué; plus tard nous découvrirons clairement la raison de ce phénomène.} choisie, parce qu'elle conduit à un mode d'expression en harmonie parfaite avec les lois de la théorie des nombres rationnels.

\NFolio{F77b}{78}Il s'ensuit d'abord, pour \(n=1\), qu'un nombre \(\omega=x+y\theta\) est divisible par \(\alpha\) dans le cas, et seulement dans ce cas, où \(N(\omega)\) est un nombre pair, et où l'on a, par suite,
\[x\equiv y\Mod{2}.\tag{\(\alpha\)}\]
Le nombre \(\omega\) \emph{n'est pas} divisible par \(\alpha\), quand \(N(\omega)\) est un nombre impair, et que l'on a par suite \(x\equiv 1+y\Mod{2}\); et de là résulte évidemment le théorème dans lequel on reconnaîtra le caractère du nombre idéal \(\alpha\) comme nombre premier: « Tout produit de deux nombres non divisibles par \(\alpha\) est aussi non divisible par \(\alpha\) ».

Relativement aux puissances supérieures de \(\alpha\), on conclut d'abord de la définition qu'un nombre \(\omega\) divisible par \(\alpha^n\) l'est aussi par toutes les puissances inférieures de \(\alpha\), puisqu'un nombre \(\omega^2\) divisible par \(2^n\) l'est aussi par toutes les puissances inférieures de \(2\). Nous allons maintenant, si \(\omega\) est différent de zéro, chercher l'exposant \(m\) de \emph{la plus haute} puissance de \(\alpha\) qui divise \(\omega\), c'est-à-dire l'exposant de la plus haute puissance de \(2\) qui divise \(\omega^2\). Soit \(s\) l'exposant de la plus haute puissance de \(2\) qui divise \(\omega\) lui-même; on aura
\[\omega=2^s\omega_1=2^s(x_1+y_1\theta),\]
et l'un au moins des deux nombres rationnels entiers \(x_1\), \(y_1\) sera impair; si les deux sont impairs, \(\omega_1\) sera divisible par \(\alpha\), et l'on aura
\[\omega_1^2=x_1^2-5y_1^2+2x_1y_1\theta=2\omega_2,\]
\(\omega_2=x_2+y_2\theta\) n'étant pas divisible par \(\alpha\), puisque \(x_2\) est pair et \(y_2\) impair; mais si l'un des deux nombres \(x_1\), \(y_1\) est pair, et partant l'autre impair, \(\omega_1\) et par suite aussi \(\omega_1^2\) ne seront pas divisibles par \(\alpha\). Donc, dans le premier cas, \(m=2s+1\); dans le second cas, \(m=2s\); mais dans les deux cas \(\omega^2=2^m\omega'\), \(\omega'\) désignant un nombre non divisible par \(\alpha\). On voit en même temps que \(m\) est aussi l'exposant de la plus haute puissance de \(2\) qui divise la norme \(N(\omega)\); on a donc ce théorème: « L'exposant de la plus haute puissance de \(\alpha\) qui divise un produit est égal à la somme des exposants des plus hautes puissances de \(\alpha\) qui divisent les facteurs. » Il est pareillement évident que tout nombre \(\omega\) divisible par \(\alpha^{2n}\) est aussi divisible par \(2^n\); car, si l'exposant désigné plus haut par \(s\) était \(<n\), les nombres \(2s\), \NFolio{F77b}{79}\(2s+1\), et par suite aussi \(m\) seraient \(<2n\), ce qui est contre l'hypothèse. Il suit immédiatement de la définition que, réciproquement, tout nombre divisible par \(2^n\) l'est aussi par \(\alpha^{2n}\).

Le nombre \(1+\theta\) étant divisible par \(\alpha\), mais ne l'étant pas par \(\alpha^2\), on reconnaît aisément, à l'aide du théorème précédent, que la congruence \(\omega^2\equiv 0\Mod{2^n}\), qui a servi de définition pour la divisibilité du nombre \(\omega\) par \(\alpha^n\), peut être complétement remplacée par la congruence
\[\omega(1+\theta)^n\equiv 0\Mod{2^n},\tag{\(\alpha^n\)}\]
qui a l'avantage de ne contenir le nombre \(\omega\) qu'à la \emph{première} puissance.

\Head{\SecMark{F76-s9}{§ 9. –- Rôle des nombres 3 et 7 dans le domaine o}§ 9. --- \emph{Rôle des nombres \(3\) et \(7\) dans le domaine \(\mathfrak{o}\).}}
Quand toutes les quantités qui entrent dans les équations (4) du \Go{de-F76-s7}{§ 7} sont des nombres \emph{rationnels} entiers, et qu'en même temps \(a\) est premier avec \(b\) et avec \(c\), il est évident qu'un nombre rationnel entier quelconque \(z\) sera ou ne sera pas divisible par \(\beta_1\), \(\beta_2\), \(\gamma_1\), \(\gamma_2\), selon qu'il satisfera ou ne satisfera pas à la congruence correspondante
\[\begin{gathered}zd_2\equiv 0,\quad zd_1\equiv 0\Mod{b},\\ ze_2\equiv 0,\quad ze_1\equiv 0\Mod{c}.\end{gathered}\]
Ces congruences ont maintenant ceci de particulier, que les nombres \(\beta_1\), \(\beta_2\), \(\gamma_1\), \(\gamma_2\) n'y entrent aucunement par eux-mêmes, et c'est précisément pour cela que, dans le cas que nous traitons effectivement, et où il s'agit de nombres du domaine \(\mathfrak{o}\), elles sont appropriées pour servir à l'introduction de quatre nombres idéaux \(\beta_1\), \(\beta_2\), \(\gamma_1\), \(\gamma_2\). Nous dirons qu'un nombre quelconque \(\omega=x+y\theta\) est \emph{divisible} par l'un de ces quatre nombres, si \(\omega\) est une racine de la congruence correspondante
\[\begin{gathered}(1-\theta)\omega\equiv 0,\quad (1+\theta)\omega\equiv 0\Mod{3},\\ (3-\theta)\omega\equiv 0,\quad (3+\theta)\omega\equiv 0\Mod{7}.\end{gathered}\]
En effectuant la multiplication, ces congruences se changent dans \NFolio{F77b}{80}les suivantes:
\[x\equiv y\Mod{3},\tag{\(\beta_1\)}\]
\[x\equiv -y\Mod{3},\tag{\(\beta_2\)}\]
\[x\equiv 3y\Mod{7},\tag{\(\gamma_1\)}\]
\[x\equiv -3y\Mod{7}.\tag{\(\gamma_2\)}\]
A cela nous rattacherons les remarques suivantes.

Chacune de ces conditions peut être satisfaite par l'un des nombres \(\omega=1+\theta\), \(1-\theta\), \(3+\theta\), \(3-\theta\), ce nombre ne satisfaisant à aucune des trois autres, et il s'ensuit de là qu'il est légitime d'appeler ces quatre nombres idéaux \emph{différents entre eux}. Comme, en outre, tout nombre \(\omega\) divisible par \(\beta_1\) et par \(\beta_2\) est aussi divisible par \(3\), puisque l'on doit avoir \(x\equiv y\equiv -y\equiv 0\Mod{3}\), et que réciproquement tout nombre divisible par \(3\) est aussi divisible par chacun des nombres \(\beta_1\), \(\beta_2\), on devrait, par analogie avec la théorie des nombres rationnels, considérer le nombre \(3\) comme le plus petit commun multiple des deux nombres idéaux \(\beta_1\), \(\beta_2\). Mais chacun de ces deux nombres idéaux possède aussi le caractère d'un nombre premier, c'est-à-dire qu'il ne divise un produit \(\omega\omega'\) que lorsqu'il divise un au moins des facteurs \(\omega\), \(\omega'\); si l'on pose, en effet,
\[\omega=x+y\theta,\quad \omega'=x'+y'\theta,\quad \omega''=\omega\omega'=x''+y''\theta,\]
on aura
\[x''=xx'-5yy',\quad y''=xy'+yx',\]
et par suite
\[x''\pm y''\equiv(x\pm y)(x'\pm y')\Mod{3},\]
ce qui vérifie immédiatement notre assertion, en ayant égard aux congruences ci-dessus (\(\beta_1\)), (\(\beta_2\)). D'après cela, le nombre \(3\) devra être considéré, à un certain point de vue, comme le produit des deux nombres premiers idéaux différents \(\beta_1\), \(\beta_2\).

Comme, de plus, chacun de ces deux nombres premiers idéaux \(\beta_1\), \(\beta_2\) est différent (dans le sens indiqué ci-dessus) du nombre premier idéal \(\alpha\) introduit plus haut, dès lors, en observant que \(2\) se comporte comme le carré de \(\alpha\), et que \(1+\theta\) est divisible par \(\alpha\) et par \(\beta_1\), de même que \(1-\theta\) est divisible par \(\alpha\) et par \(\beta_2\), on devra conclure, de l'équation \(2.3=(1+\theta)(1-\theta)\), que \(1+\theta\) se comporte \NFolio{F77b}{81}comme le produit de \(\alpha\) et de \(\beta_1\), et \(1-\theta\) comme le produit de \(\alpha\) et de \(\beta_2\). Cette \emph{présomption} se confirme en effet pleinement: tout nombre \(\omega=x+y\theta\) divisible par \(1+\theta\) est, en effet, divisible par \(\alpha\) et par \(\beta_1\), puisque
\[x+y\theta=(1+\theta)(x'+y'\theta),\]
d'où
\[x=x'-5y',\quad y=x'+y',\]
et par suite
\[x\equiv y\Mod{2},\quad x\equiv y\Mod{3};\]
et réciproquement, tout nombre \(\omega=x+y\theta\), divisible par \(\alpha\) et par \(\beta_1\), c'est-à-dire satisfaisant aux deux congruences précédentes, est aussi divisible par \(1+\theta\), puisque l'on a \(y=x+6y'\), et par suite
\[x+y\theta=(1+\theta)(x+5y'+y'\theta).\]

On peut maintenant introduire aussi les \emph{puissances} des nombres premiers idéaux \(\beta_1\), \(\beta_2\), comme on l'a fait plus haut pour les puissances du nombre idéal \(\alpha\); par analogie avec la théorie des nombres rationnels, nous définirons la divisibilité d'un nombre quelconque \(\omega\) par \(\beta_1^n\) ou par \(\beta_2^n\) respectivement par les congruences
\[\omega(1-\theta)^n\equiv 0\Mod{3^n},\tag{\(\beta_1^n\)}\]
\[\omega(1+\theta)^n\equiv 0\Mod{3^n},\tag{\(\beta_2^n\)}\]
et il en résulterait une suite de théorèmes qui coïncideraient parfaitement avec ceux de la théorie des nombres rationnels. On traiterait de la même façon les nombres premiers idéaux \(\gamma_1\), \(\gamma_2\).

\Head{\SecMark{F76-s10}{§ 10. –- Lois de la divisibilité dans le domaine o}§ 10. --- \emph{Lois de la divisibilité dans le domaine \(\mathfrak{o}\).}}
En étudiant d'une manière semblable tout le domaine \(\mathfrak{o}\) des nombres \(\omega=x+y\theta\), on trouve les résultats suivants:

1° Tous les nombres premiers rationnels positifs qui sont \(\equiv 11\), \(13\), \(17\), \(19\Mod{20}\) se comportent aussi, dans le cas actuel, comme des nombres premiers.

2° Le nombre \(\theta\), dont le carré \(=-5\), possède le caractère d'un nombre premier; le nombre \(2\) se comporte comme le carré d'un nombre premier idéal \(\alpha\).

\NFolio{F77b}{82}3° Tout nombre premier rationnel positif qui est \(\equiv 1\), \(9\Mod{20}\) peut se décomposer en deux facteurs différents, réellement existants, dont chacun a le caractère d'un nombre premier.

4° Tout nombre premier rationnel positif qui est \(\equiv 3\), \(7\Mod{20}\) se comporte comme un produit de deux nombres premiers idéaux différents entre eux.

5° Tout nombre existant \(\omega\), différent de zéro et de \(\pm 1\), est ou un des nombres désignés ci-dessus qui ont le caractère de nombres premiers, ou bien il se comporte, dans toutes les questions de divisibilité, comme s'il était un produit composé d'une manière complétement déterminée de facteurs premiers existants et idéaux.

Mais, pour parvenir à ce résultat et acquérir une certitude complète sur la question de savoir si, en réalité, toutes les lois générales de la divisibilité qui régissent le domaine des nombres rationnels peuvent s'étendre à notre domaine \(\mathfrak{o}\) à l'aide des nombres idéaux que nous avons introduits\Fn{Il semblera peut-être à quelques personnes évident \emph{a priori} que le rétablissement de cette harmonie avec la théorie des nombres rationnels doit pouvoir \emph{s'imposer}; quoi qu'il arrive, par l'introduction des nombres idéaux; mais l'exemple, déjà donné plus haut, du rôle irrégulier du nombre \(2\) dans le domaine des nombres \(x+y\sqrt{-3}\), suffit bien pour dissiper cette illusion.}, il faut encore, comme on s'en apercevra bientôt quand on essayera une déduction rigoureuse, se livrer à une étude très-approfondie, lors même qu'on voudrait supposer connue ici la théorie des résidus quadratiques et celle des formes quadratiques binaires (théorie qui, réciproquement, se tire avec la plus grande facilité de la théorie générale des nombres algébriques entiers). On peut bien atteindre en toute rigueur le but proposé, en suivant la voie indiquée; mais, comme nous l'avons remarqué dans l'Introduction, la plus grande circonspection est nécessaire pour ne pas se laisser entraîner à des conclusions prématurées, et, en particulier, la notion de \emph{produit} de facteurs quelconques, existants ou idéaux, ne peut être exactement définie qu'à l'aide de détails assez minutieux. A cause de ces difficultés, il semblera toujours désirable de remplacer le nombre idéal de Kummer, qui n'est jamais défini en lui-même, mais seulement comme diviseur des nombres existants \(\omega\) du domaine \(\mathfrak{o}\), par un \emph{substantif} réellement existant, et c'est ce qui peut se faire de plusieurs manières.

\NFolio{F77b}{83}On pourrait, par exemple (et, si je ne me trompe, ce serait la voie que Kronecker aurait choisie dans ses recherches), introduire, au lieu des nombres idéaux, des nombres algébriques existants, mais non compris dans le domaine \(\mathfrak{o}\), et les \emph{adjoindre} à ce domaine dans le sens que Galois a donné à ce mot. En effet, si l'on pose
\[\beta_1=\sqrt{-2+\theta},\quad \beta_2=\sqrt{-2-\theta},\]
et que l'on choisisse ces radicaux carrés de manière que l'on ait \(\beta_1\beta_2=3\), on aura
\[\begin{gathered}\theta^2=-5,\quad \beta_1^2=-2+\theta,\quad \beta_2^2=-2-\theta,\\ \beta_1\beta_2=3,\quad \theta\beta_1=-2\beta_1-3\beta_2,\quad \theta\beta_2=3\beta_1+2\beta_2,\end{gathered}\]
d'où il s'ensuit que les nombres quadrinômes
\[x+y\theta+z_1\beta_1+z_2\beta_2,\]
où \(x\), \(y\), \(z_1\), \(z_2\) désignent des nombres rationnels entiers quelconques, se reproduiront par addition, soustraction et multiplication; le domaine \(\mathfrak{o}'\) de ces nombres embrasse le domaine \(\mathfrak{o}\), et tous les nombres idéaux qu'il fallait introduire dans ce dernier pourront être remplacés par des nombres existants du nouveau domaine \(\mathfrak{o}'\). En posant, par exemple,
\[\alpha=\beta_1+\beta_2,\quad \gamma_1=2\beta_1+\beta_2,\quad \gamma_2=\beta_1+2\beta_2,\]
toutes les équations (4) du \Go{de-F76-s7}{§ 7} seront satisfaites; pareillement, les deux facteurs premiers idéaux du nombre \(23\) dans le domaine \(\mathfrak{o}\) seront remplacés par les deux nombres existants \(2\beta_1-\beta_2\) et \(-\beta_1+2\beta_2\) du domaine \(\mathfrak{o}'\), et il en sera de même de tous les nombres idéaux du domaine \(\mathfrak{o}\).

Cependant cette voie, bien qu'elle puisse aussi conduire au but, ne me semble pas présenter toute la simplicité désirable, parce que l'on est forcé de passer du domaine donné \(\mathfrak{o}\) à un domaine plus compliqué \(\mathfrak{o}'\); et il est facile aussi de reconnaître que dans le choix de ce nouveau domaine \(\mathfrak{o}'\) il règne un grand arbitraire. Dans l'Introduction, j'ai exposé avec tant de détails le courant d'idées qui m'a conduit à fonder cette théorie sur une tout autre base, savoir, sur la notion de l'\emph{idéal}, qu'il serait superflu d'y revenir ici, et je me bornerai, en conséquence, à éclaircir cette notion par un exemple.

\NFolio{F77b}{84}\Head{\SecMark{F76-s11}{§ 11. –- Idéaux dans le domaine o}§ 11. --- \emph{Idéaux dans le domaine \(\mathfrak{o}\).}}
La condition pour qu'un nombre \(\omega=x+y\theta\) soit divisible par le nombre premier idéal \(\alpha\) consiste, d'après le \Go{de-F76-s8}{§ 8}, dans la congruence \(x\equiv y\Mod{2}\); donc, pour obtenir le système \(\mathfrak{a}\) de tous les nombres \(\omega\) divisibles par \(\alpha\), on posera \(x=y+2z\), \(y\) et \(z\) désignant des nombres rationnels entiers quelconques; ce système \(\mathfrak{a}\) se compose donc de tous les nombres de la forme \(2z+(1+\theta)y\), c'est-à-dire que \(\mathfrak{a}\) est un \emph{module fini}, dont la base se compose des deux nombres indépendants \(2\) et \(1+\theta\), et par suite
\[\mathfrak{a}=[2,1+\theta].\]
En désignant de même par \(\mathfrak{b}_1\), \(\mathfrak{b}_2\), \(\mathfrak{c}_1\), \(\mathfrak{c}_2\) les systèmes de tous les nombres \(\omega\) divisibles respectivement par les nombres premiers idéaux \(\beta_1\), \(\beta_2\), \(\gamma_1\), \(\gamma_2\), on tirera, des congruences correspondantes du \Go{de-F76-s9}{§ 9},
\[\begin{gathered}\mathfrak{b}_1=[3,1+\theta],\quad \mathfrak{b}_2=[3,1-\theta],\\ \mathfrak{c}_1=[7,3+\theta],\quad \mathfrak{c}_2=[7,3-\theta].\end{gathered}\]
Si l'on désigne maintenant par \(\mathfrak{m}\) un quelconque de ces cinq systèmes, \(\mathfrak{m}\) jouira des propriétés suivantes:

I. Les sommes et les différences de deux nombres quelconques du système \(\mathfrak{m}\) seront toujours des nombres de ce même système \(\mathfrak{m}\).

II. Tout produit d'un nombre du système \(\mathfrak{m}\) et d'un nombre du système \(\mathfrak{o}\) est un nombre du système \(\mathfrak{m}\).

La première propriété, caractéristique de chaque module, est évidente. Pour constater la seconde propriété relativement au système \(\mathfrak{m}\), dont la base se compose des deux nombres \(\mu\), \(\mu'\), il suffit évidemment de démontrer que les deux produits \(\theta\mu\), \(\theta\mu'\) appartiennent au même système; pour le système \(\mathfrak{a}\), cela résulte des deux égalités
\[2\theta=-1.2+2(1+\theta),\quad (1+\theta)\theta=-3.2+(1+\theta),\]
et il en est exactement de même pour les autres systèmes. Mais ces deux propriétés peuvent aussi s'établir sans ces vérifications, en s'appuyant sur ce que chacun des cinq systèmes \(\mathfrak{m}\) est l'ensemble de tous les nombres \(\omega\) du domaine \(\mathfrak{o}\) qui satisfont à une congruence \NFolio{F77b}{85}de la forme
\[\nu\omega\equiv 0\Mod{\mu},\]
\(\mu\), \(\nu\) étant deux nombres donnés du domaine \(\mathfrak{o}\).

Nous appellerons maintenant \emph{tout} système \(\mathfrak{m}\), composé de nombres du domaine \(\mathfrak{o}\) et jouissant des deux propriétés I et II, un \emph{idéal}, et nous nous poserons d'abord le problème de trouver la \emph{forme} générale de tous les idéaux. En excluant le cas singulier où \(\mathfrak{m}\) se compose du seul nombre zéro, et choisissant arbitrairement un nombre \(\mu\) (différent de zéro), de l'idéal \(\mathfrak{m}\), alors, si l'on désigne par \(\mu'\) le nombre conjugué, la norme \(N(\mu)=\mu\mu'\), ainsi que le produit \(\theta N(\mu)\), appartiendra aussi, en vertu de II, à l'idéal \(\mathfrak{m}\); donc tous les nombres du module \(\mathfrak{o}=[1,\theta]\), en les multipliant par le nombre rationnel \(N(\mu)\) différent de zéro, se changeront en nombres du module \(\mathfrak{m}\), lequel est en même temps un \emph{multiple} de \(\mathfrak{o}\); or il s'ensuit de là (\Go{de-F76-s3}{§ 3}, 2°) que \(\mathfrak{m}\) est un module fini, de la forme \([k,l+m\theta]\), \(k\), \(l\), \(m\) étant des nombres rationnels entiers, parmi lesquels \(k\) et \(m\) pourront être choisis \emph{positifs}. Puisque \(\mathfrak{m}\) possède déjà, comme module, la propriété I, il ne s'agit plus maintenant que de l'assujettir à la propriété II, qui consiste en ce que les deux produits \(k\theta\) et \((l+m\theta)\theta\) appartiennent au même système \(\mathfrak{m}\). Les conditions nécessaires et suffisantes pour cela consistent, comme on le voit sans peine, en ce que \(k\) et \(l\) soient divisibles par \(m\) et que les nombres rationnels entiers \(a\), \(b\), qui entrent dans l'expression
\[\mathfrak{m}=[ma,m(b+\theta)],\]
satisfassent, en outre, à la congruence
\[b^2\equiv -5\Mod{a};\]
si l'on remplace \(b\) par un nombre quelconque qui soit \(\equiv b\Mod{a}\), l'idéal \(\mathfrak{m}\) ne sera pas changé. Les cinq idéaux ci-dessus \(\mathfrak{a}\), \(\mathfrak{b}_1\), \(\mathfrak{b}_2\), \(\mathfrak{c}_1\), \(\mathfrak{c}_2\) sont évidemment contenus dans cette forme, puisque \((b+\theta)\) peut aussi être remplacé par \(-(b+\theta)\).

L'ensemble de tous les nombres conjugués avec les nombres de l'idéal \(\mathfrak{m}\) est évidemment aussi un idéal
\[\mathfrak{m}_1=[ma,m(-b+\theta)];\]
deux idéaux de cette sorte \(\mathfrak{m}\), \(\mathfrak{m}_1\) peuvent être appelés des idéaux \emph{conjugués}.

\NFolio{F77b}{86}Soit \(\mu\) un nombre quelconque du domaine \(\mathfrak{o}\); le système \([\mu,\mu\theta]\) de tous les nombres divisibles par \(\mu\) formera un idéal, que nous appellerons un \emph{idéal principal}\Fn{Si l'on étend la définition de l'idéal au domaine \(\mathfrak{o}\) des nombres rationnels entiers, ou à celui des nombres complexes entiers de Gauss, ou à l'un des cinq domaines \(\mathfrak{o}\) dont il a été question dans le \Go{de-F76-s7}{§ 7}, on voit aisément que tout idéal est un idéal principal; il est évident aussi que, dans le domaine des nombres rationnels entiers, la propriété II est déjà contenue dans la propriété I.}, et que nous désignerons par \(\mathfrak{o}(\mu)\) ou encore par \(\mathfrak{o}\mu\); il est facile de lui donner la forme ci-dessus \([ma,m(b+\theta)]\); \(m\) est le plus grand nombre rationnel entier qui divise \(\mu=m(u+v\theta)\), et l'on a, de plus
\[a=\frac{N(\mu)}{m^2},\quad vb\equiv u\Mod{a}.\]
On trouve ainsi, par exemple,
\[\mathfrak{o}(\pm 1)=\mathfrak{o}=[1,\theta],\]
et
\[\begin{gathered}\mathfrak{o}(2)=[2,2\theta],\quad \mathfrak{o}(3)=[3,3\theta],\quad \mathfrak{o}(7)=[7,7\theta],\\ \begin{array}{ll}\mathfrak{o}(1\pm\theta)=[6,\pm 1+\theta],&\mathfrak{o}(3\pm\theta)=[14,\pm 3+\theta],\\ \mathfrak{o}(-2\pm\theta)=[9,\mp 2+\theta],&\mathfrak{o}(2\pm 3\theta)=[49,\pm 17+\theta],\\ \mathfrak{o}(-1\pm 2\theta)=[21,\pm 10+\theta],&\mathfrak{o}(4\pm\theta)=[21,\pm 4+\theta].\end{array}\end{gathered}\]

Comme tous les idéaux sont en même temps des modules, nous dirons (d'après le \Go{de-F76-s2}{§ 2}, 1°) que deux nombres \(\omega\), \(\omega'\) sont \emph{congrus} par rapport à l'idéal \(\mathfrak{m}\), et nous poserons \(\omega\equiv\omega'\Mod{\mathfrak{m}}\), lorsque la différence \(\omega-\omega'\) sera un nombre contenu dans \(\mathfrak{m}\); la \emph{norme} \(N(\mathfrak{m})\) de l'idéal \(\mathfrak{m}=[ma,m(b+\theta)]\) sera le nombre
\[(\mathfrak{o},\mathfrak{m})=m^2a\]
des \emph{classes} dans lesquelles se décompose le domaine \(\mathfrak{o}\) par rapport au module \(\mathfrak{m}\) (\Go{de-F76-s4}{§ 4}, 4°). Si \(\mathfrak{m}\) est un idéal principal \(\mathfrak{o}\mu\), la congruence précédente sera identique avec \(\omega\equiv\omega'\Mod{\mu}\), et l'on aura
\[N(\mathfrak{m})=N(\mu).\]
La norme d'un nombre quelconque \(m\{ax+(b+\theta)y\}\) contenu dans l'idéal \(\mathfrak{m}=[ma,m(b+\theta)]\) est égale au produit de \(N(\mathfrak{m})=m^2a\) \NFolio{F77b}{87}par la forme quadratique binaire \(ax^2+2bxy+cy^2\), dont le déterminant, suivant la définition de Gauss, est \(b^2-ac=-5\)\Fn{La théorie générale des formes se simplifie cependant un peu si l'on admet aussi les formes \(Ax^2+Bxy+Cy^2\), où \(B\) est impair, et si l'on entend toujours par déterminant de la forme le nombre \(B^2-4AC\).}.

\Head{\SecMark{F76-s12}{§ 12. –- Divisibilité et multiplication des idéaux dans le domaine o}§ 12. --- \emph{Divisibilité et multiplication des idéaux dans le domaine \(\mathfrak{o}\).}}
Je vais maintenant montrer de quelle manière la théorie des nombres \(\omega=x+y\theta\) du domaine \(\mathfrak{o}\) peut se fonder sur la notion de l'idéal; toutefois, je serai obligé, pour abréger, de laisser au lecteur le soin de développer quelques calculs faciles.

Nous dirons, absolument comme dans la théorie des modules (\Go{de-F76-s1}{§ 1}, 2°), qu'un idéal \(\mathfrak{m}''\) est \emph{divisible} par un idéal \(\mathfrak{m}\), quand tous les nombres du premier seront contenus aussi dans le second. D'après cela, un idéal principal \(\mathfrak{o}\mu''\) sera toujours divisible par un idéal principal \(\mathfrak{o}\mu\) dans le cas, et seulement dans ce cas, où le nombre \(\mu''\) sera divisible par le nombre \(\mu\); de là résulte que la théorie de la divisibilité des nombres \emph{est contenue} dans celle des idéaux. Les conditions nécessaires et suffisantes pour que l'idéal \(\mathfrak{m}''=[m''a'',m''(b''+\theta)]\) soit divisible par l'idéal \(\mathfrak{m}=[ma,m(b+\theta)]\) consiste\Sic{d042}, comme on l'aperçoit immédiatement, dans les trois congruences
\[m''a\equiv m''a''\equiv m''(b''-b)\equiv 0\Mod{ma}.\]

La définition de la \emph{multiplication} des idéaux est celle-ci: Si \(\mu\) parcourt tous les nombres de l'idéal \(\mathfrak{m}\), et de même \(\mu'\) tous les nombres de l'idéal \(\mathfrak{m}'\), tous les produits \(\mu\mu'\) et leurs sommes formeront un \emph{idéal} \(\mathfrak{m}''\), qui sera dit le \emph{produit}\Fn{La même définition s'applique aussi à la multiplication de deux \emph{modules} quelconques.} des facteurs \(\mathfrak{m}\), \(\mathfrak{m}'\), et que l'on désignera par \(\mathfrak{m}\mathfrak{m}'\). On aura évidemment \(\mathfrak{o}\mathfrak{m}=\mathfrak{m}\), \(\mathfrak{m}\mathfrak{m}'=\mathfrak{m}'\mathfrak{m}\), \((\mathfrak{m}\mathfrak{m}')\mathfrak{n}=\mathfrak{m}(\mathfrak{m}'\mathfrak{n})\), et de là s'ensuivent, pour les produits d'un nombre quelconque d'idéaux, les mêmes théorèmes que pour les produits de nombres\Fn{\emph{Voir} \Name{Dirichlet}, \emph{Vorlesungen über Zahlentheorie}, § 2.}; de plus, il est clair que le produit des deux idéaux principaux \(\mathfrak{o}\mu\) et \(\mathfrak{o}\mu'\) est l'idéal principal \(\mathfrak{o}(\mu\mu')\).

\NFolio{F77b}{88}Soient donnés maintenant deux idéaux,
\[\mathfrak{m}=[ma,m(b+\theta)],\quad \mathfrak{m}'=[m'a',m'(b'+\theta)];\]
on déduira de là leur produit
\[\mathfrak{m}''=\mathfrak{m}\mathfrak{m}'=[m''a'',m''(b''+\theta)],\]
à l'aide des méthodes indiquées dans la première Section (\Go{de-F76-s4}{§ 4}, 5° et 6°); car il est clair d'abord, en vertu de la définition, que le produit \(\mathfrak{m}\mathfrak{m}'\) est un module fini, dont la base se compose des \emph{quatre} produits
\[\begin{gathered}mm'aa',\quad mm'a(b'+\theta),\quad mm'a'(b+\theta),\\ mm'(b+\theta)(b'+\theta)=mm'[bb'-5+(b+b')\theta],\end{gathered}\]
dont \emph{deux} seulement sont indépendants entre eux. On trouve ainsi, par exemple, pour les idéaux considérés plus haut,
\[\mathfrak{b}_1=[3,1+\theta],\quad \mathfrak{c}_2=[7,3-\theta],\]
le produit
\[\mathfrak{b}_1\mathfrak{c}_2=[21,9-3\theta,7+7\theta,8+2\theta];\]
ce module se déduit de celui qui a été considéré à la fin de la première Section (\Go{de-F76-s4}{§ 4}, 6°), en y faisant \(\omega_1=1\), \(\omega_2=\theta\), et l'on en tire
\[\mathfrak{b}_1\mathfrak{c}_2=[21,-17-\theta]=[21,4+\theta]=\mathfrak{o}(4+\theta);\text{\Sic{d166}}\]
on obtiendrait absolument de la même manière les résultats suivants, entièrement analogues aux équations hypothétiques (4) du \Go{de-F76-s7}{§ 7}:
\[\begin{gathered}\mathfrak{o}(2)=\mathfrak{a}^2,\quad \mathfrak{o}(3)=\mathfrak{b}_1\mathfrak{b}_2,\quad \mathfrak{o}(7)=\mathfrak{c}_1\mathfrak{c}_2;\\ \begin{array}{ll}\mathfrak{o}(-2+\theta)=\mathfrak{b}_1^2,&\mathfrak{o}(-2-\theta)=\mathfrak{b}_2^2;\\ \mathfrak{o}(2+3\theta)=\mathfrak{c}_1^2,&\mathfrak{o}(2-3\theta)=\mathfrak{c}_2^2;\\ \mathfrak{o}(1+\theta)=\mathfrak{a}\mathfrak{b}_1,&\mathfrak{o}(1-\theta)=\mathfrak{a}\mathfrak{b}_2;\\ \mathfrak{o}(3+\theta)=\mathfrak{a}\mathfrak{c}_1,&\mathfrak{o}(3-\theta)=\mathfrak{a}\mathfrak{c}_2;\\ \mathfrak{o}(-1+2\theta)=\mathfrak{b}_1\mathfrak{c}_1,&\mathfrak{o}(-1-2\theta)=\mathfrak{b}_2\mathfrak{c}_2;\\ \mathfrak{o}(4+\theta)=\mathfrak{b}_1\mathfrak{c}_2,&\mathfrak{o}(4-\theta)=\mathfrak{b}_2\mathfrak{c}_1;\end{array}\end{gathered}\]

Pour effectuer \emph{en général} la multiplication de deux idéaux quelconques \(\mathfrak{m}\), \(\mathfrak{m}'\), il faut transformer la base composée des quatre nombres \NFolio{F77b}{89}ci-dessus en une autre composée seulement des deux nombres \(m''a''\), \(m''(b''+\theta)\). On y parvient (en vertu du \Go{de-F76-s4}{§ 4}), au moyen de quatre équations de la forme
\[\begin{aligned}mm'aa'&=pm''a''+qm''(b''+\theta),\\ mm'a(b'+\theta)&=p'm''a''+q'm''(b''+\theta),\\ mm'a'(b+\theta)&=p''m''a''+q''m''(b''+\theta),\\ mm'[bb'-5+(b+b')\theta]&=p'''m''a''+q'''m''(b''+\theta),\end{aligned}\]
où \(p\), \(p'\), \(\ldots\), \(q'''\) désignent huit nombres rationnels entiers tellement choisis que les six déterminants, formés avec ces nombres,
\[\begin{array}{lll}P=pq'-qp',&Q=pq''-qp'',&R=pq'''-qp''',\\ U=p''q'''-q''p''',&T=p'q'''-q'p''',&S=p'q''-q'p'',\end{array}\]
n'admettent aucun diviseur commun. Des quatre équations précédentes, dont chacune se décompose en deux autres, on conclura maintenant sans peine que ces six déterminants sont respectivement proportionnels aux six nombres
\[\begin{array}{lll}a,&a',&b'+b,\\ c,&c',&b'-b,\end{array}\]
\(c\) et \(c'\) étant déterminés par les équations
\[bb-ac=b'b'-a'c'=-5;\]
or, comme ces six nombres n'admettent non plus aucun diviseur commun\Fn{Il n'en serait pas toujours ainsi dans le domaine des nombres \(x+y\sqrt{-3}\).}, ils devront coïncider précisément avec ces six déterminants. Il s'ensuit de là, puisque l'on a \(q=0\), et que \(q'\), \(q''\), \(q'''\) ne peuvent avoir aucun diviseur commun, que l'on déterminera comme il suit le produit \(\mathfrak{m}''=\mathfrak{m}\mathfrak{m}'\) des deux facteurs donnés \(\mathfrak{m}\), \(\mathfrak{m}'\). Soit \(p\) le plus grand commun diviseur (positif) des trois nombres donnés
\[a=pq',\quad a'=pq'',\quad b+b'=pq''';\]
on aura
\[m''=pmm',\quad a''=\frac{aa'}{p^2}=q'q'',\] \NFolio{F77b}{90}et \(b''\) sera déterminé par les congruences
\[q'b''\equiv q'b',\quad q''b''\equiv q''b,\quad q'''b''\equiv\frac{bb'-5}{p}\Mod{a''};\]
puis on aura en même temps \(b''b''\equiv -5\Mod{a''}\), c'est-à-dire
\[b''b''-a''c''=-5,\]
\(c''\) désignant un nombre rationnel entier, et, d'après la dénomination employée par Gauss\Fn{\emph{Disquisitiones arithmeticæ}, art. 235, 242.}, la forme quadratique binaire \((a'',b'',c'')\) sera \emph{composée} des deux formes \((a,b,c)\) et \((a',b',c')\).

Des valeurs de \(m''\), \(a''\) on tire \(m''^2a''=m^2a.m'^2a'\), d'où ce théorème
\[N(\mathfrak{m}\mathfrak{m}')=N(\mathfrak{m})N(\mathfrak{m}');\]
en outre, il faut remarquer le cas particulier où \(\mathfrak{m}'\) est l'idéal \(\mathfrak{m}_1\) conjugué avec \(\mathfrak{m}\); des formules précédentes on déduit immédiatement ce résultat
\[\mathfrak{m}\mathfrak{m}_1=\mathfrak{o}N(\mathfrak{m}).\]

Les deux notions de la \emph{divisibilité} et de la \emph{multiplication} des idéaux sont maintenant liées entre elles de la manière suivante. Le produit \(\mathfrak{m}\mathfrak{m}'\) est divisible à la fois par \(\mathfrak{m}\) et par \(\mathfrak{m}'\), puisque, en vertu de la propriété II des idéaux, tous les produits \(\mu\mu'\), dont les facteurs sont contenus respectivement dans \(\mathfrak{m}\), \(\mathfrak{m}'\), appartiennent également à ces idéaux; on tirerait la même conclusion de la forme de l'idéal-produit trouvée plus haut. Réciproquement, si l'idéal \(\mathfrak{m}''=[m''a'',m''(b''+\theta)]\) est divisible par l'idéal \(\mathfrak{m}=[ma,m(b+\theta)]\), il existera un idéal \(\mathfrak{m}'\), et un seul, tel que l'on aura \(\mathfrak{m}\mathfrak{m}'=\mathfrak{m}''\); si l'on désigne, en effet, par \(\mathfrak{m}_1\) l'idéal conjugué de \(\mathfrak{m}\), et que l'on forme, d'après les règles précédentes, le produit
\[\mathfrak{m}_1\mathfrak{m}''=[m'''a',m'''(b'+\theta)],\]
il résulte, des trois congruences établies au commencement de ce paragraphe, que \(m'''\) est divisible par \(N(\mathfrak{m})=m^2a\), et par suite que \(m'''=m^2am'\), \(m'\) désignant un nombre entier; en joignant à cela le théorème précédent, que \(\mathfrak{m}\mathfrak{m}_1=\mathfrak{o}(m^2a)\), on en conclut aisément \NFolio{F77b}{91}que l'idéal \(\mathfrak{m}'=[m'a',m'(b'+\theta)]\), et lui seul, remplit la condition \(\mathfrak{m}\mathfrak{m}'=\mathfrak{m}''\). Il en résulte en même temps que l'égalité \(\mathfrak{m}\mathfrak{m}'=\mathfrak{m}\mathfrak{m}'''\) entraîne toujours l'égalité \(\mathfrak{m}'=\mathfrak{m}'''\).

Pour arriver maintenant à la conclusion de cette théorie, il ne nous reste plus qu'à introduire encore la notion suivante: un idéal \(\mathfrak{p}\), différent de \(\mathfrak{o}\) et n'ayant pour diviseur aucun autre idéal que \(\mathfrak{o}\) et \(\mathfrak{p}\), sera dit un \emph{idéal premier}. \(\eta\) étant un nombre déterminé, le système \(\mathfrak{r}\) de \emph{toutes} les racines \(\varrho\) de la congruence \(\eta\varrho\equiv 0\Mod{\mathfrak{p}}\) formera un idéal, parce qu'il possède les propriétés I et II; cet idéal \(\mathfrak{r}\) est un diviseur de \(\mathfrak{p}\), puisque tous les nombres contenus dans \(\mathfrak{p}\) sont aussi des racines de cette congruence; donc, si \(\mathfrak{p}\) est un idéal premier, \(\mathfrak{r}\) devra être ou \(=\mathfrak{o}\) ou \(=\mathfrak{p}\). Si le nombre donné \(\eta\) n'est pas contenu dans \(\mathfrak{p}\), le nombre \(1\), contenu dans \(\mathfrak{o}\), ne sera pas une racine de la congruence, et partant dans ce cas \(\mathfrak{r}\) ne sera pas \(=\mathfrak{o}\), mais \(=\mathfrak{p}\), c'est-à-dire que toutes les racines \(\varrho\) devront être contenues dans \(\mathfrak{p}\). Ainsi se trouve évidemment établi le théorème suivant\Fn{Ce théorème conduit aisément à la détermination de tous les idéaux premiers contenus dans \(\mathfrak{o}\), et ceux-ci correspondent exactement aux nombres premiers, existants et idéaux, énumérés dans le \Go{de-F76-s10}{§ 10}.} : « Un produit \(\eta\varrho\) de deux nombres \(\eta\), \(\varrho\) n'est contenu dans un idéal premier \(\mathfrak{p}\) que si l'un au moins des deux facteurs est contenu dans \(\mathfrak{p}\) ». Et de là résulte immédiatement cet autre théorème: « Si aucun des deux idéaux \(\mathfrak{m}\), \(\mathfrak{m}'\) n'est divisible par l'idéal premier \(\mathfrak{p}\), leur produit \(\mathfrak{m}\mathfrak{m}'\) ne sera pas non plus divisible par \(\mathfrak{p}\) »; car, puisqu'il y a dans \(\mathfrak{m}\), \(\mathfrak{m}'\) respectivement des nombres \(\mu\), \(\mu'\) qui ne sont pas contenus dans \(\mathfrak{p}\), il existera aussi dans \(\mathfrak{m}\mathfrak{m}'\) un nombre \(\mu\mu'\) qui ne sera pas non plus contenu dans \(\mathfrak{p}\).

En combinant le théorème que nous venons de démontrer avec les théorèmes précédents relatifs à la dépendance entre les notions de divisibilité et de multiplication des idéaux, et ayant égard à ce que, en dehors de \(\mathfrak{o}\), il n'existe aucun autre idéal dont la norme soit \(=1\), on arrive, par les mêmes raisonnements\Fn{\emph{Voir} \Name{Dirichlet}, \emph{Vorlesungen über Zahlentheorie}, § 8.} que dans la théorie des nombres rationnels, au théorème suivant: « Tout idéal différent de \(\mathfrak{o}\) ou est un idéal premier, ou peut se mettre, et cela d'une seule manière, sous la forme d'un produit d'un nombre fini d'idéaux premiers. » De ce théorème il résulte immédiatement qu'un idéal \(\mathfrak{m}''\) \NFolio{F77b}{92}est toujours divisible par un idéal \(\mathfrak{m}\) dans le cas, et seulement dans ce cas, où toutes les puissances d'idéaux premiers qui divisent \(\mathfrak{m}\) divisent aussi \(\mathfrak{m}''\). Si \(\mathfrak{m}=\mathfrak{o}\mu\) et \(\mathfrak{m}''=\mathfrak{o}\mu''\) sont des idéaux principaux, le même critérium décide aussi de la divisibilité du \emph{nombre} \(\mu''\) par le \emph{nombre} \(\mu\). Et ainsi la théorie de la divisibilité des nombres dans le domaine \(\mathfrak{o}\) se trouve ramenée à des lois fixes et simples.

Toute cette théorie peut s'appliquer presque mot pour mot à un domaine \(\mathfrak{o}\) quelconque composé de \emph{tous} les nombres entiers d'un corps quelconque \(\Omega\) du second degré, quand la notion de nombre \emph{entier} est définie comme elle l'a été dans l'Introduction\Fn{Le domaine, mentionné plus haut, des nombres \(x+y\sqrt{-3}\), où \(x\), \(y\) prennent toutes les valeurs rationnelles et entières, \emph{n'est pas} un domaine de cette nature; mais il constitue seulement \emph{une partie} du domaine \(\mathfrak{o}\) de tous les nombres \(x+y\varrho\), \(\varrho\) étant une racine de l'équation \(\varrho^2+\varrho+1=0\).}. Mais cette base de la théorie, bien qu'elle ne laisse rien à désirer du côté de la rigueur, n'est nullement celle que je me propose d'établir. On peut remarquer, en effet, que les démonstrations des propositions les plus importantes se sont appuyées sur la représentation des idéaux par l'\emph{expression} \([ma,m(b+\theta)]\) et sur la réalisation effective de la multiplication, c'est-à-dire sur un \emph{calcul} qui coïncide avec la composition des formes quadratiques binaires, enseignée par Gauss. Si l'on voulait traiter de la même manière tous les corps \(\Omega\) de degré quelconque, on se heurterait à de grandes difficultés, peut-être insurmontables. Mais, lors même qu'il n'en serait pas ainsi, une telle théorie, fondée sur le calcul, n'offrirait pas encore, ce me semble, le plus haut degré de perfection; il est préférable, comme dans la théorie moderne des fonctions, de chercher à tirer les démonstrations, non plus du calcul, mais immédiatement des concepts fondamentaux caractéristiques, et d'édifier la théorie de manière qu'elle soit, au contraire, en état de prédire les résultats du calcul (par exemple, la composition des formes décomposables de tous les degrés). Tel est le but que je vais poursuivre dans les Sections suivantes de ce Mémoire.

\NFolio{F77c}{144}\Head{\SecMark{F76-h413}{III. PROPRIÉTÉS GÉNÉRALES DES NOMBRES ALGÉBRIQUES ENTIERS}III.}
\Head{PROPRIÉTÉS GÉNÉRALES DES NOMBRES ALGÉBRIQUES ENTIERS.}
Dans cette Section nous considérerons d'abord le domaine de tous les nombres algébriques entiers; nous introduirons ensuite la notion du corps fini \(\Omega\), et nous déterminerons la constitution du domaine \(\mathfrak{o}\), composé de tous les nombres entiers du corps \(\Omega\).

\Head{\SecMark{F76-s13}{§ 13. –- Le domaine de tous les nombres algébriques entiers}§ 13. --- \emph{Le domaine de tous les nombres algébriques entiers.}}
Un nombre réel ou complexe \(\theta\) sera dit un nombre \emph{algébrique}, lorsqu'il satisfera à une équation
\[\theta^n+a_1\theta^{n-1}+a_2\theta^{n-2}+\ldots+a_{n-1}\theta+a_n=0,\]
de degré fini \(n\) et à coefficients rationnels \(a_1\), \(a_2\), \(\ldots\), \(a_{n-1}\), \(a_n\); si cette équation a pour coefficients des nombres \emph{rationnels entiers}, c'est-à-dire des nombres de la suite \(0\), \(\pm 1\), \(\pm 2\), \(\ldots\), \(\theta\) sera dit un nombre \emph{algébrique entier}, ou simplement un nombre \emph{entier}. Il \NFolio{F77c}{145}est clair que les nombres rationnels entiers appartiennent également aux nombres algébriques entiers, et que, réciproquement, si un nombre rationnel \(\theta\) est en même temps un nombre algébrique entier, il sera aussi, en vertu d'un théorème connu, contenu dans le domaine des nombres rationnels entiers \(0\), \(\pm 1\), \(\pm 2\), \(\ldots\). De la définition des nombres entiers on tire encore aisément les propositions suivantes:

1° Les nombres entiers se reproduisent par addition, soustraction et multiplication, c'est-à-dire que les sommes, les différences et les produits de deux nombres entiers quelconques \(\alpha\), \(\beta\) sont aussi des nombres entiers.

\emph{Démonstration.} --- Par suite de l'hypothèse, il existe deux équations de la forme
\[\begin{gathered}\varphi(\alpha)=\alpha^a+p_1\alpha^{a-1}+\ldots+p_{a-1}\alpha+p_a=0,\\ \psi(\beta)=\beta^b+q_1\beta^{b-1}+\ldots+q_{b-1}\beta+q_b=0,\end{gathered}\]
dans lesquelles tous les coefficients \(p\), \(q\) sont des nombres rationnels entiers. Posons maintenant \(ab=n\), et désignons par \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) tous les \(n\) produits \(\alpha^{a'}\beta^{b'}\), formés avec l'un des \(a\) nombres
\[1,\quad \alpha,\quad \alpha^2,\quad \ldots,\quad \alpha^{a-1},\]
et l'un des \(b\) nombres
\[1,\quad \beta,\quad \beta^2,\quad \ldots,\quad \beta^{b-1}.\]
En représentant maintenant par \(\omega\) l'un des trois nombres \(\alpha+\beta\), \(\alpha-\beta\), \(\alpha\beta\), on voit facilement que chacun des \(n\) produits \(\omega\omega_1\), \(\omega\omega_2\), \(\ldots\), \(\omega\omega_n\) peut se ramener soit immédiatement, soit à l'aide des équations \(\varphi(\alpha)=0\), \(\psi(\beta)=0\), à la forme
\[k_1\omega_1+k_2\omega_2+\ldots+k_n\omega_n,\]
\(k_1\), \(k_2\), \(\ldots\), \(k_n\) étant des nombres rationnels \emph{entiers}; on a donc \(n\) équations de la forme
\[\begin{array}{l}\omega\omega_1=k_1'\omega_1+k_2'\omega_2+\ldots+k_n'\omega_n,\\ \omega\omega_2=k_1''\omega_1+k_2''\omega_2+\ldots+k_n''\omega_n,\\ \hdotsfor{1},\\ \omega\omega_n=k_1^{(n)}\omega_1+k_2^{(n)}\omega_2+\ldots+k_n^{(n)}\omega_n,\end{array}\] \NFolio{F77c}{146}tous les coefficients \(k\) étant des nombres rationnels entiers; mais, par l'élimination des \(n\) nombres \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\), parmi lesquels se trouve aussi le nombre \(1\), différent de zéro, on tire de là l'équation
\[\begin{vmatrix}k_1'-\omega&k_2'&\ldots&k_n'\\ k_1''&k_2''-\omega&\ldots&k_n''\\ \hdotsfor{4}\\ k_1^{(n)}&k_2^{(n)}&\ldots&k_n^{(n)}-\omega\end{vmatrix}=0,\]
qui est évidemment de la forme
\[\omega^n+e_1\omega^{n-1}+\ldots+e_{n-1}\omega+e_n=0,\]
où les \(n\) coefficients \(e\) sont formés par addition, soustraction et multiplication au moyen des nombres \(k\), et par suite sont des nombres rationnels entiers. Donc \(\omega\), et partant chacun des trois nombres \(\alpha+\beta\), \(\alpha-\beta\), \(\alpha\beta\) est un nombre entier.

\Right{C. Q. F. D.}
2° Toute racine \(\omega\) d'une équation de la forme
\[F(\omega)=\omega^m+\alpha\omega^{m-1}+\beta\omega^{m-2}+\ldots+\varepsilon=0,\]
dont le coefficient du terme le plus élevé est l'unité, les autres coefficients \(\alpha\), \(\beta\), \(\ldots\), \(\varepsilon\) étant des nombres entiers, est pareillement un nombre entier.

\emph{Démonstration.} --- Par suite de l'hypothèse, les coefficients \(\alpha\), \(\beta\), \(\ldots\), \(\varepsilon\) sont racines d'équations
\[\begin{array}{l}\varphi(\alpha)=\alpha^a+p_1\alpha^{a-1}+\ldots+p_a=0,\\ \psi(\beta)=\beta^b+q_1\beta^{b-1}+\ldots+q_b=0,\\ \hdotsfor{1},\\ \chi(\varepsilon)=\varepsilon^e+s_1\varepsilon^{e-1}+\ldots+s_e=0,\end{array}\]
où tous les coefficients \(p\), \(q\), \(\ldots\), \(s\) désignent des nombres rationnels entiers. En posant maintenant \(n=mab\ldots e\), et désignant par \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) tous les \(n\) produits de la forme
\[\omega^{m'}\alpha^{a'}\beta^{b'}\ldots\varepsilon^{e'},\]
où les exposants rationnels entiers satisfont aux conditions
\[0\leqq m'<m,\quad 0\leqq a'<a,\quad 0\leqq b'<b,\quad \ldots,\quad 0\leqq e'<e,\] \NFolio{F77c}{147}il est facile de s'assurer que chacun des produits \(\omega\omega_1\), \(\omega\omega_2\), \(\ldots\), \(\omega\omega_n\) peut, soit immédiatement, soit à l'aide des équations \(F(\omega)=0\), \(\varphi(\alpha)=0\), \(\psi(\beta)=0\), \(\ldots\), \(\chi(\varepsilon)=0\), se ramener à la forme
\[k_1\omega_1+k_2\omega_2+\ldots+k_n\omega_n,\]
\(k_1\), \(k_2\), \(\ldots\), \(k_n\) représentant des nombres rationnels entiers. Or il suit de là, comme dans la démonstration du théorème précédent, que \(\omega\) est un nombre entier.

\Right{C. Q. F. D.}
Du dernier théorème il résulte, par exemple, que, si \(\alpha\) désigne un nombre entier quelconque, et \(r\), \(s\) des nombres rationnels entiers positifs, \(\sqrt[s]{\alpha^r}\) sera aussi un nombre entier.

\Head{\SecMark{F76-s14}{§ 14. –- La divisibilité des nombres entiers}§ 14. --- \emph{La divisibilité des nombres entiers.}}
Nous dirons qu'un nombre entier \(\alpha\) est \emph{divisible} par un nombre entier \(\beta\), lorsqu'on aura \(\alpha=\beta\gamma\), \(\gamma\) étant également un nombre entier. Nous exprimerons encore la même chose en disant que \(\alpha\) est un multiple de \(\beta\), ou que \(\beta\) divise \(\alpha\), ou que \(\beta\) est un facteur ou un diviseur de \(\alpha\). De cette définition et du théorème 1° du \Go{de-F76-s13}{§ 13} résultent, comme nous l'avons déjà fait voir dans l'\emph{Introduction}, ces deux propositions élémentaires:

1° Si \(\alpha\), \(\alpha'\) sont divisibles par \(\mu\), \(\alpha+\alpha'\) et \(\alpha-\alpha'\) seront aussi divisibles par \(\mu\);

2° Si \(\alpha'\) est divisible par \(\alpha\) et \(\alpha\) divisible par \(\mu\), \(\alpha'\) sera aussi divisible par \(\mu\).

Mais il faut accorder une attention particulière aux \emph{unités}, c'est-à-dire aux nombres entiers qui divisent \emph{tous} les nombres entiers; une unité \(\varepsilon\) devra ainsi diviser le nombre \(1\), et réciproquement il est évident que tout diviseur \(\varepsilon\) du nombre \(1\) est une unité, puisque tout nombre entier est divisible par l'unité \(1\), et par suite aussi (en vertu de la proposition 2° ci-dessus) divisible par \(\varepsilon\). On voit en même temps que tout produit ou tout quotient de deux unités est lui-même une unité.

Si chacun des deux nombres entiers \(\alpha\) et \(\alpha'\), différents de zéro, est divisible par l'autre, on aura \(\alpha'=\alpha\varepsilon\), \(\varepsilon\) étant une unité; et réciproquement, si \(\varepsilon\) est une unité, chacun des deux nombres entiers \(\alpha\) et \(\alpha'=\alpha\varepsilon\) sera divisible par l'autre. Nous donnerons à deux \NFolio{F77c}{148}nombres de cette nature \(\alpha\), \(\alpha'\) le nom d'\emph{associés}, et il est clair que deux nombres quelconques associés avec un troisième sont associés entre eux. Dans toutes les questions qui se rapportent seulement à la divisibilité, tous les nombres associés se comportent comme un seul et même nombre; si, en effet, \(\alpha\) est divisible par \(\beta\), tout nombre associé avec \(\alpha\) sera aussi divisible par tout nombre associé avec \(\beta\).

Un examen plus approfondi ferait voir que deux nombres entiers, \(\alpha\), \(\beta\), qui ne sont pas tous les deux nuls, ont un \emph{plus grand} commun diviseur, qui peut se mettre sous la forme \(\alpha\alpha'+\beta\beta'\), et\Sic{d043}\(\alpha'\) et \(\beta'\) étant des nombres entiers. Mais ce théorème important n'est nullement facile à démontrer à l'aide des principes exposés jusqu'ici, tandis que plus tard (\Go{de-F76-s30}{§ 30}) on pourra le déduire très-simplement de la théorie des idéaux. Je terminerai donc ces considérations préliminaires sur le domaine de \emph{tous} les nombres entiers, par cette remarque, qu'il n'existe dans ce domaine absolument aucun nombre possédant le caractère des \emph{nombres premiers}; car, si \(\alpha\) est un nombre entier quelconque différent de zéro, et qui ne soit non plus une unité, on pourra le décomposer d'une infinité de manières en facteurs qui seront des nombres entiers et qui en même temps ne seront pas des unités; ainsi, par exemple, on a \(\alpha=\sqrt{\alpha}.\sqrt{\alpha}\), ou encore \(\alpha=\beta_1\beta_2\), \(\beta_1\) et \(\beta_2\) étant les deux racines \(\beta\) de l'équation \(\beta^2-\beta+\alpha=0\); or il résulte du théorème 2° du \Go{de-F76-s13}{§ 13} que \(\sqrt{\alpha}\), \(\beta_1\), \(\beta_2\) sont des nombres entiers en même temps que \(\alpha\).

\Head{\SecMark{F76-s15}{§ 15. –- Corps finis}§ 15. --- \emph{Corps finis.}}
La propriété d'être décomposables d'une infinité de manières, que nous venons de signaler et qui se présente dans le domaine comprenant tous les nombres entiers, disparaît de nouveau dès que l'on se borne à considérer les nombres entiers renfermés dans un \emph{corps fini}. Il faut d'abord définir l'étendue et la nature d'un tel corps.

Tout nombre algébrique \(\theta\), que ce soit ou non un nombre entier, satisfait évidemment à une infinité d'équations différentes à coefficients rationnels, c'est-à-dire qu'il y a une infinité de fonctions entières \NFolio{F77c}{149}\(F(t)\) d'une variable \(t\) qui s'évanouissent pour \(t=\theta\), et dont les coefficients sont rationnels. Mais, parmi toutes ces fonctions \(F(t)\), il doit nécessairement y en avoir une \(f(t)\) dont le degré \(n\) soit \emph{le plus petit possible}, et de la méthode connue de la division de ces sortes de fonctions il résulte immédiatement que chacune des fonctions \(F(t)\) doit être divisible algébriquement par cette fonction \(f(t)\), et que \(f(t)\) ne peut être divisible par aucune fonction entière de degré moindre à coefficients rationnels. Pour cette raison, la fonction \(f(t)\) et aussi l'équation \(f(\theta)=0\) seront appelées \emph{irréductibles}, et il est clair, en même temps, que les \(n\) nombres \(1\), \(\theta^1\), \(\theta^2\), \(\ldots\), \(\theta^{n-1}\) formeront un \emph{système irréductible} (\Go{de-F76-s4}{§ 4}, 1°).

Considérons maintenant l'ensemble \(\Omega\) de tous les nombres \(\omega\) de la forme \(\varphi(\theta)\), en désignant par
\[\varphi(t)=x_0+x_1t+x_2t^2+\ldots+x_{n-1}t^{n-1}\]
toute fonction entière quelconque de \(t\) à coefficients rationnels, entiers ou fractionnaires, \(x_0\), \(x_1\), \(x_2\), \(\ldots\), \(x_{n-1}\), dont le degré est \(<n\), et remarquons d'abord que tout nombre de cette espèce \(\omega=\varphi(\theta)\), en vertu de l'irréductibilité de \(f(t)\), ne peut se mettre sous cette forme que d'une seule manière. On fait voir ensuite aisément que ces nombres \(\omega\) se reproduisent toujours par les \emph{opérations rationnelles}, c'est-à-dire par addition, soustraction, multiplication et division. Pour les deux premières opérations, cela résulte évidemment de la forme commune \(\varphi(\theta)\) de tous les nombres \(\omega\), et pour la multiplication il suffit de remarquer que tout nombre de la forme \(\psi(\theta)\), \(\psi(t)\) étant une fonction entière de degré \emph{quelconque}, à coefficients rationnels, est également un nombre \(\omega\); car, si l'on divise \(\psi(t)\) par \(f(t)\), le reste de la division sera une fonction \(\varphi(t)\) de l'espèce indiquée plus haut, et l'on aura en même temps \(\psi(\theta)=\varphi(\theta)\). Pour traiter enfin le cas de la division, on n'a plus qu'à faire voir encore que, si \(\omega=\varphi(\theta)\) est différent de zéro, sa valeur réciproque \(\omega^{-1}\) appartient aussi au système \(\Omega\); or \(\varphi(t)\) n'ayant aucun diviseur commun avec la fonction irréductible \(f(t)\), la méthode par laquelle on chercherait le plus grand commun diviseur des fonctions \(f(t)\), \(\varphi(t)\) fournit, comme on sait, deux fonctions entières \(f_1(t)\), \(\varphi_1(t)\), à coefficients rationnels, qui satisfont à l'identité \NFolio{F77c}{150}\[f(t)f_1(t)+\varphi(t)\varphi_1(t)=1,\]
d'où résulte, pour \(t=\theta\), la vérité de l'énoncé précédent.

J'appellerai \emph{corps} tout système \(A\) de nombres \(a\) (ne s'annulant pas tous), tel que les sommes, les différences, les produits et les quotients de deux quelconques de ces nombres \(a\) appartiennent au système \(A\). L'exemple le plus simple d'un corps est celui du système de tous les nombres rationnels, et il est aisé de reconnaître que ce corps est contenu dans tout autre corps \(A\); car, si l'on choisit à volonté un nombre \(a\) du corps \(A\), différent de zéro, il faut, suivant la définition, que le quotient \(1\) des deux nombres \(a\) et \(a\) appartienne également au corps \(A\), d'où résulte immédiatement la proposition énoncée, tous les nombres rationnels pouvant être engendrés au moyen du nombre \(1\) par des additions, des soustractions, des multiplications et des divisions répétées.

D'après ce que nous avons démontré plus haut relativement aux nombres \(\omega=\varphi(\theta)\), notre système \(\Omega\) formera donc aussi un corps; les nombres rationnels se tirent de \(\varphi(\theta)\), en annulant tous les coefficients \(x_1\), \(x_2\), \(\ldots\), \(x_{n-1}\) qui suivent \(x_0\). Un corps \(\Omega\) qui est produit, de la manière indiquée, par une équation irréductible \(f(\theta)=0\) du degré \(n\), nous l'appellerons un corps \emph{fini}\Fn{Si l'on entend par diviseur d'un corps \(A\) tout corps \(B\) dont tous les nombres sont contenus aussi dans \(A\), un corps fini pourra être encore défini comme un corps qui ne possède qu'un nombre fini de diviseurs. En employant ici le mot \emph{diviseur} (et le mot \emph{multiple}) dans un sens directement opposé à celui que nous lui avons attaché, en parlant des modules et des idéaux, il ne pourra sûrement en résulter aucune confusion.}, et le nombre \(n\) sera dit son \emph{degré}. Un tel corps \(\Omega\) contient \(n\) nombres indépendants entre eux, par exemple, les nombres \(1\), \(\theta\), \(\theta^2\), \(\ldots\), \(\theta^{n-1}\), tandis que \(n+1\) nombres quelconques du corps formeront évidemment un système réductible (\Go{de-F76-s4}{§ 4}, 1°); cette propriété, jointe à la notion de corps, pourrait aussi servir de définition pour un corps \(\Omega\) du \(n^{\text{ième}}\) degré; je n'entrerai pas toutefois dans la démonstration de cette assertion.

Si l'on choisit maintenant arbitrairement \(n\) nombres
\[\omega_1=\varphi_1(\theta),\quad \omega_2=\varphi_2(\theta),\quad \ldots,\quad \omega_n=\varphi_n(\theta)\] \NFolio{F77c}{151}du corps \(\Omega\), ces nombres (d'après le \Go{de-F76-s4}{§ 4}, 2°) formeront toujours, et seulement alors, un système irréductible, lorsque le déterminant formé avec les \(n^2\) coefficients rationnels \(x\) sera différent de zéro; dans ce cas, nous appellerons le système des \(n\) nombres \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) une \emph{base du corps} \(\Omega\); alors il est évident que tout nombre \(\omega=\varphi(\theta)\) peut toujours, et d'une seule manière, se mettre sous la forme
\[\omega=h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n,\]
les coefficients \(h_1\), \(h_2\), \(\ldots\), \(h_n\) étant des nombres rationnels, entiers ou fractionnaires, et réciproquement, tous les nombres \(\omega\) de cette forme sont contenus dans \(\Omega\); les coefficients rationnels \(h_1\), \(h_2\), \(\ldots\), \(h_n\) seront dits les \emph{coordonnées du nombre} \(\omega\) par rapport à cette base.

\Head{\SecMark{F76-s16}{§ 16. –- Corps conjugués}§ 16. --- \emph{Corps conjugués.}}
On entend ordinairement par \emph{substitution} un acte par lequel les objets d'une étude ou les éléments d'une recherche sont remplacés par des objets ou des éléments correspondants, et l'on dit que les anciens éléments se changent, par la substitution, dans les nouveaux éléments. Soit maintenant \(\Omega\) un corps \emph{quelconque}; nous entendrons par une \emph{permutation de} \(\Omega\) une substitution par laquelle chaque nombre déterminé contenu dans \(\Omega\),
\[\alpha,\quad \beta,\quad \alpha+\beta,\quad \alpha-\beta,\quad \alpha\beta,\quad \frac{\alpha}{\beta},\]
se change dans un nombre déterminé correspondant
\[\alpha',\quad \beta',\quad (\alpha+\beta)',\quad (\alpha-\beta)',\quad (\alpha\beta)',\quad \left(\frac{\alpha}{\beta}\right)',\]
et cela de telle manière que les deux conditions
\[(\alpha+\beta)'=\alpha'+\beta',\tag{1}\]
\[(\alpha\beta)'=\alpha'\beta'\tag{2}\]
soient remplies, et que les nombres substitués \(\alpha'\), \(\beta'\), \(\ldots\) ne s'annulent pas tous. Nous allons faire voir que l'ensemble \(\Omega'\) de ces derniers nombres forme un nouveau \emph{corps}, et que la permutation satisfait \NFolio{F77c}{152}aussi aux deux conditions suivantes:
\[(\alpha-\beta)'=\alpha'-\beta',\tag{3}\]
\[\left(\frac{\alpha}{\beta}\right)'=\frac{\alpha'}{\beta'}.\tag{4}\]
Si l'on désigne, en effet, par \(\alpha'\), \(\beta'\) deux nombres quelconques du système \(\Omega'\), il existera dans le corps \(\Omega\) deux nombres \(\alpha\), \(\beta\), qui par la permutation se changeront respectivement en \(\alpha'\), \(\beta'\); or les nombres \(\alpha+\beta\), \(\alpha\beta\) étant également contenus dans \(\Omega\), il résulte de (1) et de (2) que les nombres \(\alpha'+\beta'\), \(\alpha'\beta'\) seront aussi contenus dans \(\Omega'\); donc les nombres du système \(\Omega'\) se produisent\Sic{d044} par addition et multiplication. De plus, les nombres \(\alpha=(\alpha-\beta)+\beta\) et \(\alpha-\beta\) étant pareillement contenus dans \(\Omega\), il résulte de (1) que
\[\alpha'=(\alpha-\beta)'+\beta',\]
ce qui constitue la condition (3); donc les nombres du système \(\Omega'\) se reproduisent aussi par soustraction. Enfin, si \(\beta'\) est différent de zéro, alors, en vertu de (1), \(\beta\) sera aussi différent de zéro, et par suite \(\frac{\alpha}{\beta}\) est un nombre déterminé appartenant au corps \(\Omega\); comme on a maintenant \(\alpha=\left(\frac{\alpha}{\beta}\right)\beta\), il résulte de (2) que l'on a aussi \(\alpha'=\left(\frac{\alpha}{\beta}\right)'\beta'\), ce qui constitue la condition (4); donc les nombres du système \(\Omega'\) se reproduisent aussi par division, et par suite \(\Omega'\) est un corps.

\Right{C. Q. F. D.}
Remarquons maintenant, de plus, que, si \(\beta'=0\), on devra avoir aussi \(\beta=0\); car autrement \emph{tout} nombre \(\alpha\) du corps \(\Omega\) pourrait se mettre sous la forme \(\left(\frac{\alpha}{\beta}\right)\beta\), d'où résulterait \(\alpha'=\left(\frac{\alpha}{\beta}\right)'\beta'=0\), tandis que nous avons, au contraire, admis que les nombres \(\alpha'\) du système \(\Omega'\) ne s'annulent pas tous. Il suit de là évidemment, en ayant égard à (3), que, par une permutation, deux nombres \emph{différents} \(\alpha\), \(\beta\) du corps \(\Omega\) se changeront aussi en deux nombres \emph{différents} \(\alpha'\), \(\beta'\) du corps \(\Omega'\), et qu'ainsi chaque nombre déterminé \(\alpha'\) du corps \(\Omega'\) ne correspond qu'à un seul nombre complétement déterminé \(\alpha\) du corps \(\Omega\). La correspondance peut donc être renversée d'une manière univoque, et la substitution par laquelle chaque nombre déterminé \(\alpha'\) du corps \(\Omega'\) se changera dans le nombre correspondant \NFolio{F77c}{153}\(\alpha\) du corps \(\Omega\) sera une \emph{permutation du corps} \(\Omega'\), puisqu'elle satisfera aux conditions caractéristiques (1) et (2). Chacune de ces deux permutations sera dite \emph{l'inverse} de l'autre; nous appellerons, de plus, \(\Omega\) et \(\Omega'\) des \emph{corps conjugués}, et de même deux nombres correspondants quelconques \(\alpha\), \(\alpha'\) des \emph{nombres conjugués}. Il existe évidemment pour chaque corps \(\Omega\) une permutation que nous nommerons la permutation \emph{identique} de \(\Omega\), et qui consiste en ce que chaque nombre du corps \(\Omega\) sera remplacé par lui-même; donc tout corps est conjugué à lui-même. En outre, il est facile de s'assurer que deux corps conjugués à un troisième sont aussi conjugués entre eux; car, si chaque nombre \(\alpha\) du corps \(\Omega\) se change, par une permutation \(P\), en un nombre \(\alpha'\) du corps \(\Omega'\), et que pareillement chaque nombre \(\alpha'\) de ce dernier se change, par une permutation \(P'\), en un nombre \(\alpha''\) du corps \(\Omega''\), il est clair que la substitution par laquelle chaque nombre \(\alpha\) du corps \(\Omega\) se change dans le nombre correspondant \(\alpha''\) du corps \(\Omega''\) est également une \emph{permutation} du corps \(\Omega\), et nous la désignerons par \(PP'\). Si l'on désigne par \(P^{-1}\) la permutation inverse de \(P\), alors \(PP^{-1}\) sera la permutation identique de \(\Omega\), et \(\Omega''\) se changera en \(\Omega\) par la permutation
\[(PP')^{-1}=P'^{-1}P^{-1}.\]

Nous avons déjà remarqué que chaque corps renferme tous les nombres rationnels, et il est aisé de montrer que chacun de ceux-ci, par une permutation du corps, se change toujours en lui-même; car, si l'on prend \(\alpha=\beta\), il résulte de (4) que l'on aura \(1'=1\); or, tout nombre rationnel pouvant être engendré du nombre \(1\) par une série d'opérations rationnelles, notre proposition s'ensuit immédiatement des propriétés (1), (2), (3), (4). Soit de plus \(\theta\) un nombre quelconque du corps \(\Omega\), et \(R(t)\) une fonction rationnelle quelconque de la variable \(t\) à coefficients rationnels; le nombre \(\omega=R(\theta)\), au cas où le dénominateur de la fonction \(R(t)\) ne s'annule pas pour \(t=\theta\), sera aussi contenu dans \(\Omega\), et si, par une permutation du corps, \(\theta\) se change dans le nombre \(\theta'\), alors le nombre \(\omega\), étant formé par des opérations rationnelles exécutées sur le nombre \(\theta\) et sur les coefficients rationnels de \(R(t)\), se changera, par la même permutation, dans le nombre \(\omega'=R(\theta')\). De là résulte immédiatement que, si \(\theta\) est un nombre algébrique et satisfait, par suite, à une équation de la forme \(0=F(\theta)\) dont les coefficients soient \NFolio{F77c}{154}des nombres rationnels, on devra avoir aussi \(0=F(\theta')\); donc tout nombre \(\theta'\) conjugué à un nombre algébrique \(\theta\) est également un nombre algébrique; et si \(\theta\) est un nombre entier, \(\theta'\) sera aussi un nombre entier.

Après ces considérations générales, qui sont relatives à \emph{tous} les corps, revenons à notre exemple, où il s'agit d'un corps fini \(\Omega\), de degré \(n\), et proposons-nous le problème de trouver \emph{toutes} les permutations de \(\Omega\). Tous les nombres \(\omega\) d'un tel corps \(\Omega\) étant, d'après le \Go{de-F76-s15}{§ 15}, de la forme \(\varphi(\theta)\), \(\theta\) désignant une racine d'une équation irréductible \(0=f(\theta)\) du degré \(n\), une permutation de \(\Omega\), en vertu de ce qui précède, sera déjà complétement déterminée par le choix de la racine \(\theta'\) de l'équation \(0=f(\theta')\), dans laquelle \(\theta\) se change, puisqu'en même temps tout nombre \(\omega=\varphi(\theta)\) devra se changer en \(\omega'=\varphi(\theta')\). Réciproquement, si l'on choisit pour \(\theta'\) une racine quelconque de l'équation \(0=f(\theta')\), et que l'on remplace chaque nombre \(\omega=\varphi(\theta)\) du corps \(\Omega\) par le nombre correspondant \(\omega'=\varphi(\theta')\), cette substitution sera réellement une permutation de \(\Omega\), c'est-à-dire qu'elle satisfera aux conditions (1) et (2). Pour le démontrer, désignons par \(\varphi_1(t)\), \(\varphi_2(t)\), \(\ldots\) des fonctions spéciales quelconques, de la forme \(\varphi(t)\); si l'on a maintenant
\[\alpha=\varphi_1(\theta),\quad \beta=\varphi_2(\theta),\quad \alpha+\beta=\varphi_3(\theta),\quad \alpha\beta=\varphi_4(\theta),\]
et par suite
\[\alpha'=\varphi_1(\theta'),\quad \beta'=\varphi_2(\theta'),\quad (\alpha+\beta)'=\varphi_3(\theta'),\quad (\alpha\beta)'=\varphi_4(\theta'),\]
il résulte des équations
\[\varphi_3(\theta)=\varphi_1(\theta)+\varphi_2(\theta),\quad \varphi_4(\theta)=\varphi_1(\theta)\varphi_2(\theta),\]
et de l'irréductibilité de la fonction \(f(t)\), que l'on aura identiquement
\[\varphi_3(t)=\varphi_1(t)+\varphi_2(t),\quad \varphi_4(t)=\varphi_1(t)\varphi_2(t)+\varphi_5(t)f(t),\]
ce qui donne, en faisant \(t=\theta'\), les équations (1) et (2) qu'il s'agissait de démontrer. Si donc on pose
\[f(t)=(t-\theta')(t-\theta'')\ldots(t-\theta^{(n)}),\]
les \(n\) racines \(\theta'\), \(\theta''\), \(\ldots\), \(\theta^{(n)}\) seront inégales, puisque la fonction \NFolio{F77c}{155}irréductible \(f(t)\) ne peut avoir aucun diviseur commun avec sa dérivée \(f'(t)\), et à chacune d'elles correspondra une permutation \(P'\), \(P''\), \(\ldots\), \(P^{(n)}\) du corps \(\Omega\), de telle manière que, par la permutation \(P^{(r)}\), chaque nombre \(\omega=\varphi(\theta)\) du corps \(\Omega\) se change dans le nombre conjugué \(\omega^{(r)}=\varphi(\theta^{(r)})\) du corps conjugué \(\Omega^{(r)}\). Pour éviter les malentendus, nous ferons observer que ces \(n\) corps conjugués \(\Omega^{(r)}\), bien qu'ils se déduisent de \(\Omega\) par \(n\) permutations \emph{différentes}, peuvent très-bien être cependant identiques entre eux quant à l'ensemble des nombres qu'ils contiennent, soit en partie, soit en totalité; s'ils sont tous identiques, \(\Omega\) sera dit un \emph{corps de Galois} ou bien un \emph{corps normal}. Les principes algébriques de Galois consistent en ce que l'étude des corps finis quelconques est ramenée à celle des corps normaux; mais le manque d'espace ne me permet pas maintenant de m'étendre davantage sur ce sujet.

\Head{\SecMark{F76-s17}{§ 17. –- Normes et discriminants}§ 17. --- \emph{Normes et discriminants.}}
Par la \emph{norme} \(N(\omega)\) d'un nombre quelconque \(\omega\) du corps \(\Omega\) de degré \(n\) nous entendrons le produit
\[N(\omega)=\omega'\omega''\ldots\omega^{(n)}\tag{1}\]
des \(n\) nombres conjugués \(\omega'\), \(\omega''\), \(\ldots\), \(\omega^{(n)}\), dans lesquels \(\omega\) se change par les permutations \(P'\), \(P''\), \(\ldots\), \(P^{(n)}\). Elle ne peut s'annuler que si l'on a \(\omega=0\). Si \(\omega\) est un nombre rationnel, alors tous les \(n\) nombres \(\omega^{(r)}\) seront égaux à \(\omega\), et par suite la norme d'un nombre rationnel est la \(n^{\text{ième}}\) puissance de ce nombre. Si \(\alpha\), \(\beta\) sont deux nombres quelconques du corps \(\Omega\), on aura \((\alpha\beta)^{(r)}=\alpha^{(r)}\beta^{(r)}\), et par conséquent
\[N(\alpha\beta)=N(\alpha)N(\beta).\tag{2}\]

Par le \emph{discriminant} \(\Delta(\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_n)\) d'un système quelconque de \(n\) nombres \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) du corps \(\Omega\), nous entendrons le carré
\[\Delta(\alpha_1, \alpha_2, \ldots, \alpha_n)=(\sum\pm\alpha_1'\alpha_2''\ldots\alpha_n^{(n)})^2\tag{3}\]
du déterminant formé avec les \(n^2\) nombres \(\alpha_{\iota}^{(r)}\). De là résulte, en vertu d'une proposition bien connue de la théorie des déterminants, \NFolio{F77c}{156}la relation
\[\Delta(1, \theta, \theta^2, \ldots, \theta^{n-1})=(-1)^{\frac{1}{2}n(n-1)}N[f'(\theta)],\tag{4}\]
et comme \(f'(\theta)\) ne peut pas, à cause de l'irréductibilité de la fonction \(f(t)\), devenir égale à zéro, il s'ensuit que le discriminant (4) a une valeur différente de zéro.

Si maintenant les \(n\) nombres \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) forment une \emph{base} du corps \(\Omega\) (\Go{de-F76-s15}{§ 15}), et que
\[\omega=h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n,\]
soit un nombre quelconque de ce corps, alors, puisque ses coordonnées \(h_1\), \(h_2\), \(\ldots\), \(h_n\) sont des nombres rationnels, la permutation \(P^{(r)}\) changera \(\omega\) dans le nombre
\[\omega^{(r)}=h_1\omega_1^{(r)}+h_2\omega_2^{(r)}+\ldots+h_n\omega_n^{(r)},\]
et l'on tire de là
\[\Delta(\alpha_1, \alpha_2, \ldots, \alpha_n)=a^2\Delta(\omega_1, \omega_2, \ldots, \omega_n),\tag{5}\]
\(a\) désignant le déterminant formé avec les \(n^2\) coordonnées des \(n\) nombres \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\). On en conclut d'abord que le discriminant de la base \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) ne peut s'évanouir, parce que, autrement, \emph{tout} discriminant devrait s'évanouir, tandis que, au contraire, on a fait voir plus haut que \(\Delta(1,\penalty300  \theta,\penalty300  \ldots,\penalty300  \theta^{n-1})\) est différent de zéro. Il s'ensuit en même temps que \(\Delta(\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_n)\) s'annule toujours, et seulement alors quand les nombres \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) sont dépendants les uns des autres (\Go{de-F76-s4}{§ 4}, 2°), et par suite ne forment pas une base de \(\Omega\).

Puisque les nombres du corps se reproduisent par multiplication, on pourra poser, \(\mu\) étant un nombre quelconque compris dans \(\Omega\),
\[\left\{\begin{aligned} \mu\omega_1&=m_{1,1}\omega_1+m_{2,1}\omega_2+\ldots+m_{n,1}\omega_n,\\ \mu\omega_2&=m_{1,2}\omega_1+m_{2,2}\omega_2+\ldots+m_{n,2}\omega_n,\\ \hdotsfor{2},\\ \mu\omega_n&=m_{1,n}\omega_1+m_{2,n}\omega_2+\ldots+m_{n,n}\omega_n, \end{aligned}\right.\tag{6}\]
où les \(n^2\) coordonnées \(m_{\iota,\iota'}\) sont des nombres rationnels; de là résultent, \NFolio{F77c}{157}par les \(n\) permutations \(P^{(r)}\), \(n^2\) nouveaux nombres de la forme
\[\mu^{(r)}\omega_i^{(r)}=m_{1,i}\omega_1^{(r)}+m_{2,i}\omega_2^{(r)}+\ldots+m_{n,i}\omega_n^{(r)},\]
et, comme leur déterminant est
\[N(\mu)\sum\pm\omega_1'\omega_2''\ldots\omega_n^{(n)}=\sum\pm m_{1,1}m_{2,2}\ldots m_{n,n}.\sum\pm\omega_1'\omega_2''\ldots\omega_n^{(n)},\]
on en conclut
\[N(\mu)=\sum\pm m_{1,1}m_{2,2}\ldots m_{n,n},\tag{7}\]
puisque le déterminant
\[\sum\pm\omega_1'\omega_2''\ldots\omega_n^{(n)}=\sqrt{\Delta(\omega_1, \omega_2, \ldots, \omega_n)}\]
n'est pas nul.

Il suit de là que toute norme est un nombre \emph{rationnel}, et la même conséquence, en vertu de (4) et (5), s'applique aussi à tout discriminant; ces deux propositions auraient pu aussi se déduire de la théorie de la transformation des fonctions symétriques, dont j'ai, à dessein, évité ici de me servir.

Si l'on remplace, dans les équations (6), le nombre \(\mu\) par \(\mu-z\), \(z\) étant un nombre rationnel quelconque, les coordonnées \(m_{\iota,\iota'}\) n'éprouveront aucun changement, à l'exception des coordonnées \(m_{i,i}\), qui se trouvent sur la diagonale, et qui devront être remplacées par \(m_{i,i}-z\). Le théorème (7) se trouve ainsi changé dans l'égalité
\[\begin{vmatrix} m_{1,1}-z & m_{2,1} & \ldots & m_{n,1}\\ m_{1,2} & m_{2,2}-z & \ldots & m_{n,2}\\ \ldots & \ldots & \ldots & \ldots\\ m_{1,n} & m_{2,n} & \ldots & m_{n,n}-z \end{vmatrix}=(\mu'-z)(\mu''-z)\ldots(\mu^{(n)}-z),\]
laquelle, ayant lieu pour \emph{toute} valeur rationnelle de \(z\), devra nécessairement être une \emph{identité} relativement à \(z\). On voit en même temps que les \(n\) nombres \(\mu'\), \(\mu''\), \(\ldots\), \(\mu^{(n)}\), conjugués à un nombre \(\mu\), forment l'ensemble des racines d'une équation du \(n^{\text{ième}}\) degré, dont les coefficients sont des nombres rationnels.

\NFolio{F77c}{158}\Head{\SecMark{F76-s18}{§ 18. –- Le domaine o de tous les nombres entiers d'un corps fini }§ 18. --- \emph{Le domaine \(\mathfrak{o}\) de tous les nombres entiers d'un corps fini \(\Omega\).}}
Après ces préliminaires, nous allons passer à l'objet même que nous avons en vue, savoir, la considération de tous les nombres \emph{entiers} contenus dans le corps \(\Omega\) du degré \(n\), nombres dont nous désignerons l'ensemble par \(\mathfrak{o}\). Puisque les sommes, les différences et les produits de deux nombres entiers quelconques (d'après le \Go{de-F76-s13}{§ 13}, 1°) sont encore des nombres entiers et (en vertu du \Go{de-F76-s15}{§ 15}) sont aussi compris dans \(\Omega\), les nombres du domaine \(\mathfrak{o}\), parmi lesquels se trouvent aussi tous les nombres \emph{rationnels} entiers, se reproduiront aussi par addition, soustraction et multiplication. Mais il s'agit avant tout de mettre tous ces nombres sous une forme commune et simple. On y est conduit par les considérations suivantes:

Tout nombre algébrique \(\omega\) étant racine d'une équation de la forme
\[c\omega^m+c_1\omega^{m-1}+\ldots+c_{m-1}\omega+c_m=0,\]
dont les coefficients \(c\), \(c_1\), \(\ldots\), \(c_{m-1}\), \(c_m\) sont des nombres rationnels entiers, il en résulte, en multipliant par \(c^{m-1}\), que tout nombre \(\omega\) de cette espèce au moyen de la multiplication par un nombre rationnel entier \(c\), différent de zéro, peut être changé en un nombre entier \(c\omega\). Si maintenant les \(n\) nombres \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) forment une base du corps \(\Omega\), on pourra prendre les nombres rationnels \(a_1\), \(a_2\), \(\ldots\), \(a_n\), différents de zéro, de telle manière que les \(n\) nombres
\[\alpha_1=a_1\omega_1,\quad \alpha_2=a_2\omega_2,\quad \ldots,\quad \alpha_n=a_n\omega_n\]
deviennent des nombres \emph{entiers}, et ceux-ci évidemment formeront encore une base du corps \(\Omega\), puisqu'ils sont (en vertu du \Go{de-F76-s4}{§ 4}, 2°) indépendants les uns des autres. Par conséquent (d'après le \Go{de-F76-s17}{§ 17}), leur discriminant \(\Delta(\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_n)\) sera un nombre rationnel, et même \emph{entier}, différent de zéro, puisque, suivant sa définition, il est formé par addition, soustraction et multiplication de nombres tous entiers \(\alpha_i^{(r)}\). On obtient, de plus, tous les nombres \(\omega\) du corps \(\Omega\), en faisant prendre, dans l'expression
\[\omega=x_1\alpha_1+x_2\alpha_2+\ldots+x_n\alpha_n,\] \NFolio{F77c}{159}aux coefficients \(x_1\), \(x_2\), \(\ldots\), \(x_n\) toutes les valeurs rationnelles; si on ne leur attribue que des valeurs rationnelles \emph{entières}, on est certain alors de n'obtenir que des nombres \emph{entiers} \(\omega\) (\Go{de-F76-s13}{§ 13}, 1°); mais il est très-possible que l'on ne puisse pas représenter de cette manière \emph{tous} les nombres entiers du corps \(\Omega\). A ce cas se rapporte ce théorème très-important:

\emph{S'il existe un nombre entier \(\beta\) de la forme}
\[\beta=\frac{k_1\alpha_1+k_2\alpha_2+\ldots+k_n\alpha_n}{k},\]
\emph{\(k\), \(k_1\), \(k_2\), \(\ldots\), \(k_n\) étant des nombres rationnels entiers sans diviseur commun, il existera une base du corps \(\Omega\), formée de \(n\) nombres entiers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\), qui satisfera à la condition}
\[\Delta(\alpha_1, \alpha_2, \ldots, \alpha_n)=k^2\Delta(\beta_1, \beta_2, \ldots, \beta_n).\]

\emph{Démonstration.} --- Puisque \(\beta\), \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) sont des nombres entiers, ils formeront la base d'un module \(\mathfrak{b}=[\beta,\penalty300  \alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_n]\), ne contenant que des nombres entiers du corps \(\Omega\); mais comme, de ces \(n+1\) nombres, \(n\) seulement sont indépendants entre eux, il existera (\Go{de-F76-s4}{§ 4}, 5°) \(n\) nombres indépendants \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\), qui formeront une base du même module \(\mathfrak{b}=[\beta_1,\penalty300  \beta_2,\penalty300  \ldots,\penalty300  \beta_n]\), et qui seront, par suite, des nombres entiers du corps. On aura donc \(n+1\) égalités de la forme
\[\begin{aligned} \beta&=c_1\beta_1+c_2\beta_2+\ldots+c_n\beta_n,\\ \alpha_1&=c_{1,1}\beta_1+c_{2,1}\beta_2+\ldots+c_{n,1}\beta_n,\\ \alpha_2&=c_{1,2}\beta_1+c_{2,2}\beta_2+\ldots+c_{n,2}\beta_n,\\ \hdotsfor{2},\\ \alpha_n&=c_{1,n}\beta_1+c_{2,n}\beta_2+\ldots+c_{n,n}\beta_n, \end{aligned}\]
dont tous les \(n(n+1)\) coefficients seront des nombres rationnels entiers, et en même temps seront tels que les \(n+1\) déterminants partiels du \(n^{\text{ième}}\) degré que l'on peut former par la suppression d'une ligne horizontale quelconque n'auront \emph{aucun} diviseur commun (\Go{de-F76-s4}{§ 4}, 6°). Si l'on pose
\[\sum\pm c_{1,1}c_{2,2}\ldots c_{n,n}=c,\] \NFolio{F77c}{160}on aura [\Go{de-F76-s17}{§ 17} (5)]
\[\Delta(\alpha_1, \alpha_2, \ldots, \alpha_n)=c^2\Delta(\beta_1, \beta_2, \ldots, \beta_n).\]
Or, en substituant les expressions précédentes de \(\beta\), \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) dans l'équation \(k\beta=k_1\alpha_1+k_2\alpha_2+\ldots+k_n\alpha_n\), et observant que \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) sont indépendants entre eux, il en résulte
\[\begin{aligned} kc_1&=k_1c_{1,1}+k_2c_{1,2}+\ldots+k_nc_{1,n},\\ kc_2&=k_1c_{2,1}+k_2c_{2,2}+\ldots+k_nc_{2,n},\\ \hdotsfor{2},\\ kc_n&=k_1c_{n,1}+k_2c_{n,2}+\ldots+k_nc_{n,n}; \end{aligned}\]
si l'on remplace maintenant les éléments
\[c_{1,r},\quad c_{2,r},\quad \ldots,\quad c_{n,r}\]
de la \(r^{\text{ième}}\) ligne horizontale du déterminant \(c\) respectivement par les éléments
\[c_1,\quad c_2,\quad \ldots,\quad c_n,\]
on conclura des équations précédentes, en vertu d'un théorème connu, que le déterminant partiel ainsi obtenu a pour valeur \(\frac{ck_r}{k}\). Donc les \(n+1\) quantités
\[\frac{ck}{k},\quad \frac{ck_1}{k},\quad \frac{ck_2}{k},\quad \ldots,\quad \frac{ck_n}{k}\]
sont des nombres rationnels entiers sans diviseur commun, et comme il en est de même des \(n+1\) nombres \(k\), \(k_1\), \(k_2\), \(\ldots\), \(k_n\), il faut donc que l'on ait \(c=\pm k\).

\Right{C. Q. F. D.}
Si l'on a \(k>1\), et qu'ainsi le nombre entier \(\beta\) ne soit pas contenu dans le module \(\mathfrak{a}=[\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_n]\), il existera donc une base du corps, composée de \(n\) nombres entiers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\), dont le discriminant \(\Delta(\beta_1,\penalty300  \beta_2,\penalty300  \ldots,\penalty300  \beta_n)\), pris en valeur absolue, sera \(<\Delta(\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_n)\). Or, puisque, comme on l'a montré plus haut, le discriminant de toute base du corps \(\Omega\) composée de nombres entiers est un nombre rationnel entier différent de zéro, il devra exister aussi une telle base \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\), dont le discriminant
\[\Delta(\omega_1, \omega_2, \ldots, \omega_n)=D,\] \NFolio{F77c}{161}pris en valeur absolue, aura la valeur \emph{minimum}, et de ce qui précède, il s'ensuit immédiatement que, relativement à une telle base, tout nombre entier
\[\omega=h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n\]
du corps \(\Omega\) devra nécessairement avoir pour coordonnées des nombres \emph{entiers} \(h_1\), \(h_2\), \(\ldots\), \(h_n\), et qu'un nombre entier \(\omega\) n'est divisible par un nombre rationnel entier \(k\) que si toutes ses coordonnées sont divisibles par \(k\). Comme, réciproquement, tout système de coordonnées entières \(h_1\), \(h_2\), \(\ldots\), \(h_n\) produit toujours un nombre entier \(\omega\), \emph{l'ensemble \(\mathfrak{o}\) de tous les nombres entiers du corps \(\Omega\) est identique avec le module fini} \([\omega_1,\penalty300  \omega_2,\penalty300  \ldots,\penalty300  \omega_n]\) dont la base se compose des \(n\) nombres entiers indépendants \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_r\)\Sic{d045}.

Le discriminant \(D\) d'une telle base est un invariant du corps \(\Omega\), d'une importance fondamentale; nous l'appellerons pour cette raison le \emph{nombre fondamental} ou le \emph{discriminant du corps} \(\Omega\), et nous le représenterons par \(\Delta(\Omega)\). Dans le cas singulier de \(n=1\), \(\Omega\) est le corps des nombres \emph{rationnels}, et par son discriminant nous entendrons le nombre \(+1\). Comme éclaircissement, nous allons encore considérer le cas de \(n=2\), c'est-à-dire le cas d'un \emph{corps quadratique}.

Toute racine \(\theta\) d'une équation quadratique irréductible est de la forme
\[\theta=a+b\sqrt{d},\]
\(d\) étant un nombre rationnel entier complétement déterminé, qui n'est pas un carré, et qui, de plus, n'est divisible par aucun carré (excepté \(1\)); \(a\), \(b\) sont des nombres rationnels, et \(b\) est différent de zéro. L'ensemble de tous les nombres \(\varphi(\theta)\) du corps quadratique correspondant \(\Omega\) est évidemment identique avec l'ensemble de tous les nombres de la forme
\[\omega=t+u\sqrt{d},\]
où \(t\), \(u\) prennent toutes les valeurs rationnelles. Par la permutation non identique du corps, \(\sqrt{d}\) se change en \(-\sqrt{d}\), et par suite \(\omega\) dans le nombre conjugué
\[\omega'=t-u\sqrt{d},\] \NFolio{F77c}{162}lequel est également contenu dans \(\Omega\); donc \(\Omega\) est un corps normal (\Go{de-F76-s16}{§ 16}). Pour rechercher tous les nombres \emph{entiers} \(\omega\), posons
\[t=\frac{x}{z},\quad u=\frac{y}{z},\]
\(x\), \(y\), \(z\) étant des nombres rationnels entiers sans diviseur commun, dont le dernier, \(z\), peut être supposé positif. Si maintenant \(\omega\) est un nombre entier, \(\omega'\) en sera aussi un (\Go{de-F76-s16}{§ 16}), et par suite
\[\omega+\omega'=\frac{2x}{z},\quad \omega\omega'=\frac{x^2-dy^2}{z^2}\]
devront être aussi des nombres entiers; et réciproquement, s'il en est ainsi, \(\omega\) sera évidemment un nombre entier (\Go{de-F76-s13}{§ 13}). Soit actuellement \(e\) le plus grand commun diviseur de \(z\) et de \(x\); il faudra que \(e^2\) divise \(x^2-dy^2\), et par suite aussi \(dy^2\) et enfin \(y^2\), puisque \(d\) n'est divisible par aucun carré autre que \(1\); donc \(e\) devra aussi diviser \(y\), et par conséquent être \(=1\), puisque \(z\), \(x\), \(y\) n'ont aucun diviseur commun. Puisque ainsi \(z\) est premier avec \(x\) et divise cependant \(2x\), il faudra que l'on ait soit \(z=1\), soit \(z=2\). Dans le premier cas, \(\omega=x+y\sqrt{d}\) est certainement un nombre entier; dans le second cas, \(x\) est impair, partant \(x^2\equiv 1\Mod{4}\), et comme on doit avoir \(x^2\equiv dy^2\Mod{4}\), il faut que \(y\) soit aussi impair, et que l'on ait par conséquent \(d\equiv 1\Mod{4}\). Si donc cette condition n'est pas remplie, c'est-à-dire si l'on a \(d\equiv 2\) ou \(d\equiv 3\Mod{4}\), \(z\) devra être \(=1\), et par suite on aura \(\mathfrak{o}=[1, \sqrt{d}]\), et
\[D=\begin{vmatrix} 1 & \sqrt{d}\\ 1 & -\sqrt{d} \end{vmatrix}^2=4d.\]
Mais si l'on a \(d\equiv 1\Mod{4}\), \(z\) pourra aussi devenir \(=2\) \Fn{De là résulte, par exemple, pour le cas de \(d=-3\), que les nombres entiers du corps ne sont pas \emph{tous} contenus dans la forme \(x+y\sqrt{-3}\), où \(x\), \(y\) prennent toutes les valeurs rationnelles\Sic{d046}.} et l'on aura
\[\mathfrak{o}=\left[1, \frac{1+\sqrt{d}}{2}\right],\text{ et }D=\begin{vmatrix} 1 & \frac{1+\sqrt{d}}{2}\\ 1 & \frac{1-\sqrt{d}}{2} \end{vmatrix}^2=d.\] \NFolio{F77c}{163}Ces deux cas peuvent aussi se réunir en un seul, en remarquant que l'on a, dans les deux, \(\mathfrak{o}=\left[1, \frac{D+\sqrt{D}}{2}\right]\). Il est clair en même temps qu'un corps \emph{quadratique} est déjà complétement déterminé par son discriminant \(D\). Il n'en est plus ainsi pour le cas qui suit immédiatement, savoir pour le cas de \(n=3\), dans lequel, outre le discriminant, il se présente encore d'autres invariants, qui sont nécessaires pour la détermination complète d'un corps \emph{cubique}; toutefois on ne pourra donner d'explication générale de ce fait qu'à l'aide de la théorie des \emph{idéaux}.

Revenons à la considération d'un corps quelconque \(\Omega\) du degré \(n\), et ajoutons encore les remarques suivantes sur la divisibilité et la congruence des nombres dans le domaine \(\mathfrak{o}\). Soient \(\lambda\), \(\mu\) deux de ces nombres, et supposons que \(\lambda\) soit divisible par \(\mu\); on aura, d'après la définition générale de la divisibilité (\Go{de-F76-s14}{§ 14}), \(\lambda=\mu\omega\), \(\omega\) étant un nombre entier, et comme, en vertu de la définition d'un corps, le quotient \(\omega\) des deux nombres \(\lambda\), \(\mu\) appartient au corps \(\Omega\), \(\omega\) sera également un nombre du domaine \(\mathfrak{o}\). Le système \(\mathfrak{m}\) de tous les nombres du corps \(\Omega\) divisibles par \(\mu\) se compose donc de tous les nombres de la forme \(\mu\omega\), \(\omega\) parcourant tous les nombres du domaine \(\mathfrak{o}=[\omega_1,\penalty300  \omega_2,\penalty300  \ldots,\penalty300  \omega_n]\), c'est-à-dire tous les nombres de la forme
\[\omega=h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n,\]
dont les coordonnées \(h_1\), \(h_2\), \(\ldots\), \(h_n\) sont des nombres rationnels entiers; on a par conséquent \(\mathfrak{m}=[\mu\omega_1,\penalty300  \mu\omega_2,\penalty300  \ldots,\penalty300  \mu\omega_n]\). Nous dirons maintenant que deux nombres entiers \(\alpha\), \(\beta\) du domaine \(\mathfrak{o}\) sont \emph{congrus} par rapport au \emph{module} \(\mu\), et nous poserons
\[\alpha\equiv\beta\Mod{\mu},\]
quand la différence \(\alpha-\beta\) sera divisible par \(\mu\), et sera ainsi contenue dans \(\mathfrak{m}\); par suite, cette congruence est tout à fait équivalente à la suivante:
\[\alpha\equiv\beta\Mod{\mathfrak{m}},\]
dont le sens a été expliqué au \Go{de-F76-s2}{§ 2}; dans le cas contraire, \(\alpha\), \(\beta\) sont dits \emph{incongrus} par rapport à \(\mu\). Si l'on entend par une \emph{classe} par rapport au module \(\mu\) l'ensemble de tous ceux des nombres contenus dans \(\mathfrak{o}\) qui sont congrus à un nombre déterminé et par suite aussi \NFolio{F77c}{164}congrus entre eux suivant \(\mu\), alors, d'après la notation introduite au \Go{de-F76-s2}{§ 2}, le nombre de ces classes différentes sera \(=(\mathfrak{o}, \mathfrak{m})\), et comme les nombres entiers \(\mu\omega_1\), \(\mu\omega_2\), \(\ldots\), \(\mu\omega_n\), qui forment la base de \(\mathfrak{m}\), sont liés aux nombres \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) par \(n\) équations de la forme (6), (\Go{de-F76-s17}{§ 17}), dans lesquelles les coefficients \(m_{\iota,\iota'}\) sont nécessairement des nombres rationnels \emph{entiers}, il résulte de l'équation suivante (7), jointe au théorème 4° du \Go{de-F76-s4}{§ 4}, que ce nombre des classes est
\[(\mathfrak{o}, \mathfrak{m})=\pm N(\mu).\]
Le système \(\mathfrak{m}\) est identique avec \(\mathfrak{o}\) toujours, et seulement alors quand \(\mu\) est une unité, et l'on a en même temps \(\pm N(\mu)=(\mathfrak{o}, \mathfrak{o})=1\).

Maintenant, tandis que, dans cette conception de la congruence, où un nombre déterminé \(\mu\) n'entre que comme diviseur ou module, il règne une complète analogie avec la théorie des nombres rationnels, il se manifeste, comme nous l'avons déjà indiqué en détail dans l'Introduction et dans la Section II, des phénomènes tout nouveaux à propos de la question de la composition des nombres du domaine \(\mathfrak{o}\) au moyen de facteurs appartenant à ce même domaine \(\mathfrak{o}\). Ces phénomènes seront ramenés à des lois déterminées et simples par la \emph{Théorie des idéaux}, dont nous traiterons les éléments dans la Section suivante.

\NFolio{F77d}{207}\Head{\SecMark{F76-h463}{IV. ÉLÉMENTS DE LA THÉORIE DES IDÉAUX}IV.}
\Head{ÉLÉMENTS DE LA THÉORIE DES IDÉAUX.}
Dans cette Section, nous développerons la théorie des idéaux jusqu'au point indiqué dans l'Introduction, c'est-à-dire que nous démontrerons les lois fondamentales qui s'appliquent également à tous les corps finis sans exception, et qui régissent et expliquent les phénomènes de la divisibilité dans le domaine \(\mathfrak{o}\) de tous les nombres entiers d'un tel corps \(\Omega\). Il ne sera question, dans ce qui va suivre, que de ces seuls nombres, à moins que nous n'indiquions expressément le contraire. La théorie se fonde sur la notion de l'\emph{idéal}, dont nous avons mentionné l'origine dans l'Introduction, et dont l'importance a été suffisamment mise en lumière par l'exemple de la Section II (\Go{de-F76-s11}{§§ 11} et 12). L'exposition suivante de la théorie coïncide pour le fond avec celle que j'ai donnée dans la seconde édition des \emph{Vorlesungen über Zahlentheorie} de Dirichlet (\Go{de-V71-s163}{§ 163}); mais elle en diffère notablement pour la forme extérieure; par ces changements \NFolio{F77d}{208}la théorie, si elle n'est pas abrégée, est cependant un peu simplifiée, et en particulier la principale difficulté qu'il s'agissait de surmonter est maintenant mise plus clairement en relief.

\Head{\SecMark{F76-s19}{§ 19. –- Les idéaux et leur divisibilité}§ 19. --- \emph{Les idéaux et leur divisibilité.}}
Soient, comme dans la Section précédente, \(\Omega\) un corps fini du degré \(n\), et \(\mathfrak{o}\) le domaine de tous les nombres entiers \(\omega\) contenus dans \(\Omega\). Nous entendons par un \emph{idéal} de ce domaine \(\mathfrak{o}\) tout système \(\mathfrak{a}\) de nombres \(\alpha\) du domaine \(\mathfrak{o}\) qui possède les deux propriétés suivantes:

I. Les sommes et les différences de deux nombres \(\alpha\) quelconques du système \(\mathfrak{a}\) appartiennent au même système \(\mathfrak{a}\), c'est-à-dire que \(\mathfrak{a}\) est un module.

II. Tout produit \(\alpha\omega\) d'un nombre \(\alpha\) du système \(\mathfrak{a}\) par un nombre \(\omega\) du système \(\mathfrak{o}\) est un nombre du système \(\mathfrak{a}\).

Signalons d'abord un cas particulièrement important de cette conception \emph{d'idéal}. Soit \(\mu\) un nombre déterminé; le système \(\mathfrak{a}\) de tous les nombres \(\alpha=\mu\omega\) divisibles par \(\mu\) formera un idéal. Nous appellerons un tel idéal un \emph{idéal principal}, et nous le désignerons par \(\mathfrak{o}(\mu)\), ou plus simplement par \(\mathfrak{o}\mu\) ou \(\mu\mathfrak{o}\); il est évident que cet idéal ne sera pas altéré si l'on remplace \(\mu\) par un nombre associé, c'est-à-dire par un nombre de la forme \(\varepsilon\mu\), \(\varepsilon\) désignant une unité. Si \(\mu\) est lui-même une unité, on aura \(\mathfrak{o}\mu=\mathfrak{o}\), puisque tous les nombres contenus dans \(\mathfrak{o}\) sont divisibles par \(\mu\). Il est encore facile de reconnaître qu'aucun autre idéal ne peut contenir d'unité; car si l'unité \(\varepsilon\) est contenue dans l'idéal \(\mathfrak{a}\), alors (d'après II) tous les produits \(\varepsilon\omega\), et par suite aussi tous les nombres \(\omega\) de l'idéal principal \(\mathfrak{o}\) sont contenus dans \(\mathfrak{a}\), et comme, par définition, tous les nombres de l'idéal \(\mathfrak{a}\) sont également contenus dans \(\mathfrak{o}\), on aura \(\mathfrak{a}=\mathfrak{o}\). Cet idéal \(\mathfrak{o}\) joue le même rôle parmi les idéaux que le nombre \(1\) parmi les nombres rationnels entiers. Dans la notion d'un idéal principal \(\mathfrak{o}\mu\) est compris aussi le cas singulier où \(\mu=0\), et où par conséquent l'idéal se compose du seul nombre zéro; toutefois nous exclurons ce cas dans ce qui va suivre.

Dans le cas de \(n=1\), où notre théorie se change dans l'ancienne théorie des nombres, tout idéal est évidemment un idéal principal, \NFolio{F77d}{209}c'est-à-dire un module de la forme \([m]\), \(m\) étant un nombre rationnel entier (\Go{de-F76-s1}{§§ 1} et 5); il en est également de même des corps quadratiques spéciaux, qui ont été considérés dans la Section II (\Go{de-F76-s6}{§ 6} et commencement du \Go{de-F76-s7}{§ 7}). Dans tous ces cas, où tout idéal du corps \(\Omega\) est un idéal principal, règnent les mêmes lois de la divisibilité des nombres que dans la théorie des nombres rationnels entiers, puisque tout nombre \emph{indécomposable} possède aussi le caractère d'un \emph{nombre premier} (\emph{voir} l'Introduction et le \Go{de-F76-s7}{§ 7}). C'est de quoi l'on pourra aisément se convaincre dans ce qui doit suivre; mais je présente dès maintenant cette remarque pour recommander au lecteur de faire la comparaison continuelle avec les cas spéciaux mentionnés et principalement avec l'ancienne théorie des nombres rationnels, parce que sans aucun doute cela facilitera beaucoup l'intelligence de notre théorie générale.

Puisque tout idéal (en vertu de I) est un module, nous transporterons immédiatement aux idéaux la notion de la divisibilité des modules (\Go{de-F76-s1}{§ 1}). On dit qu'un idéal \(\mathfrak{m}\) est \emph{divisible} par un idéal \(\mathfrak{a}\), ou qu'il est un \emph{multiple} de \(\mathfrak{a}\), quand tous les nombres contenus dans \(\mathfrak{m}\) sont aussi contenus dans \(\mathfrak{a}\); on dit en même temps que \(\mathfrak{a}\) est un \emph{diviseur} de \(\mathfrak{m}\). D'après cela, tout idéal est divisible par l'idéal \(\mathfrak{o}\). Si \(\alpha\) est un nombre de l'idéal \(\mathfrak{a}\), l'idéal principal \(\mathfrak{o}\alpha\) sera (d'après II) divisible par \(\mathfrak{a}\); nous dirons, pour cette raison, que le \emph{nombre} \(\alpha\), et par suite tout nombre contenu dans \(\mathfrak{a}\), est \emph{divisible} par l'idéal \(\mathfrak{a}\).

Nous dirons de même qu'un idéal \(\mathfrak{a}\) est \emph{divisible} par le \emph{nombre} \(\eta\), quand \(\mathfrak{a}\) sera divisible par l'idéal principal \(\mathfrak{o}\eta\); alors tous les nombres \(\alpha\) de l'idéal \(\mathfrak{a}\) seront de la forme \(\eta\varrho\), et il est facile de voir que le système \(\mathfrak{r}\) de tous les nombres \(\varrho=\frac{\alpha}{\eta}\) formera un idéal. Réciproquement, si \(\varrho\) devient égal successivement à tous les nombres d'un idéal quelconque \(\mathfrak{r}\), tandis que \(\eta\) désigne un nombre déterminé, différent de zéro, tous les produits \(\eta\varrho\) formeront encore un idéal divisible par \(\mathfrak{o}\eta\); un tel idéal, formé au moyen de l'idéal \(\mathfrak{r}\) et du nombre \(\eta\), et\Sic{d047}nous le désignerons, pour abréger, par \(\mathfrak{r}\eta\) ou \(\eta\mathfrak{r}\); on aura évidemment \((\mathfrak{r}\eta)\eta'=\mathfrak{r}(\eta\eta')=(\mathfrak{r}\eta')\eta\), et \(\eta\mathfrak{r}'\) sera toujours divisible par \(\eta\mathfrak{r}\) dans le cas, et seulement dans ce cas, où \(\mathfrak{r}'\) sera divisible par \(\mathfrak{r}\); donc l'équation \(\eta\mathfrak{r}'=\eta\mathfrak{r}\) entraîne l'équation \(\mathfrak{r}'=\mathfrak{r}\). La notion d'un idéal principal \(\mathfrak{o}\mu\) se déduit de celle de \(\mathfrak{r}\mu\), lorsqu'on suppose \(\mathfrak{r}=\mathfrak{o}\).

Enfin il est à remarquer que la divisibilité de l'idéal principal \NFolio{F77d}{210}\(\mathfrak{o}\mu\) par l'idéal principal \(\mathfrak{o}\eta\) est complétement identique avec la divisibilité du \emph{nombre} \(\mu\) par le \emph{nombre} \(\eta\); les lois de la divisibilité des \emph{nombres} de \(\mathfrak{o}\) sont donc entièrement contenues dans les lois de la divisibilité des \emph{idéaux}.

Le plus petit commun multiple \(\mathfrak{m}\) et le plus grand commun diviseur \(\mathfrak{d}\) de deux idéaux quelconques \(\mathfrak{a}\), \(\mathfrak{b}\) sont aussi des idéaux; car, en tous cas, \(\mathfrak{m}\) et \(\mathfrak{d}\) sont des modules (\Go{de-F76-s1}{§ 1}, 3° et 4°), et des modules divisibles par \(\mathfrak{o}\), puisque \(\mathfrak{a}\) et \(\mathfrak{b}\) sont divisibles par \(\mathfrak{o}\); si, de plus, \(\mu=\alpha=\beta\) est un nombre contenu dans \(\mathfrak{m}\) et partant aussi dans \(\mathfrak{a}\) et dans \(\mathfrak{b}\), et si \(\delta=\alpha'+\beta'\) est un nombre du module \(\mathfrak{d}\), le produit \(\mu\omega=\alpha\omega=\beta\omega\) sera également contenu dans \(\mathfrak{m}\), et le produit \(\delta\omega=\alpha'\omega+\beta'\omega\) contenu dans \(\mathfrak{d}\), puisque (en vertu de II) les produits \(\alpha\omega\), \(\alpha'\omega\) sont contenus dans \(\mathfrak{a}\) et les produits \(\beta\omega\), \(\beta'\omega\) dans \(\mathfrak{b}\). Donc \(\mathfrak{m}\) et \(\mathfrak{d}\) jouissent de toutes les propriétés d'un idéal. Il est clair en même temps que \(\mathfrak{m}\eta\) sera le plus petit commun multiple, et \(\mathfrak{d}\eta\) le plus grand commun diviseur des deux idéaux \(\mathfrak{a}\eta\), \(\mathfrak{b}\eta\).

Si \(\mathfrak{b}\) est un idéal principal \(\mathfrak{o}\eta\), le plus petit commun multiple \(\mathfrak{m}\) de \(\mathfrak{a}\), \(\mathfrak{b}\) sera en tous cas de la forme \(\eta\mathfrak{r}\), \(\mathfrak{r}\) étant encore un idéal et, en outre, un diviseur de \(\mathfrak{a}\), puisque \(\eta\mathfrak{a}\) est un multiple commun de \(\mathfrak{a}\) et de \(\mathfrak{o}\eta\), et qu'il est par suite divisible par \(\eta\mathfrak{r}\); ce cas se présentera très-fréquemment dans la suite, et pour cette raison nous appellerons, pour abréger, l'idéal \(\mathfrak{r}\) le diviseur de l'idéal \(\mathfrak{a}\) \emph{correspondant} au nombre \(\eta\). Maintenant si \(\mathfrak{r}'\) est le diviseur de \(\mathfrak{r}\) correspondant au nombre \(\eta'\), \(\mathfrak{r}'\) sera en même temps le diviseur de \(\mathfrak{a}\) correspondant au produit \(\eta\eta'\); car \(\eta\eta'\mathfrak{r}'\) est le plus petit commun multiple de \(\eta\mathfrak{r}\) et de \(\mathfrak{o}\eta\eta'\), et par conséquent aussi celui de \(\mathfrak{a}\) et de \(\mathfrak{o}\eta\eta'\), puisque \(\eta\mathfrak{r}\) est le plus petit commun multiple de \(\mathfrak{a}\) et de \(\mathfrak{o}\eta\), et que \(\mathfrak{o}\eta\eta'\) est divisible par \(\mathfrak{o}\eta\).

\Head{\SecMark{F76-s20}{§ 20. –- Normes}§ 20. --- \emph{Normes.}}
Comme tout idéal \(\mathfrak{a}\) est aussi un module, nous dirons que deux nombres quelconques \(\omega\), \(\omega'\) du domaine \(\mathfrak{o}\) sont \emph{congrus} ou \emph{incongrus suivant} \(\mathfrak{a}\), selon que leur différence \(\omega-\omega'\) sera ou non divisible par \(\mathfrak{a}\); nous représenterons la congruence de \(\omega\), \(\omega'\) suivant \(\mathfrak{a}\) (\Go{de-F76-s2}{§ 2}) par la notation
\[\omega\equiv\omega'\Mod{\mathfrak{a}}.\]
En outre des théorèmes établis précédemment, ayant lieu pour les \NFolio{F77d}{211}congruences par rapport à des modules quelconques, il faut encore remarquer que deux de ces congruences,
\[\omega\equiv\omega',\quad \omega''\equiv\omega'''\Mod{\mathfrak{a}},\]
relatives au même idéal \(\mathfrak{a}\), peuvent aussi être multipliées entre elles, et qu'elles entraînent ainsi la congruence
\[\omega\omega''\equiv\omega'\omega'''\Mod{\mathfrak{a}};\]
car les produits \((\omega-\omega')\omega''\) et \((\omega''-\omega''')\omega'\), et par suite aussi leur somme \(\omega\omega''-\omega'\omega'''\), sont des nombres de l'idéal \(\mathfrak{a}\). Si, de plus, \(\mathfrak{m}\) est un idéal principal \(\mathfrak{o}\mu\), alors (en vertu du \Go{de-F76-s18}{§ 18}) la congruence \(\omega\equiv\omega'\Mod{\mathfrak{m}}\) sera identique avec la congruence \(\omega\equiv\omega'\Mod{\mu}\).

Une considération particulièrement importante est celle du \emph{nombre} des classes de nombres différents par rapport à l'idéal \(\mathfrak{a}\), et dont se compose le domaine \(\mathfrak{o}\). Si \(\mu\) est un nombre déterminé de l'idéal \(\mathfrak{a}\), et différent de zéro, l'idéal principal \(\mathfrak{o}\mu\) sera divisible par \(\mathfrak{a}\), et comme \(\mathfrak{a}\) est divisible par \(\mathfrak{o}\), il en résulte (\Go{de-F76-s2}{§ 2}, 4°)
\[(\mathfrak{o}, \mathfrak{o}\mu)=(\mathfrak{o}, \mathfrak{a})(\mathfrak{a}, \mathfrak{o}\mu);\]
or (\Go{de-F76-s18}{§ 18}) le nombre \((\mathfrak{o}, \mathfrak{o}\mu)=\pm N(\mu)\), et par suite le domaine \(\mathfrak{o}\) ne contient qu'un nombre fini de nombres incongrus par rapport à l'idéal \(\mathfrak{a}\) (\Go{de-F76-s2}{§ 2}, 2°). Ce nombre \((\mathfrak{o}, \mathfrak{a})\) sera dit la \emph{norme de l'idéal} \(\mathfrak{a}\), et nous le représenterons par \(N(\mathfrak{a})\); la norme de l'idéal principal \(\mathfrak{o}\mu\) est égale à \(\pm N(\mu)\), et \(\mathfrak{o}\) est évidemment le seul idéal dont la norme est égale à \(1\).

Si \(\varrho\) parcourt un système complet de \(N(\mathfrak{a})\) nombres incongrus \(\Mod{\mathfrak{a}}\), la même chose aura lieu pour \((1+\varrho)\), et des congruences correspondantes \(1+\varrho\equiv\varrho'\), où \(\varrho'\) parcourt les mêmes valeurs que \(\varrho\), résulte, par addition, \(N(\mathfrak{a})\equiv 0\Mod{\mathfrak{a}}\), c'est-à-dire que \(N(\mathfrak{a})\) est toujours divisible par \(\mathfrak{a}\). Comme cas particulier, ce résultat contient ce théorème évident par lui-même, que \(N(\mu)\) est divisible par \(\mu\) (\emph{voir} \Go{de-F76-s17}{§ 17}).

Soit, de plus, \(\mathfrak{r}\) un idéal quelconque, et \(\eta\) un nombre différent de zéro; on aura toujours
\[(\mathfrak{o}\eta, \mathfrak{r}\eta)=(\mathfrak{o}, \mathfrak{r})=N(\mathfrak{r});\]
car deux nombres \(\eta\omega'\) et \(\eta\omega''\) de l'idéal principal \(\eta\mathfrak{o}\) sont congrus ou \NFolio{F77d}{212}incongrus \(\Mod{\eta\mathfrak{r}}\), suivant que les nombres \(\omega'\), \(\omega''\) du domaine \(\mathfrak{o}\) seront congrus ou incongrus \(\Mod{\mathfrak{r}}\).

Soient \(\mathfrak{a}\), \(\mathfrak{b}\) deux idéaux quelconques, \(\mathfrak{m}\) leur plus petit commun multiple, \(\mathfrak{d}\) leur plus grand commun diviseur; on aura (\Go{de-F76-s2}{§ 2}, 3° et 4°)
\[(\mathfrak{b}, \mathfrak{a})=(\mathfrak{b}, \mathfrak{m})=(\mathfrak{d}, \mathfrak{a}),\]
et, \(\mathfrak{d}\) étant divisible par \(\mathfrak{o}\),
\[(\mathfrak{o}, \mathfrak{a})=(\mathfrak{o}, \mathfrak{d})(\mathfrak{d}, \mathfrak{a}),\quad (\mathfrak{o}, \mathfrak{m})=(\mathfrak{o}, \mathfrak{b})(\mathfrak{b}, \mathfrak{m}),\]
partant
\[N(\mathfrak{a})=(\mathfrak{b}, \mathfrak{a})N(\mathfrak{d}),\quad N(\mathfrak{m})=(\mathfrak{b}, \mathfrak{a})N(\mathfrak{b}),\]
et
\[N(\mathfrak{m})N(\mathfrak{d})=N(\mathfrak{a})N(\mathfrak{b}).\]
Si l'on applique ces théorèmes au cas où \(\mathfrak{b}\) est un idéal principal \(\mathfrak{o}\eta\), et où par suite \(\mathfrak{m}\) est de la forme \(\mathfrak{r}\eta\), l'idéal \(\mathfrak{r}\) étant le diviseur de \(\mathfrak{a}\) correspondant au nombre \(\eta\) (\Go{de-F76-s19}{§ 19}), il vient
\[(\mathfrak{b}, \mathfrak{a})=(\mathfrak{o}\eta, \mathfrak{r}\eta)=N(\mathfrak{r}),\]
et par conséquent
\[N(\mathfrak{a})=N(\mathfrak{r})N(\mathfrak{d}).\]
L'idéal \(\mathfrak{r}\) peut maintenant aussi être défini comme le système de toutes les racines \(\varrho\) de la congruence \(\eta\varrho\equiv 0\Mod{\mathfrak{a}}\), comme il est facile de s'en convaincre.

\Head{\SecMark{F76-s21}{§ 21. –- Idéaux premiers}§ 21. --- \emph{Idéaux premiers.}}
Un idéal \(\mathfrak{p}\) est dit un \emph{idéal premier}, quand il est différent de \(\mathfrak{o}\), et qu'il n'admet comme diviseur aucun autre idéal que \(\mathfrak{o}\) et \(\mathfrak{p}\). De cette définition résultent les théorèmes suivants:

1° Tout idéal \(\mathfrak{a}\) différent de \(\mathfrak{o}\) est divisible au moins par un idéal premier.

Car, parmi tous les idéaux qui sont différents de \(\mathfrak{o}\) et diviseurs de l'idéal \(\mathfrak{a}\), il en existe un \(\mathfrak{p}\) dont la norme est la \emph{plus petite}, et celui-là est certainement un idéal premier; si, en effet, \(\mathfrak{d}\) était un idéal divisant \(\mathfrak{p}\), mais différent de \(\mathfrak{p}\) et de \(\mathfrak{o}\), on aurait \((\mathfrak{d}, \mathfrak{p})>1\), par \NFolio{F77d}{213}suite \(N(\mathfrak{p})=(\mathfrak{d}, \mathfrak{p})N(\mathfrak{d})>N(\mathfrak{d})\), et \(\mathfrak{d}\) serait un diviseur de l'idéal \(\mathfrak{a}\), différent de \(\mathfrak{o}\) et dont la norme serait \(<N(\mathfrak{p})\), contre l'hypothèse; donc \(\mathfrak{p}\) est un idéal premier.

\Right{C. Q. F. D.}
2° Si le nombre \(\eta\) n'est pas divisible par l'idéal premier \(\mathfrak{p}\), \(\eta\mathfrak{p}\) sera le plus petit commun multiple des deux idéaux \(\mathfrak{p}\) et \(\mathfrak{o}\eta\).

Car le plus petit commun multiple de \(\mathfrak{p}\) et de \(\mathfrak{o}\eta\) est en tous cas de la forme \(\eta\mathfrak{r}\), l'idéal \(\mathfrak{r}\) étant un diviseur de \(\mathfrak{p}\), et par suite ou \(=\mathfrak{o}\) ou \(=\mathfrak{p}\) (\Go{de-F76-s19}{§ 19}); mais \(\mathfrak{r}\) ne peut pas être \(=\mathfrak{o}\), puisque \(\eta\mathfrak{o}\) n'est pas divisible par \(\mathfrak{p}\); par conséquent \(\mathfrak{r}=\mathfrak{p}\).

\Right{C. Q. F. D.}
3° Si aucun des deux nombres \(\eta\), \(\varrho\) n'est divisible par l'idéal premier \(\mathfrak{p}\), leur produit \(\eta\varrho\) ne sera pas non plus divisible par \(\mathfrak{p}\).

Car autrement l'idéal \(\eta(\mathfrak{o}\varrho)\) serait un multiple commun de \(\mathfrak{p}\), \(\mathfrak{o}\eta\); et partant il serait divisible par le plus petit commun multiple \(\eta\mathfrak{p}\) de \(\mathfrak{p}\), \(\mathfrak{o}\eta\); mais de la divisibilité de \(\eta(\mathfrak{o}\varrho)\) par \(\eta\mathfrak{p}\) il résulterait (\Go{de-F76-s19}{§ 19}) que \(\mathfrak{o}\varrho\) serait divisible par \(\mathfrak{p}\), ce qui contredirait la supposition; donc \(\eta\varrho\) n'est pas divisible par \(\mathfrak{p}\).

\Right{C. Q. F. D.}
De là il s'ensuit immédiatement que tous les nombres \emph{rationnels} divisibles par un idéal premier \(\mathfrak{p}\), et auxquels appartient aussi \(N(\mathfrak{p})\) (\Go{de-F76-s20}{§ 20}), forment un module \([p]\), \(p\) étant un \emph{nombre premier} rationnel positif complétement déterminé; car le \emph{plus petit} nombre rationnel positif \(p\), divisible par \(\mathfrak{p}\), ne peut en aucune façon être un nombre composé \(ab\), puisque alors l'un des deux nombres moindres \(a\), \(b\) serait pareillement divisible par \(\mathfrak{p}\); et comme \(p\) ne peut non plus être \(=1\), puisqu'on aurait alors \(\mathfrak{p}=\mathfrak{o}\) (\Go{de-F76-s19}{§ 19}), \(p\) devra être un nombre premier; et tout nombre rationnel entier \(m\) divisible par \(\mathfrak{p}\) devra être divisible par \(p\), ce qui devient immédiatement évident, en mettant \(m\) sous la forme \(pq+r\), puisque le reste \(r=m-pq\) est aussi divisible par \(\mathfrak{p}\). Maintenant \(\mathfrak{o}p\) étant divisible par \(\mathfrak{p}\), et par suite \(N(\mathfrak{o}p)=p^n\) divisible par \(N(\mathfrak{p})\) (\Go{de-F76-s20}{§ 20}), \(N(\mathfrak{p})=p^f\) sera une puissance de \(p\), et l'exposant \(f\) sera dit le \emph{degré de l'idéal premier} \(\mathfrak{p}\).

4° Si l'idéal \(\mathfrak{a}\) est divisible par l'idéal premier \(\mathfrak{p}\), il existera un nombre \(\eta\) tel que \(\eta\mathfrak{p}\) soit le plus petit commun multiple de \(\mathfrak{a}\) et de \(\mathfrak{o}\eta\).

Ce théorème important est évident, si l'on a \(\mathfrak{a}=\mathfrak{p}\), puisque tout nombre \(\eta\) non divisible par \(\mathfrak{p}\), par exemple, le nombre \(\eta=1\), satisfait à la condition indiquée. Mais si \(\mathfrak{a}\) est différent de \(\mathfrak{p}\), nous nous bornerons d'abord à démontrer l'existence d'un nombre \(\eta\) tel que le diviseur \(\mathfrak{r}\) de l'idéal \(\mathfrak{a}\), correspondant à \(\eta\), soit en même temps \NFolio{F77d}{214}divisible par \(\mathfrak{p}\), mais ait une norme \emph{moindre} que celle de \(\mathfrak{a}\). Puisque l'on a \(N(\mathfrak{a})=N(\mathfrak{r})N(\mathfrak{d})\), \(\mathfrak{d}\) étant le plus grand commun diviseur de \(\mathfrak{a}\) et de \(\mathfrak{o}\eta\) (\Go{de-F76-s20}{§ 20}), la dernière condition revient à choisir \(\eta\) de manière que \(N(\mathfrak{d})\) soit \(>1\), et par suite \(\mathfrak{d}\) différent de \(\mathfrak{o}\). Pour atteindre ce but, et faire en même temps que \(\mathfrak{r}\) soit divisible par \(\mathfrak{p}\), nous distinguerons deux cas:

\emph{Premièrement}, si tous les idéaux (à l'exception de \(\mathfrak{o}\)) qui divisent \(\mathfrak{a}\) sont divisibles par \(\mathfrak{p}\), on choisira pour \(\eta\) un nombre divisible par \(\mathfrak{p}\), mais non divisible par \(\mathfrak{a}\), ce qui est toujours possible, puisque \(\mathfrak{p}\) n'est pas divisible par \(\mathfrak{a}\); alors il est clair que \(\mathfrak{d}\) sera divisible par \(\mathfrak{p}\), et par suite différent de \(\mathfrak{o}\); comme, de plus, \(\eta\) n'est pas divisible par \(\mathfrak{a}\), mais que \(\eta\mathfrak{r}\) est divisible par \(\mathfrak{a}\), \(\mathfrak{r}\) sera pareillement différent de \(\mathfrak{o}\), et par suite divisible par \(\mathfrak{p}\).

\emph{Deuxièmement}, s'il existe un idéal \(\mathfrak{e}\) divisant \(\mathfrak{a}\), et qui soit différent de \(\mathfrak{o}\) et non divisible par \(\mathfrak{p}\), choisissons pour \(\eta\) un nombre divisible par \(\mathfrak{e}\), mais non divisible par \(\mathfrak{p}\); alors \(\mathfrak{d}\) sera divisible par \(\mathfrak{e}\), et partant encore différent de \(\mathfrak{o}\); comme, de plus, \(\eta\mathfrak{r}\) est divisible par \(\mathfrak{a}\) et par suite aussi par \(\mathfrak{p}\), \(\mathfrak{r}\) sera aussi divisible par \(\mathfrak{p}\), puisque \(\eta\) n'est pas divisible par \(\mathfrak{p}\) (d'après 1\Sic{d048}°).

Après avoir établi ainsi pour les deux cas l'existence au moins d'un nombre \(\eta\) ayant la propriété demandée, on reconnaît sans peine que l'on a certainement \(\mathfrak{r}=\mathfrak{p}\), si l'on choisit, en outre, \(\eta\) de manière que \(N(\mathfrak{r})\) soit \emph{aussi petit que possible}; car, si l'idéal \(\mathfrak{r}\), divisible par \(\mathfrak{p}\), n'est pas \(=\mathfrak{p}\), on peut procéder avec \(\mathfrak{r}\) comme on vient de le faire avec \(\mathfrak{a}\), et choisir un nombre \(\eta'\) de manière que le diviseur \(\mathfrak{r}'\) de \(\mathfrak{r}\), correspondant à ce nombre, ait une norme encore moindre que celle de \(\mathfrak{r}\), et soit pareillement divisible par \(\mathfrak{p}\); mais comme (\Go{de-F76-s19}{§ 19}) \(\mathfrak{r}'\) est en même temps le diviseur de \(\mathfrak{a}\) correspondant au nombre \(\eta\eta'\), cela est en contradiction avec la supposition qu'on vient de faire sur \(\eta\) et sur \(\mathfrak{r}\). Donc \(\mathfrak{r}=\mathfrak{p}\), c'est-à-dire que \(\eta\mathfrak{p}\) est le plus petit multiple commun de \(\mathfrak{a}\) et de \(\mathfrak{o}\eta\).

\Right{C. Q. F. D.}
\Head{\SecMark{F76-s22}{§ 22. –- Multiplication des idéaux}§ 22. --- \emph{Multiplication des idéaux.}}
Si \(\alpha\) parcourt tous les nombres d'un idéal \(\mathfrak{a}\), et de même \(\beta\) tous les nombres d'un idéal \(\mathfrak{b}\), tous les produits de la forme \(\alpha\beta\) et toutes les sommes de ces produits formeront un idéal \(\mathfrak{c}\); car tous ces nombres sont contenus dans \(\mathfrak{o}\); de plus, ils se reproduisent par addition, \NFolio{F77d}{215}et aussi par soustraction, puisque les nombres \((-\alpha)\) sont également contenus dans \(\mathfrak{a}\); et enfin tout produit d'un nombre \(\sum\alpha\beta\) du système \(\mathfrak{c}\) et d'un nombre \(\omega\) du domaine \(\mathfrak{o}\) appartient également au système \(\mathfrak{c}\), puisque tout produit \(\alpha\omega\) est encore contenu dans \(\mathfrak{a}\). Cet idéal \(\mathfrak{c}\) sera dit le \emph{produit} des deux \emph{facteurs} \(\mathfrak{a}\), \(\mathfrak{b}\), et nous le désignerons par \(\mathfrak{a}\mathfrak{b}\).

De cette définition il s'ensuit immédiatement que l'on a \(\mathfrak{o}\mathfrak{a}=\mathfrak{a}\), \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\), et, si \(\mathfrak{c}\) est un troisième idéal quelconque, \((\mathfrak{a}\mathfrak{b})\mathfrak{c}=\mathfrak{a}(\mathfrak{b}\mathfrak{c})\), et l'on en conclut par le raisonnement connu \Fn{Voir le \Go{de-F76-s2}{§ 2} des \emph{Vorlesungen über Zahlentheorie} de Dirichlet.} que, dans la formation d'un produit d'un nombre quelconque d'idéaux \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\ldots\), \(\mathfrak{a}_m\), l'ordre des multiplications successives, par lesquelles on réunit chaque fois \emph{deux} idéaux en un seul produit, n'a aucune influence sur le résultat final, lequel peut être désigné, pour abréger, par \(\mathfrak{a}_1\mathfrak{a}_2\ldots\mathfrak{a}_m\), et se compose évidemment de tous les nombres de la forme \(\sum\alpha_1\alpha_2\ldots\alpha_m\), en désignant par \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_m\) des nombres quelconques des facteurs \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\ldots\), \(\mathfrak{a}_m\). Si tous les \(m\) facteurs sont \(=\mathfrak{a}\), leur produit sera dit la \(m^{\text{ième}}\) \emph{puissance} de \(\mathfrak{a}\), et on le représentera par \(\mathfrak{a}^m\); en posant, de plus, \(\mathfrak{a}^0=\mathfrak{o}\), \(\mathfrak{a}^1=\mathfrak{a}\), on aura en général \(\mathfrak{a}^r\mathfrak{a}^s=\mathfrak{a}^{r+s}\), \((\mathfrak{a}^r)^s=\mathfrak{a}^{rs}\). En outre, on aura évidemment \(\mathfrak{a}(\mathfrak{o}\eta)=\mathfrak{a}\eta\) et \((\mathfrak{o}\eta)(\mathfrak{o}\eta')=\mathfrak{o}\eta\eta'\). Enfin nous établirons encore les théorèmes suivants:

1° Le produit \(\mathfrak{a}\mathfrak{b}\) est divisible par les facteurs \(\mathfrak{a}\) et \(\mathfrak{b}\); car (en vertu de la propriété II) tout produit \(\alpha\omega\), par suite aussi tout produit \(\alpha\beta\), et conséquemment (d'après I) toute somme de semblables produits sont contenus dans \(\mathfrak{a}\), c'est-à-dire que \(\mathfrak{a}\mathfrak{b}\) est divisible par \(\mathfrak{a}\).

2° Si \(\mathfrak{a}\) est divisible par \(\mathfrak{a}'\), et \(\mathfrak{b}\) divisible par \(\mathfrak{b}'\), \(\mathfrak{a}\mathfrak{b}\) sera divisible par \(\mathfrak{a}'\mathfrak{b}'\). Car tous les nombres \(\sum\alpha\beta\) contenus dans \(\mathfrak{a}\mathfrak{b}\) sont contenus dans \(\mathfrak{a}'\mathfrak{b}'\), puisque \(\alpha\) est contenu dans \(\mathfrak{a}\) et par suite dans \(\mathfrak{a}'\), et que \(\beta\) est contenu dans \(\mathfrak{b}\) et par suite dans \(\mathfrak{b}'\).

3° Si aucun des idéaux \(\mathfrak{a}\), \(\mathfrak{b}\) n'est divisible par l'idéal premier \(\mathfrak{p}\), le produit \(\mathfrak{a}\mathfrak{b}\) ne sera pas non plus divisible par \(\mathfrak{p}\); car il existe dans \(\mathfrak{a}\), \(\mathfrak{b}\) respectivement des nombres \(\alpha\), \(\beta\) qui ne sont pas divisibles par \(\mathfrak{p}\), et par suite le nombre \(\alpha\beta\) contenu dans \(\mathfrak{a}\mathfrak{b}\) n'est pas non plus divisible par \(\mathfrak{p}\) (\Go{de-F76-s21}{§ 21}, 3°).

\NFolio{F77d}{216}\Head{\SecMark{F76-s23}{§ 23. –- La difficulté de la théorie}§ 23. --- \emph{La difficulté de la théorie.}}
Il serait aisé d'augmenter considérablement le nombre de ces théorèmes, qui se rapportent à la dépendance entre les deux notions de la \emph{divisibilité} et de la \emph{multiplication} des idéaux, et nous énoncerons encore sans démonstration les propositions suivantes, uniquement pour faire ressortir la ressemblance avec les propositions correspondantes de la théorie des nombres rationnels:

Si \(\mathfrak{a}\), \(\mathfrak{b}\) sont des idéaux \emph{premiers entre eux}, c'est-à-dire tels que leur plus grand commun diviseur soit \(=\mathfrak{o}\), leur plus petit commun multiple sera \(=\mathfrak{a}\mathfrak{b}\), et l'on aura en même temps
\[N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b}).\]

Si \(\mathfrak{p}\) est un idéal premier, \(\mathfrak{a}\) un idéal quelconque, alors ou \(\mathfrak{a}\) sera divisible par \(\mathfrak{p}\), ou \(\mathfrak{a}\) et \(\mathfrak{p}\) seront des idéaux premiers entre eux.

Si \(\mathfrak{a}\) est un idéal premier avec \(\mathfrak{b}\) et avec \(\mathfrak{c}\), \(\mathfrak{a}\) sera aussi premier avec \(\mathfrak{b}\mathfrak{c}\).

Si \(\mathfrak{a}\mathfrak{b}\) est divisible par \(\mathfrak{c}\), et que \(\mathfrak{a}\) soit premier avec \(\mathfrak{c}\), \(\mathfrak{b}\) sera divisible par \(\mathfrak{c}\).

Mais toutes ces propositions ne suffisent pas pour rendre complète l'analogie avec la théorie des nombres rationnels. Il ne faut pas oublier que la divisibilité d'un idéal \(\mathfrak{c}\) par un idéal \(\mathfrak{a}\), suivant notre définition (\Go{de-F76-s19}{§ 19}), consiste seulement en ce que tous les nombres de l'idéal \(\mathfrak{c}\) sont contenus aussi dans \(\mathfrak{a}\); or on a vu très-facilement (\Go{de-F76-s22}{§ 22}, 1°) que tout produit de \(\mathfrak{a}\) par un idéal quelconque \(\mathfrak{b}\) est divisible par \(\mathfrak{a}\), mais il n'est nullement aisé de démontrer la réciproque, savoir, que tout idéal divisible par \(\mathfrak{a}\) est aussi un produit de \(\mathfrak{a}\) par un idéal \(\mathfrak{b}\). Cette difficulté, la plus grande et, à proprement parler, la seule que présente la théorie, ne peut en aucune manière être surmontée à l'aide des seuls moyens de démonstration que nous avons employés jusqu'ici, et il faut que nous examinions ici d'un peu plus près la raison de ce phénomène, parce que celui-ci se rattache à une généralisation très-importante de la théorie. En considérant avec attention la théorie développée jusqu'à présent, on reconnaîtra que toutes les définitions conservent un sens déterminé, et que les démonstrations de tous les théorèmes ont encore toute leur force, \NFolio{F77d}{217}lors même que l'on ne \emph{suppose plus} que le domaine désigné par \(\mathfrak{o}\) comprenne \emph{tous} les nombres entiers du corps \(\Omega\). Les propriétés du système \(\mathfrak{o}\) sur lesquelles on s'est appuyé se réduisent en réalité aux suivantes:

(\emph{a}) Le système \(\mathfrak{o}\) est un module fini \([\omega_1,\penalty300  \omega_2,\penalty300  \ldots,\penalty300  \omega_n]\), dont la base forme en même temps une base du corps \(\Omega\).

(\emph{b}) Le nombre \(1\), et par suite aussi tous les nombres rationnels entiers sont contenus dans \(\mathfrak{o}\).

(\emph{c}) Tout produit de deux nombres du système \(\mathfrak{o}\) appartient au même système \(\mathfrak{o}\).

Quand un domaine \(\mathfrak{o}\) jouira de ces trois propriétés, nous l'appellerons un \emph{ordre}. De l'ensemble de (\emph{a}) et de (\emph{c}) il résulte immédiatement qu'un ordre se compose seulement de nombres \emph{entiers} du corps \(\Omega\), mais ne contient pas nécessairement \emph{tous} ces nombres entiers (excepté dans le cas \(n=1\)). Si maintenant un nombre \(\alpha\) de l'ordre \(\mathfrak{o}\) est appelé \emph{divisible} par un second nombre semblable \(\mu\) dans le cas seulement où l'on a \(\alpha=\mu\omega\), \(\omega\) désignant également un nombre contenu dans \(\mathfrak{o}\), et si l'on modifie de la même manière la notion de la \emph{congruence} des nombres dans l'étendue du domaine \(\mathfrak{o}\), on voit immédiatement que le nombre \((\mathfrak{o}, \mathfrak{o}\mu)\) des nombres du domaine \(\mathfrak{o}\) incongrus par rapport à \(\mu\) est encore maintenant \(=\pm N(\mu)\) (\Go{de-F76-s18}{§ 18}), et il est tout aussi facile de reconnaître que toutes les définitions et tous les théorèmes de la présente Section conserveront leur signification et leur vérité, si l'on entend toujours par \emph{nombre} un nombre de cet ordre \(\mathfrak{o}\). Dans tout ordre \(\mathfrak{o}\) du corps \(\Omega\) il existe donc une théorie particulière des idéaux, et cette théorie est la même pour tous les ordres (qui sont en nombre infini), jusqu'au point où elle a été développée dans ce qui précède. Mais, tandis que la théorie des idéaux, dans l'ordre \(\mathfrak{o}\) qui comprend \emph{tous} les nombres entiers du corps \(\Omega\), conduit finalement à des lois générales qui ne souffrent aucune exception et qui coïncident complétement avec les lois de la divisibilité des nombres rationnels, la théorie des idéaux de chacun des autres ordres est sujette à certaines exceptions, ou plutôt elle exige une certaine restriction de la notion d'idéal. Mais cette théorie générale des idéaux d'un ordre quelconque, dont le développement est également indispensable pour les besoins de la théorie des nombres, et qui, dans le cas \(n=2\), coïncide avec la \NFolio{F77d}{218}théorie des divers \emph{ordres} des \emph{formes} quadratiques binaires \Fn{\emph{Disquisitiones arithmeticæ}, art. 226.}, nous la laisserons entièrement de côté dans ce qui va suivre \Fn{Je traite cette théorie en détail dans le Mémoire récemment publié: « \emph{Ueber die Anzahl der Ideal-Classen in den verschiedenen Ordnungen eines endlichen Körpers.} » (\emph{Festschrift zur Säcularfeier des Geburtstages von C.-F. Gauss.} Braunschweig, 30. April 1877).}, et je me contenterai ici de donner un exemple pour appeler l'attention sur le caractère des exceptions dont nous venons de parler. Dans le corps quadratique, résultant d'une racine
\[\theta=\frac{-1+\sqrt{-3}}{2}\]
de l'équation \(\theta^2+\theta+1=0\), le module \([1, \sqrt{-3}]\) forme un ordre \(\mathfrak{o}\) qui ne comprend pas tous les nombres entiers de ce corps. Les modules \([2, 1+\sqrt{-3}]=\mathfrak{p}\) et \([2, 2\sqrt{-3}]=\mathfrak{o}(2)\) devraient être considérés comme des idéaux de cet ordre \(\mathfrak{o}\), en tant qu'ils jouissent des propriétés I et II (\Go{de-F76-s19}{§ 19}); mais, quoique \(\mathfrak{o}(2)\) soit divisible par \(\mathfrak{p}\), il n'existe toutefois dans \(\mathfrak{o}\) aucun idéal \(\mathfrak{q}\) tel que l'on ait \(\mathfrak{p}\mathfrak{q}=\mathfrak{o}(2)\).

\Head{\SecMark{F76-s24}{§ 24. –- Propositions auxiliaires}§ 24. --- \emph{Propositions auxiliaires.}}
Pour achever maintenant complétement la théorie des idéaux de celui des ordres \(\mathfrak{o}\) qui comprend \emph{tous} les nombres entiers du corps \(\Omega\), nous avons besoin des lemmes suivants, qui ne sont vrais sans restriction que pour un tel domaine \(\mathfrak{o}\).

1° Soient \(\omega\), \(\mu\), \(\nu\) trois nombres de \(\mathfrak{o}\), différents de zéro, et tels que \(\nu\) ne soit pas divisible par \(\mu\); les termes de la progression géométrique
\[\omega,\quad \omega\frac{\nu}{\mu},\quad \omega\left(\frac{\nu}{\mu}\right)^2,\quad \omega\left(\frac{\nu}{\mu}\right)^3,\quad \ldots,\]
jusqu'à un terme
\[\omega\left(\frac{\nu}{\mu}\right)^e,\]
situé à une distance finie, seront tous contenus dans \(\mathfrak{o}\), et aucun des termes suivants ne sera un nombre entier.

En effet, si le nombre des termes qui sont des nombres entiers \NFolio{F77d}{219}était plus grand que la valeur absolue \(k\) de \(N(\omega)\), il faudrait (\Go{de-F76-s18}{§ 18}) que, sur \(k+1\) de ces termes, il y en eût au moins deux différents qui correspondissent à des exposants \(s\) et \(r>s\), et qui fussent congrus entre eux suivant le module \(\omega\); or d'une telle congruence
\[\omega\left(\frac{\nu}{\mu}\right)^r\equiv\omega\left(\frac{\nu}{\mu}\right)^s\Mod{\omega}\]
il résulterait que le nombre
\[\eta=\frac{\nu}{\mu},\]
appartenant au corps \(\Omega\), satisferait à une équation du \(r^{\text{ième}}\) degré de la forme
\[\eta^r=\eta^s+\omega',\]
\(\omega'\) étant un nombre entier, et par suite (\Go{de-F76-s13}{§ 13}, 2°) serait lui-même un nombre entier, ce qui est contraire à notre hypothèse, que \(\nu\) n'est pas divisible par \(\mu\). Donc \(k\) termes au plus de la série précédente peuvent être des nombres entiers, et par suite être contenus dans \(\mathfrak{o}\). Si, de plus, le terme
\[\varrho=\omega\left(\frac{\nu}{\mu}\right)^r,\]
\(r\) étant \(\geqq 1\), est un nombre entier, et que \(s\) soit un quelconque des \(r\) exposants \(0\), \(1\), \(2\), \(\ldots\), \(r-1\), le terme
\[\sigma=\omega\left(\frac{\nu}{\mu}\right)\text{\Sic{d049}}\]
sera aussi un nombre entier, puisque
\[\sigma^r=\omega^{r-s}\varrho^s\]
est un nombre entier (\Go{de-F76-s13}{§ 13}, 2°). Ainsi la proposition se trouve complétement démontrée.

2° Soient \(\mu\), \(\nu\) deux nombres de \(\mathfrak{o}\), différents de zéro, \(\nu\) n'étant pas divisible par \(\mu\); il existe toujours dans \(\mathfrak{o}\) deux nombres \(\varkappa\), \(\lambda\), différents de zéro, et tels que l'on ait
\[\frac{\varkappa}{\lambda}=\frac{\nu}{\mu},\]
et que \(\varkappa^2\) ne soit pas divisible par \(\lambda\).

\NFolio{F77d}{220}Car si
\[\lambda=\mu\left(\frac{\nu}{\mu}\right)^{e-1},\quad \varkappa=\mu\left(\frac{\nu}{\mu}\right)^e\]
sont les deux derniers termes de la série
\[\mu,\quad \mu\left(\frac{\nu}{\mu}\right),\quad \mu\left(\frac{\nu}{\mu}\right)^2,\quad \mu\left(\frac{\nu}{\mu}\right)^3,\ldots\]
qui soient des nombres entiers et par suite contenus dans \(\mathfrak{o}\), on aura évidemment \(e\geqq 1\), et
\[\frac{\varkappa}{\lambda}=\frac{\nu}{\mu},\quad \frac{\varkappa^2}{\lambda}=\mu\left(\frac{\nu}{\mu}\right)^{e+1};\]
donc \(\varkappa^2\) n'est pas divisible par \(\lambda\).

\Right{C. Q. F. D.}
\Head{\SecMark{F76-s25}{§ 25. –- Lois de la divisibilité}§ 25. --- \emph{Lois de la divisibilité.}}
A l'aide de ces lemmes, il est facile d'apporter à la théorie des idéaux du domaine \(\mathfrak{o}\) le complément désiré, qui se trouve contenu dans les lois suivantes:

1° Si \(\mathfrak{p}\) est un idéal premier, il existe un nombre \(\lambda\) divisible par \(\mathfrak{p}\), et un nombre \(\varkappa\) non divisible par \(\mathfrak{p}\), tels que \(\varkappa\mathfrak{p}\) soit le plus petit commun multiple de \(\mathfrak{o}\lambda\) et \(\mathfrak{o}\varkappa\).

\emph{Démonstration.} --- Soit \(\mu\) un nombre quelconque, mais autre que zéro, de l'idéal premier \(\mathfrak{p}\); \(\mathfrak{o}\mu\) étant divisible par \(\mathfrak{p}\), il existera un nombre \(\nu\) tel que \(\nu\mathfrak{p}\) soit le plus petit commun multiple de \(\mathfrak{o}\)\Sic{d051} et \(\mathfrak{o}\nu\) (\Go{de-F76-s21}{§ 21}, 4°). Ce nombre \(\nu\) ne peut pas être divisible par \(\mu\); car autrement le plus petit commun multiple de \(\mathfrak{o}\mu\) et de \(\mathfrak{o}\nu\) serait \(=\mathfrak{o}\nu\), et non \(=\mathfrak{p}\nu\). Si l'on choisit maintenant (\Go{de-F76-s24}{§ 24}, 2°) les deux nombres \(\varkappa\), \(\lambda\) de telle manière qne\Sic{d050} l'on ait \(\varkappa\mu=\lambda\nu\), et que \(\varkappa^2\) ne soit pas divisible par \(\lambda\), alors (\Go{de-F76-s19}{§ 19}) l'idéal \(\varkappa\nu\mathfrak{p}\) sera le plus petit commun multiple de \(\varkappa(\mathfrak{o}\mu)=\mathfrak{o}\lambda\nu\) et de \(\mathfrak{o}\varkappa\nu\), d'où il s'ensuit (\Go{de-F76-s19}{§ 19}) que \(\varkappa\mathfrak{p}\) est le plus petit commun multiple de \(\mathfrak{o}\lambda\) et \(\mathfrak{o}\varkappa\); donc \(\mathfrak{p}\) est le diviseur correspondant au nombre \(\varkappa\) de l'idéal principal \(\mathfrak{o}\lambda\); mais \(\varkappa\) n'est pas divisible par \(\mathfrak{p}\), puisque, s'il l'était, \(\varkappa^2\) serait divisible par \(\varkappa\mathfrak{p}\) et par suite aussi par \(\lambda\).

\NFolio{F77d}{221}2° Tout idéal premier \(\mathfrak{p}\) peut, au moyen de la multiplication par un idéal \(\mathfrak{d}\), être changé en un idéal principal.

\emph{Démonstration.} --- Conservons à \(\varkappa\) et \(\lambda\) la même signification que plus haut, et soit \(\mathfrak{d}\) le plus grand commun diviseur de \(\mathfrak{o}\lambda\) et \(\mathfrak{o}\varkappa\); nous allons démontrer que l'on a \(\mathfrak{p}\mathfrak{d}=\mathfrak{o}\lambda\). En effet, tous les nombres de l'idéal \(\mathfrak{d}\) étant de la forme \(\delta=\varkappa\omega+\lambda\omega'\), où \(\omega\), \(\omega'\) sont deux nombres de \(\mathfrak{o}\), alors, si \(\varpi\) est un nombre quelconque de \(\mathfrak{p}\), on aura \(\varpi\delta=\varkappa\varpi\omega+\lambda\varpi\omega'\equiv 0\Mod{\lambda}\), puisque \(\varkappa\mathfrak{p}\) et par suite aussi \(\varkappa\varpi\) sont divisibles par \(\mathfrak{o}\lambda\); donc \(\mathfrak{p}\mathfrak{d}\) est divisible par \(\mathfrak{o}\lambda\). Réciproquement, \(\varkappa\) n'étant pas divisible par \(\mathfrak{p}\), et partant \(\mathfrak{o}\) étant le plus grand commun diviseur de \(\mathfrak{o}\varkappa\) et \(\mathfrak{p}\), on peut poser le nombre \(1\), contenu dans \(\mathfrak{o}\), \(=\varkappa\omega+\varpi\), \(\omega\) étant contenu dans \(\mathfrak{o}\) et \(\varpi\) dans \(\mathfrak{p}\); on aura donc \(\lambda=\lambda.\varkappa\omega+\varpi.\lambda\equiv 0\Mod{\mathfrak{p}\mathfrak{d}}\), puisque les premiers facteurs \(\lambda\), \(\varpi\) sont contenus dans \(\mathfrak{p}\), et les seconds facteurs \(\varkappa\omega\), \(\lambda\) contenus dans \(\mathfrak{d}\). Ainsi chacun des deux idéaux \(\mathfrak{p}\mathfrak{d}\) et \(\mathfrak{o}\lambda\) est divisible par l'autre, et par suite \(\mathfrak{p}\mathfrak{d}=\mathfrak{o}\lambda\).

\Right{C. Q. F. D.}
3° Si l'idéal \(\mathfrak{a}\) est divisible par l'idéal premier \(\mathfrak{p}\), il existera un idéal \(\mathfrak{a}'\), et un seul, tel que l'on aura \(\mathfrak{p}\mathfrak{a}'=\mathfrak{a}\), et en même temps on aura \(N(\mathfrak{a}')<N(\mathfrak{a})\).

\emph{Démonstration.} --- Soit, comme tout à l'heure, \(\mathfrak{p}\mathfrak{d}=\mathfrak{o}\lambda\); \(\mathfrak{a}\) étant divisible par \(\mathfrak{p}\), et par suite \(\mathfrak{a}\mathfrak{d}\) par \(\mathfrak{p}\mathfrak{d}\) (\Go{de-F76-s22}{§ 22}, 2°), on aura \(\mathfrak{a}\mathfrak{d}=\lambda\mathfrak{a}'\), \(\mathfrak{a}'\) représentant un idéal (\Go{de-F76-s19}{§ 19}); en multipliant par \(\mathfrak{p}\), on tire de là \(\lambda\mathfrak{a}=\lambda\mathfrak{p}\mathfrak{a}'\), et par conséquent aussi \(\mathfrak{a}=\mathfrak{p}\mathfrak{a}'\). Soit maintenant \(\mathfrak{b}\) un idéal, satisfaisant également à la condition \(\mathfrak{p}\mathfrak{b}=\mathfrak{a}\); de l'égalité \(\mathfrak{p}\mathfrak{b}=\mathfrak{p}\mathfrak{a}'\) il résulte, en multipliant par \(\mathfrak{d}\), que l'on devra avoir \(\lambda\mathfrak{b}=\lambda\mathfrak{a}'\), d'où \(\mathfrak{b}=\mathfrak{a}'\). Il existe en outre (\Go{de-F76-s21}{§ 21}, 4°) un nombre \(\eta\) tel que \(\eta\mathfrak{p}\) est le plus petit commun multiple de \(\mathfrak{a}\) et de \(\mathfrak{o}\eta\); or, \(\eta\mathfrak{p}\) étant divisible par \(\mathfrak{a}=\mathfrak{a}'\mathfrak{p}\), il s'ensuit, en multipliant par \(\mathfrak{d}\), que \(\mathfrak{o}\eta\lambda\) est divisible par \(\lambda\mathfrak{a}'\), et par suite \(\eta\) par \(\mathfrak{a}'\); mais \(\eta\) n'est certainement pas divisible par \(\mathfrak{a}\), car autrement ce serait \(\mathfrak{o}\eta\), et non \(\eta\mathfrak{p}\), qui serait le plus petit commun multiple de \(\mathfrak{a}\) et \(\mathfrak{o}\eta\). Donc, \(\eta\) étant divisible par \(\mathfrak{a}'\), mais non divisible par \(\mathfrak{a}\), il faut que \(\mathfrak{a}'\) soit \emph{différent} de \(\mathfrak{a}\), et par suite que l'on ait \(N(\mathfrak{a}')<N(\mathfrak{a})\), puisque \(\mathfrak{a}'\) est un diviseur de \(\mathfrak{a}\).

\Right{C. Q. F. D.}
4° Tout idéal \(\mathfrak{a}\) différent de \(\mathfrak{o}\) est lui-même un idéal premier, ou bien il peut se mettre sous la forme d'un produit d'idéaux tous premiers, et cela d'une seule manière.

\NFolio{F77d}{222}\emph{Démonstration.} --- Puisque \(\mathfrak{a}\) est différent de \(\mathfrak{o}\), il existe (\Go{de-F76-s21}{§ 21}, 1°) un idéal premier \(\mathfrak{p}_1\) divisant \(\mathfrak{a}\), et par suite on peut poser (d'après 3°) \(\mathfrak{a}=\mathfrak{p}_1\mathfrak{a}_1\), où \(N(\mathfrak{a}_1)<N(\mathfrak{a})\). Si l'on a \(\mathfrak{a}_1=\mathfrak{o}\), alors \(\mathfrak{a}=\mathfrak{p}_1\) sera un idéal premier; mais si \(N(\mathfrak{a}_1)\) est \(>1\), et partant \(\mathfrak{a}_1\) différent de \(\mathfrak{o}\), on pourra de même poser \(\mathfrak{a}_1=\mathfrak{p}_2\mathfrak{a}_2\), \(\mathfrak{p}_2\) étant un idéal premier, et \(N(\mathfrak{a}_2)<N(\mathfrak{a}_1)\). Si \(N(\mathfrak{a}_2)\) est \(>1\), on pourra continuer de la même manière, jusqu'à ce que, parmi les idéaux \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\mathfrak{a}_3\), \(\ldots\), dont les normes sont de plus en plus petites, se présente l'idéal \(\mathfrak{o}=\mathfrak{a}_m\), ce qui doit arriver après un nombre fini de décompositions. On aura alors
\[\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_m,\]
mis sous la forme d'un produit de \(m\) idéaux premiers. Si maintenant on a en même temps
\[\mathfrak{a}=\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_r,\]
\(\mathfrak{q}_1\), \(\mathfrak{q}_2\), \(\ldots\), \(\mathfrak{q}_r\) désignant également des idéaux premiers, \(\mathfrak{q}_1\) sera un diviseur du produit \(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_m\), et par suite (\Go{de-F76-s22}{§ 22}, 3°) l'un au moins des facteurs, \(\mathfrak{p}_1\) par exemple, devra être divisible par \(\mathfrak{q}_1\), et comme \(\mathfrak{p}_1\) n'est divisible que par les deux idéaux \(\mathfrak{o}\) et \(\mathfrak{p}_1\), il faudra que l'on ait \(\mathfrak{q}_1=\mathfrak{p}_1\), puisque \(\mathfrak{q}_1\) est différent de \(\mathfrak{o}\). On aura donc
\[\mathfrak{p}_1(\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_m)=\mathfrak{p}_1(\mathfrak{q}_2\mathfrak{q}_3\ldots\mathfrak{q}_r),\]
d'où (d'après 3°)
\[\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_m=\mathfrak{q}_2\mathfrak{q}_3\ldots\mathfrak{q}_r.\]
On pourra continuer de la même manière, absolument comme dans la théorie des nombres rationnels \Fn{Voir les \emph{Vorlesungen über Zahlentheorie} de Dirichlet, § 8.}, et l'on arrivera ainsi à ce résultat, que tout idéal premier entrant comme facteur dans l'un des produits entrera exactement le même nombre de fois comme facteur dans l'autre produit.

\Right{C. Q. F. D.}
5° Tout idéal \(\mathfrak{a}\) peut, au moyen de la multiplication par un idéal \(\mathfrak{m}\), être changé en un idéal principal.

\emph{Démonstration.} --- Soit, en effet, \(\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_m\); on pourra (d'après 2°), en multipliant les idéaux premiers \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), \(\mathfrak{p}_m\) par \NFolio{F77d}{223}les idéaux correspondants \(\mathfrak{d}_1\), \(\mathfrak{d}_2\), \(\ldots\), \(\mathfrak{d}_m\), les changer en idéaux principaux \(\mathfrak{p}_1\mathfrak{d}_1\), \(\mathfrak{p}_2\mathfrak{d}_2\), \(\ldots\), \(\mathfrak{p}_m\mathfrak{d}_m\). Si l'on pose maintenant
\[\mathfrak{m}=\mathfrak{d}_1\mathfrak{d}_2\ldots\mathfrak{d}_m,\]
alors \(\mathfrak{a}\mathfrak{m}=(\mathfrak{p}_1\mathfrak{d}_1)(\mathfrak{p}_2\mathfrak{d}_2)\ldots(\mathfrak{p}_m\mathfrak{d}_m)\) sera un produit uniquement d'idéaux principaux, et par suite sera lui-même un idéal principal.

\Right{C. Q. F. D.}
6° Si l'idéal \(\mathfrak{c}\) est divisible par l'idéal \(\mathfrak{a}\), il existera un idéal \(\mathfrak{b}\), et un seul, satisfaisant à la condition \(\mathfrak{a}\mathfrak{b}=\mathfrak{c}\). --- Si le produit \(\mathfrak{a}\mathfrak{b}\) est divisible par le produit \(\mathfrak{a}\mathfrak{b}'\), \(\mathfrak{b}\) sera divisible par \(\mathfrak{b}'\); et de \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{b}'\) il s'ensuivra \(\mathfrak{b}=\mathfrak{b}'\).

\emph{Démonstration.} --- Choisissons l'idéal \(\mathfrak{m}\) de telle sorte que \(\mathfrak{a}\mathfrak{m}\) soit un idéal principal \(\mathfrak{o}\mu\); si maintenant \(\mathfrak{c}\) est divisible par \(\mathfrak{a}\), et par suite \(\mathfrak{c}\mathfrak{m}\) divisible par \(\mathfrak{a}\mathfrak{m}\) (\Go{de-F76-s22}{§ 22}, 2°), on pourra (\Go{de-F76-s19}{§ 19}) poser \(\mathfrak{c}\mathfrak{m}=\mu\mathfrak{b}\), \(\mathfrak{b}\) étant un idéal. En multipliant par \(\mathfrak{a}\), il vient \(\mu\mathfrak{c}=\mu\mathfrak{a}\mathfrak{b}\), d'où \(\mathfrak{c}=\mathfrak{a}\mathfrak{b}\). --- Soient ensuite \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{b}'\) des idéaux quelconques, et supposons \(\mathfrak{a}\mathfrak{b}\) divisible par \(\mathfrak{a}\mathfrak{b}'\); il en résultera encore, en multipliant par \(\mathfrak{m}\) (\Go{de-F76-s22}{§ 22}, 2°), que \(\mu\mathfrak{b}\) est divisible par \(\mu\mathfrak{b}'\), et partant (\Go{de-F76-s19}{§ 19}) \(\mathfrak{b}\) divisible par \(\mathfrak{b}'\). Si, de plus, on a \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{b}'\), chacun des deux idéaux \(\mathfrak{b}\), \(\mathfrak{b}'\) devra être divisible par l'autre, c'est-à-dire qu'on aura \(\mathfrak{b}=\mathfrak{b}'\).

\Right{C. Q. F. D.}
7° La norme d'un produit d'idéaux est égale au produit des normes des facteurs; \(N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\).

\emph{Démonstration.} --- Considérons d'abord le cas d'un produit \(\mathfrak{a}=\mathfrak{p}\mathfrak{a}'\), dont un facteur \(\mathfrak{p}\) est un idéal premier. Comme \(\mathfrak{a}\) est divisible par \(\mathfrak{p}\), il existera (d'après 3°) un nombre \(\eta\) divisible par \(\mathfrak{a}'\), mais non par \(\mathfrak{a}\), et \(\eta\mathfrak{p}\) sera le plus petit commun multiple de \(\mathfrak{a}\) et de \(\mathfrak{o}\eta\); donc on aura (\Go{de-F76-s20}{§ 20}) \(N(\mathfrak{a})=N(\mathfrak{p})N(\mathfrak{d})\), \(\mathfrak{d}\) étant le plus grand commun diviseur des mêmes idéaux \(\mathfrak{a}\) et \(\mathfrak{o}\eta\). Comme \(\mathfrak{a}\) et \(\mathfrak{o}\eta\) sont divisibles par \(\mathfrak{a}'\), \(\mathfrak{d}\) devra être aussi divisible par \(\mathfrak{a}'\) (\Go{de-F76-s1}{§ 1}, 4°) et par suite il existe (d'après 6°) un idéal \(\mathfrak{n}\) satisfaisant à la condition \(\mathfrak{n}\mathfrak{a}'=\mathfrak{d}\). De plus, \(\mathfrak{a}\) étant divisible par \(\mathfrak{d}\), et conséquemment \(\mathfrak{p}\mathfrak{a}'\) par \(\mathfrak{n}\mathfrak{a}'\), l'idéal premier \(\mathfrak{p}\) devra (d'après 6°) être divisible par \(\mathfrak{n}\), et l'on devra, par suite, avoir \(\mathfrak{n}=\mathfrak{p}\) ou \(=\mathfrak{o}\). La première égalité est impossible, sans quoi l'on aurait \(\mathfrak{d}=\mathfrak{p}\mathfrak{a}'=\mathfrak{a}\), et par suite \(\eta\) serait divisible par \(\mathfrak{a}\), ce qui n'a pas lieu; on aura donc \(\mathfrak{n}=\mathfrak{o}\), d'où \(\mathfrak{d}=\mathfrak{a}'\), et aussi \(N(\mathfrak{p}\mathfrak{a}')=N(\mathfrak{p})N(\mathfrak{a}')\), ce qui démontre le théorème pour le \NFolio{F77d}{224}cas considéré. Mais on en conclut immédiatement le théorème général. Car tout idéal (autre que \(\mathfrak{o}\)) étant (d'après 4°) de la forme
\[\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_m,\]
où \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), \(\mathfrak{p}_m\) sont des idéaux premiers, il en résulte
\[N(\mathfrak{a})=N(\mathfrak{p}_1)N(\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_m)=N(\mathfrak{p}_1)N(\mathfrak{p}_2)N(\mathfrak{p}_3\ldots\mathfrak{p}_m)=\ldots,\]
et par suite aussi
\[N(\mathfrak{a})=N(\mathfrak{p}_1)N(\mathfrak{p}_2)\ldots N(\mathfrak{p}_m);\]
si l'on a de plus
\[\mathfrak{b}=\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_r,\]
\(\mathfrak{q}_1\), \(\mathfrak{q}_2\), \(\ldots\), \(\mathfrak{q}_r\) désignant encore des idéaux premiers, il viendra
\[\mathfrak{a}\mathfrak{b}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_m\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_r,\]
et par conséquent
\[\begin{aligned} N(\mathfrak{b})&=N(\mathfrak{q}_1)N(\mathfrak{q}_2)\ldots N(\mathfrak{q}_r),\\ N(\mathfrak{a}\mathfrak{b})&=N(\mathfrak{p}_1)\ldots N(\mathfrak{p}_m)N(\mathfrak{q}_1)\ldots N(\mathfrak{q}_r); \end{aligned}\]
on a donc bien
\[N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b}).\]

\Right{C. Q. F. D.}
8° Un idéal \(\mathfrak{a}\) (ou un nombre \(\alpha\)) est toujours, et seulement alors, divisible par un idéal \(\mathfrak{d}\) (ou un nombre \(\delta\)), quand toutes les puissances d'idéaux premiers qui divisent \(\mathfrak{d}\) (ou \(\delta\)) divisent aussi \(\mathfrak{a}\) (ou \(\alpha\)).

\emph{Démonstration.} --- Si \(\mathfrak{p}\) est un idéal premier, et \(\mathfrak{p}^m\) un diviseur d'un idéal \(\mathfrak{d}\), on a (d'après 6°) \(\mathfrak{d}=\mathfrak{d}_1\mathfrak{p}^m\), \(\mathfrak{d}_1\) désignant un idéal; si l'on suppose ce dernier décomposé en ses facteurs tous premiers, \(\mathfrak{d}\) se trouvera aussi sous la forme d'un produit d'idéaux tous premiers, et parmi ceux-ci le facteur \(\mathfrak{p}\) entre au moins \(m\) fois; réciproquement, si, dans la décomposition de \(\mathfrak{d}\) en facteurs premiers, l'idéal premier \(\mathfrak{p}\) entre au moins \(m\) fois comme facteur, \(\mathfrak{d}\) sera évidemment divisible par \(\mathfrak{p}^m\). Si donc on suppose que toute puissance d'idéal premier qui divise \(\mathfrak{d}\) divise aussi un idéal \(\mathfrak{a}\), cela revient à dire que tous les facteurs premiers qui entrent dans la décomposition de \(\mathfrak{d}\) \NFolio{F77d}{225}entrent tous aussi, au moins autant de fois, comme facteurs dans la décomposition de \(\mathfrak{a}\); parmi les facteurs de \(\mathfrak{a}\) se trouvent donc d'abord tous les facteurs de \(\mathfrak{d}\), et, si l'on désigne le produit des autres facteurs de \(\mathfrak{a}\) par \(\mathfrak{d}'\), on aura \(\mathfrak{a}=\mathfrak{d}\mathfrak{d}'\), et par suite \(\mathfrak{a}\) est divisible par \(\mathfrak{d}\). La proposition réciproque, que, si \(\mathfrak{d}\) est un diviseur de \(\mathfrak{a}\), toute puissance d'idéal premier qui divise \(\mathfrak{d}\) divise aussi \(\mathfrak{a}\), se vérifie d'elle-même.

\Right{C. Q. F. D.}
Si l'on réunit sous forme de puissance tous les facteurs premiers d'un idéal \(\mathfrak{a}\) qui sont égaux entre eux, on trouve
\[\mathfrak{a}=\mathfrak{p}^a\mathfrak{q}^b\mathfrak{r}^c\ldots,\]
\(\mathfrak{p}\), \(\mathfrak{q}\), \(\mathfrak{r}\), \(\ldots\) étant tous des idéaux premiers différents entre eux, et en vertu des théorèmes que nous venons de démontrer, tous les diviseurs \(\mathfrak{d}\) de \(\mathfrak{a}\) sont compris dans la formule
\[\mathfrak{d}=\mathfrak{p}^{a'}\mathfrak{q}^{b'}\mathfrak{r}^{c'}\ldots,\]
où les exposants \(a'\), \(b'\), \(c'\), \(\ldots\) satisfont aux conditions
\[0\leqq a'\leqq a,\quad 0\leqq b'\leqq b,\quad 0\leqq c'\leqq c,\quad \ldots;\]
comme à deux combinaisons différentes quelconques des exposants \(a'\), \(b'\), \(c'\), \(\ldots\) correspondent (d'après 4°) deux idéaux \(\mathfrak{d}\) différents, le nombre total des diviseurs différents sera \(=(a+1)(b+1)(c+1)\ldots\).

9° Si \(\mathfrak{d}\) est le plus grand commun diviseur des deux idéaux \(\mathfrak{a}\), \(\mathfrak{b}\), on aura
\[\mathfrak{a}=\mathfrak{d}\mathfrak{a}',\quad \mathfrak{b}=\mathfrak{d}\mathfrak{b}',\]
\(\mathfrak{a}'\), \(\mathfrak{b}'\) désignant deux idéaux premiers entre eux, et le plus petit commun multiple \(\mathfrak{m}\) de \(\mathfrak{a}\), \(\mathfrak{b}\) sera \(=\mathfrak{d}\mathfrak{a}'\mathfrak{b}'=\mathfrak{a}\mathfrak{b}'=\mathfrak{b}\mathfrak{a}'\). De plus, si \(\mathfrak{a}\mathfrak{e}\) est divisible par \(\mathfrak{b}\), \(\mathfrak{e}\) sera divisible par \(\mathfrak{b}'\).

Nous laisserons au lecteur le soin de chercher la démonstration de cette proposition et les règles qui servent à déduire les idéaux \(\mathfrak{m}\), \(\mathfrak{d}\) des décompositions de \(\mathfrak{a}\), \(\mathfrak{b}\) en facteurs premiers.

\Head{\SecMark{F76-s26}{§ 26. –- Congruences}§ 26. --- \emph{Congruences.}}
Après avoir établi les lois de la divisibilité des idéaux et, par suite, aussi des \emph{nombres} contenus dans \(\mathfrak{o}\), nous allons ajouter encore quelques considérations sur les congruences, importantes \NFolio{F77d}{226}pour la théorie des idéaux; nous nous contenterons toutefois, pour le moment, de donner de simples indications sur les démonstrations.

1° \(\mathfrak{o}\) étant le plus grand commun diviseur de deux idéaux quelconques \(\mathfrak{a}\), \(\mathfrak{b}\), \emph{premiers entre eux}, et \(\mathfrak{a}\mathfrak{b}\) étant leur plus petit commun multiple, alors (\Go{de-F76-s2}{§ 2}, 5°) le système des deux congruences
\[\omega\equiv\varrho\Mod{\mathfrak{a}},\quad \omega\equiv\sigma\Mod{\mathfrak{b}},\]
\(\varrho\), \(\sigma\) étant deux nombres donnés contenus dans \(\mathfrak{o}\), aura toujours des racines \(\omega\), et toutes ces racines seront comprises dans la forme
\[\omega\equiv\tau\Mod{\mathfrak{a}\mathfrak{b}},\]
\(\tau\) étant le représentant d'une classe de nombres par rapport à \(\mathfrak{a}\mathfrak{b}\), laquelle est complétement déterminée par les deux nombres \(\varrho\) et \(\sigma\), ou par les classes qui leur correspondent par rapport à \(\mathfrak{a}\), \(\mathfrak{b}\). Réciproquement, toute classe \(\tau\Mod{\mathfrak{a}\mathfrak{b}}\) se déterminera de cette manière au moyen d'une combinaison, et d'une seule, \(\varrho\Mod{\mathfrak{a}}\), \(\sigma\Mod{\mathfrak{b}}\).

Nous dirons maintenant que le nombre \(\varrho\) est \emph{premier avec} l'idéal \(\mathfrak{a}\), lorsque \(\mathfrak{o}\varrho\) et \(\mathfrak{a}\) seront des idéaux premiers entre eux, et nous désignerons par \(\psi(\mathfrak{a})\) le nombre de tous les nombres incongrus suivant \(\mathfrak{a}\) qui sont des nombres premiers avec \(\mathfrak{a}\). On tire aisément de là, pour deux idéaux premiers entre eux, \(\mathfrak{a}\), \(\mathfrak{b}\), le théorème
\[\psi(\mathfrak{a}\mathfrak{b})=\psi(\mathfrak{a})\psi(\mathfrak{b});\]
car \(\tau\) est toujours, et seulement alors, un nombre premier avec \(\mathfrak{a}\mathfrak{b}\), lorsque \(\varrho\) est un nombre premier avec \(\mathfrak{a}\), et \(\sigma\) un nombre premier avec \(\mathfrak{b}\). On n'a donc besoin de déterminer la fonction \(\psi(\mathfrak{a})\) que pour le cas où \(\mathfrak{a}\) est une puissance \(\mathfrak{p}^m\) de l'idéal premier \(\mathfrak{p}\). Le nombre de tous les nombres incongrus suivant \(\mathfrak{p}^m\) est, dans le cas de \(m>0\), égal à
\[N(\mathfrak{p}^m)=[N(\mathfrak{p})]^m=(\mathfrak{o},\mathfrak{p}^m)=(\mathfrak{o},\mathfrak{p})(\mathfrak{p},\mathfrak{p}^m)=(\mathfrak{p},\mathfrak{p}^m)N(\mathfrak{p});\]
il faut en soustraire le nombre de tous les nombres qui ne sont pas premiers avec \(\mathfrak{p}^m\) et, par suite, qui sont divisibles par \(\mathfrak{p}\); ce \NFolio{F77d}{227}nombre étant égal à
\[(\mathfrak{p},\mathfrak{p}^m)=[N(\mathfrak{p})]^{m-1},\]
il vient
\[\psi(\mathfrak{p}^m)=[N(\mathfrak{p})]^m-[N(\mathfrak{p})]^{m-1}=N(\mathfrak{p}^m)\left(1-\frac{1}{N(\mathfrak{p})}\right),\]
d'où l'on tire immédiatement, en vertu du théorème précédent,
\[\psi(\mathfrak{a})=N(\mathfrak{a})\prod\left(1-\frac{1}{N(\mathfrak{p})}\right),\]
le signe de multiplication \(\prod\) se rapportant à tous les idéaux premiers \(\mathfrak{p}\), différents entre eux, qui divisent l'idéal \(\mathfrak{a}\). Comme on a, de plus,
\[\psi(\mathfrak{o})=1,\]
on en conclut encore, absolument comme dans la théorie des nombres rationnels\Fn{\emph{Voir} \Name{Dirichlet}, \emph{Vorlesungen über Zahlentheorie}, § 14.}, le théorème
\[\sum\psi(\mathfrak{a}')=N(\mathfrak{a}),\]
le signe sommatoire étant relatif à tous les idéaux \(\mathfrak{a}'\) diviseurs de \(\mathfrak{a}\).

2° Si \(\mathfrak{d}\) est le plus grand commun diviseur des idéaux \(\mathfrak{a}\) et \(\mathfrak{o}\eta\), on aura \(\mathfrak{a}=\mathfrak{d}\mathfrak{a}'\), et \(\eta\mathfrak{a}'\) sera (\Go{de-F76-s25}{§ 25}, 9°) le plus petit commun multiple de \(\mathfrak{a}\) et de \(\mathfrak{o}\eta\), c'est-à-dire que \(\mathfrak{a}'\) sera le diviseur de \(\mathfrak{a}\) correspondant au nombre \(\eta\) (\Go{de-F76-s19}{§ 19}); réciproquement, si \(\eta\mathfrak{a}'\) est le plus petit commun multiple de \(\mathfrak{a}\) et de \(\mathfrak{o}\eta\), on aura \(\mathfrak{a}=\mathfrak{d}\mathfrak{a}'\), \(\mathfrak{d}\) étant le plus grand commun diviseur de \(\mathfrak{a}\) et de \(\mathfrak{o}\eta\). Il est clair aussi que les facteurs complémentaires \(\mathfrak{d}\) et \(\mathfrak{a}'\) de l'idéal \(\mathfrak{a}\) restent les mêmes pour tous les nombres \(\eta\) congrus entre eux suivant \(\mathfrak{a}\); il en sera encore de même, évidemment, si l'on remplace \(\eta\) par un nombre \(\eta'\equiv\eta\omega\Mod{\mathfrak{a}}\), \(\omega\) désignant un nombre premier avec \(\mathfrak{a}'\); et réciproquement, si le plus grand commun diviseur \(\mathfrak{d}\) de \(\mathfrak{a}\), \(\mathfrak{o}\eta\) est en même temps celui de \(\mathfrak{a}\), \(\mathfrak{o}\eta'\); il en résulte
\[\eta'\equiv\eta\omega,\quad \eta\equiv\eta'\omega'\Mod{\mathfrak{a}},\]
d'où l'on tire
\[\eta\omega\omega'\equiv\eta\Mod{\mathfrak{a}},\quad \omega\omega'\equiv1\Mod{\mathfrak{a}'},\] \NFolio{F77d}{228}et par conséquent \(\omega\) est un nombre premier avec \(\mathfrak{a}'\). Donc le nombre de tous les nombres \(\eta\) incongrus suivant \(\mathfrak{a}\), auxquels correspond le même diviseur \(\mathfrak{a}'\) de \(\mathfrak{a}\), est \(=\psi(\mathfrak{a}')\). Mais il faut bien faire attention à ce qu'ici l'on a supposé l'existence au moins d'un tel nombre \(\eta\); donc, étant donné un diviseur quelconque \(\mathfrak{a}'\) de l'idéal \(\mathfrak{a}\), tout ce que nous pouvons affirmer jusqu'ici, c'est que le nombre \(\chi(\mathfrak{a}')\) de tous les nombres \(\eta\) incongrus suivant \(\mathfrak{a}\), auxquels correspond le même diviseur \(\mathfrak{a}'\), sera égal à \(\psi(\mathfrak{a}')\) ou à zéro. Pour décider cette alternative, considérons \emph{tous} les nombres incongrus suivant \(\mathfrak{a}\), qui sont au nombre de \(N(\mathfrak{a})\), et ordonnons-les, suivant les diviseurs \(\mathfrak{a}'\) qui leur correspondent, en groupes respectifs de \(\chi(\mathfrak{a}')\) nombres; on devra avoir
\[\sum\chi(\mathfrak{a}')=N(\mathfrak{a}),\]
la sommation s'étendant à tous les diviseurs \(\mathfrak{a}'\) de \(\mathfrak{a}\); or, comme on a aussi (1°)
\[\sum\psi(\mathfrak{a}')=N(\mathfrak{a}),\]
il s'ensuit immédiatement que \(\chi(\mathfrak{a}')\) n'est jamais \(=0\), mais toujours \(=\psi(\mathfrak{a}')\). Ainsi se trouve démontré ce théorème très-important:

«Si \(\mathfrak{d}\) et \(\mathfrak{a}'\) sont deux idéaux quelconques, on pourra toujours, en multipliant \(\mathfrak{d}\) par un idéal \(\mathfrak{b}'\), premier avec \(\mathfrak{a}'\), le changer en un idéal principal \(\mathfrak{d}\mathfrak{b}'=\mathfrak{o}\eta\).»

Car, en posant \(\mathfrak{d}\mathfrak{a}'=\mathfrak{a}\), il existera toujours, puisque \(\psi(\mathfrak{a}')\) est différent de zéro, un nombre \(\eta\), auquel correspondra le diviseur \(\mathfrak{a}\)\Sic{d052} de \(\mathfrak{a}\), de telle sorte que \(\mathfrak{d}\) sera le plus grand commun diviseur de \(\mathfrak{a}\) et de \(\mathfrak{o}\eta\); si l'on pose donc \(\mathfrak{o}\eta=\mathfrak{d}\mathfrak{b}'\), \(\mathfrak{b}'\) sera un idéal premier avec \(\mathfrak{a}'\).

\Right{C. Q. F. D.}
3° Comme tout produit \(\varrho\varrho'\) de nombres \(\varrho\), \(\varrho'\) premiers avec un idéal \(\mathfrak{a}\) est également un nombre premier avec \(\mathfrak{a}\), et que, \(\varrho\) restant constant et \(\varrho'\) variant, \(\varrho\varrho'\) parcourt un système de \(\psi(\mathfrak{a})\) nombres incongrus \(\Mod{\mathfrak{a}}\), on en déduit par la méthode connue\Fn{\emph{Voir} \Name{Dirichlet}, \emph{Vorlesungen über Zahlentheorie}, § 19.}, pour chaque valeur du nombre \(\varrho\), la congruence
\[\varrho^{\psi(\mathfrak{a})}\equiv1\Mod{\mathfrak{a}},\] \NFolio{F77d}{229}qui renferme la plus haute généralisation d'un célèbre théorème de Fermat. Pour un idéal premier \(\mathfrak{p}\), on en conclut aisément que \emph{tout} nombre \(\omega\) du domaine \(\mathfrak{o}\) satisfait à la congruence
\[\omega^{N(\mathfrak{p})}\equiv\omega\Mod{\mathfrak{p}},\]
c'est-à-dire à la congruence
\[\omega^{p^f}\equiv\omega\Mod{\mathfrak{p}},\]
\(p\) étant le nombre premier rationnel positif divisible par \(\mathfrak{p}\), et \(f\) le degré de l'idéal premier \(\mathfrak{p}\) (\Go{de-F76-s21}{§ 21}, 3°). Ce théorème est de la même importance pour la théorie du domaine \(\mathfrak{o}\) que le théorème de Fermat pour la théorie des nombres rationnels, et c'est ce que nous allons du moins essayer de faire voir par les remarques suivantes, l'espace ne nous permettant pas de poursuivre plus avant la théorie générale.

Si les coefficients de la fonction rationnelle entière \(F(x)\), du degré \(m\), sont compris dans \(\mathfrak{o}\), et que le coefficient du terme le plus élevé ne soit pas divisible par l'idéal premier \(\mathfrak{p}\), on en déduit, par le raisonnement connu\Fn{\emph{Voir} \Name{Dirichlet}, \emph{Vorlesungen über Zahlentheorie}, § 26.}, que la congruence \(F(\omega)\equiv0\Mod{\mathfrak{p}}\) ne peut avoir plus de \(m\) racines incongrues entre elles, et cette proposition, combinée avec le théorème précédent, conduit à une théorie complète des congruences binômes suivant le module \(\mathfrak{p}\); on en déduit, entre autres, l'existence des \emph{racines primitives} de l'idéal premier \(\mathfrak{p}\), en entendant par là des nombres \(\gamma\) tels que leurs puissances
\[1,\gamma,\gamma^2,\ldots,\gamma^{N(\mathfrak{p})-2}\]
soient toutes incongrues entre elles. Généralement, la théorie des congruences de degré supérieur à coefficients rationnels peut s'appliquer complétement aux fonctions \(F(x)\) dont les coefficients sont des nombres du domaine \(\mathfrak{o}\).

Mais on peut déjà constater aussi une dépendance intime entre la théorie des idéaux et la théorie des congruences de degré supérieur, restreinte au cas des coefficients \emph{rationnels}, dont on doit \NFolio{F77d}{230}l'établissement aux travaux de Gauss, de Galois, de Schönemann, de Serret\Fn{\emph{Voir} mon Mémoire: \emph{Abriss einer Theorie der höheren Congruenzen in Bezug auf einen reellen Primzahl-Modulus.} (\emph{Journal de Crelle}, t. 54.)}. Tous les idéaux étant composés d'idéaux premiers, et chaque idéal premier \(\mathfrak{p}\) divisant un nombre rationnel premier déterminé \(p\), on obtiendra un aperçu complet sur tous les idéaux du domaine \(\mathfrak{o}\), en décomposant tous les idéaux de la forme \(\mathfrak{o}p\) dans leurs facteurs premiers. La théorie des congruences fournit pour cela un procédé suffisant dans un grand nombre de cas. Soit, en effet, \(\theta\) un nombre entier du corps \(\Omega\), et
\[\Delta(1,\theta,\theta^2,\ldots,\theta^{n-1})=k^2\Delta(\Omega);\]
\emph{si \(p\) n'est pas diviseur de \(k\)}, on reconnaîtra de la manière suivante la décomposition de \(\mathfrak{o}p\) en idéaux premiers. Si \(f(t)\) est la fonction entière du \(n^{\text{ième}}\) degré de la variable \(t\) qui s'annule pour \(t=\theta\), on pourra poser
\[f(t)\equiv P_1(t)^{a_1}P_2(t)^{a_2}\ldots P_e(t)^{a_e}\Mod{p},\]
\(P_1(t)\), \(P_2(t)\), \(\ldots\), \(P_e(t)\) étant des fonctions premières, différentes entre elles, des degrés respectifs \(f_1\), \(f_2\), \(\ldots\), \(f_e\), et alors on a certainement
\[\mathfrak{o}p=\mathfrak{p}_1^{a_1}\mathfrak{p}_2^{a_2}\ldots\mathfrak{p}_e^{a_e},\]
\(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), \(\mathfrak{p}_e\) étant des idéaux premiers, différents entre eux, des degrés respectifs \(f_1\), \(f_2\), \(\ldots\), \(f_e\). On tire de là facilement ce théorème extrêmement important:

«Le nombre premier rationnel \(p\) divise toujours, et seulement alors, le nombre fondamental \(\Delta(\Omega)\) du corps \(\Omega\), lorsque \(p\) est divisible par le carré d'un idéal premier.»

Ce théorème est encore vrai, quoique bien plus difficile à démontrer, lorsque les nombres \(k\), qui correspondent à tous les nombres \(\theta\) possibles, sont tous divisibles par \(p\); de tels cas se rencontrent en réalité\Fn{Voir les \emph{Göttingische gelehrte Anzeigen} du 20 septembre 1871, p. 1490.}, et c'est là une des raisons qui m'ont déterminé à fonder la théorie des idéaux non sur celle des congruences de degré supérieur, mais sur des principes entièrement nouveaux qui sont en \NFolio{F77d}{231}même temps beaucoup plus simples, et qui répondent mieux à la véritable nature du sujet.

\Head{\SecMark{F76-s27}{§ 27. –- Exemples empruntés à la division du cercle}§ 27. --- \emph{Exemples empruntés à la division du cercle.}}
Par la théorie générale des idéaux, dont j'ai développé les bases dans ce qui précède, les phénomènes de la divisibilité des nombres pour tout domaine \(\mathfrak{o}\), composé de tous les nombres entiers d'un corps fini \(\Omega\), ont été ramenés aux mêmes lois fixes qui règnent dans l'ancienne théorie des nombres rationnels. Si l'on pense à la variété infinie de ces corps \(\Omega\), dont chacun possède sa théorie des nombres spéciale, l'esprit du géomètre aura lieu, sans nul doute, d'être satisfait en constatant l'unité ou l'identité des lois générales auxquelles ces théories diverses obéissent sans exception. Mais ce n'est pas seulement un intérêt esthétique ou purement théorique, mais aussi un intérêt on ne peut plus pratique qui se rattache à cette constatation; car la certitude que ces lois générales existent réellement facilite au plus haut degré la démonstration et la découverte des phénomènes spéciaux qui se présentent dans un corps déterminé \(\Omega\). L'établissement de cette vérité dans toute son étendue exigerait, il est vrai, que l'on poussât beaucoup plus loin le développement de la théorie générale des idéaux que nous ne pouvions le faire ici, et qu'on la combinât en particulier avec les principes algébriques de Galois; mais j'essayerai du moins de montrer, sur l'exemple simple à l'occasion duquel Kummer a introduit pour la première fois ses nombres idéaux, que déjà les premiers éléments de la théorie générale, exposés dans ce qui précède, conduisent au but avec la plus grande facilité.

Soit \(m\) un \emph{nombre premier} rationnel positif, et \(\Omega\) le corps du \(n^{\text{ième}}\) degré, qui résulte, de la manière indiquée plus haut (\Go{de-F76-s15}{§ 15}), d'une racine primitive \(\theta\) de l'équation \(\theta^m=1\), c'est-à-dire d'une racine de l'équation
\[f(\theta)=\theta^{m-1}+\theta^{m-2}+\ldots+\theta^2+\theta+1=0;\]
les coefficients étant rationnels, on aura toujours \(n\leqq m-1\). Comme, de plus, \(\theta\), \(\theta^2\), \(\ldots\), \(\theta^{m-1}\) sont toutes les racines de cette équation, on aura, en désignant par \(t\) une variable,
\[f(t)=\frac{t^m-1}{t-1}=(t-\theta)(t-\theta^2)\ldots(t-\theta^{m-1}),\] \NFolio{F77d}{232}et, par suite,
\[m=(1-\theta)(1-\theta^2)\ldots(1-\theta^{m-1}).\]
Les \(m\)\Sic{d053} facteurs du second membre sont des nombres entiers et associés entre eux; car, si \(r\) désigne un des nombres \(1\), \(2\), \(\ldots\), \(m-1\), alors
\[\frac{1-\theta^r}{1-\theta}=1+\theta+\theta^2+\ldots+\theta^{r-1}\]
sera un nombre entier, et si \(s\) est positif et choisi de façon que l'on ait \(rs\equiv1\Mod{m}\),
\[\frac{1-\theta}{1-\theta^r}=\frac{1-\theta^{rs}}{1-\theta^r}=1+\theta^r+\theta^{2r}+\ldots+\theta^{(s-1)r}\]
sera aussi un nombre entier. En faisant donc, pour abréger,
\[1-\theta=\mu,\]
il vient
\[m=\varepsilon\mu^{m-1},\]
\(\varepsilon\) désignant une unité du corps \(\Omega\), et par suite, en formant la norme,
\[m^n=[N(\mu)]^{m-1}.\]
Or, \(m\) étant un nombre premier, \(N(\mu)\) devra être une puissance de \(m\); si l'on pose \(N(\mu)=m^e\), il en résulte \(n=e(m-1)\), et comme, ainsi qu'on l'a remarqué plus haut, \(n\) est toujours \(\leqq m-1\), on en conclut \(e=1\), et \(n=m-1=\varphi(m)\). L'équation précédente \(f(\theta)=0\) est donc \emph{irréductible}; les nombres \(\theta\), \(\theta^2\), \(\ldots\), \(\theta^{m-1}\) sont conjugués, et à ces nombres correspondent \(m-1\) permutations, par lesquelles le corps normal \(\Omega\) se change en lui-même; on a en même temps
\[N(\mu)=m,\quad \mathfrak{o}m=\mathfrak{o}\mu^{m-1}.\]

L'idéal principal \(\mathfrak{o}\mu\) est un \emph{idéal premier}; si l'on avait, en effet, \(\mathfrak{o}\mu=\mathfrak{a}\mathfrak{b}\), \(\mathfrak{a}\) et \(\mathfrak{b}\) étant deux idéaux différents de \(\mathfrak{o}\), il s'ensuivrait que \(m=N(\mathfrak{a})N(\mathfrak{b})\), et puisque \(m\) est un nombre premier, il faudrait que l'on eût, par exemple, \(N(\mathfrak{a})=m\), \(N(\mathfrak{b})=1\), d'où \(\mathfrak{b}=\mathfrak{o}\), ce qui est contraire à l'hypothèse. En même temps (\Go{de-F76-s21}{§ 21}, 3°), \(m\) est le plus petit nombre rationnel divisible par \(\mu\); les nombres \(0\), \(1\), \(2\), \(\ldots\), \(m-1\) forment un système complet de nombres incongrus suivant \NFolio{F77d}{233}le module \(\mu\). De là résulte encore qu'un nombre de la forme
\[\omega=k_0+k_1\mu+k_2\mu^2+\ldots+k_{m-2}\mu^{m-2},\]
\(k_0\), \(k_1\), \(k_2\), \(\ldots\), \(k_{m-2}\) désignant des nombres entiers, n'est divisible par \(m\), et conséquemment par \(\mu^{m-1}\), que si tous les nombres \(k_0\), \(k_1\), \(\ldots\), \(k_{m-2}\) sont divisibles par \(m\); car, puisque \(\omega\) doit être aussi divisible par \(\mu\), il faut que \(k_0\) soit divisible par \(\mu\), et partant aussi par \(m\); il faut ensuite que \(\omega-k_0\) soit divisible par \(m\), et partant aussi par \(\mu^2\), d'où l'on conclut de même que \(k_1\) doit être divisible par \(\mu\), et partant aussi par \(m\); et, en continuant ainsi, on en déduit que les autres nombres \(k_2\), \(k_3\), \(\ldots\), \(k_{m-2}\) sont divisibles par \(m\).

A l'aide de ce résultat, il est aisé de démontrer que les \(m-1\) nombres \(1\), \(\theta\), \(\theta^2\), \(\ldots\), \(\theta^{m-2}\) forment une base du domaine \(\mathfrak{o}\) de tous les nombres entiers du corps \(\Omega\). Puisqu'on a
\[t^m-1=(t-1)f(t),\quad m\theta^{m-1}=(\theta-1)f'(\theta),\]
il en résulte, en excluant le cas peu intéressant de \(m=2\),
\[N[f'(\theta)]=m^{m-2},\]
à cause de \(N(\theta)=1\) et de \(N(\theta-1)=m\), et il s'ensuit de là (\Go{de-F76-s17}{§ 17}) que
\[\Delta(1,\theta,\theta^2,\ldots,\theta^{m-2})=(-1)^{\frac{m-1}{2}}m^{m-2}.\]
Comme, de plus, \(\mu=1-\theta\), \(\theta=1-\mu\), il est clair que les deux modules \([1,\penalty300 \theta,\penalty300 \ldots,\penalty300 \theta^{m-2}]\) et \([1,\penalty300 \mu,\penalty300 \ldots,\penalty300 \mu^{m-2}]\) sont identiques, d'où il résulte [\Go{de-F76-s4}{§ 4}, 3°, et \Go{de-F76-s17}{§ 17}, (5)] que l'on a aussi
\[\Delta(1,\mu,\mu^2,\ldots,\mu^{m-2})=(-1)^{\frac{m-1}{2}}m^{m-2}.\]
Puisque les nombres \(1\), \(\mu\), \(\mu^2\), \(\ldots\), \(\mu^{m-2}\) sont indépendants entre eux, tout nombre du corps \(\Omega\) peut maintenant se mettre sous la forme
\[\frac{k_0+k_1\mu+k_2\mu^2+\ldots+k_{m-2}\mu^{m-2}}{k}=\frac{\omega}{k},\]
\(k\), \(k_0\), \(k_1\), \(k_2\), \(\ldots\), \(k_{m-2}\) désignant des nombres rationnels entiers \emph{sans diviseur commun}; pour que ce nombre soit entier, c'est-à-dire pour que \(\omega\) soit divisible par \(k\), il faudra (\Go{de-F76-s18}{§ 18}) que \(k^2\) divise le \NFolio{F77d}{234}discriminant de la base \(1\), \(\mu\), \(\mu^2\), \(\ldots\), \(\mu^{m-2}\), et, par suite, \(k\) ne pourra contenir d'autres facteurs premiers que le nombre \(m\); comme, de plus, il a été démontré plus haut que \(\omega\) ne peut être divisible par \(m\) que si les nombres \(k_0\), \(k_1\), \(\ldots\), \(k_{m-2}\) sont tous divisibles par \(m\), \(k\) ne pourra non plus être divisible par \(m\); il faudra donc que l'on ait \(k=\pm1\); donc tous les nombres entiers du corps sont de la forme
\[\omega=k_0+k_1\mu+k_2\mu^2+\ldots+k_{m-2}\mu^{m-2},\]
et, par suite, on aura
\[\mathfrak{o}=[1,\mu,\ldots,\mu^{m-2}]=[1,\theta,\ldots,\theta^{m-2}],\]
ou encore, à cause de \(1+\theta+\theta^2+\ldots+\theta^{m-2}+\theta^{m-1}=0\),
\[\mathfrak{o}=[\theta,\theta^2,\ldots,\theta^{m-1}],\quad \Delta(\Omega)=(-1)^{\frac{m-1}{2}}m^{m-2}.\]

Soit maintenant \(\mathfrak{p}\) un idéal premier quelconque, différent de \(\mathfrak{o}\mu\); le nombre premier rationnel positif \(p\), divisible par \(\mathfrak{p}\), sera différent de \(m\), et l'on aura
\[N(\mathfrak{p})=p^f,\]
\(f\) désignant le degré de l'idéal premier \(\mathfrak{p}\). Deux puissances \(\theta^r\), \(\theta^s\) ne sont congrues relativement à un tel idéal premier \(\mathfrak{p}\) que si elles sont égales entre elles, c'est-à-dire si l'on a \(r\equiv s\Mod{m}\); car, dans le cas contraire, on a \(\theta^r-\theta^s=\theta^r(1-\theta^{r-s})=\varepsilon\mu\)\Sic{d054}, \(\varepsilon\) désignant une unité, et, par suite, \(\theta^r\) ne pourra être \(\equiv\theta^s\Mod{\mathfrak{p}}\). Comme on a maintenant (\Go{de-F76-s26}{§ 26}, 3°)
\[\theta^{N(\mathfrak{p})}\equiv\theta\Mod{\mathfrak{p}};\]
il en résulte
\[p^f\equiv1\Mod{m}.\]
Soit \(a\) le diviseur de \(\varphi(m)=m-1\) auquel \emph{appartient} le nombre \(p\) par rapport au module \(m\), c'est-à-dire, soit \(a\) le plus petit exposant positif pour lequel on a
\[p^a\equiv1\Mod{m};\]
\(f\) devra être, comme on sait, divisible par \(a\), et partant on aura \(f\geqq a\). Or tous les nombres entiers du corps \(\Omega\) étant de la forme
\[\omega=F(\theta)=x_1\theta+x_2\theta^2+\ldots+x_{m-1}\theta^{m-1},\] \NFolio{F77d}{235}où \(x_1\), \(x_2\), \(\ldots\), \(x_m\)\Sic{d055} représentent des nombres rationnels entiers, il résulte de théorèmes connus, vrais pour tout nombre premier \(p\), que l'on a
\[\omega^p\equiv F(\theta^p),\quad \omega^{p^r}\equiv F(\theta^{p^r})\Mod{p},\]
et, par suite,
\[\omega^{p^a}\equiv\omega\Mod{p}.\]
On conclut de là d'abord que l'idéal \(\mathfrak{o}p\) est un produit d'idéaux premiers tous \emph{différents entre eux}; car, si l'on avait \(\mathfrak{o}p=\mathfrak{p}^2\mathfrak{q}\), il existerait un nombre \(\omega\) divisible par \(\mathfrak{p}\mathfrak{q}\), mais non divisible par \(p\), et \(\omega^2\), et par suite aussi \(\omega^{p^a}\) seraient donc divisibles par \(\mathfrak{p}^2\mathfrak{q}^2=p\mathfrak{q}\), et donc aussi par \(p\), ce qui est en contradiction avec la congruence précédente. Comme, de plus, \(p\) est divisible par \(\mathfrak{p}\), \emph{tout} nombre entier \(\omega\) du corps \(\Omega\) satisfait donc à la congruence
\[\omega^{p^a}\equiv\omega\Mod{\mathfrak{p}};\]
le nombre de ses racines incongrues \(\omega\) est donc \(=N(\mathfrak{p})=p^f\), et comme son degré \(=p^a\), il faut que \(p^f\) soit \(\leqq p^a\), et partant \(f\geqq a\)\Sic{d056}; mais il a été déjà démontré plus haut que \(f\) est \(\geqq a\); par conséquent \(f=a\). On parvient ainsi au résultat suivant, qui forme le théorème principal de la théorie de Kummer\Fn{Les recherches de Kummer se trouvent dans le \emph{Journal de Crelle}, t. 35, dans le \emph{Journal de Liouville}, t. XVI; dans les \emph{Mémoires de l'Académie de Berlin} pour l'année 1856.}:

«Si le nombre premier \(p\), différent de \(m\), appartient, par rapport au module \(m\), à l'exposant \(f\), qui est toujours un diviseur de \(\varphi(m)=ef\), on a
\[\mathfrak{o}p=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e,\]
\(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), \(\mathfrak{p}_e\) étant des idéaux premiers, différents entre eux, du degré \(f\).»

Tout le reste s'en déduit facilement. On peut traiter d'une manière toute semblable le cas général, où \(m\) est un nombre composé quelconque. Le degré du corps normal \(\Omega\) est toujours égal au nombre \(\varphi(m)\) de ceux des nombres \(1\), \(2\), \(3\), \(\ldots\), \(m\) qui sont premiers avec \(m\); la loi précédente n'éprouve aucun changement, et la détermination des idéaux premiers qui divisent \(m\) ne présente non plus aucune difficulté.

\NFolio{F77d}{236}D'après des recherches très-générales, que je publierai prochainement, on peut, étant connus les idéaux d'un corps normal \(\Omega\), indiquer immédiatement aussi les idéaux d'un \emph{diviseur} quelconque de \(\Omega\), c'est-à-dire d'un corps quelconque \(H\), dont les nombres soient tous contenus dans \(\Omega\). D'après cela, on connaîtra, par exemple, les idéaux de \emph{tous} les corps \(H\) qui résultent de la division du cercle, et, pour donner une idée plus précise de la portée de ces recherches, je me permettrai de signaler le cas suivant.

Soit encore \(m\) un nombre premier, d'où \(\varphi(m)=m-1\), et soit \(e\) un diviseur quelconque de \(m-1=ef\); dans la théorie des nombres rationnels, la congruence
\[k^f\equiv1\Mod{m}\text{\Sic{d057}}\]
aura précisément \(f\) racines \(h\) incongrues entre elles, qui se reproduiront par la multiplication, et qui, dans ce sens, formeront un \emph{groupe}. Si \(\theta\) est encore une racine primitive de l'équation \(\theta^m=1\), et \(\Omega\) le corps correspondant du degré \(m-1\), tous les nombres \(F(\theta)\) contenus dans ce corps et satisfaisant aux conditions \(F(\theta)=F(\theta^h)\) formeront un corps \(H\) du degré \(e\), et les \(e\) \emph{périodes}\Fn{\emph{Disquisitiones arithmeticæ}, art. 343.} conjuguées \(\eta_1\), \(\eta_2\), \(\ldots\), \(\eta_e\), formées chacune de \(f\) termes, et dont l'une est
\[\eta=\sum\theta^h,\]
formeront une base du domaine \(\mathfrak{e}\) composé de tous les nombres entiers contenus dans \(H\). A l'aide des recherches générales dont je viens de parler (ou encore, immédiatement, par des conclusions semblables à celles qu'on a tirées plus haut pour le cas de \(e=m-1\)), on obtient maintenant la détermination suivante des idéaux premiers appartenant à ce diviseur \(H\) du corps normal \(\Omega\). Si l'on pose
\[\varrho=\prod(1-\theta^h),\]
\(\varrho\) est un nombre entier du corps \(H\), \(m\) est associé avec \(\varrho^e\), et \(\mathfrak{e}\varrho\) est un idéal premier; si, de plus, \(p\) est un nombre premier rationnel différent de \(m\), et que \(p^f\) appartienne à l'exposant \(f'\) par rapport à \(m\), \(f'\) sera nécessairement un diviseur de \(e=e'f'\), et l'idéal principal \NFolio{F77d}{237}\(\mathfrak{e}p\) sera le produit de \(e'\) idéaux premiers, différents entre eux, du degré \(f'\). Dans le cas de \(e=m-1\), \(f=1\), \(H\) est identique avec \(\Omega\), et l'on obtient encore le résultat démontré plus haut. Examinons maintenant de plus près le cas de \(e=2\), \(f=\frac{m-1}{2}\).

Dans ce cas, les \(f\) nombres \(h\) sont les résidus quadratiques de \(m\); en désignant par \(k\) l'ensemble des non-résidus quadratiques, les deux périodes conjuguées
\[\eta=\sum\theta^h,\quad \eta'=\sum\theta^k\]
forment une base du domaine \(\mathfrak{e}\) composé de tous les nombres entiers contenus dans le corps quadratique \(H\), et, par suite, son discriminant sera
\[\Delta(H)=\begin{vmatrix}\eta&\eta'\\\eta'&\eta\end{vmatrix}^2=(\eta-\eta')^2,\]
à cause de \(\eta+\eta'=-1\); le nombre \(m\) est associé avec le carré du nombre \(\varrho=\prod(1-\theta^h)\), et \(\mathfrak{e}\varrho\) est un idéal premier; de plus, \(\mathfrak{e}p\) est le produit de deux idéaux premiers différents, du premier degré, ou bien \(\mathfrak{e}p\) est un idéal premier du second degré, suivant que l'on a
\[p^{\frac{m-1}{2}}\equiv+1\text{ ou }\equiv-1\Mod{m},\]
c'est-à-dire, d'après la notation de Legendre, suivant que l'on a
\[\left(\frac{p}{m}\right)=+1\text{ ou }=-1.\]

Mais on peut étudier directement tous les corps quadratiques, sans avoir recours à la division du cercle, et nous avons déjà (\Go{de-F76-s18}{§ 18}) déterminé le discriminant \(D'\) d'un tel corps \(H\). On peut déduire tout aussi facilement de \(D'\) les idéaux premiers\Fn{\emph{Voir} \Name{Dirichlet}, \emph{Vorlesungen über Zahlentheorie}, \Go{de-V71-s168}{§ 168}.} appartenant au corps \(H\): si le nombre premier rationnel \(p\) divise \(D'\), l'idéal principal \(\mathfrak{e}p\) qui lui correspond sera le carré d'un idéal premier; mais, si \(p\) ne divise pas \(D'\), et que \(p\) soit impair, \(\mathfrak{e}p\) sera le produit de deux idéaux premiers différents du premier degré, ou bien un idéal \NFolio{F77d}{238}premier du second degré, suivant que l'on aura
\[\left(\frac{D'}{p}\right)=+1\text{ ou }=-1;\]
si, de plus, \(D'\) est impair et, par suite, \(\equiv1\Mod{4}\), \(\mathfrak{e}(2)\) sera le produit de deux idéaux premiers du premier degré, ou bien un idéal premier du second degré, suivant que l'on aura
\[D'\equiv1\text{ ou }\equiv5\Mod{8}.\]

En comparant ces lois, vraies pour tous les corps quadratiques, avec le résultat déduit de la division du cercle pour le corps spécial précédent \(H\), on voit d'abord que \(D'\) doit être divisible par \(m\), mais par aucun autre nombre premier, et, par suite, qu'on doit avoir (\Go{de-F76-s18}{§ 18})
\[\Delta(H)=D'=(-1)^{\frac{m-1}{2}}m;\]
de cette manière on déduit de principes tout à fait généraux, sans aucun calcul, le résultat connu
\[(\eta-\eta')^2=(-1)^{\frac{m-1}{2}}m,\]
que l'on démontre dans la division du cercle par la formation effective du carré de \(\eta-\eta'\)\Fn{\emph{Disquisitiones arithmeticæ}, art. 356.}. En poursuivant cette comparaison, on est conduit encore au théorème
\[\left(\frac{p}{m}\right)=\left(\frac{\pm m}{p}\right),\]
\(\pm m\) étant \(\equiv1\Mod{4}\), et au théorème
\[\left(\frac{2}{m}\right)=(-1)^{\frac{m^2-1}{8}}.\]
Cette démonstration de la loi de réciprocité, par laquelle on détermine en même temps le caractère quadratique du nombre \(-1\), coïncide, au fond, avec la célèbre sixième démonstration de Gauss\Fn{\emph{Theorematis fundamentalis in doctrina de residuis quadraticis demonstrationes et ampliationes novæ}; 1817.}, reproduite plus tard sous les formes les plus différentes par Jacobi, \NFolio{F77d}{239}Eisenstein et autres, et je ferai remarquer expressément que c'est en méditant sur le nerf de cette démonstration et des démonstrations analogues de la loi de réciprocité cubique et biquadratique, que j'ai été conduit aux recherches générales que j'ai indiquées plus haut et que je publierai prochainement.

Comme dernier exemple, nous considérerons le cas de \(m=4\); on a alors \(\theta=i=\sqrt{-1}\), et les nombres entiers du corps quadratique \(\Omega\) sont les nombres complexes entiers, introduits pour la première fois par Gauss, de la forme
\[\omega=x+yi,\]
\(x\), \(y\) désignant des nombres rationnels entiers (\Go{de-F76-s6}{§ 6}); le discriminant de ce corps est
\[\begin{vmatrix}1&i\\1&-i\end{vmatrix}^2=-4.\]
Le nombre \(2=i(1-i)^2\) est associé avec le carré du nombre premier \(1-i\). Si \(p\) est un nombre premier rationnel positif impair, on a
\[i^p=(-1)^{\frac{p-1}{2}}i,\]
et, par suite,
\[\omega^p=(x+yi)^p\equiv x+(-1)^{\frac{p-1}{2}}yi\Mod{p};\]
si l'on a maintenant \(p\equiv1\Mod{4}\), tout nombre entier \(\omega\) satisfera à la congruence
\[\omega^p\equiv\omega\Mod{p},\]
d'où il s'ensuit immédiatement que \(\mathfrak{o}p\) est le produit de deux idéaux premiers du premier degré différents; mais, si l'on a \(p\equiv3\Mod{4}\), il vient
\[\omega^p\equiv\omega',\quad \omega^{p^2}\equiv\omega\Mod{p},\]
\(\omega'\) désignant le nombre conjugué avec \(\omega\), et l'on en conclut facilement que \(\mathfrak{o}p\) est un idéal premier du second degré. Or tout idéal \(\mathfrak{a}\) de ce corps doit être un idéal principal; si, en effet, \(\alpha_0\) est un des nombres de l'idéal \(\mathfrak{a}\) dont les normes ont une valeur positive \emph{minimum}, tout nombre \(\alpha\) de l'idéal \(\mathfrak{a}\) sera divisible par \(\alpha_0\); car on peut \NFolio{F77d}{240}(\Go{de-F76-s6}{§ 6}) choisir le nombre entier \(\omega\) de manière que l'on ait
\[N(\alpha-\omega\alpha_0)<N(\alpha_0),\]
et comme les nombres \(\alpha\), \(\alpha_0\) et, par suite aussi, \(\alpha-\omega\alpha_0\) appartiennent à l'idéal \(\mathfrak{a}\), il faudra que l'on ait \(N(\alpha-\omega\alpha_0)=0\), d'où \(\alpha=\omega\alpha_0\), et par conséquent \(\mathfrak{a}=\mathfrak{o}\alpha_0\).

\Right{C. Q. F. D.}
Maintenant, puisque, dans le cas où \(p\) est un nombre premier rationnel et \(\equiv1\Mod{4}\), \(\mathfrak{o}p\) est le produit de deux idéaux premiers du premier degré, il en résulte que l'on a
\[p=N(\alpha_0)=N(a+bi)=a^2+b^2,\]
ce qui constitue le célèbre théorème de Fermat.

\Head{\SecMark{F76-s28}{§ 28. –- Classes d'idéaux}§ 28. --- \emph{Classes d'idéaux.}}
Revenons maintenant à la considération d'un corps quelconque \(\Omega\) du degré \(n\), pour établir la distribution de ses idéaux en \emph{classes}. Cette distribution s'appuie d'abord sur ce théorème (\Go{de-F76-s25}{§ 25}, 5°), que tout idéal \(\mathfrak{a}\) peut, au moyen de la multiplication par un idéal \(\mathfrak{m}\), se changer en un idéal principal, et sur la définition suivante: Deux idéaux \(\mathfrak{a}\), \(\mathfrak{a}'\) seront dits \emph{équivalents}, lorsque, au moyen de la multiplication par un seul et même idéal \(\mathfrak{m}\), ils pourront se changer en idéaux principaux \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\), \(\mathfrak{a}'\mathfrak{m}=\mathfrak{o}\mu'\). Alors on a évidemment \(\mu'\mathfrak{a}=\mu\mathfrak{a}'\); et réciproquement, s'il existe deux nombres \(\eta\), \(\eta'\) différents de zéro, qui satisfassent à la condition \(\eta'\mathfrak{a}=\eta\mathfrak{a}'\), les idéaux \(\mathfrak{a}\), \(\mathfrak{a}'\) seront certainement équivalents; car si, en multipliant \(\mathfrak{a}\) par \(\mathfrak{m}\), on le change en un idéal principal \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\), il s'ensuit que \(\mathfrak{o}\mu\eta'=\eta'\mathfrak{a}\mathfrak{m}=\eta\mathfrak{a}'\mathfrak{m}\); donc \(\mu\eta'\) est divisible par \(\eta\), d'où \(\mu\eta'=\mu'\eta\), \(\mathfrak{o}\mu'\eta=\eta\mathfrak{a}'\mathfrak{m}\), et partant \(\mathfrak{a}'\mathfrak{m}=\mathfrak{o}\mu'\).

\Right{C. Q. F. D.}
Si deux idéaux \(\mathfrak{a}'\), \(\mathfrak{a}''\) sont équivalents à un troisième \(\mathfrak{a}\), alors \(\mathfrak{a}'\), \(\mathfrak{a}''\) seront aussi équivalents entre eux; car, d'après l'hypothèse, il existe quatre nombres \(\mu\), \(\mu'\), \(\eta\), \(\eta''\), satisfaisant aux conditions \(\mu'\mathfrak{a}=\mu\mathfrak{a}'\), \(\eta''\mathfrak{a}=\eta\mathfrak{a}''\), et l'on a, par suite, \((\eta''\mu)\mathfrak{a}'=(\mu'\eta)\mathfrak{a}''\); C. Q. F. D. De là résulte la distribution de tous les idéaux en classes: si \(\mathfrak{a}\) est un idéal déterminé, le système \(A\) de tous les idéaux \(\mathfrak{a}\), \(\mathfrak{a}'\), \(\mathfrak{a}''\), \(\ldots\) équivalents à \(\mathfrak{a}\) s'appellera une \emph{classe d'idéaux}, et \(\mathfrak{a}\) sera dit le \emph{représentant} de cette classe \(A\). Deux idéaux quelconques contenus dans \(A\) seront équivalents, et à la place de \(\mathfrak{a}\) on pourra \NFolio{F77d}{241}toujours choisir comme représentant tout autre idéal \(\mathfrak{a}'\) contenu dans \(A\).

Il est clair que le système de tous les idéaux principaux forme lui-même une classe; car chacun d'eux se change en lui-même quand on le multiplie par l'idéal \(\mathfrak{o}\), et, par suite, ils sont équivalents; et si un idéal \(\mathfrak{a}\) est équivalent à un idéal principal, et partant aussi à \(\mathfrak{o}\), \(\mathfrak{a}\) devra être lui-même un idéal principal; car il existe deux nombres \(\mu\), \(\mu'\), qui satisfont à la condition \(\mu'\mathfrak{a}=\mathfrak{o}\mu\), et de là résulte encore que \(\mu\) est divisible par \(\mu'\), d'où \(\mu=\mu'\mu''\), et conséquemment \(\mathfrak{a}=\mathfrak{o}\mu''\). Donc la classe représentée par \(\mathfrak{o}\) contient tous les idéaux principaux et ne contient aucun autre idéal. Nous appellerons cette classe la \emph{classe principale}, et nous la désignerons par \(O\).

Si maintenant \(\mathfrak{a}\) représente successivement tous les idéaux de la classe \(A\), et de même \(\mathfrak{b}\) tous ceux de la classe \(B\), tous les produits \(\mathfrak{a}\mathfrak{b}\) appartiendront à une seule et même classe \(K\); car si \(\mathfrak{a}'\), \(\mathfrak{a}''\) sont contenus dans \(A\), et \(\mathfrak{b}'\), \(\mathfrak{b}''\) dans \(B\), il existe quatre nombres \(\alpha'\), \(\alpha''\), \(\beta'\), \(\beta''\) satisfaisant aux conditions \(\alpha''\mathfrak{a}'=\alpha'\mathfrak{a}''\), \(\beta''\mathfrak{b}'=\beta'\mathfrak{b}''\), et de là il s'ensuit que \((\alpha''\beta'')(\mathfrak{a}'\mathfrak{b}')=(\alpha'\beta')(\mathfrak{a}''\mathfrak{b}'')\), c'est-à-dire que \(\mathfrak{a}'\mathfrak{b}'\) et \(\mathfrak{a}''\mathfrak{b}''\) sont des idéaux équivalents. Nous désignerons cette classe \(K\), à laquelle appartiennent tous les produits \(\mathfrak{a}\mathfrak{b}\), par \(AB\), et nous la nommerons le \emph{produit} de \(A\) par \(B\), ou la classe \emph{composée} de \(A\) et de \(B\). On a évidemment \(AB=BA\), et de l'égalité \((\mathfrak{a}\mathfrak{b})\mathfrak{c}=\mathfrak{a}(\mathfrak{b}\mathfrak{c})\) résulte, pour trois classes quelconques \(A\), \(B\), \(C\), le théorème \((AB)C=A(BC)\). On peut donc appliquer ici les mêmes raisonnements que pour la multiplication des nombres ou des idéaux, et démontrer que, dans la composition d'un nombre quelconque de classes \(A_1\), \(A_2\), \(\ldots\), \(A_m\), l'ordre des multiplications successives, qui réunissent chaque fois deux classes dans leur produit, n'a aucune influence sur le résultat final, que l'on peut désigner simplement par \(A_1A_2\ldots A_m\). Si les idéaux \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\ldots\), \(\mathfrak{a}_m\) sont des représentants des classes \(A_1\), \(A_2\), \(\ldots\), \(A_m\), l'idéal \(\mathfrak{a}_1\mathfrak{a}_2\ldots\mathfrak{a}_m\) sera un représentant de la classe \(A_1A_2\ldots A_m\). Si les \(m\) facteurs sont tous \(=A\), leur produit sera dit la \(m^{\text{ième}}\) puissance de \(A\), et nous le désignerons par \(A^m\); nous poserons, en outre, \(A^1=A\) et \(A^0=O\). Les deux cas suivants sont particulièrement importants:

De l'égalité \(\mathfrak{o}\mathfrak{a}=\mathfrak{a}\) résulte le théorème, vrai pour une classe quelconque \(A\), \(OA=A\).

\NFolio{F77d}{242}Comme, de plus, tout idéal \(\mathfrak{a}\) peut, au moyen de la multiplication par un idéal \(\mathfrak{m}\), être transformé en un idéal principal \(\mathfrak{a}\mathfrak{m}\), il existera pour chaque classe \(A\) une classe correspondante \(M\), satisfaisant à la condition \(AM=O\), et il en existera une seule; car si la classe \(N\) satisfait aussi à la condition \(AN=O\), il en résultera que
\[N=NO=N(AM)=M(AN)=MO=M.\]
Cette classe \(M\) s'appellera la classe \emph{opposée} ou la classe \emph{inverse} de \(A\), et nous la désignerons par \(A^{-1}\); il est clair que, réciproquement, \(A\) sera la classe inverse de \(A^{-1}\). Si l'on définit, de plus, \(A^{-m}\) comme étant la classe inverse de \(A^m\), on aura, pour des exposants rationnels entiers quelconques \(r\), \(s\), les théorèmes
\[A^rA^s=A^{r+s},\quad (A^r)^s=A^{rs},\quad (AB)^r=A^rB^r.\]

Enfin, il est évident que de \(AB=AC\) on conclura, en multipliant par \(A^{-1}\), que l'on a toujours \(B=C\).

\Head{\SecMark{F76-s29}{§ 29. –- Le nombre des classes d'idéaux}§ 29. --- \emph{Le nombre des classes d'idéaux.}}
En prenant à volonté \(n\) nombres entiers \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\), formant une base du corps \(\Omega\), tout nombre
\[\omega=h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n;\]
à coordonnées rationnelles entières \(h_1\), \(h_2\), \(\ldots\), \(h_n\), sera également un nombre entier du même corps. Si l'on attribue aux coordonnées toutes les valeurs entières qui, prises en valeur absolue, ne surpassent pas une valeur positive déterminée \(k\), il est évident que les valeurs absolues des nombres correspondants \(\omega\), s'ils sont réels, ou leurs modules analytiques, s'ils sont imaginaires, seront tous \(\leqq rk\), \(r\) étant la somme des valeurs absolues ou des modules de \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\), et, par suite, une constante entièrement indépendante de \(k\). Comme, de plus, la norme \(N(\omega)\) est un produit de \(n\) nombres conjugués \(\omega\) de la forme ci-dessus, on aura en même temps
\[\pm N(\omega)\leqq sk^n,\]
\(s\) désignant pareillement une constante dépendant uniquement de la base. On tire de là le théorème suivant:

\NFolio{F77d}{243}\emph{Dans toute classe d'idéaux \(M\) il existe au moins un idéal \(\mathfrak{m}\) dont la norme ne surpasse pas la constante \(s\).}

\emph{Démonstration.} --- Prenons à volonté un idéal \(\mathfrak{a}\) de la classe inverse \(M^{-1}\), et choisissons pour \(k\) le nombre rationnel entier positif déterminé par les conditions
\[k^n\leqq N(\mathfrak{a})<(k+1)^n;\]
si l'on attribue maintenant à chacune des \(n\) coordonnées \(h_1\), \(h_2\), \(\ldots\), \(h_n\) toutes les \(k+1\) valeurs \(0\), \(1\), \(2\), \(\ldots\), \(k\), on n'obtiendra que des nombres différents \(\omega\), et comme leur nombre \(=(k+1)^n\), et, par suite, \(>N(\mathfrak{a})\), il existe nécessairement, parmi ces nombres \(\omega\), deux nombres différents entre eux,
\[\beta=b_1\omega_1+\ldots+b_n\omega_n,\quad \gamma=c_1\omega_1+\ldots+c_n\omega_n,\]
qui sont congrus entre eux suivant \(\mathfrak{a}\); par suite, leur différence
\[\alpha=(b_1-c_1)\omega_1+\ldots+(b_n-c_n)\omega_n\]
sera un nombre différent de zéro et divisible par \(\mathfrak{a}\). Or les coordonnées \(b\), \(c\) des nombres \(\beta\), \(\gamma\) étant comprises dans la suite \(0\), \(1\), \(2\), \(\ldots\), \(k\), les coordonnées \(b-c\) du nombre \(\alpha\), prises en valeur absolue, ne surpassent pas la valeur \(k\), et, par suite, on a
\[\pm N(\alpha)\leqq sk^n.\]
Mais, \(\alpha\) étant divisible par \(\mathfrak{a}\), on a \(\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{m}\), où \(\mathfrak{m}\) désigne un idéal de la classe \(M\), et, par suite,
\[\pm N(\alpha)=N(\mathfrak{a})N(\mathfrak{m})\leqq sk^n;\]
comme on a, de plus, \(k^n\leqq N(\mathfrak{a})\), il en résulte \(N(\mathfrak{m})\leqq s\).

\Right{C. Q. F. D.}
Si l'on considère maintenant que la norme \(m\) d'un idéal \(\mathfrak{m}\) est toujours divisible par \(\mathfrak{m}\) (\Go{de-F76-s20}{§ 20}), il est clair qu'il ne peut exister qu'un nombre fini d'idéaux \(\mathfrak{m}\) ayant une norme donnée \(m\), parce que tout idéal, et partant aussi \(\mathfrak{o}m\), est divisible seulement par un nombre fini d'idéaux (\Go{de-F76-s25}{§ 25}, 8°). Comme, en outre, il n'existe qu'un nombre fini de nombres rationnels entiers \(m\) ne surpassant pas une constante donnée \(s\), il ne peut non plus y avoir qu'un nombre fini d'idéaux \(\mathfrak{m}\) satisfaisant à la condition \(N(\mathfrak{m})\leqq s\), et de là résulte évidemment ce théorème fondamental:

\NFolio{F77d}{244}\emph{Le nombre des classes d'idéaux du corps \(\Omega\) est fini.}

La détermination \emph{exacte} du nombre des classes d'idéaux forme incontestablement un des problèmes les plus importants, mais aussi les plus difficiles de la Théorie des nombres. Pour les corps quadratiques, dont la théorie coïncide essentiellement avec celle des \emph{formes} quadratiques binaires, le problème a été, comme on sait, complétement résolu pour la première fois par Dirichlet\Fn{\emph{Journal de Crelle}, t. 19, 21.}; cette solution, en exprimant tout avec la terminologie de la théorie des \emph{idéaux}, repose sur l'étude de la fonction
\[\sum\frac{1}{N(\mathfrak{a})^s}=\prod\frac{1}{1-\frac{1}{N(\mathfrak{p})^s}}\]
pour des valeurs positives infiniment petites de la variable indépendante \(s-1\); la somme s'étend à tous les idéaux \(\mathfrak{a}\), le produit à tous les idéaux premiers \(\mathfrak{p}\), et l'identité des deux expressions est une conséquence immédiate des lois de la divisibilité (\Go{de-F76-s25}{§ 25}). A l'aide de ces principes, le nombre des classes de formes ou d'idéaux a été, depuis, déterminé par Eisenstein\Fn{\emph{Journal de Crelle}, t. 28.} pour un cas particulier des corps du troisième degré, et par Kummer\Fn{\emph{Journal de Crelle}, t. 40; \emph{Journal de Liouville}, t. XVI.} pour les corps de degré supérieur qui proviennent de la division du cercle. Les résultats de ces recherches excitent le plus vif intérêt par les relations étonnantes qu'elles offrent avec l'Analyse, l'Algèbre et les autres parties de la Théorie des nombres; ainsi, par exemple, le problème traité par Kummer se relie le plus étroitement avec la célèbre démonstration qui a été donnée par Dirichlet du théorème sur la progression arithmétique, et qui peut être considérablement simplifiée à l'aide de ces recherches. On ne peut faire aucun doute qu'en poursuivant l'étude du problème général on ne doive s'attendre à réaliser d'importants progrès dans ces branches des Mathématiques; mais, bien que l'on ait réussi à terminer d'une manière générale une partie de cette recherche pour un corps quelconque \(\Omega\)\Fn{\Name{Dirichlet}, \emph{Vorlesungen über Zahlentheorie}, \Go{de-V71-s167}{§ 167}.}, on est cependant encore très-loin de la solution complète, et \NFolio{F77d}{245}l'on devra pour le moment se borner à étudier de nouveaux cas particuliers.

\Head{\SecMark{F76-s30}{§ 30. –- Conclusion}§ 30. --- \emph{Conclusion.}}
Nous allons encore déduire quelques conséquences intéressantes du théorème fondamental que nous venons de démontrer. (Voir \emph{Disquisitiones arithmeticæ}, art. 305-307.)

Soient \(h\) le nombre de toutes les classes d'idéaux du corps \(\Omega\), et \(A\) une classe déterminée; les \(h+1\) puissances
\[O,\quad A,\quad A^2,\quad \ldots,\quad A^{h-1},\quad A^h\]
ne pourront pas être toutes différentes; il se trouvera donc certainement, dans la suite \(0\), \(1\), \(2\), \(\ldots\), \(h\), deux exposants différents \(r\) et \(r+m>r\), pour lesquels on aura \(A^{r+m}=A^r\), et, par suite,
\[A^m=O;\]
si, de plus, \(m\) est \emph{le plus petit} exposant positif qui satisfasse à la condition précédente, il est aisé de voir que les \(m\) classes
\[O,\quad A,\quad A^2,\quad \ldots,\quad A^{m-1}\]
seront toutes différentes entre elles, et nous dirons que la classe \(A\) \emph{appartient} à l'exposant \(m\); on a évidemment \(A^{m-1}=A^{-1}\), et, plus généralement, on aura \(A^r=A^s\) toutes les fois, et seulement alors, que \(r\) sera \(\equiv s\Mod{m}\). En désignant, de plus, par \(B\) une classe quelconque, les \(m\) classes
\[B,\quad BA,\quad BA^2,\quad \ldots,\quad BA^{m-1}\tag{B}\]
seront aussi différentes entre elles, et deux complexes de \(m\) classes chacun, tels que le précédent (B) et le suivant:
\[C,\quad CA,\quad CA^2,\quad \ldots,\quad CA^{m-1},\tag{C}\]
seront ou identiques ou entièrement différents; s'il se trouve, en effet, dans les deux à la fois, une seule et même classe \(BA^r=CA^s\), on aura \(C=BA^{r-s}\), d'où il s'ensuit immédiatement que les \(m\) classes du système (C) coïncident complétement avec celles du complexe (B). Donc le système de toutes les \(h\) classes se compose d'un nombre déterminé \(g\) de tels complexes différents entre eux, et, comme \NFolio{F77d}{246}chaque complexe contient \(m\) classes différentes, on aura \(h=mg\), c'est-à-dire que l'exposant \(m\), auquel appartient une classe \(A\), est toujours un diviseur du nombre de classes \(h\). Donc, pour toute classe \(A\), on a le théorème
\[A^h=O.\]
Maintenant, si \(\mathfrak{a}\) est un idéal quelconque d'une classe quelconque \(A\), \(\mathfrak{a}^h\) appartiendra à la classe \(A^h\), et par suite à la classe principale, c'est-à-dire que la \(h^{\text{ième}}\) puissance de tout idéal est un idéal principal.

Par ce théorème important on arrive à concevoir la notion \emph{d'idéal} sous un nouveau point de vue, auquel on peut rattacher en même temps une définition précise des \emph{nombres idéaux}. Soit \(\mathfrak{a}\) un idéal quelconque, et \(\mathfrak{a}^h=\mathfrak{o}\alpha_1\); en désignant maintenant par \(\alpha\) un nombre quelconque de l'idéal \(\mathfrak{a}\), \(\alpha^h\) sera contenu dans \(\mathfrak{a}^h\), et, par suite, divisible par le nombre \(\alpha_1\), et il s'ensuit de là (\Go{de-F76-s13}{§ 13}, 2°) que \(\alpha\) est divisible par le nombre entier \(\mu=\sqrt[h]{\alpha_1}\), lequel toutefois n'appartient pas en général au corps \(\Omega\). Mais, réciproquement aussi, si \(\alpha\) est un nombre entier appartenant au corps \(\Omega\) et divisible par \(\mu\), \(\alpha^h\) sera divisible par \(\mu^h=\alpha_1\), et, par suite, \((\mathfrak{o}\alpha)^h\) le sera par \(\mathfrak{o}\alpha_1=\mathfrak{a}^h\), et l'on en conclut aisément, d'après les lois générales de la divisibilité (\Go{de-F76-s25}{§ 25}), que \(\mathfrak{o}\alpha\) est divisible par \(\mathfrak{a}\), c'est-à-dire que \(\alpha\) est un nombre de l'idéal \(\mathfrak{a}\). Donc l'idéal \(\mathfrak{a}\) \emph{est composé} de tous les nombres entiers contenus dans \(\Omega\) et divisibles par le nombre entier \(\mu\); pour cette raison nous dirons que le nombre \(\mu\), lors même qu'il n'est pas contenu dans \(\Omega\), est \emph{un nombre idéal du corps \(\Omega\)}, et qu'il \emph{correspond} à l'idéal \(\mathfrak{a}\). Ou, un peu plus généralement, un nombre algébrique entier \(\mu\) est dit un nombre idéal du corps \(\Omega\), lorsqu'il existe une puissance de \(\mu\), à exposant positif entier \(r\), qui est associée à un nombre \emph{existant} \(\eta\) du corps \(\Omega\), et qu'en même temps il existe un idéal \(\mathfrak{a}\) du corps \(\Omega\), qui satisfait à la condition \(\mathfrak{a}^r=\mathfrak{o}\eta\); cet idéal \(\mathfrak{a}\) est l'idéal correspondant au nombre idéal \(\mu\), et il est toujours, et seulement alors, un idéal principal, quand \(\mu\) est associé avec un nombre existant du corps \(\Omega\). (\emph{Voir} l'Introduction et le \Go{de-F76-s10}{§ 10}.)

Nous terminerons nos considérations par la démonstration du théorème suivant, annoncé déjà plus haut (\Go{de-F76-s14}{§ 14}):

\emph{Deux nombres algébriques entiers quelconques \(\alpha\), \(\beta\) admettent} \NFolio{F77d}{247}\emph{un commun diviseur \(\delta\), qui peut être représenté sous la forme \(\delta=\alpha\alpha'+\beta\beta'\), \(\alpha'\) et \(\beta'\) étant également des nombres algébriques entiers.}

\emph{Démonstration.} --- Admettons que les deux nombres \(\alpha\), \(\beta\) soient différents de zéro, le théorème étant évident dans le cas contraire. Alors il existe toujours, comme il est aisé de s'en convaincre, un corps fini \(\Omega\), contenant les deux nombres \(\alpha\), \(\beta\), et soit encore \(\mathfrak{o}\) le domaine de tous les nombres entiers de ce corps, et de plus \(h\) le nombre des classes d'idéaux. Posons maintenant
\[\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{d},\quad \mathfrak{o}\beta=\mathfrak{b}\mathfrak{d},\quad \mathfrak{d}^h=\mathfrak{o}\delta_1,\]
\(\mathfrak{d}\) étant le plus grand commun diviseur de \(\mathfrak{o}\alpha\), \(\mathfrak{o}\beta\), et \(\delta_1\) étant contenu dans \(\mathfrak{o}\). Puisque \(\alpha^h\), \(\beta^h\) sont divisibles par \(\mathfrak{d}^h\), on peut poser
\[\alpha^h=\alpha_1\delta_1,\quad \beta^h=\beta_1\delta_1,\quad \mathfrak{o}\alpha_1=\mathfrak{a}^h,\quad \mathfrak{o}\beta_1=\mathfrak{b}^h,\]
\(\alpha_1\), \(\beta_1\) étant pareillement contenus dans \(\mathfrak{o}\). Comme, en outre, \(\mathfrak{a}\) et \(\mathfrak{b}\) sont des idéaux premiers entre eux, \(\mathfrak{o}\) sera aussi le plus grand commun diviseur de \(\mathfrak{o}\alpha_1\), \(\mathfrak{o}\beta_1\), et, comme le nombre \(1\) est contenu dans \(\mathfrak{o}\), il se trouvera dans \(\mathfrak{o}\) deux nombres \(\alpha_2\), \(\beta_2\) satisfaisant à la condition
\[\alpha_1\alpha_2+\beta_1\beta_2=1,\text{ ou }\alpha^h\alpha_2+\beta^h\beta_2=\delta_1.\]
Si l'on pose maintenant
\[\delta_1=\delta^h,\]
le nombre entier \(\delta\) sera un commun diviseur entre \(\alpha\) et \(\beta\), puisque \(\alpha^h\), \(\beta^h\) sont divisibles par \(\delta_1\), et par conséquent on pourra poser, \(h\) étant \(\geqq1\),
\[\alpha_2\alpha^{h-1}=\alpha'\delta^{h-1},\quad \beta_2\beta^{h-1}=\beta'\delta^{h-1},\]
\(\alpha'\), \(\beta'\) désignant des nombres entiers qui satisfont à la condition \(\alpha\alpha'+\beta\beta'=\delta\).

\Right{C. Q. F. D.}
Si l'un au moins des deux nombres \(\alpha\), \(\beta\) est différent de zéro, le nombre \(\delta\), aussi bien que tout nombre qui lui sera associé, méritera le nom de \emph{plus grand} commun diviseur de \(\alpha\), \(\beta\). Si \(\delta\) est une unité, \(\alpha\), \(\beta\) pourront être dits des \emph{nombres premiers entre eux}, et deux pareils nombres jouissent de la propriété caractéristique que tout nombre \(\mu\) divisible par \(\alpha\) et par \(\beta\) l'est aussi par le produit \(\alpha\beta\); \NFolio{F77d}{248}car des égalités \(\mu=\alpha\alpha''=\beta\beta''\) et \(1=\alpha\alpha'+\beta\beta'\) on tire
\[\mu=\alpha\beta(\alpha'\beta''+\beta'\alpha''),\]
et la conclusion réciproque est également permise, lorsque \(\alpha\), \(\beta\) sont tous les deux différents de zéro.

\ShortRule
\Head{\SecMark{F76-h609}{TABLE DES MATIÈRES}TABLE DES MATIÈRES.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{lr}\text{\textsc{Introduction}. Tome XI}&278\\\text{Section I. --- Théorèmes auxiliaires de la théorie des modules. Tome I (2\(^{\text{e}}\) série).}&17\\\text{§ 1. Modules et leur divisibilité}&18\\\text{§ 2. Congruences et classes de nombres}&20\\\text{§ 3. Modules finis}&23\\\text{§ 4. Systèmes irréductibles}&28\\\text{Section II. --- Le germe de la théorie des idéaux}&69\\\text{§ 5. Les nombres rationnels entiers}&69\\\text{§ 6. Les nombres complexes entiers de Gauss}&71\\\text{§ 7. Le domaine \(\mathfrak{o}\) des nombres \(x+y\sqrt{-5}\)}&73\\\text{§ 8. Rôle du nombre \(2\) dans le domaine \(\mathfrak{o}\)}&76\\\text{§ 9. Rôle des nombres \(3\) et \(7\) dans le domaine \(\mathfrak{o}\)}&79\\\text{§ 10. Lois de la divisibilité dans le domaine \(\mathfrak{o}\)}&81\\\text{§ 11. Idéaux dans le domaine \(\mathfrak{o}\)}&84\\\text{§ 12. Divisibilité et multiplication des idéaux dans le domaine \(\mathfrak{o}\)}&87\\\text{Section III. --- Propriétés générales des nombres algébriques entiers}&144\\\text{§ 13. Le domaine de tous les nombres algébriques entiers}&144\\\text{§ 14. La divisibilité des nombres entiers}&147\\\text{§ 15. Corps finis}&148\\\text{§ 16. Corps conjugués}&151\\\text{§ 17. Normes et discriminants}&155\\\text{§ 18. Le domaine \(\mathfrak{o}\) de tous les nombres entiers d'un corps fini \(\Omega\)}&158\\\text{Section IV. Éléments de la théorie des idéaux}&207\\\text{§ 19. Les idéaux et leur divisibilité}&208\\\text{§ 20. Normes}&210\\\text{§ 21. Idéaux premiers}&212\\\text{§ 22. Multiplication des idéaux}&214\\\text{§ 23. La difficulté de la Théorie}&216\\\text{§ 24. Propositions auxiliaires}&218\\\text{§ 25. Lois de la divisibilité}&220\\\text{§ 26. Congruences}&225\\\text{§ 27. Exemples empruntés à la division du cercle}&231\\\text{§ 28. Classes d'idéaux}&240\\\text{§ 29. Le nombre des classes d'idéaux}&242\\\text{§ 30. Conclusion}&245\end{array}\]\par\endgroup

\selectlanguage{german}\frenchspacing
\UnitStart{O77}{1}{1877. Ideal-Classen in den Ordnungen}{1}
\Source{\emph{Festschrift zur Saecularfeier des Geburtstages von Carl Friedrich Gauss} (Braunschweig: Vieweg, 1877), pp.~1–55}
\NFolio{O77}{0}\Center{Festschrift zur Saecularfeier des Geburtstages von Carl Friedrich Gauss, dargebracht vom Herzoglichen Collegium Carolinum zu Braunschweig.}
\ChapTitle{Über die Anzahl der Ideal-Classen in den verschiedenen Ordnungen eines endlichen Körpers. Von Richard Dedekind.}
\Center{Braunschweig, Druck und Papier von Friedrich Vieweg und Sohn. 1877.}
\ShortRule
\Center{Dem Andenken des Meisters der mathematischen Wissenschaften Carl Friedrich Gauss widmet am 30. April 1877 zur Saecularfeier seines Geburtstages das Collegium Carolinum, dem er in den Jahren 1792 bis 1795 als Zögling angehört hat, dieses Zeichen der Huldigung und Bewunderung.}
\noindent \NFolio{O77}{1}Die erhabenen Schöpfungen von \Name{Carl Friedrich Gauss} haben die Bewunderung der Mathematiker dieses Jahrhunderts vor Allem deshalb erregt, weil sie in fast beispielloser Weise die Wissenschaft mit einer ausserordentlichen Fülle ganz neuer Gedanken befruchtet und vorher gänzlich unbekannte Felder zum ersten Male der Forschung erschlossen haben. Im höchsten Maasse gilt dies von Gauss' Entdeckungen im Gebiete der höheren Arithmetik, die ihn nach seinem eigenen Ausspruche das ganze Leben hindurch vor allen anderen Theilen der Mathematik gefesselt hat. Mit der Theorie der Kreistheilung ist von ihm nicht bloss der Grund zu einem neuen Theile der Mathematik gelegt, welcher von der algebraischen Verwandtschaft der Zahlen handelt, sondern sie hat auch das erste und bis jetzt noch immer fruchtbarste Beispiel des innigen Zusammenhangs zwischen der höheren Algebra und der Zahlentheorie geliefert, welche bis dahin zwei vollständig getrennte Gebiete gebildet hatten. In der nächsten Beziehung zu dieser Erweiterung der Grenzen der Wissenschaft steht der kühne Gedanke, den Begriff der ganzen Zahl durch die Einführung der ganzen complexen Zahlen von seiner bisherigen Beschränkung zu befreien, wodurch Gauss abermals der arithmetischen Forschung ein heute noch unermessliches Feld eröffnet hat. Aber es ist nicht bloss dieser wunderbare Reichthum an neuen Gedanken und grossen Entdeckungen, durch welchen Gauss sein Wirken auf allen von ihm beschrittenen Gebieten der Wissenschaft für alle Zeiten bezeichnet hat, sondern es steht diesem vollständig ebenbürtig die Tiefe der Methoden gegenüber, durch welche er die grössten Schwierigkeiten überwunden und die verborgensten Wahrheiten, die \emph{mysteria numerorum}, in das hellste Licht gesetzt hat. Es genügte seinem stets auf das Grosse und auf die zukünftige Entwicklung \NFolio{O77}{2}der Wissenschaft blickenden Geiste nicht, einen Beweis gefunden und damit die Wahrheit ausser Zweifel gesetzt zu haben, sondern er kehrte, wie er selbst so eindringlich beschreibt, unablässig zu den schon überwundenen Schwierigkeiten zurück, in der Hoffnung, durch erneute Anstrengungen neue Waffen zu gewinnen, welche eine über das unmittelbar vorliegende Ziel weit hinausreichende Tragweite besässen. Und so ist es gekommen, dass dieselben von Gauss erdachten Methoden unmittelbar oder mit geringen Modificationen auch bei der Behandlung von ähnlichen, aber allgemeineren Problemen sich als vollständig ausreichend erweisen. Diese schon oft als ein besonders charakteristisches Kennzeichen der Gedankentiefe von Gauss hervorgehobene Erscheinung an einem neuen Beispiele zu bestätigen, ist der Zweck der gegenwärtigen Abhandlung, welche dem Andenken des grossen Mathematikers gewidmet ist.

Die Theorie der binären quadratischen Formen, zu deren Entstehung einige Sätze von \Name{Fermat} die Veranlassung gegeben haben, verdankt ihre Begründung den hervorragenden Arbeiten von \Name{Euler} und \Name{Lagrange}, aber sie ist erst von Gauss durch die in der fünften Section der Disquisitiones Arithmeticae niedergelegten Untersuchungen zu einem wissenschaftlichen Ganzen gestaltet, und namentlich hat sie durch die daselbst zum ersten Male behandelte Lehre von der Composition der Formen die höchste Bereicherung erhalten. Unter den Anwendungen, welche Gauss von dieser neuen Theorie gemacht hat, ist eine der bemerkenswerthesten die Bestimmung des \emph{Verhältnisses} der Classen-Anzahlen der Formen, welche zu zwei verschiedenen \emph{Ordnungen} derselben Determinante \(D\) gehören; bezeichnet man mit \(h(D)\) die Classen-Anzahl für diejenige Ordnung der Determinante \(D\), welche nur primitive Formen (und zwar entweder nur die eigentlichen oder nur die uneigentlichen) enthält, so kommt diese Aufgabe darauf hinaus, für zwei gegebene, in quadratischem Verhältniss stehende, Determinanten \(D\) und \(D'\) das Verhältniss \(h(D):h(D')\) zu ermitteln. Die aus der Theorie der Composition der Formen geschöpfte Beantwortung dieser Frage ist im Art. 256. V. und VI. enthalten, und sie ist für den Fall \emph{negativer} Determinanten eine so vollständige, dass der Werth des Verhältnisses \(h(D):h(D')\) unmittelbar aus den Werthen von \(D\) und \(D'\) entnommen werden kann; nicht eben so vollständig durchgeführt ist der Fall \emph{positiver} Determinanten, über welchen Gauss Folgendes sagt: „\emph{Pro casu tertio autem, ubi \(D\) est numerus positivus non quadratus, regulam generalem pro comparanda multitudine formarum pr. primitivarum in \(V\), \(V'\), \(V''\) etc. cum multitudine classium diversarum inde resultantium hucusque non habemus. \NFolio{O77}{3}Id quidem asserere possumus, hanc vel illi aequalem vel ipsius partem aliquotam esse; quin etiam nexum singularem inter quotientem horum numerorum et valores minimos ipsorum \(t\), \(u\) aequationi \(tt-Duu=AA\) satisfacientes deteximus, quem hic explicare nimis prolixum foret; an vero possibile sit, illum quotientem in omnibus casibus ex sola inspectione numerorum \(D\), \(A\) cognoscere (ut in casibus praecc.), de hac re nihil certi pronunciare possumus.}“

Das umfassendere und noch viel schwierigere Problem, die Classen-Anzahl \(h(D)\) \emph{selbst}, d. h. die Abhängigkeit dieser Anzahl von der Determinante \(D\) zu bestimmen, ist schon während des Drucks der fünften Section der Disquisitiones Arithmeticae, wie aus Art. 306. X. hervorgeht, ein Gegenstand des höchsten Interesse für Gauss gewesen, und es ist ihm in der That bald darauf gelungen, die vollständige Lösung desselben zu finden, was er noch am Schlusse des grossen Werkes mit folgenden Worten ankündigen konnte: „\emph{Quaestionem hic propositam plene solvere nuper successit, quam disquisitionem plures partes tum Arithmeticae sublimioris tum Analyseos mirifice illustrantem in continuatione hujus operis trademus quam primum licebit.}“ Allein die hier in Aussicht gestellte Veröffentlichung dieser Untersuchung ist zu Gauss' Lebzeiten nicht erfolgt; der hierauf bezügliche Theil seines Nachlasses, welchen ich in dem 1863 erschienenen zweiten Bande seiner gesammelten Werke herausgegeben habe, enthält namentlich zwei Fragmente, die aus den Jahren 1834 und 1837 stammen und den gemeinsamen Titel führen „\emph{De nexu inter multitudinem classium, in quas formae binariae secundi gradus distribuuntur, earumque determinantem.}“ Obgleich jedes dieser Fragmente nach wenigen Seiten abbricht, so reicht ihr Inhalt doch aus, um den Weg vollständig überblicken zu lassen, auf welchem Gauss zu dem erstrebten Ziele gelangt ist.

Im Jahre 1839, also 38 Jahre nach dem Erscheinen der Disquisitiones Arithmeticae, trat \Name{Peter Gustav Lejeune Dirichlet}, der nach Gauss' eigenem Zeugniss zuerst von allen Mathematikern dieses Werk vollständig begriffen und die darin enthaltenen Untersuchungen selbständig weiter geführt hat, mit einer vollständigen und höchst eigenthümlichen Lösung des Problems der Classen-Anzahl hervor\Fn{Recherches sur diverses applications de l'analyse infinitésimale à la théorie des nombres (Crelle's Journal Bd. 19, 21).}. Ohne hier, was zu weit führen würde, auf eine nähere Vergleichung der Methode von Dirichlet mit derjenigen von Gauss einzugehen, bemerke ich nur, dass von Beiden für die Classen-Anzahl ein Ausdruck durch eine unendliche Reihe gewonnen wird, \NFolio{O77}{4}welche sich mit Hülfe gewisser, der Kreistheilung angehörender Sätze von Gauss summiren, also in geschlossener Form darstellen lässt. Aber es ist von Wichtigkeit, dass es schon \emph{vor} Ausführung dieser Summation gelingt, aus dem erhaltenen Ausdrucke den Werth des oben besprochenen \emph{Verhältnisses} \(h(D):h(D')\) abzuleiten. Auf diese Weise\Fn{Recherches sur diverses applications de l'analyse infinitésimale à la théorie des nombres (Crelle's Journal Bd. 21, §. 8).} ist Dirichlet für den Fall negativer Determinanten zu demselben Resultate gelangt, wie Gauss, und er hat ausserdem für den Fall positiver Determinanten zum ersten Male das Gesetz vollständig ausgesprochen, nach welchem das gesuchte Verhältniss von den kleinsten Lösungen der unbestimmten Gleichungen \(tt-Duu=1\), \(t't'-D'u'u'=1\) abhängt. Aus der oben angeführten, auf diesen Fall bezüglichen Stelle der Disquisitiones Arithmeticae geht aber wohl mit Gewissheit hervor, dass Gauss ebenfalls dieses Gesetz schon vollständig gekannt hat, welches zwar einfach, aber doch keineswegs so einfach ist, dass man \emph{ex sola inspectione numerorum \(D\), \(D'\)} den Werth des gesuchten Verhältnisses erkennen könnte; auch habe ich gezeigt\Fn{Vorlesungen über Zahlentheorie von P. G. Lejeune Dirichlet. Zweite Auflage. 1871. §§. 150, 151. --- Ich werde dieses Werk in der Folge kurz mit D. citiren.}, dass man wirklich auf dem von Gauss eingeschlagenen Wege, d. h. durch die Composition der Formen, mit wenigen Schritten zu diesem, zuerst von Dirichlet ausgesprochenen Gesetze gelangen kann.

Beide Methoden, das Verhältniss der Classen-Anzahlen zu bestimmen, sowohl die von Gauss, welche auf die Composition der Formen gegründet ist, als auch diejenige von Dirichlet, zeichnen sich nun dadurch aus, dass sie auf ähnliche Probleme von sehr allgemeinem Charakter mit demselben Erfolge anwendbar sind\Fn{Ob Dasselbe auch von der scharfsinnigen Methode gilt, welche R. Lipschitz zur Lösung derselben Aufgabe angewandt hat (Crelle's Journal Bd. 53), wage ich für jetzt nicht zu beurtheilen; doch spricht dafür der Erfolg, mit welchem er diese Methode auf ein höheres Problem übertragen hat (Crelle's Journal Bd. 54).}. Die binären quadratischen Formen, von welchen bisher ausschliesslich gesprochen ist, bilden nämlich nur einen äusserst speciellen Fall der sogenannten \emph{zerlegbaren Formen}, d. h. der homogenen Functionen von beliebig hohem Grade \(n\) mit \(n\) Variabelen, welche rationale Coefficienten haben und in \(n\) lineare Factoren mit \emph{algebraischen} Coefficienten zerlegbar sind. Das Verdienst, diese Formen zuerst betrachtet und eine charakteristische Fundamental-Eigenschaft derselben erkannt zu haben, gebührt \Name{Lagrange}\Fn{Sur la solution des problèmes indéterminés du second degré. §. VI. Mém. de l'Ac. de Berlin. T. XXIII, 1769. --- Élémens d'Algèbre par L. Euler; Additions §. IX.}, und eine weitere Verfolgung seines Gedankens hätte leicht \NFolio{O77}{5}schon früher zu der Theorie der Composition der Formen führen können. Erst viel später hat sich Dirichlet eingehend mit diesem Gegenstande beschäftigt; leider ist von seinen tiefen Untersuchungen --- abgesehen von der ebenfalls hierher gehörigen, aber speciellen Theorie der quadratischen Formen mit complexen Coefficienten und Variabeln\Fn{Crelle's Journal Bd. 24.} --- nur eine einzige veröffentlicht, welche die Theorie der Transformation dieser Formen in sich selbst, oder anders ausgedrückt, die Theorie der \emph{Einheiten} in dem entsprechenden Gebiete \emph{algebraischer Zahlen} behandelt. Der in äusserst kurzen Umrissen von Dirichlet mitgetheilte Beweis\Fn{Monatsberichte der Berliner Akademie vom October 1841, April 1842, März 1846. --- Comptes rendus der Pariser Akademie 1840, T. X, p. 286.} für die Existenz und für die allgemeine Form aller dieser Einheiten, welcher ihm erst nach grossen und anhaltenden Anstrengungen gelungen ist, muss zu seinen bedeutendsten Leistungen gezählt werden, da derselbe ein unerlässliches Fundament für die ganze Theorie bildet; und Dirichlet selbst, der seinen eigenen Schöpfungen gegenüber sich immer ein ganz unbefangenes Urtheil bewahrte, legte auf dies Resultat einen eben so hohen Werth, wie auf die Principien, welche ihn zu dem Beweise des Satzes über die arithmetische Progression und zur Bestimmung der Classen-Anzahl der binären quadratischen Formen geführt haben. Dirichlet hat auch die Classen-Anzahl für solche zerlegbare Formen bestimmt, welche aus der Theorie der Kreistheilung entspringen, aber hiervon ist Nichts veröffentlicht\Fn{Vergl. Kummer: Gedächtnissrede auf G. P. Lejeune Dirichlet, 1860, p. 21--22.}. Es folgte zunächst im Jahre 1844 eine werthvolle Untersuchung von \Name{Eisenstein}\Fn{Crelle's Journal Bd. 28.} über gewisse cubische Formen, welche aus der Kreistheilung entspringen; doch scheint dieselbe wegen ihres sehr speciellen Charakters keinen bedeutenden Einfluss auf die Entwicklung der allgemeinen Theorie ausgeübt zu haben. Den grössten und folgenreichsten Schritt aber hat \Name{Kummer}\Fn{Crelle's Journal Bd. 35.} im Jahre 1847 durch die Einführung der \emph{idealen Zahlen} gethan; denn wenn auch seine Untersuchungen ebenfalls sich zunächst nur auf die Kreistheilung und einige derselben nahe stehende Gebiete beziehen, so sind doch die ihnen zu Grunde liegenden Gedanken von viel allgemeinerer Bedeutung. Der ausserordentliche, von Kummer erreichte Erfolg hat mich schon seit dem Jahre 1856 angetrieben, meine Kräfte hauptsächlich diesem Gegenstande zu widmen, und es ist mir endlich gelungen, eine allgemeine, ausnahmelose Theorie \NFolio{O77}{6}der ganzen algebraischen Zahlen aufzustellen, deren \emph{Grundlagen} ich in dem zehnten Supplemente der zweiten Auflage von Dirichlet's Vorlesungen über Zahlentheorie veröffentlicht habe\Fn{Eine etwas ausführlichere Darstellung eines Theiles dieser Theorie erscheint gegenwärtig unter dem Titel \emph{Sur la théorie des nombres entiers algébriques} in dem \emph{Bulletin des sciences mathématiques et astronomiques} von \Name{Darboux} und \Name{Hoüel}. --- Ich werde diese Abhandlung mit B. citiren.}. Mit Hülfe dieser Principien, welche ich hier als bekannt voraussetzen muss, lässt sich nun das auf die zerlegbaren Formen von beliebigem Grade oder auf die entsprechenden Ideal-Classen übertragene Problem, das Verhältniss der Classen-Anzahlen für verschiedene Ordnungen zu bestimmen, sowohl nach der Methode von Gauss, als auch nach derjenigen von Dirichlet vollständig lösen, und hierin besteht das Ziel der vorliegenden Abhandlung.

\Head{\SecMark{O77-s1}{§ 1. Theorie der ganzen Zahlen eines endlichen Körpers}§. 1.}
\Head{Theorie der ganzen Zahlen eines endlichen Körpers.}
Obwohl diese Theorie, deren Mittelpunct die Lehre von der Multiplication der Ideale und von der Composition der Ideal-Classen bildet, hier als bekannt vorausgesetzt werden muss, so wird es doch zweckmässig sein, die wichtigsten ihr zu Grunde liegenden Begriffe hier möglichst kurz in Erinnerung zu bringen, schon um den Anknüpfungspunct der jetzigen Abhandlung an meine früheren Untersuchungen deutlicher hervorheben zu können.

Ist \(\theta\) eine algebraische Zahl, und zwar eine Wurzel einer irreductibelen Gleichung
\[f(\theta)=\theta^n+a_1\theta^{n-1}+\cdots+a_{n-1}\theta+a_n=0\]
vom \(n^{\text{ten}}\) Grade, deren Coefficienten \(a_1\), \(a_2\cdots a_{n-1}\), \(a_n\) rationale Zahlen sind, und betrachtet man die sämmtlichen Zahlen von der Form
\[\omega=\varphi(\theta)=x_0+x_1\theta+x_2\theta^2+\cdots+x_{n-1}\theta^{n-1},\]
wo \(x_0\), \(x_1\), \(x_2\cdots x_{n-1}\) willkürliche rationale Zahlen bedeuten, so besitzt der Inbegriff \(\Omega\) aller dieser Zahlen \(\omega\) die charakteristische Eigenschaft eines \emph{Körpers} (D. \Go{de-V71-s159}{§. 159}), welche darin besteht, dass die Summen, Differenzen, Producte und Quotienten von je zwei solchen Zahlen \(\omega\) ebenfalls in \(\Omega\) enthalten sind; ein Körper \(\Omega\), dessen \NFolio{O77}{7}Zahlen auf die angegebene Art aus einer Wurzel \(\theta\) einer irreductibelen Gleichung \(n^{\text{ten}}\) Grades gebildet sind, heisst speciell ein \emph{endlicher} Körper vom \emph{Grade \(n\)}. Hat man \(n\) Zahlen
\[\omega_1=\varphi_1(\theta), \omega_2=\varphi_2(\theta)\cdots\omega_n=\varphi_n(\theta)\]
nach Belieben, nur mit der einzigen Beschränkung aus \(\Omega\) ausgewählt, dass die aus den \(n^2\) rationalen Coefficienten \(x\) gebildete Determinante einen von \(0\) verschiedenen Werth besitzt, so lässt sich jede beliebige Zahl \(\omega\) des Körpers \(\Omega\) stets und nur auf eine einzige Weise in der Form
\[\omega=h_1\omega_1+h_2\omega_2+\cdots+h_n\omega_n\]
darstellen, wo \(h_1\), \(h_2\cdots h_n\) rationale Zahlen bedeuten. Ein solches System von \(n\) Zahlen \(\omega_1\), \(\omega_2\cdots\omega_n\) heisst eine \emph{Basis des Körpers \(\Omega\)}, und die \(n\) rationalen Zahlen \(h_1\), \(h_2\cdots h_n\) heissen die \emph{Coordinaten der Zahl \(\omega\)} in Bezug auf diese Basis. Offenbar bilden die Zahlen \(1\), \(\theta\), \(\theta^2\cdots\theta^{n-1}\) selbst eine solche Basis.

Ist \(\theta'\) ebenfalls eine Wurzel derselben irreductibelen Gleichung \(f(\theta')=0\), so entspricht jeder bestimmten Zahl \(\omega=\varphi(\theta)\) des Körpers \(\Omega\) eine bestimmte Zahl \(\omega'=\varphi(\theta')\), und der Inbegriff aller dieser Zahlen \(\omega'\) bildet einen mit \(\Omega\) \emph{conjugirten Körper \(\Omega'\)}; diese Correspondenz besitzt die charakteristische Eigenschaft, dass, wenn \(\alpha\), \(\beta\) zwei beliebige Zahlen des Körpers \(\Omega\) bedeuten, stets
\[(\alpha+\beta)'=\alpha'+\beta',\quad (\alpha-\beta)'=\alpha'-\beta',\quad (\alpha\beta)'=\alpha'\beta',\quad \left(\frac{\alpha}{\beta}\right)'=\frac{\alpha'}{\beta'}\]
ist; die Substitution, durch welche jede Zahl \(\omega=\varphi(\theta)\) des Körpers \(\Omega\) in die correspondirende oder \emph{conjugirte Zahl \(\omega'=\varphi(\theta')\)} des Körpers \(\Omega'\) übergeht, heisse eine \emph{Permutation des Körpers \(\Omega\)}. Sind \(\theta'\), \(\theta''\cdots\theta^{(n)}\) die sämmtlichen Wurzeln der obigen irreductibelen Gleichung, so entspricht einer jeden von ihnen, \(\theta^{(r)}\), eine Permutation \(P^{(r)}\) des Körpers \(\Omega\), durch welche jede in ihm enthaltene Zahl \(\omega=\varphi(\theta)\) in die conjugirte Zahl \(\omega^{(r)}=\varphi(\theta^{(r)})\) des Körpers \(\Omega^{(r)}\) übergeht. Die \(n\) mit \(\omega\) conjugirten Zahlen \(\omega'\), \(\omega''\cdots\omega^{(n)}\) sind dann immer die Wurzeln einer Gleichung \(n^{\text{ten}}\) Grades mit rationalen Coefficienten, welche aber nicht nothwendig irreductibel ist. Das Product \(\omega'\omega''\cdots\omega^{(n)}\) aus diesen \(n\) Zahlen ist eine rationale Zahl, welche die \emph{Norm der Zahl \(\omega\)} heisst und mit \(N(\omega)\) bezeichnet wird; sie verschwindet nur dann, wenn \(\omega=0\) ist, und die Norm eines Productes ist das Product aus den Normen der \NFolio{O77}{8}Factoren. Sind ferner \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) beliebige Zahlen des Körpers, so ist das Quadrat der Determinante
\[\sum\pm\alpha_1'\alpha_2''\cdots\alpha_n^{(n)},\]
welche aus den \(n^2\) conjugirten Zahlen \(\alpha_{\iota'}^{(\iota)}\) gebildet ist, ebenfalls eine rationale Zahl, welche die \emph{Discriminante des Systems} \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) heisst und mit \(\Delta(\alpha_1, \alpha_2\cdots\alpha_n)\) bezeichnet wird; dieselbe ist stets und nur dann von \(0\) verschieden, wenn die Zahlen \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) eine Basis des Körpers \(\Omega\) bilden; dies ergiebt sich leicht aus dem bekannten Satze
\[\Delta(1, \theta, \theta^2\cdots\theta^{n-1})=(-1)^{1/2 n(n-1)}N[f'(\theta)],\]
wo \(f'(t)\) die Derivirte der Function \(f(t)\) bedeutet.~---

Alle algebraischen Zahlen, deren Gesammtheit ebenfalls einen Körper, aber keinen endlichen Körper bildet, zerfallen nun in ganze und in gebrochene Zahlen; eine algebraische Zahl \(\eta\) heisst eine \emph{ganze Zahl}, wenn sie die Wurzel einer Gleichung von der Form
\[\eta^m+c_1\eta^{m-1}+c_2\eta^{m-2}+\cdots+c_{m-1}\eta+c_m=0\]
ist, wo \(c_1\), \(c_2\cdots c_{m-1}\), \(c_m\) ganze Zahlen im alten Sinne des Wortes bedeuten, die von nun an immer \emph{rationale ganze Zahlen} genannt werden sollen. Aus dieser Definition, welche wohl die höchste Verallgemeinerung des ursprünglich so beschränkten Begriffes der ganzen Zahl enthält, folgt unmittelbar, dass die Summen, Differenzen und Producte von je zwei ganzen Zahlen wieder ganze Zahlen sind, und hieran knüpft sich wieder der Begriff der \emph{Theilbarkeit der ganzen Zahlen:} eine ganze Zahl \(\alpha\) heisst \emph{theilbar} durch eine ganze Zahl \(\beta\), oder ein \emph{Vielfaches (Multiplum)} von \(\beta\), wenn \(\alpha=\beta\gamma\), und \(\gamma\) wieder eine ganze Zahl ist; zugleich heisst \(\gamma\)\Sic{d167} ein \emph{Theiler (Divisor)} von \(\alpha\), oder man sagt auch, \(\beta\) \emph{gehe in \(\alpha\) auf}. Eine ganze Zahl \(\varepsilon\), welche in der Zahl \(1\) und folglich auch in allen ganzen Zahlen aufgeht, heisst eine \emph{Einheit;} zwei ganze Zahlen, deren jede in der anderen aufgeht, und deren Quotient nothwendig eine Einheit ist, heissen \emph{associirte Zahlen}\Fn{Vergl. Gauss: Theoria residuorum biquadraticorum II, Art. 31.} oder \emph{Gefährten}.~---

Kehrt man mit diesen allgemeinen Begriffen zu einem endlichen Körper \(\Omega\) zurück, und bezeichnet man mit \(\mathfrak{o}\) den Inbegriff \emph{aller} in \(\Omega\) enthaltenen ganzen \NFolio{O77}{9}Zahlen, zu welchen auch alle ganzen rationalen Zahlen gehören, so ergiebt sich ohne Schwierigkeit die Existenz einer aus \(n\) ganzen Zahlen \(\omega_1\), \(\omega_2\cdots\omega_n\) bestehenden Basis des Körpers \(\Omega\) von der Beschaffenheit, dass die Coordinaten \(h_1\), \(h_2\cdots h_n\) einer jeden in \(\mathfrak{o}\) enthaltenen Zahl
\[\omega=h_1\omega_1+h_2\omega_2+\cdots+h_n\omega_n\]
\emph{ganze} rationale Zahlen sind; die Discriminante
\[D=\Delta(\omega_1, \omega_2\cdots\omega_n)\]
eines solchen Systems \(\omega_1\), \(\omega_2\cdots\omega_n\), welches auch eine \emph{Basis des Gebietes} \(\mathfrak{o}\) heissen soll, ist eine ganze rationale, von \(0\) verschiedene Zahl, die ich ihrer Wichtigkeit wegen die \emph{Grundzahl} oder die \emph{Discriminante des Körpers} \(\Omega\) nenne und mit \(\Delta(\Omega)\) bezeichne. Die Norm einer jeden von \(0\) verschiedenen Zahl \(\mu\) des Gebietes \(\mathfrak{o}\) ist eine ganze rationale, von \(0\) verschiedene Zahl, welche die folgende, wichtige Bedeutung besitzt; nennt man zwei ganze Zahlen \(\alpha\), \(\beta\) \emph{congruent} oder \emph{incongruent} in Bezug auf den \emph{Modulus} \(\mu\), je nachdem ihre Differenz \(\alpha-\beta\) durch \(\mu\) theilbar oder nicht theilbar ist, so ist die Anzahl aller in \(\mathfrak{o}\) enthaltenen, nach \(\mu\) incongruenten Zahlen \(=\pm N(\mu)\); die Congruenz der Zahlen \(\alpha\), \(\beta\) in Bezug auf \(\mu\) wird durch \(\alpha\equiv\beta\Mod{\mu}\) bezeichnet. Eine in \(\mathfrak{o}\) enthaltene Einheit ist dadurch charakterisirt, dass ihre Norm \(=\pm 1\) ist.

Die wichtigste Frage ist aber die nach der Zerlegung einer in \(\mathfrak{o}\) enthaltenen Zahl \(\mu\) in solche Factoren, welche, wie im Folgenden immer stillschweigend vorausgesetzt wird, ebenfalls dem Gebiete \(\mathfrak{o}\) angehören. Die Divisoren einer Einheit sind sämmtlich selbst Einheiten; ist aber \(\mu\) keine Einheit, so sind zwei Fälle möglich; ist \(\mu\) das Product aus zwei Factoren, von denen keiner eine Einheit, und folglich auch keiner mit \(\mu\) associirt ist, so soll \(\mu\) eine \emph{zerlegbare Zahl} heissen; im entgegengesetzten Fall, d. h. wenn jeder Divisor von \(\mu\) entweder ein Gefährte von \(\mu\) oder eine Einheit ist, heisst \(\mu\) \emph{unzerlegbar}. Aus dem Satze über die Norm eines Productes folgt nun offenbar, dass jede zerlegbare Zahl stets als Product aus einer endlichen Anzahl von unzerlegbaren Factoren darstellbar ist; während aber in der Theorie der rationalen Zahlen (d. h. im Falle \(n=1\)) diese Zerlegung, abgesehen von den Einheits-Factoren \(\pm 1\), eine völlig bestimmte, einzige ist, so tritt bei Körpern höheren Grades sehr häufig die merkwürdige Erscheinung auf, dass eine Zahl \(\mu\) als Product von unzerlegbaren Factoren auf mehrere Arten darstellbar ist, \NFolio{O77}{10}welche in dem Sinne wesentlich verschieden sind, dass z. B. ein unzerlegbarer Factor \(\alpha\) der einen Darstellung \(\mu=\alpha\beta\gamma\cdots\) mit keinem der unzerlegbaren Factoren \(\alpha_1\), \(\beta_1\cdots\) der anderen Darstellung \(\mu=\alpha_1\beta_1\cdots\) associirt ist. Es folgt hieraus, dass eine unzerlegbare Zahl durchaus nicht immer den Charakter einer eigentlichen \emph{Primzahl} besitzt, welcher darin besteht, dass ein Product nur dann durch eine Primzahl theilbar ist, wenn diese wenigstens in einem der Factoren aufgeht. Diese unwillkommene Erscheinung, welche auf den ersten Blick jeden weiteren Fortschritt auf diesem Felde zu verbieten schien, ist aber die Quelle von einer der schönsten und fruchtbarsten Entdeckungen in der höheren Arithmetik geworden: in der That ist \Name{Kummer} bei der Untersuchung solcher Gebiete \(\mathfrak{o}\), welche aus der \emph{Kreistheilung} entspringen, dahin gelangt, die Gesetze der Theilbarkeit durch Einführung \emph{idealer Zahlen} in völligen Einklang mit denjenigen zu bringen, welche in der alten Theorie der rationalen Zahlen herrschen.

Es ist das Ziel meiner langjährigen Bemühungen gewesen, dasselbe Resultat für \emph{jeden endlichen Körper} \(\Omega\) zu erreichen, also diejenigen allgemeinen Gesetze der Theilbarkeit festzustellen, welche ohne Ausnahme \emph{jedem Gebiete} \(\mathfrak{o}\) von der oben beschriebenen Art zukommen. Bei der Begründung dieser Theorie (D. \Go{de-V71-s163}{§. 163}) habe ich den von Kummer eingeschlagenen Weg verlassen und statt der \emph{idealen Zahlen} einen anderen Begriff, den des \emph{Ideals}, einführen müssen, welcher von jeder, einem speciellen Körper \(\Omega\) eigenthümlichen Färbung frei ist und gerade deshalb die erforderliche Allgemeinheit besitzt, um als Grundlage der Theorie dienen zu können. Zum Verständnisse der nachfolgenden Untersuchungen ist es unerlässlich, an die Hauptsätze dieser Theorie kurz zu erinnern.

1°. Ein System \(\mathfrak{m}\) von unendlich vielen Zahlen des Gebietes \(\mathfrak{o}\) heisst ein \emph{Ideal}, wenn es die beiden folgenden Eigenschaften besitzt:

I. Die Summen und Differenzen von je zwei Zahlen des Systems \(\mathfrak{m}\) sind ebenfalls in \(\mathfrak{m}\) enthalten.

II. Jedes Product aus einer Zahl des Systems \(\mathfrak{m}\) und aus einer Zahl des Systems \(\mathfrak{o}\) ist eine Zahl des Systems \(\mathfrak{m}\).

Bedeutet \(\mu\) eine bestimmte, \(\omega\) jede beliebige Zahl in \(\mathfrak{o}\), so kommen diese beiden Eigenschaften offenbar dem System \(\mathfrak{m}\) aller durch \(\mu\) theilbaren Zahlen \(\mu\omega\) zu; ein solches Ideal \(\mathfrak{m}\) heisst ein \emph{Hauptideal} und wird mit \(\mathfrak{o}(\mu)\) oder kürzer mit \(\mathfrak{o}\mu\) oder \(\mu\mathfrak{o}\) bezeichnet\Fn{Früher habe ich die weniger zweckmässige Bezeichnung \(\mathfrak{i}(\mu)\) angewendet (D. \Go{de-V71-s163}{§. 163}).}; es bleibt ungeändert, wenn \(\mu\) durch eine mit \(\mu\) associirte \NFolio{O77}{11}Zahl ersetzt wird. Ist \(\mu\) eine Einheit, so ist \(\mathfrak{o}\mu=\mathfrak{o}\), und umgekehrt. Da die Congruenz zweier Zahlen \(\alpha\), \(\beta\) in Bezug auf den Modulus \(\mu\) darin besteht, dass die Differenz \(\alpha-\beta\) dem Ideal \(\mathfrak{o}\mu\) angehört, so wird man zu der folgenden allgemeineren Definition der Congruenz geführt:

2°. Zwei Zahlen \(\alpha\), \(\beta\) heissen \emph{congruent in Bezug auf ein Ideal} \(\mathfrak{m}\), und dies wird durch die Congruenz \(\alpha\equiv\beta\Mod{\mathfrak{m}}\) angedeutet, wenn \(\alpha-\beta\) eine Zahl des Ideals \(\mathfrak{m}\) ist; im entgegengesetzten Falle heissen \(\alpha\), \(\beta\) \emph{incongruent} nach \(\mathfrak{m}\). Die immer endliche Anzahl aller in \(\mathfrak{o}\) enthaltenen, in Bezug auf \(\mathfrak{m}\) incongruenten Zahlen heisst die \emph{Norm des Ideals} \(\mathfrak{m}\) und wird mit \(N(\mathfrak{m})\) bezeichnet; die Norm eines Hauptideals \(\mathfrak{o}\mu\) ist \(=\pm N(\mu)\); das Hauptideal \(\mathfrak{o}\) ist das einzige Ideal, dessen Norm \(=1\) ist.

Die Theilbarkeit einer Zahl \(\mu=\alpha\beta\) durch eine Zahl \(\alpha\) besteht darin, dass alle Zahlen \(\mu\omega=\alpha(\beta\omega)\) des Ideals \(\mathfrak{o}\mu\) auch in dem Ideale \(\mathfrak{o}\alpha\) enthalten sind; dies veranlasst zu der folgenden Definition der \emph{Theilbarkeit der Ideale:}

3°. Ein Ideal \(\mathfrak{m}\) heisst \emph{theilbar} durch ein Ideal \(\mathfrak{a}\) oder ein \emph{Vielfaches} von \(\mathfrak{a}\), wenn alle Zahlen des Ideals \(\mathfrak{m}\) auch dem Ideale \(\mathfrak{a}\) angehören; zugleich heisst \(\mathfrak{a}\) ein \emph{Theiler} von \(\mathfrak{m}\), oder man sagt auch, \(\mathfrak{a}\) \emph{gehe in \(\mathfrak{m}\) auf}.

Da hiernach die Theilbarkeit der \emph{Zahlen} nur einen speciellen Fall von der Theilbarkeit der \emph{Ideale} bildet, so kommt es lediglich darauf an, die thatsächlich \emph{einfacheren} Gesetze der letzteren festzustellen. Dies geschieht durch die folgenden Begriffe und Sätze:

4°. Ist das Ideal \(\mathfrak{m}\) theilbar durch das Ideal \(\mathfrak{a}\), und letzteres theilbar durch das Ideal \(\mathfrak{d}\), so ist auch \(\mathfrak{m}\) theilbar durch \(\mathfrak{d}\).

5°. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei beliebige Ideale, so bildet das System \(\mathfrak{m}\) aller den Idealen \(\mathfrak{a}\), \(\mathfrak{b}\) gemeinschaftlich angehörenden Zahlen ein Ideal, welches das \emph{kleinste gemeinschaftliche Vielfache} von \(\mathfrak{a}\), \(\mathfrak{b}\) heisst, weil es in jedem gemeinschaftlichen Vielfachen von \(\mathfrak{a}\), \(\mathfrak{b}\) aufgeht.

6°. Durchläuft \(\alpha\) alle Zahlen eines Ideals \(\mathfrak{a}\), ebenso \(\beta\) alle Zahlen eines Ideals \(\mathfrak{b}\), so bildet das System \(\mathfrak{d}\) aller in der Form \(\alpha+\beta\) darstellbaren Zahlen ein Ideal, welches der \emph{grösste gemeinschaftliche Theiler} von \(\mathfrak{a}\), \(\mathfrak{b}\) heisst, weil jeder gemeinschaftliche Theiler von \(\mathfrak{a}\), \(\mathfrak{b}\) in dem Ideal \(\mathfrak{d}\) aufgeht.

7°. Zwei Ideale, deren grösster gemeinschaftlicher Theiler das Ideal \(\mathfrak{o}\) ist, heissen \emph{relative Primideale}.

8°. Ein von \(\mathfrak{o}\) verschiedenes Ideal \(\mathfrak{p}\) heisst ein \emph{Primideal}, wenn es kein von \NFolio{O77}{12}\(\mathfrak{o}\) und \(\mathfrak{p}\) verschiedenes Ideal zum Theiler hat; im entgegengesetzten Falle heisst \(\mathfrak{p}\) ein \emph{zusammengesetztes} Ideal.

9°. Durchläuft \(\alpha\) alle Zahlen eines Ideals \(\mathfrak{a}\), ebenso \(\beta\) alle Zahlen eines Ideals \(\mathfrak{b}\), so bilden die sämmtlichen Producte \(\alpha\beta\) und alle Summen von solchen Producten ein durch \(\mathfrak{a}\) und durch \(\mathfrak{b}\) theilbares Ideal, welches das \emph{Product} aus den \emph{Factoren} \(\mathfrak{a}\) und \(\mathfrak{b}\) heisst und mit \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\) bezeichnet wird; zugleich ist \(N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\). Die Ausdehnung dieses Begriffes auf beliebig viele Factoren und die Bedeutung einer \emph{Potenz} ist selbstverständlich.

10°. Umgekehrt: ist das Ideal \(\mathfrak{m}\) theilbar durch das Ideal \(\mathfrak{a}\), so giebt es ein und nur ein Ideal \(\mathfrak{b}\) von der Art, dass \(\mathfrak{a}\mathfrak{b}=\mathfrak{m}\) wird.

11°. Ein Product von Idealen ist nur dann durch ein Primideal theilbar, wenn dieses wenigstens in einem der Factoren aufgeht.

12°. Jedes zusammengesetzte Ideal ist als Product von lauter Primidealen darstellbar, und zwar nur auf eine einzige Weise.

13°. Damit ein Ideal \(\mathfrak{m}\) durch ein Ideal \(\mathfrak{a}\) theilbar sei, ist erforderlich und hinreichend, dass alle in \(\mathfrak{a}\) aufgehenden Potenzen von Primidealen auch in \(\mathfrak{m}\) aufgehen.

14°. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei beliebige Ideale, so giebt es ein durch \(\mathfrak{a}\) theilbares Hauptideal \(\mathfrak{a}\mathfrak{m}\) von der Art, dass \(\mathfrak{m}\) und \(\mathfrak{b}\) relative Primideale werden.

Für den Fall \(n=1\), in welchem alle Ideale Hauptideale sind, gehen die vorstehenden Sätze, deren strenge Beweise mir erst nach Ueberwindung von erheblichen Schwierigkeiten gelungen sind, in die Fundamentalsätze über die Theilbarkeit der ganzen rationalen Zahlen über. Dieselben Gesetze gelten daher auch für jeden Körper \(\Omega\) von beliebigem Grade \(n\), sobald alle seine Ideale Hauptideale sind, und für einen solchen Körper ist offenbar die Einführung der Ideale gänzlich überflüssig. Dies ist aber, wie schon oben bemerkt, im Allgemeinen keineswegs der Fall, und hieran knüpft sich die Eintheilung aller Ideale eines Körpers \(\Omega\) in bestimmte \emph{Ideal-Classen} (D. \Go{de-V71-s164}{§. 164}). Zwei Ideale \(\mathfrak{a}\), \(\mathfrak{b}\) heissen \emph{äquivalent}, wenn es ein Ideal \(\mathfrak{c}\) giebt, für welches beide Producte \(\mathfrak{a}\mathfrak{c}\), \(\mathfrak{b}\mathfrak{c}\) Hauptideale werden; da aus dieser Definition unmittelbar folgt, dass zwei mit einem dritten äquivalente Ideale auch mit einander äquivalent sind, so bildet das System \(A\) aller Ideale, welche einem bestimmten Ideale \(\mathfrak{a}\) äquivalent sind, eine \emph{Classe}, welche ungeändert bleibt, wenn ihr \emph{Repräsentant} \(\mathfrak{a}\) durch ein beliebiges, derselben Classe \(A\) angehörendes Ideal ersetzt wird. Die \emph{Anzahl \(h\)} dieser Classen ist immer eine \emph{endliche;} wählt man \NFolio{O77}{13}aus jeder Classe nach Belieben ein bestimmtes Ideal als Repräsentanten, so ist jedes Ideal mit einem und nur mit einem dieser \(h\) Ideale äquivalent. Das System aller Hauptideale bildet die \emph{Hauptclasse \(O\);} zu jeder Classe \(A\) von Idealen \(\mathfrak{a}\) gehört eine bestimmte \emph{entgegengesetzte} oder \emph{reciproke, inverse} Classe \(A^{-1}\), welche aus allen denjenigen Idealen besteht, die durch Multiplication mit den Idealen \(\mathfrak{a}\) in Hauptideale verwandelt werden. Durchläuft nun \(\mathfrak{a}\) alle Ideale einer Classe \(A\), ebenso \(\mathfrak{b}\) alle Ideale einer Classe \(B\), so gehören die sämmtlichen Producte \(\mathfrak{a}\mathfrak{b}\) einer und derselben Classe an, welche die \emph{aus \(A\) und \(B\) zusammengesetzte Classe} oder das \emph{Product} aus \(A\), \(B\) heisst und mit \(AB\) bezeichnet wird; diese \emph{Composition} oder \emph{Multiplication der Ideal-Classen} gehorcht den Gesetzen \(AB=BA\), \((AB)C=A(BC)\), \(OA=A\), \(AA^{-1}=O\), \(A^rA^s=A^{r+s}\), \(A^h=O\), und aus \(AB=AC\) folgt \(B=C\).

Aus dem Satze \(A^h=O\) folgt beiläufig, wenn man von dem endlichen Körper \(\Omega\) wieder zu dem Gebiete \emph{aller} ganzen algebraischen Zahlen übergeht, das wichtige Resultat, dass je zwei ganze Zahlen \(\alpha\), \(\beta\), die nicht beide verschwinden, einen \emph{grössten} gemeinschaftlichen Divisor \(\delta\) besitzen, welcher in der Form \(\delta=\alpha\alpha_1+\beta\beta_1\) darstellbar ist, wo \(\alpha_1\), \(\beta_1\) ebenfalls ganze Zahlen bedeuten; natürlich kann auch hier \(\delta\) durch jeden Gefährten von \(\delta\) ersetzt werden.

Das grösste Interesse nimmt aber die \emph{Bestimmung der Classen-Anzahl \(h\)} in Anspruch (D. \Go{de-V71-s167}{§. 167}). Die Uebertragung der Principien, welche Dirichlet bei dem Beweise des Satzes über die arithmetische Progression und bei der Bestimmung der Classen-Anzahl der binären quadratischen Formen geschaffen hat, führt zu der Betrachtung unendlicher Reihen und Producte von der Form
\[\sum f(\mathfrak{a})=\prod\frac{1}{1-f(\mathfrak{p})},\]
wo \(\mathfrak{a}\) alle Ideale, \(\mathfrak{p}\) alle Primideale durchläuft, und \(f(\mathfrak{a})\) eine reelle oder complexe Function bedeutet, die der Bedingung \(f(\mathfrak{a}\mathfrak{b})=f(\mathfrak{a})f(\mathfrak{b})\) genügt und ausserdem so beschaffen ist, dass die unendliche Reihe linker Hand eine von der Anordnung ihrer Glieder unabhängige endliche Summe besitzt. Diese Bedingungen sind erfüllt, wenn man
\[f(\mathfrak{a})=\frac{1}{N(\mathfrak{a})^s},\quad s>1\]
nimmt; multiplicirt man mit \((s-1)\) und theilt die Totalsumme in \(h\) Partialsummen, \NFolio{O77}{14}deren jede einer bestimmten Classe von Idealen \(\mathfrak{a}\) entspricht, so nähern sich diese Summen für unendlich kleine positive Werthe von \((s-1)\) einem \emph{gemeinschaftlichen}, endlichen, von \(0\) verschiedenen Grenzwerth \(g\), der sich nach den fundamentalen Untersuchungen Dirichlet's über die Einheiten ohne Schwierigkeit bestimmen lässt, und man erhält folglich
\[gh=\lim\sum\frac{s-1}{N(\mathfrak{a})^s}=\lim(s-1)\prod\frac{1}{1-\frac{1}{N(\mathfrak{p})^s}}.\]

Das Problem der Classen-Anzahl wird daher gelöst sein, sobald es gelingt, den Grenzwerth der unendlichen Reihe oder des mit ihr identischen Productes noch auf eine zweite Art, nämlich unmittelbar aus der Natur der sämmtlichen, dem Körper \(\Omega\) angehörenden Primideale \(\mathfrak{p}\) zu bestimmen. Dies ist bis jetzt nur für Kreistheilungs-Körper geglückt (zu welchen auch alle quadratischen Körper gehören), und eine aufmerksame Betrachtung dieser Fälle führt zu der Ueberzeugung --- in welcher ich durch meine demnächst zu veröffentlichenden Untersuchungen über die Anzahl der Ideal-Classen in cubischen Körpern bestärkt werde ---, dass die \emph{allgemeine} Lösung des Problems der Classen-Anzahl auf diesem Wege erst dann gelingen wird, wenn die algebraische Constitution eines jeden Körpers und ihr Zusammenhang mit seinen Idealen uns vollständig bekannt sein wird --- ein Ziel, von welchem wir noch ausserordentlich weit entfernt sind; ausserdem scheint auch eine viel genauere Ausbildung der Theorie der transcendenten Functionen erforderlich zu sein.

Es ist nun noch mit einigen Worten die Beziehung zwischen den Idealen eines Körpers und den zugehörigen \emph{zerlegbaren Formen} zu besprechen (D. \Go{de-V71-s165}{§. 165}). Ist \(\mathfrak{a}\) ein bestimmtes Ideal, so giebt es immer \(n\) particuläre, in \(\mathfrak{a}\) enthaltene Zahlen \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) von der Beschaffenheit, dass die sämmtlichen Zahlen \(\alpha\) des Ideals \(\mathfrak{a}\) durch den Ausdruck
\[\alpha=x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n\]
dargestellt werden, wenn die Variabelen \(x_1\), \(x_2\cdots x_n\) alle ganzen rationalen Zahlen durchlaufen. Das System der Zahlen \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) heisst eine \emph{Basis von} \(\mathfrak{a}\). Bildet man das Product aus allen \(n\) mit \(\alpha\) conjugirten Ausdrücken, so erhält man
\[N(\alpha)=N(\mathfrak{a})X,\] \NFolio{O77}{15}wo \(X\) eine homogene Function \(n^{\text{ten}}\) Grades von den Variabelen \(x_1\), \(x_2\cdots x_n\) bedeutet; die Coefficienten dieser zerlegbaren Form \(X\) sind immer ganze rationale Zahlen ohne gemeinschaftlichen Theiler. Da das Ideal \(\mathfrak{a}\) unendlich viele verschiedene Basen besitzt, so entspricht demselben eine \emph{Classe} von unendlich vielen \emph{äquivalenten} Formen \(X\), welche durch lineare Substitutionen mit ganzen rationalen Coefficienten gegenseitig in einander übergehen. Dieselben Formen entspringen aber auch aus jedem mit \(\mathfrak{a}\) äquivalenten Ideal, und folglich entspricht jeder Ideal-Classe eine bestimmte Formen-Classe. Die Multiplication der Ideale und der Ideal-Classen führt zu der Composition der Formen und der Formen-Classen.

Aber diese Formen \(X\) umfassen nur einen unendlich kleinen Theil aller möglichen zu dem Körper \(\Omega\) gehörenden Formen. Versteht man nämlich unter der \emph{Determinante} einer aus \(n\) homogenen linearen Factoren \(f_1\), \(f_2\cdots f_n\) gebildeten Function \(F\) von \(n\) Variabelen \(h_1\), \(h_2\cdots h_n\) das Quadrat der Functional-Determinante
\[\sum\pm\frac{\partial f_1}{\partial h_1}\frac{\partial f_2}{\partial h_2}\cdots\frac{\partial f_n}{\partial h_n},\]
so ergiebt sich leicht, dass die Determinante aller oben betrachteten Formen \(X\) mit der Grundzahl \(D=\Delta(\Omega)\) des Körpers \(\Omega\) übereinstimmt; für den Fall \(n=2\) würde man z. B. nur zu solchen binären Formen \(ax^2+bxy+cy^2\) gelangen, deren Determinante \(b^2-4ac=D\) durch kein ungerades Quadrat theilbar und entweder \(\equiv 1\Mod{4}\), oder \(\equiv 8\), \(12\Mod{16}\) ist\Fn{Die obige Erklärung einer Formen-Determinante stimmt für den Fall \(n=2\) nicht ganz mit derjenigen von Gauss überein; dies lässt sich aber kaum vermeiden, wenn sie allgemein für jeden Grad \(n\) gelten soll, und selbst in dem speciellen Falle \(n=2\) sprechen viele Erscheinungen zu Gunsten derselben, was ich aber hier nicht näher begründen kann.}.

Um nun eine allgemeinere Theorie der zu einem Körper \(\Omega\) gehörenden Formen aufzustellen, muss man, wie ich schon früher bemerkt habe (D. \Go{de-V71-s165}{§. 165}), den Begriff des Ideals so erweitern, dass an Stelle des bisher betrachteten Gebietes \(\mathfrak{o}\), welches \emph{alle} ganzen Zahlen des Körpers umfasst, beschränktere Gebiete \(\mathfrak{o}'\) treten, welche ich mit Rücksicht auf die in der Theorie der binären quadratischen Formen von Gauss gebrauchte Ausdrucksweise \emph{Ordnungen} genannt habe. Diese Erweiterung bildet den nächsten Gegenstand dieser Abhandlung.

\NFolio{O77}{16}\Head{\SecMark{O77-s2}{§ 2. Sätze aus der Theorie der Moduln}§. 2.}
\Head{Sätze aus der Theorie der Moduln.}
Um hierzu zu gelangen, und namentlich um beständige Wiederholungen über die Art zu vermeiden, in welcher aus gewissen Systemen von Zahlen neue Systeme gebildet werden, ist es nothwendig, hier einige sehr einfache und zugleich sehr allgemeine Sätze über solche Systeme einzuschalten, die ich \emph{Moduln} genannt habe (D. \Go{de-V71-s161}{§. 161}). Da der Begriff eines Ideals in demjenigen eines Moduls als specieller Fall enthalten ist, so wird bei einer systematischen Darstellung die Theorie der Moduln zweckmässig der Theorie der Ideale voraufgeschickt werden. Hier wird es genügen, einige Hauptbegriffe zu entwickeln und einige Sätze anzuführen, deren Beweise ich unterdrücke, weil Jeder sie leicht finden wird (vergl. D. \Go{de-V71-s161}{§. 161} und B. \Go{de-F76-s1}{§§. 1} bis 4). Da manche dieser Sätze sich in Worten nur ziemlich umständlich aussprechen lassen, so wage ich es, die Ausdrucksweise durch Einführung einer Zeichensprache abzukürzen, und ich hoffe, dass man aus diesem Grunde die Benutzung der Zeichen \(>\), \(<\), \(+\), \(-\) entschuldigen wird. Ich bemerke nur noch, dass im Folgenden die Einschränkung auf die Zahlen eines endlichen Körpers gänzlich wegfällt, also das Wort \emph{Zahl} immer in seiner allgemeinsten Bedeutung gebraucht wird.

1°. Ein System \(\mathfrak{m}\) von reellen oder complexen Zahlen heisst ein \emph{Modul}, wenn alle Summen und Differenzen dieser Zahlen demselben System \(\mathfrak{m}\) angehören. Die Zahl \(0\) findet sich in jedem Modul, und sie bildet auch für sich allein einen Modul. Ein Modul \(\mathfrak{m}\) heisst \emph{theilbar} durch einen Modul \(\mathfrak{a}\) oder ein \emph{Vielfaches} von \(\mathfrak{a}\), wenn alle Zahlen des Moduls \(\mathfrak{m}\) auch in \(\mathfrak{a}\) enthalten sind; zugleich heisst \(\mathfrak{a}\) ein \emph{Theiler} von \(\mathfrak{m}\), und wir bezeichnen die Theilbarkeit von \(\mathfrak{m}\) durch \(\mathfrak{a}\) sowohl durch \(\mathfrak{m}>\mathfrak{a}\), als durch \(\mathfrak{a}<\mathfrak{m}\). Ist jeder der beiden Moduln \(\mathfrak{m}\), \(\mathfrak{a}\) durch den andern theilbar, so sind sie identisch, was durch \(\mathfrak{m}=\mathfrak{a}\) angedeutet wird. Aus \(\mathfrak{m}>\mathfrak{a}\), \(\mathfrak{a}>\mathfrak{d}\) folgt \(\mathfrak{m}>\mathfrak{d}\). Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei beliebige Moduln, so ist das System aller derjenigen Zahlen, welche beiden Moduln gemeinschaftlich angehören, selbst ein Modul und zwar ein Vielfaches von \(\mathfrak{a}\) und von \(\mathfrak{b}\), welches durch \(\mathfrak{a}-\mathfrak{b}=\mathfrak{b}-\mathfrak{a}\) bezeichnet werden soll; dasselbe heisst das \emph{kleinste gemeinschaftliche Vielfache von} \(\mathfrak{a}\), \(\mathfrak{b}\), weil jedes gemeinschaftliche Vielfache von \(\mathfrak{a}\), \(\mathfrak{b}\) durch \(\mathfrak{a}-\mathfrak{b}\) theilbar ist. Durchläuft \NFolio{O77}{17}\(\alpha\) alle Zahlen eines Moduls \(\mathfrak{a}\), ebenso \(\beta\) alle Zahlen eines Moduls \(\mathfrak{b}\), so ist das System aller Zahlen von der Form \(\alpha+\beta\) ein Modul, und zwar ein Theiler von \(\mathfrak{a}\) und von \(\mathfrak{b}\), der mit \(\mathfrak{a}+\mathfrak{b}=\mathfrak{b}+\mathfrak{a}\) bezeichnet werden soll; derselbe heisst der \emph{grösste gemeinschaftliche Theiler von} \(\mathfrak{a}\), \(\mathfrak{b}\), weil jeder gemeinschaftliche Theiler von \(\mathfrak{a}\), \(\mathfrak{b}\) auch ein Theiler von \(\mathfrak{a}+\mathfrak{b}\) ist. Diese Begriffe lassen sich leicht auf beliebig viele, sogar auf unendlich viele Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\cdots\) ausdehnen, und man beweist leicht die beiden folgenden charakteristischen Sätze
\[\begin{aligned}(\mathfrak{a}+\mathfrak{b})-(\mathfrak{a}+\mathfrak{c})&=\mathfrak{a}+(\mathfrak{b}-(\mathfrak{a}+\mathfrak{c}))\\ (\mathfrak{a}-\mathfrak{b})+(\mathfrak{a}-\mathfrak{c})&=\mathfrak{a}-(\mathfrak{b}+(\mathfrak{a}-\mathfrak{c})),\end{aligned}\]
in welchen sich der zwischen den Begriffen des kleinsten gemeinschaftlichen Vielfachen und des grössten gemeinschaftlichen Theilers durchgängig herrschende Dualismus kundgiebt.

2°. Zwei Zahlen \(\alpha\), \(\beta\) heissen \emph{congruent} oder \emph{incongruent in Bezug auf einen Modul} \(\mathfrak{m}\), je nachdem ihre Differenz \(\alpha-\beta\) in \(\mathfrak{m}\) enthalten ist oder nicht; die Congruenz wird durch \(\alpha\equiv\beta\Mod{\mathfrak{m}}\) ausgedrückt. Alle mit einer bestimmten Zahl nach \(\mathfrak{m}\) congruenten Zahlen bilden eine \emph{Zahl-Classe} \(\Mod{\mathfrak{m}}\). Mehrere Zahlen heissen incongruent \(\Mod{\mathfrak{m}}\), wenn jede derselben mit jeder der übrigen incongruent \(\Mod{\mathfrak{m}}\) ist. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei beliebige Moduln, so kann es sein, dass \(\mathfrak{a}\) nur eine endliche Anzahl incongruenter Zahlen in Bezug auf \(\mathfrak{b}\) enthält, und dann soll diese Anzahl durch das Symbol \((\mathfrak{a}, \mathfrak{b})\) bezeichnet werden; giebt es aber in \(\mathfrak{a}\) unendlich viele, in Bezug auf \(\mathfrak{b}\) incongruente Zahlen, so soll \((\mathfrak{a}, \mathfrak{b})=0\) gesetzt werden, weil dann gewisse Determinanten-Sätze allgemein gültig bleiben. In beiden Fällen ist
\[(\mathfrak{a}, \mathfrak{b})=(\mathfrak{a}, \mathfrak{a}-\mathfrak{b})=(\mathfrak{a}+\mathfrak{b}, \mathfrak{b});\]
ist \(\mathfrak{a}>\mathfrak{b}\), so ist \((\mathfrak{a}, \mathfrak{b})=1\), und umgekehrt. Ist ferner \(\mathfrak{m}>\mathfrak{a}>\mathfrak{d}\), so ist
\[(\mathfrak{d}, \mathfrak{m})=(\mathfrak{d}, \mathfrak{a})(\mathfrak{a}, \mathfrak{m}).\]
Durch Combination beider Sätze erhält man viele andere Sätze, die hier übergangen werden können. Sind \(\varrho\), \(\sigma\) zwei gegebene Zahlen, so hat das System der beiden Congruenzen
\[\omega\equiv\varrho\Mod{\mathfrak{a}},\quad \omega\equiv\sigma\Mod{\mathfrak{b}}\]
stets und nur dann gemeinschaftliche Wurzeln \(\omega\), wenn
\[\varrho\equiv\sigma\Mod{\mathfrak{a}+\mathfrak{b}}\]
ist, und die sämmtlichen Zahlen \(\omega\) bilden eine bestimmte Zahlclasse \(\Mod{\mathfrak{a}-\mathfrak{b}}\).

\NFolio{O77}{18}3°. Sind \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) Constanten, während \(x_1\), \(x_2\cdots x_n\) alle ganzen rationalen Zahlen durchlaufen, so bilden die sämmtlichen, in der Form
\[\alpha=x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n\]
darstellbaren Zahlen \(\alpha\) einen Modul \(\mathfrak{a}\), der ein \emph{endlicher Modul} heissen und mit \([\alpha_1, \alpha_2\cdots\alpha_n]\) bezeichnet werden soll; die Constanten \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) bilden eine \emph{Basis des Moduls} \(\mathfrak{a}\). Der Modul \([1]\) ist das System aller ganzen rationalen Zahlen. Wenn alle Zahlen eines solchen endlichen Moduls \(\mathfrak{a}=[\alpha_1, \alpha_2\cdots\alpha_n]\) durch Multiplication mit rationalen, von \(0\) verschiedenen Zahlen in Zahlen eines Moduls \(\mathfrak{b}\) verwandelt werden können, so ist \((\mathfrak{a}, \mathfrak{b})\) von \(0\) verschieden, und \(\mathfrak{a}-\mathfrak{b}\) ist ein endlicher Modul; man kann die ganzen rationalen Zahlen \(a\) so wählen, dass die \(n\) Zahlen
\[\begin{array}{rl}\mu_1&=a_1'\alpha_1\\ \mu_2&=a_1''\alpha_1+a_2''\alpha_2\\ \mu_3&=a_1'''\alpha_1+a_2'''\alpha_2+a_3'''\alpha_3\\ \hdotsfor{2}\\ \mu_n&=a_1^{(n)}\alpha_1+a_2^{(n)}\alpha_2+a_3^{(n)}\alpha_3+\cdots+a_n^{(n)}\alpha_n\end{array}\]
eine Basis von \(\mathfrak{a}-\mathfrak{b}\) bilden, und dass zugleich
\[(\mathfrak{a}, \mathfrak{b})=(\mathfrak{a}, \mathfrak{a}-\mathfrak{b})=a_1'a_2''a_3'''\cdots a_n^{(n)}\]
wird; unterwirft man die \(n\) ganzen rationalen Zahlen \(x_1'\), \(x_2'\cdots x_n'\) den \(n\) Bedingungen
\[0\leqq x_r'<a_r^{(r)},\]
so sind die entsprechenden, in \(\mathfrak{a}\) enthaltenen Zahlen
\[\alpha'=x_1'\alpha_1+x_2'\alpha_2+\cdots+x_n'\alpha_n,\]
deren Anzahl \(=(\mathfrak{a}, \mathfrak{b})\) ist, sämmtlich incongruent \(\Mod{\mathfrak{b}}\) und deshalb auch incongruent \(\Mod{\mathfrak{a}-\mathfrak{b}}\).

4°. Ein System von \(n\) Zahlen \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) soll ein \emph{irreductibeles} System, und diese Zahlen sollen von einander \emph{unabhängig} heissen, wenn die Summe
\[\alpha=x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n\]
für jedes System von rationalen, nicht sämmtlich verschwindenden Zahlen \(x_1\), \(x_2\cdots x_n\) \NFolio{O77}{19}einen von \(0\) verschiedenen Werth erhält. Ist nun wieder \(\mathfrak{a}=[\alpha_1, \alpha_2\ldots\alpha_n]\), und sind die Basiszahlen eines Moduls \(\mathfrak{m}=[\mu_1, \mu_2\cdots\mu_n]\) von der Form
\[\begin{array}{rl}\mu_1&=a_1'\alpha_1+a_2'\alpha_2+\cdots+a_n'\alpha_n\\ \mu_2&=a_1''\alpha_1+a_2''\alpha_2+\cdots+a_n''\alpha_n\\ \hdotsfor{2}\\ \mu_n&=a_1^{(n)}\alpha_1+a_2^{(n)}\alpha_2+\cdots+a_n^{(n)}\alpha_n,\end{array}\]
wo die Coefficienten \(a\) ganze rationale Zahlen bedeuten, so ist
\[(\mathfrak{a}, \mathfrak{m})=\pm\sum\pm a_1'a_2''\cdots a_n^{(n)}.\]
Von besonderer Wichtigkeit ist noch der folgende Satz: besteht eine Basis eines endlichen Moduls \(\mathfrak{a}\) aus \(m\) Zahlen \(\alpha_1'\), \(\alpha_2'\cdots\alpha_m'\), von denen aber nur \(n\) von einander unabhängig sind, so giebt es immer eine aus \(n\) unabhängigen Zahlen \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) bestehende Basis desselben Moduls \(\mathfrak{a}\).

5°. Durchläuft \(\alpha\) alle Zahlen eines Moduls \(\mathfrak{a}\), ebenso \(\beta\) alle Zahlen eines Moduls \(\mathfrak{b}\), so bilden die Producte \(\alpha\beta\) und alle Summen solcher Producte einen Modul, der das \emph{Product} aus den \emph{Factoren} \(\mathfrak{a}\), \(\mathfrak{b}\) heissen und mit \(\mathfrak{a}\mathfrak{b}\) bezeichnet werden soll, aber keineswegs durch \(\mathfrak{a}\) oder \(\mathfrak{b}\) theilbar zu sein braucht. Offenbar ist \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\) und \((\mathfrak{a}\mathfrak{b})\mathfrak{c}=\mathfrak{a}(\mathfrak{b}\mathfrak{c})=\mathfrak{a}\mathfrak{b}\mathfrak{c}\); die Bedeutung einer \emph{Potenz} \(\mathfrak{a}^r\) ist selbstverständlich. Aus \(\mathfrak{a}'>\mathfrak{a}\) und \(\mathfrak{b}'>\mathfrak{b}\) folgt \(\mathfrak{a}'\mathfrak{b}'>\mathfrak{a}\mathfrak{b}\); ferner ist
\[\begin{gathered}(\mathfrak{a}+\mathfrak{b})\mathfrak{c}=\mathfrak{a}\mathfrak{c}+\mathfrak{b}\mathfrak{c};\\ (\mathfrak{a}-\mathfrak{b})\mathfrak{c}>\mathfrak{a}\mathfrak{c}-\mathfrak{b}\mathfrak{c};\\ (\mathfrak{a}+\mathfrak{b})(\mathfrak{a}-\mathfrak{b})>\mathfrak{a}\mathfrak{b};\end{gathered}\]
ist ferner \([1]>\mathfrak{o}\), so ist \(\mathfrak{a}>\mathfrak{o}\mathfrak{a}\), weil \(\mathfrak{a}[1]=\mathfrak{a}\) ist. Ist \(\mathfrak{b}\) ein eingliedriger Modul \([\mu]\), so besteht das Product \(\mathfrak{a}\mathfrak{b}\) aus den Producten \(\alpha\mu\), wo \(\alpha\) alle Zahlen des Moduls \(\mathfrak{a}\) durchläuft; ein solches Product \(\mathfrak{a}[\mu]\) soll bequemer durch \(\mathfrak{a}\mu=\mu\mathfrak{a}\) bezeichnet werden; dann ist \((\mathfrak{a}\mu)\nu=\mathfrak{a}(\mu\nu)\), und aus \(\mathfrak{a}\mu=\mathfrak{a}'\mu\) folgt immer \(\mathfrak{a}=\mathfrak{a}'\), wenn \(\mu\) von \(0\) verschieden ist.

6°. Ist \(\mathfrak{a}\) ein beliebiger Modul, so bildet das System \(\mathfrak{o}\) aller derjenigen Zahlen \(\omega\), für welche das Product \(\mathfrak{a}\omega>\mathfrak{a}\) wird, einen Modul, welcher die \emph{Ordnung des Moduls} \(\mathfrak{a}\) heissen soll und offenbar stets ein Theiler des Moduls \([1]\) ist; hieraus folgt unmittelbar, dass \(\mathfrak{a}\mathfrak{o}=\mathfrak{a}\), und \(\mathfrak{o}^2=\mathfrak{o}\) ist. Umgekehrt ist jeder Modul \NFolio{O77}{20}\(\mathfrak{o}\), der ein Theiler von \([1]\) und von \(\mathfrak{o}^2\) ist, eine Ordnung, nämlich diejenige des Moduls \(\mathfrak{o}\) selbst. Der Begriff einer Ordnung bildet eigentlich nur einen speciellen Fall des Begriffes des \emph{Quotienten} \(\mathfrak{a}:\mathfrak{b}\) von zwei beliebigen Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), worunter der grösste gemeinschaftliche Theiler aller derjenigen Moduln \(\mathfrak{c}\) zu verstehen ist, für welche das Product \(\mathfrak{b}\mathfrak{c}\) durch \(\mathfrak{a}\) theilbar wird; die Ordnung \(\mathfrak{o}\) eines Moduls \(\mathfrak{a}\) ist nämlich identisch mit dem Quotienten \(\mathfrak{a}:\mathfrak{a}\), und die charakteristische Eigenschaft einer jeden Ordnung \(\mathfrak{o}\) wird durch die Gleichung \(\mathfrak{o}:\mathfrak{o}=\mathfrak{o}\) ausgedrückt. Doch wird von dem Begriffe des Quotienten in dieser Abhandlung kein Gebrauch gemacht werden.

\Head{\SecMark{O77-s3}{§ 3. Ordnungen in einem endlichen Körper}§. 3.}
\Head{Ordnungen in einem endlichen Körper.}
Nach diesen allgemeinen Vorbereitungen kehren wir definitiv zu den Zahlen eines endlichen Körpers \(\Omega\) vom Grade \(n\) zurück, und beschränken zunächst den Begriff des Moduls in der Weise, dass unter einem Modul \(\mathfrak{a}\) stets ein endlicher Modul \([\alpha_1, \alpha_2\cdots\alpha_n]\) verstanden wird, dessen Basiszahlen \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) zugleich eine Basis des Körpers \(\Omega\) bilden (\Go{de-O77-s1}{§. 1}) und folglich von einander unabhängig sind (\Go{de-O77-s2}{§. 2}, 4°). Da hiernach jede Zahl des Körpers \(\Omega\) durch Multiplication mit einer rationalen, von \(0\) verschiedenen Zahl in eine Zahl des Moduls \(\mathfrak{a}\) verwandelt werden kann, so ergiebt sich aus den vorhergehenden allgemeinen Sätzen sehr leicht, dass das kleinste gemeinschaftliche Vielfache, der grösste gemeinschaftliche Theiler, und ebenso das Product (und auch der Quotient) von je zwei solchen Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) stets wieder ein solcher Modul, und dass \((\mathfrak{a}, \mathfrak{b})\) stets von \(0\) verschieden ist. Versteht man ferner wie früher, und wie es auch in der Folge stets geschehen soll, unter \(\mathfrak{o}\) das Gebiet \emph{aller} ganzen Zahlen des Körpers \(\Omega\), so kommt die Definition eines Ideals \(\mathfrak{m}\) (\Go{de-O77-s1}{§. 1}, 1°) darauf hinaus, dass \(\mathfrak{m}\) ein durch \(\mathfrak{o}\) theilbarer Modul ist (I), welcher der Bedingung \(\mathfrak{o}\mathfrak{m}=\mathfrak{m}\) genügt (II); die dortigen Sätze 5°, 6°, 9° enthalten nur noch die Behauptung, dass das kleinste gemeinschaftliche Vielfache, der grösste gemeinschaftliche Theiler und das Product von zwei beliebigen Idealen wieder Ideale sind; die Norm eines Ideals \(\mathfrak{m}\) ist \(=(\mathfrak{o}, \mathfrak{m})\).

\NFolio{O77}{21}Für die in Aussicht genommene Erweiterung des Ideal-Begriffs ist nun vor Allem die Constitution der \emph{Ordnung} \(\mathfrak{o}'\) eines beliebigen Moduls \(\mathfrak{a}=[\alpha_1, \alpha_2\cdots\alpha_n]\) von Wichtigkeit (\Go{de-O77-s2}{§. 2}, 6°). Damit eine Zahl \(\omega'\) der Ordnung \(\mathfrak{o}'\) des Moduls \(\mathfrak{a}\) angehöre, ist offenbar erforderlich und hinreichend, dass die \(n\) Producte \(\omega'\alpha_1\), \(\omega'\alpha_2\cdots\omega'\alpha_n\) in \(\mathfrak{a}\) enthalten sind, dass also
\[\begin{array}{rl}\omega'\alpha_1&=x_1'\alpha_1+x_2'\alpha_2+\cdots+x_n'\alpha_n\\ \omega'\alpha_2&=x_1''\alpha_1+x_2''\alpha_2+\cdots+x_n''\alpha_n\\ \hdotsfor{2}\\ \omega'\alpha_n&=x_1^{(n)}\alpha_1+x_2^{(n)}\alpha_2+\cdots+x_n^{(n)}\alpha_n\end{array}\]
ist, wo die \(n^2\) Coefficienten \(x\) sämmtlich \emph{ganze} rationale Zahlen bedeuten. Aus jeder einzelnen dieser Gleichungen folgt zunächst, dass \(\omega'\) eine Zahl des Körpers \(\Omega\) ist, und wenn man die \(n\) Zahlen \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) eliminirt, so erhält man
\[\begin{vmatrix}x_1'-\omega',&x_2'&\cdots&x_n'\\ x_1'',&x_2''-\omega'&\cdots&x_n''\\ \hdotsfor{4}\\ x_1^{(n)},&x_2^{(n)}&\cdots&x_n^{(n)}-\omega'\end{vmatrix}=0,\]
d. h. \(\omega'\) ist eine ganze algebraische Zahl, also in dem Gebiete \(\mathfrak{o}\) enthalten; mithin ist \(\mathfrak{o}'\) ein \emph{Vielfaches von} \(\mathfrak{o}\). Versteht man jetzt für einen Augenblick unter \(\omega'\) eine \emph{beliebige} Zahl des Körpers \(\Omega\), so gehören auch die \(n\) Producte \(\omega'\alpha_1\), \(\omega'\alpha_2\cdots\omega'\alpha_n\) dem Körper \(\Omega\) an, und folglich werden, da \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) eine Basis des Körpers \(\Omega\) bilden, wieder \(n\) Gleichungen von der obigen Form Statt finden, in welchen aber die \(n^2\) rationalen Coefficienten \(x\) nicht mehr nothwendig ganze Zahlen sind; es wird dann immer eine von \(0\) verschiedene, rationale Zahl \(m\) von der Art geben, dass die sämmtlichen \(n^2\) Producte \(mx\) \emph{ganze} Zahlen werden, und folglich wird das Product \(m\omega'\) eine Zahl der Ordnung \(\mathfrak{o}'\) sein; jede Zahl des Körpers \(\Omega\), also auch jede Zahl des Gebietes \(\mathfrak{o}\) kann daher durch Multiplication mit einer von \(0\) verschiedenen rationalen Zahl in eine Zahl der Ordnung \(\mathfrak{o}'\) verwandelt werden, und da das Gebiet \(\mathfrak{o}=[\omega_1, \omega_2\cdots\omega_n]\) ein Theiler von \(\mathfrak{o}'\) ist, so ist (nach \Go{de-O77-s2}{§. 2}, 3°) \(\mathfrak{o}'\) ein endlicher Modul \([\omega_1', \omega_2'\cdots\omega_n']\), dessen Basiszahlen mit denen von \(\mathfrak{o}\) durch \(n\) Gleichungen von der Form
\NFolio{O77}{22}\[\begin{array}{rl}\omega_1'&=k_1'\omega_1+k_2'\omega_2+\cdots+k_n'\omega_n\\ \omega_2'&=k_1''\omega_1+k_2''\omega_2+\cdots+k_n''\omega_n\\ \hdotsfor{2}\\ \omega_n'&=k_1^{(n)}\omega_1+k_2^{(n)}\omega_2+\cdots+k_n^{(n)}\omega_n\end{array}\]
verbunden sind, deren Coefficienten ganze rationale Zahlen sind und eine von \(0\) verschiedene, positive Determinante
\[\sum\pm k_1'k_2''\ldots k_n^{(n)}=(\mathfrak{o}, \mathfrak{o}')=k\]
besitzen. Die charakteristischen Eigenschaften einer solchen Ordnung \(\mathfrak{o}'\) sind daher (\Go{de-O77-s2}{§. 2}, 6°) die folgenden:

1°. \(\mathfrak{o}'\) ist ein durch \(\mathfrak{o}\) theilbarer Modul im obigen beschränkten Sinne des Wortes; alle in \(\mathfrak{o}'\) enthaltenen Zahlen sind ganze Zahlen des Körpers \(\Omega\).

2°. \(\mathfrak{o}'\) ist ein Theiler von \([1]\), d. h. alle ganzen rationalen Zahlen sind in \(\mathfrak{o}'\) enthalten.

3°. \(\mathfrak{o}'\) ist ein Theiler von \(\mathfrak{o}'^2\), d. h. jedes Product von zwei in \(\mathfrak{o}'\) enthaltenen Zahlen gehört ebenfalls dem System \(\mathfrak{o}'\) an. Aus 2° folgt dann \(\mathfrak{o}'^2=\mathfrak{o}'\).

Aus den obigen Gleichungen folgt nun durch Umkehrung, dass die \(n\) Producte \(k\omega_1\), \(k\omega_2\cdots k\omega_n\) der Ordnung \(\mathfrak{o}'\) angehören, und folglich ist das Hauptideal \(\mathfrak{o}k\) theilbar durch \(\mathfrak{o}'\). Da ferner der grösste gemeinschaftliche Theiler von je zwei durch \(\mathfrak{o}'\) theilbaren Idealen selbst wieder ein durch \(\mathfrak{o}'\) theilbares Ideal ist, so giebt es unter diesen, durch \(\mathfrak{o}'\) theilbaren Idealen ein einziges, völlig bestimmtes Ideal \(\mathfrak{k}\) von kleinster Norm, und die genannten Ideale sind (nach \Go{de-O77-s1}{§. 1}, 10°) identisch mit den sämmtlichen Producten \(\mathfrak{a}\mathfrak{k}\), wo \(\mathfrak{a}\) alle Ideale durchläuft. Dieses Ideal \(\mathfrak{k}\) soll der \emph{Führer der Ordnung} \(\mathfrak{o}'\) heissen. Da das Hauptideal \(\mathfrak{o}k\) durch \(\mathfrak{o}'\) und folglich auch durch \(\mathfrak{k}\) theilbar ist, so ist \(k^n\) als Norm von \(\mathfrak{o}k\) theilbar durch
\[N(\mathfrak{k})=(\mathfrak{o}, \mathfrak{k})=(\mathfrak{o}, \mathfrak{o}')(\mathfrak{o}', \mathfrak{k})=k(\mathfrak{o}', \mathfrak{k}).\]
Ist der Führer \(\mathfrak{k}\) der Ordnung \(\mathfrak{o}'\) und für jede der \((\mathfrak{o}', \mathfrak{k})\) Zahlclassen, aus denen \(\mathfrak{o}'\) besteht, ein Repräsentant gegeben, so ist \(\mathfrak{o}'\) vollständig definirt. Nicht jedes Ideal \(\mathfrak{k}\) kann der Führer einer Ordnung sein, sondern hierzu ist eine gewisse Bedingung erforderlich, deren Auffindung keine grossen Schwierigkeiten darbietet; doch würde die Ableitung derselben sowie ein näheres Eingehen auf die Constitution der Ordnungen überhaupt, uns hier zu weit führen. Das Gebiet \(\mathfrak{o}\) ist offenbar selbst eine Ordnung und auch zugleich der Führer derselben.

\NFolio{O77}{23}\Head{\SecMark{O77-s4}{§ 4. Ideale der Ordnung o'}§. 4.}
\Head{Ideale der Ordnung \(\mathfrak{o}'\).}
Es sei nun \(\mathfrak{o}'\) eine bestimmte Ordnung im Körper \(\Omega\), und \(\mathfrak{k}\) der Führer derselben, so wollen wir ein System \(\mathfrak{a}'\) von unendlich vielen Zahlen ein \emph{Ideal der Ordnung} \(\mathfrak{o}'\) oder kürzer ein \emph{Ideal in} \(\mathfrak{o}'\) nennen, wenn es die folgenden drei Bedingungen erfüllt:

I. Die Summen und Differenzen von je zwei in \(\mathfrak{a}'\) enthaltenen Zahlen gehören ebenfalls dem System \(\mathfrak{a}'\) an, d. h. \(\mathfrak{a}'\) ist ein Modul im allgemeinsten Sinne des Wortes.

II. Jedes Product aus einer Zahl des Systems \(\mathfrak{a}'\) und aus einer Zahl der Ordnung \(\mathfrak{o}'\) ist eine Zahl des Systems \(\mathfrak{a}'\); d. h. \(\mathfrak{o}'\mathfrak{a}'\) ist theilbar durch \(\mathfrak{a}'\) und folglich auch \(=\mathfrak{a}'\), weil \(\mathfrak{o}'\) ein Theiler von \([1]\) ist.

III. Der grösste gemeinschaftliche Theiler \(\mathfrak{a}'+\mathfrak{k}\) von \(\mathfrak{a}'\) und \(\mathfrak{k}\) ist \(=\mathfrak{o}'\).

Für den Fall, dass die Ordnung \(\mathfrak{o}'\) identisch mit \(\mathfrak{o}\) ist, geht diese Definition eines Ideals \(\mathfrak{a}'\) in \(\mathfrak{o}'\) vollständig in die frühere Definition (\Go{de-O77-s1}{§. 1}, 1°) eines Ideals über, da die dritte Bedingung nur darauf hinauskommt, dass \(\mathfrak{a}'\) durch \(\mathfrak{o}\) theilbar ist. Wir werden daher diese Ideale künftig, wenn Missverständnisse zu befürchten sind, \emph{Ideale in} \(\mathfrak{o}\) zu nennen haben. Im Folgenden nehmen wir immer an, dass \(\mathfrak{o}'\) von \(\mathfrak{o}\) verschieden ist.

Ist nun \(\alpha'\) eine beliebige, aber von \(0\) verschiedene Zahl in \(\mathfrak{a}'\), und bilden die \(n\) Zahlen \(\omega_1'\), \(\omega_2'\cdots\omega_n'\) eine Basis der Ordnung \(\mathfrak{o}'\), so sind die \(n\) Producte \(\alpha'\omega_1'\), \(\alpha'\omega_2'\cdots\alpha'\omega_n'\), welche (zufolge II) in \(\mathfrak{a}'\) enthalten sind, von einander unabhängig und bilden folglich eine Basis des Körpers \(\Omega\); mithin kann jede Zahl des Körpers durch Multiplication mit einer rationalen, von \(0\) verschiedenen Zahl in eine Zahl des Ideals \(\mathfrak{a}'\) verwandelt werden, woraus wieder leicht folgt, dass \(\mathfrak{a}'\) ein endlicher Modul \([\alpha_1', \alpha_2'\cdots\alpha_n']\), also ein Modul in dem Sinne des \Go{de-O77-s3}{§. 3} ist. Die Basiszahlen haben die Form
\[\begin{array}{rl}\alpha_1'&=a_1'\omega_1'+a_2'\omega_2'+\cdots+a_n'\omega_n'\\ \alpha_2'&=a_1''\omega_1'+a_2''\omega_2'+\cdots+a_n''\omega_n'\\ \hdotsfor{2}\\ \alpha_n'&=a_1^{(n)}\omega_1'+a_2^{(n)}\omega_2'+\cdots+a_n^{(n)}\omega_n',\end{array}\] \NFolio{O77}{24}wo die Coefficienten ganze rationale Zahlen sind, deren Determinante
\[\sum\pm a_1'a_2''\cdots a_n^{(n)}=(\mathfrak{o}', \mathfrak{a}')\]
die \emph{Norm} des Ideals \(\mathfrak{a}'\) heissen und mit \(N'(\mathfrak{a}')\) bezeichnet werden soll.

Es ergiebt sich ferner leicht, dass \(\mathfrak{o}'\) auch die Ordnung des Ideals \(\mathfrak{a}'\) ist; in der That besteht die letztere, die wir mit \(\mathfrak{o}_1\) bezeichnen wollen, zufolge ihrer Definition (\Go{de-O77-s2}{§. 2}, 6°) aus \emph{allen} Zahlen \(\omega_1\), für welche \(\mathfrak{a}'\omega_1>\mathfrak{a}'\) wird, und da (nach II) \(\mathfrak{a}'\mathfrak{o}'=\mathfrak{a}'\) ist, so ist jedenfalls \(\mathfrak{o}'>\mathfrak{o}_1\), und es braucht nur noch bewiesen zu werden, dass umgekehrt auch \(\mathfrak{o}_1>\mathfrak{o}'\) ist. Da nun \(\mathfrak{a}'\) ein endlicher Modul des Körpers, und folglich (nach \Go{de-O77-s3}{§. 3}, 1° und 2°) \([1]>\mathfrak{o}_1>\mathfrak{o}\) ist, so ergiebt sich \(\mathfrak{k}[1]>\mathfrak{k}\mathfrak{o}_1>\mathfrak{k}\mathfrak{o}\), mithin \(\mathfrak{k}\mathfrak{o}_1=\mathfrak{k}\), weil \(\mathfrak{k}[1]=\mathfrak{k}\mathfrak{o}=\mathfrak{k}\) ist; da ausserdem (nach \Go{de-O77-s2}{§. 2}, 6°) \(\mathfrak{a}'\mathfrak{o}_1=\mathfrak{a}'\), und (nach III) \(\mathfrak{o}'=\mathfrak{k}+\mathfrak{a}'\) ist, so folgt \(\mathfrak{o}'\mathfrak{o}_1=\mathfrak{k}\mathfrak{o}_1+\mathfrak{a}'\mathfrak{o}_1=\mathfrak{k}+\mathfrak{a}'\), also \(\mathfrak{o}'\mathfrak{o}_1=\mathfrak{o}'\); nun ist aber \([1]>\mathfrak{o}'\), also auch \([1]\mathfrak{o}_1>\mathfrak{o}'\mathfrak{o}_1\), d. h. \(\mathfrak{o}_1>\mathfrak{o}'\), w. z. b. w.

Sind ferner \(\mathfrak{a}'\), \(\mathfrak{b}'\) zwei beliebige Ideale in \(\mathfrak{o}'\), so überzeugt man sich leicht, dass \(\mathfrak{a}'-\mathfrak{b}'\), \(\mathfrak{a}'+\mathfrak{b}'\), \(\mathfrak{a}'\mathfrak{b}'\) ebenfalls Ideale in \(\mathfrak{o}'\) sind, und dass \(\mathfrak{a}'\mathfrak{b}'\) sowohl durch \(\mathfrak{a}'\) als durch \(\mathfrak{b}'\) theilbar ist. Der Kürze wegen beschränke ich mich auf die Betrachtung des Productes. Da \(\mathfrak{o}'\mathfrak{a}'=\mathfrak{a}'\), so ergiebt sich \(\mathfrak{o}'(\mathfrak{a}'\mathfrak{b}')=(\mathfrak{o}'\mathfrak{a}')\mathfrak{b}'=\mathfrak{a}'\mathfrak{b}'\), also besitzt \(\mathfrak{a}'\mathfrak{b}'\) die Eigenschaft II. Da ferner \(\mathfrak{b}'>\mathfrak{o}'\), und \(\mathfrak{o}'\mathfrak{a}'=\mathfrak{a}'\) ist, so folgt \(\mathfrak{a}'\mathfrak{b}'>\mathfrak{a}'\); ebenso ist \(\mathfrak{a}'\mathfrak{b}'\) durch \(\mathfrak{b}'\) theilbar. Da endlich \(\mathfrak{o}'=\mathfrak{a}'+\mathfrak{k}\) ist, so folgt \(\mathfrak{b}'=\mathfrak{o}'\mathfrak{b}'=\mathfrak{a}'\mathfrak{b}'+\mathfrak{k}\mathfrak{b}'\), also \(\mathfrak{o}'=\mathfrak{b}'+\mathfrak{k}=\mathfrak{a}'\mathfrak{b}'+\mathfrak{k}\mathfrak{b}'+\mathfrak{k}\); da nun \(\mathfrak{k}=\mathfrak{k}\mathfrak{o}\), und \(\mathfrak{b}'>\mathfrak{o}\) ist, so folgt \(\mathfrak{k}\mathfrak{b}'+\mathfrak{k}=\mathfrak{k}(\mathfrak{b}'+\mathfrak{o})=\mathfrak{k}\mathfrak{o}=\mathfrak{k}\), also \(\mathfrak{o}'=\mathfrak{a}'\mathfrak{b}'+\mathfrak{k}\), womit auch die Eigenschaft III für \(\mathfrak{a}'\mathfrak{b}'\) dargethan ist.

\Head{\SecMark{O77-s5}{§ 5. Correspondenz zwischen den Idealen in o' und o}§. 5.}
\Head{Correspondenz zwischen den Idealen in \(\mathfrak{o}'\) und \(\mathfrak{o}\).}
Man könnte nun eine Theorie der Ideale in \(\mathfrak{o}'\) aufstellen, welche sowohl in den Sätzen wie in ihren Beweisen eine vollständige Analogie mit der früheren Theorie der Ideale in \(\mathfrak{o}\) darbieten würde. Allein es ist viel bequemer, die neue Theorie auf die alte zurückzuführen. Dies geschieht durch die folgenden Sätze.

1°. \emph{Ist \(\mathfrak{a}'\) ein Ideal in \(\mathfrak{o}'\), so ist \(\mathfrak{o}\mathfrak{a}'\) ein Ideal in \(\mathfrak{o}\), und zwar relatives Primideal zu \(\mathfrak{k}\); zugleich ist \(\mathfrak{a}'\) das kleinste gemeinschaftliche Vielfache, \(\mathfrak{o}\) der grösste gemeinschaftliche \NFolio{O77}{25}Theiler von \(\mathfrak{o}'\) und \(\mathfrak{o}\mathfrak{a}'\), und folglich \(N'(\mathfrak{a}')=N(\mathfrak{o}\mathfrak{a}')\). Ist ferner \(\mathfrak{b}'\) ebenfalls ein Ideal in \(\mathfrak{o}'\), und \(\mathfrak{o}\mathfrak{a}'=\mathfrak{o}\mathfrak{b}'\), so ist \(\mathfrak{a}'=\mathfrak{b}'\).}

\emph{Beweis}. Der Modul \(\mathfrak{o}\mathfrak{a}'\) genügt der Bedingung \(\mathfrak{o}(\mathfrak{o}\mathfrak{a}')=\mathfrak{o}\mathfrak{a}'\), weil \(\mathfrak{o}^2=\mathfrak{o}\) ist, und er ist theilbar durch \(\mathfrak{o}\mathfrak{o}'=\mathfrak{o}\), weil \(\mathfrak{a}'>\mathfrak{o}'\) und \([1]>\mathfrak{o}'>\mathfrak{o}\) ist; also ist \(\mathfrak{o}\mathfrak{a}'\) ein Ideal in \(\mathfrak{o}\). Aus \(\mathfrak{o}'=\mathfrak{a}'+\mathfrak{k}\) folgt durch Multiplication mit \(\mathfrak{o}\) ferner \(\mathfrak{o}=\mathfrak{o}\mathfrak{a}'+\mathfrak{k}\), also sind \(\mathfrak{o}\mathfrak{a}'\) und \(\mathfrak{k}\) relative Primideale. Hieraus ergiebt sich ferner (entweder nach der bekannten Theorie der Ideale in \(\mathfrak{o}\), oder auch unmittelbar), dass ihr kleinstes gemeinschaftliches Vielfaches \(\mathfrak{k}-\mathfrak{o}\mathfrak{a}'=\mathfrak{k}\mathfrak{o}\mathfrak{a}'=\mathfrak{k}\mathfrak{a}'\) ist. Wendet man nun den allgemeinen Satz (\Go{de-O77-s2}{§. 2}, 1°)
\[(\mathfrak{a}+\mathfrak{b})-(\mathfrak{a}+\mathfrak{c})=\mathfrak{a}+(\mathfrak{b}-(\mathfrak{a}+\mathfrak{c}))\]
auf den Fall \(\mathfrak{a}=\mathfrak{a}'\), \(\mathfrak{b}=\mathfrak{k}\), \(\mathfrak{c}=\mathfrak{o}\mathfrak{a}'\) an, so ergiebt sich, weil \(\mathfrak{a}'+\mathfrak{o}\mathfrak{a}'=(\mathfrak{o}'+\mathfrak{o})\mathfrak{a}'=\mathfrak{o}\mathfrak{a}'\) ist,
\[\begin{aligned}\mathfrak{o}'-\mathfrak{o}\mathfrak{a}'&=\mathfrak{a}'+(\mathfrak{k}-\mathfrak{o}\mathfrak{a}')=\mathfrak{a}'+\mathfrak{k}\mathfrak{a}'\\ &=\mathfrak{a}'(\mathfrak{o}'+\mathfrak{k})=\mathfrak{a}'\mathfrak{o}'=\mathfrak{a}'.\end{aligned}\]
Ferner ist
\[\mathfrak{o}'+\mathfrak{o}\mathfrak{a}'=\mathfrak{k}+\mathfrak{a}'+\mathfrak{o}\mathfrak{a}'=\mathfrak{k}+\mathfrak{o}\mathfrak{a}'=\mathfrak{o}.\]
Hieraus ergiebt sich (nach \Go{de-O77-s2}{§. 2}, 2°)
\[(\mathfrak{o}', \mathfrak{o}\mathfrak{a}')=(\mathfrak{o}', \mathfrak{a}')=(\mathfrak{o}, \mathfrak{o}\mathfrak{a}'),\]
also \(N'(\mathfrak{a}')=N(\mathfrak{o}\mathfrak{a}')\). Aus \(\mathfrak{o}\mathfrak{a}'=\mathfrak{o}\mathfrak{b}'\) folgt endlich, weil \(\mathfrak{a}'=\mathfrak{o}'-\mathfrak{o}\mathfrak{a}'\) und \(\mathfrak{b}'=\mathfrak{o}'-\mathfrak{o}\mathfrak{b}'\) ist, auch \(\mathfrak{a}'=\mathfrak{b}'\), w. z. b. w.

2°. \emph{Ist \(\mathfrak{a}\) ein Ideal in \(\mathfrak{o}\), und zwar relatives Primideal zu \(\mathfrak{k}\), so ist das kleinste gemeinschaftliche Vielfache \(\mathfrak{a}'\) von \(\mathfrak{o}'\), \(\mathfrak{a}\) ein Ideal in \(\mathfrak{o}'\), und zugleich ist \(\mathfrak{o}\mathfrak{a}'=\mathfrak{a}\).}

\emph{Beweis}. Zunächst ist \(\mathfrak{o}'\mathfrak{a}'>\mathfrak{o}\mathfrak{a}=\mathfrak{a}\), weil \(\mathfrak{o}'>\mathfrak{o}\), \(\mathfrak{a}'>\mathfrak{a}\) ist; ausserdem ist \(\mathfrak{o}'\mathfrak{a}'>\mathfrak{o}'\), weil \(\mathfrak{a}'>\mathfrak{o}'\) und \(\mathfrak{o}'\mathfrak{o}'=\mathfrak{o}'\) ist; mithin ist \(\mathfrak{o}'\mathfrak{a}'\) ein gemeinschaftliches Vielfaches von \(\mathfrak{o}'\), \(\mathfrak{a}\) und folglich auch theilbar durch \(\mathfrak{a}'\), d. h. \(\mathfrak{a}'\) genügt der Bedingung II. Nach einem für drei beliebige Moduln \(\mathfrak{a}\), \(\mathfrak{k}\), \(\mathfrak{o}'\) geltenden Satze (\Go{de-O77-s2}{§. 2}, 1°) ist ferner
\[(\mathfrak{o}'-\mathfrak{a})+(\mathfrak{o}'-\mathfrak{k})=\mathfrak{o}'-(\mathfrak{a}+(\mathfrak{o}'-\mathfrak{k})),\]
und da in unserem Falle \(\mathfrak{o}'-\mathfrak{a}=\mathfrak{a}'\), \(\mathfrak{o}'-\mathfrak{k}=\mathfrak{k}\), \(\mathfrak{a}+\mathfrak{k}=\mathfrak{o}\), \(\mathfrak{o}'-\mathfrak{o}=\mathfrak{o}'\) ist, so ergiebt sich \(\mathfrak{a}'+\mathfrak{k}=\mathfrak{o}'\), also genügt \(\mathfrak{a}'\) auch der Bedingung III und ist folglich ein Ideal in \(\mathfrak{o}'\). Hieraus folgt (nach dem Satze 1°), dass \(\mathfrak{o}\mathfrak{a}'\) ein Ideal in \(\mathfrak{o}\), und dass zugleich \(\mathfrak{o}=\mathfrak{o}\mathfrak{a}'+\mathfrak{k}\), also auch \(\mathfrak{a}=\mathfrak{o}\mathfrak{a}'\mathfrak{a}+\mathfrak{k}\mathfrak{a}\) ist; da nun \(\mathfrak{a}\), \(\mathfrak{k}\) Ideale in \(\mathfrak{o}\) sind, so \NFolio{O77}{26}ist \(\mathfrak{k}\mathfrak{a}>\mathfrak{k}>\mathfrak{o}'\) und \(\mathfrak{k}\mathfrak{a}>\mathfrak{a}\), also muss \(\mathfrak{k}\mathfrak{a}\), als gemeinschaftliches Vielfaches von \(\mathfrak{o}'\), \(\mathfrak{a}\), durch \(\mathfrak{a}'\) und folglich auch durch \(\mathfrak{o}\mathfrak{a}'\) theilbar sein; da nun auch \(\mathfrak{o}\mathfrak{a}'\mathfrak{a}\) durch \(\mathfrak{o}\mathfrak{a}'\) theilbar, also \(\mathfrak{o}\mathfrak{a}'\) ein gemeinschaftlicher Theiler von \(\mathfrak{k}\mathfrak{a}\) und \(\mathfrak{o}\mathfrak{a}'\mathfrak{a}\) ist, so folgt, dass \(\mathfrak{a}\) als grösster gemeinschaftlicher Theiler von \(\mathfrak{o}\mathfrak{a}'\mathfrak{a}\) und \(\mathfrak{k}\mathfrak{a}\) gewiss durch \(\mathfrak{o}\mathfrak{a}'\) theilbar ist; umgekehrt ist aber auch \(\mathfrak{o}\mathfrak{a}'>\mathfrak{a}\), weil \(\mathfrak{a}'>\mathfrak{a}\) und \(\mathfrak{o}\mathfrak{a}=\mathfrak{a}\) ist; mithin ist \(\mathfrak{o}\mathfrak{a}'=\mathfrak{a}\), w. z. b. w.

Durch diese beiden Sätze ist eine eindeutige, gegenseitige Correspondenz zwischen allen Idealen \(\mathfrak{a}'\) in \(\mathfrak{o}'\) und allen denjenigen Idealen \(\mathfrak{a}\) in \(\mathfrak{o}\) begründet, welche relative Primideale zum Führer \(\mathfrak{k}\) der Ordnung \(\mathfrak{o}'\) sind; die Correspondenz zwischen \(\mathfrak{a}\) und \(\mathfrak{a}'\) besteht darin, dass gleichzeitig \(\mathfrak{a}=\mathfrak{o}\mathfrak{a}'\), und \(\mathfrak{a}'=\mathfrak{o}'-\mathfrak{a}\) ist. Offenbar entsprechen sich auf diese Weise die beiden Ideale \(\mathfrak{o}\) und \(\mathfrak{o}'\).

Es ist schon oben (\Go{de-O77-s4}{§. 4}) bewiesen, dass jedes Product \(\mathfrak{a}'\mathfrak{b}'\) aus zwei Idealen \(\mathfrak{a}'\), \(\mathfrak{b}'\) in \(\mathfrak{o}'\) wieder ein Ideal \(\mathfrak{c}'\) in \(\mathfrak{o}'\) und zwar durch \(\mathfrak{a}'\) und durch \(\mathfrak{b}'\) theilbar ist; da nun \(\mathfrak{o}^2=\mathfrak{o}\) ist, so ist gleichzeitig \(\mathfrak{o}\mathfrak{a}'\cdot\mathfrak{o}\mathfrak{b}'=\mathfrak{o}\mathfrak{a}'\mathfrak{b}'=\mathfrak{o}\mathfrak{c}'\), also (nach \Go{de-O77-s1}{§. 1}, 9°) \(N(\mathfrak{o}\mathfrak{a}'\mathfrak{b}')=N(\mathfrak{o}\mathfrak{a}')N(\mathfrak{o}\mathfrak{b}')\) und folglich auch
\[N'(\mathfrak{a}'\mathfrak{b}')=N'(\mathfrak{a}')N'(\mathfrak{b}').\]
Umgekehrt: wenn \(\mathfrak{a}'\), \(\mathfrak{c}'\) Ideale in \(\mathfrak{o}'\) sind, und wenn \(\mathfrak{c}'\) durch \(\mathfrak{a}'\) theilbar ist, so ist auch \(\mathfrak{o}\mathfrak{c}'>\mathfrak{o}\mathfrak{a}'\), und folglich (\Go{de-O77-s1}{§. 1}, 10°) giebt es ein und nur ein Ideal \(\mathfrak{b}\) in \(\mathfrak{o}\), für welches \(\mathfrak{o}\mathfrak{c}'=\mathfrak{o}\mathfrak{a}'\mathfrak{b}\) wird; da nun \(\mathfrak{o}\mathfrak{c}'\), also auch \(\mathfrak{b}\), relatives Primideal zu \(\mathfrak{k}\) ist, so giebt es (nach 2°) ein und nur ein Ideal \(\mathfrak{b}'\) in \(\mathfrak{o}'\), für welches \(\mathfrak{o}\mathfrak{b}'=\mathfrak{b}\) wird; es ist daher \(\mathfrak{o}\mathfrak{c}'=\mathfrak{o}\mathfrak{a}'\cdot\mathfrak{o}\mathfrak{b}'=\mathfrak{o}(\mathfrak{a}'\mathfrak{b}')\), woraus (nach 1°) \(\mathfrak{c}'=\mathfrak{a}'\mathfrak{b}'\) folgt; wäre nun zugleich \(\mathfrak{c}'=\mathfrak{a}'\mathfrak{d}'\) und \(\mathfrak{d}'\) ebenfalls ein Ideal in \(\mathfrak{o}'\), so würde \(\mathfrak{o}\mathfrak{c}'=\mathfrak{o}\mathfrak{a}'\cdot\mathfrak{o}\mathfrak{d}'=\mathfrak{o}\mathfrak{a}'\cdot\mathfrak{o}\mathfrak{b}'\), und hieraus (nach \Go{de-O77-s1}{§. 1}, 10°) \(\mathfrak{o}\mathfrak{d}'=\mathfrak{o}\mathfrak{b}'\), also auch \(\mathfrak{d}'=\mathfrak{b}'\) folgen. Hiermit ist folgender Satz bewiesen:

3°. \emph{Ist das Ideal \(\mathfrak{c}'\) in \(\mathfrak{o}'\) theilbar durch das Ideal \(\mathfrak{a}'\) in \(\mathfrak{o}'\), so giebt es ein und nur ein Ideal \(\mathfrak{b}'\) in \(\mathfrak{o}'\) von der Art, dass \(\mathfrak{a}'\mathfrak{b}'=\mathfrak{c}'\) wird; ausserdem ist immer \(N'(\mathfrak{a}'\mathfrak{b}')=N'(\mathfrak{a}')N'(\mathfrak{b}')\).}

Aus allem Diesen ergiebt sich ohne Weiteres, dass die Gesetze der Theilbarkeit der Ideale in \(\mathfrak{o}'\) und ihrer Multiplication gänzlich mit den Gesetzen der Theilbarkeit derjenigen Ideale in \(\mathfrak{o}\), welche relative Primideale zu \(\mathfrak{k}\) sind, übereinstimmen und durch die genannte Correspondenz aus den letzteren unmittelbar entnommen werden.

\NFolio{O77}{27}\Head{\SecMark{O77-s6}{§ 6. Hauptideale und Ideal-Classen in o'}§. 6.}
\Head{Hauptideale und Ideal-Classen in \(\mathfrak{o}'\).}
Zwei Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) des Körpers \(\Omega\), d. h. endliche Moduln, deren Basen zugleich Basen des Körpers sind (\Go{de-O77-s3}{§. 3}), sollen \emph{äquivalent} heissen, wenn es eine Zahl \(\mu\) von der Beschaffenheit giebt, dass \(\mathfrak{a}\mu=\mathfrak{b}\), und folglich, da \(\mu\) nicht verschwinden kann, auch \(\mathfrak{b}\mu^{-1}=\mathfrak{a}\) wird. Offenbar muss \(\mu\) eine Zahl des Körpers \(\Omega\) sein, und wir wollen dem vorstehenden Begriffe der \emph{Aequivalenz} noch die Beschränkung hinzufügen, dass \(\mathfrak{a}\), \(\mathfrak{b}\) nur dann äquivalent heissen sollen, wenn eine Zahl \(\mu\) von der genannten Beschaffenheit existirt, deren \emph{Norm} zugleich \emph{positiv} ist; wenn aber der Bedingung \(\mathfrak{a}\mu=\mathfrak{b}\) nur durch solche Zahlen \(\mu\) genügt werden kann, deren Normen \emph{negativ} sind, so können \(\mathfrak{a}\), \(\mathfrak{b}\) \emph{halb-äquivalent} genannt werden. Sind zwei Moduln \(\mathfrak{b}\), \(\mathfrak{c}\) mit einem dritten \(\mathfrak{a}\) äquivalent, so sind \(\mathfrak{b}\), \(\mathfrak{c}\) offenbar auch mit einander äquivalent. Man kann daher die Moduln des Körpers \(\Omega\) in \emph{Modul-Classen} eintheilen, deren jede aus allen den Moduln besteht, welche mit einem bestimmten Modul, dem \emph{Repräsentanten} der Classe, äquivalent sind. Alle Moduln einer Classe besitzen dieselbe Ordnung \(\mathfrak{o}'\), welche die \emph{Ordnung der Classe} heissen soll; denn wenn \(\mathfrak{a}\mu=\mathfrak{b}\), und \(\omega'\) irgend eine Zahl ist, für welche \(\mathfrak{a}\omega'>\mathfrak{a}\) wird, so folgt durch Multiplication mit \(\mu\) oder \([\mu]\), dass auch \(\mathfrak{b}\omega'>\mathfrak{b}\) ist, und umgekehrt ergiebt sich hieraus wieder \(\mathfrak{a}\omega'>\mathfrak{a}\). Durchläuft \(\mathfrak{a}\) alle Moduln einer Classe \(A\), ebenso \(\mathfrak{b}\) alle Moduln einer Classe \(B\), so gehören offenbar alle Producte \(\mathfrak{a}\mathfrak{b}\) einer und derselben Classe an, welche die aus \(A\), \(B\) \emph{zusammengesetzte} Classe oder das \emph{Product aus \(A\), \(B\)} heissen und mit \(AB\) bezeichnet werden soll.

Wir beschränken uns aber hier auf die Betrachtung der \emph{Ideale} und verstehen unter einer \emph{Ideal-Classe} der Ordnung \(\mathfrak{o}'\) den Inbegriff \(A'\) aller Ideale in \(\mathfrak{o}'\), welche mit einem bestimmten Ideal \(\mathfrak{a}'\) in \(\mathfrak{o}'\) äquivalent sind. Jedes mit \(\mathfrak{o}'\) selbst äquivalente Ideal soll ein \emph{Hauptideal in} \(\mathfrak{o}'\), und der Inbegriff aller dieser Hauptideale soll die \emph{Hauptclasse in} \(\mathfrak{o}'\) heissen und mit \(O'\) bezeichnet werden. Ein solches Hauptideal ist daher von der Form \(\mathfrak{o}'\mu\), wo \(\mu\) in \(\mathfrak{o}'\) enthalten ist, weil \(\mathfrak{o}'\mu\) durch \(\mathfrak{o}'\) theilbar sein muss; ausserdem muss das zugehörige Ideal \(\mathfrak{o}\mathfrak{o}'\mu=\mathfrak{o}\mu\) relatives Primideal zu \(\mathfrak{k}\), d. h. \(\mu\) muss relative Primzahl zu \(\mathfrak{k}\) sein (D. \Go{de-V71-s163}{§. 163}, 7.). Umgekehrt, ist die in \(\mathfrak{o}'\) enthaltene Zahl \(\mu\) relative Primzahl zu \(\mathfrak{k}\), und ist \(N(\mu)>0\), so ist \(\mathfrak{o}'\mu\) offenbar \NFolio{O77}{28}ein Hauptideal in \(\mathfrak{o}'\). Nun besteht folgender Satz, von welchem wichtige Anwendungen zu machen sind:

1°. \emph{Ist \(\mathfrak{a}'\) ein Ideal in \(\mathfrak{o}'\), und \(\mathfrak{n}'\) ein durch \(\mathfrak{o}'\) theilbarer Modul, welcher der Bedingung \(\mathfrak{o}'\mathfrak{n}'=\mathfrak{n}'\) genügt, so giebt es immer ein Ideal \(\mathfrak{b}'\) in \(\mathfrak{o}'\) von der Art, dass \(\mathfrak{a}'\mathfrak{b}'\) ein Hauptideal in \(\mathfrak{o}'\), und \(\mathfrak{b}'+\mathfrak{n}'=\mathfrak{o}'\) wird.}

\emph{Beweis}. Der Modul \(\mathfrak{o}\mathfrak{n}'\) ist ein Ideal in \(\mathfrak{o}\), weil er durch \(\mathfrak{o}\) theilbar ist und der Bedingung \(\mathfrak{o}(\mathfrak{o}\mathfrak{n}')=\mathfrak{o}\mathfrak{n}'\) genügt. Man zerlege nun \(\mathfrak{o}\mathfrak{n}'\) in seine sämmtlichen Primideal-Factoren (\Go{de-O77-s1}{§. 1}, 12°) und bezeichne mit \(\mathfrak{k}_1\) das Product aller derjenigen dieser Primideale, welche in \(\mathfrak{k}\) aufgehen, mit \(\mathfrak{n}_1\) das Product aller übrigen, so dass \(\mathfrak{o}\mathfrak{n}'=\mathfrak{k}_1\mathfrak{n}_1\) wird. Nun giebt es (\Go{de-O77-s1}{§. 1}, 14° oder D. \Go{de-V71-s163}{§. 163}, 7.) immer ein Ideal \(\mathfrak{m}_1\) in \(\mathfrak{o}\) von der Art, dass \(\mathfrak{o}\mathfrak{a}'\mathfrak{m}_1=\mathfrak{a}'\mathfrak{m}_1=\mathfrak{o}\alpha\), d. h. ein Hauptideal in \(\mathfrak{o}\), und dass zugleich \(\mathfrak{m}_1+\mathfrak{n}_1=\mathfrak{o}\), also \(\mathfrak{o}\alpha+\mathfrak{a}'\mathfrak{n}_1=\mathfrak{o}\mathfrak{a}'\) wird. Da ferner \(\mathfrak{a}'\) ein Ideal in \(\mathfrak{o}'\), also \(\mathfrak{o}\mathfrak{a}'\) relatives Primideal zu \(\mathfrak{k}\) ist, so sind auch \(\mathfrak{o}\mathfrak{a}'\mathfrak{n}_1=\mathfrak{a}'\mathfrak{n}_1\) und \(\mathfrak{k}\mathfrak{k}_1\) relative Primideale, und folglich (\Go{de-O77-s2}{§. 2}, 2° oder D. \Go{de-V71-s163}{§. 163}, 7.) giebt es Zahlen \(\mu\), welche den beiden gleichzeitigen Congruenzen
\[\mu\equiv\alpha\Mod{\mathfrak{a}'\mathfrak{n}_1},\quad \mu\equiv 1\Mod{\mathfrak{k}\mathfrak{k}_1}\]
genügen; diese Zahlen \(\mu\) bilden eine bestimmte Zahl-Classe in Bezug auf den Modul \(\mathfrak{a}'\mathfrak{n}_1\mathfrak{k}\mathfrak{k}_1=\mathfrak{k}\mathfrak{a}'\mathfrak{n}'\), und man kann, wie unten nachträglich bewiesen werden soll, die Zahl \(\mu\) zugleich so wählen, dass \(N(\mu)>0\) wird. Aus der zweiten der beiden vorstehenden Congruenzen folgt nun, dass \(\mu\) relative Primzahl zu \(\mathfrak{k}\mathfrak{k}_1\) und folglich auch zu \(\mathfrak{k}\) ist; da ferner \(\mathfrak{k}\mathfrak{k}_1>\mathfrak{k}>\mathfrak{o}'\), und da die Zahl \(1\) in der Ordnung \(\mathfrak{o}'\) enthalten ist, so ist zufolge der zweiten Congruenz auch \(\mu\) in \(\mathfrak{o}'\) enthalten, und folglich ist \(\mathfrak{o}'\mu\) ein Hauptideal in \(\mathfrak{o}'\). Aus der ersten Congruenz folgt ferner mit Rücksicht auf \(\mathfrak{o}\alpha+\mathfrak{a}'\mathfrak{n}_1=\mathfrak{o}\mathfrak{a}'\), dass auch \(\mathfrak{o}\mu+\mathfrak{a}'\mathfrak{n}_1=\mathfrak{o}\mathfrak{a}'\), und folglich \(\mathfrak{o}\mu=\mathfrak{o}\mathfrak{a}'\mathfrak{b}=\mathfrak{a}'\mathfrak{b}\) ist, wo \(\mathfrak{b}\) ein Ideal in \(\mathfrak{o}\), und zwar relatives Primideal zu \(\mathfrak{n}_1\) ist. Da ferner \(\mathfrak{o}\mu\), und folglich auch \(\mathfrak{b}\) relatives Primideal zu \(\mathfrak{k}\mathfrak{k}_1\) ist, so ist \(\mathfrak{b}\) auch relatives Primideal zu \(\mathfrak{k}\mathfrak{k}_1\mathfrak{n}_1=\mathfrak{k}\mathfrak{n}'\), also \(\mathfrak{b}+\mathfrak{k}\mathfrak{n}'=\mathfrak{o}\). Bedeutet ferner \(\mathfrak{b}'\) das dem Ideale \(\mathfrak{b}\) entsprechende Ideal in \(\mathfrak{o}'\) (\Go{de-O77-s5}{§. 5}), so ist \(\mathfrak{b}=\mathfrak{o}\mathfrak{b}'\), und aus \(\mathfrak{o}\mu=\mathfrak{a}'\mathfrak{b}\), d. h. aus \(\mathfrak{o}(\mathfrak{o}'\mu)=\mathfrak{o}(\mathfrak{a}'\mathfrak{b}')\) folgt \(\mathfrak{o}'\mu=\mathfrak{a}'\mathfrak{b}'\). Nun ist \(\mathfrak{k}>\mathfrak{o}'\) und nach Voraussetzung \(\mathfrak{o}'\mathfrak{n}'=\mathfrak{n}'\), folglich \(\mathfrak{k}\mathfrak{n}'>\mathfrak{n}'\), und da ebenfalls \(\mathfrak{n}'>\mathfrak{o}'\) vorausgesetzt ist, so folgt \(\mathfrak{k}\mathfrak{n}'>\mathfrak{o}'\), also \(\mathfrak{o}'-\mathfrak{k}\mathfrak{n}'=\mathfrak{k}\mathfrak{n}'\); wendet man daher den allgemeinen Satz (\Go{de-O77-s2}{§. 2}, 1°)
\[(\mathfrak{a}-\mathfrak{b})+(\mathfrak{a}-\mathfrak{c})=\mathfrak{a}-(\mathfrak{b}+(\mathfrak{a}-\mathfrak{c}))\] \NFolio{O77}{29}auf den Fall \(\mathfrak{a}=\mathfrak{o}'\), \(\mathfrak{c}=\mathfrak{k}\mathfrak{n}'\) an und berücksichtigt ausserdem, dass \(\mathfrak{o}'-\mathfrak{b}=\mathfrak{b}'\), und \(\mathfrak{b}+\mathfrak{k}\mathfrak{n}'=\mathfrak{o}\) ist, so folgt \(\mathfrak{b}'+\mathfrak{k}\mathfrak{n}'=\mathfrak{o}'-\mathfrak{o}=\mathfrak{o}'\), woraus mit Rücksicht auf \(\mathfrak{k}\mathfrak{n}'>\mathfrak{n}'>\mathfrak{o}'\) sich endlich auch \(\mathfrak{b}'+\mathfrak{n}'=\mathfrak{o}'\) ergiebt, w. z. b. w.

Es ist nun noch der oben vorläufig übergangene Beweis nachzuholen, dass man \(\mu\) so wählen kann, dass \(N(\mu)\) \emph{positiv} wird. Dies geschieht offenbar durch den Beweis des folgenden allgemeineren Satzes:

2°. \emph{Ist \(\mathfrak{m}\) ein Modul des Körpers \(\Omega\), und \(\mu_0\) eine bestimmte Zahl dieses Körpers, so giebt es unter den Zahlen \(\mu\), welche \(\equiv\mu_0\Mod{\mathfrak{m}}\) sind, unendlich viele, die eine positive Norm haben.}

\emph{Beweis.} Dieser Satz ist selbstverständlich, sobald die sämmtlichen Wurzeln der Gleichung \(f(\theta)=0\), aus welcher der Körper \(\Omega\) abgeleitet ist, imaginär, und folglich die \(n\) Factoren von \(N(\mu)=\mu'\mu''\cdots\mu^{(n)}\) aus \({}^1/_2n\) Paaren von zwei Zahlen \(a+bi\), \(a-bi\) bestehen; und wenn die Gleichung eine oder mehrere reelle Wurzeln hat, so braucht man offenbar nur die diesen Wurzeln entsprechenden Factoren von \(N(\mu)\) zu betrachten, weil das Product der übrigen gewiss positiv ist. Da nun nach Voraussetzung die Basiszahlen des endlichen Moduls \(\mathfrak{m}\) zugleich eine Basis des Körpers \(\Omega\) bilden, so kann die dem Körper angehörende Zahl \(1\) durch Multiplication mit einer positiven rationalen Zahl \(m\) in eine Zahl \(m\) des Moduls \(\mathfrak{m}\) verwandelt werden, und wenn \(h\) eine beliebige ganze rationale Zahl bedeutet, so wird \(hm\equiv 0\Mod{\mathfrak{m}}\), und folglich \(\mu=\mu_0+hm\equiv\mu_0\Mod{\mathfrak{m}}\). Offenbar kann man nun die ganze rationale Zahl \(h\) positiv und so gross wählen, dass diejenigen Factoren
\[\mu'=\mu_0'+hm, \mu''=\mu_0''+hm\cdots\mu^{(n)}=\mu_0^{(n)}+hm,\]
welche den reellen Wurzeln der Gleichung \(f(\theta)=0\) entsprechen, sämmtlich positiv ausfallen, womit der Satz bewiesen ist.

\Head{\SecMark{O77-s7}{§ 7. Composition der Ideal-Classen}§. 7.}
\Head{Composition der Ideal-Classen.}
Sind \(\mathfrak{o}'\), \(\mathfrak{o}''\) zwei beliebige Ordnungen des Körpers \(\Omega\), und \(\mathfrak{k}'\), \(\mathfrak{k}''\) ihre Führer, so ist offenbar ihr Product \(\mathfrak{o}'''=\mathfrak{o}'\mathfrak{o}''\) ebenfalls eine Ordnung (\Go{de-O77-s3}{§. 3}), und da \(\mathfrak{o}'''\) ein gemeinschaftlicher Theiler von \(\mathfrak{o}'\), \(\mathfrak{o}''\) ist, so muss der Führer \(\mathfrak{k}'''\) der Ordnung \(\mathfrak{o}'''\) auch ein gemeinschaftlicher Theiler von \(\mathfrak{k}'\), \(\mathfrak{k}''\) sein. Ist nun \(\mathfrak{a}'\) ein beliebiges \NFolio{O77}{30}Ideal in \(\mathfrak{o}'\), ebenso \(\mathfrak{b}''\) ein beliebiges Ideal in \(\mathfrak{o}''\), so wird \(\mathfrak{a}'\mathfrak{b}''=\mathfrak{c}'''\) ein Ideal in \(\mathfrak{o}'''\); denn aus \(\mathfrak{o}'\mathfrak{a}'=\mathfrak{a}'\), \(\mathfrak{o}''\mathfrak{b}''=\mathfrak{b}''\) folgt \(\mathfrak{o}'''\mathfrak{c}'''=\mathfrak{o}'\mathfrak{o}''\mathfrak{a}'\mathfrak{b}''=\mathfrak{a}'\mathfrak{b}''=\mathfrak{c}'''\); aus \(\mathfrak{a}'+\mathfrak{k}'=\mathfrak{o}'\), \(\mathfrak{b}''+\mathfrak{k}''=\mathfrak{o}''\) ergiebt sich ferner durch Multiplication
\[\mathfrak{a}'\mathfrak{b}''+\mathfrak{a}'\mathfrak{k}''+\mathfrak{k}'\mathfrak{b}''+\mathfrak{k}'\mathfrak{k}''=\mathfrak{o}'''\]
und hieraus, weil jedes der Ideale \(\mathfrak{a}'\mathfrak{k}''\), \(\mathfrak{k}'\mathfrak{b}''\), \(\mathfrak{k}'\mathfrak{k}''\) durch \(\mathfrak{k}'''\), und \(\mathfrak{k}'''\) durch \(\mathfrak{o}'''\) theilbar ist, \(\mathfrak{a}'\mathfrak{b}''+\mathfrak{k}'''=\mathfrak{o}'''\); also besitzt der Modul \(\mathfrak{a}'\mathfrak{b}''\) die charakteristischen Eigenschaften eines Ideals in \(\mathfrak{o}'''\) (\Go{de-O77-s4}{§. 4}), und da allgemein bewiesen ist, dass die Ordnung eines Ideals in \(\mathfrak{o}'\) identisch mit \(\mathfrak{o}'\) ist, so ergiebt sich, dass die Ordnung eines Productes von Idealen gleich dem Producte aus den Ordnungen der Factoren ist\Fn{Wenn, wie es bei den quadratischen Körpern der Fall ist, jede Modul-Classe auch Ideale enthält, so gilt der obige Satz auch für Producte aus \emph{Moduln;} aber schon bei cubischen Körpern giebt es Moduln, welche keinem Ideale äquivalent sind, und der obige Satz darf nicht mehr auf alle Producte von Moduln übertragen werden. Auf diese wichtige Frage werde ich bei einer anderen Gelegenheit zurückkommen.}.

Ist \(\mathfrak{a}'\) ein Repräsentant der Ideal-Classe \(A'\) in \(\mathfrak{o}'\), und \(\mathfrak{b}''\) ein Repräsentant der Ideal-Classe \(B''\) in \(\mathfrak{o}''\), so ist jedes Product von zwei beliebigen Idealen in \(A'\), \(B''\) von der Form \(\mathfrak{a}'\mu\cdot\mathfrak{b}''\nu=\mathfrak{a}'\mathfrak{b}''(\mu\nu)\), also ein mit \(\mathfrak{a}'\mathfrak{b}''\) äquivalentes Ideal; alle diese Producte gehören daher einer und derselben Ideal-Classe in \(\mathfrak{o}'''\) an, welche (wie bei den Moduln) die aus \(A'\), \(B''\) \emph{zusammengesetzte} Classe oder das \emph{Product} aus \(A'\), \(B''\) heissen und mit \(A'B''\) bezeichnet werden soll. Bedeuten \(A\), \(B\), \(C\) beliebige Ideal-Classen beliebiger Ordnungen, so ist offenbar \(AB=BA\), \((AB)C=A(BC)\).

Von dieser allgemeinsten Composition der Ideal-Classen aller Ordnungen kehren wir zurück zu der Betrachtung der Ideal-Classen einer einzigen Ordnung \(\mathfrak{o}'\); jedes Product von solchen Classen gehört derselben Ordnung \(\mathfrak{o}'\) an, weil \(\mathfrak{o}'^2=\mathfrak{o}'\) ist. Da das Product \(\mathfrak{o}'\mu\cdot\mathfrak{a}'=\mu\mathfrak{a}'\) aus einem Hauptideal \(\mathfrak{o}'\mu\) und einem beliebigen Ideal \(\mathfrak{a}'\) mit diesem letzteren äquivalent ist, so folgt \(O'A'=A'\), wo \(A'\) eine beliebige Idealclasse in \(\mathfrak{o}'\), und \(O'\) die Hauptclasse in \(\mathfrak{o}'\) bedeutet. Da ferner, wenn \(\mathfrak{a}'\) ein beliebiger Repräsentant der Ideal-Classe \(A'\) in \(\mathfrak{o}'\) ist, immer ein solches Ideal \(\mathfrak{b}'\) in \(\mathfrak{o}'\) existirt, dass \(\mathfrak{a}'\mathfrak{b}'\) ein Hauptideal in \(\mathfrak{o}'\) wird, so giebt es eine Ideal-Classe \(B'\) in \(\mathfrak{o}'\) von der Art, dass \(A'B'=O'\) wird; und zwar giebt es nur eine einzige solche Classe \(B'\); denn wenn \(C'\) ebenfalls eine Ideal-Classe in \(\mathfrak{o}'\), und wenn \(AC'=O'\)\Sic{d082} ist, so folgt \(A'B'C'=O'B'=O'C'=B'=C'\). Diese Classe \(B'\) soll die zu \(A'\) gehörende \emph{entgegengesetzte}, oder die \emph{reciproke}, oder \emph{inverse} Classe heissen und durch \(A'^{-1}\) bezeichnet werden; offenbar ist \(A'\) zugleich die inverse Classe von \(A'^{-1}\). Sind \NFolio{O77}{31}nun \(A'\), \(B'\), \(C'\) beliebige Ideal-Classen derselben Ordnung \(\mathfrak{o}'\), so folgt aus \(A'B'=A'C'\) durch Multiplication mit \(A'^{-1}\) stets \(B'=C'\)\Fn{Dieser Satz verliert, wie man leicht sieht, seine allgemeine Gültigkeit, wenn die Classen \(A'\), \(B'\), \(C'\) nicht derselben Ordnung angehören.}. Sind ferner \(A'\), \(B'\) beliebige Ideal-Classen derselben Ordnung \(\mathfrak{o}'\), so giebt es immer eine und nur eine Ideal-Classe \(C'=A'^{-1}B'\) der Ordnung \(\mathfrak{o}'\), welche der Bedingung \(A'C'=B'\) genügt.

\Head{\SecMark{O77-s8}{§ 8. Correspondenz zwischen den Ideal-Classen in o und o'}§. 8.}
\Head{Correspondenz zwischen den Ideal-Classen in \(\mathfrak{o}\) und \(\mathfrak{o}'\).}
Ist \(\mathfrak{o}\) wieder die aus allen ganzen Zahlen des Körpers \(\Omega\) bestehende Ordnung, \(O\) die Classe der Hauptideale in \(\mathfrak{o}\), und \(\mathfrak{o}'\) eine beliebige Ordnung, so wird durch jede bestimmte Ideal-Classe \(A'\) der Ordnung \(\mathfrak{o}'\) eine bestimmte Ideal-Classe \(OA'=A\) der Ordnung \(\mathfrak{o}\mathfrak{o}'=\mathfrak{o}\) erzeugt, z. B. \(O\) selbst durch die Hauptclasse \(O'\) der Ordnung \(\mathfrak{o}'\). Umgekehrt, ist \(A\) eine Ideal-Classe der Ordnung \(\mathfrak{o}\), so giebt es in ihr immer einen Repräsentanten \(\mathfrak{a}\), der relatives Primideal zum Führer \(\mathfrak{k}\) der Ordnung \(\mathfrak{o}'\) ist (denn nach \Go{de-O77-s1}{§. 1}, 14° oder \Go{de-O77-s6}{§. 6} oder D. \Go{de-V71-s163}{§. 163}, 7. kann jedes Ideal der inversen Classe \(A^{-1}\) durch Multiplication mit einem solchen Ideal \(\mathfrak{a}\) in ein Hauptideal verwandelt werden, und dies muss folglich in \(A\) enthalten sein); dann ist \(\mathfrak{a}'=\mathfrak{o}'-\mathfrak{a}\) das correspondirende Ideal in \(\mathfrak{o}'\), und \(\mathfrak{o}\mathfrak{a}'=\mathfrak{a}\) (\Go{de-O77-s5}{§. 5}, 2°), und wenn \(A'\) die Ideal-Classe in \(\mathfrak{o}'\) ist, welcher \(\mathfrak{a}'\) angehört, so ist \(OA'=A\); also wird jede Ideal-Classe \(A\) der Ordnung \(\mathfrak{o}\) durch \emph{mindestens} eine Ideal-Classe \(A'\) der Ordnung \(\mathfrak{o}'\) auf diese Weise erzeugt. Wir suchen nun zunächst \emph{alle} Ideal-Classen \(B'\) der Ordnung \(\mathfrak{o}'\), welche dieselbe Classe \(A\) hervorbringen, so dass \(OB'=OA'\) wird; hieraus folgt aber \(OB'A'^{-1}=OO'\), also, wenn
\[B'A'^{-1}=M', B'=M'A'\]
gesetzt wird,
\[OM'=O.\]
Umgekehrt, wenn \(M'\) eine der vorstehenden Bedingung genügende Ideal-Classe der Ordnung \(\mathfrak{o}'\), und wenn \(B'=M'A'\) ist, so ist auch wirklich \(OB'=OA'\).

Der Complex \(\mathfrak{M}'\) aller dieser Ideal-Classen \(M'\), unter denen sich auch \(O'\) und jede inverse Classe \(M'^{-1}\) befindet, besitzt den Charakter einer \emph{Gruppe}, insofern \NFolio{O77}{32}das Product von je zwei solchen Classen \(M'\) offenbar wieder demselben Complex \(\mathfrak{M}'\) angehört. In den folgenden Paragraphen wird gezeigt werden, dass die Anzahl dieser Classen \(M'\) eine endliche ist; wir wollen dieselbe mit \(m\) bezeichnen und zunächst ihre Bedeutung für das Problem nachweisen, welches den Hauptgegenstand dieser Abhandlung bildet. Ist \(A'\) eine bestimmte Ideal-Classe in \(\mathfrak{o}'\), und durchläuft \(M'\) alle \(m\) Classen der Gruppe \(\mathfrak{M}'\), so bilden die sämmtlichen Producte \(M'A'\) einen Complex von Classen der Ordnung \(\mathfrak{o}'\), der mit \(\mathfrak{M}'A'\) bezeichnet werden mag; da aus \(M_1'A'=M_2'A'\) auch \(M_1'=M_2'\) folgt (\Go{de-O77-s7}{§. 7}), so besteht ein solcher Complex \(\mathfrak{M}'A'\) aus \(m\) verschiedenen Classen. Enthalten ferner zwei solche Complexe \(\mathfrak{M}'A'\), \(\mathfrak{M}'B'\) eine und dieselbe Classe \(M_1'A'=M_2'B'\), so ist \(B'=M_2'^{-1}M_1'A'=M_3'A'\), wo \(M_3'=M_2'^{-1}M_1'\) ebenfalls in \(\mathfrak{M}'\) enthalten ist, und hieraus folgt offenbar, dass die sämmtlichen \(m\) Classen des Complexes \(\mathfrak{M}'B'\) mit denen von \(\mathfrak{M}'A'\) vollständig übereinstimmen. Man kann daher alle Ideal-Classen der Ordnung \(\mathfrak{o}'\) in lauter verschiedene solche Complexe von der Form \(\mathfrak{M}'A'\), \(\mathfrak{M}'B'\cdots\) eintheilen. Nun ist oben gezeigt, dass jede bestimmte Ideal-Classe \(A\) der Ordnung \(\mathfrak{o}\) in der angegebenen Weise durch die sämmtlichen \(m\) Classen eines bestimmten solchen Complexes \(\mathfrak{M}'A'\), und durch keine andere Classe der Ordnung \(\mathfrak{o}'\) erzeugt wird, und dass umgekehrt alle \(m\) Classen eines solchen Complexes durch Multiplication mit \(O\) eine und nur eine Classe \(A\) der Ordnung \(\mathfrak{o}\) erzeugen. Mithin ist die Anzahl aller dieser Complexe identisch mit der Anzahl \(h\) der verschiedenen Ideal-Classen der Ordnung \(\mathfrak{o}\), deren Endlichkeit schon bewiesen ist (D. \Go{de-V71-s164}{§. 164}, 2°), und zugleich ergiebt sich, dass
\[h'=mh\]
die Anzahl aller verschiedenen Ideal-Classen der Ordnung \(\mathfrak{o}'\) ist.

\Head{\SecMark{O77-s9}{§ 9. Bestimmung des Verhältnisses m der Classen-Anzahlen h' und h}§. 9.}
\Head{Bestimmung des Verhältnisses \(m\) der Classen-Anzahlen \(h'\) und \(h\).}
Es sei \(M'\) eine bestimmte Classe der Gruppe \(\mathfrak{M}'\), und \(\mathfrak{m}'\) ein bestimmter Repräsentant von \(M'\). Da \(OM'=O\) ist, so ist \(\mathfrak{o}\mathfrak{m}'\) ein Hauptideal in \(\mathfrak{o}\), also von der Form \(\mathfrak{o}\mu\), wo \(\mu\) eine ganze Zahl von positiver Norm und zwar relative Primzahl zu \(\mathfrak{k}\) ist, wo \(\mathfrak{k}\) wieder den Führer der Ordnung \(\mathfrak{o}'\) bedeutet. Umgekehrt, ist \(\mu\) eine solche Zahl, so ist \(\mathfrak{o}\mu\) ein Hauptideal in \(\mathfrak{o}\) und relatives Primideal zu \(\mathfrak{k}\), \NFolio{O77}{33}mithin giebt es (\Go{de-O77-s5}{§. 5}, 2°) ein und nur ein Ideal \(\mathfrak{m}'\) in \(\mathfrak{o}'\), welches der Bedingung \(\mathfrak{o}\mathfrak{m}'=\mathfrak{o}\mu\) genügt, und wenn \(M'\) die durch \(\mathfrak{m}'\) repräsentirte Idealclasse in \(\mathfrak{o}'\) bedeutet, so ist \(OM'=O\); jeder bestimmten Zahl \(\mu\) von der angegebenen Beschaffenheit entspricht daher auf diese Weise eine und nur eine Idealclasse \(M'\), welche der Gruppe \(\mathfrak{M}'\) angehört. Auf diese Correspondenz bezieht sich der folgende Satz:

\emph{Sind \(\mu\), \(\mu_1\) ganze Zahlen von positiver Norm und relative Primzahlen zu \(\mathfrak{k}\), so besteht die erforderliche und hinreichende Bedingung dafür, dass beiden Zahlen eine und dieselbe Classe \(M'\) der Gruppe \(\mathfrak{M}'\) entspreche, in der Congruenz}
\[\mu_1\equiv\mu\varepsilon\omega'\Mod{\mathfrak{k}},\]
\emph{wo \(\varepsilon\) eine Einheit in \(\mathfrak{o}\), und \(\omega'\) eine in \(\mathfrak{o}'\) enthaltene relative Primzahl zu \(\mathfrak{k}\) bedeutet, deren Normen beide positiv sind.}

\emph{Beweis.} Ist \(\mathfrak{m}'=\mathfrak{o}'-\mathfrak{o}\mu\) das Ideal in \(\mathfrak{o}'\), welches dem Ideal \(\mathfrak{o}\mu\) entspricht und folglich der Bedingung \(\mathfrak{o}\mathfrak{m}'=\mathfrak{o}\mu\) genügt, so kann man, weil \(\mathfrak{m}'+\mathfrak{k}=\mathfrak{o}'\) ist, eine Zahl \(\mu'\) so wählen, dass \(\mu'\equiv 0\Mod{\mathfrak{m}'}\) und \(\mu'\equiv 1\Mod{\mathfrak{k}}\) wird (\Go{de-O77-s2}{§. 2}, 2°); auch leuchtet ein, dass zugleich die Bedingung \(N(\mu')>0\) erfüllt werden kann (\Go{de-O77-s6}{§. 6}, 2°). Dann ist \(\mathfrak{o}'\mu'\) ein durch \(\mathfrak{m}'\) theilbares Hauptideal in \(\mathfrak{o}'\), weil \(\mathfrak{o}'\mu'+\mathfrak{k}=\mathfrak{o}'\) ist, und folglich giebt es ein Ideal \(\mathfrak{n}'\) in \(\mathfrak{o}'\), welches der Bedingung \(\mathfrak{m}'\mathfrak{n}'=\mathfrak{o}'\mu'\) genügt und folglich der inversen Classe \(M'^{-1}\) angehört. Hieraus folgt durch Multiplication mit \(\mathfrak{o}\), dass \(\mathfrak{o}\mu'=\mathfrak{o}\mathfrak{n}'\mu\), also \(\mu'\) durch \(\mu\) theilbar ist; setzt man \(\mu'=\mu\nu\), so ist \(\nu\) eine ganze Zahl von positiver Norm und relative Primzahl zu \(\mathfrak{k}\), weil \(\mu\nu=\mu'\equiv 1\Mod{\mathfrak{k}}\) ist; zugleich wird \(\mathfrak{o}\mu\nu=\mathfrak{o}\mathfrak{n}'\mu\), und folglich \(\mathfrak{o}\mathfrak{n}'=\mathfrak{o}\nu\).

Wenn nun das dem Ideale \(\mathfrak{o}\mu_1\) entsprechende Ideal \(\mathfrak{m}_1'=\mathfrak{o}'-\mathfrak{o}\mu_1\) derselben Classe \(M'\) angehört, wie \(\mathfrak{m}'\), so ist auch \(\mathfrak{m}_1'\mathfrak{n}'\) ein Hauptideal in \(\mathfrak{o}'\), also \(\mathfrak{m}_1'\mathfrak{n}'=\mathfrak{o}'\omega'\), wo \(\omega'\) eine Zahl in \(\mathfrak{o}'\) von positiver Norm und relative Primzahl zu \(\mathfrak{k}\) ist. Multiplicirt man mit \(\mathfrak{o}\) und berücksichtigt, dass \(\mathfrak{o}\mathfrak{m}_1'=\mathfrak{o}\mu_1\) und \(\mathfrak{o}\mathfrak{n}'=\mathfrak{o}\nu\) ist, so folgt \(\mathfrak{o}\mu_1\nu=\mathfrak{o}\omega'\), und hieraus \(\mu_1\nu=\varepsilon\omega'\), wo \(\varepsilon\) eine Einheit in \(\mathfrak{o}\) bedeutet, deren Norm \(=+1\) sein muss, weil die Normen der Zahlen \(\mu_1\), \(\nu\), \(\omega'\) positiv sind. Multiplicirt man mit \(\mu\), so ergiebt sich die zu beweisende Congruenz, weil \(\mu\nu=\mu'\equiv 1\Mod{\mathfrak{k}}\) und \(\mathfrak{o}\mathfrak{k}=\mathfrak{k}\) ist.

Umgekehrt, wenn diese Congruenz, in welcher \(\mu\), \(\mu_1\), \(\varepsilon\), \(\omega'\) die in dem Satze angegebene Bedeutung haben, erfüllt ist, so folgt durch Multiplication mit \(\nu\varepsilon^{-1}\) die Congruenz
\[\nu\mu_1\varepsilon^{-1}\equiv\omega'\Mod{\mathfrak{k}},\]
aus welcher hervorgeht, dass die ganze Zahl \(\alpha'=\nu\mu_1\varepsilon^{-1}\), welche relative Primzahl \NFolio{O77}{34}zu \(\mathfrak{k}\) ist und eine positive Norm besitzt, der Ordnung \(\mathfrak{o}'\) angehört, und folglich ist \(\mathfrak{o}'\alpha'\) ein Hauptideal in \(\mathfrak{o}'\). Da nun \(\mathfrak{o}\nu=\mathfrak{o}\mathfrak{n}'\) und \(\mathfrak{o}\mu_1\varepsilon^{-1}=\mathfrak{o}\mu_1=\mathfrak{o}\mathfrak{m}_1'\) ist, so folgt \(\mathfrak{o}(\mathfrak{o}'\alpha')=\mathfrak{o}(\mathfrak{n}'\mathfrak{m}_1')\), also auch \(\mathfrak{o}'\alpha'=\mathfrak{n}'\mathfrak{m}_1'\) (\Go{de-O77-s5}{§. 5}, 1°), mithin gehören die Ideale \(\mathfrak{n}'\), \(\mathfrak{m}_1'\) zu entgegengesetzten Classen, d. h. das dem Ideal \(\mathfrak{o}\mu_1\) entsprechende Ideal \(\mathfrak{m}_1'\) ist äquivalent mit \(\mathfrak{m}'\), w. z. b. w.

Mit Hülfe dieses Satzes ist es leicht, die Anzahl \(m\) der in der Gruppe \(\mathfrak{M}'\) enthaltenen Classen \(M'\) zu bestimmen. Wir bezeichnen mit \(\psi(\mathfrak{k})\) die Anzahl aller der in \(\mathfrak{o}\) enthaltenen Zahlen \(\omega\), welche incongruent in Bezug auf den Modul \(\mathfrak{k}\) und zugleich relative Primzahlen zu \(\mathfrak{k}\) sind; diese Anzahl ist (D. \Go{de-V71-s163}{§. 163}, 7.)
\[\psi(\mathfrak{k})=N(\mathfrak{k})\prod\left(1-\frac{1}{N(\mathfrak{q})}\right),\]
wo das Productzeichen \(\prod\) sich auf alle verschiedenen, in \(\mathfrak{k}\) aufgehenden Primideale \(\mathfrak{q}\) bezieht. Die Repräsentanten \(\omega\) selbst können (nach \Go{de-O77-s6}{§. 6}, 2°) immer so gewählt werden, dass sie positive Normen haben. Wenn eine dieser Zahlen (wie z. B. die Zahl \(1\)) in \(\mathfrak{o}'\) enthalten ist, so gehören auch alle mit ihr congruenten Zahlen der Ordnung \(\mathfrak{o}'\) an, weil \(\mathfrak{k}\) durch \(\mathfrak{o}'\) theilbar ist; die Anzahl dieser nach \(\mathfrak{k}\) incongruenten Zahlen \(\omega'\) oder der zugehörigen Zahlclassen ist ebenfalls als bekannt anzusehen, sobald \(\mathfrak{o}'\) gegeben ist, und soll mit \(\psi'(\mathfrak{k})\) bezeichnet werden. Da \(\mathfrak{o}'^2=\mathfrak{o}'\) ist, so ist das Product aus je zwei Repräsentanten dieser Zahlclassen immer wieder einem solchen Repräsentanten congruent, und der Complex dieser \(\psi'(\mathfrak{k})\) Repräsentanten hat daher den Charakter einer \emph{Gruppe}. Multiplicirt man dieselben mit einer beliebigen in \(\mathfrak{o}\) enthaltenen Zahl \(\omega\), welche relative Primzahl zu \(\mathfrak{k}\) ist, so erhält man \(\psi'(\mathfrak{k})\) incongruente Zahlen, welche ebenfalls relative Primzahlen zu \(\mathfrak{k}\) sind, und deren Complex kurz mit \((\omega)\) bezeichnet werden soll; zwei solche Complexe \((\alpha)\), \((\beta)\) sind (nach der in \Go{de-O77-s8}{§. 8} angewendeten Schlussweise) entweder gänzlich verschieden, d. h. keine der in \((\alpha)\) enthaltenen Zahlen ist congruent mit einer der in \((\beta)\) enthaltenen Zahlen, oder sie sind völlig identisch, d. h. alle durch den einen Complex vertretenen \(\psi'(\mathfrak{k})\) Zahlclassen stimmen gänzlich mit den Zahlclassen des anderen Complexes überein. Es wird daher auch das System aller \(\psi(\mathfrak{k})\) Repräsentanten in eine Anzahl solcher Complexe \((\omega)\) zerfallen, d. h. \(\psi(\mathfrak{k})\) wird theilbar sein durch \(\psi'(\mathfrak{k})\); wir betrachten zunächst aber nur alle diejenigen Complexe \((\varepsilon)\), welche entstehen, wenn \(\varepsilon\) alle \emph{Einheiten} des Gebietes \(\mathfrak{o}\) durchläuft, deren Normen \(=+1\) sind. Es sei \(s\) die Anzahl aller verschiedenen Complexe
\NFolio{O77}{35}\[(\varepsilon_1), (\varepsilon_2)\cdots(\varepsilon_s)\]
dieser Art, so bilden die in ihnen enthaltenen \(s\psi'(\mathfrak{k})\) Repräsentanten offenbar wieder eine \emph{Gruppe} im obigen Sinne; jede Zahl von der Form \(\varepsilon\omega'\) ist einer und nur einer dieser Zahlen congruent, welche umgekehrt selbst in dieser Form enthalten sind. Ist nun \(\mu\) eine in \(\mathfrak{o}\) enthaltene relative Primzahl zu \(\mathfrak{k}\), deren Norm positiv ist, und bezeichnet man mit \(((\mu))\) den Complex der \(s\psi'(\mathfrak{k})\) incongruenten, in den \(s\) Complexen \((\mu\varepsilon_1)\), \((\mu\varepsilon_2)\cdots(\mu\varepsilon_s)\) enthaltenen Zahlen, so sind wieder zwei solche Complexe \(((\mu))\) und \(((\mu_1))\) entweder gänzlich verschieden, oder völlig identisch, und folglich besteht das System aller \(\psi(\mathfrak{k})\) Repräsentanten \(\omega\) aus einer Anzahl von solchen Complexen \(((\mu))\); diese Anzahl muss aber nothwendig \(=m\), d. h. gleich der Anzahl der verschiedenen, in der Gruppe \(\mathfrak{M}'\) enthaltenen Idealclassen \(M'\) sein, weil nach dem obigen Satze je zwei Hauptidealen \(\mathfrak{o}\mu\), \(\mathfrak{o}\mu_1\) dieselbe Classe \(M'\) oder zwei verschiedene solche Classen entsprechen, je nachdem die beiden Complexe \(((\mu))\), \(((\mu_1))\) identisch oder verschieden sind. Mithin ist
\[\psi(\mathfrak{k})=ms\psi'(\mathfrak{k}),\]
also
\[\frac{h'}{h}=m=\frac{\psi(\mathfrak{k})}{s\psi'(\mathfrak{k})}.\]

\Head{\SecMark{O77-s10}{§ 10. Umformung des Resultates}§. 10.}
\Head{Umformung des Resultates.}
Es ist nun noch von Wichtigkeit, die Anzahl \(s\) in bestimmter Weise darzustellen, und hierzu gelangt man mit Hülfe der in der Einleitung erwähnten Theorie der Einheiten von Dirichlet, welche ich zu diesem Zweck in etwas verallgemeinerter Form dargestellt habe (D. \Go{de-V71-s166}{§. 166}). Wir fragen zunächst: wie müssen zwei Einheiten \(\varepsilon\), \(\varepsilon_0\) von positiver Norm beschaffen sein, damit die oben mit \((\varepsilon)\), \((\varepsilon_0)\) bezeichneten Complexe identisch ausfallen? Offenbar ist hierzu erforderlich, dass \(\varepsilon\equiv\varepsilon_0\omega'\Mod{\mathfrak{k}}\) sei, wo \(\omega'\) eine der Ordnung \(\mathfrak{o}'\) angehörende Zahl bedeutet; mithin muss \(\varepsilon\varepsilon_0^{-1}\equiv\omega'\Mod{\mathfrak{k}}\), also \(\varepsilon=\varepsilon'\varepsilon_0\) sein, wo \(\varepsilon'=\varepsilon\varepsilon_0^{-1}\) eine der Ordnung \(\mathfrak{o}'\) angehörende Einheit von positiver Norm bedeutet; und es leuchtet unmittelbar ein, dass diese Bedingung \(\varepsilon=\varepsilon'\varepsilon_0\) auch hinreichend ist, dass sie also die Identität der Complexe \((\varepsilon)\), \((\varepsilon_0)\) zur Folge hat. Bezeichnet man daher, wie oben, mit \NFolio{O77}{36}\((\varepsilon_1)\), \((\varepsilon_2)\cdots(\varepsilon_s)\) die sämmtlichen \(s\) verschiedenen Complexe von der Form \((\varepsilon)\), so ergiebt sich, dass man alle Einheiten \(\varepsilon\) der Ordnung \(\mathfrak{o}\), und jede nur ein einziges Mal erhält, wenn man jede der \(s\) particulären Einheiten \(\varepsilon_1\), \(\varepsilon_2\cdots\varepsilon_s\) mit allen Einheiten \(\varepsilon'\) der Ordnung \(\mathfrak{o}'\) multiplicirt. Hieraus folgt zunächst, dass die \(s^{\text{te}}\) Potenz \(\varepsilon^s\) einer jeden Einheit \(\varepsilon\) in \(\mathfrak{o}\) immer eine Einheit \(\varepsilon'\) in \(\mathfrak{o}'\) ist, weil die \(s\) Complexe \((\varepsilon\varepsilon_1)\), \((\varepsilon\varepsilon_2)\cdots(\varepsilon\varepsilon_s)\) nothwendig mit den Complexen \((\varepsilon_1)\), \((\varepsilon_2)\cdots(\varepsilon_s)\), wenn auch in anderer Ordnung, übereinstimmen müssen, und weil folglich das Product
\[\varepsilon\varepsilon_1\cdot\varepsilon\varepsilon_2\cdots\varepsilon\varepsilon_s=\varepsilon^s\cdot\varepsilon_1\varepsilon_2\cdots\varepsilon_s\]
von der Form \(\varepsilon'\cdot\varepsilon_1\varepsilon_2\cdots\varepsilon_s\) ist, wo \(\varepsilon'\) eine Einheit der Ordnung \(\mathfrak{o}'\) bedeutet.

Wir müssen nun das Hauptresultat der Theorie der Einheiten kurz in Erinnerung bringen. Es sei \(\nu\) die Gesammtanzahl der \((2\nu-n)\) reellen Wurzeln und der \((n-\nu)\) Paare von je zwei conjugirt-imaginären Wurzeln \(a\pm bi\) der irreductibelen Gleichung \(f(\theta)=0\), aus welcher der Körper \(\Omega\) entsprungen ist (\Go{de-O77-s1}{§. 1}); behält man von jedem Paare imaginärer Wurzeln nur die eine bei, so bleiben \(\nu\) Wurzeln übrig, die mit
\[\theta', \theta''\cdots\theta^{(\nu)}\]
bezeichnet werden mögen. Ist nun \(\varepsilon=\varphi(\theta)\) eine beliebige Einheit des Körpers \(\Omega\), so soll durch das Symbol \(l'(\varepsilon)\) der reelle Theil des Logarithmen von \(\varphi(\theta')\) oder das Doppelte dieses reellen Theils bezeichnet werden, je nachdem \(\theta'\) reell oder imaginär ist, und die Symbole \(l''(\varepsilon)\), \(l'''(\varepsilon)\cdots l^{(\nu)}(\varepsilon)\) sollen die entsprechende Bedeutung in Bezug auf die anderen Wurzeln \(\theta''\), \(\theta'''\cdots\theta^{(\nu)}\) haben. Dann folgt aus \(N(\varepsilon)=1\), dass immer
\[l'(\varepsilon)+l''(\varepsilon)+\cdots+l^{(\nu)}(\varepsilon)=0\]
ist. Es wird nun zunächst bewiesen (D. \Go{de-V71-s166}{§. 166}, 5.), dass es in jeder Ordnung \(\mathfrak{o}'\) immer \((\nu-1)\) von einander \emph{unabhängige}, d. h. solche Einheiten \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\) giebt, für welche die Determinante
\[\sum\pm l'(\varrho_1')l''(\varrho_2')\cdots l^{(\nu-1)}(\varrho_{\nu-1}'),\]
welche wir zur Abkürzung mit
\[L(\varrho_1', \varrho_2'\cdots\varrho_{\nu-1}')\] \NFolio{O77}{37}bezeichnen wollen, einen von \(0\) verschiedenen (positiven) Werth besitzt. Lässt man nun \(u_1\), \(u_2\cdots u_{\nu-1}\) alle ganzen rationalen Zahlen durchlaufen, so erhält man eine \emph{Gruppe} \(R'\) von unendlich vielen in \(\mathfrak{o}'\) enthaltenen Einheiten
\[\varrho_1'^{u_1}\varrho_2'^{u_2}\cdots\varrho_{\nu-1}'^{u_{\nu-1}},\]
die sich durch Multiplication und Division reproduciren; je zwei verschiedenen Systemen von Exponenten entsprechen zwei verschiedene Individuen der Gruppe \(R'\). Die Einheiten \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\), welche eine \emph{Basis} der Gruppe \(R'\) bilden, können offenbar ohne Aenderung von \(R'\) und \(L(\varrho_1', \varrho_2'\cdots\varrho_{\nu-1}')\) durch je \((\nu-1)\) Einheiten ersetzt werden, welche aus \(R'\) so ausgewählt sind, dass die aus den zugehörigen \((\nu-1)^2\) Exponenten \(u\) gebildete Determinante \(=1\) wird. Bezeichnet man mit \(R'\alpha\) den Inbegriff aller Producte aus einer bestimmten Zahl \(\alpha\) und jeder der in \(R'\) enthaltenen Einheiten, so sind zwei solche Complexe entweder gänzlich identisch, oder sie haben keine einzige Zahl gemeinschaftlich; das System \emph{aller} Einheiten \(\varepsilon'\) der Ordnung \(\mathfrak{o}'\) besteht (D. \Go{de-V71-s166}{§. 166}, 6.) aus einer \emph{endlichen}, von \(R'\) abhängigen Anzahl \(r'\) solcher Complexe, woraus leicht folgt, dass \(\varepsilon'^{r'}\) stets der Gruppe \(R'\) angehört. Hieraus ergiebt sich unmittelbar, dass unter allen Systemen von \((\nu-1)\) unabhängigen Einheiten der Ordnung \(\mathfrak{o}'\) auch solche Systeme \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\) existiren, für welche die Determinante \(L(\varrho_1', \varrho_2'\cdots\varrho_{\nu-1}')\) einen \emph{Minimumwerth} erhält; dann besteht das System aller Einheiten \(\varepsilon'\) der Ordnung \(\mathfrak{o}'\) aus \(r'\) Complexen von der Form
\[R', R'\varrho', R'\varrho'^2\cdots R'\varrho'^{r'-1},\]
wo \(\varrho'\) eine primitive Wurzel der Gleichung \(\varrho'^{r'}=1\) bedeutet (D. \Go{de-V71-s166}{§. 166}, 7.). Ein solches System von \((\nu-1)\) unabhängigen Einheiten \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\) heisst ein \emph{Fundamental-System} der Ordnung \(\mathfrak{o}'\), und wir wollen zur Abkürzung den durch die Ordnung \(\mathfrak{o}'\) vollständig bestimmten Quotienten
\[\frac{L(\varrho_1', \varrho_2'\cdots\varrho_{\nu-1}')}{r'}=\mathrm{E}(\mathfrak{o}')\]
setzen\Fn{In dem singulären Fall eines imaginären quadratischen Körpers (\(n=2\), \(\nu=1\)) besteht \(R'\) aus der einzigen Einheit \(1\), \(r'\) bedeutet die endliche Anzahl aller in \(\mathfrak{o}'\) enthaltenen Einheiten, und die Determinante \(L(\varrho_1', \varrho_2'\ldots\varrho_{\nu-1}')\) ist durch \(1\) zu ersetzen.}. Es würde sich, wie wir beiläufig bemerken, durch Betrachtungen, welche \NFolio{O77}{38}den gleich folgenden sehr ähnlich sind (vergl. D. \Go{de-V71-s161}{§. 161}), auch leicht beweisen lassen, dass Zähler und Nenner dieses Quotienten sich mit einer und derselben ganzen rationalen Zahl multipliciren, wenn das Fundamental-System \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\) durch ein \emph{beliebiges} System von \((\nu-1)\) unabhängigen Einheiten der Ordnung \(\mathfrak{o}'\) ersetzt wird. Wir wollen nun beweisen, dass die in dem Verhältniss \(h':h=m\) auftretende Anzahl \(s\) der Complexe \(\varepsilon'\varepsilon_1\), \(\varepsilon'\varepsilon_2\cdots\varepsilon'\varepsilon_s\), aus welchen das System aller Einheiten \(\varepsilon\) der Ordnung \(\mathfrak{o}\) besteht,
\[=\frac{\mathrm{E}(\mathfrak{o}')}{\mathrm{E}(\mathfrak{o})}\]
ist.

Zu diesem Zwecke bezeichnen wir mit \(\varrho_1\), \(\varrho_2\cdots\varrho_{\nu-1}\) ein Fundamental-System von Einheiten der Ordnung \(\mathfrak{o}\), mit \(R\) die zugehörige Gruppe der aus ihnen durch Multiplication und Division gebildeten Einheiten, und mit \(r\) die Anzahl der Complexe
\[R, R\varrho, R\varrho^2\cdots R\varrho^{r-1},\]
aus welchen das System aller Einheiten \(\varepsilon\) der Ordnung \(\mathfrak{o}\) besteht, wo nun \(\varrho\) eine primitive Wurzel der Gleichung \(\varrho^r=1\) bedeutet. Unter diesen Einheiten \(\varepsilon\) befinden sich auch alle Einheiten \(\varepsilon'\) der Ordnung \(\mathfrak{o}'\), weil \(\mathfrak{o}'\) durch \(\mathfrak{o}\) theilbar ist. Ist nun \(e\) ein bestimmter Index aus der Reihe \(0\), \(1\), \(2\cdots(\nu-1)\), so giebt es unter allen denjenigen Einheiten von der Form
\[\sigma_e'=\varrho^u\varrho_1^{u_1}\varrho_2^{u_2}\cdots\varrho_e^{u_e},\]
welche, wie z. B. \(\varrho_e^s\), auch der Ordnung \(\mathfrak{o}'\) angehören, mindestens eine
\[\varrho_e'=\varrho^{a^{(e)}}\varrho_1^{a_1^{(e)}}\varrho_2^{a_2^{(e)}}\cdots\varrho_e^{a_e^{(e)}},\]
in welcher der letzte Exponent \(u_e\) seinen \emph{kleinsten positiven Werth} \(a_e^{(e)}\) erreicht, und es leuchtet ein, dass in jeder anderen Einheit \(\sigma_e'\) der letzte Exponent \(u_e\) nothwendig durch \(a_e^{(e)}\) theilbar, also von der Form \(a_e^{(e)}x_e\) sein muss, wo \(x_e\) eine ganze rationale Zahl bedeutet; es wird daher
\[\sigma_e'\varrho_e'^{-x_e}\] \NFolio{O77}{39}eine in \(\mathfrak{o}'\) enthaltene Einheit von der Form \(\sigma_{e-1}'\), oder \(=1\) sein, wenn \(e=0\) ist. In diesem letzteren Fall ist
\[\varrho'=\varrho^a,\]
und da \(\varrho^r=1\) eine Einheit der Ordnung \(\mathfrak{o}'\) ist, so muss \(r\) durch \(a\) theilbar, also
\[r=ar'\]
sein, und folglich ist \(\varrho'\) eine primitive Wurzel der Gleichung \(\varrho'^{r'}=1\). Hat man nun nach der obigen Vorschrift für jeden Index \(e=0\), \(1\), \(2\cdots(\nu-1)\) eine solche particuläre Einheit \(\varrho'\), \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\) der Ordnung \(\mathfrak{o}'\) aufgestellt, so ergiebt sich, dass jede Einheit \(\varepsilon'\) der Ordnung \(\mathfrak{o}'\), d. h. jede Einheit \(\sigma_{\nu-1}'\), von der Form
\[\sigma_{\nu-2}'\varrho_{\nu-1}'^{x_{\nu-1}}=\sigma_{\nu-3}'\varrho_{\nu-2}'^{x_{\nu-2}}\varrho_{\nu-1}'^{x_{\nu-1}}=\text{etc.},\]
also schliesslich von der Form
\[\varepsilon'=\varrho'^x\varrho_1'^{x_1}\varrho_2'^{x_2}\cdots\varrho_{\nu-1}'^{x_{\nu-1}}\]
ist, wo \(x\), \(x_1\), \(x_2\cdots x_{\nu-1}\) ganze rationale Zahlen bedeuten, deren erste \(x\) auf die \(r'\) Werthe \(0\), \(1\), \(2\cdots(r'-1)\) einzuschränken ist; umgekehrt leuchtet ein, dass alle Zahlen \(\varepsilon'\) von der vorstehenden Form auch wirklich Einheiten der Ordnung \(\mathfrak{o}'\) sind. Da die Zahlen \(a\), \(a_1'\), \(a_2''\cdots a_{\nu-1}^{(\nu-1)}\) sämmtlich positiv sind, so ist auch ihr Product
\[A=aa_1'a_2''\cdots a_{\nu-1}^{(\nu-1)}\]
positiv; nun ergiebt sich aus der Bildung der Einheiten \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\), dass
\[L(\varrho_1', \varrho_2'\cdots\varrho_{\nu-1}')=\frac{A}{a}L(\varrho_1, \varrho_2\cdots\varrho_{\nu-1})\]
einen von \(0\) verschiedenen, positiven Werth hat; mithin bilden dieselben ein System von \((\nu-1)\) unabhängigen Einheiten der Ordnung \(\mathfrak{o}'\), ja sogar ein Fundamental-System, weil für jedes beliebige System von \((\nu-1)\) Einheiten \(\varepsilon_1'\), \(\varepsilon_2'\cdots\varepsilon_{\nu-1}'\) dieser Ordnung \(\mathfrak{o}'\) offenbar \(L(\varepsilon_1', \varepsilon_2'\cdots\varepsilon_{\nu-1}')=pL(\varrho_1', \varrho_2'\cdots\varrho_{\nu-1}')\) wird, wo \(p\) eine ganze rationale Zahl bedeutet. Bezeichnet man wieder mit \(R'\) die Gruppe aller Einheiten, welche aus \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\) durch Multiplication und Division gebildet \NFolio{O77}{40}werden können, so besteht das System aller Einheiten \(\varepsilon'\) der Ordnung \(\mathfrak{o}'\) aus den \(r'\) verschiedenen Complexen
\[R', R'\varrho', R'\varrho'^2\cdots R'\varrho'^{r'-1}.\]

Da ferner oben \(r=ar'\) gefunden ist, so ergiebt sich aus der vorhergehenden Gleichung
\[\mathrm{E}(\mathfrak{o}')=A\mathrm{E}(\mathfrak{o}).\]

Nun ist offenbar \(A\) die Anzahl aller derjenigen in \(\mathfrak{o}\) enthaltenen Einheiten
\[\varepsilon_0=\varrho^v\varrho_1^{v_1}\varrho_2^{v_2}\cdots\varrho_{\nu-1}^{v_{\nu-1}},\]
deren Exponenten den Bedingungen
\[0\leqq v<a, \quad 0\leqq v_1<a_1'\cdots 0\leqq v_{\nu-1}<a_{\nu-1}^{(\nu-1)}\]
genügen. Da ferner jede Einheit der Ordnung \(\mathfrak{o}'\) die Form
\[\varepsilon'=\varrho'^x\varrho_1'^{x_1}\varrho_2'^{x_2}\cdots\varrho_{\nu-1}'^{x_{\nu-1}}=\varrho^w\varrho_1^{w_1}\varrho_2^{w_2}\cdots\varrho_{\nu-1}^{w_{\nu-1}}\]
hat, wo
\[\begin{aligned} w_{\nu-1}&=a_{\nu-1}^{(\nu-1)}x_{\nu-1}\\ w_{\nu-2}&=a_{\nu-2}^{(\nu-1)}x_{\nu-1}+a_{\nu-2}^{(\nu-2)}x_{\nu-2}\\ \hdotsfor{2}\\ w_1&=a_1^{(\nu-1)}x_{\nu-1}+a_1^{(\nu-2)}x_{\nu-2}+\cdots+a_1'x_1\\ w&=a^{(\nu-1)}x_{\nu-1}+a^{(\nu-2)}x_{\nu-2}+\cdots+a'x_1+ax \end{aligned}\]
ist, so kann man, wenn eine beliebige Einheit
\[\varepsilon=\varrho^u\varrho_1^{u_1}\varrho_2^{u_2}\cdots\varrho_{\nu-1}^{u_{\nu-1}}\]
der Ordnung \(\mathfrak{o}\) gegeben ist, die Einheit \(\varepsilon'\), d. h. die Exponenten \(x_{\nu-1}\), \(x_{\nu-2}\cdots x_1\), \(x\) stets und nur auf \Sic{d083}einzige Weise so wählen, dass die Zahlen
\[v=u-w, v_1=u_1-w_1\cdots v_{\nu-1}=u_{\nu-1}-w_{\nu-1}\]
den obigen Bedingungen genügen, dass also \(\varepsilon\varepsilon'^{-1}\) eine der \(A\) Einheiten \(\varepsilon_0\) wird; \NFolio{O77}{41}jede Einheit \(\varepsilon\) der Ordnung \(\mathfrak{o}\) lässt sich daher stets und nur auf eine einzige Weise in die Form \(\varepsilon'\varepsilon_0\) setzen, wo \(\varepsilon'\) eine Einheit in \(\mathfrak{o}'\), \(\varepsilon_0\) eine der obigen \(A\) Einheiten in \(\mathfrak{o}\) bedeutet. Durchläuft \(\varepsilon'\) alle Einheiten der Ordnung \(\mathfrak{o}'\), während \(\varepsilon_0\) constant bleibt, so erhält man einen Complex von unendlich vielen Einheiten \(\varepsilon=\varepsilon'\varepsilon_0\), und zwei solche Complexe, welche zwei verschiedenen Werthen von \(\varepsilon_0\) entsprechen, sind gänzlich verschieden von einander; mithin besteht das System aller Einheiten \(\varepsilon\) der Ordnung \(\mathfrak{o}\) aus \(A\) solchen Complexen. Aber es ist oben gezeigt, dass die Anzahl dieser Complexe \(=s\) ist; mithin ist \(s=A\), d. h.
\[s=\frac{\mathrm{E}(\mathfrak{o}')}{\mathrm{E}(\mathfrak{o})},\]
w. z. b. w.

Hiernach nimmt das frühere Resultat für das Verhältniss der Classenanzahlen die folgende Form an
\[\frac{h'}{h}=m=\frac{\psi(\mathfrak{k})}{\psi'(\mathfrak{k})}\cdot\frac{\mathrm{E}(\mathfrak{o})}{\mathrm{E}(\mathfrak{o}')},\]
in welcher die Lösung unseres Problems nach der Methode von Gauss enthalten ist.

\Head{\SecMark{O77-s11}{§ 11. Zerlegbare Formen, welche den Idealen von beliebiger Ordnung entsprechen}§. 11.}
\Head{Zerlegbare Formen, welche den Idealen von beliebiger Ordnung entsprechen.}
Bevor wir zu der Ableitung desselben Resultates nach der Methode von Dirichlet übergehen, wird es zweckmässig sein, mit einigen Worten den Zusammenhang zwischen den Idealen von beliebiger Ordnung und den zerlegbaren Formen des Körpers \(\Omega\) zu besprechen.

Bilden die Zahlen \(\omega_1\), \(\omega_2\cdots\omega_n\) eine bestimmte Basis der aus allen ganzen Zahlen des Körpers bestehenden Ordnung \(\mathfrak{o}\), so wollen wir die \(n\) Basiszahlen
\[\omega_{\iota}'=k_1^{(\iota)}\omega_1+k_2^{(\iota)}\omega_2+\cdots+k_n^{(\iota)}\omega_n\]
der Ordnung \(\mathfrak{o}'\) (\Go{de-O77-s3}{§. 3}) und die \(n\) Basiszahlen
\NFolio{O77}{42}\[\alpha_{\iota}'=a_1^{(\iota)}\omega_1'+a_2^{(\iota)}\omega_2'+\cdots+a_n^{(\iota)}\omega_n'\]
eines Ideals \(\mathfrak{a}'\) in \(\mathfrak{o}'\) (\Go{de-O77-s4}{§. 4}) immer so wählen, dass die Determinanten
\[\begin{gathered} \sum\pm k_1'k_2''\cdots k_n^{(n)}=(\mathfrak{o}, \mathfrak{o}')=k\\ \sum\pm a_1'a_2''\cdots a_n^{(n)}=(\mathfrak{o}', \mathfrak{a}')=N'(\mathfrak{a}') \end{gathered}\]
werden, also \emph{positive} Werthe erhalten.

Die sämmtlichen Zahlen des Ideals \(\mathfrak{a}'\) sind von der Form
\[\alpha'=x_1\alpha_1'+x_2\alpha_2'+\cdots+x_n\alpha_n',\]
wo die Variabelen \(x_1\), \(x_2\cdots x_n\) alle ganzen rationalen Zahlen durchlaufen, und es ergiebt sich, genau wie für die Ideale in \(\mathfrak{o}\) (D. \Go{de-V71-s165}{§. 165}), dass
\[N(\alpha')=N'(\mathfrak{a}')X\]
ist, wo \(X\) eine homogene Function \(n\)ten Grades der \(n\) Variabelen \(x_1\), \(x_2\cdots x_n\) mit ganzen rationalen Coefficienten bedeutet, welche, wie aus \Go{de-O77-s6}{§. 6} folgt, keinen gemeinschaftlichen Theiler haben; die Determinante dieser Form \(X\) (\Go{de-O77-s1}{§. 1}) ist
\[=D(\mathfrak{o}, \mathfrak{o}')^2=Dk^2,\]
wo \(D=\Delta(\Omega)\) wieder die Grundzahl des Körpers \(\Omega\) bedeutet. Alle Formen \(X\), welche allen verschiedenen Basen aller mit \(\mathfrak{a}'\) äquivalenten Ideale entsprechen, sind äquivalent, d. h. sie gehen durch lineare Substitutionen mit ganzen rationalen Coefficienten, deren Determinanten \(=+1\) sind, in einander über; jeder Idealclasse entspricht also eine bestimmte Formenclasse. Der Multiplication zweier Ideale \(\mathfrak{a}'\), \(\mathfrak{b}''\) der Ordnungen \(\mathfrak{o}'\), \(\mathfrak{o}''\) oder der Composition der sie enthaltenden Idealclassen \(A'\), \(B''\) entspricht die Composition der zu den Idealen \(\mathfrak{a}'\), \(\mathfrak{b}''\) gehörigen Formen \(X\), \(Y\) zu einer dem Ideale \(\mathfrak{a}'\mathfrak{b}''\) entsprechenden Form \(Z\), deren Determinante
\[=D(\mathfrak{o}, \mathfrak{o}'\mathfrak{o}'')^2\]
ist, und zugleich folgt hieraus die Composition der Formenclassen\Fn{Da, wie schon oben (\Go{de-O77-s7}{§. 7}, Anmerkung) bemerkt ist, Moduln existiren, welche keinem Ideale äquivalent sind, so ist, was ich hervorheben zu müssen glaube, in dem Obigen noch nicht die Theorie aller zerlegbaren Formen enthalten, welche den sämmtlichen Moduln eines Körpers \(\Omega\) entsprechen.}.

\NFolio{O77}{43}Um die Rückkehr von diesen allgemeinen Untersuchungen zu dem Fall der \emph{quadratischen} Körper und Formen zu erleichtern, füge ich noch folgende Bemerkungen hinzu, von deren Richtigkeit man sich leicht überzeugen wird (vergl. D. \Go{de-V71-s168}{§§. 168} bis 170). Jede Wurzel einer irreductibelen quadratischen Gleichung ist von der Form \(a+b\sqrt{c}\), wo \(c\) eine ganze rationale Zahl bedeutet, welche keine Quadratzahl und auch durch keine Quadratzahl ausser \(1\) theilbar ist; \(a\) und \(b\) sind rationale Zahlen, und \(b\) ist von \(0\) verschieden. Die Grundzahl \(D\) des quadratischen Körpers \(\Omega\), welcher aus der Zahl \(a+b\sqrt{c}\) entspringt, ist \(=c\) oder \(=4c\), je nachdem \(c\equiv 1\), oder \(c\equiv 2, 3\Mod{4}\) ist; setzt man
\[\theta=\frac{D+\sqrt{D}}{2},\]
so bilden die Zahlen \(1\), \(\theta\) eine Basis der Ordnung \(\mathfrak{o}\), welche aus allen ganzen Zahlen
\[\omega=\frac{t+u\sqrt{D}}{2}\]
des Körpers besteht, wo \(t\), \(u\) alle, der Bedingung \(t\equiv Du\Mod{2}\) genügenden Paare von ganzen rationalen Zahlen zu durchlaufen haben. Jede Ordnung \(\mathfrak{o}'\) ist dann von der Form \([1, k\theta]\), wo \(k=(\mathfrak{o}, \mathfrak{o}')\) eine beliebige positive ganze rationale Zahl bedeutet; der Führer \(\mathfrak{k}\) einer solchen Ordnung ist das Hauptideal \(\mathfrak{o}k=[k, k\theta]\), und es ist \(N(\mathfrak{k})=k^2\). Setzt man, wenn \(p\) eine positive rationale Primzahl bedeutet,
\[(D, p)=0, +1 \text{ oder } -1,\]
je nachdem \(\mathfrak{o}p\) das Quadrat eines Primideals, das Product aus zwei verschiedenen Primidealen, oder selbst ein Primideal ist (vergl. D. \Go{de-V71-s168}{§. 168}), so ist
\[\psi(\mathfrak{o}k)=k^2\prod\left(1-\frac{1}{p}\right)\left(1-\frac{(D, p)}{p}\right),\]
wo \(p\) alle verschiedenen in \(k\) aufgehenden Primzahlen durchläuft; da ferner jede Zahl der Ordnung \(\mathfrak{o}'\) mit einer \emph{rationalen} Zahl congruent ist in Bezug auf \(\mathfrak{o}k\), so ist
\[\psi'(\mathfrak{o}k)=\varphi(k)=k\prod\left(1-\frac{1}{p}\right),\]
und folglich
\NFolio{O77}{44}\[\frac{\psi(\mathfrak{o}k)}{\psi'(\mathfrak{o}k)}=k\prod\left(1-\frac{(D, p)}{p}\right).\]

Ist nun der Körper \(\Omega\) imaginär, also \(D\) \emph{negativ}, so ist (vergl. \Go{de-O77-s10}{§. 10}, Anmerkung)
\[\frac{\mathrm{E}(\mathfrak{o})}{\mathrm{E}(\mathfrak{o}')}=\frac{r'}{r},\]
wo \(r\) die Anzahl aller Einheiten in \(\mathfrak{o}\), und \(r'\) die Anzahl aller Einheiten in \(\mathfrak{o}'\) bedeutet. Die letztere Anzahl \(r'\) ist (wenn \(\mathfrak{o}'\) von \(\mathfrak{o}\) verschieden ist) immer \(=2\), und ebenso ist \(r\) immer \(=2\), ausgenommen die beiden Fälle \(D=-3\), wo \(r=6\), und \(D=-4\), wo \(r=4\) ist. Es ist daher im Allgemeinen
\[\frac{h'}{h}=m=k\prod\left(1-\frac{(D, p)}{p}\right),\]
aber dieses Product ist im Falle \(D=-3\) durch \(3\), im Falle \(D=-4\) durch \(2\) zu dividiren. Ist der Körper \(\Omega\) reell, also \(D\) \emph{positiv}, so ist \(r=r'=2\), und folglich
\[\frac{\mathrm{E}(\mathfrak{o})}{\mathrm{E}(\mathfrak{o}')}=\frac{\log\varepsilon}{\log\varepsilon'},\]
wo, wenn \(k\sqrt{D}=\sqrt{D'}\) gesetzt wird,
\[\varepsilon=\frac{T+U\sqrt{D}}{2}, \varepsilon'=\frac{T'+U'\sqrt{D'}}{2}\]
die Fundamentaleinheiten der Ordnungen \(\mathfrak{o}\), \(\mathfrak{o}'\) bedeuten, und man erhält
\[\frac{h'}{h}=\frac{\log\varepsilon}{\log\varepsilon'}\cdot k\prod\left(1-\frac{(D, p)}{p}\right).\]
Was das Zeichen \((D, p)\) betrifft, so ist sein Werth \(=0\), wenn \(p\) in \(D\) aufgeht; ist \(p=2\) und \(D\) ungerade, also \(D\equiv 1\Mod{4}\), so ist \((D, p)=+1\) oder \(=-1\), je nachdem \(D\equiv 1\Mod{8}\) oder \(D\equiv 5\Mod{8}\); ist endlich \(p\) ungerade, und \(D\) nicht theilbar durch \(p\), so ist unter Anwendung der Bezeichnung von Legendre
\[(D, p)=\left(\frac{D}{p}\right).\]

\NFolio{O77}{45}Jeder Idealclasse in \(\mathfrak{o}'\) entspricht nach den obigen Festsetzungen eine Classe von äquivalenten quadratischen Formen \(ax^2+bxy+cy^2\), deren constante Coefficienten \(a\), \(b\), \(c\) ganze rationale Zahlen \emph{ohne gemeinschaftlichen Theiler} sind, und die gemeinschaftliche \emph{Determinante}\Fn{Es ist wohl darauf zu achten, dass die hier im Sinne von \Go{de-O77-s1}{§. 1} definirte Determinante das Vierfache der Zahl ist, welche von Gauss die Determinante der Form genannt wird, während der Begriff der (eigentlichen) Aequivalenz der Formen derselbe bleibt.} dieser Formen ist \(D'=b^2-4ac=Dk^2\); wenn \(D\) negativ ist, so treten nur sogenannte \emph{positive}, d. h. solche Formen auf, deren äussere Coefficienten \(a\), \(c\) positiv sind. Umgekehrt entspricht eine bestimmte Classe von äquivalenten quadratischen Formen, deren Determinante \(D'\) keine Quadratzahl ist, immer einer und nur einer Idealclasse eines quadratischen Körpers \(\Omega\), und wenn \(\mathfrak{o}'\) die Ordnung dieser Idealclasse bedeutet, so ist \(D'=D(\mathfrak{o}, \mathfrak{o}')^2=Dk^2\), wo \(D\) die Grundzahl von \(\Omega\) ist. Mithin sind in den obigen Formeln die verschiedenen Sätze enthalten, welche sich auf die Anzahl der quadratischen Formen in verschiedenen Ordnungen und auf die Unterscheidung der eigentlich und uneigentlich primitiven Formen beziehen.

\Head{\SecMark{O77-s12}{§ 12. Methode von Dirichlet}§. 12.}
\Head{Methode von Dirichlet.}
Wir wenden uns nun der zweiten Lösung desselben allgemeinen Problems zu, welche auf den von Dirichlet eingeführten Principien beruht. Durchläuft \(\mathfrak{a}'\) alle Ideale der Ordnung \(\mathfrak{o}'\), so convergirt die Reihe
\[S'=\sum\frac{s-1}{N'(\mathfrak{a}')^s}\]
für alle \emph{positiven} Werthe von \((s-1)\); denn weil \(N'(\mathfrak{a}')=N(\mathfrak{o}\mathfrak{a}')\) ist (\Go{de-O77-s5}{§. 5}, 1°), so bilden die Glieder dieser Reihe nur einen Theil der gleichfalls aus lauter positiven Gliedern bestehenden Reihe
\[S=\sum\frac{s-1}{N(\mathfrak{a})^s},\]
in welcher \(\mathfrak{a}\) alle Ideale der Ordnung \(\mathfrak{o}\) durchläuft, und deren Convergenz schon \NFolio{O77}{46}früher bewiesen ist (D. \Go{de-V71-s167}{§. 167}); übrigens ergiebt sich die Convergenz der Reihe \(S'\) auch aus den weiter unten folgenden Untersuchungen.

Unsere Hauptaufgabe besteht darin, den \emph{Grenzwerth} zu ermitteln, welchem die Summe \(S'\) sich für unendlich kleine positive Werthe von \((s-1)\) annähert. Zu diesem Zweck betrachten wir aber zunächst nur denjenigen Theil \(S''\) der Reihe \(S'\), welcher allen, durch ein gegebenes Ideal \(\mathfrak{m}'\) der Ordnung \(\mathfrak{o}'\) theilbaren Hauptidealen \(\mathfrak{a}'\) entspricht. Die allgemeine Form dieser Ideale \(\mathfrak{a}'\) ergiebt sich auf die folgende Weise.

1) Jedes Ideal \(\mathfrak{a}'\) ist von der Form \(\mu\mathfrak{o}'\), wo \(\mu\) eine in \(\mathfrak{o}'\) enthaltene Zahl bedeutet, welche relative Primzahl zu dem Führer \(\mathfrak{k}\) der Ordnung \(\mathfrak{o}'\) ist.

2) Die Zahl \(\mu\) muss in dem gegebenen Ideal \(\mathfrak{m}'\) enthalten sein.

3) Die Norm der Zahl \(\mu\) muss positiv sein.

Umgekehrt, wenn \(\mu\) diese drei Bedingungen erfüllt, so ist \(\mu\mathfrak{o}'\) jedenfalls eins von den Idealen \(\mathfrak{a}'\), auf welche sich die Summe \(S''\) erstreckt.

Bilden nun die Zahlen \(\mu_1\), \(\mu_2\cdots\mu_n\) eine Basis des gegebenen Ideals \(\mathfrak{m}'\), so ist zur Erfüllung der Bedingung 2) erforderlich und hinreichend, dass
\[\mu=m_1\mu_1+m_2\mu_2+\cdots+m_n\mu_n\]
sei, wo \(m_1\), \(m_2\cdots m_n\) ganze rationale Zahlen bedeuten, und da \(\mathfrak{m}'\) durch \(\mathfrak{o}'\) theilbar ist, so ist jede solche Zahl \(\mu\) auch in \(\mathfrak{o}'\) enthalten. Aber sie soll zufolge 1) auch relative Primzahl zu \(\mathfrak{k}\) sein. Bezeichnen wir nun wieder (wie in \Go{de-O77-s9}{§. 9}) mit \(\psi'(\mathfrak{k})\) die Anzahl aller in \(\mathfrak{o}'\) enthaltenen Zahlen \(\omega'\), welche incongruent in Bezug auf \(\mathfrak{k}\) und zugleich relative Primzahlen zu \(\mathfrak{k}\) sind, so muss gleichzeitig
\[\mu\equiv\omega'\Mod{\mathfrak{k}}, \mu\equiv 0\Mod{\mathfrak{m}'}\]
sein; da \(\mathfrak{k}+\mathfrak{m}'=\mathfrak{o}'\) ist, so giebt es (nach \Go{de-O77-s2}{§. 2}, 2°) immer Zahlen \(\mu\), welche einem solchen Congruenz-Paar genügen, und sie bilden eine bestimmte Zahlclasse in Bezug auf den Modul \(\mathfrak{k}-\mathfrak{m}'\), welcher offenbar \(=\mathfrak{k}\mathfrak{m}'\) ist; denn da \(\mathfrak{m}'>\mathfrak{o}\mathfrak{m}'\) ist, so ist \(\mathfrak{k}-\mathfrak{m}'\) ein gemeinschaftliches Vielfaches der beiden relativen Primideale \(\mathfrak{k}\), \(\mathfrak{o}\mathfrak{m}'\), also auch ein Vielfaches ihres Productes \(\mathfrak{k}\mathfrak{o}\mathfrak{m}'=\mathfrak{k}\mathfrak{m}'\), und umgekehrt ist \(\mathfrak{k}\mathfrak{m}'\) ein gemeinschaftliches Vielfaches von \(\mathfrak{k}\) und \(\mathfrak{m}'\), weil \(\mathfrak{m}'>\mathfrak{o}\), \(\mathfrak{k}>\mathfrak{o}'\) und \(\mathfrak{k}\mathfrak{o}=\mathfrak{k}\), \(\mathfrak{o}'\mathfrak{m}'=\mathfrak{m}'\) ist. Die sämmtlichen Zahlen \(\mu\), welche den Bedingungen 1) und 2) genügen, bilden daher \(\psi'(\mathfrak{k})\) verschiedene Zahlclassen \(\Mod{\mathfrak{k}\mathfrak{m}'}\). Jede solche Zahlclasse besteht \NFolio{O77}{47}aber, weil \(k\mathfrak{m}'>\mathfrak{k}\mathfrak{m}'\) ist, aus \((\mathfrak{k}\mathfrak{m}', k\mathfrak{m}')\) verschiedenen Zahlclassen \(\Mod{k\mathfrak{m}'}\), und folglich ist
\[c=\psi'(\mathfrak{k})(\mathfrak{k}\mathfrak{m}', k\mathfrak{m}')\]
die Anzahl der Zahlclassen \(\Mod{k\mathfrak{m}'}\), aus welchen das System aller dieser Zahlen \(\mu\) besteht. Es lässt sich leicht zeigen, dass diese Anzahl \(c\) von \(\mathfrak{m}'\) unabhängig ist. In der That, aus
\[(\mathfrak{o}, \mathfrak{m}')=(\mathfrak{o}, \mathfrak{o}')(\mathfrak{o}', \mathfrak{m}')=(\mathfrak{o}, \mathfrak{o}\mathfrak{m}')(\mathfrak{o}\mathfrak{m}', \mathfrak{m}')\]
folgt
\[kN'(\mathfrak{m}')=N(\mathfrak{o}\mathfrak{m}')(\mathfrak{o}\mathfrak{m}', \mathfrak{m}'),\]
mithin, weil \(N'(\mathfrak{m}')=N(\mathfrak{o}\mathfrak{m}')\) ist (\Go{de-O77-s5}{§. 5}, 1°), \((\mathfrak{o}\mathfrak{m}', \mathfrak{m}')=k\), also auch
\[(k\mathfrak{o}\mathfrak{m}', k\mathfrak{m}')=k,\]
weil offenbar für je zwei Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) der Satz \((\eta\mathfrak{a}, \eta\mathfrak{b})=(\mathfrak{a}, \mathfrak{b})\) gilt, sobald \(\eta\) eine von \(0\) verschiedene Zahl ist. Da ferner
\[(\mathfrak{o}, k\mathfrak{o}\mathfrak{m}')=(\mathfrak{o}, \mathfrak{k}\mathfrak{m}')(\mathfrak{k}\mathfrak{m}', k\mathfrak{o}\mathfrak{m}'),\]
also
\[(\mathfrak{k}\mathfrak{m}', k\mathfrak{o}\mathfrak{m}')=\frac{N(k\mathfrak{o}\mathfrak{m}')}{N(\mathfrak{k}\mathfrak{m}')}=\frac{N(k\mathfrak{o})}{N(\mathfrak{k})}=\frac{k^n}{N(\mathfrak{k})}\]
ist, so ergiebt sich
\[(\mathfrak{k}\mathfrak{m}', k\mathfrak{m}')=(\mathfrak{k}\mathfrak{m}', k\mathfrak{o}\mathfrak{m}')(k\mathfrak{o}\mathfrak{m}', k\mathfrak{m}')=\frac{k^{n+1}}{N(\mathfrak{k})},\]
und folglich ist
\[c=\frac{\psi'(\mathfrak{k})}{N(\mathfrak{k})}k^{n+1}\]
die Anzahl der fraglichen Zahlclassen in Bezug auf den Modul
\[k\mathfrak{m}'=[k\mu_1, k\mu_2\cdots k\mu_n].\]
Wählt man aus jeder dieser Classen einen bestimmten Repräsentanten
\[a_1\mu_1+a_2\mu_2+\cdots+a_n\mu_n,\]
so werden alle Zahlen \(\mu\) derselben Classe durch die Form
\[\mu=(a_1+kz_1)\mu_1+(a_2+kz_2)\mu_2+\cdots+(a_n+kz_n)\mu_n\tag{I}\]
erzeugt, wenn \(z_1\), \(z_2\cdots z_n\) alle ganzen rationalen Zahlen durchlaufen; und die sämmtlichen Zahlen \(\mu\), welche den Bedingungen 1) und 2) genügen, werden durch \(c\) solche lineare Formen erzeugt, und zwar jede nur einmal.

\NFolio{O77}{48}Von diesen Zahlen \(\mu\) sind aber nur diejenigen beizubehalten, welche auch der dritten Bedingung
\[N(\mu)>0\tag{II}\]
genügen. Umgekehrt erzeugt jede solche Zahl \(\mu\) ein Hauptideal \(\mu\mathfrak{o}'\) in \(\mathfrak{o}'\), welches durch das gegebene Ideal \(\mathfrak{m}'\) theilbar ist.

Aber es leuchtet ein, dass, wenn \(\mu\) \emph{alle} diese Zahlen durchläuft, jedes bestimmte, durch \(\mathfrak{m}'\) theilbare Hauptideal \(\mathfrak{a}'\) unendlich oft erzeugt wird. Ist nämlich \(\mu_0\) eine bestimmte von diesen Zahlen \(\mu\), so wird dasselbe Hauptideal \(\mathfrak{o}'\mu_0\) offenbar durch alle, und nur durch die Zahlen \(\mu\) erzeugt, welche von der Form \(\mu=\varepsilon'\mu_0\) sind, wo \(\varepsilon'\) eine beliebige in \(\mathfrak{o}'\) enthaltene Einheit (von positiver Norm) bedeutet. Um dies zu vermeiden, muss man den Zahlen \(\mu\) neue Beschränkungen auferlegen. Zu diesem Zwecke kehren wir zu den Betrachtungen und Bezeichnungen des \Go{de-O77-s10}{§. 10} zurück und erweitern die Bedeutung der dort erklärten \(\nu\) Symbole \(l'\), \(l''\cdots l^{(\nu)}\). Ist \(\omega=\varphi(\theta)\) eine \emph{beliebige} von \(0\) verschiedene Zahl des Körpers \(\Omega\), und \(\omega'=\varphi(\theta')\), so verstehen wir unter \(l'(\omega)\) den reellen Theil des Logarithmen von
\[\frac{\omega'}{\sqrt[n]{N(\omega)}}\]
oder das Doppelte dieses reellen Theiles, je nachdem \(\theta'\) eine relle\Sic{d084} oder imaginäre Wurzel der irreductibelen Gleichung \(f(\theta')=0\) ist; legt man ferner den Symbolen \(l''(\omega)\), \(l'''(\omega)\cdots l^{(\nu)}(\omega)\) die entsprechende Bedeutung in Bezug auf die Wurzeln \(\theta''\), \(\theta'''\cdots\theta^{(\nu)}\) bei, so ist offenbar
\[l'(\omega)+l''(\omega)+\cdots+l^{(\nu)}(\omega)=0.\]
Bilden nun \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\) ein bestimmtes Fundamentalsystem \(\mathfrak{R}\) von Einheiten der Ordnung \(\mathfrak{o}'\), so wollen wir unter den \emph{Exponenten} der Zahl \(\omega\) in Bezug auf \(\mathfrak{R}\) diejenigen völlig bestimmten reellen Werthe \(x_1(\omega)\), \(x_2(\omega)\cdots x_{\nu-1}(\omega)\) verstehen, welche den \(\nu\) Gleichungen
\[\begin{aligned} l'(\varrho_1')x_1(\omega)+l'(\varrho_2')x_2(\omega)+\cdots+l'(\varrho_{\nu-1}')x_{\nu-1}(\omega)&=l'(\omega)\\ l''(\varrho_1')x_1(\omega)+l''(\varrho_2')x_2(\omega)+\cdots+l''(\varrho_{\nu-1}')x_{\nu-1}(\omega)&=l''(\omega)\\ \hdotsfor{2}\\ l^{(\nu)}(\varrho_1')x_1(\omega)+l^{(\nu)}(\varrho_2')x_2(\omega)+\cdots+l^{(\nu)}(\varrho_{\nu-1}')x_{\nu-1}(\omega)&=l^{(\nu)}(\omega) \end{aligned}\]
genügen, deren letzte eine Folge der übrigen ist. Da \(l'(\alpha\beta)=l'(\alpha)+l'(\beta)\) ist, \NFolio{O77}{49}und dasselbe für die anderen Symbole \(l''\), \(l'''\cdots l^{(\nu)}\) gilt, so ist auch \(x_1(\alpha\beta)=x_1(\alpha)+x_1(\beta)\), und dasselbe gilt auch für die anderen Exponenten \(x_2\), \(x_3\cdots x_{\nu-1}\). Die Exponenten der Einheit
\[\varepsilon'=\varrho'^u\varrho_1'^{u_1}\varrho_2'^{u_2}\cdots\varrho_{\nu-1}'^{u_{\nu-1}},\]
wo \(\varrho'\) wieder eine primitive Wurzel der Gleichung \(\varrho'^{r'}=1\) bedeutet, sind offenbar die ganzen rationalen Zahlen \(u_1\), \(u_2\cdots u_{\nu-1}\).

Ist nun \(\mu_0\) eine bestimmte der oben definirten Zahlen \(\mu\), d. h. eine Zahl, welche in einer der \(c\) linearen Formen (I) enthalten ist und zugleich der Bedingung (II) genügt, so sind die sämmtlichen Producte \(\mu=\varepsilon'\mu_0\), welche den sämmtlichen Einheiten \(\varepsilon'\) der Ordnung \(\mathfrak{o}'\) entsprechen, eben solche Zahlen, und alle diese Zahlen \(\mu\) und keine anderen liefern, wie oben bemerkt, ein und dasselbe durch \(\mathfrak{m}'\) theilbare Hauptideal \(\mathfrak{a}'=\mathfrak{o}'\mu_0=\mathfrak{o}'\mu\) der Ordnung \(\mathfrak{o}'\). Da nun
\[x_1(\mu)=x_1(\mu_0)+u_1\cdots x_{\nu-1}(\mu)=x_{\nu-1}(\mu_0)+u_{\nu-1}\]
ist, so kann man die ganzen rationalen Zahlen \(u_1\), \(u_2\cdots u_{\nu-1}\) offenbar stets und nur auf eine einzige Art so wählen, dass
\[0\leqq x_1(\mu)<1\cdots 0\leqq x_{\nu-1}(\mu)<1\tag{III}\]
wird, und da hierbei der in \(\varepsilon'\) auftretende Factor \(\varrho'^u\) seine sämmtlichen \(r'\) Werthe
\[1, \varrho', \varrho'^2\cdots\varrho'^{r'-1}\]
durchlaufen darf, so werden durch diese Bedingungen (III) aus dem System aller mit \(\mu_0\) associirten Zahlen \(\mu=\varepsilon'\mu_0\) genau \(r'\) Zahlen \(\mu\) herausgehoben, während alle übrigen ausgeschlossen werden. Lässt man daher \(\mu\) alle diejenigen Zahlen durchlaufen, welche in den \(c\) linearen Formen (I) enthalten sind und zugleich den Bedingungen (II) und (III) genügen, so wird jedes durch \(\mathfrak{m}'\) theilbare Hauptideal \(\mathfrak{a}'=\mathfrak{o}'\mu\) der Ordnung \(\mathfrak{o}'\) genau \(r'\) mal erzeugt, und folglich ist der von uns betrachtete Theil \(S''\) der Summe \(S'\) identisch mit
\[\frac{1}{r'}\sum\frac{s-1}{N'(\mathfrak{o}'\mu)^s}=\frac{1}{r'}\sum\frac{s-1}{N(\mu)^s}.\]

Nun zerlegen wir diese Summe abermals in \(c\) Partialsummen, indem wir jedesmal die Beiträge derjenigen Zahlen \(\mu\) zu einer Partialsumme sammeln, welche in \NFolio{O77}{50}\emph{einer und derselben} Linearform (I) enthalten sind und ausserdem den Bedingungen (II) und (III) genügen. Es sei \(t\) eine beliebige positive Grösse, und \(T\) die entsprechende Anzahl dieser Zahlen \(\mu\), für welche zugleich
\[N(\mu)\leqq t\tag{IV}\]
wird, so wollen wir beweisen, dass der Quotient \(T:t\) mit unendlich wachsendem \(t\) sich einem endlichen Grenzwerthe nähert. Zu diesem Zwecke bezeichnen wir mit
\[h_1, h_2\cdots h_n\]
ein System von reellen, \emph{stetig} veränderlichen Grössen und betrachten die \(n\) homogenen linearen Functionen \(\omega'\), \(\omega''\cdots\omega^{(n)}\), welche aus
\[\omega=h_1\mu_1+h_2\mu_2+\cdots+h_n\mu_n\]
dadurch hervorgehen, dass die dem Körper \(\Omega\) angehörigen Constanten \(\mu_1\), \(\mu_2\cdots\mu_n\) durch die mit ihnen conjugirten Zahlen ersetzt werden, welche der Reihe nach den Wurzeln \(\theta'\), \(\theta''\cdots\theta^{(n)}\) der Gleichung \(f(\theta)=0\) entsprechen. Setzen wir auch in allen Fällen, wo die Werthe der Variabeln \(h_1\), \(h_2\cdots h_n\) nicht sämmtlich rational sind, der Kürze wegen
\[\omega'\omega''\cdots\omega^{(n)}=N(\omega),\]
so ist \(N(\omega)\) eine homogene Function \(n^{\text{ten}}\) Grades von den Variabeln \(h_1\), \(h_2\cdots h_n\). Wir beschränken nun zunächst die Variabilität dieser Grössen durch die Bedingung
\[0<N(\omega)\leqq 1\tag{V}\]
und definiren hierauf ein System von \(\nu\) Functionen
\[l'(\omega), l''(\omega)\cdots l^{(\nu)}(\omega)\]
und aus diesem ein System von \((\nu-1)\) Functionen
\[x_1(\omega), x_2(\omega)\cdots x_{\nu-1}(\omega)\]
genau nach denselben Regeln, wie dies oben für den Fall geschehen ist, dass die sämmtlichen Variabeln \(h_1\), \(h_2\cdots h_n\) rationale Werthe haben, und folglich \(\omega\) eine Zahl des Körpers \(\Omega\) ist. Hierauf beschränken wir die Variabilität der Grössen \(h_1\), \(h_2\cdots h_n\) ferner durch die \((\nu-1)\) Bedingungen
\NFolio{O77}{51}\[0\leqq x_1(\omega)<1\cdots 0\leqq x_{\nu-1}(\omega)<1.\tag{VI}\]
Hierdurch, sowie durch die Bedingung (V), ist den Variabeln \(h_1\), \(h_2\cdots h_n\) ein bestimmtes Gebiet \(G\) angewiesen, und zwar ist (vergl. D. \Go{de-V71-s167}{§. 167}) das über dieses Gebiet \(G\) ausgedehnte \(n\)fache Integral
\[g=\int dh_1dh_2\cdots dh_n=\frac{\sigma L(\varrho_1', \varrho_2'\cdots\varrho_{\nu-1}')}{\sqrt{\pm\Delta(\mu_1, \mu_2\cdots\mu_n)}}=\frac{\sigma r'\mathrm{E}(\mathfrak{o}')}{kN'(\mathfrak{m}')\sqrt{\pm D}},\]
wo \(\sigma=2^{\nu-1}\pi^{n-\nu}\), im Falle \(n=2\nu\) aber \(=(2\pi)^{\nu}\) ist; \(\sqrt{\pm D}\) bedeutet die positive Quadratwurzel aus dem absoluten Werthe der Grundzahl \(D\) des Körpers \(\Omega\).

Die oben mit \(T\) bezeichnete Anzahl der in einer bestimmten Linearform (I) enthaltenen Zahlen \(\mu\), welche ausserdem den Bedingungen (II), (III), (IV) genügen, besitzt nun die folgende Bedeutung für das eben definirte Gebiet \(G\). Setzt man
\[h_1=\frac{a_1+kz_1}{\sqrt[n]{t}}, h_2=\frac{a_2+kz_2}{\sqrt[n]{t}}\cdots h_n=\frac{a_n+kz_n}{\sqrt[n]{t}},\]
so bringt jedes System von \(n\) ganzen rationalen Zahlen \(z_1\), \(z_2\cdots z_n\), welchem eine solche Zahl \(\mu\) entspricht, ein System von \(n\) reellen Werthen \(h_1\), \(h_2\cdots h_n\) hervor, welches dem Gebiete \(G\) angehört; denn da \(N(\omega)\) eine homogene Function \(n^{\text{ten}}\) Grades, jede der Functionen \(x_1(\omega)\), \(x_2(\omega)\cdots x_{\nu-1}(\omega)\) aber eine homogene Function \(0^{\text{ten}}\) Grades von den Variabeln \(h_1\), \(h_2\cdots h_n\) ist, so gehen die Bedingungen (II) und (IV) in die Bedingung (V), und die Bedingungen (III) in die Bedingungen (VI) über. Setzt man ferner
\[\frac{k}{\sqrt[n]{t}}=\delta; \frac{a_1}{\sqrt[n]{t}}=h_1^0, \frac{a_2}{\sqrt[n]{t}}=h_2^0\cdots\frac{a_n}{\sqrt[n]{t}}=h_n^0,\]
so ist das durch \(z_1\), \(z_2\cdots z_n\) hervorgebrachte, dem Gebiet \(G\) angehörende Werthsystem \(h_1\), \(h_2\cdots h_n\) von der Beschaffenheit, dass die Grössen
\[\frac{h_1-h_1^0}{\delta}=z_1, \frac{h_2-h_2^0}{\delta}=z_2\cdots\frac{h_n-h_n^0}{\delta}=z_n\]
\emph{ganze rationale Zahlen} werden; und umgekehrt leuchtet ein, dass jedes dem Gebiete \(G\) angehörende Werthsystem \(h_1\), \(h_2\cdots h_n\), welches dieser letzten Bedingung genügt, rückwärts ein System von ganzen rationalen Zahlen \(z_1\), \(z_2\cdots z_n\) und dadurch \NFolio{O77}{52}eine Zahl \(\mu\) der Linearform (I) hervorbringt, welche auch den Bedingungen (II), (III), (IV) genügt. Mithin ist \(T\) die Anzahl derjenigen dem Gebiete \(G\) angehörenden Werthsysteme \(h_1\), \(h_2\cdots h_n\), für welche die Quotienten
\[\frac{h_1-h_1^0}{\delta}, \frac{h_2-h_2^0}{\delta}\cdots\frac{h_n-h_n^0}{\delta}\]
ganze rationale Zahlen werden. Wächst nun \(t\) über alle Grenzen, so wird \(\delta\) unendlich klein, und aus dem Begriffe eines \(n\)fachen bestimmten Integrals ergiebt sich, dass
\[\lim(T\delta^n)=k^n\lim\left(\frac{T}{t}\right)=\int dh_1dh_2\cdots dh_n=g\]
ist, mögen die Grössen \(h_1^0\), \(h_2^0\cdots h_n^0\) von \(\delta\) unabhängig sein oder nicht. Nach einem Fundamentalsatze von Dirichlet (D. §. 118) folgt hieraus, dass die auf alle Zahlen \(\mu\) der einen Linearform (I) ausgedehnte Partialsumme
\[\frac{1}{r'}\sum\frac{s-1}{N(\mu)^s}\]
für alle positiven Werthe von \((s-1)\) convergirt und für unendlich kleine Werthe von \((s-1)\) sich dem Grenzwerthe
\[\frac{1}{r'}\lim\left(\frac{T}{t}\right)=\frac{g}{k^nr'}=\frac{\sigma\mathrm{E}(\mathfrak{o}')}{k^{n+1}N'(\mathfrak{m}')\sqrt{\pm D}}\]
nähert. Da derselbe von den Zahlen \(a_1\), \(a_2\cdots a_n\), welche diese eine Linearform charakterisiren, gänzlich unabhängig ist, und da die Anzahl der Partialsummen, aus welchen die bis jetzt von uns betrachtete Summe \(S''\) besteht,
\[=c=\frac{\psi'(\mathfrak{k})}{N(\mathfrak{k})}k^{n+1}\]
ist, so erhalten wir das Resultat
\[\lim S''=\lim\sum\frac{s-1}{N'(\mathfrak{a}')^s}=\frac{\psi'(\mathfrak{k})}{N(\mathfrak{k})}\cdot\frac{\sigma\mathrm{E}(\mathfrak{o}')}{N'(\mathfrak{m}')\sqrt{\pm D}},\]
wo links die Summe über alle durch \(\mathfrak{m}'\) theilbaren Hauptideale \(\mathfrak{a}'\) der Ordnung \(\mathfrak{o}'\) ausgedehnt ist.

\NFolio{O77}{53}\Head{\SecMark{O77-s13}{§ 13. Resultat dieser Methode}§. 13.}
\Head{Resultat dieser Methode.}
Mit Hülfe des eben bewiesenen Satzes ist es leicht, unsere Aufgabe zu lösen. Nimmt man \(\mathfrak{m}'=\mathfrak{o}'\), also \(N'(\mathfrak{m}')=1\), so ergiebt sich
\[\lim\sum\frac{s-1}{N'(\mathfrak{a}')^s}=\frac{\psi'(\mathfrak{k})}{N(\mathfrak{k})}\cdot\frac{\sigma\mathrm{E}(\mathfrak{o}')}{\sqrt{\pm D}},\]
wo die Summe links über alle Ideale \(\mathfrak{a}'\) ausgedehnt ist, welche der Hauptclasse \(O'\) der Ordnung \(\mathfrak{o}'\) angehören.

Nun sei \(B'\) eine beliebige Ideal-Classe der Ordnung \(\mathfrak{o}'\), und \(\mathfrak{m}'\) ein bestimmtes Ideal der inversen Classe \(B'^{-1}\). Durchläuft \(\mathfrak{b}'\) alle Ideale der Classe \(B'\), während \(\mathfrak{m}'\) unverändert bleibt, so werden die Producte \(\mathfrak{b}'\mathfrak{m}'\) lauter Hauptideale \(\mathfrak{a}'\) der Ordnung \(\mathfrak{o}'\), welche durch \(\mathfrak{m}'\) theilbar sind; und umgekehrt, ist \(\mathfrak{a}'\) ein durch \(\mathfrak{m}'\) theilbares Hauptideal der Ordnung \(\mathfrak{o}'\), so giebt es (nach \Go{de-O77-s5}{§. 5}, 3°) ein und nur ein Ideal \(\mathfrak{b}'\) in \(\mathfrak{o}'\) von der Art, dass \(\mathfrak{b}'\mathfrak{m}'=\mathfrak{a}'\) wird, und \(\mathfrak{b}'\) muss nothwendig der Classe \(B'\) angehören, weil \(\mathfrak{m}'\) ein Ideal der inversen Classe ist. Da ausserdem \(N'(\mathfrak{b}'\mathfrak{m}')=N'(\mathfrak{b}')N'(\mathfrak{m}')\) ist, so ist die über alle Ideale \(\mathfrak{b}'\) der Classe \(B'\) ausgedehnte Summe
\[\sum\frac{s-1}{N'(\mathfrak{b}')^s}=N'(\mathfrak{m}')^s\sum\frac{s-1}{N'(\mathfrak{a}')^s},\]
wo \(\mathfrak{a}'\) alle durch \(\mathfrak{m}'\) theilbaren Hauptideale der Ordnung \(\mathfrak{o}'\) durchläuft. Hieraus ergiebt sich nach dem Schlusssatz des vorigen Paragraphen für unendlich kleine positive Werthe von \((s-1)\)
\[\lim\sum\frac{s-1}{N'(\mathfrak{b}')^s}=\frac{\psi'(\mathfrak{k})}{N(\mathfrak{k})}\cdot\frac{\sigma\mathrm{E}(\mathfrak{o}')}{\sqrt{\pm D}},\]
d. h. der Grenzwerth der über alle Ideale einer beliebigen Classe in \(\mathfrak{o}'\) ausgedehnten Summe ist für jede Classe \emph{derselbe}, und zwar offenbar von \(0\) verschieden.

\NFolio{O77}{54}Für den Specialfall, in welchem \(\mathfrak{o}'\) das Gebiet \(\mathfrak{o}\) aller ganzen Zahlen des Körpers \(\Omega\) ist, ergiebt sich hieraus, weil \(\mathfrak{k}=\mathfrak{o}\), \(N(\mathfrak{k})=\psi'(\mathfrak{k})=1\) wird, und weil die Anzahl \(h\) aller Ideal-Classen der Ordnung \(\mathfrak{o}\) endlich ist (D. \Go{de-V71-s164}{§. 164}), das Resultat
\[\lim S=\lim\sum\frac{s-1}{N(\mathfrak{a})^s}=h\frac{\sigma\mathrm{E}(\mathfrak{o})}{\sqrt{\pm D}},\]
wo die Summe über alle Ideale \(\mathfrak{a}\) der Ordnung \(\mathfrak{o}\) auszudehnen ist.

Durchläuft nun \(\mathfrak{a}'\) alle Ideale der Ordnung \(\mathfrak{o}'\), so durchläuft \(\mathfrak{o}\mathfrak{a}'\) alle diejenigen Ideale der Ordnung \(\mathfrak{o}\), welche relative Primideale zu dem Führer \(\mathfrak{k}\) sind, und jedes nur ein einziges Mal. Da zugleich \(N'(\mathfrak{a}')=N(\mathfrak{o}\mathfrak{a}')\) ist, so ist die über alle Ideale \(\mathfrak{a}'\) der Ordnung \(\mathfrak{o}'\) ausgedehnte Summe
\[S'=\sum\frac{s-1}{N'(\mathfrak{a}')^s}=\sum\frac{s-1}{N(\mathfrak{o}\mathfrak{a}')^s};\]
durchläuft aber \(\mathfrak{p}\) alle verschiedenen in \(\mathfrak{k}\) aufgehenden Primideale in \(\mathfrak{o}\), so ist nach den allgemeinen Gesetzen der Theilbarkeit die über alle Ideale \(\mathfrak{a}\) der Ordnung \(\mathfrak{o}\) ausgedehnte Summe
\[\sum\frac{1}{N(\mathfrak{a})^s}=\prod\frac{1}{1-\frac{1}{N(\mathfrak{p})^s}}\cdot\sum\frac{1}{N(\mathfrak{o}\mathfrak{a}')^s}=\prod\frac{1}{1-\frac{1}{N(\mathfrak{p})^s}}\cdot\sum\frac{1}{N'(\mathfrak{a}')^s},\]
und folglich, weil
\[\prod\left(1-\frac{1}{N(\mathfrak{p})}\right)=\frac{\psi(\mathfrak{k})}{N(\mathfrak{k})}\]
ist,
\[\lim\sum\frac{s-1}{N'(\mathfrak{a}')^s}=\frac{\psi(\mathfrak{k})}{N(\mathfrak{k})}\lim\sum\frac{s-1}{N(\mathfrak{a})^s},\]
d. h.
\[\lim S'=\frac{\psi(\mathfrak{k})}{N(\mathfrak{k})}\lim S.\]
Da die rechte Seite einen endlichen Werth hat, so folgt zunächst, dass die Anzahl \(h'\) der Ideal-Classen in \(\mathfrak{o}'\) endlich sein muss, weil oben für jeden Bestandtheil der \NFolio{O77}{55}linken Seite, welcher einer einzelnen Classe entspricht, ein und derselbe von \(0\) verschiedene Grenzwerth gefunden ist. Setzt man diesen Werth und ebenso den Grenzwerth der rechten Seite ein, so ergiebt sich
\[h'\frac{\psi'(\mathfrak{k})}{N(\mathfrak{k})}\cdot\frac{\sigma\mathrm{E}(\mathfrak{o}')}{\sqrt{\pm D}}=\frac{\psi(\mathfrak{k})}{N(\mathfrak{k})}\cdot h\frac{\sigma\mathrm{E}(\mathfrak{o})}{\sqrt{\pm D}},\]
und hieraus
\[\frac{h'}{h}=\frac{\psi(\mathfrak{k})}{\psi'(\mathfrak{k})}\cdot\frac{\mathrm{E}(\mathfrak{o})}{\mathrm{E}(\mathfrak{o}')},\]
was mit dem in \Go{de-O77-s10}{§. 10} nach der Methode von Gauss gefundenen Resultat übereinstimmt.

\selectlanguage{german}\frenchspacing
\UnitStart{A78}{1}{1878. Ideale und höhere Congruenzen}{1}
\Source{\emph{Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen} 23 (1878), pp.~3–37}
\NFolio{A78}{3}\ChapTitle{Über den Zusammenhang zwischen der Theorie der Ideale und der Theorie der höheren Congruenzen.}
\Center{Von \emph{R. \Name{Dedekind}.}}
\Center{Vorgetragen in der Sitzung der Königl. Gesellsch. d. Wissensch. am 5. Januar 1878.}
\noindent Die neuen Principien, durch welche ich zu einer ausnahmelosen und strengen Theorie der Ideale gelangt bin, habe ich zuerst vor sieben Jahren in der zweiten Auflage der \emph{Vorlesungen über Zahlentheorie von Dirichlet} (\Go{de-V71-s159}{§§ 159}--170) entwickelt und neuerdings in dem \emph{Bulletin des sciences mathématiques et astronomiques} (t. XI, p. 278; t. I (2e série), p. 17, 69, 144, 207) ausführlicher und in etwas veränderter Form dargestellt. Mit demselben Gegenstande hatte ich mich schon vorher, durch die grosse Entdeckung \Name{Kummer}'s angeregt, eine lange Reihe von Jahren hindurch beschäftigt, wobei ich von einer ganz anderen Grundlage, nämlich von der Theorie der höheren Congruenzen ausging; allein obgleich diese Untersuchungen mich dem erstrebten Ziele sehr nahe brachten, so konnte ich mich zu ihrer Veröffentlichung doch nicht entschliessen, weil die so entstandene Theorie hauptsächlich an zwei Unvollkommenheiten leidet. Die eine besteht darin, dass die Untersuchung eines Gebietes von ganzen algebraischen Zahlen sich zunächst auf die Betrachtung einer bestimmten Zahl und der ihr entsprechenden Gleichung gründet, welche als Congruenz aufgefasst wird, und dass die so erhaltenen Definitionen der idealen Zahlen (oder vielmehr der Theilbarkeit durch die idealen Zahlen) zufolge dieser bestimmt gewählten Darstellungsform nicht von vornherein den Charakter der \emph{Invarianz} erkennen lassen, welcher in Wahrheit diesen Begriffen zukommt; die zweite Unvollkommenheit dieser Begründungsart besteht darin, dass bisweilen eigenthümliche Ausnahmefälle auftreten, \NFolio{A78}{4}welche eine besondere Behandlung verlangen. Meine neuere Theorie dagegen gründet sich ausschliesslich auf solche Begriffe, wie die des \emph{Körpers}, der \emph{ganzen Zahl}, des \emph{Ideals}, zu deren Definition es gar keiner bestimmten Darstellungsform der Zahlen bedarf, und wie hierdurch der erstgenannte Mangel von selbst wegfällt, so bewährt sich die Kraft dieser äusserst einfachen Begriffe auch darin, dass bei dem Beweise der allgemeinen Gesetze der Theilbarkeit eine Unterscheidung mehrerer Fälle gar niemals mehr auftritt. Über den Zusammenhang zwischen beiden Begründungsarten habe ich in den \emph{Göttingischen gelehrten Anzeigen} vom 20. September 1871 (S. 1488--1492) einige Bemerkungen und Sätze ohne Beweis mitgetheilt, und namentlich habe ich daselbst den Grund aufgedeckt, auf welchem das Auftreten der erwähnten eigenthümlichen Ausnahmefälle beruht. Seitdem ist im Jahre 1874 eine Theorie der idealen Zahlen von \Name{Zolotareff} erschienen, welche in russischer Sprache abgefasst und unter dem Titel \emph{Théorie des nombres entiers complexes, avec une application au calcul intégral} im \emph{Jahrbuch über die Fortschritte der Mathematik} (Bd. 6, S. 117) angezeigt und kurz besprochen ist. Aus dieser Anzeige\Fn{Nur auf diese kann ich mich hier berufen; zwar habe ich das Originalwerk nach mehreren vergeblichen Versuchen, es mir im Buchhandel zu verschaffen, kürzlich durch die Güte des Herrn Professor \Name{Wangerin} geliehen erhalten, aber bei meiner Unkenntniss der russischen Sprache habe ich zu meinem grossen Bedauren nur das Wenige verfolgen können, was schon aus dem Anblick der Formeln verständlich ist.} geht hervor, dass die Theorie von \Name{Zolotareff} sich ebenfalls auf die Theorie der höheren Congruenzen gründet, dass aber gerade die Behandlung der erwähnten Ausnahmefälle vorläufig ausgeschlossen und einer späteren Darstellung vorbehalten ist. Ich weiss nicht, ob diese in Aussicht gestellte Vervollständigung seitdem veröffentlicht worden ist; da aber der Zusammenhang zwischen den beiden Begründungsarten der allgemeinen Idealtheorie an sich ein hinreichendes Interesse besitzt, so erlaube ich mir, im Folgenden die Beweise zu den in den \emph{Göttingischen gelehrten Anzeigen} mitgetheilten Bemerkungen nachzuliefern. Hierbei muss ich sowohl meine Theorie der Ideale, als auch die Theorie der höheren \NFolio{A78}{5}Congruenzen, von welcher ich früher in \Name{Borchardt}'s \emph{Journal} (Bd. 54, S. 1) eine gedrängte Darstellung gegeben habe, als bekannt voraussetzen; der Kürze halber werde ich diese Abhandlung über die Congruenzen mit \emph{C.}, die zweite Auflage der \emph{Zahlentheorie von Dirichlet} mit \emph{D.}, und die oben angeführte Abhandlung im \emph{Bulletin des sciences mathématiques} mit \emph{B.} citiren.

\Head{\SecMark{A78-s1}{§ 1}§. 1.}
Es sei \(\Omega\) ein endlicher Körper vom Grade \(n\), und \(\mathfrak{o}\) das Gebiet aller in \(\Omega\) enthaltenen ganzen Zahlen, so giebt es immer eine aus \(n\) von einander unabhängigen ganzen Zahlen
\[\omega_1, \omega_2 \ldots \omega_n\]
bestehende Basis des Gebietes \(\mathfrak{o}\), d. h. das System \(\mathfrak{o}\) ist identisch mit dem Inbegriffe
\[[\omega_1, \omega_2 \ldots \omega_n]\]
aller Zahlen \(\omega\) von der Form
\[\omega = h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n,\]
wo
\[h_1, h_2 \ldots h_n\]
willkürliche ganze rationale Zahlen bedeuten; die Discriminante
\[\Delta(\omega_1, \omega_2 \ldots \omega_n) = \Delta(\Omega) = D,\]
welche von der Wahl der Basiszahlen \(\omega_1\), \(\omega_2 \ldots \omega_n\) unabhängig ist, heisst die Grundzahl oder die Discriminante des Körpers \(\Omega\) (\emph{D.} \Go{de-V71-s159}{§§. 159}, 160, 162; \emph{B.} \Go{de-F76-s13}{§§. 13}--18).

Ist nun \(\theta\) eine bestimmte ganze Zahl des Körpers, so kann man
\[\begin{array}{llll} 1 & = c_1^0\omega_1 & +c_2^0\omega_2 & +\ldots+c_n^0\omega_n \\ \theta & = c_1'\omega_1 & +c_2'\omega_2 & +\ldots+c_n'\omega_n \\ \theta^2 & = c_1''\omega_1 & +c_2''\omega_2 & +\ldots+c_n''\omega_n \\ \hdotsfor{4} \\ \theta^{n-1} & = c_1^{(n-1)}\omega_1 & +c_2^{(n-1)}\omega_2 & +\ldots+c_n^{(n-1)}\omega_n \end{array}\] \NFolio{A78}{6}setzen, wo die sämmtlichen \(n^2\) Coefficienten oder Coordinaten \(c\) ganze rationale Zahlen bedeuten, und es ist
\[\Delta(1, \theta, \theta^2 \ldots \theta^{n-1}) = Dk^2,\]
wo
\[k = \sum\pm c_1^0 c_2' \ldots c_n^{(n-1)}\]
eine ganze rationale Zahl ist; diese Zahl \(k\), deren absoluter Werth von der Wahl der Basiszahlen \(\omega_1\), \(\omega_2 \ldots \omega_n\) unabhängig ist, soll im Folgenden der Kürze halber der \emph{Index} der ganzen Zahl \(\theta\) genannt werden. Ist \(k\), wie wir immer voraussetzen werden, von \(0\) verschieden, so sind die \(n\) Zahlen
\[1, \theta, \theta^2 \ldots \theta^{n-1}\]
von einander unabhängig (\emph{D.} \Go{de-V71-s159}{§. 159}; \emph{B.} \Go{de-F76-s4}{§§. 4}, 15, 17) und \(\theta\) ist die Wurzel einer irreductibelen Gleichung \(n\)ten Grades
\[F(\theta) = \theta^n+a_1\theta^{n-1}+a_2\theta^{n-2}+\ldots+a_n = 0,\]
deren Coefficienten \(1\), \(a_1\), \(a_2 \ldots a_n\) ganze rationale Zahlen sind.

Bedeutet ferner \(\varphi(t)\) jede beliebige \emph{Function} der Variabelen \(t\), --- und ich bemerke ein für allemal, dass unter diesem Namen und unter einem Zeichen von der Form \(\varphi(t)\), \(f(t) \ldots\) in der gegenwärtigen Abhandlung ausschliesslich eine ganze Function von \(t\) verstanden werden soll, deren Coefficienten ganze rationale Zahlen sind ---, so bildet der Inbegriff \(\mathfrak{o}'\) aller Zahlen von der Form
\[\omega' = \varphi(\theta)\]
eine sogenannte \emph{Ordnung} (\emph{D.} \Go{de-V71-s165}{§§. 165}, 166; \emph{B.} \Go{de-F76-s23}{§. 23}); alle diese Zahlen sind ganze Zahlen des Körpers \(\Omega\) und folglich auch in \(\mathfrak{o}\) enthalten. Offenbar ist es gestattet, nur solche Functionen
\[\varphi(t) = x_0+x_1t+x_2t^2+\ldots+x_{n-1}t^{n-1}\]
zu betrachten, deren Grad kleiner als \(n\) ist; denn wenn der Grad einer Function \(\varphi_1(t)\) gleich \(n\) oder grösser ist, so liefert sie, durch die Function
\[F(t) = t^n+a_1t^{n-1}+a_2t^{n-2}+\ldots+a_{n-1}t+a_n\] \NFolio{A78}{7}dividirt, einen Rest \(\varphi(t)\) von niedrigerem Grade als \(n\), und gleichzeitig ist \(\varphi_1(\theta) = \varphi(\theta)\); mit Benutzung einer schon oben gebrauchten Bezeichnungsweise (\emph{B.} \Go{de-F76-s3}{§. 3}) kann man daher
\[\mathfrak{o}' = [1, \theta, \theta^2 \ldots \theta^{n-1}]\]
setzen. Ausserdem ergiebt sich aus der Irreductibilität der Gleichung \(F(\theta) = 0\), dass jede Zahl \(\omega'\) nur auf eine einzige Weise in dieser letzteren Form \(\varphi(\theta)\) darstellbar ist; doch werden wir uns im Folgenden durchaus nicht immer auf diese Darstellungsform der Zahlen \(\omega'\) beschränken, vielmehr auch Functionen von beliebig hohem Grade zulassen.

Die sämmtlichen \emph{Primzahlen} \(p\), --- mit welchem Namen stets rationale, positive Primzahlen bezeichnet sein sollen ---, zerfallen nun, nachdem einmal eine bestimmte Zahl \(\theta\) gewählt und der Darstellung zu Grunde gelegt ist, in zwei verschiedene Arten; die \emph{erste} Art besteht aus den unendlich vielen Primzahlen, welche in dem Index \(k\) der Zahl \(\theta\) \emph{nicht} aufgehen; falls \(k = \pm 1\) ist, gehören alle Primzahlen dieser ersten Art an, und \(\mathfrak{o}'\) ist identisch mit \(\mathfrak{o}\). Wenn aber \(k^2 > 1\) ist, so giebt es eine endliche Anzahl von Primzahlen der \emph{zweiten} Art, nämlich solchen, welche in \(k\) aufgehen. Es wird sich im folgenden Paragraphen zeigen, dass die Zerlegung der Primzahlen \(p\) der ersten Art, oder vielmehr die Zerlegung der ihnen entsprechenden Hauptideale \(\mathfrak{o}p\)\Fn{Diese Bezeichnung der Hauptideale ist zweckmässiger als diejenige \(\mathfrak{i}(p)\), welche ich früher (\emph{D.} \Go{de-V71-s163}{§. 163}) gebraucht habe.} in Producte aus lauter Primidealen sich vollständig zurückführen lässt auf die Zerlegung der Function \(F(t)\) in ein Product aus lauter Primfunctionen in Bezug auf den Modul \(p\) (\emph{C.} 6.), während dies für Primzahlen der zweiten Art nicht in gleich einfacher Weise möglich ist. Dieser Untersuchung sind folgende Bemerkungen vorauszuschicken.

Es sei \(p\) eine bestimmte Primzahl der \emph{ersten} Art, also \(k\) nicht theilbar durch \(p\). In diesem Fall ist eine in \(\mathfrak{o}'\) enthaltene Zahl
\[\omega' = x_0+x_1\theta+x_2\theta^2+\ldots+x_{n-1}\theta^{n-1}\]
nur dann durch \(p\) theilbar (also von der Form \(p\omega\), wo \(\omega\) eine ganze, \NFolio{A78}{8}d. h. in \(\mathfrak{o}\) enthaltene Zahl bedeutet), wenn alle Coefficienten \(x_0\), \(x_1\), \(x_2 \ldots x_{n-1}\) durch \(p\) theilbar sind; denn setzt man
\[\begin{aligned} h_1 & = c_1^0x_0+c_1'x_1+c_1''x_2+\ldots+c_1^{(n-1)}x_{n-1} \\ h_2 & = c_2^0x_0+c_2'x_1+c_2''x_2+\ldots+c_2^{(n-1)}x_{n-1} \\ \hdotsfor{2} \\ h_n & = c_n^0x_0+c_n'x_1+c_n''x_2+\ldots+c_n^{(n-1)}x_{n-1}, \end{aligned}\]
so ist
\[\omega' = h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n,\]
und wenn \(\omega'\) durch \(p\) theilbar sein soll, so muss (zufolge der Bedeutung von \(\omega_1\), \(\omega_2 \ldots \omega_n\)) jede der Coordinaten \(h_1\), \(h_2 \ldots h_n\) durch \(p\) theilbar sein; hieraus ergiebt sich aber weiter, dass die Producte \(kx_0\), \(kx_1\), \(kx_2 \ldots kx_{n-1}\), und folglich auch die Coefficienten \(x_0\), \(x_1\), \(x_2 \ldots x_{n-1}\) sämmtlich durch \(p\) theilbar sein müssen, wie behauptet war. Denselben Satz kann man offenbar auch so aussprechen: ist eine Zahl \(\omega'\) der Ordnung \(\mathfrak{o}'\) theilbar durch eine Primzahl \(p\) der ersten Art, so ist auch der Quotient \(\frac{\omega'}{p}\) eine Zahl derselben Ordnung \(\mathfrak{o}'\). Umgekehrt, wenn alle Coefficienten \(x_0\), \(x_1\), \(x_2 \ldots x_{n-1}\) durch \(p\) theilbar sind, so ist selbstverständlich auch \(\omega'\) durch \(p\) theilbar. Es sind daher zwei Zahlen \(\varphi_1(\theta)\) und \(\varphi_2(\theta)\) der Ordnung \(\mathfrak{o}'\) stets und nur dann einander congruent nach dem Modul \(p\), d. h. ihre Differenz \(\varphi_1(\theta)-\varphi_2(\theta)\) ist theilbar durch \(p\), wenn je zwei entsprechende Coefficienten der beiden Functionen \(\varphi_1(t)\) und \(\varphi_2(t)\) einander nach \(p\) congruent sind, d. h. in der Bezeichnungsweise der Theorie der höheren Congruenzen, wenn
\[\varphi_1(t)\equiv\varphi_2(t)\Mod{p}\]
ist (\emph{C.} 1.). Hierbei war aber vorausgesetzt, dass die Grade der Functionen \(\varphi_1(t)\), \(\varphi_2(t)\) kleiner als \(n\) waren; ist dies nicht der Fall, so erhält man durch Division mit \(F(t)\) eine Identität von der Form
\[\varphi_1(t)-\varphi_2(t) = F(t)\psi(t)+\psi_1(t),\]
wo \(\psi_1(t)\) von niedrigerem Grade als \(n\) ist, und hieraus \(\varphi_1(\theta)-\varphi_2(\theta) = \psi_1(\theta)\); soll nun
\NFolio{A78}{9}\[\varphi_1(\theta)\equiv\varphi_2(\theta)\Mod{p}\]
sein, so muss nach dem Obigen \(\psi_1(t) = p\psi_2(t)\), also
\[\varphi_1(t)-\varphi_2(t) = F(t)\psi(t)+p\psi_2(t)\]
sein; das Stattfinden einer solchen Identität bezeichnet man aber in der Theorie der höheren Congruenzen durch
\[\varphi_1(t)-\varphi_2(t)\equiv F(t)\psi(t)\Mod{p}\]
oder noch kürzer (\emph{C.} 7.) durch
\[\varphi_1(t)\equiv\varphi_2(t)\Modd{p, F(t)}.\]
Umgekehrt leuchtet ein, dass aus dieser letzten Functionen-Congruenz auch wieder die Zahlen-Congruenz
\[\varphi_1(\theta)\equiv\varphi_2(\theta)\Mod{p}\]
folgt; beide Congruenzen sind daher gleichbedeutend. Mithin giebt es in \(\mathfrak{o}'\) genau ebenso viele nach \(p\) incongruente Zahlen \(\varphi(\theta)\), als es incongruente Functionen \(\varphi(t)\) in Bezug auf den Doppelmodul \(p\), \(F(t)\) giebt; da nun die Anzahl der letzteren \(= p^n\) ist (\emph{C.} 8.), und da die Anzahl \((\mathfrak{o}, \mathfrak{o}p) = N(p)\) aller in \(\mathfrak{o}\) enthaltenen, nach \(p\) incongruenten Zahlen genau ebenso gross ist (\emph{B.} \Go{de-F76-s18}{§. 18}; \emph{D.} \Go{de-V71-s162}{§. 162}), so ergiebt sich das wichtige Resultat: \emph{jede Zahl \(\omega\) des Gebietes \(\mathfrak{o}\) ist mit einer Zahl \(\omega' = \varphi(\theta)\) der Ordnung \(\mathfrak{o}'\) congruent nach dem Modul \(p\).}

Zu derselben Folgerung gelangt man unmittelbar auch durch folgende einfache Betrachtung. Aus den \(n\) Relationen zwischen den Zahlen \(1\), \(\theta\), \(\theta^2 \ldots \theta^{n-1}\) einerseits und den Zahlen \(\omega_1\), \(\omega_2 \ldots \omega_n\) andererseits geht hervor, dass die Producte \(k\omega_1\), \(k\omega_2 \ldots k\omega_n\) und folglich auch alle Producte von der Form \(k\omega\), wo \(\omega\) jede beliebige Zahl in \(\mathfrak{o}\) bedeutet, in der Ordnung \(\mathfrak{o}'\) enthalten sind; man kann daher \(k\omega = \varphi(\theta)\) setzen. Da nun \(k\) durch die Primzahl \(p\) nicht theilbar ist, so kann man die ganze rationale Zahl \(l\) so wählen, dass \(kl\equiv 1\Mod{p}\) wird, und hieraus folgt \(\omega\equiv lk\omega\equiv l\varphi(\theta)\Mod{p}\); also ist \(\omega\) wirklich mit einer Zahl \(l\varphi(\theta)\) der Ordnung \(\mathfrak{o}'\) congruent nach dem Modul \(p\).

Ganz anders verhält es sich dagegen, wenn \(p\) eine Primzahl der \emph{zweiten} Art ist; da in diesem Falle die Determinante \(k\) durch \(p\) theilbar \NFolio{A78}{10}ist, so kann man nach einem Satze, dessen sehr leichten Beweis ich hier wohl übergehen darf, \(n\) ganze rationale Zahlen \(x_0\), \(x_1 \ldots x_{n-1}\), die nicht alle durch \(p\) theilbar sind, so wählen, dass die oben mit \(h_1\), \(h_2 \ldots h_n\) bezeichneten Summen sämmtlich durch \(p\) theilbar werden; dann ist die entsprechende Zahl
\[\omega' = x_0+x_1\theta+x_2\theta^2+\ldots+x_{n-1}\theta^{n-1}\]
der Ordnung \(\mathfrak{o}'\) wirklich theilbar durch \(p\), obgleich ihre Coefficienten \(x_0\), \(x_1 \ldots x_{n-1}\) nicht alle durch \(p\) theilbar sind. Hieraus folgt sofort, dass die Anzahl \((\mathfrak{o}', \mathfrak{o}p)\) der in \(\mathfrak{o}'\) enthaltenen, nach \(p\) incongruenten Zahlen kleiner als \(p^n\) ist, und folglich giebt es in \(\mathfrak{o}\) Zahlen \(\omega\), welche mit \emph{keiner} in \(\mathfrak{o}'\) enthaltenen Zahl \(\varphi(\theta)\) nach \(p\) congruent sind, d. h. es giebt Zahlclassen \(\Mod{p}\) in \(\mathfrak{o}\), für welche in \(\mathfrak{o}'\) kein Repraesentant vorhanden ist. Die genaue Bestimmung der Anzahl \((\mathfrak{o}', \mathfrak{o}p)\) ist für unseren Hauptzweck nicht erforderlich.

\Head{\SecMark{A78-s2}{§ 2}§. 2.}
In diesem Paragraphen machen wir durchweg die Voraussetzung, dass \(p\) eine Primzahl der \emph{ersten} Art ist, und wir wollen beweisen, dass in diesem Falle die Theorie der höheren Congruenzen ein einfaches Mittel giebt, um das Hauptideal \(\mathfrak{o}p\) in seine Primfactoren zu zerlegen. Dies geschieht dadurch, dass die Function \(F(t)\), die wir kürzer auch durch \(F\) bezeichnen werden, nach dem Modul \(p\) als Product von lauter \emph{Primfunctionen} \(P(t)\) dargestellt wird (\emph{C.} 6.); der bequemeren Ausdrucksweise halber wollen wir, was erlaubt ist, jede Primfunction \(P\) so wählen, dass ihr höchster Coefficient \(= 1\) ist, woraus folgt, dass zwei incongruente Primfunctionen auch immer relative Primfunctionen sein werden (\emph{C.} 5.). Durch Vereinigung aller einander congruenten Factoren in eine Potenz erhält man
\[F\equiv P_1^{e_1}P_2^{e_2} \ldots P_m^{e_m}\Mod{p},\]
wo \(P_1\), \(P_2 \ldots P_m\) die sämmtlichen incongruenten, in \(F\) aufgehenden Primfunctionen bedeuten.

\NFolio{A78}{11}Ist nun \(P\) eine beliebige dieser \(m\) Primfunctionen, und \(\varrho = P(\theta)\), so entspricht derselben ein bestimmtes Ideal \(\mathfrak{p}\), welches wir als den grössten gemeinschaftlichen Theiler der beiden Hauptideale \(\mathfrak{o}p\) und \(\mathfrak{o}\varrho\) definiren. Um die Eigenschaften dieses Ideals \(\mathfrak{p}\) festzustellen, betrachten wir zunächst alle diejenigen, in der Ordnung \(\mathfrak{o}'\) enthaltenen Zahlen \(\psi(\theta)\), welche durch \(\mathfrak{p}\) theilbar (d. h. in \(\mathfrak{p}\) enthalten) sind, und wir wollen beweisen, dass die Zahlen-Congruenz
\[\psi(\theta)\equiv 0\Mod{\mathfrak{p}} \tag{1}\]
völlig gleichbedeutend ist mit der Functionen-Congruenz
\[\psi(t)\equiv 0\Modd{p, P}. \tag{2}\]
In der That, da das Ideal \(\mathfrak{p}\) zufolge seiner Definition (\emph{D.} \Go{de-V71-s163}{§. 163}; \emph{B.} \Go{de-F76-s19}{§. 19}) der Inbegriff aller Zahlen von der Form
\[\varrho\alpha+p\beta\]
ist, wo \(\alpha\), \(\beta\) willkürliche Zahlen des Gebietes \(\mathfrak{o}\) bedeuten, und da (nach \Go{de-A78-s1}{§ 1}) jede Zahl \(\alpha\) mit einer Zahl \(\varphi(\theta)\) der Ordnung \(\mathfrak{o}'\) congruent ist nach dem Modul \(p\), so folgt aus (1) eine Congruenz von der Form
\[\psi(\theta)\equiv P(\theta)\varphi(\theta)\Mod{p};\]
hieraus ergiebt sich aber (nach \Go{de-A78-s1}{§. 1}) die Functionen-Congruenz
\[\psi(t)\equiv P(t)\varphi(t)\Modd{p, F},\]
also auch die Congruenz (2), weil \(F\) durch \(P\) theilbar ist. Umgekehrt folgt aus (2) unmittelbar, dass \(\psi(\theta)\) von der Form \(\varrho\alpha+p\beta\), also \(\equiv 0\Mod{\mathfrak{p}}\) sein muss, womit die obige Behauptung bewiesen ist.

Mit Hülfe dieses Resultates kann man leicht die \emph{Norm} des Ideals \(\mathfrak{p}\), d. h. die Anzahl \((\mathfrak{o}, \mathfrak{p}) = N(\mathfrak{p})\) der in \(\mathfrak{o}\) enthaltenen, nach \(\mathfrak{p}\) incongruenten Zahlen bestimmen. Sind nämlich \(\alpha_1\), \(\alpha_2\) zwei beliebige Zahlen in \(\mathfrak{o}\), so giebt es (nach \Go{de-A78-s1}{§. 1}) in \(\mathfrak{o}'\) zwei Zahlen \(\varphi_1(\theta)\), \(\varphi_2(\theta)\), welche resp. den Zahlen \(\alpha_1\), \(\alpha_2\) nach \(p\) congruent sind, und da \(p\) durch \(\mathfrak{p}\) theilbar ist, so ist auch
\[\alpha_1\equiv\varphi_1(\theta), \alpha_2\equiv\varphi_2(\theta)\Mod{\mathfrak{p}};\] \NFolio{A78}{12}die beiden Zahlen \(\alpha_1\), \(\alpha_2\) sind daher stets und nur dann congruent in Bezug auf \(\mathfrak{p}\), wenn
\[\varphi_1(\theta)\equiv\varphi_2(\theta)\Mod{\mathfrak{p}}\]
ist; diese Congruenz ist aber nach dem Obigen gleichbedeutend mit der Congruenz
\[\varphi_1(t)\equiv\varphi_2(t)\Modd{p, P};\]
es giebt daher in \(\mathfrak{o}\) genau ebenso viele incongruente Zahlen \(\alpha\) in Bezug auf \(\mathfrak{p}\), als es incongruente Functionen \(\varphi(t)\) in Bezug auf den Doppelmodul \(p\), \(P\) giebt, und da die Anzahl der letzteren \(= p^f\) ist, wo \(f\) den Grad der Function \(P\) bedeutet (\emph{C.} 8.), so erhalten wir
\[N(\mathfrak{p}) = p^f.\]

Ebenso leicht ergiebt sich, dass \(\mathfrak{p}\) ein \emph{Primideal} ist. Da nämlich \(f\geqq 1\), also \(N(\mathfrak{p}) > 1\) ist, so ist \(\mathfrak{p}\) jedenfalls von \(\mathfrak{o}\) verschieden, und es braucht daher nur noch gezeigt zu werden, dass \(\mathfrak{p}\) kein zusammengesetztes Ideal, d. h. kein Product von der Form \(\mathfrak{a}_1\mathfrak{a}_2\) ist, wo die Ideale \(\mathfrak{a}_1\), \(\mathfrak{a}_2\) beide von \(\mathfrak{o}\) verschieden sind. (\emph{D.} \Go{de-V71-s163}{§. 163}; \emph{B.} \Go{de-F76-s25}{§. 25}, 4°). Ein solches zusammengesetztes Ideal \(\mathfrak{m} = \mathfrak{a}_1\mathfrak{a}_2\) besitzt die charakteristische Eigenschaft, dass immer zwei durch \(\mathfrak{m}\) nicht theilbare Zahlen \(\alpha_1\), \(\alpha_2\) existiren, deren Product \(\alpha_1\alpha_2\) durch \(\mathfrak{m}\) theilbar ist; denn weil die Ideale \(\mathfrak{a}_1\), \(\mathfrak{a}_2\) beide von \(\mathfrak{o}\) verschieden sind, so kann auch keines von ihnen durch ihr Product \(\mathfrak{m} = \mathfrak{a}_1\mathfrak{a}_2\) theilbar sein, und folglich giebt es eine durch \(\mathfrak{a}_1\), aber nicht durch \(\mathfrak{m}\) theilbare Zahl \(\alpha_1\), und ebenso eine durch \(\mathfrak{a}_2\), aber nicht durch \(\mathfrak{m}\) theilbare Zahl \(\alpha_2\), und offenbar ist \(\alpha_1\alpha_2\) theilbar durch \(\mathfrak{m}\). Es wird daher \(\mathfrak{p}\) gewiss ein Primideal sein, wenn wir beweisen können, dass ein Product \(\alpha_1\alpha_2\) nur dann durch \(\mathfrak{p}\) theilbar ist, wenn wenigstens einer der Factoren \(\alpha_1\), \(\alpha_2\) durch \(\mathfrak{p}\) theilbar ist. Zu diesem Zweck setzen wir, wie oben,
\[\alpha_1\equiv\varphi_1(\theta), \alpha_2\equiv\varphi_2(\theta)\Mod{\mathfrak{p}},\]
so ist
\[\alpha_1\alpha_2\equiv\varphi_1(\theta)\varphi_2(\theta)\Mod{\mathfrak{p}};\]
soll nun \(\alpha_1\alpha_2\equiv 0\Mod{\mathfrak{p}}\) sein, so muss auch
\NFolio{A78}{13}\[\varphi_1(\theta)\varphi_2(\theta)\equiv 0\Mod{\mathfrak{p}},\]
mithin
\[\varphi_1(t)\varphi_2(t)\equiv 0\Modd{p, P}\]
sein; da aber \(P\) eine \emph{Primfunction} ist, so muss wenigstens eine der beiden Congruenzen
\[\varphi_1(t)\equiv 0, \varphi_2(t)\equiv 0\Modd{p, P}\]
Statt finden (\emph{C.} 6.), also auch wenigstens eine der Congruenzen
\[\varphi_1(\theta)\equiv 0, \varphi_2(\theta)\equiv 0\Mod{\mathfrak{p}},\]
d. h. wenigstens eine der beiden Zahlen \(\alpha_1\), \(\alpha_2\) muss \(\equiv 0\Mod{\mathfrak{p}}\) sein. Also ist \(\mathfrak{p}\) ein Primideal; und zwar sagen wir (\emph{B.} \Go{de-F76-s21}{§. 21}), dass \(\mathfrak{p}\) ein Primideal vom \emph{Grade} \(f\) ist, weil \(N(\mathfrak{p}) = p^f\) ist.

Jetzt wollen wir beweisen, dass der Exponent \(e\) der höchsten in \(F\) aufgehenden Potenz von \(P\) zugleich der Exponent der höchsten in \(p\) aufgehenden Potenz des Primideals \(\mathfrak{p}\) ist. In der That, wenn \(F\) nach dem Modul \(p\) durch \(P^e\), aber nicht durch \(P^{e+1}\) theilbar ist, so kann man
\[F\equiv SP^e\Mod{p}\]
setzen, wo \(S\) nicht theilbar durch \(P\) ist, woraus nach dem Obigen folgt, dass die Zahl
\[\sigma = S(\theta)\]
nicht durch \(\mathfrak{p}\) theilbar ist. Da ferner \(\mathfrak{p}\) der grösste gemeinschaftliche Theiler der beiden Ideale \(\mathfrak{o}p\) und \(\mathfrak{o}\varrho\) ist, so können wir
\[\mathfrak{o}p = \mathfrak{p}\mathfrak{a}, \mathfrak{o}\varrho = \mathfrak{p}\mathfrak{b}\]
setzen, wo \(\mathfrak{a}\), \(\mathfrak{b}\) relative Primideale bedeuten, und wir haben zu beweisen, dass \(\mathfrak{p}^{e-1}\) die höchste in \(\mathfrak{a}\) aufgehende Potenz von \(\mathfrak{p}\) ist. Zu diesem Zweck betrachten wir die Zahl
\[\eta = \sigma\varrho^{e-1} = S(\theta)P(\theta)^{e-1};\]
dieselbe kann nicht durch \(p\) theilbar sein, weil der Grad der Function \(SP^{e-1}\) kleiner als \(n\), und weil ihr höchster Coefficient \(= 1\) ist; aber \(\eta\) ist theilbar durch \(\mathfrak{p}^{e-1}\), weil \(\varrho\) durch \(\mathfrak{p}\) theilbar ist. Vermöge der Congruenz \(F\equiv SP^e\Mod{p}\) ist nun das Product \(\eta\varrho = \sigma\varrho^e\) theilbar durch \NFolio{A78}{14}\(p\), also ist auch das Ideal \(\eta\mathfrak{p}\mathfrak{b}\) theilbar durch \(\mathfrak{p}\mathfrak{a}\), mithin \(\eta\mathfrak{b}\) theilbar durch \(\mathfrak{a}\), folglich \(\eta\) theilbar durch \(\mathfrak{a}\), weil \(\mathfrak{a}\) und \(\mathfrak{b}\) relative Primideale sind. Man kann daher
\[\mathfrak{o}\eta = \mathfrak{a}\mathfrak{c}\]
setzen, wo \(\mathfrak{c}\) ein Ideal bedeutet, welches nicht durch \(\mathfrak{p}\) theilbar ist\Fn{Es ist daher \(\mathfrak{a}\) der grösste gemeinschaftliche Theiler, und folglich \(\eta\mathfrak{p}\) das kleinste gemeinschaftliche Vielfache der beiden Ideale \(\mathfrak{o}p\) und \(\mathfrak{o}\eta\), d. h. \(\mathfrak{p}\) ist der Inbegriff aller Wurzeln \(\pi\) der Congruenz \(\eta\pi\equiv 0\Mod{p}\). Dies hätte auch als Definition des Ideals \(\mathfrak{p}\) benutzt werden können.}, weil sonst \(\eta\) durch \(\mathfrak{a}\mathfrak{p}\), also durch \(p\) theilbar wäre, was nicht der Fall ist. Da nun \(\eta\) durch \(\mathfrak{p}^{e-1}\) theilbar ist, so muss auch \(\mathfrak{a}\) durch \(\mathfrak{p}^{e-1}\) theilbar sein. Wir haben jetzt nur noch zu zeigen, dass \(\mathfrak{a}\) nicht durch \(\mathfrak{p}^e\) theilbar ist. Da \(e\geqq 1\) ist, so müsste\Sic{d001} wenn \(\mathfrak{a}\) durch \(\mathfrak{p}^e\) theilbar wäre, jedenfalls \(\mathfrak{a}\) durch \(\mathfrak{p}\) selbst theilbar sein; sobald aber \(\mathfrak{a}\) durch \(\mathfrak{p}\) theilbar ist, kann \(\mathfrak{b}\) nicht durch \(\mathfrak{p}\) theilbar sein, und folglich ist dann \(\varrho\) nicht theilbar durch \(\mathfrak{p}^2\); da ferner \(\sigma\) nicht durch \(\mathfrak{p}\) theilbar ist, so ist in diesem Falle \(\mathfrak{p}^{e-1}\) die höchste in der Zahl \(\eta = \sigma\varrho^{e-1}\) aufgehende Potenz von \(\mathfrak{p}\), und folglich kann das in \(\eta\) aufgehende Ideal \(\mathfrak{a}\) nicht durch \(\mathfrak{p}^e\) theilbar sein, w. z. b. w.

Nachdem die Untersuchung für eine bestimmte in \(F\) aufgehende Primfunction \(P\) und für das ihr entsprechende Primideal \(\mathfrak{p}\) so weit geführt ist, wenden wir dieselbe auf alle in der Function
\[F\equiv P_1^{e_1}P_2^{e_2} \ldots P_m^{e_m}\Mod{p}\]
aufgehenden, incongruenten Primfunctionen
\[P_1, P_2 \ldots P_m\]
an, deren Grade wir resp. mit
\[f_1, f_2 \ldots f_m\]
bezeichnen; die diesen Functionen entsprechenden Primideale
\[\mathfrak{p}_1, \mathfrak{p}_2 \ldots \mathfrak{p}_m\]
haben resp. dieselben Grade, d. h. es ist
\NFolio{A78}{15}\[N(\mathfrak{p}_1) = p^{f_1}, N(\mathfrak{p}_2) = p^{f_2} \ldots N(\mathfrak{p}_m) = p^{f_m},\]
und
\[\mathfrak{p}_1^{e_1}, \mathfrak{p}_2^{e_2} \ldots \mathfrak{p}_m^{e_m}\]
sind die höchsten in \(p\) aufgehenden Potenzen dieser Ideale. Diese \(m\) Primideale sind verschieden von einander; denn da z. B. \(P_2\) nicht durch \(P_1\) theilbar ist \(\Mod{p}\), so ist die durch \(\mathfrak{p}_2\) theilbare Zahl \(P_2(\theta)\) nicht durch \(\mathfrak{p}_1\) theilbar, und folglich sind \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) verschiedene Primideale. Endlich bemerken wir, dass \(p\) durch kein anderes Primideal theilbar sein kann; da nämlich
\[P_1(\theta)^{e_1}P_2(\theta)^{e_2} \ldots P_m(\theta)^{e_m}\equiv 0\Mod{p}\]
ist, so muss ein in \(p\) aufgehendes Primideal auch in einer der \(m\) Zahlen \(\varrho = P(\theta)\) aufgehen und folglich mit dem Primideale \(\mathfrak{p}\) identisch sein, welches der grösste gemeinschaftliche Theiler der beiden Ideale \(\mathfrak{o}p\) und \(\mathfrak{o}\varrho\) ist.

Aus allem Diesem folgt (\emph{D.} \Go{de-V71-s163}{§. 163}; \emph{B.} \Go{de-F76-s25}{§. 25}), dass
\[\mathfrak{o}p = \mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2} \ldots \mathfrak{p}_m^{e_m}\]
ist, und eine Bestätigung dieses Resultates ergiebt sich durch die Betrachtung der Normen, wenn man berücksichtigt, dass
\[n = e_1f_1+e_2f_2+\ldots+e_mf_m\]
ist. Es ist somit folgender Satz bewiesen, den ich zuerst in den \emph{Göttingischen gelehrten Anzeigen} vom 20. September 1871 ohne Beweis mitgetheilt habe:

I. \emph{Ist der Index \(k\) der Zahl \(\theta\), welche der irreductibelen Gleichung \(n\)}ten \emph{Grades \(F(\theta) = 0\) genügt, nicht theilbar durch die Primzahl \(p\), und ist}
\[F\equiv P_1^{e_1}P_2^{e_2} \ldots P_m^{e_m}\Mod{p},\]
\emph{wo \(P_1\), \(P_2 \ldots P_m\) incongruente Primfunctionen resp. vom Grade \(f_1\), \(f_2 \ldots f_m\) bedeuten, so ist}
\NFolio{A78}{16}\[\mathfrak{o}p = \mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2} \ldots \mathfrak{p}_m^{e_m},\]
\emph{wo \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\) von einander verschiedene Primideale resp. vom Grade \(f_1\), \(f_2 \ldots f_m\) sind, und zwar entspricht je einer Primfunction \(P\) ein bestimmtes Primideal \(\mathfrak{p}\) in der Weise, dass \(\mathfrak{p}\) der grösste gemeinschaftliche Theiler der beiden Ideale \(\mathfrak{o}p\) und \(\mathfrak{o}P(\theta)\) ist.}

\Head{\SecMark{A78-s3}{§ 3}§. 3.}
Aus diesem Satze geht hervor, dass man bei Zugrundelegung einer bestimmten ganzen Zahl \(\theta\) des Körpers \(\Omega\), welche zur Darstellung von unendlich vielen ganzen Zahlen \(\varphi(\theta)\) dient, mit voller Sicherheit die Zerlegung aller derjenigen Primzahlen \(p\) findet, welche nicht in dem Index \(k\) dieser Zahl \(\theta\) aufgehen; es ist daher von grosser Wichtigkeit zu wissen, ob eine Primzahl \(p\) in dem Index \(k\) aufgeht oder nicht. Sobald freilich eine Basis \(\omega_1\), \(\omega_2 \ldots \omega_n\) des Gebietes \(\mathfrak{o}\), oder auch nur die Grundzahl \(D\) des Körpers \(\Omega\) bekannt ist, erledigt sich diese Frage sehr leicht, weil hieraus \(k\) direct gefunden werden kann; denn aus den Coefficienten der Gleichung \(F(\theta) = 0\) lässt sich ihre Discriminante
\[\Delta(1, \theta, \theta^2 \ldots \theta^{n-1}) = (-1)^{\frac{1}{2}n(n-1)}N(F'(\theta)) = Dk^2,\]
und hieraus durch Division mit \(D\) das Quadrat des Index \(k\) bestimmen. Bei den meisten Untersuchungen liegt aber die Sache ganz anders, nämlich so, dass nur die Gleichung \(F(\theta) = 0\), nicht aber die Grundzahl \(D\) des ihr entsprechenden Körpers \(\Omega\) gegeben ist; es kommt darauf an zu entscheiden, ob eine bestimmte Primzahl \(p\) in dem noch unbekannten Index \(k\) der Zahl \(\theta\) aufgeht oder nicht. Dies gelingt nun in der That, wie wir jetzt zeigen wollen, mit Hülfe der Theorie der höheren Congruenzen, und zwar hängt die Entscheidung, wenn wir die früheren Bezeichnungen beibehalten, wesentlich von der Beschaffenheit der Function \(M\) ab, welche in der Identität
\[F = P_1^{e_1}P_2^{e_2} \ldots P_m^{e_m}-pM\]
auftritt. Dies ergiebt sich aus den beiden folgenden Sätzen.

\NFolio{A78}{17}II. \emph{Ist der Index \(k\) der Zahl \(\theta\) nicht theilbar durch \(p\), so kann \(M\) nach dem Modul \(p\) durch keine Primfunction \(P\) theilbar sein, deren Quadrat in \(F\) aufgeht.}

Zum Beweise dürfen wir alle Folgerungen benutzen, welche im vorigen Paragraphen aus der Annahme gezogen sind, dass \(k\) nicht durch \(p\) theilbar ist. Indem wir alle dort gebrauchten Bezeichnungen beibehalten, setzen wir \(F\equiv SP^e\Mod{p}\), also
\[F = SP^e-pM,\]
und nehmen an, es sei \(e\geqq 2\); dann ist \(p\) theilbar durch \(\mathfrak{p}^2\), folglich \(\mathfrak{a}\) theilbar durch \(\mathfrak{p}\), mithin \(\mathfrak{b}\) nicht theilbar durch \(\mathfrak{p}\). Es ist daher \(\mathfrak{p}^e\) die höchste in der Zahl
\[S(\theta)P(\theta)^e = pM(\theta)\]
aufgehende Potenz von \(\mathfrak{p}\), und da \(p\) durch \(\mathfrak{p}^e\) theilbar ist, so kann \(M(\theta)\) nicht durch \(\mathfrak{p}\) theilbar sein, und folglich kann die Function \(M\) auch nicht \(\equiv 0\Modd{p, P}\) sein, w. z. b. w.

Auch ohne Benutzung der im vorigen Paragraphen gewonnenen Resultate lässt sich derselbe Satz leicht in der folgenden indirecten, aber vollständig aequivalenten Form beweisen:

\emph{Ist \(F\) nach dem Modul \(p\) theilbar durch das Quadrat einer Primfunction \(P\), also}
\[F = SP^e-pM,\]
\emph{wo \(e\geqq 2\), und ist \(M\) theilbar durch \(P\), so muss der Index \(k\) der Zahl \(\theta\) durch die Primzahl \(p\) theilbar sein.}

Behalten die Buchstaben \(\varrho\), \(\sigma\), \(\eta\) dieselbe Bedeutung, wie im vorigen Paragraphen, setzen wir also
\[\varrho = P(\theta), \sigma = S(\theta), \eta = \sigma\varrho^{e-1},\]
so wird (nach \Go{de-A78-s1}{§. 1}) der Beweis unseres Satzes geführt sein, wenn wir zeigen, dass unter den jetzigen Annahmen die Zahl \(\eta = S(\theta)P(\theta)^{e-1}\) durch \(p\) theilbar sein muss; denn die Function \(SP^{e-1}\) ist von niedrigerem Grade als \(n\) und auch nicht \(\equiv 0\Mod{p}\). Die Zahl \(\eta\) wird ferner gewiss durch \(p\) theilbar sein, wenn bewiesen wird, dass alle in \(p\) aufgehenden \NFolio{A78}{18}Potenzen von Primidealen auch in \(\eta\) aufgehen (\emph{D.} \Go{de-V71-s163}{§. 163}; \emph{B.} \Go{de-F76-s25}{§. 25}). Zu diesem Zweck setzen wir
\[\mu = M(\theta)\]
und betrachten die Gleichung
\[\sigma\varrho^e = \eta\varrho = p\mu.\]
Ist nun \(\mathfrak{p}\) ein in \(p\), aber nicht in \(\varrho\) aufgehendes Primideal, so folgt aus \(\eta\varrho = p\mu\) unmittelbar, dass \(\eta\) durch die höchste in \(p\) aufgehende Potenz von \(\mathfrak{p}\) theilbar ist. Ist aber \(\mathfrak{p}\) ein in \(p\) und gleichzeitig in \(\varrho\) aufgehendes Primideal, so ergiebt sich Folgendes. Da \(S\) und \(P\) relative Primfunctionen sind, so existiren zwei Functionen \(U\), \(V\), welche der Congruenz
\[SU+PV\equiv 1\Mod{p}\]
genügen (\emph{C.} 4.); hieraus ergeben sich die Zahlen-Congruenzen
\[\begin{gathered} \sigma U(\theta)+\varrho V(\theta)\equiv 1\Mod{p} \\ \sigma U(\theta)\equiv 1\Mod{\mathfrak{p}}, \end{gathered}\]
und folglich ist \(\sigma\) nicht theilbar durch \(\mathfrak{p}\). Sind daher \(\mathfrak{p}^h\), \(\mathfrak{p}^r\), \(\mathfrak{p}^m\) die höchsten resp. in \(p\), \(\varrho\), \(\mu\) aufgehenden Potenzen von \(\mathfrak{p}\), so folgt aus \(\sigma\varrho^e = p\mu\) und \(\eta = \sigma\varrho^{e-1}\), dass
\[er = h+m,\]
und dass der Exponent der höchsten in \(\eta\) aufgehenden Potenz von \(\mathfrak{p}\) gleich
\[(e-1)r = h+m-r\]
ist; um daher wieder zu beweisen, dass \(\eta\) durch \(\mathfrak{p}^h\) theilbar ist, brauchen wir nur noch zu zeigen, dass
\[m\geqq r\]
ist. Hierbei unterscheiden wir zwei Fälle. Ist erstens \(r\geqq h\), so verwerthen wir die erste Annahme unseres Satzes, derzufolge \(e\geqq 2\) ist; hieraus folgt in der That \(h+m = er\geqq 2r\), mithin \(m-r\geqq r-h\geqq 0\), wie behauptet war. Ist aber zweitens \(r\leqq h\), so benutzen wir die zweite Annahme unseres Satzes, derzufolge \(M\equiv 0\Modd{p, P}\), d. h. \(M\equiv PT\Mod{p}\), also \(\mu\equiv\varrho T(\theta)\Mod{p}\) ist; da nun sowohl \(\varrho\), als auch \(p\) durch \NFolio{A78}{19}\(\mathfrak{p}^r\) theilbar ist, so folgt aus dieser Congruenz, dass auch \(\mu\) durch \(\mathfrak{p}^r\) theilbar, d. h. dass \(m\geqq r\) ist, w. z. b. w.

Nachdem der Satz II auf zwei verschiedene Arten bewiesen ist, behaupten wir auch die Richtigkeit des umgekehrten Satzes:

III. \emph{Ist \(M\) durch keine solche Primfunction \(P\) theilbar \(\Mod{p}\), deren Quadrat zugleich in \(F\) aufgeht, so ist der Index \(k\) der Zahl \(\theta\) nicht theilbar durch \(p\).}

Derselbe Satz kann offenbar auch in der folgenden Form ausgesprochen werden:

\emph{Ist der Index \(k\) der Zahl \(\theta\) theilbar durch die Primzahl \(p\), so giebt es eine in \(M\) aufgehende Primfunction \(P\), deren Quadrat zugleich in \(F\) aufgeht \(\Mod{p}\).}

Dem Beweise legen wir die letztere Form zu Grunde, weil die Annahme, dass \(k\) durch \(p\) theilbar ist, eine leichtere Verwerthung gestattet, insofern aus ihr (nach \Go{de-A78-s1}{§. 1}) die Existenz einer durch \(p\) theilbaren Zahl
\[\varphi(\theta) = x_0+x_1\theta+x_2\theta^2+\ldots+x_{n-1}\theta^{n-1}\]
folgt, deren Coefficienten \(x_0\), \(x_1\), \(x_2 \ldots x_{n-1}\) nicht alle durch \(p\) theilbar sind. Bezeichnet man nun mit \(A\) den grössten gemeinschaftlichen Theiler der beiden Functionen \(\varphi(t)\) und \(F\) nach dem Modul \(p\), so ist der Grad von \(A\) kleiner als \(n\), weil \(\varphi\) von niedrigerem Grade als \(n\) und auch nicht \(\equiv 0\Mod{p}\) ist; setzt man daher
\[F = AB-pM,\]
so ist \(B\) keine Constante. Nun existiren zwei Functionen \(\varphi_1\), \(\varphi_2\), welche der Congruenz
\[\varphi(t)\varphi_1(t)+F(t)\varphi_2(t)\equiv A(t)\Mod{p}\]
genügen (\emph{C.} 4.); hieraus ergiebt sich, dass die Zahl \(A(\theta)\) ebenfalls durch \(p\) theilbar ist\Fn{In ähnlicher Weise kann man leicht zeigen, dass das Kriterium für die Theilbarkeit einer Zahl \(\varphi(\theta)\) durch \(p\) in der Congruenz \(\varphi(t)\equiv 0\Modd{p, K}\) besteht, wo \(K\) einen völlig bestimmten Theiler der Function \(F\) nach dem Modul \(p\) bedeutet.} und folglich einer Gleichung von der Form
\NFolio{A78}{20}\[A(\theta)^s+ph_1A(\theta)^{s-1}+p^2h_2A(\theta)^{s-2}+\ldots+p^sh_s = 0\]
genügt, wo \(h_1\), \(h_2 \ldots h_s\) ganze rationale Zahlen bedeuten (\emph{D.} \Go{de-V71-s160}{§. 160}; \emph{B.} \Go{de-F76-s13}{§. 13}). Da die Gleichung \(F(\theta) = 0\) irreductibel ist, so ergiebt sich hieraus eine in Bezug auf die Variabele \(t\) identische Gleichung von der Form
\[A^s+ph_1A^{s-1}+p^2h_2A^{s-2}+\ldots+p^sh_s = FG,\]
also auch die Congruenz
\[A^s\equiv 0\Modd{p, F};\]
mithin muss die Function \(A\) durch jede in \(F\) aufgehende Primfunction nach dem Modul \(p\) theilbar sein (\emph{C.} 5. und 6.). Multiplicirt man ferner die obige Gleichung, welcher die Zahl \(A(\theta)\) genügt, mit \(B(\theta)^s\), und bedenkt, dass \(A(\theta)B(\theta) = pM(\theta)\) ist, so erhält man
\[M(\theta)^s+h_1M(\theta)^{s-1}B(\theta)+h_2M(\theta)^{s-2}B(\theta)^2+\ldots+h_sB(\theta)^s = 0,\]
und hieraus eine Identität von der Form
\[M^s+h_1M^{s-1}B+h_2M^{s-2}B^2+\ldots+h_sB^s = FH;\]
da nun \(F\equiv 0\Modd{p, B}\), so ergiebt sich
\[M^s\equiv 0\Modd{p, B},\]
und folglich ist die Function \(M\) durch jede in \(B\) aufgehende Primfunction theilbar nach dem Modul \(p\). Oben ist aber gezeigt, dass \(B\) keine Constante ist, mithin giebt es wenigstens eine in \(B\) aufgehende Primfunction \(P\), und diese muss folglich auch in \(M\) aufgehen. Da ferner \(P\) in \(F\) aufgeht, weil \(F\) durch \(B\) theilbar ist, und da oben gezeigt ist, dass jede in \(F\) aufgehende Primfunction auch in \(A\) aufgeht, so geht \(P\) ebenfalls in \(A\) auf, und folglich ist \(F\) theilbar durch \(P^2\), weil \(F\equiv AB\Mod{p}\) ist. Wir haben mithin wirklich gezeigt, dass es eine in \(M\) aufgehende Primfunction \(P\) giebt, deren Quadrat zugleich in \(F\) aufgeht, w. z. b. w.

Durch die Sätze II und III ist nun in der That die Entscheidung \NFolio{A78}{21}der Frage, ob der Index \(k\) der Zahl \(\theta\) durch die Primzahl \(p\) theilbar ist, vollständig zurückgeführt auf die Zerlegung
\[F = P_1^{e_1}P_2^{e_2} \ldots P_m^{e_m}-pM,\]
durch welche die Function \(F\) als Product von lauter Primfunctionen nach dem Modul \(p\) dargestellt wird. Zeigt es sich, dass \(F\) durch kein Quadrat einer Primfunction theilbar ist, dass also alle Exponenten \(e_1\), \(e_2 \ldots e_m = 1\) sind\Fn{Dies wird stets und nur dann der Fall sein, wenn die Discriminante \(\Delta(1, \theta, \theta^2 \ldots \theta^{n-1})\) der Gleichung \(F(\theta) = 0\) nicht durch \(p\) theilbar ist.}, oder zeigt es sich, dass keine derjenigen Primfunctionen, deren Quadrate in \(F\) aufgehen, in \(M\) aufgeht, so ist \(k\) nicht durch \(p\) theilbar, und es gilt der Satz I des \Go{de-A78-s2}{§. 2}. Giebt es aber eine in \(M\) aufgehende Primfunction, deren Quadrat zugleich in \(F\) aufgeht, so ist \(k\) theilbar durch \(p\), und aus dem zweiten Beweise des Satzes II geht leicht hervor, dass dann die Zerlegung des Ideals \(\mathfrak{o}p\) in Primfactoren eine \emph{andere} ist, als die im Satz I behauptete.

Diesem Resultate fügen wir noch folgende Bemerkung hinzu. Sind die Functionen \(R_1\), \(R_2 \ldots R_m\) resp. congruent den Functionen \(P_1\), \(P_2 \ldots P_m\), so sind sie ebenfalls Primfunctionen, und es wird
\[F = R_1^{e_1}R_2^{e_2} \ldots R_m^{e_m}-pN,\]
wo die Function \(N\) durchaus nicht \(\equiv M\Mod{p}\) zu sein braucht. Da aber die Theilbarkeit des Index \(k\) der Zahl \(\theta\) durch \(p\) von dieser Auswahl der Primfunctionen gänzlich unabhängig ist, so muss man schliessen, dass die Eigenschaft der Function \(M\), welche für diese Frage allein entscheidend ist, auch für jede Function \(N\) bestehen bleibt. Dies liesse sich leicht durch die Rechnung unmittelbar bestätigen; bezeichnet man mit \(Q\) das Product aller derjenigen in \(F\) aufgehenden Primfunctionen, deren Quadrate in \(F\) \emph{nicht} aufgehen, so kann man durch geeignete Wahl der Functionen \(R_1\), \(R_2 \ldots R_m\) stets zu einer Function \(N\) gelangen, die relative Primfunction zu \(Q\) ist; aber sobald \(M\) durch eine Primfunction \NFolio{A78}{22}\(P\) theilbar ist, deren Quadrat in \(F\) aufgeht, so zeigt die Rechnung, dass auch jede Function \(N\) durch \(P\) theilbar ist\Fn{Hiernach beschränkt sich die Idealtheorie von \Name{Zolotareff} auf den Fall, dass der Index \(k\) nicht durch \(p\) theilbar ist. Dies scheint wenigstens aus folgenden Worten hervorzugehen, welche sich in der oben erwähnten Anzeige finden (\emph{Jahrbuch über die Fortschritte der Mathematik}, Bd. 6.): „Um die Theorie in ihrer einfachsten Gestalt darzustellen, nimmt der Verfasser an, dass \(F_1(x)\) durch keine der Functionen \(V\), \(V_1\), \(V_2 \ldots\) theilbar ist. Ist diese Bedingung nicht erfüllt, so kann man für einen gegebenen Modul \(p\) die Gleichung \(F(x) = 0\) derart transformiren, dass jene Annahme erfüllt ist. Die Auseinandersetzung jener Transformation behält sich der Verfasser für eine andere Gelegenheit vor“. --- Da es nach meinen Untersuchungen (vergl. \Go{de-A78-s5}{§. 5} dieser Abhandlung) Körper giebt, in welchen die Indices \emph{aller} ganzen Zahlen \(\theta\) durch dieselbe Primzahl \(p\) theilbar sind, und folglich auch \emph{alle} Gleichungen \(F(\theta) = 0\) diejenige störende Eigenschaft besitzen, welche sich der unmittelbaren Anwendung der Theorie von \Name{Zolotareff} widersetzt, so vermuthe ich, dass in den eben citirten Worten der Anzeige ein Missverständniss obwaltet. Wahrscheinlich wird die von dem Verfasser beabsichtigte Vervollständigung seiner Theorie sich auf ähnliche Betrachtungen stützen, wie diejenigen, welche in der Theorie der idealen Zahlen von \Name{Selling} entwickelt sind (\Name{Schlömilch}'s \emph{Zeitschrift}, Bd. 10. S. 12 ff.)}.

\Head{\SecMark{A78-s4}{§ 4}§. 4.}
In den zuerst von \Name{Kummer} behandelten Zahlengebieten \(\mathfrak{o}\), welche aus einer primitiven Wurzel \(\theta\) der Gleichung \(\theta^m = 1\) entspringen, tritt der glückliche Umstand auf, dass die Potenzen \(1\), \(\theta\), \(\theta^2 \ldots \theta^{n-1}\), wo \(n = \varphi(m)\), eine Basis des Gebietes \(\mathfrak{o}\) bilden, und dass folglich der Index \(k\) der Zahl \(\theta\), welche der ganzen Untersuchung zu Grunde gelegt wird, stets \(= 1\) ist. Bei der allgemeinen Untersuchung eines \emph{beliebigen} endlichen Körpers \(\Omega\) und des Gebietes \(\mathfrak{o}\), welches aus allen in \(\Omega\) enthaltenen ganzen Zahlen besteht, erkannte ich zwar sehr bald, dass derselbe einfache Fall nur ausnahmeweise auftritt, aber ich hielt es doch lange Zeit für sehr wahrscheinlich, dass für jede gegebene Primzahl \(p\) sich eine ganze Zahl \(\theta\) des Körpers \(\Omega\) würde finden lassen, deren Index nicht durch \(p\) theilbar wäre, und mit deren Hülfe es folglich gelingen würde, die Bestimmung der Idealfactoren von \(p\) auf die Theorie der höheren \NFolio{A78}{23}Congruenzen zurückzuführen. Da aber alle meine Versuche, die Existenz einer solchen Zahl \(\theta\) nachzuweisen, fruchtlos blieben, so entschloss ich mich endlich, wo möglich die Unrichtigkeit dieser Vermuthung darzuthun, und zu diesem Ziele gelangte ich, wie ich schon in den \emph{Göttingischen gelehrten Anzeigen} vom 20. September 1871 angedeutet habe, durch die Betrachtungen, welche den Gegenstand dieses und des folgenden Paragraphen bilden.

Es sei \(p\) eine bestimmte Primzahl, und \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\) seien die sämmtlichen von einander verschiedenen Primideale, welche in \(p\) aufgehen; ihre Grade wollen wir mit \(f_1\), \(f_2 \ldots f_m\) bezeichnen, so dass z. B. \(N(\mathfrak{p}_1) = p^{f_1}\) ist. Existirt nun eine ganze Zahl \(\theta\) in \(\Omega\), deren Index \(k\) nicht durch \(p\) theilbar ist, so folgt aus dem Satze I in \Go{de-A78-s2}{§. 2}, dass es in Bezug auf den Modul \(p\) auch \(m\) \emph{incongruente} Primfunctionen \(P_1\), \(P_2 \ldots P_m\) \emph{giebt}, deren Grade resp. gleich \(f_1\), \(f_2 \ldots f_m\) sind. Es ist nun von der grössten Wichtigkeit für unsere Untersuchung, dass diese Folgerung sich umkehren lässt, dass also folgender Satz besteht:

IV\Sic{d002} \emph{Sind \(f_1\), \(f_2 \ldots f_m\) die Grade der sämmtlichen verschiedenen, in der Primzahl \(p\) aufgehenden Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\), und giebt es \(m\) nach dem Modul \(p\) incongruente Primfunctionen \(P_1\), \(P_2 \ldots P_m\) resp. vom Grade \(f_1\), \(f_2 \ldots f_m\), so existirt in \(\Omega\) eine ganze Zahl \(\theta\), deren Index \(k\) nicht durch \(p\) theilbar ist.}

Dem Beweise dieses Satzes schicken wir aber zunächst einige Betrachtungen voraus, welche zum Theil von den Voraussetzungen desselben unabhängig sind.

Es sei \(\mathfrak{p}\) irgend ein in \(p\) aufgehendes Primideal vom Grade \(f\), so genügen (\emph{D.} \Go{de-V71-s163}{§. 163}; \emph{B.} \Go{de-F76-s26}{§. 26}, 3°) \emph{alle} ganzen Zahlen \(\omega\) des Körpers \(\Omega\) der Congruenz
\[\omega^{p^f}-\omega\equiv 0\Mod{\mathfrak{p}};\]
bedeutet nun \(t\) wieder eine Variabele, so ist die Function
\[t^{p^f}-t\]
nach dem Modul \(p\) congruent dem Producte aus allen incongruenten Primfunctionen, deren Grade Divisoren der Zahl \(f\) sind (\emph{C.} 19.); unter \NFolio{A78}{24}diesen wähle man \emph{nach Belieben} eine solche Primfunction \(P\), deren Grad \(= f\) ist; dies ist stets möglich, da es immer mindestens eine solche Function giebt (\emph{C.} 20.). Da nun
\[t^{p^f}-t\equiv P(t)H(t)\Mod{p},\]
also auch
\[\omega^{p^f}-\omega\equiv P(\omega)H(\omega)\Mod{p},\]
und da \(p\) durch \(\mathfrak{p}\) theilbar ist, so folgt, dass \emph{jede} in \(\mathfrak{o}\) enthaltene Zahl \(\omega\) der Congruenz
\[P(\omega)H(\omega)\equiv 0\Mod{\mathfrak{p}}\]
genügt; mithin ist die Anzahl ihrer nach \(\mathfrak{p}\) incongruenten Wurzeln \(= (\mathfrak{o}, \mathfrak{p}) = N(\mathfrak{p}) = p^f\), also genau so gross, wie ihr Grad. Durch dieselben einfachen Schlüsse, welche in der rationalen Zahlentheorie zu einem ähnlichen Zwecke angewendet werden (\emph{D.} §. 26), kann man nun leicht beweisen, was ich der Kürze halber hier übergehe, dass in dem Zahlengebiete \(\mathfrak{o}\) eine Congruenz \(r\)ten Grades, deren Modul ein Primideal dieses Gebietes ist, niemals mehr als \(r\) incongruente Wurzeln haben kann, und hieraus folgt für unseren Fall, dass die Congruenz \(H(\omega)\equiv 0\Mod{\mathfrak{p}}\) höchstens \((p^f-f)\) incongruente Wurzeln besitzt, und dass folglich die Repraesentanten \(\omega\) der \(f\) übrigen Zahlclassen nothwendig der Congruenz \(P(\omega)\equiv 0\Mod{\mathfrak{p}}\) genügen müssen. Für unseren Zweck reicht aber schon die Gewissheit aus, dass diese Congruenz wenigstens eine Wurzel hat. Es sei \(\alpha\) eine bestimmte solche Wurzel, also
\[P(\alpha)\equiv 0\Mod{\mathfrak{p}};\]
wir betrachten nun alle Zahlen von der Form \(\varphi(\alpha)\) und wollen beweisen, dass die Congruenz
\[\varphi(\alpha)\equiv 0\Mod{\mathfrak{p}}\]
mit der Functionen-Congruenz
\[\varphi(t)\equiv 0\Modd{p, P}\]
gleichbedeutend ist. In der That, wenn die letztere Statt findet, wenn also
\NFolio{A78}{25}\[\varphi(t)\equiv P(t)\psi(t)\Mod{p}\]
ist, so folgt auch
\[\varphi(\alpha)\equiv P(\alpha)\psi(\alpha)\Mod{p},\]
und da die beiden Zahlen \(p\) und \(P(\alpha)\) durch \(\mathfrak{p}\) theilbar sind, so ist auch \(\varphi(\alpha)\equiv 0\Mod{p}\)\Sic{d003}; ist aber zweitens \(\varphi(t)\) \emph{nicht} theilbar durch die Primfunction \(P(t)\), so sind \(\varphi(t)\) und \(P(t)\) relative Primfunctionen, und folglich existiren zwei Functionen \(\varphi_1(t)\), \(\varphi_2(t)\), welche der Congruenz
\[\varphi(t)\varphi_1(t)+P(t)\varphi_2(t)\equiv 1\Mod{p}\]
genügen (\emph{C.} 5.); dann ist auch
\[\varphi(\alpha)\varphi_1(\alpha)+P(\alpha)\varphi_2(\alpha)\equiv 1\Mod{p},\]
und da \(p\) und \(P(\alpha)\) durch \(\mathfrak{p}\) theilbar sind, so ist
\[\varphi(\alpha)\varphi_1(\alpha)\equiv 1\Mod{\mathfrak{p}},\]
und folglich ist in diesem Falle \(\varphi(\alpha)\) \emph{nicht} \(\equiv 0\Mod{\mathfrak{p}}\). Hiermit ist unsere obige Behauptung vollständig bewiesen.

Für den Fall, dass \(p\) durch \(\mathfrak{p}^2\) theilbar ist, wollen wir ferner die Wurzel \(\alpha\) der Congruenz \(P(\alpha)\equiv 0\Mod{\mathfrak{p}}\) so wählen, dass die Zahl \(P(\alpha)\) \emph{nicht} durch \(\mathfrak{p}^2\) theilbar wird. Dies ist stets möglich; ist nämlich \(\alpha\) eine Wurzel der Congruenz \(P(\alpha)\equiv 0\Mod{\mathfrak{p}^2}\), so wähle man nach Belieben eine durch \(\mathfrak{p}\), aber nicht durch \(\mathfrak{p}^2\) theilbare Zahl \(\lambda\), und setze \(\alpha' = \alpha+\lambda\), so ist
\[\begin{aligned} P(\alpha') & = P(\alpha)+\lambda P'(\alpha)+\lambda^2P''(\alpha)+\ldots \\ & \equiv \lambda P'(\alpha)\Mod{\mathfrak{p}^2}; \end{aligned}\]
da nun die derivirte Function \(P'(t)\) den Grad \((f-1)\) hat und nicht \(\equiv 0\Mod{p}\) ist, so kann sie auch nicht \(\equiv 0\Modd{p, P}\) sein, und folglich ist nach dem Obigen die Zahl \(P'(\alpha)\) nicht theilbar durch \(\mathfrak{p}\); mithin ist das Product \(\lambda P'(\alpha)\), und folglich auch die Zahl \(P(\alpha')\) wohl theilbar durch \(\mathfrak{p}\), aber nicht theilbar durch \(\mathfrak{p}^2\). Nachdem so die Existenz einer solchen Zahl \(\alpha'\) bewiesen ist, lassen wir den Accent wieder weg, und nehmen also an, dass \(P(\alpha)\) durch \(\mathfrak{p}\), aber nicht durch \(\mathfrak{p}^2\) theilbar ist.

\NFolio{A78}{26}Ist nun \(\mathfrak{p}^e\) die höchste in \(p\) aufgehende Potenz des Primideals \(\mathfrak{p}\), so wollen wir beweisen, dass die Zahlen-Congruenz
\[\varphi(\alpha)\equiv 0\Mod{\mathfrak{p}^e}\]
mit der Functionen-Congruenz
\[\varphi(t)\equiv 0\Modd{p, P^e}\]
gleichbedeutend ist. In der That, wenn die letztere Statt findet, so ist
\[\varphi(t)\equiv P(t)^e\psi(t)\Mod{p},\]
also auch
\[\varphi(\alpha)\equiv P(\alpha)^e\psi(\alpha)\Mod{p},\]
und da beide Zahlen \(p\) und \(P(\alpha)^e\) durch \(\mathfrak{p}^e\) theilbar sind, so folgt \(\varphi(\alpha)\equiv 0\Mod{\mathfrak{p}^e}\); wenn dagegen die Functionen-Congruenz \emph{nicht} Statt findet, so ist der grösste gemeinschaftliche Theiler, welchen die Functionen \(\varphi(t)\) und \(P(t)^e\) nach dem Modul \(p\) haben, von der Form \(P(t)^s\), wo \(s < e\); bestimmt man die Functionen \(\varphi_1(t)\), \(\varphi_2(t)\) so, dass
\[\varphi(t)\varphi_1(t)+P(t)^e\varphi_2(t)\equiv P(t)^s\Mod{p}\]
wird (\emph{C.} 4.), und bedenkt, dass \(p\) und \(P(\alpha)^e\) durch \(\mathfrak{p}^e\) theilbar sind, so ergiebt sich
\[\varphi(\alpha)\varphi_1(\alpha)\equiv P(\alpha)^s\Mod{\mathfrak{p}^e};\]
da nun \(s < e\), und \(P(\alpha)\) nicht durch \(\mathfrak{p}^2\) theilbar ist, so ist \(P(\alpha)^s\) nicht theilbar durch \(\mathfrak{p}^e\), und folglich ist auch \(\varphi(\alpha)\) \emph{nicht} \(\equiv 0\Mod{\mathfrak{p}^e}\). Unsere Behauptung ist daher erwiesen.

Man verfahre nun mit jedem der in \(p\) aufgehenden verschiedenen Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\) so, wie es im Vorhergehenden beschrieben ist, d. h. man wähle \emph{nach Belieben} \(m\) Primfunctionen \(P_1\), \(P_2 \ldots P_m\), welche resp. dieselben Grade \(f_1\), \(f_2 \ldots f_m\) haben, wie jene Primideale, und bestimme ebenso viele Zahlen \(\alpha_1\), \(\alpha_2 \ldots \alpha_m\) der Art, dass \(P_1(\alpha_1)\), \(P_2(\alpha_2) \ldots P_m(\alpha_m)\) resp. durch \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\) theilbar werden, mit der eventuellen Beschränkung, dass eine solche Zahl \(P_r(\alpha_r)\) nicht durch \(\mathfrak{p}_r^2\) theilbar sein darf, falls \(p\) durch \(\mathfrak{p}_r^2\) theilbar ist. Da nun die Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) \NFolio{A78}{27}\(\ldots \mathfrak{p}_m\) von einander verschieden, und ihre Quadrate folglich relative Primideale sind, so kann man stets eine Zahl \(\theta\) so bestimmen, dass
\[\begin{aligned} \theta & \equiv\alpha_1\Mod{\mathfrak{p}_1^2} \\ \theta & \equiv\alpha_2\Mod{\mathfrak{p}_2^2} \\ \hdotsfor{2} \\ \theta & \equiv\alpha_m\Mod{\mathfrak{p}_m^2} \end{aligned}\]
wird (\emph{D.} \Go{de-V71-s163}{§. 163}; \emph{B.} \Go{de-F76-s26}{§. 26}); da hieraus
\[\begin{aligned} P_1(\theta) & \equiv P_1(\alpha_1)\Mod{\mathfrak{p}_1^2} \\ P_2(\theta) & \equiv P_2(\alpha_2)\Mod{\mathfrak{p}_2^2} \\ \hdotsfor{2} \\ P_m(\theta) & \equiv P_m(\alpha_m)\Mod{\mathfrak{p}_m^2} \end{aligned}\]
folgt, so ergiebt sich, dass die Zahlen \(P_1(\theta)\), \(P_2(\theta) \ldots P_m(\theta)\) resp. durch \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\) theilbar sind, dass aber, falls \(p\) durch \(\mathfrak{p}_r^2\) theilbar ist, die Zahl \(P_r(\theta)\) \emph{nicht} durch \(\mathfrak{p}_r^2\) theilbar ist. Die Zahl \(\theta\) vereinigt daher in sich alle diejenigen Eigenschaften in Bezug auf die sämmtlichen \(m\) Primideale, welche einer jeden Zahl \(\alpha_r\) in Bezug auf das ihr correspondirende Primideal \(\mathfrak{p}_r\) zukommen. Ist daher
\[\mathfrak{o}p = \mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2} \ldots \mathfrak{p}_m^{e_m},\]
also, wie aus der Bildung der Norm hervorgeht,
\[n = e_1f_1+e_2f_2+\ldots+e_mf_m,\]
so ist eine Zahl von der Form \(\varphi(\theta)\) stets und nur dann durch eine der Potenzen \(\mathfrak{p}_1^{e_1}\), \(\mathfrak{p}_2^{e_2} \ldots \mathfrak{p}_m^{e_m}\) theilbar, wenn die ihr entsprechende Functionen-Congruenz
\[\begin{aligned} \varphi(t) & \equiv 0\Modd{p, P_1^{e_1}} \\ \varphi(t) & \equiv 0\Modd{p, P_2^{e_2}} \\ \hdotsfor{2} \\ \varphi(t) & \equiv 0\Modd{p, P_m^{e_m}} \end{aligned}\]
Statt findet; da ferner eine ganze Zahl des Körpers stets und nur dann \NFolio{A78}{28}durch \(p\) theilbar ist, wenn sie durch \emph{jede} der \(m\) Potenzen \(\mathfrak{p}_1^{e_1}\), \(\mathfrak{p}_2^{e_2} \ldots \mathfrak{p}_m^{e_m}\) theilbar ist, so leuchtet ein, dass die eine Zahlen-Congruenz
\[\varphi(\theta)\equiv 0\Mod{p}\]
gleichbedeutend ist mit dem \emph{System} der \(m\) vorstehenden Functionen-Congruenzen.

Bis hierher haben wir absichtlich über die \emph{Wahl} der Primfunctionen \(P_1\), \(P_2 \ldots P_m\) nichts Anderes festgesetzt, als dass ihre Grade resp. mit denen der Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\) übereinstimmen sollen, und es war z. B., falls \(f_1 = f_2\), nicht ausgeschlossen, \(P_1 = P_2\) zu wählen. Wir wollen jetzt die besondere Annahme unseres Satzes hinzufügen, welche darin besteht, dass es \(m\) unter einander \emph{incongruente} Primfunctionen von den vorgeschriebenen Graden \emph{giebt}, und wir wollen unter \(P_1\), \(P_2 \ldots P_m\) solche incongruente Primfunctionen verstehen. Dann sind die Potenzen \(P_1^{e_1}\), \(P_2^{e_2} \ldots P_m^{e_m}\) relative Primfunctionen, und wenn man ihr Product
\[P_1^{e_1}P_2^{e_2} \ldots P_m^{e_m} = R\]
setzt, so ist (\emph{C.} 5.) das System der \(m\) obigen Functionen-Congruenzen, und folglich auch die eine Zahlen-Congruenz
\[\varphi(\theta)\equiv 0\Mod{p}\]
gleichbedeutend mit der einzigen Functionen-Congruenz
\[\varphi(t)\equiv 0\Modd{p, R}.\]
Da ferner der Grad des Productes \(R\) gleich
\[e_1f_1+e_2f_2+\ldots+e_mf_m\]
und folglich \(= n\) ist, so kann eine Zahl
\[\varphi(\theta) = x_0+x_1\theta+x_2\theta^2+\ldots+x_{n-1}\theta^{n-1}\]
nur dann durch \(p\) theilbar sein, wenn
\[\varphi(t)\equiv 0\Mod{p},\]
d. h. wenn alle \(n\) Coefficienten \(x_0\), \(x_1\), \(x_2 \ldots x_{n-1}\) durch \(p\) theilbar sind. Der Index \(k\) der Zahl \(\theta\) ist folglich (nach \Go{de-A78-s1}{§. 1}) \emph{nicht} theilbar durch \(p\). \NFolio{A78}{29}Hiermit ist unser obiger Satz bewiesen, und wir fügen nur noch die folgende Bemerkung hinzu.

Da \(k\) nicht theilbar durch \(p\) ist, so ist \(k\) auch von \(0\) verschieden, und folglich ist die gefundene Zahl \(\theta\) die Wurzel einer irreductibelen Gleichung \(F(\theta) = 0\) vom \(n\)ten Grade; da nun \(F(\theta)\equiv 0\Mod{p}\), so muss die Function \(F\) durch \(R\) theilbar sein nach dem Modul \(p\); da ferner beide Functionen denselben Grad \(n\) und denselben höchsten Coefficienten \(1\) haben, so muss \(F\equiv R\Mod{p}\), d. h.
\[F\equiv P_1^{e_1}P_2^{e_2} \ldots P_m^{e_m}\Mod{p}\]
sein, und hiermit sind wir zum Ausgangspuncte unserer Untersuchung in \Go{de-A78-s2}{§. 2} zurückgekehrt.

\Head{\SecMark{A78-s5}{§ 5}§. 5.}
Die letzte Untersuchung hat uns ein Kriterium geliefert, durch welches die Frage entschieden wird, ob es wirklich in \(\Omega\) eine ganze Zahl \(\theta\) giebt, deren Index durch eine gegebene Primzahl \(p\) \emph{nicht} theilbar ist. Wenn
\[\mathfrak{o}p = \mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2} \ldots \mathfrak{p}_m^{e_m}\]
ist, wo \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\) verschiedene Primideale resp. von den Graden \(f_1\), \(f_2 \ldots f_m\) bedeuten, so wird der singuläre Fall, dass die Indices \emph{aller} in \(\Omega\) enthaltenen ganzen Zahlen durch \(p\) theilbar sind, jedesmal und nur dann eintreten, wenn es unmöglich ist, \(m\) nach dem Modul \(p\) incongruente Primfunctionen von den Graden \(f_1\), \(f_2 \ldots f_m\) aufzustellen. Es fragt sich daher nur noch, ob diese Erscheinung, dass nicht genug Primfunctionen existiren, wirklich jemals auftreten kann. Um hierüber zu entscheiden, wollen wir den denkbar einfachsten Versuch anstellen. Die incongruenten Primfunctionen \emph{ersten} Grades sind die folgenden
\[t, t+1, t+2 \ldots t+(p-1),\]
ihre Anzahl ist \(= p\); der obige singuläre Fall wird daher gewiss in einem Körper \(\Omega\) eintreten, in welchem die Primzahl \(p\) durch mindestens \((p+1)\) verschiedene Primideale ersten Grades theilbar ist; da aber, wie \NFolio{A78}{30}aus der Betrachtung der Normen hervorgeht, das Ideal \(\mathfrak{o}p\) ein Product von höchstens \(n\) Primidealen ist, so muss der Grad \(n\) eines solchen Körpers mindestens \(= p+1\) sein. Nimmt man, um den einfachsten Fall zu erhalten, die kleinste Primzahl \(p = 2\), so entsteht also die Frage, ob es \emph{cubische} Körper \(\Omega\) giebt, in welchen die Zahl \(2\) durch \emph{drei} verschiedene Primideale ersten Grades theilbar ist; in einem solchen Körper würden die Indices \emph{aller} ganzen Zahlen \emph{gerade} sein. Diese Untersuchung ist in den \emph{Göttingischen gelehrten Anzeigen} vom 20. September 1871 in voller Allgemeinheit angestellt, und sie hat zu einer \emph{bejahenden} Antwort geführt; hier will ich mich begnügen, ein einziges, auch dort schon angeführtes Beispiel mitzutheilen.

Es sei \(\alpha\) eine Wurzel der irreductibelen Gleichung dritten Grades
\[F(\alpha) = \alpha^3-\alpha^2-2\alpha-8 = 0;\]
um ihre Discriminante zu finden, betrachten wir die Zahl
\[F'(\alpha) = \delta = -2-2\alpha+3\alpha^2\]
und bilden successive, unter Zuziehung von \(F(\alpha) = 0\), die Producte
\[\begin{aligned} \delta\alpha & = 24+4\alpha+\alpha^2 \\ \delta\alpha^2 & = 8+26\alpha+5\alpha^2; \end{aligned}\]
durch lineare Elimination von \(1\), \(\alpha\), \(\alpha^2\) aus diesen drei Gleichungen erhält man
\[\begin{vmatrix} -2-\delta, & -2, & 3 \\ 24, & 4-\delta, & 1 \\ 8, & 26, & 5-\delta \end{vmatrix} = 0,\]
d. h.
\[\delta^3-7\delta^2-2012 = 0,\]
und folglich ist die Discriminante
\[\Delta(1, \alpha, \alpha^2) = -N(\delta) = -2012 = -2^2.503.\]
Da 503 eine Primzahl ist, so gehen in dieser Discriminante nur die beiden Quadrate \(1\) und \(4\) auf, und folglich ist der Index \(k\) der Zahl \(\alpha\) entweder \(= 1\), oder \(= 2\); es ist daher die Function
\NFolio{A78}{31}\[F(t) = t^3-t^2-2t-8\]
nur in Bezug auf den Modul \(p = 2\) zu untersuchen. Offenbar ist
\[F = P_1^2P_2-2M\equiv P_1^2P_2\Mod{2},\]
wo
\[P_1 = t, P_2 = t-1, M = t+4;\]
da nun gleichzeitig \(P_1\) in \(M\), und \(P_1^2\) in \(F\) aufgeht nach dem Modul \(2\), so muss (nach dem zweiten Beweise des Satzes II in \Go{de-A78-s3}{§. 3}) die Zahl
\[P_1(\alpha)P_2(\alpha) = \alpha(\alpha-1)\]
durch \(2\) theilbar, und folglich \(k = 2\) sein. Dies wird sich sofort dadurch bestätigen, dass die Zahl
\[\beta = \frac{1}{2}\alpha(\alpha-1)-1\]
sich ebenfalls als eine ganze Zahl erweist; in der That, man erhält mit Rücksicht auf \(F(\alpha) = 0\) die Gleichungen
\[\begin{aligned} \alpha^2 & = 2+\alpha+2\beta \\ \beta^2 & = -2+2\alpha-\beta \\ \alpha\beta & = 4 \end{aligned}\]
und hieraus
\[\beta^3+\beta^2+2\beta-8 = 0.\]
Da ferner
\[\begin{aligned} 1 & = 1.1+0.\alpha+0.\beta \\ \alpha & = 0.1+1.\alpha+0.\beta \\ \alpha^2 & = 2.1+1.\alpha+2.\beta, \end{aligned}\]
so ist
\[\Delta(1, \alpha, \alpha^2) = \begin{vmatrix} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 2, & 1, & 2 \end{vmatrix}^2\Delta(1, \alpha, \beta) = 2^2\Delta(1, \alpha, \beta),\]
also
\[\Delta(1, \alpha, \beta) = -503,\] \NFolio{A78}{32}und da diese Zahl durch kein Quadrat (ausser \(1\)) theilbar ist, so ist sie die Grundzahl \(D\) unseres cubischen Körpers \(\Omega\), und die Zahlen \(1\), \(\alpha\), \(\beta\) bilden eine Basis des aus allen ganzen Zahlen \(\omega\) dieses Körpers \(\Omega\) bestehenden Gebietes \(\mathfrak{o}\), d. h. nach der schon mehrfach gebrauchten Bezeichnung, es ist
\[\mathfrak{o} = [1, \alpha, \beta];\]
jede solche ganze Zahl, d. h. jede in \(\mathfrak{o}\) enthaltene Zahl \(\omega\) ist von der Form
\[\omega = z+x\alpha+y\beta,\]
wo \(z\), \(x\), \(y\) willkürliche ganze rationale Zahlen bedeuten.

Wir wollen nun auf Grund dieses Resultates die Idealfactoren der Zahl \(2\) bestimmen. Da
\[\left.\begin{aligned} \alpha^2 & = 2+\alpha+2\beta\equiv\alpha \\ \beta^2 & = -2+2\alpha-\beta\equiv\beta \end{aligned}\right\}\Mod{2},\]
so folgt allgemein
\[(z+x\alpha+y\beta)^2\equiv z^2+x^2\alpha^2+y^2\beta^2\equiv z+x\alpha+y\beta\Mod{2},\]
d. h. \emph{jede} Zahl \(\omega\) des Gebietes \(\mathfrak{o}\) genügt der Congruenz
\[\omega^2-\omega\equiv 0\Mod{2}.\]
Hieraus folgt zunächst, dass die Zahl \(2\) durch kein Quadrat eines Primideals theilbar sein kann; wäre nämlich \(\mathfrak{o}(2) = \mathfrak{p}^2\mathfrak{q}\), wo \(\mathfrak{p}\) ein Primideal oder wenigstens ein von \(\mathfrak{o}\) verschiedenes Ideal bedeutet, so würde, da \(\mathfrak{p}\mathfrak{q}\) nicht durch \(\mathfrak{o}(2)\) theilbar ist, eine Zahl \(\omega\) existiren, welche durch \(\mathfrak{p}\mathfrak{q}\), aber nicht durch \(2\) theilbar wäre; dann wäre aber \(\omega^2\) theilbar durch \(\mathfrak{p}^2\mathfrak{q}^2\), also auch durch \(2\), und dies widerspricht der vorstehenden Congruenz \(\omega^2\equiv\omega\Mod{2}\). Mithin ist \(\mathfrak{o}(2)\) entweder ein Primideal oder ein Product aus lauter verschiedenen Primidealen. Es sei \(\mathfrak{p}\) irgend ein in \(2\) aufgehendes Primideal, so genügt \emph{jede} in \(\mathfrak{o}\) enthaltene Zahl \(\omega\) der Congruenz
\[\omega^2-\omega\equiv 0\Mod{\mathfrak{p}},\]
und folglich ist die Anzahl ihrer incongruenten Wurzeln \(= (\mathfrak{o}, \mathfrak{p}) = N(\mathfrak{p})\); da diese Anzahl aber niemals grösser als der Grad der Congruenz sein \NFolio{A78}{33}kann, so ergiebt sich \(N(\mathfrak{p})\leqq 2\), und folglich \(N(\mathfrak{p}) = 2\), weil \(\mathfrak{p}\) ein Primideal, also von \(\mathfrak{o}\) verschieden, mithin \(N(\mathfrak{p}) > 1\) ist. Jedes in \(2\) aufgehende Primideal ist daher vom \emph{ersten} Grade, und folglich muss, da \(N(2) = 2^3 = 8\) ist,
\[\mathfrak{o}(2) = \mathfrak{a}\mathfrak{b}\mathfrak{c}\]
sein, wo \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) \emph{drei} von einander verschiedene Primideale ersten Grades bedeuten. Hiermit ist das Auftreten der erwähnten singulären Erscheinung erwiesen, und es muss sich bestätigen, dass die Indices \emph{aller} Zahlen \(\omega\) durch \(2\) theilbar sind. In der That, setzt man
\[\begin{aligned} z' & = z^2+2x^2-2y^2+8xy \\ x' & = x^2+2y^2+2xz \\ y' & = 2x^2-y^2+2yz, \end{aligned}\]
so ist
\[\omega^2 = z'+x'\alpha+y'\beta,\]
und der Index der Zahl \(\omega\) ist gleich der Determinante
\[\begin{vmatrix} 1, & 0, & 0 \\ z, & x, & y \\ z', & x', & y' \end{vmatrix} = xy'-yx' = 2x^3-x^2y-xy^2-2y^3,\]
welche offenbar stets eine \emph{gerade} Zahl ist.

Um unser Beispiel ganz zu vollenden, und um die aus der allgemeinen Theorie geschöpften Voraussagungen auch durch die \emph{Rechnung} zu bestätigen, wollen wir endlich zur \emph{Darstellung} der hier auftretenden Ideale in Form von \emph{endlichen}, \emph{dreigliedrigen Moduln} (\emph{D.} \Go{de-V71-s161}{§. 161}; \emph{B.} \Go{de-F76-s3}{§. 3}), d. h. zur Bestimmung dieser Ideale durch ihre Basiszahlen schreiten. Diese Darstellungen sind die folgenden:
\[\begin{aligned} \mathfrak{a} & = [2, \alpha, 1+\beta] \\ \mathfrak{b} & = [2, 1+\alpha, \beta] \\ \mathfrak{c} & = [2, \alpha, \beta]. \end{aligned}\]
Das System \(\mathfrak{a}\) aller Zahlen von der Form
\[\alpha' = 2z+\alpha x+(1+\beta)y,\] \NFolio{A78}{34}wo \(z\), \(x\), \(y\) willkürliche ganze rationale Zahlen bedeuten, besitzt in der That die beiden fundamentalen Eigenschaften eines Ideals, nämlich:

I. Die Summen und Differenzen von je zwei Zahlen \(\alpha'\) des Systems \(\mathfrak{a}\) gehören demselben System \(\mathfrak{a}\) an.

II. Jedes Product aus einer Zahl \(\alpha'\) des Systems \(\mathfrak{a}\) und aus einer Zahl \(\omega\) des Gebietes \(\mathfrak{o}\) ist wieder eine Zahl des Systems \(\mathfrak{a}\).

Die erste Eigenschaft ist evident, und um die zweite nachzuweisen, genügt es darzuthun, dass die Producte aus je einer der Basiszahlen \(2\), \(\alpha\), \((1+\beta)\) von \(\mathfrak{a}\) und je einer der Basiszahlen \(1\), \(\alpha\), \(\beta\) von \(\mathfrak{o}\) sämmtlich in \(\mathfrak{a}\) enthalten sind; dies ist unmittelbar evident für die fünf Producte
\[2.1, \alpha.1, (1+\beta).1, 2.\alpha, 2.\beta = -2+2(1+\beta),\]
und für die übrigen vier ergiebt sich dasselbe aus den Gleichungen
\[\begin{gathered} \alpha.\alpha = \alpha+2(1+\beta), \alpha.\beta = 2.2, \\ (1+\beta)\alpha = 2.2+\alpha, (1+\beta)\beta = -2+2\alpha. \end{gathered}\]
Ebenso wird bewiesen, dass die Systeme \(\mathfrak{b}\) und \(\mathfrak{c}\) Ideale sind.

Die \emph{Norm} \(N(\mathfrak{m})\) eines Ideals \(\mathfrak{m}\) ist die Anzahl \((\mathfrak{o}, \mathfrak{m})\) der in \(\mathfrak{o}\) enthaltenen, nach \(\mathfrak{m}\) incongruenten Zahlen (\emph{D.} \Go{de-V71-s163}{§. 163}; \emph{B.} \Go{de-F76-s20}{§. 20}), und diese Anzahl ist gleich der Determinante der Ausdrücke, welche in Bezug auf die Basiszahlen von \(\mathfrak{o}\) linear sind und die Basiszahlen von \(\mathfrak{m}\) darstellen (\emph{D.} \Go{de-V71-s161}{§. 161}; \emph{B.} \Go{de-F76-s4}{§. 4}, 4°). Es ist daher z. B.
\[N(\mathfrak{a}) = \begin{vmatrix} 2, & 0, & 0 \\ 0, & 1, & 0 \\ 1, & 0, & 1 \end{vmatrix} = 2,\]
und ebenso ergiebt sich
\[N(\mathfrak{b}) = N(\mathfrak{c}) = 2.\]
Wenn aber die Norm eines Ideals eine Primzahl ist, so muss das Ideal nothwendig ein Primideal sein, weil allgemein \(N(\mathfrak{a}_1\mathfrak{a}_2) = N(\mathfrak{a}_1)N(\mathfrak{a}_2)\) ist; mithin sind \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) Primideale. Sie sind ferner verschieden von einander, weil die in \(\mathfrak{b}\) und in \(\mathfrak{c}\) enthaltene Zahl \(\beta\) nicht in \(\mathfrak{a}\) enthalten, und weil die in \(\mathfrak{c}\) enthaltene Zahl \(\alpha\) nicht in \(\mathfrak{b}\) enthalten ist. Es muss folglich die in allen drei Idealen enthaltene Zahl \(2\) auch in dem Producte \NFolio{A78}{35}\(\mathfrak{a}\mathfrak{b}\mathfrak{c}\) enthalten sein; mithin ist \(\mathfrak{o}(2) = \mathfrak{m}\mathfrak{a}\mathfrak{b}\mathfrak{c}\), wo \(\mathfrak{m}\) ein Ideal bedeutet; nimmt man aber die Norm, so ergiebt sich
\[N(2) = 8 = N(\mathfrak{m})N(\mathfrak{a})N(\mathfrak{b})N(\mathfrak{c}) = 8N(\mathfrak{m});\]
mithin ist \(N(\mathfrak{m}) = 1\), also \(\mathfrak{m} = \mathfrak{o}\), und \(\mathfrak{o}(2) = \mathfrak{a}\mathfrak{b}\mathfrak{c}\). Aber auch dieses, aus allgemeinen Sätzen geschlossene Resultat wollen wir durch die eigentliche Rechnung, d. h. durch die wirkliche Ausführung der \emph{Multiplication} der Ideale bestätigen (\emph{D.} \Go{de-V71-s165}{§. 165}; \emph{B.} \Go{de-F76-s12}{§. 12}).

Unter dem \emph{Producte} \(\mathfrak{a}\mathfrak{b}\) zweier Ideale wird das System aller Producte \(\alpha'\beta'\) und aller Summen von solchen Producten \(\alpha'\beta'\) verstanden, wo \(\alpha'\), \(\beta'\) beliebige Zahlen resp. der Ideale \(\mathfrak{a}\), \(\mathfrak{b}\) bedeuten (\emph{D.} \Go{de-V71-s163}{§. 163}; \emph{B.} \Go{de-F76-s22}{§. 22}). Ein solches Product erscheint daher zunächst als ein endlicher Modul, dessen Basiszahlen die sämmtlichen Producte aus je einer Basiszahl von \(\mathfrak{a}\) und je einer Basiszahl von \(\mathfrak{b}\) sind. In unserem Falle ist daher \(\mathfrak{a}\mathfrak{b}\) der endliche Modul, dessen Basiszahlen die neun Producte
\[\begin{gathered} 2.2 = 4, \quad 2(1+\alpha) = 2+2\alpha, \quad 2.\beta = 2\beta, \\ \alpha.2 = 2\alpha, \quad \alpha(1+\alpha) = 2+2\alpha+2\beta, \quad \alpha\beta = 4, \\ (1+\beta).2 = 2+2\beta, \quad (1+\beta)(1+\alpha) = 5+\alpha+\beta, \quad (1+\beta)\beta = -2+2\alpha \end{gathered}\]
sind; da aber von diesen neun Zahlen nur drei von einander \emph{unabhängig} sind (\emph{D.} \Go{de-V71-s159}{§. 159}; \emph{B.} \Go{de-F76-s4}{§. 4}), so ist die von mir ausführlich beschriebene Methode (\emph{B.} \Go{de-F76-s4}{§. 4}, 6°) anzuwenden, um diesen neungliedrigen Modul auf einen dreigliedrigen zurückzuführen; durch die Ausführung dieser sehr einfachen und leichten Rechnung erhält man die eine der sechs folgenden Gleichungen:
\[\begin{aligned} \mathfrak{a}^2 & = [4, \alpha, 3+\beta]; & \mathfrak{b}\mathfrak{c} & = [2, 2\alpha, \beta] \\ \mathfrak{b}^2 & = [4, 1+\alpha, \beta]; & \mathfrak{c}\mathfrak{a} & = [2, \alpha, 2\beta] \\ \mathfrak{c}^2 & = [4, 2+\alpha, 2+\beta]; & \mathfrak{a}\mathfrak{b} & = [2, 2\alpha, 1+\alpha+\beta]. \end{aligned}\]
Die übrigen ergeben sich auf dieselbe Weise; und wenn man abermals nach derselben Methode mit \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) multiplicirt, so erhält man folgende zehn Hauptideale:
\NFolio{A78}{36}\[\begin{array}{rll} \mathfrak{a}\mathfrak{b}\mathfrak{c} & = [2, 2\alpha, 2\beta] & = \mathfrak{o}(2) \\ \mathfrak{a}^2\mathfrak{c} & = [4, \alpha, 2+2\beta] & = \mathfrak{o}\alpha \\ \mathfrak{b}^2\mathfrak{c} & = [4, 2+2\alpha, \beta] & = \mathfrak{o}\beta \\ \mathfrak{a}\mathfrak{c}^2 & = [4, 2+\alpha, 2\beta] & = \mathfrak{o}(\alpha-2) \\ \mathfrak{b}\mathfrak{c}^2 & = [4, 2\alpha, 2+\beta] & = \mathfrak{o}(2-\beta) \\ \mathfrak{a}^2\mathfrak{b} & = [4, 2\alpha, 3+\alpha+\beta] & = \mathfrak{o}(3+\alpha+\beta) \\ \mathfrak{a}\mathfrak{b}^2 & = [4, 2+2\alpha, 1+\alpha+\beta] & = \mathfrak{o}(1+\alpha+\beta) \\ \mathfrak{a}^3 & = [8, 4+\alpha, 3+\beta] & = \mathfrak{o}(3+2\alpha+\beta) \\ \mathfrak{b}^3 & = [8, 1+\alpha, 4+\beta] & = \mathfrak{o}(1+\alpha) \\ \mathfrak{c}^3 & = [8, 2+\alpha, 2+\beta] & = \mathfrak{o}(\alpha+\beta-4) \end{array}\]
Die zehn Zahlen \(\mu\), welchen diese Hauptideale \(\mathfrak{o}\mu = [\mu, \alpha\mu, \beta\mu]\) entsprechen, sind durch die folgenden, leicht zu verificirenden Relationen mit einander verbunden:
\[\begin{aligned} \alpha(\alpha-2)(1+\alpha) & = 2^3; & \alpha\beta & = (\alpha-2)(1+\alpha+\beta) = 2^2 \\ (\alpha-2)(3+\alpha+\beta) & = 2\alpha; & \alpha(2-\beta) & = 2(\alpha-2) \\ (\alpha-2)(3+2\alpha+\beta) & = \alpha^2; & \alpha(\alpha+\beta-4) & = (\alpha-2)^2. \end{aligned}\]

Durch dieses Beispiel, welchem man viele andere an die Seite stellen könnte, ist ausser Zweifel gesetzt, dass es Körper \(\Omega\) giebt, in welchen die Indices \emph{aller} ganzen Zahlen durch eine und dieselbe Primzahl \(p\) theilbar sind. Dies Resultat ist in mancher Beziehung kein willkommenes. Es giebt in der That sehr wichtige Sätze der Idealtheorie, welche sich durch die Theorie der höheren Congruenzen sehr leicht würden beweisen lassen, wenn der Satz I in \Go{de-A78-s2}{§. 2} nicht an die Voraussetzung gebunden wäre, dass der Index \(k\) der Zahl \(\theta\) nicht durch \(p\) theilbar sein darf; wir haben aber jetzt gesehen, dass in manchen Fällen diese Voraussetzung auf keine Weise zu erfüllen ist, wie man auch die Zahl \(\theta\) wählen mag, und hieraus geht hervor, dass solche Beweise, die sich auf den genannten Satz stützen, häufig die erforderliche Allgemeinheit nicht besitzen. Als Beispiel führe ich den folgenden, besonders wichtigen Satz an, den ich ebenfalls in den \emph{Göttingischen gelehrten Anzeigen} vom 20. September 1871 zuerst ausgesprochen habe:

\NFolio{A78}{37}\emph{Die Grundzahl \(D\) eines Körpers \(\Omega\) ist aus allen und nur aus denjenigen rationalen Primzahlen \(p\) zusammengesetzt, welche in diesem Körper durch das Quadrat eines Primideals theilbar sind.}

Giebt es in \(\Omega\) eine ganze Zahl, deren Index durch die Primzahl \(p\) nicht theilbar ist, so folgt für diese Primzahl \(p\) die Richtigkeit des Satzes augenscheinlich sehr leicht aus \Go{de-A78-s2}{§. 2}. Aber auf diese Weise gelangt man offenbar nicht zu dem Beweise der \emph{allgemeinen} Gültigkeit des Satzes, und es ist mir erst nach manchen vergeblichen Versuchen gelungen, den allgemeinen Beweis in aller Strenge zu führen. Die ausführliche Darstellung dieses Gegenstandes, bei welcher der Satz selbst noch eine wesentliche Erweiterung erfahren wird, muss ich aber für eine andere Gelegenheit mir vorbehalten.

\selectlanguage{german}\frenchspacing
\UnitStart{VW79}{1}{1880a. Vorwort zur dritten Auflage}{1}
\Source{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, third edition (Braunschweig: Vieweg, 1879), title page, dedication and pp.~VII–VIII; the foreword is dated 11 November 1880}
\NFolio{VW79}{0}\Center{Vorlesungen über Zahlentheorie von P. G. Lejeune Dirichlet.}
\Center{Herausgegeben und mit Zusätzen versehen von R. Dedekind, Professor an der technischen Hochschule Carolo-Wilhelmina zu Braunschweig.}
\Center{Dritte umgearbeitete und vermehrte Auflage. Braunschweig, Druck und Verlag von Friedrich Vieweg und Sohn. 1879.}
\ShortRule
\Center{Herrn Wilhelm Weber, Geh. Hofrath und Professor zu Göttingen, in herzlicher Verehrung und Dankbarkeit gewidmet von R. Dedekind.}
\NFolio{VW79}{VII}\ChapTitle{VORWORT.}
\noindent Ueber die Entstehung des vorliegenden Werkes, dessen erste Hälfte im Wesentlichen eine im Winter 1856 bis 1857 von Dirichlet zu Göttingen gehaltene Vorlesung wiedergiebt, habe ich in den Vorreden zu den beiden ersten Auflagen und in den Göttingischen gelehrten Anzeigen vom 27. Januar 1864 und 20. September 1871 das Erforderliche berichtet. Der Hauptzweck der Herausgabe, durch möglichst getreue Ueberlieferung des vollendeten Dirichlet'schen Vortrages den Anfänger in die Elemente der Zahlentheorie und namentlich in die Theorie der binären quadratischen Formen einzuführen, ist auch jetzt festgehalten, und ich habe mich nicht entschliessen können, irgend eine erhebliche Veränderung an diesem Theile des Werkes vorzuenhmen\Sic{d136}. Die schon in den früheren Auflagen zur Vervollständigung von mir hinzugefügten Zusätze, welche mit dem vierten Supplemente beginnen und theils nach Abhandlungen von Dirichlet ausgearbeitet, theils aus eigenen Untersuchungen hervorgegangen sind, habe ich abermals beträchtlich vermehrt. Besonders zu erwähnen ist die in dem letzten Supplemente enthaltene breitere Darstellung derselben Idealtheorie, welche ich zuerst in der zweiten Auflage, aber in so gedrängter Form veröffentlicht \NFolio{VW79}{VIII}habe, dass der Wunsch nach einer ausführlicheren Behandlung von mehreren Seiten gegen mich ausgesprochen ist. Ich bin dieser Aufforderung um so lieber nachgekommen, als eine von meinem Freunde H. Weber in Königsberg in Gemeinschaft mit mir ausgeführte Untersuchung, welche demnächst erscheinen wird, das Resultat ergeben hat, dass dieselben Principien sich mit Erfolg auf die Theorie der algebraischen Functionen übertragen lassen. Die neue Darstellung, in welcher Manches aus der vor drei Jahren erschienenen Schrift \emph{Sur la théorie des nombres entiers algébriques} wörtlich entlehnt ist, hat nun freilich einen viel grösseren Raum erfordert; doch wird dies wohl Entschuldigung finden, wenn man, wie ich hoffe, sich davon überzeugt, dass der einheitliche Charakter des ganzen Werkes keineswegs Schaden gelitten hat. Ich benutze noch die Gelegenheit, den Leser auf die Abhandlungen von Selling (im zehnten Bande der Zeitschrift für Mathematik und Physik von Schlömilch, 1865) und von Zolotareff (im sechsten Bande der dritten Folge des Journals von Liouville und Resal, 1880) aufmerksam zu machen, in welchen die Theorie der Ideale auf diejenige der höheren Congruenzen gegründet wird, und ich darf schliesslich die Hoffnung aussprechen, dass auch die bezüglichen Untersuchungen von Kronecker, welche aus einer früheren Zeit stammen, binnen Kurzem veröffentlicht werden.

Braunschweig, 11. November 1880.

\Right{R. \Name{Dedekind}.}
\selectlanguage{german}\frenchspacing
\UnitStart{V79}{1}{1879. Supplement XI, §§ 170–173}{1}
\Source{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, third edition (Braunschweig: Vieweg, 1879), pp.~515–530}
\ChapTitle{\Ours{Aus dem elften Supplement der dritten Auflage, §§ 170–173}}
\NFolio{V79}{515}\Head{\SecMark{V79-s170}{§ 170}§. 170.}
Während unsere bisherigen Untersuchungen über Ideale wesentlich nur in einer Anwendung der Lehre von der Theilbarkeit der Moduln bestanden, gehen wir jetzt zu einer neuen Idealbildung, nämlich zur \emph{Multiplication der Ideale} über, welche den eigentlichen Kern der Idealtheorie bildet.

Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei beliebige Ideale, und bedeutet \(\alpha\) jede Zahl in \(\mathfrak{a}\), ebenso \(\beta\) jede Zahl in \(\mathfrak{b}\), so verstehen wir unter dem \emph{Producte} \(\mathfrak{a}\mathfrak{b}\) der Factoren \(\mathfrak{a}\), \(\mathfrak{b}\) den Inbegriff aller Zahlen, welche als ein Product \(\alpha\beta\) oder als Summe von mehreren solchen Producten \(\alpha\beta\) darstellbar sind. Alle diese Zahlen sind wieder in \(\mathfrak{o}\) enthalten, und sie verschwinden nicht sämmtlich; sie reproduciren sich durch Addition und Subtraction, sowie durch Multiplication mit beliebigen Zahlen \(\omega\) des Gebietes \(\mathfrak{o}\), weil jedes Product \(\beta\omega\) wieder in \(\mathfrak{b}\) enthalten ist. Mithin ist das Product \(\mathfrak{a}\mathfrak{b}\) wieder ein \emph{Ideal}.

Es leuchtet ohne Weiteres ein, dass \(\mathfrak{a}\mathfrak{o}=\mathfrak{a}\), \(\mathfrak{a}(\mathfrak{o}\eta)=\mathfrak{a}\eta\), \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\) und \((\mathfrak{a}\mathfrak{b})\mathfrak{c}=\mathfrak{a}(\mathfrak{b}\mathfrak{c})\) ist; wir bezeichnen dieses letztere Product kurz mit \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\), und aus der schon öfter angewendeten Schlussweise (§§. 2, 147) geht hervor, dass das mit \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\mathfrak{d}\ldots\) zu bezeichnende Product aus \(m\) beliebigen Idealen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\ldots\) eine vollständig bestimmte, von der Anordnung der successiven Multiplicationen gänzlich unabhängige Bedeutung hat\Fn{Es ist der Inbegriff aller Zahlen von der Form \(\sum\alpha\beta\gamma\delta\ldots\), wo \(\alpha\), \(\beta\), \(\gamma\), \(\delta\ldots\) beliebige Zahlen resp. der Ideale \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\ldots\) bedeuten; dies könnte auch von vornherein als Definition eines Productes von beliebig vielen Idealen gelten.}. Sind alle diese \(m\) Factoren identisch mit dem Ideal \(\mathfrak{a}\), so bezeichnen wir ihr Product mit \(\mathfrak{a}^m\) und nennen es die \(m^{\text{te}}\) \emph{Potenz} von \(\mathfrak{a}\); \(m\) heisst der \emph{Exponent} dieser Potenz, und wir dehnen diesen Begriff auch auf die beiden Fälle \(m=0\) und \(m=1\) aus, indem wir \(\mathfrak{a}^0=\mathfrak{o}\) und \(\mathfrak{a}^1=\mathfrak{a}\) setzen; dann gelten allgemein die Sätze \(\mathfrak{a}^r\mathfrak{a}^s=\mathfrak{a}^{r+s}\) und \((\mathfrak{a}^r)^s=\mathfrak{a}^{rs}\).

Es wird nun unsere Hauptaufgabe sein, den \emph{Zusammenhang} zwischen diesem Begriffe der Multiplication und demjenigen der Theilbarkeit der Ideale vollständig zu ergründen; diese Untersuchung bietet erhebliche Schwierigkeiten dar, und wir begnügen uns für jetzt, die folgenden, äusserst einfachen Sätze zu beweisen.

\NFolio{V79}{516}1. Ist \(\mathfrak{a}\) theilbar durch \(\mathfrak{a}'\), und \(\mathfrak{b}\) theilbar durch \(\mathfrak{b}'\), so ist \(\mathfrak{a}\mathfrak{b}\) theilbar durch \(\mathfrak{a}'\mathfrak{b}'\).

Denn da jede Zahl \(\alpha\) des Ideals \(\mathfrak{a}\) auch in \(\mathfrak{a}'\), und jede Zahl \(\beta\) des Ideals \(\mathfrak{b}\) auch in \(\mathfrak{b}'\) enthalten ist, so ist jedes Product \(\alpha\beta\), und folglich auch jede Summe solcher Producte \(\alpha\beta\) in \(\mathfrak{a}'\mathfrak{b}'\) enthalten.

2. Das Product \(\mathfrak{a}\mathfrak{b}\) ist ein gemeinschaftliches Vielfaches der beiden Factoren \(\mathfrak{a}\) und \(\mathfrak{b}\).

Denn \(\mathfrak{a}\) ist durch \(\mathfrak{a}\), und \(\mathfrak{b}\) ist durch \(\mathfrak{o}\) theilbar, woraus (nach 1.) folgt, dass \(\mathfrak{a}\mathfrak{b}\) durch \(\mathfrak{a}\mathfrak{o}\), d. h. durch \(\mathfrak{a}\) theilbar ist.

3. Ist \(\mathfrak{m}\) das kleinste gemeinschaftliche Vielfache, und \(\mathfrak{d}\) der grösste gemeinschaftliche Theiler von \(\mathfrak{a}\) und \(\mathfrak{b}\), so ist \(\mathfrak{m}\mathfrak{d}\) durch \(\mathfrak{a}\mathfrak{b}\) theilbar\Fn{Dass \(\mathfrak{m}\mathfrak{d}=\mathfrak{a}\mathfrak{b}\) ist, werden wir erst später (\Go{de-V79-s173}{§. 173}, 9.) beweisen können.}.

Denn jede Zahl \(\delta\) des Ideals \(\mathfrak{d}\) ist von der Form \(\alpha+\beta\), wo \(\alpha\) in \(\mathfrak{a}\), und \(\beta\) in \(\mathfrak{b}\) enthalten ist, und jede Zahl \(\mu\) des Ideals \(\mathfrak{m}\) ist sowohl in \(\mathfrak{b}\), als auch in \(\mathfrak{a}\) enthalten, woraus folgt, dass die beiden Producte \(\alpha\mu\) und \(\mu\beta\) dem Ideal \(\mathfrak{a}\mathfrak{b}\) angehören; dasselbe gilt mithin auch von ihrer Summe \(\mu\delta\), also auch von jeder Zahl des Ideals \(\mathfrak{m}\mathfrak{d}\).

\Head{\SecMark{V79-s171}{§ 171}§. 171.}
Zwei Ideale \(\mathfrak{a}\), \(\mathfrak{b}\) heissen \emph{relative Primideale}, und jedes von ihnen heisst relatives Primideal zu dem anderen, wenn ihr grösster gemeinschaftlicher Theiler \(=\mathfrak{o}\) ist; da nun die Zahl \(1\) in \(\mathfrak{o}\) enthalten ist, so giebt es eine Zahl \(\alpha\) in \(\mathfrak{a}\), und eine Zahl \(\beta\) in \(\mathfrak{b}\), welche der Bedingung
\[\alpha+\beta=1\]
genügen, und umgekehrt folgt aus der Existenz eines solchen Zahlenpaares \(\alpha\), \(\beta\), dass \(\mathfrak{a}\), \(\mathfrak{b}\) relative Primideale sind, weil (nach §. 168, 1.) \(\mathfrak{o}\) das einzige Ideal ist, welches in \(1\) aufgeht. Dasselbe Kriterium kann man offenbar auch so ausdrücken, dass in \(\mathfrak{b}\) eine Zahl \(\beta\) existirt, welche der Congruenz
\[\beta\equiv1\Mod{\mathfrak{a}}\]
genügt. Wir bemerken ferner ein- für allemal, dass, wenn wir \NFolio{V79}{517}mehr als zwei Ideale \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) relative Primideale nennen, hierunter immer zu verstehen ist, dass jedes dieser Ideale relatives Primideal zu jedem der übrigen ist. Aus dieser Definition ergeben sich zunächst die folgenden Sätze.

1. Ist \(\mathfrak{a}\) relatives Primideal zu \(\mathfrak{b}\) und zu \(\mathfrak{c}\), so ist \(\mathfrak{a}\) auch relatives Primideal zu dem Producte \(\mathfrak{b}\mathfrak{c}\).

Denn es giebt in \(\mathfrak{b}\), \(\mathfrak{c}\) Zahlen \(\beta\), \(\gamma\), welche den Bedingungen \(\beta\equiv1\), \(\gamma\equiv1\Mod{\mathfrak{a}}\) genügen, und hieraus folgt, dass die in \(\mathfrak{b}\mathfrak{c}\) enthaltene Zahl \(\beta\gamma\equiv1\Mod{\mathfrak{a}}\) ist.

2. Ist jedes der Ideale \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\mathfrak{a}_3\ldots\) relatives Primideal zu jedem der Ideale \(\mathfrak{b}_1\), \(\mathfrak{b}_2\ldots\), so sind die Producte \(\mathfrak{a}_1\mathfrak{a}_2\mathfrak{a}_3\ldots\) und \(\mathfrak{b}_1\mathfrak{b}_2\ldots\) relative Primideale.

Der Beweis ergiebt sich durch wiederholte Anwendung des vorhergehenden Satzes (vergl. §. 5, 3.).

3. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) relative Primideale, so ist \(\mathfrak{a}\mathfrak{b}\) ihr kleinstes gemeinschaftliches Vielfaches, und \(N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\).

Denn bedeutet \(\mathfrak{m}\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{a}\), \(\mathfrak{b}\), so ist \(\mathfrak{m}\mathfrak{o}\), also \(\mathfrak{m}\) selbst theilbar durch \(\mathfrak{a}\mathfrak{b}\) (nach \Go{de-V79-s170}{§. 170}, 3.); da aber \(\mathfrak{a}\mathfrak{b}\) (nach \Go{de-V79-s170}{§. 170}, 2.) ein gemeinschaftliches Vielfaches von \(\mathfrak{a}\), \(\mathfrak{b}\), also durch \(\mathfrak{m}\) theilbar ist, so ist \(\mathfrak{m}=\mathfrak{a}\mathfrak{b}\); und hieraus folgt (nach §. 169, 3.) der Satz über die Normen\Fn{Dass der letztere allgemein für je zwei beliebige Ideale \(\mathfrak{a}\), \(\mathfrak{b}\) gilt, kann erst später bewiesen werden (\Go{de-V79-s173}{§. 173}, 7.).}.

4. Sind \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) relative Primideale, so ist ihr Product \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\ldots\) auch ihr kleinstes gemeinschaftliches Vielfaches, und zugleich ist \(N(\mathfrak{a}\mathfrak{b}\mathfrak{c}\ldots)=N(\mathfrak{a})N(\mathfrak{b})N(\mathfrak{c})\ldots\).

Der Beweis ergiebt sich durch wiederholte Anwendung der vorhergehenden Sätze (vergl. §. 7).

5. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) relative Primideale, und ist \(\mathfrak{b}\mathfrak{c}\) theilbar durch \(\mathfrak{a}\), so geht \(\mathfrak{a}\) in \(\mathfrak{c}\) auf.

Denn es giebt in \(\mathfrak{b}\) eine Zahl \(\beta\equiv1\Mod{\mathfrak{a}}\); ist nun \(\gamma\) eine beliebige Zahl in \(\mathfrak{c}\), so ist \(\beta\gamma\) in \(\mathfrak{b}\mathfrak{c}\), also auch in \(\mathfrak{a}\) enthalten, woraus \(\gamma\equiv\beta\gamma\equiv0\Mod{\mathfrak{a}}\) folgt, was zu beweisen war.~---

Die bisher von uns entwickelten Sätze der Idealtheorie bieten eine augenscheinliche Analogie dar mit den Sätzen über die Theilbarkeit der ganzen rationalen Zahlen, und dies findet seinen natürlichen Grund darin, dass, wenn der Körper \(\Omega\) vom Grade \(n=1\) ist, das Gebiet \(\mathfrak{o}=[1]\), und jedes Ideal \(\mathfrak{m}\) dieses Gebietes ein Modul \([m]\) ist, wo \(m\) irgend eine positive ganze rationale Zahl \NFolio{V79}{518}bedeutet (§. 165). Es liegt nun nahe, in die Theorie der Ideale auch einen Begriff einzuführen, welcher dem Begriffe der rationalen Primzahl entspricht. Das Ideal \(\mathfrak{o}\) besitzt offenbar nur einen einzigen Theiler, nämlich \(\mathfrak{o}\) selbst; jedes von \(\mathfrak{o}\) verschiedene Ideal besitzt aber mindestens zwei verschiedene Theiler, da es ausser durch \(\mathfrak{o}\) auch noch durch sich selbst theilbar ist. Wir wollen nun ein Ideal \(\mathfrak{p}\) ein \emph{Primideal} nennen, wenn es von \(\mathfrak{o}\) verschieden ist und keinen anderen Theiler als \(\mathfrak{o}\) und \(\mathfrak{p}\) besitzt; dagegen soll \(\mathfrak{a}\) ein \emph{zusammengesetztes} Ideal heissen, wenn es mindestens einen von \(\mathfrak{a}\) und \(\mathfrak{o}\) verschiedenen Theiler besitzt. Hieraus fliessen die folgenden Sätze.

6. Ist \(\mathfrak{a}\) von \(\mathfrak{o}\) verschieden, so giebt es mindestens ein in \(\mathfrak{a}\) aufgehendes Primideal.

Denn wählt man unter den von \(\mathfrak{o}\) verschiedenen Theilern von \(\mathfrak{a}\) ein solches Ideal \(\mathfrak{p}\) aus, dessen Norm den möglich kleinsten Werth hat, so kann \(\mathfrak{p}\) (nach §. 169, 5.) keinen von \(\mathfrak{o}\) und \(\mathfrak{p}\) verschiedenen Theiler haben, und folglich ist \(\mathfrak{p}\) ein in \(\mathfrak{a}\) aufgehendes Primideal.

7. Zwei Ideale sind entweder relative Primideale, oder es giebt ein in beiden aufgehendes Primideal.

Denn ihr grösster gemeinschaftlicher Theiler ist entweder \(=\mathfrak{o}\), oder er ist (nach 6.) durch ein Primideal theilbar.

8. Ist \(\mathfrak{p}\) ein Primideal, \(\mathfrak{a}\) ein beliebiges Ideal, so findet einer und nur einer der folgenden beiden Fälle Statt: entweder geht \(\mathfrak{p}\) in \(\mathfrak{a}\) auf, oder \(\mathfrak{a}\) und \(\mathfrak{p}\) sind relative Primideale.

Denn der grösste gemeinschaftliche Theiler von \(\mathfrak{a}\), \(\mathfrak{p}\) ist ein Theiler von \(\mathfrak{p}\), also entweder \(=\mathfrak{p}\), oder \(=\mathfrak{o}\).

9. Wenn ein Product von Idealen oder Zahlen durch das Primideal \(\mathfrak{p}\) theilbar ist, so geht \(\mathfrak{p}\) in mindestens einem der Factoren auf.

Denn wenn \(\mathfrak{p}\) in keinem der Ideale \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) aufgeht, so ist \(\mathfrak{p}\) (nach 8.) relatives Primideal zu jedem derselben, also auch zu ihrem Producte (nach 2.), welches folglich (nach 8.) nicht durch \(\mathfrak{p}\) theilbar ist; und handelt es sich um ein Product aus Zahlen \(\eta\), \(\eta'\ldots\), so ergiebt sich dasselbe, wenn man die entsprechenden Hauptideale \(\mathfrak{o}\eta\), \(\mathfrak{o}\eta'\ldots\) betrachtet.

10. Ist \(\mathfrak{p}\) ein Primideal, so giebt es im Körper der rationalen Zahlen eine und nur eine positive Primzahl \(p\), welche durch \(\mathfrak{p}\) theilbar ist; zugleich ist \(N(\mathfrak{p})=p^f\), und der Exponent \(f\) soll der \emph{Grad} des Primideals \(\mathfrak{p}\) heissen.

\NFolio{V79}{519}Denn die durch \(\mathfrak{p}\) theilbaren ganzen \emph{rationalen} Zahlen, zu denen (nach §. 169, 1.) auch \(N(\mathfrak{p})\) gehört, bilden offenbar einen Modul, und wenn \(p\) die \emph{kleinste} positive dieser Zahlen bedeutet, so ist dieser Modul \(=[p]\) (nach §. 165, (8)); nun kann \(p\) nicht \(=1\) sein, weil sonst \(\mathfrak{p}=\mathfrak{o}\) wäre (nach §. 168, 1.), und \(p\) kann auch nicht ein Product aus zwei kleineren rationalen Zahlen sein, weil sonst eine von beiden (nach 9.) durch \(\mathfrak{p}\) theilbar sein müsste, was gegen die Definition von \(p\) verstossen würde; mithin ist \(p\) eine Primzahl im Körper der rationalen Zahlen, und es kann keine andere solche Primzahl durch \(\mathfrak{p}\) theilbar sein, weil \([p]\) der Inbegriff \emph{aller} durch \(\mathfrak{p}\) theilbaren rationalen Zahlen ist. Da nun \(\mathfrak{o}p\) durch \(\mathfrak{p}\), und folglich \(N(\mathfrak{o}p)\), d. h. \(p^n\) durch \(N(\mathfrak{p})\) theilbar ist (§. 169, 5.), so folgt, dass \(N(\mathfrak{p})\) selbst eine Potenz von \(p\) ist.

11. Ist \(\mathfrak{a}\) ein zusammengesetztes Ideal, so giebt es zwei durch \(\mathfrak{a}\) nicht theilbare Zahlen \(\eta\), \(\eta'\), deren Product durch \(\mathfrak{a}\) theilbar ist.

Denn \(\mathfrak{a}\) besitzt einen von \(\mathfrak{o}\) und \(\mathfrak{a}\) verschiedenen Theiler \(\mathfrak{e}\), und da derselbe nicht durch \(\mathfrak{a}\) theilbar ist, so giebt es in \(\mathfrak{e}\) eine durch \(\mathfrak{a}\) nicht theilbare Zahl \(\eta\); der grösste gemeinschaftliche Theiler \(\mathfrak{d}\) der beiden Ideale \(\mathfrak{a}\) und \(\mathfrak{o}\eta\) ist theilbar durch \(\mathfrak{e}\), also von \(\mathfrak{o}\) verschieden, und folglich ist \(N(\mathfrak{d})>1\) (nach §. 169, 2.). Nun sei \(\mathfrak{a}'\eta\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{a}\) und \(\mathfrak{o}\eta\), so ist \(\mathfrak{a}'\) ein Theiler von \(\mathfrak{a}\), und zugleich ist (nach §. 169, 4.) \(N(\mathfrak{a})=N(\mathfrak{a}')N(\mathfrak{d})>N(\mathfrak{a}')\); mithin ist \(\mathfrak{a}'\) ein echter Theiler von \(\mathfrak{a}\), und es giebt folglich in \(\mathfrak{a}'\) eine durch \(\mathfrak{a}\) nicht theilbare Zahl \(\eta'\); dann ist das Product \(\eta\eta'\) in \(\eta\mathfrak{a}'\) und folglich auch in \(\mathfrak{a}\) enthalten, was zu beweisen war.

12. Ist \(\mathfrak{a}\) theilbar durch das Primideal \(\mathfrak{p}\), so kann man die Zahl \(\nu\) so wählen, dass \(\mathfrak{p}\nu\) das kleinste gemeinschaftliche Vielfache der beiden Ideale \(\mathfrak{a}\) und \(\mathfrak{o}\nu\) wird.

Der Beweis dieses einfachen, aber für unsere Theorie äusserst wichtigen Satzes\Fn{Derselbe lässt sich, ohne an Inhalt wesentlich zu gewinnen oder zu verlieren, in sehr verschiedenen Formen ausdrücken; so z. B. ergiebt sich aus ihm ohne Zuziehung neuer Beweismittel der folgende Satz: Wenn \(\mathfrak{a}\), \(\mathfrak{b}\) nicht relative Primideale sind, so giebt es ein durch \(\mathfrak{a}\) nicht theilbares Ideal \(\mathfrak{c}\) von der Art, dass \(\mathfrak{b}\mathfrak{c}\) durch \(\mathfrak{a}\) theilbar wird (vergl. \Go{de-V79-s171}{§. 171}, 5.). Umgekehrt folgt der obige Satz ebenso leicht aus diesem letzteren, der aber, trotz seiner scheinbaren Evidenz, schwerlich einen einfacheren directen Beweis gestattet.} ist mit einigen Schwierigkeiten verknüpft, die \NFolio{V79}{520}sich jedoch durch die folgende Kette von Schlüssen überwinden lassen. Zunächst leuchtet die Richtigkeit des Satzes ein, wenn \((\mathfrak{p},\mathfrak{a})=1\), also \(\mathfrak{a}=\mathfrak{p}\) ist, weil in diesem Falle die Zahl \(\nu=1\) die verlangte Eigenschaft besitzt. Es sei nun \(m\) irgend eine ganze rationale Zahl \(>1\), und wir wollen annehmen, der Satz sei schon für alle die Fälle bewiesen, in welchen \((\mathfrak{p},\mathfrak{a})<m\) ist, so brauchen wir offenbar nur noch zu zeigen, dass hieraus immer seine Richtigkeit auch für den Fall \((\mathfrak{p},\mathfrak{a})=m\) folgt. Zu diesem Zweck wollen wir wieder, wenn \(\eta\) eine von Null verschiedene Zahl ist, mit \(\mathfrak{d}\) den grössten gemeinschaftlichen Theiler, mit \(\mathfrak{a}'\eta\) das kleinste gemeinschaftliche Vielfache der Ideale \(\mathfrak{a}\), \(\mathfrak{o}\eta\) bezeichnen; dann ist \(\mathfrak{a}'\) ein Theiler von \(\mathfrak{a}\), und zugleich ist \(N(\mathfrak{a})=N(\mathfrak{a}')N(\mathfrak{d})\). Ist nun \((\mathfrak{p},\mathfrak{a})=m>1\), also \(\mathfrak{p}\) ein \emph{echter} Theiler von \(\mathfrak{a}\), so wollen wir zunächst zeigen, dass man durch geeignete Wahl der Zahl \(\eta\) ein zugehöriges Ideal \(\mathfrak{a}'\) erhalten kann, welches erstens durch \(\mathfrak{p}\) \emph{theilbar} und zweitens ein \emph{echter} Theiler von \(\mathfrak{a}\) ist; die letztere Forderung kommt offenbar darauf hinaus, dass \(\mathfrak{d}\) von \(\mathfrak{o}\) verschieden, also \(N(\mathfrak{d})>1\), \(N(\mathfrak{a}')<N(\mathfrak{a})\) werde. Um diesen Existenz-Beweis zu führen, müssen wir zwei Fälle unterscheiden:

a) Wenn \(\mathfrak{p}\) das \emph{einzige} in \(\mathfrak{a}\) aufgehende Primideal ist, so wähle man für \(\eta\) eine durch \(\mathfrak{p}\), aber nicht durch \(\mathfrak{a}\) theilbare Zahl, was stets möglich ist, weil \(\mathfrak{p}\) ein echter Theiler von \(\mathfrak{a}\), also nicht durch \(\mathfrak{a}\) theilbar ist. Da nun \(\mathfrak{o}\eta\), und folglich auch \(\mathfrak{d}\) durch \(\mathfrak{p}\) theilbar ist, so ist \(N(\mathfrak{d})>1\), also \(\mathfrak{a}'\) ein echter Theiler von \(\mathfrak{a}\). Da ferner \(\mathfrak{o}\eta\) nicht durch \(\mathfrak{a}\) theilbar ist, so kann \(\mathfrak{a}'\) nicht \(=\mathfrak{o}\) sein, und folglich giebt es (nach 6.) ein in \(\mathfrak{a}'\) aufgehendes Primideal \(\mathfrak{q}\); da aber \(\mathfrak{a}'\) ein Theiler von \(\mathfrak{a}\) ist, so geht \(\mathfrak{q}\) auch in \(\mathfrak{a}\) auf und ist folglich \(=\mathfrak{p}\); mithin ist \(\mathfrak{a}'\) theilbar durch \(\mathfrak{p}\), was zu zeigen war.

b) Wenn \(\mathfrak{a}\) durch ein von \(\mathfrak{p}\) verschiedenes Primideal \(\mathfrak{q}\) theilbar ist, so wähle man für \(\eta\) eine durch \(\mathfrak{q}\), aber nicht durch \(\mathfrak{p}\) theilbare Zahl, was stets möglich ist, weil \(\mathfrak{q}\) nicht durch \(\mathfrak{p}\) theilbar ist. Da nun \(\mathfrak{o}\eta\), und folglich auch \(\mathfrak{d}\) durch \(\mathfrak{q}\) theilbar ist, so ist \(N(\mathfrak{d})>1\), also \(\mathfrak{a}'\) ein echter Theiler von \(\mathfrak{a}\). Da ferner \(\mathfrak{a}'\eta\) durch \(\mathfrak{a}\) und folglich auch durch \(\mathfrak{p}\) theilbar ist, während \(\mathfrak{p}\) in dem Factor \(\eta\) nicht aufgeht, so ist (nach 9.) das Ideal \(\mathfrak{a}'\) theilbar durch \(\mathfrak{p}\), was zu zeigen war.

Hiermit ist die Existenz einer solchen Zahl \(\eta\) in allen Fällen nachgewiesen. Da nun das zugehörige Ideal \(\mathfrak{a}'\) durch \(\mathfrak{p}\) theilbar und zugleich ein echter Theiler von \(\mathfrak{a}\) ist, so ist \(m=(\mathfrak{p},\penalty300 \mathfrak{a})=(\mathfrak{p},\penalty300 \mathfrak{a}')(\mathfrak{a}',\penalty300 \mathfrak{a})\), und \((\mathfrak{a}',\mathfrak{a})>1\), also \((\mathfrak{p},\mathfrak{a}')<m\); mithin giebt es \NFolio{V79}{521}nach unserer obigen Annahme eine Zahl \(\eta'\) von der Art, dass \(\mathfrak{p}\eta'\) das kleinste gemeinschaftliche Vielfache der Ideale \(\mathfrak{a}'\), \(\mathfrak{o}\eta'\) ist, und da \(\mathfrak{a}'\eta\) dasjenige der Ideale \(\mathfrak{a}\), \(\mathfrak{o}\eta\) ist, so folgt (nach §. 168, 4.), dass \(\mathfrak{p}\eta\eta'\) das kleinste gemeinschaftliche Vielfache der Ideale \(\mathfrak{a}\) und \(\mathfrak{o}\eta\eta'\) ist; mithin hat die Zahl \(\nu=\eta\eta'\) die in unserem Satze verlangte Eigenschaft.

\Head{\SecMark{V79-s172}{§ 172}§. 172.}
Man würde nun unsere bisherige Untersuchung auch ohne Zuziehung neuer Hülfsmittel noch einige Schritte weiter führen und z. B. den folgenden Satz beweisen können, in welchem unter einem \emph{einartigen} Ideal ein solches verstanden wird, welches durch ein und nur durch ein einziges Primideal theilbar ist:

Jedes von \(\mathfrak{o}\) verschiedene Ideal ist entweder einartig, oder es lässt sich, und zwar nur auf eine einzige Weise, als Product von lauter einartigen Idealen darstellen, die zugleich relative Primideale sind.

Indessen ist dieser Satz, den wir später (\Go{de-V79-s173}{§. 173}, 4.) doch durch einen noch schärferen zu ersetzen haben werden, für \emph{unsere} Zwecke nicht erforderlich, und wir haben ihn nur erwähnt, um zu zeigen, wie weit man mit den bisherigen Beweismitteln gelangen kann. Bei einer sorgfältigen Prüfung der letzteren und der durch sie gewonnenen Resultate ergiebt sich nun Folgendes.

So augenfällig auch die Analogie zwischen den vorhergehenden Sätzen und denjenigen über die Theilbarkeit der ganzen rationalen Zahlen ist, so kann dieselbe bis jetzt doch keineswegs eine \emph{vollständige} genannt werden. Man darf nicht vergessen, dass die Theilbarkeit eines Ideals \(\mathfrak{c}\) durch ein Ideal \(\mathfrak{a}\) nach unserer Definition (§§. 165, 168) lediglich darin besteht, dass alle Zahlen des Ideals \(\mathfrak{c}\) auch in \(\mathfrak{a}\) enthalten sind; nun ergab sich zwar sehr leicht (\Go{de-V79-s170}{§. 170}, 2.), dass jedes \emph{Product} aus \(\mathfrak{a}\) und einem beliebigen Ideal \(\mathfrak{b}\) stets durch \(\mathfrak{a}\) \emph{theilbar} ist, aber es ist keineswegs leicht zu beweisen, dass umgekehrt jedes durch \(\mathfrak{a}\) theilbare Ideal \(\mathfrak{c}\) auch ein Product aus \(\mathfrak{a}\) und einem Ideal \(\mathfrak{b}\) ist. Diese Schwierigkeit lässt sich auch mit den bisher von uns gebrauchten Beweismitteln allein durchaus \emph{nicht} überwinden, und wir müssen den Grund dieser Thatsache hier etwas näher erörtern, weil dieselbe mit einer sehr wichtigen Verallgemeinerung der Theorie zusammenhängt. Bei einer genauen \NFolio{V79}{522}Prüfung der bisher entwickelten Theorie wird man sich leicht davon überzeugen, dass alle Definitionen einen bestimmten Sinn, und die Beweise aller Sätze ihre volle Kraft behalten, auch wenn \emph{nicht} vorausgesetzt wird, dass das mit \(\mathfrak{o}\) bezeichnete Gebiet \emph{alle} ganzen Zahlen des Körpers \(\Omega\) umfasst. Die wirklich benutzten Eigenschaften des Systems \(\mathfrak{o}\) kommen vielmehr auf die folgenden zurück:

a) Das System \(\mathfrak{o}\) ist ein endlicher Modul \([\omega_1,\omega_2\ldots\omega_n]\), dessen Basis zugleich eine Basis des Körpers \(\Omega\) bildet (§. 162).

b) Jedes Product aus zwei Zahlen des Systems \(\mathfrak{o}\) gehört demselben System \(\mathfrak{o}\) an.

c) Die Zahl \(1\) ist in \(\mathfrak{o}\) enthalten.

Ein Gebiet \(\mathfrak{o}\), welches diese drei Eigenschaften besitzt, wollen wir eine \emph{Ordnung} nennen. Aus der Verbindung von a) und b) folgt unmittelbar, dass eine Ordnung \(\mathfrak{o}\) nur aus \emph{ganzen} Zahlen des Körpers \(\Omega\) besteht, und zufolge c) sind auch alle ganzen \emph{rationalen} Zahlen in \(\mathfrak{o}\) enthalten; aber hieraus folgt noch nicht (ausgenommen im Fall \(n=1\)), dass \(\mathfrak{o}\) \emph{alle} ganzen Zahlen des Körpers \(\Omega\) enthält. Nennt man nun eine Zahl \(\alpha\) der Ordnung \(\mathfrak{o}\) nur dann \emph{theilbar} durch eine zweite solche Zahl \(\mu\), wenn \(\alpha=\mu\nu\) ist, wo \(\nu\) ebenfalls eine Zahl in \(\mathfrak{o}\) bedeutet (vergl. §. 167), und modificirt man in derselben Weise den Begriff der \emph{Congruenz} der Zahlen innerhalb des Gebietes \(\mathfrak{o}\), so leuchtet unmittelbar ein, dass die Anzahl \((\mathfrak{o},\mathfrak{o}\mu)\) der in Bezug auf \(\mu\) incongruenten Zahlen der Ordnung \(\mathfrak{o}\) auch jetzt \(=\pm N(\mu)\) ist (§. 167, (9)), und ebenso leicht wird man erkennen, dass alle später entwickelten Begriffe und Sätze ihren Sinn und ihre Geltung behalten, wenn unter einer \emph{Zahl} stets eine Zahl dieser Ordnung \(\mathfrak{o}\) verstanden wird. In jeder Ordnung \(\mathfrak{o}\) des Körpers \(\Omega\) existirt daher eine besondere Theorie der Ideale, und diese Theorie ist für alle Ordnungen eine gemeinsame, soweit sie im Vorhergehenden entwickelt ist. Aber während die Theorie der Ideale in derjenigen Ordnung \(\mathfrak{o}\), welche aus \emph{allen} ganzen Zahlen des Körpers \(\Omega\) besteht, schliesslich (\Go{de-V79-s173}{§. 173}) zu allgemeinen Gesetzen führen wird, welche keine Ausnahme erleiden und vollständig mit den Gesetzen der Theilbarkeit der rationalen Zahlen übereinstimmen, so ist die Theorie der Ideale jeder anderen Ordnung nicht von gleicher Einfachheit, insofern eine (immer endliche) Anzahl von Primidealen existirt, aus welchen sich die zugehörigen einartigen Ideale nicht alle durch Potenzirung bilden lassen. Diese allgemeinste Theorie der Ideale \emph{jeder} Ordnung, deren Entwicklung \NFolio{V79}{523}für die Ziele der Zahlentheorie ebenfalls unerlässlich ist, und welche für den Fall \(n=2\) mit der Theorie der verschiedenen \emph{Ordnungen} der binären quadratischen \emph{Formen} zusammenfällt (§. 61), soll aber im Folgenden von unserer Betrachtung gänzlich ausgeschlossen bleiben\Fn{In einem gewissen Umfange ist diese Theorie behandelt in des Herausgebers Abhandlung: \emph{Ueber die Anzahl der Ideal-Classen in den verschiedenen Ordnungen eines endlichen Körpers} (Braunschweig 1877).}, und wir wollen uns begnügen, an einem Beispiel auf den Charakter der oben erwähnten Ausnahmen aufmerksam zu machen.

Das Gebiet \(\mathfrak{o}\) aller ganzen Zahlen desjenigen quadratischen Körpers, dessen Grundzahl \(=-3\), ist \(=[1,\theta]\), wo \(\theta\) eine Wurzel der Gleichung \(\theta^2+\theta+1=0\) bedeutet (§. 166). Das System \(\mathfrak{o}'=[1,2\theta]=[1,\sqrt{-3}]\) ist eine Ordnung, welche nicht alle ganzen Zahlen des Körpers enthält, weil \((\mathfrak{o},\mathfrak{o}')=2\) ist (§. 165); die durch \(\mathfrak{o}'\) theilbaren Moduln \(\mathfrak{p}'=[2,2\theta]=\mathfrak{o}(2)\) und \(\mathfrak{o}'(2)=[2,4\theta]\) sind Ideale dieser Ordnung \(\mathfrak{o}'\) (insofern sie die Eigenschaften I. und II. besitzen); aber obgleich \(\mathfrak{o}'(2)\) durch \(\mathfrak{p}'\) theilbar ist, so existirt in \(\mathfrak{o}'\) doch kein Ideal \(\mathfrak{q}'\) von der Art, dass \(\mathfrak{p}'\mathfrak{q}'=\mathfrak{o}'(2)\) würde.~---

Um nun die Theorie der Ideale in derjenigen Ordnung \(\mathfrak{o}\), welche \emph{alle} ganzen Zahlen des Körpers \(\Omega\) umfasst, zum vollständigen Abschlusse zu bringen, bedürfen wir der folgenden Hülfssätze:

1. Ist \(\mu\) eine von Null verschiedene ganze, und \(\varphi\) eine gebrochene, d. h. nicht ganze Zahl des Körpers \(\Omega\)\Fn{Da, wenn \(\mu\), \(\varphi\) irgend welche algebraische Zahlen sind, sich immer leicht die Existenz eines endlichen Körpers \(\Omega\) nachweisen lässt, welchem beide Zahlen angehören, so gilt der obige Satz allgemein, und ebenso der folgende Satz.}, so sind alle Glieder der geometrischen Reihe
\[\mu,\mu\varphi,\mu\varphi^2\ldots\mu\varphi^e,\mu\varphi^{e+1}\ldots\]
bis zu einem in endlicher Entfernung liegenden Gliede \(\mu\varphi^e\) ganze Zahlen, und alle folgenden Glieder sind gebrochene Zahlen.

Zum Beweise bemerken wir zunächst, dass alle Glieder der Reihe in \(\Omega\) enthalten sind, und dass das Anfangsglied eine ganze Zahl ist. Bedeutet nun \(m\) den absoluten Werth von \(N(\mu)\), so können höchstens \(m\) Glieder ganze Zahlen, also in \(\mathfrak{o}\) enthalten sein; wären nämlich mindestens \((m+1)\) Glieder ganze Zahlen, so \NFolio{V79}{524}müssten unter ihnen (nach §. 167, (9)) mindestens zwei verschiedene einander congruent sein nach dem Modul \(\mu\); bezeichnet man dieselben mit \(\mu\varphi^s\) und \(\mu\varphi^r\), wo \(r>s\), so wäre \(\mu\varphi^r\equiv\mu\varphi^s\Mod{\mu}\), und folglich würde die gebrochene Zahl \(\varphi\) einer Gleichung \(r^{\text{ten}}\) Grades von der Form
\[\varphi^r-\varphi^s-\omega=0\]
genügen, wo \(\omega\) eine ganze Zahl, was (nach §. 160, 2.) unmöglich ist. Von einer bestimmten Stelle ab werden daher alle Glieder der Reihe gewiss gebrochene Zahlen sein; ist nun
\[\mu\varphi^e=\varkappa\]
die letzte in der Reihe auftretende ganze Zahl, so ist \(e\) ein endlicher Exponent \(\geqq0\); ist \(e>0\), so sind alle vorhergehenden Glieder ebenfalls ganze Zahlen; denn wenn \(r<e\), so ist
\[(\mu\varphi^r)^e=\mu^{e-r}\varkappa^r\]
eine ganze Zahl, und hieraus folgt (nach §. 160, 2.), dass auch \(\mu\varphi^r\) eine ganze Zahl ist, was zu beweisen war.

2. Sind \(\mu\), \(\nu\) zwei von Null verschiedene Zahlen in \(\mathfrak{o}\), und ist \(\nu\) nicht theilbar durch \(\mu\), so giebt es in \(\mathfrak{o}\) immer zwei von Null verschiedene Zahlen \(\varkappa\), \(\lambda\) von der Art, dass \(\varkappa\mu=\lambda\nu\), und dass \(\varkappa^2\) nicht durch \(\lambda\) theilbar ist.

Dies folgt unmittelbar aus dem vorhergehenden Satze; denn wenn man \(\nu=\mu\varphi\) setzt, so ist \(\varphi\) eine gebrochene Zahl des Körpers \(\Omega\), und von den Gliedern der Reihe
\[\mu,\mu\varphi,\mu\varphi^2\ldots\]
sind die beiden ersten in \(\mathfrak{o}\) enthalten; bezeichnet man nun (wie in 1.) die beiden letzten Glieder der Reihe, welche ganze Zahlen, also in \(\mathfrak{o}\) enthalten sind, mit
\[\lambda=\mu\varphi^{e-1},\quad \varkappa=\mu\varphi^e,\]
so ist offenbar \(\varkappa\mu=\lambda\nu\), und da das nächstfolgende Glied
\[\mu\varphi^{e+1}=\frac{\varkappa^2}{\lambda}\]
eine gebrochene Zahl ist, so kann \(\varkappa^2\) nicht durch \(\lambda\) theilbar sein, was zu beweisen war.

\NFolio{V79}{525}\Head{\SecMark{V79-s173}{§ 173}§. 173.}
Mit Hülfe dieser Sätze ist es leicht, die Theorie der Ideale unseres Gebietes \(\mathfrak{o}\) zu dem gewünschten Abschluss zu bringen; dies geschieht durch die folgende Reihe von Sätzen.

1. Ist \(\mathfrak{p}\) ein Primideal, so giebt es eine durch \(\mathfrak{p}\) theilbare Zahl \(\lambda\) und eine durch \(\mathfrak{p}\) nicht theilbare Zahl \(\varkappa\) von der Art, dass \(\mathfrak{p}\varkappa\) das kleinste gemeinschaftliche Vielfache der Ideale \(\mathfrak{o}\lambda\) und \(\mathfrak{o}\varkappa\) ist.

Denn es sei \(\mu\) eine beliebige, aber von Null verschiedene Zahl in \(\mathfrak{p}\), so giebt es, weil \(\mathfrak{o}\mu\) durch \(\mathfrak{p}\) theilbar ist, eine Zahl \(\nu\) von der Art, dass \(\mathfrak{p}\nu\) das kleinste gemeinschaftliche Vielfache der Ideale \(\mathfrak{o}\mu\) und \(\mathfrak{o}\nu\) wird (\Go{de-V79-s171}{§. 171}, 12.); diese Zahl \(\nu\) kann nicht durch \(\mu\) theilbar sein, weil sonst \(\mathfrak{o}\nu\), und nicht \(\mathfrak{p}\nu\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{o}\mu\) und \(\mathfrak{o}\nu\) wäre. Man kann daher (nach \Go{de-V79-s172}{§. 172}, 2.) die beiden Zahlen \(\varkappa\), \(\lambda\) so wählen, dass \(\varkappa\mu=\lambda\nu\), und \(\varkappa^2\) nicht durch \(\lambda\) theilbar wird; dann ist (nach §. 165) \(\mathfrak{p}\nu\varkappa\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{o}\mu\varkappa\) und \(\mathfrak{o}\nu\varkappa\), und da das erste dieser beiden Ideale \(=\mathfrak{o}\lambda\nu\) ist, so folgt durch Division mit \(\nu\) (nach §. 165), dass \(\mathfrak{p}\varkappa\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{o}\lambda\) und \(\mathfrak{o}\varkappa\) ist; mithin ist \(\mathfrak{p}\) ein Theiler von \(\mathfrak{o}\lambda\) (nach §. 168, 4.), d. h. \(\lambda\) ist theilbar durch \(\mathfrak{p}\); aber \(\varkappa\) ist nicht theilbar durch \(\mathfrak{p}\), weil sonst \(\varkappa^2\) durch \(\mathfrak{p}\varkappa\), also auch durch \(\lambda\) theilbar wäre, was nicht der Fall ist.

2. Jedes Primideal \(\mathfrak{p}\) kann durch Multiplication mit einem geeignet gewählten Ideal \(\mathfrak{d}\) in ein Hauptideal \(\mathfrak{o}\lambda=\mathfrak{p}\mathfrak{d}\) verwandelt werden.

Denn behalten \(\varkappa\), \(\lambda\) dieselbe Bedeutung, wie im vorhergehenden Satze, und bezeichnet man mit \(\mathfrak{d}\) den grössten gemeinschaftlichen Theiler von \(\mathfrak{o}\lambda\), \(\mathfrak{o}\varkappa\), so ist (nach \Go{de-V79-s170}{§. 170}, 3.) das Product \(\mathfrak{p}\varkappa\mathfrak{d}\) durch das Product \(\mathfrak{o}\lambda\varkappa\), und folglich \(\mathfrak{p}\mathfrak{d}\) durch \(\mathfrak{o}\lambda\) theilbar (§. 165). Da aber \(\varkappa\) nicht durch \(\mathfrak{p}\) theilbar ist, so ist \(\mathfrak{p}\) (nach \Go{de-V79-s171}{§. 171}, 8.) relatives Primideal zu dem Ideal \(\mathfrak{o}\varkappa\) und folglich auch zu dessen Theiler \(\mathfrak{d}\), mithin ist (nach \Go{de-V79-s171}{§. 171}, 3.) \(\mathfrak{p}\mathfrak{d}\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{p}\) und \(\mathfrak{d}\), und da \(\lambda\) durch diese beiden Ideale theilbar ist, so muss \(\mathfrak{o}\lambda\) auch durch \(\mathfrak{p}\mathfrak{d}\) theilbar sein. Mithin ist \(\mathfrak{p}\mathfrak{d}=\mathfrak{o}\lambda\), was zu beweisen war.

3. Ist das Ideal \(\mathfrak{a}\) theilbar durch das Primideal \(\mathfrak{p}\), so giebt es ein und nur ein Ideal \(\mathfrak{q}\) von der Art, dass \(\mathfrak{p}\mathfrak{q}=\mathfrak{a}\) wird; dieses Ideal \(\mathfrak{q}\) ist ein echter Theiler von \(\mathfrak{a}\), und folglich ist \(N(\mathfrak{q})<N(\mathfrak{a})\).

\NFolio{V79}{526}Denn wählt man (nach 2.) ein Ideal \(\mathfrak{d}\) so, dass \(\mathfrak{p}\mathfrak{d}=\mathfrak{o}\lambda\) wird, so muss \(\mathfrak{a}\mathfrak{d}\) (nach \Go{de-V79-s170}{§. 170}, 1.) durch \(\mathfrak{p}\mathfrak{d}\), also durch \(\lambda\) theilbar sein, weil \(\mathfrak{a}\) durch \(\mathfrak{p}\) theilbar ist, und folglich ist \(\mathfrak{a}\mathfrak{d}=\lambda\mathfrak{q}\), wo \(\mathfrak{q}\) ein bestimmtes Ideal bedeutet (§. 168). Multiplicirt man diese Gleichung mit \(\mathfrak{p}\), so ergiebt sich \(\lambda\mathfrak{a}=\lambda\mathfrak{p}\mathfrak{q}\), also \(\mathfrak{a}=\mathfrak{p}\mathfrak{q}\). Genügt nun das Ideal \(\mathfrak{r}\) ebenfalls der Bedingung \(\mathfrak{p}\mathfrak{r}=\mathfrak{a}\), so ist \(\mathfrak{p}\mathfrak{r}=\mathfrak{p}\mathfrak{q}\); durch Multiplication mit \(\mathfrak{d}\) folgt hieraus \(\lambda\mathfrak{r}=\lambda\mathfrak{q}\), also ist \(\mathfrak{r}=\mathfrak{q}\) (§. 165). Man kann ferner (nach \Go{de-V79-s171}{§. 171}, 12.) die Zahl \(\nu\) so wählen, dass \(\mathfrak{p}\nu\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{a}\) und \(\mathfrak{o}\nu\) wird; da nun \(\mathfrak{p}\nu\) durch \(\mathfrak{a}\), also durch \(\mathfrak{p}\mathfrak{q}\) theilbar ist, so ergiebt sich (nach \Go{de-V79-s170}{§. 170}, 1.) durch Multiplication mit \(\mathfrak{d}\), dass \(\lambda\nu\) durch \(\lambda\mathfrak{q}\), also die Zahl \(\nu\) durch \(\mathfrak{q}\) theilbar ist; aber \(\nu\) ist gewiss nicht theilbar durch \(\mathfrak{a}\), weil sonst \(\mathfrak{o}\nu\), und nicht \(\mathfrak{p}\nu\), das kleinste gemeinschaftliche Vielfache von \(\mathfrak{a}\) und \(\mathfrak{o}\nu\) wäre. Da also \(\nu\) theilbar durch \(\mathfrak{q}\), aber nicht theilbar durch \(\mathfrak{a}\) ist, so ist das Ideal \(\mathfrak{q}\), welches offenbar in \(\mathfrak{a}\) aufgeht, \emph{verschieden} von \(\mathfrak{a}\), also ein echter Theiler von \(\mathfrak{a}\), was zu beweisen war.

4. Jedes von \(\mathfrak{o}\) verschiedene Ideal \(\mathfrak{a}\) ist entweder ein Primideal, oder es lässt sich, und zwar nur auf eine einzige Weise, als Product von lauter Primidealen darstellen.

Da \(\mathfrak{a}\) von \(\mathfrak{o}\) verschieden ist, so giebt es (nach \Go{de-V79-s171}{§. 171}, 6.) ein in \(\mathfrak{a}\) aufgehendes Primideal \(\mathfrak{p}_1\), und folglich kann man (nach 3.) \(\mathfrak{a}=\mathfrak{p}_1\mathfrak{a}_1\) setzen, wo \(N(\mathfrak{a}_1)<N(\mathfrak{a})\) ist. Wenn \(N(\mathfrak{a}_1)=1\), also \(\mathfrak{a}_1=\mathfrak{o}\) ist, so ergiebt sich \(\mathfrak{a}=\mathfrak{p}_1\); ist aber \(N(\mathfrak{a}_1)>1\), also \(\mathfrak{a}_1\) von \(\mathfrak{o}\) verschieden, so kann man wieder \(\mathfrak{a}_1=\mathfrak{p}_2\mathfrak{a}_2\) setzen, wo \(\mathfrak{p}_2\) ein Primideal, und \(N(\mathfrak{a}_2)<N(\mathfrak{a}_1)\) ist. Wenn \(N(\mathfrak{a}_2)>1\) ist, so kann man in derselben Weise fortfahren, bis unter den Idealen \(\mathfrak{a}_1\), \(\mathfrak{a}_2\ldots\) das Ideal \(\mathfrak{o}=\mathfrak{a}_r\) auftritt, was nach einer endlichen Anzahl von Zerlegungen geschehen muss, weil die Normen dieser Ideale immer kleiner werden. Auf diese Weise erhält man
\[\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_r,\]
wo \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_r\) sämmtlich Primideale sind. Ist nun zugleich
\[\mathfrak{a}=\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_s,\]
wo \(\mathfrak{q}_1\), \(\mathfrak{q}_2\ldots\mathfrak{q}_s\) ebenfalls Primideale bedeuten, so geht \(\mathfrak{q}_1\) in \(\mathfrak{a}\), also in dem Producte der \(r\) Ideale \(\mathfrak{p}\), und folglich (nach \Go{de-V79-s171}{§. 171}, 9.) auch in einem der Factoren \(\mathfrak{p}\), z. B. in \(\mathfrak{p}_1\) auf; da aber \(\mathfrak{p}_1\) als Primideal keinen anderen Theiler, als \(\mathfrak{o}\) und \(\mathfrak{p}_1\) besitzt, so muss \(\mathfrak{q}_1=\mathfrak{p}_1\) sein. Es ist daher
\NFolio{V79}{527}\[\mathfrak{p}_1(\mathfrak{p}_2\ldots\mathfrak{p}_r)=\mathfrak{p}_1(\mathfrak{q}_2\ldots\mathfrak{q}_s),\]
und hieraus folgt (nach 3.)
\[\mathfrak{p}_2\ldots\mathfrak{p}_r=\mathfrak{q}_2\ldots\mathfrak{q}_s.\]
Offenbar kann man in derselben Weise fortfahren (vergl. §. 8), und man gelangt so zu dem Resultate, dass jedes Primideal, welches in dem einen Producte einmal oder öfter als Factor auftritt, genau ebenso oft in dem anderen Producte als Factor auftreten muss.

5. Jedes Ideal \(\mathfrak{a}\) kann durch Multiplication mit einem passend gewählten Ideal \(\mathfrak{m}\) in ein Hauptideal \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\) verwandelt werden.

Denn man setze \(\mathfrak{a}\) (nach 4.) in die Form \(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_r\), so lassen sich die Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_r\) (nach 2.) durch Multiplication in Hauptideale \(\mathfrak{p}_1\mathfrak{d}_1=\mathfrak{o}\lambda_1\), \(\mathfrak{p}_2\mathfrak{d}_2=\mathfrak{o}\lambda_2\ldots\mathfrak{p}_r\mathfrak{d}_r=\mathfrak{o}\lambda_r\) verwandeln; setzt man nun \(\mathfrak{d}_1\mathfrak{d}_2\ldots\mathfrak{d}_r=\mathfrak{m}\), \(\lambda_1\lambda_2\ldots\lambda_r=\mu\), so wird \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\), was zu beweisen war.

6. Ist das Ideal \(\mathfrak{c}\) theilbar durch das Ideal \(\mathfrak{a}\), so giebt es ein und nur ein Ideal \(\mathfrak{b}\), welches der Bedingung \(\mathfrak{a}\mathfrak{b}=\mathfrak{c}\) genügt. --- Ist \(\mathfrak{a}\mathfrak{b}\) theilbar durch \(\mathfrak{a}\mathfrak{b}'\), so ist \(\mathfrak{b}\) theilbar durch \(\mathfrak{b}'\), und aus \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{b}'\) folgt \(\mathfrak{b}=\mathfrak{b}'\).

Denn wenn \(\mathfrak{c}\) durch \(\mathfrak{a}\) theilbar, und \(\mathfrak{m}\) ein beliebiges Ideal ist, so ist (nach \Go{de-V79-s170}{§. 170}, 1.) \(\mathfrak{c}\mathfrak{m}\) theilbar durch \(\mathfrak{a}\mathfrak{m}\); wählt man daher (nach 5.) das Ideal \(\mathfrak{m}\) so, dass \(\mathfrak{a}\mathfrak{m}\) ein Hauptideal \(\mathfrak{o}\mu\) wird, so ist (nach §. 168) \(\mathfrak{c}\mathfrak{m}=\mathfrak{b}\mu\), wo \(\mathfrak{b}\) ein bestimmtes Ideal bedeutet; hieraus folgt, wenn man mit \(\mathfrak{a}\) multiplicirt, \(\mathfrak{c}\mu=\mathfrak{a}\mathfrak{b}\mu\), also \(\mathfrak{c}=\mathfrak{a}\mathfrak{b}\). --- Sind ferner \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{b}'\) beliebige Ideale, und nehmen wir an, es sei \(\mathfrak{a}\mathfrak{b}\) theilbar durch \(\mathfrak{a}\mathfrak{b}'\), so folgt durch Multiplication mit \(\mathfrak{m}\), dass \(\mathfrak{b}\mu\) durch \(\mathfrak{b}'\mu\), also \(\mathfrak{b}\) durch \(\mathfrak{b}'\) theilbar ist. Und wenn \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{b}'\) ist, so muss jedes der Ideale \(\mathfrak{b}\), \(\mathfrak{b}'\) durch das andere theilbar, folglich \(\mathfrak{b}=\mathfrak{b}'\) sein, was zu beweisen war.

7. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) beliebige Ideale, so ist \(N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\), und folglich \((\mathfrak{a},\mathfrak{a}\mathfrak{b})=N(\mathfrak{b})\).

Wir betrachten zunächst ein Product \(\mathfrak{a}=\mathfrak{p}\mathfrak{q}\), dessen einer Factor \(\mathfrak{p}\) ein Primideal ist. Dann ist der andere Factor \(\mathfrak{q}\) ein \emph{echter} Theiler von \(\mathfrak{a}\), weil sonst \(\mathfrak{q}=\mathfrak{a}\), und folglich (nach 6.) \(\mathfrak{p}=\mathfrak{o}\) wäre, und es giebt daher in \(\mathfrak{q}\) eine durch \(\mathfrak{a}\) nicht theilbare Zahl \(\eta\); bezeichnen wir nun (wie in §. 169, 4.) mit \(\mathfrak{a}'\eta\) das kleinste gemeinschaftliche Vielfache, mit \(\mathfrak{d}\) den grössten gemeinschaftlichen Theiler der beiden Ideale \(\mathfrak{a}\) und \(\mathfrak{o}\eta\), so ist \(N(\mathfrak{a})=N(\mathfrak{a}')N(\mathfrak{d})\), und hieraus folgt
\[N(\mathfrak{p}\mathfrak{q})=N(\mathfrak{p})N(\mathfrak{q}),\] \NFolio{V79}{528}weil, wie wir sogleich zeigen wollen, \(\mathfrak{a}'=\mathfrak{p}\) und \(\mathfrak{d}=\mathfrak{q}\) ist. In der That, da \(\eta\) durch \(\mathfrak{q}\), also \(\mathfrak{p}\eta\) (nach \Go{de-V79-s170}{§. 170}, 1.) durch \(\mathfrak{p}\mathfrak{q}\) theilbar ist, so ist \(\mathfrak{p}\eta\) ein gemeinschaftliches Vielfaches von \(\mathfrak{a}\) und \(\mathfrak{o}\eta\), mithin theilbar durch \(\mathfrak{a}'\eta\), woraus folgt, dass \(\mathfrak{a}'\) in \(\mathfrak{p}\) aufgehen, also \(=\mathfrak{o}\) oder \(=\mathfrak{p}\) sein muss; das Erstere ist aber unmöglich, weil \(\mathfrak{o}\eta\) nicht durch \(\mathfrak{a}\) theilbar ist; also ist \(\mathfrak{a}'=\mathfrak{p}\). Da ferner \(\mathfrak{q}\) ein gemeinschaftlicher Theiler von \(\mathfrak{a}\) und \(\mathfrak{o}\eta\) ist und folglich in \(\mathfrak{d}\) aufgeht, so kann man (nach 6.) \(\mathfrak{d}=\mathfrak{e}\mathfrak{q}\) setzen, und da dieses Ideal \(\mathfrak{d}\) in \(\mathfrak{a}=\mathfrak{p}\mathfrak{q}\) aufgeht, so muss (nach 6.) das Ideal \(\mathfrak{e}\) in \(\mathfrak{p}\) aufgehen, also \(=\mathfrak{o}\) oder \(=\mathfrak{p}\) sein, woraus entsprechend \(\mathfrak{d}=\mathfrak{q}\), oder \(\mathfrak{d}=\mathfrak{p}\mathfrak{q}=\mathfrak{a}\) folgt; das Letztere ist aber unmöglich, weil \(\eta\) nicht durch \(\mathfrak{a}\) theilbar ist; also ist \(\mathfrak{d}=\mathfrak{q}\), wie behauptet war. Nachdem hiermit unser Satz für den Fall bewiesen ist, dass einer der Factoren ein Primideal ist, ergiebt sich seine Allgemeingültigkeit leicht wie folgt. Da (nach 4.) jedes von \(\mathfrak{o}\) verschiedene Ideal
\[\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_r\]
gesetzt werden darf, wo \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_r\) Primideale bedeuten, so folgt aus dem eben Bewiesenen, dass
\[N(\mathfrak{a})=N(\mathfrak{p}_1)N(\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_r)=N(\mathfrak{p}_1)N(\mathfrak{p}_2)N(\mathfrak{p}_3\ldots\mathfrak{p}_r),\]
also
\[N(\mathfrak{a})=N(\mathfrak{p}_1)N(\mathfrak{p}_2)N(\mathfrak{p}_3)\ldots N(\mathfrak{p}_r)\]
ist. Setzt man nun, wenn \(\mathfrak{b}\) ein zweites Ideal ist,
\[\mathfrak{b}=\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_s,\]
so folgt ebenso
\[N(\mathfrak{b})=N(\mathfrak{q}_1)N(\mathfrak{q}_2)\ldots N(\mathfrak{q}_s);\]
zugleich ist aber
\[\mathfrak{a}\mathfrak{b}=\mathfrak{p}_1\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_r\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_s,\]
also
\[N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{p}_1)N(\mathfrak{p}_2)\ldots N(\mathfrak{p}_r)N(\mathfrak{q}_1)\ldots N(\mathfrak{q}_s),\]
mithin wirklich \(N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\), was zu beweisen war.

8. Ein Ideal \(\mathfrak{a}\) (oder eine Zahl \(\alpha\)) ist stets und nur dann durch ein Ideal \(\mathfrak{d}\) (oder eine Zahl \(\delta\)) theilbar, wenn alle in \(\mathfrak{d}\) (oder \(\delta\)) aufgehenden Potenzen von Primidealen auch in \(\mathfrak{a}\) (oder \(\alpha\)) aufgehen.

Denn wenn \(\mathfrak{p}\) ein Primideal ist, und \(\mathfrak{p}^m\) in einem Ideale \(\mathfrak{d}\) aufgeht, so ist (nach 6.) \(\mathfrak{d}=\mathfrak{e}\mathfrak{p}^m\), und wenn man das Ideal \(\mathfrak{e}\) (nach 4.) in seine Primfactoren zerlegt, so ist auch \(\mathfrak{d}\) als Product von lauter \NFolio{V79}{529}Primidealen dargestellt, unter denen folglich der Factor \(\mathfrak{p}\) mindestens \(m\)mal vorkommt; umgekehrt, wenn in der Zerlegung von \(\mathfrak{d}\) in Primfactoren das Primideal \(\mathfrak{p}\) mindestens \(m\)mal als Factor auftritt, so ist \(\mathfrak{d}\) offenbar durch \(\mathfrak{p}^m\) theilbar. Wenn daher gesagt wird, dass alle in \(\mathfrak{d}\) aufgehenden Potenzen von Primidealen auch in einem Ideale \(\mathfrak{a}\) aufgehen, so heisst dies nichts Anderes, als dass alle in der Zerlegung von \(\mathfrak{d}\) auftretenden Primfactoren auch sämmtlich mindestens ebenso oft in der Zerlegung von \(\mathfrak{a}\) als Factoren auftreten; unter den Factoren von \(\mathfrak{a}\) finden sich daher zunächst alle Factoren von \(\mathfrak{d}\), und wenn man das Product der übrigen Factoren von \(\mathfrak{a}\) mit \(\mathfrak{r}\) bezeichnet, so ist \(\mathfrak{a}=\mathfrak{r}\mathfrak{d}\), und folglich ist \(\mathfrak{a}\) theilbar durch \(\mathfrak{d}\). Dass aber umgekehrt, wenn \(\mathfrak{d}\) ein Theiler von \(\mathfrak{a}\) ist, alle in \(\mathfrak{d}\) aufgehenden Potenzen von Primidealen auch in \(\mathfrak{a}\) aufgehen, versteht sich von selbst.

Nachdem unser Satz bewiesen ist, bemerken wir noch Folgendes. Vereinigt man alle unter einander gleichen Primfactoren eines Ideals \(\mathfrak{a}\) zu einer Potenz, so erhält man
\[\mathfrak{a}=\mathfrak{p}^a\mathfrak{q}^b\mathfrak{r}^c\ldots,\]
wo \(\mathfrak{p}\), \(\mathfrak{q}\), \(\mathfrak{r}\ldots\) lauter von einander \emph{verschiedene} Primideale bedeuten, und nach dem eben bewiesenen Satze sind die sämmtlichen Theiler von \(\mathfrak{a}\) in der Form
\[\mathfrak{d}=\mathfrak{p}^{a'}\mathfrak{q}^{b'}\mathfrak{r}^{c'}\ldots\]
enthalten, wo die Exponenten \(a'\), \(b'\), \(c'\ldots\) den Bedingungen
\[0\leqq a'\leqq a,\quad 0\leqq b'\leqq b,\quad 0\leqq c'\leqq c\ldots\]
genügen; da je zwei verschiedenen Combinationen von Exponenten \(a'\), \(b'\), \(c'\ldots\) (nach 4.) zwei verschiedene Ideale \(\mathfrak{d}\) entsprechen, so ist die Anzahl aller verschiedenen Theiler
\[=(a+1)(b+1)(c+1)\ldots\]

9. Ist \(\mathfrak{m}\) das kleinste gemeinschaftliche Vielfache, und \(\mathfrak{d}\) der grösste gemeinschaftliche Theiler der beiden Ideale \(\mathfrak{a}\), \(\mathfrak{b}\), so ist
\[\begin{gathered}\mathfrak{a}=\mathfrak{d}\mathfrak{a}',\quad \mathfrak{b}=\mathfrak{d}\mathfrak{b}',\quad \mathfrak{m}\mathfrak{d}=\mathfrak{a}\mathfrak{b},\\\mathfrak{m}=\mathfrak{d}\mathfrak{a}'\mathfrak{b}'=\mathfrak{a}\mathfrak{b}'=\mathfrak{b}\mathfrak{a}',\end{gathered}\]
wo \(\mathfrak{a}'\), \(\mathfrak{b}'\) relative Primideale bedeuten. Ist ferner \(\mathfrak{b}\mathfrak{c}\) theilbar durch \(\mathfrak{a}\), so ist \(\mathfrak{c}\) theilbar durch \(\mathfrak{a}'\).

Denn weil \(\mathfrak{a}\) und \(\mathfrak{b}\) durch \(\mathfrak{d}\) theilbar sind, so kann man (nach 6.) \(\mathfrak{a}=\mathfrak{d}\mathfrak{a}'\), \(\mathfrak{b}=\mathfrak{d}\mathfrak{b}'\) setzen; bedeutet nun \(\mathfrak{d}'\) den grössten gemeinschaftlichen Theiler der Ideale \(\mathfrak{a}'\), \(\mathfrak{b}'\), so ist (nach \Go{de-V79-s170}{§. 170}, 1.) das Product \(\mathfrak{d}\mathfrak{d}'\) ein gemeinschaftlicher Theiler von \(\mathfrak{a}\), \(\mathfrak{b}\), also auch ein Theiler von \(\mathfrak{d}\), woraus (nach 6.) \(\mathfrak{d}'=\mathfrak{o}\) folgt; mithin sind \(\mathfrak{a}'\), \(\mathfrak{b}'\) relative \NFolio{V79}{530}Primideale. Ist nun \(\mathfrak{b}\mathfrak{c}\) theilbar durch \(\mathfrak{a}\), also \(\mathfrak{d}\mathfrak{b}'\mathfrak{c}\) theilbar durch \(\mathfrak{d}\mathfrak{a}'\), so muss (nach 6.) \(\mathfrak{a}'\) in \(\mathfrak{b}'\mathfrak{c}\), mithin (nach \Go{de-V79-s171}{§. 171}, 5.) auch in \(\mathfrak{c}\) aufgehen. Hieraus folgen sofort die Behauptungen über \(\mathfrak{m}\); da nämlich \(\mathfrak{m}\) theilbar durch \(\mathfrak{b}\), also (nach 6.) von der Form \(\mathfrak{b}\mathfrak{c}\), zugleich aber auch theilbar durch \(\mathfrak{a}\) ist, so ist \(\mathfrak{c}\) theilbar durch \(\mathfrak{a}'\), also \(\mathfrak{m}\) theilbar durch \(\mathfrak{b}\mathfrak{a}'\) (nach \Go{de-V79-s170}{§. 170}, 1.); da aber umgekehrt dieses letztere Ideal \(\mathfrak{b}\mathfrak{a}'=\mathfrak{d}\mathfrak{a}'\mathfrak{b}'=\mathfrak{a}\mathfrak{b}'\) ein gemeinschaftliches Vielfaches von \(\mathfrak{a}\), \(\mathfrak{b}\) ist, so muss es durch \(\mathfrak{m}\) theilbar und folglich \(=\mathfrak{m}\) sein, was zu beweisen war.

\selectlanguage{german}\frenchspacing
\UnitStart{K79}{1}{about 1879. Ein gestrichener Beweis}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} III (Braunschweig: Vieweg, 1932), pp.~303–304}
\ChapTitle{\Ours{Ein Satz mit Beweis, für die dritte Auflage bestimmt}}
\NFolio{K79}{303}13. Jedes von \(\mathfrak{o}\) verschiedene Ideal \(\mathfrak{a}\) ist entweder einartiges Ideal, oder es läßt sich, und zwar nur auf eine einzige Weise, als ein Produkt von lauter einartigen Idealen darstellen, die zugleich relative Primideale sind.

Es sei \(\mathfrak{p}\) ein in \(\mathfrak{a}\) aufgehendes Primideal, und \(\mathfrak{p}'\) das kleinste gemeinschaftliche Vielfache aller in \(\mathfrak{a}\) aufgehenden, durch \(\mathfrak{p}\) teilbaren einartigen Ideale \(\mathfrak{e}\), zu denen auch \(\mathfrak{p}\) gehört, so ist \(\mathfrak{p}'\) offenbar selbst eins der Ideale \(\mathfrak{e}\); denn \(\mathfrak{p}'\) geht in \(\mathfrak{a}\) auf, weil \(\mathfrak{a}\) ein gemeinschaftliches Vielfaches dieser Ideale \(\mathfrak{e}\) ist, und \(\mathfrak{p}'\) ist nur durch das einzige Primideal \(\mathfrak{p}\) teilbar, weil selbst das durch \(\mathfrak{p}'\) teilbare Produkt aller Ideale \(\mathfrak{e}\) (nach 9.) durch kein von \(\mathfrak{p}\) verschiedenes Primideal teilbar sein kann. Es sei ferner \(\mathfrak{d}\) das kleinste gemeinschaftliche Vielfache aller derjenigen \NFolio{K79}{304}in \(\mathfrak{a}\) aufgehenden Ideale \(\mathfrak{q}\), welche, wie z. B. \(\mathfrak{o}\), \Sp{nicht} durch \(\mathfrak{p}\) teilbar sind, so ergibt sich auf dieselbe Weise, daß \(\mathfrak{d}\) selbst eins dieser Ideale \(\mathfrak{q}\) ist. Offenbar sind \(\mathfrak{p}'\) und \(\mathfrak{d}\) relative Primideale. Wir wollen uns nun begnügen, zu beweisen, daß \(\mathfrak{a}=\mathfrak{p}'\mathfrak{d}\) ist, weil der Leser hieraus alles Übrige mit Hilfe der früheren Sätze leicht ableiten wird. Man wähle nach Belieben eine durch \(\mathfrak{d}\), aber nicht durch \(\mathfrak{p}\) teilbare Zahl \(\eta\) (was möglich ist, weil \(\mathfrak{d}\) nicht durch \(\mathfrak{p}\) teilbar ist), so wird \(\mathfrak{d}\) immer der größte gemeinschaftliche Teiler von \(\mathfrak{a}\) und \(\mathfrak{o}\eta\) sein; denn jeder gemeinschaftliche Teiler dieser Ideale ist offenbar eins der Ideale \(\mathfrak{q}\), mithin ein Teiler von \(\mathfrak{d}\), und außerdem ist \(\mathfrak{d}\) selbst ein solcher gemeinschaftlicher Teiler. Es sei nun \(\mathfrak{r}\eta\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{a}\) und \(\mathfrak{o}\eta\), so ist \(\mathfrak{r}\) ein Teiler von \(\mathfrak{a}\) und (nach § 169, 4.)
\[N(\mathfrak{a})=N(\mathfrak{r})\cdot N(\mathfrak{d}).\]
Die Zahl \(\eta^2\) ist ebenfalls, wie \(\eta\), durch \(\mathfrak{d}\), aber nicht durch \(\mathfrak{p}\) teilbar, mithin haben die beiden Ideale \(\mathfrak{a}\), \(\mathfrak{o}\eta^2\) denselben größten gemeinschaftlichen Teiler \(\mathfrak{d}\) wie die Ideale \(\mathfrak{a}\), \(\mathfrak{o}\eta\); hieraus folgt (nach § 168, 4.), daß \(\mathfrak{r}\eta^2\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{a}\), \(\mathfrak{o}\eta^2\), mithin \(\mathfrak{r}\eta\) dasjenige der Ideale \(\mathfrak{r}\), \(\mathfrak{o}\eta\) ist; bedeutet aber \(\mathfrak{d}'\) den größten gemeinschaftlichen Teiler dieser beiden Ideale, so ist (nach § 169, 4.) \(N(\mathfrak{r})=N(\mathfrak{r})N(\mathfrak{d}')\), also \(N(\mathfrak{d}')=1\), \(\mathfrak{d}'=\mathfrak{o}\). Es ist daher \(\mathfrak{r}\) relatives Primideal zu dem Hauptideal \(\mathfrak{o}\eta\) und folglich auch zu dessen Teiler \(\mathfrak{d}\); mithin ist \(\mathfrak{r}\mathfrak{d}\) (nach 3.) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{r}\) und \(\mathfrak{d}\), und \(N(\mathfrak{r}\mathfrak{d})=N(\mathfrak{r})\cdot N(\mathfrak{d})\), also \(N(\mathfrak{r}\mathfrak{d})=N(\mathfrak{a})\); da aber \(\mathfrak{a}\) ein gemeinschaftliches Vielfaches von \(\mathfrak{r}\) und \(\mathfrak{d}\), mithin durch \(\mathfrak{r}\mathfrak{d}\) teilbar ist, so folgt aus der Gleichheit der Normen (nach § 169, 5.), daß
\[\mathfrak{a}=\mathfrak{r}\mathfrak{d}\]
ist. Wir haben nun noch zu zeigen, daß \(\mathfrak{r}=\mathfrak{p}'\) ist; zunächst leuchtet ein, daß das Ideal \(\mathfrak{p}'\), weil es in \(\mathfrak{r}\mathfrak{d}\) aufgeht, zugleich aber relatives Primideal zu \(\mathfrak{d}\) ist, in \(\mathfrak{r}\) aufgehen muß; wäre ferner \(\mathfrak{r}\) durch ein von \(\mathfrak{p}\) verschiedenes Primideal teilbar, so müßte letzteres auch in \(\mathfrak{a}\) aufgehen, es wäre folglich eins der Ideale \(\mathfrak{q}\) und ginge folglich in \(\mathfrak{d}\) auf, was nicht möglich ist, weil \(\mathfrak{r}\) und \(\mathfrak{d}\) relative Primideale sind; hieraus folgt offenbar, daß \(\mathfrak{r}\) eins der Ideale \(\mathfrak{e}\) ist und daher in \(\mathfrak{p}'\) aufgeht. Also ist \(\mathfrak{r}=\mathfrak{p}'\), was wir zeigen wollten.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{H80}{1}{1880b. Nombres complexes idéaux}{1}
\Source{\emph{Comptes rendus hebdomadaires des séances de l'Académie des sciences} 90 (1880), pp.~1205–1207}
\NFolio{H80}{1205}\ChapTitle{ANALYSE MATHÉMATIQUE. --- \emph{Sur la théorie des nombres complexes idéaux}. Note de M. \textbf{R. \Name{Dedekind}}. (Extrait d'une Lettre adressée à M. Hermite.)}
« Je prends la liberté de vous communiquer la remarque suivante sur les théorèmes signalés par M. Sylvester dans les \emph{Comptes rendus} des 16 et 23 février, lesquels se rapportent à quelques congruences ressortant de la théorie de la division du cercle. Comme toute la théorie des congruences est entièrement contenue dans celle des \emph{idéaux}, les théorèmes de M. Sylvester ne sont que des conséquences très spéciales d'un seul théorème, par lequel sont définis tous les idéaux qui se rencontrent dans la théorie des nombres, composés rationnellement de racines de l'unité. Ce théorème, comme je l'ai déjà fait remarquer dans le \Go{de-F76-s27}{§ 27} de mon Mémoire \emph{Sur la théorie des nombres entiers algébriques} (Paris, 1877, p. 109), se déduit facilement des résultats obtenus par M. Kummer, à l'aide de certains principes généraux dont l'exposition complète dépasserait les bornes de cette Communication; pour le moment, il suffira d'énoncer le théorème en question.

» Soit \(\theta\) une racine primitive de l'équation \(\theta^m=1\); l'ensemble \(K_m\) de tous les nombres \(\eta=F(\theta)\) qui se déduisent de \(\theta\) par les opérations rationnelles de l'Arithmétique constitue ce que j'appelle un \emph{corps} de nombres; la théorie des idéaux de ce corps cyclotomique \(K_m\), dont le \emph{degré} est égal à \(\varphi(m)\), a été établie par M. Kummer (\emph{Mémoires de l'Académie de Berlin}, 1856). Prenons maintenant un nombre déterminé \(\eta=F(\theta)\), et cherchons le degré \(n\) de l'équation irréductible \(\psi(\eta)=0\), dont \(\eta\) est la racine; pour cela, il faut considérer le système de tous les nombres entiers rationnels qui sont premiers avec \(m\) et incongrus suivant \(m\); parmi ces nombres, dont le nombre est égal à \(\varphi(m)\), il y a un système \((h)\), comprenant tous les exposants \(h\), qui satisfont à la condition \(F(\theta^h)=F(\theta)\) et qui forment un \emph{groupe}, c'est-à-dire que le produit de deux quelconques d'entre eux se trouve dans le même système \((h)\); le nombre de ces exposants \(h\) est \(\frac{\varphi(m)}{n}\).

\NFolio{H80}{1206}» L'ensemble de tous les nombres \(\omega=f(\eta)\), composés rationnellement de \(\eta\), constitue un corps cyclotomique \(\Omega\) de degré \(n\), lequel est un \emph{diviseur} du corps \(K_m\). Réciproquement, si \(\Omega\) est un corps dont tous les nombres sont contenus dans le corps \(K_m\), il existe toujours des nombres \(\eta\) qui engendrent le corps \(\Omega\) de la manière indiquée ci-dessus. Le corps \(\Omega\) est complètement déterminé par le groupe \((h)\), et à chaque groupe \((h)\) correspond un corps \(\Omega\).

» Après avoir rappelé ces principes bien connus de la théorie de la division du cercle, je vais maintenant proposer le théorème général sur les idéaux d'un tel corps cyclotomique \(\Omega\). En me servant des notations dont j'ai fait usage dans le Mémoire cité plus haut, je désigne par \(\mathfrak{o}\) l'idéal principal consistant en tous les nombres \emph{entiers} contenus dans le corps \(\Omega\). Soit \(p\) un nombre premier quelconque (rationnel, positif); on peut poser \(m=m'p'\), où \(p'\) désigne la plus haute puissance de \(p\), laquelle divise le nombre \(m\); soit en outre \(\frac{\varphi(p')}{g}\) le nombre de tous ceux, parmi les nombres \(h\) contenus dans le groupe \((h)\), qui sont égaux à \(1\Mod{m'}\), et soit \(f\) le plus petit exposant positif qui satisfasse à la condition que \(p^f\) soit congru, suivant le module \(m'\), à l'un des nombres \(h\) du groupe \((h)\); alors le degré \(n\) du corps \(\Omega\) sera divisible par le produit \(fg\), et, si l'on pose \(n=efg\), on aura la décomposition
\[\mathfrak{o}p=(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e)^g,\]
où les \(e\) idéaux premiers \(\mathfrak{p}\) sont différents entre eux; le \emph{degré} de ces idéaux est égal à \(f\), c'est-à-dire que leur \emph{norme} est donnée par l'équation
\[N(\mathfrak{p})=p^f.\]

» Ce théorème général revient à celui de M. Kummer pour le cas \(n=\varphi(m)\).

» Dans un Mémoire sur la dépendance entre la théorie des congruences et celle des idéaux (Göttingue, 1878), j'ai démontré que les équations irréductibles de degré \(n\) auxquelles satisfont les nombres entiers d'un corps quelconque \(\Omega\) de degré \(n\), prises par rapport à un module premier \(p\), se résolvent en facteurs irréductibles, dont les degrés coïncident, en général, avec les degrés des idéaux premiers \(\mathfrak{p}\) qui divisent le nombre \(p\). Par suite, la condition pour que ces congruences aient des racines \emph{commensurables} consiste dans l'existence d'un tel idéal \(\mathfrak{p}\) dont le degré soit égal à 1. En faisant l'application de ce fait à notre exemple, où il \NFolio{H80}{1207}s'agit des équations \(\psi(\eta)=0\) de la division du cercle, on voit bien que les racines \(x\) de la congruence cyclotomique \(\psi(x)\equiv 0\Mod{p}\) ne seront commensurables que dans le cas \(f=1\), c'est-à-dire dans le cas que \(p\) soit congru, suivant le module \(m'\), à l'un des nombres \(h\) du groupe \((h)\). Pour descendre finalement de la théorie générale aux théorèmes de M. Sylvester, il suffit d'observer que le corps \(\Omega\) du degré \(\frac{1}{2}\varphi(m)\), qui provient du nombre \(\eta=\theta+\theta^{-1}\), correspond au groupe \((h)\) des deux nombres \(h\equiv\pm 1\Mod{m}\). »

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{S80}{1}{1880c. Réponse à Sylvester}{1}
\Source{\emph{Comptes rendus hebdomadaires des séances de l'Académie des sciences} 91 (1880), pp.~154–156}
\NFolio{S80}{154}\ChapTitle{ANALYSE MATHÉMATIQUE. --- \emph{Réponse à une remarque de M.} Sylvester \emph{concernant les Leçons sur la théorie des nombres de Dirichlet;} par M. \textbf{R. \Name{Dedekind}.}}
» Dans le § 47 de la \emph{Zahlentheorie} de Dirichlet (\(3^{\text{e}}\) éd., p. 110), où il s'agit de l'algorithme connu qui sert à déterminer la valeur du symbole \(\left(\frac{b}{a}\right)\), on rencontre cette phrase: « Es zeigt sich nun, dass die damals nothwendige Zerlegung in Primzahlfactoren (abgeschen\Sic{d090} von dem Factor \(z\)\Sic{d091}) ganz überflüssig geworden ». Ce passage a donné lieu à la remarque \NFolio{S80}{155}suivante de M. Sylvester (\emph{Comptes rendus} du 10 mai 1880, p. 1105): « Ce qui précède ici rend évident (il me semble) que cette exclusion du nombre \(z\)\Sic{d092} (due probablement à quelque mésintelligence de la part des auditeurs de Dirichlet) est elle-même (\emph{überflüssig}) superflue. » Je me permets de répondre à M. Sylvester que sa remarque, dont je n'ai eu connaissance qu'aujourd'hui, 11 juillet 1880, repose sur un malentendu de sa part, en ce qu'il prend pour synonymes les deux mots \emph{superflu} et \emph{inévitable\Sic{d094}}. En désignant comme superflue une opération, on veut bien dire qu'elle est aussi évitable; mais la réciproque n'est pas juste; une opération évitable peut en même temps être très-utile, et dans ce cas elle n'est pas du tout superflue. Comme M. Sylvester l'a remarqué dans une Note antérieure (\emph{Comptes rendus} du 3 mai 1880, p. 1054), il est évident qu'on peut toujours former une chaîne réductive impaire dont les deux premiers termes sont des nombres impairs donnés. Je me permets d'ajouter que certainement cette évidence n'a pu échapper à personne et que l'algorithme de M. Sylvester coïncide à peu près avec celui que Eisenstein a publié il y a trente-six ans (\emph{Journal de Crelle}, t. 27, p. 317); mais, en excluant les restes pairs et en évitant ainsi la décomposition relative au nombre \(2\), on est amené très souvent à une chaîne réductive beaucoup plus longue; sans aucun doute, l'illustre géomètre anglais se serait aperçu de cette circonstance s'il avait voulu traiter, non seulement le deuxième et le troisième, mais aussi le premier des exemples proposés à l'endroit cité de la \emph{Zahlentheorie} (p. 110). En effet, pour calculer d'après la méthode des restes impairs la valeur du symbole \(\left(\frac{365}{1847}\right)\), il faut former la chaîne réductive contenant les 21 nombres suivants:
\[\begin{array}{rrrrrrr}1847,&365,&-343,&-321,&299,&277,&-255,\\ -233,&211,&189,&-167,&-145,&123,&101,\\ -79,&-51,&35,&13,&9,&-5,&-1,\end{array}\text{\Sic{d093}}\]
tandis que, dans la méthode des plus petits restes, il suffit de former seulement les deux chaînes
\[1847,\quad 365,\quad 22\text{ et }365,\quad 11,\quad 2.\]

» Je suis persuadé que tout calculateur préférera la dernière méthode, et j'en conclus que la conservation des restes pairs et de la décomposition relative au nombre \(2\), bien qu'elle soit évitable, n'est pas du tout superflue, \NFolio{S80}{156}comme le veut M. Sylvester. Je laisse donc au lecteur le soin de juger de quel côté se trouve la mésintelligence; sans doute, j'aurais pu éviter d'entrer dans cette discussion, provoquée par M. Sylvester, mais j'espère que ma réponse ne sera pas tout à fait superflue. »

\selectlanguage{german}\frenchspacing
\UnitStart{W82}{1}{1882a. Algebraische Functionen}{1}
\Source{With Heinrich Weber. \emph{Journal für die reine und angewandte Mathematik} 92 (1882), pp.~181–290}
\NFolio{W82}{181}\ChapTitle{Theorie der algebraischen Functionen einer Veränderlichen.}
\Center{(Von den Herren \Name{R. Dedekind} in Braunschweig und \Name{H. Weber} in Königsberg.)}
\Head{\SecMark{W82-h921}{Einleitung}Einleitung.}
Die im Nachstehenden mitgetheilten Untersuchungen verfolgen den Zweck, die Theorie der algebraischen Functionen einer Veränderlichen, welche eines der Hauptergebnisse der \Name{Riemann}schen Schöpfung ist, von einem einfachen und zugleich strengen und völlig allgemeinen Gesichtspunkt aus zu begründen. Bei den bisherigen Untersuchungen über diesen Gegenstand werden in der Regel gewisse beschränkende Voraussetzungen über die Singularitäten der betrachteten Functionen gemacht, und die sogenannten Ausnahmefälle entweder als Grenzfälle beiläufig erwähnt oder auch ganz bei Seite gesetzt. Ebenso werden gewisse Grundsätze über die Stetigkeit und Entwickelbarkeit zugelassen, deren Evidenz sich auf geometrische Anschauung verschiedener Art stützt. Eine sichere Basis für die Grundvorstellungen sowie für eine allgemeine und ausnahmslose Behandlung der Theorie lässt sich gewinnen, wenn man von einer Verallgemeinerung der Theorie der rationalen Functionen einer Veränderlichen, ins Besondere des Satzes, dass jede ganze rationale Function einer Veränderlichen sich in lineare Factoren zerlegen lässt, ausgeht. Diese Verallgemeinerung ist einfach und bekannt in dem ersten Falle, in welchem die von \Name{Riemann} mit \(p\) bezeichnete Zahl (das Geschlecht nach \Name{Clebsch}) den Werth Null hat. Für den allgemeinen Fall, welcher sich zu dem eben genannten ähnlich verhält, wie der Fall der allgemeinsten algebraischen Zahlen zu demjenigen der rationalen Zahlen, wiesen die mit bestem Erfolge in der Zahlentheorie angewandten Methoden, die sich an \Name{Kummer}s Schöpfung der idealen Zahlen anschliessen, und der \NFolio{W82}{182}Uebertragung auf die Theorie der Functionen fähig sind, auf den richtigen Weg\Fn{Die idealen Zahlen sind von \Name{Kummer} zuerst eingeführt durch die Abhandlung: \emph{Zur Theorie der complexen Zahlen} (\Name{Crelle}s Journal, Bd. 35); eine weitere Fortführung und eine allgemeine Darstellung der Theorie der algebraischen Zahlen findet man in der zweiten und dritten Auflage von \Name{Dirichlet}s Vorlesungen über Zahlentheorie, sowie in der Abhandlung von \emph{Dedekind: Sur la théorie des nombres entiers algébriques} (Paris 1877. Abdruck aus dem Bulletin des Sciences math. et astron. von \Name{Darboux} und \Name{Hoüel}). Die Kenntniss dieser Schriften wird aber in unserer Arbeit nirgends vorausgesetzt.\NPar Aus mündlichen Mittheilungen ist uns jetzt bekannt geworden, dass bereits vor Jahren \Name{Kronecker} mit Beziehung auf die Arbeiten von \Name{Weierstrass} Untersuchungen angestellt hat, die auf derselben Grundlage, wie die unsrigen, beruhen.}.

Versteht man, analog der Zahlentheorie, unter einem \emph{Körper algebraischer Functionen} ein System solcher Functionen von der Beschaffenheit, dass die Anwendung der vier Species auf Functionen des Systems immer zu Functionen desselben Systems führt, so deckt sich dieser Begriff vollständig mit dem der \Name{Riemann}schen Classe algebraischer Functionen. Unter den Functionen eines solchen Körpers kann eine beliebige als unabhängige Veränderliche und die übrigen als von ihr abhängig betrachtet werden. Für jede dieser „Darstellungsweisen“ ergiebt sich ein System von Functionen des Körpers, die als \emph{ganze Functionen} zu bezeichnen sind, deren Quotienten den ganzen Körper erschöpfen. Unter diesen ganzen Functionen lassen sich nun wieder Gruppen von Functionen aussondern, welchen die charakteristischen Merkmale solcher ganzen rationalen Functionen zukommen, die einen gemeinschaftlichen Theiler haben. Ein solcher Theiler existirt zwar im allgemeinen Falle nicht, wenn man aber die bezüglichen Sätze über rationale Functionen nicht an den Theiler selbst, sondern an das System der durch denselben theilbaren Functionen knüpft, so gestatten sie eine vollkommene Uebertragung auf die allgemeinen algebraischen Functionen. Auf diese Weise gelangt man zu dem Begriff des \emph{Ideals}, ein Name, der aus \Name{Kummer}s zahlentheoretischen Arbeiten stammt, wo die nicht existirenden Theiler als „ideale Theiler“ in die Rechnung eingeführt werden.

Obwohl es sich in der vorliegenden Arbeit keineswegs um „ideale“ Functionen handelt, sondern alle Operationen nur an Systemen wirklich existirender Functionen ausgeführt werden, schien es doch zweckmässig, den Namen „Ideal“, der in der Zahlentheorie bereits gebräuchlich ist, beizubehalten.

Mit diesen Idealen lässt sich nach gehöriger Erklärung der Multiplication ganz nach denselben Regeln rechnen, wie mit rationalen Functionen. \NFolio{W82}{183}Ins Besondere ergiebt sich der Satz, dass jedes Ideal auf eine einzige Weise in Factoren zerlegbar ist, welche selbst nicht weiter zerlegt werden können und daher \emph{Primideale} genannt werden. Diese Primideale entsprechen den linearen Factoren in der Theorie der ganzen rationalen Functionen. Auf Grund derselben gelangt man zu einer völlig präcisen und allgemeinen Definition des „Punktes der \Name{Riemann}schen Fläche“, d. h. eines vollkommen bestimmten Systems von Zahlwerthen, welche man den Functionen des Körpers widerspruchslos beilegen kann.

Eine darauf gegründete formale Definition des Differentialquotienten führt sodann zu der Geschlechtszahl und zu einer ganz allgemeinen, eleganten Darstellung der Differentiale erster Gattung. Hieran schliesst sich der Beweis des \Name{Riemann-Roch}schen Satzes über die Anzahl der willkürlichen Constanten in einer durch ihre Unendlichkeitspunkte bestimmten Function, und die Theorie der Differentiale zweiter und dritter Gattung. Bis zu diesem Punkte kommt die Stetigkeit und Entwickelbarkeit der untersuchten Functionen in keiner Weise in Betracht. Es würde z. B. nirgends eine Lücke bleiben, wenn man das Gebiet der benutzten Zahlen auf das System der algebraischen Zahlen beschränken wollte. Dadurch wird ein wohl abgegrenzter und ziemlich umfassender Theil der Theorie der algebraischen Functionen lediglich durch die seiner eigenen Sphäre angehörigen Mittel behandelt.

Freilich ergeben sich alle diese Resultate durch einen weit geringeren Aufwand von Mitteln und als Specialfälle einer vielumfassenden Allgemeinheit aus \Name{Riemann}s Theorie; allein es ist bekannt, dass diese Theorie bezüglich einer strengen Begründung noch gewisse Schwierigkeiten bietet, und bis es gelungen ist, diese Schwierigkeiten vollständig zu überwinden, dürfte der von uns betretene Weg oder wenigstens ein verwandter, wohl der einzige sein, der für die Theorie der algebraischen Functionen mit befriedigender Strenge und Allgemeinheit zum Ziele führt. So würde sich die Theorie der Ideale selbst ausserordentlich vereinfachen, wenn man den Begriff der \Name{Riemann}schen Fläche und ins Besondere den eines Punktes derselben sammt den auf die Stetigkeit der algebraischen Functionen gegründeten Anschauungen voraussetzen wollte. In unserer Arbeit ist umgekehrt auf einem langen Umwege die Theorie der Ideale algebraisch begründet und aus dieser eine vollkommen präcise und strenge Definition des „Punktes der \Name{Riemann}schen Fläche“ gewonnen, welche auch als Basis für die Untersuchung der Stetigkeit und der damit zusammenhängenden Fragen dienen kann. Diese Fragen, \NFolio{W82}{184}wozu auch die auf die \Name{Abel}schen Integrale und die Periodicitätsmoduln bezüglichen gehören, bleiben von unserer Untersuchung einstweilen ausgeschlossen. Wir hoffen bei einer anderen Gelegenheit darauf zurückzukommen.

Königsberg, den 22. October 1880.

\Head{\SecMark{W82-h929}{I. Abtheilung}I. Abtheilung.}
\Head{\SecMark{W82-s1}{§ 1. Körper algebraischer Functionen}§ 1.}
\Head{Körper algebraischer Functionen.}
Eine Variable \(\theta\) heisst eine \emph{algebraische Function} einer unabhängigen Veränderlichen \(z\), wenn dieselbe einer irreductibeln algebraischen Gleichung
\[F(\theta, z)=0 \tag{1.}\]
genügt. \(F\) bedeutet hierin einen Ausdruck von der Form
\[F(\theta, z)=a_0\theta^n+a_1\theta^{n-1}+\cdots+a_{n-1}\theta+a_n,\]
worin die Coefficienten \(a_0\), \(a_1\), \(\ldots\) \(a_n\) ganze rationale Functionen von \(z\) ohne gemeinschaftlichen Theiler sind. Die vorausgesetzte Irreductibilität der Gleichung (1.) involvirt, dass \(\theta\) nicht einer Gleichung niedrigeren Grades in Bezug auf \(\theta\) genügt, und, wie sich aus dem Algorithmus des grössten gemeinschaftlichen Theilers ergiebt, wenn
\[G(\theta, z)=b_0\theta^m+b_1\theta^{m-1}+\cdots+b_{m-1}\theta+b_m=0\]
eine zweite Gleichung ist, welcher \(\theta\) genügt, dass \(G(\theta, z)\) durch \(F(\theta, z)\) algebraisch theilbar sein muss. Es lässt sich nun nachweisen, dass \(G(\theta, z)\) auch in Bezug auf \(z\) nicht von niedrigerem Grade sein kann als \(F(\theta, z)\) und nur dann vom selben Grade, wenn sich aus \(G(\theta, z)\) ein von \(z\) unabhängiger Factor absondern lässt. Nehmen wir an, die Coefficienten \(b_0\), \(b_1\), \(\ldots\) \(b_m\) seien von gemeinschaftlichen Factoren befreit, und bezeichnen wir mit
\[H(\theta, z)=c_0\theta^{m-n}+c_1\theta^{m-n-1}+\cdots+c_{m-n}\]
den vom Nenner befreiten Quotienten von \(G\) durch \(F\), so ist
\[kG(\theta, z)=F(\theta, z).H(\theta, z),\]
worin \(k\) eine ganze rationale Function von \(z\) ist, und die Vergleichung der Coefficienten ergiebt
\[\begin{array}{rcl} kb_0&=&a_0c_0,\\ kb_1&=&a_0c_1+a_1c_0,\\ kb_2&=&a_0c_2+a_1c_1+a_2c_0,\\ \hdotsfor{3} \end{array}\] \NFolio{W82}{185}worin die \(c_0\), \(c_1\), \(\ldots\) \(c_{m-n}\) gleichfalls ohne gemeinschaftlichen Theiler vorausgesetzt werden können.

Hieraus folgt zunächst, dass \(k\) constant sein muss, und \(=1\) gesetzt werden kann; denn ist durch irgend einen Linearfactor von \(k\) \(a_0\), \(a_1\), \(\ldots\) \(a_{r-1}\), \(c_0\), \(c_1\), \(\ldots\) \(c_{s-1}\) theilbar, \(a_r\), \(c_s\) nicht theilbar, so folgt aus
\[kb_{r+s}=\cdots a_{r-1}c_{s+1}+a_rc_s+a_{r+1}c_{s-1}+\cdots\]
der Widerspruch, dass \(a_rc_s\) durch denselben Linearfactor theilbar sein müsste. Hieraus aber folgt weiter, dass der Grad von \(G(\theta, z)\) in Bezug auf \(z\) gleich ist der Summe der Grade von \(F\) und \(H\) in Bezug auf \(z\); denn sind \(a_r\), \(c_s\) die ersten unter den Coefficienten \(a\), \(c\), deren Grad den Maximalwerth erreicht, so folgt wieder aus
\[b_{r+s}=\cdots a_{r-1}c_{s+1}+a_rc_s+a_{r+1}c_{s-1}+\cdots,\]
dass der Grad von \(b_{r+s}\) gleich der Summe der Grade von \(a_r\) und \(c_s\) ist.

Dividirt man die Gleichung (1.) durch \(a_0\), so kann dieselbe auch in die Form gesetzt werden
\[f(\theta, z)=\theta^n+b_1\theta^{n-1}+\cdots+b_{n-1}\theta+b_n=0, \tag{2.}\]
worin die Coefficienten \(b_1\), \(b_2\), \(\ldots\) \(b_n\) auch gebrochene rationale Functionen von \(z\) sein können.

Das System aller rationalen Functionen von \(\theta\) und \(z\), \(\Phi(\theta, z)\), hat die Eigenschaft, dass seine Individuen sich durch die elementaren Rechenoperationen, Addition, Subtraction, Multiplication und Division reproduciren, und dies System wird daher als ein \emph{Körper algebraischer Functionen \(\Omega\) vom Grade \(n\)} bezeichnet. Ist zunächst \(\varphi(\theta)\) eine \emph{ganze} rationale Function von \(\theta\), deren Coefficienten rational von \(z\) abhängen, so kann man durch algebraische Division zwei eben solche Functionen \(q(\theta)\), \(r(\theta)\) bestimmen, von denen die zweite den Grad \(n-1\) nicht übersteigt, so dass
\[\varphi(\theta)=q(\theta)f(\theta)+r(\theta)\]
oder wegen (2.)
\[\varphi(\theta)=r(\theta).\]
Ist \(\varphi(\theta)\) durch \(f(\theta)\) nicht theilbar, so haben diese beiden Functionen (wegen der vorausgesetzten Irreductibilität von \(f(\theta)\)) keinen Theiler gemein, und daher lassen sich durch die Methode des grössten gemeinschaftlichen Theilers zwei Functionen \(f_1(\theta)\), \(\varphi_1(\theta)\) so bestimmen, dass
\[f(\theta)f_1(\theta)+\varphi(\theta)\varphi_1(\theta)=1,\] \NFolio{W82}{186}also wegen (2.)
\[\varphi_1(\theta)=\frac{1}{\varphi(\theta)}.\]
Aus diesen beiden Bemerkungen, zusammengenommen mit der Voraussetzung der Irreductibilität von \(f(\theta)\) ergiebt sich der folgende

\Sp{Lehrsatz}. \emph{Jede Function \(\zeta\) des Körpers \(\Omega\) lässt sich auf eine einzige Weise in die Form setzen:}
\[\zeta=x_0+x_1\theta+\cdots+x_{n-1}\theta^{n-1},\]
\emph{worin die Coefficienten \(x_0\), \(x_1\), \(\ldots\) \(x_{n-1}\) rationale Functionen von \(z\) sind. Umgekehrt gehört jede Function dieser Form selbstverständlich dem Körper \(\Omega\) an.}

Wählt man unter den Functionen des Körpers \(\Omega\) \(n\) beliebige aus:
\[\begin{array}{rcl} \eta_1&=&x_0^{(1)}+x_1^{(1)}\theta+\cdots+x_{n-1}^{(1)}\theta^{n-1},\\ \eta_2&=&x_0^{(2)}+x_1^{(2)}\theta+\cdots+x_{n-1}^{(2)}\theta^{n-1},\\ \hdotsfor{3}\\ \eta_n&=&x_0^{(n)}+x_1^{(n)}\theta+\cdots+x_{n-1}^{(n)}\theta^{n-1}, \end{array}\]
jedoch so, dass die Determinante
\[\sum\pm x_0^{(1)}x_1^{(2)}\ldots x_{n-1}^{(n)}\]
nicht identisch Null ist, so ergiebt sich, dass jede Function des Körpers \(\Omega\) auch in der Form dargestellt werden kann
\[\zeta=y_1\eta_1+y_2\eta_2+\cdots+y_n\eta_n,\]
deren Coefficienten \(y_1\), \(y_2\), \(\ldots\) \(y_n\) rationale Functionen von \(z\) sind. Ein solches System von Functionen \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) soll eine \emph{Basis des Körpers \(\Omega\)} heissen.

Damit ein Functionensystem \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) des Körpers \(\Omega\) eine Basis desselben bilde, ist erforderlich und hinreichend, dass zwischen ihnen keine Gleichung (Identität) von der Form
\[y_1\eta_1+y_2\eta_2+\cdots+y_n\eta_n=0\]
bestehe, in welcher die Coefficienten \(y_1\), \(y_2\), \(\ldots\) \(y_n\) nicht sämmtlich verschwinden. Beispielsweise bilden die Functionen \(1\), \(\theta\), \(\theta^2\), \(\ldots\) \(\theta^{n-1}\) eine Basis von \(\Omega\).

\Head{\SecMark{W82-s2}{§ 2. Normen, Spuren und Discriminanten}§ 2.}
\Head{Normen, Spuren und Discriminanten.}
Wählt man zur Darstellung der Functionen von \(\Omega\) eine beliebige Basis \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\), so kann man, wenn \(\zeta\) irgend eine Function in \(\Omega\) bedeutet, \NFolio{W82}{187}setzen:
\[\left\{\begin{array}{rcl} \zeta\eta_1&=&y_{1,1}\eta_1+y_{1,2}\eta_2+\cdots+y_{1,n}\eta_n,\\ \zeta\eta_2&=&y_{2,1}\eta_1+y_{2,2}\eta_2+\cdots+y_{2,n}\eta_n,\\ \hdotsfor{3}\\ \zeta\eta_n&=&y_{n,1}\eta_1+y_{n,2}\eta_2+\cdots+y_{n,n}\eta_n, \end{array}\right. \tag{1.}\]
worin die Coefficienten \(y_{\iota,\iota'}\) rationale Functionen von \(z\) sind. Hieraus ergiebt sich die Gleichung
\[\begin{vmatrix} y_{1,1}-\zeta, & y_{1,2}, & \ldots & y_{1,n}\\ y_{2,1}, & y_{2,2}-\zeta, & \ldots & y_{2,n}\\ \hdotsfor{4}\\ y_{n,1}, & y_{n,2}, & \ldots & y_{n,n}-\zeta \end{vmatrix}=0, \tag{2.}\]
welche, nach Potenzen von \(\zeta\) geordnet, die Gestalt hat
\[\varphi(\zeta)=\zeta^n+b_1\zeta^{n-1}+\cdots+b_{n-1}\zeta+b_n=0 \tag{3.}\]
und, wie sich aus dem Multiplicationssatz der Determinanten ohne Schwierigkeit ergiebt, von der Wahl der zu Grunde gelegten Basis \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) ganz unabhängig ist. Von den Coefficienten \(b_1\), \(b_2\), \(\ldots\) \(b_n\) der Function \(\varphi\), welche sämmtlich rationale Functionen von \(z\) und durch die Function \(\zeta\) vollkommen bestimmt sind, sollen zwei, die in der Folge von Wichtigkeit sind, durch besondere Namen ausgezeichnet werden. Die Function
\[(-1)^nb_n=\begin{vmatrix} y_{1,1}, & y_{1,2}, & \ldots & y_{1,n}\\ y_{2,1}, & y_{2,2}, & \ldots & y_{2,n}\\ \hdotsfor{4}\\ y_{n,1}, & y_{n,2}, & \ldots & y_{n,n} \end{vmatrix} \tag{4.}\]
heisst die \emph{Norm} der Function \(\zeta\), und wird mit \(N(\zeta)\) bezeichnet. Von dieser Function gelten folgende Sätze.

1. Die einzige Function, deren Norm identisch verschwindet, ist die Function „Null“; denn macht man in dem System (1.) die Annahme, dass \(N(\zeta)=0\) sei, so folgt, dass sich ein System rationaler Functionen von \(z\), die nicht sämmtlich verschwinden, \(y_1\), \(y_2\), \(\ldots\) \(y_n\) so bestimmen lässt, dass
\[\zeta(y_1\eta_1+y_2\eta_2+\cdots+y_n\eta_n)=0,\]
also, da \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) eine Basis von \(\Omega\) bilden, \(\zeta=0\).

2. Die Norm einer rationalen Function von \(z\) ist die \(n^{\text{te}}\) Potenz dieser Function. Denn ist \(\zeta\) rational, so reduciren sich die Gleichungen (1.) auf die Identitäten \(\zeta\eta_h=\zeta\eta_h\), woraus \(N(\zeta)=\zeta^n\) folgt.

\NFolio{W82}{188}3. Ist \(\zeta'\) irgend eine zweite Function des Körpers \(\Omega\) und das dem System (1.) entsprechende Gleichungssystem für diese Function
\[\zeta'\eta_h=\sum^{\iota}y_{h,\iota}'\eta_\iota,\]
so folgt:
\[\zeta\zeta'\eta_h=\sum^{\iota,\iota'}y_{h,\iota}'y_{\iota,\iota'}'\eta_{\iota'}\text{\Sic{d138}}\]
und daraus nach dem Multiplicationssatz der Determinanten
\[N(\zeta\zeta')=N(\zeta)N(\zeta').\]

4. Aus 2. und 3. folgt:
\[N(\zeta)N\left(\frac{1}{\zeta}\right)=1,\]
also:
\[N\left(\frac{\zeta}{\zeta'}\right)=\frac{N(\zeta)}{N(\zeta')}.\]

5. Endlich ergiebt sich aus der Definition der Function \(\varphi\), (2.), (3.) der wichtige Satz: Ist \(t\) eine beliebige Constante (oder auch eine rationale Function von \(z\)), so ist
\[\varphi(t)=N(t-\zeta).\]

Es soll sodann die Function
\[-b_1=y_{1,1}+y_{2,2}+\cdots+y_{n,n} \tag{5.}\]
die \emph{Spur} von \(\zeta\) genannt und mit \(S(\zeta)\) bezeichnet werden. Für diese ergeben sich unmittelbar aus der Definition die Sätze:
\[S(0)=0, \tag{6.}\]
\[S(1)=n. \tag{7.}\]

Und wenn \(x\) eine rationale Function von \(z\), ferner \(\zeta\), \(\zeta'\) zwei Functionen in \(\Omega\) bedeuten:
\[S(x\zeta)=xS(\zeta), \tag{8.}\]
\[S(\zeta+\zeta')=S(\zeta)+S(\zeta'). \tag{9.}\]

Es hat sich aus dieser Betrachtung ergeben, \emph{dass jede Function \(\zeta\) in \(\Omega\) einer Gleichung \(n^{\text{ten}}\) Grades, \(\varphi(\zeta)=0\), genügt, deren Coefficienten rational von \(z\) abhängen.} Wenn diese Gleichung irreductibel ist, so bilden die Functionen \(1\), \(\zeta\), \(\zeta^2\), \(\ldots\) \(\zeta^{n-1}\) eine Basis von \(\Omega\). Im andern Falle sei
\[\varphi_1(\zeta)=\zeta^e+b_0'\zeta^{e-1}+\cdots+b_{e-1}'\zeta+b_e'=0\text{\Sic{d137}} \tag{10.}\]
die Gleichung niedrigsten Grades, deren Coefficienten in \(z\) rational sind, welcher die Function \(\zeta\) genügt, und mithin \(\varphi_1(\zeta)=0\) irreductibel, \(e<n\). \NFolio{W82}{189}Da gleichwohl \(\varphi(\zeta)\) verschwindet, so muss \(\varphi(\zeta)\) durch \(\varphi_1(\zeta)\) algebraisch theilbar sein, und wie in \Go{de-W82-s1}{§ 1} ergiebt sich, dass jede rationale Function \(\eta\) von \(z\) und \(\zeta\) in der Form darstellbar ist
\[\eta=x_0+x_1\zeta+\cdots+x_{e-1}\zeta^{e-1},\]
deren Coefficienten \(x_0\), \(x_1\), \(\ldots\) \(x_{e-1}\) rational von \(z\) abhängen\Fn{Aus der Gleichung \(\varphi_1(\zeta)=0\) entspringt ein Körper algebraischer Functionen \(\Omega_1\) vom Grade \(e\), dessen Functionen sämmtlich zugleich im Körper \(\Omega\) enthalten sind, und der daher als ein Theiler des Körpers \(\Omega\) bezeichnet werden kann.}. Ist nun
\[\theta^f+\eta_1\theta^{f-1}+\cdots+\eta_{f-1}\theta+\eta_f=0\]
die Gleichung niedrigsten Grades, welcher \(\theta\) genügt, deren Coefficienten rational von \(z\) \emph{und} \(\zeta\) abhängen, so besteht zwischen den \(e.f\) Functionen
\[\zeta^h\theta^k \quad (h=0, 1, \ldots e-1; k=0, 1, \ldots f-1) \tag{11.}\]
keine lineare Gleichung mit rational von \(z\) abhängigen Coefficienten, während \emph{jede} Function in \(\Omega\) \emph{linear} mit rational von \(z\) abhängigen Coefficienten durch diese Functionen darstellbar ist. Es ergiebt sich daraus, dass dieselben eine Basis von \(\Omega\) bilden, und dass sonach
\[e.f=n,\]
also \(e\) ein Theiler von \(n\) ist.

Wendet man die Basis (11.) zur Aufstellung der Norm von \(\zeta\) an, so erkennt man leicht mittels der Gleichung (10.), dass
\[N(\zeta)=((-1)^eb_e')^f=(-1)^nb_e'^f\]
wird. Da ferner für ein beliebiges constantes \(t\) die Function \(\zeta-t\) einer Gleichung von demselben Grade genügt wie \(\zeta\), so ergiebt sich der Satz:

10. \emph{Die Function \(\varphi(t)\) }(3.)\emph{ ist entweder irreductibel oder eine ganze Potenz einer irreductibeln Function.}

Ist \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) ein beliebiges System von \(n\) Functionen in \(\Omega\), gleichviel ob dasselbe eine Basis bildet oder nicht, so führen wir eine zu diesem System gehörige rationale Function von \(z\) ein, die wir als dessen \emph{Discriminante}, \(\Delta(\eta_1, \eta_2, \ldots \eta_n)\) bezeichnen und folgendermassen definiren
\[\Delta(\eta_1, \eta_2, \ldots \eta_n)=\begin{vmatrix} S(\eta_1\eta_1), & S(\eta_1\eta_2), & \ldots & S(\eta_1\eta_n)\\ S(\eta_2\eta_1), & S(\eta_2\eta_2), & \ldots & S(\eta_2\eta_n)\\ \hdotsfor{4}\\ S(\eta_n\eta_1), & S(\eta_n\eta_2), & \ldots & S(\eta_n\eta_n) \end{vmatrix}. \tag{12.}\]
\emph{Die Discriminante ist dann und nur dann nicht identisch Null, wenn die Functionen \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) eine Basis von \(\Omega\) bilden.}

\NFolio{W82}{190}Um den ersten Theil dieser Behauptung zu beweisen, nehmen wir an, es sei \(\Delta(\eta_1, \eta_2, \ldots \eta_n)=0\). Es lässt sich unter dieser Voraussetzung ein System rationaler Functionen \(y_1\), \(y_2\), \(\ldots\) \(y_n\) von \(z\), die nicht alle identisch verschwinden, so bestimmen, dass
\[\begin{gathered} y_1S(\eta_1\eta_k)+y_2S(\eta_2\eta_k)+\cdots+y_nS(\eta_n\eta_k)=S(\eta_k(y_1\eta_1+y_2\eta_2+\cdots+y_n\eta_n))=0.\\ (k=1, 2, \ldots n) \end{gathered}\]
Wählt man daher ein System rationaler Functionen \(x_1\), \(x_2\), \(\ldots\) \(x_n\) von \(z\), ganz beliebig und setzt:
\[\begin{aligned} y_1\eta_1+y_2\eta_2+\cdots+y_n\eta_n&=\eta,\\ x_1\eta_1+x_2\eta_2+\cdots+x_n\eta_n&=\xi, \end{aligned}\]
so folgt:
\[S(\xi\eta)=0.\]
Wenn aber die Functionen \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) eine Basis von \(\Omega\) bilden, so kann \(\xi\) jede beliebige Function in \(\Omega\), also, da \(\eta\) nicht verschwindet, beispielsweise auch \(\frac{1}{\eta}\) sein. Dann ist aber die letzte Gleichung sicher nicht erfüllt, und es kann also unter dieser Voraussetzung die Discriminante von \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) \emph{nicht} identisch verschwinden.

Halten wir die Annahme fest, dass \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) eine Basis von \(\Omega\) sei, und setzen:
\[\eta_k'=x_{1,k}\eta_1+x_{2,k}\eta_2+\cdots+x_{n,k}\eta_n, \quad (k=1, 2, \ldots n)\]
so bilden die Functionen \(\eta_1'\), \(\eta_2'\), \(\ldots\) \(\eta_n'\) eine Basis von \(\Omega\) oder nicht, je nachdem die Determinante der rationalen Functionen \(x_{h,k}\) von \(z\)
\[X=\sum\pm x_{1,1}x_{2,2}\ldots x_{n,n}\]
von Null verschieden ist oder nicht. Nun ist aber
\[S(\eta_h'\eta_k')=\sum_{1,n}^{\iota,\iota'}x_{\iota,h}x_{\iota',k}S(\eta_\iota\eta_{\iota'}),\]
und daraus ergiebt sich nach dem Multiplicationssatz der Determinanten der \emph{Hauptsatz über die Discriminanten}
\[\Delta(\eta_1', \eta_2', \ldots \eta_n')=X^2\Delta(\eta_1, \eta_2, \ldots \eta_n), \tag{13.}\]
woraus auch die Richtigkeit des zweiten Theils der obigen Behauptung erhellt, dass die Discriminante eines Functionensystems stets dann identisch verschwindet, wenn dasselbe keine Basis von \(\Omega\) bildet.

\NFolio{W82}{191}\Head{\SecMark{W82-s3}{§ 3. Das System der ganzen Functionen von z im Körper }§ 3.}
\Head{Das System der ganzen Functionen von \(z\) im Körper \(\Omega\).}
\emph{Definition.} Eine Function \(\omega\) des Körpers \(\Omega\) soll eine \emph{ganze} Function von \(z\) heissen, wenn in der Gleichung niedrigsten Grades, welcher dieselbe nach \Go{de-W82-s2}{§ 2} genügt:
\[\varphi(\omega)=\omega^e+b_1\omega^{e-1}+\cdots+b_{e-1}\omega+b_e=0, \tag{1.}\]
die Coefficienten \(b_1\), \(b_2\), \(\ldots\) \(b_e\) \emph{ganze rationale} Functionen von \(z\) sind; im entgegengesetzten Fall heisse sie eine \emph{gebrochene} Function. Der Inbegriff aller ganzen Functionen von \(z\) in \(\Omega\) soll mit \(\mathfrak{o}\) bezeichnet werden. Da nach \Go{de-W82-s2}{§ 2} \(N(t-\omega)\) eine ganze Potenz von \(\varphi(t)\) ist, so folgt, dass für eine ganze Function \(\omega\) auch die sämmtlichen Coefficienten von \(N(t-\omega)\) ganze rationale Functionen von \(z\) sind, also ins Besondere:

1. Die Norm und die Spur einer ganzen Function sind ganze rationale Functionen von \(z\).

Aus der Definition der ganzen Functionen ergiebt sich ferner:

2. Eine rationale Function von \(z\) gehört dann und nur dann zu dem System \(\mathfrak{o}\), wenn sie eine ganze rationale Function von \(z\) ist.

3. Jede Function \(\eta\) in \(\Omega\) kann durch Multiplication mit einer von Null verschiedenen ganzen rationalen Function von \(z\) in eine Function des Systems \(\mathfrak{o}\) verwandelt werden. Denn es genügt \(\eta\) nach \Go{de-W82-s2}{§ 2} einer Gleichung niedrigsten Grades von der Form
\[b_0\eta^e+b_1\eta^{e-1}+\cdots+b_{e-1}\eta+b_e=0,\]
deren Coefficienten ganze rationale Functionen von \(z\) sind, und diese geht durch die Substitution \(b_0\eta=\omega\) in eine Gleichung von der Form (1.) für \(\omega\) über.

4. Eine Function \(\omega\) des Körpers \(\Omega\), welche irgend einer Gleichung von der Form genügt
\[\psi(\omega)=\omega^m+c_1\omega^{m-1}+\cdots+c_{m-1}\omega+c_m=0,\]
in welcher die Coefficienten \(c_1\), \(\ldots\) \(c_m\) ganze rationale Functionen von \(z\) sind, ist eine \emph{ganze Function}. Denn ist
\[\varphi(\omega)=\omega^e+b_1\omega^{e-1}+\cdots+b_{e-1}\omega+b_e=0\]
die Gleichung niedrigsten Grades, welcher \(\omega\) genügt, so muss \(\psi(\omega)\) durch \(\varphi(\omega)\) algebraisch theilbar sein:
\[\psi(\omega)=\varphi(\omega)\chi(\omega),\] \NFolio{W82}{192}was, wie leicht zu zeigen ist, zur Folge hat, dass auch die Coefficienten von \(\varphi(\omega)\) und \(\chi(\omega)\) ganze rationale Functionen von \(z\) sind (\Name{Gauss}, Disq. Ar. art. 42). Hieraus ergiebt sich der Hauptsatz über die ganzen Functionen:

5. \emph{Summe, Differenz, Product zweier ganzen Functionen sind wieder ganze Functionen.}

Sind nämlich \(\omega'\), \(\omega''\) zwei ganze Functionen in \(\Omega\), welche resp. den Gleichungen genügen
\[\begin{aligned} \omega'^{n'}+b_1'\omega'^{n'-1}+\cdots+b_{n'-1}'\omega'+b_{n'}'&=0,\\ \omega''^{n''}+b_1''\omega''^{n''-1}+\cdots+b_{n''-1}''\omega''+b_{n''}''&=0, \end{aligned}\]
so kann man, wenn man unter \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_m\) die \(m=n'n''\) Producte
\[\omega'^{h'}\omega''^{h''} \quad (h'=0, 1, \ldots n'-1; h''=0, 1, \ldots n''-1)\]
und unter \(\omega\) eine der drei Functionen \(\omega'\pm\omega''\), \(\omega'\omega''\) versteht, setzen:
\[\begin{array}{rcl} \omega\omega_1&=&x_{1,1}\omega_1+\cdots+x_{1,m}\omega_m,\\ \hdotsfor{3}\\ \omega\omega_m&=&x_{m,1}\omega_1+\cdots+x_{m,m}\omega_m, \end{array}\]
worin die \(x_{h,h'}\) ganze rationale Functionen von \(z\) sind, und daraus erhält man
\[\begin{vmatrix} x_{1,1}-\omega, & x_{1,2}, & \ldots & x_{1,m}\\ x_{2,1}, & x_{2,2}-\omega, & \ldots & x_{2,m}\\ \hdotsfor{4}\\ x_{m,1}, & x_{m,2}, & \ldots & x_{m,m}-\omega \end{vmatrix}=0,\]
also eine Gleichung für \(\omega\), deren Coefficienten ganze rationale Functionen von \(z\) sind.

Als Corollar ergiebt sich hieraus, dass jede ganze rationale Function von Functionen in \(\mathfrak{o}\) selbst eine Function des Systems \(\mathfrak{o}\) ist.

6. Eine ganze Function \(\omega\) heisst durch eine andere ganze Function \(\omega'\) \emph{theilbar}, wenn eine dritte ganze Function \(\omega''\) existirt, welche der Bedingung genügt
\[\omega=\omega'\omega''.\]
Aus dieser Definition ergiebt sich sofort:

Ist \(\omega\) theilbar durch \(\omega'\), \(\omega'\) durch \(\omega''\), so ist auch \(\omega\) durch \(\omega''\) theilbar.

Ist \(\omega'\) und \(\omega''\) durch \(\omega\) theilbar, so ist auch \(\omega'\pm\omega''\) durch \(\omega\) theilbar, und allgemein: sind \(\omega_1\), \(\omega_2\), \(\omega_3\), \(\ldots\) durch \(\omega\) theilbar, \(\omega_1'\), \(\omega_2'\), \(\omega_3'\), \(\ldots\) beliebige Functionen in \(\mathfrak{o}\), so ist auch \(\omega_1'\omega_1+\omega_2'\omega_2+\omega_3'\omega_3+\cdots\) durch \(\omega\) theilbar.

\NFolio{W82}{193}7. Bilden die Functionen \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) eine Basis von \(\Omega\), so kann man (nach 3.) \(n\) von Null verschiedene ganze rationale Functionen von \(z\), \(a_1\), \(a_2\), \(\ldots\) \(a_n\) der Art bestimmen, dass
\[\omega_1=a_1\eta_1, \quad \omega_2=a_2\eta_2, \quad \ldots \quad \omega_n=a_n\eta_n\]
ganze Functionen sind, und diese bilden ebenfalls eine Basis von \(\Omega\), da
\[\Delta(\omega_1, \omega_2, \ldots \omega_n)=a_1^2a_2^2\ldots a_n^2\Delta(\eta_1, \eta_2, \ldots \eta_n)\]
von Null verschieden ist. Es giebt also Basen von \(\Omega\), \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_n\), welche aus lauter ganzen Functionen bestehen, und die Discriminante einer solchen Basis ist, da \(S(\omega_r\omega_s)\) ganze rationale Functionen von \(z\) sind, selbst eine von Null verschiedene ganze rationale Function von \(z\). Jede Function von der Form
\[\omega=x_1\omega_1+x_2\omega_2+\cdots+x_n\omega_n, \tag{2.}\]
in welcher die \(x_1\), \(x_2\), \(\ldots\) \(x_n\) ganze rationale Functionen von \(z\) sind, gehört dann zu dem System \(\mathfrak{o}\); aber es ist durchaus nicht nothwendig, dass umgekehrt jede Function in \(\mathfrak{o}\) in dieser Form darstellbar sei.

Nehmen wir also an, es existiren in \(\mathfrak{o}\) noch andere Functionen als die in der Form (2.) enthaltenen, so müssen sich eine lineare Function \(z-c\) und gewisse ganze rationale Functionen \(x_1\), \(x_2\), \(\ldots\) \(x_n\), die nicht alle durch \(z-c\) theilbar sind, so wählen lassen, dass
\[\frac{x_1\omega_1+x_2\omega_2+\cdots+x_n\omega_n}{z-c}\]
eine ganze Function ist. Die Functionen \(x_1\), \(x_2\), \(\ldots\) \(x_n\) lassen sich nun auf ihre nicht sämmtlich verschwindenden constanten Reste \(c_1\), \(c_2\), \(\ldots\) \(c_n\) in Bezug auf \(z-c\) reduciren, und daraus erhellt, dass auch
\[\omega=\frac{c_1\omega_1+c_2\omega_2+\cdots+c_n\omega_n}{z-c}\]
eine ganze Function ist. Ist \(c_1\) von Null verschieden, so bilden auch die \(n\) ganzen Functionen
\[\omega \text{ und } \omega_2, \omega_3, \ldots \omega_n\]
eine Basis von \(\Omega\) und zugleich ist nach \Go{de-W82-s2}{§ 2} (13.)
\[\Delta(\omega, \omega_2, \ldots \omega_n)=\frac{c_1^2}{(z-c)^2}\Delta(\omega_1, \omega_2, \ldots \omega_n),\]
also von niedrigerem Grade als \(\Delta(\omega_1, \omega_2, \ldots \omega_n)\). Da nun diese beiden Discriminanten ganze rationale Functionen von \(z\) sind, so gelangt man durch wiederholte Anwendung dieses Verfahrens schliesslich zu einer aus ganzen \NFolio{W82}{194}Functionen bestehenden Basis von \(\Omega\), \(\omega_1'\), \(\omega_2'\), \(\ldots\) \(\omega_n'\), deren Discriminante im Grade nicht weiter erniedrigt werden kann, und welche folglich die Eigenschaft hat, \emph{dass \Sp{jede} Function \(\omega\) in \(\mathfrak{o}\) in der Form enthalten ist}
\[\omega=x_1\omega_1'+x_2\omega_2'+\cdots+x_n\omega_n'\]
\emph{mit ganzen rationalen Functionen von \(z\) als Coefficienten. Ein solches System soll eine Basis von \(\mathfrak{o}\) genannt werden.}

Ist \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_n\) eine Basis von \(\mathfrak{o}\) und
\[\omega_\iota'=x_{\iota,1}\omega_1+x_{\iota,2}\omega_2+\cdots+x_{\iota,n}\omega_n, \quad (\iota=1, 2, \ldots n)\]
so wird das System \(\omega_1'\), \(\omega_2'\), \(\ldots\) \(\omega_n'\) dann und nur dann ebenfalls eine Basis von \(\mathfrak{o}\) bilden, wenn die Determinante der ganzen rationalen Functionen \(x_{\iota,\iota'}\)
\[X=\sum\pm x_{1,1}x_{2,2}\ldots x_{n,n}\]
eine von Null verschiedene \emph{Constante} ist. Denn nehmen wir an, es habe diese Determinante irgend einen Linearfactor \(z-c\), so lassen sich Constanten \(c_1\), \(c_2\), \(\ldots\) \(c_n\), nicht sämmtlich verschwindend, so bestimmen, dass die \(n\) ganzen rationalen Functionen von \(z\)
\[c_1x_{1,\iota}+c_2x_{2,\iota}+\cdots+c_nx_{n,\iota}\]
durch \(z-c\) theilbar werden (d. h. für \(z=c\) verschwinden); dann aber ist
\[\frac{c_1\omega_1'+c_2\omega_2'+\cdots+c_n\omega_n'}{z-c}\]
eine ganze Function und mithin \(\omega_1'\), \(\omega_2'\), \(\ldots\) \(\omega_n'\) keine Basis von \(\mathfrak{o}\).

Da nun andererseits
\[\Delta(\omega_1', \omega_2', \ldots \omega_n')=X^2\Delta(\omega_1, \omega_2, \ldots \omega_n)\]
ist, so folgt, dass die Discriminante einer Basis von \(\mathfrak{o}\) von einem constanten Factor abgesehen von der Wahl dieser Basis unabhängig ist. Man erhält also eine vollkommen bestimmte ganze rationale Function von \(z\), wenn man in der Discriminante einer beliebigen Basis von \(\mathfrak{o}\) den Coefficienten der höchsten Potenz von \(z\) durch Division \(=1\) macht. \emph{Diese Function soll die Discriminante des Körpers \(\Omega\) oder des Systems \(\mathfrak{o}\) genannt und mit \(\Delta(\Omega)\) oder \(\Delta(\mathfrak{o})\) bezeichnet werden.}

\Head{\SecMark{W82-s4}{§ 4. Die Functionenmoduln}§ 4.}
\Head{Die Functionenmoduln.}
Wir betrachten im Folgenden Systeme von Functionen, welche wir \emph{Functionenmoduln} oder auch schlechtweg \emph{Moduln} nennen und folgendermassen \NFolio{W82}{195}definiren. \emph{Ein Functionensystem (in \(\Omega\)) heisst ein Modul, wenn sich die Functionen desselben durch Addition, Subtraction und durch Multiplication mit ganzen rationalen Functionen von \(z\) reproduciren.}

Bezeichnet man mit \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_m\) irgend \(m\) gegebene Functionen, mit \(x_1\), \(x_2\), \(\ldots\) \(x_m\) willkürliche ganze rationale Functionen von \(z\), so bildet der Inbegriff aller Functionen von der Form
\[\alpha=x_1\alpha_1+x_2\alpha_2+\cdots+x_m\alpha_m\]
einen Modul. Ein solcher soll ein \emph{endlicher Modul} genannt und mit
\[\mathfrak{a}=[\alpha_1, \alpha_2, \ldots \alpha_m]\]
bezeichnet werden. Das Functionensystem \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_m\) heisst die Basis dieses Moduls.

Wir wollen ein Functionensystem \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_m\) \emph{rational irreductibel} oder die Functionen \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_m\) \emph{rational unabhängig} nennen, wenn eine Gleichung von der Form
\[x_1\alpha_1+x_2\alpha_2+\cdots+x_m\alpha_m=0\]
für rationale \(x\) nur dann bestehen kann, wenn \(x_1=0\), \(x_2=0\), \(\ldots\) \(x_m=0\) ist. Ein Functionensystem, welches eine Basis des Körpers \(\Omega\) bildet, ist daher stets rational irreductibel, und es giebt kein System von mehr als \(n\) rational unabhängigen Functionen in \(\Omega\).

Wir beweisen nun zunächst den Satz:

1. \emph{Jeder endliche Modul besitzt eine rational irreductible Basis.}

Der Beweis desselben ergiebt sich unmittelbar aus dem folgenden Hülfssatz:

Sind die ganzen rationalen Functionen \(y_{1,1}\), \(y_{2,1}\), \(\ldots\) \(y_{m,1}\) ohne gemeinschaftlichen Theiler, so lassen sich andere ganze rationale Functionen \(y_{1,2}\), \(y_{2,2}\), \(\ldots\) \(y_{m,m}\) so bestimmen, dass
\[\sum\pm y_{1,1}y_{2,2}\ldots y_{m,m}=1.\]\Fn{Der Satz ist richtig und bekannt für \(m=2\). Nehmen wir also an, er sei bewiesen für \(m-1\), so können wir, wenn \(\partial\) den grössten gemeinschaftlichen Theiler von \(y_{1,1}\), \(y_{2,1}\), \(\ldots\) \(y_{m-1,1}\) bedeutet, der Gleichung genügen \[\begin{vmatrix} y_{1,1}, & y_{2,1}, & \ldots & y_{m-1,1}\\ y_{1,3}, & y_{2,3}, & \ldots & y_{m-1,3}\\ \hdotsfor{4}\\ y_{1,m}, & y_{2,m}, & \ldots & y_{m-1,m} \end{vmatrix}=\partial\] und wenn wir also die ganzen rationalen Functionen \(x\), \(y\) so bestimmen, dass \[xy_{m,1}-y\partial=(-1)^{m-1}\] ist, so folgt: \[\begin{vmatrix} y_{1,1}, & y_{2,1}, & \ldots & y_{m-1,1}, & y_{m,1}\\ \frac{xy_{1,1}}{\partial}, & \frac{xy_{2,1}}{\partial}, & \ldots & \frac{xy_{m-1,1}}{\partial}, & y\\ y_{1,3}, & y_{2,3}, & \ldots & y_{m-1,3}, & 0\\ \hdotsfor{5}\\ y_{1,m}, & y_{2,m}, & \ldots & y_{m-1,m}, & 0 \end{vmatrix}=1.\]} \NFolio{W82}{196}Genügen nun die Functionen \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_m\) einer Gleichung
\[\sum_{1,m}^{\iota}y_{\iota,1}\alpha_\iota=0,\]
in welcher die ganzen rationalen Functionen \(y_{1,1}\), \(\ldots\) \(y_{m,1}\) ohne gemeinschaftlichen Theiler angenommen werden können, so setze man
\[\begin{array}{rcl} \sum_{1,m}^{\iota}y_{\iota,2}\alpha_\iota&=&\beta_2,\\ \hdotsfor{3}\\ \sum_{1,m}^{\iota}y_{\iota,m}\alpha_\iota&=&\beta_m; \end{array}\]
dann ist der Modul \([\alpha_1, \alpha_2, \ldots \alpha_m]\) völlig identisch mit dem Modul \([\beta_2, \beta_3, \ldots \beta_m]\), dessen Basis eine Function weniger enthält. Sind die Functionen \(\beta_\iota\) noch nicht rational unabhängig, so kann man sie in derselben Weise weiter reduciren, und gelangt schliesslich, falls die Functionen \(\alpha_\iota\) nicht sämmtlich verschwinden (ein Fall, welchen wir von dem Modulbegriff ganz ausschliessen wollen) zu einer irreductibeln Basis. Wir werden in der Folge unter einer Basis schlechtweg stets eine irreductible Basis verstehen.

2. Obwohl man nach dem Vorhergehenden für einen und denselben Modul sehr verschiedene irreductible Basen auffinden kann, so ist doch die Zahl der Functionen, die in einer solchen enthalten sind, stets dieselbe, da im entgegengesetzten Fall dasjenige Functionensystem, welches mehr Functionen enthält, nicht rational irreductibel sein könnte. Sind also \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_m\); \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_m\) zwei irreductible Basen desselben Moduls \(\mathfrak{a}\), so ist, da sowohl die \(\alpha_k\) als die \(\beta_k\) in \(\mathfrak{a}\) enthalten sind:
\[\alpha_k=\sum_{1,m}^{\iota}p_k^{(\iota)}\beta_\iota; \quad \beta_k=\sum_{1,m}^{\iota}q_\iota^{(k)}\alpha_\iota,\]
worin die Coefficienten \(p\), \(q\) ganze rationale Functionen von \(z\) sind. Hieraus aber folgt:
\[\sum_{1,m}^{\iota}q_\iota^{(k)}p_\iota^{(h)}=0 \text{ oder } 1,\] \NFolio{W82}{197}je nachdem \(h\) von \(k\) verschieden ist oder nicht, und daraus:
\[\sum\pm p_1^{(1)}p_2^{(2)}\ldots p_m^{(m)}.\sum\pm q_1^{(1)}q_2^{(2)}\ldots q_m^{(m)}=1,\]
und da beide Determinanten ganze rationale Functionen von \(z\) sind, so müssen sie beide \emph{constant} sein.

3. \emph{Definition.} Ein Modul \(\mathfrak{a}\) heisst durch einen Modul \(\mathfrak{b}\) \emph{theilbar}, oder \(\mathfrak{b}\) ein \emph{Theiler (Divisor)} von \(\mathfrak{a}\), \(\mathfrak{a}\) ein \emph{Vielfaches (Multiplum)} von \(\mathfrak{b}\) (\(\mathfrak{b}\) geht in \(\mathfrak{a}\) auf), wenn jede Function in \(\mathfrak{a}\) zugleich in \(\mathfrak{b}\) enthalten ist. \(\mathfrak{b}\) soll ein \emph{echter Theiler} von \(\mathfrak{a}\) heissen, wenn \(\mathfrak{a}\) durch \(\mathfrak{b}\) theilbar, aber nicht mit \(\mathfrak{b}\) identisch ist\Fn{Der Begriff der Theilbarkeit der Moduln ist der von den Zahlen her gewohnten Anschauung zuwider gebildet, insofern der Theiler einen grösseren Inhalt an Functionen enthält als das Vielfache.}.

Aus dieser Definition ergiebt sich sofort:

Ist \(\mathfrak{a}\) theilbar durch \(\mathfrak{b}\), \(\mathfrak{b}\) theilbar durch \(\mathfrak{c}\), so ist auch \(\mathfrak{a}\) theilbar durch \(\mathfrak{c}\).

4. \emph{Definition.} Der Inbegriff \(\mathfrak{m}\) aller derjenigen Functionen, welche zugleich in zwei Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) enthalten sind, bildet, falls er nicht aus der einzigen Function „Null“ besteht, einen Modul (nach der allgemeinen Definition), welcher das \emph{kleinste gemeinschaftliche Vielfache von \(\mathfrak{a}\) und \(\mathfrak{b}\)} heisst, weil jeder Modul, welcher ein Vielfaches zugleich von \(\mathfrak{a}\) und von \(\mathfrak{b}\) ist, auch ein Vielfaches von \(\mathfrak{m}\) ist. Das kleinste gemeinschaftliche Vielfache von einer beliebigen Zahl von Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) ist dem entsprechend der Inbegriff aller der Functionen, die zugleich in \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) enthalten sind. Man kann dasselbe bilden, indem man nach Belieben je zwei der Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) durch ihr kleinstes gemeinschaftliches Vielfache ersetzt.

5. \emph{Definition.} Ist \(\alpha\) eine beliebige Function in \(\mathfrak{a}\), \(\beta\) eine beliebige Function in \(\mathfrak{b}\), so bildet der Inbegriff aller Functionen von der Form \(\alpha+\beta\) einen Modul \(\mathfrak{d}\), welcher der \emph{grösste gemeinschaftliche Theiler der beiden Moduln \(\mathfrak{a}\) und \(\mathfrak{b}\) heisst.} Derselbe ist, wenn \(\mathfrak{a}\) und \(\mathfrak{b}\) endliche Moduln sind, selbst ein solcher. Ist nämlich
\[\mathfrak{a}=[\alpha_1, \alpha_2, \ldots \alpha_r], \quad \mathfrak{b}=[\beta_1, \beta_2, \ldots \beta_s],\]
so ist
\[\mathfrak{d}=[\alpha_1, \alpha_2, \ldots \alpha_r, \beta_1, \beta_2, \ldots \beta_s].\]
Nach der Definition der Theilbarkeit ist \(\mathfrak{d}\) ein Theiler sowohl von \(\mathfrak{a}\) als von \(\mathfrak{b}\). Ist umgekehrt \(\mathfrak{d}'\) ein Theiler von \(\mathfrak{a}\) und von \(\mathfrak{b}\), so sind die Functionen \NFolio{W82}{198}\(\alpha\) sowohl als die Functionen \(\beta\), mithin auch die Functionen \(\alpha+\beta\) in \(\mathfrak{d}'\) enthalten; daher ist \(\mathfrak{d}\) durch \(\mathfrak{d}'\) theilbar.

Die Definition des grössten gemeinschaftlichen Theilers einer beliebigen Anzahl von Moduln ergiebt sich hiernach von selbst.

6. \emph{Definition.} Ist \(\mathfrak{a}\) ein Modul, \(\alpha\) jede Function in \(\mathfrak{a}\) und \(\mu\) eine beliebige Function in \(\Omega\), so verstehen wir unter dem Product \(\mu\mathfrak{a}\) oder \(\mathfrak{a}\mu\) den Inbegriff aller Functionen \(\mu\alpha\), welcher wieder ein Modul ist. Ist
\[\mathfrak{a}=[\alpha_1, \alpha_2, \ldots \alpha_r]\]
ein endlicher Modul, so ist
\[\mu\mathfrak{a}=[\mu\alpha_1, \mu\alpha_2, \ldots \mu\alpha_r],\]
also ebenfalls ein endlicher Modul, und aus \(\mu\mathfrak{a}=\mu\mathfrak{b}\) folgt \(\mathfrak{a}=\mathfrak{b}\), wenn \(\mu\) von Null verschieden ist.

7. \emph{Definition.} Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei Moduln, \(\alpha\), \(\beta\) sämmtliche Functionen in \(\mathfrak{a}\), resp. in \(\mathfrak{b}\), so verstehen wir unter dem \emph{Product}
\[\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}=\mathfrak{c}\]
den Inbegriff aller Producte einer Function \(\alpha\) und einer Function \(\beta\) und aller Summen solcher Producte, also sämmtlicher Functionen, welche durch das Zeichen
\[\gamma=\sum\alpha\beta\]
bezeichnet werden können.

Dieses Functionensystem bildet jederzeit einen Modul, und zwar einen endlichen, wenn \(\mathfrak{a}\) und \(\mathfrak{b}\) solche sind. Sind nämlich \(\mathfrak{a}\) und \(\mathfrak{b}\) so definirt, wie in 5., so bilden die \(r.s\) Functionen \(\alpha_\iota\beta_\varkappa\) eine, wenn auch reductible, Basis von \(\mathfrak{c}\). Ein Product aus beliebig vielen Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) erklärt sich hiernach von selbst, und es gilt für dasselbe der Fundamentalsatz der Multiplication von der Vertauschbarkeit der Factoren. Sind die einzelnen Functionen\Sic{d139} eines solchen Products, deren Anzahl \(m\) sei, einander gleich und \(=\mathfrak{a}\), so wird dasselbe mit \(\mathfrak{a}^m\) bezeichnet, und es ist
\[\mathfrak{a}^{m+m'}=\mathfrak{a}^m\mathfrak{a}^{m'}.\]

Im Allgemeinen ist ein Product \(\mathfrak{a}\mathfrak{b}\) \emph{nicht} durch \(\mathfrak{a}\) theilbar. Dagegen gilt der Satz, dessen Beweis sich unmittelbar aus der Definition ergiebt:

\emph{Ist \(\mathfrak{a}\) theilbar durch \(\mathfrak{a}_1\), \(\mathfrak{b}\) durch \(\mathfrak{b}_1\), so ist \(\mathfrak{a}\mathfrak{b}\) theilbar durch \(\mathfrak{a}_1\mathfrak{b}_1\).}

8. \emph{Definition.} Unter dem Quotienten \(\frac{\mathfrak{b}}{\mathfrak{a}}\) zweier Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) soll der Inbegriff aller derjenigen Functionen \(\gamma\) verstanden werden, welche die Eigenschaft \NFolio{W82}{199}haben, dass \(\gamma\mathfrak{a}\) durch \(\mathfrak{b}\) theilbar ist. Dieser Quotient ist, falls er nicht aus der einzigen Function „Null“ besteht, ein Modul \(\mathfrak{c}\), was sofort aus der Definition erhellt. Das Product \(\frac{\mathfrak{b}}{\mathfrak{a}}\cdot\mathfrak{a}\) ist jederzeit durch \(\mathfrak{b}\) theilbar, wenn auch nicht immer gleich \(\mathfrak{b}\).

\Head{\SecMark{W82-s5}{§ 5. Congruenzen}§ 5.}
\Head{Congruenzen.}
Zwei Functionen \(\alpha\), \(\beta\) heissen \emph{congruent} nach dem Modul \(\mathfrak{a}\)
\[\alpha\equiv\beta\Mod{\mathfrak{a}},\]
wenn die Differenz der beiden Functionen, \(\alpha-\beta\), in dem Modul \(\mathfrak{a}\) enthalten ist.

Aus dieser Definition ergeben sich unmittelbar die folgenden Sätze:

1. Ist \(\alpha\equiv\beta\), \(\beta\equiv\gamma\Mod{\mathfrak{a}}\), so ist \(\alpha\equiv\gamma\Mod{\mathfrak{a}}\).

2. Ist \(\mathfrak{d}\) irgend ein Theiler von \(\mathfrak{a}\), so folgt aus \(\alpha\equiv\beta\Mod{\mathfrak{a}}\), dass auch \(\alpha\equiv\beta\Mod{\mathfrak{d}}\) ist.

3. Ist \(\alpha\equiv\beta\Mod{\mathfrak{a}}\), \(\mu\) eine beliebige Function in \(\Omega\), so folgt \(\mu\alpha\equiv\mu\beta\Mod{\mu\mathfrak{a}}\), und umgekehrt folgt aus der letzteren Congruenz die erstere, wenn \(\mu\) von Null verschieden.

4. Ist \(\alpha\equiv\beta\), \(\alpha_1\equiv\beta_1\Mod{\mathfrak{a}}\), so ist auch \(\alpha\pm\alpha_1\equiv\beta\pm\beta_1\Mod{\mathfrak{a}}\).

Sind \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_m\) beliebig gegebene Functionen in \(\Omega\), \(c_1\), \(c_2\), \(\ldots\) \(c_m\) \emph{willkürliche Constanten}, so heisst der Inbegriff aller Functionen von der Form
\[c_1\lambda_1+c_2\lambda_2+\cdots+c_m\lambda_m\]
eine \emph{Schaar} und wird mit \((\lambda_1, \lambda_2, \ldots \lambda_m)\) bezeichnet. Das Functionensystem \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_m\) heisst \emph{die Basis der Schaar.} Die Functionen \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_m\) heissen \emph{linear unabhängig} oder ihr System \emph{linear irreductibel}, wenn eine Gleichung (Identität) von der Form
\[c_1\lambda_1+c_2\lambda_2+\cdots+c_m\lambda_m=0\]
nicht anders bestehen kann, als wenn die constanten Coefficienten \(c_1\), \(c_2\), \(\ldots\) \(c_m\) alle verschwinden.

Hiernach gilt der Satz, \emph{dass jede Schaar eine linear irreductible Basis besitzt.} Denn ist \(c_1\lambda_1+c_2\lambda_2+\cdots+c_m\lambda_m=0\) und \(c_1\) von Null verschieden, so ist die Schaar \((\lambda_1, \lambda_2, \ldots \lambda_m)\) identisch mit der Schaar \((\lambda_2, \lambda_3, \ldots \lambda_m)\), deren Basis eine Function weniger enthält. Ist diese noch nicht linear irreductibel, so kann man auf die gleiche Weise weiterschliessen. Auch hier soll in \NFolio{W82}{200}der Folge unter einer Basis schlechtweg eine irreductible Basis verstanden sein. Die Anzahl der Functionen, welche in einer irreductiblen Basis einer Schaar enthalten sind, ist stets dieselbe und heisst die \emph{Dimension} der Schaar. Ist \(m\) die Dimension, so heisst die Schaar auch eine \emph{\(m\)-fache.} Irgend \(m\) Functionen einer solchen Schaar bilden eine irreductible Basis derselben dann und nur dann, wenn sie linear unabhängig sind.

Die Functionen \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_m\) heissen \emph{linear unabhängig in Bezug auf den Modul} \(\mathfrak{a}\), wenn eine Congruenz von der Form
\[c_1\lambda_1+c_2\lambda_2+\cdots+c_m\lambda_m\equiv 0\Mod{\mathfrak{a}}\]
für keine anderen als verschwindende constante Coefficienten \(c_1\), \(c_2\), \(\ldots\) \(c_m\) besteht. Zwei Summen von der Form \(\sum c_\iota\lambda_\iota\) mit verschiedenen Werthen der constanten Coefficienten \(c_\iota\) sind dann auch stets incongruent nach dem Modul \(\mathfrak{a}\).

Es seien nun \(\mathfrak{a}\) und \(\mathfrak{b}\) zwei Moduln, und es werde \emph{zunächst} angenommen, es existiren in \(\mathfrak{b}\) nur eine endliche Anzahl von Functionen \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_m\), welche nach dem Modul \(\mathfrak{a}\) linear unabhängig sind. Jede Function \(\beta\) in \(\mathfrak{b}\) genügt dann einer und nur einer Congruenz von der Form
\[\beta\equiv c_1\lambda_1+c_2\lambda_2+\cdots+c_m\lambda_m\Mod{\mathfrak{a}}\]
mit constanten Coefficienten \(c_1\), \(c_2\), \(\ldots\) \(c_m\). Die Schaar \((\lambda_1, \lambda_2, \ldots \lambda_m)\) kann daher ein \emph{vollständiges Restsystem des Moduls \(\mathfrak{b}\) nach dem Modul \(\mathfrak{a}\)} und \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_m\) eine \emph{Basis} desselben genannt werden, und man kann in symbolischer Bezeichnung setzen:
\[\mathfrak{b}\equiv(\lambda_1, \lambda_2, \ldots \lambda_m)\Mod{\mathfrak{a}}.\]

Wählt man in \(\mathfrak{b}\) irgend ein System von \(m\) Functionen \(\lambda_1'\), \(\lambda_2'\), \(\ldots\) \(\lambda_m'\) aus, so gelten \(m\) Congruenzen
\[\lambda_h'\equiv\sum^{\iota}k_{h,\iota}\lambda_\iota\Mod{\mathfrak{a}}\]
mit constanten \(k_{h,\iota}\), und dies System bildet dann und nur dann eine Basis eines vollständigen Restsystems von \(\mathfrak{b}\) nach \(\mathfrak{a}\), wenn die Determinante
\[\sum\pm k_{1,1}k_{2,2}\ldots k_{m,m}\]
von Null verschieden ist.

\Head{\SecMark{W82-s6}{§ 6. Norm eines Moduls in Bezug auf einen andern}§ 6.}
\Head{Norm eines Moduls in Bezug auf einen andern.}
Ist \((\lambda_1, \lambda_2, \ldots \lambda_m)\) ein beliebiges vollständiges Restsystem eines Moduls \(\mathfrak{b}\) in Bezug auf einen andern \(\mathfrak{a}\), so ergiebt sich, weil \(z\mathfrak{b}\) durch \(\mathfrak{b}\) \NFolio{W82}{201}theilbar ist, ein ganz bestimmtes System von \(m^2\) Constanten \(c_{h,k}\), durch welches die Congruenzen erfüllt werden:
\[\left.\begin{array}{rcl} z\lambda_1&\equiv&c_{1,1}\lambda_1+c_{2,1}\lambda_2+\cdots+c_{m,1}\lambda_m\\ z\lambda_2&\equiv&c_{1,2}\lambda_1+c_{2,2}\lambda_2+\cdots+c_{m,2}\lambda_m\\ \hdotsfor{3}\\ z\lambda_m&\equiv&c_{1,m}\lambda_1+c_{2,m}\lambda_2+\cdots+c_{m,m}\lambda_m \end{array}\right\}\Mod{\mathfrak{a}}\]
und durch Auflösung dieses Systems erkennt man, dass jede Function \(\lambda_\iota\), und mithin jede Function \(\beta\) des Moduls \(\mathfrak{b}\) durch Multiplication mit der ganzen rationalen Function \(m^{\text{ten}}\) Grades von \(z\)
\[(\mathfrak{b}, \mathfrak{a})=(-1)^m\begin{vmatrix} c_{1,1}-z, & c_{2,1}, & \ldots & c_{m,1}\\ c_{1,2}, & c_{2,2}-z, & \ldots & c_{m,2}\\ \hdotsfor{4}\\ c_{1,m}, & c_{2,m}, & \ldots & c_{m,m}-z \end{vmatrix}\]
in eine Function des Moduls \(\mathfrak{a}\) verwandelt wird. Diese Function \((\mathfrak{b}, \mathfrak{a})\) ist, wie sich aus dem Multiplicationssatz der Determinanten leicht ergiebt, von der Wahl der Basis \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_m\) unabhängig, also nur von den beiden Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) abhängig und soll die \emph{Norm von \(\mathfrak{a}\) in Bezug auf \(\mathfrak{b}\)} genannt werden.

Ist jede Function in \(\mathfrak{b}\) zugleich in \(\mathfrak{a}\) enthalten, also \(\mathfrak{b}\) durch \(\mathfrak{a}\) theilbar, so ist \(m=0\) und \((\mathfrak{b}, \mathfrak{a})=1\) zu setzen. Wenn dagegen \(\mathfrak{b}\) \emph{nicht}, wie oben angenommen, eine endliche Anzahl in Bezug auf \(\mathfrak{a}\) linear unabhängiger Functionen enthält, dann soll festgesetzt werden, dass \((\mathfrak{b}, \mathfrak{a})=0\) sei.

1. Ist \(\mathfrak{m}\) das kleinste gemeinschaftliche Vielfache, \(\mathfrak{d}\) der grösste gemeinschaftliche Theiler von \(\mathfrak{a}\) und \(\mathfrak{b}\), so ist jede Congruenz zwischen Functionen des Moduls \(\mathfrak{b}\) in Bezug auf den Modul \(\mathfrak{a}\) vollkommen gleichbedeutend mit der Congruenz derselben Functionen nach dem Modul \(\mathfrak{m}\); andererseits ist jede Function in \(\mathfrak{b}\) einer Function in \(\mathfrak{d}\) und umgekehrt jede Function in \(\mathfrak{d}\) einer Function in \(\mathfrak{b}\) congruent nach dem Modul \(\mathfrak{a}\). Aus diesen Bemerkungen ergiebt sich sofort der wichtige Satz:
\[(\mathfrak{b}, \mathfrak{a})=(\mathfrak{b}, \mathfrak{m})=(\mathfrak{d}, \mathfrak{a}),\]
welcher auch richtig bleibt, wenn \((\mathfrak{b}, \mathfrak{a})=0\) ist.

2. \emph{Ist der Modul \(\mathfrak{a}\) theilbar durch den Modul \(\mathfrak{b}\), dieser durch den dritten Modul \(\mathfrak{c}\), so ist}
\[(\mathfrak{c}, \mathfrak{a})=(\mathfrak{c}, \mathfrak{b})(\mathfrak{b}, \mathfrak{a}).\]
Der Satz ist offenbar richtig, wenn von den beiden Normen \((\mathfrak{c}, \mathfrak{b})\), \((\mathfrak{b}, \mathfrak{a})\) \NFolio{W82}{202}eine verschwindet. Ist dies nicht der Fall und ist
\[\begin{aligned} \mathfrak{c}&\equiv(\varrho_1, \varrho_2, \ldots \varrho_r)\Mod{\mathfrak{b}},\\ \mathfrak{b}&\equiv(\lambda_1, \lambda_2, \ldots \lambda_s)\Mod{\mathfrak{a}}, \end{aligned}\]
so sind die Functionen \(\varrho_1\), \(\varrho_2\), \(\ldots\) \(\varrho_r\), \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_s\) zusammengenommen linear unabhängig nach dem Modul \(\mathfrak{a}\); denn ist
\[\sum^{\iota}c_\iota\varrho_\iota+\sum^{\iota}c_\iota'\lambda_\iota\equiv 0\Mod{\mathfrak{a}},\]
so folgt, da \(\mathfrak{a}\) durch \(\mathfrak{b}\) theilbar ist und die Functionen \(\lambda_\iota\) in \(\mathfrak{b}\) enthalten sind,
\[\begin{aligned} \sum^{\iota}c_\iota\varrho_\iota&\equiv 0\Mod{\mathfrak{b}}, \text{ mithin } c_\iota=0,\\ \sum^{\iota}c_\iota'\lambda_\iota&\equiv 0\Mod{\mathfrak{a}}, \text{ mithin } c_\iota'=0. \end{aligned}\]
Da ferner jede Function \(\gamma\) in \(\mathfrak{c}\) einer Congruenz von der Form genügt:
\[\gamma\equiv\sum c_\iota\varrho_\iota+\sum c_\iota'\lambda_\iota\Mod{\mathfrak{a}},\]
so ist die \((r+s)\)-fache Schaar \((\varrho_1,\penalty300  \varrho_2,\penalty300  \ldots \varrho_r,\penalty300  \lambda_1,\penalty300  \lambda_2,\penalty300  \ldots \lambda_s)\) ein vollständiges Restsystem von \(\mathfrak{c}\) nach \(\mathfrak{a}\), oder
\[\mathfrak{c}\equiv(\varrho_1, \varrho_2, \ldots \varrho_r, \lambda_1, \lambda_2, \ldots \lambda_s)\Mod{\mathfrak{a}}.\]
Ist daher
\[\begin{array}{rcl} z\varrho_1&=&e_{1,1}\varrho_1+\cdots+e_{r,1}\varrho_r+\beta_1\\ \hdotsfor{3}\\ z\varrho_r&=&e_{1,r}\varrho_1+\cdots+e_{r,r}\varrho_r+\beta_r, \end{array}\]
worin die \(e_{\iota,\varkappa}\) Constanten, die \(\beta_\iota\) Functionen in \(\mathfrak{b}\) sind, also:
\[(\mathfrak{c}, \mathfrak{b})=(-1)^r\begin{vmatrix} e_{1,1}-z, & \ldots & e_{r,1}\\ \hdotsfor{3}\\ e_{1,r}, & \ldots & e_{r,r}-z \end{vmatrix},\]
ferner:
\[\left.\begin{array}{rcl} \beta_1&\equiv&h_{1,1}\lambda_1+\cdots+h_{s,1}\lambda_s\\ \hdotsfor{3}\\ \beta_r&\equiv&h_{1,r}\lambda_1+\cdots+h_{s,r}\lambda_s\\ z\lambda_1&\equiv&c_{1,1}\lambda_1+\cdots+c_{s,1}\lambda_s\\ \hdotsfor{3}\\ z\lambda_s&\equiv&c_{1,s}\lambda_1+\cdots+c_{s,s}\lambda_s \end{array}\right\}\Mod{\mathfrak{a}}\]
mit constanten Coefficienten \(h_{\iota,\varkappa}\), \(c_{\iota,\varkappa}\), also
\[(\mathfrak{b}, \mathfrak{a})=(-1)^s\begin{vmatrix} c_{1,1}-z, & \ldots & c_{s,1}\\ \hdotsfor{3}\\ c_{1,s}, & \ldots & c_{s,s}-z \end{vmatrix},\] \NFolio{W82}{203}so folgt:
\[\left.\begin{array}{rcll} z\varrho_1&\equiv&e_{1,1}\varrho_1+\cdots+e_{r,1}\varrho_r&+h_{1,1}\lambda_1+\cdots+h_{s,1}\lambda_s\\ \hdotsfor{4}\\ z\varrho_r&\equiv&e_{1,r}\varrho_1+\cdots+e_{r,r}\varrho_r&+h_{1,r}\lambda_1+\cdots+h_{s,r}\lambda_s\\ z\lambda_1&\equiv&&c_{1,1}\lambda_1+\cdots+c_{s,1}\lambda_s\\ \hdotsfor{4}\\ z\lambda_s&\equiv&&c_{1,s}\lambda_1+\cdots+c_{s,s}\lambda_s \end{array}\right\}\Mod{\mathfrak{a}}\]
und hieraus
\[(\mathfrak{c}, \mathfrak{a})=(-1)^{r+s}\begin{vmatrix} e_{1,1}-z, & \ldots & e_{r,1}, & h_{1,1}, & \ldots & h_{s,1}\\ \hdotsfor{6}\\ e_{1,r}, & \ldots & e_{r,r}-z, & h_{1,r}, & \ldots & h_{s,r}\\ 0 & \ldots & 0 & c_{1,1}-z, & \ldots & c_{s,1}\\ \hdotsfor{6}\\ 0 & \ldots & 0 & c_{1,s}, & \ldots & c_{s,s}-z \end{vmatrix}=(\mathfrak{c}, \mathfrak{b})(\mathfrak{b}, \mathfrak{a}).\]

3. Wenn die Basis-Functionen \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_s\) eines endlichen Moduls \(\mathfrak{b}=[\beta_1, \beta_2, \ldots \beta_s]\) durch Multiplication mit von Null verschiedenen ganzen rationalen Functionen von \(z\) in Functionen eines Moduls \(\mathfrak{a}\) verwandelt werden können, so ist die Norm von \(\mathfrak{a}\) in Bezug auf \(\mathfrak{b}\), \((\mathfrak{b}, \mathfrak{a})\) von Null verschieden. Zugleich ist das kleinste gemeinschaftliche Vielfache von \(\mathfrak{a}\) und \(\mathfrak{b}\) ein endlicher Modul \(\mathfrak{m}\), von dem eine irreductible Basis in der Form angenommen werden kann:
\[\begin{array}{rcl} \mu_1&=&a_{1,1}\beta_1,\\ \mu_2&=&a_{1,2}\beta_1+a_{2,2}\beta_2,\\ \hdotsfor{3}\\ \mu_s&=&a_{1,s}\beta_1+a_{2,s}\beta_2+\cdots+a_{s,s}\beta_s, \end{array}\]
worin die Coefficienten \(a_{\iota,\varkappa}\) ganze rationale Functionen von \(z\) sind, und zwar so, dass
\[(\mathfrak{b}, \mathfrak{a})=a_{1,1}a_{2,2}\ldots a_{s,s}.\]

Zum Beweise dieses wichtigen Theorems nehmen wir an, es sei \(\mathfrak{a}_1\) der grösste gemeinschaftliche Theiler von \(\mathfrak{a}\) und \([\beta_1]\), \(\mathfrak{a}_2\) der von \(\mathfrak{a}_1\) und \([\beta_2]\) u. s. f., so dass \(\mathfrak{a}_r\) der Inbegriff aller Functionen von der Form
\[\alpha_r=\alpha+y_1\beta_1+\cdots+y_r\beta_r\]
ist, wo \(\alpha\) eine Function in \(\mathfrak{a}\), \(y_1\), \(\ldots\) \(y_r\) ganze rationale Functionen von \(z\) sind. Es ist dann \(\mathfrak{a}_s\) der grösste gemeinschaftliche Theiler von \(\mathfrak{a}\) und \(\mathfrak{b}\). Da nun jeder Modul \(\mathfrak{a}_r\) durch den folgenden \(\mathfrak{a}_{r+1}\) theilbar ist, so folgt aus \NFolio{W82}{204}1. und 2.
\[(\mathfrak{b}, \mathfrak{a})=(\mathfrak{a}_s, \mathfrak{a})=(\mathfrak{a}_s, \mathfrak{a}_{s-1})(\mathfrak{a}_{s-1}, \mathfrak{a}_{s-2})\ldots(\mathfrak{a}_1, \mathfrak{a}),\]
und es handelt sich also noch um die Bestimmung von \((\mathfrak{a}_r, \mathfrak{a}_{r-1})\). Es ist aber
\[\alpha_r=\alpha_{r-1}+y_r\beta_r\equiv y_r\beta_r\Mod{\mathfrak{a}_{r-1}},\]
und nach der Voraussetzung giebt es eine von Null verschiedene ganze rationale Function \(x_r\) von \(z\), für welche
\[x_r\beta_r\equiv 0\Mod{\mathfrak{a}},\]
also auch
\[x_r\beta_r\equiv 0\Mod{\mathfrak{a}_{r-1}}.\]
Ist nun \(a_{r,r}\) unter allen der letzteren Congruenz genügenden Functionen \(x_r\) eine von möglichst niedrigem Grade \(m_r\), die zugleich so angenommen sei, dass der Coefficient der höchsten Potenz von \(z=1\) ist, so sind alle andern dieser Congruenz genügenden Functionen \(x_r\) durch \(a_{r,r}\) theilbar; denn es ist für ein beliebiges ganzes rationales \(q\)
\[(x_r-qa_{r,r})\beta_r\equiv 0\Mod{\mathfrak{a}_{r-1}},\]
und wenn \(x_r\) nicht durch \(a_{r,r}\) theilbar ist, so lässt sich \(q\) so wählen, dass \(x_r-qa_{r,r}\) von niedrigerem Grade wird als \(a_{r,r}\), gegen die Voraussetzung.

Setzt man also
\[y_r=qa_{r,r}+b_{r,r}\]
und bestimmt \(q\) so, dass der Grad von \(b_{r,r}\) kleiner als \(m_r\) wird, so folgt:
\[\alpha_r\equiv b_{r,r}\beta_r\Mod{\mathfrak{a}_{r-1}}\]
und hieraus
\[\mathfrak{a}_r\equiv(\beta_r, z\beta_r, \ldots z^{m_r-1}\beta_r)\Mod{\mathfrak{a}_{r-1}}.\]
Wenn man daher für den Augenblick setzt:
\[\begin{aligned} a_{r,r}&=c_0+c_1z+\cdots+c_{m_r-1}z^{m_r-1}+z^{m_r},\\ \lambda_k&=z^{k-1}\beta_r, \end{aligned}\]
so folgt:
\[\begin{gathered} z\lambda_1=\lambda_2, \quad z\lambda_2=\lambda_3, \quad \ldots\\ z\lambda_{m_r}\equiv-c_0\lambda_1-c_1\lambda_2-\cdots-c_{m_r-1}\lambda_{m_r}\Mod{\mathfrak{a}_{r-1}} \end{gathered}\]
also:
\[(\mathfrak{a}_r, \mathfrak{a}_{r-1})=(-1)^{m_r}\begin{vmatrix} -z, & 1, & 0, & \ldots & 0\\ 0, & -z, & 1, & \ldots & 0\\ \hdotsfor{5}\\ 0, & 0, & 0, & \ldots & 1\\ -c_0, & -c_1, & -c_2, & \ldots & -c_{m_r-1}-z \end{vmatrix}=a_{r,r}.\] \NFolio{W82}{205}Hieraus ergiebt sich wie in 2., dass das Functionensystem
\[\begin{array}{llll} \beta_1, & z\beta_1, & \ldots & z^{m_1-1}\beta_1,\\ \beta_2, & z\beta_2, & \ldots & z^{m_2-1}\beta_2,\\ \hdotsfor{4}\\ \beta_s, & z\beta_s, & \ldots & z^{m_s-1}\beta_s, \end{array}\]
eine Basis eines vollständigen Restsystems von \(\mathfrak{b}\) nach \(\mathfrak{a}\) bildet, und dass
\[(\mathfrak{b}, \mathfrak{a})=a_{1,1}a_{2,2}\ldots a_{s,s}\]
vom Grade
\[m=m_1+m_2+\cdots+m_s\]
ist.

Da nun \(a_{r,r}\beta_r\equiv 0\Mod{\mathfrak{a}_{r-1}}\), so lässt sich eine Function \(\mu_r\) in \(\mathfrak{a}\) und ganze rationale Functionen \(a_{k,r}\) so bestimmen, dass
\[\mu_r=a_{1,r}\beta_1+a_{2,r}\beta_2+\cdots+a_{rr}\beta_r\text{\Sic{d140}}\]
wird; die auf diese Weise bestimmten Functionen
\[\begin{array}{rcl} \mu_1&=&a_{1,1}\beta_1,\\ \mu_2&=&a_{1,2}\beta_1+a_{2,2}\beta_2,\\ \hdotsfor{3}\\ \mu_s&=&a_{1,s}\beta_1+a_{2,s}\beta_2+\cdots+a_{s,s}\beta_s \end{array}\]
sind, da keine der Functionen \(a_{1,1}\), \(\ldots\) \(a_{s,s}\) verschwindet, rational unabhängig und sind sämmtlich zugleich in \(\mathfrak{a}\) und in \(\mathfrak{b}\), also auch in dem kleinsten gemeinschaftlichen Vielfachen \(\mathfrak{m}\) dieser beiden Moduln enthalten. Es ist noch nachzuweisen, dass dieselben eine Basis von \(\mathfrak{m}\) bilden.

Es sei \(\mathfrak{m}_r\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{a}\) und \([\beta_1, \beta_2, \ldots \beta_r]\), \(\mathfrak{m}_s=\mathfrak{m}\), so dass unter den Moduln \(\mathfrak{m}_1\), \(\mathfrak{m}_2\), \(\ldots\) \(\mathfrak{m}_s\) jeder durch alle folgenden, also auch durch \(\mathfrak{m}\) theilbar ist, und
\[\nu_r=z_1\beta_1+z_2\beta_2+\cdots+z_r\beta_r\]
eine Function in \(\mathfrak{m}_r\), also auch in \(\mathfrak{a}\).

Es ist hiernach
\[z_r\beta_r\equiv 0\Mod{\mathfrak{a}_{r-1}},\]
also
\[z_r=x_ra_{r,r},\]
worin \(x_r\) eine ganze rationale Function bedeutet. Daher ist
\[\nu_r-x_r\mu_r\equiv 0\Mod{\mathfrak{m}_{r-1}}, \quad \nu_1-x_1\mu_1=0,\]
woraus folgt:
\[\nu_r=x_1\mu_1+x_2\mu_2+\cdots+x_r\mu_r,\] \NFolio{W82}{206}also:
\[\begin{aligned} \mathfrak{m}_r&=[\mu_1, \mu_2, \ldots \mu_r],\\ \mathfrak{m}&=[\mu_1, \mu_2, \ldots \mu_s], \end{aligned}\]
w. z. b. w.

Hiernach enthält eine irreductible Basis des Moduls \(\mathfrak{m}\) genau ebenso viele Functionen wie eine irreductible Basis von \(\mathfrak{b}\). Wählt man statt der Basis \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_s\) eine andere \(\mu_1'\), \(\mu_2'\), \(\ldots\) \(\mu_s'\), so lässt sich \(\mu_1'\), \(\mu_2'\), \(\ldots\) \(\mu_s'\) in der Form ausdrücken
\[\mu_k'=a_{1,k}'\beta_1+a_{2,k}'\beta_2+\cdots+a_{s,k}'\beta_s\]
mit ganzen rationalen Coefficienten \(a_{\iota,k}'\), und aus \Go{de-W82-s4}{§ 4}, 2. ergiebt sich
\[(\mathfrak{b}, \mathfrak{a})=\text{const.}\sum\pm a_{1,1}'a_{2,2}'\ldots a_{s,s}'.\]

4. Machen wir ins Besondere die Annahme, es sei \(\mathfrak{a}\) gleichfalls ein endlicher Modul, der eine irreductible Basis von ebenso vielen Functionen besitzt wie \(\mathfrak{b}\), und es sei ausserdem \(\mathfrak{a}\) theilbar durch \(\mathfrak{b}\), dann lassen sich, wenn
\[\mathfrak{a}=[\alpha_1, \alpha_2, \ldots \alpha_s]\]
ist, die ganzen rationalen Functionen \(b_{\iota,k}\) von \(z\) so bestimmen, dass
\[\alpha_k=b_{1,k}\beta_1+b_{2,k}\beta_2+\cdots+b_{s,k}\beta_s,\]
und die Voraussetzung von 3., dass die Functionen \(\beta_\iota\) durch Multiplication mit ganzen rationalen Functionen von \(z\) in Functionen des Moduls \(\mathfrak{a}\) verwandelt werden können, ist erfüllt, wie man durch Auflösung dieses Gleichungssystems erkennt. Zugleich ist hier \(\mathfrak{a}\) selbst das kleinste gemeinschaftliche Vielfache von \(\mathfrak{a}\) und \(\mathfrak{b}\), und daraus ergiebt sich
\[(\mathfrak{b}, \mathfrak{a})=\text{const.}\sum\pm b_{1,1}b_{2,2}\ldots b_{n,n}.\text{\Sic{d141}}\]

5. Ist \(\mathfrak{m}\) das kleinste gemeinschaftliche Vielfache zweier Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) und \(\nu\) eine beliebige Function in \(\Omega\), so ist, wie sich aus der Definition ohne Schwierigkeit ergiebt, \(\nu\mathfrak{m}\) das kleinste gemeinschaftliche Vielfache von \(\nu\mathfrak{a}\) und \(\nu\mathfrak{b}\). Ist \((\mathfrak{b}, \mathfrak{a})=0\), so ist auch \((\nu\mathfrak{b}, \nu\mathfrak{a})=0\). Ist aber \((\mathfrak{b}, \mathfrak{a})\) und \(\nu\) von Null verschieden, so ergiebt sich
\[(\nu\mathfrak{b}, \nu\mathfrak{a})=(\mathfrak{b}, \mathfrak{a}),\]
wenn man in 3. die Basis-Functionen \(\mu_\iota\), \(\beta_\iota\) von \(\mathfrak{m}\) und \(\mathfrak{b}\) durch \(\nu\mu_\iota\), \(\nu\beta_\iota\) ersetzt.

\Head{\SecMark{W82-s7}{§ 7. Die Ideale in o}§ 7.}
\Head{Die Ideale in \(\mathfrak{o}\).}
Ein System \(\mathfrak{a}\) von \emph{ganzen} Functionen von \(z\) im Körper \(\Omega\) heisst ein \emph{Ideal}, wenn es die beiden folgenden Bedingungen erfüllt:

\NFolio{W82}{207}I. Summe und Differenz je zweier Functionen in \(\mathfrak{a}\) ergeben wieder eine Function in \(\mathfrak{a}\).

II. Das Product einer jeden Function in \(\mathfrak{a}\) mit einer jeden Function in \(\mathfrak{o}\) (\Go{de-W82-s3}{§ 3}) ist wieder eine Function in \(\mathfrak{a}\).

Jedes Ideal ist also zugleich ein Modul und alle für die Moduln erklärten Begriffe und Bezeichnungen können auf die Ideale angewandt werden.

Der Modul \(\mathfrak{o}\) (das System aller ganzen Functionen von \(z\)) ist selbst ein Ideal, und \emph{jedes Ideal ist durch \(\mathfrak{o}\) theilbar.} Ebenso ist, wenn \(\mu\) eine beliebige von Null verschiedene Function in \(\mathfrak{o}\) bedeutet, der Modul \(\mathfrak{o}\mu\) (das System aller durch \(\mu\) theilbaren ganzen Functionen) ein Ideal. Ein solches Ideal soll ein \emph{Hauptideal} genannt werden. Ist \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_n\) eine Basis von \(\mathfrak{o}\), so ist
\[\mathfrak{o}\mu=[\omega_1\mu, \omega_2\mu, \ldots \omega_n\mu]\]
und \(\mathfrak{o}\mu\) ist das kleinste gemeinschaftliche Vielfache von \(\mathfrak{o}\) und \(\mathfrak{o}\mu\). Daher ist nach \Go{de-W82-s6}{§ 6}, 4. und nach der Definition (4.) in \Go{de-W82-s2}{§ 2}:
\[(\mathfrak{o}, \mathfrak{o}\mu)=\text{const.}N(\mu) \tag{1.}\]
und mithin von Null verschieden.

Ist \(\mathfrak{a}\) irgend ein Ideal und \(\alpha\) eine beliebige Function in \(\mathfrak{a}\), so ist (wegen II.) das Hauptideal \(\mathfrak{o}\alpha\) theilbar durch \(\mathfrak{a}\), und mithin nach \Go{de-W82-s6}{§ 6}, 2.:
\[(\mathfrak{o}, \mathfrak{o}\alpha)=(\mathfrak{o}, \mathfrak{a})(\mathfrak{a}, \mathfrak{o}\alpha), \tag{2.}\]
mithin auch \((\mathfrak{o}, \mathfrak{a})\) von Null verschieden. Da nun wieder \(\mathfrak{a}\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{a}\) und \(\mathfrak{o}\) ist, so besitzt \(\mathfrak{a}\) nach \Go{de-W82-s6}{§ 6}, 3. eine irreductible Basis, welche aus \(n\) ganzen Functionen \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) besteht, die demnach auch eine Basis des Körpers \(\Omega\) bilden.

Die Norm von \(\mathfrak{a}\) in Bezug auf \(\mathfrak{o}\), d. h. die ganze rationale Function \((\mathfrak{o}, \mathfrak{a})\) von \(z\) soll die \emph{Norm des Ideals} \(\mathfrak{a}\) genannt und mit \(N(\mathfrak{a})\) bezeichnet werden. Der Grad dieser ganzen rationalen Function heisst zugleich der \emph{Grad des Ideals} \(\mathfrak{a}\).

Ist
\[\mathfrak{a}=[\alpha_1, \alpha_2, \ldots \alpha_n], \quad \mathfrak{o}=[\omega_1, \omega_2, \ldots \omega_n]\]
und
\[\begin{array}{rcl} \alpha_1&=&a_{1,1}\omega_1+a_{2,1}\omega_2+\cdots+a_{n,1}\omega_n,\\ \alpha_2&=&a_{1,2}\omega_1+a_{2,2}\omega_2+\cdots+a_{n,2}\omega_n,\\ \hdotsfor{3}\\ \alpha_n&=&a_{1,n}\omega_1+a_{2,n}\omega_2+\cdots+a_{n,n}\omega_n \end{array}\] \NFolio{W82}{208}mit ganzen rationalen Coefficienten \(a_{\iota,\varkappa}\), so ergiebt sich aus \Go{de-W82-s6}{§ 6}, 4.:
\[N(\mathfrak{a})=\text{const.}\sum\pm a_{1,1}a_{2,2}\ldots a_{n,n}. \tag{3.}\]
Da jede Function in \(\mathfrak{o}\), also auch die Function „\(1\)“ durch Multiplication mit \(N(\mathfrak{a})\) in eine Function des Ideals \(\mathfrak{a}\) verwandelt wird, so ist \(N(\mathfrak{a})\) stets eine Function in \(\mathfrak{a}\).

Die Norm des Ideals \(\mathfrak{o}\) ist gleich \(1\) und umgekehrt ist \(\mathfrak{o}\) das einzige Ideal, welches diese Eigenschaft hat. Auch ist \(\mathfrak{o}\) das einzige Ideal, welches die Function „\(1\)“ (oder eine Constante) enthält.

Ist \(\alpha\) eine Function in \(\mathfrak{a}\), so folgt aus (1.), (2.), (3.):
\[N(\alpha)=\text{const.}N(\mathfrak{a})(\mathfrak{a}, \mathfrak{o}\alpha), \tag{4.}\]
d. h. die Norm einer jeden in \(\mathfrak{a}\) enthaltenen Function ist durch die Norm von \(\mathfrak{a}\) theilbar.

Für die Congruenzen in Bezug auf einen Idealmodul gilt der folgende Satz, welcher die Ideale wesentlich von den allgemeinen Moduln unterscheidet.

Sind \(\mu\), \(\mu_1\), \(\nu\), \(\nu_1\) Functionen in \(\mathfrak{o}\), welche den Congruenzen genügen
\[\mu\equiv\mu_1, \quad \nu\equiv\nu_1\Mod{\mathfrak{a}},\]
so ist auch
\[\mu\nu\equiv\mu_1\nu_1\Mod{\mathfrak{a}}.\]

\Head{\SecMark{W82-s8}{§ 8. Multiplication und Theilung der Ideale}§ 8.}
\Head{Multiplication und Theilung der Ideale.}
Aus den Grundeigenschaften I., II. der Ideale und aus den Begriffsbestimmungen in \Go{de-W82-s4}{§ 4} ergiebt sich zunächst:

1. Das kleinste gemeinschaftliche Vielfache, der grösste gemeinschaftliche Theiler, das Product von zwei (und also auch von beliebig vielen) Idealen sind selbst Ideale. Ebenso ist, wenn \(\nu\) eine Function in \(\mathfrak{o}\), \(\mathfrak{a}\) ein Ideal ist, das Product \(\mathfrak{a}\nu\) ein Ideal.

2. Das Product aus mehreren Idealen ist durch jeden seiner Factoren theilbar, und es ist für jedes Ideal \(\mathfrak{a}\)
\[\mathfrak{a}\mathfrak{o}=\mathfrak{a};\]
denn nach I., II. ist jede Function in \(\mathfrak{a}\mathfrak{o}\) zugleich eine Function in \(\mathfrak{a}\), und, da \(\mathfrak{o}\) die Function „\(1\)“ enthält, auch umgekehrt jede Function in \(\mathfrak{a}\) zugleich eine Function in \(\mathfrak{a}\mathfrak{o}\).

\NFolio{W82}{209}3. Ein Hauptideal \(\mathfrak{o}\mu\) ist dann und nur dann theilbar durch ein Hauptideal \(\mathfrak{o}\nu\), wenn die ganze Function \(\mu\) theilbar ist durch die ganze Function \(\nu\).

Wir fügen noch folgende Definitionen hinzu:

4. \emph{Definition.} Eine Function \(\alpha\) in \(\mathfrak{o}\) soll durch das Ideal \(\mathfrak{a}\) \emph{theilbar} heissen, wenn das Hauptideal \(\mathfrak{o}\alpha\) durch \(\mathfrak{a}\) theilbar, oder, was dasselbe sagt, wenn \(\alpha\) eine Function in \(\mathfrak{a}\) ist.

5. \emph{Definition.} Zwei Ideale \(\mathfrak{a}\), \(\mathfrak{b}\) heissen \emph{relativ prim}, wenn ihr grösster gemeinschaftlicher Theiler \(\mathfrak{o}\) ist. Die nothwendige und hinreichende Bedingung dafür ist, dass in \(\mathfrak{a}\) eine Function \(\alpha\), in \(\mathfrak{b}\) eine Function \(\beta\) existirt der Art, dass
\[\alpha+\beta=1,\]
oder, anders ausgedrückt, dass in \(\mathfrak{a}\) eine der Congruenz \(\alpha\equiv 1\Mod{\mathfrak{b}}\) oder in \(\mathfrak{b}\) eine der Congruenz \(\beta\equiv 1\Mod{\mathfrak{a}}\) genügende Function existirt.

6. \emph{Definition.} Ein von \(\mathfrak{o}\) verschiedenes Ideal \(\mathfrak{p}\) heisst ein \emph{Primideal}, wenn kein anderes Ideal ausser \(\mathfrak{p}\) und \(\mathfrak{o}\) in \(\mathfrak{p}\) aufgeht.

Auf Grund dieser Definitionen ergeben sich nun die folgenden Sätze über die Theilbarkeit der Ideale.

7. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei Ideale mit dem kleinsten gemeinschaftlichen Vielfachen \(\mathfrak{m}\) und dem grössten gemeinschaftlichen Theiler \(\mathfrak{d}\), so folgt aus \Go{de-W82-s6}{§ 6}, 1., 2.
\[\begin{aligned} N(\mathfrak{m})&=N(\mathfrak{b})(\mathfrak{b}, \mathfrak{m})=N(\mathfrak{b})(\mathfrak{b}, \mathfrak{a}),\\ N(\mathfrak{a})&=N(\mathfrak{d})(\mathfrak{d}, \mathfrak{a})=N(\mathfrak{d})(\mathfrak{b}, \mathfrak{a}), \end{aligned}\]
folglich \((\mathfrak{b}, \mathfrak{a})\) von Null verschieden und
\[N(\mathfrak{a})N(\mathfrak{b})=N(\mathfrak{m})N(\mathfrak{d}).\]

8. Ist das Ideal \(\mathfrak{a}\) theilbar durch das Ideal \(\mathfrak{b}\), so ist, nach \Go{de-W82-s6}{§ 6}, 2.
\[N(\mathfrak{a})=(\mathfrak{b}, \mathfrak{a})N(\mathfrak{b}),\]
also \(N(\mathfrak{a})\) theilbar durch \(N(\mathfrak{b})\).

Ist ins Besondere \((\mathfrak{b}, \mathfrak{a})=1\), so ist auch \(\mathfrak{b}\) theilbar durch \(\mathfrak{a}\), und es folgt:

9. Ist \(\mathfrak{a}\) theilbar durch \(\mathfrak{b}\) und ist zugleich \(N(\mathfrak{a})=N(\mathfrak{b})\), so ist \(\mathfrak{a}=\mathfrak{b}\), d. h. beide Ideale sind identisch.

10. Ist \(\mathfrak{a}\) theilbar durch \(\mathfrak{a}_1\), \(\mathfrak{b}\) durch \(\mathfrak{b}_1\), so ist \(\mathfrak{a}\mathfrak{b}\) theilbar durch \(\mathfrak{a}_1\mathfrak{b}_1\) (\Go{de-W82-s4}{§ 4}, 7.).

\NFolio{W82}{210}11. Ist ein Ideal \(\mathfrak{a}\) theilbar durch ein Hauptideal \(\mathfrak{o}\mu\), so sind alle Functionen in \(\mathfrak{a}\) von der Form \(\beta\mu\), und der Inbegriff der Functionen \(\beta\) ist wieder ein Ideal \(\mathfrak{b}\), so dass man setzen kann
\[\mathfrak{a}=\mu\mathfrak{b}.\]

12. Ist \(\mu\) eine beliebige von Null verschiedene Function in \(\mathfrak{o}\) und das Ideal \(\mathfrak{a}\mu\) theilbar durch das Ideal \(\mathfrak{b}\mu\), so ist \(\mathfrak{a}\) theilbar durch \(\mathfrak{b}\), und aus \(\mathfrak{a}\mu=\mathfrak{b}\mu\) folgt \(\mathfrak{a}=\mathfrak{b}\).

13. Das kleinste gemeinschaftliche Vielfache zweier Ideale \(\mathfrak{a}\), \(\mathfrak{o}\nu\), davon eines ein Hauptideal ist, hat nach 11. die Form \(\mathfrak{r}\nu\), worin \(\mathfrak{r}\) ein Ideal ist. Da andererseits \(\mathfrak{a}\nu\) ein gemeinschaftliches Vielfache von \(\mathfrak{a}\) und \(\mathfrak{o}\nu\), also durch \(\mathfrak{r}\nu\) theilbar ist, so ist nach 12. \(\mathfrak{r}\) ein Theiler von \(\mathfrak{a}\).

14. Ist \(\mathfrak{a}\) ein Ideal, \(\nu\) eine Function in \(\mathfrak{o}\), so ist nach \Go{de-W82-s6}{§ 6}, 2., 5.:
\[(\mathfrak{o}, \mathfrak{a}\nu)=(\mathfrak{o}, \mathfrak{o}\nu)(\mathfrak{o}\nu, \mathfrak{a}\nu)=(\mathfrak{o}, \mathfrak{o}\nu)(\mathfrak{o}, \mathfrak{a}),\]
also
\[N(\mathfrak{a}\nu)=\text{const.}N(\mathfrak{a})N(\nu).\]
Ist also \(\mathfrak{r}\nu\) das kleinste gemeinschaftliche Vielfache, \(\mathfrak{d}\) der grösste gemeinschaftliche Theiler der beiden Ideale \(\mathfrak{a}\), \(\mathfrak{o}\nu\), so ergiebt sich aus 7.
\[N(\mathfrak{a})=N(\mathfrak{r})N(\mathfrak{d}).\]

15. Jedes von \(\mathfrak{o}\) verschiedene Ideal \(\mathfrak{a}\) ist durch ein Primideal \(\mathfrak{p}\) theilbar.

Ist nämlich \(\mathfrak{a}\) kein Primideal, so hat es mindestens einen von \(\mathfrak{o}\) verschiedenen echten Theiler, und von diesen sei \(\mathfrak{p}\) ein solcher, dessen Norm von möglichst niedrigem Grade ist. Dieser kann keinen von \(\mathfrak{o}\) verschiedenen echten Theiler \(\mathfrak{p}'\) haben, denn es wäre auch \(\mathfrak{p}'\) ein Theiler von \(\mathfrak{a}\) und zugleich (nach 8.) \(N(\mathfrak{p}')\) von niedrigerem Grade als \(N(\mathfrak{p})\). Dies widerspricht der Voraussetzung über \(\mathfrak{p}\), und folglich ist \(\mathfrak{p}\) ein Primideal.

16. Ist \(\mathfrak{a}\) relativ prim zu \(\mathfrak{b}\), so ist \(\mathfrak{a}\mathfrak{b}\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{a}\) und \(\mathfrak{b}\), und folglich ist jedes durch \(\mathfrak{a}\) und durch \(\mathfrak{b}\) theilbare Ideal auch durch das Product \(\mathfrak{a}\mathfrak{b}\) theilbar.

Denn nach Voraussetzung giebt es in \(\mathfrak{a}\), \(\mathfrak{b}\) zwei Functionen \(\alpha_1\), \(\beta_1\) der Art, dass
\[\alpha_1+\beta_1=1\]
ist (5.). Ist andererseits \(\alpha=\beta\) eine Function des kleinsten gemeinschaftlichen Vielfachen \(\mathfrak{m}\) von \(\mathfrak{a}\) und \(\mathfrak{b}\), so ist hiernach
\[\alpha=\beta=\alpha_1\beta+\alpha\beta_1,\] \NFolio{W82}{211}also eine Function in \(\mathfrak{a}\mathfrak{b}\). Es ist demnach \(\mathfrak{m}\) theilbar durch \(\mathfrak{a}\mathfrak{b}\), und da umgekehrt (zufolge 2.) \(\mathfrak{a}\mathfrak{b}\) durch \(\mathfrak{m}\) theilbar ist, so ist \(\mathfrak{m}\) mit \(\mathfrak{a}\mathfrak{b}\) identisch, und aus 7. folgt noch für diesen Fall
\[N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b}).\]

17. Ist \(\mathfrak{a}\) ein beliebiges Ideal, \(\mathfrak{p}\) ein Primideal, so ist entweder \(\mathfrak{a}\) durch \(\mathfrak{p}\) theilbar oder \(\mathfrak{a}\) relativ prim zu \(\mathfrak{p}\); denn da \(\mathfrak{p}\) keinen anderen Theiler hat als \(\mathfrak{o}\) und \(\mathfrak{p}\), so kann auch der grösste gemeinschaftliche Theiler von \(\mathfrak{a}\) und \(\mathfrak{p}\) kein anderer sein als \(\mathfrak{o}\) oder \(\mathfrak{p}\).

18. Ist \(\mathfrak{a}\) relativ prim zu \(\mathfrak{b}\) und zu \(\mathfrak{c}\), so ist \(\mathfrak{a}\) auch relativ prim zu \(\mathfrak{b}\mathfrak{c}\).

Nach Voraussetzung (5.) giebt es in \(\mathfrak{b}\), \(\mathfrak{c}\) zwei den Congruenzen
\[\beta\equiv 1, \quad \gamma\equiv 1\Mod{\mathfrak{a}}\]
genügende Functionen, folglich nach \Go{de-W82-s7}{§ 7}
\[\beta\gamma\equiv 1\Mod{\mathfrak{a}}.\]
Da \(\beta\gamma\) in \(\mathfrak{b}\mathfrak{c}\) enthalten ist, so ist hiermit die Behauptung erwiesen.

Es folgt hieraus noch, dass, falls das Product \(\mathfrak{a}\mathfrak{b}\) durch ein Primideal \Sic{d142}theilbar ist, wenigstens einer der beiden Factoren \(\mathfrak{a}\), \(\mathfrak{b}\) durch \(\mathfrak{p}\) theilbar sein muss, und, auf Hauptideale angewandt, dass, wenn das Product zweier ganzen Functionen, \(\mu\nu\), in \(\mathfrak{p}\) enthalten ist, wenigstens der eine der beiden Factoren \(\mu\), \(\nu\) in \(\mathfrak{p}\) enthalten sein muss.

19. Ist \(\mathfrak{a}\) relativ prim zu \(\mathfrak{c}\) und \(\mathfrak{a}\mathfrak{b}\) durch \(\mathfrak{c}\) theilbar, so ist \(\mathfrak{b}\) durch \(\mathfrak{c}\) theilbar. Nach Voraussetzung giebt es in \(\mathfrak{a}\) eine Function \(\alpha\), welche der Congruenz genügt
\[\alpha\equiv 1\Mod{\mathfrak{c}}.\]
Ist nun \(\beta\) eine beliebige Function in \(\mathfrak{b}\), so ist hiernach
\[\beta\equiv\alpha\beta \text{ und nach Vor. } \equiv 0\Mod{\mathfrak{c}},\]
folglich \(\beta\) in \(\mathfrak{c}\) enthalten, also \(\mathfrak{b}\) durch \(\mathfrak{c}\) theilbar.

\Head{\SecMark{W82-s9}{§ 9. Gesetze der Theilbarkeit der Ideale}§ 9.}
\Head{Gesetze der Theilbarkeit der Ideale.}
Alle diese Sätze, die sich meist unmittelbar aus der Definition der Ideale ergaben, reichen nicht aus, um die vollständige Analogie zu beweisen, die zwischen den Gesetzen der Theilbarkeit der Ideale und denen der ganzen rationalen Functionen herrscht. Wir stützen uns bei diesem Beweis auf folgenden Satz:

\NFolio{W82}{212}1. \emph{Ist \(\mathfrak{a}\) ein Ideal und \(k\) eine beliebige ganze rationale Function von \(z\), so lässt sich in \(\mathfrak{a}\) eine Function \(\alpha\) so auswählen, dass \((\mathfrak{a}, \mathfrak{o}\alpha)\) mit \(k\) keinen Theiler gemeinschaftlich hat}\Fn{Die Möglichkeit, diesen Satz schon an dieser Stelle zu beweisen, unterscheidet wesentlich die Theorie der algebraischen Functionen von der der algebraischen Zahlen und gestattet bei ersterer eine nicht unerhebliche Vereinfachung im Vergleich mit letzterer.}.

Ist nämlich
\[\begin{aligned} \mathfrak{a}&=[\alpha_1, \alpha_2, \ldots \alpha_n],\\ \mathfrak{o}&=[\omega_1, \omega_2, \ldots \omega_n], \end{aligned}\]
und \(\alpha\) eine beliebige Function in \(\mathfrak{a}\), so lassen sich die ganzen rationalen Functionen \(x_{h,k}\) so bestimmen, dass
\[\begin{array}{rcl} \alpha\omega_1&=&x_{1,1}\alpha_1+x_{2,1}\alpha_2+\cdots+x_{n,1}\alpha_n,\\ \alpha\omega_2&=&x_{1,2}\alpha_1+x_{2,2}\alpha_2+\cdots+x_{n,2}\alpha_n,\\ \hdotsfor{3}\\ \alpha\omega_n&=&x_{1,n}\alpha_1+x_{2,n}\alpha_2+\cdots+x_{n,n}\alpha_n, \end{array}\]
und es ist (\Go{de-W82-s6}{§ 6}, 4.)
\[(\mathfrak{a}, \mathfrak{o}\alpha)=\text{const.}\sum\pm x_{1,1}x_{2,2}\ldots x_{n,n}.\]
Ist nun \(\sum\pm x_{1,1}x_{2,2}\ldots x_{n,n}\) durch einen Linearfactor \(z-c\) von \(k\) theilbar, so lässt sich eine nicht durch \(z-c\) theilbare Function \(\omega\) in \(\mathfrak{o}\) und eine Function \(\alpha'\) in \(\mathfrak{a}\) so bestimmen, dass
\[\alpha\omega=(z-c)\alpha'\]\Fn{Wenn nämlich die Determinante \(\sum\pm x_{1,1}x_{2,2}\ldots x_{n,n}\) durch \(z-c\) theilbar ist, d. h. für \(z=c\) verschwindet, so kann man ein System von Constanten \(c_1\), \(c_2\), \(\ldots\) \(c_n\), die nicht sämmtlich verschwinden, so bestimmen, dass die ganzen rationalen Functionen \[c_1x_{k,1}+c_2x_{k,2}+\cdots+c_kx_{k,n} \quad (k=1, 2 \ldots n)\text{\Sic{d143}}\] für \(z=c\) verschwinden, also durch \(z-c\) theilbar sind, und es ist dann \[\omega=c_1\omega_1+c_2\omega_2+\cdots+c_n\omega_n\] zu setzen.}. Setzt man nun, indem man unter \(t\) eine unbestimmte Constante versteht:
\[t(z-c)-\omega=\omega',\]
so ist
\[N(\omega')=t^n(z-c)^n+a_1t^{n-1}(z-c)^{n-1}+\cdots+a_{n-1}t(z-c)+a_n,\]
worin die von \(t\) unabhängigen Coefficienten \(a_1\), \(a_2\), \(\ldots\) \(a_n\) ganze rationale Functionen von \(z\) sind. Es kann nun nicht zugleich \(a_1\) durch \(z-c\), \(a_2\) durch \((z-c)^2\), \(\ldots\), \(a_n\) durch \((z-c)^n\) theilbar sein, weil sonst gegen die Voraussetzung \(\frac{\omega}{z-c}\) eine ganze Function wäre (\Go{de-W82-s2}{§ 2}, 5., \Go{de-W82-s3}{§ 3}, 4.). Daher lassen sich nicht \NFolio{W82}{213}alle Glieder von \(N(\omega')\) durch \((z-c)^n\) theilen, und wenn also \((z-c)^{n-r}\) die höchste Potenz von \(z-c\) ist, durch welche dieselben theilbar sind, so ist \(r>0\) und
\[\frac{N(\omega')}{(z-c)^{n-r}}=t^n(z-c)^r+b_1t^{n-1}+\cdots+b_{n-1}t+b_n=f(t),\]
worin die ganzen rationalen Functionen \(b_1\), \(b_2\), \(\ldots\) \(b_n\) nicht alle für \(z=c\) verschwinden. Es giebt daher nur eine endliche Anzahl von constanten Werthen \(t\), für welche \(f(t)\) durch \(z-c\) theilbar ist. Ist \(z-c'\) ein von \(z-c\) verschiedener Linearfactor von \(k\), so wird \(f(t)\) auch nur für eine endliche Anzahl von Werthen \(t\) durch \(z-c'\) theilbar. Daraus folgt, dass man über \(t\) so verfügen kann, dass \(N(\omega')\) nicht durch \((z-c)^n\) und zugleich durch keinen andern Linearfactor von \(k\) theilbar wird\Fn{Diese Schlüsse gelten in der analogen Frage der Zahlentheorie nicht mehr.}. Setzt man, wenn dies geschehen,
\[t\alpha-\alpha'=\alpha'',\]
welches ebenfalls eine Function in \(\mathfrak{a}\) ist, so folgt
\[\begin{aligned} \alpha\omega'&=(z-c)\alpha'',\\ N(\alpha'')&=\frac{N(\alpha)N(\omega')}{(z-c)^n} \end{aligned}\]
und mithin, da nach \Go{de-W82-s7}{§ 7}, (4.)
\[(\mathfrak{a}, \mathfrak{o}\alpha)=\text{const.}\frac{N(\alpha)}{N(\mathfrak{a})}\]
ist:
\[(\mathfrak{a}, \mathfrak{o}\alpha'')=\text{const.}\frac{(\mathfrak{a}, \mathfrak{o}\alpha)N(\omega')}{(z-c)^n}.\]
Die Function \((\mathfrak{a}, \mathfrak{o}\alpha'')\) enthält daher den Factor \(z-c\) mindestens einmal weniger als \((\mathfrak{a}, \mathfrak{o}\alpha)\), während sie zugleich keinen anderen Linearfactor von \(k\) öfter enthält als \((\mathfrak{a}, \mathfrak{o}\alpha)\). Durch wiederholte Anwendung dieses Verfahrens ergiebt sich die Richtigkeit des ausgesprochenen Satzes.

2. Jedes Ideal \(\mathfrak{a}\) kann als grösster gemeinschaftlicher Theiler zweier Hauptideale \(\mathfrak{o}\mu\), \(\mathfrak{o}\nu\) dargestellt werden, von denen das eine ganz beliebig, nur theilbar durch \(\mathfrak{a}\), angenommen werden kann.

\emph{Beweis.} Man wähle nach Belieben in \(\mathfrak{a}\) eine von Null verschiedene Function \(\nu\), und eine zweite Function \(\mu\) der Art, dass die beiden Functionen \((\mathfrak{a}, \mathfrak{o}\nu)\) und \((\mathfrak{a}, \mathfrak{o}\mu)\) keinen gemeinschaftlichen Theiler haben (nach 1). Ist nun \(\alpha\) eine beliebige Function in \(\mathfrak{a}\), so ist nach \Go{de-W82-s6}{§ 6} \((\mathfrak{a}, \mathfrak{o}\mu)\alpha\) in \(\mathfrak{o}\mu\), \((\mathfrak{a}, \mathfrak{o}\nu)\alpha\) in \(\mathfrak{o}\nu\) enthalten, so dass es zwei Functionen \(\omega\), \(\omega'\) in \(\mathfrak{o}\) giebt, für welche
\[(\mathfrak{a}, \mathfrak{o}\mu)\alpha=\mu\omega, \quad (\mathfrak{a}, \mathfrak{o}\nu)\alpha=\nu\omega'.\] \NFolio{W82}{214}Wählt man daher, was nach der Voraussetzung über \((\mathfrak{a}, \mathfrak{o}\mu)\), \((\mathfrak{a}, \mathfrak{o}\nu)\) möglich ist, zwei ganze rationale Functionen \(g\), \(h\) von \(z\), welche der Bedingung genügen
\[g(\mathfrak{a}, \mathfrak{o}\mu)+h(\mathfrak{a}, \mathfrak{o}\nu)=1,\]
so folgt
\[\alpha=g\mu\omega+h\nu\omega',\]
d. h. \(\mathfrak{a}\) ist theilbar durch den grössten gemeinschaftlichen Theiler von \(\mathfrak{o}\mu\) und \(\mathfrak{o}\nu\). Und da letzterer umgekehrt durch \(\mathfrak{a}\) theilbar ist (weil \(\mathfrak{o}\mu\) und \(\mathfrak{o}\nu\) durch \(\mathfrak{a}\) theilbar sind), so ist er gleich \(\mathfrak{a}\), w. z. b. w.

3. Jedes Ideal \(\mathfrak{a}\) kann durch Multiplication mit einem Ideal \(\mathfrak{m}\) in ein Hauptideal \(\mathfrak{o}\mu=\mathfrak{a}\mathfrak{m}\) verwandelt werden.

\emph{Beweis.} Man wähle (nach 1.) in \(\mathfrak{a}\) eine Function \(\mu\) so, dass \((\mathfrak{a}, \mathfrak{o}\mu)\) keinen Theiler mit \(N(\mathfrak{a})\) gemein hat, hierauf eine zweite Function \(\nu\) so, dass \((\mathfrak{a}, \mathfrak{o}\nu)\) mit \((\mathfrak{a}, \mathfrak{o}\mu)\) keinen Theiler gemein hat. Dann ist (nach 2.) \(\mathfrak{a}\) der grösste gemeinschaftliche Theiler von \(\mathfrak{o}\mu\) und \(\mathfrak{o}\nu\). Das kleinste gemeinschaftliche Vielfache von \(\mathfrak{o}\mu\) und \(\mathfrak{o}\nu\) ist (nach \Go{de-W82-s8}{§ 8}, 13) von der Form \(\mathfrak{m}\nu\), worin \(\mathfrak{m}\) ein Theiler von \(\mathfrak{o}\mu\) ist. Nach \Go{de-W82-s8}{§ 8}, 14 ist alsdann
\[N(\mathfrak{m})=\frac{N(\mathfrak{o}\mu)}{N(\mathfrak{a})}=(\mathfrak{a}, \mathfrak{o}\mu),\]
also, nach Voraussetzung, ohne gemeinschaftlichen Theiler mit \(N(\mathfrak{a})\). Bestimmt man also wieder zwei ganze rationale Functionen \(g\), \(h\) von \(z\), so dass
\[gN(\mathfrak{m})+hN(\mathfrak{a})=1,\]
so folgt aus \Go{de-W82-s8}{§ 8}, 5, da \(N(\mathfrak{m})\) in \(\mathfrak{m}\), \(N(\mathfrak{a})\) in \(\mathfrak{a}\) enthalten ist, dass \(\mathfrak{m}\) und \(\mathfrak{a}\) relative Primideale sind, und daraus, nach \Go{de-W82-s8}{§ 8}, 16.
\[N(\mathfrak{m}\mathfrak{a})=N(\mathfrak{m})N(\mathfrak{a})=N(\mathfrak{o}\mu).\]
Da nun \(\mathfrak{o}\mu\) durch \(\mathfrak{m}\) und durch \(\mathfrak{a}\), also auch durch \(\mathfrak{m}\mathfrak{a}\) theilbar ist (\Go{de-W82-s8}{§ 8}, 16.), so ist nach \Go{de-W82-s8}{§ 8}, 9.
\[\mathfrak{m}\mathfrak{a}=\mathfrak{o}\mu,\]
w. z. b. w.\Fn{Man kann das Ideal \(\mathfrak{m}\) zugleich so wählen, dass es relativ prim zu einem beliebigen Ideal \(\mathfrak{b}\) wird. Dies wird erreicht, wenn man die Function \(\mu\) so annimmt, dass \((\mathfrak{a}, \mathfrak{o}\mu)=N(\mathfrak{m})\) keinen Theiler mit \(N(\mathfrak{a})N(\mathfrak{b})\) gemein hat (\Go{de-W82-s8}{§ 8}, 8.).}

4. Ist ein Ideal \(\mathfrak{c}\) theilbar durch ein Ideal \(\mathfrak{a}\), so giebt es ein und \emph{nur} ein Ideal \(\mathfrak{b}\), welches der Bedingung
\[\mathfrak{a}\mathfrak{b}=\mathfrak{c}\]
genügt, welches der \emph{Quotient von \(\mathfrak{c}\) durch \(\mathfrak{a}\)} heisst.

\NFolio{W82}{215}Ist \(\mathfrak{a}\mathfrak{b}\) theilbar durch \(\mathfrak{a}\mathfrak{b}'\), so ist \(\mathfrak{b}\) theilbar durch \(\mathfrak{b}'\), und aus \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{b}'\) folgt \(\mathfrak{b}=\mathfrak{b}'\).

\emph{Beweis.} Es sei \(\mathfrak{c}\) theilbar durch \(\mathfrak{a}\) und (nach 3.) \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\). Es ist alsdann auch \(\mathfrak{c}\mathfrak{m}\) theilbar durch \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\) und folglich \(\mathfrak{c}\mathfrak{m}=\mathfrak{b}\mu\) (\Go{de-W82-s8}{§ 8}, 10., 11.); also, durch Multiplication der letzten Gleichung mit \(\mathfrak{a}\),
\[\mathfrak{c}\mu=\mathfrak{a}\mathfrak{b}\mu\]
und nach \Go{de-W82-s8}{§ 8}, 12.
\[\mathfrak{c}=\mathfrak{a}\mathfrak{b},\]
womit der erste Theil des Satzes bewiesen ist\Fn{Diese Definition des Quotienten zweier Ideale stimmt mit der in \Go{de-W82-s4}{§ 4}, 8. gegebenen völlig überein.}.

Ist ferner \(\mathfrak{a}\mathfrak{b}\) theilbar durch \(\mathfrak{a}\mathfrak{b}'\), so ist (\Go{de-W82-s8}{§ 8}, 10.) \(\mu\mathfrak{b}\) theilbar durch \(\mu\mathfrak{b}'\), also \(\mathfrak{b}\) durch \(\mathfrak{b}'\). --- Ist \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{b}'\), so folgt \(\mu\mathfrak{b}=\mu\mathfrak{b}'\) und mithin \(\mathfrak{b}=\mathfrak{b}'\) (\Go{de-W82-s8}{§ 8}, 12.).

5. Jedes von \(\mathfrak{o}\) verschiedene Ideal ist entweder ein Primideal, oder es lässt sich, und nur auf eine Weise, als Product von lauter Primidealen darstellen.

\emph{Beweis.} Ist das Ideal \(\mathfrak{a}\) von \(\mathfrak{o}\) verschieden, so ist es (\Go{de-W82-s8}{§ 8}, 15.) durch ein Primideal \(\mathfrak{p}_1\) theilbar, und folglich (nach 4.) \(=\mathfrak{p}_1\mathfrak{a}_1\), worin \(\mathfrak{a}_1\) ein \emph{echter} Theiler von \(\mathfrak{a}\) ist (denn aus \(\mathfrak{a}_1=\mathfrak{a}\) würde nach 4. folgen \(\mathfrak{p}_1=\mathfrak{o}\)). Es ist also der Grad von \(N(\mathfrak{a}_1)\) niedriger als der von \(N(\mathfrak{a})\). Ist \(\mathfrak{a}_1\) von \(\mathfrak{o}\) verschieden, so schliesst man ebenso, dass \(\mathfrak{a}_1=\mathfrak{p}_2\mathfrak{a}_2\) sein muss, wobei der Grad von \(N(\mathfrak{a}_2)\) wieder niedriger ist als der von \(N(\mathfrak{a}_1)\). Fährt man auf diese Weise fort, so gelangt man schliesslich nach einer endlichen Anzahl von Zerlegungen zu einem Ideal \(\mathfrak{a}_{r-1}=\mathfrak{p}_r\mathfrak{a}_r\) der Art, dass \(N(\mathfrak{a}_r)=1\), also \(\mathfrak{a}_r=\mathfrak{o}\) ist. Es ist daher
\[\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_r.\]
Wäre eine solche Zerlegung auf eine zweite Art möglich, etwa
\[\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_r=\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_s,\]
so müsste (\Go{de-W82-s8}{§ 8}, 18.) von den Primidealen \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_r\) mindestens eines, etwa \(\mathfrak{p}_1\) durch \(\mathfrak{q}_1\) theilbar und also \(=\mathfrak{q}_1\) sein, also nach 4.
\[\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_r=\mathfrak{q}_2\mathfrak{q}_3\ldots\mathfrak{q}_s.\]
Hieraus schliesst man ebenso \(\mathfrak{p}_2=\mathfrak{q}_2\) u. s. f.

Fasst man in der so gewonnenen Zerlegung die einander gleichen Primideale zu Potenzen zusammen, so kann man setzen
\[\mathfrak{a}=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots\mathfrak{p}_r^{e_r}.\]

\NFolio{W82}{216}Irgend ein Theiler \(\mathfrak{a}_1\) von \(\mathfrak{a}\) kann dann durch kein von \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_r\) verschiedenes Primideal und durch keines öfter als \(\mathfrak{a}\) theilbar sein. Man erhält also die sämmtlichen Divisoren von \(\mathfrak{a}\), deren Anzahl endlich und \(=(e_1+1)(e_2+1)\ldots(e_r+1)\) ist, wenn man in
\[\mathfrak{p}_1^{h_1}\mathfrak{p}_2^{h_2}\ldots\mathfrak{p}_r^{h_r}\]
die Exponenten \(h_\iota\) die Reihe der Zahlen \(0\), \(1\), \(2\), \(\ldots\) \(e_\iota\) durchlaufen lässt (wobei unter \(\mathfrak{p}^0\) das Ideal \(\mathfrak{o}\) zu verstehen ist). Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei Ideale
\[\mathfrak{a}=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots\mathfrak{p}_r^{e_r}; \quad \mathfrak{b}=\mathfrak{p}_1^{f_1}\mathfrak{p}_2^{f_2}\ldots\mathfrak{p}_r^{f_r}\]
(worin die Exponenten \(e\), \(f\) auch zum Theil Null sein können), so erhält man den grössten gemeinschaftlichen Theiler und das kleinste gemeinschaftliche Vielfache von \(\mathfrak{a}\) und \(\mathfrak{b}\) in der Form
\[\mathfrak{p}_1^{g_1}\mathfrak{p}_2^{g_2}\ldots\mathfrak{p}_r^{g_r},\]
wenn man für \(g_1\), \(g_2\), \(\ldots\) \(g_r\) für ersteren die kleinsten, für letzteres die grössten unter den Zahlen \(e_1\), \(f_1\); \(e_2\), \(f_2\); \(\ldots\) \(e_r\), \(f_r\) nimmt.

6. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) irgend zwei Ideale, so ist allgemein
\[N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b}).\]

\emph{Beweis.} Es sei, wie in 5., \(\mathfrak{a}=\mathfrak{p}_1\mathfrak{a}_1\), so giebt es, weil \(\mathfrak{a}_1\) ein echter Theiler von \(\mathfrak{a}\) ist, in \(\mathfrak{a}_1\) eine durch \(\mathfrak{a}\) nicht theilbare Function \(\eta\). Das kleinste gemeinschaftliche Vielfache und der grösste gemeinschaftliche Theiler von \(\mathfrak{a}\) und \(\mathfrak{o}\eta\) sind bezw. \(\mathfrak{p}_1\eta\) und \(\mathfrak{a}_1\), wie sich (nach 5.) sofort aus der Zerlegung von \(\mathfrak{a}\) und \(\mathfrak{o}\eta\) in ihre Primfactoren ergiebt. Hieraus folgt aber nach \Go{de-W82-s8}{§ 8}, 14.
\[N(\mathfrak{a})=N(\mathfrak{p}_1)N(\mathfrak{a}_1).\]
Durch Wiederholung desselben Schlusses für \(\mathfrak{a}_1\) u. s. f. ergiebt sich, wenn \(\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_r\) ist:
\[N(\mathfrak{a})=N(\mathfrak{p}_1)N(\mathfrak{p}_2)\ldots N(\mathfrak{p}_r)\]
und daraus
\[N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b}).\]

7. Jedes Primideal ist ein Ideal \emph{ersten Grades} (\Go{de-W82-s7}{§ 7}) und umgekehrt, jedes Ideal ersten Grades ist ein Primideal\Fn{Durch diesen Satz unterscheidet sich die Theorie der algebraischen Functionen wesentlich von der analogen Theorie der algebraischen Zahlen.}.

\emph{Beweis.} Ist \(\mathfrak{p}\) ein Primideal, so ist \(N(\mathfrak{p})\) durch \(\mathfrak{p}\) theilbar, und daher wenigstens einer der Linearfactoren von \(N(\mathfrak{p})\), etwa \(z-c\), durch \(\mathfrak{p}\) theilbar \NFolio{W82}{217}(\Go{de-W82-s8}{§ 8}, 18.). Ist \(\omega\) eine beliebige Function in \(\mathfrak{o}\), welche der Gleichung genügt:
\[\omega^n+a_1\omega^{n-1}+\cdots+a_{n-1}\omega+a_n=0,\]
so erhält man daraus, indem man die ganzen rationalen Functionen \(a_1\), \(a_2\), \(\ldots\) \(a_n\) auf ihre constanten Reste \(a_1^{(0)}\), \(a_2^{(0)}\), \(\ldots\) \(a_n^{(0)}\) nach \(z-c\) reducirt, und die ganze Function
\[\omega^n+a_1^{(0)}\omega^{n-1}+\cdots+a_{n-1}^{(0)}\omega+a_n^{(0)}\]
in ihre Linearfactoren \((\omega-b_1)\), \((\omega-b_2)\), \(\ldots\) \((\omega-b_n)\) zerlegt:
\[(\omega-b_1)(\omega-b_2)\ldots(\omega-b_n)=(z-c)\omega'\equiv 0\Mod{\mathfrak{p}}.\]

Es muss also wenigstens einer der Factoren \(\omega-b_1\), \(\omega-b_2\), \(\ldots\) durch \(\mathfrak{p}\) theilbar sein, d. h. es ist
\[\omega\equiv b\Mod{\mathfrak{p}},\]
worin \(b\) eine Constante bedeutet. Da hiernach jede Function in \(\mathfrak{o}\) congruent einer Constanten ist \(\Mod{\mathfrak{p}}\), so ist nach \Go{de-W82-s6}{§ 6} \((\mathfrak{o}, \mathfrak{p})=N(\mathfrak{p})=z-c\) eine \emph{lineare} Function von \(z\), wodurch der erste Theil der Behauptung erwiesen ist.

Umgekehrt: ist \(\mathfrak{q}\) ein Ideal ersten Grades, und
\[N(\mathfrak{q})=z-c,\]
so ist \(\mathfrak{q}\) gewiss durch ein Primideal \(\mathfrak{p}\) theilbar, und da \(N(\mathfrak{q})\) durch \(N(\mathfrak{p})\) theilbar ist, so ist \(N(\mathfrak{p})=N(\mathfrak{q})=z-c\), also (\Go{de-W82-s8}{§ 8}, 9.)
\[\mathfrak{p}=\mathfrak{q}.\]

Es ergiebt sich hieraus, dass der Grad eines Ideals gleich ist der Anzahl der Primfactoren, in welche sich dasselbe zerlegen lässt. Ist daher
\[\mathfrak{o}(z-c)=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\mathfrak{p}_3^{e_3}\ldots,\]
so ist
\[e_1+e_2+e_3+\cdots=n.\]
Es folgt ferner noch, dass eine ganze \emph{rationale} Function von \(z\) dann und nur dann durch ein Primideal \(\mathfrak{p}\) theilbar ist, wenn sie durch die Norm von \(\mathfrak{p}\) theilbar ist.

\Head{\SecMark{W82-s10}{§ 10. Die complementären Basen des Körpers }§ 10.}
\Head{Die complementären Basen des Körpers \(\Omega\).}
1. \emph{Definition.} Bilden die Functionen \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) eine Basis von \(\Omega\), und setzt man zur Abkürzung
\[\begin{gathered} S(\alpha_r\alpha_s)=a_{r,s}=a_{s,r},\\ \Delta(\alpha_1, \alpha_2, \ldots \alpha_n)=\sum\pm a_{1,1}a_{2,2}\ldots a_{n,n}=a \quad (\text{§ 2}), \end{gathered}\] \NFolio{W82}{218}so lässt sich, da \(a\) von Null verschieden ist, ein ganz bestimmtes Functionensystem \(\alpha_1'\), \(\alpha_2'\), \(\ldots\) \(\alpha_n'\) aus den linearen Gleichungen bestimmen
\[\alpha_r = \sum_{1,n}^{\iota} a_{r,\iota}\alpha_\iota', \tag{1.}\]
und da
\[\Delta(\alpha_1', \alpha_2', \ldots \alpha_n') = \frac{1}{a}\]
von Null verschieden ist, so bilden die Functionen \(\alpha_1'\), \(\alpha_2'\), \(\ldots\) \(\alpha_n'\) ebenfalls eine Basis von \(\Omega\). Diese soll die zu \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) \emph{complementäre Basis} heissen.

2. Bezeichnet man, wenn die Indices \(r\), \(s\) der Zahlenreihe 1, 2, \(\ldots\) \(n\) angehören, mit \((r, s)\) die Zahl 1 oder 0, je nachdem \(r\), \(s\) gleich oder verschieden sind, so ist
\[S(\alpha_r\alpha_s') = (r, s), \tag{2.}\]
denn durch Auflösung der Gleichungen (1.) folgt
\[\begin{gathered} \alpha_s' = \sum^{\iota} a_{\iota,s}'\alpha_\iota; \\ a_{r,s}' = a_{s,r}'; \quad \sum^{\iota} a_{r,\iota}a_{s,\iota}' = (r, s), \end{gathered}\]
hieraus:
\[\alpha_r\alpha_s' = \sum^{\iota} a_{\iota,s}'\alpha_\iota\alpha_r; \quad S(\alpha_r\alpha_s') = \sum^{\iota} a_{\iota,s}'a_{\iota,r} = (r, s).\]
Genügt umgekehrt ein Functionensystem \(\beta_s\) den Bedingungen \(S(\alpha_r\beta_s) = (r, s)\), so ist \(\beta_s = \alpha_s'\); denn setzt man \(\beta_s = \sum^{\iota} b_{\iota,s}\alpha_\iota'\), so folgt wegen (2.)
\[b_{r,s} = S(\beta_s\alpha_r) = (r, s).\]
Daraus folgt unmittelbar, dass die Beziehung der \(\alpha_\iota\) zu den \(\alpha_\iota'\) eine gegenseitige ist, d. h. dass die Basis \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) complementär ist zu \(\alpha_1'\), \(\alpha_2'\), \(\ldots\) \(\alpha_n'\).

3. Ist \(\eta\) eine beliebige Function in \(\Omega\), so kann man stets setzen
\[\eta = \sum x_\iota\alpha_\iota = \sum x_\iota'\alpha_\iota',\]
und durch Anwendung von (2.) folgt:
\[x_\iota = S(\eta\alpha_\iota'), \quad x' = S(\eta\alpha_\iota),\text{\Sic{d144}}\]
also:
\[\eta = \sum^{\iota} \alpha_\iota S(\eta\alpha_\iota') = \sum^{\iota} \alpha_\iota' S(\eta\alpha_\iota). \tag{3.}\]

4. Ist \(\eta\) eine beliebige von Null verschiedene Function in \(\Omega\), so ist
\[\frac{\alpha_1'}{\eta}, \frac{\alpha_2'}{\eta}, \ldots \frac{\alpha_n'}{\eta}\]
die zu \(\eta\alpha_1\), \(\eta\alpha_2\), \(\ldots\) \(\eta\alpha_n\) complementäre Basis. Dies folgt aus 2. wegen
\[S\left(\eta\alpha_r\cdot\frac{\alpha_s'}{\eta}\right) = S(\alpha_r\alpha_s') = (r, s).\]

\NFolio{W82}{219}5. Wenn zwei Basen von \(\Omega\), \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) und \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_n\) durch die \(n\) Gleichungen zusammenhängen
\[\beta_s = \sum^{\iota} x_{\iota,s}\alpha_\iota\]
mit rationalen Coefficienten \(x_{\iota,s}\), so hängen die zu ihnen complementären Basen zusammen durch die \(n\) Gleichungen
\[\alpha_r' = \sum^{\iota} x_{r,\iota}\beta_\iota'\]
(transponirte Substitution). Es ist dies eine unmittelbare Folge aus 3. wegen
\[x_{r,s} = S(\alpha_r'\beta_s).\]

6. Es ist
\[\sum^{\iota} \alpha_\iota\alpha_\iota' = 1,\]
also:
\[\sum^{\iota,\iota'} a_{\iota,\iota'}\alpha_\iota'\alpha_{\iota'}' = \sum^{\iota,\iota'} a_{\iota,\iota'}'\alpha_\iota\alpha_{\iota'} = 1.\]
Setzt man nämlich zunächst
\[\sum \alpha_\iota\alpha_{\iota'} = \sigma,\text{\Sic{d145}}\]
so folgt aus 3. (auf die Functionen \(\eta\alpha_r\) angewandt),
\[\eta\alpha_r = \sum^{\iota} \alpha_\iota S(\eta\alpha_r\alpha_\iota'),\]
mithin, nach der Definition der Spur in \Go{de-W82-s2}{§ 2}, (5.)
\[S(\eta) = \sum^{\iota} S(\eta\alpha_\iota\alpha_\iota') = S(\sum \eta\alpha_\iota\alpha_\iota'),\]
also:
\[S(\eta\sigma) = S(\eta),\]
und daraus, wenn man in 3. einmal \(\eta = \sigma\), dann \(\eta = 1\) setzt:
\[\sigma = \sum^{\iota} \alpha_\iota S(\sigma\alpha_\iota') = \sum^{\iota} \alpha_\iota S(\alpha_\iota') = 1.\]

Wir gehen etwas genauer ein auf die Bildung der complementären Basen in zwei besonderen Fällen:

7. Es sei \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_n\) eine Basis von \(\mathfrak{o}\) und \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) \(\varepsilon_n\) die complementäre Basis (von \(\Omega\)). Es sei
\[e_{r,s} = e_{s,r} = S(\omega_r\omega_s),\]
welches \emph{ganze} rationale Functionen sind, und
\[D = \text{const. } \sum\pm e_{1,1}e_{2,2}\ldots e_{n,n}\]
die Discriminante von \(\Omega\); es ist dann nach 2.
\[\varepsilon_r = \frac{1}{D}\sum^{\iota}\frac{\partial D}{\partial e_{\iota,r}} \omega_\iota,\] \NFolio{W82}{220}woraus hervorgeht, dass die Functionen \(D\varepsilon_r\) zu den \emph{ganzen Functionen} gehören. Aus 6. folgt aber ferner
\[D = \sum^{\iota,\iota'}\frac{\partial D}{\partial e_{\iota,\iota'}}\omega_\iota\omega_{\iota'}\]
und hieraus
\[\begin{aligned} \varepsilon_r\varepsilon_s &= \frac{1}{D^2}\sum^{\iota,\iota'}\frac{\partial D}{\partial e_{r,\iota}}\frac{\partial D}{\partial e_{s,\iota'}}\omega_\iota\omega_{\iota'} \\ &= \frac{1}{D}\frac{\partial D}{\partial e_{r,s}}+\frac{1}{D^2}\sum^{\iota,\iota'}\left(\frac{\partial D}{\partial e_{r,\iota}}\frac{\partial D}{\partial e_{s,\iota'}}-\frac{\partial D}{\partial e_{r,s}}\frac{\partial D}{\partial e_{\iota,\iota'}}\right)\omega_\iota\omega_{\iota'} \end{aligned}\]
und daraus nach einem bekannten Determinantensatz:
\[\varepsilon_r\varepsilon_s = \frac{1}{D}\frac{\partial D}{\partial e_{r,s}}+\frac{1}{D}\sum^{\iota,\iota'}\frac{\partial^2 D}{\partial e_{r,\iota}\partial e_{s,\iota'}}\omega_\iota\omega_{\iota'},\text{\Sic{d168}}\]
woraus das wichtige Resultat folgt, dass auch die Functionen \(D\varepsilon_r\varepsilon_s\) zu den \emph{ganzen Functionen} gehören.

8. Es sei \(\theta\) eine solche Function in \(\Omega\), dass 1, \(\theta\), \(\theta^2\), \(\ldots\) \(\theta^{n-1}\) eine Basis von \(\Omega\) bilden, und es sei also
\[f(\theta) = \theta^n+a_1\theta^{n-1}+\cdots+a_{n-1}\theta+a_n = 0 \tag{4.}\]
mit rationalen Coefficienten \(a\) irreductibel. Es soll die complementäre Basis zu 1, \(\theta\), \(\theta^2\), \(\ldots\) \(\theta^{n-1}\) aufgesucht werden. Setzen wir, wenn \(t\) eine unbestimmte Constante bedeutet,
\[\frac{f(t)}{t-\theta} = \eta_0+\eta_1 t+\eta_2 t^2+\cdots+\eta_{n-1}t^{n-1},\]
also:
\[\left\{\begin{aligned} \eta_0 &= a_{n-1}+a_{n-2}\theta+\cdots+a_1\theta^{n-2}+\theta^{n-1}, \\ \eta_1 &= a_{n-2}+a_{n-3}\theta+\cdots+\theta^{n-2}, \\ \hdotsfor{2} \\ \eta_{n-2} &= a_1+\theta, \\ \eta_{n-1} &= 1, \end{aligned}\right. \tag{5.}\]
so bilden die Functionen \(\eta_0\), \(\eta_1\), \(\ldots\) \(\eta_{n-1}\) gleichfalls eine Basis von \(\Omega\), da die Determinante der Gleichungen (5.) \(= (-1)^{\frac{1}{2}n(n-1)}\), also von Null verschieden ist. Es lässt sich daher jede Function \(\zeta\) in \(\Omega\) in der Form darstellen
\[\zeta = y_0\eta_0+y_1\eta_1+\cdots+y_{n-1}\eta_{n-1}.\]
Die Reihe der rationalen Functionen \(y_0\), \(y_1\), \(\ldots\) \(y_{n-1}\) setzen wir nun fort, indem wir die Functionen \(y_n\), \(y_{n+1}\), \(\ldots\) durch die Recursion bestimmen
\[a_n y_r+a_{n-1}y_{r+1}+\cdots+a_2 y_{r+n-2}+a_1 y_{r+n-1}+y_{r+n} = 0. \tag{6.}\] \NFolio{W82}{221}Nun ist nach (5.)
\[\left\{\begin{aligned} \theta\eta_0 &= -a_n\eta_{n-1}, \\ \theta\eta_1 &= \eta_0-a_{n-1}\eta_{n-1}, \\ \theta\eta_2 &= \eta_1-a_{n-2}\eta_{n-1}, \\ \hdotsfor{2} \\ \theta\eta_{n-1} &= \eta_{n-2}-a_1\eta_{n-1}, \end{aligned}\right. \tag{7.}\]
also
\[\zeta\theta = y_1\eta_0+y_2\eta_1+\cdots+y_{n-1}\eta_{n-2}+y_n\eta_{n-1},\]
und ebenso allgemein für jedes ganze positive \(r\):
\[\zeta\theta^r = y_r\eta_0+y_{r+1}\eta_1+\cdots+y_{r+n-2}\eta_{n-2}+y_{r+n-1}\eta_{n-1},\]
oder, wenn man \(\eta_0\), \(\eta_1\), \(\ldots\) \(\eta_{n-1}\) durch 1, \(\theta\), \(\theta^2\), \(\ldots\) \(\theta^{n-1}\) ausdrückt:
\[\zeta\theta^r = x_0^{(r)}+x_1^{(r)}\theta+x_2^{(r)}\theta^2+\cdots+x_{n-1}^{(r)}\theta^{n-1},\]
worin
\[\begin{aligned} x_0^{(r)} &= y_r a_{n-1}+y_{r+1}a_{n-2}+\cdots+y_{r+n-2}a_1+y_{r+n-1}, \\ x_1^{(r)} &= y_r a_{n-2}+y_{r+1}a_{n-3}+\cdots+y_{r+n-2}, \\ \hdotsfor{2} \\ x_{n-2}^{(r)} &= y_r a_1+y_{r+1}, \\ x_{n-1}^{(r)} &= y_r. \end{aligned}\]
Mithin ist (nach der Definition von \(S\), \Go{de-W82-s2}{§ 2} (5.))
\[\begin{aligned} S(\zeta) &= x_0^{(0)}+x_1^{(1)}+x_2^{(2)}+\cdots+x_{n-1}^{(n-1)} \\ &= y_0 a_{n-1}+2y_1 a_{n-2}+\cdots+(n-1)y_{n-2}a_1+ny_{n-1}, \end{aligned}\]
also, auf \(\zeta = \eta_r\) angewandt:
\[S(\eta_r) = (r+1)a_{n-1-r}; \quad S(\eta_{n-1-r}) = (n-r)a_r,\]
worin \(a_0 = 1\) zu setzen ist.

Setzt man daher zur Abkürzung
\[S(\theta^r) = s_r,\]
so folgt, so lange \(r \leqq n\), mittels (5.)
\[(n-r)a_r = a_r s_0+a_{r-1}s_1+\cdots+a_1 s_{r-1}+s_r \tag{8.}\]
und nach (4.) allgemein
\[0 = a_n s_r+a_{n-1}s_{r+1}+\cdots+a_1 s_{r+n-1}+s_{r+n}. \tag{9.}\]
Aus diesen Formeln folgt aber ferner:
\[\left\{\begin{aligned} f'(\theta) &= n\theta^{n-1}+(n-1)a_1\theta^{n-1}+\cdots+2a_{n-2}\theta+a_{n-1} \\ &= s_0\eta_0+s_1\eta_1+\cdots+s_{n-1}\eta_{n-1}, \\ \theta^r f'(\theta) &= s_r\eta_0+s_{r+1}\eta_1+\cdots+s_{r+n-2}\eta_{n-2}+s_{r+n-1}\eta_{n-1}. \end{aligned}\right.\text{\Sic{d146}} \tag{10.}\] \NFolio{W82}{222}Beachtet man nun den Werth der Determinante des Gleichungssystems (5.), so folgt hieraus mit Rücksicht auf die Definition der Norm und der Discriminante in \Go{de-W82-s2}{§ 2} (4.) und (12.) die wichtige Formel
\[Nf'(\theta) = (-1)^{\frac{1}{2}n(n-1)}\begin{vmatrix} s_0, & s_1, & \ldots & s_{n-1} \\ s_1, & s_2, & \ldots & s_n \\ \hdotsfor{4} \\ s_{n-1}, & s_n, & \ldots & s_{2n-2} \end{vmatrix} = (-1)^{\frac{1}{2}n(n-1)}\Delta(1, \theta, \theta^2, \ldots \theta^{n-1}). \tag{11.}\]
Die Gleichungen (10.) ergeben aber auch mit Rücksicht auf die Definition 1. die zu 1, \(\theta\), \(\theta^2\), \(\ldots\) \(\theta^{n-1}\) complementäre Basis:
\[\frac{\eta_0}{f'(\theta)}, \frac{\eta_1}{f'(\theta)}, \ldots \frac{\eta_{n-1}}{f'(\theta)}.\]

9. Bedeutet \(\mathfrak{a} = [\alpha_1, \alpha_2, \ldots \alpha_n]\) einen Modul, dessen Basis zugleich eine Basis von \(\Omega\) ist, so erhält man aus der zu \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) complementären Basis von \(\Omega\), \(\alpha_1'\), \(\alpha_2'\), \(\ldots\) \(\alpha_n'\) einen anderen Modul \(\mathfrak{a}' = [\alpha_1', \alpha_2', \ldots \alpha_n']\), welcher der zu \(\mathfrak{a}\) \emph{complementäre Modul} genannt wird. Derselbe ist, wie sich aus 5. in Verbindung mit \Go{de-W82-s4}{§ 4}, 2. sofort ergiebt, von der Wahl der Basis von \(\mathfrak{a}\) unabhängig.

10. Wir betrachten ins Besondere den zu \(\mathfrak{o} = [\omega_1, \omega_2, \ldots \omega_n]\) complementären Modul \(\mathfrak{e} = [\varepsilon_1, \varepsilon_2, \ldots \varepsilon_n]\). Setzen wir
\[\omega_r\omega_s = \sum^{\iota} e_{r,s}^{(\iota)}\omega_\iota,\]
so ist nach 3.
\[e_{r,s}^{(\iota)} = e_{s,r}^{(\iota)} = S(\omega_r\omega_s\varepsilon_\iota)\]
eine ganze rationale Function von \(z\), und es folgt:
\[\omega_r\varepsilon_s = \sum^{\iota} e_{r,\iota}^{(s)}\varepsilon_\iota.\]
Hieraus ergiebt sich, dass der Modul \(\mathfrak{o}\mathfrak{e}\) (\Go{de-W82-s4}{§ 4}, 7.) theilbar ist durch \(\mathfrak{e}\); andererseits ist, weil \(\mathfrak{o}\) die Function 1 enthält, \(\mathfrak{e}\) theilbar durch \(\mathfrak{o}\mathfrak{e}\), also
\[\mathfrak{o}\mathfrak{e} = \mathfrak{e},\]
d. h. der Modul \(\mathfrak{e}\), der zwar nicht bloss ganze Functionen enthält, besitzt die charakteristische Eigenschaft II. \Go{de-W82-s7}{§ 7} der Ideale. Dasselbe gilt in Folge dessen auch von dem Modul \(\mathfrak{e}^2\). Da die beiden Moduln \(D\mathfrak{e}\), \(D\mathfrak{e}^2\) nach 7. nur ganze Functionen enthalten, so sind dieselben Ideale, und aus 7. ergiebt sich noch
\[N(D\mathfrak{e}) = D^{n-1}.\]

\NFolio{W82}{223}11. Ist \(\theta\) eine Function in \(\mathfrak{o}\) von der Art, dass 1, \(\theta\), \(\theta^2\), \(\ldots\) \(\theta^{n-1}\) eine Basis von \(\Omega\) bildet, so dass in der irreductibeln Gleichung
\[f(\theta) = \theta^n+a_1\theta^{n-1}+\cdots+a_{n-1}\theta+a_n = 0\]
die Coefficienten \emph{ganze} rationale Functionen von \(z\) sind, so kann man für \(r = 0\), 1, 2, \(\ldots\) \(n-1\) die ganzen rationalen Functionen \(k_\iota^{(r)}\) so bestimmen, dass
\[\theta^r = \sum_{1,n}^{\iota} k_\iota^{(r)}\omega_\iota\]
wird. Wendet man hierauf den Satz 5. und 8. an, so folgt:
\[f'(\theta)\varepsilon_s = k_s^{(0)}\eta_0+k_s^{(1)}\eta_1+\cdots+k_s^{(n-1)}\eta_{n-1},\]
und hieraus ergiebt sich, dass der Modul
\[f'(\theta)\mathfrak{e} = \mathfrak{k}\]
nur \emph{ganze} Functionen enthält. Aus 10. schliesst man, dass derselbe ein \emph{Ideal} ist.

\Head{\SecMark{W82-s11}{§ 11. Das Verzweigungsideal}§ 11.}
\Head{Das Verzweigungsideal.}
1. \emph{Hülfssatz.} Sind je zwei der Ideale \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) relativ prim, so existirt immer eine Function, welche in Bezug auf jedes von ihnen einer gegebenen Function in \(\mathfrak{o}\) congruent ist.

\emph{Beweis.} Man setze
\[\mathfrak{m} = \mathfrak{a}\mathfrak{b}\mathfrak{c}\cdots = \mathfrak{a}\mathfrak{a}_1 = \mathfrak{b}\mathfrak{b}_1 = \mathfrak{c}\mathfrak{c}_1 = \cdots;\]
der grösste gemeinschaftliche Theiler von \(\mathfrak{a}_1 = \mathfrak{b}\mathfrak{c}\ldots\), \(\mathfrak{b}_1 = \mathfrak{a}\mathfrak{c}\ldots\), \(\mathfrak{c}_1 = \mathfrak{a}\mathfrak{b}\ldots\) ist alsdann gleich \(\mathfrak{o}\), da kein Primideal zugleich in \(\mathfrak{a}_1\), \(\mathfrak{b}_1\), \(\mathfrak{c}_1\), \(\ldots\) aufgehen kann. Folglich kann man (\Go{de-W82-s4}{§ 4}, 5.) \(\alpha_1\) aus \(\mathfrak{a}_1\), \(\beta_1\) aus \(\mathfrak{b}_1\), \(\gamma_1\) aus \(\mathfrak{c}_1\), \(\ldots\) so auswählen, dass
\[\alpha_1+\beta_1+\gamma_1+\cdots = 1,\]
also:
\[\begin{gathered} \alpha_1\equiv 1, \quad \beta_1\equiv 0, \quad \gamma_1\equiv 0, \quad \ldots \quad \Mod{\mathfrak{a}}, \\ \alpha_1\equiv 0, \quad \beta_1\equiv 1, \quad \gamma_1\equiv 0, \quad \ldots \quad \Mod{\mathfrak{b}}, \\ \alpha_1\equiv 0, \quad \beta_1\equiv 0, \quad \gamma_1\equiv 1, \quad \ldots \quad \Mod{\mathfrak{c}}, \\ \hdotsfor{1} \end{gathered}\]
Sind daher \(\lambda\), \(\mu\), \(\nu\), \(\ldots\) gegebene Functionen in \(\mathfrak{o}\), so genügt
\[\omega\equiv \lambda\alpha_1+\mu\beta_1+\nu\gamma_1+\cdots\Mod{\mathfrak{m}}\]
den Bedingungen
\[\omega\equiv\lambda\Mod{\mathfrak{a}}, \quad \omega\equiv\mu\Mod{\mathfrak{b}}, \quad \omega\equiv\nu\Mod{\mathfrak{c}}, \quad \ldots\]

\NFolio{W82}{224}2. Es seien \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) die sämmtlichen von einander verschiedenen in einer beliebigen linearen Function \(z-c\) aufgehenden Primideale und
\[\mathfrak{o}(z-c) = \mathfrak{p}^e\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots, \quad e+e_1+e_2+\cdots = n \quad \text{(§ 9, 7.).}\]
Man wähle die Functionen \(\lambda\), \(\lambda_1\), \(\lambda_2\), \(\ldots\) theilbar resp. durch \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), aber nicht durch \(\mathfrak{p}^2\), \(\mathfrak{p}_1^2\), \(\mathfrak{p}_2^2\), \(\ldots\) und lasse \(b\), \(b_1\), \(b_2\), \(\ldots\) beliebige, jedoch von einander verschiedene Constanten bedeuten. Nach 1. lässt sich dann eine Function \(\zeta\) bestimmen, welche den Congruenzen genügt
\[\zeta\equiv b+\lambda\Mod{\mathfrak{p}^2}, \quad \zeta\equiv b_1+\lambda_1\Mod{\mathfrak{p}_1^2}, \quad \zeta\equiv b_2+\lambda_2\Mod{\mathfrak{p}_2^2}, \quad \ldots,\]
also
\[\zeta\equiv b\Mod{\mathfrak{p}}, \quad \zeta\equiv b_1\Mod{\mathfrak{p}_1}, \quad \zeta\equiv b_2\Mod{\mathfrak{p}_2}, \quad \ldots,\]
so dass, wenn \(a\) irgend eine Constante bedeutet, \(\zeta-a\) höchstens durch eines der Primideale \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) und niemals durch eines ihrer Quadrate theilbar ist. Ist daher \(\varphi(t) = \prod(t-a)\) eine ganze Function der Variablen \(t\) mit constanten Coefficienten, so ist \(\varphi(\zeta) = \prod(\zeta-a)\) stets und nur dann durch \(\mathfrak{p}^m\) theilbar, wenn \(\varphi(t)\) algebraisch durch \((t-b)^m\) theilbar ist, und wenn \(\mathfrak{p}^m\) die höchste in \(\varphi(\zeta)\) aufgehende Potenz von \(\mathfrak{p}\) ist, so ist folglich \(\mathfrak{p}^{m-1}\) die höchste in \(\varphi'(\zeta)\) aufgehende Potenz von \(\mathfrak{p}\). Soll daher \(\varphi(\zeta)\) durch \(z-c\) theilbar sein, so muss \(\varphi(t)\) durch die Function \(n^{\text{ten}}\) Grades
\[\psi(t) = (t-b)^e(t-b_1)^{e_1}(t-b_2)^{e_2}\ldots\]
theilbar sein. Mithin ist die Congruenz
\[x_0+x_1\zeta+x_2\zeta^2+\cdots+x_{n-1}\zeta^{n-1}\equiv 0\Mod{z-c}\]
nur durch solche ganze rationale \(x\) zu befriedigen, die alle durch \(z-c\) theilbar sind. Setzt man also, indem man mit \(k_1^{(0)}\), \(k_1^{(1)}\), \(\ldots\) ganze rationale Functionen von \(z\) und mit \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_n\) eine Basis von \(\mathfrak{o}\) bezeichnet:
\[\begin{aligned} 1 &= k_1^{(0)}\omega_1+k_2^{(0)}\omega_2+\cdots+k_n^{(0)}\omega_n, \\ \zeta &= k_1^{(1)}\omega_1+k_2^{(1)}\omega_2+\cdots+k_n^{(1)}\omega_n, \\ \zeta^2 &= k_1^{(2)}\omega_1+k_2^{(2)}\omega_2+\cdots+k_n^{(2)}\omega_n, \\ \hdotsfor{2} \\ \zeta^{n-1} &= k_1^{(n-1)}\omega_1+k_2^{(n-1)}\omega_2+\cdots+k_n^{(n-1)}\omega_n, \end{aligned}\]
so kann die Determinante
\[k = \sum\pm k_1^{(0)}k_2^{(1)}\ldots k_n^{(n-1)}\]
weder identisch verschwinden, noch durch \(z-c\) theilbar sein (vgl. die Note zu \Go{de-W82-s9}{§ 9}, 1.).

\NFolio{W82}{225}Es folgt also, dass
\[N(t-\zeta) = f(t, z)\]
irreductibel ist. Da nun \(f(\zeta, z) = 0\), also \(f(\zeta, c)\) durch \(z-c\) theilbar ist, so muss \(f(t, c)\) durch \(\psi(t)\) theilbar, also, da beide Functionen von gleichem Grade sind,
\[f(t, c) = \psi(t)\]
sein, woraus man noch für eine folgende Anwendung schliesst:
\[S(\zeta)\equiv eb+e_1b_1+e_2b_2+\cdots\Mod{z-c},\]
und, indem man dieselbe Betrachtung auf die Functionen \(\zeta^2\), \(\zeta^3\), \(\ldots\) anwendet, was falls keine der Constanten \(b\) verschwindet, sicher gestattet ist:
\[\begin{aligned} S(\zeta^2) &\equiv eb^2+e_1b_1^2+e_2b_2^2+\cdots\Mod{z-c}, \\ S(\zeta^3) &\equiv eb^3+e_1b_1^3+e_2b_2^3+\cdots\Mod{z-c}. \\ \hdotsfor{2} \end{aligned}\]

Es ist also \(\mathfrak{p}^e\) die höchste in \(f(\zeta, c)\), also \(\mathfrak{p}^{e-1}\) die höchste in \(f'(\zeta, c)\) aufgehende Potenz von \(\mathfrak{p}\), und da
\[f'(\zeta, c)\equiv f'(\zeta, z)\Mod{\mathfrak{p}^e},\]
so ist \(\mathfrak{p}^{e-1}\) auch die höchste in \(f'(\zeta, z)\) aufgehende Potenz von \(\mathfrak{p}\). Hieraus ergiebt sich
\[\mathfrak{o}f'(\zeta, z) = \mathfrak{m}\mathfrak{p}^{e-1}\mathfrak{p}_1^{e_1-1}\ldots,\]
worin \(\mathfrak{m}\) und folglich auch \(N(\mathfrak{m})\) relativ prim zu \(z-c\) ist.

Ist nun \(D\) die Discriminante von \(\Omega\), so ist hiernach und nach \Go{de-W82-s10}{§ 10}, (11.) und \Go{de-W82-s2}{§ 2}, (13.) (von constanten Factoren abgesehen)
\[Nf'(\zeta, z) = \Delta(1, \zeta, \zeta^2, \ldots \zeta^{n-1}) = Dk^2 = (z-c)^{n-s}N(\mathfrak{m}),\]
wenn \(s\) die Anzahl der verschiedenen in \(z-c\) aufgehenden Primideale \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) bedeutet; und da \(k\) und \(N(\mathfrak{m})\) durch \(z-c\) nicht theilbar sind, so ist \((z-c)^{n-s}\) die höchste in \(D\) aufgehende Potenz von \(z-c\). Folglich:
\[D = \prod(z-c)^{n-s}, \tag{1.}\]
worin das Productzeichen \(\prod\) sich auf alle solche linearen Ausdrücke \(z-c\) bezieht, in denen weniger als \(n\) \emph{verschiedene} Primfactoren aufgehen, die also durch die zweite oder eine höhere Potenz eines Primideals theilbar sind.

\emph{Es giebt also nur eine endliche Anzahl linearer Functionen \(z-c\), die durch das Quadrat eines Primideals theilbar sind.}

Wir setzen nun
\[\mathfrak{z} = \prod\mathfrak{p}^{e-1}, \tag{2.}\]
worin sich das Productzeichen \(\prod\) auf alle diejenigen Primideale \(\mathfrak{p}\) bezieht, \NFolio{W82}{226}von denen eine höhere als die erste, nämlich die \(e^{\text{te}}\) Potenz in ihrer Norm aufgeht, und nennen dieses Ideal \(\mathfrak{z}\) das \emph{Verzweigungsideal}. Aus (1.) und (2.) folgt sofort
\[N(\mathfrak{z}) = D. \tag{3.}\]
Da ferner \(n-s \geqq e-1\), also \(e(n-s)-2(e-1) \geqq (e-1)(e-2) \geqq 0\) ist, so ist \(D\) theilbar durch \(\mathfrak{p}^{2(e-1)}\), also auch durch \(\mathfrak{z}^2\), und man kann, wenn man mit \(\mathfrak{d}\) gleichfalls ein Ideal bezeichnet, setzen:
\[\mathfrak{o}D = \mathfrak{d}\mathfrak{z}^2, \quad N(\mathfrak{d}) = D^{n-2}. \tag{4.}\]

3. Ist eine Function \(\varrho\) in \(\mathfrak{o}\) durch jedes in \(z-c\) aufgehende Primideal theilbar, so ist \(S(\varrho)\) durch \(z-c\) theilbar.

\emph{Beweis.} Es sei \(\zeta\) dieselbe Function wie in 2., so dass man setzen kann:
\[x\varrho = x_0+x_1\zeta+x_2\zeta^2+\cdots+x_{n-1}\zeta^{n-1},\]
worin die Coefficienten \(x\), \(x_0\), \(x_1\), \(\ldots\) \(x_{n-1}\) ganze rationale Functionen von \(z\) ohne gemeinsamen Theiler sind, von denen die erste durch \(z-c\) nicht theilbar ist (vgl. 2.). Aus unserer Voraussetzung über die Function \(\varrho\) folgt, wenn die Constanten \(b\) dieselbe Bedeutung wie in 2. haben
\[\begin{aligned} x_0+x_1b+x_2b^2+\cdots+x_{n-1}b^{n-1} &\equiv 0\Mod{z-c}, \\ x_0+x_1b_1+x_2b_1^2+\cdots+x_{n-1}b_1^{n-1} &\equiv 0\Mod{z-c}, \\ x_0+x_1b_2+x_2b_2^2+\cdots+x_{n-1}b_2^{n-1} &\equiv 0\Mod{z-c}, \\ \hdotsfor{2} \end{aligned}\]
und hieraus, indem man die Congruenzen mit \(e\), \(e_1\), \(e_2\), \(\ldots\) multiplicirt und addirt:
\[x_0n+x_1S(\zeta)+x_2S(\zeta^2)+\cdots+x_{n-1}S(\zeta^{n-1}) = xS(\varrho)\equiv 0\Mod{z-c},\]
also, da \(x\) durch \(z-c\) nicht theilbar ist,
\[S(\varrho)\equiv 0\Mod{z-c}\]
w. z. b. w.

4. Es sei jetzt
\[r = (z-c)(z-c_1)(z-c_2)\ldots\]
das Product sämmtlicher von einander verschiedenen Linearfactoren von \(D\) und
\[\mathfrak{r} = \mathfrak{p}\mathfrak{p}_1\mathfrak{p}_2\ldots\]
das Product der sämmtlichen von einander verschiedenen in \(r\) aufgehenden Primideale. Ist wie oben \(\mathfrak{z}\) das Verzweigungsideal, so ist
\[\mathfrak{r}\mathfrak{z} = \prod\mathfrak{p}^e = \mathfrak{o}r \tag{5.}\]
und mithin
\[N(\mathfrak{r}) = \frac{r^n}{D}.\] \NFolio{W82}{227}Jede Function \(\varrho\) in \(\mathfrak{r}\) hat nach 3. die Eigenschaft, dass \(S(\varrho)\) durch \(r\) theilbar ist. Ist nun, wie in \Go{de-W82-s10}{§ 10}
\[\mathfrak{e} = [\varepsilon_1, \varepsilon_2, \ldots \varepsilon_n]\]
der zu \(\mathfrak{o}\) complementäre Modul, \(\varrho\) eine beliebige Function in \(\mathfrak{r}\), so kann man setzen
\[\varrho = x_1\varepsilon_1+x_2\varepsilon_2+\cdots+x_n\varepsilon_n,\]
worin nach \Go{de-W82-s10}{§ 10}, 3.
\[x_\iota = S(\varrho\omega_\iota),\]
also, da \(\varrho\omega_\iota\) eine Function in \(\mathfrak{r}\) ist, \(x_\iota\) eine durch \(r\) theilbare ganze rationale Function von \(z\). Hieraus folgt, dass das Ideal \(\mathfrak{r}\) durch den Modul \(r\mathfrak{e}\) theilbar ist. Es ist also auch das Ideal \(D\mathfrak{r}\) theilbar durch das Ideal \(rD\mathfrak{e}\). Zugleich ist
\[N(D\mathfrak{r}) = r^nD^{n-1}, \quad N(rD\mathfrak{e}) = r^nD^{n-1} \quad \text{(§ 10, 10.);}\]
mithin nach \Go{de-W82-s8}{§ 8}, 9.
\[D\mathfrak{r} = rD\mathfrak{e}\]
oder
\[\mathfrak{r} = r\mathfrak{e}. \tag{6.}\]
Woraus mittelst der obigen Bemerkung über \(\varrho\) folgt, dass, wenn \(\varepsilon\) eine beliebige Function in \(\mathfrak{e}\) bedeutet, \(S(\varepsilon)\) eine \emph{ganze} rationale Function von \(z\) ist. Aus der Formel (6.) folgt durch Multiplication mit \(\mathfrak{z}\) nach (5.)
\[\mathfrak{r}\mathfrak{z} = r\mathfrak{e}\mathfrak{z} = \mathfrak{o}r\]
und folglich
\[\mathfrak{e}\mathfrak{z} = \mathfrak{o}. \tag{7.}\]
Multiplicirt man die letzte Gleichung mit \(D\), so ergiebt sich aus (4.)
\[\mathfrak{e}D\mathfrak{z} = \mathfrak{z}^2\mathfrak{d},\]
folglich
\[D\mathfrak{e} = \mathfrak{z}\mathfrak{d} \tag{8.}\]
und durch Multiplication dieser Gleichung mit \(\mathfrak{e}\) nach (7.)
\[D\mathfrak{e}^2 = \mathfrak{d}. \tag{9.}\]

4\Sic{d147}. Ist \(\theta\) eine ganze Function von \(z\) in \(\Omega\) und \(N(t-\theta) = f(t)\), so ist \(f'(\theta)\) theilbar durch das Verzweigungsideal \(\mathfrak{z}\).

\emph{Beweis.} Ist \(f(t)\) reductibel, so ist \(f'(\theta) = 0\), also sicher theilbar durch \(\mathfrak{z}\). Im anderen Fall ist nach \Go{de-W82-s10}{§ 10}, 11.
\[\mathfrak{e}f'(\theta) = \mathfrak{k}\] \NFolio{W82}{228}ein Ideal, folglich durch Multiplication mit \(\mathfrak{z}\) nach (7.)
\[\mathfrak{o}f'(\theta) = \mathfrak{k}\mathfrak{z}. \tag{10.}\]
Zugleich folgt, wenn wir wie in \Go{de-W82-s10}{§ 10}, 11.
\[\begin{aligned} \theta^r &= \sum^{\iota} k_\iota^{(r)}\omega_\iota, \\ k &= \sum\pm k_1^{(0)}k_2^{(1)}\ldots k_n^{(n-1)} \end{aligned}\]
setzen,
\[\begin{aligned} Nf'(\theta) &= N(\mathfrak{k})N(\mathfrak{z}) = DN(\mathfrak{k}) \\ &= \text{const. } k^2D \quad \text{(§ 10, (11.) und § 2, (13.)),} \end{aligned}\]
also:
\[N(\mathfrak{k}) = \text{const. } k^2 \tag{11.}\]
ein vollständiges Quadrat.

\Head{\SecMark{W82-s12}{§ 12. Die gebrochenen Functionen von z im Körper }§ 12.}
\Head{Die gebrochenen Functionen von \(z\) im Körper \(\Omega\).}
1. Jede beliebige Function \(\eta\) in \(\Omega\) lässt sich nach \Go{de-W82-s3}{§ 3}, 3. auf unendlich viele Arten als Quotient zweier ganzen Functionen von \(z\) darstellen (der Nenner kann sogar eine ganze rationale Function von \(z\) sein). Es sei also
\[\eta = \frac{\nu}{\mu}\]
und \(\mu\), \(\nu\) ganze Functionen von \(z\) (Functionen in \(\mathfrak{o}\)). Ist nun \(\mathfrak{m}\) der grösste gemeinschaftliche Theiler der beiden Hauptideale \(\mathfrak{o}\mu\), \(\mathfrak{o}\nu\), also, wenn \(\mathfrak{a}\), \(\mathfrak{b}\) relative Primideale sind,
\[\mathfrak{o}\mu = \mathfrak{a}\mathfrak{m}, \quad \mathfrak{o}\nu = \mathfrak{b}\mathfrak{m}, \tag{1.}\]
so folgt (\Go{de-W82-s4}{§ 4}, 6.)
\[\mathfrak{a}\nu = \mathfrak{b}\mu \text{ oder } \mathfrak{a}\eta = \mathfrak{b}. \tag{2.}\]

Ist also \(\alpha\) eine beliebige Function in \(\mathfrak{a}\), so ist \(\alpha\eta\) in \(\mathfrak{b}\) enthalten, also jedenfalls eine ganze Function von \(z\). Ist umgekehrt \(\alpha\) eine ganze Function von \(z\), welche die Eigenschaft hat, dass \(\alpha\eta = \beta\) eine ganze Function ist, so folgt
\[\alpha\nu = \beta\mu,\]
also nach (1.)
\[\alpha\mathfrak{b} = \beta\mathfrak{a};\]
da nun \(\mathfrak{a}\), \(\mathfrak{b}\) relativ prim sind, so muss \(\alpha\) durch \(\mathfrak{a}\), \(\beta\) durch \(\mathfrak{b}\) theilbar sein, und daraus folgt:

\NFolio{W82}{229}Es ist \(\mathfrak{a}\) der Inbegriff aller derjenigen ganzen Functionen \(\alpha\), welche die Eigenschaft haben, dass \(\alpha\eta\) eine ganze Function ist, und der Inbegriff aller dieser ganzen Functionen \(\alpha\eta\) ist das Ideal \(\mathfrak{b}\); oder anders ausgedrückt:

\emph{Es ist \(\mathfrak{b}\) das kleinste gemeinschaftliche Vielfache von \(\mathfrak{o}\eta\) und \(\mathfrak{o}\), ebenso \(\mathfrak{a}\) das kleinste gemeinschaftliche Vielfache von \(\frac{\mathfrak{o}}{\eta}\) und \(\mathfrak{o}\).} Hiernach muss, wenn \(\mathfrak{a}'\), \(\mathfrak{b}'\) zwei der Bedingung
\[\mathfrak{a}'\eta = \mathfrak{b}'\]
genügende Ideale sind, \(\mathfrak{a}'\) durch \(\mathfrak{a}\) theilbar sein. Sei also
\[\mathfrak{a}' = \mathfrak{n}\mathfrak{a},\]
so folgt:
\[\mathfrak{b}' = \mathfrak{n}\mathfrak{a}\eta = \mathfrak{n}\mathfrak{b}.\]
Umgekehrt ist auch für ein beliebiges Ideal \(\mathfrak{n}\)
\[\mathfrak{n}\mathfrak{a}\eta = \mathfrak{n}\mathfrak{b}.\]

2. Es seien jetzt \(\mathfrak{a}\), \(\mathfrak{b}\) zwei der Bedingung
\[\mathfrak{a}\eta = \mathfrak{b}\]
genügende Ideale, gleichviel ob relativ prim oder nicht. Der Quotient \(\frac{\mathfrak{b}}{\mathfrak{a}}\) ist nach \Go{de-W82-s4}{§ 4}, 8. der Inbegriff aller derjenigen Functionen \(\gamma\), welche die Eigenschaft haben, dass \(\mathfrak{a}\gamma\) durch \(\mathfrak{b}\) theilbar ist. Zu diesen Functionen gehören gewiss alle Functionen von der Form \(\omega\eta\), wenn \(\omega\) eine beliebige Function in \(\mathfrak{o}\) bedeutet. Aber auch umgekehrt ist jede Function \(\gamma\) von dieser Form; denn da \(\mathfrak{a}\gamma\) durch \(\mathfrak{b}\), also auch durch \(\mathfrak{o}\) theilbar ist, so ist es ein Ideal (da es die Eigenschaften I., II. \Go{de-W82-s7}{§ 7} besitzt), also wenn \(\mathfrak{c}\) gleichfalls ein Ideal ist:
\[\mathfrak{a}\gamma = \mathfrak{c}\mathfrak{b}\]
und durch Multiplication mit \(\eta\)
\[\mathfrak{b}\gamma = \mathfrak{c}\mathfrak{b}\eta.\]
Ist nun wie oben \(\eta = \frac{\nu}{\mu}\), und, wenn \(\varrho\), \(\sigma\) ganze Functionen sind, \(\gamma = \frac{\varrho}{\sigma}\), so folgt hieraus
\[\mathfrak{b}\varrho\mu = \mathfrak{c}\mathfrak{b}\nu\sigma,\]
also:
\[\mathfrak{o}\varrho\mu = \mathfrak{c}\nu\sigma, \quad \mathfrak{o}\gamma = \mathfrak{c}\eta.\]
Beides zusammen liefert den Satz
\[\mathfrak{o}\eta = \frac{\mathfrak{b}}{\mathfrak{a}}. \tag{3.}\] \NFolio{W82}{230}Sind in dieser Darstellung \(\mathfrak{b}\), \(\mathfrak{a}\) relativ prim, was nach 1. stets und nur auf eine Weise angenommen werden kann, so soll \(\mathfrak{b}\) das \emph{Oberideal}, \(\mathfrak{a}\) das \emph{Unterideal} der Function \(\eta\) heissen.

3. Ist wieder allgemein
\[\mathfrak{a}\eta = \mathfrak{b}, \text{ also } \mathfrak{o}\eta = \frac{\mathfrak{b}}{\mathfrak{a}}\]
und \(\alpha\) eine beliebige Function in \(\mathfrak{a}\), \(\beta\) eine zugehörige Function in \(\mathfrak{b}\), so ist
\[\eta = \frac{\beta}{\alpha} \text{ und } \mathfrak{a}\beta = \mathfrak{b}\alpha.\]
Hieraus folgt durch Bildung der Normen
\[N(\eta) = \text{const. } \frac{N(\mathfrak{a})}{N(\mathfrak{b})}.\text{\Sic{d148}}\]

4. Sind \(\eta\), \(\eta'\) zwei Functionen in \(\Omega\) und ist wie in 1.
\[\mathfrak{a}\eta = \mathfrak{b}; \quad \mathfrak{a}'\eta' = \mathfrak{b}',\]
gleichviel ob \(\mathfrak{a}\), \(\mathfrak{b}\); \(\mathfrak{a}'\), \(\mathfrak{b}'\) relativ prim sind oder nicht, so folgt
\[\mathfrak{a}\mathfrak{a}'\eta\eta' = \mathfrak{b}\mathfrak{b}'.\]
Es folgen also aus
\[\mathfrak{o}\eta = \frac{\mathfrak{b}}{\mathfrak{a}}, \quad \mathfrak{o}\eta' = \frac{\mathfrak{b}'}{\mathfrak{a}'}\]
die Gleichungen
\[\mathfrak{o}\eta\eta' = \frac{\mathfrak{b}\mathfrak{b}'}{\mathfrak{a}\mathfrak{a}'}, \quad \mathfrak{o}\frac{1}{\eta} = \frac{\mathfrak{a}}{\mathfrak{b}}, \quad \mathfrak{o}\frac{\eta}{\eta'} = \frac{\mathfrak{b}\mathfrak{a}'}{\mathfrak{a}\mathfrak{b}'}.\]

5. Ist \(\mathfrak{a}\eta = \mathfrak{b}\), \(\mathfrak{a}\eta' = \mathfrak{b}'\), so wird auch
\[\mathfrak{a}(\eta\pm\eta') = \mathfrak{b}''\]
ein Ideal sein, weil, wenn \(\alpha\eta\), \(\alpha\eta'\) ganze Functionen sind, stets auch \(\alpha(\eta\pm\eta')\) eine solche ist. Ist also
\[\mathfrak{o}\eta = \frac{\mathfrak{b}}{\mathfrak{a}}, \quad \mathfrak{o}\eta' = \frac{\mathfrak{b}'}{\mathfrak{a}},\]
so folgt
\[\mathfrak{o}(\eta\pm\eta') = \frac{\mathfrak{b}''}{\mathfrak{a}};\]
haben die beiden Ideale \(\mathfrak{b}\), \(\mathfrak{b}'\) einen gemeinsamen Theiler, so ist derselbe auch Theiler von \(\mathfrak{b}''\).

6. Es sei jetzt \(\varrho\) eine Function in \(\Omega\), deren Oberideal durch ein beliebig gegebenes Primideal \(\mathfrak{p}\), aber nicht durch \(\mathfrak{p}^2\) theilbar ist (solche Functionen \NFolio{W82}{231}existiren stets; dieselben können sogar ganze Functionen von \(z\) sein), also
\[\mathfrak{o}\varrho = \frac{\mathfrak{m}\mathfrak{p}}{\mathfrak{n}},\]
worin \(\mathfrak{m}\), \(\mathfrak{n}\) durch \(\mathfrak{p}\) nicht theilbare Ideale sind. Sei ferner \(\eta\) eine beliebige Function in \(\Omega\), deren Unterideal durch \(\mathfrak{p}\) nicht theilbar ist, also
\[\mathfrak{o}\eta = \frac{\mathfrak{b}}{\mathfrak{a}}\]
und \(\mathfrak{a}\) nicht theilbar durch \(\mathfrak{p}\). Man wähle eine beliebige Function \(\alpha\) in \(\mathfrak{a}\), die nicht durch \(\mathfrak{p}\) theilbar ist, und eine entsprechende Function \(\beta\) in \(\mathfrak{b}\), so dass
\[\eta = \frac{\beta}{\alpha}\]
wird. Sei
\[\alpha\equiv\alpha_0, \quad \beta\equiv\beta_0\Mod{\mathfrak{p}}, \quad c_0 = \frac{\beta_0}{\alpha_0},\]
worin \(\alpha_0\), \(\beta_0\), \(c_0\) Constanten sind, deren erste von Null verschieden ist. Nach 5. ist
\[\mathfrak{o}(\eta-c_0) = \mathfrak{o}\frac{\beta-c_0\alpha}{\alpha} = \frac{\mathfrak{b}_1}{\mathfrak{a}},\]
und aus
\[\mathfrak{a}(\beta-c_0\alpha) = \mathfrak{b}_1\alpha, \quad \beta-c_0\alpha\equiv 0\Mod{\mathfrak{p}}\]
folgt, da \(\alpha\) durch \(\mathfrak{p}\) nicht theilbar ist, dass \(\mathfrak{b}_1\) durch \(\mathfrak{p}\) theilbar sein muss. Setzt man also
\[\eta-c_0 = \varrho\eta_1,\]
so ist auch das Unterideal von \(\eta_1\) durch \(\mathfrak{p}\) nicht theilbar. Auf diese Weise lässt sich eine ganz bestimmte Reihe von Constanten \(c_0\), \(c_1\), \(\ldots\) \(c_{r-1}\), \(\ldots\) der Art ermitteln, dass
\[\begin{aligned} \eta &= c_0+\varrho\eta_1, \\ \eta_1 &= c_1+\varrho\eta_2, \\ \hdotsfor{2} \\ \eta_{r-1} &= c_{r-1}+\varrho\eta_r, \quad \ldots, \end{aligned}\]
worin die \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_r\), \(\ldots\) Functionen bedeuten, deren Unterideale keine andern Primfactoren haben können als das Unterideal von \(\eta\) und das Oberideal von \(\varrho\) mit Ausschluss von \(\mathfrak{p}\). Demnach ist für jedes ganze positive \(r\)
\[\eta = c_0+c_1\varrho+\cdots+c_{r-1}\varrho^{r-1}+\eta_r\varrho^r.\]
Ist das Unterideal von \(\zeta\) durch \(\mathfrak{p}^s\), nicht durch \(\mathfrak{p}^{s+1}\) theilbar, so kann man dieselbe Betrachtung auf die Function \(\eta = \zeta\varrho^s\) anwenden und erhält
\[\zeta = c_0\varrho^{-s}+c_1\varrho^{-s+1}+\cdots+c_{r-1}\varrho^{-s+r}+\eta_r\varrho^{-s+r}.\text{\Sic{d149}}\]

\NFolio{W82}{232}\Head{\SecMark{W82-s13}{§ 13. Die rationalen Transformationen der Functionen des Körpers }§ 13.}
\Head{Die rationalen Transformationen der Functionen des Körpers \(\Omega\).}
Ist \(z_1\) eine beliebige, nicht constante, Function des Körpers \(\Omega\) (eine \emph{Variable} in \(\Omega\)), so besteht, wie in \Go{de-W82-s2}{§ 2} nachgewiesen, zwischen \(z_1\) und \(z\) eine irreductible algebraische Gleichung, welche, von Nennern befreit, in Bezug auf \(z_1\) vom Grade \(e\), in Bezug auf \(z\) vom Grade \(e_1\) sei. Es ist, wie eben dort gezeigt, \(e\) ein Divisor von \(n\), \(n = ef\). Es sei diese Gleichung
\[G(\overset{e}{z}_1, \overset{e_1}{z}) = 0. \tag{1.}\]
Jede rationale Function \(\zeta\) von \(z\) und \(z_1\) lässt sich (\Go{de-W82-s1}{§ 1}) mit Hilfe dieser Gleichung auf die beiden Formen bringen
\[\left\{\begin{aligned} \zeta &= x_0+x_1z_1+\cdots+x_{e-1}z_1^{e-1}, \\ \zeta &= x_0^{(1)}+x_1^{(1)}z+\cdots+x_{e_1-1}^{(1)}z^{e_1-1} \end{aligned}\right. \tag{2.}\]
und zwar nur auf eine Weise so, dass \(x_0\), \(x_1\), \(\ldots\) \(x_{e-1}\) rationale Functionen von \(z\), \(x_0^{(1)}\), \(x_1^{(1)}\), \(\ldots\) \(x_{e_1-1}^{(1)}\) rationale Functionen von \(z_1\) sind.

Ist nun \(\theta\) eine solche Function, dass 1, \(\theta\), \(\theta^2\), \(\ldots\) \(\theta^{n-1}\) eine Basis\Fn{Man könnte statt der Basis 1, \(\theta\), \(\ldots\) \(\theta^{n-1}\) auch eine beliebige andere Basis von \(\Omega\) dieser Betrachtung zu Grunde legen. Es genügt aber für unsern Zweck, wenn wir gerade diese wählen.} von \(\Omega\) (in Bezug auf \(z\)) bilden, so bilden nach \Go{de-W82-s2}{§ 2} die \(n\) Functionen
\[\left\{\begin{array}{lllll} 1, & z_1, & z_1^2, & \ldots & z_1^{e-1}, \\ \theta, & \theta z_1, & \theta z_1^2, & \ldots & \theta z_1^{e-1}, \\ \hdotsfor{5} \\ \theta^{f-1}, & \theta^{f-1}z_1, & \theta^{f-1}z_1^2, & \ldots & \theta^{f-1}z_1^{e-1} \end{array}\right. \tag{3.}\]
gleichfalls eine solche Basis, und daraus ergiebt sich nach (2.), dass zwischen den \(e_1f = n_1\) Functionen
\[\left\{\begin{array}{lllll} 1, & z, & z^2, & \ldots & z^{e_1-1}, \\ \theta, & \theta z, & \theta z^2, & \ldots & \theta z^{e_1-1} \\ \hdotsfor{5} \\ \theta^{f-1}, & \theta^{f-1}z, & \theta^{f-1}z^2, & \ldots & \theta^{f-1}z^{e_1-1}, \end{array}\right. \tag{4.}\]
die zur Abkürzung mit
\[\eta_1^{(1)}, \quad \eta_2^{(1)}, \quad \ldots \quad \eta_{n_1}^{(1)}\]
bezeichnet sein mögen, eine Gleichung von der Form
\[x_1^{(1)}\eta_1^{(1)}+x_2^{(1)}\eta_2^{(1)}+\cdots+x_{n_1}^{(1)}\eta_{n_1}^{(1)} = 0\] \NFolio{W82}{233}nur dann besteht, wenn die rationalen Functionen \(x_1^{(1)}\), \(x_2^{(1)}\), \(\ldots\) \(x_{n_1}^{(1)}\) von \(z_1\) sämmtlich verschwinden. Daraus folgt nach (2.), dass jede Function \(\eta\) in \(\Omega\), und zwar nur auf eine einzige Art, darstellbar ist in der Form:
\[\eta = x_1^{(1)}\eta_1^{(1)}+x_2^{(1)}\eta_2^{(1)}+\cdots+x_{n_1}^{(1)}\eta_{n_1}^{(1)},\]
worin die \(x^{(1)}\) rationale Functionen von \(z_1\) sind.

Jede solche Function \(\eta\) genügt einer algebraischen Gleichung vom Grade \(n_1\), deren Coefficienten rational von \(z_1\) abhängen, denn es ist
\[\begin{aligned} \eta\eta_1^{(1)} &= x_{1,1}^{(1)}\eta_1^{(1)}+x_{1,2}^{(1)}\eta_2^{(1)}+\cdots+x_{1,n_1}^{(1)}\eta_{n_1}^{(1)}, \\ \eta\eta_2^{(1)} &= x_{2,1}^{(1)}\eta_1^{(1)}+x_{2,2}^{(1)}\eta_2^{(1)}+\cdots+x_{2,n_1}^{(1)}\eta_{n_1}^{(1)}, \\ \hdotsfor{2} \\ \eta\eta_{n_1}^{(1)} &= x_{n_1,1}^{(1)}\eta_1^{(1)}+x_{n_1,2}^{(1)}\eta_2^{(1)}+\cdots+x_{n_1,n_1}^{(1)}\eta_{n_1}^{(1)}, \end{aligned}\]
und mithin
\[\begin{vmatrix} x_{1,1}^{(1)}-\eta, & x_{1,2}^{(1)}, & \ldots & x_{1,n_1}^{(1)} \\ x_{2,1}^{(1)}, & x_{2,2}^{(1)}-\eta, & \ldots & x_{2,n_1}^{(1)} \\ \hdotsfor{4} \\ x_{n_1,1}^{(1)}, & x_{n_1,2}^{(1)}, & \ldots & x_{n_1,n_1}^{(1)}-\eta \end{vmatrix} = 0.\]

Es lässt sich nun zeigen, dass man eine Function \(\eta = \theta_1\) so auswählen kann, dass \(\theta_1\) nicht zugleich einer Gleichung niedrigeren Grades, deren Coefficienten rational von \(z_1\) abhängen, genügt.

Wir stützen uns zum Beweis dieser Behauptung auf den folgenden Satz, dessen Beweis sich leicht durch den Schluss von \(m-1\) auf \(m\) ergiebt. Ist
\[F(x_1, x_2, \ldots x_m)\]
eine ganze rationale Function von \(x_1\), \(x_2\), \(\ldots\) \(x_m\), deren Coefficienten Functionen in \(\Omega\) sind, die nicht alle verschwinden, so kann man für die \(x_1\), \(x_2\), \(\ldots\) \(x_m\) solche constanten oder rational von \(z_1\) abhängigen Grössen setzen, dass \(F\) in eine nicht verschwindende Function in \(\Omega\) übergeht. Ist also \(F(x_1, x_2, \ldots x_m)\) für \emph{alle} solche \(x_1\), \(x_2\), \(\ldots\) \(x_m\) gleich Null, so folgt auch für beliebige constante oder rational von \(z_1\) abhängige \(dx_1\), \(dx_2\), \(\ldots\) \(dx_m\)
\[dF = F'(x_1)dx_1+F'(x_2)dx_2+\cdots+F'(x_m)dx_m = 0.\]
Ist nun
\[\theta_1 = x_1\eta_1^{(1)}+x_2\eta_2^{(1)}+\cdots+x_{n_1}\eta_{n_1}^{(1)}\]
und
\[\left\{\begin{aligned} 1 &= x_{1,0}\eta_1^{(1)}+x_{2,0}\eta_2^{(1)}+\cdots+x_{n_1,0}\eta_{n_1}^{(1)}, \\ \theta_1 &= x_{1,1}\eta_1^{(1)}+x_{2,1}\eta_2^{(1)}+\cdots+x_{n_1,1}\eta_{n_1}^{(1)}, \\ \hdotsfor{2} \\ \theta_1^m &= x_{1,m}\eta_1^{(1)}+x_{2,m}\eta_2^{(1)}+\cdots+x_{n_1,m}\eta_{n_1}^{(1)}, \end{aligned}\right. \tag{5.}\] \NFolio{W82}{234}so sind die \(x_{k,h}\) ganze rationale und homogene Functionen vom Grade \(h\) von \(x_1\), \(x_2\), \(\ldots\) \(x_{n_1}\) und hängen ausserdem rational von \(z_1\) ab.

Ist also
\[\varphi(\theta_1) = a_m\theta_1^m+a_{m-1}\theta_1^{m-1}+\cdots+a_1\theta_1+a_0 = 0\]
die Gleichung niedrigsten Grades, welcher \(\theta_1\) genügt, deren Coefficienten rational von \(z_1\) abhängen, so genügen die Functionen \(a_0\), \(a_1\), \(\ldots\) \(a_m\) der Bedingung
\[a_0x_{\iota,0}+a_1x_{\iota,1}+\cdots+a_mx_{\iota,m} = 0, \quad (\iota = 1, 2, \ldots n_1)\]
und zugleich ist \(m \leqq n_1\). Da nun nicht alle aus den Coefficienten \(x_{h,k}\) zu bildenden \(m\)-reihigen Determinanten verschwinden können, weil sonst \(\theta_1\) einer Gleichung von niedrigerem als dem \(m^{\text{ten}}\) Grade genügen würde, so folgt aus letzteren Gleichungen, dass man die \(a_0\), \(a_1\), \(\ldots\) \(a_m\) als ganze homogene Functionen von \(x_1\), \(x_2\), \(\ldots\) \(x_{n_1}\) voraussetzen kann.

Wenn nun die Gleichung \(\varphi(\theta_1) = 0\) für alle rational von \(z_1\) abhängigen \(x_1\), \(x_2\), \(\ldots\) \(x_{n_1}\) bestehen soll, so muss nach obigem Satze auch
\[d\varphi = \varphi'(\theta_1)d\theta_1+da_m\theta_1^m+\cdots+da_1\theta_1+da_0 = 0\]
sein, und wenn \(m < n_1\) ist, so lassen sich die \(dx_1\), \(dx_2\), \(\ldots\) \(dx_{n_1}\), ohne dass sie alle verschwinden, so bestimmen, dass
\[da_m : da_{m-1} : \ldots : da_1 : da_0 = a_m : a_{m-1} : \ldots : a_1 : a_0\]
und folglich
\[\varphi'(\theta_1)d\theta_1 = 0\]
ist. Da aber \(\varphi'(\theta_1)\) vom Grade \(m-1\) ist, so muss \(d\theta_1 = 0\), also \(dx_1 = 0\), \(dx_2 = 0\), \(\ldots\) \(dx_{n_1} = 0\) sein. Daher kann nur \(m = n_1\) sein.

Ist also \(\theta_1\) so bestimmt, dass die Gleichung niedrigsten Grades
\[F_1(\overset{n_1}{\theta}_1, z_1) = 0\]
den Grad \(n_1\) wirklich erreicht, so lassen sich alle Functionen in \(\Omega\), und zwar nur auf eine Weise in der Form darstellen
\[\eta = x_0^{(1)}+x_1^{(1)}\theta_1+\cdots+x_{n_1-1}^{(1)}\theta_1^{n_1-1},\]
worin die Coefficienten \(x_0^{(1)}\), \(x_1^{(1)}\), \(\ldots\) \(x_{n_1-1}^{(1)}\) rational von \(z_1\) abhängen; denn man kann unter dieser Voraussetzung \(\eta_1^{(1)}\), \(\eta_2^{(1)}\), \(\ldots\) \(\eta_{n_1}^{(1)}\) vermittelst der Gleichungen (5.) in der angegebenen Weise darstellen.

\emph{Es lassen sich also sowohl \(z_1\), \(\theta_1\) rational durch \(z\), \(\theta\), als auch umgekehrt \(z\), \(\theta\) rational durch \(z_1\), \(\theta_1\) darstellen.}

Die Variable \(z\), die wir bisher als die unabhängige bezeichnet haben, kann daher jede beliebige (nicht constante) Function des Körpers \(\Omega\) sein. \NFolio{W82}{235}Während aber die Gesammtheit aller Functionen des Körpers \(\Omega\) gänzlich ungeändert bleibt, sind die Begriffe: \emph{Basis, Norm, Spur, Discriminante, ganze Function, Modul, Ideal,} wesentlich abhängig von der Wahl der \emph{unabhängigen} Veränderlichen \(z\).

In dem besonderen Falle nur, wenn zwei Variable \(z\), \(z_1\) linear von einander abhängen, ist eine Basis von \(\Omega\) in Bezug auf \(z\) zugleich eine solche in Bezug auf \(z_1\); ebenso sind Normen, Spuren und Discriminanten in diesem Fall für \(z\) und \(z_1\) identisch.

Sind \(\alpha\), \(\beta\) irgend zwei Functionen in \(\Omega\), so bestehen zwischen denselben Gleichungen, deren linker Theil eine ganze rationale Function von \(\alpha\) und \(\beta\) ist.

Unter diesen ist eine (nach \Go{de-W82-s1}{§ 1})
\[F(\alpha, \beta) = 0,\]
welche sowohl in Bezug auf \(\alpha\) als in Bezug auf \(\beta\) von möglichst niedrigem Grade ist, und diese soll die \emph{zwischen \(\alpha\) und \(\beta\) bestehende irreductible Gleichung} heissen. Diese ist, von einem constanten Factor abgesehen, völlig bestimmt.

\Head{\SecMark{W82-h1146}{II. Abtheilung}II. Abtheilung.}
\Head{\SecMark{W82-s14}{§ 14. Die Punkte der Riemannschen Fläche}§ 14.}
\Head{Die Punkte der \Name{Riemann}schen Fläche.}
Die bisherigen Betrachtungen über die Functionen des Körpers \(\Omega\) waren rein formaler Natur. Alle Resultate waren rationale, d. h. nach den Regeln der Buchstabenrechnung mittelst der vier Species abgeleitete Folgerungen aus der zwischen zwei Functionen in \(\Omega\) bestehenden irreductibeln Gleichung. Die numerischen Werthe dieser Functionen kamen nirgends in Betracht. Man würde sogar, ohne andere Principien anzuwenden, die formelle Behandlung noch wesentlich weiter treiben können, indem man zwei Functionen des Körpers \(\Omega\) nicht als durch eine Gleichung verbunden, sondern als unabhängige Veränderliche auffasst, wobei dann alles auf algebraische Theilbarkeit von rationalen Functionen zweier Veränderlichen hinausläuft. Wir haben auch diesen Weg durchgeführt, der jedoch in Darstellung und Ausdrucksweise sehr schwerfällig ist und bezüglich der Strenge \NFolio{W82}{236}nichts mehr leistet als der im Vorhergehenden benutzte Gang. Nachdem nun aber der formale Theil der Untersuchung so weit geführt ist, drängt sich die Frage auf, \emph{in welchem Umfange es möglich ist, den Functionen in \(\Omega\) solche bestimmten Zahlenwerthe beizulegen, dass alle zwischen diesen Functionen bestehenden rationalen Relationen (Identitäten) in richtige Zahlengleichungen übergehen.} Es erweist sich bei dieser Untersuchung als zweckmässig, auch das Unendlichgrosse als \emph{eine} bestimmte Zahl \(\infty\) (Constante) zu betrachten, mit welcher nach bestimmten Regeln gerechnet wird\Fn{Das Unendliche als einen bestimmten Werth zu betrachten ist in der Functionentheorie vielfach üblich und nützlich. Es spricht sich dies bei \Name{Riemann} z. B. darin aus, dass er seine die algebraischen Functionen darstellenden Flächen als geschlossen betrachtet.}. Die mittelst der rationalen Operationen in dem so erweiterten Zahlengebiet ausgeführten Rechnungen führen stets zu einem ganz bestimmten Zahlenresultat, wenn nicht im Verlaufe der Rechnung eines der Zeichen \(\infty\pm\infty\), \(0.\infty\), \(\frac{0}{0}\), \(\frac{\infty}{\infty}\) auftritt, Zeichen, welchen kein bestimmter Werth zukommt. Das Auftreten einer solchen Unbestimmtheit in einer Gleichung ist nicht als ein Widerspruch aufzufassen, da in diesem Fall die Gleichung gar keine bestimmte Behauptung mehr enthält, also von der Wahrheit oder Unwahrheit derselben auch keine Rede sein kann. Unter den Functionen des Körpers \(\Omega\) finden sich ausser unendlich vielen Veränderlichen auch sämmtliche Constanten, d. h. Zahlen. Hiernach gelangt man durch die oben gestellte Forderung zu folgendem Begriff.

1. \emph{Definition.} Wenn \emph{alle} Individuen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) des Körpers \(\Omega\) durch \emph{bestimmte} Zahlwerthe \(\alpha_0\), \(\beta_0\), \(\gamma_0\), \(\ldots\) so ersetzt werden, dass
\[\begin{gathered} \text{(I.)}\quad \alpha_0 = \alpha, \text{ falls } \alpha \text{ constant ist, und allgemein} \\ \text{(II.)}\quad (\alpha+\beta)_0 = \alpha_0+\beta_0, \qquad \text{(IV.)}\quad (\alpha\beta)_0 = \alpha_0\beta_0, \\ \text{(III.)}\quad (\alpha-\beta)_0 = \alpha_0-\beta_0, \qquad \text{(V.)}\quad \left(\frac{\alpha}{\beta}\right)_0 = \frac{\alpha_0}{\beta_0} \end{gathered}\]
wird, so soll einem solchen Zusammentreffen bestimmter Werthe ein \emph{Punkt} \(\mathfrak{P}\) zugeordnet werden (den man sich zur Versinnlichung irgend wie im Raume gelegen vorstellen mag\Fn{Eine geometrische Versinnlichung des „Punktes“ ist übrigens keineswegs nothwendig, und trägt zu einer leichteren Auffassung nicht einmal viel bei. Es genügt, das Wort „Punkt“ als einen kurzen und bequemen Ausdruck für die beschriebene Werth-Coexistenz zu betrachten.}), und wir sagen, \emph{in} \(\mathfrak{P}\) sei \(\alpha = \alpha_0\), oder \(\alpha\) habe \emph{in} \(\mathfrak{P}\) den Werth \(\alpha_0\). Zwei Punkte heissen stets und nur dann verschieden, \NFolio{W82}{237}wenn eine Function \(\alpha\) in \(\Omega\) existirt, die in beiden Punkten verschiedene Werthe hat.

Aus dieser Definition des Punktes soll nun die Existenz desselben, sowie der Umfang des Begriffes deducirt werden. Zunächst ist aber hervorzuheben, dass nach dieser Definition der „Punkt“ ein zum Körper \(\Omega\) gehöriger \emph{invarianter} Begriff ist, der in keiner Weise abhängt von der Wahl der unabhängigen Veränderlichen, durch welche man die Functionen des Körpers darstellt.

2. \emph{Satz.} Ist ein Punkt \(\mathfrak{P}\) gegeben, und \(z\) eine in \(\mathfrak{P}\) endliche Variable in \(\Omega\) (eine solche existirt für jeden Punkt; denn ist \(z_0 = \infty\), so ist \(\left(\frac{1}{z}\right)_0 = 0\), also endlich), so hat auch jede ganze Function \(\omega\) von \(z\) in \(\mathfrak{P}\) einen endlichen Werth \(\omega_0\) --- denn zwischen \(\omega\) und \(z\) besteht eine Relation von der Form
\[1 = a\frac{1}{\omega}+b\frac{1}{\omega^2}+\cdots+k\frac{1}{\omega^m},\]
worin \(a\), \(b\), \(\ldots\) \(k\) als \emph{ganze rationale} Functionen von \(z\) nach (II.), (III.), (IV.) in \(\mathfrak{P}\) endliche Werthe haben. Mithin kann \(\left(\frac{1}{\omega}\right)_0\) nicht gleich 0, also \(\omega_0\) nicht gleich \(\infty\) sein.

3. \emph{Satz.} Ist \(z\) irgend eine in \(\mathfrak{P}\) endliche Variable, so ist der Inbegriff \(\mathfrak{p}\) aller derjenigen ganzen Functionen \(\pi\) von \(z\), welche in \(\mathfrak{P}\) verschwinden, ein Primideal in \(z\); wir sagen, der Punkt \(\mathfrak{P}\) \emph{erzeuge} dies Primideal \(\mathfrak{p}\). Ist \(\omega\) eine ganze Function von \(z\), welche in \(\mathfrak{P}\) den Werth \(\omega_0\) hat, so ist \(\omega\equiv\omega_0\Mod{\mathfrak{p}}\).

\emph{Beweis.} Ist \(\pi_0' = 0\), \(\pi_0'' = 0\), so ist auch \((\pi'+\pi'')_0 = \pi_0'+\pi_0'' = 0\), und wenn \(\omega\) eine beliebige ganze Function von \(z\), also \(\omega_0\) endlich ist, so folgt aus \(\pi_0 = 0\) auch \((\omega\pi)_0 = \omega_0\pi_0 = 0\); also ist \(\mathfrak{p}\) ein \emph{Ideal} in \(z\) (\Go{de-W82-s7}{§ 7}, I., II.). Das Ideal \(\mathfrak{p}\) ist von \(\mathfrak{o}\) verschieden, da es die Function „1“ nicht enthält.

Hat \(\omega\) in \(\mathfrak{P}\) den Werth \(\omega_0\), so ist \((\omega-\omega_0)_0 = 0\), folglich \(\omega\equiv\omega_0\Mod{\mathfrak{p}}\), also jede ganze Function von \(z\) einer Constanten congruent nach dem Modul \(\mathfrak{p}\). Daher ist (\Go{de-W82-s9}{§ 9}, 7.) \(\mathfrak{p}\) ein \emph{Primideal.}

4. \emph{Satz.} Dasselbe Primideal \(\mathfrak{p}\) kann nicht durch zwei verschiedene Punkte erzeugt werden.

Denn zunächst ist der Werth einer jeden ganzen Function \(\omega\) in einem das Ideal \(\mathfrak{p}\) erzeugenden Punkt \(\mathfrak{P}\) durch die Congruenz \(\omega\equiv\omega_0\Mod{\mathfrak{p}}\) vollkommen bestimmt. Ist aber \(\eta\) eine beliebige Function in \(\Omega\), so lassen \NFolio{W82}{238}sich nach \Go{de-W82-s12}{§ 12}, 1. zwei ganze Functionen \(\alpha\), \(\beta\), die nicht beide durch \(\mathfrak{p}\) theilbar sind, so bestimmen, dass
\[\eta = \frac{\alpha}{\beta}\]
wird. Da nun die endlichen Werthe \(\alpha_0\), \(\beta_0\) nicht beide verschwinden, so folgt aus (V.)
\[\eta_0 = \frac{\alpha_0}{\beta_0},\]
also ebenfalls durch \(\mathfrak{p}\) vollkommen bestimmt.

Es ergiebt sich hieraus noch, dass zwei Punkte, in denen eine Variable \(z\) endliche Werthe hat, dann und nur dann von einander verschieden sind, wenn eine \emph{ganze} Function von \(z\) existirt, welche in beiden verschiedene Werthe hat.

5. \emph{Satz.} Ist \(z\) irgend eine Variable in \(\Omega\) und \(\mathfrak{p}\) ein Primideal in \(z\), so giebt es \emph{einen} (und nach 4. auch \emph{nur} einen) Punkt \(\mathfrak{P}\), welcher dies Primideal erzeugt, und welcher der \emph{Nullpunkt} des Ideals \(\mathfrak{p}\) genannt werden soll.

\emph{Beweis.} Es sei \(\eta\) eine beliebige Function in \(\Omega\), und \(\varrho\) eine solche, deren Oberideal durch \(\mathfrak{p}\) aber nicht durch \(\mathfrak{p}^2\) theilbar ist. Es lassen sich dann nach \Go{de-W82-s12}{§ 12}, 6. stets und nur auf eine Weise eine ganze Zahl \(m\), eine von Null verschiedene endliche Constante \(c\) und eine Function \(\eta_1\), deren Unterideal nicht durch \(\mathfrak{p}\) theilbar ist, so bestimmen, dass
\[\eta = c\varrho^m+\eta_1\varrho^{m+1}.\]
Wir setzen
\[\eta_0 = 0, \quad c, \quad \infty,\]
je nachdem \(m\) positiv, Null oder negativ ist. Dieser Werthbestimmung der Functionen des Körpers \(\Omega\) entspricht ein Punkt \(\mathfrak{P}\), da die Bedingungen (I.) bis (V.), wie man sofort übersieht, erfüllt sind\Fn{Ist \(\eta' = c'\varrho^{m'}+\eta_1'\varrho^{m'+1}\), so ist z. B. \[\frac{\eta}{\eta'} = \varrho^{m-m'}\left(\frac{c}{c'}+\varrho\eta_1''\right),\] worin \[\eta_1'' = \frac{c'\eta_1-c\eta_1'}{c'(c'+\varrho\eta_1')}\] eine Function von derselben Beschaffenheit ist wie \(\eta_1\) (noch einfacher ist der Beweis in den übrigen Fällen).}.

\NFolio{W82}{239}Jede Function, deren Oberideal durch \(\mathfrak{p}\) theilbar ist, also ins Besondere jede Function in \(\mathfrak{p}\) erhält nach dieser Festsetzung in \(\mathfrak{P}\) den Werth Null, d. h. der so bestimmte Punkt \(\mathfrak{P}\) erzeugt das Primideal \(\mathfrak{p}\).

Jede Function, deren Unterideal durch \(\mathfrak{p}\) theilbar ist, und nur eine solche hat in \(\mathfrak{P}\) den Werth \(\infty\), und daraus geht hervor, dass eine \emph{ganze} Function von \(z\) in keinem Punkt, in welchem \(z\) einen endlichen Werth hat, unendlich ist, und, da eine gebrochene Function von \(z\) im Unterideal gewiss ein Primideal enthält, also mindestens in einem Punkt, in welchem \(z\) endlich ist, unendlich sein muss, so ist auch umgekehrt jede Function, die in keinem Punkt, in welchem \(z\) einen endlichen Werth hat, unendlich ist, eine ganze Function von \(z\).

6. Aus 3., 4., 5. ergiebt sich nun das folgende Resultat. Um alle existirenden Punkte \(\mathfrak{P}\) und jeden nur ein einziges mal zu erhalten, ergreife man eine beliebige Variable \(z\) des Körpers \(\Omega\); man bilde alle Primideale \(\mathfrak{p}\) in \(z\) und construire für jedes derselben den Nullpunkt, so sind alle diejenigen Punkte \(\mathfrak{P}\) gefunden, in denen \(z\) endlich bleibt; ist \(\mathfrak{P}'\) ein von diesen verschiedener Punkt, so hat in ihm \(z' = \frac{1}{z}\) den endlichen Werth Null; umgekehrt ist jeder Punkt \(\mathfrak{P}'\), in dem \(z'\) den Werth Null hat, von den Punkten \(\mathfrak{P}\) verschieden. Das durch einen solchen Punkt \(\mathfrak{P}'\) erzeugte Primideal \(\mathfrak{p}'\) in \(z'\) (welches aus allen in \(\mathfrak{P}'\) verschwindenden ganzen Functionen von \(z'\) besteht) geht in \(z'\) auf, und umgekehrt ist der Nullpunkt eines jeden in \(z'\) aufgehenden Primideals \(\mathfrak{p}'\) in \(z'\) ein Punkt \(\mathfrak{P}'\), in welchem \(z' = 0\) also \(z = \infty\) ist. Mit diesen in endlicher Anzahl vorhandenen, den verschiedenen \(\mathfrak{p}'\) entsprechenden Ergänzungspunkten und den vorher aus den Primidealen \(\mathfrak{p}\) in \(z\) abgeleiteten ist die Gesammtheit aller Punkte \(\mathfrak{P}\) erschöpft, deren Inbegriff die \Name{Riemann}sche \emph{Fläche \(T\)} bildet.

\Head{\SecMark{W82-s15}{§ 15. Die Ordnungszahlen}§ 15.}
\Head{Die Ordnungszahlen.}
1. \emph{Definition.} Ist \(\mathfrak{P}\) ein bestimmter Punkt, so betrachten wir die sämmtlichen in \(\mathfrak{P}\) verschwindenden Functionen \(\pi\) in \(\Omega\), und ertheilen jeder derselben eine bestimmte \emph{Ordnungszahl} nach folgendem Gesichtspunkt.

Eine solche Function \(\varrho\) hat die Ordnungszahl 1, oder heisst \emph{unendlich klein in der ersten Ordnung} oder \(0^1\) in \(\mathfrak{P}\), wenn \emph{alle} Quotienten \(\frac{\pi}{\varrho}\) in \(\mathfrak{P}\) endlich bleiben. Ist \(\varrho'\) eine ebensolche Function wie \(\varrho\), so ist \(\frac{\varrho'}{\varrho}\) in \(\mathfrak{P}\) \NFolio{W82}{240}weder 0 noch \(\infty\), und umgekehrt, ist \(\frac{\varrho'}{\varrho}\) in \(\mathfrak{P}\) weder 0 noch \(\infty\), so ist \(\varrho'\) gleichfalls unendlich klein von der ersten Ordnung. Giebt es ferner für irgend eine Function \(\pi\) einen ganzen positiven Exponenten \(r\), so dass \(\frac{\pi}{\varrho^r}\) in \(\mathfrak{P}\) weder 0 noch \(\infty\) wird, so gilt dasselbe von \(\frac{\pi}{\varrho'^r}\), und \(\pi\) erhält die Ordnungszahl \(r\) oder heisst unendlich klein in der Ordnung \(r\) im Punkte \(\mathfrak{P}\). Wir werden auch sagen, \(\pi\) ist \(0^r\) in \(\mathfrak{P}\) oder \(\pi\) ist 0 in \(\mathfrak{P}^r\).

Um die Frage nach der Existenz solcher Functionen \(\varrho\) und solcher Ordnungszahlen \(r\) zu entscheiden, ergreife man eine beliebige in \(\mathfrak{P}\) endliche Variable \(z\), bezeichne mit \(\mathfrak{p}\) das durch \(\mathfrak{P}\) erzeugte Primideal in \(z\), und stelle jede Function \(\pi\) (mit Ausnahme der ordnungslosen Constanten 0) nach \Go{de-W82-s12}{§ 12} als Quotienten von zwei relativen Primidealen in \(z\) dar. Das Oberideal jeder dieser Functionen ist dann durch \(\mathfrak{p}\) theilbar, und es giebt darunter auch solche, deren Oberideal nicht durch \(\mathfrak{p}^2\) theilbar ist; diese haben die Ordnungszahl 1; für die übrigen Functionen \(\pi\) ist die Ordnungszahl der Exponent der höchsten im Oberideal aufgehenden Potenz von \(\mathfrak{p}\), was sich aus den Sätzen des \Go{de-W82-s12}{§ 12} ohne Weiteres ergiebt.

2. Hat eine Function \(\eta\) den endlichen Werth \(\eta_0\) in \(\mathfrak{P}\), so sagen wir, \(\eta\) habe diesen Werth \(r\)-mal in \(\mathfrak{P}\) oder in \(r\) mit \(\mathfrak{P}\) zusammenfallenden Punkten, oder in \(\mathfrak{P}^r\), wenn die Function \(\eta-\eta_0\) in \(\mathfrak{P}\) unendlich klein in der Ordnung \(r\) ist. Ist aber \(\eta_0 = \infty\), so sagen wir, \(\eta\) habe den Werth \(\infty\) \(r\)-mal in \(\mathfrak{P}\) oder in \(r\) mit \(\mathfrak{P}\) zusammenfallenden Punkten, oder \(\eta\) sei \(\infty^r\) in \(\mathfrak{P}\) oder \(\infty\) in \(\mathfrak{P}^r\), wenn \(\frac{1}{\eta}\) in \(\mathfrak{P}^r\) verschwindet.

3. Wird eine Function \(\eta\) in \(\mathfrak{P}\) \(\infty^r\), so legen wir derselben auch die Ordnungszahl \(-r\) bei, wenn aber \(\eta\) in \(\mathfrak{P}\) weder 0 noch \(\infty\) wird, so habe sie die Ordnungszahl 0. Hiernach kommt in einem beliebigen Punkt \(\mathfrak{P}\) jeder Function des Körpers \(\Omega\) eine ganz bestimmte \emph{Ordnungszahl} zu, mit Ausnahme der beiden Constanten 0 und \(\infty\).

4. Ist \(\varrho\) eine Function, welche in einem beliebigen Punkt \(\mathfrak{P}\) die Ordnungszahl 1 besitzt, und \(\eta\) eine Function mit der (positiven, negativen oder verschwindenden) Ordnungszahl \(m\), so lässt sich nach dem Schlusssatz des \Go{de-W82-s12}{§ 12} für jedes beliebige positive \(r\) eine Reihe von Constanten \(c_0\), \(c_1\), \(\ldots\) \(c_{r-1}\), deren erste \emph{nicht} verschwindet, und eine in \(\mathfrak{P}\) endliche Function \(\sigma\) so bestimmen, dass
\[\eta = c_0\varrho^m+c_1\varrho^{m+1}+\cdots+c_{r-1}\varrho^{m+r-1}+\sigma\varrho^{m+r}\]
wird.

\NFolio{W82}{241}5. Hieraus ergiebt sich unmittelbar, dass die Ordnungszahl eines Productes zweier oder mehrerer Functionen gleich ist der Summe der Ordnungszahlen der einzelnen Factoren.

Die Ordnungszahl eines Quotienten zweier Functionen ist gleich der Differenz der Ordnungszahlen des Zählers und Nenners.

Ist \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_s\) eine Reihe von Functionen und \(m\) die algebraisch kleinste unter ihren Ordnungszahlen, so ist
\[\begin{aligned} \eta_1 &= e_1\varrho^m+\sigma_1\varrho^{m+1}, \\ \eta_2 &= e_2\varrho^m+\sigma_2\varrho^{m+1}, \\ \hdotsfor{2} \\ \eta_s &= e_s\varrho^m+\sigma_s\varrho^{m+1}, \end{aligned}\]
worin die Constanten \(e_1\), \(e_2\), \(\ldots\) \(e_s\) jedenfalls nicht alle verschwinden. Sind daher \(c_1\), \(c_2\), \(\ldots\) \(c_s\) Constanten, so ist die Ordnungszahl von
\[\eta = c_1\eta_1+c_2\eta_2+\cdots+c_s\eta_s,\]
falls \(c_1e_1+c_2e_2+\cdots+c_se_s\) von Null verschieden ist, ebenfalls \(m\), sonst grösser als \(m\).

6. Complexe von Punkten, welche denselben Punkt auch mehrmals enthalten können, nennen wir \emph{Polygone} und bezeichnen dieselben mit \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\)

Es bedeute ferner \(\mathfrak{A}\mathfrak{B}\) das aus den Punkten von \(\mathfrak{A}\) und von \(\mathfrak{B}\) zusammengesetzte Polygon, in der Weise, dass, wenn ein Punkt \(\mathfrak{P}\) \(r\)-mal in \(\mathfrak{A}\), \(s\)-mal in \(\mathfrak{B}\) auftritt, er \((r+s)\)-mal in \(\mathfrak{A}\mathfrak{B}\) vorkommt. Daraus ergiebt sich die Bedeutung von \(\mathfrak{P}^r\) und von \(\mathfrak{A} = \mathfrak{P}^r\mathfrak{P}_1^{r_1}\mathfrak{P}_2^{r_2}\ldots\), und die Gesetze der Theilbarkeit der Polygone in vollkommener Uebereinstimmung mit denen der Theilbarkeit der ganzen Zahlen und der Ideale. Die Rolle der Primfactoren übernehmen dabei die Punkte; um aber auch die Einheit zu erhalten, muss man das gar keinen Punkt enthaltende Polygon \(\mathfrak{O}\) (das Nulleck) zulassen.

Die Anzahl der Punkte eines Polygons heisst seine \emph{Ordnung.} Ein Polygon von der Ordnung \(n\) wird auch kurz ein \emph{\(n\)-Eck} genannt.

Der \emph{grösste gemeinschaftliche Theiler} zweier Polygone \(\mathfrak{A}\), \(\mathfrak{B}\) ist dasjenige Polygon, welches jeden Punkt \(\mathfrak{P}\) so oft enthält, als er in \(\mathfrak{A}\) und \(\mathfrak{B}\) \emph{mindestens} vorkommt. Ist dies \(\mathfrak{O}\), so heissen \(\mathfrak{A}\), \(\mathfrak{B}\) \emph{relativ prim.}

Das \emph{kleinste gemeinschaftliche Vielfache} von \(\mathfrak{A}\) und \(\mathfrak{B}\) ist dasjenige Polygon, welches jeden Punkt so oft enthält, als er in \(\mathfrak{A}\) und \(\mathfrak{B}\) \emph{höchstens} \NFolio{W82}{242}vorkommt. Sind \(\mathfrak{A}\), \(\mathfrak{B}\) relativ prim, so ist \(\mathfrak{A}\mathfrak{B}\) ihr kleinstes gemeinschaftliches Vielfache.

Ist \(\mathfrak{A} = \mathfrak{P}^r\mathfrak{P}_1^{r_1}\mathfrak{P}_2^{r_2}\ldots\) ein beliebiges Polygon, so giebt es stets Functionen \(z\) in \(\Omega\), welche in keinem der Punkte \(\mathfrak{A}\) unendlich sind. Denn wenn \(z\) in einigen Punkten von \(\mathfrak{A}\) unendlich ist, so kann man eine Constante \(c\) so wählen, dass \(z-c\) in keinem der Punkte von \(\mathfrak{A}\) den Werth 0 hat, und dann ist \(\frac{1}{z-c}\) in allen Punkten des Polygons \(\mathfrak{A}\) endlich. Legt man eine solche Variable \(z\) zu Grunde, so ist der Inbegriff aller derjenigen ganzen Functionen von \(z\), welche in den Punkten des Polygons \(\mathfrak{A}\) (jeden nach seiner Vielfachheit gezählt) verschwinden, ein Ideal \(\mathfrak{a} = \mathfrak{p}^r\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\ldots\), und man kann sagen, das Polygon \(\mathfrak{A}\) \emph{erzeuge} das Ideal \(\mathfrak{a}\), oder \(\mathfrak{A}\) sei das \emph{Nullpolygon} des Ideals \(\mathfrak{a}\). Der Idealbegriff fällt hiernach vollständig zusammen mit dem Begriff eines Systems ganzer Functionen, welche alle in denselben festen Punkten verschwinden. Das Ideal \(\mathfrak{o}\) wird erzeugt durch das Nulleck \(\mathfrak{O}\).

Das Product zweier oder mehrerer Ideale wird erzeugt durch das Product der Nullpolygone der Factoren, grösster gemeinschaftlicher Theiler und kleinstes gemeinschaftliches Vielfache zweier Ideale durch den grössten gemeinschaftlichen Theiler und das kleinste gemeinschaftliche Vielfache der entsprechenden Nullpolygone.

7. \emph{Satz.} Ist \(z\) irgend eine Variable in \(\Omega\) und \(n\) der Grad des Körpers \(\Omega\) in Bezug auf \(z\), so nimmt \(z\) jeden bestimmten Werth \(c\) in genau \(n\) Punkten an. --- Denn wenn \(\mathfrak{o}\) das System aller ganzen Functionen von \(z\) und \(c\) eine endliche Constante bedeutet, so ist
\[\mathfrak{o}(z-c) = \mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots, \quad e_1+e_2+\cdots = n \quad \text{(§ 9, 7.),}\]
wenn \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) von einander verschiedene Primideale in \(z\) bedeuten. Bezeichnet man mit \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\ldots\) die Nullpunkte von \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), so hat nach 2. \(z\) den Werth \(c\) in \(e_1\) Punkten \(\mathfrak{P}_1\) (oder in \(\mathfrak{P}_1^{e_1}\)), in \(e_2\) Punkten \(\mathfrak{P}_2\) (oder in \(\mathfrak{P}_2^{e_2}\)) u. s. f., also in den \(n\) Punkten des Polygons \(\mathfrak{P}_1^{e_1}\mathfrak{P}_2^{e_2}\ldots\) Umgekehrt: ist \(\mathfrak{P}\) ein Punkt, in welchem \(z\) den Werth \(c\) hat, und \(\mathfrak{p}\) das durch \(\mathfrak{P}\) erzeugte Primideal in \(z\), so ist \(z\equiv c\Mod{\mathfrak{p}}\), und folglich ist \(\mathfrak{p}\) eines der Ideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), mithin \(\mathfrak{P}\) einer der Punkte \(\mathfrak{P}_1\mathfrak{P}_2\ldots\) Dasselbe Resultat gilt aber auch für \(c = \infty\); denn weil \(n\) auch der Grad von \(\Omega\) in Bezug auf \(\frac{1}{z}\) ist, so nimmt letztere Variable den Werth 0, folglich \(z\) den Werth \(\infty\) in genau \(n\) Punkten an. Aus \Go{de-W82-s11}{§ 11} folgt, dass nur für eine endliche Anzahl \NFolio{W82}{243}von Werthen der Constanten \(c\) einer der Exponenten \(e_1\), \(e_2\), \(\ldots\) grösser als 1 sein kann.

Die Zahl \(n\), d. h. die Anzahl der Punkte, in welchen die Function \(z\) je einen constanten Werth hat, soll die \emph{Ordnung} der Function \(z\) genannt werden. Die Constanten und \emph{nur} diese haben die Ordnung Null. Für alle anderen Functionen in \(\Omega\) ist die Ordnung eine positive ganze Zahl. Die Ordnung einer Variablen \(z\) ist zugleich der Grad des Körpers \(\Omega\) in Bezug auf \(z\).

\Head{\SecMark{W82-s16}{§ 16. Conjugirte Punkte und conjugirte Werthe}§ 16.}
\Head{Conjugirte Punkte und conjugirte Werthe.}
1. \emph{Definition.} Ist \(c\) ein bestimmter Zahlwerth, so entspricht demselben, wie in \Go{de-W82-s15}{§ 15} gezeigt, ein Polygon \(\mathfrak{A}\) von \(n\) (gleichen oder verschiedenen) Punkten \(\mathfrak{P}'\), \(\mathfrak{P}''\), \(\ldots\) \(\mathfrak{P}^{(n)}\), in welchen die Variable \(n^{\text{ter}}\) Ordnung \(z\) eben diesen Werth hat; diese \(n\) Punkte sollen \emph{conjugirt nach \(z\)} heissen; durch einen von ihnen (und durch die Variable \(z\)) sind die übrigen bestimmt. Lässt man \(c\) nach und nach alle Werthe annehmen, so bewegt sich das Polygon \(\mathfrak{A} = \mathfrak{P}'\mathfrak{P}''\ldots\mathfrak{P}^{(n)}\) und zwar so, dass stets alle seine Punkte sich verändern. Man erhält hierbei also alle überhaupt existirenden Punkte und nur diejenigen (in endlicher Anzahl vorhandenen) mehrfach, in welchen \(z-z_0\) oder \(\frac{1}{z}\) in höherer als der ersten Ordnung verschwindet. Es ist daher das Product aller dieser Polygone
\[\prod\mathfrak{A} = T\mathfrak{Z}_z,\]
wo \(T\) die einfache Gesammtheit aller Punkte, die \Name{Riemann}sche \emph{Fläche,} \(\mathfrak{Z}_z\) ein bestimmtes endliches Polygon ist, welches das \emph{Verzweigungs-} oder \emph{Windungspolygon von \(T\) in \(z\)} heisst. Jeder in \(\mathfrak{Z}_z\) enthaltene Punkt \(\mathfrak{Q}\) heisst ein \emph{Verzweigungs-} oder \emph{Windungspunkt von \(T\) in \(z\)}, und zwar von der Ordnung \(s\), wenn er genau \(s\)-mal in \(\mathfrak{Z}_z\) vorkommt. Es ist \(s = e-1\), wenn \(z-z_0\) oder \(\frac{1}{z}\) in \(\mathfrak{Q}\) unendlich klein von der \(e^{\text{ten}}\) Ordnung ist. Die Ordnung des Polygons \(\mathfrak{Z}_z\) heisst die \emph{Verzweigungs-} oder \emph{Windungszahl} \(\mathrm{w}_z\) der Fläche \(T\) nach \(z\). Diejenigen Punkte des Verzweigungspolygons, in welchen \(z\) einen endlichen Werth hat, erzeugen zusammen das \emph{Verzweigungsideal} in \(z\) (\Go{de-W82-s11}{§ 11}).

Will man von dieser Definition der „absoluten“ \Name{Riemann}schen Fläche, welche ein zu dem Körper \(\Omega\) gehöriger invarianter Begriff ist, zu der bekannten \Name{Riemann}schen Vorstellung übergehen, so hat man sich die Fläche \NFolio{W82}{244}in einer \(z\)-Ebene ausgebreitet zu denken, welche sie dann überall mit Ausnahme der Verzweigungspunkte \(n\)-fach bedeckt.

2. \emph{Satz.} Ist
\[z' = \frac{c+dz}{a+bz},\]
worin \(a\), \(b\), \(c\), \(d\) Constanten bedeuten, deren Determinante \(ad-bc\) von Null verschieden ist, so ist
\[\mathfrak{Z}_z = \mathfrak{Z}_{z'}; \quad \mathrm{w}_z = \mathrm{w}_{z'}.\]
Denn wenn in einem Punkt \(\mathfrak{P}\) \(z-z_0\) oder \(\frac{1}{z}\) unendlich klein in der \(e^{\text{ten}}\) Ordnung ist, so ist in demselben Punkte auch
\[z'-z_0' = \frac{(ad-bc)(z-z_0)}{(a+bz)(a+bz_0)},\]
oder falls \(z_0\) unendlich ist:
\[z'-z_0' = \frac{-(ad-bc)}{b(a+bz)},\]
oder falls \(z_0' = \infty\), also \(a+bz_0 = 0\) ist:
\[\frac{1}{z'} = \frac{a+bz}{c+dz}\]
unendlich klein in der \(e^{\text{ten}}\) Ordnung.

Ist ins Besondere \(z' = \frac{1}{z}\), so ist die Verzweigungszahl \(\mathrm{w}_z = \mathrm{w}_{z'}\) gleich dem Grad der Discriminante \(\Delta_z(\Omega)\) vermehrt um die Anzahl der verschwindenden Wurzeln von \(\Delta_{z'}(\Omega) = 0\) (\Go{de-W82-s11}{§ 11}).

3. \emph{Definition.} Die Werthe \(\eta'\), \(\eta''\), \(\ldots\) \(\eta^{(n)}\), welche eine beliebige Function \(\eta\) in \(\Omega\) in \(n\) nach \(z\) conjugirten Punkten \(\mathfrak{P}'\), \(\mathfrak{P}''\), \(\ldots\) \(\mathfrak{P}^{(n)}\) annimmt, heissen \emph{conjugirte Werthe von \(\eta\) nach \(z\).}

4. \emph{Satz.} Ist \(N_z(\eta)\) die Norm einer beliebigen Function \(\eta\) in Bezug auf \(z\), so ist der Werth, welchen diese rationale Function von \(z\) für \(z = z_0\) besitzt, gleich dem Product \(\eta'\eta''\ldots\eta^{(n)}\) der zu \(z = z_0\) gehörigen conjugirten Werthe von \(\eta\), wobei von dem Fall, dass dies Product unbestimmt wird, also einer dieser conjugirten Werthe 0, ein anderer \(\infty\) ist, abzusehen ist. Beim Beweis dieses Satzes können wir annehmen, es sei \(z_0\) endlich; denn ist \(z_0 = \infty\), so legen wir statt \(z\) die Variable \(z' = \frac{1}{z}\) zu Grunde, wobei die Norm ungeändert bleibt. Ferner können wir annehmen, die Werthe \(\eta'\), \(\eta''\), \(\ldots\) \(\eta^{(n)}\) seien alle endlich; denn ist einer von ihnen unendlich, so ist n. V. keiner derselben gleich 0, und wir betrachten statt \(\eta\) die Function \(\frac{1}{\eta}\).

\NFolio{W82}{245}Es sei nun unter diesen Voraussetzungen
\[\mathfrak{o}(z-z_0) = \mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\mathfrak{p}_3^{e_3}\ldots\]
und \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\mathfrak{P}_3\), \(\ldots\) die Nullpunkte der von einander verschiedenen Primideale \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\), \(\ldots\) Wir construiren ein System ganzer Functionen \(\lambda\), \(\mu\) von \(z\) nach folgender Regel: Es sei
\[\begin{array}{lllllll} \lambda_1 & \text{theilbar} & \text{durch} & \mathfrak{p}_1, & \text{nicht} & \text{durch} & \mathfrak{p}_1^2; \\ \lambda_2 & \text{„} & \text{„} & \mathfrak{p}_2, & \text{„} & \text{„} & \mathfrak{p}_2^2; \\ \lambda_3 & \text{„} & \text{„} & \mathfrak{p}_3, & \text{„} & \text{„} & \mathfrak{p}_3^2; \\ \hdotsfor{7} \end{array}\]
\[\begin{array}{lllllll} \mu_1 & \text{theilbar} & \text{durch} & \mathfrak{p}_2^{e_2}, \mathfrak{p}_3^{e_3}, \ldots, & \text{nicht} & \text{durch} & \mathfrak{p}_1, \mathfrak{p}_2^{e_2+1}, \mathfrak{p}_3^{e_3+1}, \ldots; \\ \mu_2 & \text{„} & \text{„} & \mathfrak{p}_1^{e_1}, \mathfrak{p}_3^{e_3}, \ldots, & \text{„} & \text{„} & \mathfrak{p}_2, \mathfrak{p}_1^{e_1+1}, \mathfrak{p}_3^{e_3+1}, \ldots; \\ \mu_3 & \text{„} & \text{„} & \mathfrak{p}_1^{e_1}, \mathfrak{p}_2^{e_2}, \ldots, & \text{„} & \text{„} & \mathfrak{p}_3, \mathfrak{p}_1^{e_1+1}, \mathfrak{p}_2^{e_2+1}, \ldots\text{\FnM}. \\ \hdotsfor{7} \end{array}\]\FnT{Die Möglichkeit, solche Functionen zu bestimmen, ergiebt sich aus § 9, 3. Anmerkung, oder auch nach § 11, 2., wonach man z. B. setzen kann \[\lambda = \varrho-b, \quad \mu\lambda^e = \psi(\varrho).\]}
Die \(n\) Functionen
\[\begin{array}{lllll} \mu_1, & \mu_1\lambda_1, & \mu_1\lambda_1^2, & \ldots & \mu_1\lambda_1^{e_1-1}, \\ \mu_2, & \mu_2\lambda_2, & \mu_2\lambda_2^2, & \ldots & \mu_2\lambda_2^{e_2-1}, \\ \mu_3, & \mu_3\lambda_3, & \mu_3\lambda_3^2, & \ldots & \mu_3\lambda_3^{e_3-1}, \\ \hdotsfor{5} \end{array}\]
die wir mit \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) bezeichnen, bilden dann eine Basis von \(\Omega\); diese Behauptung ist in der nun zu beweisenden allgemeineren enthalten.

Wenn
\[(z-z_0)\zeta = x_1\eta_1+x_2\eta_2+\cdots+x_n\eta_n\]
mit ganzen rationalen Coefficienten \(x_1\), \(x_2\), \(\ldots\) \(x_n\) ist, und \(\zeta\) in den Punkten \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\mathfrak{P}_3\), \(\ldots\) endliche Werthe \(\zeta'\), \(\zeta''\), \(\zeta'''\), \(\ldots\) hat, so müssen die sämmtlichen Coefficienten \(x_1\), \(x_2\), \(\ldots\) \(x_n\) durch \(z-z_0\) theilbar sein. In der That ist z. B. im Punkte \(\mathfrak{P}_1\) die linke Seite unendlich klein mindestens in der Ordnung \(e_1\). Es muss also nach \Go{de-W82-s15}{§ 15}, 5. auch
\[x_1\eta_1+x_2\eta_2+\cdots+x_{e_1}\eta_{e_1} = \mu_1(x_1+x_2\lambda_1+\cdots+x_{e_1}\lambda_1^{e_1-1})\]
in dieser Ordnung unendlich klein sein. Dies ist aber nur möglich, wenn \(x_1\), \(x_2\), \(\ldots\) \(x_{e_1}\) in \(\mathfrak{P}_1\) verschwinden, also durch \(z-z_0\) theilbar sind, w. z. b. w.

\NFolio{W82}{246}Hiernach können wir setzen:
\[\begin{aligned} \eta\mu_1\lambda_1^r &= \mu_1(x_1^{(0)}+x_1^{(1)}\lambda_1+\cdots+x_1^{(e_1-1)}\lambda_1^{e_1-1}) \\ &+\mu_2(x_2^{(0)}+x_2^{(1)}\lambda_2+\cdots+x_2^{(e_2-1)}\lambda_2^{e_2-1}) \\ &+\mu_3(x_3^{(0)}+x_3^{(1)}\lambda_3+\cdots+x_3^{(e_3-1)}\lambda_3^{e_3-1})+\cdots, \end{aligned}\]
worin die \(x_1^{(0)}\), \(x_1^{(1)}\), \(\ldots\) \(x_2^{(0)}\), \(\ldots\) rationale Functionen von \(z\) sind, die alle für \(z = z_0\) endlich bleiben. In den Punkten \(\mathfrak{P}_2\), \(\mathfrak{P}_3\), \(\ldots\) ist die linke Seite unendlich klein mindestens in der Ordnung \(e_2\), \(e_3\), \(\ldots\) Dasselbe gilt für \(\mathfrak{P}_2\) von \(\mu_1\), \(\mu_3\), \(\ldots\) aber nicht von \(\mu_2\), für \(\mathfrak{P}_3\) von \(\mu_1\), \(\mu_2\), \(\ldots\) aber nicht von \(\mu_3\), \(\ldots\); folglich ist für \(z = z_0\)
\[\begin{gathered} x_2^{(0)} = 0, \quad x_2^{(1)} = 0, \quad \ldots \quad x_2^{(e_2-1)} = 0, \\ x_3^{(0)} = 0, \quad x_3^{(1)} = 0, \quad \ldots \quad x_3^{(e_3-1)} = 0, \\ \hdotsfor{1} \end{gathered}\]
In \(\mathfrak{P}_1\) ist die linke Seite unendlich klein mindestens in der Ordnung \(r\); daher wird, wenn \(r < e_1\) ist, für \(z = z_0\)
\[x_1^{(0)} = 0, \quad x_1^{(1)} = 0, \quad \ldots \quad x_1^{(r-1)} = 0, \quad x_1^{(r)} = \eta'.\]
Dieselbe Betrachtung lässt sich auf die Functionen \(\eta\mu_2\lambda_2^r\), \(\eta\mu_3\lambda_3^r\), \(\ldots\) anwenden. Setzt man also
\[\begin{aligned} \eta\eta_1 &= x_{1,1}\eta_1+x_{1,2}\eta_2+\cdots+x_{1,n}\eta_n, \\ \eta\eta_2 &= x_{2,1}\eta_1+x_{2,2}\eta_2+\cdots+x_{2,n}\eta_n, \\ \hdotsfor{2} \\ \eta\eta_n &= x_{n,1}\eta_1+x_{n,2}\eta_2+\cdots+x_{n,n}\eta_n, \end{aligned}\]
so werden in der Determinante
\[N(\eta) = \sum\pm x_{1,1}x_{2,2}\ldots x_{n,n}\]
sämmtliche links von der Diagonalreihe stehenden Glieder für \(z = z_0\) verschwinden, während von den Diagonalgliedern \(e_1\) gleich \(\eta'\), \(e_2\) gleich \(\eta''\), \(e_3\) gleich \(\eta'''\), \(\ldots\) werden. Es ist also für \(z = z_0\)
\[N(\eta) = \eta'^{e_1}\eta''^{e_2}\eta'''^{e_3}\ldots\]
w. z. b. w.

5. Da nach der Definition der Spur (\Go{de-W82-s2}{§ 2})
\[S(\eta) = x_{1,1}+x_{2,2}+\cdots+x_{n,n}\]
ist, so führen dieselben Betrachtungen zu dem Satze:

Es ist für \(z = z_0\)
\[S(\eta) = e_1\eta'+e_2\eta''+e_3\eta'''+\cdots,\] \NFolio{W82}{247}welcher jedoch nur unter der Voraussetzung gilt, dass die Werthe \(\eta'\), \(\eta''\), \(\eta'''\), \(\ldots\) endlich sind.

Der Satz 4. ergiebt für ein beliebiges constantes (oder rational von \(z\) abhängiges) \(t\) für \(z = z_0\)
\[N(t-\eta) = (t-\eta')^{e_1}(t-\eta'')^{e_2}(t-\eta''')^{e_3}\ldots,\]
und daraus durch Vergleichung der Coefficienten gleicher Potenzen von \(t\) für jeden dieser Coefficienten einen Ausdruck durch die conjugirten Werthe (symmetrische Functionen).

6. Ist \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) eine Basis von \(\Omega\), so ergiebt sich durch Anwendung von 5. sofort der Werth der Discriminante dieses Systems für \(z = z_0\)
\[\Delta_z(\eta_1, \eta_2, \ldots \eta_n) = (\sum\pm\eta_1'\eta_2''\ldots\eta_n^{(n)})^2,\]
wenn \(\eta_\iota'\), \(\eta_\iota''\), \(\ldots\) \(\eta_\iota^{(n)}\) die sämmtlichen gleichen oder verschiedenen, aber als endlich vorausgesetzten, zu \(z = z_0\) gehörigen conjugirten Werthe von \(\eta_\iota\) bedeuten.

\Head{\SecMark{W82-s17}{§ 17. Darstellung der Functionen des Körpers durch Polygonquotienten}§ 17.}
\Head{Darstellung der Functionen des Körpers \(\Omega\) durch Polygonquotienten.}
Eine Function \(\eta\) des Körpers \(\Omega\) hat nur in einer endlichen Anzahl von Punkten eine von Null verschiedene Ordnungszahl; die Summe sämmtlicher Ordnungszahlen ist gleich 0, also die Summe der positiven gleich der Summe der negativen Ordnungszahlen, und zwar gleich der Ordnung der Function \(\eta\) (\Go{de-W82-s15}{§ 15}). Sind die Ordnungszahlen einer Function \(\eta\) für jeden Punkt \(\mathfrak{P}\) bekannt, so ist damit die Function \(\eta\) bis auf einen constanten Factor bestimmt; denn hat \(\eta'\) überall dieselbe Ordnungszahl wie \(\eta\), so hat \(\frac{\eta}{\eta'}\) (nach \Go{de-W82-s15}{§ 15}, 5.) überall die Ordnungszahl Null und ist also (nach \Go{de-W82-s15}{§ 15}, 7.) eine Constante.

Bilden wir also ein Polygon \(\mathfrak{A}\), in welches wir jeden Punkt, in dem \(\eta\) eine positive Ordnungszahl hat, so oft aufnehmen, als diese Ordnungszahl angiebt, und ein zweites Polygon \(\mathfrak{B}\), in welches wir in entsprechender Weise die Punkte aufnehmen, in welchen \(\eta\) eine negative Ordnungszahl hat, so sind die Polygone \(\mathfrak{A}\), \(\mathfrak{B}\) von gleicher Ordnung, und zwar von der Ordnung der Function \(\eta\). Durch diese Polygone \(\mathfrak{A}\), \(\mathfrak{B}\) ist also die Function \(\eta\) bis auf einen constanten Factor bestimmt. Wir setzen in symbolischer Bezeichnung \NFolio{W82}{248}\[\eta = \frac{\mathfrak{A}}{\mathfrak{B}},\]
und nennen \(\mathfrak{A}\) das \emph{Obereck}, \(\mathfrak{B}\) das \emph{Untereck} der Function \(\eta\)\Fn{Alle Functionen der einfachen Schaar \((\eta)\) haben hiernach dieselbe Bezeichnung \(\frac{\mathfrak{A}}{\mathfrak{B}}\), und es würde daher correcter sein, \((\eta) = \frac{\mathfrak{A}}{\mathfrak{B}}\) zu setzen; indessen führt diese Bezeichnung zu unnöthigen Weitläufigkeiten.}.

Nach dieser Festsetzung sind die beiden Polygone \(\mathfrak{A}\), \(\mathfrak{B}\) relativ prim; es ist aber zweckmässig, die Bezeichnung dahin auszudehnen, dass man auch gemeinschaftliche Factoren in \(\mathfrak{A}\), \(\mathfrak{B}\) zulässt, was durch die Bestimmung geschieht, dass
\[\frac{\mathfrak{M}\mathfrak{A}}{\mathfrak{M}\mathfrak{B}} = \frac{\mathfrak{A}}{\mathfrak{B}}\]
sein soll, wenn \(\mathfrak{M}\) ein beliebiges Polygon bedeutet. Setzen wir nach dieser verallgemeinerten Bezeichnung
\[\eta = \frac{\mathfrak{A}}{\mathfrak{B}},\]
so kann ein Punkt \(\mathfrak{P}\), in welchem \(\eta\) die Ordnungszahl \(m\) besitzt, \(m_1\)-mal in \(\mathfrak{A}\), \(m_2\)-mal in \(\mathfrak{B}\) aufgenommen werden, wenn \(m_1-m_2 = m\) ist. Es ist auch jetzt noch die Ordnung von \(\mathfrak{A}\) gleich der von \(\mathfrak{B}\), aber nicht mehr gleich der Ordnung der Function \(\eta\).

Aus dieser Definition ergiebt sich (nach \Go{de-W82-s15}{§ 15}, 5.) unmittelbar der Satz: Ist
\[\eta = \frac{\mathfrak{A}}{\mathfrak{B}}, \quad \eta' = \frac{\mathfrak{A}'}{\mathfrak{B}'},\]
so ist
\[\eta\eta' = \frac{\mathfrak{A}\mathfrak{A}'}{\mathfrak{B}\mathfrak{B}'}, \quad \frac{\eta}{\eta'} = \frac{\mathfrak{A}\mathfrak{B}'}{\mathfrak{B}\mathfrak{A}'}.\]
Nach \Go{de-W82-s14}{§ 14}, 5. \emph{ist eine Function \(\eta'\) dann und nur dann eine ganze Function von \(\eta\), wenn jeder im Untereck von \(\eta'\) aufgehende Punkt auch in dem von \(\eta\) enthalten ist.}

\Head{\SecMark{W82-s18}{§ 18. Aequivalente Polygone und Polygonclassen}§ 18.}
\Head{Aequivalente Polygone und Polygonclassen.}
1. \emph{Definition.} Zwei Polygone \(\mathfrak{A}\), \(\mathfrak{A}'\) von gleichviel Punkten heissen \emph{äquivalent}, wenn eine Function \(\eta\) in \(\Omega\) existirt, welche (nach \Go{de-W82-s17}{§ 17}) die Bezeichnung \NFolio{W82}{249}hat:
\[\eta = \frac{\mathfrak{A}}{\mathfrak{A}'}.\]

2. \emph{Satz.} Ist \(\mathfrak{A}\) äquivalent mit \(\mathfrak{A}'\) und mit \(\mathfrak{A}''\), so ist auch \(\mathfrak{A}'\) mit \(\mathfrak{A}''\) äquivalent; denn aus
\[\eta' = \frac{\mathfrak{A}'}{\mathfrak{A}}; \quad \eta'' = \frac{\mathfrak{A}''}{\mathfrak{A}}\]
folgt:
\[\frac{\eta'}{\eta''} = \frac{\mathfrak{A}'}{\mathfrak{A}''}.\]

3. \emph{Definition und Satz.} Alle mit einem gegebenen Polygon \(\mathfrak{A}\) äquivalenten Polygone \(\mathfrak{A}'\), \(\mathfrak{A}''\), \(\ldots\) bilden eine \emph{Polygonclasse \(A\).} Nach 2. kommt dann jedes beliebige Polygon in einer und \emph{nur} in einer Classe vor; denn sind \(\mathfrak{A}\), \(\mathfrak{B}\) zwei äquivalente Polygone, welche zu den Classen \(A\), \(B\) führen, so ist nach 2. jedes Polygon der Classe \(B\) zugleich in \(A\) enthalten und umgekehrt, und daher sind beide Classen identisch.

Alle Polygone einer Classe haben dieselbe Ordnung, welche die \emph{Ordnung der Classe} genannt werden soll.

4. Es können aber Polygone existiren, welche mit keinem andern äquivalent sind, und deren jedes daher für sich eine Classe bildet. Solche Polygone mögen \emph{isolirte} genannt sein.

5. Ist \(\mathfrak{M}\) ein beliebiges Polygon, und \(\mathfrak{A}\) äquivalent mit \(\mathfrak{A}'\), so ist auch \(\mathfrak{M}\mathfrak{A}\) äquivalent mit \(\mathfrak{M}\mathfrak{A}'\); aber auch umgekehrt folgt aus der Aequivalenz von \(\mathfrak{M}\mathfrak{A}\) mit \(\mathfrak{M}\mathfrak{A}'\) die Aequivalenz von \(\mathfrak{A}\) mit \(\mathfrak{A}'\).

6. Ist \(\mathfrak{A}\) mit \(\mathfrak{A}'\), \(\mathfrak{B}\) mit \(\mathfrak{B}'\) äquivalent, so ist auch \(\mathfrak{A}\mathfrak{B}\) mit \(\mathfrak{A}'\mathfrak{B}'\) äquivalent. Die Classe \(C\), welcher das Product \(\mathfrak{A}\mathfrak{B}\) angehört, umfasst daher die sämmtlichen Producte je zweier Polygone der Classen \(A\), \(B\) von \(\mathfrak{A}\) und \(\mathfrak{B}\) (aber ausserdem unter Umständen noch unendlich viele andere Polygone) und soll als das \emph{Product} der beiden Classen \(A\), \(B\) bezeichnet sein:
\[C = AB = BA.\]
Die Definition des Products von mehreren Classen und die Gültigkeit des Fundamentalsatzes der Multiplication ergiebt sich hieraus von selbst.

7. Sind \(A\), \(B\), \(D\) drei Classen, welche der Bedingung
\[DA = DB\]
genügen, so folgt \(A = B\); denn sind \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{D}\) drei Polygone der Classen \(A\), \(B\), \(D\), so folgt aus der Voraussetzung, dass \(\mathfrak{D}\mathfrak{B}\) mit \(\mathfrak{D}\mathfrak{A}\), und folglich \(\mathfrak{B}\) mit \(\mathfrak{A}\) äquivalent ist.

\NFolio{W82}{250}8. Geht ein Polygon \(\mathfrak{A}\) der Classe \(A\) in einem Polygon \(\mathfrak{C}\) der Classe \(C\) auf, so gilt dasselbe von jedem Polygon \(\mathfrak{A}'\) der Classe \(A\); denn aus \(\mathfrak{C} = \mathfrak{A}\mathfrak{B}\) folgt nach 5., dass \(\mathfrak{C}' = \mathfrak{A}'\mathfrak{B}\) in \(C\) enthalten ist, und wir können also, obschon nicht umgekehrt jedes Polygon der Classe \(C\) durch ein Polygon der Classe \(A\) theilbar zu sein braucht, sagen, \emph{die Classe \(C\) sei durch die Classe \(A\) theilbar.} Ist \(\mathfrak{B}'\) irgend ein Polygon der Classe \(B\) von \(\mathfrak{B}\), so ist auch \(\mathfrak{C}'' = \mathfrak{A}'\mathfrak{B}'\) in \(C\) enthalten und folglich
\[C = AB.\]
Ist also \(C\) durch \(A\) theilbar, so giebt es eine und (nach 7.) \emph{nur} eine Classe \(B\), welche der Bedingung
\[C = AB\]
genügt.

\Head{\SecMark{W82-s19}{§ 19. Die Polygonschaaren}§ 19.}
\Head{Die Polygonschaaren.}
1. Sind \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) bestimmte, und zwar äquivalente Polygone, und \(\mathfrak{A}\) ein beliebiges Polygon derselben Classe \(A\), so existiren \(s\) Functionen in \(\Omega\)
\[\eta_1 = \frac{\mathfrak{A}_1}{\mathfrak{A}}, \quad \eta_2 = \frac{\mathfrak{A}_2}{\mathfrak{A}}, \quad \ldots \quad \eta_s = \frac{\mathfrak{A}_s}{\mathfrak{A}}.\]
Setzt man, wie in \Go{de-W82-s15}{§ 15}, 5. für einen beliebigen Punkt \(\mathfrak{P}\)
\[\begin{aligned} \eta_1 &= e_1\varrho^m+\sigma_1\varrho^{m+1}, \\ \eta_2 &= e_2\varrho^m+\sigma_2\varrho^{m+1}, \\ \hdotsfor{2} \\ \eta_s &= e_s\varrho^m+\sigma_s\varrho^{m+1}, \end{aligned}\]
worin \(\varrho\) in \(\mathfrak{P}\) \(0^1\) ist, \(e_1\), \(e_2\), \(\ldots\) \(e_s\) Constanten, die nicht alle verschwinden, und \(\sigma_1\), \(\sigma_2\), \(\ldots\) \(\sigma_s\) in \(\mathfrak{P}\) endliche Functionen bedeuten, so folgt, dass jede Function \(\eta\) der Schaar \((\eta_1, \eta_2, \ldots \eta_s)\), d. h. jede Function von der Form
\[\eta = c_1\eta_1+c_2\eta_2+\cdots+c_s\eta_s\]
in \(\mathfrak{P}\) eine Ordnungszahl hat, die nicht kleiner als \(m\) ist, und daraus nach \Go{de-W82-s17}{§ 17}, dass die Function \(\eta\) in die Form
\[\eta = \frac{\mathfrak{A}'}{\mathfrak{A}}\]
gesetzt werden kann, wo \(\mathfrak{A}'\) gleichfalls in der Classe \(A\) enthalten ist.

Wählt man für \(\mathfrak{A}\) ein beliebiges anderes Polygon \(\mathfrak{B}\) der Classe \(A\), und setzt
\NFolio{W82}{251}\[\begin{gathered} \zeta = \frac{\mathfrak{A}}{\mathfrak{B}}, \\ \eta_1\zeta = \eta_1' = \frac{\mathfrak{A}_1}{\mathfrak{B}}, \quad \eta_2\zeta = \eta_2' = \frac{\mathfrak{A}_2}{\mathfrak{B}}, \quad \ldots \quad \eta_s\zeta = \eta_s' = \frac{\mathfrak{A}_s}{\mathfrak{B}}, \end{gathered}\]
so wird auch
\[\eta\zeta = \eta' = c_1\eta_1'+c_2\eta_2'+\cdots+c_s\eta_s',\]
und folglich
\[\eta' = \frac{\mathfrak{A}'}{\mathfrak{B}}.\]
Jedes durch den Nenner \(\mathfrak{A}\) und ein Constantensystem \(c_1\), \(c_2\), \(\ldots\) \(c_s\) erzeugte Polygon wird daher auch durch jeden andern derselben Classe angehörigen Nenner \(\mathfrak{B}\) erzeugt, und der Inbegriff der sämmtlichen Polygone \(\mathfrak{A}'\), die den verschiedenen Werthen der Constanten \(c_1\), \(c_2\), \(\ldots\) \(c_s\) entsprechen, ist nur abhängig von den Polygonen \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\). Dieser Inbegriff soll daher eine \emph{Polygonschaar} mit der Basis \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) genannt und mit
\[(\mathfrak{A}_1, \mathfrak{A}_2, \ldots \mathfrak{A}_s)\]
bezeichnet werden.

2. Haben die Polygone \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) einen grössten gemeinschaftlichen Theiler \(\mathfrak{M}\), so ist derselbe nach 1. auch Theiler eines jeden Polygons \(\mathfrak{A}'\) der Schaar \((\mathfrak{A}_1, \mathfrak{A}_2, \ldots \mathfrak{A}_s)\), und kann der \emph{Theiler der Schaar} genannt werden; aber es lässt sich in dieser Schaar ein Polygon \(\mathfrak{A}' = \mathfrak{M}\mathfrak{B}\) der Art bestimmen, dass \(\mathfrak{B}\) relativ prim zu einem beliebig gegebenen Polygon wird. Ist nämlich unter Beibehaltung der Bezeichnung von 1. ein Punkt \(\mathfrak{P}\) genau \(\mu\)-mal in \(\mathfrak{M}\) und \(\nu\)-mal in \(\mathfrak{A}\) enthalten, so ist, wenn
\[\eta = e\varrho^m+\sigma\varrho^{m+1}\]
gesetzt wird, \(m\) niemals kleiner als \(\mu-\nu\), und es ist \(m = \mu-\nu\), wenn man die Constanten \(c_1\), \(c_2\), \(\ldots\) \(c_s\) so wählt, dass
\[e = c_1e_1+c_2e_2+\cdots+c_se_s\]
von Null verschieden ist. Der Punkt \(\mathfrak{P}\) ist daher mindestens \(\mu\)-mal in \(\mathfrak{A}'\) enthalten, und unter der letzteren Voraussetzung auch nicht öfter als \(\mu\)-mal. Da man nun die Constanten \(c_1\), \(c_2\), \(\ldots\) \(c_s\) immer so wählen kann, dass eine beliebige Anzahl von Ausdrücken der Form
\[\sum c_\iota e_\iota, \quad \sum c_\iota e_\iota', \quad \ldots,\]
in deren keinem die sämmtlichen Constanten \(e_\iota\), \(e_\iota'\), \(\ldots\) verschwinden, von Null verschiedene Werthe haben, so folgt die Richtigkeit der aufgestellten Behauptung.

\NFolio{W82}{252}3. Sind die Functionen \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_s\) in 1. linear abhängig oder unabhängig, so gilt das Gleiche von den Functionen \(\eta_1'\), \(\eta_2'\), \(\ldots\) \(\eta_s'\). Wir werden dem entsprechend auch die Polygone \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) \emph{linear abhängig} oder \emph{unabhängig} und ihr System \emph{linear reductibel} oder \emph{irreductibel nennen.}

Da nach \Go{de-W82-s5}{§ 5}, 4. jede Functionenschaar eine irreductible Basis besitzt, so folgt, dass auch jede Polygonschaar eine \emph{irreductible Basis} hat. Ist \(s\) die Anzahl der Polygone einer solchen Basis, so heisst die Schaar \emph{eine \(s\)-fache}, oder \(s\) die \emph{Dimension der Schaar.} Irgend \(s\) Polygone einer solchen Schaar bilden eine irreductible Basis derselben oder nicht, je nachdem sie linear unabhängig oder abhängig sind. (Vgl. \Go{de-W82-s5}{§ 5}, 4.).

4. Sind die Polygone \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) linear abhängig oder unabhängig, so sind, wenn \(\mathfrak{M}\) ein beliebiges Polygon bedeutet, auch \(\mathfrak{M}\mathfrak{A}_1\), \(\mathfrak{M}\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{M}\mathfrak{A}_s\) linear abhängig oder unabhängig und umgekehrt.

\Head{\SecMark{W82-s20}{§ 20. Erniedrigung der Dimension der Schaar durch Theilbarkeitsbedingungen}§ 20.}
\Head{Erniedrigung der Dimension der Schaar durch Theilbarkeitsbedingungen.}
1. Es sei
\[S = (\mathfrak{A}_1, \mathfrak{A}_2, \ldots \mathfrak{A}_s)\]
eine \(s\)-fache Schaar vom Theiler \(\mathfrak{M}\). Es wird nach der Mannigfaltigkeit derjenigen Polygone \(\mathfrak{A}'\) der Schaar \(S\) gefragt, welche einen beliebig gegebenen Punkt wenigstens einmal öfter enthalten als der Theiler \(\mathfrak{M}\) der Schaar.

Ist der Punkt \(\mathfrak{P}\) \(\mu\)-mal in \(\mathfrak{M}\) und \(\nu\)-mal in einem beliebigen mit \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) äquivalenten Polygon \(\mathfrak{A}\) enthalten, so ist, wenn wir wie in \Go{de-W82-s19}{§ 19}
\[\begin{aligned} \frac{\mathfrak{A}_1}{\mathfrak{A}} &= \eta_1 = e_1\varrho^m+\sigma_1\varrho^{m+1}, \\ \frac{\mathfrak{A}_2}{\mathfrak{A}} &= \eta_2 = e_2\varrho^m+\sigma_2\varrho^{m+1}, \\ \hdotsfor{2} \\ \frac{\mathfrak{A}_s}{\mathfrak{A}} &= \eta_s = e_s\varrho^m+\sigma_s\varrho^{m+1} \end{aligned}\]
setzen, \(m = \mu-\nu\), und von den Constanten \(e_1\), \(e_2\), \(\ldots\) \(e_s\) ist wenigstens eine, etwa \(e_s\), von Null verschieden. Die gesuchten Polygone \(\mathfrak{A}'\) sind dann durch die Gleichung charakterisirt
\[\frac{\mathfrak{A}'}{\mathfrak{A}} = \eta' = c_1\eta_1+c_2\eta_2+\cdots+c_s\eta_s,\]
worin die Constanten \(c_1\), \(c_2\), \(\ldots\) \(c_s\) an die Bedingung gebunden sind
\[c_1e_1+c_2e_2+\cdots+c_se_s = 0.\] \NFolio{W82}{253}Hiernach können wir setzen
\[\frac{\mathfrak{A}'}{\mathfrak{A}} = e_s\eta' = c_1(e_s\eta_1-e_1\eta_s)+\cdots+c_{s-1}(e_s\eta_{s-1}-e_{s-1}\eta_s).\]
Daraus aber ergiebt sich, wenn wir
\[\begin{aligned} \eta_1' &= e_s\eta_1-e_1\eta_s, \\ \eta_2' &= e_s\eta_2-e_2\eta_s, \\ \hdotsfor{2} \\ \eta_{s-1}' &= e_s\eta_{s-1}-e_{s-1}\eta_s \end{aligned}\]
setzen, dass die Functionen \(\eta'\) eine \((s-1)\)-fache Schaar \((\eta_1', \eta_2', \ldots \eta_{s-1}')\) bilden; denn die Functionen \(\eta_1'\), \(\eta_2'\), \(\ldots\) \(\eta_{s-1}'\) sind linear unabhängig, wenn es, wie vorausgesetzt, die Functionen \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_s\) sind. Es bilden also auch die Polygone \(\mathfrak{A}'\) eine \((s-1)\)-fache Schaar
\[S' = (\mathfrak{A}_1', \mathfrak{A}_2', \ldots \mathfrak{A}_{s-1}'),\]
wenn
\[\frac{\mathfrak{A}_\iota'}{\mathfrak{A}} = e_s\eta_\iota-e_\iota\eta_s\]
gesetzt wird. Der Theiler dieser Schaar ist durch \(\mathfrak{M}\mathfrak{P}\) theilbar, wenn auch nicht nothwendig damit identisch.

2. Hieraus ergiebt sich sofort, dass die Polygone einer Schaar \(S\), welche durch ein beliebiges \(r\)-Eck \(\mathfrak{R}\) theilbar sind, eine \emph{mindestens} \((s-r)\)-fache Schaar bilden. Denn nehmen wir an, es sei dies bereits für ein \(r\)-Eck \(\mathfrak{R}\) bewiesen, so folgt die Richtigkeit der Behauptung für ein \((r+1)\)-Eck \(\mathfrak{P}\mathfrak{R}\) unmittelbar aus 1, indem durch das Hinzutreten des Punktes \(\mathfrak{P}\), wenn \(\mathfrak{P}\) im Theiler der durch \(\mathfrak{R}\) bereits reducirten Schaar enthalten ist, die Dimension nicht weiter geändert, sonst um 1 erniedrigt wird.

Hieraus folgt als Specialfall, dass es in einer \(s\)-fachen Schaar immer \emph{wenigstens ein} Polygon giebt, welches durch ein gegebenes \((s-1)\)-Eck theilbar ist.

3. Man kann, wenn \(r \leqq s\) ist, das \(r\)-Eck \(\mathfrak{R}\) so wählen, dass die durch \(\mathfrak{R}\) theilbaren Polygone der Schaar \(S\) eine genau \((s-r)\)-fache Schaar bilden. Zu diesem Ende wähle man einen Punkt \(\mathfrak{P}\), welcher im Theiler von \(S\) nicht enthalten ist; die durch \(\mathfrak{P}\) theilbaren Polygone in \(S\) bilden nach 1. eine \((s-1)\)-fache Schaar \(S'\); man wähle einen zweiten Punkt \(\mathfrak{P}'\), der nicht im Theiler von \(S'\) enthalten ist; die Polygone in \(S'\), die durch \(\mathfrak{P}'\), d. h. die Polygone in \(S\), die durch \(\mathfrak{P}\mathfrak{P}'\) theilbar sind, bilden eine \((s-2)\)-fache \NFolio{W82}{254}Schaar, u. s. f.; zugleich erhellt aus dieser Bildungsweise, dass man \(\mathfrak{R}\) zu einem beliebig gegebenen Polygon relativ prim annehmen kann. Ist \(r = s\), so wird hiernach in \(S\) kein durch \(\mathfrak{R}\) theilbares Polygon existiren.

\Head{\SecMark{W82-s21}{§ 21. Die Dimensionen der Polygonclassen}§ 21.}
\Head{Die Dimensionen der Polygonclassen.}
1. \emph{Die Polygone einer Classe bilden eine Schaar von endlicher Dimension, welche die Dimension der Classe heissen soll.}

\emph{Beweis.} Wählt man in einer Classe \(A\), deren Ordnung \(m\) sei, irgend \(s\) Polygone \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) aus, so gehören alle Polygone der Schaar \((\mathfrak{A}_1, \mathfrak{A}_2, \ldots \mathfrak{A}_s)\) zugleich in die Classe \(A\). Die Anzahl der linear unabhängigen Polygone, die in \(A\) enthalten sind, kann daher gewiss nicht grösser sein als \(m+1\), weil man sonst (nach \Go{de-W82-s20}{§ 20}, 2.) in der Classe ein durch ein beliebiges \((m+1)\)-Eck theilbares Polygon finden könnte, was widersinnig ist. Wenn daher \(s\) die Maximalzahl der linear unabhängigen Polygone \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) der Classe \(A\) ist, so muss jedes Polygon dieser Classe in der Schaar \((\mathfrak{A}_1, \mathfrak{A}_2, \ldots \mathfrak{A}_s)\) enthalten sein, und \(s\) ist die \emph{Dimension der Classe.} Das System der Polygone \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) soll eine \emph{Basis der Classe} genannt werden.

Die isolirten Polygone bilden Classen von der Dimension 1.

2. Giebt es in einer Classe \(C\) \(s\) und nicht mehr linear unabhängige, durch ein gegebenes Polygon \(\mathfrak{A}\) der Classe \(A\) theilbare Polygone
\[\mathfrak{C}_1 = \mathfrak{A}\mathfrak{B}_1, \quad \mathfrak{C}_2 = \mathfrak{A}\mathfrak{B}_2, \quad \ldots \quad \mathfrak{C}_s = \mathfrak{A}\mathfrak{B}_s,\]
so ist \(C\) durch \(A\) theilbar, und es existiren in \(C\) auch ebenso viele linear unabhängige Polygone
\[\mathfrak{C}_1' = \mathfrak{A}'\mathfrak{B}_1, \quad \mathfrak{C}_2' = \mathfrak{A}'\mathfrak{B}_2, \quad \ldots \quad \mathfrak{C}_s' = \mathfrak{A}'\mathfrak{B}_s,\]
welche durch ein beliebiges mit \(\mathfrak{A}\) äquivalentes Polygon \(\mathfrak{A}'\) theilbar sind. (\Go{de-W82-s18}{§ 18}, 8.; \Go{de-W82-s19}{§ 19}, 4.). Diese Zahl \(s\) hängt daher nur von den beiden Classen \(A\), \(C\) ab und kann füglich mit \((A, C)\) bezeichnet werden. Der Werth des Symbols \((A, C)\) ist gleich 0 zu setzen, wenn \(C\) nicht durch \(A\) theilbar ist. Die Dimension einer Classe \(A\) wird hiernach mit \((O, A)\) bezeichnet, wo \(O\) die aus dem Nulleck \(\mathfrak{O}\) bestehende Classe bedeutet. Ist (nach \Go{de-W82-s18}{§ 18}, 8.)
\[C = AB,\]
so folgt:
\[(A, C) = (A, AB) = (O, B); \tag{1.}\] \NFolio{W82}{255}denn die Polygone \(\mathfrak{B}_1\), \(\mathfrak{B}_2\), \(\ldots\) \(\mathfrak{B}_s\), die sämmtlich in \(B\) enthalten sind, sind linear unabhängig, daher \((O, B)\) gewiss nicht kleiner als \(s\). Ist umgekehrt \(\mathfrak{B}\) ein beliebiges Polygon der Classe \(B\), so ist \(\mathfrak{A}\mathfrak{B}\) in \(C\) enthalten, also auch in der Schaar \((\mathfrak{A}\mathfrak{B}_1, \mathfrak{A}\mathfrak{B}_2, \ldots \mathfrak{A}\mathfrak{B}_s)\), mithin \(\mathfrak{B}\) in der Schaar \((\mathfrak{B}_1, \mathfrak{B}_2, \ldots \mathfrak{B}_s)\) enthalten, d. h. \((O, B)=s\).

Ist \(a\) die Ordnung der Classe \(A\), so ist nach \Go{de-W82-s20}{§ 20}, 2. \((A, C)\geqq(O, C)-a\), und daraus folgt mittelst (1.) der allgemeine Satz
\[(O, B)\geqq(O, AB)-a.\tag{2.}\]

3. Haben die sämmmtlichen\Sic{d150} Basis-Polygone einer Classe \(A\) den grössten gemeinschaftlichen Theiler \(\mathfrak{M}\), so ist dieser auch Theiler sämmtlicher Polygone der Classe \(A\). Ist \(\mathfrak{M}\) gleich dem Nulleck \(\mathfrak{O}\), so heisst die Classe eine \emph{eigentliche}, im entgegengesetzten Fall eine \emph{uneigentliche vom Theiler} \(\mathfrak{M}\).

Unterdrückt man in sämmtlichen Polygonen einer uneigentlichen Classe \(A\) den Theiler \(\mathfrak{M}\), so erhält man eine eigentliche Classe \(A'\) von niedrigerer Ordnung, aber von derselben Dimension. Diese Beziehung von \(A\) zu \(A'\) soll durch das Zeichen ausgedrückt sein
\[A=\mathfrak{M}A'.\]

4. Der Theiler \(\mathfrak{M}\) einer uneigentlichen Classe \(A\) ist stets ein isolirtes Polygon. Ist nämlich
\[A=\mathfrak{M}A',\]
so kann man in der eigentlichen Classe \(A'\) nach \Go{de-W82-s19}{§ 19}, 2. ein Polygon \(\mathfrak{A}'\) so wählen, dass es relativ prim zu \(\mathfrak{M}\) ist. Ist also \(\mathfrak{M}'\) äquivalent mit \(\mathfrak{M}\), so ist \(\mathfrak{M}'\mathfrak{A}'\) äquivalent mit \(\mathfrak{M}\mathfrak{A}'\), also in \(A\) enthalten, mithin durch \(\mathfrak{M}\) theilbar. Es ist also auch \(\mathfrak{M}'\) durch \(\mathfrak{M}\) theilbar, und da \(\mathfrak{M}\) und \(\mathfrak{M}'\) von gleicher Ordnung sind,
\[\mathfrak{M}=\mathfrak{M}'.\]
Hiernach bildet das einzige Polygon \(\mathfrak{M}\) eine Classe \(M\), und die Bezeichnung \(\mathfrak{M}A'\) ist gleichbedeutend mit \(MA'\) (\Go{de-W82-s18}{§ 18}, 6.).

\Head{\SecMark{W82-s22}{§ 22. Die Normalbasen von o}§ 22.}
\Head{Die Normalbasen von \(\mathfrak{o}\).}
1. Wir betrachten im Folgenden das System \(\mathfrak{o}\) der ganzen Functionen \(\omega\) einer beliebigen Variablen \(z\) in \(\Omega\) und zugleich das System \(\mathfrak{o}'\) der ganzen Functionen \(\omega'\) von \(z'=\frac{1}{z}\). Aus der Definition der ganzen Functionen \NFolio{W82}{256}erhellt sofort, dass die beiden Systeme \(\mathfrak{o}\), \(\mathfrak{o}'\) \emph{nur} die Constanten mit einander gemein haben, dass dagegen \emph{jede} Function \(\omega\) durch Multiplication mit einer bestimmten positiven Potenz von \(z'\) in eine Function \(\omega'\) verwandelt werden kann. Ist \(\omega z'^r\) in \(\mathfrak{o}'\) enthalten, so gilt das Gleiche auch von \(\omega z'^{r+1}\), \(\omega z'^{r+2}\), \(\ldots\) In der Reihe der Functionen
\[\omega,\quad \frac{\omega}{z}=z'\omega,\quad \frac{\omega}{z^2}=z'^2\omega,\quad \ldots\]
werden also von einem bestimmten Gliede \(\omega z'^r\) an alle folgenden Functionen in \(\mathfrak{o}'\) enthalten sein, während alle vorangehenden nicht darin enthalten sind. Die kleinste Zahl \(r\), für welche \(z'^r\omega\) in \(\mathfrak{o}'\) enthalten ist, soll der \emph{Exponent} der Function \(\omega\) in Bezug auf \(z\) genannt werden. Die Constanten, und nur diese, haben den Exponenten Null. Ist \(\omega\) von Null verschieden, und \(r\) sein Exponent, so ist \(r+1\) der Exponent von \((z-c)\omega\); denn ist \(\omega=z^r\omega'\), so ist
\[\begin{aligned}\frac{(z-c)\omega}{z^{r+1}}&=(1-cz')\omega'\quad\text{in }\mathfrak{o}'\text{ enthalten,}\\ \frac{(z-c)\omega}{z^r}&=z\omega'-c\omega'\quad\text{nicht in }\mathfrak{o}'\text{ enthalten,}\end{aligned}\]
da zwar \(c\omega'\), nicht aber \(z\omega'=\frac{\omega}{z^{r-1}}\) in \(\mathfrak{o}'\) enthalten ist. Daraus folgt allgemein:

\emph{Ist \(x\) eine ganze rationale Function von \(z\) vom Grade \(s\), und \(r\) der Exponent von \(\omega\), so ist \((r+s)\) der Exponent von \(x\omega\).}

2. Wir wählen nun ein Functionensystem \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_n\) in \(\mathfrak{o}\) nach folgender Regel aus:

Es sei \(\lambda_1\) eine von Null verschiedene Constante, z. B. 1; \(\lambda_2\) sei unter denjenigen Functionen in \(\mathfrak{o}\), welche nicht einer Constanten nach dem Modul \(\mathfrak{o}z\) congruent sind, eine von möglichst niedrigem Exponenten \(r_2\) u. s. f.; allgemein sei \(\lambda_s\) unter denjenigen Functionen in \(\mathfrak{o}\), welche nicht congruent sind einer Function der Schaar \((\lambda_1, \lambda_2, \ldots \lambda_{s-1})\Mod{\mathfrak{o}z}\), eine von möglichst niedrigem Exponenten \(r_s\). Da \((\mathfrak{o}, \mathfrak{o}z)=N(z)=z^n\) vom \(n^{\text{ten}}\) Grade ist, so giebt es in \(\mathfrak{o}\) \(n\) und nicht mehr nach dem Modul \(\mathfrak{o}z\) linear unabhängige Functionen (\Go{de-W82-s6}{§ 6}), und daher kann die Reihe der Functionen \(\lambda_1\), \(\lambda_2\), \(\lambda_3\), \(\ldots\) nicht mehr und nicht weniger als \(n\) Glieder enthalten. Es ist dann (\Go{de-W82-s5}{§ 5})
\[\mathfrak{o}\equiv(\lambda_1, \lambda_2, \ldots \lambda_n)\Mod{\mathfrak{o}z}.\]
Die Exponenten \(r_1\), \(r_2\), \(\ldots\) \(r_n\) der Functionen \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_n\) genügen der Forderung
\[r_1=0,\quad 1\leqq r_2\leqq r_3\cdots\leqq r_n.\] \NFolio{W82}{257}Jede Function in \(\mathfrak{o}\), deren Exponent \(<r_s\), ist nach dem Modul \(\mathfrak{o}z\) congruent einer Function aus der \((s-1)\)-fachen Schaar
\[(\lambda_1, \lambda_2, \ldots \lambda_{s-1}).\]
\emph{Diese Functionen \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_n\) bilden eine Basis von \(\mathfrak{o}\)}, wie sich aus folgender Betrachtung ergiebt.

Wäre es nicht der Fall, so könnte man (\Go{de-W82-s3}{§ 3}, 7.) eine lineare Function \(z-c\) und ein System nicht alle verschwindender Constanten \(a_1\), \(a_2\), \(\ldots\) \(a_n\) so bestimmen, dass
\[a_1\lambda_1+a_2\lambda_2+\cdots+a_n\lambda_n=(z-c)\omega\]
wäre. Ist unter den Constanten \(a\) die letzte nicht verschwindende \(a_s\), so ist auch
\[a_1\lambda_1+a_2\lambda_2+\cdots+a_s\lambda_s=(z-c)\omega,\]
und der Exponent von \(\omega\) ist sicher kleiner als \(r_s\) (weil \(\frac{(z-c)\omega}{z^{r_s}}\) in \(\mathfrak{o}'\) enthalten ist). Es ist also \(\omega\), und mithin, da \(a_s\) von 0 verschieden ist, auch \(\lambda_s\) congruent einer Function der Schaar \((\lambda_1, \lambda_2, \ldots \lambda_{s-1})\Mod{\mathfrak{o}z}\), was gegen die Voraussetzung ist.

Die Functionen \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_n\) bilden daher eine Basis von \(\mathfrak{o}\), und diese soll \emph{Normalbasis} genannt werden. Die charakteristischen Eigenschaften der Normalbasis sind:

I. Die Functionen \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_n\) sind linear unabhängig nach dem Modul \(\mathfrak{o}z\).

II. Jede Function in \(\mathfrak{o}\), deren Exponent kleiner ist als der Exponent \(r_s\) von \(\lambda_s\), ist in der Form enthalten
\[c_1\lambda_1+c_2\lambda_2+\cdots+c_{s-1}\lambda_{s-1}+z\omega_s,\]
worin \(c_1\), \(c_2\), \(\ldots\) \(c_{s-1}\) Constanten, \(\omega_s\) eine Function in \(\mathfrak{o}\).

3. Die in \(\mathfrak{o}'\) enthaltenen Functionen
\[\lambda_1'=\frac{\lambda_1}{z^{r_1}},\quad \lambda_2'=\frac{\lambda_2}{z^{r_2}},\quad \ldots\quad \lambda_n'=\frac{\lambda_n}{z^{r_n}}\]
bilden eine \emph{Normalbasis} von \(\mathfrak{o}'\).

Ist nämlich \(\omega\) eine \emph{durch \(z\) nicht theilbare} Function in \(\mathfrak{o}\) vom Exponenten \(r\), so ist der Exponent von \(\omega'=\frac{\omega}{z^r}\) in Bezug auf \(z'\) ebenfalls \(r\); denn es ist zwar \(\frac{\omega'}{z'^r}=\omega\), aber nicht \(\frac{\omega'}{z'^{r-1}}=\frac{\omega}{z}\) in \(\mathfrak{o}\) enthalten. Da die Functionen \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_n\) alle durch \(z\) nicht theilbar sind, so sind hiernach \NFolio{W82}{258}die Exponenten von \(\lambda_1'\), \(\lambda_2'\), \(\ldots\) \(\lambda_n'\) in Bezug auf \(z'\) resp. \(r_1\), \(r_2\), \(\ldots\) \(r_n\). Dies vorausgeschickt beweisen wir, dass das Functionensystem \(\lambda_1'\), \(\lambda_2'\), \(\ldots\) \(\lambda_n'\) die Eigenschaften I., II. besitzt, wenn dort \(\mathfrak{o}\), \(z\) durch \(\mathfrak{o}'\), \(z'\) ersetzt werden.

Wäre die Bedingung I. nicht erfüllt, so liessen sich die Constanten \(a_1\), \(a_2\), \(\ldots\) \(a_s\), deren letzte nicht verschwindet, so bestimmen, dass
\[a_1\lambda_1'+a_2\lambda_2'+\cdots+a_s\lambda_s'=z'\omega',\]
also auch (durch Multiplication mit \(z^{r_s}\))
\[a_1z^{r_s-r_1}\lambda_1+a_2z^{r_s-r_2}\lambda_2+\cdots+a_s\lambda_s=\omega,\]
worin
\[\omega=z^{r_s-1}\omega',\]
also eine Function in \(\mathfrak{o}\), deren Exponent kleiner als \(r_s\) wäre. Dies ist aber, da \(a_s\) von Null verschieden, wegen der Voraussetzung über die \(\lambda\) unmöglich, und folglich die Bedingung I. erfüllt; daraus folgt:
\[\mathfrak{o}'\equiv(\lambda_1', \lambda_2', \ldots \lambda_n')\Mod{\mathfrak{o}'z'}.\]

Wäre die Bedingung II. nicht erfüllt, und \(\lambda'\) eine Function in \(\mathfrak{o}'\), deren Exponent \(r<r_s\), die nicht in der Form enthalten ist
\[a_1\lambda_1'+a_2\lambda_2'+\cdots+a_{s-1}\lambda_{s-1}'+z'\omega',\]
so könnte man \(e\geqq s\) so wählen, dass
\[\lambda'=a_1\lambda_1'+a_2\lambda_2'+\cdots+a_e\lambda_e'+z'\omega'\]
mit constanten Coefficienten, deren letzter \(a_e\) nicht verschwindet. Es ist hiernach auch \(r_e\geqq r_s>r\).

Demnach ist \(\lambda=z^{r_e-1}\lambda'\) eine Function in \(\mathfrak{o}\), und es ergiebt sich durch Multiplication mit \(z^{r_e}\)
\[z\lambda=a_1z^{r_e-r_1}\lambda_1+a_2z^{r_e-r_2}\lambda_2+\cdots+a_e\lambda_e+z^{r_e-1}\omega'.\]
Es ist daher \(\omega=z^{r_e-1}\omega'\) eine Function in \(\mathfrak{o}\), deren Exponent (nach 1.) \(\leqq r_e-1\), und welche der Congruenz genügt
\[\omega\equiv a_1'\lambda_1+a_2'\lambda_2+\cdots+a_e'\lambda_e\Mod{\mathfrak{o}z},\]
worin \(a_e'=-a_e\) von Null verschieden ist. Hiernach müsste aber wegen der Eigenschaft II. der Functionen \(\lambda\) der Exponent von \(\omega\geqq r_e\) sein, woraus der Widerspruch erhellt.

Hiermit ist nachgewiesen, dass das Functionensystem \(\lambda_1'\), \(\lambda_2'\), \(\ldots\) \(\lambda_n'\) eine Normalbasis von \(\mathfrak{o}'\) bildet.

\NFolio{W82}{259}4. Wir bilden nun die Discriminante von \(\Omega\) in Bezug auf die Variable \(z\) und \(z'\) mit Hülfe der beiden Normalbasen \(\lambda\), \(\lambda'\); es ist:
\[\begin{aligned}\Delta_z(\Omega)&=\text{const.}\Delta(\lambda_1, \lambda_2, \ldots \lambda_n),\\ \Delta_{z'}(\Omega)&=\text{const.}\Delta(\lambda_1', \lambda_2', \ldots \lambda_n').\end{aligned}\]
Setzt man aber für \(\lambda_\iota'\) die Ausdrücke \(z'^{r_\iota}\lambda_\iota\), so folgt aus dem Satze \Go{de-W82-s2}{§ 2}, (13.)
\[\Delta_{z'}(\Omega)=\text{const.}z'^{2(r_1+r_2+\cdots+r_n)}\Delta_z(\Omega).\]
Ist \(\Delta_z(\Omega)\) vom Grade \(\delta\), so besitzt \(\Delta_{z'}(\Omega)\) die Wurzel \(z'=0\) \((2(r_1+r_2+\cdots+r_n)-\delta)\)-mal, und daraus ergiebt sich nach \Go{de-W82-s16}{§ 16}, 2. die \emph{Verzweigungszahl}
\[\mathrm{w}_z=2(r_1+r_2+\cdots+r_n),\]
welche hiernach stets eine \emph{gerade Zahl} ist.

\Head{\SecMark{W82-s23}{§ 23. Die Differentialquotienten}§ 23.}
\Head{Die Differentialquotienten.}
1. Da eine jede von Null verschiedene Function des Körpers \(\Omega\) nur in einer endlichen Anzahl von Punkten den Werth Null hat, so folgt, dass eine Function in \(\Omega\), von der sich unendlich viele Nullpunkte nachweisen lassen, nothwendig identisch Null ist, oder dass zwei Functionen in \(\Omega\), welche in unendlich vielen Punkten denselben Werth haben, identisch sein müssen.

2. Sind \(\alpha\), \(\beta\) irgend zwei Variable des Körpers \(\Omega\), so existirt in \(\Omega\) eine mit \(\left(\frac{d\alpha}{d\beta}\right)\) zu bezeichnende Function, welche in unendlich vielen Punkten \(\mathfrak{P}\) der Bedingung genügt:
\[\left(\frac{d\alpha}{d\beta}\right)_0=\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0,\]
welche der \emph{Differentialquotient} von \(\alpha\) nach \(\beta\) genannt wird. Ist nämlich \(F(\alpha, \beta)=0\) die zwischen \(\alpha\), \(\beta\) bestehende irreductible Gleichung, so ist, wenn wir zunächst diejenigen (in endlicher Zahl vorhandenen) Punkte ausschliessen, in welchen \(\alpha_0\) oder \(\beta_0=\infty\) oder \(F'(\alpha_0)=0\) oder \(F'(\beta_0)=0\) ist,
\[\begin{gathered}0=F(\alpha, \beta)=F(\alpha_0, \beta_0)+(\alpha-\alpha_0)F'(\alpha_0)+(\beta-\beta_0)F'(\beta_0)\\ +\frac{1}{2}\{(\alpha-\alpha_0)^2F''(\alpha_0, \alpha_0)+2(\alpha-\alpha_0)(\beta-\beta_0)F''(\alpha_0, \beta_0)+(\beta-\beta_0)^2F''(\beta_0, \beta_0)\}+\cdots\end{gathered}\]
Von den beiden Quotienten \(\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0\), \(\left(\frac{\beta-\beta_0}{\alpha-\alpha_0}\right)_0\) ist gewiss der eine endlich; ist es der erstere, so ziehen wir aus der letzten Gleichung die folgende:
\NFolio{W82}{260}\[\begin{gathered}0=\frac{\alpha-\alpha_0}{\beta-\beta_0}F'(\alpha_0)+F'(\beta_0)\\ +(\beta-\beta_0)\frac{1}{2}\left\{\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)^2F''(\alpha_0, \alpha_0)+2\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)F''(\alpha_0, \beta_0)+F''(\beta_0, \beta_0)\right\}+\cdots,\end{gathered}\]
woraus für den Punkt \(\mathfrak{P}\) folgt:
\[\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0=-\frac{F'(\beta_0)}{F'(\alpha_0)}=-\left(\frac{F'(\beta)}{F'(\alpha)}\right)_0.\]
Wäre \(\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0\) unendlich, so würden wir ebenso in Bezug auf \(\frac{\beta-\beta_0}{\alpha-\alpha_0}\) schliessen.

Es hat also
\[\left(\frac{d\alpha}{d\beta}\right)=-\frac{F'(\beta)}{F'(\alpha)}\tag{1.}\]
die verlangte Eigenschaft. Dies bleibt auch noch richtig, wenn von den beiden Functionen \(\alpha\), \(\beta\) eine constant ist; denn ist z. B. \(\alpha\) constant, so ist \(F(\alpha, \beta)=\alpha-\alpha_0\) von \(\beta\) unabhängig, also \(F'(\alpha)=1\), \(F'(\beta)=0\).

3. Aus Vorstehendem folgt, dass, falls \(\beta\) nicht constant ist, abgesehen von einer \emph{endlichen} Anzahl von Punkten \(\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0\) ein endlicher Werth ist. Ist daher \(\gamma\) eine dritte Variable in \(\Omega\), so ist in unendlich vielen Punkten
\[\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0=\left(\frac{\alpha-\alpha_0}{\gamma-\gamma_0}\right)_0\left(\frac{\gamma-\gamma_0}{\beta-\beta_0}\right)_0,\]
also auch
\[\left(\frac{d\alpha}{d\beta}\right)_0=\left(\frac{d\alpha}{d\gamma}\right)_0\left(\frac{d\gamma}{d\beta}\right)_0.\]
Hiernach und nach 1. ist aber die Identität erfüllt:
\[\left(\frac{d\alpha}{d\beta}\right)=\left(\frac{d\alpha}{d\gamma}\right)\left(\frac{d\gamma}{d\beta}\right)\FnM.\tag{2.}\]\FnT{Man kann auch den Differentialquotienten durch die Gleichung \[\left(\frac{d\alpha}{d\beta}\right)=-\frac{F'(\beta)}{F'(\alpha)}\] definiren und durch algebraische Division zum Beweis des Satzes \[\left(\frac{d\alpha}{d\beta}\right)=\left(\frac{d\alpha}{d\gamma}\right)\left(\frac{d\gamma}{d\beta}\right)\] gelangen.}

4. In Folge dieses letzten Satzes können wir jeder der Functionen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) des Körpers \(\Omega\) eine Function \(d\alpha\), \(d\beta\), \(d\gamma\), \(\ldots\) (Differential) in \NFolio{W82}{261}der Weise zuordnen, dass allgemein
\[\frac{d\alpha}{d\beta}=\left(\frac{d\alpha}{d\beta}\right)\]
wird. Die Differentiale der Constanten, und \emph{nur} diese sind Null zu setzen; die übrigen sind völlig bestimmt, sobald eines derselben willkürlich angenommen ist. Besteht zwischen den Variablen \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) eine rationale Gleichung
\[F(\alpha, \beta, \gamma, \ldots)=0,\]
so folgt aus derselben
\[F'(\alpha)d\alpha+F'(\beta)d\beta+F'(\gamma)d\gamma+\cdots=0;\tag{3.}\]
denn auf dieselbe Weise wie in 2. schliesst man, dass diese Gleichung für unendlich viele Punkte befriedigt ist.

Unmittelbare Folgen des letzten Satzes sind die bekannten Regeln für die Differentiation von Summen, Differenzen, Producten und Quotienten:
\[d(\alpha\pm\beta)=d\alpha\pm d\beta,\tag{4.}\]
\[d(\alpha\beta)=\alpha d\beta+\beta d\alpha,\tag{5.}\]
\[d\left(\frac{\alpha}{\beta}\right)=\frac{\beta d\alpha-\alpha d\beta}{\beta^2}.\tag{6.}\]

5. Ist \(\omega\) eine \emph{ganze} Function von \(z\), so wird im Allgemeinen \(\frac{d\omega}{dz}\) keine ganze Function von \(z\) sein. Es ist aber aus dem Ausdruck (\Go{de-W82-s3}{§ 3}, 7.)
\[\omega=x_1\omega_1+x_2\omega_2+\cdots+x_n\omega_n\]
ersichtlich, da die Differentialquotienten der ganzen rationalen Functionen \(x_1\), \(x_2\), \(\ldots\) \(x_n\) wieder ganze rationale Functionen sind, dass die Unterideale der sämmtlichen Functionen \(\frac{d\omega}{dz}\) in einem bestimmten Ideal aufgehen müssen, nämlich in dem kleinsten gemeinschaftlichen Vielfachen der Unterideale von \(\frac{d\omega_1}{dz}\), \(\frac{d\omega_2}{dz}\), \(\ldots\) \(\frac{d\omega_n}{dz}\). Es soll untersucht werden, welches dies Ideal ist. Zu dem Ende sei \(z-c\) eine beliebige lineare Function von \(z\) und
\[\mathfrak{o}(z-c)=\mathfrak{p}^e\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots,\]
worin die Primideale \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) von einander verschieden sind. Es sei nun \(\zeta\) dieselbe Function wie in \Go{de-W82-s11}{§ 11}, 2., d. h. eine ganze Function von \(z\), welche in den durch die Primideale \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) erzeugten Punkten \(\mathfrak{P}\), \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\ldots\) lauter verschiedene Werthe hat und jeden derselben nur einfach; \NFolio{W82}{262}dann lässt sich \(\omega\) in der Form darstellen
\[\omega=y_0+y_1\zeta+\cdots+y_{n-1}\zeta^{n-1},\]
worin die rationalen Functionen \(y_0\), \(y_1\), \(\ldots\) \(y_{n-1}\) von \(z\) zwar gebrochen sein können, aber den Factor \(z-c\) gewiss nicht im Nenner enthalten. Daraus folgt, dass das Unterideal von \(\frac{d\omega}{dz}\) durch keine höheren Potenzen der Ideale \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) theilbar sein kann, als das Unterideal von \(\frac{d\zeta}{dz}\). Ist aber
\[f(\zeta, z)=0\]
die zwischen \(\zeta\) und \(z\) bestehende irreductible Gleichung, so ist nach \Go{de-W82-s11}{§ 11}, 2.
\[\mathfrak{o}f'(\zeta)=\mathfrak{m}\mathfrak{p}^{e-1}\mathfrak{p}_1^{e_1-1}\mathfrak{p}_2^{e_2-1}\ldots\]
und \(\mathfrak{m}\) relativ prim zu \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) Da aber
\[\frac{d\zeta}{dz}=-\frac{f'(z)}{f'(\zeta)}\]
ist, so kann das Unterideal von \(\frac{d\zeta}{dz}\), und mithin auch das von \(\frac{d\omega}{dz}\) keinen der Factoren \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) öfter als \((e-1)\), \((e_1-1)\), \((e_2-1)\), \(\ldots\) mal enthalten. Da nun \(z-c\) jede beliebige lineare Function sein kann, so folgt, dass \(\frac{d\omega}{dz}\) kein anderes Unterideal haben kann, als ein solches, welches in dem Verzweigungsideal \(\mathfrak{z}=\prod\mathfrak{p}^{e-1}\) (\Go{de-W82-s11}{§ 11}) aufgeht. Es ist also, wenn \(\mathfrak{a}\) ein Ideal bedeutet:
\[\mathfrak{z}\frac{d\omega}{dz}=\mathfrak{a},\]
also nach \Go{de-W82-s11}{§ 11}, (7.)
\[\mathfrak{o}\frac{d\omega}{dz}=\mathfrak{e}\mathfrak{a},\]
woraus hervorgeht, dass die Functionen \(\frac{d\omega}{dz}\) sämmtlich dem zu \(\mathfrak{o}\) complementären Modul \(\mathfrak{e}\) angehören.

6. Ist die irreductible Gleichung \(F(\omega, z)=0\) zwischen \(\omega\) und \(z\) vom \(n^{\text{ten}}\) Grade in Bezug auf \(\omega\), also 1, \(\omega\), \(\omega^2\), \(\ldots\) \(\omega^{n-1}\) eine Basis von \(\Omega\), so ist nach \Go{de-W82-s11}{§ 11}, (10.)
\[\mathfrak{o}F'(\omega)=\mathfrak{z}\mathfrak{k},\]
und daher muss wegen
\[\frac{d\omega}{dz}=-\frac{F'(z)}{F'(\omega)}\] \NFolio{W82}{263}\(\mathfrak{o}F'(z)\) durch das Ideal \(\mathfrak{k}\) theilbar sein,
\[\mathfrak{o}F'(z)=\mathfrak{k}\mathfrak{a},\]
\(\mathfrak{k}\) kann man daher das \emph{Ideal der Doppelpunkte} in Bezug auf \(\omega\), \(z\) nennen.

7. Ist \(\mathfrak{P}\) ein Punkt, in welchem \(z-c\) unendlich klein in der ersten Ordnung ist (also kein Verzweigungspunkt in \(z\)), so sind nach 5. die Functionen \(\frac{d\omega}{dz}\) in \(\mathfrak{P}\) alle endlich. Ist also \(\eta\) irgend eine Function in \(\Omega\), welche in \(\mathfrak{P}\) endlich ist, so kann man diese als Quotienten zweier ganzen Functionen \(\frac{\alpha}{\beta}\) darstellen, von denen \(\beta\) in \(\mathfrak{P}\) nicht verschwindet, und daher ist nach (6.) auch \(\frac{d\eta}{dz}\) in \(\mathfrak{P}\) endlich.

8. Es seien jetzt \(\alpha\), \(\beta\) irgend zwei Variable in \(\Omega\); es soll das Verhalten von \(\frac{d\alpha}{d\beta}\) in irgend einem Punkt \(\mathfrak{P}\) untersucht werden.

Man wähle eine Variable \(z\) in \(\Omega\), welche in \(\mathfrak{P}\) unendlich klein in der ersten Ordnung ist. Hat \(\alpha\) in \(\mathfrak{P}\) einen endlichen Werth \(\alpha_0\), so kann man nach \Go{de-W82-s15}{§ 15}, 1., 2. eine positive ganze Zahl \(r\) und eine in \(\mathfrak{P}\) endliche und von Null verschiedene Function \(\alpha'\) so bestimmen, dass
\[\alpha=\alpha_0+z^r\alpha'\]
wird. Dies gilt auch noch, wenn \(\alpha\) in \(\mathfrak{P}\) unendlich ist; nur ist dann \(r\) eine negative ganze Zahl, und \(\alpha_0\) ist durch eine beliebige endliche Constante, z. B. 0 zu ersetzen. Ebenso kann man
\[\beta=\beta_0+z^s\beta'\]
setzen; \(r\) und \(s\) sind dann die Ordnungszahlen von \(\alpha-\alpha_0\), \(\beta-\beta_0\) im Punkte \(\mathfrak{P}\), die sowohl positiv als negativ, aber nicht 0 sein können. Aus (2.) ergiebt sich dann:
\[\frac{d\alpha}{d\beta}=z^{r-s}\frac{r\alpha'+z\frac{d\alpha'}{dz}}{s\beta'+z\frac{d\beta'}{dz}}\]
oder
\[\frac{\beta-\beta_0}{\alpha-\alpha_0}\frac{d\alpha}{d\beta}=\frac{r+z\frac{d\alpha'}{\alpha'dz}}{s+z\frac{d\beta'}{\beta'dz}}.\]
Bezeichnet man nun wieder durch den Index 0 den Werth einer Function im Punkte \(\mathfrak{P}\), so ist, da
\[\left(\frac{d\alpha'}{\alpha'dz}\right)_0,\quad \left(\frac{d\beta'}{\beta'dz}\right)_0\] \NFolio{W82}{264}nach 7. endlich sind,
\[\left(\frac{\beta-\beta_0}{\alpha-\alpha_0}\frac{d\alpha}{d\beta}\right)_0=\frac{r}{s},\tag{7.}\]
also endlich und von Null verschieden. Hieraus ergiebt sich, dass \emph{die Ordnungszahl des Differentialquotienten \(\frac{d\alpha}{d\beta}\) gleich ist der Differenz der Ordnungszahlen von \(\alpha-\alpha_0\) und \(\beta-\beta_0\)}. Ist \(r\gtrless s\), so ist \(\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0\) und mithin \(\left(\frac{d\alpha}{d\beta}\right)_0\) Null oder unendlich. Ist dagegen \(r=s\), so sind beide Werthe endlich und von 0 verschieden, und wir haben daher in allen Fällen
\[\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0=\left(\frac{d\alpha}{d\beta}\right)_0.\tag{8.}\]
Hierin sind \(\alpha_0\), \(\beta_0\) die Werthe von \(\alpha\), \(\beta\) in \(\mathfrak{P}\), wenn diese Werthe endlich sind, sonst beliebige Constanten, z. B. 0.

9. Sind \(a\), \(b\) die Ordnungszahlen von \(\alpha-\alpha_0\), \(\beta-\beta_0\) in \(\mathfrak{P}\), so kommt, falls \(a\), \(b\) positiv sind, der Punkt \(\mathfrak{P}\) \((a-1)\)-mal resp. \((b-1)\)-mal in den Verzweigungspolygonen \(\mathfrak{Z}_\alpha\), \(\mathfrak{Z}_\beta\) in \(\alpha\), \(\beta\) vor. Ist aber \(a\) negativ, so enthält \(\mathfrak{Z}_\alpha\) den Punkt \(\mathfrak{P}\) \((-a-1)\)-mal, und Entsprechendes gilt, wenn \(b\) negativ ist (\Go{de-W82-s16}{§ 16}, 1.). Bezeichnet man also mit \(\mathfrak{A}\), \(\mathfrak{B}\) die Unterecke von \(\alpha\), \(\beta\), so erhält man, weil die Ordnungszahl von \(\frac{d\alpha}{d\beta}\) (wie eben bewiesen) immer gleich \(a-b\) ist, für diese Function folgenden Ausdruck als Polygonquotienten
\[\frac{d\alpha}{d\beta}=\frac{\mathfrak{Z}_\alpha\mathfrak{B}^2}{\mathfrak{Z}_\beta\mathfrak{A}^2}.\tag{9.}\]

\Head{\SecMark{W82-s24}{§ 24. Das Geschlecht des Körpers }§ 24.}
\Head{Das Geschlecht des Körpers \(\Omega\).}
1. Bezeichnet man mit \(\mathrm{w}_\alpha\), \(\mathrm{w}_\beta\) die Verzweigungszahlen, mit \(n_\alpha\), \(n_\beta\) die Ordnungen der Variablen \(\alpha\), \(\beta\), so folgt aus der Formel (9.) des vorigen §, da Zähler und Nenner von \(\frac{d\alpha}{d\beta}\) gleichviel Punkte enthalten müssen, die wichtige Relation
\[\mathrm{w}_\alpha-2n_\alpha=\mathrm{w}_\beta-2n_\beta;\]
wenn man also
\[p=\frac{1}{2}\mathrm{w}-n+1\tag{1.}\]
setzt, welches nach \Go{de-W82-s22}{§ 22}, 4. eine ganze Zahl ist, so ist diese von der Wahl der Variablen unabhängig und eine für den Körper \(\Omega\) charakteristische Zahl, \NFolio{W82}{265}welche das \emph{Geschlecht} des Körpers \(\Omega\) genannt wird. Dass diese Zahl niemals negativ ist, ergiebt sich, wenn man für \(\frac{1}{2}\mathrm{w}\) den Werth \(r_1+r_2+\cdots+r_n\) aus \Go{de-W82-s22}{§ 22} einsetzt. Man erhält dann
\[p=(r_2-1)+(r_3-1)+\cdots+(r_n-1),\tag{2.}\]
was, da \(r_2\), \(r_3\), \(\ldots\) \(r_n\geqq 1\) sind, nicht negativ werden kann.

2. Es seien \(\alpha\), \(\beta\) zwei Functionen in \(\Omega\) von den Ordnungen \(m\), \(n\), von der Beschaffenheit, dass \emph{alle} Functionen in \(\Omega\) rational durch \(\alpha\), \(\beta\) darstellbar sind. Es ist dann
\[\begin{aligned}F(\alpha, \beta)&=a_0\alpha^n+a_1\alpha^{n-1}+\cdots+a_{n-1}\alpha+a_n\\ &=b_0\beta^m+b_1\beta^{m-1}+\cdots+b_{m-1}\beta+b_m=0\end{aligned}\]
die zwischen \(\alpha\), \(\beta\) bestehende irreductible Gleichung, worin \(a_0\), \(a_1\), \(\ldots\) \(a_n\) ganze rationale Functionen von \(\beta\), ebenso \(b_0\), \(b_1\), \(\ldots\) \(b_m\) ganze rationale Functionen von \(\alpha\) sind.

Es sei ferner
\[\alpha=\frac{\mathfrak{A}_1}{\mathfrak{A}},\quad \beta=\frac{\mathfrak{B}_1}{\mathfrak{B}}\]
und \(\mathfrak{A}_1\) relativ prim zu \(\mathfrak{A}\), \(\mathfrak{B}_1\) zu \(\mathfrak{B}\), so dass \(\mathfrak{A}\), \(\mathfrak{A}_1\) von der Ordnung \(m\), \(\mathfrak{B}\), \(\mathfrak{B}_1\) von der Ordnung \(n\) sind. Nun ist
\[\begin{aligned}F'(\alpha)&=na_0\alpha^{n-1}+(n-1)a_1\alpha^{n-2}+\cdots+a_{n-1},\\ \alpha F'(\alpha)&=-a_1\alpha^{n-1}-2a_2\alpha^{n-2}-\cdots-na_n,\end{aligned}\]
woraus hervorgeht, dass
\[F'(\alpha)=\frac{\mathfrak{K}}{\mathfrak{A}^{n-2}\mathfrak{B}^m}\]
und ebenso
\[F'(\beta)=\frac{\mathfrak{L}}{\mathfrak{A}^n\mathfrak{B}^{m-2}}\]
sein muss. Es ist nun nachzuweisen, dass das Polygon \(\mathfrak{K}\) durch \(\mathfrak{Z}_\beta\), \(\mathfrak{L}\) durch \(\mathfrak{Z}_\alpha\) theilbar ist.

Für \(\mathfrak{K}\) ist dies leicht einzusehen unter der Voraussetzung, dass in sämmtlichen Punkten von \(\mathfrak{Z}_\beta\) die Function \(\beta\) einen endlichen, und \(a_0\) einen von Null verschiedenen Werth hat; denn es ist
\[\alpha'=a_0\alpha\]
eine ganze Function von \(\beta\), und wenn man
\[f(\alpha')=a^{n-1}F(\alpha, \beta)\text{\Sic{d151}}\]
setzt, so ist
\[f'(\alpha')=a_0^{n-2}F'(\alpha).\] \NFolio{W82}{266}Da nun nach \Go{de-W82-s11}{§ 11}, 5. \(\mathfrak{o}_\beta f'(\alpha')\) durch das von \(\mathfrak{Z}_\beta\) erzeugte Verzweigungsideal in \(\beta\) theilbar ist, so folgt hieraus die Richtigkeit der Behauptung. Analoges gilt für \(F'(\beta)\).

Macht man nun für \(\alpha\), \(\beta\) beliebige lineare Substitutionen:
\[\begin{gathered}\alpha=\frac{c+d\alpha'}{a+b\alpha'};\quad \beta=\frac{c'+d'\beta'}{a'+b'\beta'},\\ (a+b\alpha')(d-b\alpha)=ad-bc,\\ (a'+b'\beta')(d'-b'\beta)=a'd'-b'c',\end{gathered}\]
so ist nach \Go{de-W82-s16}{§ 16}, 2.
\[\mathfrak{Z}_\alpha=\mathfrak{Z}_{\alpha'};\quad \mathfrak{Z}_\beta=\mathfrak{Z}_{\beta'},\]
und die zwischen \(\alpha'\), \(\beta'\) bestehende irreductible Gleichung lautet:
\[F_1(\alpha', \beta')=(a+b\alpha')^n(a'+b'\beta')^mF(\alpha, \beta)=0.\]
Es lassen sich aber unter allen Umständen die Constanten \(a\), \(b\), \(c\), \(d\); \(a'\), \(b'\), \(c'\), \(d'\) so wählen, dass die oben angegebenen Voraussetzungen sowohl für \(\alpha'\) als für \(\beta'\) erfüllt sind.

Denn setzt man die Coefficienten \(a_0'\), \(b_0'\) von \(\alpha'^n\), \(\beta'^m\) in \(F_1(\alpha', \beta')\) in die Form
\[\begin{aligned}a_0'&=(a'+b'\beta')^m(a_0d^n+a_1d^{n-1}b+\cdots+a_nb^n)=\left(\frac{a'd'-b'c'}{d'-b'\beta}\right)^m(a_0d^n+a_1d^{n-1}b+\cdots+a_nb^n),\\ b_0'&=(a+b\alpha')^n(b_0d'^m+b_1d'^{m-1}b'+\cdots+b_mb'^m)=\left(\frac{ad-bc}{d-b\alpha}\right)^n(b_0d'^m+b_1d'^{m-1}b'+\cdots+b_mb'^m),\end{aligned}\]
so erkennt man leicht, dass nur für eine endliche Anzahl von Werthen der Verhältnisse \(d:b\), \(d':b'\) die Functionen \(a_0'\), \(d'-b'\beta\) in einem Punkt von \(\mathfrak{Z}_\beta\), \(b_0'\), \(d-b\alpha\) in einem Punkt von \(\mathfrak{Z}_\alpha\) verschwinden können.

Setzen wir nun
\[\alpha'=\frac{\mathfrak{A}_1'}{\mathfrak{A}'},\quad \beta'=\frac{\mathfrak{B}_1'}{\mathfrak{B}'},\]
so folgt (\Go{de-W82-s19}{§ 19}, 1.)
\[d-b\alpha=\frac{\mathfrak{A}_2}{\mathfrak{A}},\quad a+b\alpha'=\frac{\mathfrak{A}_2'}{\mathfrak{A}'},\]
also:
\[\mathfrak{A}_2\mathfrak{A}_2'=\mathfrak{A}\mathfrak{A}'.\]
Ist aber, wie angenommen, \(b\) von Null verschieden, so ist \(\mathfrak{A}_2\) relativ prim zu \(\mathfrak{A}\), weil in einem Punkt von \(\mathfrak{A}\) die Ordnungszahl von \(d-b\alpha\) dieselbe ist, wie die von \(\alpha\) (\Go{de-W82-s15}{§ 15}, 5.) und folglich
\[\mathfrak{A}_2=\mathfrak{A}',\quad \mathfrak{A}_2'=\mathfrak{A},\] \NFolio{W82}{267}also:
\[a+b\alpha'=\frac{\mathfrak{A}}{\mathfrak{A}'},\]
und ebenso:
\[a'+b'\beta'=\frac{\mathfrak{B}}{\mathfrak{B}'}.\]
Nun ist aber, da \(F(\alpha, \beta)=0\) ist:
\[F_1'(\alpha')=(ad-bc)(a+b\alpha')^{n-2}(a'+b'\beta')^mF'(\alpha),\]
und wenn also, wie vorausgesetzt:
\[F_1'(\alpha')=\frac{\mathfrak{R}\mathfrak{Z}_\beta}{\mathfrak{A}'^{n-2}\mathfrak{B}'^m},\]
so folgt
\[F'(\alpha)=\frac{\mathfrak{R}\mathfrak{Z}_\beta}{\mathfrak{A}^{n-2}\mathfrak{B}^m}\]
und in gleicher Weise
\[F'(\beta)=\frac{\mathfrak{R}\mathfrak{Z}_\alpha}{\mathfrak{A}^n\mathfrak{B}^{m-2}}.\]
Dass das im Zähler dieser beiden Ausdrücke auftretende Polygon \(\mathfrak{R}\) in beiden Ausdrücken dasselbe sein muss, ergiebt sich aus
\[\frac{d\alpha}{d\beta}=-\frac{F'(\beta)}{F'(\alpha)}=\frac{\mathfrak{B}^2\mathfrak{Z}_\alpha}{\mathfrak{A}^2\mathfrak{Z}_\beta}.\]
Nun ist die Ordnung des Polygons \(\mathfrak{A}^{n-2}\mathfrak{B}^m\)
\[m(n-2)+mn=2m(n-1),\]
also die Ordnung von \(\mathfrak{R}\)
\[2r=2m(n-1)-\mathrm{w}_\beta\]
stets eine gerade Zahl, und daraus ergiebt sich
\[p=\frac{1}{2}\mathrm{w}_\beta-n+1=(n-1)(m-1)-r.\tag{3.}\]
Das Polygon \(\mathfrak{R}\) wird das \emph{Polygon der Doppelpunkte} in \((\alpha, \beta)\) genannt.

\Head{\SecMark{W82-s25}{§ 25. Die Differentiale in }§ 25.}
\Head{Die Differentiale in \(\Omega\).}
Sind \(z\), \(z_1\) irgend zwei Variable in \(\Omega\) von den Ordnungen \(n\), \(n_1\) und den Verzweigungszahlen \(\mathrm{w}\), \(\mathrm{w}_1\), ferner \(\mathfrak{Z}\), \(\mathfrak{Z}_1\) die Verzweigungspolygone, \(\mathfrak{U}\), \(\mathfrak{U}_1\) die Unterecke von \(z\), \(z_1\), so ist (\Go{de-W82-s23}{§ 23})
\[\frac{dz}{dz_1}=\frac{\mathfrak{Z}\mathfrak{U}_1^2}{\mathfrak{Z}_1\mathfrak{U}^2}.\tag{1.}\] \NFolio{W82}{268}Jede Function \(\omega\) in \(\Omega\) lässt sich in die Form setzen
\[\omega=\frac{\mathfrak{U}^2\mathfrak{A}}{\mathfrak{Z}\mathfrak{B}},\tag{2.}\]
worin \(\mathfrak{A}\), \(\mathfrak{B}\) Polygone bedeuten, deren Ordnungen \(a\), \(b\) der Bedingung genügen
\[2n+a=\mathrm{w}+b\]
oder (\Go{de-W82-s24}{§ 24})
\[a=b+2p-2.\tag{3.}\]
Wenn man nun eine Function \(\omega_1\) durch die Gleichung erklärt
\[\omega dz=\omega_1dz_1,\]
so erhält nach (1.) \(\omega_1\) die Bezeichnung
\[\omega_1=\frac{\mathfrak{U}_1^2\mathfrak{A}}{\mathfrak{Z}_1\mathfrak{B}}.\]
Wir nennen in der Folge solche Ausdrücke, wie
\[\omega dz=\omega_1dz_1\]
\emph{Differentiale in \(\Omega\)}, und bezeichnen dieselben in symbolischer Weise durch ein Zeichen wie \(d\varpi\). Ein solches Differential ist hierdurch \emph{invariant}, d. h. unabhängig von der Wahl der Veränderlichen \(z\) erklärt und ist durch die beiden Polygone \(\mathfrak{A}\), \(\mathfrak{B}\) vollständig bestimmt.

Wir können ohne Gefahr eines Missverständnisses die symbolische Bezeichnung
\[d\varpi=\frac{\mathfrak{A}}{\mathfrak{B}},\]
also beispielsweise auch
\[dz=\frac{\mathfrak{Z}}{\mathfrak{U}^2}\]
anwenden. Diese Bezeichnung eines Differentials durch einen Polygonquotienten unterscheidet sich von der ähnlichen Bezeichnung der Functionen in \(\Omega\) (\Go{de-W82-s17}{§ 17}) dadurch, dass bei letzterer Zähler und Nenner von gleicher Ordnung sind, während bei den Differentialen die Ordnung des Zählers die des Nenners um \(2p-2\) übertrifft. Wie bei der Bezeichnung in \Go{de-W82-s17}{§ 17}, können auch hier gemeinschaftliche Theiler, welche \(\mathfrak{A}\) und \(\mathfrak{B}\) etwa enthalten, unterdrückt werden. Sind \(\mathfrak{A}\) und \(\mathfrak{B}\) relativ prim, so heisst \(\mathfrak{A}\) das Obereck, \(\mathfrak{B}\) das Untereck des Differentials \(d\varpi\).

Unter den hier aufgestellten allgemeinen Begriff des Differentials in \(\Omega\) fallen als specielle Fälle auch die in \Go{de-W82-s23}{§ 23}, 4. erklärten Differentiale der Functionen des Körpers \(\Omega\). Diese nennen wir \emph{eigentliche Differentiale}, \NFolio{W82}{269}während die anderen, welche nicht als Differentiale von in \(\Omega\) existirenden Functionen dargestellt werden können, \emph{uneigentliche oder Abelsche Differentiale} genannt werden.

Functionen von der Form (2.), die nach unserer jetzt getroffenen Festsetzung mit \(\frac{d\varpi}{dz}\) bezeichnet werden können, nennen wir \emph{Differentialquotienten nach \(z\)} und unterscheiden gleichfalls zwischen \emph{eigentlichen} und \emph{uneigentlichen} Differentialquotienten, je nachdem \(d\varpi\) ein eigentliches oder uneigentliches Differential ist\Fn{Der Quotient irgend zweier eigentlichen oder uneigentlichen Differentiale \(\frac{d\varpi}{d\varpi'}\) hat stets die Bedeutung einer bestimmten Function in \(\Omega\). Wir beschränken uns im Folgenden aber auf die Betrachtung solcher Quotienten, bei denen wenigstens der Nenner ein eigentliches Differential ist.}.

Es entsteht nun die Aufgabe, den Umfang des Begriffs der Differentiale festzustellen, d. h. alle Polygone \(\mathfrak{A}\), \(\mathfrak{B}\) zu finden, welche Ober- und Untereck eines Differentials sein können. Wir schicken darüber die folgenden allgemeinen Bemerkungen voraus:

Die nothwendige und hinreichende Bedingung dafür, dass \(\frac{\mathfrak{A}}{\mathfrak{B}}\) ein Differential sei, ist die, dass für eine beliebige Variable \(z\)
\[\frac{\mathfrak{U}^2\mathfrak{A}}{\mathfrak{Z}\mathfrak{B}}\]
eine Function in \(\Omega\) ist, also dass \(\mathfrak{U}^2\mathfrak{A}\) mit \(\mathfrak{Z}\mathfrak{B}\) äquivalent ist. Dies Verhältniss bleibt aber bestehen, wenn \(\mathfrak{A}\), \(\mathfrak{B}\) selbst durch äquivalente Polygone \(\mathfrak{A}'\), \(\mathfrak{B}'\) ersetzt werden. Halten wir \(\mathfrak{B}\) fest, und ist \(\frac{\mathfrak{A}}{\mathfrak{B}}\) ein Differential, so werden hiernach
\[\frac{\mathfrak{A}'}{\mathfrak{B}},\quad \frac{\mathfrak{A}''}{\mathfrak{B}},\quad \ldots\]
dann und nur dann Differentiale darstellen, wenn die Polygone \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\), \(\ldots\) alle derselben Classe \(A\) angehören. Bilden die Polygone \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\mathfrak{A}_3\), \(\ldots\) eine Basis von \(A\), ist also
\[A=(\mathfrak{A}_1, \mathfrak{A}_2, \mathfrak{A}_3, \ldots),\]
so bilden die zugehörigen Differentialquotienten in Bezug auf eine beliebige Variable \(z\), \(\frac{d\varpi_1}{dz}\), \(\frac{d\varpi_2}{dz}\), \(\frac{d\varpi_3}{dz}\), \(\ldots\) die Basis einer Functionenschaar von endlicher Dimension, und dem entsprechend werden wir auch \(d\varpi_1\), \(d\varpi_2\), \(d\varpi_3\), \(\ldots\) die Basis einer \emph{Schaar von Differentialen}
\[(d\varpi_1, d\varpi_2, d\varpi_3, \ldots)\] \NFolio{W82}{270}von derselben Dimension nennen. Dies besagt, dass jedes Differential \(d\varpi\), dessen Untereck \(\mathfrak{B}\) oder ein Theiler von \(\mathfrak{B}\) ist, in der Form dargestellt werden kann
\[d\varpi=c_1d\varpi_1+c_2d\varpi_2+c_3d\varpi_3+\cdots\]
mit constanten Coefficienten \(c_1\), \(c_2\), \(c_3\), \(\ldots\)

\Head{\SecMark{W82-s26}{§ 26. Die Differentiale erster Gattung}§ 26.}
\Head{Die Differentiale erster Gattung.}
Wir betrachten zunächst die einfachsten unter den Differentialen in \(\Omega\), nämlich die, deren Untereck das Nulleck \(\mathfrak{O}\) ist. Solche Differentiale (deren Existenz freilich erst noch nachzuweisen ist) heissen \emph{Differentiale erster Gattung}. Das Obereck \(\mathfrak{W}\) eines solchen Differentials \(dw\), dessen Ordnung \(2p-2\) ist, wird als das \emph{Grundpolygon} von \(dw\) bezeichnet und heisst ein \emph{vollständiges Polygon erster Gattung}, während jeder Theiler eines solchen ein \emph{Polygon erster Gattung} schlechtweg genannt wird. Ist \(\mathfrak{W}=\mathfrak{A}\mathfrak{B}\), so heissen \(\mathfrak{A}\), \(\mathfrak{B}\) \emph{Ergänzungspolygone} von einander. Ein Polygon, welches nicht Theiler eines vollständigen Polygons erster Gattung ist, also ins Besondere jedes Polygon von mehr als \(2p-2\) Punkten heisst ein \emph{Polygon zweiter Gattung}.

1. Nach dem oben Bemerkten bilden alle vollständigen Polygone erster Gattung eine Polygonclasse \(W\), deren Dimension zu bestimmen ist; ergiebt sich diese Dimension \(>0\), so ist damit zugleich die Existenz der Polygone erster Gattung nachgewiesen. Diese Dimension ist aber dieselbe wie die Dimension der Schaar der Differentiale erster Gattung oder auch, für eine beliebige Variable \(z\), der Schaar der \emph{Differentialquotienten erster Gattung}, wenn wir als Differentialquotienten erster Gattung nach \(z\) die Functionen
\[u=\frac{dw}{dz}\]
bezeichnen. Eine solche Function \(u\) hat nach \Go{de-W82-s25}{§ 25}, (2.) den Ausdruck
\[u=\frac{\mathfrak{U}^2\mathfrak{W}}{\mathfrak{Z}},\]
und man erkennt leicht aus der Betrachtung der Ordnungszahlen in den verschiedenen Punkten, dass ein solcher Differentialquotient erster Gattung durch folgende beiden Eigenschaften vollkommen definirt ist:

I. In jedem Punkt \(\mathfrak{P}\), in welchem \(z\) einen endlichen Werth \(z_0\) hat, ist
\[(u(z-z_0))_0=0.\]

\NFolio{W82}{271}II. In einem Punkt \(\mathfrak{P}\), in welchem \(z\) unendlich ist, ist
\[(zu)_0=0.\]

Bedeutet wie in \Go{de-W82-s11}{§ 11}, 4.
\[r=(z-c)(z-c_1)(z-c_2)\ldots\]
das Product sämmtlicher von einander verschiedenen Linearfactoren der Discriminante \(\Delta_z(\Omega)\), \(\mathfrak{r}\) das Product sämmtlicher von einander verschiedenen in \(r\) aufgehenden Primideale, so ist die Bedingung I. vollkommen gleichbedeutend mit der, dass \(ru\) eine Function in \(\mathfrak{r}\), oder dass \(u\) eine Function des zu \(\mathfrak{o}\) complementären Moduls \(\mathfrak{e}\) sein muss (\Go{de-W82-s11}{§ 11}, 4. (6.)). Um also die Gesammtheit der Functionen \(u\) zu erhalten, hat man unter den Functionen in \(\mathfrak{e}\) diejenigen aufzusuchen, welche der Bedingung II. genügen.

2. Zu diesem Zweck legen wir eine \emph{Normalbasis} \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_n\) von \(\mathfrak{o}\) zu Grunde (\Go{de-W82-s22}{§ 22}) und bezeichnen die dazu complementäre Basis mit \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_n\), so dass jede der Bedingung I. genügende Function, also auch jeder Differentialquotient erster Gattung, in der Form enthalten ist
\[u=y_1\mu_1+y_2\mu_2+\cdots+y_n\mu_n,\tag{1.}\]
worin \(y_1\), \(y_2\), \(\ldots\) \(y_n\) \emph{ganze} rationale Functionen von \(z\) sind. Aus den Grundeigenschaften der complementären Basis ergiebt sich aber (\Go{de-W82-s10}{§ 10}, 3.)
\[y_s=S(u\lambda_s);\quad \frac{y_s}{z^{r_s-1}}=S\left(uz\cdot\frac{\lambda_s}{z^{r_s}}\right).\]
Da nun \(\frac{\lambda_s}{z^{r_s}}\) in \(\mathfrak{o}'\) enthalten, also für \(z=\infty\) endlich ist, und \(uz\) nach II. in jedem solchen Punkt verschwindet, so folgt (\Go{de-W82-s16}{§ 16}, 5.), dass \(\frac{y_s}{z^{r_s-1}}\) für \(z=\infty\) verschwinden muss, d. h. dass die ganze rationale Function \(y_s\) den Grad \(r_s-2\) nicht übersteigen kann.

Es muss daher, falls \(r_s<2\) ist, \(y_s\) verschwinden, also ist unter allen Umständen (\Go{de-W82-s22}{§ 22}, 2.)
\[y_1=0;\quad S(u)=0\]
\emph{(Abelsches Theorem für Differentiale erster Gattung)} und, falls \(r_s\geqq 2\):
\[y_s=c_0+c_1z+c_2z^2+\cdots+c_{r_s-2}z^{r_s-2}.\tag{2.}\]
Es ist noch zu zeigen, dass diese Bedingungen auch hinreichend sind, d. h. dass jede Function von der Form (1.), in welcher die \(y_s\) den Ausdruck (2.) haben, der Forderung II. genügt, oder, was dasselbe ist, dass, wenn \(r_s\geqq 2\) ist, \(z^{r_s-1}\mu_s\) in allen Punkten, in welchen \(z\) unendlich wird, verschwindet. \NFolio{W82}{272}Dies ergiebt sich sofort durch die Betrachtung des Systems \(\mathfrak{o}'\) der ganzen Functionen von \(z'=\frac{1}{z}\), für welches nach \Go{de-W82-s22}{§ 22}, 3. die Functionen
\[\lambda_1'=\frac{\lambda_1}{z^{r_1}},\quad \lambda_2'=\frac{\lambda_2}{z^{r_2}},\quad \ldots\quad \lambda_n'=\frac{\lambda_n}{z^{r_n}}\]
eine Normalbasis bilden. Die hierzu complementäre Basis ist nach \Go{de-W82-s10}{§ 10}, 5.
\[\mu_1'=z^{r_1}\mu_1,\quad \mu_2'=z^{r_2}\mu_2,\quad \ldots\quad \mu_n'=z^{r_n}\mu_n,\]
und da (wegen der Eigenschaft I., auf \(z'\), \(\mu'\) angewandt)
\[z'\mu_s'=0\text{ für }z'=0,\]
so folgt
\[z^{r_s-1}\mu_s=0\text{ für }z=\infty\]
w. z. b. w.

Da aber die Functionen \(z^h\mu_s\) linear unabhängig sind (wegen der rationalen Unabhängigkeit der Functionen \(\mu_s\)), so ergiebt sich hieraus nach \Go{de-W82-s24}{§ 24}, (2.) der \emph{Hauptsatz:}

\emph{Die Schaar der Differentiale erster Gattung ist von der Dimension}
\[(r_2-1)+(r_3-1)+\cdots+(r_n-1)=p,\]
\emph{und demnach ist auch \(p\) die Dimension der Classe \(W\) der vollständigen Polygone erster Gattung.}

Als Basis der Schaar der Differentialquotienten erster Gattung nach \(z\) kann man die \(p\) Functionen \(z^h\mu_s\) \((h\leqq r_s-2)\) wählen, und die Grundpolygone \(\mathfrak{W}_1\), \(\mathfrak{W}_2\), \(\ldots\) \(\mathfrak{W}_p\) der zugehörigen Differentiale \(dw\) bilden eine Basis der Classe \(W\).

3. Wegen einer späteren Anwendung soll hier noch eine besondere Art von Differentialquotienten erster Gattung \(u'\) betrachtet werden, nämlich die, bei welchen die Bedingung II. ersetzt ist durch die dieselbe einschliessende Bedingung.

III. In jedem Punkte \(\mathfrak{P}\), in welchem \(z\) unendlich ist, sei
\[(z^ku')_0=0,\]
wo \(k\) eine gegebene positive ganze Zahl.

Die Functionen \(u'\) lassen sich darstellen durch
\[u'=\frac{\mathfrak{U}^{k+1}\mathfrak{W}'}{\mathfrak{Z}}\]
und bilden ebenfalls eine Schaar; desgleichen bilden die Polygone \(\mathfrak{W}'\) eine Classe \(W'\), deren Ordnung ist
\[\mathrm{w}-n(k+1)=2p-2-n(k-1).\]
Die Polygone \(\mathfrak{W}'\) sind jedoch von der Wahl der Variablen \(z\) \emph{nicht} unabhängig. \NFolio{W82}{273}Die Dimension der Classe \(W'\) lässt sich nach derselben Methode bestimmen, wie die der Classe \(W\). Da nämlich die Bedingung I. erfüllt ist, so sind die Functionen \(u'\) gleichfalls in der Form (1.) enthalten; jedoch muss jetzt
\[\frac{y_s}{z^{r_s-k}}=S\left(u'z^k\frac{\lambda_s}{z^{r_s}}\right)\]
für \(z=\infty\) verschwinden, und daher kann der Grad der ganzen rationalen Function \(y_s\) die Zahl \(r_s-k-1\) nicht übersteigen. Es verschwindet also \(y_s\) identisch, sobald \(r_s<k+1\); andernfalls ist
\[y_s=c_0+c_1z+\cdots+c_{r_s-k-1}z^{r_s-k-1}.\tag{3.}\]
Hat umgekehrt \(y_s\) diese Form, so wird durch die Function
\[u'=\sum^{s}y_s\mu_s\]
der Bedingung III. genügt, denn es hat, wie in 2. bewiesen,
\[z^k(z^{r_s-k-1}\mu_s)=z^{r_s-1}\mu_s\]
für \(z=\infty\) den Werth 0.

Daraus ergiebt sich, dass die Dimension der Schaar der Functionen \(u'\) und folglich auch der Classe \(W'\)
\[=\sum^{\iota}(r_\iota-k)\]
ist, wobei jedoch in der Summe nur diejenigen Glieder beizubehalten sind, die einen positiven Werth haben. Sind alle \(r_\iota-k\leqq 0\), so existiren die gesuchten Functionen überhaupt nicht.

\Head{\SecMark{W82-s27}{§ 27. Polygonclassen erster und zweiter Gattung}§ 27.}
\Head{Polygonclassen erster und zweiter Gattung.}
Ist \(\mathfrak{A}\) ein Polygon erster Gattung, so sind alle mit \(\mathfrak{A}\) äquivalenten Polygone gleichfalls von der ersten Gattung. Denn wenn \(\mathfrak{A}\) und \(\mathfrak{B}\) Ergänzungspolygone sind und
\[\mathfrak{A}\mathfrak{B}=\mathfrak{W},\]
so ist, wenn \(A\), \(B\) die Classen von \(\mathfrak{A}\) und \(\mathfrak{B}\) sind:
\[AB=W,\]
und, wenn \(\mathfrak{A}'\) mit \(\mathfrak{A}\) äquivalent ist, auch \(\mathfrak{A}'\mathfrak{B}=\mathfrak{W}'\) äquivalent mit \(\mathfrak{W}\) (\Go{de-W82-s18}{§ 18}, 5.).

Wir nennen daher solche Classen, welche Polygone erster Gattung enthalten, \emph{Polygonclassen erster Gattung}, die übrigen \emph{Polygonclassen zweiter} \NFolio{W82}{274}\emph{Gattung}. Die Classe \(W\) der vollständigen Polygone erster Gattung heisst die \emph{Hauptclasse}, und zwei Classen \(A\), \(B\), die der Bedingung genügen
\[AB=W,\]
\emph{Ergänzungsclassen}.

Ist
\[\eta=\frac{\mathfrak{A}'}{\mathfrak{A}}\]
eine Function in \(\Omega\), und \(\mathfrak{A}'\) relativ prim zu \(\mathfrak{A}\), also die Classe \(A\) von \(\mathfrak{A}\) eine eigentliche, so nennen wir \(\eta\) eine Function \emph{erster} oder \emph{zweiter Gattung}, je nachdem die Classe \(A\) von der ersten oder von der zweiten Gattung ist.

Ist \(A\) eine beliebige Classe erster Gattung und \(q\) die Anzahl der von einander unabhängigen Polygone \(\mathfrak{W}\), die durch irgend ein Polygon \(\mathfrak{A}\) der Classe \(A\) theilbar sind, so ist nach \Go{de-W82-s21}{§ 21}, 2.
\[q=(A, W)=(O, B)\]
d. h. gleich der Dimension der Ergänzungsclasse \(B\) von \(A\). Ebenso ist \((B, W)\) gleich der Dimension der Classe \(A\). Ist \(A\) eine Classe zweiter Gattung, so ist \((A, W)=0\). Da \(p\) die Dimension von \(W\) ist, so ist nach \Go{de-W82-s20}{§ 20}, 2., 3. jede Classe, deren Ordnung \(\leqq p-1\) ist, von der ersten Gattung, und es giebt ins Besondere Classen \(A\) von der Ordnung \(p-k\) der Art, dass \((A, W)=(O, B)=k\) ist. Aus den gleichen Sätzen folgt, dass es Classen von der Ordnung \(p\) giebt, welche von der zweiten Gattung sind.

\Head{\SecMark{W82-s28}{§ 28. Der Riemann-Rochsche Satz für eigentliche Classen}§ 28.}
\Head{Der \Name{Riemann-Roch}sche Satz für eigentliche Classen.}
Der \Name{Riemann-Roch}sche Satz, der nach seiner gewöhnlichen Ausdrucksweise die Anzahl der willkürlichen Constanten kennen lehrt, welche eine Function enthält, die in einer gewissen Anzahl gegebener Punkte unendlich wird, enthält nach unserer Darstellungsweise eine Beziehung zwischen der Dimension und der Ordnung einer Classe, resp. einer Classe und ihrer Ergänzungsclasse. Indem wir uns zunächst auf \emph{eigentliche} Classen beschränken, schicken wir der Ableitung dieser fundamentalen Relation die folgenden Bemerkungen voraus.

1. In einer eigentlichen Classe \(A\) kann man nach \Go{de-W82-s19}{§ 19}, 2. stets zwei zu einander relativ prime Polygone \(\mathfrak{A}\), \(\mathfrak{A}'\) auswählen (eines derselben kann in der Classe beliebig angenommen werden). Setzt man also
\[z=\frac{\mathfrak{A}'}{\mathfrak{A}}\] \NFolio{W82}{275}und, wenn \(\mathfrak{A}''\) ein beliebiges drittes Polygon der Classe \(A\) bedeutet:
\[\omega=\frac{\mathfrak{A}''}{\mathfrak{A}},\quad \frac{\omega}{z}=\frac{\mathfrak{A}''}{\mathfrak{A}'},\]
so ist nach \Go{de-W82-s17}{§ 17} \(\omega\) eine \emph{ganze} Function von \(z\), \(\frac{\omega}{z}\) eine ganze Function von \(\frac{1}{z}\). Es ist daher (\Go{de-W82-s22}{§ 22}) der Exponent von \(\omega\leqq 1\).

Ist umgekehrt \(\omega\) eine ganze Function von \(z\), deren Exponent \(\leqq 1\) ist, so hat es die Form
\[\omega=\frac{\mathfrak{A}''}{\mathfrak{A}},\]
wo \(\mathfrak{A}''\) ein Polygon der Classe \(A\) ist. Wenn nämlich
\[\omega=\frac{\mathfrak{A}_1''}{\mathfrak{A}_1},\quad \frac{\omega}{z}=\frac{\mathfrak{A}_1''\mathfrak{A}}{\mathfrak{A}_1\mathfrak{A}'}\]
und \(\mathfrak{A}_1''\) relativ prim zu \(\mathfrak{A}_1\) angenommen wird, so kann zunächst, da \(\omega\) eine ganze Function von \(z\) sein soll, \(\mathfrak{A}_1\) keinen Punkt enthalten, der nicht auch in \(\mathfrak{A}\) enthalten wäre. Es kann aber auch \(\mathfrak{A}_1\) keinen Punkt öfter als \(\mathfrak{A}\) enthalten, weil sonst \(\frac{\omega}{z}\) in einem solchen Punkt (der nicht in \(\mathfrak{A}'\) vorkommen kann) unendlich, also keine ganze Function von \(\frac{1}{z}\) wäre. Daher ist \(\mathfrak{A}\) theilbar durch \(\mathfrak{A}_1\), und \(\omega\) kann in die Form \(\frac{\mathfrak{A}''}{\mathfrak{A}}\) gesetzt werden.

2. Um also die Gesammtheit der Polygone der Classe \(A\) zu erhalten, haben wir nur diejenigen ganzen Functionen von \(z\) aufzusuchen, deren Exponent \(\leqq 1\) ist.

Ist \(n\) die Ordnung der Classe \(A\), also auch die Ordnung der Variablen \(z\), und bilden \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_n\) eine Normalbasis von \(\mathfrak{o}\) mit den Exponenten \(r_1\), \(r_2\), \(\ldots\) \(r_n\), darunter \(r_s\) der letzte, welcher \(\leqq 1\) ist, so kann jede Function \(\omega\), deren Exponent \(\leqq 1\) ist, nach \Go{de-W82-s22}{§ 22}, 2. in der Form dargestellt werden
\[\omega=c_1\lambda_1+c_2\lambda_2+\cdots+c_s\lambda_s+z\omega_1.\]
Da der Exponent von \(z\omega_1\) aber nicht grösser als 1 sein kann, so muss \(\omega_1\) eine Constante sein, und daher
\[\omega=c_1\lambda_1+c_2\lambda_2+\cdots+c_s\lambda_s+c_{s+1}z.\]
Umgekehrt genügt jede Function von dieser Form der gestellten Forderung. Es ist also \(s+1\) die Dimension der Classe \(A\), welche hiernach, in Uebereinstimmung mit \Go{de-W82-s21}{§ 21}, 1., stets \(\leqq n+1\) ist. Die obere Grenze \(n+1\) kann aber nur in dem Falle \(p=0\) erreicht werden und wird auch wirklich erreicht, weil in diesem Falle \(r_2\), \(r_3\), \(\ldots\) \(r_n=1\) sind. Daraus ergiebt sich, \NFolio{W82}{276}dass ein \emph{einzelner Punkt \(\mathfrak{P}\) nur}, falls \(p=0\) ist, zu einer eigentlichen Classe gehören kann.

3. Wenn von den Exponenten \(r_{s+1}\), \(r_{s+2}\), \(\ldots\) \(r_n\) einer grösser als 2 ist, so ist sicher auch \(r_n>2\), und es sind nach \Go{de-W82-s26}{§ 26}, 2., wenn \(\mathfrak{Z}\) das Verzweigungspolygon in \(z\) bedeutet,
\[\mu_n=\frac{\mathfrak{A}^2\mathfrak{W}}{\mathfrak{Z}},\quad \mu_nz=\frac{\mathfrak{A}^2\mathfrak{W}_1}{\mathfrak{Z}}=\frac{\mathfrak{A}\mathfrak{A}'\mathfrak{W}}{\mathfrak{Z}}\]
Differentialquotienten erster Gattung nach \(z\), also
\[\mathfrak{A}\mathfrak{W}_1=\mathfrak{A}'\mathfrak{W}\]
oder, da \(\mathfrak{A}\), \(\mathfrak{A}'\) relativ prim sind,
\[\mathfrak{W}=\mathfrak{A}\mathfrak{B},\quad \mathfrak{W}_1=\mathfrak{A}'\mathfrak{B},\]
d. h. die Classe \(A\) ist von der \emph{ersten} Gattung (\(z\) eine Variable erster Gattung). Machen wir daher zunächst die Annahme, es sei \(A\) eine Classe \emph{zweiter} Gattung, so folgt
\[r_{s+1}=2,\quad r_{s+2}=2,\quad \ldots\quad r_n=2\]
und
\[p=(r_2-1)+\cdots+(r_s-1)+(r_{s+1}-1)+\cdots+(r_n-1)=n-s.\]
Die Dimension \(s+1\) der Classe \(A\) ist daher
\[(O, A)=n-p+1.\]

4. Machen wir zweitens die Annahme, es sei \(A\) von der \emph{ersten} Gattung und wie in \Go{de-W82-s27}{§ 27}
\[q=(A, W),\]
so existiren \(q\) linear unabhängige, durch \(\mathfrak{A}\) theilbare vollständige Polygone erster Gattung, und die diesen entsprechenden Differentialquotienten erster Gattung nach \(z\), deren es ebenfalls \(q\) und nicht mehr linear unabhängige giebt, haben den Ausdruck
\[v=\frac{\mathfrak{A}^3\mathfrak{B}}{\mathfrak{Z}},\]
worin \(\mathfrak{B}\) ein Polygon von \(2p-2-n\) Punkten bedeutet; die Classe \(B\) von \(\mathfrak{B}\) ist die Ergänzungsclasse von \(A\), und daher ihre Dimension gleich \(q\) (\Go{de-W82-s27}{§ 27}).

Diese Functionen \(v\) haben aber die Eigenschaft, dass in den Eckpunkten von \(\mathfrak{A}\), d. h. für \(z=\infty\) nicht nur \(zv\), sondern auch
\[z^2v=\frac{\mathfrak{A}\mathfrak{A}'^2\mathfrak{B}}{\mathfrak{Z}}\]
verschwindet, und sind hierdurch und durch die Forderung, Differentialquotienten \NFolio{W82}{277}erster Gattung zu sein, völlig bestimmt. Denn ist
\[v=\frac{\mathfrak{A}^2\mathfrak{W}}{\mathfrak{Z}},\quad vz^2=\frac{\mathfrak{A}'^2\mathfrak{W}}{\mathfrak{Z}},\]
so muss, wenn \(z^2v\) in allen Punkten von \(\mathfrak{A}\) verschwinden soll, \(\mathfrak{W}\) durch \(\mathfrak{A}\) theilbar sein, da \(\mathfrak{A}'\) relativ prim zu \(\mathfrak{A}\) vorausgesetzt ist. Es ist daher nach \Go{de-W82-s26}{§ 26}, 3:
\[q=(r_{s+1}-2)+(r_{s+2}-2)+\cdots+(r_n-2),\]
andererseits
\[p=(r_{s+1}-1)+(r_{s+2}-1)+\cdots+(r_n-1),\]
folglich:
\[p-q=n-s,\quad s=n-p+q.\]
Hierin ist der \Name{Riemann-Roch}sche \emph{Satz} enthalten, dem wir, mit Rücksicht auf \Go{de-W82-s27}{§ 27}, für diesen Fall folgenden Ausdruck geben können: \emph{Sind \(A\), \(B\) Ergänzungsclassen erster Gattung, von denen wenigstens die eine eine eigentliche ist, und \(a\), \(b\) ihre Ordnungen, also}
\[a+b=2p-2,\]
\emph{so ist}
\[(O, A)-\frac{1}{2}a=(O, B)-\frac{1}{2}b.\]

5. Wir können, wenn wir den Fall \((A, W)=0\) nicht ausschliessen, den \Name{Riemann-Roch}schen Satz für beide Fälle dahin zusammenfassen:

\emph{Ist \(A\) eine eigentliche Classe von der Ordnung \(n\), so ist ihre Dimension}
\[(O, A)=n-p+1+(A, W).\]
Da die Dimension einer eigentlichen Classe (wenn sie nicht aus dem einzigen Nulleck besteht) mindestens \(=2\) sein muss, so folgt noch, wenn \((A, W)=0\) ist,
\[n\geqq p+1,\]
und daraus der von \Name{Riemann} herrührende Satz:

\emph{Jede Function, deren Ordnung \(\leqq p\) ist, ist eine Function erster Gattung.}

6. Es lässt sich mit Hülfe dieser Sätze leicht beweisen, \emph{dass die Hauptclasse \(W\) der vollständigen Polygone erster Gattung stets eine eigentliche ist.}

Ist nämlich \(\mathfrak{M}\) der Theiler von \(W\), so lässt sich nach \Go{de-W82-s19}{§ 19}, 2. in \(W\) ein Polygon \(\mathfrak{A}\mathfrak{M}\) der Art finden, dass \(\mathfrak{A}\) relativ prim zu \(\mathfrak{M}\) ist. Die Classe \(A\) von \(\mathfrak{A}\) ist eine eigentliche (\Go{de-W82-s21}{§ 21}, 3.), und zugleich ist \(\mathfrak{A}\mathfrak{M}\) das einzige durch \(\mathfrak{A}\) theilbare Polygon der Classe \(W\) (weil jedes Polygon in \(W\) den Theiler \(\mathfrak{M}\) hat). Also ist
\[(A, W)=1.\] \NFolio{W82}{278}Nun ist \(p\) die Dimension von \(W\), also auch die von \(A\), und mithin nach dem \Name{Riemann-Roch}schen Satze die Ordnung von \(A\) gleich \(2p-2\), d. h. ebenso gross wie die von \(W\). Mithin ist \(\mathfrak{M}=\mathfrak{O}\).

\Head{\SecMark{W82-s29}{§ 29. Der Riemann-Rochsche Satz für uneigentliche Classen erster Gattung}§ 29.}
\Head{Der \Name{Riemann-Roch}sche Satz für uneigentliche Classen erster Gattung.}
Ist \(A\) eine Classe erster Gattung vom Theiler \(\mathfrak{M}\) und
\[A=\mathfrak{M}A',\]
so ist \(A'\) eine eigentliche Classe erster Gattung. Es sei \(B\) die Ergänzungsclasse von \(A\); \(B'\) die von \(A'\); \(a\), \(b\) die Ordnungen der Classen \(A\), \(B\); \(m\) die Ordnung von \(\mathfrak{M}\). Die gesammte Classe \(B\) erhält man, wenn man in sämmtlichen durch \(\mathfrak{M}\) theilbaren Polygonen der Classe \(B'\) den Factor \(\mathfrak{M}\) unterdrückt; denn ist
\[\mathfrak{A}\mathfrak{B}=\mathfrak{A}'\mathfrak{M}\mathfrak{B}=\mathfrak{W},\]
so gehört \(\mathfrak{M}\mathfrak{B}\) in die Classe \(B'\), und umgekehrt, wenn
\[\mathfrak{A}'\mathfrak{B}'=\mathfrak{A}'\mathfrak{M}\mathfrak{B}=\mathfrak{W}\]
ist, so gehört \(\mathfrak{B}\) in die Classe \(B\).

Hieraus ergiebt sich aber nach \Go{de-W82-s21}{§ 21}, 2.
\[(O, B)\geqq(O, B')-m.\]
Nun ist \(A'\) eine eigentliche Classe von derselben Dimension wie \(A\) und von der Ordnung \(a-m\), also (\Go{de-W82-s28}{§ 28}, 5.)
\[(O, A)=(O, A')=a-m-p+1+(A', W),\]
oder
\[(O, A)=(O, B')-m+a-p+1;\]
daher
\[(O, A)\leqq(O, B)+a-p+1=(O, B)+\frac{1}{2}(a-b),\]
also
\[(O, A)-\frac{1}{2}a\leqq(O, B)-\frac{1}{2}b.\]
Da aber die Classen \(A\), \(B\) mit einander vertauscht werden können, so folgt in gleicher Weise
\[(O, B)-\frac{1}{2}b\leqq(O, A)-\frac{1}{2}a,\]
d. h.
\[(O, A)-\frac{1}{2}a=(O, B)-\frac{1}{2}b,\] \NFolio{W82}{279}\emph{wodurch der Riemann-Rochsche Satz in derselben Form wie in} \Go{de-W82-s28}{§ 28}, 4. \emph{für Polygonclassen erster Gattung allgemein nachgewiesen ist}\Fn{Nach der Ausdrucksweise von \Name{Christoffel} (Ueber die canonische Form der \Name{Riemann}schen Integrale erster Gattung, Annali di Matematica pura ed applicata, Serie II, Tomo IX) ist \[(A, W)+a-p=(O, B)+a-p=(O, A)-1\] der „Ueberschuss“, \[(A, W)-1=(O, B)-1\] der „Defect“ des Punktsystems \(\mathfrak{A}\).}.

\Head{\SecMark{W82-s30}{§ 30. Uneigentliche Classen zweiter Gattung}§ 30.}
\Head{Uneigentliche Classen zweiter Gattung.}
Es soll nun die Bedingung aufgesucht werden, unter der eine Polygonclasse zweiter Gattung \(A\) von der Ordnung \(n\) überhaupt eine uneigentliche sein kann, wobei sich die allgemeine Gültigkeit des \Name{Riemann-Roch}schen Satzes von selbst ergeben wird.

1. Jede Classe \(A\) kann stets durch Multiplication mit einer andern Classe \(N\) von der Ordnung \(\nu\) in eine eigentliche Classe \(AN\) verwandelt werden. Denn ist \(\mathfrak{A}\) ein beliebiges Polygon in \(A\), so wähle man eine Variable \(z\), welche in sämmtlichen Punkten von \(\mathfrak{A}\) endlich bleibt (\Go{de-W82-s15}{§ 15}, 6.). Ist dann \(\eta\) eine beliebige Function des durch \(\mathfrak{A}\) erzeugten Ideals in \(z\), so ist das Obereck von \(\eta\) durch \(\mathfrak{A}\) theilbar, also von der Form \(\mathfrak{A}\mathfrak{N}\), und die Classe von \(\mathfrak{A}\mathfrak{N}\) ist eine eigentliche.

2. Die Dimension der eigentlichen Classe \(AN\) zweiter Gattung ist nach \Go{de-W82-s28}{§ 28}, 3.
\[(O, AN)=n+\nu-p+1,\]
und hieraus folgt nach \Go{de-W82-s21}{§ 21}, 2.
\[(O, A)\geqq n-p+1.\]
Ist nun der Theiler \(\mathfrak{M}\) der Classe \(A\) von der Ordnung \(m\), und
\[A=\mathfrak{M}A',\]
so ist \(A'\) eine eigentliche Classe von derselben Dimension wie \(A\), und mithin (\Go{de-W82-s28}{§ 28}, 5.)
\[(O, A)=(O, A')=n-m-p+1+(A', W),\]
also
\[(A', W)\geqq m,\]
d. h. \(A'\) muss gewiss von der ersten Gattung sein, wenn \(A\) eine uneigentliche Classe ist. Ist also \(B'\) die Ergänzungsclasse von \(A'\), so ist auch
\[(O, B')\geqq m.\] \NFolio{W82}{280}Wäre aber \((O, B')>m\), so würde sich nach \Go{de-W82-s20}{§ 20}, 2. in \(B'\) ein durch \(\mathfrak{M}\) theilbares Polygon \(\mathfrak{M}\mathfrak{B}\) finden lassen und es wäre
\[\mathfrak{A}'\mathfrak{M}\mathfrak{B}=\mathfrak{A}\mathfrak{B}=\mathfrak{W},\]
also \(A\) von der ersten Gattung, gegen die Voraussetzung. Es ist also
\[(A', W)=m\]
und folglich
\[(O, A)=n-p+1,\]
worin wieder der \Name{Riemann-Roch}sche Satz für diesen Fall, genau in der Form von \Go{de-W82-s28}{§ 28}, 3. enthalten ist.

3. Enthält die Classe \(A\) nur ein einziges isolirtes Polygon, so ist \((O, A)=n-p+1=1\), mithin \(n=p\), d. h. ein isolirtes Polygon zweiter Gattung hat stets die Ordnung \(p\). Umgekehrt ist nach 2. jedes Polygon zweiter Gattung von der Ordnung \(p\) ein isolirtes.

4. Unter Beibehaltung der Bezeichnung von 2. ist \((O, B')=m\), und daher lässt sich nach dem oft angewandten Satze (\Go{de-W82-s20}{§ 20}, 2.) in \(B'\) ein durch ein beliebiges \((m-1)\)-Eck theilbares Polygon finden. Setzt man also, indem man einen beliebigen Punkt \(\mathfrak{P}\) von \(\mathfrak{M}\) absondert,
\[\mathfrak{M}=\mathfrak{P}\mathfrak{M}',\]
so ist ein Polygon \(\mathfrak{M}'\mathfrak{B}\) in \(B'\) enthalten und also
\[\mathfrak{A}'\mathfrak{M}'\mathfrak{B}=\mathfrak{W}.\]
Das Polygon \(\mathfrak{A}'\mathfrak{M}'=\mathfrak{A}''\) und seine Classe \(A''\) sind daher von der \emph{ersten Gattung}, und \(A\) hat, wenn \(P\) die Classe von \(\mathfrak{P}\) bedeutet, die Form
\[A=PA''.\]
Zugleich muss \((A'', W)=(O, B'')=1\) sein, d. h. die Ergänzungsclasse \(B''\) von \(A''\) enthält nur ein einziges isolirtes Polygon \(\mathfrak{B}''\), da sonst in \(B''\) ein durch \(\mathfrak{P}\) theilbares Polygon existiren würde, und also auch \(A\) gegen die Voraussetzung von der ersten Gattung wäre.

5. Ist umgekehrt \(A''\) eine Classe erster Gattung, für welche \((A'', W)=1\), so dass die Ergänzungsclasse \(B''\) von \(A''\) aus einem isolirten Polygon \(\mathfrak{B}''\) besteht; ist ferner \(\mathfrak{P}\) ein in \(\mathfrak{B}''\) nicht aufgehender Punkt, und seine Classe \(P\), so ist \(A=PA''\) eine uneigentliche Classe zweiter Gattung von der Ordnung \(n\), in deren Theiler \(\mathfrak{P}\) aufgeht.

Dass \(A\) von der zweiten Gattung ist, ergiebt sich zunächst aus der Annahme, dass \(\mathfrak{P}\) in \(\mathfrak{B}''\) nicht aufgeht. Die Dimension von \(A\) ist daher nach 2.
\[(O, A)=n-p+1,\] \NFolio{W82}{281}wo \(n\) die Ordnung von \(A\) bedeutet; andererseits ist die Dimension der Classe \(A''\) nach \Go{de-W82-s28}{§§ 28} und 29:
\[(O, A'')=n-p+(A'', W)=n-p+1;\]
also sind \(A\) und \(A''\) von derselben Dimension. Sämmtliche Polygone der Classe \(A''\) gehen aber durch Multiplication mit \(\mathfrak{P}\) in Polygone der Classe \(A\) über, und wegen der Gleichheit der Dimensionen wird hierdurch auch die letzte Classe vollständig erschöpft. Es enthalten daher sämmtliche Polygone der Classe \(A\) den Factor \(\mathfrak{P}\), der sonach auch im Theiler von \(A\) aufgeht.

6. In dem besonderen Fall, wo das Geschlecht \(p\) des Körpers \(\Omega\) den Werth 0 hat, kommen Polygone und Classen erster Gattung überhaupt nicht vor. Es existiren also in diesem Falle auch keine uneigentlichen Classen. Die Dimension einer jeden Classe ist um 1 grösser als ihre Ordnung. Insbesondere gehört also auch jeder Punkt \(\mathfrak{P}\) zu einer eigentlichen Classe von der Dimension 2, und daher existiren in diesem Fall in \(\Omega\) Functionen \(z\), welche von der ersten Ordnung sind. Durch eine solche lässt sich jede andere Function des Körpers \emph{rational} ausdrücken, denn die zwischen \(z\) und einer andern Variabeln des Körpers bestehende irreductible Gleichung ist in Bezug auf letztere vom ersten Grad (\Go{de-W82-s15}{§ 15}, 7.).

\Head{\SecMark{W82-s31}{§ 31. Die Differentiale zweiter und dritter Gattung}§ 31.}
\Head{Die Differentiale zweiter und dritter Gattung.}
1. Ist jetzt nach der in \Go{de-W82-s25}{§ 25} eingeführten Bezeichnung
\[d\varpi=\frac{\mathfrak{A}}{\mathfrak{B}}\]
ein beliebiges Differential in \(\Omega\), also, wenn \(a\), \(b\) die Ordnungen von \(\mathfrak{A}\) und \(\mathfrak{B}\) sind,
\[a=b+2p-2,\]
und werden \(\mathfrak{A}\), \(\mathfrak{B}\) als relativ prim vorausgesetzt, so muss, wenn \(\mathfrak{U}\), \(\mathfrak{Z}\) Untereck und Verzweigungspolygon für eine beliebige Variable \(z\) bedeuten, \(\mathfrak{U}^2\mathfrak{A}\) mit \(\mathfrak{Z}\mathfrak{B}\) äquivalent sein (\Go{de-W82-s25}{§ 25}). Bezeichnet man also mit \(U\), \(Z\), \(A\), \(B\) die Classen der Polygone \(\mathfrak{U}\), \(\mathfrak{Z}\), \(\mathfrak{A}\), \(\mathfrak{B}\), so muss
\[U^2A=ZB\]
sein. Andererseits ist aber, wenn \(W\) die Hauptclasse erster Gattung ist,
\[U^2W=Z,\] \NFolio{W82}{282}woraus sich die Relation
\[A=BW\]
ergiebt. Ist umgekehrt \(\mathfrak{A}\) ein beliebiges Polygon der Classe \(BW\), so folgt daraus die Aequivalenz von \(\mathfrak{U}^2\mathfrak{A}\) mit \(\mathfrak{Z}\mathfrak{B}\), also die Existenz eines Differentials von der Bezeichnung \(\frac{\mathfrak{A}}{\mathfrak{B}}\). Daraus ergiebt sich, dass \(\mathfrak{B}\) dann und nur dann Untereck eines Differentials \(d\varpi\) sein kann, wenn in \(BW\) ein zu \(\mathfrak{B}\) relativ primes Polygon existirt, d. h. wenn der Theiler der Classe \(BW\) relativ prim zu \(\mathfrak{B}\) ist. Die Dimension der Classe \(BW\) giebt dann zugleich die Dimension der zum Untereck \(\mathfrak{B}\) gehörigen Schaar von Differentialen \(d\varpi\) (\Go{de-W82-s25}{§ 25}). Die Sätze \Go{de-W82-s30}{§ 30}, 4., 5. ergeben daher, da \((W, W)=1\) ist, das folgende Resultat.

\emph{a}) Besteht \(\mathfrak{B}\) aus einem einzigen Punkt (ist \(b=1\)), so ist die Classe \(BW\) eine uneigentliche mit dem Theiler \(\mathfrak{B}\); \emph{also kann die Ordnung \(b\) des Unterecks eines Differentials \(d\varpi\) nicht gleich Eins sein.}

\emph{b}) Ist \(b\geqq 2\), so ist \(BW\) stets eine eigentliche Classe zweiter Gattung und daher ihre Dimension
\[b+p-1.\]
\emph{Untereck eines Differentials kann also jedes beliebige Polygon von mehr als einem Punkt sein, und es existiren unter den zu einem Untereck von der Ordnung \(b\) gehörigen Differentialen \(b+p-1\) linear unabhängige.}

2. Wir suchen jetzt unter der Voraussetzung, dass \(b\geqq 2\) ist, für die Classe \(A\) eine Basis der Art auf, dass jedes Element \(\mathfrak{A}_r\) dieser Basis ein Differential \(d\varpi_r\) von möglichst einfacher Beschaffenheit liefert, nämlich ein solches, dessen Untereck eine Potenz eines einzelnen Punktes oder das Product aus nur zwei verschiedenen Punkten ist.

Angenommen, es sei für die Classe \(BW\) eine solche Basis bereits gefunden
\[\mathfrak{A}_1,\quad \mathfrak{A}_2,\quad \mathfrak{A}_3,\quad \ldots\quad \mathfrak{A}_{b+p-1},\tag{1.}\]
so bilden wir daraus, wenn \(P\) die Classe eines beliebigen Punktes \(\mathfrak{P}\) bedeutet, eine ebensolche Basis für die Classe \(BPW\) von der Dimension \(b+p\), nämlich
\[\mathfrak{P}\mathfrak{A}_1,\quad \mathfrak{P}\mathfrak{A}_2,\quad \ldots\quad \mathfrak{P}\mathfrak{A}_{b+p-1},\quad \mathfrak{A}'.\tag{2.}\]
Die ersten \(b+p-1\) dieser Polygone gehören wirklich der Classe \(BPW\) an und sind von einander unabhängig, weil es die Polygone (1.) sind; zugleich \NFolio{W82}{283}sind die aus ihnen gebildeten Differentiale
\[d\varpi_r=\frac{\mathfrak{P}\mathfrak{A}_r}{\mathfrak{P}\mathfrak{B}}=\frac{\mathfrak{A}_r}{\mathfrak{B}}\]
mit den aus (1.) gebildeten identisch. Es kommt also nur noch auf die Bildung von \(\mathfrak{A}'\) an, wobei zwei Fälle zu unterscheiden sind.

\emph{a}) Geht \(\mathfrak{P}\) in \(\mathfrak{B}\) auf und ist \(\mathfrak{B}=\mathfrak{M}\mathfrak{P}^m\), \(\mathfrak{M}\) nicht durch \(\mathfrak{P}\) theilbar, so ist \(P^{m+1}W\) eine eigentliche Classe (weil \(m+1\geqq 2\), \Go{de-W82-s30}{§ 30}, 4.), in welcher folglich ein durch \(\mathfrak{P}\) nicht theilbares Polygon \(\mathfrak{N}\) existirt; setzt man nun \(\mathfrak{A}'=\mathfrak{M}\mathfrak{N}\), so gehört \(\mathfrak{A}'\) der Classe \(BPW\) an und ist durch \(\mathfrak{P}\) nicht theilbar, folglich auch nicht in der Schaar \((\mathfrak{P}\mathfrak{A}_1, \mathfrak{P}\mathfrak{A}_2, \ldots \mathfrak{P}\mathfrak{A}_{b+p-1})\), deren Theiler \(\mathfrak{P}\) ist, enthalten; mithin sind die Polygone (2.) unabhängig von einander, und da ihre Anzahl \(b+p\) ist, so bilden sie eine Basis der Classe \(BPW\). Das aus \(\mathfrak{A}'\) gebildete Differential
\[d\varpi'=\frac{\mathfrak{A}'}{\mathfrak{P}\mathfrak{B}}=\frac{\mathfrak{N}}{\mathfrak{P}^{m+1}}\]
hat die geforderte Form, da sein Untereck eine Potenz eines einzelnen Punktes ist.

\emph{b}) Geht \(\mathfrak{P}\) nicht in \(\mathfrak{B}\) auf, so wähle man ein für allemal einen in \(\mathfrak{B}\) aufgehenden Punkt \(\mathfrak{P}_1\) und setze \(\mathfrak{B}=\mathfrak{M}\mathfrak{P}_1\) (gleichgültig ob \(\mathfrak{M}\) durch \(\mathfrak{P}_1\) theilbar ist oder nicht). Man wähle sodann in der eigentlichen Classe \(PP_1W\) ein durch \(\mathfrak{P}\) und \(\mathfrak{P}_1\) nicht theilbares Polygon \(\mathfrak{N}\), so gehört \(\mathfrak{A}'=\mathfrak{M}\mathfrak{N}\) wieder in die Classe \(PBW\), und da \(\mathfrak{A}'\) nicht durch \(\mathfrak{P}\) theilbar ist, so folgt wie oben, dass die Polygone (2.) eine Basis von \(BPW\) bilden. Zugleich ist
\[d\varpi'=\frac{\mathfrak{A}'}{\mathfrak{P}\mathfrak{B}}=\frac{\mathfrak{N}}{\mathfrak{P}\mathfrak{P}_1},\]
also von der verlangten Form.

Es bleibt noch übrig, den Anfang dieser Operation zu beschreiben. Ist \(b=0\), also \(\mathfrak{B}=\mathfrak{O}\), so ist
\[BW=W=(\mathfrak{W}_1, \mathfrak{W}_2, \ldots \mathfrak{W}_p)\]
(die Hauptclasse erster Gattung).

Ist \(b=2\), so wähle man aus der eigentlichen Classe \(BW\) ein Polygon \(\mathfrak{N}\), welches relativ prim zu \(\mathfrak{B}\) ist; dann ist
\[BW=(\mathfrak{B}\mathfrak{W}_1, \mathfrak{B}\mathfrak{W}_2, \ldots \mathfrak{B}\mathfrak{W}_p, \mathfrak{N}).\]
Geht man von dieser Basis aus, um in der oben beschriebenen Weise eine Basis (1.) zu bestimmen, die dem beliebig gegebenen Polygon
\[\mathfrak{B}=\mathfrak{P}_1^{m_1}\mathfrak{P}_2^{m_2}\mathfrak{P}_3^{m_3}\ldots\] \NFolio{W82}{284}entspricht, und bestimmt die beiden Polygone \(\mathfrak{A}_r'\), \(\mathfrak{B}_r'\) aus der Bedingung
\[d\varpi_r=\frac{\mathfrak{A}_r}{\mathfrak{B}}=\frac{\mathfrak{A}_r'}{\mathfrak{B}_r'},\]
so dass sie keinen gemeinschaftlichen Theiler haben, so sind die Polygone \(\mathfrak{B}_r'\), die als Unterecke der Differentiale \(d\varpi_r\) auftreten, folgende:

\emph{a}) \(p\)-mal tritt der Nenner \(\mathfrak{O}\) auf, und die zugehörigen Differentiale \(d\varpi_r\) sind die \emph{Differentiale erster Gattung}.

\emph{b}) Je einmal treten die Unterecke \(\mathfrak{P}_1^2\), \(\mathfrak{P}_1^3\), \(\ldots\) \(\mathfrak{P}_1^{m_1}\) (wenn \(m_1\geqq 2\)), \(\mathfrak{P}_2^2\), \(\mathfrak{P}_2^3\), \(\ldots\) \(\mathfrak{P}_2^{m_2}\); \(\mathfrak{P}_3^2\), \(\mathfrak{P}_3^3\), \(\ldots\) \(\mathfrak{P}_3^{m_3}\), \(\ldots\) auf.

Die zu den Unterecken \(\mathfrak{P}^r\) gehörigen Differentiale \(d\varpi_r\) werden, wenn eine genauere Unterscheidung nöthig ist, mit \(dt_{(\mathfrak{P}^{r-1})}\) bezeichnet und heissen \emph{Differentiale zweiter Gattung}.

\emph{c}) Endlich treten die Producte \(\mathfrak{P}_1\mathfrak{P}_2\), \(\mathfrak{P}_1\mathfrak{P}_3\), \(\ldots\) (bei festgehaltenem \(\mathfrak{P}_1\)) je einmal auf. Die zugehörigen Differentiale \(d\varpi_r\) werden mit \(d\pi_{(\mathfrak{P}_1, \mathfrak{P}_r)}\) bezeichnet und heissen \emph{Differentiale dritter Gattung}.

Jedes Differential \(d\varpi\), dessen Untereck \(\mathfrak{B}\) ist, kann in der Form dargestellt werden
\[d\varpi=\sum^{r}c_rd\varpi_r\tag{3.}\]
mit constanten Coefficienten \(c_r\), welche die \emph{Normalform} des Differentials \(d\varpi\) genannt wird. Hat man jedes der einzelnen Differentiale \(d\varpi_r\) auf eine bestimmte Art gewählt, so lässt sich die Normalform auch \emph{nur auf eine einzige Weise} herstellen, was unmittelbar aus der linearen Unabhängigkeit der Differentiale \(d\varpi_r\) folgt.

\Head{\SecMark{W82-s32}{§ 32. Die Residuen}§ 32.}
\Head{Die Residuen.}
1. Ist \(d\varpi\) ein beliebiges Differential in \(\Omega\) und \(\mathfrak{P}\) ein Punkt, der \(m\)-mal im Untereck \(\mathfrak{B}\) desselben vorkommt \((m\geqq 0)\), so wähle man eine Variable \(z\) so, dass sie in \(\mathfrak{P}\) \(\infty^1\) wird. Es lässt sich dann (nach \Go{de-W82-s15}{§ 15}, 4.), und zwar nur auf eine Weise, setzen
\[\frac{d\varpi}{dz}=a_{m-2}z^{m-2}+a_{m-3}z^{m-3}+\cdots+a_1z+a_0+a_{-1}z^{-1}+\eta z^{-2},\tag{1.}\]
worin die \(a\) Constanten, \(\eta\) eine Function in \(\Omega\), die in \(\mathfrak{P}\) endlich ist. Der Coefficient \(-a_{-1}\) von \(-z^{-1}\) in diesem Ausdruck heisst das \emph{Residuum des Differentials \(d\varpi\) in Bezug auf den Punkt \(\mathfrak{P}\)}. Aus dieser Definition ergeben sich die folgenden Sätze:

\NFolio{W82}{285}2. Das Residuum in Bezug auf einen Punkt \(\mathfrak{P}\) kann nur dann von Null verschieden sein, wenn \(m>0\), d. h. wenn der Punkt \(\mathfrak{P}\) im Untereck von \(d\varpi\) wirklich vorkommt, und ist daher für die Differentiale erster Gattung immer gleich 0.

3. Das Residuum einer Summe von Differentialen ist gleich der Summe der Residuen der einzelnen Differentiale.

4. Das Residuum eines \emph{eigentlichen} Differentials ist stets gleich 0. Ist nämlich \(\sigma\) eine Function in \(\Omega\), und wenn die \(b\) Constanten, \(\sigma'\) eine in \(\mathfrak{P}\) endliche Function bedeuten,
\[\sigma=b_mz^m+b_{m-1}z^{m-1}+\cdots+b_1z+\sigma',\]
so ergiebt sich durch Differentiation dieses Ausdruckes nach \(z\), da \(\frac{d\sigma'}{dz}\) in \(\mathfrak{P}\) unendlich klein von mindestens zweiter Ordnung ist (\Go{de-W82-s23}{§ 23}, 10\Sic{d152}.), dass in dem Ausdruck für \(\frac{d\sigma}{dz}\) ein Glied mit \(z^{-1}\) gar nicht vorkommt, womit die Behauptung erwiesen ist.

5. Das Residuum eines Differentials \(d\varpi\) ist unabhängig von der Wahl der Veränderlichen \(z\). Ist nämlich \(z_1\) eine zweite Veränderliche von derselben Beschaffenheit wie \(z\), also, wenn \(a\) constant, \(\zeta\) in \(\mathfrak{P}\) endlich ist:
\[z=az_1+\zeta,\tag{2.}\]
so ergiebt sich, wenn zur Abkürzung
\[\alpha=\frac{a_{m-2}z^{m-1}}{m-1}+\frac{a_{m-3}z^{m-2}}{m-2}+\cdots+a_0z\]
gesetzt wird:
\[\frac{d\varpi}{dz_1}=\frac{d\varpi}{dz}\frac{dz}{dz_1}=\frac{d\alpha}{dz_1}+a_{-1}z^{-1}\frac{dz}{dz_1}-\eta\frac{dz^{-1}}{dz_1}.\]
Nun ist, wenn \(\zeta'\), \(\zeta''\) in \(\mathfrak{P}\) endliche Functionen sind, wie sich nach \Go{de-W82-s23}{§ 23} und \Go{de-W82-s15}{§ 15}, 4. leicht ergiebt:
\[z^{-1}\frac{dz}{dz_1}=z_1^{-1}+z_1^{-2}\zeta',\quad \frac{dz^{-1}}{dz_1}=z_1^{-2}\zeta'',\]
und daraus folgt nach 3., 4. die Richtigkeit der aufgestellten Behauptung\Fn{Man kann bei der Definition des Residuums auch eine Veränderliche \(r\) zu Grunde legen, die in \(\mathfrak{P}\) unendlich \emph{klein} in der ersten Ordnung ist. Ist dann \[\frac{d\varpi}{dr}=a_mr^{-m}+\cdots+a_1r^{-1}+\eta\] und \(\eta\) in \(\mathfrak{P}\) endlich, so ist \(a_1\) das Residuum von \(d\varpi\) in Bezug auf \(\mathfrak{P}\).}.

6. \emph{Die Summe der Residuen eines jeden Differentials \(d\varpi\) in Bezug auf alle Punkte \(\mathfrak{P}\) ist stets gleich Null.}

\NFolio{W82}{286}Beim Beweise dieses wichtigen Satzes können wir uns auf die Betrachtung der Residuen beschränken, welche zu den sämmtlichen im Untereck \(\mathfrak{B}\) von \(d\varpi\) aufgehenden von einander verschiedenen Punkten gehören; wir fügen jedoch zu diesen noch so viele von einander verschiedene willkürliche Punkte mit verschwindenden Residuen hinzu, bis wir ein aus lauter einfachen Punkten bestehendes einer eigentlichen Classe angehöriges Polygon \(\mathfrak{P}_1\mathfrak{P}_2\ldots\mathfrak{P}_n\) erhalten. Dann wählen wir eine Variable \(z\) von der Ordnung \(n\), deren Untereck eben dies Polygon ist, welche also in jedem der Punkte \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\ldots\) \(\mathfrak{P}_n\) und nur in diesen \(\infty^1\) wird. Unter diesen finden sich dann sämmtliche von einander verschiedene in \(\mathfrak{B}\) aufgehende Punkte. Es ergiebt sich unter dieser Voraussetzung für \(\iota=1, 2, \ldots n\)
\[\frac{d\varpi}{dz}=a_{m-2}^{(\iota)}z^{m-2}+a_{m-3}^{(\iota)}z^{m-3}+\cdots+a_0^{(\iota)}+a_{-1}^{(\iota)}z^{-1}+\eta^{(\iota)}z^{-2},\tag{3.}\]
wo \(\eta^{(\iota)}\) eine in \(\mathfrak{P}_\iota\) endliche Function bedeutet. Lassen wir für die Constanten \(a^{(\iota)}\) auch den Werth 0 zu, so kann der Exponent \(m\) unabhängig von \(\iota\) angenommen werden (\(m\) ist dann, wenn nicht alle \(a_{m-2}^{(\iota)}\) verschwinden, der Exponent der höchsten Potenz eines einzelnen Punktes, welche in \(\mathfrak{B}\) vorkommt). Der zu beweisende Satz besteht dann darin, dass \(\sum^{\iota}a_{-1}^{(\iota)}=0\) ist. Um ihn zu beweisen, bilden wir die Spur der Function \(\frac{d\varpi}{dz}\) für die Variable \(z\) (\Go{de-W82-s2}{§ 2}) und bedienen uns dabei einer Erweiterung des Verfahrens \Go{de-W82-s16}{§ 16}, 4. Wir wählen ein Functionensystem \(\varrho_1\), \(\varrho_2\), \(\ldots\) \(\varrho_n\) in \(\Omega\) folgendermassen: Es sei
\[\begin{array}{lccccccl}\varrho_1=0^m\text{ in }\mathfrak{P}_2, \mathfrak{P}_3, \ldots \mathfrak{P}_n,&\text{endlich}&\text{und}&\text{von}&\text{Null}&\text{verschieden}&\text{in}&\mathfrak{P}_1,\\ \varrho_2=0^m\text{ in }\mathfrak{P}_1, \mathfrak{P}_3, \ldots \mathfrak{P}_n,&\text{„}&\text{„}&\text{„}&\text{„}&\text{„}&\text{„}&\mathfrak{P}_2,\\ \hdotsfor{8}\\ \varrho_n=0^m\text{ in }\mathfrak{P}_1, \mathfrak{P}_2, \ldots \mathfrak{P}_{n-1},&\text{„}&\text{„}&\text{„}&\text{„}&\text{„}&\text{„}&\mathfrak{P}_n.\end{array}\]
Sind nun \(x_1\), \(x_2\), \(\ldots\) \(x_n\) rationale Functionen von \(z\), und ist
\[\eta=x_1\varrho_1+x_2\varrho_2+\cdots+x_n\varrho_n\]
eine Function in \(\Omega\), welche für \(z=\infty\), d. h. in \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\ldots\) \(\mathfrak{P}_n\) endlich ist, so müssen \(x_1\), \(x_2\), \(\ldots\) \(x_n\) ebenfalls für \(z=\infty\) endlich sein. Sind nämlich die \(x_1\), \(x_2\), \(\ldots\) \(x_n\) für \(z=\infty\) \emph{nicht} alle endlich, so existirt ein positiver Exponent \(r\) von der Beschaffenheit, dass die Producte \(x_1z^{-r}\), \(x_2z^{-r}\), \(\ldots\) \(x_nz^{-r}\) für \(z=\infty\) alle endlich sind, und mindestens eines von ihnen, etwa \(x_1z^{-r}\) von Null verschieden; dann enthält aber die Gleichung
\[\eta z^{-r}=x_1z^{-r}\varrho_1+\cdots+x_nz^{-r}\varrho_n\]
den Widerspruch, dass im Punkte \(\mathfrak{P}_1\) die linke Seite und alle Glieder der rechten Seite mit Ausnahme des ersten verschwinden.

\NFolio{W82}{287}Hieraus ergiebt sich zugleich, wenn man \(\eta=0\) setzt, dass die Functionen \(\varrho_1\), \(\varrho_2\), \(\ldots\) \(\varrho_n\) eine Basis von \(\Omega\) bilden. Setzt man daher, indem man mit \(x_{\iota,\iota'}\) rationale Functionen von \(z\) bezeichnet,
\[\frac{d\varpi}{dz}\varrho_\iota=x_{\iota,1}\varrho_1+x_{\iota,2}\varrho_2+\cdots+x_{\iota,n}\varrho_n,\quad (\iota=1, 2, \ldots n)\tag{4.}\]
so ist (\Go{de-W82-s2}{§ 2})
\[S\left(\frac{d\varpi}{dz}\right)=x_{1,1}+x_{2,2}+\cdots+x_{n,n}.\tag{5.}\]
Nun ist, wie aus (3.) hervorgeht, \(z^{-m+2}\frac{d\varpi}{dz}\varrho_\iota\) für \(z=\infty\) endlich und daraus ergiebt sich nach der soeben bewiesenen Eigenschaft der Functionen \(\varrho\), dass auch
\[z^{-m+2}x_{\iota,\iota'}\]
für \(z=\infty\) endlich sind. Nun sind z. B. in dem Punkt \(\mathfrak{P}_2\) die Functionen \(\varrho_1\), \(\varrho_3\), \(\ldots\) \(\varrho_n\) unendlich klein in der \(m^{\text{ten}}\) Ordnung, während \(\varrho_2\) dort endlich und von Null verschieden ist. Daher werden in \(\mathfrak{P}_2\) die Functionen
\[z\frac{d\varpi}{dz}\varrho_1,\quad zx_{1,1}\varrho_1,\quad zx_{1,3}\varrho_3,\quad \ldots\quad zx_{1,n}\varrho_n\]
alle verschwinden, und es muss mithin auch \(zx_{1,2}\) für \(z=\infty\) verschwinden. Das Gleiche folgt für \(zx_{1,3}\), \(\ldots\) \(zx_{1,n}\) und allgemein für \(zx_{\iota,\iota'}\), sobald \(\iota\), \(\iota'\) von einander verschieden sind. Daher wird \(z^2x_{\iota,\iota'}\) für \(z=\infty\) endlich sein.

Setzt man nun, indem man \(x_\iota\) eine neue rationale Function bedeuten lässt,
\[x_{\iota,\iota}=a_{m-2}^{(\iota)}z^{m-2}+a_{m-3}^{(\iota)}z^{m-3}+\cdots+a_{-1}^{(\iota)}z^{-1}+x_\iota z^{-2},\tag{6.}\]
so folgt aus (3.)
\[x_{\iota,\iota}-\frac{d\varpi}{dz}=z^{-2}(x_\iota-\eta^{(\iota)}),\]
und aus (4.)
\[(\eta^{(\iota)}-x_\iota)\varrho_\iota=z^2x_{\iota,1}\varrho_1+\cdots+z^2x_{\iota,\iota-1}\varrho_{\iota-1}+z^2x_{\iota,\iota+1}\varrho_{\iota+1}+\cdots+z^2x_{\iota,n}\varrho_n.\]
Da nun in \(\mathfrak{P}_\iota\) \(\eta^{(\iota)}\) endlich und \(\varrho_\iota\) von Null verschieden, ferner alle Glieder der rechten Seite Null sind, so folgt, dass auch \(x_\iota\) im Punkte \(\mathfrak{P}_\iota\), und mithin, da es rational ist, für \(z=\infty\) endlich ist. Aus (5.) und (6.) ergiebt sich dann
\[S\left(\frac{d\varpi}{dz}\right)=\sum^{\iota}a_{m-2}^{(\iota)}z^{m-2}+\sum^{\iota}a_{m-3}^{(\iota)}z^{m-3}+\cdots+\sum^{\iota}a_{-1}^{(\iota)}z^{-1}+\sum^{\iota}x_\iota z^{-2}.\tag{7.}\]
Nun ist aber andererseits, wenn wieder \(\mathfrak{U}\) das Untereck, \(\mathfrak{Z}\) das Verzweigungspolygon von \(z\) ist:
\[\frac{d\varpi}{dz}=\frac{\mathfrak{U}^2\mathfrak{A}}{\mathfrak{Z}\mathfrak{B}},\] \NFolio{W82}{288}und \(\mathfrak{B}\) enthält keinen Punkt, der nicht auch in \(\mathfrak{U}\) enthalten ist. Daraus ergiebt sich wie in \Go{de-W82-s26}{§ 26}, dass \(\frac{d\varpi}{dz}\), als Function von \(z\) aufgefasst, eine Function des zu \(\mathfrak{o}\) complementären Moduls \(\mathfrak{e}\) ist, und mithin ist
\[S\left(\frac{d\varpi}{dz}\right)\]
eine \emph{ganze} rationale Function von \(z\) (\Go{de-W82-s11}{§ 11}, 4.). Beachtet man dies, so folgt aus (7.) \(\sum^{\iota}x_\iota=0\) und ferner der zu beweisende Satz
\[\sum^{(\iota)}a_{-1}^{(\iota)}=0.\]

Wir können diesem Satze auch den folgenden Ausdruck geben: Das Residuum eines Differentials zweiter Gattung \(dt_{(\mathfrak{P}^r)}\) in Bezug auf den Punkt \(\mathfrak{P}\) ist Null.

Die Residuen eines Integrals\Sic{d169} dritter Gattung \(d\pi_{(\mathfrak{P}_1, \mathfrak{P}_2)}\) in Bezug auf \(\mathfrak{P}_1\), \(\mathfrak{P}_2\) sind einander gleich und entgegengesetzt, und sicher von Null verschieden, da sonst \(d\pi\) ein Differential erster Gattung sein würde.

Aus diesen Bemerkungen ergiebt sich noch mittelst 4., dass ein eigentliches Differential \(d\sigma\), in der Normalform dargestellt, kein Differential dritter Gattung enthalten kann. Es verdient ferner erwähnt zu werden, dass die Residuen des \emph{logarithmischen} Differentials \(\frac{d\sigma}{\sigma}\) ganze Zahlen, nämlich die Ordnungszahlen der Function \(\sigma\) sind (zufolge \Go{de-W82-s23}{§ 23}).

\Head{\SecMark{W82-s33}{§ 33. Relationen zwischen Differentialen erster und zweiter Gattung}§ 33.}
\Head{Relationen zwischen Differentialen erster und zweiter Gattung.}
1. Es sei \(\sigma\) eine Function in \(\Omega\) mit dem Untereck
\[\mathfrak{B}'=\mathfrak{P}_1^{m_1-1}\mathfrak{P}_2^{m_2-1}\ldots\quad (m_1, m_2, \ldots\geqq 2)\]
und dem Verzweigungspolygon (\Go{de-W82-s16}{§ 16})
\[\mathfrak{S}=\mathfrak{S}'\mathfrak{P}_1^{m_1-2}\mathfrak{P}_2^{m_2-2}\ldots,\]
worin \(\mathfrak{S}'\) durch die als verschieden vorausgesetzten Punkte \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\ldots\) nicht theilbar ist. Demnach ist in der symbolischen Bezeichnung von \Go{de-W82-s25}{§ 25} das eigentliche Differential
\[d\sigma=\frac{\mathfrak{S}}{\mathfrak{B}'^2}=\frac{\mathfrak{S}'}{\mathfrak{P}_1^{m_1}\mathfrak{P}_2^{m_2}\ldots},\]
woraus zunächst hervorgeht, \emph{dass ein eigentliches Differential niemals von der ersten Gattung sein kann.}

\NFolio{W82}{289}2. Das eigentliche Differential \(d\sigma\), welches in seiner Darstellung durch die Normalform nur Differentiale erster und zweiter Gattung enthalten kann, gehört zu der Schaar derjenigen Differentiale, deren Untereck
\[\mathfrak{B}=\mathfrak{P}_1^{m_1}\mathfrak{P}_2^{m_2}\cdots=\mathfrak{B}'\mathfrak{P}_1\mathfrak{P}_2\ldots\]
ist. Umgekehrt wird man also auch in einer solchen Schaar, vorausgesetzt dass \(m_1\), \(m_2\), \(\ldots\geqq 2\) sind, und dass \(\mathfrak{B}'\) zu einer \emph{eigentlichen Polygonclasse} gehört, stets mindestens ein eigentliches Differential \(d\sigma\) finden. Denn dazu ist nach 1. nur erforderlich, dass in \(\Omega\) eine Function \(\sigma\) mit dem Untereck \(\mathfrak{B}'\) existirt.

3. Hieraus ergiebt sich nun der folgende wichtige Satz. \emph{Alle Differentiale zweiter Gattung lassen sich linear mit constanten Coefficienten darstellen durch \(p\) besondere passend gewählte Differentiale zweiter Gattung, durch Differentiale erster Gattung und durch eigentliche Differentiale.}

Um dies einzusehen, wähle man ein beliebiges Polygon zweiter Gattung \(\mathfrak{A}\) von der Ordnung \(p\). Ist nun \(\mathfrak{P}\) ein beliebiger Punkt, \(r\) ein positiver Exponent, so ist das Polygon \(\mathfrak{A}\mathfrak{P}^r\) gleichfalls von der zweiten Gattung, und folglich kann der Theiler \(\mathfrak{M}\) der zugehörigen Classe nicht durch \(\mathfrak{P}\) theilbar sein, weil sonst \(\mathfrak{A}\mathfrak{P}^{r-1}\), also auch \(\mathfrak{A}\) ein Polygon erster Gattung wäre (\Go{de-W82-s30}{§ 30}, 4.). Setzt man daher
\[\mathfrak{A}\mathfrak{P}^r=\mathfrak{M}\mathfrak{B}',\]
so wird \(\mathfrak{P}\) nicht in \(\mathfrak{M}\) aufgehen, und folglich enthält \(\mathfrak{B}'\) den Factor \(\mathfrak{P}\) genau \(r\)-mal öfter als \(\mathfrak{A}\). Zugleich gehört \(\mathfrak{B}'\) in eine eigentliche Classe. Ist nun
\[\mathfrak{B}'=\mathfrak{P}^{m+r}\mathfrak{P}'^{m'}\mathfrak{P}''^{m''}\ldots,\]
so gehen die Punktpotenzen \(\mathfrak{P}^m\), \(\mathfrak{P}'^{m'}\), \(\mathfrak{P}''^{m''}\), \(\ldots\) alle in \(\mathfrak{A}\) auf. Setzen wir also
\[\mathfrak{B}=\mathfrak{P}^{m+r+1}\mathfrak{P}'^{m'+1}\mathfrak{P}''^{m''+1}\cdots=\mathfrak{B}'\mathfrak{P}\mathfrak{P}'\mathfrak{P}''\ldots,\]
so existirt nach 2. in der zu dem Untereck \(\mathfrak{B}\) gehörigen Differentialschaar gewiss ein eigentliches Differential \(d\sigma\). Die Darstellung desselben durch die Normalform enthält sicher das Differential
\[dt_{(\mathfrak{P}^{m+r})}\tag{1.}\]
und ausserdem alle oder einige der Differentiale
\[\left\{\begin{array}{llll}dt_{(\mathfrak{P})},&dt_{(\mathfrak{P}^2)},&\ldots&dt_{(\mathfrak{P}^m)}\cdots dt_{(\mathfrak{P}^{m+r-1})},\\ dt_{(\mathfrak{P}')},&dt_{(\mathfrak{P}'^2)},&\ldots&dt_{(\mathfrak{P}'^{m'})},\\ dt_{(\mathfrak{P}'')},&dt_{(\mathfrak{P}''^2)},&\ldots&dt_{(\mathfrak{P}''^{m''})}\\ \hdotsfor{4}\end{array}\right.\tag{2.}\] \NFolio{W82}{290}nebst Differentialen erster Gattung. Es lässt sich also das Differential (1.) linear und mit constanten Coefficienten durch (2.), durch Differentiale erster Gattung und durch \(d\sigma\) ausdrücken.

Ist daher das \(p\)-Eck zweiter Gattung
\[\mathfrak{A}=\mathfrak{P}_1^{m_1}\mathfrak{P}_2^{m_2}\ldots\]
so erkennt man durch wiederholte Anwendung des hier beschriebenen Verfahrens, dass alle Differentiale zweiter Gattung in der Weise, wie unser Satz es ausspricht, darstellbar sind durch die \(p\) Differentiale
\[\left\{\begin{array}{l}dt_{(\mathfrak{P}_1)}\cdots dt_{(\mathfrak{P}_1^{m_1})},\\ dt_{(\mathfrak{P}_2)}\cdots dt_{(\mathfrak{P}_2^{m_2})},\\ \hdotsfor{1}\end{array}\right.\tag{3.}\]

Braunschweig und Königsberg i. Pr., im October 1880.

\selectlanguage{german}\frenchspacing
\UnitStart{D82}{1}{1882b. Discriminanten endlicher Körper}{1}
\Source{\emph{Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen} 29 (1882), pp.~1–56}
\NFolio{D82}{1}\ChapTitle{Über die Discriminanten endlicher Körper.}
\Center{Von \emph{R. \Name{Dedekind}.}}
\Center{Vorgelegt in der Sitzung der Königl. Ges. d. Wiss. am 5. August 1882.}
Unter den charakteristischen Zahlen oder Invarianten, von denen die Eigenschaften eines endlichen Zahlkörpers \(\Omega\) abhängen, ist nächst dem \Sp{Grade} vor Allem die \Sp{Grundzahl} oder \Sp{Discriminante} \(\Delta(\Omega)\) zu nennen\Fn{Hinsichtlich der von mir benutzten Kunstausdrücke muss ich auf meine anderen Schriften verweisen, namentlich auf das Supplement XI in der dritten Auflage der \Sp{Vorlesungen über Zahlentheorie von Dirichlet}, die ich im Folgenden mit Z. citiren werde.}, und es ist von grosser Wichtigkeit für die Zahlentheorie und Algebra, die Bildung dieser ganzen rationalen Zahl auf allgemeine Gesetze zurückzuführen. In den \Sp{Göttingischen gelehrten Anzeigen} vom 20. September 1871 (S. 1490) habe ich zuerst einen hierauf bezüglichen Satz ohne Beweis mitgetheilt, durch welchen die in der Grundzahl aufgehenden Primzahlen bestimmt werden; so einfach und naheliegend dieser Satz ist, so war es mir doch erst nach vielen vergeblichen Anstrengungen im Juli 1871 gelungen, ihn streng und allgemein zu beweisen; es treten nämlich hierbei dieselben eigenthümlichen Umstände als hemmende Schwierigkeiten auf, die ich schon damals erwähnt habe, und die später in der Abhandlung\Fn{Bd. 23 dieser Abhandlungen, 1878. Dieselbe soll mit G. citirt werden.} \Sp{Über den Zusammenhang zwischen der Theorie der Ideale und der Theorie der höheren Congruenzen} eingehend dargestellt sind. In der gegenwärtigen Abhandlung, welche als eine Fortsetzung der eben genannten anzusehen ist, werden zunächst zwei verschiedene Beweise für den \NFolio{D82}{2}oben erwähnten Satz gegeben, in \Go{de-D82-s3}{§ 3} ein unvollständiger, in den \Go{de-D82-s4}{§§ 4}--6 ein vollständiger, welcher im Wesentlichen mit dem im Juli 1871 gefundenen übereinstimmt. Der übrige und zwar grössere Theil der Abhandlung ist aber einer genaueren Untersuchung der Grundzahl gewidmet und führt zu einem allgemeinen Gesetze, von welchem die Constitution dieser Zahl beherrscht wird; das Resultat, zu welchem man gelangt, besteht darin, dass die Grundzahl, absolut genommen, immer die Norm eines Ideals ist, welches ich das \Sp{Grundideal} des Körpers \(\Omega\) nenne, und dessen Zusammensetzung aus Primidealen, abgesehen von gewissen singulären Fällen, vollständig bestimmt wird; und hieraus folgt ohne Weiteres ein dritter Beweis des oben erwähnten Satzes.

Dieser Satz gestattet, was ich schon am Schlusse der früheren Abhandlung ausgesprochen habe, noch eine wesentliche Erweiterung, und ich füge hinzu, dass dasselbe auch von allen übrigen in der vorliegenden Abhandlung gewonnenen Resultaten gilt. Zu dieser wichtigen Verallgemeinerung gelangt man, wenn man den Körper der rationalen Zahlen, soweit er als solcher in unserer Untersuchung auftritt, überall durch einen beliebigen in \(\Omega\) als Divisor enthaltenen Körper ersetzt; die Modificationen, welche unsere Resultate hierdurch erleiden, bestehen im Wesentlichen nur darin, dass neben den gewöhnlichen Normen, Discriminanten, Spuren auch partielle oder relative, auf diesen Körper bezügliche Normen u. s. w. einzuführen, und gewisse rationale Zahlen durch Ideale dieses Körpers zu ersetzen sind. Da aber diese Erweiterung mancherlei Vorbereitungen und einen beträchtlichen Raum erfordert, so muss ihre Darstellung einer besonderen Abhandlung vorbehalten bleiben.

\Head{\SecMark{D82-s1}{§ 1}§ 1.}
Ist \(\Omega\) ein endlicher Körper \(n\)ten Grades (Z. §§. 162--164), so geht derselbe durch \(n\) Permutationen \(\varphi^{(1)}\), \(\varphi^{(2)} \ldots \varphi^{(n)}\) in \(n\) conjugirte Körper \(\Omega^{(1)}\), \(\Omega^{(2)} \ldots \Omega^{(n)}\) über, und wir wollen, wenn \(\theta\) irgend eine Zahl in \(\Omega\) bedeutet, mit \(\theta^{(1)}\), \(\theta^{(2)} \ldots \theta^{(n)}\) die conjugirten Zahlen bezeichnen, \NFolio{D82}{3}welche durch diese Permutationen aus \(\theta\) erzeugt werden. Führt man eine Variable \(t\) ein, so entspricht jeder Zahl \(\theta\) eine zugehörige ganze Function
\[\begin{aligned} F(t) &= (t-\theta^{(1)})(t-\theta^{(2)}) \ldots (t-\theta^{(n)}) \\ &= t^n + a_1 t^{n-1} + a_2 t^{n-2} + \ldots + a_{n-1} t + a_n, \end{aligned} \tag{1}\]
deren Coëfficienten rationale Zahlen \(1\), \(a_1\), \(a_2 \ldots a_n\) sind. Diese Function erhält man auch auf folgende Weise. Bilden die \(n\) Zahlen \(\omega_1\), \(\omega_2 \ldots \omega_n\) eine beliebige Basis des Körpers \(\Omega\), so kann man
\[\begin{array}{l} \theta\omega_1 = e_{1,1}\omega_1 + e_{2,1}\omega_2 + \ldots + e_{n,1}\omega_n \\ \theta\omega_2 = e_{1,2}\omega_1 + e_{2,2}\omega_2 + \ldots + e_{n,2}\omega_n \\ \hdotsfor{1} \\ \theta\omega_n = e_{1,n}\omega_1 + e_{2,n}\omega_2 + \ldots + e_{n,n}\omega_n \end{array} \tag{2}\]
setzen, wo die Coefficienten \(e_{r,s}\) rationale Zahlen bedeuten, und es ist
\[(-1)^n F(t) = \begin{vmatrix} e_{1,1}-t, & e_{2,1} & \ldots & e_{n,1} \\ e_{1,2}, & e_{2,2}-t & \ldots & e_{n,2} \\ \hdotsfor{4} \\ e_{1,n}, & e_{2,n} & \ldots & e_{n,n}-t \end{vmatrix}. \tag{3}\]
Die mit \(N(\theta)\) zu bezeichnende Norm der Zahl \(\theta\) ist das Product aus allen mit \(\theta\) conjugirten Zahlen, also
\[N(\theta) = \theta^{(1)}\theta^{(2)} \ldots \theta^{(n)} = (-1)^n a_n = \begin{vmatrix} e_{1,1} & \ldots & e_{n,1} \\ \hdotsfor{3} \\ e_{1,n} & \ldots & e_{n,n} \end{vmatrix}. \tag{4}\]
Die der Zahl \(\theta\) entsprechende Function \(F(t)\) kann daher auch dadurch definirt werden, dass für jeden \Sp{rationalen} Werth von \(t\)
\[F(t) = N(t-\theta) \tag{5}\]
ist.

\NFolio{D82}{4}Da die Function \(F(t)\), also auch ihre Derivirte \(F'(t)\) durch die Zahl \(\theta\) vollständig bestimmt ist, so gilt dasselbe von der Zahl \(F'(\theta)\), welche wir zur Abkürzung mit \(\theta^*\) bezeichnen wollen, weil sie häufig auftreten wird; bedeutet \(\varphi^{(1)}\) die identische Permutation des Körpers \(\Omega\) (d. h. diejenige, durch welche jede Zahl \(\theta\) in sich selbst übergeht), so ist hiernach
\[\begin{aligned} \theta^* = F'(\theta) &= (\theta-\theta^{(2)})(\theta-\theta^{(3)}) \ldots (\theta-\theta^{(n)}) \\ &= n\theta^{n-1} + (n-1)a_1\theta^{n-2} + \ldots + a_{n-1}; \end{aligned} \tag{6}\]
bekanntlich ist die Function \(F(t)\) stets und nur dann irreductibel, wenn diese Zahl \(\theta^*\) nicht verschwindet.

Die Discriminante \(\Delta(\alpha_1, \alpha_2 \ldots \alpha_n)\) eines beliebigen Systems von \(n\) Zahlen \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\), welche dem Körper \(\Omega\) angehören, ist das Quadrat der aus den conjugirten Zahlen \(\alpha_r^{(s)}\) gebildeten Determinante, also
\[\Delta(\alpha_1, \alpha_2 \ldots \alpha_n) = \begin{vmatrix} \alpha_1^{(1)}, & \alpha_2^{(1)} & \ldots & \alpha_n^{(1)} \\ \alpha_1^{(2)}, & \alpha_2^{(2)} & \ldots & \alpha_n^{(2)} \\ \hdotsfor{4} \\ \alpha_1^{(n)}, & \alpha_2^{(n)} & \ldots & \alpha_n^{(n)} \end{vmatrix}^2; \tag{7}\]
sie ist stets und nur dann von Null verschieden, wenn \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) eine Basis des Körpers \(\Omega\) bilden. Ist
\[\begin{array}{l} \alpha_1 = a_{1,1}\omega_1 + a_{2,1}\omega_2 + \ldots + a_{n,1}\omega_n \\ \alpha_2 = a_{1,2}\omega_1 + a_{2,2}\omega_2 + \ldots + a_{n,2}\omega_n \\ \hdotsfor{1} \\ \alpha_n = a_{1,n}\omega_1 + a_{2,n}\omega_2 + \ldots + a_{n,n}\omega_n \end{array} \tag{8}\]
wo die Coefficienten \(\alpha_{r,s}\)\Sic{d016}, rationale Zahlen bedeuten, so ist
\[\Delta(\alpha_1, \alpha_2 \ldots \alpha_n) = \left(\sum\pm a_{1,1}a_{2,2} \ldots a_{n,n}\right)^2 \Delta(\omega_1, \omega_2 \ldots \omega_n). \tag{9}\]
Die oben definirten Zahlen \(\theta^*\) stehen in naher Beziehung zum Begriff der Discriminante, denn es ist bekanntlich
\NFolio{D82}{5}\[\Delta(1, \theta, \theta^2 \ldots \theta^{n-1}) = (-1)^{\frac{n(n-1)}{2}} N(\theta^*). \tag{10}\]

Unter der \Sp{Spur} der Zahl \(\theta\) verstehen wir die \Sp{Summe} aller mit ihr conjugirten Zahlen; wir bezeichnen diese offenbar rationale Zahl mit \(S(\theta)\); dann ist
\[\begin{aligned} S(\theta) &= \theta^{(1)} + \theta^{(2)} + \ldots + \theta^{(n)} = -a_1 \\ &= e_{1,1} + e_{2,2} + \ldots + e_{n,n}, \end{aligned} \tag{11}\]
wo \(a_1\) und die Grössen \(e_{r,s}\), dieselbe Bedeutung haben, wie in (1) und (2). Ueber den Gebrauch dieses Zeichens ist Folgendes zu merken. Da jede rationale Zahl durch alle Permutationen in sich selbst übergeht, so ist
\[S(0) = 0, \quad S(1) = n; \tag{12}\]
da ferner \((\alpha\pm\beta)^{(r)} = \alpha^{(r)}\pm\beta^{(r)}\), und \((\alpha\beta)^{(r)} = \alpha^{(r)}\beta^{(r)}\) ist, so folgt
\[S(\alpha\pm\beta) = S(\alpha)\pm S(\beta), \tag{13}\]
und wenn \(c\) rational ist,
\[S(c\alpha) = cS(\alpha). \tag{14}\]
Ferner folgt aus
\[S(\alpha\beta) = \alpha^{(1)}\beta^{(1)} + \alpha^{(2)}\beta^{(2)} + \ldots + \alpha^{(n)}\beta^{(n)}\]
nach dem Satze über die Multiplication der Determinanten
\[\sum\pm\alpha_1^{(1)}\alpha_2^{(2)} \ldots \alpha_n^{(n)} . \sum\pm\beta_1^{(1)}\beta_2^{(2)} \ldots \beta_n^{(n)} = \begin{vmatrix} S(\alpha_1\beta_1) & \ldots & S(\alpha_1\beta_n) \\ \hdotsfor{3} \\ S(\alpha_n\beta_1) & \ldots & S(\alpha_n\beta_n) \end{vmatrix}, \tag{15}\]
mithin
\[\Delta(\alpha_1, \alpha_2 \ldots \alpha_n) = \begin{vmatrix} S(\alpha_1\alpha_1), & S(\alpha_1\alpha_2) & \ldots & S(\alpha_1\alpha_n) \\ S(\alpha_2\alpha_1), & S(\alpha_2\alpha_2) & \ldots & S(\alpha_2\alpha_n) \\ \hdotsfor{4} \\ S(\alpha_n\alpha_1), & S(\alpha_n\alpha_2) & \ldots & S(\alpha_n\alpha_n) \end{vmatrix}. \tag{16}\]

\NFolio{D82}{6}Hat eine Zahl \(\alpha\) die Eigenschaft, dass für \Sp{jede} in \(\Omega\) enthaltene Zahl \(\omega\) die Spur \(S(\alpha\omega)\) verschwindet, so ist gewiss \(\alpha = 0\), weil sonst für \(\omega = \alpha^{-1}\) sich ein Widerspruch mit (12) ergeben würde; und hieraus folgt mit Rücksicht auf (13) allgemeiner, dass, wenn für \Sp{jede} Zahl \(\omega\) die Gleichung
\[S(\alpha\omega) = S(\beta\omega) \tag{17}\]
gilt, nothwendig
\[\alpha = \beta \tag{18}\]
ist.

\Head{\SecMark{D82-s2}{§ 2}§ 2.}
Der Inbegriff \(\mathfrak{o}\) aller in \(\Omega\) enthaltenen \Sp{ganzen} Zahlen (Z. §. 166) ist ein endlicher Modul
\[\mathfrak{o} = [\omega_1, \omega_2 \ldots \omega_n], \tag{1}\]
d. h. es giebt \(n\) ganze Zahlen \(\omega_1\), \(\omega_2 \ldots \omega_n\) von der Beschaffenheit, dass jede ganze Zahl \(\omega\) in der Form
\[\omega = h_1\omega_1 + h_2\omega_2 + \ldots + h_n\omega_n \tag{2}\]
darstellbar ist, wo die Coefficienten \(h_1\), \(h_2 \ldots h_n\) \Sp{ganze} rationale Zahlen bedeuten. Dieses System \(\omega_1\), \(\omega_2 \ldots \omega_n\) heisst eine Basis von \(\mathfrak{o}\), und seine Discriminante
\[D = \Delta(\omega_1, \omega_2 \ldots \omega_n), \tag{3}\]
welche eine von Null verschiedene ganze rationale Zahl ist, heisst die Grundzahl oder Discriminante des Körpers \(\Omega\).

Sind \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) ganze Zahlen, so sind die in den Gleichungen (8) und (9) des vorigen Paragraphen auftretenden rationalen Coefficienten \(a_{r,s}\), ganze Zahlen; folglich ist die Discriminante \(\Delta(\alpha_1, \alpha_2 \ldots \alpha_n)\) theilbar durch \(D\) (und nur dann \(= D\), wenn diese Zahlen ebenfalls eine Basis von \(\mathfrak{o}\) bilden). Ist \(\theta\) eine ganze Zahl, so kann man dies auf das System \(1\), \(\theta\), \(\theta^2 \ldots \theta^{n-1}\) anwenden und erhält
\[\Delta(1, \theta, \theta^2 \ldots \theta^{n-1}) = Dk^2 = \pm N(\theta^*) \tag{4}\] \NFolio{D82}{7}wo \(k\) eine ganze rationale Zahl ist, die wir, wie früher (G. \Go{de-A78-s1}{§ 1}), den \Sp{Index} der Zahl \(\theta\) nennen wollen.

Ist \(\omega\) eine beliebige ganze Zahl, so gilt dasselbe von den mit ihr conjugirten Zahlen, mithin ist die Spur \(S(\omega)\) eine \Sp{ganze} rationale Zahl; und wenn \(\omega\) durch die ganze \Sp{rationale} Zahl \(c\) theilbar ist, so ist \(S(\omega)\) ebenfalls durch \(c\) theilbar, weil \(\omega = c\alpha\), also \(S(\omega) = cS(\alpha)\), und \(S(\alpha)\) ganz ist.

Mit \(p\) bezeichnen wir im Folgenden immer eine (positive) \Sp{rationale Primzahl}; dann folgt aus einer bekannten Eigenschaft der zum Exponenten \(p\) gehörenden Binomial-Coefficienten, dass, wenn \(\mu\), \(\nu\) irgend zwei ganze algebraische Zahlen bedeuten, immer
\[(\mu + \nu)^p = \mu^p + \nu^p + p\varrho \tag{5}\]
ist, wo \(\varrho\) ebenfalls eine ganze Zahl ist. Hieraus folgt, wenn \(\omega\) irgend eine Zahl in \(\mathfrak{o}\) bedeutet, zunächst
\[S(\omega)^p = (\omega^{(1)} + \omega^{(2)} + \ldots + \omega^{(n)})^p \equiv S(\omega^p) \Mod{p};\]
da aber \(S(\omega)\) eine ganze \Sp{rationale} Zahl, mithin nach dem Satze von Fermat
\[S(\omega)^p \equiv S(\omega) \Mod{p}\]
ist, so ergiebt sich
\[S(\omega) \equiv S(\omega^p) \Mod{p}, \tag{6}\]
und allgemeiner, wenn man \(\omega\) immer durch \(\omega^p\) ersetzt,
\[S(\omega) \equiv S(\omega^{p^m}) \Mod{p}. \tag{7}\]
Sind \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) beliebige Zahlen in \(\mathfrak{o}\), so folgt hieraus mit Rücksicht auf die Gleichung (16) des vorigen Paragraphen der Satz
\[\Delta(\alpha_1^p, \alpha_2^p \ldots \alpha_n^p) \equiv \Delta(\alpha_1, \alpha_2 \ldots \alpha_n) \Mod{p}. \tag{8}\]

Ebenso ergiebt sich aus (7) unmittelbar der folgende (nicht umzukehrende) Satz: wenn \(\omega\) durch alle in \(p\) aufgehenden Primideale theilbar ist, so ist
\[S(\omega) \equiv 0 \Mod{p}; \tag{9}\] \NFolio{D82}{8}denn wenn man den Exponenten \(m\) hinreichend gross wählt, so wird die Zahl \(\omega^{p^m}\) durch \(p\) theilbar.

\Head{\SecMark{D82-s3}{§ 3}§ 3.}
Wir wenden uns nun zum Beweise des in der Einleitung erwähnten Satzes:

\Sp{Die rationale Primzahl} \(p\) \Sp{geht stets und nur dann in der Grundzahl} \(D\) \Sp{des Körpers} \(\Omega\) \Sp{auf, wenn} \(p\) \Sp{in diesem Körper durch das Quadrat eines Primideals theilbar ist.}

Am Schlusse der früheren Abhandlung (G. \Go{de-A78-s5}{§ 5}) ist bemerkt, dass dieser Beweis, falls es in \(\mathfrak{o}\) eine Zahl \(\theta\) giebt, deren Index \(k\) \Sp{nicht theilbar durch} \(p\) ist, leicht aus den dort gewonnenen Resultaten abgeleitet werden kann. Dies soll zunächst geschehen.

In der That, wenn es eine solche Zahl \(\theta\) giebt, so ist damals gezeigt (G. \Go{de-A78-s2}{§ 2}), dass die Zerlegung des Ideals \(\mathfrak{o}p\) in Primfactoren auf die Zerlegung der zugehörigen Function \(F(t)\) in Primfunctionen nach dem Modul \(p\) zurückkommt. Ist nämlich
\[F(t) \equiv P(t)^e P_1(t)^{e_1} \ldots \Mod{p},\]
wo \(P(t)\), \(P_1(t) \ldots\) wesentlich verschiedene Primfunctionen bedeuten, so entsprechen denselben ebenso viele verschiedene Primideale \(\mathfrak{p}\), \(\mathfrak{p}_1 \ldots\), und gleichzeitig gilt die Zerlegung
\[\mathfrak{o}p = \mathfrak{p}^e \mathfrak{p}_1^{e_1} \ldots;\]
ist ferner \(\psi(t)\) eine beliebige ganze Function von \(t\) mit ganzen rationalen Coefficienten, so ist die ganze Zahl \(\psi(\theta)\) stets und nur dann durch das Primideal \(\mathfrak{p}\) theilbar, wenn \(\psi(t)\) nach dem Modul \(p\) durch die entsprechende Primfunction \(P(t)\) theilbar ist. Verbinden wir hiermit den allgemeinen Satz\Fn{In meiner Abhandlung über die \Sp{Theorie der höheren Congruenzen} (Borchardt's Journal, Bd. 54, S. 7), die ich im Folgenden wieder mit C. citiren werde, ist zwar nur der erste Theil bewiesen, dass \(F'(t)\) gewiss durch \(P(t)\) theilbar ist, wenn \(P(t)^2\) in \(F(t)\) aufgeht; bedenkt man aber, dass die Derivirte \(P'(t)\) niemals \(\equiv 0\Mod{p}\) ist (weil sonst die Primfunction \(P(t)\) der \(p^{\text{ten}}\) Potenz einer Function congruent wäre), und dass folglich \(P'(t)\) auch nicht durch \(P(t)\) theilbar sein kann (weil der Grad von \(P'(t)\) kleiner als der von \(P(t)\) ist), so ergiebt sich auch der andere Theil des obigen Satzes.}, dass eine Function \(F(t)\) und ihre Derivirte \(F'(t)\) stets \NFolio{D82}{9}und nur dann durch eine und dieselbe Primfunction \(P(t)\) nach \(p\) theilbar sind, wenn \(F(t)\) durch das Quadrat von \(P(t)\) theilbar ist, so ergiebt sich Folgendes.

Wenn \(p\) durch das Quadrat eines Primideals theilbar ist, so muss einer der Exponenten \(e\), \(e_1 \ldots\), z. B. \(e > 1\) sein; dann ist \(F'(t)\) durch \(P(t)\), folglich die Zahl \(\theta^*\) durch \(\mathfrak{p}\) theilbar; mithin geht die Norm von \(\mathfrak{p}\), welche immer durch \(p\) theilbar, nämlich eine Potenz von \(p\) ist, in der Norm von \(\theta^*\) auf (Z. §. 169, 5.); hieraus folgt mit Rücksicht auf die Gleichung (4) in \Go{de-D82-s2}{§. 2}., dass \(Dk^2\) durch \(p\) theilbar ist, und da \(p\) nicht in \(k\) aufgeht, so muss die Grundzahl \(D\) durch \(p\) theilbar sein.

Wenn aber \(p\) durch kein Primideal-Quadrat theilbar ist, so sind die Exponenten \(e\), \(e_1 \ldots\) sämmtlich \(= 1\); dann ist \(F'(t)\) durch keine der Primfunctionen \(P(t)\), \(P_1(t) \ldots\) theilbar, und folglich ist die Zahl \(\theta^*\) auch durch keines der Primideale \(\mathfrak{p}\), \(\mathfrak{p}_1 \ldots\) theilbar; mithin ist \(\theta^*\) relative Primzahl zu \(p\), und hieraus folgt (Z. §. 174, 8.), dass ihre Norm \(\pm Dk^2\), und also auch deren Theiler \(D\) nicht durch \(p\) theilbar ist.

Hiermit ist der obige Satz vollständig bewiesen, aber nur unter Voraussetzung der Existenz einer Zahl \(\theta\), deren Index \(k\) nicht durch \(p\) theilbar ist; da nun in der früheren Abhandlung (G. \Go{de-A78-s5}{§. 5}.) gezeigt ist, dass es Körper \(\Omega\) giebt, bei denen diese Voraussetzung nicht für alle Primzahlen \(p\) zutrifft, so bedarf es eines anderen Beweises, um die Wahrheit des Satzes für alle Fälle ausser Zweifel zu setzen.

\Head{\SecMark{D82-s4}{§ 4}§. 4.}
Der zu beweisende Satz zerfällt in zwei Theile, von denen der eine in folgender Form ausgesprochen werden kann:

\Sp{Ist} \(p\) \Sp{durch das Quadrat eines Primideals theilbar, so geht} \(p\) \Sp{in der Grundzahl} \(D\) \Sp{auf.}

\NFolio{D82}{10}Dies ist sehr leicht zu beweisen. Denn wenn \(\mathfrak{o}p = \mathfrak{a}\mathfrak{p}^2\) ist, wo \(\mathfrak{p}\) ein Primideal (oder auch irgend ein von \(\mathfrak{o}\) verschiedenes Ideal) bedeutet, so ist \(\mathfrak{a}\mathfrak{p}\) nicht theilbar durch \(\mathfrak{o}p\), und es giebt folglich in \(\mathfrak{a}\mathfrak{p}\) eine durch \(p\) nicht theilbare Zahl \(\omega\); da ferner \((\mathfrak{a}\mathfrak{p})^2 = \mathfrak{a}p\), also durch \(\mathfrak{o}p\) theilbar ist, so geht \(p\) in \(\omega^2\), also auch in \(\omega^p\) auf. Setzt man nun wieder
\[\mathfrak{o} = [\omega_1, \omega_2 \ldots \omega_n],\]
also
\[D = \Delta(\omega_1, \omega_2 \ldots \omega_n),\]
so ist
\[\omega = \sum h_\iota\omega_\iota,\]
wo die ganzen rationalen Coordinaten \(h_1\), \(h_2 \ldots h_n\) nicht alle durch \(p\) theilbar sind, weil sonst auch \(\omega\) durch \(p\) theilbar wäre, was nicht der Fall ist. Erhebt man zur \(p^{\text{ten}}\) Potenz, so folgt aus dem Satze (5) in \Go{de-D82-s2}{§. 2}. mit Rücksicht auf den Satz von \Name{Fermat}
\[\omega^p \equiv \sum (h_\iota\omega_\iota)^p \equiv \sum h_\iota\omega_\iota^p \Mod{p},\]
und da \(\omega^p\) durch \(p\) theilbar ist, so ist auch
\[\sum h_\iota\omega_\iota^p \equiv 0 \Mod{p}.\]
Da aber die Zahlen \(h_\iota\), wie oben bemerkt, nicht alle durch \(p\) theilbar sind, so folgt aus einem früher bewiesenen Satze (Z. §. 166. (1)), dass die Discriminante
\[\Delta(\omega_1^p, \omega_2^p \ldots \omega_n^p)\]
durch \(p\) (sogar durch \(p^2\)) theilbar ist\Fn{Dies gilt offenbar auch dann, wenn die Potenzen \(\omega_1^p\), \(\omega_2^p \ldots \omega_n^p\) keine Basis des Körpers \(\Omega\) bilden, weil in diesem Falle ihre Discriminante verschwindet, also durch \(p\) theilbar ist.}, und hieraus ergiebt sich nach dem Satze (8) in \Go{de-D82-s2}{§. 2}., dass \(p\) auch in \(D\) aufgeht, w. z. b. w.

\Head{\SecMark{D82-s5}{§ 5}§. 5.}
Bei weitem schwieriger ist der zweite Theil des Satzes, die Umkehrung des ersten Theils, zu beweisen, und wir müssen zunächst einige \NFolio{D82}{11}Hülfssätze entwickeln, die aber auch für verwandte Untersuchungen von Nutzen sind.

1. Satz: Ist die aus lauter ganzen rationalen Zahlen \(c_{r,s}\) gebildete Determinante \(n^{\text{ten}}\) Grades
\[C = \begin{vmatrix} c_{1,1}, & c_{2,1} & \ldots & c_{n,1} \\ c_{1,2}, & c_{2,2} & \ldots & c_{n,2} \\ \hdotsfor{4} \\ c_{1,n}, & c_{2,n} & \ldots & c_{n,n} \end{vmatrix}\]
theilbar durch die Primzahl \(p\), so kann man \(n\) ganze rationale Zahlen \(x_1\), \(x_2 \ldots x_n\), die nicht alle durch \(p\) theilbar sind, so wählen, dass die \(n\) Congruenzen
\[\begin{array}{l} c_{1,1}x_1 + c_{1,2}x_2 + \ldots + c_{1,n}x_n \equiv 0 \\ c_{2,1}x_1 + c_{2,2}x_2 + \ldots + c_{2,n}x_n \equiv 0 \\ \hdotsfor{1} \\ c_{n,1}x_1 + c_{n,2}x_2 + \ldots + c_{n,n}x_n \equiv 0 \end{array} \Mod{p}\]
erfüllt werden\Fn{Von demselben Satze ist auch schon in der früheren Abhandlung (G. \Go{de-A78-s1}{§. 1}.) Gebrauch gemacht; der Vollständigkeit wegen soll jetzt der Beweis nachgeholt werden.}.

Dies leuchtet von selbst ein, wenn alle Coefficienten \(c_{r,s}\) durch \(p\) theilbar sind. Im entgegengesetzten Falle wird es eine Unterdeterminante \(C'\) von \Sp{höchstem} Grade \(m < n\) geben, welche \Sp{nicht} durch \(p\) theilbar ist, und wir dürfen annehmen, es sei
\[C' = \begin{vmatrix} c_{1,1}, & c_{1,2} & \ldots & c_{1,m} \\ c_{2,1}, & c_{2,2} & \ldots & c_{2,m} \\ \hdotsfor{4} \\ c_{m,1}, & c_{m,2} & \ldots & c_{m,m} \end{vmatrix};\]
dann genügt man allen vorstehenden Congruenzen z. B. dadurch, dass man
\[x_{m+2} = 0, \quad x_{m+3} = 0 \ldots x_n = 0,\]
und für \(x_1\), \(x_2 \ldots x_m\), \(x_{m+1}\) resp. die Coefficienten setzt, mit welchen die unbestimmten Grössen \(u_1\), \(u_2 \ldots u_m\), \(u_{m+1}\) in der Determinante
\NFolio{D82}{12}\[\begin{vmatrix} c_{1,1}, & c_{1,2} & \ldots & c_{1,m}, & c_{1,m+1} \\ c_{2,1}, & c_{2,2} & \ldots & c_{2,m}, & c_{2,m+1} \\ \hdotsfor{5} \\ c_{m,1}, & c_{m,2} & \ldots & c_{m,m}, & c_{m,m+1} \\ u_1, & u_2 & \ldots & u_m, & u_{m+1} \end{vmatrix}\]
multiplicirt sind; denn diese Determinante
\[u_1x_1 + u_2x_2 + \ldots u_mx_m + u_{m+1}x_{m+1}\text{\Sic{d017}}\]
wird zufolge unserer Annahme immer eine durch \(p\) theilbare Zahl, sobald
\[u_1 = c_{r,1}, \quad u_2 = c_{r,2} \ldots u_m = c_{r,m}, \quad u_{m+1} = c_{r,m+1}\]
gesetzt wird. Und da \(x_{m+1} = C'\), also nicht durch \(p\) theilbar ist, so ist der Satz bewiesen\Fn{Ersetzt man die oben benutzten Elemente \(c_{r,m+1}\) successive durch \(c_{r,m+2}\), \(c_{r,m+3} \ldots c_{r,n}\), so erhält man im Ganzen \(n-m\) particuläre Lösungen der gegebenen Congruenzen, aus welchen ihre allgemeinste Lösung leicht abzuleiten ist.}.

2. Sind \(\alpha_1\), \(\alpha_2 \ldots \alpha_r\) bestimmte Zahlen in \(\mathfrak{o}\), während \(x_1\), \(x_2 \ldots x_r\) willkürliche ganze rationale Zahlen bedeuten, so bilden die Zahlen
\[\alpha = x_1\alpha_1 + x_2\alpha_2 + \ldots + x_r\alpha_r\]
einen durch \(\mathfrak{o}\) theilbaren endlichen Modul \(\mathfrak{a} = [\alpha_1, \alpha_2 \ldots \alpha_r]\), und die Anzahl \((\mathfrak{a}, \mathfrak{o}p)\) der in \(\mathfrak{a}\) enthaltenen, nach \(p\) incongruenten Zahlen ist offenbar \Sp{höchstens} \(= p^r\); sie wird stets und nur dann \Sp{genau} \(= p^r\) sein, wenn die Zahlen \(\alpha_1\), \(\alpha_2 \ldots \alpha_r\) die Eigenschaft haben, dass die Congruenz \(\alpha \equiv 0\Mod{p}\) nur durch \(x_1 \equiv 0\), \(x_2 \equiv 0 \ldots x_r \equiv 0\Mod{p}\) befriedigt werden kann; in diesem Fall wollen wir sagen, dass die Zahlen \(\alpha_1\), \(\alpha_2 \ldots \alpha_r\) ein \Sp{nach} \(p\) \Sp{irreductibeles System} bilden, und es leuchtet ein, dass \(r \leqq n\) ist, weil \((\mathfrak{o}, \mathfrak{o}p) = p^n\) ist. Bilden die Zahlen \(\alpha_1\), \(\alpha_2 \ldots \alpha_r\) aber ein nach \(p\) \Sp{reductibeles} System, giebt es also ganze rationale Zahlen \(a_1\), \(a_2 \ldots a_r\), welche die Congruenz
\[a_1\alpha_1 + a_2\alpha_2 + \ldots + a_r\alpha_r \equiv 0 \Mod{p}\]
befriedigen, und von denen wenigstens eine, z. B. \(a_r\), \Sp{nicht} durch \(p\) \NFolio{D82}{13}theilbar ist, so kann man, weil \(p\) eine \Sp{Primzahl} ist, eine ganze rationale Zahl \(a'\) so bestimmen, dass \(a'a_r \equiv 1\Mod{p}\) wird; multiplicirt man die obige Congruenz mit \(a'\), so folgt, dass
\[\alpha_r \equiv b_1\alpha_1 + b_2\alpha_2 + \ldots + b_{r-1}\alpha_{r-1} \Mod{p}\]
ist, wo \(b_1\), \(b_2 \ldots b_{r-1}\) ganze rationale Zahlen bedeuten, und hieraus ergiebt sich, dass jede Zahl \(\alpha\) des Moduls \(\mathfrak{a}\) mit einer Zahl \(\alpha'\) des Moduls \(\mathfrak{a}' = [\alpha_1, \alpha_2 \ldots \alpha_{r-1}]\) nach \(p\) congruent ist; da ferner \(\mathfrak{a}'\) theilbar durch \(\mathfrak{a}\), d. h. da jede Zahl \(\alpha'\) auch in \(\mathfrak{a}\) enthalten ist, so folgt \((\mathfrak{a}, \mathfrak{o}p) = (\mathfrak{a}', \mathfrak{o}p)\), und diese Anzahl ist höchstens \(= p^{r-1}\). Ist das System \(\alpha_1\), \(\alpha_2 \ldots \alpha_{r-1}\) ebenfalls reductibel nach \(p\), so kann man in derselben Weise fortfahren, bis man zu einem nach \(p\) irreductibelen System gelangt; besteht dasselbe aus \(m\) Zahlen, so ist
\[(\mathfrak{a}, \mathfrak{o}p) = p^m;\]
die Zahl \(m\) ist dadurch charakterisirt, dass es \(m\) Zahlen \(\alpha_1'\), \(\alpha_2' \ldots \alpha_m'\) in \(\mathfrak{a}\) giebt, welche ein nach \(p\) irreductibeles System bilden, während jedes aus \((m+1)\) Zahlen des Moduls \(\mathfrak{a}\) gebildete System reductibel nach \(p\) ist; ist \(\alpha\) eine beliebige Zahl in \(\mathfrak{a}\), so giebt es immer \(m\) ganze rationale Zahlen \(y_1\), \(y_2 \ldots y_m\), welche die Congruenz
\[\alpha \equiv y_1\alpha_1' + y_2\alpha_2' + \ldots + y_m\alpha_m' \Mod{p}\]
befriedigen und in Bezug auf den Modul \(p\) vollständig bestimmt sind. (Wenn \(\mathfrak{a}\) durch \(\mathfrak{o}p\) theilbar ist, so ist \(m = 0\) zu setzen).

3. Bilden die Zahlen \(\omega_1\), \(\omega_2 \ldots \omega_n\) eine Basis von \(\mathfrak{o}\), und betrachtet man ein System von \(n\) ganzen Zahlen
\[\begin{array}{l} \alpha_1 = c_{1,1}\omega_1 + c_{2,1}\omega_2 + \ldots + c_{n,1}\omega_n \\ \alpha_2 = c_{1,2}\omega_1 + c_{2,2}\omega_2 + \ldots + c_{n,2}\omega_n \\ \hdotsfor{1} \\ \alpha_n = c_{1,n}\omega_1 + c_{2,n}\omega_2 + \ldots + c_{n,n}\omega_n \end{array}\]
so geht aus dem obigen Satze 1. hervor, dass dasselbe stets und nur dann nach \(p\) irreductibel ist, wenn die aus den Coordinaten \(c_{r,s}\) gebildete Determinante \(C\) \Sp{nicht} durch \(p\) theilbar ist. Unter dieser Voraussetzung giebt es daher, wenn \(\omega\) eine gegebene ganze Zahl ist, immer \NFolio{D82}{14}\(n\) ganze rationale, nach dem Modul \(p\) vollständig bestimmte Zahlen \(x_1\), \(x_2 \ldots x_n\), welche die Congruenz
\[\omega \equiv x_1\alpha_1 + x_2\alpha_2 + \ldots + x_n\alpha_n \Mod{p}\]
befriedigen. Man kann daher auch
\[\begin{array}{l} \omega\alpha_1 \equiv x_{1,1}\alpha_1 + x_{2,1}\alpha_2 + \ldots + x_{n,1}\alpha_n \\ \omega\alpha_2 \equiv x_{1,2}\alpha_1 + x_{2,2}\alpha_2 + \ldots + x_{n,2}\alpha_n \\ \hdotsfor{1} \\ \omega\alpha_n \equiv x_{1,n}\alpha_1 + x_{2,n}\alpha_2 + \ldots + x_{n,n}\alpha_n \end{array} \Mod{p}\]
setzen, wo die ganzen rationalen Zahlen \(x_{r,s}\) nach dem Modul \(p\) bestimmt sind, und wir wollen den \Sp{Satz}\Fn{Offenbar gelten ähnliche Sätze für \(N(\omega)\) und alle übrigen Coefficienten der zu \(\omega\) zugehörigen Function \(n^{\text{ten}}\) Grades (\Go{de-D82-s1}{§. 1}).} beweisen, dass
\[S(\omega) \equiv x_{1,1} + x_{2,2} + \ldots + x_{n,n} \Mod{p}\]
ist.

In der That, da jede der Zahlen \(\omega_1\), \(\omega_2 \ldots \omega_n\) und folglich jede ganze Zahl durch Multiplication mit \(C\) in eine Zahl des Moduls \([\alpha_1, \alpha_2 \ldots \alpha_n]\) verwandelt wird, so kann man
\[\begin{array}{l} C\omega\alpha_1 = y_{1,1}\alpha_1 + y_{2,1}\alpha_2 + \ldots + y_{n,1}\alpha_n \\ C\omega\alpha_2 = y_{1,2}\alpha_1 + y_{2,2}\alpha_2 + \ldots + y_{n,2}\alpha_n \\ \hdotsfor{1} \\ C\omega\alpha_n = y_{1,n}\alpha_1 + y_{2,n}\alpha_2 + \ldots + y_{n,n}\alpha_n \end{array}\]
setzen, wo die Coefficienten \(y_{r,s}\) ganze rationale Zahlen bedeuten, welche offenbar mit den obigen Coefficienten \(x_{r,s}\) durch die Congruenzen
\[y_{r,s} \equiv Cx_{r,s} \Mod{p}\]
zusammenhängen; da andererseits (zufolge \Go{de-D82-s1}{§. 1}. (11) und (14))
\[S(C\omega) = CS(\omega) = y_{1,1} + y_{2,2} + \ldots + y_{n,n},\]
und \(C\) nicht durch \(p\) theilbar ist, so ergiebt sich die Richtigkeit der zu beweisenden Congruenz.

4. Wir zerlegen nun das Ideal \(\mathfrak{o}p\) auf irgend eine Weise in ein \NFolio{D82}{15}Product von zwei Idealen \(\mathfrak{p}\), \(\mathfrak{q}\), und bezeichnen deren Grade\Fn{Unter dem \Sp{Grade} eines beliebigen Ideals \(\mathfrak{a}\) wird die \Sp{Anzahl} der (gleichen oder ungleichen) rationalen Primzahlen verstanden, deren Product \(= N(\mathfrak{a})\) ist (vergl. Z. \Go{de-V79-s171}{§. 171}, 10.).} resp. mit \(r\), \(s\); dann ist
\[\mathfrak{o}p = \mathfrak{p}\mathfrak{q}; \quad N(\mathfrak{o}p) = p^n = N(\mathfrak{p})N(\mathfrak{q}) = p^r p^s,\]
also \(r + s = n\). Da ferner (Z. \Go{de-V79-s173}{§. 173}, 7.)
\[(\mathfrak{q}, \mathfrak{o}p) = N(\mathfrak{p}) = p^r\]
ist, so giebt es (zufolge 2.) in dem endlichen Modul \(\mathfrak{q}\) ein System von \(r\) Zahlen
\[\varrho_0, \quad \varrho_1 \ldots \varrho_{r-1},\]
welches irreductibel nach \(p\) ist, und jede durch \(\mathfrak{q}\) theilbare (d. h. in \(\mathfrak{q}\) enthaltene) Zahl ist
\[\equiv h_0\varrho_0 + h_1\varrho_1 + \ldots + h_{r-1}\varrho_{r-1} \Mod{p},\]
wo \(h_0\), \(h_1 \ldots h_{r-1}\) ganze rationale Zahlen bedeuten. Ebenso giebt es in \(\mathfrak{p}\) ein nach \(p\) irreductibeles System von \(s\) Zahlen
\[\sigma_0, \quad \sigma_1 \ldots \sigma_{s-1},\]
und jede durch \(\mathfrak{p}\) theilbare Zahl ist
\[\equiv k_0\sigma_0 + k_1\sigma_1 + \ldots + k_{s-1}\sigma_{s-1} \Mod{p},\]
wo \(k_0\), \(k_1 \ldots k_{s-1}\) ebenfalls ganze rationale Zahlen bedeuten.

Wir nehmen nun ferner an, dass \(\mathfrak{p}\), \(\mathfrak{q}\) \Sp{relative Primideale} sind, dass also \(\mathfrak{o}\) ihr grösster gemeinschaftlicher Theiler ist; dann lässt sich leicht zeigen, dass die \(n\) Zahlen
\[\varrho_0, \quad \varrho_1 \ldots \varrho_{r-1}, \quad \sigma_0, \quad \sigma_1 \ldots \sigma_{s-1}\]
ebenfalls ein nach \(p\) irreductibeles System bilden; da nämlich \Sp{jede} in \(\mathfrak{o}\) enthaltene Zahl \(\omega\) eine Summe von zwei Zahlen ist, deren eine in \(\mathfrak{q}\), und deren andere in \(\mathfrak{p}\) enthalten ist (Z. §. 165 oder \Go{de-V79-s171}{§. 171}), so ist auch
\[\omega \equiv h_0\varrho_0 + \ldots + h_{r-1}\varrho_{r-1} + k_0\sigma_0 + \ldots + k_{s-1}\sigma_{s-1} \Mod{p},\]
und hieraus ergiebt sich unsere Behauptung (zufolge 2.), weil \NFolio{D82}{16}\((\mathfrak{o}, \mathfrak{o}p) = p^n = p^{r+s}\) ist. Dasselbe geht aber unmittelbar auch daraus hervor, dass die rechte Seite \(\omega'\) der vorstehenden Congruenz nur dann durch \(p\) theilbar wird, wenn alle \(n\) Coefficienten \(h\), \(k \equiv 0\Mod{p}\) sind; ist nämlich \(\omega'\) durch \(p\) theilbar, so ist auch \(\omega' \equiv 0\Mod{\mathfrak{p}}\), mithin
\[h_0\varrho_0 + \ldots + h_{r-1}\varrho_{r-1} \equiv 0 \Mod{\mathfrak{p}},\]
weil die Zahlen \(\sigma_0\), \(\sigma_1 \ldots \sigma_{s-1}\) in \(\mathfrak{p}\) enthalten sind; da nun die linke Seite dieser Congruenz auch in \(\mathfrak{q}\) enthalten ist, so ist sie, weil \(\mathfrak{p}\), \(\mathfrak{q}\) relative Primideale sind, auch durch \(\mathfrak{p}\mathfrak{q}\), also durch \(p\) theilbar, und folglich müssen die \(r\) Coefficienten \(h\) durch \(p\) theilbar sein, weil \(\varrho_0\), \(\varrho_1 \ldots \varrho_{r-1}\) ein nach \(p\) irreductibeles System bilden; und auf dieselbe Weise ergiebt sich, dass auch die \(s\) Coefficienten \(k\) durch \(p\) theilbar sein müssen, was zu zeigen war.

Nachdem dieser Punct festgestellt ist, wollen wir den in 3. bewiesenen Satz über die Spur \(S(\omega)\) auf unser System \(\varrho_0\), \(\varrho_1 \ldots \varrho_{r-1}\), \(\sigma_0\), \(\sigma_1 \ldots \sigma_{s-1}\) und auf den Fall anwenden, dass \(\omega\) eine beliebige \Sp{durch} \(\mathfrak{q}\) \Sp{theilbare} Zahl \(\mu\) ist. Da \(\mathfrak{q}\) ein Ideal ist, so sind auch die \(r\) Producte \(\mu\varrho_0\), \(\mu\varrho_1 \ldots \mu\varrho_{r-1}\) durch \(\mathfrak{q}\) theilbar, und folglich wird
\[\begin{array}{l} \mu\varrho_0 \equiv h_{0,0}\varrho_0 + h_{1,0}\varrho_1 + \ldots + h_{r-1,0}\varrho_{r-1} \\ \mu\varrho_1 \equiv h_{0,1}\varrho_0 + h_{1,1}\varrho_1 + \ldots + h_{r-1,1}\varrho_{r-1} \\ \hdotsfor{1} \\ \mu\varrho_{r-1} \equiv h_{0,r-1}\varrho_0 + h_{1,r-1}\varrho_1 + \ldots + h_{r-1,r-1}\varrho_{r-1} \end{array} \Mod{p}.\]
Da ferner die übrigen \(s\) Producte \(\mu\sigma_0\), \(\mu\sigma_1 \ldots \mu\sigma_{s-1}\) durch \(\mathfrak{q}\mathfrak{p}\), also durch \(p\) theilbar sind, so werden in ihrer Darstellung durch die Zahlen \(\varrho\), \(\sigma\) alle Coefficienten \(h\), \(k \equiv 0\Mod{p}\), und hieraus folgt nach dem in 3. bewiesenen Satze
\[S(\mu) \equiv h_{0,0} + h_{1,1} + \ldots + h_{r-1,r-1} \Mod{p}.\]

5. Wir nehmen jetzt, indem wir die bisherigen Voraussetzungen und Bezeichnungen beibehalten, ferner an, dass \(\mathfrak{p}\) ein \Sp{Primideal} ist; unsere frühere Annahme, dass \(\mathfrak{p}\) und \(\mathfrak{q}\) relative Primideale sind, kommt also darauf hinaus, dass \(p\) \Sp{nicht} durch \(\mathfrak{p}^2\) theilbar ist. Dann gilt der \Sp{Satz}, dass die Determinante
\NFolio{D82}{17}\[R = \begin{vmatrix} S(\varrho_0\varrho_0), & S(\varrho_0\varrho_1) & \ldots & S(\varrho_0\varrho_{r-1}) \\ S(\varrho_1\varrho_0), & S(\varrho_1\varrho_1) & \ldots & S(\varrho_1\varrho_{r-1}) \\ \hdotsfor{4} \\ S(\varrho_{r-1}\varrho_0), & S(\varrho_{r-1}\varrho_1) & \ldots & S(\varrho_{r-1}\varrho_{r-1}) \end{vmatrix}\]
\Sp{nicht} durch \(p\) theilbar ist. Wir bemerken zunächst, dass dieser Satz, wenn er für ein bestimmtes System \(\varrho_0\), \(\varrho_1 \ldots \varrho_{r-1}\) bewiesen ist, auch für jedes andere System \(\varrho_0'\), \(\varrho_1' \ldots \varrho_{r-1}'\) gelten muss, welches dem Ideal \(\mathfrak{q}\) angehört und nach \(p\) irreductibel ist; man kann nämlich
\[\begin{array}{l} \varrho_0' \equiv a_{0,0}\varrho_0 + \ldots + a_{r-1,0}\varrho_{r-1} \\ \hdotsfor{1} \\ \varrho_{r-1}' \equiv a_{0,r-1}\varrho_0 + \ldots + a_{r-1,r-1}\varrho_{r-1} \end{array} \Mod{p}\]
setzen, wo die aus den Coefficienten \(a_{\iota,\iota'}\) gebildete Determinante \(A\) nicht durch \(p\) theilbar ist, weil sonst (zufolge 1.) das System linker Hand reductibel nach \(p\) wäre; da ferner, wenn die Summationsbuchstaben \(\iota\), \(\iota'\) die Werthe \(0\), \(1 \ldots r-1\) durchlaufen,
\[\varrho_h'\varrho_k' \equiv \sum a_{\iota,h}a_{\iota',k}\varrho_\iota\varrho_{\iota'} \Mod{p},\]
also auch
\[S(\varrho_h'\varrho_k') \equiv \sum a_{\iota,h}a_{\iota',k}S(\varrho_\iota\varrho_{\iota'}) \Mod{p}\]
ist, so ergiebt sich aus bekannten Determinanten-Sätzen, dass die aus den Spuren \(S(\varrho_h'\varrho_k')\) gebildete Determinante \(R' \equiv RA^2\Mod{p}\) ist, woraus unsere obige Behauptung folgt.

Wir construiren nun ein bestimmtes nach \(p\) irreductibeles System \(\varrho_0\), \(\varrho_1 \ldots \varrho_{r-1}\) auf folgende Weise. Da \(\mathfrak{p}\) ein in \(p\) aufgehendes Primideal \(r^{\text{ten}}\) Grades ist, so wählen wir, wie in der früheren Abhandlung (G. \Go{de-A78-s4}{§. 4}), eine ganze Function
\[P(t) = t^r + a_1t^{r-1} + \ldots + a_{r-1}t + a_r \tag{1}\]
vom Grade \(r\), welche ganze rationale Coefficienten \(1\), \(a_1 \ldots a_{r-1}\), \(a_r\) hat und eine \Sp{Primfunction} in Bezug auf den Modul \(p\) ist; dann hat die Congruenz
\[P(\alpha) \equiv 0 \Mod{\mathfrak{p}} \tag{2}\]
immer \(r\) incongruente Wurzeln, und wir bezeichnen mit \(\alpha\) eine bestimmte \NFolio{D82}{18}von ihnen (die übrigen sind dann \(\alpha^p\), \(\alpha^{p^2} \ldots \alpha^{p^{r-1}}\)); sind ferner \(x_0\), \(x_1 \ldots x_{r-1}\) ganze rationale Zahlen, so kann, wie damals bewiesen ist, die Congruenz
\[x_0 + x_1\alpha + x_2\alpha^2 + \ldots + x_{r-1}\alpha^{r-1} \equiv 0 \Mod{\mathfrak{p}} \tag{3}\]
nur dann bestehen, wenn diese Zahlen sämmtlich durch \(p\) theilbar sind. Da ferner \(\mathfrak{p}\), \(\mathfrak{q}\) relative Primideale sind, so kann man immer eine Zahl \(\varrho\) so wählen, dass
\[\varrho \equiv 1 \Mod{\mathfrak{p}}, \quad \varrho \equiv 0 \Mod{\mathfrak{q}}, \tag{4}\]
mithin
\[\varrho^2 \equiv \varrho \Mod{p} \tag{5}\]
wird. Setzen wir nun
\[\varrho_0 = \varrho, \quad \varrho_1 = \varrho\alpha, \quad \varrho_2 = \varrho\alpha^2 \ldots \varrho_{r-1} = \varrho\alpha^{r-1}, \tag{6}\]
so sind diese \(r\) Zahlen in dem Ideal \(\mathfrak{q}\) enthalten, weil \(\varrho\) in \(\mathfrak{q}\) enthalten ist, und da die Congruenz
\[x_0\varrho_0 + x_1\varrho_1 + \ldots + x_{r-1}\varrho_{r-1} \equiv 0 \Mod{p}\]
die obige Congruenz (3) nach sich zieht, so bilden die Zahlen \(\varrho_0\), \(\varrho_1 \ldots \varrho_{r-1}\) ein nach \(p\) irreductibeles System in \(\mathfrak{q}\).

Um für dieses System die Spuren \(S(\varrho_\iota\varrho_{\iota'})\) und die zugehörige Determinante \(R\) zu bilden, dividiren wir alle Potenzen \(1\), \(t\), \(t^2 \ldots\) mit beliebig hohen Exponenten durch \(P(t)\), wodurch Gleichungen von der Form
\[t^m = c_0^{(m)} + c_1^{(m)}t + \ldots + c_{r-1}^{(m)}t^{r-1} + P(t)Q_m(t) \tag{7}\]
entstehen, in denen die Coefficienten \(c_\iota^{(m)}\) ganze rationale Zahlen bedeuten; da \(Q_m(t)\) ebenfalls eine ganze Function mit ganzen rationalen Coefficienten ist, so folgt
\[\alpha^m \equiv c_0^{(m)} + c_1^{(m)}\alpha + \ldots + c_{r-1}^{(m)}\alpha^{r-1} \Mod{\mathfrak{p}} \tag{8}\]
und hieraus durch Multiplication mit \(\varrho\)
\[\varrho\alpha^m \equiv c_0^{(m)}\varrho_0 + c_1^{(m)}\varrho_1 + \ldots + c_{r-1}^{(m)}\varrho_{r-1} \Mod{p}. \tag{9}\]
Ersetzt man hierin \(m\) durch \(m+1\), \(m+2 \ldots m+r-1\), und bedenkt, \NFolio{D82}{19}dass \(\varrho\alpha^m\) eine in \(\mathfrak{q}\) enthaltene Zahl \(\mu\), und dass \(\mu\varrho_\iota = \varrho^2\alpha^{m+\iota} \equiv \varrho\alpha^{m+\iota}\Mod{p}\) ist, so folgt aus dem in 4. bewiesenen Satze
\[S(\varrho\alpha^m) \equiv s_m \Mod{p}, \tag{10}\]
wo zur Abkürzung
\[s_m = c_0^{(m)} + c_1^{(m+1)} + \ldots + c_{r-1}^{(m+r-1)} \tag{11}\]
gesetzt ist. Da ferner \(\varrho_\iota\varrho_{\iota'} = \varrho^2\alpha^{\iota+\iota'} \equiv \varrho\alpha^{\iota+\iota'}\Mod{p}\), und folglich auch
\[S(\varrho_\iota\varrho_{\iota'}) \equiv S(\varrho\alpha^{\iota+\iota'}) \equiv s_{\iota+\iota'} \Mod{p} \tag{12}\]
ist, so ergiebt sich die entsprechende Determinante
\[R \equiv \begin{vmatrix} s_0, & s_1 & \ldots & s_{r-1} \\ s_1, & s_2 & \ldots & s_r \\ \hdotsfor{4} \\ s_{r-1}, & s_r & \ldots & s_{2r-2} \end{vmatrix} \Mod{p}. \tag{13}\]

Um nun zu beweisen, dass diese aus den Zahlen \(s_m\) gebildete Determinante \(E\) \Sp{nicht} durch \(p\) theilbar ist, wollen wir folgenden Weg einschlagen. Bezeichnen wir mit \(\xi\) eine Wurzel der \Sp{irreductibelen Gleichung} \(r^{\text{ten}}\) Grades
\[P(\xi) = 0, \tag{2'}\]
so ist \(\xi\) eine ganze Zahl, und der Inbegriff \(\mathrm{X}\) aller durch \(\xi\) rational darstellbaren Zahlen ist ein Körper \(r^{\text{ten}}\) Grades, in welchem wir die Normen, Spuren und Discriminanten resp. durch \(N'\), \(S'\) und \(\Delta'\) bezeichnen wollen. Aus den Gleichungen (7) folgt nun zunächst
\[\xi^m = c_0^{(m)} + c_1^{(m)}\xi + \ldots + c_{r-1}^{(m)}\xi^{r-1}, \tag{7'}\]
und da die Zahlen \(1\), \(\xi\), \(\xi^2 \ldots \xi^{r-1}\) eine Basis von \(\mathrm{X}\) bilden, so ist (zufolge \Go{de-D82-s1}{§. 1}, (11))
\[S'(\xi^m) = c_0^{(m)} + c_1^{(m+1)} + \ldots + c_{r-1}^{(m+r-1)} = s_m, \tag{10'}\]
mithin (zufolge \Go{de-D82-s1}{§. 1}, (16)) die Determinante
\[E = \Delta'(1, \xi, \xi^2 \ldots \xi^{r-1})\]
oder (zufolge \Go{de-D82-s1}{§. 1}, (10))
\[E = (-1)^{\frac{r(r-1)}{2}} N'(P'(\xi)). \tag{14}\] \NFolio{D82}{20}Da nun \(P'(t)\) und \(P(t)\) relative Primfunctionen nach dem Modul \(p\) sind (\Go{de-D82-s3}{§. 3}, Anmerkung), so giebt es bekanntlich (C. §. 4) zwei Functionen \(\varphi(t)\), \(\psi(t)\), welche der Congruenz
\[\varphi(t)P'(t) + \psi(t)P(t) \equiv 1 \Mod{p}\]
genügen, aus welcher
\[\varphi(\xi)P'(\xi) \equiv 1 \Mod{p}\]
folgt; mithin ist \(P'(\xi)\) relative Primzahl zu \(p\); dasselbe gilt folglich (Z. §. 174, 2. und 8.) von ihrer Norm, also (zufolge (14)) auch von \(E\) und (zufolge (13)) von \(R\), w. z. b. w.

Dass die aus den Zahlen \(s_m\) gebildete Determinante \(E\) nicht durch \(p\) theilbar ist, kann man auch ohne Einführung des Körpers \(\mathrm{X}\) auf folgendem Wege beweisen. Zunächst sind aus den Definitionen (1), (7), (11) die bekannten Formeln abzuleiten:
\[s_{m+r} + a_1s_{m+r-1} + \ldots + a_rs_m = 0 \tag{15}\]
und, wenn \(k < r\),
\[s_k + a_1s_{k-1} + \ldots + a_ks_0 = (r-k)a_k. \tag{16}\]
Drückt man nach (7) die einzelnen Glieder des durch \(P(t)\) theilbaren Aggregates
\[P(t)t^m = t^{m+r} + a_1t^{m+r-1} + \ldots + a_rt^m\]
durch die niedrigsten Potenzen von \(t\) aus, so ergiebt sich
\[c_h^{(m+r)} + a_1c_h^{(m+r-1)} + \ldots + a_rc_h^{(m)} = 0, \tag{17}\]
wo \(h\) jede beliebige der Zahlen \(0\), \(1\), \(2 \ldots (r-1)\)\Sic{d018}; ersetzt man hierin \(m\) durch \((m+h)\) und summirt die so entstandenen Gleichungen für alle Werthe von \(h\), so erhält man unter Berücksichtigung von (11) die Gleichung (15). Ist ferner \(m < r\), so folgt aus (7), dass
\[c_h^{(m)} = 1 \text{ oder } = 0 \tag{18}\]
ist, je nachdem \(m\) und \(h\) gleich oder verschieden sind\Fn{Hieraus und aus (17) folgt, dass das allgemeine Integral der DifferenzenGleichung \(r^{\text{ter}}\) Ordnung \[y_{m+r} + a_1y_{m+r-1} + \cdots + a_ry_m = 0\] durch \[y_m = c_0^{(m)}y_0 + c_1^{(m)}y_1 + \cdots + c_{r-1}^{(m)}y_{r-1}\] ausgedrückt wird.}; ist nun \(k\) eine \NFolio{D82}{21}bestimmte der Zahlen \(0\), \(1\), \(2 \ldots (r-1)\), so folgt aus (18) und (17), dass die Summe
\[c_h^{(k+h)} + a_1c_h^{(k+h-1)} + \ldots + a_kc_h^{(h)} = a_k \text{ oder } = 0\]
ist, je nachdem
\[h \leqq r-1-k \text{ oder } h \geqq r-k\]
ist; durch Summation aller dieser Gleichungen für die verschiedenen Werthe von \(h\) ergiebt sich (16). Hierauf setzen wir
\[P(t) - P(\alpha) = (t-\alpha)(\beta_0 + \beta_1t + \beta_2t^2 + \ldots + \beta_{r-1}t^{r-1}),\]
so ist
\[\begin{array}{l} \beta_0 = \alpha^{r-1} + a_1\alpha^{r-2} + \ldots + a_{r-2}\alpha + a_{r-1} \\ \beta_1 = \alpha^{r-2} + a_1\alpha^{r-3} + \ldots + a_{r-2} \\ \hdotsfor{1} \\ \beta_{r-2} = \alpha + a_1 \\ \beta_{r-1} = 1 \end{array} \tag{19}\]
und
\[\begin{array}{l} \alpha\beta_0 = P(\alpha) - a_r \equiv -a_r\beta_{r-1} \Mod{\mathfrak{p}}. \\ \alpha\beta_1 = \beta_0 - a_{r-1}\beta_{r-1} \\ \hdotsfor{1} \\ \alpha\beta_{r-2} = \beta_{r-3} - a_2\beta_{r-1} \\ \alpha\beta_{r-1} = \beta_{r-2} - a_1\beta_{r-1} \end{array} \tag{20}\]
Setzen wir ferner
\[\eta_m = s_m\beta_0 + s_{m+1}\beta_1 + \ldots + s_{m+r-1}\beta_{r-1}, \tag{21}\]
so folgt aus (15) und (20)
\[\alpha\eta_m \equiv \eta_{m+1} \Mod{\mathfrak{p}},\]
also
\[\eta_m \equiv \eta_0\alpha^m \Mod{\mathfrak{p}},\] \NFolio{D82}{22}mithin
\[\eta_0\alpha^m \equiv s_m\beta_0 + s_{m+1}\beta_1 + \ldots + s_{m+r-1}\beta_{r-1} \Mod{\mathfrak{p}}.\]
Wäre nun die aus den Zahlen \(s_m\) gebildete Determinante \(E\) durch \(p\) theilbar, so könnte man nach dem in 1. bewiesenen Satze \(r\) ganze rationale Zahlen \(x_0\), \(x_1 \ldots x_{r-1}\), die nicht alle durch \(p\) theilbar sind, so wählen, dass
\[\begin{array}{l} s_0x_0 + s_1x_1 + \ldots + s_{r-1}x_{r-1} \equiv 0 \\ s_1x_0 + s_2x_1 + \ldots + s_rx_{r-1} \equiv 0 \\ \hdotsfor{1} \\ s_{r-1}x_0 + s_rx_1 + \ldots + s_{2r-2}x_{r-1} \equiv 0 \end{array} \Mod{p}\]
wird; dann würde
\[\eta_0(x_0 + x_1\alpha + x_2\alpha^2 + \ldots + x_{r-1}\alpha^{r-1}) \equiv 0 \Mod{\mathfrak{p}},\]
und da der zweite Factor \Sp{nicht} durch \(\mathfrak{p}\) theilbar ist, so wäre
\[\eta_0 = s_0 + s_1\beta_1 + \ldots + s_{r-1}\beta_{r-1} \equiv 0 \Mod{\mathfrak{p}};\text{\Sic{d019}}\]
allein es folgt aus (19) und (16), dass
\[\eta_0 = P'(\alpha)\]
und folglich nicht durch \(\mathfrak{p}\) theilbar ist; mithin kann auch \(E\), also auch \(R\) \Sp{nicht} durch \(p\) theilbar sein, w. z. b. w.

\Head{\SecMark{D82-s6}{§ 6}§. 6.}
Die eben gewonnenen Resultate sind mehr als ausreichend, um auch den \Sp{zweiten} Theil unseres Satzes (\Go{de-D82-s3}{§. 3}.) zu beweisen; derselbe lässt sich in folgender Weise aussprechen:

\Sp{Geht} \(p\) \Sp{in der Grundzahl} \(D\) \Sp{des Körpers} \(\Omega\) \Sp{auf, so ist} \(p\) \Sp{in diesem Körper durch das Quadrat eines Primideals theilbar.}

In der That, wenn wir wieder mit \(\omega_1\), \(\omega_2 \ldots \omega_n\) eine Basis von \(\mathfrak{o}\) bezeichnen, so ist die Grundzahl
\[D = \begin{vmatrix} S(\omega_1\omega_1), & S(\omega_1\omega_2) & \ldots & S(\omega_1\omega_n) \\ S(\omega_2\omega_1), & S(\omega_2\omega_2) & \ldots & S(\omega_2\omega_n) \\ \hdotsfor{4} \\ S(\omega_n\omega_1), & S(\omega_n\omega_2) & \ldots & S(\omega_n\omega_n) \end{vmatrix},\] \NFolio{D82}{23}und wenn dieselbe durch die Primzahl \(p\) theilbar ist, so giebt es (zufolge \Go{de-D82-s5}{§. 5}, 1.) \(n\) ganze rationale Zahlen \(x_1\), \(x_2 \ldots x_n\), welche die Congruenzen
\[\begin{array}{l} x_1S(\omega_1\omega_1) + x_2S(\omega_2\omega_1) + \ldots + x_nS(\omega_n\omega_1) \equiv 0 \\ x_1S(\omega_1\omega_2) + x_2S(\omega_2\omega_2) + \ldots + x_nS(\omega_n\omega_2) \equiv 0 \\ \hdotsfor{1} \\ x_1S(\omega_1\omega_n) + x_2S(\omega_2\omega_n) + \ldots + x_nS(\omega_n\omega_n) \equiv 0 \end{array} \Mod{p}\]
befriedigen und nicht alle durch \(p\) theilbar sind; setzt man nun
\[\mu = x_1\omega_1 + x_2\omega_2 + \ldots + x_n\omega_n,\]
so ist \(\mu\) nicht theilbar durch \(p\), und die vorstehenden Congruenzen sind identisch mit den folgenden:
\[S(\mu\omega_1) \equiv 0, \quad S(\mu\omega_2) \equiv 0 \ldots S(\mu\omega_n) \equiv 0 \Mod{p};\]
bezeichnet man mit \(h_1\), \(h_2 \ldots h_n\) beliebige ganze rationale Zahlen und setzt
\[\omega = h_1\omega_1 + h_2\omega_2 + \ldots + h_n\omega_n,\]
so ist \(\omega\) eine \Sp{willkürliche} Zahl in \(\mathfrak{o}\), und die vorstehenden Congruenzen lassen sich zusammenfassen in die folgende
\[S(\mu\omega) \equiv 0 \Mod{p};\]
bedeutet \(\omega'\) ebenfalls eine \Sp{willkürliche} Zahl in \(\mathfrak{o}\), so folgt hieraus auch
\[S(\mu\omega + p\omega') \equiv 0 \Mod{p}.\]
Der Inbegriff \(\mathfrak{n}\) aller Zahlen \(\nu\) von der Form \(\mu\omega + p\omega'\) ist der grösste gemeinschaftliche Theiler der beiden Hauptideale \(\mathfrak{o}\mu\), \(\mathfrak{o}p\), also ein Theiler von \(\mathfrak{o}p\) und zwar ein \Sp{echter} (d. h. verschieden von \(\mathfrak{o}p\)), weil \(\mu\) nicht durch \(p\) theilbar ist, und \Sp{alle} in diesem Ideal \(\mathfrak{n}\) enthaltenen Zahlen \(\nu\) genügen der Bedingung
\[S(\nu) \equiv 0 \Mod{p}.\]
Umgekehrt würde sich leicht zeigen lassen, dass hieraus die Theilbarkeit von \(D\) durch \(p\) folgt.

Nehmen wir nun an, unser Satz sei \Sp{unrichtig}, d. h. \(\mathfrak{o}p\) sei ein \NFolio{D82}{24}Primideal oder ein Product von lauter \Sp{verschiedenen} Primidealen, so muss es unter denselben wenigstens ein solches \(\mathfrak{p}\) geben, welches in dem Ideal \(\mathfrak{n}\) \Sp{nicht} aufgeht, weil sonst \(\mathfrak{n}\) durch \(\mathfrak{o}p\) theilbar wäre. Setzt man dann \(\mathfrak{o}p = \mathfrak{p}\mathfrak{q}\), so muss \(\mathfrak{q}\) durch \(\mathfrak{n}\) theilbar, d. h. jede in \(\mathfrak{q}\) enthaltene Zahl \(\lambda\) muss auch in \(\mathfrak{n}\) enthalten sein, und folglich sind auch alle Spuren \(S(\lambda)\) durch \(p\) theilbar. Dies steht aber im Widerspruch mit dem letzten Satze des vorigen Paragraphen; da nämlich nach unserer Annahme \(\mathfrak{o}p\) nicht durch \(\mathfrak{p}^2\), also \(\mathfrak{q}\) nicht durch \(\mathfrak{p}\) theilbar ist, so kann man (zufolge \Go{de-D82-s5}{§. 5}, 5.) \(r\) Zahlen \(\varrho_0\), \(\varrho_1 \ldots \varrho_{r-1}\) aus \(\mathfrak{q}\) so auswählen, dass die aus den Spuren \(S(\varrho_\iota\varrho_{\iota'})\) gebildete Determinante \(R\) \Sp{nicht} durch \(p\) theilbar ist; da aber die Producte \(\varrho_\iota\varrho_{\iota'}\) ebenfalls in \(\mathfrak{q}\) enthaltene Zahlen \(\lambda\) sind, deren Spuren folglich durch \(p\) theilbar sind, so müsste auch \(R\) durch \(p\) \Sp{theilbar} sein. Aus diesem Widerspruche folgt, dass unsere Annahme, \(\mathfrak{o}p\) sei durch kein Primideal-Quadrat theilbar, unzulässig ist, und hiermit ist unser Satz \Sp{bewiesen}.~---

Dieser Satz ist an sich von grossem Interesse und er gestattet zahlreiche wichtige Anwendungen; allein er giebt doch nur ein sehr unvollständiges Bild von der wirklichen Constitution der Grundzahl \(D\), die wir im Folgenden viel genauer erforschen wollen; dabei wird sich von selbst ein neuer, von dem vorstehenden durchaus verschiedener Beweis des genannten Satzes ergeben.

\Head{\SecMark{D82-s7}{§ 7}§. 7.}
Wir beginnen unsere neue Untersuchung mit einigen Betrachtungen, welche der allgemeinen Theorie der \Sp{Moduln} angehören (Z. §. 165.). Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei beliebige Moduln, deren Zahlen wir resp. mit \(\alpha\), \(\beta\) bezeichnen wollen, so besteht ihr \Sp{grösster gemeinschaftlicher Theiler} \(\mathfrak{d}\) aus allen in der Form \(\alpha + \beta\) darstellbaren Zahlen, und ihr \Sp{kleinstes gemeinschaftliches Vielfaches} \(\mathfrak{m}\) ist der Inbegriff aller in \(\mathfrak{a}\) und \(\mathfrak{b}\) gleichzeitig enthaltenen Zahlen \(\alpha = \beta\); diese beiden aus \(\mathfrak{a}\) und \(\mathfrak{b}\) abgeleiteten Moduln \(\mathfrak{d}\) und \(\mathfrak{m}\) werden wir in der Folge zur Abkürzung resp. mit \(\mathfrak{a} + \mathfrak{b} = \mathfrak{b} + \mathfrak{a}\) und \(\mathfrak{a} - \mathfrak{b} = \mathfrak{b} - \mathfrak{a}\) bezeichnen\Fn{Von derselben Bezeichnung habe ich in Ermangelung einer besseren auch früher schon Gebrauch gemacht in der Festschrift \Sp{Über die Anzahl der Ideal-Classen in den verschiedenen Ordnungen eines endlichen Körpers} (Braunschweig, 1877).}. \NFolio{D82}{25}Ist \(\eta\) eine bestimmte Zahl, so bedeutet \(\mathfrak{a}\eta\) oder \(\eta\mathfrak{a}\) den aus allen Producten \(\eta\alpha\) bestehenden Modul, und allgemein wird unter dem \Sp{Product} \(\mathfrak{a}\mathfrak{b}\) der Modul verstanden, dessen Zahlen die Producte \(\alpha\beta\) oder Summen von solchen Producten sind. Der \Sp{Quotient}
\[\frac{\mathfrak{b}}{\mathfrak{a}} \text{ oder } \mathfrak{b}:\mathfrak{a}\]
soll den Inbegriff \(\mathfrak{e}\) aller derjenigen Zahlen \(\eta\) bedeuten, für welche \(\mathfrak{a}\eta\) durch \(\mathfrak{b}\) theilbar wird; sind \(\eta'\), \(\eta''\) solche Zahlen, so sind alle Producte \(\alpha\eta'\), \(\alpha\eta''\) in \(\mathfrak{b}\) enthalten, und da \(\mathfrak{b}\) ein Modul ist, so sind auch alle Producte \(\alpha(\eta'\pm\eta'')\) in \(\mathfrak{b}\) enthalten, d. h. die beiden Moduln \(\mathfrak{a}(\eta'\pm\eta'')\) sind ebenfalls theilbar durch \(\mathfrak{b}\); mithin gehören die beiden Zahlen \((\eta'\pm\eta'')\) dem System \(\mathfrak{e}\) an, welches folglich auch ein Modul ist. Offenbar ist das Product \(\mathfrak{a}\mathfrak{e}\) durch \(\mathfrak{b}\) \Sp{theilbar}; und wenn \(\mathfrak{a}\mathfrak{c}\) durch \(\mathfrak{b}\) theilbar ist, so ist der Modul \(\mathfrak{c}\) durch den Quotient \(\mathfrak{e}\) theilbar.

Unter der \Sp{Ordnung} \(\mathfrak{a}^0\) des Moduls \(\mathfrak{a}\) verstehen wir den Quotient
\[\mathfrak{a}^0 = \frac{\mathfrak{a}}{\mathfrak{a}};\]
es leuchtet unmittelbar ein, erstens dass die Zahlen einer solchen Ordnung sich auch durch Multiplication reproduciren, und zweitens dass unter ihnen sich auch alle ganzen rationalen Zahlen befinden, dass also der Modul \([1]\) durch \(\mathfrak{a}^0\) theilbar ist; aus dieser letzteren Eigenschaft folgt, dass \(\mathfrak{a}\) durch \(\mathfrak{a}\mathfrak{a}^0\) theilbar ist, und da umgekehrt zufolge der Definition des Quotienten auch \(\mathfrak{a}\mathfrak{a}^0\) durch \(\mathfrak{a}\) theilbar ist, so ergiebt sich der Satz
\[\mathfrak{a}\mathfrak{a}^0 = \mathfrak{a}. \tag{1}\]

Die angeführten beiden Eigenschaften von \(\mathfrak{a}^0\) sind \Sp{charakteristisch} für jede Ordnung: ist \(\mathfrak{n}\) ein Modul, dessen Zahlen sich auch durch Multiplication reproduciren, und ist der Modul \([1]\) theilbar durch \NFolio{D82}{26}\(\mathfrak{n}\), so ist \(\mathfrak{n}\) gewiss eine \Sp{Ordnung}, nämlich die von \(\mathfrak{n}\) selbst, d. h. es ist
\[\mathfrak{n}^0 = \frac{\mathfrak{n}}{\mathfrak{n}} = \mathfrak{n}; \tag{2}\]
die erste Eigenschaft besagt nämlich, dass \(\mathfrak{n}^2\) durch \(\mathfrak{n}\), mithin \(\mathfrak{n}\) durch den Quotient \(\mathfrak{n}^0\) theilbar ist, und da zufolge der zweiten Eigenschaft \(\mathfrak{n}^0\) durch \(\mathfrak{n}\mathfrak{n}^0\), also zufolge (1) durch \(\mathfrak{n}\) theilbar ist, so ist \(\mathfrak{n} = \mathfrak{n}^0\). Zugleich folgt aus (1), wenn \(\mathfrak{a} = \mathfrak{n}\) gesetzt wird,
\[\mathfrak{n}^2 = \mathfrak{n}. \tag{3}\]

Diese allgemeinen Betrachtungen wenden wir auf folgenden speciellen Fall an. Es sei \(\Omega\) wieder ein endlicher Körper \(n^{\text{ten}}\) Grades, und \(\mathfrak{a}\), \(\mathfrak{b}\) seien zwei \Sp{endliche Moduln, deren Basen zugleich Basen von} \(\Omega\) sind; man überzeugt sich dann leicht, dass die Moduln
\[\mathfrak{a} + \mathfrak{b}, \quad \mathfrak{a} - \mathfrak{b}, \quad \mathfrak{a}\mathfrak{b}, \quad \frac{\mathfrak{b}}{\mathfrak{a}}, \quad \mathfrak{a}^0 \tag{4}\]
von derselben Beschaffenheit sind. Ist nämlich
\[\mathfrak{a} = [\alpha_1, \alpha_2 \ldots \alpha_n], \quad \mathfrak{b} = [\beta_1, \beta_2 \ldots \beta_n], \tag{5}\]
so folgt
\[\mathfrak{a} + \mathfrak{b} = [\alpha_1, \alpha_2 \ldots \alpha_n, \beta_1, \beta_2 \ldots \beta_n],\]
und nach einem bekannten Satze (Z. §. 165. S. 490) kann diese aus \(2n\) Zahlen \(\alpha_\iota\), \(\beta_\iota\) bestehende Basis auf eine irreductibele, aus \(n\) Zahlen bestehende reducirt werden. Da ferner jede Zahl des Körpers \(\Omega\), also auch jede Zahl in \(\mathfrak{b}\) durch Multiplication mit einem von Null verschiedenen rationalen Factor in eine Zahl des Moduls \(\mathfrak{a}\) verwandelt werden kann, so besitzt nach einem anderen Satze (Z. §. 165. S. 486) auch \(\mathfrak{a} - \mathfrak{b}\) eine aus \(n\) Zahlen bestehende, irreductibele Basis. Für das Product und den Quotienten kann man dasselbe in ähnlicher Weise direct darthun, aber wir ziehen es vor, diese Fälle auf die beiden vorigen durch folgenden \Sp{Satz} zurückzuführen:

Das Product \(\mathfrak{a}\mathfrak{b}\) ist der grösste gemeinschaftliche Theiler der Moduln
\[\mathfrak{b}\alpha_1, \quad \mathfrak{b}\alpha_2 \ldots \mathfrak{b}\alpha_n, \tag{6}\] \NFolio{D82}{27}und der Quotient \(\mathfrak{b}:\mathfrak{a}\) ist das kleinste gemeinschaftliche Vielfache der Moduln
\[\mathfrak{b}\alpha_1^{-1}, \quad \mathfrak{b}\alpha_2^{-1} \ldots \mathfrak{b}\alpha_n^{-1}. \tag{7}\]

Hiervon überzeugt man sich leicht; da nämlich jeder der Moduln (6) durch \(\mathfrak{a}\mathfrak{b}\) theilbar ist, so gilt dasselbe von ihrem grössten gemeinschaftlichen Theiler \(\mathfrak{c}\); da ferner jedes Product \(\alpha\beta\) von der Form \(\beta\sum x_\iota\alpha_\iota\), also eine Summe von \(n\) Zahlen \((\beta x_\iota)\alpha_\iota\) ist, deren jede einem der \(n\) Moduln (6) angehört, so ist \(\alpha\beta\) in \(\mathfrak{c}\) enthalten, also \(\mathfrak{a}\mathfrak{b}\) theilbar durch \(\mathfrak{c}\), mithin \(\mathfrak{a}\mathfrak{b} = \mathfrak{c}\). Da endlich eine Zahl \(\eta\) stets und nur dann dem Quotienten \(\mathfrak{b}:\mathfrak{a}\) angehört, wenn die \(n\) Producte \(\eta\alpha_\iota\) in \(\mathfrak{b}\), und folglich \(\eta\) in jedem der Moduln (7) enthalten ist, so ist dieser Quotient das kleinste gemeinschaftliche Vielfache der Moduln (7), w. z. b. w.

Nachdem unsere obige Behauptung über die aus \(\mathfrak{a}\), \(\mathfrak{b}\) abgeleiteten Moduln (4) hiermit gerechtfertigt ist, wollen wir zur Abkürzung festsetzen, dass unter einem \Sp{Modul} schlechthin und ebenso unter einer \Sp{Ordnung} immer nur ein solcher endlicher Modul verstanden werden soll, dessen Basis zugleich eine Basis des Körpers \(\Omega\) bildet; nur solche Moduln \(\mathfrak{a}\), \(\mathfrak{b} \ldots\) werden im weiteren Verlaufe unserer Untersuchung auftreten. In diesem Sinne gilt zunächst folgender \Sp{Satz}:

Ist \(\mathfrak{b}\) theilbar durch \(\mathfrak{a}\), so besteht der Quotient \(\mathfrak{b}:\mathfrak{a}\) aus lauter ganzen Zahlen, d. h. er ist theilbar durch \(\mathfrak{o}\).

Denn wenn \(\eta\) eine beliebige Zahl dieses Quotienten bedeutet, so sind die Producte \(\eta\alpha_1\), \(\eta\alpha_2 \ldots \eta\alpha_n\) in \(\mathfrak{b}\), also auch in \(\mathfrak{a}\) enthalten, also von der Form \(\sum x_\iota\alpha_\iota\), wo \(x_1\), \(x_2 \ldots x_n\) ganze rationale Zahlen sind, und hieraus folgt der Satz bekanntlich durch Elimination von \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\).

Hieraus folgt von selbst, dass auch jede Ordnung \(\mathfrak{a}^0\) oder \(\mathfrak{n}\) durch die Ordnung \(\mathfrak{o}\) theilbar ist; da ferner die Zahl \(1\) in \(\mathfrak{n}\) enthalten ist, so leuchtet ein, dass
\[\mathfrak{n}\mathfrak{o} = \mathfrak{o} \tag{8}\]
ist. Aus der Theilbarkeit von \(\mathfrak{n}\) durch \(\mathfrak{o}\) folgt durch abermalige Anwendung desselben Satzes, dass der Quotient
\NFolio{D82}{28}\[\mathfrak{k} = \frac{\mathfrak{n}}{\mathfrak{o}}, \tag{9}\]
welchen wir (wie in \Go{de-O77-s3}{§. 3}. der oben citirten Festschrift) den \Sp{Führer der Ordnung} \(\mathfrak{n}\) nennen wollen, ebenfalls durch \(\mathfrak{o}\) theilbar ist. Da die Zahl \(1\) in \(\mathfrak{o}\) enthalten, mithin \(\mathfrak{k}\) durch \(\mathfrak{k}\mathfrak{o}\) theilbar ist, so folgt aus (9), dass \(\mathfrak{k}\) \Sp{durch} \(\mathfrak{n}\) \Sp{theilbar} ist; da ferner \(\mathfrak{o}^2 = \mathfrak{o}\), also das Product \((\mathfrak{k}\mathfrak{o})\mathfrak{o} = \mathfrak{k}\mathfrak{o}\) theilbar durch \(\mathfrak{n}\) ist, so muss zufolge (9) auch der erste Factor \(\mathfrak{k}\mathfrak{o}\) durch den Quotienten \(\mathfrak{k}\) theilbar sein, mithin ist
\[\mathfrak{k}\mathfrak{o} = \mathfrak{k}, \tag{10}\]
d. h. der Führer \(\mathfrak{k}\) ist stets ein \Sp{Ideal}\Fn{Die erforderliche und hinreichende Bedingung, welche ein Ideal \(\mathfrak{k}\) erfüllen muss, um Führer einer Ordnung \(\mathfrak{n}\) sein zu können, besteht darin, dass wenn \(\mathfrak{p}\) irgend ein in \(\mathfrak{k}\) aufgehendes Primideal \Sp{ersten} Grades, und \(\mathfrak{k} = \mathfrak{p}\mathfrak{q}\) ist, jede durch das Ideal \(\mathfrak{q}\) theilbare \Sp{rationale} Zahl auch durch \(\mathfrak{k}\) theilbar ist; unter dieser Voraussetzung bildet das System aller derjenigen Zahlen, welche in Bezug auf \(\mathfrak{k}\) mit \Sp{rationalen} Zahlen congruent sind, jedenfalls \Sp{eine} Ordnung \(\mathfrak{n}\), deren Führer \(\mathfrak{k}\) ist.}, und es leuchtet ein, dass \Sp{jedes} durch die Ordnung \(\mathfrak{n}\) theilbare Ideal \(\mathfrak{a}\) auch durch \(\mathfrak{k}\) theilbar ist, weil das Product \(\mathfrak{o}\mathfrak{a} = \mathfrak{a}\), also durch \(\mathfrak{n}\) theilbar ist. Offenbar ist \(\mathfrak{o}\) selbst der Führer der Ordnung \(\mathfrak{o}\).

\Head{\SecMark{D82-s8}{§ 8}§. 8.}
Ein anderes wichtiges Hülfsmittel für die genaue Untersuchung der Grundzahl \(D\) gewinnen wir durch die folgenden Betrachtungen.

1. Bilden die ganzen oder gebrochenen Zahlen \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\), deren Complex wir im Folgenden kurz durch \(((\alpha_\iota))\) bezeichnen wollen, eine Basis des Körpers \(\Omega\), so ist bekanntlich ihre Discriminante \(A\) von Null verschieden (Z. §. 164, S. 477); da nun (zufolge \Go{de-D82-s1}{§. 1}, (16)) diese Discriminante
\[A = \begin{vmatrix} S(\alpha_1\alpha_1) & \ldots & S(\alpha_1\alpha_n) \\ \hdotsfor{3} \\ S(\alpha_n\alpha_1) & \ldots & S(\alpha_n\alpha_n) \end{vmatrix} \tag{1}\] \NFolio{D82}{29}ist, so giebt es ein und nur ein System \(((\alpha_\iota'))\) von \(n\) Zahlen \(\alpha_1'\), \(\alpha_2' \ldots \alpha_n'\), welche den \(n\) Gleichungen
\[\alpha_r = \sum S(\alpha_r\alpha_\iota)\alpha_\iota' \tag{2}\]
genügen; diese \(n\) Zahlen gehören offenbar demselben Körper \(\Omega\) an und bilden ebenfalls eine Basis von \(\Omega\), die wir das \Sp{Complement der Basis} \(((\alpha_\iota))\) nennen wollen. Bei dieser Ausdrucksweise ist wohl darauf zu achten, dass jeder bestimmten Zahl \(\alpha_r\) der ersten Basis \(((\alpha_\iota))\) eine bestimmte Zahl \(\alpha_r'\) der complementären Basis \(((\alpha_\iota'))\) \Sp{correspondirt}.

2. Ist \(\omega\) eine beliebige Zahl des Körpers \(\Omega\), so sind die \(n\) Spuren \(S(\omega\alpha_\iota)\) zugleich die Coordinaten von \(\omega\) in Bezug auf die Basis \(((\alpha_\iota'))\), d. h. es ist
\[\omega = \sum S(\omega\alpha_\iota)\alpha_\iota'. \tag{3}\]

Da nämlich \(((\alpha_\iota))\) eine Basis von \(\Omega\) ist, so kann \(\omega\) in die Form \(\sum x_\iota\alpha_\iota\) gesetzt werden, wo die Coefficienten \(x_\iota\) rationale Zahlen sind, und offenbar folgt aus (2) unmittelbar die allgemeinere Gleichung (3).

3. Bezeichnet man durch das Symbol \((r, s)\) den Werth \(1\) oder \(0\), je nachdem die der Reihe \(1\), \(2 \ldots n\) angehörenden Indices \(r\), \(s\) gleich oder ungleich sind, so ist stets
\[S(\alpha_r\alpha_s') = (r, s). \tag{4}\]
Dies ergiebt sich unmittelbar aus (3), wenn man \(\omega = \alpha_s'\) setzt.

4. Umgekehrt, wenn zwei Systeme \(((\alpha_\iota))\) und \(((\beta_\iota))\) den \(n^2\) Relationen
\[S(\alpha_r\beta_s) = (r, s) \tag{5}\]
genügen, so bilden sie zwei Basen des Körpers, von denen jede das Complement der anderen ist.

Denn zufolge (5) ist die aus den Spuren \(S(\alpha_r\beta_s)\) gebildete Determinante \(= 1\), also von Null verschieden, woraus (nach \Go{de-D82-s1}{§. 1}. (15)) folgt, dass die Systeme \(((\alpha_\iota))\) und \(((\beta_\iota))\) Basen des Körpers sind, weil ihre Discriminanten nicht verschwinden. Mithin besitzt \(((\alpha_\iota))\) eine complementäre Basis \(((\alpha_\iota'))\), und da aus (3) und (5)
\NFolio{D82}{30}\[\beta_s = \sum S(\beta_s\alpha_\iota)\alpha_\iota' = \sum (s, \iota)\alpha_\iota' = \alpha_s'\]
folgt, so ist \(((\alpha_\iota'))\) identisch mit \(((\beta_\iota))\). Da ferner die Relationen (5) durchaus symmetrisch in Bezug auf beide Systeme sind, so ist ebenso \(((\alpha_\iota))\) das Complement von \(((\beta_\iota))\). Es ergiebt sich daher auch der Satz:

5. Ist \(((\alpha_\iota'))\) das Complement der Basis \(((\alpha_\iota))\), so ist \(((\alpha_\iota))\) dasjenige von \(((\alpha_\iota'))\). Es gehören daher immer zwei Basen zu einem \Sp{Paar complementärer Basen} zusammen, und folglich gilt für jede Zahl \(\omega\) auch die Gleichung
\[\omega = \sum S(\omega\alpha_\iota')\alpha_\iota. \tag{6}\]

6. Wenn zwei Systeme \(((\alpha_\iota))\), \(((\beta_\iota))\) die Eigenschaft haben, dass für \Sp{jede} Zahl \(\omega\) die Gleichung
\[\omega = \sum S(\omega\alpha_\iota)\beta_\iota \tag{7}\]
gilt, so bilden sie ein Paar complementärer Basen.

Denn daraus, dass jede Zahl \(\omega\) des Körpers in der vorstehenden Form (7) darstellbar ist, folgt zunächst, dass das System \(((\beta_\iota))\) eine Basis von \(\Omega\) ist; und wenn man \(\omega = \beta_s\) setzt, so folgen hieraus ferner die Relationen (5).

7. Bezeichnen wir immer mit \(((\alpha_\iota'))\) das Complement der Basis \(((\alpha_\iota))\), so ist
\[\sum \alpha_\iota\alpha_\iota' = 1. \tag{8}\]
Denn wenn man \(\omega\) in (3) durch \(\omega\alpha_s'\) ersetzt, so erhält man
\[\omega\alpha_s' = \sum S(\omega\alpha_\iota\alpha_s')\alpha_\iota';\]
hieraus folgt (nach \Go{de-D82-s1}{§. 1}, (11))
\[S(\omega) = \sum S(\omega\alpha_\iota\alpha_\iota') = S(\omega\sum\alpha_\iota\alpha_\iota'),\]
woraus unser Satz sich ergiebt (zufolge \Go{de-D82-s1}{§. 1}, (17) und (18)).

8. Der Coefficient, welchen das Element \(\alpha_m^{(r)}\) in der Determinante
\[\sum\pm \alpha_1^{(1)}\alpha_2^{(2)} \ldots \alpha_n^{(n)} = \sqrt{A} \tag{9}\]
hat, ist
\[= \alpha_m'^{(r)}\sqrt{A}, \tag{10}\] \NFolio{D82}{31}und folglich ist auch
\[\sum \alpha_\iota^{(r)}\alpha_\iota'^{(s)} = (r, s). \tag{11}\]
In diesem Satze, welcher ohne Weiteres aus (4) und bekannten Determinanten-Sätzen folgt, ist der vorige Satz als specieller Fall enthalten.

9. Ist \(\eta\) von Null verschieden, so sind die Basen \(((\eta\alpha_\iota))\) und \(((\eta^{-1}\alpha_\iota'))\) complementär.

Dies folgt sofort aus den obigen Sätzen 3. und 4., oder auch aus Gleichung (3), wenn man \(\omega\) durch \(\omega\eta\) ersetzt, durch \(\eta\) dividirt, und den Satz 6. zuzieht.

10. Sind zwei Basen \(((\alpha_\iota))\), \(((\beta_\iota))\) durch die \(n\) Gleichungen
\[\alpha_r = \sum c_{r,\iota}\beta_\iota \tag{12}\]
mit rationalen Coefficienten \(c_{r,s}\) verbunden, so gelten für ihre Complemente \(((\alpha_\iota'))\), \(((\beta_\iota'))\) die \(n\) Gleichungen
\[\beta_s' = \sum c_{\iota,s}\alpha_\iota'. \tag{13}\]
Denn zufolge (12) und (6) ist \(c_{r,s} = S(\alpha_r\beta_s')\) und hieraus folgt (13) vermöge (3).

11. Die Potenzen \(1\), \(\theta\), \(\theta^2 \ldots \theta^{n-1}\) bilden bekanntlich eine Basis des Körpers, wenn die zugehörige Gleichung \(n^{\text{ten}}\) Grades
\[F(\theta) = 0 \tag{14}\]
irreductibel, d.h. wenn die Zahl
\[\theta^* = F'(\theta) \tag{15}\]
von Null verschieden ist (\Go{de-D82-s1}{§. 1}); unter dieser Voraussetzung stellen wir uns die Aufgabe, die complementäre Basis zu finden.

Jede Zahl \(\omega\) des Körpers lässt sich in der Form \(\omega = \psi(\theta)\) darstellen, wo \(\psi(t)\) eine ganze Function bedeutet, deren Grad \(< n\), und deren Coefficienten rationale Zahlen sind; dann ist bekanntlich
\[\psi(t) = \frac{\psi(\theta^{(1)})}{F'(\theta^{(1)})} \cdot \frac{F(t)}{t - \theta^{(1)}} + \ldots + \frac{\psi(\theta^{(n)})}{F'(\theta^{(n)})} \cdot \frac{F(t)}{t - \theta^{(n)}};\]
setzt man nun die ganze Function \((n-1)^{\text{ten}}\) Grades
\NFolio{D82}{32}\[\frac{F(t)}{t - \theta} = \eta_0 + \eta_1 t + \eta_2 t^2 + \ldots + \eta_{n-1}t^{n-1} = \sum \eta_s t^s \tag{16}\]
so nimmt diese Gleichung folgende Form an
\[\psi(t) = \sum S\left(\frac{\omega\eta_s}{\theta^*}\right)t^s,\]
und folglich ist
\[\omega = \sum S\left(\frac{\omega\eta_s}{\theta^*}\right)\theta^s.\]
Hieraus ergiebt sich nach dem Satze 6., dass die Systeme
\[\left(\left(\frac{\eta_s}{\theta^*}\right)\right) \text{ und } ((\theta^s)) \tag{17}\]
complementär sind. Setzt man (wie in \Go{de-D82-s1}{§. 1}, (1))
\[F(t) = t^n + a_1 t^{n-1} + \ldots + a_{n-1}t + a_n, \tag{18}\]
so ergeben sich für die durch (16) definirten Zahlen \(\eta_s\) folgende Ausdrücke (vergl. \Go{de-D82-s5}{§. 5}, (19)):
\[\begin{aligned} \eta_0 &= \theta^{n-1} + a_1\theta^{n-2} + \ldots + a_{n-2}\theta + a_{n-1} \\ \eta_1 &= \theta^{n-2} + a_1\theta^{n-3} + \ldots + a_{n-2} \\ \hdotsfor{2} \\ \eta_{n-2} &= \theta + a_1 \\ \eta_{n-1} &= 1. \end{aligned} \tag{19}\]

\Head{\SecMark{D82-s9}{§ 9}§. 9.}
Wir verbinden nun die in den beiden vorhergehenden Paragraphen gewonnenen Resultate mit einander, wobei, wie wir nochmals bemerken, unter einem \Sp{Modul} stets ein solcher endlicher Modul zu verstehen ist, dessen Basis zugleich eine Basis des Körpers \(\Omega\) bildet.

1. Die beiden Systeme \(((\alpha_\iota))\) und \(((\beta_\iota))\) bilden bekanntlich stets und nur dann Basen eines und desselben Moduls \(\mathfrak{a}\), wenn sie durch \(n\) Gleichungen von der Form
\[\alpha_r = \sum c_{r,\iota}\beta_\iota\] \NFolio{D82}{33}mit einander verbunden sind, wo die Coefficienten \(c_{r,s}\) ganze rationale Zahlen bedeuten, deren Determinante
\[\sum\pm c_{1,1}c_{2,2} \ldots c_{n,n} = \pm 1\]
ist (Z. §. 165, S. 489). Da nun (nach \Go{de-D82-s8}{§. 8}, (10)\Sic{d021}) die zugehörigen complementären Basen \(((\alpha_\iota'))\) und \(((\beta_\iota'))\) durch die Gleichungen
\[\beta_s' = \sum c_{\iota,s}\alpha_\iota'\]
mit einander verbunden sind, so bilden sie ebenfalls Basen eines und desselben Moduls, welcher mithin durch den Modul \(\mathfrak{a}\) allein schon vollständig bestimmt und von der Wahl der Basis \(((\alpha_\iota))\) oder \(((\beta_\iota))\) gänzlich unabhängig ist; dieser Modul soll das \Sp{Complement} von \(\mathfrak{a}\) heissen und immer mit \(\mathfrak{a}'\) bezeichnet werden. Da ferner (nach \Go{de-D82-s8}{§. 8}, 5.) umgekehrt \(((\alpha_\iota)\)\Sic{d020} die complementäre Basis von \(((\alpha_\iota'))\) ist, so ergiebt sich, dass der Modul \(\mathfrak{a}\) das Complement des Moduls \(\mathfrak{a}'\) ist, was wir durch die Gleichung
\[(\mathfrak{a}')' = \mathfrak{a} \tag{1}\]
ausdrücken.

2. Ist \(\mathfrak{a}\) theilbar durch \(\mathfrak{b}\), so ist \(\mathfrak{b}'\) theilbar durch \(\mathfrak{a}'\), und zugleich ist \((\mathfrak{b}, \mathfrak{a}) = (\mathfrak{a}', \mathfrak{b}')\).

Denn die Basen \(((\alpha_\iota))\) und \(((\beta_\iota))\) der beiden Moduln \(\mathfrak{a}\) und \(\mathfrak{b}\) sind durch \(2n\) Gleichungen von der Form
\[\alpha_r = \sum c_{r,\iota}\beta_\iota, \quad \beta_s' = \sum c_{\iota,s}\alpha_\iota'\]
verbunden, wo die Coefficienten \(c_{r,s}\) ganze rationale Zahlen sind, und der absolute Werth der aus ihnen gebildeten Determinante ist nach einem bekannten Satze (Z. §. 165, S. 493) sowohl \(= (\mathfrak{b}, \mathfrak{a})\), als \(= (\mathfrak{a}', \mathfrak{b}')\).

3. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei beliebige Moduln, so ist
\[(\mathfrak{a} + \mathfrak{b})' = \mathfrak{a}' - \mathfrak{b}'; \quad (\mathfrak{a} - \mathfrak{b})' = \mathfrak{a}' + \mathfrak{b}'. \tag{2}\]

Da nämlich \(\mathfrak{a}\) und \(\mathfrak{b}\) durch \(\mathfrak{a} + \mathfrak{b}\) theilbar sind, so ist (nach 2.) umgekehrt \((\mathfrak{a} + \mathfrak{b})'\) durch \(\mathfrak{a}'\) und \(\mathfrak{b}'\), also auch durch \(\mathfrak{a}' - \mathfrak{b}'\) theilbar. Umgekehrt, da \(\mathfrak{a}' - \mathfrak{b}'\) durch \(\mathfrak{a}'\) und \(\mathfrak{b}'\) theilbar ist, so sind (nach 2.) die Moduln \(\mathfrak{a}\) und \(\mathfrak{b}\), also auch \(\mathfrak{a} + \mathfrak{b}\) durch \((\mathfrak{a}' - \mathfrak{b}')'\) theilbar, woraus wieder (nach 2. und (1)) folgt, dass \(\mathfrak{a}' - \mathfrak{b}'\) durch \((\mathfrak{a} + \mathfrak{b})'\) theilbar ist. Aus dieser \NFolio{D82}{34}gegenseitigen Theilbarkeit der beiden Moduln \((\mathfrak{a} + \mathfrak{b})'\) und \(\mathfrak{a}' - \mathfrak{b}'\) folgt aber ihre Identität; der zweite Satz (2) ist identisch mit diesem ersten, wie man leicht erkennt, wenn man \(\mathfrak{a}\), \(\mathfrak{b}\) resp. durch \(\mathfrak{a}'\), \(\mathfrak{b}'\) ersetzt und den Satz (1) zuzieht.

4. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei beliebige Moduln, so ist
\[(\mathfrak{b}, \mathfrak{a}) = (\mathfrak{a}', \mathfrak{b}') \tag{3}\]
Denn nach allgemeinen Sätzen (Z. §. 165, S. 484) ist
\[(\mathfrak{b}, \mathfrak{a}) = (\mathfrak{a} + \mathfrak{b}, \mathfrak{a}); \quad (\mathfrak{a}', \mathfrak{b}') = (\mathfrak{a}', \mathfrak{a}' - \mathfrak{b}'),\]
und da \(\mathfrak{a}\) theilbar durch \(\mathfrak{a} + \mathfrak{b}\) ist, so folgt aus den Sätzen 2. und 3., dass
\[(\mathfrak{a} + \mathfrak{b}, \mathfrak{a}) = (\mathfrak{a}', (\mathfrak{a} + \mathfrak{b})') = (\mathfrak{a}', \mathfrak{a}' - \mathfrak{b}')\]
ist, w. z. b. w.

5. Ist \(\eta\) eine von Null verschiedene Zahl des Körpers \(\Omega\), so ist
\[(\mathfrak{a}\eta)' = \mathfrak{a}'\eta^{-1}. \tag{4}\]
Dies folgt ohne Weiteres aus dem Satze 9. in \Go{de-D82-s8}{§. 8}.

6. Mit Zuziehung der complementären Moduln lassen sich die beiden Operationen der Multiplication und Division der Moduln auf einander zurückführen:
\[(\mathfrak{a}\mathfrak{b})' = \frac{\mathfrak{b}'}{\mathfrak{a}} = \frac{\mathfrak{a}'}{\mathfrak{b}}; \quad \mathfrak{a}\mathfrak{b} = \left(\frac{\mathfrak{b}'}{\mathfrak{a}}\right)' = \left(\frac{\mathfrak{a}'}{\mathfrak{b}}\right)'. \tag{5}\]

Da nämlich, wenn \(((\alpha_\iota))\) eine Basis von \(\mathfrak{a}\) bedeutet, das Product \(\mathfrak{a}\mathfrak{b}\) (zufolge \Go{de-D82-s7}{§. 7}, (6)) der grösste gemeinschaftliche Theiler der Moduln
\[\mathfrak{b}\alpha_1, \mathfrak{b}\alpha_2 \ldots \mathfrak{b}\alpha_n\]
ist, so folgt (aus 3.), dass das Complement \((\mathfrak{a}\mathfrak{b})'\) das kleinste gemeinschaftliche Vielfache der Complemente
\[(\mathfrak{b}\alpha_1)', \quad (\mathfrak{b}\alpha_2)' \ldots (\mathfrak{b}\alpha_n)'\]
ist; da diese letzteren (zufolge 5.) mit
\[\mathfrak{b}'\alpha_1^{-1}, \quad \mathfrak{b}'\alpha_2^{-1} \ldots \mathfrak{b}'\alpha_n^{-1}\]
identisch sind, so folgt (nach \Go{de-D82-s7}{§. 7}, (7)), dass \((\mathfrak{a}\mathfrak{b})'\) zugleich der Quotient \NFolio{D82}{35}\(\mathfrak{b}' : \mathfrak{a}\) ist. Hiermit ist unser Satz vollständig bewiesen; es wird aber dem Leser vielleicht willkommen sein, wenn wir noch den folgenden, auf Rechnung gegründeten Beweis hinzufügen.

Ist \(((\beta_\iota))\) eine Basis von \(\mathfrak{b}\), so bilden die \(n^2\) Producte \(\alpha_r\beta_s\) eine Basis des Productes \(\mathfrak{a}\mathfrak{b}\), welche sich nach allgemeinen Sätzen (Z. §. 165) auf eine irreductibele Basis \(((\gamma_\iota))\) zurückführen lässt; es gelten dann \(n^2\) Gleichungen von der Form
\[\alpha_r\beta_s = \sum p_\iota^{r,s}\gamma_\iota \tag{6}\]
und umgekehrt \(n\) Gleichungen von der Form
\[\gamma_m = \sum q_m^{\iota,\iota'}\alpha_\iota\beta_{\iota'}, \tag{7}\]
wo alle Coefficienten \(p_m^{r,s}\) und \(q_m^{r,s}\) ganze rationale Zahlen sind; substituirt man in (7) für die Producte \(\alpha_\iota\beta_{\iota'}\) ihre Ausdrücke gemäss (6), so folgt aus der Irreductibilität der Basis \(((\gamma_\iota))\), dass die Summe
\[\sum p_h^{\iota,\iota'}q_m^{\iota,\iota'} = (h, m), \tag{8}\]
d. h. \(= 1\) oder \(= 0\) ist, je nachdem \(h\), \(m\) gleich oder ungleich sind. Da nun zwischen den Basen \(((\alpha_r\beta_\iota))\) und \(((\gamma_\iota))\) der Moduln \(\mathfrak{b}\alpha_r\) und \(\mathfrak{a}\mathfrak{b}\) diejenigen \(n\) linearen Relationen (6) Statt finden, in denen \(r\) einen und denselben Werth behauptet, so folgen (nach den Sätzen 9. und 10. in \Go{de-D82-s8}{§. 8}) durch den Übergang zu den Complementen \(\mathfrak{b}'\alpha_r^{-1}\) und \((\mathfrak{a}\mathfrak{b})'\) die Gleichungen\Fn{Dies ergiebt sich noch einfacher durch die Bemerkung, dass \(p_m^{r,s} = S(\alpha_r\beta_s\gamma_m')\) ist.}
\[\alpha_r\gamma_m' = \sum p_m^{r,\iota}\beta_\iota'; \tag{9}\]
mithin ist das Product \(\mathfrak{a}(\mathfrak{a}\mathfrak{b})'\) theilbar durch \(\mathfrak{b}'\), also \((\mathfrak{a}\mathfrak{b})'\) theilbar durch den Quotient \(\mathfrak{b}' : \mathfrak{a}\). Umgekehrt, wenn \(\eta\) eine beliebige Zahl dieses Quotienten bedeutet, also \(\mathfrak{a}\eta\) durch \(\mathfrak{b}'\) theilbar ist, so gelten \(n\) Gleichungen von der Form
\[\eta\alpha_r = \sum c^{r,\iota}\beta_\iota', \tag{10}\]
wo die Coefficienten \(c^{r,s}\) ebenfalls ganze rationale Zahlen sind; setzt man ferner
\NFolio{D82}{36}\[e_m = S(\eta\gamma_m), \text{ also } \eta = \sum e_\iota\gamma_\iota', \tag{11}\]
so folgt mit Rücksicht auf (9) die Gleichung
\[\eta\alpha_r = \sum e_\iota\alpha_r\gamma_\iota' = \sum e_\iota p_\iota^{r,\iota'}\beta_{\iota'}';\]
vergleicht man dies mit (10), so folgt
\[c^{r,s} = \sum e_\iota p_\iota^{r,s};\]
multiplicirt man jetzt mit \(q_m^{r,s}\) und summirt über alle Werthe von \(r\), \(s\), so ergiebt sich mit Rücksicht auf (8)
\[e_m = \sum c^{\iota,\iota'}q_m^{\iota,\iota'};\]
mithin sind die Zahlen \(e_m\) ebenfalls \Sp{ganze} Zahlen, woraus nach (11) folgt, dass \(\eta\) in \((\mathfrak{a}\mathfrak{b})'\) enthalten ist. Also ist der Quotient \(\mathfrak{b}' : \mathfrak{a}\) theilbar durch \((\mathfrak{a}\mathfrak{b})'\), und aus dieser gegenseitigen Theilbarkeit beider Moduln folgt ihre Identität, w. z. b. w.

7. Je zwei complementäre Moduln \(\mathfrak{a}\), \(\mathfrak{a}'\) haben dieselbe Ordnung.

Denn setzt man in dem vorigen Satze \(\mathfrak{b} = \mathfrak{a}'\) also \(\mathfrak{b}' = \mathfrak{a}\), so folgt
\[(\mathfrak{a}\mathfrak{a}')' = \mathfrak{a}^0 = (\mathfrak{a}')^0. \tag{12}\]

8. Ist \(\theta\) eine \Sp{ganze} Zahl und zwar Wurzel einer \Sp{irreductibelen} Gleichung \(n^{\text{ten}}\) Grades \(F(\theta) = 0\), also \(\theta^* = F'(\theta)\) von Null verschieden, so ist der Modul
\[\mathfrak{n} = [1, \theta, \theta^2 \ldots \theta^{n-1}] \tag{13}\]
offenbar eine Ordnung, und solche Ordnungen wollen wir \Sp{reguläre} Ordnungen nennen. Durch den Übergang zum Complement erhält man
\[\theta^*\mathfrak{n}' = [\eta_0, \eta_1 \ldots \eta_{n-1}],\]
wo die Zahlen \(\eta_0\), \(\eta_1 \ldots \eta_{n-1}\) durch die Gleichungen (19) in \Go{de-D82-s8}{§. 8} definirt sind; da nun in unserem Falle, wo \(\theta\) eine ganze Zahl ist, die Coefficienten \(1\), \(a_1\), \(a_2 \ldots a_n\) der Function \(F(t)\) \Sp{ganze} rationale Zahlen sind, so bilden offenbar die Zahlen \(\eta_0\), \(\eta_1 \ldots \eta_{n-1}\) ebenfalls eine Basis von \(\mathfrak{n}\), und folglich ist
\[\theta^*\mathfrak{n}' = \mathfrak{n}. \tag{14}\] \NFolio{D82}{37}Hieraus folgt durch Multiplication mit \(\mathfrak{o}\) nach dem Satze (8) in \Go{de-D82-s7}{§. 7}
\[\theta^*\mathfrak{o}\mathfrak{n}' = \mathfrak{o},\]
und hieraus (nach dem obigen Satze 5.)
\[(\mathfrak{o}\mathfrak{n}')' = \theta^*\mathfrak{o}'.\]
Bezeichnen wir nun wieder mit \(\mathfrak{k}\) den \Sp{Führer} der Ordnung \(\mathfrak{n}\) (\Go{de-D82-s7}{§. 7}, (9)), so ist (nach dem obigen Satze 6.)
\[\mathfrak{k} = \frac{\mathfrak{n}}{\mathfrak{o}} = (\mathfrak{o}\mathfrak{n}')',\]
mithin
\[\mathfrak{k} = \theta^*\mathfrak{o}'. \tag{15}\]
Bedeutet ferner \(k\) wieder den \Sp{Index} der Zahl \(\theta\) (\Go{de-D82-s2}{§. 2}), so ist nach (14), (15) und früheren Sätzen
\[k = (\mathfrak{o}, \mathfrak{n}) = (\mathfrak{n}', \mathfrak{o}') = (\theta^*\mathfrak{n}', \theta^*\mathfrak{o}') = (\mathfrak{n}, \mathfrak{k}),\]
und da \(\mathfrak{k}\) durch \(\mathfrak{n}\), ferner \(\mathfrak{n}\) durch \(\mathfrak{o}\) theilbar ist, so folgt
\[(\mathfrak{o}, \mathfrak{k}) = (\mathfrak{o}, \mathfrak{n})(\mathfrak{n}, \mathfrak{k}),\]
mithin
\[N(\mathfrak{k}) = k^2. \tag{16}\]
Da endlich jede Zahl in \(\mathfrak{o}\) durch Multiplication mit \(k\) in eine Zahl der Ordnung \(\mathfrak{n}\) verwandelt wird (Z. §. 165, S. 485), so ist das Hauptideal \(\mathfrak{o}k\) durch \(\mathfrak{n}\), folglich auch durch den Führer \(\mathfrak{k}\) theilbar (\Go{de-D82-s7}{§. 7}); mithin giebt es ein und nur ein \Sp{Ideal} \(\mathfrak{k}_1\), welches der Bedingung
\[\mathfrak{o}k = \mathfrak{k}\mathfrak{k}_1 \tag{17}\]
genügt, und hieraus folgt
\[N(\mathfrak{k}_1) = k^{n-2}. \tag{18}\]

\Head{\SecMark{D82-s10}{§ 10}§. 10.}
Bezeichnen wir mit \(((\omega_\iota))\) eine Basis von \(\mathfrak{o}\), mit \(((\omega_\iota'))\) die entsprechende Basis des Complements \(\mathfrak{o}'\), so gelten die \(n\) Gleichungen
\[\omega_r = \sum S(\omega_r\omega_\iota)\omega_\iota', \tag{1}\] \NFolio{D82}{38}und da die Spuren der ganzen Zahlen \(\omega_r\omega_s\) auch ganze Zahlen sind, so ist \(\mathfrak{o}\) \Sp{theilbar durch} \(\mathfrak{o}'\); da ferner die Grundzahl
\[D = \begin{vmatrix} S(\omega_1\omega_1) & \ldots & S(\omega_1\omega_n) \\ \hdotsfor{3} \\ S(\omega_n\omega_1) & \ldots & S(\omega_n\omega_n) \end{vmatrix} \tag{2}\]
ist, so folgt (Z. §. 165, S. 493), dass ihr absoluter Werth
\[(D) = (\mathfrak{o}', \mathfrak{o}) \tag{3}\]
ist, und zugleich leuchtet ein, dass der Modul \(D\mathfrak{o}'\) \Sp{theilbar durch} \(\mathfrak{o}\) ist. Das Complement \(\mathfrak{o}'\) hat (nach \Go{de-D82-s9}{§. 9}, 7.) dieselbe Ordnung \(\mathfrak{o}\), wie \(\mathfrak{o}\) selbst; mithin ist \(\mathfrak{o}\mathfrak{o}' = \mathfrak{o}'\), also auch \(\mathfrak{o}(D\mathfrak{o}') = D\mathfrak{o}'\), und folglich ist der Modul \(D\mathfrak{o}'\) ein \Sp{Ideal}. Da ferner, wie schon oben bemerkt, \(\mathfrak{o}\) durch \(\mathfrak{o}'\) theilbar ist, so ist das Hauptideal \(D\mathfrak{o}\) auch theilbar durch das Ideal \(D\mathfrak{o}'\), und folglich giebt es ein und nur ein \Sp{Ideal} \(\mathfrak{d}\), welches der Bedingung
\[D\mathfrak{o} = \mathfrak{d}(D\mathfrak{o}'), \quad \mathfrak{o} = \mathfrak{d}\mathfrak{o}' \tag{4}\]
genügt; dieses Ideal \(\mathfrak{d}\) wollen wir das \Sp{Grundideal des Körpers} \(\Omega\) nennen. Aus (3) und einem bekannten Satze der Idealtheorie (Z. \Go{de-V79-s173}{§. 173}, 7.) folgt nun
\[(D) = (D\mathfrak{o}', D\mathfrak{o}) = (D\mathfrak{o}', \mathfrak{d}D\mathfrak{o}') = (\mathfrak{o}, \mathfrak{d}),\]
also erhalten wir den Fundamentalsatz:
\[N(\mathfrak{d}) = (D) \tag{5}\]
\Sp{die Grundzahl eines Körpers ist, absolut genommen, immer die Norm seines Grundideals}.

Betrachten wir nun die aus den conjugirten Zahlen \(\omega_r^{(s)}\) gebildete Determinante
\[\sum\pm \omega_1^{(1)}\omega_2^{(2)} \ldots \omega_n^{(n)} = \sqrt{D}, \tag{6}\]
so ist \(\omega_r'\sqrt{D}\) (nach \Go{de-D82-s8}{§. 8}, 8.) der Coefficient des Elementes \(\omega_r\), mithin eine \Sp{ganze} Zahl, weil alle diese Coefficienten durch Addition, Subtraction und Multiplication aus den Elementen \(\omega_r^{(s)}\) gebildet werden, welche in unserem Falle ganze algebraische Zahlen sind. Hieraus folgt weiter, dass alle Producte \(D\omega_r'\omega_s'\) aus zwei solchen Zahlen \(\omega_r'\sqrt{D}\) und \NFolio{D82}{39}\(\omega_s'\sqrt{D}\) ebenfalls ganze Zahlen, mithin in \(\mathfrak{o}\) enthalten sind; diese Producte bilden aber eine (reductibele) Basis des Moduls
\[D\mathfrak{o}'\mathfrak{o}' = \mathfrak{d}_1, \tag{7}\]
welcher mithin \Sp{theilbar durch} \(\mathfrak{o}\) ist. Da ferner, wie schon bemerkt, \(\mathfrak{o}\mathfrak{o}' = \mathfrak{o}'\) ist, so folgt \(\mathfrak{o}\mathfrak{d}_1 = \mathfrak{d}_1\), mithin ist \(\mathfrak{d}_1\) ein \Sp{Ideal}. Multiplicirt man nun die Gleichung (4) mit \(\mathfrak{o}'\), so folgt
\[D\mathfrak{o}' = \mathfrak{d}\mathfrak{d}_1, \tag{8}\]
also auch
\[D\mathfrak{o} = \mathfrak{d}^2\mathfrak{d}_1. \tag{9}\]
\Sp{Die Grundzahl} \(D\) \Sp{ist daher stets theilbar durch das Quadrat des Grundideals} \(\mathfrak{d}\), \Sp{und zugleich ist}
\[N(\mathfrak{d}_1) = (D)^{n-2}. \tag{10}\]

Nachdem durch den Satz (5) die Bestimmung der Grundzahl eines Körpers auf diejenige seines Grundideals zurückgeführt ist, leuchtet ein, wie wichtig es ist, die Constitution des letzteren, d. h. seine Zusammensetzung aus Primidealen genau zu erforschen. Für diese Untersuchung, welche in den folgenden Paragraphen ausgeführt werden soll, ist die Betrachtung der \Sp{regulären Ordnungen} erforderlich, und hierzu geben auch die am Schlusse des vorhergehenden Paragraphen gewonnenen Resultate die natürlichste Veranlassung. In der That, wenn man dieselben Bezeichnungen beibehält und die dortige Gleichung (15) mit \(\mathfrak{d}\) multiplicirt, so ergiebt sich mit Rücksicht auf die obige Gleichung (4) der wichtige \Sp{Satz}:
\[\mathfrak{o}\theta^* = \mathfrak{d}\mathfrak{k}. \tag{11}\]
Nimmt man die Norm, so erhält man von Neuem das schon (aus \Go{de-D82-s2}{§. 2}, (4)) bekannte Resultat
\[N(\theta^*) = \pm Dk^2, \tag{12}\]
wo \(k\) wieder den Index der Zahl \(\theta\) bedeutet; da ferner \(\mathfrak{o}k = \mathfrak{k}\mathfrak{k}_1\) ist, so folgt mit Rücksicht auf (9)
\[\mathfrak{o}N(\theta^*) = \mathfrak{d}^2\mathfrak{d}_1\mathfrak{k}^2\mathfrak{k}_1^2,\] \NFolio{D82}{40}also zufolge (11)
\[\mathfrak{o}N(\theta^*) = \theta^*\theta^* . \mathfrak{d}_1\mathfrak{k}_1^2, \tag{13}\]
mithin ist \(N(\theta^*)\) stets durch das \Sp{Quadrat} von \(\theta^*\) theilbar, ein Satz, der auch unmittelbar aus der Definition von \(\theta^*\) leicht abzuleiten ist.

Aber diese letzten Bemerkungen sind nur von sehr untergeordneter Bedeutung in Vergleich mit dem äusserst wichtigen Satze, welcher in der Gleichung (11) enthalten ist. Das Grundideal \(\mathfrak{d}\) ist demnach ein fester gemeinschaftlicher Theiler aller Zahlen \(\theta^*\), die allen ganzen Zahlen \(\theta\) entsprechen, während der andere Factor \(\mathfrak{k}\) von \(\theta\) abhängig, nämlich der Führer der durch \(\theta\) erzeugten regulären Ordnung \(\mathfrak{n}\) ist; wenn zwei Zahlen \(\theta\) dieselbe Ordnung \(\mathfrak{n}\) erzeugen, so werden folglich die ihnen entsprechenden beiden Zahlen \(\theta^*\) associirt, d. h. ihr Quotient wird eine Einheit sein. Wenn \(\mathfrak{o}\) selbst eine reguläre Ordnung ist, wie es z. B. bei jedem quadratischen Körper und auch bei jedem Körper geschieht, der aus einer Gleichung von der Form \(\theta^m = 1\) entspringt, so reicht der genannte Satz allein schon aus, um die Constitution des Grundideals \(\mathfrak{d}\) und der Grundzahl \(D\) zu bestimmen, weil denn \(\mathfrak{o}\theta^* = \mathfrak{d}\) wird. Aber diese Fälle bilden doch nur Ausnahmen unter der unendlichen Mannigfaltigkeit der Körper, und es bedarf daher, um zu unserem Ziele zu gelangen, einer genauen Untersuchung der regulären Ordnungen. Während wir in der füheren\Sic{d022} Abhandlung (G. \Go{de-A78-s5}{§. 5}) nachgewiesen haben, dass es Körper giebt, in welchen die \Sp{Indices} \(k\) aller Zahlen \(\theta\) durch eine und dieselbe Primzahl \(p\) theilbar sind, so werden wir jetzt zeigen, dass die \Sp{Führer} \(\mathfrak{k}\) der entsprechenden regulären Ordnungen \(\mathfrak{n}\) \Sp{niemals} alle durch ein und dasselbe Primideal \(\mathfrak{p}\) theilbar sind, woraus nach (11) folgt, dass das Grundideal \(\mathfrak{d}\) der \Sp{grösste} gemeinschaftliche Theiler aller Hauptideale von der Form \(\mathfrak{o}\theta^*\) ist.

\Head{\SecMark{D82-s11}{§ 11}§. 11.}
Um diesen Nachweis zu liefern, benutzen wir die Theorie der höheren Congruenzen, und um keine Lücken zu lassen, schicken wir, auf die Gefahr hin Bekanntes zu wiederholen, einige Bemerkungen über den Zusammenhang zwischen Zahlen-Congruenzen und Functionen-Congruenzen \NFolio{D82}{41}voraus, bei denen es sich immer nur um ganze Functionen einer Variabelen \(t\) handelt, deren Coefficienten ganze rationale Zahlen sind.

Es sei \(\mathfrak{p}\) ein \Sp{bestimmtes} Primideal im Körper \(\Omega\), und \(p\) die durch \(\mathfrak{p}\) theilbare positive rationale Primzahl. Wenn nun \(\theta\) irgend eine ganze Zahl des Körpers, und \(F(t)\) wieder die zugehörige Function \(n^{\text{ten}}\) Grades bedeutet (\Go{de-D82-s1}{§. 1}), so kann man die letztere in Bezug auf den Modul \(p\) in Primfunctionen \(P(t)\) zerlegen, deren höchste Coefficienten wir immer \(= 1\) annehmen (C. §. 6); aus dieser Zerlegung
\[F(t) \equiv \prod P(t) \Mod{p} \tag{1}\]
folgt, weil \(F(\theta) = 0\) ist, die Zahlen-Congruenz
\[\prod P(\theta) \equiv 0 \Mod{p}, \tag{2}\]
mithin muss einer der Factoren, den wir mit \(P(\theta)\) bezeichnen wollen, durch das in \(p\) aufgehende Primideal \(\mathfrak{p}\) theilbar sein, also
\[P(\theta) \equiv 0 \Mod{\mathfrak{p}}. \tag{3}\]
Da eine beliebige Function \(\psi(t)\) entweder durch \(P(t)\) theilbar oder relative Primfunction zu \(P(t)\) ist \(\Mod{p}\), und da im letzteren Falle eine Congruenz von der Form
\[\psi(t)\psi_1(t) + P(t)\psi_2(t) \equiv 1 \Mod{p} \tag{4}\]
Statt findet (C. §. 4), so leuchtet ein, dass die Zahlen-Congruenz
\[\psi(\theta) \equiv 0 \Mod{\mathfrak{p}} \tag{5}\]
durchaus gleichbedeutend mit der Functionen-Congruenz
\[\psi(t) \equiv 0 \Modd{p, P(t)} \tag{5'}\]
ist (C. §. 7). Hieraus folgt einerseits, dass die Primfunction \(P(t)\), deren \Sp{Grad} wir mit \(f\) bezeichnen wollen, durch die Zahl \(\theta\), für welche die Congruenz (3) gelten soll, vollständig \Sp{bestimmt} ist \(\Mod{p}\); man würde auch --- was aber hier kein weiteres Interesse hat --- leicht finden, dass allen und nur denjenigen Zahlen, welche mit einer der \(f\) incongruenten Zahlen
\[\theta, \quad \theta^p, \quad \theta^{p^2} \ldots \theta^{p^{f-1}}\] \NFolio{D82}{42}nach \(\mathfrak{p}\) congruent sind, dieselbe Primfunction \(P(t)\) entspricht, und dass \(f\) ein \Sp{Divisor} vom Grade des Primideals \(\mathfrak{p}\) ist. Andererseits ergiebt sich aus der Aequivalenz von (5) und (5'), dass zwei ganze Zahlen von der Form \(\psi_1(\theta)\), \(\psi_2(\theta)\) stets und nur dann nach \(\mathfrak{p}\) congruent sind, wenn die Functionen \(\psi_1(t)\), \(\psi_2(t)\) nach dem Doppelmodul \(p\), \(P(t)\) congruent sind, und da \(p^f\) die genaue Anzahl aller nach diesem Doppelmodul incongruenten Functionen \(\psi(t)\) ist (C. §. 8), so ist \(p^f\) zugleich die Anzahl aller nach \(\mathfrak{p}\) incongruenten Zahlen von der Form \(\psi(\theta)\).

Ist daher die Zahl \(\theta\) die Wurzel einer \Sp{irreductibelen} Gleichung \(n^{\text{ten}}\) Grades \(F(\theta) = 0\), ist also die entsprechende Zahl \(\theta^* = F'(\theta)\) von Null verschieden, so wird, wenn wir wieder die durch \(\theta\) erzeugte reguläre Ordnung
\[[1, \quad \theta, \quad \theta^2 \ldots \theta^{n-1}] = \mathfrak{n} \tag{6}\]
setzen,
\[(\mathfrak{n}, \mathfrak{p}) = p^f. \tag{7}\]
Unter dieser Voraussetzung gilt nun, wenn wir zur Abkürzung
\[P(\theta) = \varrho \tag{8}\]
setzen und mit \(\mathfrak{k}\) den \Sp{Führer} der Ordnung \(\mathfrak{n}\) bezeichnen, der folgende wichtige Satz;\Sic{d023}

\Sp{Die erforderlichen und hinreichenden Bedingungen dafür, dass} \(\mathfrak{k}\) \Sp{nicht durch} \(\mathfrak{p}\) \Sp{theilbar ist, bestehen darin, erstens dass} \(f\) \Sp{auch der Grad von} \(\mathfrak{p}\), \Sp{also}
\[N(\mathfrak{p}) = p^f, \tag{9}\]
\Sp{und zweitens dass} \(\mathfrak{p}\) \Sp{der grösste gemeinschaftliche Theiler von} \(\mathfrak{o}p\) \Sp{und} \(\mathfrak{o}\varrho\) \Sp{ist}.

In der That, \Sp{wenn} \(\mathfrak{k}\) \Sp{nicht durch} \(\mathfrak{p}\) \Sp{theilbar ist}, so ist \(\mathfrak{o}\) der grösste gemeinschaftliche Theiler dieser beiden Ideale und folglich auch derjenige von \(\mathfrak{n}\) und \(\mathfrak{p}\), weil \(\mathfrak{k}\) durch \(\mathfrak{n}\), und \(\mathfrak{n}\) durch \(\mathfrak{o}\) theilbar ist; hieraus folgt nach einem schon oft benutzten Satze (Z. §. 165, S. 484)
\[(\mathfrak{n}, \mathfrak{p}) = (\mathfrak{o}, \mathfrak{p}) = N(\mathfrak{p}),\] \NFolio{D82}{43}woraus sich mit Rücksicht auf (7) die zu beweisende Gleichung (9) ergiebt. Ferner leuchtet ein, dass der grösste gemeinschaftliche Theiler \(\mathfrak{e}\) der Ideale \(\mathfrak{o}p\), \(\mathfrak{o}\varrho\) jedenfalls theilbar durch \(\mathfrak{p}\) ist, weil zufolge (3) und (8) auch \(\varrho\) durch \(\mathfrak{p}\) theilbar ist; dass aber wirklich \(\mathfrak{e} = \mathfrak{p}\) ist, ergiebt sich auf folgende Weise. Da \(\mathfrak{k}\mathfrak{p}\) nicht durch \(\mathfrak{p}^2\) theilbar ist, so giebt es in \(\mathfrak{k}\mathfrak{p}\) eine durch \(\mathfrak{p}^2\) nicht theilbare Zahl, welche gewiss von der Form \(\psi(\theta)\) ist, weil \(\mathfrak{k}\mathfrak{p}\) durch \(\mathfrak{k}\), also auch durch \(\mathfrak{n}\) theilbar ist; da nun \(\psi(\theta)\) durch \(\mathfrak{k}\mathfrak{p}\), mithin auch durch \(\mathfrak{p}\) theilbar ist, so ist zufolge (5')
\[\psi(t) \equiv P(t)\psi_1(t) \Mod{p},\]
also
\[\psi(\theta) \equiv \varrho\psi_1(\theta) \Mod{p},\]
woraus sich ergiebt, dass die Zahlen \(p\), \(\varrho\) nicht beide durch \(\mathfrak{p}^2\) theilbar sein können, weil \(\psi(\theta)\) nicht durch \(\mathfrak{p}^2\) theilbar ist; mithin kann auch \(\mathfrak{e}\) nicht durch \(\mathfrak{p}^2\) theilbar sein. Ist ferner \(\mathfrak{q}\) irgend ein von \(\mathfrak{p}\) verschiedenes, in \(p\) aufgehendes Primideal, so giebt es in dem Ideal \(\mathfrak{k}\mathfrak{q}\), weil es nicht durch \(\mathfrak{p}\) theilbar ist, eine durch \(\mathfrak{p}\) nicht theilbare Zahl, welche wieder von der Form \(\psi(\theta)\) ist, weil \(\mathfrak{k}\mathfrak{q}\) durch \(\mathfrak{k}\), also auch durch \(\mathfrak{n}\) theilbar ist; da \(\psi(\theta)\) nicht durch \(\mathfrak{p}\), also \(\psi(t)\) nicht durch \(P(t)\) theilbar ist \(\Mod{p}\), so gilt die Congruenz (4), aus welcher, weil \(p\) und die in \(\mathfrak{k}\mathfrak{q}\) enthaltene Zahl \(\psi(\theta)\) durch \(\mathfrak{q}\) theilbar sind, die Congruenz
\[\varrho\psi_2(\theta) \equiv 1 \Mod{\mathfrak{q}}\]
folgt; mithin kann \(\varrho\) nicht durch \(\mathfrak{q}\), also \(\mathfrak{e}\) nicht durch \(\mathfrak{p}\mathfrak{q}\) theilbar sein. Hieraus folgt offenbar, dass das in \(p\) aufgehende Ideal \(\mathfrak{e} = \mathfrak{p}\) ist, womit der erste Theil unseres Satzes bewiesen ist.

Wir wenden uns jetzt zu dem bei weitem schwierigeren zweiten Theile: \Sp{wenn erstens der Grad} \(f\) \Sp{der Primfunction} \(P(t)\) \Sp{zugleich der Grad des Primideals} \(\mathfrak{p}\), \Sp{und wenn zweitens} \(\mathfrak{p}\) \Sp{der grösste gemeinschaftliche Theiler von} \(\mathfrak{o}p\) \Sp{und} \(\mathfrak{o}\varrho\) \Sp{ist}, so haben wir zu zeigen, dass \(\mathfrak{k}\) nicht durch \(\mathfrak{p}\) theilbar ist. Wir bezeichnen mit \(\mathfrak{p}^e\) \Sp{die höchste in} \(p\) \Sp{aufgehende Potenz von} \(\mathfrak{p}\) und setzen
\[\mathfrak{o}p = \mathfrak{a}\mathfrak{p}^e, \tag{10}\] \NFolio{D82}{44}wo \(\mathfrak{a}\) ein durch \(\mathfrak{p}\) nicht theilbares Ideal bedeutet, und wir wollen auf Grund unserer \Sp{zweiten} Annahme zunächst beweisen, dass die Zahlen-Congruenz
\[\psi(\theta) \equiv 0 \Mod{\mathfrak{p}^e} \tag{11}\]
mit der Functionen-Congruenz
\[\psi(t) \equiv 0 \Modd{p, P(t)^e} \tag{11'}\]
durchaus gleichbedeutend ist; in der That leuchtet unmittelbar ein, dass (11) eine Folge von (11') ist; findet aber (11') \Sp{nicht} Statt, so ist der grösste gemeinschaftliche Theiler, welchen \(\psi(t)\) und \(P(t)^e\) nach dem Modul \(p\) besitzen, von der Form \(P(t)^r\), wo \(r < e\), und es gilt bekanntlich (C. §. 4) eine Congruenz von der Form
\[\psi(t)\psi_1(t) + P(t)^e\psi_2(t) \equiv P(t)^r \Mod{p},\]
aus welcher
\[\psi(\theta)\psi_1(\theta) \equiv \varrho^r \Mod{\mathfrak{p}^e}\]
folgt; im Falle \(e = 1\) (der eigentlich schon oben in (5) und (5') erledigt ist) muss \(r = 0\) sein, und folglich kann auch (11) \Sp{nicht} Statt finden; ist aber \(e > 1\), also \(p\) theilbar durch \(\mathfrak{p}^2\), so ist zufolge unserer zweiten Annahme \(\varrho\) nicht theilbar durch \(\mathfrak{p}^2\), mithin ist \(\mathfrak{p}^r\) die höchste in \(\varrho^r\) aufgehende Potenz von \(\mathfrak{p}\), also \(\varrho^r\) nicht theilbar durch \(\mathfrak{p}^e\), und folglich kann auch in diesem Falle die Congruenz (11) \Sp{nicht} Statt finden, was zu zeigen war. Aus dieser Aequivalenz zwischen (11) und (11') folgt unmittelbar, dass die Anzahl der nach \(\mathfrak{p}^e\) incongruenten Zahlen von der Form \(\psi(\theta)\) zugleich die Anzahl der nach dem Doppelmodul \(p\), \(P(t)^e\) incongruenten Functionen \(\psi(t)\) ist, also (C. §. 8)
\[(\mathfrak{n}, \mathfrak{p}^e) = p^{ef}.\]
Verbinden wir hiermit unsere \Sp{erste} Annahme (9), so ergiebt sich
\[(\mathfrak{n}, \mathfrak{p}^e) = N(\mathfrak{p}^e) = (\mathfrak{o}, \mathfrak{p}^e), \tag{12}\]
woraus wir schliessen, dass \(\mathfrak{o}\) der grösste gemeinschaftliche Theiler von \(\mathfrak{n}\) und \(\mathfrak{p}^e\) ist, und dass \Sp{alle} Zahlclassen in Bezug auf \(\mathfrak{p}^e\) auch durch Zahlen der Ordnung \(\mathfrak{n}\) repraesentirt werden können; ist daher \(\omega\) eine \NFolio{D82}{45}beliebige Zahl in \(\mathfrak{o}\), so giebt es immer eine Zahl \(\nu\) in \(\mathfrak{n}\), welche der Bedingung
\[\omega \equiv \nu \Mod{\mathfrak{p}^e} \tag{13}\]
genügt. Wir ersetzen nun die Congruenz (1) durch die folgende
\[F(t) \equiv A(t)P(t)^m \Mod{p}, \tag{14}\]
wo \(A(t)\) nach dem Modul \(p\) nicht durch \(P(t)\) theilbar, also \(m \geqq 1\) ist; dann ist zufolge (5) und (5') die in \(\mathfrak{n}\) enthaltene Zahl
\[\alpha = A(\theta) \tag{15}\]
\Sp{nicht} theilbar durch \(\mathfrak{p}\); da ferner \(F(\theta) = 0\), mithin
\[\alpha\varrho^m \equiv 0 \Mod{\mathfrak{a}\mathfrak{p}^e}, \tag{16}\]
so folgt
\[\alpha \equiv 0 \Mod{\mathfrak{a}}, \tag{17}\]
weil nach unserer \Sp{zweiten} Annahme \(\varrho\) relative Primzahl zu \(\mathfrak{a}\) ist. Multiplicirt man daher die Congruenz (13) mit \(\alpha\), so erhält man
\[\omega\alpha \equiv \nu\alpha \Mod{p},\]
also
\[\omega\alpha = \nu\alpha + p\omega_1,\]
wo \(\omega_1\) eine ganze Zahl; da aber \(\nu\) und \(\alpha\), mithin auch \(\nu\alpha\) in der Ordnung \(\mathfrak{n}\) enthalten ist, so folgt hieraus
\[\omega\alpha \equiv p\omega_1 \Mod{\mathfrak{n}}. \tag{18}\]
Auf diese Weise kann man aus einer \Sp{beliebig} gewählten ganzen Zahl \(\omega\) eine Kette von ganzen Zahlen \(\omega\), \(\omega_1\), \(\omega_2 \ldots\) bilden, indem man immer \(\alpha\omega_r \equiv p\omega_{r+1} \Mod{\mathfrak{n}}\) setzt; da nun jede auf den Modul \(\mathfrak{n}\) bezügliche Congruenz mit jeder in \(\mathfrak{n}\) enthaltenen Zahl, also mit \(p\) und \(\alpha\) multiplicirt werden darf, weil \(\mathfrak{n}\) eine \Sp{Ordnung} ist, so ergiebt sich allgemein, dass
\[\omega\alpha^r \equiv \omega_r p^r \Mod{\mathfrak{n}} \tag{19}\]
ist. Da nun \(\theta\) die Wurzel einer \Sp{irreductibelen} Gleichung \(n^{\text{ten}}\) \NFolio{D82}{46}Grades ist, so kann ihr \Sp{Index} \(k\) nicht verschwinden, und folglich kann man
\[k = (\mathfrak{o}, \mathfrak{n}) = hp^s \tag{20}\]
setzen, wo \(h\) eine durch \(p\) nicht theilbare ganze rationale Zahl bedeutet; setzen wir daher
\[\varkappa = h\alpha^s, \tag{21}\]
so ist \(\varkappa\) \Sp{nicht} theilbar durch \(\mathfrak{p}\), und da das Hauptideal \(\mathfrak{o}k\) durch \(\mathfrak{n}\) theilbar ist, so folgt aus (19) und (20)
\[\omega\varkappa \equiv k\omega_s \equiv 0 \Mod{\mathfrak{n}}. \tag{22}\]
Mithin wird \Sp{jede} ganze Zahl \(\omega\) durch Multiplication mit \(\varkappa\) in eine Zahl der Ordnung \(\mathfrak{n}\) verwandelt, d. h. das durch \(\mathfrak{p}\) nicht theilbare Ideal \(\mathfrak{o}\varkappa\) ist theilbar durch \(\mathfrak{n}\); da nun der Führer \(\mathfrak{k}\) einer Ordnung \(\mathfrak{n}\) in jedem durch \(\mathfrak{n}\) theilbaren Ideal aufgeht (\Go{de-D82-s7}{§. 7}), so ist \(\mathfrak{k}\) \Sp{nicht theilbar durch} \(\mathfrak{p}\), w. z. b. w.

\Head{\SecMark{D82-s12}{§ 12}§. 12.}
Nachdem soeben die Bedingungen genau festgestellt sind, unter welchen der Führer einer regulären Ordnung durch ein gegebenes Primideal nicht theilbar ist, wollen wir beweisen, dass diese Bedingungen stets erfüllbar sind, d. h. dass folgender Satz besteht:

\Sp{Ist} \(\mathfrak{p}\) \Sp{ein gegebenes Primideal, so giebt es immer eine reguläre Ordnung} \(\mathfrak{n}\), \Sp{deren Führer} \(\mathfrak{k}\) \Sp{durch} \(\mathfrak{p}\) \Sp{nicht theilbar ist}.

In der That, wenn \(p\) die durch \(\mathfrak{p}\) theilbare rationale Primzahl, und \(f\) der Grad von \(\mathfrak{p}\), also
\[N(\mathfrak{p}) = p^f\]
ist, so wählen wir (wie in \Go{de-D82-s5}{§. 5}, 5. oder in G. \Go{de-A78-s4}{§. 4}) nach Belieben eine Function \(P(t)\) von \Sp{demselben} Grade \(f\), welche eine Primfunction in Bezug auf den Modul \(p\) ist, und unterwerfen die zu suchende Zahl \(\theta\), welche die reguläre Ordnung \(\mathfrak{n}\) erzeugen soll, zunächst der Bedingung
\[P(\theta) \equiv 0 \Mod{\mathfrak{p}},\] \NFolio{D82}{47}welche Congruenz bekanntlich immer \(f\) Wurzeln besitzt. Für den Fall, dass \(p\) durch \(\mathfrak{p}^2\) theilbar ist, stellen wir ferner an \(\theta\) die Forderung, dass \(P(\theta)\) \Sp{nicht} durch \(\mathfrak{p}^2\) theilbar ist, was sich ebenfalls erreichen lässt, weil die Derivirte \(P'(t)\) in Bezug auf \(p\) relative Primfunction zu \(P(t)\) ist (G. \Go{de-A78-s4}{§. 4}). Ist ferner \(\mathfrak{q}\) irgend ein von \(\mathfrak{p}\) verschiedenes, in \(p\) aufgehendes Primideal, so giebt es jedenfalls Zahlen \(\mu\), für welche \(P(\mu)\) \Sp{nicht} durch \(\mathfrak{q}\) theilbar ist; denn wenn etwa die rationale Zahl \(P(0)\) durch \(\mathfrak{q}\) und folglich auch durch \(p\) theilbar ist, was nur dann geschieht, wenn \(P(t) \equiv t \Mod{p}\), so ist \(P(1)\) nicht theilbar durch \(\mathfrak{q}\), mithin ist mindestens eine der beiden Zahlen \(0\), \(1\) eine solche Zahl \(\mu\). Wählt man nun die Zahl \(\theta\) so, dass sie in Bezug auf jedes Primideal \(\mathfrak{q}\) einer entsprechenden solchen Zahl \(\mu\) congruent wird, welche Bedingungen bekanntlich unter einander und auch mit der früheren, auf \(\mathfrak{p}\) oder \(\mathfrak{p}^2\) bezüglichen verträglich sind, so wird offenbar \(\mathfrak{p}\) der grösste gemeinschaftliche Theiler von \(p\) und \(P(\theta)\), und dies bleibt auch bestehen, wenn \(\theta\) durch irgend eine andere Zahl derselben Zahlclasse \(\Mod{p}\) ersetzt wird. Die beiden in dem Satze des vorigen Paragraphen aufgestellten charakteristischen Bedingungen sind dann immer erfüllt, und wir haben daher nur noch zu zeigen, dass aus einer solchen Zahlclasse, welche den bisherigen Bedingungen genügt, die Zahl \(\theta\) immer so ausgewählt werden kann, dass die abgeleitete Zahl \(\theta^*\) nicht verschwindet, dass also \(\theta\) die Wurzel einer \Sp{irreductibelen} Gleichung \(n^{\text{ten}}\) Grades wird und folglich eine wirkliche Ordnung \(\mathfrak{n}\) erzeugt, welche dann unfehlbar die verlangte Eigenschaft besitzen muss. Hierzu gelangt man leicht auf folgende Weise. Da jeder Körper \(n^{\text{ten}}\) Grades \(\Omega\) gewiss Zahlen enthält, die einer irreductibelen Gleichung \(n^{\text{ten}}\) Grades genügen\Fn{Dies liegt entweder schon in der \Sp{Definition} von \(\Omega\) (Z. S. 464. 469), oder es wird leicht bewiesen, falls diese Definition durch eine andere ersetzt wird (zweite Auflage der Zahlentheorie, S. 425. 427).}, so giebt es unter ihnen auch ganze Zahlen, und es sei \(\omega\) eine solche; setzen wir wieder fest (wie in \Go{de-D82-s1}{§. 1}), dass die Permutation \(\varphi^{(1)}\) alle Zahlen ungeändert lässt, so ist
\NFolio{D82}{48}\[\omega^* = (\omega - \omega^{(2)})(\omega - \omega^{(3)}) \ldots (\omega - \omega^{(n)})\]
und ebenso
\[\theta^* = (\theta - \theta^{(2)})(\theta - \theta^{(3)}) \ldots (\theta - \theta^{(n)}).\]
Ist nun \(\xi\) eine bestimmte Zahl, welche allen, der Zahl \(\theta\) oben auferlegten Congruenz-Bedingungen genügt, und setzt man
\[\theta = \xi + px\omega,\]
wo \(x\) eine willkürliche ganze rationale Zahl bedeutet, so genügt auch diese Zahl \(\theta\) denselben Bedingungen; da ferner \(\omega^*\) von Null verschieden ist, so gilt dasselbe von den \((n-1)\) Differenzen \(\omega - \omega^{(r)}\), wo \(r\) die Werthe \(2\), \(3 \ldots n\) durchläuft, und man kann folglich die Zahl \(x\) immer so wählen, dass keine der Differenzen
\[\theta - \theta^{(r)} = (\xi - \xi^{(r)}) + px(\omega - \omega^{(r)})\]
verschwindet, mithin auch deren Product \(\theta^*\) von Null verschieden wird, w. z. b. w.

Dem Beweise des Satzes wollen wir, um etwaigen Missverständnissen vorzubeugen, noch folgende Bemerkung hinzufügen. Wenn \Sp{ein} Primideal \(\mathfrak{p}\) gegeben ist, so kann man, wie eben bewiesen ist, immer eine reguläre Ordnung construiren, deren Führer durch \(\mathfrak{p}\) nicht theilbar ist. Sind aber \Sp{zwei} verschiedene Primideale \(\mathfrak{p}\), \(\mathfrak{q}\) gegeben, so kann schon der Fall eintreten, dass \Sp{jeder} Führer einer regulären Ordnung durch mindestens eins der Ideale \(\mathfrak{p}\), \(\mathfrak{q}\) theilbar ist. Ein einfaches Beispiel hierfür liefert der in der früheren Abhandlung (G. \Go{de-A78-s5}{§. 5}) betrachtete cubische Körper \(\Omega\), dessen Grundzahl \(D = -503\) ist\Fn{Dass zu dieser Grundzahl nur ein einziger cubischer Körper oder vielmehr drei conjugirte Körper gehören, hängt mit tieferen Gesetzen zusammen, welche den Gegenstand einer anderen Abhandlung bilden sollen.}; es ist dort gezeigt, dass der Index \(k\) einer jeden ganzen Zahl \(\theta\) eine \Sp{gerade} Zahl, und dass \(\mathfrak{o}(2) = \mathfrak{a}\mathfrak{b}\mathfrak{c}\) ist, wo \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) von einander verschiedene Primideale ersten Grades bedeuten; und dies reicht hin, um unsere Behauptung mit Zuziehung der jetzigen allgemeinen Theorie zu rechtfertigen. Ist nämlich \(\theta\) eine bestimmte Zahl, und \(2^s\) die höchste in \NFolio{D82}{49}ihrem Index \(k\) aufgehende Potenz von \(2\), so ist \(s > 0\), und wenn man mit \(\mathfrak{a}^a\), \(\mathfrak{b}^b\), \(\mathfrak{c}^c\) die höchsten Potenzen von \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) bezeichnet, welche in dem entsprechenden Ordnungsführer \(\mathfrak{k}\) aufgehen, so sind die Exponenten \(a\), \(b\), \(c\) alle \(\leqq s\); weil \(k\) immer durch \(\mathfrak{k}\) theilbar ist; da ferner \(N(\mathfrak{a}) = N(\mathfrak{b}) = N(\mathfrak{c}) = 2\), und \(N(\mathfrak{k}) = k^2\) ist (\Go{de-D82-s9}{§. 9}, (16)), so ist \(2^{a+b+c}\) die höchste in \(k^2\) aufgehende Potenz von \(2\), folglich \(a + b + c = 2s\); mithin kann von den drei Exponenten \(a\), \(b\), \(c\), weil sie \(\leqq s\) sind, höchstens einer \(= 0\) sein, d. h. \(\mathfrak{k}\) ist theilbar durch mindestens zwei der drei Ideale \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) (also auch durch mindestens eins der beiden Ideale \(\mathfrak{a}\), \(\mathfrak{b}\)). Diese theoretischen Vorhersagungen bestätigen sich vollständig durch die wirkliche Rechnung, und man findet z. B. leicht, dass \(\mathfrak{a}\mathfrak{c}\), \(\mathfrak{b}\mathfrak{c}\), \(\mathfrak{a}\mathfrak{b}\) die Führer der regulären Ordnungen sind, welche durch die dort mit \(\alpha\), \(\beta\), \(\alpha + \beta\) bezeichneten Zahlen erzeugt werden.

\Head{\SecMark{D82-s13}{§ 13}§. 13.}
Der im vorigen Paragraphen bewiesene Satz kann mit Rücksicht auf den Satz (11) in \Go{de-D82-s10}{§. 10}. folgendermaassen ausgesprochen werden:

\Sp{Das Grundideal} \(\mathfrak{d}\) \Sp{ist der grösste gemeinschaftliche Theiler aller Zahlen} \(\theta^* = F'(\theta)\), \Sp{welche allen ganzen Zahlen} \(\theta\) \Sp{des Körpers entsprechen}.

Wir stützen uns nun auf die gewonnenen Resultate, um die Constitution des Grundideals \(\mathfrak{d}\) zu erforschen, d. h. um zu untersuchen, ob und wie oft ein gegebenes Primideal \(\mathfrak{p}\) als Factor von \(\mathfrak{d}\) auftritt. Zu diesem Zweck wählen wir die ganze Zahl \(\theta\) so, dass der Führer \(\mathfrak{k}\) der durch sie erzeugten regulären Ordnung \(\mathfrak{n}\) nicht durch \(\mathfrak{p}\) theilbar ist, und behalten alle in den letzten Paragraphen gebrauchten Bezeichnungen bei. Wir wollen jetzt zeigen, dass die beiden durch die Gleichung (10) und die Congruenz (14) in \Go{de-D82-s11}{§. 11}. definirten Exponenten \(e\) und \(m\) einander \Sp{gleich} sind. In der That, da die Zahl \(\alpha\) nicht durch \(\mathfrak{p}\) theilbar ist, so folgt aus der dortigen Congruenz (16)
\[\varrho^m \equiv 0 \Mod{\mathfrak{p}^e},\]
und hieraus \Sp{zunächst} \(m \geqq e\); dies leuchtet unmittelbar ein, wenn \NFolio{D82}{50}\(e = 1\) ist; wenn aber \(e > 1\), also \(p\) durch \(\mathfrak{p}^2\) theilbar ist, so kann, wie damals bewiesen ist, \(\varrho\) nicht durch \(\mathfrak{p}^2\) theilbar sein, mithin ist \(\mathfrak{p}^m\) die höchste in \(\varrho^m\) aufgehende Potenz von \(\mathfrak{p}\), woraus unsere Behauptung folgt. Umgekehrt, da zufolge der dortigen Congruenz (17) die Zahl \(\alpha\) durch das Ideal \(\mathfrak{a}\), ferner \(\varrho\) durch \(\mathfrak{p}\) theilbar ist, so kann man zufolge der dortigen Gleichung (10)
\[\alpha\varrho^e = p\omega\]
setzen, wo \(\omega\) eine ganze Zahl bedeutet; multiplicirt man mit der durch die dortige Gleichung (21) definirten Zahl \(\varkappa = h\alpha^s\), so erhält man
\[h\alpha^{s+1}\varrho^e = p\varkappa\omega;\]
nun ist damals in (22) gezeigt, dass \(\varkappa\omega\) in \(\mathfrak{n}\) enthalten, also eine Zahl von der Form \(\psi(\theta)\) ist; die vorstehende Gleichung geht daher, wenn wir noch \(\alpha\) und \(\varrho\) durch ihre Ausdrücke \(A(\theta)\) und \(P(\theta)\) ersetzen, in die folgende über:
\[hA(\theta)^{s+1}P(\theta)^e = p\psi(\theta).\]
Hieraus folgt wegen der Irreductibilität der Gleichung \(F(\theta) = 0\) eine Identität von der Form
\[hA(t)^{s+1}P(t)^e = p\psi(t) + F(t)\psi_1(t),\]
und da \(m\) durch die Congruenz
\[F(t) \equiv A(t)P(t)^m \Mod{p}\]
definirt war, so erhalten wir
\[hA(t)^{s+1}P(t)^e \equiv A(t)\psi_1(t)P(t)^m \Mod{p}\]
oder auch
\[hA(t)^s P(t)^e \equiv \psi_1(t)P(t)^m \Mod{p}.\]
Da nun die rationale Zahl \(h\) nicht durch \(p\) theilbar, und die Function \(A(t)\) nicht durch die Primfunction \(P(t)\) theilbar ist \(\Mod{p}\), so ist \(P(t)^e\) die \Sp{höchste} in der linken Seite aufgehende Potenz von \(P(t)\), und da die rechte Seite durch \(P(t)^m\) theilbar ist, so muss nach dem \NFolio{D82}{51}Fundamentalsatze (C. §. 6) in der Theorie der höheren Congruenzen \(e \geqq m\) sein. Oben haben wir aber schon bewiesen, dass \(m \geqq e\) ist, und wir erhalten folglich das Resultat
\[m = e, \tag{1}\]
wo \(e\) (zufolge \Go{de-D82-s11}{§. 11}, (10)) den Exponenten der \Sp{höchsten} in \(p\) aufgehenden Potenz von \(\mathfrak{p}\) bedeutet. Zugleich ist also
\[F(t) \equiv A(t)P(t)^e \Mod{p}, \tag{2}\]
d. h.
\[F(t) = A(t)P(t)^e - pM(t),\]
und wir wollen beiläufig bemerken, dass, wenn \(e > 1\) ist, die hier auftretende Function \(M(t)\) nach dem Modul \(p\) \Sp{nicht} durch \(P(t)\) theilbar sein kann; denn \(P(\theta)\) ist in diesem Falle (zufolge \Go{de-D82-s11}{§. 11}) nicht theilbar durch \(\mathfrak{p}^2\), und folglich ist \(\mathfrak{p}^e\) die höchste Potenz von \(\mathfrak{p}\), welche in der linken Seite der Gleichung
\[A(\theta)P(\theta)^e = pM(\theta)\]
aufgeht, und da \(\mathfrak{p}^e\) auch in \(p\) aufgeht, so kann \(M(\theta)\) nicht durch \(\mathfrak{p}\) theilbar sein, woraus unsere Behauptung folgt, welche von Interesse für die in der früheren Abhandlung (G. \Go{de-A78-s3}{§. 3}) ausgeführte Untersuchung der Function \(M(t)\) ist.

Durch Differentiation der Congruenz (2) ergiebt sich nun, wenn wir zur Abkürzung
\[B(t) = P(t)A'(t) + eA(t)P'(t) \tag{3}\]
setzen, die folgende Congruenz
\[F'(t) \equiv B(t)P(t)^{e-1} \Mod{p}, \tag{4}\]
aus welcher zunächst
\[\theta^* \equiv B(\theta)P(\theta)^{e-1} \Mod{p}, \tag{5}\]
also jedenfalls
\NFolio{D82}{52}\[\theta^* \equiv 0 \Mod{\mathfrak{p}^{e-1}} \tag{6}\]
folgt. Um aber zu entscheiden, ob \(\mathfrak{p}^{e-1}\) die \Sp{höchste} in \(\theta^*\) aufgehende Potenz von \(\mathfrak{p}\) ist, müssen wir zwei wesentlich verschiedene Fälle unterscheiden. \Sp{Erstens}, wenn der Exponent \(e\) \Sp{nicht theilbar durch} \(p\) ist, so geht aus (3) hervor, dass die Function \(B(t)\) nach dem Modul \(p\) nicht durch \(P(t)\) theilbar ist, weil dasselbe auch von \(A(t)\) und \(P'(t)\) gilt; mithin ergiebt sich aus (4), dass \(F'(t)\) nach dem Modul \(p\) nicht durch \(P(t)^e\) theilbar ist, und hieraus folgt nach einem früheren Satze (\Go{de-D82-s11}{§. 11}, (11) und (11')), dass die Zahl \(F'(\theta)\) nicht durch \(\mathfrak{p}^e\) theilbar ist; mithin ist in diesem Falle \(\mathfrak{p}^{e-1}\) die \Sp{höchste} in der Zahl \(\theta^*\) aufgehende Potenz von \(\mathfrak{p}\). \Sp{Zweitens}, wenn der Exponent \(e\) \Sp{theilbar durch} \(p\) ist, so ist die Function \(B(t)\) offenbar durch \(P(t)\), mithin \(F'(t)\) durch \(P(t)^e\) theilbar \(\Mod{p}\), woraus sich ergiebt, dass in diesem Falle die Zahl \(\theta^*\) \Sp{mindestens} durch \(\mathfrak{p}^e\), vielleicht aber auch durch noch höhere Potenzen von \(\mathfrak{p}\) theilbar ist.

Da nun der Führer \(\mathfrak{k}\) nicht durch \(\mathfrak{p}\) theilbar, und (zufolge \Go{de-D82-s10}{§. 10}, (11))
\[\mathfrak{o}\theta^* = \mathfrak{d}\mathfrak{k}\]
ist, so sind die Ideale \(\mathfrak{o}\theta^*\) und \(\mathfrak{d}\) durch gleich hohe Potenzen von \(\mathfrak{p}\) theilbar, und somit erhalten wir den folgenden Fundamentalsatz:

\Sp{Ist} \(\mathfrak{p}\) \Sp{ein beliebiges Primideal}, \(p\) \Sp{die durch} \(\mathfrak{p}\) \Sp{theilbare rationale Primzahl, und} \(\mathfrak{p}^e\) \Sp{die höchste in} \(p\) \Sp{aufgehende Potenz von} \(\mathfrak{p}\), \Sp{so ist das Grundideal} \(\mathfrak{d}\) \Sp{allemal theilbar durch} \(\mathfrak{p}^{e-1}\); \Sp{ist ferner der Exponent} \(e\) \Sp{nicht theilbar durch} \(p\), \Sp{so ist} \(\mathfrak{d}\) \Sp{nicht theilbar durch} \(\mathfrak{p}^e\); \Sp{ist aber} \(e\) \Sp{theilbar durch} \(p\), \Sp{so ist} \(\mathfrak{d}\) \Sp{theilbar durch} \(\mathfrak{p}^e\) \Sp{und vielleicht durch noch höhere Potenzen von} \(\mathfrak{p}\).

\Head{\SecMark{D82-s14}{§ 14}§. 14.}
Man erkennt leicht, dass der Satz über die Theilbarkeit der Grundzahl \(D\) durch eine Primzahl \(p\), von welchem wir in \Go{de-D82-s3}{§. 3}. einen unvollständigen, \NFolio{D82}{53}in den folgenden \Go{de-D82-s4}{§§. 4}--6. aber einen vollständigen Beweis gegeben haben, jetzt aus der Verbindung des eben gewonnenen Resultates über das Grundideal \(\mathfrak{d}\) mit dem Satze \(N(\mathfrak{d}) = (D)\) unmittelbar hervorgehen muss. In der That, wenn die rationale Primzahl \(p\) durch das Quadrat eines Primideals \(\mathfrak{p}\) theilbar ist, so geht \(\mathfrak{p}\) jedenfalls in dem Grundideal \(\mathfrak{d}\) auf, dessen Norm \((D)\) mithin durch \(N(\mathfrak{p})\), also auch durch \(p\) theilbar ist. Umgekehrt, wenn \(D\), also auch \(N(\mathfrak{d})\) durch \(p\) theilbar ist, so muss nach einem bekannten Satze (Z. §. 174, 8.) das Ideal \(\mathfrak{d}\) selbst durch ein in \(p\) aufgehendes Primideal \(\mathfrak{p}\) theilbar sein, und folglich muss \(\mathfrak{p}^2\) in \(p\) aufgehen, w. z. b. w.

Aber es leuchtet ein, dass wir durch diesen Satz über das Grundideal \(\mathfrak{d}\) eine viel tiefere Grundlage gewonnen haben, insofern derselbe die Constitution dieses Ideals und folglich auch diejenige der Grundzahl \(D\) --- von gewissen singulären Fällen abgesehen --- \Sp{genau} bestimmt. Ein solcher Ausnahmefall tritt nur dann ein, wenn der Exponent \(e\) der höchsten in \(p\) aufgehenden Potenz von \(\mathfrak{p}\) selbst durch \(p\) theilbar ist, und da \(e\) niemals grösser als der Grad \(n\) des Körpers sein kann, weil die Norm von \(\mathfrak{p}^e\) in \(p^n\) aufgeht, so können von der in unserem Satze enthaltenen Unbestimmtheit höchstens solche Primzahlen \(p\) getroffen werden, die \(\leqq n\) sind. Diese Unbestimmtheit ist auch in der Natur der Sache selbst begründet und nicht etwa einem Mangel in unserer Untersuchung zuzuschreiben; es wird wenigstens nicht leicht sein, diese Ausnahmefälle doch auf bestimmte einfache Gesetze zurückzuführen. In der That, wenn der Exponent \(e\) durch \(p\) theilbar ist, und wenn man mit \(r\) den Exponenten der höchsten in \(\mathfrak{d}\) aufgehenden Potenz von \(\mathfrak{p}\) bezeichnet, so kann es geschehen, dass \(r = e\) ist, aber es kann auch \(r > e\) sein, ja man kann sogar, wenn irgend ein Vielfaches von \(e\) gegeben ist, Fälle nachweisen, in denen \(r\) dieses Vielfache überschreitet. Um die grosse Mannigfaltigkeit der hierbei auftretenden Erscheinungen darzuthun, wollen wir nur zwei Beispiele anführen.

Ist \(\Omega\) ein \Sp{quadratischer} Körper, also \(n = 2\), und \(p\) eine in der Grundzahl \(D\) aufgehende Primzahl, so ist \(p\) durch das Quadrat \NFolio{D82}{54}eines Primideals \(\mathfrak{p}\) theilbar, und hieraus folgt mit Nothwendigkeit, dass
\[\mathfrak{o}p = \mathfrak{p}^2, \quad e = 2, \quad N(\mathfrak{p}) = p, \quad f = 1\]
ist, weil allgemein die Anzahl der Primideale, deren Product \(= \mathfrak{o}p\) ist, niemals grösser als der Grad \(n\) des Körpers \(\Omega\) sein kann. Ist nun \(p\) \Sp{ungerade}, also der Exponent \(e\) nicht theilbar durch \(p\), so ist das Grundideal \(\mathfrak{d}\) durch \(\mathfrak{p}\), aber nicht durch \(\mathfrak{p}^2\) theilbar, und folglich ist dessen Norm \((D)\) durch \(p\), aber nicht durch \(p^2\) theilbar. Ist aber \(p = 2\), also der Exponent \(e\) theilbar durch \(p\), so ist \(\mathfrak{d}\) mindestens durch \(\mathfrak{p}^2\), und folglich \(D\) mindestens durch \(4\) theilbar, und es sind \Sp{zwei} Fälle möglich: die höchste in \(\mathfrak{d}\) aufgehende Potenz von \(\mathfrak{p}\) ist \(= \mathfrak{p}^2\) oder \(= \mathfrak{p}^3\), je nachdem \(\frac{1}{4}D \equiv 3\) oder \(\equiv 2 \Mod{4}\) ist. In allen Fällen ist
\[\mathfrak{o}D = \mathfrak{d}^2, \quad \mathfrak{o}\sqrt{D} = \mathfrak{d}.\]

Wir wollen zweitens den Kreistheilungs-Körper \(\Omega\) betrachten, welcher aus einer primitiven Wurzel \(\theta\) der Gleichung \(\theta^m = 1\) entspringt, und dessen Grad \(n = \varphi(m)\) ist. Man findet ohne erhebliche Schwierigkeit, dass auch in diesem Falle das Gebiet \(\mathfrak{o}\) selbst eine reguläre Ordnung, nämlich
\[\mathfrak{o} = [1, \theta, \theta^2 \ldots \theta^{n-1}],\]
und folglich das Grundideal \(\mathfrak{d} = \mathfrak{o}\theta^*\) ist; die Grundzahl \(D\) ergiebt sich (wenn \(m > 2\) ist) aus der Gleichung
\[D\prod p^{\frac{n}{p-1}} = (-1)^{\frac{1}{2}n}m^n,\]
wo das Productzeichen \(\prod\) sich auf alle in \(m\) aufgehenden Primzahlen \(p\) bezieht. Setzt man ferner
\[m = m'p^s, \quad \varphi(p^s) = e,\]
wo \(m'\) nicht theilbar durch \(p\), und bedeutet \(f\) den kleinsten positiven Exponenten, für welchen
\[p^f \equiv 1 \Mod{m'},\] \NFolio{D82}{55}so ist
\[\varphi(m') = af, \quad n = aef,\]
und man findet, dass
\[\mathfrak{o}p = (\mathfrak{p}_1\mathfrak{p}_2 \ldots \mathfrak{p}_a)^e\]
ist, wo \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_a\) von einander verschiedene Primideale vom Grade \(f\) sind. Diese Zerlegung gilt für jede Primzahl \(p\), auch wenn sie in \(m\) nicht aufgeht und folglich durch kein Primideal-Quadrat theilbar ist (\(s = 0\), \(e = 1\)); uns interessirt aber nur der entgegengesetzte Fall \(s > 0\), und dann ist
\[\mathfrak{o}(1 - \theta^{m'}) = \mathfrak{p}_1\mathfrak{p}_2 \ldots \mathfrak{p}_a.\]
Bezeichnen wir mit \(\mathfrak{p}\) irgend eins dieser Primideale, so hat die höchste in \(p\) aufgehende Potenz von \(\mathfrak{p}\) den Exponenten
\[e = (p - 1)p^{s-1};\]
bezeichnet man ferner mit \(r\) den Exponenten der höchsten in dem Grundideal \(\mathfrak{d}\) aufgehenden Potenz von \(\mathfrak{p}\), so ist
\[\mathfrak{d} = \mathfrak{a}(1 - \theta^{m'})^r\]
wo \(\mathfrak{a}\) relatives Primideal zu \(p\) ist, und
\[r = se - \frac{e}{p - 1} = (s(p - 1) - 1)p^{s-1}.\]
Der Exponent \(e\) ist nur dann nicht durch \(p\) theilbar und zwar \(= p - 1\), wenn \(s = 1\), also \(m\) nicht theilbar durch \(p^2\) ist, und zugleich ist der Exponent \(r = e - 1 = p - 2\); ist aber \(m\) theilbar durch \(p^2\), also \(s \geqq 2\), so ist \(e\) theilbar durch \(p\), und zugleich \(r > e\), ausgenommen den Fall \(p = 2\), \(s = 2\), in welchem \(r = e = 2\) ist.

Da man \(m\) so wählen kann, dass \(s\) beliebig gross ist, so wird hierdurch unsere obige Behauptung gerechtfertigt, dass es Beispiele giebt, in welchen der Exponent \(r\) ein beliebiges, gegebenes Vielfaches \((s-1)e\) des Exponenten \(e\) überschreitet. Achtet man aber zugleich auf die höchste in \(e\) selbst aufgehende Potenz von \(p\) (welche in unserem \NFolio{D82}{56}Beispiele \(= p^{s-1}\) ist), so scheint es allerdings, als ob sich eine obere Grenze für \(r\) angeben lasse, und vielleicht gilt für beliebige Körper der Satz, dass stets \(r < se\) ist, wenn \(s - 1\) der Exponent der höchsten in \(e\) aufgehenden Potenz von \(p\) ist. Indessen wage ich hierüber keine Vermuthung zu äussern, nachdem einige flüchtige Versuche, zu einem Beweise zu gelangen, mir missglückt sind.

\selectlanguage{german}\frenchspacing
\UnitStart{K91}{1}{1891. Brief an Minkowski}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} III (Braunschweig: Vieweg, 1932), pp.~461–463}
\NFolio{K91}{461}\ChapTitle{1891. 7. 22. Herrn Dr. H. \Name{Minkowski}, Privatdoc. an d. Univ. Bonn.}
\(\ldots\) Erst in den letzten Wochen habe ich Zeit gefunden mich eingehend mit dem höchst wichtigen Satze zu beschäftigen, welchen Sie auf der ersten Seite Ihres an Herrn \Name{Hermite} gerichteten Briefes aussprechen. Der Beweis, den ich hierbei für diesen Satz gefunden habe, stimmt vermuthlich gänzlich mit dem Ihrigen überein. Er beruht wesentlich darauf, daß die Function
\[\varphi(x,y\ldots)=\left\{\text{abs. }\xi^p+\text{abs. }\eta^p+\cdots\right\}^{\frac{1}{p}}\]
die Eigenschaft
\[\varphi(x'-x'',y'-y''\ldots)\leqq\varphi(x',y'\ldots)+\varphi(x'',y''\ldots)\]
hat, und daß durch jede vorgeschriebene endliche obere Grenze von \(\varphi(x,y\ldots)\) auch alle Variabelen \(x\), \(y\ldots\) in endliche Grenzen eingeschlossen werden; bedeutet \(M\) den Minimumwerth, welchen \(\varphi(x,y\ldots)\) für irgend welche ganze rationale Zahlen \(x\), \(y\ldots\) erreichen kann, die nicht alle verschwinden, so folgt hieraus leicht, daß das über das Gebiet \(\varphi(x,y\ldots)<\frac{1}{2}M\) erstreckte Integral \(\int\int\ldots\partial x\partial y\ldots\leqq 1\) sein muß, und die Ermittelung des Integrals giebt Ihren Satz. \(\ldots\)

\ShortRule
\InnerTitle{Beweise zu meinem Briefe (1891. 7. 22) an H. \Name{Minkowski}.}
Nennt man jede Folge \(\mathfrak{p}\) von \(n\) bestimmten reellen Werten \(x\), \(y\), \(z\ldots\) einen \Sp{Punkt}, und jene Werte die \Sp{Koordinaten} von \(\mathfrak{p}\), bezeichnet man ferner mit \(\mathfrak{p}'\pm\mathfrak{p}''\) die beiden Punkte, deren Koordinaten aus denen von \(\mathfrak{p}'\) und \(\mathfrak{p}''\) durch Addition und Subtraktion \NFolio{K91}{462}gebildet sind, so wollen wir eine reelle Punkt-Funktion \(\varphi(\mathfrak{p})\) betrachten, welche durchweg der Bedingung
\[\varphi(\mathfrak{p}'-\mathfrak{p}'')\leqq\varphi(\mathfrak{p}')+\varphi(\mathfrak{p}'')\tag{1}\]
genügt und außerdem die Eigenschaft (2) besitzt, daß durch jede vorgeschriebene endliche obere Grenze von \(\varphi(\mathfrak{p})\) auch alle Koordinaten von \(\mathfrak{p}\) in endliche Grenzen eingeschlossen werden.

Setzt man in (1) für \(\mathfrak{p}''\) den Nullpunkt \(0\), dessen Koordinaten alle verschwinden, so folgt \(\varphi(0)\geqq 0\), und wenn man für \(\mathfrak{p}'\), \(\mathfrak{p}''\) einen und denselben beliebigen Punkt \(\mathfrak{p}\) setzt, so folgt
\[\varphi(\mathfrak{p})\geqq\frac{1}{2}\varphi(0)\geqq 0.\]

Aus (2) ergibt sich folgendes. Versteht man unter einem \Sp{Gitterpunkt} jeden Punkt \(\mathfrak{g}\), dessen Koordinaten ganze rationale Zahlen sind, und wählt man nach Belieben einen von Null verschiedenen Gitterpunkt \(\mathfrak{g}'\), so sind zufolge (2) die Koordinaten aller Punkte \(\mathfrak{p}\), welche der Bedingung \(\varphi(\mathfrak{p})\leqq\varphi(\mathfrak{g}')\) genügen, in endliche Grenzen eingeschlossen, und folglich befindet sich unter diesen Punkten \(\mathfrak{p}\) nur eine endliche Anzahl solcher Gitterpunkte \(\mathfrak{g}''\), die von Null verschieden sind wie \(\mathfrak{g}'\); bezeichnet man mit \(M\) den kleinsten der ihnen entsprechenden Werte \(\varphi(\mathfrak{g}'')\), so ist offenbar \(M\) überhaupt der \Sp{kleinste von allen Werten} \(\varphi(\mathfrak{g})\), die allen von Null verschiedenen Gitterpunkten \(\mathfrak{g}\) entsprechen (ob \(\varphi(0)\) ebenfalls \(\geqq M\) ist oder nicht, möge dahingestellt bleiben).

Bedeutet nun \(\mathfrak{A}\) das Gebiet aller derjenigen Punkte \(\mathfrak{a}\), welche der Bedingung
\[\varphi(\mathfrak{a})<\frac{1}{2}M\]
genügen, so besteht der in dem Briefe von mir ausgesprochene \Sp{Satz} darin, daß das über das Gebiet \(\mathfrak{A}\) erstreckte \(n\)-fache Integral
\[A=\iint\ldots\partial x\partial y\ldots\leqq 1\]
ist (der Satz hat natürlich nur dann Wert, wenn das Gebiet \(\mathfrak{A}\) \Sp{existiert} und ein von Null verschiedenes Integral \(A\) erzeugt).

Der \Sp{Beweis} beruht lediglich auf folgender Eigenschaft des Gebietes \(\mathfrak{A}\): Bedeutet, wenn \(\mathfrak{p}\) ein bestimmter Punkt ist, das Zeichen \(\mathfrak{p}+\mathfrak{A}\) den Inbegriff aller Punkte \(\mathfrak{p}+\mathfrak{a}\), welche allen Punkten \(\mathfrak{a}\) des Gebietes \(\mathfrak{A}\) entsprechen, so haben, wenn \(\mathfrak{g}'\), \(\mathfrak{g}''\) zwei \Sp{verschiedene} Gitterpunkte sind, die beiden Gebiete \(\mathfrak{g}'+\mathfrak{A}\) und \(\mathfrak{g}''+\mathfrak{A}\) keinen gemeinschaftlichen Punkt. Dies folgt unmittelbar aus (1); wäre nämlich \NFolio{K91}{463}\(\mathfrak{g}'+\mathfrak{a}'=\mathfrak{g}''+\mathfrak{a}''\), wo \(\mathfrak{a}'\), \(\mathfrak{a}''\) Punkte in \(\mathfrak{A}\) bedeuten, so wäre \(\mathfrak{g}=\mathfrak{g}''-\mathfrak{g}'=\mathfrak{a}'-\mathfrak{a}''\) ein von Null verschiedener Gitterpunkt, und da \(\varphi(\mathfrak{a}')\) und \(\varphi(\mathfrak{a}'')<\frac{1}{2}M\), so wäre zufolge (1)
\[\varphi(\mathfrak{g})=\varphi(\mathfrak{a}'-\mathfrak{a}'')\leqq\varphi(\mathfrak{a}')+\varphi(\mathfrak{a}'')<M,\]
was im Widerspruch mit der Definition von \(M\) steht.

Aus dieser Eigenschaft des Gebietes \(\mathfrak{A}\) und daraus, daß zufolge (2) die Koordinaten aller Punkte \(\mathfrak{a}\) absolut kleiner als eine endliche positive Konstante \(a\) sind, ergibt sich unser Satz auf folgende einfache Weise. Es sei \(k\) eine beliebige natürliche Zahl, so konstruieren wir für jeden der \((2k+1)^n\) Gitterpunkte \(\mathfrak{g}\), deren Koordinaten absolut \(\leqq k\) sind, das Gebiet \(\mathfrak{g}+\mathfrak{A}\), dessen \Sp{Inhalt} das von \(\mathfrak{g}\) unabhängige Integral \(A\) ist. Konstruiert man ferner das Gebiet \(\mathfrak{P}\) aller derjenigen Punkte, deren Koordinaten absolut \(\leqq k+a\) sind, und dessen Inhalt \(=(2k+2a)^n\) ist, so bildet die Gesamtheit jener Gebiete \(\mathfrak{g}+\mathfrak{A}\), von denen je zwei keinen gemeinsamen Punkt haben, einen echten Teil von \(\mathfrak{P}\), und folglich ist
\[(2k+1)^nA<(2k+2a)^n,\quad A<\left(\frac{2k+2a}{2k+1}\right)^n;\]
da \(A\) und \(a\) feste Größen sind, während \(k\) beliebig groß gewählt werden darf, so folgt \(A\leqq 1\), w. z. b. w. \(\ldots\)

\selectlanguage{german}\frenchspacing
\UnitStart{G92}{1}{1892a. Ein arithmetischer Satz von Gauß}{1}
\Source{\emph{Mitteilungen der Deutschen mathematischen Gesellschaft in Prag} (1892), pp.~1–11; here after the \emph{Gesammelte mathematische Werke} II (1931), pp.~28–38}
\NFolio{G92}{28}\ChapTitle{Über einen arithmetischen Satz von Gauß.}
\Head{\SecMark{G92-s1}{§ 1}§ 1.}
Die folgenden Betrachtungen beziehen sich auf den im Art. 42 der Disquisitiones Arithmeticae enthaltenen Satz:

I. \Sp{Wenn die Koeffizienten der beiden ganzen Funktionen}
\[\begin{aligned} P &= x^m+p_1x^{m-1}+p_2x^{m-2}+\cdots+p_m, \\ Q &= x^n+q_1x^{n-1}+q_2x^{n-2}+\cdots+q_n \end{aligned}\]
\Sp{der Variablen} \(x\) \Sp{rationale, aber nicht sämtlich ganze Zahlen sind, so können auch die Koeffizienten ihres Produkts}
\[PQ=x^{m+n}+r_1x^{m+n-1}+\cdots+r_{m+n}\]
\Sp{nicht sämtlich ganze Zahlen sein.}

Derselbe kommt meines Wissens nur ein einziges Mal, nämlich im Art. 341 zur Anwendung, und für diese Anwendung reicht die obige Fassung auch vollständig aus. Aber bei näherer Prüfung erkennt man leicht, daß der im Art. 42 enthaltene \Sp{Beweis} eine viel größere Tragweite besitzt, als diese Fassung des Satzes erkennen läßt. Um dies ganz deutlich zu machen, wollen wir mit \(p'\), \(q'\), \(r'\) bzw. die Nenner der in den Funktionen \(P\), \(Q\), \(PQ\) auftretenden, in den kleinsten Zahlen ausgedrückten Koeffizienten \(p\), \(q\), \(r\) und mit \(h\) irgendeine Primzahl bezeichnen; ist nun unter den Nennern \(p'\) mindestens einer durch die Potenz \(h^\mu\), aber keiner durch \(h^{\mu+1}\) teilbar, und ist ebenso mindestens einer der Nenner \(q'\) durch \(h^\nu\), aber keiner durch \(h^{\nu+1}\) teilbar, so zeigt Gauß, daß mindestens einer der Nenner \(r'\) durch die Potenz \(h^{\mu+\nu}\) teilbar ist, und hiermit ist der obige Satz bewiesen, weil es (nach Annahme) mindestens eine Primzahl \(h\) gibt, für welche \(\mu+\nu>0\) ist. Um aber von dem, was Gauß bewiesen hat, nichts zu opfern, wollen wir mit \(a_0\) das kleinste gemeinsame \NFolio{G92}{29}Vielfache der Nenner \(p'\), mit \(b_0\) dasjenige der Nenner \(q'\), mit \(c_0\) dasjenige der Nenner \(r'\) bezeichnen; nach der bekannten Regel für die Bildung des kleinsten gemeinsamen Vielfachen von gegebenen Zahlen sind dann \(h^\mu\), \(h^\nu\) und (weil offenbar keiner der Nenner \(r'\) durch \(h^{\mu+\nu+1}\) teilbar sein kann) \(h^{\mu+\nu}\) die höchsten Potenzen von \(h\), welche bzw. in \(a_0\), \(b_0\) und \(c_0\) aufgehen; und weil Ähnliches für jede Primzahl gilt, so folgt hieraus offenbar
\[a_0b_0=c_0,\]
während im obigen Satze nur behauptet wird, daß \(c_0\) gewiß nicht \(=1\) sein kann, wenn mindestens eine der beiden Zahlen \(a_0\), \(b_0>1\) ist.

Multipliziert man nun eine Funktion \(P\), deren höchster Koeffizient \(=1\) ist, mit dem Generalnenner \(a_0\) der übrigen (oder auch aller) Koeffizienten, so entsteht immer eine sogenannte \Sp{ursprüngliche} (primitive) Funktion, d. h. eine Funktion
\[A=a_0x^m+a_1x^{m-1}+a_2x^{m-2}+\cdots+a_m,\]
deren Koeffizienten ganze Zahlen ohne gemeinsamen Teiler sind; und umgekehrt, dividiert man eine ursprüngliche Funktion \(A\) durch ihren höchsten Koeffizienten \(a_0\), so entsteht eine Funktion \(P\), deren höchster Koeffizient \(=1\) und deren übrige Koeffizienten den Generalnenner \(a_0\) haben. Aus dieser Bemerkung ergibt sich sofort, daß der von Gauß bewiesene Satz \(a_0b_0=c_0\) auch in folgender Form ausgesprochen werden kann:

II. \Sp{Das Produkt von zwei ursprünglichen Funktionen ist wieder eine ursprüngliche Funktion.}

Versteht man ferner unter dem \Sp{Teiler} einer mit beliebigen \Sp{ganzen} rationalen Koeffizienten behafteten Funktion den größten gemeinsamen Teiler dieser Koeffizienten, so ist jede solche Funktion offenbar das Produkt aus ihrem Teiler und aus einer ursprünglichen Funktion, und der vorstehende Satz nimmt folgende Form an, in welcher ich ihn gelegentlich\Fn{Daß dieser naheliegende und so leicht zu beweisende Satz schon vor mir von anderen ausgesprochen sein mag, ist zwar sehr wahrscheinlich, aber ich habe keine solche Stelle finden können.} in \Name{Dirichlets} Vorlesungen über Zahlentheorie (S. 466 der zweiten, S. 545 der dritten Auflage) erwähnt habe:

III. \Sp{Der Teiler eines Produktes von zwei Funktionen ist das Produkt aus den Teilern der beiden Faktoren.}

\NFolio{G92}{30}Offenbar gilt derselbe Satz auch für Funktionen mit \Sp{gebrochenen} rationalen Koeffizienten, wenn man unter dem \Sp{Teiler} einer solchen Funktion \(F\) diejenige vollständig bestimmte (positive) Zahl \(t\) versteht, für welche der Quotient \(F:t\) eine ursprüngliche Funktion wird; dann sind z. B. die Teiler der oben mit \(P\), \(Q\), \(PQ\) bezeichneten Funktionen die umgekehrten Werte von \(a_0\), \(b_0\), \(c_0\), und der Satz besteht wieder in der Gleichung \(c_0=a_0b_0\). Man findet ferner leicht, daß der Satz für Produkte von beliebig vielen Faktoren und für Funktionen von beliebig vielen unabhängigen Variablen gilt. Statt aber auf solche Verallgemeinerungen einzugehen, ziehe ich es vor, dem Satze noch eine andere gleichwertige Form zu geben, welche insofern einfacher und deshalb leichter auf höhere Zahlengebiete zu übertragen ist, als in ihr der Begriff des Teilers gar nicht mehr auftritt:

IV. \Sp{Sind alle Koeffizienten} \(a\) \Sp{der Funktion} \(A\) \Sp{und alle Koeffizienten} \(b\) \Sp{der Funktion} \(B\) \Sp{rationale Zahlen, und sind alle Koeffizienten} \(c\) \Sp{des Produktes} \(AB\) \Sp{ganze Zahlen, so sind auch alle Produkte} \(ab\) \Sp{ganze Zahlen.}

Um dies zu beweisen, bezeichne ich mit \(\alpha\), \(\beta\) die Teiler der Funktionen \(A=\alpha A'\), \(B=\beta B'\) und mit \(a'\), \(b'\) alle Koeffizienten der ursprünglichen Funktionen \(A'\), \(B'\); jedes Produkt \(ab\) ist dann von der Form \((\alpha a')(\beta b')\), und weil \(\alpha\beta\) (nach II oder III) der Teiler der Funktion \(AB\) ist, diese aber (nach Annahme) lauter ganze Koeffizienten \(c\) hat, so ist \(\alpha\beta\) und folglich auch jedes Produkt \(ab\) eine ganze Zahl, w. z. b. w.

Ebenso leicht ist es, aus diesem Satze IV umgekehrt den Satz II oder III abzuleiten, ohne nochmals auf den Nerv des Beweises von Gauß, also auf die Bildung der Koeffizienten eines Produktes aus denen der Faktoren zurückzugehen. Wäre nämlich ein Produkt aus zwei ursprünglichen Funktionen \(A\), \(B\), deren Koeffizienten mit \(a\), \(b\) bezeichnet werden mögen, keine ursprüngliche Funktion, wären also alle (offenbar ganzen) Koeffizienten von \(AB\) durch eine Primzahl \(h\) teilbar, so müßten, weil dann das Produkt \(\frac{A}{h}\cdot B\) lauter ganze Koeffizienten hätte, alle Produkte \(\frac{a}{h}\cdot b\) (nach IV) ganze Zahlen sein, was offenbar nicht der Fall ist, weil sowohl in \(A\) als auch in \(B\) sich mindestens ein durch \(h\) nicht teilbarer Koeffizient \(a\), \(b\) findet.

Der Satz IV ist daher vollkommen gleichwertig mit dem Satze II oder III; aber jeder dieser Sätze ist schärfer als der Satz I.

\NFolio{G92}{31}\Head{\SecMark{G92-s2}{§ 2}§ 2.}
Ich gehe nun dazu über, den Satz in der Weise zu verallgemeinern, daß die Koeffizienten, welche bisher als \Sp{rational} angenommen waren, beliebige \Sp{algebraische} Zahlen sein dürfen. Unter einer algebraischen Zahl verstehe ich jede Wurzel einer Gleichung mit rationalen Koeffizienten, und ich nenne sie eine ganze algebraische Zahl oder kürzer eine \Sp{ganze Zahl}, wenn unter den unendlich vielen Gleichungen, deren Wurzel sie ist, es auch eine solche gibt, deren höchster Koeffizient \(=1\) und deren übrige Koeffizienten ganze rationale Zahlen sind (Dirichlets Zahlentheorie, Aufl. 2 und 3, \Go{de-V71-s160}{§ 160}). Hieraus ergeben sich sofort die a. a. O. bewiesenen Sätze:

1. Die Summen, Differenzen, Produkte von je zwei ganzen Zahlen sind ganze Zahlen.

2. Jede Wurzel einer Gleichung, deren höchster Koeffizient \(=1\) und deren übrige Koeffizienten ganze Zahlen sind, ist eine ganze Zahl.

Aus diesen beiden Sätzen leiten wir leicht noch den folgenden ab:

3. Eine Zahl \(a\) ist gewiß eine ganze Zahl, wenn es ein endliches System von Zahlen \(\mu_1\), \(\mu_2\ldots\mu_n\) gibt, die nicht sämtlich verschwinden und deren jede \((\mu_r)\) durch Multiplikation mit \(a\) ein Produkt von der Form
\[a\mu_r=z_1^{(r)}\mu_1+z_2^{(r)}\mu_2+\cdots+z_n^{(r)}\mu_n\]
gibt, wo alle mit \(z\) bezeichneten Koeffizienten ganze Zahlen sind.

Denn durch Elimination der \(n\) Größen \(\mu_r\) aus diesen \(n\) homogenen linearen Gleichungen ergibt sich bekanntlich die Gleichung
\[\begin{vmatrix} z_1'-a, & z_2' & \ldots & z_n' \\ z_1'', & z_2''-a & \ldots & z_n'' \\ \hdotsfor{4} \\ z_1^{(n)}, & z_2^{(n)} & \ldots & z_n^{(n)}-a \end{vmatrix}=0;\]
entwickelt man die Determinante nach Potenzen von \(a\), so erhält man eine Gleichung von der Form
\[a^n+y_1a^{n-1}+y_2a^{n-2}+\cdots+y_n=0,\]
deren Koeffizienten \(y_1\), \(y_2\ldots y_n\) durch Addition, Subtraktion, Multiplikation aus den ganzen Zahlen \(z\) entstehen und folglich (nach 1.) ebenfalls ganze Zahlen sind, und hieraus folgt (nach 2.), daß auch \(a\) eine ganze Zahl ist, w. z. b. w.

\NFolio{G92}{32}Mit Hilfe der in dem genannten Werke begründeten allgemeinen Zahlentheorie, die sich auf die Begriffe des endlichen \Sp{Zahlenkörpers} und der ihm angehörenden \Sp{Ideale} stützt, ist es nun leicht, den obigen Satz III auf Funktionen mit beliebigen algebraischen Koeffizienten zu übertragen. Sind nämlich die Koeffizienten der beiden Funktionen
\[\begin{aligned} A &= a_0x^m+a_1x^{m-1}+\cdots+a_m, \\ B &= b_0x^n+b_1x^{n-1}+\cdots+b_n \end{aligned}\]
und folglich auch diejenigen ihres Produktes
\[AB=c_0x^{m+n}+c_1x^{m+n-1}+\cdots+c_{m+n}\]
ganze Zahlen eines endlichen Körpers \(\Omega\), und bedeutet \(\mathfrak{p}\) irgendein Primideal in \(\Omega\), so ergibt sich in ganz ähnlicher Art wie bei dem Beweise von \Name{Gauß}, daß die höchste in allen Koeffizienten \(c\) aufgehende Potenz von \(\mathfrak{p}\) gleich \(\mathfrak{p}^{\mu+\nu}\) ist, wo \(\mathfrak{p}^\mu\) die höchste in allen Zahlen \(a\), und \(\mathfrak{p}^\nu\) die höchste in allen Zahlen \(b\) enthaltene Potenz ist; sind nämlich \(r\), \(s\) die kleinsten Indizes, für welche \(a_r\) nicht durch \(\mathfrak{p}^{\mu+1}\) und \(b_s\) nicht durch \(\mathfrak{p}^{\nu+1}\) teilbar ist, so kann der Koeffizient \(c_{r+s}\) gewiß nicht durch \(\mathfrak{p}^{\mu+\nu+1}\) teilbar sein, weil er ein Aggregat von Produkten \(ab\) ist, die alle, mit Ausnahme des einzigen Gliedes \(a_rb_s\), durch \(\mathfrak{p}^{\mu+\nu+1}\) teilbar sind. Hiermit ist aber nach den Prinzipien der Idealtheorie wirklich bewiesen, daß der \Sp{Teiler} des Produktes \(AB\)\Sic{d060} d. h. der größte gemeinsame Idealteiler aller Koeffizienten \(c\), das Produkt aus den Teilern von \(A\) und \(B\) ist.

Aber welche weit ausgedehnte Theorie gehört dazu, um diesen Satz beweisen, ja um ihn nur mit Verständnis aussprechen zu können! Ganz anders verhält es sich mit der folgenden Verallgemeinerung des Satzes IV, die nur den obigen einfachen Begriff der ganzen Zahl aber gar nichts von Körpern oder Idealen voraussetzt:

V. \Sp{Wenn das Produkt aus zwei Funktionen} \(A\), \(B\) \Sp{lauter ganze Koeffizienten besitzt, so ist jedes aus einem Koeffizienten von} \(A\) \Sp{und einem Koeffizienten von} \(B\) \Sp{gebildete Produkt eine ganze Zahl.}

Dieser Satz ist zwar für den Kenner der Idealtheorie wieder gleichwertig mit der eben besprochenen Verallgemeinerung des Satzes III, aber seine viel einfachere Form läßt auch die Möglichkeit eines einfacheren Beweises vermuten. Die Herstellung eines solchen \NFolio{G92}{33}Beweises bildet den eigentlichen Gegenstand der vorliegenden Abhandlung, und dies wird wohl im Hinblick auf die zahlreichen Anwendungen, welche der Satz V gestattet, hinreichend gerechtfertigt erscheinen.

\Head{\SecMark{G92-s3}{§ 3}§ 3.}
Am kürzesten gelangt man zu dem gewünschten Ziele, indem man sich auf den folgenden speziellen Fall stützt:

VI. \Sp{Wenn die ganze Funktion} \(f(x)\) \Sp{lauter ganze Koeffizienten hat, und wenn} \(\omega\) \Sp{irgendeine Wurzel der Gleichung} \(f(\omega)=0\) \Sp{bedeutet, so hat auch die ganze Funktion}
\[f_1(x)=\frac{f(x)}{x-\omega}\]
\Sp{lauter ganze Koeffizienten.}

Um dies zu beweisen, setzen wir
\[\begin{aligned} f(x) &= c_0x^k+c_1x^{k-1}+\cdots+c_k, \\ f_1(x) &= a_0x^{k-1}+a_1x^{k-2}+\cdots+a_{k-1}, \end{aligned}\]
woraus
\[a_r=c_0\omega^r+c_1\omega^{r-1}+\cdots+c_r\]
folgt. Multipliziert man nun einen bestimmten solchen Koeffizienten \(a_r\) mit jeder der \(k\) Potenzen \(1\), \(\omega\), \(\omega^2\ldots\omega^{k-1}\), so erhält man
\[a_r\omega^s=c_0\omega^{r+s}+c_1\omega^{r+s-1}+\cdots+c_r\omega^s;\]
ist der Exponent \(s\) eine der \(k-r\) Zahlen \(0\), \(1\), \(2\ldots k-r-1\), also \(r+s<k\), so behalten wir diese Form des Produktes bei; ist aber der Exponent \(s\) eine der \(r\) Zahlen \(k-r\), \(k-r+1\ldots k-1\), so multiplizieren wir die Gleichung
\[f(\omega)=c_0\omega^k+c_1\omega^{k-1}+\cdots+c_k=0\]
mit \(\omega^{r+s-k}\), wodurch sich die andere Form
\[a_r\omega^s=-c_{r+1}\omega^{s-1}-c_{r+2}\omega^{s-2}-\cdots-c_k\omega^{s+r-k}\]
ergibt; da mithin alle diese Produkte \(a_r\omega^s\) in der Form
\[z_1\omega^{k-1}+z_2\omega^{k-2}+\cdots+z_k\]
darstellbar sind, wo die Koeffizienten \(z\) ganze Zahlen bedeuten, so ist (nach 3. in \Go{de-G92-s2}{§ 2}) auch jeder Koeffizient \(a_r\) eine ganze Zahl, w. z. b. w.

Durch wiederholte Anwendung dieses Satzes ergibt sich offenbar folgendes. Wenn die Funktion
\[f(x)=c_0(x-\omega_1)(x-\omega_2)\ldots(x-\omega_k)\] \NFolio{G92}{34}lauter ganze Koeffizienten hat, so behält sie diese Eigenschaft nach Division durch beliebig viele der Faktoren ersten Grades \((x-\omega)\); der letzte Koeffizient einer so erhaltenen Funktion ist (abgesehen vom Vorzeichen) immer von der Form \(c_0\omega'=c_0\omega_r\omega_s\omega_t\ldots\), wo \(r\), \(s\), \(t\ldots\) irgendwelche voneinander verschiedene Indizes aus der Reihe \(1\), \(2\ldots k\) bedeuten, also \(\omega'\) jedes beliebige Glied des entwickelten Produktes
\[(1+\omega_1)(1+\omega_2)\ldots(1+\omega_k)\]
sein kann. \Sp{Alle Produkte von der Form} \(c_0\omega'\) \Sp{sind also ganze Zahlen.}

Und hieraus folgt leicht der zu beweisende Satz V. Denken wir uns nämlich die Funktion \(f(x)\) auf irgendeine Weise in zwei Faktoren \(A\), \(B\) zerlegt, und setzen
\[\begin{aligned} A &= a_0(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_m), \\ B &= b_0(x-\beta_1)(x-\beta_2)\ldots(x-\beta_n), \end{aligned}\]
so ist \(a_0b_0=c_0\), \(m+n=k\), und der Komplex der \(m+n\) Zahlen \(\alpha\), \(\beta\) ist identisch mit dem Komplex der \(k\) Zahlen \(\omega\). Bezeichnen wir daher mit \(\alpha'\) jedes Glied des entwickelten Produktes
\[(1+\alpha_1)(1+\alpha_2)\ldots(1+\alpha_m),\]
ebenso mit \(\beta'\) jedes Glied des entwickelten Produktes
\[(1+\beta_1)(1+\beta_2)\ldots(1+\beta_n),\]
so sind die Produkte \(\alpha'\beta'\) identisch mit den Zahlen \(\omega'\), und folglich ist jedes Produkt \(a_0\alpha'.b_0\beta'=c_0\omega'\), also eine ganze Zahl. Da nun jeder Koeffizient \(a\) der Funktion \(A\) (abgesehen vom Vorzeichen) ein Aggregat von Produkten \(a_0\alpha'\) und ebenso jeder Koeffizient \(b\) der Funktion \(B\) ein Aggregat von Produkten \(b_0\beta'\) ist, so ist jedes Produkt \(ab\) auch ein Aggregat von Produkten \(a_0\alpha'.b_0\beta'\), also eine Summe von ganzen Zahlen und folglich (nach 1. in \Go{de-G92-s2}{§ 2}) ebenfalls eine ganze Zahl, w. z. b. w.

Man sieht leicht, daß der nunmehr bewiesene Satz V auch für Produkte von beliebig vielen Faktoren gilt. Sind \(a\), \(b\), \(c\) die Koeffizienten der drei Funktionen \(A\), \(B\), \(C\), so wird, wenn das Produkt \(ABC=(AB)C\) lauter ganze Koeffizienten hat, nach V auch jede Funktion \((AB)c\), also auch jedes Produkt \(A(Bc)\) ganze Koeffizienten haben, woraus nach V wieder folgt, daß die Produkte \(a(bc)\) ganze Zahlen sind; und so kann man offenbar fortfahren. Übrigens leuchtet \NFolio{G92}{35}ein, daß man den obigen Beweis auch ohne weiteres für Produkte von beliebig vielen Faktoren hätte führen können.

Ebenso würde die Übertragung des Satzes auf den Fall, wo die Koeffizienten nicht Zahlen, sondern algebraische Funktionen von veränderlichen Größen sind, keine neue Schwierigkeit darbieten, und in dieser Allgemeinheit kann der Satz sehr wohl dazu dienen, die Betrachtungen, welche \Name{Kronecker} in § 14 seiner „Grundzüge einer arithmetischen Theorie der algebraischen Größen“ (1882) entwickelt hat, zu vereinfachen und zu vervollständigen. Der in dieser gedankenreichen Abhandlung herrschenden Auffassung der arithmetisch-algebraischen Probleme würde freilich der obige Beweis des Satzes V insofern wohl nicht vollkommen entsprechen, als in ihm die Zerlegbarkeit der Funktion \(f(x)\) in Faktoren ersten Grades vorausgesetzt wird. Aus diesem Grunde will ich zum Schluß noch einen ganz anderen Beweis des Satzes V mitteilen, in welchem diese Zerlegbarkeit durchaus nicht benutzt wird.

\Head{\SecMark{G92-s4}{§ 4}§ 4.}
Der Gang des neuen Beweises läßt sich am einfachsten darstellen, wenn man einige wenige Begriffe aus der Theorie der \Sp{Moduln} entlehnt. Ein System \(\mathfrak{a}\) von Zahlen \(\alpha\) nenne ich einen \Sp{Modul}\Fn{Dirichlets Zahlentheorie, Aufl. 2, \Go{de-V71-s161}{§ 161}.}, wenn die Summen und Differenzen von je zwei solchen Zahlen \(\alpha\) wieder demselben System \(\mathfrak{a}\) angehören. Sind alle diese Zahlen \(\alpha\) auch in dem Modul \(\mathfrak{d}\) enthalten, so heißt \(\mathfrak{a}\) \Sp{teilbar} durch \(\mathfrak{d}\); sind zwei Moduln \(\mathfrak{a}\), \(\mathfrak{d}\) gegenseitig durch einander teilbar, so sind sie identisch, was durch \(\mathfrak{a}=\mathfrak{d}\) bezeichnet wird. Bedeutet \(\alpha\) jede Zahl des Moduls \(\mathfrak{a}\), ebenso \(\beta\) jede Zahl des Moduls \(\mathfrak{b}\), so bilden alle Produkte \(\alpha\beta\) und alle Summen solcher Produkte wieder einen Modul, welcher das \Sp{Produkt} von \(\mathfrak{a}\) und \(\mathfrak{b}\) heißt und mit \(\mathfrak{a}\mathfrak{b}\) bezeichnet wird. Ist \(\mathfrak{a}\) teilbar durch \(\mathfrak{d}\), so ist offenbar \(\mathfrak{a}\mathfrak{b}\) teilbar durch \(\mathfrak{d}\mathfrak{b}\)\Sic{d061} Ebenso kann man Produkte von beliebig vielen Moduln und Potenzen von Moduln bilden, und es gelten hierbei dieselben Multiplikationsgesetze wie bei Produkten von Zahlen.

Wir brauchen uns hier nur mit sogenannten \Sp{endlichen} Moduln zu beschäftigen. Sind \(a_0\), \(a_1\), \(a_2\ldots a_m\) irgendwelche bestimmte Zahlen, \NFolio{G92}{36}während \(x_0\), \(x_1\), \(x_2\ldots x_m\) willkürliche rationale ganze Zahlen bedeuten, so bilden alle in der Form
\[\alpha=a_0x_0+a_1x_1+a_2x_2+\cdots+a_mx_m \tag{1}\]
darstellbaren Zahlen \(\alpha\) einen solchen endlichen Modul \(\mathfrak{a}\), der durch das Symbol
\[\mathfrak{a}=[a_0, a_1, a_2\ldots a_m] \tag{2}\]
bezeichnet wird; das System der Zahlen \(a_0\), \(a_1\ldots a_m\) heißt eine \Sp{Basis} von \(\mathfrak{a}\), und diese Zahlen selbst heißen die \Sp{Glieder} oder \Sp{Elemente} dieser Basis. Offenbar kann die Basis eines endlichen Moduls \(\mathfrak{a}\) in unendlich viele, äußerlich verschiedene Formen gebracht werden, ohne die geringste Änderung des gesamten Zahleninhalts von \(\mathfrak{a}\); z. B. darf man das erste Glied \(a_0\), indem man alle anderen beibehält, durch jede Zahl von der Form (1) ersetzen, in welcher \(x_0=\pm1\) ist. Wenn nun
\[\mathfrak{b}=[b_0, b_1\ldots b_n] \tag{3}\]
ebenfalls ein endlicher Modul ist, so gilt dasselbe offenbar auch von dem Produkt \(\mathfrak{a}\mathfrak{b}\), und zwar ist
\[\mathfrak{a}\mathfrak{b}=[p_0, p_1\ldots], \tag{4}\]
wo die Zahlen \(p_0\), \(p_1\ldots\) alle Produkte von der Form \(a_rb_s\) bedeuten.

Ebenso leuchtet ein, daß auch jede Potenz des endlichen Moduls (2) wieder ein endlicher Modul ist; die Basis einer solchen Potenz
\[\mathfrak{a}^{n+1}=[\alpha_0, \alpha_1, \alpha_2\ldots]\]
besteht aus allen Produkten \(\alpha\) von \(n+1\) gleichen oder verschiedenen Faktoren aus der Reihe \(a_0\), \(a_1\ldots a_m\); die Anzahl dieser Produkte \(\alpha\) ist bekanntlich
\[\frac{\Pi(m+n+1)}{\Pi(m)\Pi(n+1)}.\]
Für unseren Zweck ist aber eine Transformation dieser Basis in eine andere erforderlich, deren Glieder gewisse aus den Größen \(a_0\), \(a_1\ldots a_m\) gebildete Determinanten sind. Der Kürze halber wollen wir mit \(r\) irgendeine Kombination von \(n+1\) verschiedenen, der Größe nach geordneten Indizes
\[r_0<r_1<r_2\cdots<r_n \tag{\(r\)}\]
bezeichnen, welche der Reihe der \(m+n+1\) Zahlen
\[0, 1, 2\ldots(m+n)\] \NFolio{G92}{37}angehören; dann ist zugleich
\[r_0\leqq r_1-1\leqq r_2-2\cdots\leqq r_n-n,\]
und diese \(n+1\) Zahlen \(r_\nu-\nu\) gehören alle der Reihe der \(m+1\) Zahlen
\[0, 1, 2\ldots m\]
an; jeder Kombination \(r\) entspricht daher ein bestimmtes Produkt
\[\alpha_r=a_{r_0}a_{r_1-1}a_{r_2-2}\ldots a_{r_n-n},\]
und umgekehrt leuchtet ein, daß jedes Produkt \(\alpha\), also jedes Glied der Basis von \(\mathfrak{a}^{n+1}\), aus einer und nur aus einer einzigen Kombination \(r\) entspringt. Ist ferner \(s\) eine von \(r\) verschiedene Kombination
\[s_0<s_1<s_2\cdots<s_n, \tag{\(s\)}\]
so können die Differenzen \(r_0-s_0\), \(r_1-s_1\ldots r_n-s_n\) nicht alle verschwinden, und wir wollen von den beiden entsprechenden Gliedern \(\alpha_r\), \(\alpha_s\) das erste als das höhere, das zweite als das niedrigere ansehen, wenn die erste nicht verschwindende dieser Differenzen positiv ausfällt; offenbar ordnen sich dann alle Glieder \(\alpha\) ihrer Höhe nach in eine bestimmte Folge der Art, daß, wenn von drei Gliedern \(\alpha_r\), \(\alpha_s\), \(\alpha\)\Sic{d062} das erste höher als das zweite und dieses höher als das dritte ist, gewiß das erste auch höher als das letzte ist; von allen Gliedern \(\alpha\) ist \(a_m^{n+1}\) das höchste, \(a_0^{n+1}\) das niedrigste.

Indem wir ferner festsetzen, daß \(a_i=0\) sein soll, so oft der Index \(i\) nicht in der Reihe der \(m+1\) Zahlen \(0\), \(1\), \(2\ldots m\) enthalten ist, lassen wir jeder Kombination \(r\), also jedem Produkte \(\alpha_r\) eine bestimmte Determinante
\[\alpha_r'=\begin{vmatrix} a_{r_0} & a_{r_0-1} & \ldots & a_{r_0-n} \\ a_{r_1} & a_{r_1-1} & \ldots & a_{r_1-n} \\ \hdotsfor{4} \\ a_{r_n} & a_{r_n-1} & \ldots & a_{r_n-n} \end{vmatrix}\]
entsprechen. Dieselbe ist ein Aggregat von lauter Produkten \(\alpha\), unter denen sich das Hauptglied \(\alpha_r\) befindet, und man kann beweisen --- was wir der Kürze halber dem Leser überlassen müssen --- daß alle anderen Glieder \Sp{niedriger} als \(\alpha_r\) sind. Hieraus folgt mit Rücksicht auf eine frühere Bemerkung, daß man die aus den Produkten \(\alpha_0\), \(\alpha_1\ldots\) bestehende Basis des Moduls \(\mathfrak{a}^{n+1}\) schrittweise, indem man immer \(\alpha_r\) durch \(\alpha_r'\) ersetzt, in eine neue Basis transformieren kann, welche aus den sämtlichen Determinanten \(\alpha_r'\) besteht, daß also
\[\mathfrak{a}^{n+1}=[\alpha_0', \alpha_1'\ldots]\] \NFolio{G92}{38}ist. Mit Hilfe dieser Transformation kann man leicht den folgenden Satz beweisen:

VII. \Sp{Bildet man aus den Koeffizienten der drei ganzen Funktionen}
\[\begin{aligned} A &= a_0x^m+a_1x^{m-1}+\cdots+a_m, \\ B &= b_0x^n+b_1x^{n-1}+\cdots+b_n, \\ AB &= c_0x^{m+n}+c_1x^{m+n-1}+\cdots+c_{m+n} \end{aligned}\]
\Sp{die drei endlichen Moduln}
\[\begin{aligned} \mathfrak{a} &= [a_0, a_1\ldots a_m], \\ \mathfrak{b} &= [b_0, b_1\ldots b_n], \\ \mathfrak{c} &= [c_0, c_1\ldots c_{m+n}], \end{aligned}\]
\Sp{so ist}
\[\mathfrak{a}^{n+1}\mathfrak{b}=\mathfrak{a}^n\mathfrak{c}, \quad \mathfrak{a}\mathfrak{b}^{m+1}=\mathfrak{b}^m\mathfrak{c}.\]

\Sp{Beweis}. Aus der Bildungsweise der Koeffizienten
\[c_i=a_ib_0+a_{i-1}b_1+\cdots+a_{i-n}b_n\]
geht zunächst hervor, daß der Modul \(\mathfrak{c}\) durch \(\mathfrak{a}\mathfrak{b}\) und folglich \(\mathfrak{a}^n\mathfrak{c}\) durch \(\mathfrak{a}^{n+1}\mathfrak{b}\) \Sp{teilbar} ist. Setzt man ferner für \(i\) die in einer bestimmten Kombination \(r\) enthaltenen Indizes \(r_0\), \(r_1\ldots r_n\), so ergibt sich, daß alle Produkte \(\alpha_r'b_\nu\) in der Form
\[\alpha_{r,0}'c_{r_0}+\alpha_{r,1}'c_{r_1}\cdots+\alpha_{r,n}'c_{r_n}\]
darstellbar sind, wo \(\alpha_{r,0}'\), \(\alpha_{r,1}'\ldots\alpha_{r,n}'\) gewisse Unterdeterminanten \(n^{\text{ten}}\) Grades von \(\alpha_r'\) bedeuten und folglich in dem Modul \(\mathfrak{a}^n\) enthalten sind. Mithin ist jedes Produkt \(\alpha_r'b_\nu\) in \(\mathfrak{a}^n\mathfrak{c}\) enthalten, und da die Determinanten \(\alpha_r'\) eine Basis von \(\mathfrak{a}^{n+1}\) und die Zahlen \(b_\nu\) eine Basis von \(\mathfrak{b}\) bilden, so ist das Produkt \(\mathfrak{a}^{n+1}\mathfrak{b}\) \Sp{teilbar} durch \(\mathfrak{a}^n\mathfrak{c}\) und folglich \(\mathfrak{a}^{n+1}\mathfrak{b}=\mathfrak{a}^n\mathfrak{c}\), w. z. b. w.

Aus diesem ganz allgemeinen Satze, in welchem über die Beschaffenheit der Koeffizienten \(a\), \(b\), \(c\) gar nichts vorausgesetzt wird, ergibt sich nun unmittelbar unser Satz V. Bilden nämlich die Zahlen \(\mu_1\), \(\mu_2\ldots\mu_k\) eine Basis des Moduls \(\mathfrak{a}^n\), so sind alle Produkte
\[ab\mu_1, ab\mu_2\ldots ab\mu_k\]
in \((\mathfrak{a}\mathfrak{b})\mathfrak{a}^n\), d. h. in \(\mathfrak{a}^n\mathfrak{c}\) enthalten, also von der Form
\[z_1\mu_1+z_2\mu_2+\cdots+z_k\mu_k,\]
wo \(z_1\), \(z_2\ldots z_k\) Zahlen des Moduls \(\mathfrak{c}\) bedeuten. Setzen wir also jetzt (wie in V) voraus, daß alle Koeffizienten \(c\) \Sp{ganze} Zahlen sind, so gilt dasselbe (nach 1. in \Go{de-G92-s2}{§ 2}) auch von diesen Zahlen \(z_1\), \(z_2\ldots z_k\) und folglich (nach 3. in \Go{de-G92-s2}{§ 2}) auch von jedem Produkt \(ab\), w. z. b. w.

\selectlanguage{german}\frenchspacing
\UnitStart{J92}{1}{1892b. Gleichungen mit rationalen Coefficienten}{1}
\Source{\emph{Jahresbericht der Deutschen Mathematiker-Vereinigung} 1 (1892), pp.~33–35}
\NFolio{J92}{33}\ChapTitle{Ueber Gleichungen mit rationalen Coefficienten\Fn{In Verhinderung des Verfassers durch Herrn G. \Name{Cantor} vorgelegt.}.}
\Center{Von \Name{R. Dedekind} (Braunschweig).}
Dass solche Sätze über Gleichungen, die für jeden endlichen Grad gelten, nicht ohne weiteres für Gleichungen von unendlich hohem Grade in Anspruch zu nehmen sind, wird zu unserer Zeit wohl von fast allen Mathematikern anerkannt. Da aber die Entscheidung über eine solche Frage bisweilen nicht leicht zu finden ist, so erlaube ich mir im folgenden einen besonderen, nicht unwichtigen Fall zu behandeln. In der Lehre von denjenigen Gleichungen, welche einen \Sp{endlichen} Grad und lauter \Sp{rationale} Coefficienten haben, wird der bekannte Satz bewiesen:

1. Hat die irreducible Gleichung \(\varphi(x)=0\) eine Wurzel gemein mit der Gleichung \(\psi(x)=0\), so ist jede Wurzel der ersteren Gleichung auch eine Wurzel der letzteren.

Dieser Satz verliert aber, wenn die Gleichung \(\psi(x)=0\) von \Sp{unendlich hohem} Grade ist, seine allgemeine Gültigkeit, und zwar selbst für solche Gleichungen, deren linke Seite \(\psi(x)\) eine für \Sp{alle} Werthe von \(x\) convergirende Potenzenreihe mit rationalen Coefficienten ist. Dies ergiebt sich unmittelbar aus dem Satze:

2. Ist \(\alpha\) irgend eine reelle Zahl, so \Sp{giebt} es eine solche Gleichung \(\psi(x)=0\) von unendlich hohem oder auch endlichem Grade, welche \(\alpha\) als \Sp{einzige reelle} Wurzel besitzt.

Ist nämlich dies bewiesen, so folgt daraus jedesmal ein offenbarer Widerspruch mit dem Satze 1., wenn man für \(\alpha\) eine Wurzel einer irreduciblen Gleichung \(\varphi(x)=0\) (z. B. \(x^2-2=0\)) wählt, die mindestens zwei reelle Wurzeln \(\alpha\), \(\beta\) hat. Es kommt also nur noch darauf an, den Satz 2. zu beweisen, und hierbei darf man sich auf den Fall einer \Sp{positiven} Zahl \(\alpha\) beschränken, weil auf diesen der entgegengesetzte Fall durch Verwandlung von \(x\) in \(-x\) zurückgeführt wird; im Falle \(\alpha=0\) kann man natürlich \(\psi(x)=x\) nehmen.

Aus jeder positiven Zahl \(\alpha\) entsteht --- in ähnlicher Weise und mit derselben Bestimmtheit, wie bei der Entwicklung in einen gemeinen Kettenbruch --- immer eine Reihe von \Sp{ganzen} Zahlen \(a_1\), \(a_2\), \(a_3, \ldots\) und eine Reihe von zugehörigen \Sp{Resten}, d. h. solchen Zahlen \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3, \ldots\), welche alle der Bedingung
\[0\leqq\varepsilon<1\]
genügen, nach folgender Regel: zunächst setze man
\NFolio{J92}{34}\[\frac{1}{\alpha}=a_1+\varepsilon_1,\]
wodurch \(a_1\) als die grösste in \(\frac{1}{\alpha}\) enthaltene ganze Zahl, also auch \(\varepsilon_1\) als Rest bestimmt ist; für jeden grösseren Index \(n\) aber setze man
\[\frac{2\varepsilon_1}{\alpha^2}=a_2+\varepsilon_2, \quad \frac{3\varepsilon_2}{\alpha^2}=a_3+\varepsilon_3, \quad \ldots, \quad \frac{n\varepsilon_{n-1}}{\alpha^2}=a_n+\varepsilon_n, \quad \ldots,\]
wodurch auch \Sp{alle} folgenden Zahlen \(a\) als grösste Ganze und \Sp{alle} Reste \(\varepsilon\) vollständig bestimmt sind; zugleich leuchtet ein, dass von den Zahlen \(a\) \Sp{keine negativ} ist. Dann besitzt die vollkommen definirte Function
\[\psi(x)=-1+a_1\frac{x}{1}+a_2\frac{x^3}{1.2}+a_3\frac{x^5}{1.2.3}+\cdots+a_n\frac{x^{2n-1}}{\Pi(n)}+\cdots\]
alle im Satze 2. angegebenen Eigenschaften. In der That:

1) Die Coefficienten von \(\psi(x)\) sind sämtlich \Sp{rationale} Zahlen.

2) Da \(\varepsilon_{n-1}<1\), also \(a_n<\frac{n}{\alpha^2}\), so ist das allgemeine Glied der Reihe \(\psi(x)\) absolut kleiner als
\[\frac{x}{\alpha^2}\cdot\frac{(x^2)^{n-1}}{\Pi(n-1)},\]
woraus bekanntlich folgt, dass die Reihe \(\psi(x)\) (wie die Exponentialreihe) für \Sp{jeden} Wert von \(x\) convergirt.

3) Aus den Definitionen der Zahlen \(a\) und \(\varepsilon\) folgt, dass die aus \((n+1)\) Gliedern bestehende Summe
\[-1+a_1\frac{\alpha}{1}+a_2\frac{\alpha^3}{1.2}+a_3\frac{\alpha^5}{1.2.3}+\cdots+a_n\frac{\alpha^{2n-1}}{\Pi(n)}=-\varepsilon_n\frac{\alpha^{2n-1}}{\Pi(n)}\]
ist, und da die rechte Seite mit unendlich wachsendem \(n\) unendlich klein wird, so folgt \(\psi(\alpha)=0\), d. h. \(\alpha\) ist eine \Sp{Wurzel} der Gleichung \(\psi(x)=0\).

4) Da von den Zahlen \(a\) keine negativ, wohl aber mindestens eine positiv ist (wie aus \(\psi(\alpha)=0\) hervorgeht), da ferner, abgesehen von dem constanten Gliede \(-1\), die Variable \(x\) in der Reihe \(\psi(x)\) nur in Potenzen mit ungeraden Exponenten auftritt, so wird gleichzeitig mit \(x\) auch \(\psi(x)\) das ganze reelle Gebiet von \(-\infty\) bis \(+\infty\) stets wachsend durchlaufen und folglich auch nur für den \Sp{einzigen} Wert \(x=\alpha\) den Wert Null erhalten; d. h. die Gleichung \(\psi(x)=0\) hat \Sp{ausser} \(\alpha\) \Sp{keine reelle} Wurzel, w. z. b. w.

Hiermit ist die \Sp{Unzuverlässigkeit} des Satzes 1. für Gleichungen \(\psi(x)=0\) von unendlich hohem Grade erwiesen. Dieser Nachweis ist wohl nicht ganz wertlos, weil verschiedene Mathematiker auf den Gedanken gekommen sind, durch Anwendung dieses unzuverlässigen Satzes auf \NFolio{J92}{35}das Beispiel \(\psi(x)=\sin x\) einen Beweis für die Transcendenz der Zahl \(\pi\) zu gewinnen, der offenbar nur wenige Zeilen erfordern würde.

Der Beweis des Satzes 2. lässt sich, wie man leicht sieht, in der mannigfaltigsten Weise abändern; zugleich leuchtet ein, dass dieser Satz auch für jede endliche Anzahl von vorgeschriebenen reellen Wurzeln \(\alpha\) gilt.

\selectlanguage{german}\frenchspacing
\UnitStart{VW94}{1}{1893. Vorwort zur vierten Auflage}{1}
\Source{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, fourth edition (Braunschweig: Vieweg, 1894), title page and pp.~V–VIII; the foreword is dated 30 September 1893}
\NFolio{VW94}{0}\Center{Vorlesungen über Zahlentheorie von P. G. Lejeune Dirichlet.}
\Center{Herausgegeben und mit Zusätzen versehen von R. Dedekind, Professor an der technischen Hochschule Carolo-Wilhelmina zu Braunschweig.}
\Center{Vierte umgearbeitete und vermehrte Auflage. Braunschweig, Druck und Verlag von Friedrich Vieweg und Sohn. 1894.}
\NFolio{VW94}{V}\ChapTitle{VORWORT.}
\noindent In den Vorreden zu den drei ersten Auflagen (1863, 1871, 1879--1880) und in den Göttingischen gelehrten Anzeigen vom 27. Januar 1864 und 20. September 1871 habe ich über die erste Entstehung und die allmälige Ausdehnung dieses Werkes die erforderlichen Mittheilungen gemacht, auf welche ich hiermit verweise. Auch jetzt, bei der Herausgabe der vierten Auflage, ist der erste Theil, welcher im Wesentlichen eine im Winter 1856 bis 1857 von Dirichlet zu Göttingen gehaltene Vorlesung wiedergiebt und bis §. 120 reicht, fast ungeändert geblieben, und ich habe mich begnügt, meinen früheren Anmerkungen einige neue hinzuzufügen, um gelegentlich auf eine andere Beweisart oder auch auf neuere Erscheinungen der Literatur aufmerksam zu machen. Das Gleiche gilt auch von meinen Zusätzen, welche theils nach Abhandlungen von Dirichlet ausgearbeitet, theils aus eigenen Untersuchungen hervorgegangen sind. Nur das letzte Supplement, welches die allgemeine Theorie der ganzen algebraischen Zahlen behandelt, hat eine vollständige Umarbeitung erfahren; \NFolio{VW94}{VI}sowohl die algebraischen als auch die eigentlich zahlentheoretischen Grundlagen sind in grösserer Ausführlichkeit und in derjenigen Auffassung dargestellt, welche ich nach langjähriger Ueberzeugung für die einfachste halte, weil sie hauptsächlich nur einen deutlichen Ueberblick über das Reich der Zahlen und die Kenntniss der rationalen Grundoperationen voraussetzt. Dieselbe Auffassung liegt auch einigen Arbeiten über die Idealtheorie zu Grunde, welche ich demnächst zu veröffentlichen hoffe, und so mag es Entschuldigung finden, wenn ich Manches eingehender behandelt habe, als es die unmittelbaren Ziele des vorliegenden Werkes zu erfordern scheinen.

In der grossen Festschrift, \emph{Grundzüge einer arithmetischen Theorie der algebraischen Grössen}, durch welche Kronecker dem so bald nach ihm dahin geschiedenen Lehrer und Freunde Kummer im Voraus ein schönes Denkmal gesetzt hat, sind die umfassenden Gedanken niedergelegt, auf welchen sich eine andere Theorie der Ideale erhebt. Durch die Veröffentlichung derselben (1882 in Crelle's Journal, Bd. 92) hat Kronecker einen Wunsch erfüllt, den ich schon öfter, zuletzt im Juni 1880 bei Gelegenheit der Enthüllung unseres Braunschweiger Standbildes von Gauss ausgesprochen hatte, wo zugleich verabredet wurde, dass diese Abhandlung vor der von H. Weber und mir ausgearbeiteten \emph{Theorie der algebraischen Functionen einer Veränderlichen} in Crelle's Journal erscheinen sollte. Ihr Inhalt war auch für mich vollständig neu, da ich nach einer alten brieflichen Mittheilung aus dem Jahre 1857 geglaubt hatte, die \NFolio{VW94}{VII}Theorie Kronecker's auf ganz anderen Wegen suchen zu müssen, die ich in \Go{de-F76-s10}{§. 10} meiner Schrift \emph{Sur la théorie des nombres entiers algébriques} (1877) angedeutet habe. Ein sicheres Urtheil über die Vorzüge und Nachtheile dieser Theorie auszusprechen, deren hohe Bedeutung unzweifelhaft ist, halte ich jetzt noch nicht für möglich, da in der Abhandlung nur die Grundgedanken in grossen Zügen vorgezeichnet sind; ich möchte daher den Wunsch aussprechen, dass einer der zahlreichen Schüler Kronecker's es unternähme, eine vollständige, systematische Darstellung dieser Theorie auszuarbeiten; einen kleinen Beitrag dazu habe ich vor Kurzem in den Mittheilungen der Deutschen mathematischen Gesellschaft in Prag (1892) zu geben versucht. Bedenkt man, welche Umgestaltungen andere Theile der Mathematik, z. B. die Theorie der elliptischen Functionen, seit ihren ersten Anfängen im Laufe der Zeit erlitten haben, so wird man es für sehr wahrscheinlich halten, dass auch für die Idealtheorie noch einfachere Grundlagen, als die bisher bekannten, aufgefunden werden. Als eine solche Grundlage kann z. B. der von mir aus der Idealtheorie abgeleitete Satz (S. 465, 541, 577 der zweiten, dritten, vierten Auflage dieses Werkes) über den grössten gemeinsamen Theiler von zwei beliebigen ganzen algebraischen Zahlen angesehen werden, und ich habe schon vor vielen Jahren versucht, diesen Weg einzuschlagen; hierbei ist es mir zwar nicht gelungen, eine wesentliche Vereinfachung zu erzielen, weil ich den unmittelbaren Beweis dieses Satzes doch nur mit denselben Hülfsmitteln führen \NFolio{VW94}{VIII}konnte, welche im Wesentlichen auch meiner Theorie der Ideale zu Grunde liegen; immerhin möchte ich diesen Weg jüngeren Mathematikern zur Beachtung empfehlen, welche unbefangen dieses Feld der Forschung betreten, und denen deshalb ein solcher Beweis wohl leichter gelingen mag als mir.

\Sp{Bad Harzburg}, 30. September 1893.

\Right{\textbf{R. \Name{Dedekind}.}}
\selectlanguage{german}\frenchspacing
\UnitStart{V94}{1}{1894a. Supplement XI}{1}
\Source{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, fourth edition (Braunschweig: Vieweg, 1894), pp.~434–657}
\NFolio{V94}{434}\ChapTitle{XI. Ueber die Theorie der ganzen algebraischen Zahlen.}
\Head{\SecMark{V94-s159}{§ 159}§. 159.}
Der Begriff der \emph{ganzen Zahl} hat in diesem Jahrhundert eine Erweiterung erfahren, durch welche der Zahlentheorie wesentlich neue Bahnen eröffnet sind; den ersten und wichtigsten Schritt auf diesem Gebiete hat \Name{Gauss}\Fn{\emph{Theoria residuorum biquadraticorum.} II. 1832. --- Vergl. die Abhandlungen von \emph{Dirichlet: Recherches sur les formes quadratiques à coefficients et à indéterminées complexes} (Crelle's Journal, Bd. 24) und \emph{Untersuchungen über die Theorie der complexen Zahlen} (Abh. d. Berliner Akad. 1841).} gethan, und wir wollen zunächst die Theorie der von ihm eingeführten \emph{ganzen complexen Zahlen} wenigstens in ihren wichtigsten Grundzügen darstellen, weil hierdurch das Verständniss der später folgenden Untersuchungen über die allgemeinsten ganzen algebraischen Zahlen gewiss erleichtert wird.

Bisher haben wir unter \emph{ganzen} Zahlen ausschliesslich die Zahlen
\[0, \pm 1, \pm 2, \pm 3, \pm 4 \ldots\]
verstanden, nämlich alle diejenigen Zahlen, welche durch wiederholte Addition und Subtraction aus der Zahl \(1\) entstehen; diese Zahlen reproduciren sich durch Addition, Subtraction und Multiplication, oder mit anderen Worten, die Summen, Differenzen und Producte von je zwei ganzen Zahlen sind wieder ganze Zahlen. Dagegen führt die vierte Grundoperation, die Division, auf den umfassenderen Begriff der \emph{rationalen Zahlen}, unter welchem Namen die Quotienten\Fn{Dem Begriffe eines Quotienten gemäss wird es hier und im Folgenden als selbstverständlich angesehen, dass der Divisor oder Nenner eine von Null verschiedene Zahl ist.} von irgend zwei ganzen Zahlen verstanden \NFolio{V94}{435}werden; offenbar reproduciren sich diese rationalen Zahlen durch alle vier Grundoperationen. Jedes System von reellen oder complexen Zahlen, welches diese fundamentale Eigenschaft der Reproduction besitzt, wollen wir künftig einen \emph{Zahlkörper} oder kurz einen \emph{Körper} nennen; der Inbegriff \(R\) aller rationalen Zahlen ist daher ein Körper, und zwar bildet er das einfachste Beispiel eines solchen. Dieser Körper \(R\) der rationalen Zahlen besteht nun aus ganzen und gebrochenen, d. h. nicht ganzen Zahlen; die ersteren wollen wir in Zukunft \emph{rationale ganze Zahlen} nennen, um sie von den neu einzuführenden ganzen Zahlen zu unterscheiden.

Wir wenden uns nun, indem wir zur Abkürzung \(\sqrt{-1}=i\) setzen, zu der Betrachtung desjenigen Körpers \(J\), welcher aus allen complexen Zahlen \(\omega\) von der Form
\[x+yi\]
besteht, wo \(x\) und \(y\) willkürliche \emph{rationale} Zahlen bedeuten, die wir die \emph{Coordinaten} der Zahl \(\omega\) nennen wollen. Diese Zahlen \(\omega\) bilden in der That einen Körper; denn, wenn
\[\alpha=x_1+y_1i\text{ und }\beta=x_2+y_2i\]
irgend zwei solche Zahlen sind, so gehören auch ihre Summe, Differenz, ihr Product und Quotient, d. h. die Zahlen
\[\begin{aligned}\alpha\pm\beta&=(x_1\pm x_2)+(y_1\pm y_2)i\\ \alpha\beta&=(x_1x_2-y_1y_2)+(x_1y_2+y_1x_2)i\\ \frac{\alpha}{\beta}&=\frac{x_1x_2+y_1y_2}{x_2^2+y_2^2}+\frac{y_1x_2-x_1y_2}{x_2^2+y_2^2}i\end{aligned}\]
demselben System \(J\) an. Dieser Körper \(J\), welcher offenbar auch alle rationalen Zahlen enthält, soll ein \emph{Körper zweiten Grades} oder ein \emph{quadratischer Körper} heissen, weil alle seine Zahlen \(\omega\) durch wiederholte Anwendung der vier Grundoperationen aus der einen Zahl \(i\) entstehen, welche eine Wurzel der mit rationalen Coefficienten behafteten quadratischen Gleichung
\[i^2+1=0\]
ist. Diese Gleichung hat die Zahl \(-i\) zur zweiten Wurzel; ist nun \(\omega=x+yi\) auf die angegebene Weise aus \(i\) entstanden, also eine Zahl des Körpers \(J\), so wird aus der Zahl \(-i\) durch dieselben Operationen die mit \(\omega\) \emph{conjugirte} Zahl \(x-yi\) entstehen, die ebenfalls dem Körper \(J\) angehört, und welche wir immer mit \(\omega'\) bezeichnen wollen. Dann ist umgekehrt die mit \(\omega'\) conjugirte \NFolio{V94}{436}Zahl \((\omega')'=\omega\), und man überzeugt sich leicht, dass für je zwei Zahlen \(\alpha\), \(\beta\) des Körpers \(J\) die folgenden Gesetze gelten:
\[\begin{aligned}(\alpha\pm\beta)'&=\alpha'\pm\beta'\\ (\alpha\beta)'&=\alpha'\beta'\\ \left(\frac{\alpha}{\beta}\right)'&=\frac{\alpha'}{\beta'}.\end{aligned}\]

Unter der \emph{Norm} einer Zahl \(\omega\) verstehen wir das Product \(\omega\omega'\) aus den beiden conjugirten Zahlen \(\omega\) und \(\omega'\), und wir bezeichnen diese Norm durch das Symbol \(N(\omega)\); es wird daher
\[N(x+yi)=(x+yi)(x-yi)=x^2+y^2,\]
und hieraus folgt, dass die Norm immer eine positive rationale Zahl ist und nur dann verschwindet, wenn \(\omega=0\), also \(x=0\) und \(y=0\) ist. Da ferner \((\alpha\beta)'=\alpha'\beta'\), also
\[(\alpha\beta)(\alpha\beta)'=(\alpha\alpha')(\beta\beta')\]
ist, so ergiebt sich der Satz:
\[N(\alpha\beta)=N(\alpha)N(\beta),\]
d. h. die Norm eines Productes ist gleich dem Producte aus den Normen der Factoren; und ein ganz ähnlicher Satz gilt offenbar auch für die Quotienten.

Wir theilen nun alle Zahlen des Körpers \(J\) in zwei grosse Classen ein; eine solche Zahl \(\omega=x+yi\) soll eine \emph{ganze complexe} oder kürzer eine \emph{ganze Zahl} heissen, wenn ihre beiden Coordinaten \(x\), \(y\) \emph{ganze} rationale Zahlen sind; ist aber mindestens eine der beiden Coordinaten eine gebrochene Zahl, so soll auch \(\omega\) eine \emph{gebrochene} Zahl heissen. Offenbar bilden die ganzen rationalen Zahlen \(x\) einen Theil des Systems aller ganzen complexen Zahlen, und umgekehrt ist jede ganze complexe Zahl \(x+yi\), wenn sie zugleich rational ist, nothwendig eine ganze rationale Zahl \(x\). Unter einer \emph{natürlichen} Zahl verstehen wir nach altem Herkommen immer eine \emph{positive}, also von Null verschiedene, \emph{ganze rationale} Zahl.

Aus den obigen Formeln für die Summe, Differenz und das Product zweier in \(J\) enthaltenen Zahlen leuchtet nun zunächst ein, dass unsere ganzen Zahlen sich durch Addition, Subtraction und Multiplication reproduciren. Die Analogie mit der Theorie der rationalen Zahlen veranlasst uns daher, den Begriff der \emph{Theilbarkeit} einzuführen: die ganze Zahl \(\alpha\) heisst \emph{theilbar} durch die ganze Zahl \(\beta\), wenn \(\alpha=\beta\gamma\), und \(\gamma\) ebenfalls eine ganze Zahl ist; zugleich heisst \(\alpha\) ein Vielfaches oder Multiplum von \(\beta\), und \(\beta\) ein Theiler oder Divisor oder Factor von \(\alpha\), oder man sagt auch, \(\beta\) gehe in \(\alpha\) \NFolio{V94}{437}auf. Aus dieser Erklärung, durch welche der Begriff der Theilbarkeit für rationale ganze Zahlen nicht geändert wird, ergeben sich (wie in §. 3) die beiden folgenden \emph{Elementarsätze}:

I. \emph{Sind \(\alpha\) und \(\beta\) theilbar durch \(\mu\), so sind auch die Zahlen \(\alpha+\beta\) und \(\alpha-\beta\) theilbar durch \(\mu\).} Denn aus \(\alpha=\mu\alpha_1\) und \(\beta=\mu\beta_1\) folgt \(\alpha\pm\beta=\mu(\alpha_1\pm\beta_1)\), und da \(\alpha_1\), \(\beta_1\) ganze Zahlen sind, so gilt dasselbe auch von den Zahlen \(\alpha_1\pm\beta_1\).

II. \emph{Ist \(\varkappa\) theilbar durch \(\lambda\), und \(\lambda\) theilbar durch \(\mu\), so ist auch \(\varkappa\) theilbar durch \(\mu\).} Denn aus \(\varkappa=\alpha\lambda\) und \(\lambda=\beta\mu\) folgt \(\varkappa=(\alpha\beta)\mu\), und da \(\alpha\) und \(\beta\) ganze Zahlen sind, so ist auch \(\alpha\beta\) eine ganze Zahl.

Ist \(\omega=x+yi\) eine ganze Zahl, so ist offenbar die conjugirte Zahl \(\omega'=x-yi\) ebenfalls eine ganze Zahl, und folglich ist \(N(\omega)\) theilbar durch \(\omega\). Diese Norm ist immer eine natürliche Zahl, wenn \(\omega\) von Null verschieden ist, und aus dem Satze über die Norm eines Productes ergiebt sich der folgende, welcher aber nicht umgekehrt werden darf:

\emph{Ist \(\alpha\) theilbar durch \(\beta\), so ist \(N(\alpha)\) auch theilbar durch \(N(\beta)\).}

Unter einer \emph{Einheit} wird jede ganze Zahl \(\varepsilon\) verstanden, welche ein Divisor der Zahl \(1\) ist und folglich auch in allen ganzen Zahlen aufgeht; nach dem vorstehenden Satze muss \(N(\varepsilon)\) in \(N(1)\), d. h. in der Zahl \(1\) aufgehen, und folglich muss
\[N(\varepsilon)=1,\text{ d. h. }\varepsilon\varepsilon'=1\]
sein; und umgekehrt leuchtet ein, dass jede ganze Zahl \(\varepsilon\), deren Norm \(=1\) ist, gewiss eine Einheit ist. Setzt man nun \(\varepsilon=x+yi\), so ist \(x^2+y^2=1\), und da \(x\), \(y\) ganze rationale Zahlen sind, so ist entweder \(x^2=1\) und \(y=0\), oder \(x=0\) und \(y^2=1\); man erhält daher die folgenden vier Einheiten
\[\varepsilon=1, -1, i, -i,\]
welche man auch in der Form
\[\varepsilon=i^n\]
zusammenfassen kann, wo \(n\) eine beliebige ganze rationale Zahl bedeutet. In der Theorie der rationalen Zahlen giebt es nur zwei Einheiten, nämlich die Zahlen \(\pm1\).

Sind zwei ganze, von Null verschiedene Zahlen \(\alpha\), \(\beta\) gegenseitig durch einander theilbar, so sind die Quotienten
\[\frac{\beta}{\alpha}\text{ und }\frac{\alpha}{\beta}\] \NFolio{V94}{438}ganze Zahlen, und da ihr Product \(=1\) ist, so sind sie nothwendig Einheiten, mithin ist \(\beta=\alpha\varepsilon\), wo \(\varepsilon\) eine Einheit; umgekehrt, wenn dies der Fall ist, so ist auch \(\alpha=\beta\varepsilon'\), also ist jede der beiden Zahlen \(\alpha\), \(\beta\) durch die andere theilbar. Zwei solche Zahlen heissen \emph{associirte} Zahlen, und es leuchtet ein, dass je vier associirte Zahlen
\[\alpha, \alpha i, -\alpha, -\alpha i\]
bei allen Fragen der Theilbarkeit sich ganz gleich verhalten; ist nämlich eine ganze Zahl \(\alpha\) theilbar durch eine ganze Zahl \(\mu\), so ist auch jede mit \(\alpha\) associirte Zahl durch jede mit \(\mu\) associirte Zahl theilbar. Wir sehen daher im Folgenden vier solche associirte Zahlen als nicht \emph{wesentlich} verschieden an.

Um nun eine ausreichende Grundlage für die Theorie der Theilbarkeit in unserem Gebiete der ganzen complexen Zahlen zu gewinnen, bemerken wir zunächst, dass jede dem Körper \(J\) angehörige Zahl \(\omega=x+yi\), mag sie ganz oder gebrochen sein, stets als Summe von zwei Zahlen \(\nu\) und \(\omega_1\) dargestellt werden kann, von denen die erstere \(\nu\) eine ganze Zahl ist, während \(N(\omega_1)<1\) wird; sondert man nämlich aus den rationalen Coordinaten \(x\), \(y\) die nächstliegenden ganzen Zahlen \(r\), \(s\) aus, so wird \(x=r+x_1\), \(y=s+y_1\), wo \(x_1\), \(y_1\) rationale Zahlen bedeuten, deren absolute Werthe \(\leqq\frac{1}{2}\) sind; setzt man daher \(\nu=r+si\), \(\omega_1=x_1+y_1i\), so wird \(\omega=\nu+\omega_1\), wo \(\nu\) eine ganze Zahl, und
\[N(\omega_1)=x_1^2+y_1^2\leqq\frac{1}{2}<1\]
ist. Hieraus ergiebt sich unmittelbar der folgende wichtige Satz:

\emph{Ist \(\alpha\) eine beliebige ganze, und \(\beta\) eine von Null verschiedene ganze Zahl, so kann man zwei ganze Zahlen \(\gamma\) und \(\nu\) immer so wählen, dass}
\[\alpha=\nu\beta+\gamma,\text{ \emph{und} }N(\gamma)<N(\beta)\]
\emph{wird.}

Da nämlich der Quotient der beiden Zahlen \(\alpha\), \(\beta\) eine dem Körper \(J\) angehörige Zahl \(\omega\) ist, so kann man
\[\frac{\alpha}{\beta}=\nu+\omega_1,\text{ also }\alpha=\nu\beta+\beta\omega_1\]
setzen, wo \(\nu\) eine ganze Zahl, und \(N(\omega_1)<1\) ist; hieraus folgt aber, dass die Zahl \(\gamma=\beta\omega_1=\alpha-\nu\beta\) ebenfalls eine ganze Zahl, und dass ihre Norm
\NFolio{V94}{439}\[N(\gamma)=N(\beta)N(\omega_1)<N(\beta)\]
ist, was zu beweisen war.

Mit Hülfe dieses Satzes lässt sich nun die Aufgabe behandeln, alle gemeinschaftlichen Divisoren von zwei gegebenen ganzen Zahlen \(\alpha\), \(\beta\) zu finden (vergl. §. 4); behalten nämlich \(\nu\) und \(\gamma\) die eben festgesetzte Bedeutung, so ergiebt sich aus den obigen Elementarsätzen I. und II., dass jeder gemeinschaftliche Divisor von \(\alpha\), \(\beta\) auch gemeinschaftlicher Divisor von \(\beta\), \(\gamma\) ist, und umgekehrt; man wird daher, wenn \(\gamma\) nicht \(=0\) ist, wieder zwei ganze Zahlen \(\delta\) und \(\pi\) so bestimmen, dass
\[\beta=\pi\gamma+\delta,\text{ und }N(\delta)<N(\gamma)\]
wird, und wenn \(\delta\) noch nicht \(=0\) ist, wird man auf dieselbe Weise so lange fortfahren, bis unter den successiven Divisionsresten \(\gamma\), \(\delta\ldots\) die Zahl Null auftritt. Dies muss nothwendig nach einer endlichen Anzahl von Operationen geschehen, weil die Normen dieser Reste natürliche Zahlen sind, die beständig abnehmen. Ist \(\mu\) der letzte von diesen Resten, welcher einen von Null verschiedenen Werth hat, so haben wir eine Kette von Gleichungen von der Form
\[\begin{aligned}\alpha&=\nu\beta+\gamma\\ \beta&=\pi\gamma+\delta\\ \hdotsfor{2}\\ \varkappa&=\sigma\lambda+\mu\\ \lambda&=\tau\mu,\end{aligned}\]
aus welcher hervorgeht, dass \(\mu\) gemeinschaftlicher Divisor von \(\alpha\), \(\beta\), und dass umgekehrt jeder gemeinschaftliche Divisor von \(\alpha\), \(\beta\) nothwendig ein Divisor von \(\mu\) ist. Diese Zahl \(\mu\), und ebenso jede mit ihr associirte Zahl, heisst der \emph{grösste} gemeinschaftliche Divisor von \(\alpha\) und \(\beta\), weil er unter allen gemeinschaftlichen Divisoren die grösste Norm hat. Sind \(\alpha\) und \(\beta\) \emph{rational}, so ist \(\mu\) ebenfalls rational und identisch mit derjenigen Zahl, welche in der Theorie der rationalen Zahlen der grösste gemeinschaftliche Divisor von \(\alpha\) und \(\beta\) genannt wurde.

Durch Umkehrung der obigen Gleichungen, wobei man sich wieder des Euler'schen Algorithmus (§. 23) bedienen kann, ergiebt sich, dass immer zwei ganze Zahlen \(\xi\), \(\eta\) existiren, welche der Bedingung
\[\alpha\xi+\beta\eta=\mu\] \NFolio{V94}{440}genügen (im Falle \(\gamma=0\), \(\mu=\beta\), kann man \(\xi=0\), \(\eta=1\) setzen), und derselbe Satz gilt offenbar auch dann, wenn \(\mu\) nicht den grössten gemeinschaftlichen Theiler von \(\alpha\), \(\beta\) selbst, sondern irgend eine durch denselben theilbare Zahl bedeutet.

Nachdem für je zwei ganze Zahlen \(\alpha\), \(\beta\) (die nicht beide verschwinden) die Existenz eines grössten gemeinschaftlichen Theilers nachgewiesen, und zugleich eine Methode zur Auffindung desselben angegeben ist, leuchtet ein, dass die Lehre von der Theilbarkeit der complexen ganzen Zahlen sich ganz ähnlich gestalten muss, wie bei den rationalen Zahlen. Wir heben zunächst folgende Puncte hervor. Zwei ganze Zahlen \(\alpha\), \(\beta\) heissen \emph{relative Primzahlen} oder Zahlen ohne gemeinschaftlichen Divisor, wenn sie ausser den vier Einheiten keinen gemeinschaftlichen Divisor besitzen; es giebt dann immer zwei ganze Zahlen \(\xi\), \(\eta\), welche der Bedingung
\[\alpha\xi+\beta\eta=1\]
genügen, und umgekehrt folgt aus der vorstehenden Gleichung, dass \(\alpha\), \(\beta\) relative Primzahlen sind. Ist nun \(\omega\) eine beliebige ganze Zahl, so ergiebt sich aus
\[\alpha(\omega\xi)+(\beta\omega)\eta=\omega,\]
dass jeder gemeinschaftliche Theiler von \(\alpha\) und \(\beta\omega\) nothwendig Divisor von \(\omega\) ist (vergl. §. 5); wenn daher \(\omega\) ebenfalls relative Primzahl zu \(\alpha\) ist, so folgt, dass auch das Product \(\beta\omega\) relative Primzahl zu \(\alpha\) ist, und dieser Satz, wiederholt angewendet, liefert den folgenden:

\emph{Wenn jede der Zahlen \(\alpha_1\), \(\alpha_2\), \(\alpha_3\ldots\) relative Primzahl zu jeder der Zahlen \(\beta_1\), \(\beta_2\ldots\) ist, so sind auch die beiden Producte \(\alpha_1\alpha_2\alpha_3\ldots\) und \(\beta_1\beta_2\ldots\) relative Primzahlen.}

Aus derselben Gleichung ergeben sich offenbar auch die folgenden Sätze:

\emph{Sind \(\alpha\), \(\beta\) relative Primzahlen, und ist \(\beta\omega\) theilbar durch \(\alpha\), so ist auch \(\omega\) theilbar durch \(\alpha\).}

\emph{Ist \(\omega\) ein gemeinschaftliches Multiplum der beiden relativen Primzahlen \(\alpha\), \(\beta\), so ist \(\omega\) auch durch ihr Product \(\alpha\beta\) theilbar.}

Unter einer \emph{complexen Primzahl} ist eine ganze Zahl \(\pi\) zu verstehen, welche keine Einheit ist, und deren Divisoren entweder mit \(\pi\) associirt oder Einheiten sind (vergl. §. 8). Ist nun \(\alpha\) eine beliebige ganze Zahl, so muss einer und nur einer der beiden folgenden Fälle eintreten: entweder ist \(\alpha\) theilbar durch die \NFolio{V94}{441}Primzahl \(\pi\), oder \(\alpha\) ist relative Primzahl zu \(\pi\); denn der grösste gemeinschaftliche Theiler der beiden Zahlen \(\alpha\), \(\pi\) ist entweder associirt mit \(\pi\) oder eine Einheit. Mit Rücksicht auf das Vorhergehende folgt hieraus offenbar der Satz:

\emph{Wenn ein Product aus mehreren ganzen Zahlen \(\alpha\), \(\beta\), \(\gamma\ldots\) durch eine Primzahl \(\pi\) theilbar ist, so geht \(\pi\) mindestens in einem der Factoren \(\alpha\), \(\beta\), \(\gamma\ldots\) auf.}

Jede ganze, von Null verschiedene Zahl \(\alpha\) ist nun entweder eine Einheit, oder eine Primzahl, oder sie besitzt mindestens einen Divisor \(\beta\), welcher weder eine Einheit, noch mit \(\alpha\) associirt ist; in diesem letzten Falle heisst \(\alpha\) eine \emph{zusammengesetzte Zahl}, und wenn \(\alpha=\beta\lambda\) gesetzt wird, so ist auch \(\lambda\) keine Einheit, und da \(N(\alpha)=N(\beta)N(\lambda)\) ist, so ergiebt sich \(N(\alpha)>N(\beta)>1\), weil die vier Einheiten die einzigen Zahlen sind, deren Norm \(=1\) ist. Hieraus folgt leicht (vergl. §. 8), dass mindestens eine in \(\alpha\) aufgehende Primzahl existirt; denn wenn \(\beta\) noch keine Primzahl, mithin eine zusammengesetzte Zahl ist, so besitzt sie wieder einen Divisor \(\gamma\), der der Bedingung \(N(\beta)>N(\gamma)>1\) genügt, und wenn \(\gamma\) noch keine Primzahl ist, so kann man in derselben Weise so lange fortfahren, bis in der Reihe der Zahlen \(\alpha\), \(\beta\), \(\gamma\ldots\) eine Primzahl \(\pi\) auftritt, was nach einer endlichen Anzahl von Zerlegungen geschehen muss, weil die Reihe der beständig abnehmenden natürlichen Zahlen \(N(\alpha)\), \(N(\beta)\), \(N(\gamma)\ldots\) nothwendig einmal abbrechen wird. Offenbar ist nun \(\alpha\) theilbar durch \(\pi\) und folglich von der Form \(\pi\alpha_1\), wo \(\alpha_1\) entweder eine Primzahl oder eine zusammengesetzte Zahl ist; im letzteren Falle kann man wieder \(\alpha_1=\pi_1\alpha_2\), also \(\alpha=\pi\pi_1\alpha_2\) setzen, wo \(\pi_1\) eine Primzahl bedeutet, und wenn \(\alpha_2\) noch keine Primzahl, sondern eine zusammengesetzte Zahl ist, so kann man in derselben Weise fortfahren, bis in der Reihe der Zahlen \(\alpha_1\), \(\alpha_2\ldots\) eine Primzahl \(\alpha_n=\pi_n\) auftritt, was, wie sich abermals aus der Betrachtung der Normen ergiebt, nach einer endlichen Anzahl von Zerlegungen geschehen muss. Dann ist die zusammengesetzte Zahl
\[\alpha=\pi\pi_1\pi_2\ldots\pi_n\]
dargestellt als ein Product von \(n+1\) Factoren, welche sämmtlich Primzahlen sind. Gesetzt nun, dieselbe Zahl \(\alpha\) sei auch ein Product aus \(m+1\) Primzahlen \(\varrho\), \(\varrho_1\), \(\varrho_2\ldots\varrho_m\), also
\[\pi\pi_1\pi_2\ldots\pi_n=\varrho\varrho_1\varrho_2\ldots\varrho_m,\] \NFolio{V94}{442}so muss nach dem oben bewiesenen Satze die in diesem Producte \(\alpha\) aufgehende Primzahl \(\pi\) nothwendig in einem der Factoren \(\varrho\), \(\varrho_1\), \(\varrho_2\ldots\varrho_m\), z. B. in \(\varrho\) aufgehen; da aber \(\varrho\) ebenfalls eine Primzahl ist und folglich ausser den Einheiten nur solche Divisoren besitzt, welche mit \(\varrho\) associirt sind, so muss \(\pi=\varepsilon\varrho\) sein, wo \(\varepsilon\) eine Einheit bedeutet, und hieraus folgt durch Division mit \(\varrho\) die Gleichung
\[\varepsilon\pi_1\pi_2\ldots\pi_n=\varrho_1\varrho_2\ldots\varrho_m;\]
da nun das Product rechter Hand durch die Primzahl \(\pi_1\) theilbar ist, so muss zufolge derselben Schlüsse die Zahl \(\pi_1\) mit einem der Factoren dieses Productes, z. B. mit \(\varrho_1\) associirt, also von der Form \(\varepsilon_1\varrho_1\) sein, wo \(\varepsilon_1\) eine Einheit bedeutet. Die durch Division mit \(\varrho_1\) entstehende Gleichung
\[\varepsilon\varepsilon_1\pi_2\ldots\pi_n=\varrho_2\ldots\varrho_m\]
kann man offenbar in derselben Weise weiter behandeln; es ergiebt sich hieraus zunächst, dass \(m\) nicht kleiner als \(n\) ist, und dass man \(\pi_2=\varepsilon_2\varrho_2\), \(\pi_3=\varepsilon_3\varrho_3\ldots\pi_n=\varepsilon_n\varrho_n\) setzen kann, wo \(\varepsilon_2\), \(\varepsilon_3\ldots\varepsilon_n\) Einheiten bedeuten. Wäre nun \(m>n\), so würde sich
\[\varepsilon\varepsilon_1\varepsilon_2\ldots\varepsilon_n=\varrho_{n+1}\varrho_{n+2}\ldots\varrho_m\]
ergeben, und es wäre folglich ein Product von lauter Einheiten durch mindestens eine Primzahl \(\varrho_{n+1}\) theilbar, was unmöglich ist. Mithin ist \(m=n\), und die beiden Zerlegungen der Zahl \(\alpha\) in Primfactoren sind \emph{wesentlich} identisch, d. h. wenn in der einen Zerlegung genau \(r\) Factoren auftreten, welche mit einer und derselben Primzahl \(\pi\) associirt sind, so finden sich auch in der anderen Zerlegung genau \(r\) solche mit \(\pi\) associirte Factoren. In diesem Sinne ist der hiermit bewiesene \emph{Fundamentalsatz} (vergl. §. 8) zu verstehen:

\emph{Jede zusammengesetzte Zahl lässt sich stets und wesentlich nur auf eine einzige Weise als Product aus einer endlichen Anzahl von Primzahlen darstellen.}

Es ist nun auch nicht schwer, sich einen deutlichen Ueberblick über alle in unserem Körper \(J\) vorhandenen complexen Primzahlen \(\pi\) zu verschaffen. Es giebt offenbar unendlich viele natürliche Zahlen, die durch eine bestimmte Primzahl \(\pi\) theilbar sind (eine solche ist z. B. \(N(\pi)=\pi\pi'\)); von allen diesen Zahlen muss die \emph{kleinste} \(p\) nothwendig eine \emph{natürliche Primzahl}, d. h. eine positive Primzahl des Körpers \(R\), also eine Primzahl im alten \NFolio{V94}{443}Sinne des Wortes sein; denn \(p\) ist \(>1\), weil sonst \(\pi\) eine Einheit wäre, und \(p\) kann auch nicht ein Product von zwei kleineren natürlichen Zahlen sein, weil sonst \(\pi\) als Primzahl in einer derselben aufgehen müsste, was aber der Definition von \(p\) widerspricht. Jede complexe Primzahl \(\pi\) ist daher Divisor von einer (und offenbar auch nur von einer einzigen) natürlichen Primzahl \(p\), und es werden folglich alle complexen Primzahlen \(\pi\) entdeckt werden, wenn man die Divisoren aller natürlichen Primzahlen \(p\) aufsucht. Es sei daher \(p\) eine natürliche Primzahl, und \(\pi\) eine in \(p\) aufgehende complexe Primzahl, so ist \(N(\pi)\) ein Divisor von \(p^2=N(p)\), und folglich ist \(N(\pi)\) entweder \(=p\) oder \(=p^2\); je nachdem der erste oder zweite Fall eintritt, wollen wir \(\pi\) eine Primzahl \emph{ersten} oder \emph{zweiten Grades} nennen. Im ersten Falle ist \(p=\pi\pi'=N(\pi)\) das Product aus zwei conjugirten Primzahlen ersten Grades, weil offenbar \(\pi'\) stets gleichzeitig mit \(\pi\) eine Primzahl ist; im zweiten Falle ist \(p=\pi\varepsilon\), \(N(\varepsilon)=1\), also ist \(p\) associirt mit \(\pi\) und folglich selbst eine complexe Primzahl zweiten Grades.

Die Entscheidung über das Eintreten des einen oder anderen Falles je nach der Beschaffenheit der natürlichen Primzahl \(p\) würde sich augenblicklich aus der Theorie der binären quadratischen Formen von der Determinante \(-1\) ergeben (§. 68); allein unser Hauptziel besteht gerade darin, nachzuweisen, dass die Theorie der Formen überhaupt entbehrlich ist, oder vielmehr, dass sie auf die einfachere und zugleich tiefer eindringende Theorie der ganzen algebraischen Zahlen zurückgeführt werden kann. Wir suchen daher auch hier unsere Aufgabe selbständig zu lösen. Es leuchtet nun ein, dass der zweite Fall jedesmal stattfinden muss, wenn \(p\equiv3\Mod{4}\) ist; denn da die Norm einer jeden ganzen complexen Zahl eine Summe von zwei ganzen rationalen Quadratzahlen ist und folglich, durch vier dividirt, den Rest \(0\), \(1\) oder \(2\) lässt, je nachdem beide Quadrate gerade, oder eines, oder beide ungerade sind, so kann der erste Fall höchstens dann eintreten, wenn \(p=2\), oder \(p\equiv1\Mod{4}\) ist. Wir erhalten hiermit das erste Resultat:

\emph{Jede natürliche Primzahl \(p\) von der Form \(4h+3\) ist eine complexe Primzahl zweiten Grades.}

Der Fall \(p=2\) erledigt sich unmittelbar durch die Bemerkung, dass
\[2=N(1-i)=(1-i)(1+i)=i(1-i)^2\]
ist, und liefert das Resultat:

\NFolio{V94}{444}\emph{Die Zahl \(2\) ist associirt mit dem Quadrate der Primzahl ersten Grades \(1-i\).}

Es handelt sich jetzt nur noch um die natürlichen Primzahlen \(p\) von der Form \(4h+1\); die Entscheidung wird sofort gegeben, sobald man aus der Theorie der rationalen Zahlen den Satz (§. 40) entlehnt, dass die Zahl \(-1\) quadratischer Rest von jeder solchen Zahl \(p\) ist, dass also eine ganze rationale Zahl \(x\) existirt, für welche \(x^2+1\), d. h. das Product \((x+i)(x-i)\) durch \(p\) theilbar ist; da nämlich keiner der beiden Factoren \(x+i\), \(x-i\) durch \(p\) theilbar ist, so kann (nach dem obigen Satze) \(p\) keine complexe Primzahl sein, und folglich ist \(p\) gewiss das Product aus zwei conjugirten Primzahlen ersten Grades \(\pi\) und \(\pi'\). Setzt man \(\pi=a+bi\), so ergiebt sich auf diese Weise der Fermat'sche Satz (§. 68)
\[p=a^2+b^2.\]
Die beiden Primzahlen \(\pi\), \(\pi'\) können nicht associirt sein, weil aus \(a-bi=i^n(a+bi)\) entweder \(b=0\), oder \(a=0\), oder \(a^2=b^2\) folgen würde, was alles unmöglich ist. Mithin ergiebt sich das letzte Resultat:

\emph{Jede natürliche Primzahl \(p\) von der Form \(4h+1\) ist das Product aus zwei conjugirten, nicht associirten complexen Primzahlen ersten Grades.}

Will man aber den obigen Satz aus der Theorie der quadratischen Reste nicht voraussetzen, so ergiebt sich dasselbe Resultat im weiteren Fortgange der Theorie unserer complexen Zahlen, wie folgt. Zwei ganze complexe Zahlen \(\alpha\), \(\beta\) heissen \emph{congruent} in Bezug auf eine dritte \(\mu\), den \emph{Modulus}, wenn ihre Differenz \(\alpha-\beta\) durch \(\mu\) theilbar ist, und dies wird durch die \emph{Congruenz}
\[\alpha\equiv\beta\Mod{\mu}\]
angedeutet. Es leuchtet dann ohne Weiteres ein, dass die elementaren Sätze über Congruenzen (§. 17) von den rationalen Zahlen unmittelbar auf die complexen Zahlen übertragen werden dürfen, und es ergiebt sich ebenso wie früher (§. 26), dass eine Congruenz \(n^{\text{ten}}\) Grades, deren Modulus eine complexe \emph{Primzahl} ist, niemals mehr als \(n\) incongruente Wurzeln besitzen kann. Ist nun \(p\) eine natürliche Primzahl von der Form \(4h+1\), so wird die Congruenz \((p-1)^{\text{ten}}\) Grades
\[\omega^{p-1}\equiv1\Mod{p}\] \NFolio{V94}{445}durch mindestens \(p\) incongruente Zahlen \(\omega\), nämlich durch \(\omega=i\) und (nach §. 19) durch \(\omega=1, 2, 3\ldots(p-1)\) befriedigt; mithin ist der Modulus \(p\) keine complexe Primzahl, und hieraus folgt dasselbe Resultat wie oben.

Nachdem die Grundlagen der Theorie der complexen ganzen Zahlen im Vorhergehenden gewonnen sind, wollen wir uns darauf beschränken, einige wenige Fragen zu behandeln, bei deren Auswahl uns der Wunsch leitet, gewisse Begriffe, welche in der später folgenden allgemeinen Theorie der ganzen algebraischen Zahlen auftreten werden, an dem einfachen, uns vorliegenden Beispiel des Körpers \(J\) zu entwickeln.

Ist \(\mu\) eine ganze complexe und zwar von Null verschiedene Zahl, so theilen wir alle ganzen complexen Zahlen in \emph{Zahl-Classen} ein, indem wir zwei Zahlen stets und nur dann in dieselbe Classe aufnehmen, wenn sie in Bezug auf \(\mu\) congruent sind (vergl. §. 18); der Grund für die Möglichkeit einer solchen Eintheilung liegt darin, dass zwei mit einer dritten congruente Zahlen nothwendig auch mit einander congruent sind. Wir stellen uns die Aufgabe, die \emph{Anzahl} dieser verschiedenen Classen zu bestimmen. Zu diesem Zweck betrachten wir vorläufig nur eine einzige von diesen Classen, nämlich den \emph{Inbegriff} \(\mathfrak{m}\) aller derjenigen Zahlen, welche durch \(\mu\) theilbar, d. h. \(\equiv0\Mod{\mu}\) sind. Dieser Inbegriff \(\mathfrak{m}\) ist identisch mit dem System aller Zahlen von der Form \(\mu(x+yi)\), wo \(x\) und \(y\) willkürliche ganze rationale Zahlen bedeuten. Auf solche \emph{homogene lineare Formen}, in welchen die Variabelen \emph{ganze rationale Zahlen} sind, werden wir in der Folge\Fn{Vergl. \Go{de-V94-s168}{§§. 168}, 172.} sehr häufig stossen, und wir wollen, wenn z. B. \(\alpha\), \(\beta\) irgend welche reelle oder complexe Constanten, \(x\) und \(y\) aber willkürliche ganze rationale Zahlen bedeuten, den \emph{Inbegriff} aller in der Linearform \(\alpha x+\beta y\) enthaltenen Werthe zur Abkürzung mit dem Symbol \([\alpha, \beta]\) bezeichnen, welches also von jetzt an in ganz anderer Bedeutung gebraucht wird, als früher bei dem Euler'schen Kettenbruch-Algorithmus. Die beiden Constanten \(\alpha\), \(\beta\), welche wir die \emph{Basiszahlen} des Systems \([\alpha, \beta]\) nennen, können nun auf unendlich mannigfaltige Weise abgeändert, d. h. durch andere Basiszahlen \(\alpha_1\), \(\beta_1\) ersetzt werden, und zwar so, dass das System \([\alpha_1, \beta_1]\) vollständig identisch mit dem System \([\alpha, \beta]\) bleibt. Dies wird z. B. immer dann eintreten, wenn zwischen den beiden Paaren von Basiszahlen zwei Relationen von der Form
\NFolio{V94}{446}\[\alpha=p\alpha_1+q\beta_1,\quad \beta=r\alpha_1+s\beta_1\]
stattfinden, wo \(p\), \(q\), \(r\), \(s\) vier ganze rationale Zahlen bedeuten, deren Determinante
\[ps-qr=\pm1\]
ist; denn hieraus folgt umgekehrt
\[\pm\alpha_1=s\alpha-q\beta,\quad \pm\beta_1=-r\alpha+p\beta,\]
mithin ist jede Zahl, welche dem einen der beiden Systeme \([\alpha, \beta]\), \([\alpha_1, \beta_1]\) angehört, auch in dem anderen enthalten, was wir kurz durch \([\alpha, \beta]=[\alpha_1, \beta_1]\) ausdrücken wollen.

Eine solche Transformation der Basis wollen wir auf unseren Fall anwenden, in welchem es sich um das System
\[\mathfrak{m}=[\mu, \mu i]\]
aller durch \(\mu\) theilbaren Zahlen \(\mu(x+yi)\) handelt. Wir bezeichnen mit \(m\) die grösste in \(\mu\) aufgehende natürliche Zahl und setzen demgemäss
\[\mu=m(p-qi),\quad \mu i=m(q+pi),\]
wo \(p\), \(q\) ganze rationale Zahlen ohne gemeinschaftlichen Theiler bedeuten; hierauf wählen wir (nach §. 24) zwei ganze rationale Zahlen \(r\), \(s\), welche der Bedingung
\[ps-qr=1\]
genügen, und setzen
\[a=p^2+q^2,\quad b=pr+qs,\]
so ist
\[\begin{aligned}ma&=p.\mu+q.\mu i\\ m(b+i)&=r.\mu+s.\mu i,\end{aligned}\]
und hieraus folgt nach der obigen Bemerkung, dass diese beiden Zahlen \(ma\) und \(m(b+i)\) ebenfalls eine Basis des Systems \(\mathfrak{m}\) bilden, d. h. es wird
\[\mathfrak{m}=[ma, m(b+i)].\]

Mit Hülfe dieser Transformation können wir leicht die Anzahl aller in Bezug auf den Modul \(\mu\) incongruenten Zahlen bestimmen. Denn, wenn
\[\omega=h+ki\]
eine beliebige gegebene ganze complexe Zahl ist, so erhält man die Classe, welche aus allen mit ihr congruenten Zahlen
\[\omega_1=h_1+k_1i\] \NFolio{V94}{447}besteht, indem man
\[\omega_1=\omega+max+m(b+i)y,\]
also
\[h_1=h+max+mby,\quad k_1=k+my\]
setzt, wo \(x\), \(y\) alle ganzen rationalen Zahlen durchlaufen; aus der Form dieser beiden Gleichungen geht aber hervor, dass man zuerst \(y\), hierauf \(x\) immer und nur auf eine einzige Weise so bestimmen kann, dass
\[0\leqq k_1<m\text{ und }0\leqq h_1<ma\]
wird. Es giebt daher in jeder Classe einen und nur einen Repräsentanten \(\omega_1=h_1+k_1i\), welcher den beiden vorstehenden Bedingungen genügt; mithin ist die Anzahl aller verschiedenen Classen gleich der Anzahl aller verschiedenen, diese Bedingungen erfüllenden Paare \(h_1\), \(k_1\), also gleich dem Producte \(m^2a=N(\mu)\) aus der Anzahl \(m\) der Werthe von \(k_1\) und der Anzahl \(ma\) der Werthe von \(h_1\). Wir erhalten mithin das folgende Resultat:

\emph{Die Anzahl aller in Bezug auf den Modul \(\mu\) incongruenten Zahlen ist \(=N(\mu)\).}

Es hat nun auch keine Schwierigkeit, die Anzahl \(\psi(\mu)\) aller derjenigen von diesen incongruenten Zahlen zu bestimmen, welche relative Primzahlen zum Modul \(\mu\) sind; diese Function \(\psi(\mu)\) hat für unsere jetzige Zahlentheorie augenscheinlich dieselbe Wichtigkeit, wie die Function \(\varphi(m)\) für die Theorie der rationalen Zahlen (§§. 11--14, 138); durch Betrachtungen, welche den damals angestellten ganz ähnlich sind, findet man
\[\psi(\mu)=1,\]
wenn \(\mu\) eine Einheit ist, sonst aber
\[\psi(\mu)=N(\mu)\prod\left(1-\frac{1}{N(\pi)}\right),\]
wo das Productzeichen sich auf alle wesentlich verschiedenen, in \(\mu\) aufgehenden Primzahlen \(\pi\) bezieht; ausserdem ist
\[\psi(\mu_1\mu_2)=\psi(\mu_1)\psi(\mu_2),\]
wenn \(\mu_1\), \(\mu_2\) relative Primzahlen sind, und
\[\sum\psi(\delta)=N(\mu),\]
wo das Summenzeichen sich auf alle wesentlich verschiedenen Divisoren \(\delta\) der Zahl \(\mu\) bezieht. Ist ferner \(\omega\) relative Primzahl zu \(\mu\), so ist stets
\[\omega^{\psi(\mu)}\equiv1\Mod{\mu},\] \NFolio{V94}{448}was dem Satze von Fermat entspricht (§§. 19, 127). Wir müssen aber der Kürze halber die Durchführung der Beweise dieser Sätze dem Leser überlassen, und wir dürfen dies um so eher thun, als wir später (\Go{de-V94-s180}{§. 180}) dieselben Fragen in ihrer allgemeinsten Form behandeln werden.

Dagegen wollen wir noch mit einigen Worten auf den Zusammenhang eingehen, welcher zwischen der Theorie der complexen ganzen Zahlen und derjenigen der \emph{quadratischen Formen} von der Determinante \(-1\) besteht. Wir haben oben das System \(\mathfrak{m}=[\mu, \mu i]\) aller durch \(\mu\) theilbaren Zahlen in die Form \([ma, m(b+i)]\) gebracht, wo die Zahlen \(m\), \(a\), \(b\) nach gewissen Regeln aus der gegebenen Zahl \(\mu\) abzuleiten waren; von diesen drei Zahlen waren \(m\) und \(a\) völlig bestimmt, während \(b\) von der Wahl der beiden Hülfszahlen \(r\), \(s\) abhing; jedes andere Paar \(r_1\), \(s_1\), welches der Bedingung
\[ps_1-qr_1=1\]
genügt, ist (nach §. 24) von der Form
\[r_1=r+hp,\quad s_1=s+hq,\]
wo \(h\) eine willkürliche ganze rationale Zahl bedeutet, und liefert an Stelle von \(b\) die Zahl
\[b_1=pr_1+qs_1=b+ha\equiv b\Mod{a};\]
die rationalen Zahlen \(b_1\) durchlaufen daher alle Individuen einer völlig bestimmten Zahlclasse in Bezug auf den Modul \(a\), und es ist offenbar gleichgültig, welchen Repräsentanten \(b\) dieser Classe man wählt. Dieselbe lässt sich auch direct, ohne Zuziehung der Hülfszahlen \(r\), \(s\) definiren; da nämlich \(a=p^2+q^2\) ist, so ergiebt sich aus der Definition von \(b\), dass
\[pb\equiv q,\quad qb\equiv-p\Mod{a}\]
ist, und da jede der beiden gegebenen Zahlen \(p\), \(q\), weil sie keinen gemeinschaftlichen Theiler haben, nothwendig relative Primzahl zu \(a\) ist, so ist \(b\) durch jede einzelne dieser beiden Congruenzen vollständig bestimmt in Bezug auf den Modul \(a\). Quadrirt man eine dieser Congruenzen und bedenkt, dass \(p^2\equiv-q^2\Mod{a}\) ist, so ergiebt sich
\[b^2\equiv-1\Mod{a};\]
es ist folglich
\[b^2=-1+ac,\]
wo \(c\), wie \(a\), eine natürliche Zahl, und \((a, b, c)\) ist eine positive quadratische Form von der Determinante \(-1\). Nun sind alle \NFolio{V94}{449}durch \(\mu\) theilbaren, also in dem System \(\mathfrak{m}\) enthaltenen Zahlen \(\lambda\) von der Form
\[\lambda=m(ax+(b+i)y),\]
wo \(x\), \(y\) willkürliche ganze rationale Zahlen bedeuten, und durch Multiplication mit der conjugirten Zahl \(\lambda'\) erhält man, weil \(m^2a=N(\mu)\) ist, das Resultat
\[N(\lambda)=N(\mu)(ax^2+2bxy+cy^2).\]
Auf diese Weise führt jede bestimmte ganze complexe Zahl \(\mu\) zu einer bestimmten Schaar von parallelen\Fn{Vergl. §. 56, Anmerkung.} quadratischen Formen \((a, b, c)\), deren Determinante \(=-1\) ist.

Umgekehrt, wenn \((a, b, c)\) eine solche (positive) Form, und folglich
\[ac=(b+i)(b-i)\]
ist, so bezeichnen wir mit \(\gamma\) den grössten gemeinschaftlichen Theiler der beiden ganzen complexen Zahlen \(a\) und \(b+i\), und setzen
\[a=\alpha\gamma,\quad b+i=\beta\gamma;\]
da nun \(\alpha\), \(\beta\) relative Primzahlen sind und beide in der Zahl \(\alpha c=\beta(b-i)\) aufgehen, so muss diese durch das Product \(\alpha\beta\) theilbar sein, und folglich ist
\[c=\beta\delta,\quad b-i=\alpha\delta,\]
wo \(\delta\) ebenfalls eine ganze complexe Zahl bedeutet. Ersetzt man, was stets erlaubt ist, alle hier auftretenden Zahlen durch die conjugirten Zahlen, so ergiebt sich
\[a=\alpha'\gamma',\quad b+i=\alpha'\delta',\]
und da \(\gamma\) der grösste gemeinschaftliche Theiler dieser beiden Zahlen ist, so muss die in beiden aufgehende Zahl \(\alpha'\) nothwendig auch in \(\gamma\) aufgehen; setzt man demgemäss
\[\gamma=\varepsilon\alpha',\]
so folgt
\[a=\varepsilon\alpha\alpha'=\varepsilon N(\alpha),\]
mithin ist \(\varepsilon\) eine natürliche Zahl, und da dieselbe in \(\gamma\), also auch in \(b+i\) aufgeht, so muss sie \(=1\) sein. Wir erhalten daher \(\gamma=\alpha'\), also
\[a=\alpha\alpha'=N(\alpha),\quad b+i=\beta\alpha';\] \NFolio{V94}{450}da aber \(b+i=\alpha'\delta'\), so folgt \(\delta'=\beta\), \(\delta=\beta'\), mithin
\[c=\beta\beta'=N(\beta),\quad b-i=\alpha\beta'.\]
Man setze nun
\[\alpha=p+qi,\quad \beta=r+si,\]
so folgt
\[\begin{aligned}a&=p^2+q^2,&\quad c&=r^2+s^2\\ b&=pr+qs,&\quad 1&=ps-qr,\end{aligned}\]
mithin geht die Form \((1, 0, 1)\) durch die Substitution \(\left(\begin{smallmatrix}p,&r\\q,&s\end{smallmatrix}\right)\) in die Form \((a, b, c)\) über (§. 54); unsere Theorie der ganzen complexen Zahlen liefert also unmittelbar den Beweis, dass alle (positiven) Formen von der Determinante \(-1\) äquivalent sind (§. 68).~---

Genau in derselben Weise, wie hier die ganzen complexen Zahlen \(x+yi\) untersucht sind, würden sich noch manche andere Gebiete von ganzen Zahlen behandeln lassen. Bedeutet z. B. \(\theta\) eine Wurzel von einer der folgenden acht quadratischen Gleichungen
\[\begin{gathered}\theta^2+\theta+1=0, \theta^2+\theta+2=0, \theta^2+2=0, \theta^2+\theta+3=0,\\ \theta^2+\theta-1=0, \theta^2-2=0, \theta^2-3=0, \theta^2+\theta-3=0,\end{gathered}\]
und lässt man \(x\), \(y\) alle ganzen und gebrochenen rationalen Zahlen durchlaufen, so bilden die entsprechenden Zahlen von der Form \(x+y\theta\) einen quadratischen Körper; nach der allgemeinsten Definition der \emph{ganzen algebraischen Zahl}, welche wir in \Go{de-V94-s173}{§. 173} aufstellen werden, sind von diesen Zahlen \(x+y\theta\) alle und nur diejenigen als ganze Zahlen anzusehen, deren Coordinaten \(x\), \(y\) \emph{ganze} rationale Zahlen sind. In jedem der acht auf diese Weise gebildeten Gebiete \([1, \theta]\) von ganzen algebraischen Zahlen gelten nun dieselben Fundamentalgesetze über die Theilbarkeit und die Zusammensetzung der Zahlen aus solchen Zahlen, welche den Namen von Primzahlen verdienen. Dies ergiebt sich sofort durch die Bemerkung, dass in allen diesen Fällen der grösste gemeinschaftliche Theiler von zwei solchen ganzen Zahlen sich durch den bekannten Divisionsprocess finden lässt; man erkennt auch ebenso leicht den Zusammenhang dieser Zahlgebiete mit den quadratischen Formen theils erster, theils zweiter Art (§. 61), deren Determinanten die acht Zahlen
\[\begin{gathered}-3, -7, -2, -11,\\ +5, +2, +3, +13\end{gathered}\]
sind. In den letzten vier Fällen giebt es zwar unendlich viele Einheiten (welche den sämmtlichen Lösungen der Pell'schen \NFolio{V94}{451}Gleichung entsprechen), doch wird hierdurch die Theorie dieser Gebiete nicht wesentlich erschwert. Die genannten Formen bilden jedesmal eine einzige Classe; nur für die Determinante \(+3\) giebt es zwei Classen, welche aber durch Multiplication mit \(-1\) in einander übergehen (vergl. \Go{de-V94-s181}{§§. 181}, 182).

Es giebt ferner Zahlengebiete, in welchen zwar der genannte Divisionsprocess (wenigstens in seiner obigen, einfachsten Form) \emph{nicht} mehr gelingt, in welchen aber \emph{dennoch} dieselben Gesetze der Zusammensetzung der Zahlen aus Primzahlen gelten. Ein Beispiel hierzu liefert das Gebiet der ganzen Zahlen von der Form \(x+y\theta\), wo \(\theta\) eine Wurzel der Gleichung
\[\theta^2+\theta+5=0\]
ist; die entsprechenden quadratischen Formen zweiter Art von der Determinante \(-19\) bilden wieder nur eine einzige Classe.

Gänzlich anders verhält es sich aber z. B. mit dem Gebiete \([1, \theta]\) der ganzen Zahlen von der Form \(x+y\theta\), wo \(\theta\) eine Wurzel der Gleichung
\[\theta^2+5=0\]
bedeutet, und \(x\), \(y\) wieder alle ganzen rationalen Zahlen durchlaufen. Hier gelingt der genannte Divisionsprocess nicht mehr, und zugleich tritt hier zum ersten Male die eigenthümliche Erscheinung auf, dass Zahlen, welche nicht weiter in Factoren von kleinerer Norm zerlegt werden können, doch nicht den Charakter von eigentlichen Primzahlen besitzen, dass vielmehr eine und dieselbe Zahl häufig auf mehrere, wesentlich verschiedene Arten als Product von solchen unzerlegbaren Zahlen dargestellt werden kann; es ist z. B. die Zahl \(21\) gleich
\[3.7=(1+2\theta)(1-2\theta)\]
und jede der vier Zahlen \(3\), \(7\), \(1\pm2\theta\) eine unzerlegbare Zahl\Fn{Vergl. §§. 16, 176.}. Die entsprechenden quadratischen Formen von der Determinante \(-5\) zerfallen in \emph{zwei} verschiedene Classen, als deren Repräsentanten die Formen \((1, 0, 5)\) und \((2, 1, 3)\) angesehen werden können (§. 71), und hiermit hängt die eben beschriebene Erscheinung untrennbar zusammen.

Dieselbe Erscheinung tritt bei unendlich vielen anderen Gebieten von ganzen algebraischen Zahlen in Körpern zweiten oder höheren Grades auf; in allen diesen Fällen schien es ein durchaus \NFolio{V94}{452}hoffnungsloses Unternehmen, die Zusammensetzung und Theilbarkeit der Zahlen auf einfache Gesetze zurückführen zu wollen. Allein, wie es sich bei ähnlicher Lage der Dinge schon öfter in der Entwicklung der mathematischen Wissenschaften ereignet hat, so ist auch hier diese scheinbar unüberwindliche Schwierigkeit zur Quelle einer wahrhaft grossen und folgenschweren Entdeckung geworden; in der That fand \Name{Kummer}\Fn{\emph{Zur Theorie der complexen Zahlen} (Crelle's Journal, Bd. 35).} bei der Untersuchung derjenigen Zahlengebiete, auf welche das Problem der Kreistheilung führt, dass die alten Euclidischen Gesetze der Theilbarkeit auch in diesen Gebieten ihre volle Geltung wieder erlangen, sobald dieselben durch die Einführung neuer Zahlen, die er \emph{ideale Zahlen} nannte, vervollständigt werden. Dasselbe Resultat für \emph{jedes}, aus einer beliebigen algebraischen Gleichung entspringende Gebiet von ganzen Zahlen zu erreichen, ist nun die Aufgabe, die wir in diesem letzten Supplemente des vorliegenden Werkes behandeln und dadurch lösen wollen, dass wir die \emph{Grundlagen einer allgemeinen Zahlentheorie} entwickeln, welche alle speciellen Fälle ohne Ausnahme umfasst.

\Head{\SecMark{V94-s160}{§ 160}§. 160.}
Um dieses Ziel zu erreichen, müssen wir uns vor Allem mit den wichtigsten Grundlagen der heutigen Algebra beschäftigen, was in den nächsten Paragraphen (bis \Go{de-V94-s167}{§. 167}) geschehen soll. Den Ausgangspunct für unsere Darstellung dieses Gegenstandes bildet der folgende, schon oben erwähnte Begriff:

Ein System \(A\) von reellen oder complexen Zahlen \(a\) soll ein \emph{Körper}\Fn{Vergl. \Go{de-V71-s159}{§. 159} der zweiten Auflage dieses Werkes (1871). Dieser Name soll, ähnlich wie in den Naturwissenschaften, in der Geometrie und im Leben der menschlichen Gesellschaft, auch hier ein System bezeichnen, das eine gewisse Vollständigkeit, Vollkommenheit, Abgeschlossenheit besitzt, wodurch es als ein organisches Ganzes, als eine natürliche Einheit erscheint. Anfangs, in meinen Göttinger Vorlesungen (1857 bis 1858), hatte ich denselben Begriff mit dem Namen eines \emph{rationalen Gebietes} belegt, der aber weniger bequem ist. Der Begriff fällt im Wesentlichen zusammen mit Dem, was \Name{Kronecker} einen \emph{Rationalitätsbereich} genannt hat (\emph{Grundzüge einer arithmetischen Theorie der algebraischen Grössen.} 1882). Vergl. auch die von \Name{H. Weber} und mir verfasste \emph{Theorie der algebraischen Functionen einer Veränderlichen.} (Crelle's Journal, Bd. 92, 1882).} heissen, wenn die Summen, Differenzen, Producte und \NFolio{V94}{453}Quotienten von je zwei dieser Zahlen \(a\) demselben System \(A\) angehören.

Dieselbe Eigenschaft sprechen wir auch so aus, dass die Zahlen eines Körpers sich durch die rationalen Operationen (Addition, Subtraction, Multiplication, Division) reproduciren. Hierbei sehen wir es als selbstverständlich an, dass die Zahl Null niemals den Nenner eines Quotienten bilden kann; wir setzen deshalb auch immer voraus, dass ein Körper mindestens eine von Null verschiedene Zahl enthält, weil sonst von einem Quotienten innerhalb dieses Systems gar nicht gesprochen werden könnte.

Offenbar bildet das System \(R\) aller \emph{rationalen} Zahlen einen Körper, und dies ist der einfachste oder, wie man auch sagen kann, der \emph{kleinste} Körper, weil er in jedem anderen Körper \(A\) vollständig enthalten ist. In der That, wählt man aus \(A\) nach Belieben eine von Null verschiedene Zahl \(a\) aus, so ist der Quotient dieser Zahl \(a\) in sich selbst, d. h. die Zahl \(1\), zufolge der Definition ebenfalls in \(A\) enthalten, und da aus dieser Zahl durch wiederholte Addition und Subtraction alle ganzen rationalen Zahlen, und hieraus durch Division alle rationalen Zahlen entstehen, so ist \(R\) gänzlich in \(A\) enthalten.

Jede bestimmte irrationale Wurzel \(\theta\) einer quadratischen Gleichung mit rationalen Coefficienten erzeugt, wie schon in \Go{de-V94-s159}{§. 159} bemerkt ist, einen bestimmten \emph{quadratischen} Körper, den wir mit \(R(\theta)\) bezeichnen werden; er besteht aus allen Zahlen von der Form \(x+y\theta\), wo \(x\) und \(y\) alle rationalen Zahlen durchlaufen. Man sieht leicht ein, dass es unendlich viele verschiedene quadratische Körper \(R(\theta)\) giebt, obgleich ein und derselbe Körper immer durch unendlich viele verschiedene Zahlen \(\theta\) erzeugt wird.

Das System \(Z\) \emph{aller} reellen und complexen Zahlen ist ebenfalls ein Körper, und zwar der denkbar \emph{grösste}, weil jeder andere Körper in ihm enthalten ist. Zwischen den beiden Extremen \(R\) und \(Z\) liegt ferner der Körper, welcher aus allen \emph{reellen}, sowohl rationalen als irrationalen Zahlen besteht.

Man hat, wie schon die eben erwähnten Beispiele zeigen, sehr häufig auszudrücken, dass alle Zahlen eines Körpers \(D\) auch einem Körper \(M\) angehören; in diesem Falle wollen wir der Kürze halber \(D\) einen \emph{Divisor} von \(M\), umgekehrt \(M\) ein \emph{Multiplum} von \(D\) nennen. Hiernach ist jeder Körper Divisor und Multiplum von sich selbst, und wenn jeder der beiden Körper \NFolio{V94}{454}\(A\), \(B\) Divisor des anderen ist, so sind sie identisch, was durch \(A=B\) bezeichnet wird. Ist \(D\) ein Divisor von \(M\), aber verschieden von \(M\), so mag \(D\) ein \emph{echter} Divisor von \(M\), und \(M\) ein \emph{echtes} Multiplum von \(D\) heissen. Ist \(A\) Divisor von \(B\), und \(B\) Divisor von \(C\), so ist \(A\) auch Divisor von \(C\). Der Körper \(R\) ist ein gemeinschaftlicher Divisor, der Körper \(Z\) ein gemeinsames Multiplum aller Körper.

Aus gegebenen Körpern lassen sich nun nach bestimmten Regeln neue Körper bilden; wir betrachten im Folgenden zwei solche Körperbildungen, nämlich die des \emph{grössten} gemeinsamen Divisors und die des \emph{kleinsten} gemeinsamen Multiplums oder des \emph{Productes.}

Sind \(A\), \(B\) zwei beliebige Körper, so ist der Inbegriff \(D\) aller derjenigen Zahlen \(u\), \(v\ldots\), welche beiden Körpern gemeinsam angehören, wieder ein Körper, weil die Summen, Differenzen, Producte, Quotienten von \(u\), \(v\) sowohl in \(A\) als in \(B\), also auch in \(D\) enthalten sind. Dieser Körper \(D\) ist ein gemeinsamer Divisor von \(A\), \(B\), und er soll der \emph{grösste} gemeinsame Divisor von \(A\), \(B\) heissen, weil jeder andere offenbar Divisor von \(D\) ist. Wenn \(A\) Divisor von \(B\) ist, so ist \(D=A\), und umgekehrt.

Diese Betrachtung lässt sich unmittelbar auf ein System von mehr als zwei, ja von unendlich vielen Körpern \(A\), \(B\ldots\) übertragen; die Gesammtheit derjenigen Zahlen, welche allen diesen Körpern gemeinsam angehören, ist ein Körper und heisst ihr grösster gemeinsamer Divisor.

Die zweite Art der Körperbildung beruht auf der folgenden, ebenfalls sehr einfachen Betrachtung. Ist ein bestimmtes System \(G\) von Zahlen \(g\) gegeben, deren Anzahl endlich oder unendlich sein kann, so giebt es immer solche Körper \(M'\) (z. B. den oben genannten Körper \(Z\)), in welchen alle diese Zahlen \(g\) enthalten sind; der grösste gemeinsame Divisor \(M\) aller dieser Körper \(M'\) ist nach dem Obigen selbst ein solcher Körper \(M'\), und zwar von allen der kleinste. Es ist wichtig, sich von diesem, durch das System \(G\) vollständig bestimmten Körper \(M\), durch eine einfache Construction ein deutliches Bild zu verschaffen, wobei wir annehmen dürfen, dass \(G\) nicht aus der einzigen Zahl Null besteht. Zunächst muss \(M\) jede Zahl \(h\) enthalten, welche entweder selbst eine Zahl \(g\) oder doch ein Product aus mehreren\Fn{Hiermit soll, wie auch später, immer eine \emph{endliche} Anzahl von Dingen bezeichnet werden.} Factoren \(g\) \NFolio{V94}{455}ist; diese Zahlen \(h\) reproduciren sich durch Multiplication. Sodann muss \(M\) jede Zahl \(k\) enthalten, welche entweder selbst eine Zahl \(h\) oder doch eine Summe von mehreren Zahlen \(h\) ist; diese Zahlen \(k\), unter denen sich auch die Zahlen \(g\) befinden, reproduciren sich durch Addition und Multiplication. Ferner muss \(M\) jede Differenz \(l\) von irgend zwei Zahlen \(k\) enthalten; diese Zahlen \(l\) reproduciren sich durch Addition, Subtraction und Multiplication, und unter ihnen befinden sich auch alle Zahlen \(k=(k+k)-k\). Endlich muss \(M\) auch jeden Quotienten \(m\) von irgend zwei Zahlen \(l\) enthalten; diese Zahlen \(m\) reproduciren sich durch alle vier rationalen Operationen und bilden offenbar den Körper \(M\), weil unter ihnen sich jede Zahl \(l=ll:l\), folglich auch jede Zahl \(k\), \(h\), \(g\) befindet. Auf diese Weise hat sich ergeben, dass jede Zahl \(m\) dieses Körpers \(M\) durch eine \emph{endliche} Anzahl rationaler Operationen aus den Zahlen \(g'\), \(g''\ldots\) des gegebenen Systems \(G\) herstellbar ist; solche Zahlen \(m\) heissen \emph{rational darstellbar durch das System \(G\)}; der Körper \(M\) ist der Inbegriff aller dieser Zahlen \(m\) und kann zweckmässig durch \(R(G)\) oder \(R(g', g''\ldots)\) bezeichnet werden. Im Anschluss an eine von \Name{Galois} herrührende Ausdrucksweise wollen wir auch sagen, der Körper \(M\) entstehe aus dem Körper \(R\) der rationalen Zahlen durch \emph{Adjunction} des Systems \(G\) der Zahlen \(g'\), \(g''\ldots\); allgemeiner bezeichnen wir, wenn \(A\) irgend ein Körper ist, mit \(A(g', g''\ldots)\) den durch Adjunction der Zahlen \(g'\), \(g''\ldots\) aus \(A\) erzeugten Körper, d. h. den kleinsten Körper, welcher ausser den Zahlen des Körpers \(A\) auch die Zahlen \(g'\), \(g''\ldots\) enthält.

Liegt nun irgend ein System von Körpern \(A\), \(B\ldots\) vor, und nimmt man in das System \(G\) jede und nur jede solche Zahl \(g\) auf, welche in mindestens einem dieser Körper enthalten ist, so wird der entsprechende Körper \(M\), welcher aus allen durch diese Zahlen \(g\) rational darstellbaren Zahlen \(m\) besteht, ein gemeinsames Multiplum von \(A\), \(B\ldots\), und zwar das \emph{kleinste}, weil nach dem Obigen jedes andere \(M'\) ein Multiplum von \(M\) ist. Der Kürze halber werden wir aber den Körper \(M\) auch das \emph{Product} der \emph{Factoren} \(A\), \(B\ldots\) nennen und mit \(AB\ldots\) bezeichnen, wobei die Anordnung der Factoren gleichgültig ist; denn offenbar ist \(AB=BA\), \((AB)C=A(BC)\) u. s. w. Wendet man die oben beschriebene Construction des Körpers \(M\) auf den Fall von zwei Körpern \(A\), \(B\) an, so besteht das System \(G\) aus \NFolio{V94}{456}allen Zahlen \(a\) des Körpers \(A\) und allen Zahlen \(b\) des Körpers \(B\), die Zahlen \(h\) sind die Producte \(ab\), die Zahlen \(k\) und \(l\) sind Summen von solchen Producten, und folglich besteht das Product \(AB\) aus allen Quotienten von der Form
\[m=\frac{a_1'b_1'+a_2'b_2'+\cdots+a_r'b_r'}{a_1b_1+a_2b_2+\cdots+a_sb_s}.\]
Dass \(A\) ein Divisor von \(B\) ist, kann bequem durch \(AB=B\) ausgedrückt werden, und immer ist \(AA=A\).

\Head{\SecMark{V94-s161}{§ 161}§. 161.}
Es geschieht in der Mathematik und in anderen Wissenschaften sehr häufig, dass, wenn ein System \(A\) von Dingen oder Elementen \(a\) vorliegt, jedes bestimmte Element \(a\) nach einem gewissen Gesetze durch ein bestimmtes, ihm entsprechendes Element \(a'\) ersetzt wird (welches in \(A\) enthalten sein kann oder auch nicht); ein solches Gesetz pflegt man eine \emph{Substitution} zu nennen, und man sagt, dass durch diese Substitution das Element \(a\) in das Element \(a'\), und ebenso das System \(A\) in das System \(A'\) der Elemente \(a'\) übergeht\Fn{Schon in der dritten Auflage dieses Werkes (1879, Anmerkung auf S. 470) ist ausgesprochen, dass auf dieser Fähigkeit des Geistes, ein Ding \(a\) mit einem Ding \(a'\) zu vergleichen, oder \(a\) auf \(a'\) zu beziehen, oder dem \(a\) ein \(a'\) entsprechen zu lassen, ohne welche überhaupt kein Denken möglich ist, auch die gesammte Wissenschaft der Zahlen beruht. Die Durchführung dieses Gedankens ist seitdem veröffentlicht in meiner Schrift \emph{Was sind und was sollen die Zahlen?} (Braunschweig 1888); die daselbst angewandte Bezeichnungsweise für Abbildungen und deren Zusammensetzung weicht äusserlich von der hier gebrauchten ein wenig ab.}. Die Ausdrucksweise gestaltet sich noch etwas bequemer und anschaulicher, wenn man, was wir thun wollen, diese Substitution wie eine \emph{Abbildung} des Systems \(A\) auffasst und demgemäss \(a'\) das \emph{Bild} von \(a\), ebenso \(A'\) das Bild von \(A\) nennt. Der Deutlichkeit halber ist es oft nothwendig, ein solches Abbildungsgesetz, um es von anderen zu unterscheiden, mit einem besonderen Zeichen, z. B. \(\varphi\), zu belegen; geschieht dies, so wollen wir das Bild \(a'\), in welches \(a\) durch \(\varphi\) übergeht, auch durch \(a\varphi\) bezeichnen; ist ferner \(T\) ein \emph{Theil} von \(A\), d. h. ein System von Elementen \(t\), welche alle in \(A\) enthalten sind, so soll \(T\varphi\) das System bedeuten, welches aus den Bildern \NFolio{V94}{457}\(t\varphi\) aller dieser Elemente \(t\) besteht; demnach ist \(A\varphi\) identisch mit dem obigen \(A'\).

Wir wenden nun diesen Begriff auf einen beliebigen \emph{Zahlenkörper} \(A\) an, betrachten aber nur solche Substitutionen \(\varphi\), durch welche jede in \(A\) enthaltene Zahl \(a\) wieder in eine Zahl \(a'=a\varphi\) übergeht. In dieser Allgemeinheit aufgefasst, würden solche Substitutionen indessen noch gar kein Interesse darbieten; wir fragen vielmehr, ob es möglich ist, die Zahlen \(a\) des Körpers \(A\) in der Weise durch Zahlen \(a'\) abzubilden, \emph{dass alle zwischen den Zahlen \(a\) bestehenden rationalen Beziehungen sich vollständig auf die Bilder \(a'\) übertragen}; oder mit anderen Worten, wir verlangen, dass, wenn aus beliebigen Zahlen \(u\), \(v\), \(w\ldots\) des Körpers \(A\) durch rationale Operationen eine Zahl \(t\) abgeleitet ist, welche folglich ebenfalls dem Körper \(A\) angehört, durch dieselben rationalen Operationen aus den Bildern \(u'\), \(v'\), \(w'\ldots\) immer das Bild \(t'\) der Zahl \(t\) entstehen soll. Eine Substitution oder Abbildung \(\varphi\), welche sich durch diese Eigenschaft vor anderen auszeichnet, wollen wir eine \emph{Permutation des Körpers \(A\)} nennen. Da jede rationale Operation aus einer endlichen Anzahl von einfachen Additionen, Subtractionen, Multiplicationen und Divisionen zusammengesetzt ist, so leuchtet ein, dass die Abbildung \(\varphi\) stets und nur dann eine solche Permutation ist, wenn für je zwei in \(A\) enthaltene Zahlen \(u\), \(v\) die folgenden vier \emph{Grundgesetze} gelten:
\[(u+v)'=u'+v'\tag{1}\]
\[(u-v)'=u'-v'\tag{2}\]
\[(uv)'=u'v'\tag{3}\]
\[\left(\frac{u}{v}\right)'=\frac{u'}{v'}.\tag{4}\]

Von diesen für eine Permutation charakteristischen, d. h. erforderlichen und hinreichenden Bedingungen verlangt die letzte offenbar, \emph{dass die Bilder \(a'\) nicht alle verschwinden}; umgekehrt, wenn eine \emph{Abbildung} \(\varphi\), durch welche jede Zahl \(a\) des Körpers \(A\) in eine Zahl \(a'\) übergeht, diese Eigenschaft besitzt und ausserdem den Gesetzen (1) und (3) gehorcht, so ergeben sich hieraus, wie wir jetzt beweisen wollen, die Gesetze (2) und (4), und folglich ist \(\varphi\) eine \emph{Permutation} des Körpers \(A\). In der That, aus der Gleichung (1) folgt unmittelbar die Gleichung (2), wenn man, was offenbar erlaubt ist, die willkürliche Zahl \(u\) des Körpers \NFolio{V94}{458}\(A\) durch die ebenfalls in \(A\) enthaltene Zahl \((u-v)\) ersetzt; ebenso darf man in (3), wenn \(v\) von Null verschieden ist, \(u\) durch den Quotienten \(u:v\) ersetzen, wodurch man zunächst
\[u'=\left(\frac{u}{v}\right)'v'\]
erhält; wäre nun \(v'=0\), so würden die Bilder \(u'\) von \emph{allen} in \(A\) enthaltenen Zahlen \(u\) verschwinden, was aber im Widerspruch mit unserer ausdrücklichen Voraussetzung steht; mithin ist das Bild \(v'\) jeder von Null verschiedenen Zahl \(v\) ebenfalls von Null verschieden, und es gilt folglich das Gesetz (4), was zu beweisen war.

Es ergiebt sich ferner, dass das System \(A'\), in welches der Körper \(A\) durch eine Permutation \(\varphi\) übergeht, wieder ein \emph{Körper} ist. Berücksichtigt man nämlich, dass \(A'\) aus allen und nur solchen Zahlen \(u'\), \(v'\ldots\), besteht, welche Bilder von Zahlen \(u\), \(v\ldots\) des Körpers \(A\) sind, und dass jede von Null verschiedene Zahl \(v'\) des Systems \(A'\) zufolge (1) gewiss das Bild einer von Null verschiedenen Zahl \(v\) des Körpers \(A\) ist, so ergiebt sich, dass die Summen, Differenzen, Producte, Quotienten von je zwei in \(A'\) enthaltenen Zahlen \(u'\), \(v'\) ebenfalls dem System \(A'\) angehören, weil sie zufolge der Gesetze (1), (2), (3), (4) ebenfalls Bilder von Zahlen des Körpers \(A\) sind; mithin ist \(A'\) ein Körper, was zu beweisen war.

Wir bemerken sodann, dass je zwei von einander \emph{verschiedene} Zahlen \(u\), \(v\) des Körpers \(A\) auch von einander \emph{verschiedene} Bilder \(u'\), \(v'\) besitzen\Fn{Nach der in der oben citirten Schrift (§. 3) gewählten Ausdrucksweise ist daher jede Permutation eines Körpers eine \emph{ähnliche} oder \emph{deutliche} Abbildung desselben; \(A\) und \(A'\) sind \emph{ähnliche} Systeme.}, weil sonst zufolge (2) das Bild der von Null verschiedenen Zahl \((u-v)\) verschwinden würde, was, wie wir oben schon bewiesen haben, nicht möglich ist. Mithin ist jede bestimmte im Körper \(A'\) enthaltene Zahl \(a'\) das Bild von einer einzigen, völlig bestimmten Zahl \(a\) des Körpers \(A\), und folglich kann man der Permutation \(\varphi\), durch welche \(A\) in \(A'\) übergeht, eine mit \(\varphi^{-1}\) zu bezeichnende Abbildung des Körpers \(A'\) gegenüberstellen, durch welche jede bestimmte, in \(A'\) enthaltene Zahl \(a'\) in diese bestimmte Zahl \(a\) des Körpers \(A\) übergeht; diese Abbildung \(\varphi^{-1}\) ist aber gewiss eine \emph{Permutation des} \NFolio{V94}{459}\emph{Körpers \(A'\)}; denn wenn \(u'\), \(v'\) zwei beliebige Zahlen des Körpers \(A'\), und \(u\), \(v\) die ihnen entsprechenden Zahlen des Körpers \(A\) bedeuten, so gehen zufolge (1) und (3) die Zahlen \(u'+v'\) und \(u'v'\) des Körpers \(A'\) durch \(\varphi^{-1}\) in die Zahlen \(u+v\) und \(uv\) über, was zu zeigen war. Ausserdem leuchtet ein, dass der Körper \(A'\) durch \(\varphi^{-1}\) in den vollen Körper \(A\), nicht etwa in einen echten Divisor von \(A\) übergeht; denn \emph{jede} in \(A\) enthaltene Zahl \(a\) ist wirklich das durch die Permutation \(\varphi^{-1}\) erzeugte Bild einer in \(A'\) enthaltenen Zahl \(a'\). Wir wollen jede dieser beiden Permutationen \(\varphi\) und \(\varphi^{-1}\) die \emph{umgekehrte} oder \emph{inverse} der anderen nennen, die beiden Körper \(A\) und \(A'\) sollen \emph{conjugirte Körper}, und je zwei einander entsprechende Zahlen \(a\) und \(a'\) sollen \emph{conjugirte Zahlen} heissen.

Diejenige Abbildung eines Körpers \(A\)\Sic{d115} durch welche jede seiner Zahlen \emph{in sich selbst} übergeht, genügt offenbar den Bedingungen (1), (2), (3), (4) und ist folglich eine Permutation; wir wollen sie die \emph{identische} Permutation von \(A\) nennen. Hieraus geht hervor, dass jeder Körper mit sich selbst conjugirt ist.

Der in \Go{de-V94-s159}{§. 159} betrachtete Körper \(J\) oder \(R(i)\) besitzt ausser der identischen noch eine zweite Permutation, durch welche jede in ihm enthaltene Zahl \(x+yi\) in die conjugirte Zahl \(x-yi\) übergeht. Dieselbe Permutation gilt, wenn \(x\), \(y\) nicht auf rationale Zahlen beschränkt werden, sondern beliebige reelle Zahlen bedeuten, auch für den aus allen Zahlen bestehenden Körper \(Z\).

Wir haben im vorigen Paragraphen gesehen, dass jeder Körper \(A\) auch alle rationalen Zahlen enthält; ist nun \(\varphi\) wieder eine beliebige Permutation von \(A\), und wendet man das Gesetz (4) auf den Fall \(u=v\) an, so ergiebt sich, dass \(1'=1\) ist, und hieraus folgt mit Rücksicht auf die Gesetze (1), (2), (3), (4), dass jede \emph{rationale} Zahl des Körpers \(A\), weil sie durch eine endliche Anzahl von einfachen rationalen Operationen aus der Zahl \(1\) entsteht, durch die Permutation \(\varphi\) \emph{in sich selbst} übergeht. Der Körper \(R\) der rationalen Zahlen besitzt daher keine andere, als die identische Permutation.

Ist \(\varphi\) eine Permutation des Körpers \(A\), so wollen wir umgekehrt sagen, \(A\) \emph{gehöre zu} \(\varphi\) oder sei der zu \(\varphi\) \emph{gehörige} Körper, oder wir wollen der Kürze halber \(A\) auch geradezu \emph{den Körper der Permutation \(\varphi\)} nennen, während \(A\varphi\) \emph{der durch \(\varphi\) erzeugte Körper} heisst.

\NFolio{V94}{460}Dass \(\varphi\) und \(\psi\) nur verschiedene Zeichen für eine und dieselbe Körper-Permutation sind, werden wir durch \(\varphi=\psi\) andeuten; hierin liegt also, dass \(\varphi\) und \(\psi\) Permutationen desselben Körpers \(A\) sind, und dass für jede in \(A\) enthaltene Zahl \(a\) stets \(a\varphi=a\psi\) ist. Falls eine dieser beiden Bedingungen nicht erfüllt ist, nennen wir \(\varphi\) und \(\psi\) \emph{verschieden.}

Bedeutet nun \(\Phi\) ein System von Permutationen irgend welcher Körper, so wollen wir eine in allen diesen Körpern (also auch in ihrem grössten gemeinsamen Divisor) enthaltene Zahl \emph{einwerthig}, \emph{zweiwerthig} u. s. w. \emph{in Bezug auf \(\Phi\)} oder \emph{zu \(\Phi\)} nennen, je nachdem die Anzahl der \emph{verschiedenen} Werthe, in welche sie durch alle diese Permutationen übergeht, \(=1\), \(2\) u. s. w. ist. Nach dem Obigen ist daher jede \emph{rationale} Zahl einwerthig in Bezug auf jedes System \(\Phi\); ebenso wichtig ist der folgende Satz:

\emph{Ist \(\Phi\) ein System von \(n\) verschiedenen Permutationen \(\varphi_1\), \(\varphi_2\ldots\varphi_n\) desselben Körpers \(A\), so giebt es in letzterem unendlich viele Zahlen, welche \(n\)-werthig zu \(\Phi\) sind.}

Um dies zu beweisen, wollen wir, wenn \(t\) irgend eine Zahl in \(A\) bedeutet, der Kürze halber \(t\varphi_r=t_r\) setzen. Ist \(n=2\), so versteht sich der Satz nach dem Obigen von selbst. Ist \(n>2\), so dürfen wir annehmen, es sei schon eine Zahl \(a\) in \(A\) gefunden, welche durch die \(n-1\) Permutationen \(\varphi_2\), \(\varphi_3\ldots\varphi_n\) in ebenso viele verschiedene Zahlen \(a_2\), \(a_3\ldots a_n\) übergeht. Wenn nun \(a_1\) ebenfalls von allen diesen Zahlen verschieden ist, so besitzt die Zahl \(a\) die im Satze ausgesprochene Eigenschaft. Im entgegengesetzten Falle, wenn z. B. \(a_1=a_2\) ist, wähle man aus \(A\) eine andere Zahl \(b\) aus, welche durch \(\varphi_1\), \(\varphi_2\) in zwei verschiedene Zahlen \(b_1\), \(b_2\) übergeht, und betrachte alle Zahlen von der Form \(y=ax+b\), welche durch beliebige \emph{rationale} Zahlen \(x\) erzeugt werden und folglich demselben Körper \(A\) angehören; da \(x\) nach dem Obigen durch jede Permutation in sich selbst übergeht, so ist nach den Gesetzen (1) und (3) allgemein \(y_r=a_rx+b_r\), also auch
\[y_r-y_s=(a_r-a_s)x+(b_r-b_s),\]
wo \(r\), \(s\) irgend eine Combination von zwei verschiedenen Zahlen aus der Reihe \(1\), \(2\ldots n\) bedeutet. Für die Combination \(r=1\), \(s=2\) ergiebt sich, dass die Zahlen \(y_1\), \(y_2\) stets von einander verschieden ausfallen, wie auch die rationale Zahl \(x\) gewählt sein mag, weil \(a_1=a_2\), aber \(b_1\) von \(b_2\) verschieden ist. Für jede der übrigen Combinationen \(r\), \(s\) ist \(a_r\) verschieden von \(a_s\), und \NFolio{V94}{461}folglich giebt es entweder gar keine oder nur eine rationale Zahl \(x\), für die \(y_r=y_s\) wird; schliesst man, indem man alle Combinationen durchgeht, diese etwa vorhandenen Zahlen \(x\) aus, deren Anzahl gewiss \(<\frac{1}{2}n(n-1)\) ist, so erzeugt jede andere rationale Zahl \(x\) gewiss eine Zahl \(y\), welche durch die \(n\) Permutationen in \(n\) verschiedene Zahlen \(y_1\), \(y_2\ldots y_n\) übergeht, was zu beweisen war.

Hieraus ziehen wir noch eine wichtige Folgerung. Nach einem sehr bekannten Satze der Determinanten-Theorie, auf den wir später (in \Go{de-V94-s167}{§. 167}) noch einmal zurückkommen werden, ist das Product aller derjenigen Differenzen \(y_r-y_s\), in denen \(r<s\), gleich der Determinante
\[\begin{vmatrix}y_1^{n-1}&y_1^{n-2}&\ldots&y_1&1\\ y_2^{n-1}&y_2^{n-2}&\ldots&y_2&1\\ \hdotsfor{5}\\ y_n^{n-1}&y_n^{n-2}&\ldots&y_n&1\end{vmatrix}\]
deren Elemente die Potenzen \((y_r)^{n-s}\) sind, wo jetzt \(r\), \(s\) unabhängig von einander alle Werthe \(1\), \(2\ldots n\) durchlaufen. Diese Determinante ist daher in unserem Falle von Null verschieden\Sic{d116} Da nun \(y_r=y\varphi_r\) und folglich nach dem Gesetze (3) die Potenz \((y_r)^{n-s}=(y^{n-s})\varphi_r\) ist, so erhält man, wenn man \(y^{n-s}=a^{(s)}\) setzt, den Satz:

\emph{Sind die \(n\) Permutationen \(\varphi_1\), \(\varphi_2\ldots\varphi_n\) desselben Körpers \(A\) von einander verschieden, so giebt es in \(A\) ein System von \(n\) Zahlen \(a'\), \(a''\ldots a^{(n)}\) der Art, dass die aus den Elementen \(a^{(s)}\varphi_r\) gebildete Determinante nicht verschwindet.}

\Head{\SecMark{V94-s162}{§ 162}§. 162.}
Nach diesen Betrachtungen, welche sich auf Permutationen eines und desselben Körpers beziehen, gehen wir zu der \emph{Zusammensetzung}\Fn{Dieselbe bildet nur einen speciellen Fall der Zusammensetzung von Abbildungen beliebiger Systeme; vergl. den Schluss in §. 2 meiner oben citirten Schrift, wo aber die Bezeichnungsweise eine andere ist.} von zwei Permutationen \(\varphi\), \(\psi\) über, die aber nur dann möglich ist, wenn \(\psi\) eine Permutation des durch \(\varphi\) erzeugten Körpers \(A\varphi\) ist; im Anschluss an die einzuführende \NFolio{V94}{462}Zeichensprache kann man zweckmässig \(\psi\) einen \emph{rechten Nachbar von \(\varphi\)}, und \(\varphi\) einen \emph{linken Nachbar von \(\psi\)} nennen. Jede bestimmte Zahl \(a\) des Körpers \(A\) geht durch die Permutation \(\varphi\) in eine bestimmte Zahl \(a\varphi\) des Körpers \(A\varphi\), und diese geht durch \(\psi\) in eine bestimmte Zahl \((a\varphi)\psi\) über; man kann daher eine \emph{Abbildung} \(\pi\) des Körpers \(A\) dadurch definiren, dass man allgemein \(a\pi=(a\varphi)\psi\) setzt. Wendet man nun die Gesetze (1) und (3) des vorigen Paragraphen erst auf \(\varphi\), dann auf \(\psi\) an, so ergiebt sich, wie der Leser leicht finden wird, dass dieselben Gesetze auch für diese Abbildung \(\pi\) gelten, und da die Bilder \(a\pi\) offenbar nicht alle verschwinden (weil z. B. \(1\pi=1\) ist), so ist \(\pi\) eine \emph{Permutation} des Körpers \(A\). Wir nennen sie die \emph{Resultante der Componenten} \(\varphi\), \(\psi\) und bezeichnen sie durch das Symbol \(\varphi\psi\), wobei der Einfluss der \emph{linken} oder \emph{ersten} Componente \(\varphi\) von dem der \emph{rechten} oder \emph{zweiten} Componente \(\psi\) durch die Stellung wohl zu unterscheiden ist. Die Definition dieser Resultante \(\varphi\psi\) besteht nach dem Obigen darin, dass das aus jeder in \(A\) enthaltenen Zahl \(a\) erzeugte Bild
\[a(\varphi\psi)=(a\varphi)\psi\]
ist; man kann daher unbedenklich die Klammern weglassen und dieses Bild kurz durch \(a\varphi\psi\) bezeichnen. Ebenso leicht erkennt man, dass, wenn \(T\) irgend ein Theil von \(A\) ist, die beiden Systeme \(T(\varphi\psi)\) und \((T\varphi)\psi\) vollständig identisch sind und daher kurz durch \(T\varphi\psi\) bezeichnet werden können. Hieraus ergiebt sich unmittelbar der Satz:

\emph{Wenn zwei Körper \(A\), \(A''\) mit einem dritten \(A'\) conjugirt sind, so sind sie auch mit einander conjugirt.}

Denn zufolge der Annahme giebt es eine Permutation \(\varphi\) von \(A\), und eine Permutation \(\psi\) von \(A'\), für welche \(A\varphi=A'\), und \(A'\psi=A''\) wird; mithin ist \(A(\varphi\psi)=(A\varphi)\psi=A'\psi=A''\), was zu beweisen war.

Nachdem die Zusammensetzung benachbarter Permutationen ausführlich beschrieben ist, heben wir noch die folgenden, darauf bezüglichen wichtigen Sätze hervor, deren Beweise der Leser leicht finden wird.

Ist \(\varphi\) eine Permutation des Körpers \(A\), so ist \(\varphi\varphi^{-1}\) die identische Permutation von \(A\). Ist \(\psi\) ein rechter Nachbar von \(\varphi\), so ist \(\psi^{-1}\) ein linker Nachbar von \(\varphi^{-1}\), und \((\varphi\psi)^{-1}=\psi^{-1}\varphi^{-1}\). Ist ferner \(\psi_1\) ebenfalls ein rechter Nachbar von \(\varphi\), und \(\varphi_1\) ein \NFolio{V94}{463}linker Nachbar von \(\psi\), so folgt aus \(\varphi\psi=\varphi\psi_1\), dass \(\psi=\psi_1\), und aus \(\varphi\psi=\varphi_1\psi\), dass \(\varphi=\varphi_1\) ist. Wenn ausserdem die Permutation \(\chi\) ein rechter Nachbar von \(\psi\) ist, so ist \((\varphi\psi)\chi=\varphi(\psi\chi)\), und man kann daher diese Resultante kurz durch \(\varphi\psi\chi\) bezeichnen; hieraus ergiebt sich, wenn man dieselbe Schlussweise wie in §. 2 anwendet, die vollständig bestimmte Bedeutung der Resultante \(\varphi_1\varphi_2\ldots\varphi_{n-1}\varphi_n\) von \(n\) Componenten \(\varphi_1\), \(\varphi_2\ldots\varphi_{n-1}\), \(\varphi_n\), deren jede ein rechter Nachbar der vorhergehenden ist; da die Componenten nicht mit einander vertauscht werden dürfen, und jede immer nur mit der nächstfolgenden zu einer Resultante verbunden werden kann, so ist die Anzahl der verschiedenen Herstellungsarten dieser Resultante \(=(n-1)(n-2)\ldots2.1\).

\Head{\SecMark{V94-s163}{§ 163}§. 163.}
Ausser der eben beschriebenen Zusammensetzung benachbarter Permutationen haben wir nun noch die ebenso wichtigen Beziehungen zu betrachten, welche zwischen den Permutationen eines Körpers und denen seiner Divisoren stattfinden. Ist der Körper \(A\) ein Divisor des Körpers \(M\), und \(\pi\) eine Permutation des letzteren, so ist in ihr immer eine \emph{vollständig bestimmte} Abbildung \(\varphi\) von \(A\) enthalten, welche darin besteht, dass für jede in \(A\), also auch in \(M\) enthaltene Zahl \(a\) das Bild \(a\varphi=a\pi\) ist, und es leuchtet aus den Grundgesetzen in \Go{de-V94-s161}{§. 161} unmittelbar ein, dass diese Abbildung \(\varphi\) eine \emph{Permutation} von \(A\) ist; wir wollen sie \emph{den auf \(A\) bezüglichen Divisor} von \(\pi\), und umgekehrt \(\pi\) \emph{ein Multiplum von} \(\varphi\) nennen. Offenbar ist \(\varphi^{-1}\) zugleich ein Divisor von \(\pi^{-1}\). Wenn \(A=M\) ist, so ist natürlich auch \(\varphi=\pi\); in jedem anderen Falle, d. h. wenn \(A\) ein \emph{echter} Divisor von \(M\) ist, wird man aber \(\varphi\) von \(\pi\) streng unterscheiden müssen\Fn{Auf diese Unterscheidung brauchte in der oben citirten Schrift (§. 2) kein Gewicht gelegt zu werden.}. Ist \(\pi\) wieder ein Divisor einer Permutation \(\varrho\), so leuchtet ein, dass \(\varphi\) auch ein Divisor von \(\varrho\) ist. Ist \(\pi\) die identische Permutation von \(M\), so ist \(\varphi\) die identische Permutation von \(A\). Die einzige --- nämlich die identische --- Permutation des Körpers \(R\) der rationalen Zahlen ist (nach \Go{de-V94-s161}{§. 161}) gemeinsamer Divisor aller Körper-Permutationen. Allgemein gilt der folgende Fundamentalsatz:

\NFolio{V94}{464}\emph{Bedeutet \(\Pi\) irgend ein System von Permutationen \(\pi\) beliebiger Körper \(M\), so bildet die Gesammtheit \(A\) aller zu \(\Pi\) einwerthigen Zahlen \(a\) einen Körper, der ein gemeinsamer Divisor der Körper \(M\) ist; die Permutationen \(\pi\) haben alle einen und denselben auf \(A\) bezüglichen Divisor \(\varphi\), und jeder gemeinsame Divisor \(\psi\) der Permutationen \(\pi\) ist Divisor dieser Permutation \(\varphi\).}

Denn das Wesen einer zu \(\Pi\) \emph{einwerthigen} Zahl \(a\) besteht (nach \Go{de-V94-s161}{§. 161}) darin, dass die den sämmtlichen Permutationen \(\pi\) entsprechenden Bilder \(a\pi\) einen und denselben Werth besitzen, mithin folgt aus den Grundgesetzen (in \Go{de-V94-s161}{§. 161}), dass die Summen, Differenzen, Producte und Quotienten von je zwei solchen einwerthigen Zahlen \(u\), \(v\) ebenfalls einwerthig zu \(\Pi\) sind; also ist \(A\) ein Körper. Definirt man ferner die Abbildung \(\varphi\) von \(A\), indem man \(a\varphi=a\pi\) setzt, so ist \(\varphi\) offenbar der auf \(A\) bezügliche Divisor von jeder einzelnen Permutation \(\pi\). Wenn endlich eine Permutation \(\psi\) eines Körpers \(B\) gemeinsamer Divisor der Permutationen \(\pi\), und \(b\) irgend eine Zahl in \(B\) ist, so muss \(b\psi\) mit jedem der Bilder \(b\pi\) übereinstimmen, d. h. \(b\) ist eine zu \(\Pi\) einwerthige Zahl; folglich ist \(B\) Divisor von \(A\), und zugleich \(\psi\) Divisor von \(\varphi\), was zu beweisen war.

Da dieser Körper \(A\), welcher ein gemeinsamer, aber keineswegs immer der grösste gemeinsame Divisor der Körper \(M\) ist, durch das System \(\Pi\) vollständig bestimmt ist, so wollen wir sagen, \(A\) \emph{gehöre} zu \(\Pi\) oder sei der \emph{zu \(\Pi\) gehörige} Körper, oder wir wollen kurz \(A\) \emph{den Körper des Systems \(\Pi\)} nennen, und man sieht sofort, dass diese Ausdrucksweise, falls \(\Pi\) nur aus einer einzigen Permutation besteht, vollständig mit der in \Go{de-V94-s161}{§. 161} eingeführten übereinstimmt. Die Permutation \(\varphi\) kann unbedenklich der \emph{grösste} gemeinsame Divisor der Permutationen \(\pi\) genannt werden; der Kürze halber wollen wir aber \(\varphi\) auch den \emph{Rest} des Systems \(\Pi\) oder der Permutationen \(\pi\) nennen.~---

Ganz anders verhält es sich dagegen mit der Existenz eines \emph{gemeinsamen Multiplum} von gegebenen Permutationen; denn es leuchtet z. B. ein, dass zwei \emph{verschiedene} Permutationen eines und desselben Körpers gewiss kein gemeinsames Multiplum haben. Hierauf gründet sich eine sehr wichtige Unterscheidung: die Permutationen \(\varphi\), \(\psi\ldots\) sollen \emph{einig} (harmonisch) oder \emph{uneinig} heissen, je nachdem sie ein gemeinsames Multiplum besitzen oder nicht. Beschränken wir uns auf die Betrachtung von \emph{zwei einigen} Permutationen \(\varphi\), \(\psi\) der Körper \(A\), \(B\), und bezeichnen mit \(\varrho\) ein \NFolio{V94}{465}gemeinsames Multiplum von \(\varphi\), \(\psi\), so ist der zu \(\varrho\) gehörige Körper ein gemeinsames Multiplum von \(A\), \(B\) und folglich auch von \(AB\); bedeutet ferner \(a\) jede in \(A\), \(b\) jede in \(B\) enthaltene Zahl, und \(\pi\) den auf \(AB\) bezüglichen Divisor von \(\varrho\), so ist \(a\varphi=a\varrho=a\pi\), \(b\psi=b\varrho=b\pi\), und folglich ist \(\pi\) ebenfalls ein gemeinsames Multiplum von \(\varphi\), \(\psi\). Da nun jede bestimmte Zahl \(m\) des Körpers \(AB\) (nach \Go{de-V94-s160}{§. 160}) durch eine endliche Menge von Zahlen \(a\), \(b\) rational darstellbar ist, und das Bild \(m\pi\) (nach den Grundgesetzen jeder Permutation) auf dieselbe Weise aus den Bildern \(a\pi\), \(b\pi\), also aus den Zahlen \(a\varphi\), \(b\psi\) abgeleitet wird, so ergiebt sich, dass die Permutation \(\pi\) des Productes \(AB\) durch die Permutationen \(\varphi\), \(\psi\) der Factoren \(A\), \(B\) \emph{vollständig bestimmt}, also gänzlich unabhängig von der Auswahl der obigen Permutation \(\varrho\) ist. Diese Permutation \(\pi\), welche folglich Divisor von jedem gemeinsamen Multiplum \(\varrho\) der Permutationen \(\varphi\), \(\psi\) ist, kann daher ihr \emph{kleinstes} gemeinsames Multiplum oder kürzer ihre \emph{Union}\Fn{Ich würde das Wort \emph{Product} vorziehen, wenn dasselbe nicht von manchen Schriftstellern schon bei der Zusammensetzung von Substitutionen in dem Sinne benutzt wäre, wofür ich oben (\Go{de-V94-s162}{§. 162}) den ebenfalls gebräuchlichen Namen \emph{Resultante} gewählt habe.} genannt werden.

Umgekehrt, wenn \(\pi\) eine Permutation eines Productes \(AB\), und \(\varphi\), \(\psi\) die auf \(A\), \(B\) bezüglichen Divisoren von \(\pi\) bedeuten, so sind diese Permutationen \(\varphi\), \(\psi\) offenbar einig, und \(\pi\) ist ihre Union. Zugleich leuchtet ein, dass \((AB)\pi=(A\pi)(B\pi)=(A\varphi)(B\psi)\), und dass \(\pi^{-1}\) die Union von \(\varphi^{-1}\), \(\psi^{-1}\) ist. Sind ausserdem \(\varphi_1\), \(\psi_1\) zwei einige Permutationen der Körper \(A\varphi\), \(B\psi\), und \(\pi_1\) ihre Union, so erkennt man leicht, dass die Resultanten \(\varphi\varphi_1\), \(\psi\psi_1\) ebenfalls einig sind, und dass die Resultante \(\pi\pi_1\) ihre Union ist.

Auf diesen Betrachtungen, die genau ebenso für Systeme von mehr als zwei, ja von unendlich vielen \emph{einigen} Permutationen gelten, beruht endlich noch der folgende Begriff. Ein System von beliebigen (einigen oder uneinigen) Permutationen
\[\varphi_1, \varphi_2, \varphi_3\ldots\]
und ein System von correspondirenden Permutationen
\[\varphi_1', \varphi_2', \varphi_3'\ldots\]
sollen \emph{conjugirte} Systeme heissen, wenn je zwei correspondirende Glieder \(\varphi_r\), \(\varphi_r'\) Permutationen eines und desselben Körpers \(A_r\) sind, und wenn zugleich die resultirenden Permutationen
\NFolio{V94}{466}\[\varphi_1^{-1}\varphi_1', \varphi_2^{-1}\varphi_2', \varphi_3^{-1}\varphi_3'\ldots\]
einig sind. Aus dem Vorhergehenden ergiebt sich dann sofort der Satz, dass zwei mit einem dritten conjugirte Systeme von Permutationen auch mit einander conjugirt sind. Der Nutzen, welchen diese und die früher entwickelten Begriffe gewähren, würde freilich erst bei einer ausführlicheren, ins Einzelne gehenden Darstellung der Algebra deutlich erkennbar werden.

\Head{\SecMark{V94-s164}{§ 164}§. 164.}
Für die genaue Untersuchung der Verwandtschaft zwischen den verschiedenen Körpern --- und hierin besteht der eigentliche Gegenstand der heutigen Algebra --- bildet der folgende Begriff\Fn{Vergl. \emph{Dirichlet: Verallgemeinerung eines Satzes aus der Lehre von den Kettenbrüchen nebst einigen Anwendungen auf die Theorie der Zahlen.} (Berliner Monatsberichte, April 1842, oder Dirichlet's Werke, Bd. 1, S. 633.)} die allgemeinste und zugleich einfachste Grundlage:

Ein System \(T\) von \(m\) Zahlen \(\omega_1\), \(\omega_2\ldots\omega_m\) heisst \emph{reducibel in Bezug auf einen Körper \(A\)}, wenn es \(m\) Zahlen \(a_1\), \(a_2\ldots a_m\) in \(A\) giebt, die der Bedingung
\[a_1\omega_1+a_2\omega_2+\cdots+a_m\omega_m=0\]
genügen und nicht alle verschwinden; im entgegengesetzten Falle heisst das System \(T\) \emph{irreducibel nach \(A\)}. Je nachdem der erstere oder letztere Fall stattfindet, werden wir auch sagen, die \(m\) Zahlen \(\omega_1\), \(\omega_2\ldots\omega_m\) seien von einander \emph{abhängig} oder \emph{unabhängig} (in Bezug auf \(A\)).

Ist \(A\) ein Divisor des Körpers \(B\), so leuchtet ein, dass jedes in Bezug auf \(A\) reducibele System auch reducibel nach \(B\), und jedes nach \(B\) irreducibele System auch irreducibel in Bezug auf \(A\) ist. Bei den zunächst folgenden Bemerkungen werden aber alle Systeme \(T\) immer auf einen und denselben Körper \(A\) bezogen, und es wird deshalb erlaubt sein, diese Beziehung unerwähnt zu lassen.

Jedes irreducibele System besteht aus lauter von einander und von Null verschiedenen Zahlen, und ein aus einer einzigen Zahl bestehendes System ist dann und nur dann irreducibel, wenn diese Zahl von Null verschieden ist.

\NFolio{V94}{467}Ein reducibeles oder irreducibeles System behält diesen Charakter, wenn die Zahlen desselben mit einem beliebigen gemeinsamen, von Null verschiedenen Factor multiplicirt werden.

Fügt man zu einem reducibelen Systeme noch eine oder mehrere Zahlen hinzu, so bleibt das System reducibel; jeder Theil eines irreducibelen Systems ist irreducibel.

Von besonderem Interesse ist die folgende Anwendung des obigen Begriffes. Wir sagen, eine Zahl \(\theta\) sei \emph{algebraisch in Bezug auf den Körper \(A\)}, wenn sie die Wurzel einer endlichen algebraischen Gleichung von der Form
\[\theta^n+a_1\theta^{n-1}+\cdots+a_{n-1}\theta+a_n=0\]
ist, deren Coefficienten \(a_r\) dem Körper \(A\) angehören. Dieselbe Eigenschaft können wir jetzt so aussprechen, dass die \(n+1\) Potenzen \(\theta^n\), \(\theta^{n-1}\ldots\theta\), \(1\) ein nach \(A\) reducibeles System bilden. Unter allen positiven Exponenten \(n\), für welche diese Reducibilität besteht, muss es nun einen \emph{kleinsten} \(n\) geben, in der Weise, dass das System der \(n\) Potenzen \(\theta^{n-1}\ldots\theta\), \(1\) irreducibel ist, aber durch Hinzufügung von \(\theta^n\) reducibel wird; diese natürliche Zahl \(n\) wollen wir den \emph{Grad} der Zahl \(\theta\) in Bezug auf \(A\) nennen, und wir sagen kurz, \(\theta\) sei eine (algebraische) Zahl \(n\)ten Grades in Bezug auf \(A\). Ist \(n=1\), so ist \(\theta\) offenbar in \(A\) enthalten, und umgekehrt ist jede Zahl des Körpers \(A\) algebraisch vom ersten Grade in Bezug auf \(A\).

Kehren wir jetzt zu dem allgemeinen Falle zurück und nehmen wir an, das obige System der \(m\) Zahlen \(\omega_1\), \(\omega_2\ldots\omega_m\) (die nicht alle verschwinden) sei reducibel, so wird offenbar ein Theil dieses Systems, der etwa aus den \(n\) Zahlen \(\omega_1\), \(\omega_2\ldots\omega_n\) bestehen mag, irreducibel sein, während jede der übrigen \(m-n\) Zahlen \(\omega_{n+1}\), \(\omega_{n+2}\ldots\omega_m\) mit jenen ein reducibeles System bildet. Wir wollen nun allgemein mit \(\omega\) \emph{jede} Zahl bezeichnen, welche von den Zahlen \(\omega_1\), \(\omega_2\ldots\omega_n\) \emph{abhängig} ist, d. h. welche mit diesen Zahlen ein reducibeles System bildet; es leuchtet ein, dass jede solche Zahl \(\omega\) stets und nur auf eine \emph{einzige} Art in der Form
\[\omega=h_1\omega_1+h_2\omega_2+\cdots+h_n\omega_n\tag{1}\]
darstellbar ist, wo die Coefficienten \(h_1\), \(h_2\ldots h_n\) Zahlen des Körpers \(A\) bedeuten, und dass umgekehrt jede in dieser Form darstellbare Zahl abhängig ist von den \(n\) Zahlen \(\omega_1\), \(\omega_2\ldots\omega_n\). Die Gesammtheit \(\Omega\) aller dieser Zahlen \(\omega\) nennen wir eine \emph{Schaar} \NFolio{V94}{468}(in Bezug auf \(A\)); das System der \(n\) bestimmten Zahlen \(\omega_1\), \(\omega_2\ldots\omega_n\) heisst eine (irreducibele) \emph{Basis} der Schaar \(\Omega\), und diese \(n\) Zahlen \(\omega_r\) selbst heissen die \emph{Glieder} oder \emph{Elemente} dieser Basis. Zu jeder in \(\Omega\) enthaltenen Zahl \(\omega\) gehören dann \(n\) völlig bestimmte Zahlen \(h_1\), \(h_2\ldots h_n\) des Körpers \(A\), die in der Darstellung (1) von \(\omega\) auftreten und die \emph{Coordinaten von} \(\omega\) in Bezug auf diese Basis heissen sollen. Die charakteristischen Eigenschaften einer solchen Schaar \(\Omega\) sind die folgenden:

I. \emph{Die Zahlen in \(\Omega\) reproduciren sich durch Addition und Subtraction, d. h. die Summen und Differenzen von je zwei solchen Zahlen sind ebenfalls Zahlen in \(\Omega\).}

II. \emph{Jedes Product aus einer Zahl in \(\Omega\) und einer Zahl in \(A\) ist eine Zahl in \(\Omega\).}

III. \emph{Es giebt \(n\) von einander unabhängige Zahlen in \(\Omega\), aber je \(n+1\) solche Zahlen sind von einander abhängig.}

Nur der zweite Theil dieser letzten Eigenschaft bedarf noch einer Begründung, und wir dürfen dabei annehmen, dass sie für jede ähnliche Schaar, deren Basis aus weniger als \(n\) Gliedern besteht, schon bewiesen sei. Nimmt man nun \(n+1\) beliebige Zahlen \(\alpha\), \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) aus \(\Omega\), so sind sie, falls eine von ihnen, z. B. \(\alpha=0\) ist, gewiss von einander abhängig; im entgegengesetzten Falle dürfen wir voraussetzen, dass z. B. die erste Coordinate der Zahl \(\alpha\) nicht verschwindet; dann kann man offenbar \(n\) Zahlen \(c_1\), \(c_2\ldots c_n\) in \(A\) so bestimmen, dass die erste Coordinate von jeder der \(n\) Zahlen
\[\alpha_1+c_1\alpha, \alpha_2+c_2\alpha\ldots\alpha_n+c_n\alpha\]
verschwindet\Fn{Im Falle \(n=1\) ist hierdurch allein die Behauptung schon erwiesen.}; diese \(n\) Zahlen gehören dann einer Schaar an, deren Basis aus nur \(n-1\) Zahlen \(\omega_2\), \(\omega_3\ldots\omega_n\) besteht, und sind folglich von einander abhängig; es giebt daher \(n\) Zahlen \(a_1\), \(a_2\ldots a_n\) in \(A\), die nicht alle verschwinden, und welche der Bedingung
\[a_1(\alpha_1+c_1\alpha)+a_2(\alpha_2+c_2\alpha)+\cdots+a_n(\alpha_n+c_n\alpha)=0\]
genügen, und da auch die Summe \(a=a_1c_1+a_2c_2+\cdots+a_nc_n\) in \(A\) enthalten ist, so folgt hieraus, dass die \(n+1\) Zahlen \(\alpha\), \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) wirklich von einander abhängig sind, was zu beweisen war.

\NFolio{V94}{469}Umgekehrt, wenn ein Zahlensystem \(\Omega\) die obigen drei Eigenschaften I, II, III besitzt, so folgt aus der letzten, dass, nachdem man \(n\) von einander unabhängige Zahlen \(\omega_1\), \(\omega_2\ldots\omega_n\) aus \(\Omega\) gewählt hat, jede in \(\Omega\) enthaltene Zahl \(\omega\) gewiss von der Form (1) ist; sodann folgt aus II und I, dass auch jede in der Form (1) enthaltene Zahl \(\omega\) dem System \(\Omega\) angehört. Also sind wirklich diese drei Eigenschaften charakteristisch für die aus allen Zahlen \(\omega\) von der Form (1) bestehende Schaar \(\Omega\).

Zugleich leuchtet hieraus ein, dass jedes aus \(n\) solchen Zahlen \(\omega\) bestehende irreducibele System ebenfalls als eine Basis von \(\Omega\) angesehen und benutzt werden kann; mit jedem Uebergange von einer Basis zu einer anderen ist offenbar eine Transformation der Coordinaten aller Zahlen \(\omega\) verbunden, ähnlich wie in der analytischen Geometrie. Auf die Auswahl einer solchen neuen Basis bezieht sich der folgende wichtige Satz, von dem wir, wenn auch erst später, oft Gebrauch zu machen haben werden.

IV. \emph{Ein beliebiges System von \(n\) Zahlen der Schaar \(\Omega\) ist reducibel oder irreducibel, je nachdem die aus ihren Coordinaten gebildete Determinante verschwindet oder nicht verschwindet.}

Um dies zu beweisen, betrachten wir ein beliebiges System von \(n\) Zahlen \(\alpha_1\), \(\alpha_2\ldots\alpha_n\), die in \(\Omega\) enthalten, also von der Form
\[\alpha_r=a_{r,1}\omega_1+a_{r,2}\omega_2+\cdots+a_{r,n}\omega_n\]
sind, und bezeichnen mit \(a\) die aus den Coordinaten \(a_{r,s}\) gebildete Determinante. Bilden nun diese \(n\) Zahlen \(\alpha_r\) ein reducibeles System, so giebt es \(n\) Zahlen \(x_1\), \(x_2\ldots x_n\) in \(A\), die nicht alle verschwinden und die der Bedingung
\[x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n=0\]
genügen; ersetzt man hierin die \(n\) Zahlen \(\alpha_r\) durch die vorstehenden Ausdrücke, so müssen, weil die \(n\) Zahlen \(\omega_s\) von einander unabhängig sind, die in \(A\) enthaltenen \(n\) Summen
\[a_{1,s}x_1+a_{2,s}x_2+\cdots+a_{n,s}x_s=0\text{\Sic{d117}}\]
sein, und hieraus folgt bekanntlich, dass jedes der Producte \(ax_1\), \(ax_2\ldots ax_n\), also auch \(a\) selbst verschwindet. Bilden aber die \(n\) Zahlen \(\alpha_r\) ein irreducibeles System, also auch eine neue Basis von \(\Omega\), so sind die \(n\) Zahlen \(\omega_s\) darstellbar in der Form
\[\omega_s=b_{1,s}\alpha_1+b_{2,s}\alpha_2+\cdots+b_{n,s}\alpha_n\] \NFolio{V94}{470}wo wieder alle Coefficienten \(b_{r,s}\), deren Determinante wir mit \(b\) bezeichnen, in \(A\) enthalten sind. Substituirt man diese Darstellungen der Zahlen \(\omega_s\) in den obigen Ausdruck für \(\alpha_r\), so folgt, dass jede der in \(A\) enthaltenen \(n^2\) Summen
\[a_{r,1}b_{s,1}+a_{r,2}b_{s,2}+\cdots+a_{r,n}b_{s,n}=1\text{ oder }=0\]
ist, je nachdem \(r\), \(s\) gleich oder verschieden sind; nach dem bekannten Satze über die Multiplication der Determinanten folgt hieraus \(ab=1\), mithin ist \(a\) von Null verschieden, was zu beweisen war.~---

Wir wenden uns nun zu der wichtigen Frage: wann ist eine solche, durch die Eigenschaften I, II, III charakterisirte Schaar \(\Omega\) ein \emph{Körper?} Soll dies der Fall sein, so müssen alle Producte \(\omega_r\omega_s\) aus je zwei Elementen der Basis ebenfalls in \(\Omega\) enthalten, also muss
\[\omega_r\omega_s=a_1^{r,s}\omega_1+a_2^{r,s}\omega_2+\cdots+a_n^{r,s}\omega_n\]
sein, wo alle Coefficienten \(a_m^{r,s}\) Zahlen des Körpers \(A\) bedeuten\Fn{Zufolge der allgemeinen Gesetze \(\omega_r\omega_s=\omega_s\omega_r\) und \((\omega\omega_s)\omega_t=\omega_r(\omega_s\omega_t)\)\Sic{d118} müssen diese Coefficienten gewisse Bedingungen erfüllen, die wir aber hier nicht weiter zu verfolgen brauchen. Vergl. \Go{de-V71-s159}{§. 159} der \emph{zweiten} Auflage (1871) dieses Werkes und meinen Aufsatz: \emph{Zur Theorie der aus \(n\) Haupteinheiten gebildeten complexen Grössen} (Nachrichten von der Göttinger Ges. d. W. 1885. S. 141).}. Sind diese Bedingungen erfüllt, so leuchtet ein, dass die Zahlen \(\omega\) der Schaar \(\Omega\) sich nicht nur (zufolge I) durch Addition und Subtraction, sondern auch durch Multiplication reproduciren; ist ferner \(\alpha\) eine beliebige, aber von Null verschiedene Zahl in \(\Omega\), so bilden die \(n\) Producte \(\alpha\omega_r\) gewiss ein irreducibeles System, und da sie ebenfalls in \(\Omega\) enthalten sind, so können sie als eine neue Basis von \(\Omega\) dienen; mithin ist jede Zahl \(\omega\) auch darstellbar in der Form:
\[\omega=\alpha(k_1\omega_1+k_2\omega_2+\cdots+k_n\omega_n),\]
wo die \(n\) neuen Coordinaten \(k_r\) wieder dem Körper \(A\) angehören, und folglich ist auch jeder Quotient von zwei Zahlen \(\omega\), \(\alpha\) der Schaar \(\Omega\) wieder eine Zahl in \(\Omega\). Wir haben daher folgenden Satz gewonnen:

V. \emph{Die erforderlichen und hinreichenden Bedingungen dafür, dass die Schaar \(\Omega\) ein Körper ist, bestehen darin, dass alle Producte aus zwei Elementen einer Basis von \(\Omega\) wieder in \(\Omega\) enthalten sind.}

\NFolio{V94}{471}Jede Basis der Schaar \(\Omega\) nennen wir nun auch eine Basis des Körpers \(\Omega\) in Bezug auf \(A\). Da dieser Körper \(\Omega\) gewiss die Zahl \(1\) enthält, so ergiebt sich aus II der Satz:

VI. \emph{Ist die Schaar \(\Omega\) ein Körper, so ist \(A\) ein Divisor von \(\Omega\).}

Da ferner, wenn \(\omega\) eine beliebige Zahl dieses Körpers \(\Omega\) bedeutet, auch alle Potenzen \(\omega^2\), \(\omega^3 \ldots\) in \(\Omega\) enthalten sind, so bilden zufolge III die \(n+1\) Zahlen \(\omega^n\), \(\omega^{n-1} \ldots \omega\), \(1\) gewiss ein reducibeles System, was wir so aussprechen können:

VII. \emph{Ist die Schaar \(\Omega\) ein Körper, so ist jede darin enthaltene Zahl algebraisch in Bezug auf \(A\) und zwar höchstens vom Grade \(n\).}

Wir betrachten jetzt zwei Körper \(A\), \(B\) und nehmen an, es gebe \(n\) Zahlen \(\omega_1\), \(\omega_2 \ldots \omega_n\) in \(B\), die ein nach \(A\) irreducibeles System bilden, aber jedes System von \(n+1\) Zahlen des Körpers \(B\) sei reducibel; da jeder Theil eines irreducibelen Systems ebenfalls irreducibel ist, so kann es nur eine einzige solche Anzahl \(n\) geben; in diesem Falle sagen wir, der Körper \(B\) sei \emph{endlich} und vom \emph{Grade \(n\)} in Bezug auf \(A\), und bezeichnen dies durch die Gleichung\Fn{In dieser Bedeutung habe ich das Symbol \((B, A)\) zuerst benutzt auf S. 21 der Literaturzeitung im Jahrgang 18 von Schlömilch's Zeitschrift für Mathematik und Physik (1873).}
\[(B, A) = n.\]
Zunächst leuchtet ein, dass der Fall \(n = 1\) dann und nur dann eintritt, wenn \(B\) Divisor von \(A\) ist; die beiden Gleichungen
\[(B, A) = 1, \quad AB = A\]
sind daher gleichbedeutend. Für einen beliebigen Grad \(n\) ergiebt sich, dass \(B\) in der Schaar \(\Omega\) enthalten ist, welche aus allen Zahlen \(\omega\) von der Form (1) besteht, und da alle Producte \(\omega_r \omega_s\) in \(B\), mithin auch in \(\Omega\) enthalten sind, so ist \(\Omega\) (nach V, VI) ein Körper, und zwar ein Multiplum von \(AB\); da ferner jede Zahl \(\omega\) rational aus Zahlen \(h_r\) des Körpers \(A\) und Zahlen \(\omega_r\) des Körpers \(B\) gebildet und folglich in \(AB\) enthalten ist, so ergiebt sich, dass \(\Omega\) auch ein Divisor von \(AB\), mithin \(\Omega = AB\) ist. Wir können also folgenden Satz aussprechen:

VIII. \emph{Ist \(B\) ein Körper \(n^{\text{ten}}\) Grades in Bezug auf den Körper \(A\), so ist auch}
\NFolio{V94}{472}\[(AB, A) = (B, A) = n \tag{2}\]
\emph{und jedes nach \(A\) irreducibele System von \(n\) Zahlen in \(B\) oder in \(AB\) bildet eine Basis der Schaar \(AB\) in Bezug auf \(A\).}

Zugleich ergiebt sich (aus VII), dass alle Zahlen in \(AB\), also auch alle Zahlen in \(B\) \emph{algebraisch} in Bezug auf \(A\) sind, und zwar \emph{höchstens vom Grade \(n\)}; dass es in \(B\) auch Zahlen \(n^{\text{ten}}\) Grades giebt, könnte zwar schon jetzt bewiesen werden, doch wollen wir, weil dies später (in \Go{de-V94-s165}{§. 165}, VI) sich ganz von selbst ergeben wird, für jetzt darauf verzichten und nur die folgende Umkehrung beweisen:

IX. \emph{Ist \(\theta\) eine algebraische Zahl \(n^{\text{ten}}\) Grades in Bezug auf \(A\), und \(B\) der Körper \(R(\theta)\), welcher aus allen durch \(\theta\) rational darstellbaren Zahlen besteht, also \(AB = A(\theta)\), so ist \((B, A) = n\), und die \(n\) Potenzen \(\theta^{n-1}\), \(\theta^{n-2} \ldots \theta\), \(1\) bilden eine Basis von \(A(\theta)\) in Bezug auf \(A\).}

Hierzu betrachten wir die Schaar \(\Omega\) aller Zahlen \(\omega\) von der Form
\[\omega = h_1 \theta^{n-1} + h_2 \theta^{n-2} + \cdots + h_{n-1} \theta + h_n,\]
deren Coordinaten \(h_r\) beliebige Zahlen in \(A\) sind. Da (nach Annahme) die Potenz \(\theta^n\) in \(\Omega\) enthalten ist, so gilt dasselbe (nach II, I) von \(h_1 \theta^n\) und von jedem Producte \(\omega\theta\), also auch von allen höheren Potenzen \(\theta^{n+1}\), \(\theta^{n+2} \ldots\); mithin sind alle Producte aus je zwei Gliedern der Basis ebenfalls in \(\Omega\) enthalten, und folglich ist \(\Omega\) (nach V) ein Körper. Da dieser Körper \(\Omega\) ein Multiplum von \(A\) ist und die Zahl \(\theta\) enthält, so ist er auch ein Multiplum von \(A(\theta)\) und folglich \(= A(\theta)\), weil umgekehrt jede Zahl \(\omega\) gewiss in \(A(\theta)\) enthalten ist. Der Körper \(A(\theta)\) oder \(AB\) ist daher vom Grade \(n\) in Bezug auf \(A\), und dasselbe gilt folglich auch von \(B\), was zu beweisen war.

Hieran knüpfen wir die folgenden Bemerkungen. Bedeutet \(t\) eine \emph{Variabele}, und bezeichnen wir mit \(F(t)\), \(f(t)\), \(f_1(t)\), \(f_2(t) \ldots\) ausschliesslich solche ganze Functionen von \(t\), deren Coefficienten im Körper \(A\) enthalten sind, so sind die Summen, Differenzen, Producte derselben ebenfalls solche Functionen, und durch Division von \(f_1(t)\) durch \(f(t)\) entspringt eine Identität von der Form \(f_1(t) = f(t) f_2(t) + F(t)\), wo der Rest \(F(t)\) von niedrigerem Grade als \(f(t)\), oder identisch \(= 0\) wird, falls \(f_1(t)\) durch \(f(t)\) theilbar ist. Hat nun \(\theta\) dieselbe Bedeutung wie im vorstehenden Satze, so giebt es eine und nur eine Function \(n^{\text{ten}}\) Grades
\NFolio{V94}{473}\[f(t) = t^n + a_1 t^{n-1} + \cdots + a_{n-1} t + a_n, \tag{3}\]
welche zugleich mit \(t - \theta\) verschwindet und folglich durch die Zahl \(\theta\) (und \(A\)) vollständig bestimmt ist. Bezeichnet man mit \(F(t)\) jede Function, deren Grad \(< n\) ist, so wird nur dann \(F(\theta) = 0\), wenn identisch \(F(t) = 0\) ist. Ist daher \(f_1(\theta) = 0\), so muss \(f_1(t)\) \emph{durch \(f(t)\) theilbar} sein. Die Function \(f(t)\) selbst kann durch keine Function \(F(t)\) theilbar sein, weil aus \(f(t) = F(t) F_1(t)\) und \(f(\theta) = 0\) entweder \(F(\theta) = 0\) oder \(F_1(\theta) = 0\) folgen würde, was unmöglich ist. Eine solche Function \(f(t)\), deren Coefficienten in \(A\) enthalten sind, und welche durch keine ähnliche Function niedrigeren Grades theilbar ist, heisst \emph{irreducibel} oder eine \emph{Primfunction} in Bezug auf \(A\), und ebenso heisst auch die \emph{Gleichung \(f(\theta) = 0\) irreducibel}. Der Körper \(A(\theta)\) besteht aus allen Zahlen \(\omega\) von der Form \(F(\theta)\), und jede solche Zahl \(\omega\) kann auch nur auf eine einzige Weise in der Form \(F(\theta)\) dargestellt werden.

Hierauf gehen wir zur Betrachtung von \emph{drei} Körpern \(A\), \(B\), \(C\) über und stellen folgenden Satz\Fn{Vergl. das vorhergehende Citat.} auf:

X. \emph{Ist \(B\) endlich in Bezug auf \(A\), und \(C\) endlich in Bezug auf \(AB\), so ist auch \(BC\) endlich in Bezug auf \(A\), und}
\[(BC, A) = (C, AB)(B, A). \tag{4}\]

Bilden nämlich, wenn \((B, A) = n\) und \((C, AB) = p\) gesetzt wird, die \(n\) Zahlen \(\omega_r\) in \(B\) ein irreducibeles System nach \(A\), und die \(p\) Zahlen \(\tau_s\) in \(C\) ein irreducibeles System nach \(AB\), so bilden, wie man leicht sieht, die \(np\) Producte \(\omega_r \tau_s\) eine irreducibele Basis des Körpers \(ABC\) in Bezug auf \(A\), was zu beweisen war.

Am häufigsten tritt der Fall auf, wo \(B\) Multiplum von \(A\) und zugleich Divisor von \(C\), also \(AB = B\), \(BC = C\), und folglich
\[(C, A) = (C, B)(B, A) \tag{5}\]
ist. Ausserdem folgt aus dem Satze X, dass jedes Product aus zwei oder mehreren, in Bezug auf \(A\) endlichen Körpern wieder ein solcher Körper ist. Sind nun \(\theta\), \(\eta\) irgend zwei \emph{algebraische} Zahlen in Bezug auf \(A\), so sind (nach IX) die Körper \(R(\theta)\), \(R(\eta)\) endlich in Bezug auf \(A\), und folglich gilt dasselbe von ihrem Producte \(R(\theta, \eta)\); mithin sind auch die in dem letzteren enthaltene \NFolio{V94}{474}Summe, die Differenz, das Product und der Quotient von \(\theta\), \(\eta\) \emph{algebraisch} in Bezug auf \(A\), und folglich ist der Inbegriff aller in Bezug auf \(A\) algebraischen Zahlen ein \emph{Körper}.

Es ist vortheilhaft, dem Symbol \((B, A)\) auch dann eine Bedeutung beizulegen und zwar \((B, A) = 0\) zu setzen\Fn{Wenn man es vorzieht, so mag man \((B, A) = \infty\) setzen, was im Wesentlichen denselben Erfolg hat.}, wenn \(B\) \emph{nicht} endlich in Bezug auf \(A\) ist. Hierdurch erreicht man nämlich, wie der Leser leicht finden wird, dass die in den beiden Gleichungen (2), (4) enthaltenen Sätze \emph{ohne jede Voraussetzung} für beliebige Körper \(A\), \(B\), \(C\) gelten. Vertauscht man nun die letzteren mit einander, so erhält man gewisse Reciprocitäten und andere Beziehungen, wie z. B.
\[(B, C)(C, A)(A, B) = (C, B)(A, C)(B, A), \tag{6}\]
deren tiefere Bedeutung aber erst durch die nachfolgenden Untersuchungen erkannt werden kann.

\Head{\SecMark{V94-s165}{§ 165}§. 165.}
Wir verbinden jetzt die in den vorhergehenden Paragraphen erklärten Begriffe mit einander und nehmen an, der Körper \(A\) sei ein Divisor des Körpers \(M\), und \(\pi\) sei eine Permutation des letzteren; der Kürze wegen bezeichnen wir, wenn \(\omega\) irgend eine Zahl in \(M\) bedeutet, mit \(\omega'\) die conjugirte Zahl \(\omega\pi\). Bilden nun die in \(M\) enthaltenen \(m\) Zahlen \(\omega_1\), \(\omega_2 \ldots \omega_m\) ein nach \(A\) \emph{reducibeles} System \(T\), giebt es also \(m\) Zahlen \(a_1\), \(a_2 \ldots a_m\) in \(A\), die der Bedingung
\[a_1 \omega_1 + a_2 \omega_2 + \cdots + a_m \omega_m = 0\]
genügen und nicht alle verschwinden, so folgt hieraus, weil \(0' = 0\) ist, auch
\[a_1' \omega_1' + a_2' \omega_2' + \cdots + a_m' \omega_m' = 0,\]
und da einer von Null verschiedenen Zahl \(a\) in \(A\) immer eine von Null verschiedene Zahl \(a'\) in \(A\pi\) entspricht, so ist das in \(M\pi\) enthaltene, aus den \(m\) Zahlen \(\omega_1'\), \(\omega_2' \ldots \omega_m'\) bestehende System \(T\pi\) \emph{reducibel} in Bezug auf \(A\pi\). Da ferner jede Zahl \(\omega'\) des Körpers \(M\pi\) durch die inverse Permutation \(\pi^{-1}\) in eine Zahl \(\omega\) des Körpers \(M\) übergeht, so ist umgekehrt das System \(T\) \NFolio{V94}{475}gewiss reducibel nach \(A\), wenn das System \(T\pi\) reducibel nach \(A\pi\) ist. Wir können daher folgenden Satz aussprechen:

I. \emph{Ist der Körper \(M\) ein Multiplum des Körpers \(A\), und \(\pi\) eine Permutation von \(M\), so wird, je nachdem das in \(M\) enthaltene System \(T\) reducibel oder irreducibel nach \(A\) ist, das System \(T\pi\) auch reducibel oder irreducibel nach \(A\pi\) sein.}

Wenden wir dies auf den Fall an, wo \(M\) das Product der beiden Körper \(A\), \(B\) ist, so ergiebt sich unmittelbar der Satz:

II. \emph{Ist \(\pi\) eine Permutation des Productes \(AB\) der beiden Körper \(A\), \(B\), so ist}
\[(B, A) = (B\pi, A\pi).\]

Hierauf schreiten wir zum Beweise des folgenden Fundamentalsatzes:

III. \emph{Ist der Körper \(B\) endlich in Bezug auf den Körper \(A\), und \(\varphi\) eine Permutation von \(A\), so ist der Grad \((B, A)\) die Anzahl aller derjenigen verschiedenen Permutationen \(\pi\) des Productes \(AB\), welche Multipla von \(\varphi\) sind. Zugleich ist \(A\) der Körper und \(\varphi\) der Rest des Systems \(\Pi\) dieser Permutationen \(\pi\).}

Derselbe leuchtet für den Fall \((B, A) = 1\) unmittelbar ein, weil dann \(B\) ein Divisor von \(A\), also \(AB = A\), mithin nothwendig \(\pi = \varphi\) sein muss. Um ihn allgemein zu beweisen, wenden wir die vollständige Induction an; wir nehmen an, er sei schon für alle Fälle bewiesen, wo der Grad \((B, A) < n\) ist, und zeigen, dass er dann auch für \((B, A) = n\) gilt.

Hierbei müssen wir \emph{zwei Fälle} unterscheiden, deren \emph{erster} dann eintritt, wenn es einen dritten Körper \(K\) giebt, der ein \emph{echter} Divisor von \(AB\) und zugleich ein \emph{echtes} Multiplum von \(A\) ist. Setzen wir \((AB, K) = p\), \((K, A) = q\), so ist (nach den Sätzen VIII und X in \Go{de-V94-s164}{§. 164}) \(n = (B,\penalty300  A) = (AB,\penalty300  A) = (AB,\penalty300  K)(K,\penalty300  A) = pq\), und da \(K\) verschieden von \(AB\) und \(A\) ist, so ist jeder der beiden Grade \(p\), \(q > 1\) und folglich auch \(< n\). Nach unserer Annahme giebt es daher \(q\) und nur \(q\) verschiedene Permutationen
\[\chi_1, \chi_2 \cdots \chi_q\]
des Körpers \(AK = K\), welche Multipla von \(\varphi\) sind, und wenn \(\chi_r\) irgend eine dieser Permutationen ist, so giebt es \(p\) und nur \(p\) verschiedene Permutationen
\[\pi_{r,1}, \pi_{r,2} \ldots \pi_{r,p}\] \NFolio{V94}{476}des Körpers \(ABK = AB\), welche Multipla von \(\chi_r\) sind, und jede dieser Permutationen \(\pi_{r,s}\) ist (nach \Go{de-V94-s163}{§. 163}) zugleich Multiplum von \(\varphi\). Da ferner jeder Permutation \(\pi\) des Körpers \(AB\), welche Multiplum von \(\varphi\) ist, immer eine und nur eine Permutation \(\chi\) von \(K\) entspricht, welche Divisor von \(\pi\) und folglich ebenfalls Multiplum von \(\varphi\) ist, so sind die oben erhaltenen \(n\) Permutationen \(\pi_{r,s}\), welche den \(q\) Werthen \(r\) und den \(p\) Werthen \(s\) entsprechen, alle von einander verschieden, und ausser diesen \(n\) Permutationen \(\pi_{r,s}\) kann es keine andere Permutation \(\pi\) von \(AB\) geben, die ein Multiplum von \(\varphi\) wäre. Also ist in diesem Falle unser Satz über die \emph{Anzahl} der Permutationen \(\pi\) bewiesen.

Im entgegengesetzten \emph{zweiten} Falle, wo es keinen Körper \(K\) von der obigen Beschaffenheit giebt, wählen wir aus \(B\) (oder auch aus \(AB\)) eine nicht in \(A\) enthaltene Zahl \(\theta\), was stets möglich ist, weil \(n > 1\), also \(B\) nicht Divisor von \(A\) ist. Dann muss der aus \(A\) durch Adjunction von \(\theta\) erzeugte Körper \(A(\theta) = AB\) sein, weil er Divisor von \(AB\) und zugleich Multiplum von \(A\), aber verschieden von \(A\) ist, und die in Bezug auf \(A\) algebraische Zahl \(\theta\) ist (nach IX in \Go{de-V94-s164}{§. 164}) gewiss vom Grade \(n = (B, A)\); der Körper \(A(\theta)\) besteht aus allen Zahlen \(\alpha\) von der Form
\[\alpha = F(\theta) = x_1 \theta^{n-1} + x_2 \theta^{n-2} + \cdots + x_{n-1} \theta + x_n, \tag{1}\]
wo die \(n\) Coefficienten oder Coordinaten \(x\) willkürliche Zahlen in \(A\) bedeuten, und zwar ist jede Zahl \(\alpha\) nur auf eine einzige Art so darstellbar, weil die \(n\) Potenzen \(\theta^{n-1} \ldots \theta\), \(1\) ein nach \(A\) irreducibeles System bilden. Die Zahl \(\theta\) ist die Wurzel einer bestimmten, nach \(A\) irreducibelen Gleichung
\[f(\theta) = \theta^n + a_1 \theta^{n-1} + a_2 \theta^{n-2} + \cdots + a_{n-1} \theta + a_n = 0, \tag{2}\]
deren Coefficienten \(a_r\) zugleich die Coordinaten der Zahl \(-\theta^n\) sind\Fn{Es ist gut, zu bemerken, dass alles Folgende für \emph{jeden} solchen Körper \(A(\theta)\) gilt, der aus einer Zahl \(\theta\) vom Grade \(n\) entspringt.}.

Wir suchen nun alle etwa vorhandenen Permutationen \(\pi\) dieses Körpers \(A(\theta)\), welche Multipla von der gegebenen Permutation \(\varphi\) des Körpers \(A\) sind. Der Einfachheit halber setzen wir, wenn \(x\) irgend eine Zahl in \(A\) bedeutet, die aus ihr durch \(\varphi\) erzeugte, also gegebene Zahl
\[x\varphi = x'; \tag{3}\] \NFolio{V94}{477}dann muss, weil \(\pi\) ein Multiplum von \(\varphi\) sein soll, auch
\[x\pi = x' \tag{4}\]
sein, und da alle Zahlen \(\alpha\) des Körpers \(AB\) rational aus Zahlen \(x\) und der einzigen Zahl \(\theta\) gebildet sind, so wird die Permutation \(\pi\) vollständig bestimmt sein, sobald auch \(\theta\pi\) bekannt ist; setzen wir der Kürze halber diese Zahl
\[\theta\pi = \eta, \tag{5}\]
so folgt aus (1) und (2), dass jede in der Form (1) dargestellte Zahl \(\alpha\) durch \(\pi\) in die zugehörige Zahl
\[\alpha\pi = \mathfrak{F}(\eta) = x_1' \eta^{n-1} + x_2' \eta^{n-2} + \cdots + x_{n-1}' \eta + x_n' \tag{6}\]
übergeht, und dass \(\eta\) eine Wurzel der bestimmten Gleichung
\[\mathfrak{f}(\eta) = \eta^n + a_1' \eta^{n-1} + a_2' \eta^{n-2} + \cdots + a_{n-1}' \eta + a_n' = 0 \tag{7}\]
sein muss. Umgekehrt, wenn \(\eta\) eine bestimmte Wurzel dieser Gleichung (7) bedeutet, so ist, weil jede Zahl \(\alpha\) des Körpers \(A(\theta)\) stets und nur auf eine einzige Weise in der Form (1) darstellbar ist, durch das Gesetz (6), worin (4) und (5) als specielle Fälle enthalten sind, eine \emph{Abbildung} \(\pi\) dieses Körpers vollständig bestimmt, und wir wollen jetzt beweisen, dass dieselbe wirklich eine \emph{Permutation} ist. Hierzu brauchen wir (nach \Go{de-V94-s161}{§. 161}) nur zu zeigen, dass für je zwei Zahlen \(\alpha\), \(\beta\) des Körpers \(AB\) die beiden Gesetze
\[(\alpha + \beta)\pi = \alpha\pi + \beta\pi \tag{8}\]
\[(\alpha\beta)\pi = (\alpha\pi)(\beta\pi) \tag{9}\]
gelten. Bezeichnet man mit \(y_r\) die Coordinaten von \(\beta\), so sind \(x_r + y_r\) diejenigen von \(\alpha + \beta\); da nun \(\varphi\) eine Permutation von \(A\), also \((x_r + y_r)' = x_r' + y_r'\) ist, so ergiebt sich aus (6) unmittelbar das Gesetz (8). Da dasselbe natürlich auch für Summen von mehr als zwei Gliedern gilt, und da jede Zahl \(\beta\) eine Summe von Producten ist, deren Factoren theils in \(A\) enthalten, theils \(= \theta\) sind, so erkennt man leicht, dass das Gesetz (9) nur noch für die beiden Fälle zu beweisen ist, wo \(\beta\) entweder eine beliebige Zahl \(y\) des Körpers \(A\) oder \(= \theta\) ist. Da nun die Coordinaten \(yx_r\) des Productes \(\alpha y\) durch die Permutation \(\varphi\) in \((yx_r)' = y' x_r'\) übergehen, so folgt aus (6) der erste Fall \((\alpha y)\pi = (\alpha\pi) y'\), und ebenso leicht ergiebt sich der zweite Fall \((\alpha\theta)\pi = (\alpha\pi)\eta\), wenn man bedenkt, dass zufolge (2), (6), (7) auch \((\theta^n)\pi = \eta^n\) ist. Hiermit ist der Beweis geliefert, dass jeder Wurzel \(\eta\) der \NFolio{V94}{478}Gleichung (7) wirklich eine durch (6) definirte \emph{Permutation} \(\pi\) des Körpers \(AB\) entspricht, welche ein Multiplum von \(\varphi\) ist\Fn{Bedeuten (wie in \Go{de-V94-s164}{§. 164}) \(f(t)\), \(F(t)\), \(f_1(t) \ldots\) ganze Functionen der \emph{Variabelen} \(t\), deren Coefficienten \(c\) in \(A\) enthalten sind, und gehen aus ihnen resp. die Functionen \(\mathfrak{f}(t)\), \(\mathfrak{F}(t)\), \(\mathfrak{f}_1(t) \ldots\) dadurch hervor, dass jeder Coefficient \(c\) durch \(c' = c\varphi\) ersetzt wird, so folgen, weil \(\varphi\) eine \emph{Permutation} von \(A\) ist, aus den Identitäten \(F(t) + F_1(t) = F_2(t)\), \(F(t) F_1(t) = f(t) f_1(t) + F_3(t)\) immer die Identitäten \(\mathfrak{F}(t) + \mathfrak{F}_1(t) = \mathfrak{F}_2(t)\), \(\mathfrak{F}(t) \mathfrak{F}_1(t) = \mathfrak{f}(t) \mathfrak{f}_1(t) + \mathfrak{F}_3(t)\). Hierin liegt offenbar ein Beweis der Gesetze (8) und (9), von welchem der oben im Text gegebene nur eine Umschreibung ist.}.

Zugleich folgt aus dem Satze I, dass die \(n\) Potenzen \(\eta^{n-1} \ldots \eta\), \(1\) ein \emph{irreducibeles} System in Bezug auf den Körper \(A\pi = A\varphi\) bilden. Nun giebt es nach dem zuerst von \Name{Gauss} bewiesenen Hauptsatze der Algebra im Allgemeinen \(n\) verschiedene Wurzeln \(\eta\) der Gleichung (7), und ihre Anzahl ist bekanntlich nur dann kleiner als \(n\), wenn wenigstens eine dieser Zahlen \(\eta\) zugleich der Bedingung
\[\mathfrak{f}'(\eta) = n\eta^{n-1} + (n-1) a_1' \eta^{n-2} + (n-2) a_2' \eta^{n-3} + \cdots + a_{n-1}' = 0\]
genügt; da dies aber mit der eben bewiesenen Irreducibilität im Widerspruch stehen würde, so hat die Gleichung (7) wirklich \(n\) verschiedene Wurzeln \(\eta\), und es giebt folglich genau \(n\) \emph{verschiedene} Permutationen \(\pi\) des Körpers \(AB\), welche Multipla von \(\varphi\) sind, was zu beweisen war.

Nachdem hiermit der Satz III, soweit er von der \emph{Anzahl} der Permutationen \(\pi\) handelt, allgemein bewiesen ist, können wir auch seinen letzten Theil leicht erledigen. Denn wenn \(K\) den \emph{Körper}, und \(\chi\) den \emph{Rest} des Systems \(\Pi\) bedeutet, so besteht \(K\) (nach \Go{de-V94-s163}{§. 163}) aus allen zu \(\Pi\) einwerthigen Zahlen, ist also Multiplum von \(A\) und Divisor von \(AB\), und seine Permutation \(\chi\) ist Multiplum von \(\varphi\); setzt man wieder \((AB, K) = p\), \((K, A) = q\), so ist \(n = pq\), und nach dem schon bewiesenen Theile des Satzes ist \(p\) die genaue Anzahl derjenigen verschiedenen Permutationen von \(AB\), welche Multipla von \(\chi\) sind; unter diesen befinden sich aber gewiss die \(n\) Permutationen \(\pi\), und folglich ist \(p \geqq n\), mithin \(p = n\), \(q = 1\), \(K = A\), \(\chi = \varphi\), was zu beweisen war.~---

Nachdem der Fundamentalsatz III vollständig bewiesen ist, bemerken wir zunächst, dass die auf \(B\) bezüglichen Divisoren \(\psi\) der \(n\) Permutationen \(\pi\) ebenfalls von einander verschieden sind, weil (nach \Go{de-V94-s163}{§. 163}) jede Permutation \(\pi\) des Productes \(AB\) umgekehrt \NFolio{V94}{479}durch ihre auf \(A\), \(B\) bezüglichen Divisoren \(\varphi\), \(\psi\) vollständig bestimmt ist. Der Körper des Systems \(\Psi\) dieser \(n\) mit \(\varphi\) \emph{einigen} Permutationen \(\psi\) ist, wie unmittelbar einleuchtet, der grösste gemeinsame Divisor \(D\) von \(A\), \(B\), und der Rest von \(\Psi\) ist der auf \(D\) bezügliche Divisor von \(\varphi\).

Ist ferner \(\varphi'\) ebenfalls eine Permutation von \(A\), also \(\varphi^{-1}\varphi\)\Sic{d119} eine Permutation von \(A\varphi\), und \(\Pi'\) das System derjenigen \(n\) Permutationen \(\pi'\) von \(AB\), welche Multipla von \(\varphi'\) sind, so sind, wenn \(\pi\) eine bestimmte Permutation in \(\Pi\) bedeutet, die \(n\) Permutationen \(\pi^{-1}\pi'\) des Körpers \((AB)\pi\) verschieden und zugleich Multipla von \(\varphi^{-1}\varphi'\) (nach \Go{de-V94-s163}{§. 163}), und da der Körper \((AB)\pi\) zufolge II vom Grade \(n\) in Bezug auf \(A\varphi\) ist, so kann es zufolge III ausser diesen \(n\) Permutationen \(\pi^{-1}\pi'\), durch welche \((AB)\pi\) in die \(n\) Körper \((AB)\pi'\) übergeht, und deren Complex zweckmässig durch \(\pi^{-1}\Pi'\) bezeichnet wird, keine andere Permutation von \((AB)\pi\) geben, die zugleich Multiplum von \(\varphi^{-1}\varphi'\) wäre; es ist also \(A\varphi\) der Körper, \(\varphi^{-1}\varphi'\) der Rest des Systems \(\pi^{-1}\Pi'\).~---

Von jetzt ab wollen wir nur noch den speciellen Fall betrachten, in welchem \(\varphi\) die \emph{identische} Permutation von \(A\) ist; dann sind in den Systemen \(\Pi\), \(\Psi\) offenbar auch die \emph{identischen} Permutationen von \(AB\), \(B\) enthalten; \(A\) ist der Inbegriff aller Zahlen in \(AB\), welche durch jede Permutation \(\pi\) \emph{in sich selbst} übergehen, und ebenso ist \(D\) der Inbegriff aller Zahlen in \(B\), welche durch jede Permutation \(\psi\) in sich selbst übergehen. Bedeutet nun \(T\) irgend eine in \(AB\) enthaltene Reihe von \(n\) Zahlen \(\omega_1\), \(\omega_2 \ldots \omega_n\), und sind \(\pi_1\), \(\pi_2 \ldots \pi_n\) die in einer bestimmten Folge geordneten Permutationen in \(\Pi\), so wollen wir die aus den \(n^2\) Elementen \(\omega_r \pi_s\) gebildete Determinante
\[\begin{vmatrix} \omega_1 \pi_1, & \omega_2 \pi_1 & \ldots & \omega_n \pi_1 \\ \omega_1 \pi_2, & \omega_2 \pi_2 & \ldots & \omega_n \pi_2 \\ \hdotsfor{4} \\ \omega_1 \pi_n, & \omega_2 \pi_n & \ldots & \omega_n \pi_n \end{vmatrix} = (T) \tag{10}\]
setzen und kurz die \emph{Determinante des Systems \(T\)} nennen. Dann gilt folgender Satz:

IV. \emph{Die erforderliche und hinreichende Bedingung dafür, dass das System \(T\) irreducibel nach \(A\) ist und folglich eine Basis von \(AB\) bildet, besteht darin, dass die Determinante \((T)\)} \NFolio{V94}{480}\emph{nicht verschwindet; und der Quotient von je zwei solchen Determinanten \((T)\) ist in \(A\) enthalten.}

Denn wenn \(T\) \emph{irreducibel} ist, so kann jede Zahl \(\alpha\) der Schaar \(AB\) in der Form
\[\alpha = x_1 \omega_1 + x_2 \omega_2 + \cdots + x_n \omega_n \tag{11}\]
dargestellt werden, wo die Zahlen \(x_r\) die in \(A\) enthaltenen Coordinaten von \(\alpha\) bedeuten, und folglich ist zugleich
\[\alpha\pi_s = x_1(\omega_1 \pi_s) + x_2(\omega_2 \pi_s) + \cdots + x_n(\omega_n \pi_s). \tag{12}\]

Ist nun \(U\) ein System von \(n\) solchen Zahlen \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\), und \(a_{r,s}\) die \(s^{\text{te}}\) Coordinate von \(\alpha_r\), so ist
\[\alpha_r = a_{r,1} \omega_1 + a_{r,2} \omega_2 + \cdots + a_{r,n} \omega_n \tag{13}\]
\[\alpha_r \pi_s = a_{r,1}(\omega_1 \pi_s) + a_{r,2}(\omega_2 \pi_s) + \cdots + a_{r,n}(\omega_n \pi_s)\]
und folglich nach dem bekannten Satze der Determinanten-Theorie
\[(U) = a(T), \tag{14}\]
wo \(a\) die aus den Coordinaten \(a_{r,s}\) gebildete Determinante
\[a = \begin{vmatrix} a_{1,1}, & a_{1,2} & \ldots & a_{1,n} \\ a_{2,1}, & a_{2,2} & \ldots & a_{2,n} \\ \hdotsfor{4} \\ a_{n,1}, & a_{n,2} & \ldots & a_{n,n} \end{vmatrix} \tag{15}\]
bedeutet, also in \(A\) enthalten ist. Da nun nach einem früheren Satze (am Schlusse von \Go{de-V94-s161}{§. 161}) in \(AB\) gewiss ein System \(U\) existirt, dessen Determinante \((U)\) nicht verschwindet, so folgt aus (14), dass \((T)\) von Null verschieden ist\Fn{Man vergleiche hiermit den Satz IV in \Go{de-V94-s164}{§. 164}.}. Wenn aber zweitens \(T\) \emph{reducibel} ist, so giebt es \(n\) Zahlen \(x_r\) in \(A\), welche nicht sämmtlich verschwinden, für welche aber die Summe \(\alpha\) in (11), also auch alle \(n\) Summen \(\alpha\pi_s\) in (12) verschwinden, und hieraus folgt bekanntlich, dass auch \((T) = 0\) ist, was zu beweisen war.

Unter der in Bezug auf \(A\) genommenen \emph{Norm} des Körpers \(B\) verstehen wir das Product \(P\) der \(n\) conjugirten Körper \(B\pi\) oder \(B\psi\), in welche \(B\) durch die \(n\) Permutationen \(\psi\) des Systems \(\Psi\) übergeht; da unter diesen sich auch die identische Permutation von \(B\) befindet, so ist die Norm \(P\) immer ein \NFolio{V94}{481}Multiplum von \(B\). Offenbar ist \(AP\) zugleich die Norm von \(AB\), weil \(A\pi = A\), also \((AB)\pi = A(B\psi)\) ist, und aus dem Beweise des vorhergehenden Satzes ergiebt sich leicht der folgende:

V. \emph{Ist \(P\) die Norm des Körpers \(B\) in Bezug auf \(A\), und \(Q\) der grösste gemeinsame Divisor von \(P\) und \(A\), so ist \((B, A) = (B, Q)\).}

Denn wenn man aus \(B\) ein nach \(A\) irreducibeles System \(T\) von \(n\) Zahlen \(\omega_1\), \(\omega_2 \ldots \omega_n\) wählt, so ist jede Zahl \(\alpha\) des Körpers \(B\) in der Form (11) darstellbar; da nun die Determinante \((T)\) nicht verschwindet, und da alle in (12) auftretenden Zahlen \(\alpha\pi\), \(\omega_r \pi\) in \(P\) enthalten sind, so gilt dasselbe von den Coordinaten \(x_r\), welche mithin gewiss dem Körper \(Q\) angehören; das nach \(A\), und folglich auch nach \(Q\) irreducibele System \(T\) wird daher durch Hinzufügung jeder in \(B\) enthaltenen Zahl \(\alpha\) reducibel nach \(Q\), und folglich ist \((B, Q) = n\), was zu beweisen war.

Bedeutet ferner \(\theta\) eine beliebige Zahl in \(AB\), und \(T\) das System der \(n\) Potenzen \(\theta^{n-1}\), \(\theta^{n-2} \ldots \theta\), \(1\), so ist die Determinante \((T)\), wie wir schon früher (am Schlusse von \Go{de-V94-s161}{§. 161}) bemerkt haben, das Product der sämmtlichen Differenzen \(\theta\pi_r - \theta\pi_s\), wo \(r < s\), und folglich wird das System \(T\) stets und nur dann \emph{irreducibel} nach \(A\), wenn \(\theta\) eine \emph{\(n\)-werthige} Zahl zu \(\Pi\) ist; da nun jede in \(AB\) enthaltene Zahl (nach \Go{de-V94-s164}{§. 164}, VIII) algebraisch in Bezug auf \(A\) und höchstens vom Grade \(n\) ist, so folgt hieraus, dass \emph{jede \(n\)-werthige Zahl \(\theta\) und keine andere vom Grade \(n\)} ist. Da ferner das System \(\Psi\) aus \(n\) verschiedenen Permutationen \(\psi\) des Körpers \(B\) besteht, so giebt es in \(B\) (nach \Go{de-V94-s161}{§. 161}) unendlich viele Zahlen \(\theta\), welche \(n\)-werthig zu \(\Psi\), also auch zu \(\Pi\) sind, und wir können daher folgenden Satz aussprechen:

VI. \emph{Ist \(B\) ein Körper \(n^{\text{ten}}\) Grades in Bezug auf \(A\), so giebt es in \(B\) auch unendlich viele Zahlen \(\theta\) vom Grade \(n\) in Bezug auf \(A\), und zugleich ist \(A(\theta) = AB\).}

Wenn umgekehrt ein Körper \(B\) aus lauter Zahlen besteht, die algebraisch in Bezug auf \(A\) sind, und deren Grade eine endliche Höhe nicht überschreiten, so ergiebt sich aus den vorhergehenden Sätzen ohne Schwierigkeit, dass \(B\) \emph{endlich} in Bezug auf \(A\) ist. Ein anderes, ebenfalls charakteristisches Kriterium dieser Endlichkeit besteht darin, dass die \emph{Anzahl} aller der verschiedenen Körper \(K\), welche Multipla von \(A\) und zugleich Divisoren von \(AB\) sind, \emph{endlich} ist. Wir wollen hier aber nur auf den einen Theil dieses Satzes eingehen, indem wir wieder annehmen, \NFolio{V94}{482}\(B\) sei vom Grade \(n\) in Bezug auf \(A\), und mit \(\Pi\) das System der \(n\) Permutationen \(\pi\) von \(AB\) bezeichnen, welche Multipla der \emph{identischen} Permutation \(\varphi\) von \(A\) sind; setzt man \((AB, K) = p\), \((K, A) = q\), so ist \(n = pq\), und \(K\) ist (nach VI) von der Form \(A(\alpha)\), wo \(\alpha\) eine in \(K\), also auch in \(AB\) enthaltene Zahl vom Grade \(q\) bedeutet, und umgekehrt erzeugt jede Zahl \(\alpha\) in \(AB\) einen solchen Körper \(K = A(\alpha)\). Nun giebt es (nach III) \(q\) verschiedene Permutationen \(\chi\) von \(K\), welche Multipla von \(\varphi\) sind, und durch welche \(\alpha\) in \(q\) verschiedene Werthe \(\alpha\chi\) übergeht; jede bestimmte solche Permutation \(\chi\) ist wieder der Rest eines Systems \(\Pi'\) von \(p\) Permutationen \(\pi'\), welche einen und denselben Werth \(\alpha\pi' = \alpha\chi\) erzeugen, und das System \(\Pi\) besteht aus diesen \(q\) Complexen \(\Pi'\). Da nun umgekehrt \(K\) durch jeden einzelnen Complex \(\Pi'\) als zugehöriger Körper (nach \Go{de-V94-s163}{§. 163}) vollständig bestimmt ist, so leuchtet ein, dass die Anzahl solcher Körper \(K\) endlich ist, weil ein endliches System \(\Pi\) auch nur eine endliche Anzahl von Theilen \(\Pi'\) besitzt. --- Auf den Beweis der Umkehrung, welcher zwar nicht schwierig ist, aber doch einige Hülfssätze erfordert, müssen wir der Kürze halber hier verzichten.

Für die Algebra bildet nun die vollständige Bestimmung aller dieser Körper \(K\) und die Untersuchung ihrer gegenseitigen Beziehungen die wichtigste Aufgabe, deren Lösung von \Name{Lagrange}\Fn{\emph{Réflexions sur la résolution algébrique des équations} (Mém. de l'Acad. de Berlin. 1770, 1771. --- OEuvres de L. Tome III).} begonnen und endlich von \Name{Galois}\Fn{\emph{Sur les conditions de résolubilité des équations par radicaux} (Liouville's Journal, t. XI, 1846).} zu einem systematischen Abschluss durch die \emph{Theorie der Gruppen} gebracht ist. Obgleich wir auf die letztere selbst nicht näher eingehen können, so wollen wir doch von unserem Standpuncte aus noch andeuten, worin diese Zurückführung besteht.

\Head{\SecMark{V94-s166}{§ 166}§. 166.}
Ein System \(\Pi\) von \(n\) verschiedenen Körper-Permutationen \(\pi\) heisst eine \emph{Gruppe}, wenn jede mit jeder zusammensetzbar, und wenn die Resultante immer in \(\Pi\) enthalten ist.

\NFolio{V94}{483}Aus dieser Erklärung folgt zunächst, dass die in einer Gruppe \(\Pi\) enthaltenen Permutationen \(\pi\) sich alle auf einen und denselben Körper beziehen, und dass dieser Körper \(M\) durch jede Permutation \(\pi\) in sich selbst übergeht. Bedeutet ferner \(\pi'\) eine bestimmte dieser \(n\) Permutationen, während \(\pi\) sie alle durchläuft, so sind die \(n\) Resultanten \(\pi\pi'\) (nach \Go{de-V94-s162}{§. 162}) alle verschieden, mithin ist ihr Complex identisch mit \(\Pi\); es giebt daher, wenn \(\pi'\), \(\pi''\) zwei bestimmte Permutationen sind, immer eine und nur eine Permutation \(\pi\), welche der Bedingung \(\pi\pi' = \pi''\) genügt. Nimmt man \(\pi' = \pi''\), so ergiebt sich, dass in \(\Pi\) auch die \emph{identische} Permutation von \(M\) enthalten ist. Auf diesen Eigenschaften einer Gruppe beruht der folgende Fundamentalsatz:

I. \emph{Besteht eine Gruppe \(\Pi\) aus \(n\) verschiedenen Permutationen \(\pi\) des Körpers \(M\), und ist \(A\) der Körper von \(\Pi\), so ist \((M, A) = n\), und der Rest von \(\Pi\) ist die identische Permutation von \(A\).}

Um dies zu beweisen, wählen wir (nach \Go{de-V94-s161}{§. 161}) aus \(M\) ein System von \(n\) Zahlen \(\alpha_r\) so aus, dass die aus den \(n^2\) Zahlen \(\alpha_r \pi\) gebildete Determinante nicht verschwindet; dann giebt es, wenn \(\omega\) irgend eine bestimmte Zahl in \(M\) bedeutet, ein und nur ein System von \(n\) Zahlen \(x_r\), welche den \(n\) linearen Gleichungen
\[\omega\pi = x_1(\alpha_1 \pi) + x_2(\alpha_2 \pi) + \cdots + x_n(\alpha_n \pi) \tag{1}\]
genügen; da alle hier auftretenden Zahlen \(\omega\pi\), \(\alpha\pi\) in \(M\) enthalten sind, so gilt dasselbe auch von diesen \(n\) Zahlen \(x_r\), und folglich entspringt, wenn \(\pi'\) eine bestimmte Permutation in \(\Pi\) bedeutet, aus dem vorstehenden System (1) das folgende
\[\omega\pi\pi' = (x_1 \pi')(\alpha_1 \pi\pi') + (x_2 \pi')(\alpha_2 \pi\pi') + \cdots + (x_n \pi')(\alpha_n \pi'),\text{\Sic{d120}}\]
welches, weil \(\pi\pi'\) zugleich mit \(\pi\) das ganze System \(\Pi\) durchläuft, auch in der Form
\[\omega\pi = (x_1 \pi')(\alpha_1 \pi) + (x_2 \pi')(\alpha_2 \pi) + \cdots + (x_n \pi')(\alpha_n \pi)\]
dargestellt werden kann; durch Vergleichung mit (1) ergiebt sich hieraus \(x_r \pi' = x_r\), und folglich sind die \(n\) Zahlen \(x_r\) in dem Körper \(A\) enthalten, welcher (nach \Go{de-V94-s163}{§. 163}) aus allen zu \(\Pi\) einwerthigen Zahlen besteht. Da unter den Permutationen \(\pi\) sich auch die identische Permutation von \(M\) befindet, so folgt aus (1), dass jede Zahl \(\omega\) des Körpers \(M\) in der Form
\[\omega = x_1 \alpha_1 + x_2 \alpha_2 + \cdots + x_n \alpha_n\]
darstellbar ist, wo die Coefficienten \(x_r\) dem Körper \(A\) angehören; mithin ist \(M\) endlich in Bezug auf \(A\), und zwar \((M, A) \leqq n\); \NFolio{V94}{484}da es aber \(n\) \emph{verschiedene} Permutationen \(\pi\) von \(M\) giebt, welche Multipla der identischen Permutation von \(A\) sind, so folgt (nach \Go{de-V94-s165}{§. 165}, III), dass \((M, A) = n\), und dass das System der \(n\) Zahlen \(\alpha_r\) \emph{irreducibel} nach \(A\) ist, was zu beweisen war.

Bildet nun ein Theil der Gruppe \(\Pi\) ebenfalls eine \emph{Gruppe} \(\Pi'\), welche aus \(p\) Permutationen \(\pi'\) besteht, so ist der zu \(\Pi'\) gehörige Körper \(A'\) Divisor von \(M\) und Multiplum von \(A\), weil jede zu \(\Pi\) einwerthige Zahl auch einwerthig zu \(\Pi'\) ist, und zugleich ist \(n = pq\), wo \(p = (M, A')\), \(q = (A', A)\); bezeichnet man ferner, wenn \(\pi\) eine bestimmte Permutation in \(\Pi\) bedeutet, \(\pi'\) aber alle Permutationen der Gruppe \(\Pi'\) durchläuft, mit \(\Pi'\pi\) den Complex der \(p\) Resultanten \(\pi'\pi\), und mit \(\varphi'\) den Rest von \(\Pi'\pi\), so besteht die Gruppe \(\Pi\) aus \(q\) verschiedenen Complexen \(\Pi'\pi\), und deren Reste \(\varphi'\) stimmen überein mit denjenigen \(q\) Permutationen des Körpers \(A'\), welche Multipla der identischen Permutation von \(A\) sind. Umgekehrt, wenn ein Körper \(A'\) Divisor von \(M\) und Multiplum von \(A\) ist, so bilden, wie man leicht sieht, diejenigen Permutationen von \(M\), welche Multipla der identischen Permutation von \(A'\) sind, eine in \(\Pi\) enthaltene Gruppe \(\Pi'\), und \(A'\) ist der zu \(\Pi'\) gehörige Körper. Ist ferner \(\Pi''\) ebenfalls eine in \(\Pi\) enthaltene Gruppe, und \(A''\) der zugehörige Körper, so bilden die den beiden Gruppen \(\Pi'\), \(\Pi''\) gemeinsamen Permutationen wieder eine Gruppe; und der zugehörige Körper ist das Product \(A'A''\).

Hieraus erkennt man, dass die vollständige Bestimmung aller dieser Körper \(A'\), \(A'' \ldots\) und die Untersuchung ihrer gegenseitigen Beziehungen vollständig erledigt wird durch die Bestimmung aller in der Gruppe \(\Pi\) enthaltenen Gruppen \(\Pi'\), \(\Pi'' \ldots\), und diese Aufgabe gehört in die allgemeine\Fn{Schon in meinen Göttinger Vorlesungen (1857--1858) habe ich diese Theorie in der Weise vorgetragen, dass sie für Gruppen \(\Pi\) von \emph{beliebigen Elementen} \(\pi\) gilt.} Theorie der Gruppen.

Nun lässt sich der allgemeine Fall (\Go{de-V94-s165}{§. 165}), wo \((B, A) = n > 0\), und wo es sich um die Bestimmung aller Körper \(K\) handelt, die Multipla von \(A\) und zugleich Divisoren von \(AB\) sind, leicht auf den eben besprochenen zurückführen. Bedeutet \(\varphi\) wieder die \emph{identische} Permutation von \(A\), und \(\Pi\) das System der \(n\) Permutationen \(\pi\) von \(AB\), welche Multipla von \(\varphi\) sind, so haben wir schon bemerkt, dass die Norm von \(B\), d. h. das Product \(P\) der \(n\) Körper \(B\pi\), ein Multiplum von \(B\) ist. Wenn nun \(P = B\), \NFolio{V94}{485}also \(B\) seine eigene Norm ist, soll \(B\) ein \emph{Normalkörper} in Bezug auf \(A\) heissen; dieser Fall tritt stets und auch nur\Fn{Zunächst folgt allerdings nur, dass jeder Körper \(B\pi\) Divisor von \(B\) sein muss; da aber (nach \Go{de-V94-s164}{§. 164}) jede Zahl \(\omega\) in \(B\) \emph{algebraisch} in Bezug auf \(A\) ist, und da die Zahlen der unendlichen Kette \(\omega\), \(\omega' = \omega\pi\), \(\omega'' = \omega'\pi\), \(\omega''' = \omega''\pi \ldots\) in \(B\) enthalten und Wurzeln einer und derselben, nach \(A\) irreducibelen Gleichung sind, so müssen in ihr Wiederholungen von der Form \(\omega^{(r)} = \omega^{(r+s)}\) auftreten, wo \(s > 0\), und da aus \(\alpha\pi = \beta\pi\) stets \(\alpha = \beta\) folgt, so ergiebt sich \(\omega = \omega^{(s)}\), und folglich ist jede in \(B\) enthaltene Zahl \(\omega\) auch in \(B\pi\) enthalten, also \(B\pi = B\). --- Um diese Betrachtung in das rechte Licht zu setzen, bemerken wir noch Folgendes. Sind \(\tau\), \(\tau'\) irgend zwei \emph{transcendente}, d. h. nicht algebraische Zahlen in Bezug auf \(A\), so geht der Körper \(A(\tau)\) durch unendlich viele Permutationen, welche Multipla der identischen Permutation von \(A\) sind, in \(A(\tau')\) über, und unter ihnen ist eine einzige \(\pi\), für welche \(\tau\pi = \tau'\) wird; nimmt man nun z. B. \(\tau' = \tau^2\), so leuchtet leicht ein, dass der mit \(A(\tau)\) conjugirte Körper \(A(\tau^2)\) ein \emph{echter} Divisor von \(A(\tau)\) ist.} dann ein, wenn alle Körper \(B\pi\) identisch mit \(B\) sind, und offenbar ist dann auch \(AB\) normal in Bezug auf \(A\). Ist nun das Letztere der Fall --- was, wie wir doch bemerken wollen, auch eintreten kann, ohne dass \(B\) normal in Bezug auf \(A\) ist ---, so überzeugt man sich leicht, dass \(\Pi\) eine \emph{Gruppe} ist, und dass Alles, was oben von dem Körper \(M\) gesagt ist, für diesen Körper \(AB\) gilt. Ist aber \(AB\) (und folglich auch \(B\)) nicht normal in Bezug auf \(A\), so ist doch immer die Norm \(P\) von \(B\) und folglich auch \(AP\) normal in Bezug auf \(A\); ist nämlich \(\chi\) eine bestimmte Permutation von \(AP\) und zwar Multiplum von \(\varphi\), so sind (nach \Go{de-V94-s165}{§. 165}) die auf die \(n\) Körper \(AB\pi\) bezüglichen Divisoren von \(\chi\) von der Form \(\pi^{-1}\pi'\), wo \(\pi'\) gleichzeitig mit \(\pi\) \emph{alle} in \(\Pi\) enthaltenen Permutationen durchläuft\Fn{Denn wählt man aus \(AB\) irgend eine \(n\)-werthige Zahl \(\theta\), so müssen die \(n\) verschiedenen, in \(AP\) enthaltenen Zahlen \(\theta\pi\) durch die Permutation \(\chi\) (nach \Go{de-V94-s161}{§. 161}) auch in \(n\) verschiedene Bilder \(\theta\pi'\) übergehen, und folglich sind auch die \(n\) Permutationen \(\pi'\) verschieden; die Permutation \(\chi\) erzeugt also eine gewisse Vertauschung (Permutation) der \(n\) Werthe \(\theta\pi\) unter einander.}, und folglich ist \((AP)\chi = AP\), d. h. \(AP\) (und ebenso auch \(P\)) ist normal in Bezug auf \(A\), das System \(X\) aller Permutationen \(\chi\) ist eine Gruppe, \(\varphi\) deren Rest, und die obigen Principien gelten für den Körper \(M = AP\).

Hieraus folgt beiläufig auch noch der wichtige Satz, dass, wenn \(\omega\) irgend eine in \(AB\) enthaltene Zahl bedeutet, jede aus den \(n\) Zahlen \(\omega\pi\) auf rationale und \emph{symmetrische} Weise abgeleitete Zahl gewiss in \(A\) enthalten ist, weil sie offenbar \emph{einwerthig} zu \(X\) ist.

\NFolio{V94}{486}\Head{\SecMark{V94-s167}{§ 167}§. 167.}
Wir bezeichnen wieder mit \(\varphi\) die \emph{identische} Permutation eines Körpers \(A\), mit \(B\) einen in Bezug auf \(A\) endlichen Körper vom Grade \(n\), mit \(\Pi\) das System der \(n\) verschiedenen Permutationen \(\pi\) von \(AB\), welche Multipla von \(\varphi\) sind, und führen folgende Begriffe ein. Ist \(\alpha\) eine beliebige Zahl in \(AB\), so verstehen wir unter ihrer \emph{Spur} \(S(\alpha)\) die Summe, unter ihrer \emph{Norm} \(N(\alpha)\) das Product der \(n\) mit \(\alpha\) conjugirten Zahlen \(\alpha\pi\); da (nach \Go{de-V94-s161}{§. 161}) das Bild \(\alpha\pi\) einer von Null verschiedenen Zahl \(\alpha\) niemals verschwindet, so ist nur dann \(N(\alpha) = 0\), wenn \(\alpha = 0\) ist. Ist \(x\) eine einwerthige, also in \(A\) enthaltene Zahl, so ergiebt sich
\[S(x) = nx, \quad S(x\alpha) = xS(\alpha) \tag{1}\]
\[N(x) = x^n, \quad N(x\alpha) = x^n N(\alpha), \tag{2}\]
und wenn \(\beta\) ebenfalls eine in \(AB\) enthaltene Zahl ist, so folgt aus den Gesetzen \((\alpha \pm \beta)\pi = \alpha\pi \pm \beta\pi\) und \((\alpha\beta)\pi = (\alpha\pi)(\beta\pi)\), dass
\[S(\alpha \pm \beta) = S(\alpha) \pm S(\beta) \tag{3}\]
\[N(\alpha\beta) = N(\alpha) N(\beta), \tag{4}\]
dass also die Spur einer Summe von Zahlen gleich der Summe ihrer Spuren, und die Norm eines Productes gleich dem Producte aus den Normen der Factoren ist.

Bedeutet \(T\) irgend ein System von \(n\) Zahlen \(\omega_1\), \(\omega_2 \ldots \omega_n\) in \(AB\), so haben wir schon (in \Go{de-V94-s165}{§. 165}, (10)) die aus den \(n^2\) Zahlen \(\omega_r \pi_s\) gebildete Determinante mit \((T)\) bezeichnet, und wir wollen jetzt das \emph{Quadrat} von \((T)\), welches von der Reihenfolge der Zahlen \(\omega_r\) und der Permutationen \(\pi_s\) gänzlich unabhängig ist, die \emph{Discriminante} des Systems \(T\) nennen und kurz mit \(\Delta T\) oder \(\Delta(\omega_1, \omega_2 \ldots \omega_n)\) bezeichnen; dieselbe ist (nach \Go{de-V94-s165}{§. 165}, IV) stets und nur dann von Null verschieden, wenn das System \(T\) \emph{irreducibel} ist und folglich eine \emph{Basis} von \(AB\) bildet; und wenn ein System \(U\) von \(n\) Zahlen \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) mit \(T\) durch \(n\) Gleichungen von der Form
\[\alpha_r = a_{r,1} \omega_1 + a_{r,2} \omega_2 + \cdots + a_{r,n} \omega_n \tag{5}\]
verbunden ist, wo alle Coefficienten \(a_{r,s}\) in \(A\) enthalten sind\Sic{d121} so folgt
\[(U) = a(T), \quad \Delta U = a^2 \Delta T, \tag{6}\] \NFolio{V94}{487}wo \(a\) die aus diesen Coefficienten \(a_{r,s}\) gebildete \emph{Determinante} bedeutet (\Go{de-V94-s165}{§. 165}, (13) bis (15)).

Zwischen den Determinanten \((T)\), den Spuren und Normen bestehen ferner die folgenden Beziehungen. Bezeichnet man das System der \(n\) Producte \(\alpha\omega_1\), \(\alpha\omega_2 \ldots \alpha\omega_n\) kurz mit \(\alpha T\), so folgt aus \((\alpha\omega_r)\pi_s = (\alpha\pi_s)(\omega_r \pi_s)\), dass die zugehörige Determinante
\[(\alpha T) = N(\alpha)(T) \tag{7}\]
ist. Wenn ferner \(U\) ein System von \(n\) Zahlen \(\alpha_r\), und \(V\) ein System von \(n\) Zahlen \(\beta_s\) ist, so folgt bekanntlich aus
\[S(\alpha_r \beta_s) = (\alpha_r \pi_1)(\beta_s \pi_1) + \cdots + (\alpha_r \pi_n)(\beta_s \pi_n),\]
dass das Product
\[(U)(V) = \begin{vmatrix} S(\alpha_1 \beta_1) & \ldots & S(\alpha_1 \beta_n) \\ \hdotsfor{3} \\ S(\alpha_n \beta_1) & \ldots & S(\alpha_n \beta_n) \end{vmatrix} \tag{8}\]
und folglich die Discriminante
\[\Delta T = \begin{vmatrix} S(\omega_1 \omega_1) & \ldots & S(\omega_1 \omega_n) \\ \hdotsfor{3} \\ S(\omega_n \omega_1) & \ldots & S(\omega_n \omega_n) \end{vmatrix} \tag{9}\]
ist.

Aus der Schlussbemerkung des vorigen Paragraphen folgt unmittelbar, dass alle Spuren und Normen \emph{Zahlen des Körpers \(A\)} sind, und da (nach \Go{de-V94-s165}{§. 165}, VI) alle Zahlen des Körpers \(AB\) rational durch die des Körpers \(A\) und durch eine einzige \(n\)-werthige Zahl \(\theta\) darstellbar sind, so folgt dasselbe (ohne Zuziehung von (8) und (9)) auch für jedes Product von zwei Determinanten \((T)\), also auch für jede Discriminante \(\Delta T\), weil diese Grössen ebenfalls \emph{symmetrisch} aus den \(n\) conjugirten Zahlen \(\theta\pi\) gebildet sind. Es ist aber von Wichtigkeit, diese Voraussagungen der allgemeinen Theorie durch die Rechnung zu bestätigen. Zu diesem Zwecke wählen wir aus \(AB\) ein \emph{irreducibeles} System \(T\) von \(n\) Zahlen \(\omega_r\); dann ergiebt sich schon aus (6) und (7), dass die Norm \(N(\alpha)\) als Quotient der beiden Determinanten \((\alpha T)\) und \((T)\) gewiss in \(A\) enthalten ist. Wir wollen dies etwas näher ausführen. Da \(T\) eine Basis von \(AB\) bildet, so kann man
\[\alpha = x_1 \omega_1 + x_2 \omega_2 + \cdots + x_n \omega_n \tag{10}\]
und ebenso
\[\alpha\omega_r = x_{r,1} \omega_1 + x_{r,2} \omega_2 + \cdots + x_{r,n} \omega_n \tag{11}\] \NFolio{V94}{488}setzen, wo die Coordinaten \(x_r\) und \(x_{r,s}\) sämmtlich in \(A\) enthalten sind, und zufolge (6) und (7) ist die aus den letzteren\Fn{Diese sind offenbar homogene lineare Functionen der \(n\) Coordinaten \(x_r\), und die Coefficienten dieser Functionen sind die Coordinaten der Producte \(\omega_r \omega_s\). Vergl. \Go{de-V94-s182}{§. 182}.} gebildete Determinante
\[\sum\pm x_{1,1} x_{2,2} \ldots x_{n,n} = N(\alpha). \tag{12}\]
Jeder Zahl \(\alpha\) entspricht nun, wenn \(t\) eine \emph{Variabele} bedeutet, eine ganze Function \(n^{\text{ten}}\) Grades
\[f(t) = \prod(t - \alpha\pi) = t^n + a_1 t^{n-1} + \cdots + a_{n-1} t + a_n, \tag{13}\]
wo sich das Productzeichen \(\prod\) auf alle \(n\) Permutationen \(\pi\) bezieht. Dieselbe ist offenbar dadurch völlig bestimmt, dass für \emph{jeden in \(A\) enthaltenen Werth \(t\)}
\[f(t) = N(t - \alpha) \tag{14}\]
wird; ersetzt man aber in (11) die Zahl \(\alpha\) durch \(\alpha - t\), so bleiben die Coordinaten \(x_{r,s}\) ungeändert mit Ausnahme derjenigen \(x_{r,r}\), welche in der Diagonale liegen und durch \(x_{r,r} - t\) zu ersetzen sind, und folglich entspringt aus (12) die Gleichung
\[\begin{vmatrix} x_{1,1} - t & \cdots & x_{1,n} \\ \hdotsfor{3} \\ x_{n,1} & \ldots & x_{n,n} - t \end{vmatrix} = (-1)^n f(t), \tag{15}\]
welche identisch für \emph{jeden} Werth von \(t\) gilt, weil auch die linke Seite eine ganze Function \(n^{\text{ten}}\) Grades von \(t\) ist; mithin sind \emph{die Coefficienten \(a_r\) der Function \(f(t)\) in \(A\) enthalten.} Dies gilt also insbesondere von der Spur
\[S(\alpha) = x_{1,1} + x_{2,2} + \cdots + x_{n,n} = -a_1 \tag{16}\]
und zufolge (8) und (9) auch von allen Producten \((U)(V)\) und von allen Discriminanten \(\Delta T\), was zu beweisen war.

Ist \(\alpha\) eine \(n\)-werthige und folglich (nach \Go{de-V94-s165}{§. 165}) eine Zahl \(n^{\text{ten}}\) Grades in Bezug auf \(A\), so ist die zugehörige \emph{Function \(f(t)\) irreducibel} in Bezug auf \(A\), d. h. sie kann nicht in Factoren niedrigeren Grades zerlegt werden, deren Coefficienten ebenfalls in \(A\) enthalten sind (\Go{de-V94-s164}{§. 164}); allgemein, wenn \(\alpha\) eine \(q\)-werthige Zahl ist, so ist (nach \Go{de-V94-s165}{§. 165}) \(n = pq\), und \(f(t)\) ist die \(p^{\text{te}}\) Potenz einer irreducibelen Function vom Grade \(q\). Da die Function \(f(t)\), also auch ihre Derivirte \(f'(t)\) durch die Zahl \(\alpha\) vollständig bestimmt \NFolio{V94}{489}ist, so gehört zu jeder Zahl \(\alpha\) eine bestimmte Zahl \(\alpha^*\), welche durch
\[\alpha^* = f'(\alpha) = n\alpha^{n-1} + \cdots + a_{n-1} \tag{17}\]
definirt wird und ebenfalls in \(AB\) enthalten ist, und wenn \(\pi\) eine bestimmte Permutation in \(\Pi\) bedeutet, so folgt aus (13), dass
\[\alpha^* \pi = f'(\alpha\pi) = \prod\nolimits'(\alpha\pi - \alpha\pi') \tag{18}\]
ist, wo das Productzeichen \(\prod\nolimits'\) sich auf alle \(n - 1\) von \(\pi\) verschiedenen Permutationen \(\pi'\) bezieht, und hieraus ergiebt sich
\[N(\alpha^*) = (-1)^{1/2 n(n-1)} \prod\nolimits''(\alpha\pi_r - \alpha\pi_s)^2, \tag{19}\]
wo die Multiplication \(\prod\nolimits''\) auf alle Combinationen \(r\), \(s\) auszudehnen ist, in denen \(r < s\) ist. Offenbar ist die Zahl \(\alpha^*\) dann und nur dann von Null verschieden, wenn \(\alpha\) eine \(n\)-werthige, also eine Zahl \(n^{\text{ten}}\) Grades ist, und folglich das aus den \(n\) Potenzen \(\alpha^{n-1}\), \(\alpha^{n-2} \ldots \alpha\), \(1\) bestehende System \(T_\alpha\) eine \emph{Basis} von \(AB\) bildet. In dieser Annahme folgt aus
\[f(\alpha) = \alpha^n + a_1 \alpha^{n-1} + \cdots + a_n = 0, \tag{20}\]
dass \(a_r\) die \(r^{\text{te}}\) Coordinate der Zahl \(-\alpha^n\) ist; bedeuten ferner \(x\), \(y\) willkürliche Variabele, so können wir
\[\frac{f(x) - f(y)}{x - y} = f_1(x) y^{n-1} + f_2(x) y^{n-2} + \cdots + f_n(x) \tag{21}\]
setzen, wo
\[f_r(x) = x^{r-1} + a_1 x^{r-2} + \cdots + a_{r-2} x + a_{r-1},\]
und hieraus entspringt wieder ein bestimmtes System \(U_\alpha\) von \(n\) Zahlen \(\alpha_1\), \(\alpha_2 \cdots \alpha_n\), welche durch
\[\alpha_r = f_r(\alpha) = \alpha^{r-1} + a_1 \alpha^{r-2} + \cdots + a_{r-2} \alpha + a_{r-1} \tag{22}\]
definirt sind und den Bedingungen
\[\alpha_1 = 1; \quad \alpha_{r+1} = \alpha\alpha_r + a_r; \quad 0 = \alpha\alpha_n + a_n \tag{23}\]
genügen. Da die aus ihren Coordinaten gebildete Determinante \(= (-1)^{1/2 n(n-1)}\) ist, so folgt aus (6):
\[(U_\alpha) = (-1)^{1/2 n(n-1)}(T_\alpha). \tag{24}\]
Wählt man ferner irgend zwei Permutationen \(\pi\), \(\pi'\) und setzt \(x = \alpha\pi\), \(y = \alpha\pi'\), so ergiebt sich aus (21), dass die Summe
\[\begin{gathered} (\alpha_1 \pi)(\alpha^{n-1} \pi') + (\alpha_2 \pi)(\alpha^{n-2} \pi') + \cdots + (\alpha_n \pi)(1\pi') \\ = \alpha^* \pi \text{ oder } = 0 \end{gathered} \tag{25}\] \NFolio{V94}{490}ist, je nachdem \(\pi\), \(\pi'\) gleich oder verschieden sind; lässt man \(\pi\) und \(\pi'\) unabhängig von einander alle \(n\) Permutationen durchlaufen, und bildet man die Determinante aus den entsprechenden \(n^2\) Summen, so ist dieselbe bekanntlich das Product aus den Determinanten \((U_\alpha)\), \((T_\alpha)\), und man erhält daher
\[(U_\alpha)(T_\alpha) = N(\alpha^*), \tag{26}\]
also mit Rücksicht auf (24) auch
\[N(\alpha^*) = (-1)^{1/2 n(n-1)} \Delta T_\alpha; \tag{27}\]
da nach einem sehr bekannten, schon öfter (z. B. in \Go{de-V94-s161}{§. 161}) von uns benutzten Satze die Determinante \((T_\alpha)\) gleich dem Producte aller Differenzen \(\alpha\pi_r - \alpha\pi_s\) ist, wo \(r < s\), so stimmt (27) völlig mit (19) überein.

Das Vorhergehende hängt nahe zusammen mit der folgenden allgemeinen Betrachtung\Fn{Vergl. meine Abhandlung \emph{Ueber die Discriminanten endlicher Körper} (1882, Bd. 29 der Abhandlungen der Ges. d. Wissensch. zu Göttingen).}. Bedeutet wieder \(T\) irgend ein \emph{irreducibeles} System von \(n\) Zahlen \(\omega_r\), so giebt es, weil die in (9) dargestellte Discriminante \(\Delta T\) von Null verschieden ist, immer ein und nur ein System \(T'\) von \(n\) correspondirenden Zahlen \(\omega_r'\), welches den \(n\) linearen Gleichungen
\[\omega_r = S(\omega_r \omega_1) \omega_1' + S(\omega_r \omega_2) \omega_2' + \cdots + S(\omega_r \omega_n) \omega_n' \tag{28}\]
genügt und offenbar ebenfalls in \(AB\) enthalten ist, weil dies von allen anderen hier auftretenden Zahlen \(\omega_r\), \(S(\omega_r \omega_s)\) gilt. Setzt man diese Ausdrücke (28) in die Gleichung (10) ein, so geht die letztere mit Rücksicht auf (1) und (3) in die Gleichung
\[\alpha = S(\alpha\omega_1) \omega_1' + S(\alpha\omega_2) \omega_2' + \cdots + S(\alpha\omega_n) \omega_n' \tag{29}\]
über, in welcher umgekehrt die Gleichungen (28) als specielle Fälle enthalten sind. Zugleich leuchtet ein, dass das System \(T'\) ebenfalls eine Basis von \(AB\) bildet, und dass die ihr entsprechenden \emph{Coordinaten} einer beliebigen Zahl \(\alpha\) die \(n\) Spuren \(S(\alpha\omega_r)\) sind. Wir wollen \(T'\) die \emph{zu \(T\) complementäre Basis} oder das \emph{Complement von \(T\)} nennen, wobei wohl zu beachten ist, dass jedem Elemente \(\omega_r\) der Basis \(T\) ein bestimmtes Element \(\omega_r'\) der Basis \(T'\) entspricht. Setzt man nun \(\alpha = \omega_s'\), so ergiebt sich aus (29), dass
\[S(\omega_r \omega_s') = 1 \text{ oder } = 0 \tag{30}\] \NFolio{V94}{491}ist, je nachdem \(r\), \(s\) gleich oder verschieden sind, und aus (8) folgt daher
\[(T)(T') = 1, \quad \Delta T . \Delta T' = 1. \tag{31}\]
Umgekehrt, wenn zwei Systeme \(T\) und \(T'\) von je \(n\) Zahlen \(\omega_r\) und \(\omega_r'\) des Körpers \(AB\) den \(n^2\) Gleichungen (30) genügen, so folgt zunächst aus (31), dass beide Systeme Basen von \(AB\) sind; jede Zahl \(\alpha\) in \(AB\) ist daher von der Form
\[\alpha = y_1 \omega_1' + y_2 \omega_2' + \cdots + y_n \omega_n',\]
wo die Coefficienten \(y_r\) in \(A\) enthalten sind; multiplicirt man mit \(\omega_r\), so ergiebt sich mit Rücksicht auf (1), (3) und (30), dass \(y_r = S(\alpha\omega_r)\) ist; mithin gilt (29), also auch (28), und folglich ist \(T'\) das Complement von \(T\). Da aber die Gleichungen (30) durchaus symmetrisch in Bezug auf die beiden Systeme \(T\) und \(T'\) sind, so ist zugleich \emph{\(T\) das Complement von \(T'\)}. Aus denselben Gleichungen (30) und aus der Bedeutung einer Spur ergiebt sich ferner nach bekannten Sätzen, dass \(\omega_r' \pi_s . (T)\) der Coefficient des Elementes \(\omega_r \pi_s\) in der Determinante \((T)\) ist; zugleich folgt, dass auch die Summe
\[(\omega_1 \pi)(\omega_1' \pi') + \cdots + (\omega_n \pi)(\omega_n' \pi') = 1 \text{ oder } = 0 \tag{32}\]
ist, je nachdem die Permutationen \(\pi\), \(\pi'\) gleich oder verschieden sind, und umgekehrt folgt (30) aus (32). Nimmt man für \(\pi\) und \(\pi'\) die identische Permutation von \(AB\), so ergiebt sich die Beziehung
\[\omega_1 \omega_1' + \omega_2 \omega_2' + \cdots + \omega_n \omega_n' = 1, \tag{33}\]
welche man auch auf anderem Wege aus (29) und (16) ableiten kann.

Vergleicht man die Gleichungen (25) mit (32), so ergiebt sich, dass das dort mit \(U_\alpha\) bezeichnete System \(= \alpha^* T_\alpha'\) ist, wo \(T_\alpha'\) das Complement des dortigen Systems \(T_\alpha\) bedeutet; hieraus folgt zugleich mit Rücksicht auf (30), dass
\[S\left(\frac{\alpha_r \alpha^{n-s}}{\alpha^*}\right) = 1 \text{ oder } = 0 \tag{34}\]
ist, je nachdem \(r\), \(s\) gleich oder verschieden sind; das Letztere ergiebt sich aber auch unmittelbar aus dem bekannten Satze über die Zerlegung echt gebrochener Functionen mit dem Nenner \(f(t)\) in Partialbrüche.

\NFolio{V94}{492}Durch Vertauschung von \(T\) mit \(T'\) ergiebt sich aus (29), dass jede Zahl \(\alpha\) auch in der Form
\[\alpha = S(\alpha\omega_1') \omega_1 + S(\alpha\omega_2') \omega_2 + \cdots + S(\alpha\omega_n') \omega_n \tag{35}\]
darstellbar, also \(S(\alpha\omega_s')\) die \(s^{\text{te}}\) Coordinate von \(\alpha\) in Bezug auf die Basis \(T\) ist. Verstehen wir jetzt unter \(\alpha_1\), \(\alpha_2 \cdots \alpha_n\) nicht mehr die in (22) definirten Zahlen, sondern die in (5) dargestellten Elemente einer \emph{beliebigen} Basis \(U\), so ist die Zahl \(a_{r,s} = S(\alpha_r \omega_s')\) die \(s^{\text{te}}\) Coordinate von \(\alpha_r\) in Bezug auf die Basis \(T\) und folglich zugleich die \(r^{\text{te}}\) Coordinate von \(\omega_s'\) in Bezug auf die Basis \(U'\); hieraus ergiebt sich, dass gleichzeitig mit den \(n\) Gleichungen (5) auch die \(n\) Gleichungen
\[\omega_s' = a_{1,s} \alpha_1' + a_{2,s} \alpha_2' + \cdots + a_{n,s} \alpha_n' \tag{36}\]
gelten.~---

Zum Schlusse der in den \Go{de-V94-s160}{§§. 160} bis 167 enthaltenen Darstellung algebraischer Grundlagen bemerken wir, dass in dem weiteren Verlaufe des vorliegenden Werkes der Körper, auf welchen sich die Begriffe der reducibelen und irreducibelen Systeme, der algebraischen Zahlen, der endlichen Körper u. s. w\Sic{d122} beziehen, ausschliesslich \emph{der Körper \(R\) der rationalen Zahlen} sein wird. Ein System von \(m\) Zahlen \(\omega_1\), \(\omega_2 \ldots \omega_m\) heisst daher \emph{reducibel}, wenn es \(m\) rationale Zahlen \(a_1\), \(a_2 \ldots a_m\) giebt, die der Bedingung \(a_1 \omega_1 + a_2 \omega_2 + \cdots + a_m \omega_m = 0\) genügen und nicht alle verschwinden; im entgegengesetzten Falle heisst das System schlechthin \emph{irreducibel}. Eine Zahl \(\theta\) heisst \emph{algebraisch}\Fn{Aus dem Satze X in \Go{de-V94-s164}{§. 164} und dessen unmittelbaren Folgerungen geht hervor, dass der Inbegriff \(\mathfrak{A}\) aller dieser algebraischen Zahlen ein (nicht endlicher) Körper, und dass jede in Bezug auf \(\mathfrak{A}\) algebraische Zahl nothwendig in \(\mathfrak{A}\) selbst enthalten ist. Dass aber mit \(\mathfrak{A}\) das Reich aller Zahlen noch nicht erschöpft ist, dass es also noch andere, sogenannte \emph{transcendente} Zahlen giebt, ist meines Wissens zuerst von \Name{Liouville} bewiesen (\emph{Sur des classes très-étendues de quantités dont la valeur n'est ni algébrique, ni même réductible à des irrationnelles algébriques.} Journal de Math. t. XVI, 1851). Einen anderen Beweis findet man in der Abhandlung von \emph{G. Cantor: Ueber eine Eigenschaft des Inbegriffes aller reellen algebraischen Zahlen} (Crelle's Journal, Bd. 77, 1874). Dann hat \Name{Ch. Hermite} (in der Abhandlung \emph{Sur la fonction exponentielle}, 1874) zuerst den strengen Beweis geliefert, dass die Basis \(e\) des natürlichen Logarithmensystems eine transcendente Zahl ist, und durch die hieran sich anschliessenden Untersuchungen von \Name{Lindemann} (\emph{Ueber die Zahl \(\pi\)}; Math. Annalen, Bd. 20) und \Name{Weierstrass} (Sitzungsberichte der Berliner Ak. 1885) ist endlich der allgemeinere Satz bewiesen, dass, wenn \(\alpha\) irgend welche verschiedene Zahlen in \(\mathfrak{A}\) durchläuft, die entsprechenden Potenzen \(e^\alpha\) immer ein nach \(\mathfrak{A}\) irreducibeles System bilden, woraus als specieller Fall die Transcendenz der Ludolph'schen Zahl \(\pi\), also auch die vorher noch nicht erwiesene Unmöglichkeit der Quadratur des Cirkels hervorgeht. Vergl. auch \emph{Hurwitz: Ueber arithmetische Eigenschaften gewisser transcendenter Functionen} (Math. Annalen, Bdde. 22 und 32), ferner die neuesten, sehr einfachen Beweise für die Transcendenz der Zahlen \(e\) und \(\pi\) von \Name{Hilbert} und \Name{Hurwitz} (Nachr. v. d. Göttinger Ges. d. W., 1893).} und vom Grade \(n\), wenn die \(n\) Potenzen \(1\), \(\theta\), \(\theta^2 \ldots \theta^{n-1}\) ein \NFolio{V94}{493}irreducibeles System bilden, das durch Hinzufügung von \(\theta^n\) reducibel wird. Aus jeder solchen Zahl \(\theta\) entspringt ein \emph{endlicher Körper \(R(\theta)\)}, und umgekehrt ist jeder endliche Körper \(n^{\text{ten}}\) Grades von dieser Form; er besitzt, weil es nur eine einzige Permutation von \(R\) giebt, \(n\) und nur \(n\) verschiedene Permutationen, von denen eine die identische Permutation ist.

\Head{\SecMark{V94-s168}{§ 168}§. 168.}
Wir wenden uns jetzt zu einer anderen allgemeinen Untersuchung, welche eine wichtige Grundlage unserer Zahlentheorie bildet und auch auf andere Theile der Mathematik sich mit Nutzen anwenden lässt. Sie beruht auf dem folgenden einfachen Begriffe:

Ein System \(\mathfrak{a}\) von beliebigen reellen oder complexen Zahlen soll ein \emph{Modul} heissen, wenn dieselben sich durch Subtraction reproduciren, d. h. wenn die Differenzen von je zwei solchen Zahlen demselben System \(\mathfrak{a}\) angehören.

Zufolge dieser Erklärung ist jeder Zahlenkörper (\Go{de-V94-s160}{§. 160}) gewiss auch ein Modul; aber wir wollen von vornherein bemerken, dass in der folgenden allgemeinen Theorie auf diesen Umstand nicht das geringste Gewicht zu legen ist, weil diejenigen besonderen Moduln, welche wir später (\Go{de-V94-s172}{§. 172}) ausschliesslich zu betrachten haben, niemals zugleich Körper sind.

In jedem Modul \(\mathfrak{a}\) ist die Zahl \emph{Null} enthalten; denn wenn \(\alpha\) irgend eine Zahl in \(\mathfrak{a}\) bedeutet, so muss auch die Differenz \(\alpha - \alpha\) in \(\mathfrak{a}\) enthalten sein. Zugleich leuchtet ein, dass die Zahl Null für sich allein schon einen Modul, den Modul \(0\), bildet.

Hieraus folgt weiter, dass mit \(\alpha\) auch stets die entgegengesetzte Zahl \(-\alpha = 0 - \alpha\) in \(\mathfrak{a}\) enthalten ist. Sind ferner \(\alpha_1\), \(\alpha_2\) und folglich auch \(-\alpha_2\) Zahlen in \(\mathfrak{a}\), so gilt dasselbe von der Differenz \(\alpha_1 - (-\alpha_2)\), d. h. von der \emph{Summe} \(\alpha_1 + \alpha_2\), und ebenso \NFolio{V94}{494}von jeder aus mehreren Zahlen des Moduls \(\mathfrak{a}\) gebildeten Summe. Die Zahlen eines Moduls reproduciren sich daher nicht bloss durch Subtraction, sondern auch durch Addition\Fn{In \Go{de-V71-s161}{§. 161} der \emph{zweiten} Auflage dieses Werkes (1871), wo der Begriff des Moduls zuerst in die Zahlentheorie eingeführt ist, und ebenso in §. 165 der \emph{dritten} Auflage (1879) war diese Eigenschaft in die Erklärung selbst aufgenommen.}, und folglich besteht jeder von \(0\) verschiedene Modul immer aus unendlich vielen verschiedenen Zahlen; denn wenn \(\alpha\) in \(\mathfrak{a}\) enthalten ist, so müssen auch alle Zahlen von der Form \(x\alpha\) in \(\mathfrak{a}\) enthalten sein, wo \(x\) alle ganzen rationalen Zahlen durchläuft.

Hieran schliesst sich die Bemerkung, dass jedes endliche oder unendliche System \(T\) von Zahlen \(\alpha\), falls es nicht selbst schon ein Modul ist, durch Hinzufügung der Zahlen \(-\alpha\) und aller Summen von mehreren Zahlen \(\pm\alpha\) offenbar zu einem Modul \(\mathfrak{a}\) ergänzt wird; diesen, durch das System \(T\) vollständig bestimmten Modul \(\mathfrak{a}\) kann man zweckmässig durch das Symbol \([T]\) bezeichnen, und wir wollen \emph{\(T\) eine Basis} des Moduls \(\mathfrak{a}\) nennen. Zugleich leuchtet ein, dass jeder Modul \(\mathfrak{d}\), welcher alle Zahlen \(\alpha\) des Systems \(T\) enthält, auch alle Zahlen des Moduls \([T]\) enthalten muss.

Ist \(T\) ein \emph{endliches} System, welches aus den \(n\) Zahlen \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) besteht, so bezeichnen wir den zugehörigen Modul \(\mathfrak{a}\) durch das Symbol
\[[\alpha_1, \alpha_2 \ldots \alpha_n];\]
derselbe besteht offenbar aus allen Zahlen von der Form
\[x_1 \alpha_1 + x_2 \alpha_2 + \cdots + x_n \alpha_n,\]
wo \(x_1\), \(x_2 \ldots x_n\) willkürliche ganze rationale Zahlen bedeuten. Jeden solchen Modul \(\mathfrak{a}\) wollen wir einen \emph{endlichen Modul} nennen; die \(n\) Zahlen \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) heissen die \emph{Elemente} oder \emph{Glieder} seiner Basis, und \(\mathfrak{a}\) selbst heisst danach ein \emph{\(n\)-gliedriger} Modul. Offenbar ist es stets erlaubt, diese Basis in der Weise abzuändern, dass man zu ihren Gliedern noch irgend welche in dem Modul \(\mathfrak{a}\) enthaltene Zahlen als neue Glieder hinzufügt; derselbe Modul \(\mathfrak{a}\) ist daher auch ein \((n+1)\)-gliedriger Modul\Fn{Erst später (\Go{de-V94-s172}{§. 172}) kann es zweckmässig erscheinen, diese Ausdrucksweise abzuändern.}. Der eingliedrige Modul \([1]\), \emph{den wir immer durch \(\mathfrak{z}\) bezeichnen wollen}, ist nichts \NFolio{V94}{495}Anderes als das System aller ganzen rationalen Zahlen; ebenso ist \([2]\) oder auch \([2, 6, 10]\) das System aller geraden Zahlen, und der zweigliedrige Modul \([1, i]\) ist das System aller ganzen complexen Zahlen von \Name{Gauss} (\Go{de-V94-s159}{§. 159}).

\Head{\SecMark{V94-s169}{§ 169}§. 169.}
Sehr häufig wird, wie z. B. in der vorstehenden Betrachtung der Fall auftreten, dass alle Zahlen eines Moduls \(\mathfrak{m}\) auch in einem Modul \(\mathfrak{d}\) enthalten sind; dann heisst \(\mathfrak{m}\) \emph{theilbar durch} \(\mathfrak{d}\), oder wir sagen, \(\mathfrak{m}\) sei ein \emph{Vielfaches} oder \emph{Multiplum} von \(\mathfrak{d}\), \(\mathfrak{d}\) sei ein \emph{Theiler} oder \emph{Divisor} von \(\mathfrak{m}\), oder \(\mathfrak{d}\) \emph{gehe in \(\mathfrak{m}\) auf}, und wir bezeichnen dies symbolisch\Fn{Diese und die später folgenden Zeichen \(\mathfrak{a} + \mathfrak{b}\), \(\mathfrak{a} - \mathfrak{b}\) u. s. w. habe ich schon benutzt in der Festschrift: \emph{Ueber die Anzahl der Ideal-Classen in den verschiedenen Ordnungen eines endlichen Körpers} (Braunschweig 1877).} auf doppelte Weise durch
\[\mathfrak{m} > \mathfrak{d} \text{ oder } \mathfrak{d} < \mathfrak{m}.\]
Diese Ausdrucks- und Bezeichnungsweise mag auf den ersten Blick Anstoss erregen, weil das Vielfache \(\mathfrak{m}\) in Wahrheit einen \emph{Theil} des Theilers \(\mathfrak{d}\) bildet, doch wird dieselbe sich in der Folge hinreichend rechtfertigen durch die Analogie mit der Theilbarkeit der Zahlen\Fn{Selbst der Umstand, dass bei den \emph{Körpern}, die doch auch Moduln sind, die entgegengesetzte Ausdrucksweise gebraucht ist, kann hier nicht ins Gewicht fallen, weil bei einiger Aufmerksamkeit eine Verwechselung nicht möglich ist.}; so ist z. B. \([4]\) ein Vielfaches von \([2]\), weil alle durch \(4\) theilbaren ganzen rationalen Zahlen auch gerade Zahlen sind. Allgemein bemerken wir, dass der Modul \(0\) ein gemeinschaftliches Vielfaches, und das System aller Zahlen ein gemeinsamer Theiler aller Moduln ist. Der im vorigen Paragraphen betrachtete Modul \([T]\) ist theilbar durch jeden Modul, welcher alle Zahlen der Basis \(T\) enthält. Ist jeder der Moduln \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\mathfrak{a}_3 \ldots\) durch den zunächst folgenden theilbar, so ist jeder auch ein Multiplum von allen folgenden. Jeder Modul ist durch sich selbst theilbar, und wenn jeder der beiden Moduln \(\mathfrak{m}\), \(\mathfrak{d}\) durch den anderen theilbar, also \(\mathfrak{m} > \mathfrak{d}\) und \(\mathfrak{d} > \mathfrak{m}\) ist, so folgt \(\mathfrak{m} = \mathfrak{d}\), d. h. \(\mathfrak{m}\) und \(\mathfrak{d}\) sind nur verschiedene Zeichen für einen und denselben Modul. Wenn dagegen \(\mathfrak{m}\) theilbar durch \(\mathfrak{d}\), aber \NFolio{V94}{496}verschieden von \(\mathfrak{d}\) ist, so soll \(\mathfrak{d}\) ein \emph{echter} Theiler von \(\mathfrak{m}\), und \(\mathfrak{m}\) ein \emph{echtes} Vielfaches von \(\mathfrak{d}\) heissen; es giebt dann in \(\mathfrak{d}\) mindestens eine und folglich, wie leicht zu sehen, auch unendlich viele Zahlen, die nicht in \(\mathfrak{m}\) enthalten sind.

Sind nun \(\mathfrak{a}\), \(\mathfrak{b}\) irgend zwei Moduln, und bedeutet \(\alpha\) jede Zahl in \(\mathfrak{a}\), ebenso \(\beta\) jede Zahl in \(\mathfrak{b}\), so bezeichnen wir mit
\[\mathfrak{a} + \mathfrak{b}\]
das System aller in der Form \(\alpha + \beta\) darstellbaren Zahlen; dasselbe ist ebenfalls ein Modul, weil die Differenz von je zwei solchen Zahlen \(\alpha_1 + \beta_1\), \(\alpha_2 + \beta_2\), nämlich \((\alpha_1 - \alpha_2) + (\beta_1 - \beta_2)\) wieder in \(\mathfrak{a} + \mathfrak{b}\) enthalten ist. Dieser Modul, den wir kurz die \emph{Summe} der beiden Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) nennen, ist offenbar ein gemeinsamer Theiler von \(\mathfrak{a}\), \(\mathfrak{b}\), weil er alle Zahlen \(\alpha + 0\) des Moduls \(\mathfrak{a}\) und alle Zahlen \(0 + \beta\) des Moduls \(\mathfrak{b}\) enthält. Ist ferner der Modul \(\mathfrak{d}\) irgend ein gemeinsamer Theiler von \(\mathfrak{a}\), \(\mathfrak{b}\), also \(\mathfrak{d} < \mathfrak{a}\) und \(\mathfrak{d} < \mathfrak{b}\), so sind alle Zahlen \(\alpha\), \(\beta\), also auch alle Summen \(\alpha + \beta\) in \(\mathfrak{d}\) enthalten, mithin ist \(\mathfrak{d} < \mathfrak{a} + \mathfrak{b}\). Aus diesem Grunde nennen wir der Analogie wegen die Summe \(\mathfrak{a} + \mathfrak{b}\) auch den \emph{grössten} gemeinsamen Theiler von \(\mathfrak{a}\), \(\mathfrak{b}\), obgleich er unter allen Moduln \(\mathfrak{d}\) den kleinsten Zahleninhalt besitzt.

Aus dieser Erklärung folgen unmittelbar die für beliebige Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c} \ldots\) geltenden Sätze:
\[\mathfrak{a} + \mathfrak{a} = \mathfrak{a} \tag{1}\]
\[\mathfrak{a} + \mathfrak{b} = \mathfrak{b} + \mathfrak{a} \tag{2}\]
\[(\mathfrak{a} + \mathfrak{b}) + \mathfrak{c} = \mathfrak{a} + (\mathfrak{b} + \mathfrak{c}), \tag{3}\]
und wendet man auf (2) und (3) die in §. 2 vorgetragene Schlussweise an, so ergiebt sich die Bedeutung der in beliebiger Ordnung gebildeten Summe
\[\sum \mathfrak{a} = \mathfrak{a}_1 + \mathfrak{a}_2 + \cdots + \mathfrak{a}_n \tag{4}\]
von beliebigen Moduln \(\mathfrak{a}\), deren Anzahl \emph{endlich} ist; diese Summe ist der grösste gemeinsame Theiler aller \(n\) Moduln \(\mathfrak{a}\), d. h. sie geht in jedem Modul \(\mathfrak{a}\) auf und ist zugleich theilbar durch jeden gemeinsamen Theiler aller \(\mathfrak{a}\). Offenbar ist z. B.
\[[\alpha_1, \alpha_2 \ldots \alpha_n] = [\alpha_1] + [\alpha_2] + \cdots + [\alpha_n], \tag{5}\]
und die Summe von mehreren endlichen Moduln ist wieder ein endlicher Modul. Ausserdem leuchtet ein, dass die \emph{Theilbarkeit} eines Moduls \(\mathfrak{m}\) durch einen Modul \(\mathfrak{d}\) vollständig durch
\[\mathfrak{m} + \mathfrak{d} = \mathfrak{d} \tag{6}\] \NFolio{V94}{497}ausgedrückt wird, und dass aus \(\mathfrak{a} > \mathfrak{a}'\) und \(\mathfrak{b} > \mathfrak{b}'\) auch \(\mathfrak{a} + \mathfrak{b} > \mathfrak{a}' + \mathfrak{b}'\) folgt.

Der Begriff der Summe \(\sum \mathfrak{a}\) oder des grössten gemeinsamen Theilers von beliebigen Moduln \(\mathfrak{a}\) lässt sich aber von vornherein auch so erklären, dass er einen vollständig bestimmten Sinn und zwar die oben ausgesprochene Bedeutung behält, mag die Anzahl der Moduln \(\mathfrak{a}\) endlich oder \emph{unendlich gross} sein, welcher letztere Fall auch bei unseren Untersuchungen gelegentlich auftreten wird. Hierzu führt am kürzesten die im vorigen Paragraphen betrachtete Bildung des Moduls \([T]\) aus einem gegebenen System \(T\); in der That, nimmt man in \(T\) jede und nur jede solche Zahl \(\alpha\) auf, welche in wenigstens einem der Moduln \(\mathfrak{a}\) enthalten ist\Fn{Nach der Ausdrucksweise der in \Go{de-V94-s161}{§. 161} mehrmals citirten Schrift (§. 1) ist \(T\) das aus den Systemen \(\mathfrak{a}\) \emph{zusammengesetzte} System.}, so besteht der zugehörige Modul \([T]\) aus diesen Zahlen \(\alpha\) und allen Summen von mehreren Zahlen \(\alpha\), und es leuchtet ein, dass dieser Modul \([T]\), den wir nun auch durch \(\sum \mathfrak{a}\) bezeichnen, im obigen Sinne auch der grösste gemeinsame Theiler aller Moduln \(\mathfrak{a}\) ist.

Ein besonderer Fall, welcher uns später (\Go{de-V94-s172}{§§. 172}, 173) wirklich begegnen wird, ist der, wo die Moduln \(\mathfrak{a}\) eine einfach unendliche Reihe \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\mathfrak{a}_3 \ldots\) von der Art bilden, dass jeder Modul \(\mathfrak{a}_n\) durch den nächstfolgenden \(\mathfrak{a}_{n+1}\) und also durch alle folgenden theilbar ist. Dann ist offenbar ihr grösster gemeinsamer Theiler \([T] = T\); bedeuten nämlich \(\varrho\), \(\sigma\) irgend zwei Zahlen in \(T\), so gehört \(\varrho\) einem Modul \(\mathfrak{a}_r\), ebenso \(\sigma\) einem Modul \(\mathfrak{a}_s\) an; ist nun \(r \leqq s\), so sind beide Zahlen \(\varrho\), \(\sigma\) in \(\mathfrak{a}_s\) enthalten, und da \(\mathfrak{a}_s\) ein Modul ist, so ist die Differenz \(\varrho - \sigma\) in \(\mathfrak{a}_s\) und folglich auch in \(T\) enthalten, mithin ist \(T\) ein Modul und folglich \(= [T]\), wie behauptet war. Offenbar kann der grösste gemeinsame Theiler \([T]\) oder \(\sum \mathfrak{a}\) in diesem Falle zweckmässig mit \(\mathfrak{a}_\infty\) bezeichnet werden.

Ist z. B. \(\mathfrak{a}_n = [2^{-n}]\), so besteht \(\mathfrak{a}_n\) aus allen ganzen und denjenigen gebrochenen rationalen Zahlen, welche, auf die kleinste Benennung gebracht, zum Nenner eine Potenz von \(2\) haben, deren Exponent \(\leqq n\) ist; offenbar ist \(\mathfrak{a}_{n+1}\) ein echter Theiler von \(\mathfrak{a}_n\); der grösste gemeinsame Theiler \(\mathfrak{a}_\infty\) aller dieser Moduln \(\mathfrak{a}_n\) ist das System aller derjenigen rationalen Zahlen, deren Nenner irgend eine Potenz von \(2\) ist; alle Moduln \(\mathfrak{a}_n\) sind endliche, eingliedrige Moduln, aber \(\mathfrak{a}_\infty\) ist kein endlicher Modul.~---

\NFolio{V94}{498}Auf der Erklärung der Theilbarkeit der Moduln, aus welcher der Begriff des grössten gemeinsamen Theilers von beliebigen Moduln \(\mathfrak{a}\) hervorgegangen ist, beruht ebenso der Begriff ihres \emph{kleinsten gemeinsamen Vielfachen}; wir verstehen darunter das System \(\mathfrak{m}\) aller derjenigen Zahlen \(\mu\), welche (wie z. B. die Zahl \(0\)) allen Moduln \(\mathfrak{a}\) gemeinsam angehören, deren jede also in jedem dieser Moduln \(\mathfrak{a}\) enthalten ist\Fn{Nach der Ausdrucksweise der eben wieder citirten Schrift (§. 1) ist \(\mathfrak{m}\) die \emph{Gemeinheit} der Systeme \(\mathfrak{a}\).}. Da, wenn \(\mu_1\), \(\mu_2\) zwei solche Zahlen in \(\mathfrak{m}\) sind, auch ihre Differenz \(\mu_1 - \mu_2\) in jedem der Moduln \(\mathfrak{a}\) und folglich auch in \(\mathfrak{m}\) enthalten ist, so ist \(\mathfrak{m}\) ein Modul und zwar ein gemeinsames Vielfaches dieser Moduln \(\mathfrak{a}\). Da ferner jedes gemeinsame Vielfache \(\mathfrak{m}'\) der Moduln \(\mathfrak{a}\) nur aus solchen Zahlen besteht, welche in jedem dieser Moduln \(\mathfrak{a}\) und folglich in \(\mathfrak{m}\) enthalten sind, so ist \(\mathfrak{m}' > \mathfrak{m}\); aus diesem Grunde haben wir der Analogie wegen \(\mathfrak{m}\) das \emph{kleinste} gemeinsame Vielfache der Moduln \(\mathfrak{a}\) genannt, obgleich \(\mathfrak{m}\) unter allen Moduln \(\mathfrak{m}'\) den grössten Zahleninhalt besitzt.

Bezeichnet man das kleinste gemeinsame Vielfache zweier Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) durch das Symbol
\[\mathfrak{a} - \mathfrak{b},\]
so ergeben sich folgende Sätze, deren Beweise wir wieder übergehen dürfen:
\[\mathfrak{a} - \mathfrak{a} = \mathfrak{a} \tag{1'}\]
\[\mathfrak{a} - \mathfrak{b} = \mathfrak{b} - \mathfrak{a} \tag{2'}\]
\[(\mathfrak{a} - \mathfrak{b}) - \mathfrak{c} = \mathfrak{a} - (\mathfrak{b} - \mathfrak{c}). \tag{3'}\]
Zugleich leuchtet ein, dass die \emph{Theilbarkeit} eines Moduls \(\mathfrak{m}\) durch einen Modul \(\mathfrak{d}\) vollständig durch
\[\mathfrak{m} - \mathfrak{d} = \mathfrak{m} \tag{6'}\]
ausgedrückt wird, und dass aus \(\mathfrak{a} > \mathfrak{a}'\) und \(\mathfrak{b} > \mathfrak{b}'\) auch \(\mathfrak{a} - \mathfrak{b} > \mathfrak{a}' - \mathfrak{b}'\) folgt.~---

Zwischen den Begriffen des grössten gemeinsamen Theilers und des kleinsten gemeinsamen Vielfachen beliebiger Moduln besteht ein eigenthümlicher Dualismus, dessen \emph{letzter} Grund schwer zu erkennen sein mag. Wir führen hier nur folgenden besonders charakteristischen Satz an:

\emph{Ist \(\mathfrak{m}\) theilbar durch \(\mathfrak{d}\), und \(\mathfrak{a}\) ein beliebiger Modul, so ist}\Fn{Dass umgekehrt, wenn drei Moduln \(\mathfrak{m}\), \(\mathfrak{d}\), \(\mathfrak{a}\) die Gleichung (7) erfüllen, \(\mathfrak{m}\) durch \(\mathfrak{d}\) theilbar ist, leuchtet unmittelbar ein.}
\[\mathfrak{m} + (\mathfrak{a} - \mathfrak{d}) = (\mathfrak{m} + \mathfrak{a}) - \mathfrak{d}. \tag{7}\]

\NFolio{V94}{499}Um dies zu beweisen, bezeichnen wir den Modul linker Hand mit \(\mathfrak{p}\), den rechter Hand mit \(\mathfrak{q}\), und wir haben zu zeigen, dass sie gegenseitig durch einander theilbar sind. Die Theilbarkeit von \(\mathfrak{p}\) \emph{durch} \(\mathfrak{q}\) ergiebt sich ohne Mühe aus den früheren Sätzen, weil jeder der beiden Moduln \(\mathfrak{m}\) und \(\mathfrak{a} - \mathfrak{d}\) theilbar durch jeden der beiden Moduln \(\mathfrak{m} + \mathfrak{a}\) und \(\mathfrak{d}\), und folglich der grösste gemeinsame Divisor \(\mathfrak{p}\) der beiden ersteren auch theilbar durch das kleinste gemeinsame Vielfache \(\mathfrak{q}\) der beiden letzteren ist. Um aber die Theilbarkeit von \(\mathfrak{q}\) \emph{durch} \(\mathfrak{p}\) darzuthun, genügen die früheren Sätze durchaus nicht, sondern es ist erforderlich, noch einmal auf den Begriff des Moduls zurückzugehen und die in \(\mathfrak{q}\) enthaltenen Zahlen zu betrachten; da jede solche Zahl gleichzeitig in \(\mathfrak{m} + \mathfrak{a}\) und \(\mathfrak{d}\) enthalten ist, so ist sie von der Form \(\mu + \alpha = \delta\), wo \(\mu\), \(\alpha\), \(\delta\) resp. in \(\mathfrak{m}\), \(\mathfrak{a}\), \(\mathfrak{d}\) enthalten sind; da nun \(\mathfrak{m} > \mathfrak{d}\), also \(\mu\) auch in \(\mathfrak{d}\) enthalten ist, so gilt dasselbe von der Zahl \(\alpha = \delta - \mu\), welche folglich auch in \(\mathfrak{a} - \mathfrak{d}\) enthalten ist, und hieraus folgt, dass die Zahl \(\mu + \alpha\) wirklich in \(\mathfrak{p}\) enthalten ist, was zu beweisen war.

Bedeuten nun \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) willkürliche Moduln, und setzt man in dem eben bewiesenen Satze einmal \(\mathfrak{m} = \mathfrak{b}\), \(\mathfrak{d} = \mathfrak{b} + \mathfrak{c}\), hierauf \(\mathfrak{m} = \mathfrak{b} - \mathfrak{c}\), \(\mathfrak{d} = \mathfrak{b}\), so ist die Bedingung \(\mathfrak{m} > \mathfrak{d}\) erfüllt, und man erhält die beiden Sätze
\[(\mathfrak{a} + \mathfrak{b}) - (\mathfrak{b} + \mathfrak{c}) = \mathfrak{b} + (\mathfrak{a} - (\mathfrak{b} + \mathfrak{c})) \tag{8}\]
\[(\mathfrak{a} - \mathfrak{b}) + (\mathfrak{b} - \mathfrak{c}) = \mathfrak{b} - (\mathfrak{a} + (\mathfrak{b} - \mathfrak{c})), \tag{8'}\]
in welchen sich der erwähnte Dualismus recht auffällig ausspricht\Fn{Leitet man aus drei beliebigen Moduln neue Moduln ab, indem man immer wieder die gemeinsamen grössten Theiler und kleinsten Vielfachen bildet, so gelangt man zu einer endlichen \emph{Modulgruppe}, welche im Allgemeinen aus 28 verschiedenen Moduln besteht. Die merkwürdigen Gesetze jeder Gruppe, welche mit je zwei Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) zugleich die Moduln \(\mathfrak{a} \pm \mathfrak{b}\) enthält, sollen an einem anderen Orte besprochen werden; hier mag nur der folgende, oft anzuwendende Satz erwähnt werden: sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei beliebige Moduln, so findet zwischen der Gruppe aller Moduln \(\mathfrak{a}'\), welche Theiler von \(\mathfrak{a}\), und zugleich Vielfache von \(\mathfrak{a} + \mathfrak{b}\) sind, und der Gruppe aller Moduln \(\mathfrak{b}_1\), welche Vielfache von \(\mathfrak{b}\) und zugleich Theiler von \(\mathfrak{a} - \mathfrak{b}\) sind, eine gegenseitige eindeutige Correspondenz statt, welche durch jede der beiden, wechselseitig aus einander folgenden Beziehungen \(\mathfrak{b}_1 = \mathfrak{b} - \mathfrak{a}'\), \(\mathfrak{a}' = \mathfrak{a} + \mathfrak{b}_1\) ausgedrückt wird.}. Aus jedem dieser beiden Sätze folgt rückwärts der Satz (7), aus dem ersten, wenn man \(\mathfrak{b} = \mathfrak{m}\), \(\mathfrak{c} = \mathfrak{d}\), aus dem zweiten, wenn man \(\mathfrak{b} = \mathfrak{d}\), \(\mathfrak{c} = \mathfrak{m}\) setzt und wieder \(\mathfrak{m} > \mathfrak{d}\) voraussetzt. Der Satz (7) entspricht dualistisch sich selbst.

\NFolio{V94}{500}\Head{\SecMark{V94-s170}{§ 170}§. 170.}
Während die eben betrachteten Modulbildungen auf dem Begriffe der \emph{Theilbarkeit} beruhten, gehen wir jetzt zu der hiervon durchaus unabhängigen \emph{Multiplication} der Moduln über. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei beliebige Moduln, und bedeutet \(\alpha\) jede Zahl in \(\mathfrak{a}\), ebenso \(\beta\) jede Zahl in \(\mathfrak{b}\), so verstehen wir unter dem \emph{Producte \(\mathfrak{a}\mathfrak{b}\) der Factoren} \(\mathfrak{a}\), \(\mathfrak{b}\) den Inbegriff aller Zahlen \(\mu\), welche als ein Product \(\alpha\beta\) oder als Summe von mehreren solchen Producten \(\alpha\beta\) darstellbar sind. Da auch jede Zahl \(-\alpha\) in \(\mathfrak{a}\) enthalten ist, so leuchtet ein, dass jede Differenz von zwei Zahlen \(\mu\) ebenfalls eine solche Zahl \(\mu\), dass also das Product \(\mathfrak{a}\mathfrak{b}\) wieder ein \emph{Modul} ist; aber man darf, wie kaum bemerkt zu werden braucht, das Product \(\mathfrak{a}\mathfrak{b}\) nicht mit einem \emph{Vielfachen} von \(\mathfrak{a}\), \(\mathfrak{b}\) verwechseln.

Aus dieser Erklärung ergiebt sich ohne Weiteres, dass
\[\mathfrak{a}\mathfrak{b} = \mathfrak{b}\mathfrak{a} \tag{1}\]
\[(\mathfrak{a}\mathfrak{b})\mathfrak{c} = \mathfrak{a}(\mathfrak{b}\mathfrak{c}) \tag{2}\]
ist; wir bezeichnen dieses letztere Product kurz mit \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\), und aus der schon oft angewendeten Schlussweise (§. 2) geht hervor, dass das mit \(\mathfrak{a}_1 \mathfrak{a}_2 \ldots \mathfrak{a}_m\) zu bezeichnende Product aus \(m\) beliebigen Moduln \(\mathfrak{a}_1\), \(\mathfrak{a}_2 \ldots \mathfrak{a}_m\) eine vollständig bestimmte, von der Anordnung der auf einander folgenden Multiplicationen gänzlich unabhängige Bedeutung hat. Man könnte dieses Product auch unmittelbar als den Modul \([T]\) erklären (\Go{de-V94-s168}{§. 168}), dessen Basis \(T\) aus allen Producten \(\alpha_1 \alpha_2 \ldots \alpha_m\) besteht, wo \(\alpha_1\), \(\alpha_2 \ldots \alpha_m\) resp. beliebige Zahlen der Moduln \(\mathfrak{a}_1\), \(\mathfrak{a}_2 \ldots \mathfrak{a}_m\) bedeuten. Sind alle diese \(m\) Moduln mit einander identisch \(= \mathfrak{a}\), so bezeichnen wir ihr Product mit \(\mathfrak{a}^m\), und nennen es die \(m^{\text{te}}\) \emph{Potenz} von \(\mathfrak{a}\); \(m\) heisst der \emph{Exponent} derselben, und wir dehnen diese Erklärung auch auf den Fall \(m = 1\) aus, indem wir \(\mathfrak{a}^1 = \mathfrak{a}\) setzen; dann gelten allgemein die Sätze
\[\mathfrak{a}^r \mathfrak{a}^s = \mathfrak{a}^{r+s}, \quad (\mathfrak{a}^r)^s = \mathfrak{a}^{rs}, \quad (\mathfrak{a}\mathfrak{b})^r = \mathfrak{a}^r \mathfrak{b}^r. \tag{3}\]

Wir bemerken zunächst, dass ein Product aus zwei oder mehreren Moduln dann und nur dann \(= 0\) ist, wenn unter den Factoren sich auch der Modul Null befindet. Sodann leuchtet ein, dass, wenn \(\mathfrak{z}\) wieder das System \([1]\) aller ganzen rationalen Zahlen bedeutet, immer
\[\mathfrak{a}\mathfrak{z} = \mathfrak{a} \tag{4}\] \NFolio{V94}{501}ist; und zwar ist \(\mathfrak{z}\) auch der einzige Modul \(\mathfrak{b}\), welcher als Factor \emph{jeden} Modul \(\mathfrak{a}\) ungeändert lässt, weil \(\mathfrak{b}\mathfrak{z} = \mathfrak{b} = \mathfrak{z}\) sein muss.

Sehr häufig wird der Fall auftreten, wo der eine Factor \(\mathfrak{b}\) eines Productes \(\mathfrak{a}\mathfrak{b}\) ein eingliedriger Modul \([\eta]\) ist; dann setzen wir zur Abkürzung das Product
\[\mathfrak{a}[\eta] = \mathfrak{a}\eta = \eta\mathfrak{a}; \tag{5}\]
dasselbe besteht offenbar aus allen Producten \(\alpha\eta\), wo \(\alpha\) alle Zahlen in \(\mathfrak{a}\) durchläuft, und insbesondere ist stets
\[[\eta] = \mathfrak{z}\eta. \tag{6}\]
Ferner ergiebt sich, dass das Product \((\mathfrak{a}\eta)\eta_1 = (\mathfrak{a}\eta_1)\eta = \mathfrak{a}(\eta\eta_1)\) ist und deshalb kurz durch \(\mathfrak{a}\eta\eta_1\) bezeichnet werden darf.

Sodann leuchtet ein, dass ein Product aus zwei oder mehreren \emph{endlichen} Moduln (\Go{de-V94-s168}{§. 168}) wieder ein \emph{endlicher} Modul ist; bilden z. B. die \(m\) Zahlen \(\alpha_r\) eine Basis von \(\mathfrak{a}\), und die \(n\) Zahlen \(\beta_s\) eine Basis von \(\mathfrak{b}\), so bilden die \(mn\) Producte \(\alpha_r \beta_s\) eine Basis des Productes \(\mathfrak{a}\mathfrak{b}\). Insbesondere ist
\[\eta[\alpha_1, \alpha_2 \ldots \alpha_m] = [\eta\alpha_1, \eta\alpha_2 \ldots \eta\alpha_m]. \tag{7}\]

Nach diesen, allein auf die Multiplication der Moduln bezüglichen Bemerkungen lassen wir zunächst einige Sätze folgen, in welchen es sich um eine Verbindung mit dem Begriffe der \emph{Theilbarkeit} handelt:

I. \emph{Ist \(\mathfrak{a} > \mathfrak{a}'\), so ist auch \(\mathfrak{a}\mathfrak{b} > \mathfrak{a}'\mathfrak{b}\), und wenn ausserdem \(\mathfrak{b} > \mathfrak{b}'\) ist, so ist \(\mathfrak{a}\mathfrak{b} > \mathfrak{a}'\mathfrak{b}'\).}

Denn weil jede Zahl \(\alpha\) des Moduls \(\mathfrak{a}\) auch in \(\mathfrak{a}'\), und jede Zahl \(\beta\) des Moduls \(\mathfrak{b}\) auch in \(\mathfrak{b}'\) enthalten ist, so ist jedes Product \(\alpha\beta\) und folglich auch jede Summe solcher Producte \(\alpha\beta\) zugleich in \(\mathfrak{a}'\mathfrak{b}'\) enthalten, was zu beweisen war.

Mit Rücksicht auf (4), oder auch unmittelbar aus den Begriffen selbst, ergiebt sich der besondere Satz:

II. \emph{Ist die Zahl \(1\) in dem Modul \(\mathfrak{o}\) enthalten, also \(\mathfrak{z} > \mathfrak{o}\), so ist allgemein \(\mathfrak{a} > \mathfrak{a}\mathfrak{o}\).}

Wir wollen noch bemerken, dass umgekehrt aus der Theilbarkeit von \(\mathfrak{a}\mathfrak{b}\) durch \(\mathfrak{a}'\mathfrak{b}\) \emph{nicht} allgemein die Theilbarkeit von \(\mathfrak{a}\) durch \(\mathfrak{a}'\) folgt\Fn{Nimmt man z. B. \(\mathfrak{a} = [1]\), \(\mathfrak{a}' = [i]\), \(\mathfrak{b} = [1, i]\), wo \(i^2 = -1\), so ist \(\mathfrak{a}\mathfrak{b} = \mathfrak{a}'\mathfrak{b} = \mathfrak{b}\), aber keiner der beiden Moduln \(\mathfrak{a}\), \(\mathfrak{a}'\) ist durch den anderen theilbar.}; doch ist dies offenbar der Fall, \NFolio{V94}{502}wenn \(\mathfrak{b}\) ein von Null verschiedener eingliedriger Modul \([\eta]\) ist, d. h. es besteht der Satz:

III. \emph{Ist \(\eta\) eine von Null verschiedene Zahl, und \(\mathfrak{a}\eta > \mathfrak{a}'\eta\), so ist \(\mathfrak{a} > \mathfrak{a}'\); und aus \(\mathfrak{a}\eta = \mathfrak{a}'\eta\) folgt \(\mathfrak{a} = \mathfrak{a}'\).}

Von der grössten Wichtigkeit ist aber der folgende Satz:

IV. \emph{Sind \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) drei beliebige Moduln, so ist immer}
\[(\mathfrak{a} + \mathfrak{b})\mathfrak{c} = \mathfrak{a}\mathfrak{c} + \mathfrak{b}\mathfrak{c}. \tag{8}\]

Bezeichnen wir den Modul linker Hand mit \(\mathfrak{p}\), den rechter Hand mit \(\mathfrak{q}\), so haben wir zu zeigen, dass \(\mathfrak{p} > \mathfrak{q}\), und \(\mathfrak{q} > \mathfrak{p}\) ist. Das Letztere folgt ohne Weiteres aus dem Satze I; da nämlich \(\mathfrak{a} + \mathfrak{b}\) ein gemeinsamer Theiler von \(\mathfrak{a}\), \(\mathfrak{b}\) ist, so muss das Product \(\mathfrak{p}\) auch ein gemeinsamer Theiler der Producte \(\mathfrak{a}\mathfrak{c}\), \(\mathfrak{b}\mathfrak{c}\), also ein Theiler von deren grösstem gemeinsamen Theiler \(\mathfrak{q}\) sein. Um aber das Erstere zu beweisen, müssen wir alle in den Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) enthaltenen Zahlen \(\alpha\), \(\beta\), \(\gamma\) betrachten; nun ist jede Zahl des Productes \(\mathfrak{p}\) ein Product \((\alpha + \beta)\gamma\) oder eine Summe von mehreren solchen Producten, und da \((\alpha + \beta)\gamma = \alpha\gamma + \beta\gamma\) die Summe einer in \(\mathfrak{a}\mathfrak{c}\) enthaltenen Zahl \(\alpha\gamma\) und einer in \(\mathfrak{b}\mathfrak{c}\) enthaltenen Zahl \(\beta\gamma\) ist, so ist jedes Product \((\alpha + \beta)\gamma\) und folglich jede Zahl des Moduls \(\mathfrak{p}\) in der Summe \(\mathfrak{q}\) der Moduln \(\mathfrak{a}\mathfrak{c}\), \(\mathfrak{b}\mathfrak{c}\) enthalten, d. h. \(\mathfrak{p} > \mathfrak{q}\), was zu beweisen war.

Wir bemerken, dass es keinen ebenso bestimmten Satz für das kleinste gemeinsame Vielfache giebt; aus dem Satze I folgt lediglich, dass
\[(\mathfrak{a} - \mathfrak{b})\mathfrak{c} > \mathfrak{a}\mathfrak{c} - \mathfrak{b}\mathfrak{c} \tag{9}\]
ist, und mehr lässt sich im Allgemeinen nicht beweisen\Fn{Ist z. B. \(\mathfrak{a} = [1]\), \(\mathfrak{b} = [i]\), \(\mathfrak{c} = [1, i]\), wo \(i^2 = -1\), so ist \(\mathfrak{a} - \mathfrak{b} = (\mathfrak{a} - \mathfrak{b})\mathfrak{c} = 0\), hingegen \(\mathfrak{a}\mathfrak{c} = \mathfrak{b}\mathfrak{c} = \mathfrak{a}\mathfrak{c} - \mathfrak{b}\mathfrak{c} = \mathfrak{c}\).}. Wenn aber \(\mathfrak{c}\) z. B. ein eingliedriger Modul \([\eta]\) ist, so ergiebt sich leicht
\[(\mathfrak{a} - \mathfrak{b})\eta = \mathfrak{a}\eta - \mathfrak{b}\eta. \tag{10}\]

Der Satz IV lässt sich, wie man leicht erkennt, auf Producte von beliebig vielen Factoren (in endlicher Anzahl) ausdehnen, deren jeder eine Summe von beliebig vielen (auch unendlich vielen) Moduln ist; als specieller Fall ergiebt sich z. B. wieder, dass jedes Product aus zwei endlichen Moduln \(\sum [\alpha_r]\) und \(\sum [\beta_s]\) ebenfalls ein endlicher Modul \(\sum [\alpha_r \beta_s]\) ist. Zugleich leuchtet ein, dass sehr viele Identitäten der gewöhnlichen \NFolio{V94}{503}Buchstabenrechnung, in denen nur die Addition und Multiplication der \emph{Zahlen} auftritt, sich unmittelbar auf unsere \emph{Moduln} übertragen lassen. So ist z. B.:
\[\begin{gathered} (\mathfrak{a} + \mathfrak{b}_1)(\mathfrak{a} + \mathfrak{b}_2) \ldots (\mathfrak{a} + \mathfrak{b}_n) \\ = \mathfrak{a}^n + \mathfrak{c}_1 \mathfrak{a}^{n-1} + \mathfrak{c}_2 \mathfrak{a}^{n-2} + \cdots + \mathfrak{c}_{n-1} \mathfrak{a} + \mathfrak{c}_n, \end{gathered} \tag{11}\]
wo \(\mathfrak{c}_1\), \(\mathfrak{c}_2 \ldots \mathfrak{c}_{n-1}\), \(\mathfrak{c}_n\) die einfachsten, auf symmetrische Weise aus \(\mathfrak{b}_1\), \(\mathfrak{b}_2 \ldots \mathfrak{b}_n\) gebildeten Moduln (Summen von Producten) bedeuten. Allein viele dieser Sätze erleiden doch, weil \(\mathfrak{a} + \mathfrak{a} = \mathfrak{a}\) und \emph{nicht} \(= 2\mathfrak{a}\) ist, eine wesentliche Aenderung. Sind z. B. in der vorstehenden Gleichung die \(n\) Moduln \(\mathfrak{b}_1\), \(\mathfrak{b}_2 \ldots \mathfrak{b}_n\) alle \(= \mathfrak{b}\), so wird \(\mathfrak{c}_r = \mathfrak{b}^r\), und man erhält
\[(\mathfrak{a} + \mathfrak{b})^n = \mathfrak{a}^n + \mathfrak{a}^{n-1}\mathfrak{b} + \mathfrak{a}^{n-2}\mathfrak{b}^2 + \cdots + \mathfrak{b}^n. \tag{12}\]
Unter diesen, der Modultheorie eigenthümlichen Identitäten müssen wir wenigstens eine hier noch besonders hervorheben, weil sie uns später (\Go{de-V94-s173}{§. 173}) von sehr grossem Nutzen sein wird, nämlich
\[(\mathfrak{a} + \mathfrak{b} + \mathfrak{c})(\mathfrak{b}\mathfrak{c} + \mathfrak{c}\mathfrak{a} + \mathfrak{a}\mathfrak{b}) = (\mathfrak{b} + \mathfrak{c})(\mathfrak{c} + \mathfrak{a})(\mathfrak{a} + \mathfrak{b}). \tag{13}\]
Ihre Wahrheit ergiebt sich unmittelbar durch Auflösung aller Klammern, worauf beide Producte dieselbe Form
\[\mathfrak{a}\mathfrak{b}\mathfrak{c} + \mathfrak{a}\mathfrak{b}^2 + \mathfrak{a}\mathfrak{c}^2 + \mathfrak{b}\mathfrak{c}^2 + \mathfrak{b}\mathfrak{a}^2 + \mathfrak{c}\mathfrak{a}^2 + \mathfrak{c}\mathfrak{b}^2\]
annehmen. Das Charakteristische dieses Satzes\Fn{Derselbe ist nur ein specieller Fall des folgenden allgemeinen, nicht ganz leicht zu beweisenden Satzes, in welchem wir die oben in (11) gebrauchte Bezeichnung beibehalten: Wenn \(n > r > 0\), so ist das Product aller Summen von je \((r+1)\) mit verschiedenen Zeigern behafteten Moduln aus der Reihe \(\mathfrak{b}_1\), \(\mathfrak{b}_2 \ldots \mathfrak{b}_n\) identisch mit dem Producte \[\mathfrak{c}_1^{e_1} \mathfrak{c}_2^{e_2} \ldots \mathfrak{c}_{n-r}^{e_{n-r}},\] wo die Exponenten die Binomialcoefficienten \[e_s = \frac{\Pi(n-1-s)}{\Pi(r-1)\Pi(n-r-s)}\] bedeuten. Für \(r = 1\) wird dieses Product \(= \mathfrak{c}_1 \mathfrak{c}_2 \ldots \mathfrak{c}_{n-2} \mathfrak{c}_{n-1}\), und hieraus folgt unser obiger Satz (13) für \(n = 3\).} besteht darin, dass ein und derselbe Modul auf zwei wesentlich verschiedene Arten als Product von Factoren dargestellt wird, und dass eine Summe von \emph{drei} beliebigen Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) durch Multiplication mit einem Modul, dessen Zahlen auf \emph{rationale} Weise aus denen von \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) gebildet sind, in ein Product verwandelt wird, dessen Factoren die Summen von je \emph{zwei} dieser Moduln sind.~---

\NFolio{V94}{504}Wir wenden uns endlich zu einer letzten Art von Modulbildung, der \emph{Division}. Unter dem \emph{Quotienten}
\[\frac{\mathfrak{b}}{\mathfrak{a}} \text{ oder } \mathfrak{b} : \mathfrak{a}\]
zweier Moduln, des \emph{Nenners} \(\mathfrak{a}\) und des \emph{Zählers} \(\mathfrak{b}\) verstehen wir den Inbegriff \(\mathfrak{n}\) aller derjenigen Zahlen \(\nu\) (z. B. \(0\)), für welche \(\mathfrak{a}\nu > \mathfrak{b}\) wird. Sind \(\nu_1\), \(\nu_2\) solche Zahlen, während \(\alpha\) jede Zahl in \(\mathfrak{a}\) bedeutet, so sind alle Producte \(\alpha\nu_1\), \(\alpha\nu_2\), also auch alle Producte \(\alpha(\nu_1 - \nu_2)\) in dem Modul \(\mathfrak{b}\) enthalten, also ist \(\mathfrak{a}(\nu_1 - \nu_2) > \mathfrak{b}\), und folglich gehört die Differenz \(\nu_1 - \nu_2\) ebenfalls dem Quotienten \(\mathfrak{n}\) an, welcher mithin ein \emph{Modul} ist\Fn{Ist der Nenner \(\mathfrak{a} = 0\), so ist der Quotient der Inbegriff aller Zahlen.}. Offenbar ist jede der beiden Aussagen
\[\mathfrak{a}\mathfrak{m} > \mathfrak{b} \text{ und } \mathfrak{m} > \frac{\mathfrak{b}}{\mathfrak{a}} \tag{14}\]
eine Folge der anderen, mithin könnte der Quotient \(\mathfrak{n}\) auch erklärt werden als der grösste gemeinsame Theiler (die Summe) aller der Moduln \(\mathfrak{m}\), welche der Bedingung \(\mathfrak{a}\mathfrak{m} > \mathfrak{b}\) genügen. Hierauf beruhen die leicht zu findenden Beweise der folgenden Sätze, in denen sich eine gewisse Fortsetzung des im \Go{de-V94-s169}{§. 169} erwähnten Dualismus offenbart:
\[\text{Aus } \mathfrak{a} > \mathfrak{a}', \mathfrak{b} > \mathfrak{b}' \text{ folgt } \frac{\mathfrak{b}}{\mathfrak{a}'} > \frac{\mathfrak{b}'}{\mathfrak{a}}. \tag{15}\]
\[\text{Allgemein ist } \mathfrak{a}\left(\frac{\mathfrak{b}}{\mathfrak{a}}\right) > \mathfrak{b} > \frac{\mathfrak{a}\mathfrak{b}}{\mathfrak{a}}, \tag{16}\]
aber der erste Modul ist gleich dem zweiten, wenn \(\mathfrak{a}\) ein Factor von \(\mathfrak{b}\), d. h. wenn \(\mathfrak{b} = \mathfrak{a}\mathfrak{c}\), und der zweite Modul ist gleich dem dritten, wenn \(\mathfrak{b} = \mathfrak{c} : \mathfrak{a}\) ist. Ferner ergiebt sich
\[\frac{\mathfrak{a}}{\mathfrak{z}} = \mathfrak{a}; \quad \frac{\mathfrak{c}}{\mathfrak{a}\mathfrak{b}} = \left(\frac{\mathfrak{c}}{\mathfrak{a}}\right) : \mathfrak{b}; \quad \mathfrak{b}\left(\frac{\mathfrak{a}}{\mathfrak{c}}\right) > \frac{\mathfrak{a}\mathfrak{b}}{\mathfrak{c}} \tag{17}\]
\[\frac{\mathfrak{a} - \mathfrak{b}}{\mathfrak{c}} = \frac{\mathfrak{a}}{\mathfrak{c}} - \frac{\mathfrak{b}}{\mathfrak{c}}; \quad \frac{\mathfrak{c}}{\mathfrak{a} + \mathfrak{b}} = \frac{\mathfrak{c}}{\mathfrak{a}} - \frac{\mathfrak{c}}{\mathfrak{b}} \tag{18}\]
\[\frac{\mathfrak{c}}{\mathfrak{a} - \mathfrak{b}} < \frac{\mathfrak{c}}{\mathfrak{a}} + \frac{\mathfrak{c}}{\mathfrak{b}}; \quad \frac{\mathfrak{a} + \mathfrak{b}}{\mathfrak{c}} < \frac{\mathfrak{a}}{\mathfrak{c}} + \frac{\mathfrak{b}}{\mathfrak{c}}. \tag{19}\]

In den Untersuchungen, auf welche wir uns \emph{hier} beschränken müssen, wird vorzugsweise der besondere Fall auftreten, wo \NFolio{V94}{505}Zähler und Nenner eines Quotienten mit einander identisch sind. Wenn \(\mathfrak{a}\) ein beliebiger Modul ist, so setzen wir
\[\mathfrak{a}^0 = \frac{\mathfrak{a}}{\mathfrak{a}} \tag{20}\]
und nennen \(\mathfrak{a}^0\) die \emph{Ordnung von} \(\mathfrak{a}\); nach (14) ist dann jede der beiden Aussagen
\[\mathfrak{a}\mathfrak{m} > \mathfrak{a} \text{ und } \mathfrak{m} > \mathfrak{a}^0 \tag{21}\]
eine Folge der anderen. Hieraus ergiebt sich nach (4) zunächst
\[\mathfrak{z} > \mathfrak{a}^0, \text{ also allgemein } \mathfrak{b} > \mathfrak{b}\mathfrak{a}^0, \tag{22}\]
d. h. in jeder Ordnung sind alle ganzen rationalen Zahlen enthalten. Da mithin \(\mathfrak{a} > \mathfrak{a}\mathfrak{a}^0\), und zufolge (21) auch \(\mathfrak{a}\mathfrak{a}^0 > \mathfrak{a}\) ist, so ergiebt sich
\[\mathfrak{a}\mathfrak{a}^0 = \mathfrak{a}, \tag{23}\]
und hieraus ebenso leicht
\[\frac{\mathfrak{a}}{\mathfrak{a}^0} = \mathfrak{a}. \tag{24}\]
Aus (23) folgt \(\mathfrak{a}\mathfrak{a}^0\mathfrak{a}^0 = \mathfrak{a}\), also nach (21) auch \(\mathfrak{a}^0\mathfrak{a}^0 > \mathfrak{a}^0\), und da aus (22) ebenso \(\mathfrak{a}^0 > \mathfrak{a}^0\mathfrak{a}^0\) folgt, so ist
\[\mathfrak{a}^0\mathfrak{a}^0 = \mathfrak{a}^0, \tag{25}\]
mithin reproduciren sich die Zahlen einer jeden Ordnung nicht bloss durch Addition und Subtraction, sondern auch durch \emph{Multiplication.}

Umgekehrt, wenn ein Modul \(\mathfrak{o}\) die Zahl \(1\) enthält, und wenn seine Zahlen sich durch Multiplication reproduciren, wenn also
\[\mathfrak{z} > \mathfrak{o}, \quad \mathfrak{o}^2 > \mathfrak{o} \tag{26}\]
ist, so folgt leicht, dass \(\mathfrak{o}\) eine \emph{Ordnung}, nämlich
\[\mathfrak{o} = \mathfrak{o}^0 \tag{27}\]
ist; denn zufolge der zweiten Annahme (26) ist \(\mathfrak{o} > \mathfrak{o}^0\) und aus der ersten folgt durch Multiplication mit \(\mathfrak{o}^0\) und mit Rücksicht auf (23) auch \(\mathfrak{o}^0 > \mathfrak{o}\), woraus sich (27) ergiebt.

Da nun zufolge (22), (25) jede Ordnung \(\mathfrak{a}^0\) die beiden Eigenschaften (26) besitzt, so folgt
\[(\mathfrak{a}^0)^0 = \mathfrak{a}^0, \tag{28}\]
und ebenso findet man, dass das kleinste gemeinsame Vielfache \(\mathfrak{a}^0 - \mathfrak{b}^0\) von zwei Ordnungen \(\mathfrak{a}^0\), \(\mathfrak{b}^0\), und ihr Product \(\mathfrak{a}^0\mathfrak{b}^0\), welches \NFolio{V94}{506}auch \(= (\mathfrak{a}^0 + \mathfrak{b}^0)^2\) und \(< \mathfrak{a}^0 + \mathfrak{b}^0\) ist, wieder Ordnungen sind. Offenbar ist
\[\mathfrak{a}\mathfrak{b} = \mathfrak{a}^0(\mathfrak{a}\mathfrak{b}) = \mathfrak{b}^0(\mathfrak{a}\mathfrak{b}) = \mathfrak{a}^0\mathfrak{b}^0(\mathfrak{a}\mathfrak{b}), \tag{29}\]
und aus (14), (16), (22), (23) folgt ebenso
\[\frac{\mathfrak{b}}{\mathfrak{a}} = \mathfrak{a}^0\left(\frac{\mathfrak{b}}{\mathfrak{a}}\right) = \mathfrak{b}^0\left(\frac{\mathfrak{b}}{\mathfrak{a}}\right) = \mathfrak{a}^0\mathfrak{b}^0\left(\frac{\mathfrak{b}}{\mathfrak{a}}\right), \tag{30}\]
mithin
\[\mathfrak{a}^0 + \mathfrak{b}^0 > \mathfrak{a}^0\mathfrak{b}^0 > (\mathfrak{a}\mathfrak{b})^0, \quad \mathfrak{a}^0\mathfrak{b}^0 > \left(\frac{\mathfrak{b}}{\mathfrak{a}}\right)^0. \tag{31}\]

Es liegt nun nahe, den Begriff der Potenz eines Moduls \(\mathfrak{a}\) auch auf den Fall \emph{negativer} Exponenten auszudehnen, indem man
\[\mathfrak{a}^{-n} = \frac{\mathfrak{a}^0}{\mathfrak{a}^n} \tag{32}\]
setzt, wenn \(n > 0\) ist. Allein es ist \emph{im Allgemeinen} unmöglich, die Gesetze der Multiplication und Division von Zahlenpotenzen auf die Modulpotenzen zu übertragen; vielmehr zerfallen die Moduln hinsichtlich ihres Verhaltens zu ihrer Ordnung in zwei wesentlich verschiedene Arten. Aus (16) und (30) folgt jedenfalls
\[\mathfrak{a}\mathfrak{a}^{-1} > \mathfrak{a}^0, \quad \mathfrak{a}^0\mathfrak{a}^{-1} = \mathfrak{a}^{-1}, \quad \mathfrak{a}^0 > (\mathfrak{a}^{-1})^0, \quad \mathfrak{a} > (\mathfrak{a}^{-1})^{-1}; \tag{33}\]
wir wollen aber \(\mathfrak{a}\) einen \emph{eigentlichen} Modul nennen,
\[\text{wenn } \mathfrak{a}\mathfrak{a}^{-1} = \mathfrak{a}^0, \tag{34}\]
oder, was nach (4), (23), (33) hiermit gleichwerthig ist,
\[\text{wenn } \mathfrak{z} > \mathfrak{a}\mathfrak{a}^{-1} \tag{34'}\]
ist. Aus dieser Erklärung ergeben sich die folgenden Sätze.

V. \emph{Ein Modul \(\mathfrak{a}\) ist gewiss (und auch nur dann) ein eigentlicher Modul, wenn er ein Factor seiner Ordnung \(\mathfrak{a}^0\) ist, d\Sic{d123} h. wenn es einen Modul \(\mathfrak{n}\) giebt, welcher der Bedingung \(\mathfrak{a}\mathfrak{n} = \mathfrak{a}^0\) genügt; und hieraus folgt \(\mathfrak{a}^{-1} = \mathfrak{n}\mathfrak{a}^0\).}

Denn nach (23) ist \(\mathfrak{a}(\mathfrak{n}\mathfrak{a}^0) = \mathfrak{a}^0\), also \(\mathfrak{n}\mathfrak{a}^0 > \mathfrak{a}^{-1}\), und aus (33) folgt \(\mathfrak{a}^{-1} = \mathfrak{a}^0\mathfrak{a}^{-1} = \mathfrak{n}\mathfrak{a}\mathfrak{a}^{-1} > \mathfrak{n}\mathfrak{a}^0\); mithin ist \(\mathfrak{a}^{-1} = \mathfrak{n}\mathfrak{a}^0\), und folglich \(\mathfrak{a}\mathfrak{a}^{-1} = \mathfrak{n}\mathfrak{a}\mathfrak{a}^0 = \mathfrak{n}\mathfrak{a} = \mathfrak{a}^0\), was zu beweisen war.

VI. \emph{Ist \(\mathfrak{a}\) ein eigentlicher Modul, so gilt dasselbe von \(\mathfrak{a}^{-1}\), und es ist}
\[(\mathfrak{a}^{-1})^0 = \mathfrak{a}^0, \quad (\mathfrak{a}^{-1})^{-1} = \mathfrak{a}. \tag{35}\]

Denn da nach (31) die Ordnung eines Productes ein Theiler von der Ordnung jedes Factors ist, so folgt aus (34) mit Rücksicht \NFolio{V94}{507}auf (28), dass \(\mathfrak{a}^0 < (\mathfrak{a}^{-1})^0\), und hieraus mit Rücksicht auf (33), dass \(\mathfrak{a}^0 = (\mathfrak{a}^{-1})^0\) ist. Da nun zufolge (34) der Modul \(\mathfrak{a}^{-1}\) ein Factor seiner Ordnung \(\mathfrak{a}^0\) ist, so ist er zufolge V ein eigentlicher Modul, und zugleich ergiebt sich die zweite Gleichung (35), was zu beweisen war.

VII. \emph{Ist \(\mathfrak{a}\) ein eigentlicher, \(\mathfrak{b}\) ein beliebiger Modul, so ist}
\[\frac{\mathfrak{a}\mathfrak{b}}{\mathfrak{a}} = \mathfrak{b}\mathfrak{a}^0, \quad \frac{\mathfrak{b}\mathfrak{a}^0}{\mathfrak{a}} = \mathfrak{b}\mathfrak{a}^{-1}. \tag{36}\]

Diese beiden Sätze gehen aus einander hervor, wenn man \(\mathfrak{b}\) durch \(\mathfrak{b}\mathfrak{a}^{-1}\) oder durch \(\mathfrak{b}\mathfrak{a}\) ersetzt und (34), (33), (23) berücksichtigt. Bezeichnet man die linke und rechte Seite der ersten Gleichung resp. mit \(\mathfrak{p}\) und \(\mathfrak{q}\), so ist zufolge (17) immer \(\mathfrak{q} > \mathfrak{p}\). Ist aber \(\mathfrak{a}\) ein eigentlicher Modul (34), so ist zufolge (22) \(\mathfrak{p} > \mathfrak{p}\mathfrak{a}\mathfrak{a}^{-1}\), und da nach (16) \(\mathfrak{p}\mathfrak{a} > \mathfrak{b}\mathfrak{a}\), also \(\mathfrak{p}\mathfrak{a}\mathfrak{a}^{-1} > \mathfrak{b}\mathfrak{a}\mathfrak{a}^{-1}\) ist, so folgt \(\mathfrak{p} > \mathfrak{q}\), mithin \(\mathfrak{p} = \mathfrak{q}\), was zu beweisen war.

VIII. \emph{Sind \(\mathfrak{a}\), \(\mathfrak{b}\) eigentliche Moduln, so gilt dasselbe von ihrem Producte \(\mathfrak{a}\mathfrak{b}\), und es ist}
\[(\mathfrak{a}\mathfrak{b})^0 = \mathfrak{a}^0\mathfrak{b}^0, \quad (\mathfrak{a}\mathfrak{b})^{-1} = \mathfrak{a}^{-1}\mathfrak{b}^{-1}. \tag{37}\]

Die erste Gleichung ergiebt sich aus dem zweiten Satze (17), wenn man \(\mathfrak{c} = \mathfrak{a}\mathfrak{b}\) setzt und den ersten Satz (36) zweimal anwendet. Da ferner \(\mathfrak{a}\mathfrak{a}^{-1} = \mathfrak{a}^0\), \(\mathfrak{b}\mathfrak{b}^{-1} = \mathfrak{b}^0\), mithin \((\mathfrak{a}\mathfrak{b})(\mathfrak{a}^{-1}\mathfrak{b}^{-1}) = \mathfrak{a}^0\mathfrak{b}^0 = (\mathfrak{a}\mathfrak{b})^0\), also das Product \(\mathfrak{a}\mathfrak{b}\) ein Factor seiner Ordnung \((\mathfrak{a}\mathfrak{b})^0\) ist, so ist es nach V ein eigentlicher Modul, und zugleich ergiebt sich mit Rücksicht auf (33), dass \((\mathfrak{a}\mathfrak{b})^{-1} = (\mathfrak{a}\mathfrak{b})^0(\mathfrak{a}^{-1}\mathfrak{b}^{-1}) = \mathfrak{a}^0\mathfrak{b}^0\mathfrak{a}^{-1}\mathfrak{b}^{-1} = \mathfrak{a}^{-1}\mathfrak{b}^{-1}\) ist, was zu beweisen war.

Mit Hülfe dieser Sätze wird man leicht finden, dass die Multiplication und Division \emph{aller} Potenzen eines eigentlichen Moduls, ebenso aller eigentlichen Moduln, welche \emph{dieselbe} Ordnung haben, genau nach denselben Regeln geschieht, wie bei Producten und Quotienten von Zahlen.

\Head{\SecMark{V94-s171}{§ 171}§. 171.}
Wir gehen nun zu derjenigen Betrachtung über, die uns veranlasst hat, für die hier untersuchten Zahlengebiete den Namen \emph{Moduln} zu wählen, obgleich derselbe schon in so vielen anderen Bedeutungen gebraucht wird. Wenn \(\mathfrak{m}\) ein beliebiger Modul ist, \NFolio{V94}{508}so nennen wir zwei Zahlen \(\alpha\), \(\beta\) \emph{congruent nach} \(\mathfrak{m}\), wenn ihre Differenz \(\alpha-\beta\) in \(\mathfrak{m}\) enthalten ist, und wir bezeichnen dies durch die \emph{Congruenz}
\[\alpha\equiv\beta\Mod{\mathfrak{m}}, \tag{1}\]
in welcher offenbar die beiden Zahlen \(\alpha\), \(\beta\), deren jede auch ein \emph{Rest} der anderen heisst, stets mit einander vertauscht werden dürfen. Wir nennen dagegen die Zahlen \(\alpha\), \(\beta\), \(\gamma \ldots\) \emph{incongruent nach} \(\mathfrak{m}\), wenn keine von ihnen mit einer der übrigen congruent ist\Fn{Der von Gauss zuerst eingeführte Begriff der Congruenz bildet offenbar einen besonderen Fall des obigen; denn wenn \(a\), \(b\), \(m\) ganze rationale Zahlen sind, so ist die Congruenz \(a\equiv b\Mod{m}\) gleichbedeutend mit der Congruenz der Zahlen \(a\), \(b\) nach dem Modul \([m]=m[1]\); und wenn \(\alpha\), \(\beta\), \(\mu\) ganze Zahlen des Körpers \(J\) sind (\Go{de-V94-s159}{§. 159}), so ist die Congruenz \(\alpha\equiv\beta\Mod{\mu}\) gleichbedeutend mit der Congruenz der Zahlen \(\alpha\), \(\beta\) nach dem Modul \([\mu, \mu i]=\mu[1, i]\).}. Aus dem Begriffe eines Moduls und aus den früheren Sätzen folgt, dass man beliebig viele solche Congruenzen, die sich auf einen und denselben Modul \(\mathfrak{m}\) beziehen, addiren und subtrahiren darf, wie Gleichungen; auch darf man beide Seiten einer solchen Congruenz mit derselben ganzen rationalen Zahl, allgemeiner mit jeder in der \emph{Ordnung} \(\mathfrak{m}^0\) des Moduls \(\mathfrak{m}\) enthaltenen Zahl multipliciren. Aus der Congruenz zweier Zahlen in Bezug auf einen Modul \(\mathfrak{m}\) folgt auch ihre Congruenz in Bezug auf jeden Theiler von \(\mathfrak{m}\), und wenn eine Congruenz in Bezug auf mehrere Moduln gilt, so gilt sie auch für deren kleinstes gemeinsames Vielfaches.

Ferner leuchtet ein, dass jede Zahl sich selbst congruent, und dass zwei mit einer dritten Zahl \(\gamma\) congruente Zahlen \(\alpha\), \(\beta\) auch einander congruent sind; denn wenn \(\alpha-\gamma\), \(\beta-\gamma\) Zahlen des Moduls \(\mathfrak{m}\) sind, so ist auch ihre Differenz \(\alpha-\beta\) im\Sic{d124} \(\mathfrak{m}\) enthalten. Hierauf beruht die Möglichkeit, \emph{alle} Zahlen in Bezug auf einen Modul \(\mathfrak{m}\) in \emph{Zahlclassen} einzutheilen, in der Weise, dass je zwei beliebige Zahlen in dieselbe oder in verschiedene Classen aufgenommen werden, je nachdem sie congruent oder incongruent sind; ist \(\alpha\) eine bestimmte Zahl, während \(\mu\) alle Zahlen des Moduls \(\mathfrak{m}\) durchläuft, so bilden die Zahlen \(\alpha+\mu\) eine solche Classe, die wir mit \(\alpha+\mathfrak{m}\) oder \(\mathfrak{m}+\alpha\) bezeichnen wollen, und man kann \(\alpha\) oder jede andere dieser Zahlen als \emph{Repräsentant} oder auch als \emph{Rest der Classe} ansehen. Die Gleichung \(\mathfrak{m}+\alpha=\mathfrak{m}+\beta\) ist dann gleichbedeutend mit der Congruenz (1); findet \NFolio{V94}{509}sie \emph{nicht} statt, so sind die Classen \(\alpha+\mathfrak{m}\), \(\beta+\mathfrak{m}\) verschieden und besitzen keine einzige gemeinsame Zahl. Offenbar bildet der Modul \(\mathfrak{m}\) selbst die durch die Zahl \(0\) repräsentirte Classe.

Auf diesem Begriffe beruhen die folgenden Betrachtungen. Ist \(\mathfrak{a}\) ein \emph{Theiler} von \(\mathfrak{m}\), und \(\alpha'\) eine bestimmte Zahl in \(\mathfrak{a}\), so sind alle Zahlen der Classe \(\alpha'+\mathfrak{m}\) auch in \(\mathfrak{a}\) enthalten, und folglich \emph{besteht} der Modul \(\mathfrak{a}\) aus einer endlichen oder unendlichen Anzahl verschiedener Classen \(\alpha'+\mathfrak{m}\), von denen je zwei keine gemeinsame Zahl besitzen. Ist ferner \(\varrho\) eine beliebige Zahl, so besteht zugleich die auf den Modul \(\mathfrak{a}\) bezügliche Classe \(\varrho+\mathfrak{a}\) aus den sämmtlichen entsprechenden, ebenfalls verschiedenen Zahlclassen \((\varrho+\alpha')+\mathfrak{m}\).

Allgemeiner, sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei beliebige Moduln, deren kleinstes gemeinsames Vielfaches \(\mathfrak{a}-\mathfrak{b}\) zur Abkürzung mit \(\mathfrak{m}\) bezeichnet werden möge, und ist \(\alpha'\) eine bestimmte Zahl in \(\mathfrak{a}\), so bilden alle diejenigen in \(\mathfrak{a}\) enthaltenen Zahlen \(\alpha\), welche \(\equiv\alpha'\Mod{\mathfrak{b}}\) sind, die auf \(\mathfrak{m}\) bezügliche, durch \(\alpha'\) repräsentirte Classe \(\alpha'+\mathfrak{m}\); da nämlich \(\alpha-\alpha'\) sowohl in \(\mathfrak{a}\) als auch in \(\mathfrak{b}\) enthalten ist, so ist \(\alpha=\alpha'+\mu\), wo \(\mu\) eine Zahl des Moduls \(\mathfrak{m}\) bedeutet, und umgekehrt, wenn \(\mu\) in \(\mathfrak{m}\), also auch in \(\mathfrak{a}\) und in \(\mathfrak{b}\) enthalten ist, so ist die Summe \(\alpha=\alpha'+\mu\) in \(\mathfrak{a}\) enthalten und zugleich \(\equiv\alpha'\Mod{\mathfrak{b}}\). Wählt man daher aus jeder der verschiedenen Classen \(\alpha'+\mathfrak{m}\), aus denen \(\mathfrak{a}\) besteht, einen bestimmten Rest \(\alpha'\) aus, so besitzt das System aller dieser in \(\mathfrak{a}\) enthaltenen Zahlen \(\alpha'\) offenbar die charakteristische Eigenschaft, dass jede beliebige in \(\mathfrak{a}\) enthaltene Zahl \(\alpha\) mit einer, aber auch nur mit einer einzigen Zahl \(\alpha'\) congruent ist nach dem Modul \(\mathfrak{b}\); ein solches System von Zahlen \(\alpha'\) nennen wir daher ein \emph{Repräsentanten-System} oder ein \emph{Restsystem von} \(\mathfrak{a}\) \emph{nach} \(\mathfrak{b}\). Ist die \emph{Anzahl} dieser in \(\mathfrak{a}\) enthaltenen, nach \(\mathfrak{b}\) incongruenten Zahlen \(\alpha'\) \emph{endlich}, so wollen wir dieselbe durch das Symbol
\[(\mathfrak{a}, \mathfrak{b})\]
bezeichnen\Fn{Dasselbe habe ich zuerst in \Go{de-V71-s169}{§. 169} der zweiten Auflage benutzt. Sollten die Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) zugleich Körper sein, was aber bei unseren Untersuchungen niemals vorkommen wird, so würde die dem Symbol \((\mathfrak{a}, \mathfrak{b})\) jetzt beigelegte Bedeutung von der in \Go{de-V94-s164}{§. 164} wohl zu unterscheiden sein.}, und dies ist zugleich die Anzahl der Classen \(\alpha'+\mathfrak{m}\), aus denen \(\mathfrak{a}\) besteht; ist sie aber \emph{unendlich}, so ist es zweckmässig, unter dem Symbol \((\mathfrak{a}, \mathfrak{b})\) die Zahl \emph{Null} zu verstehen, weil \NFolio{V94}{510}dann die meisten Sätze allgemein gültig bleiben\Fn{Vergl. z. B. die Sätze im folgenden \Go{de-V94-s172}{§. 172}.}. Ist \((\mathfrak{a}, \mathfrak{b})=1\), sind also alle Zahlen \(\alpha\) des Moduls \(\mathfrak{a}\) einander congruent, mithin alle \(\alpha\equiv 0\Mod{\mathfrak{b}}\), so ist \(\mathfrak{a}\) \emph{theilbar} durch \(\mathfrak{b}\), und aus dieser Theilbarkeit folgt umgekehrt \((\mathfrak{a}, \mathfrak{b})=1\).

Aus dem Obigen leuchtet unmittelbar ein, dass dieselben Zahlen \(\alpha'\) zugleich ein Restsystem von \(\mathfrak{a}\) nach \(\mathfrak{m}\) bilden, und folglich ist in allen Fällen
\[(\mathfrak{a}, \mathfrak{b})=(\mathfrak{a}, \mathfrak{a}-\mathfrak{b}). \tag{2}\]

Dieselben Zahlen \(\alpha'\) bilden aber auch ein Restsystem von \(\mathfrak{a}+\mathfrak{b}\) nach \(\mathfrak{b}\), d. h. \(\mathfrak{a}+\mathfrak{b}\) besteht aus den sämmtlichen Classen \(\alpha'+\mathfrak{b}\), und folglich ist
\[(\mathfrak{a}, \mathfrak{b})=(\mathfrak{a}+\mathfrak{b}, \mathfrak{b}); \tag{3}\]
denn die Zahlen \(\alpha'\) sind auch in \(\mathfrak{a}+\mathfrak{b}\) enthalten und incongruent nach \(\mathfrak{b}\), und jede in \(\mathfrak{a}+\mathfrak{b}\) enthaltene Zahl \(\alpha+\beta\) ist \(\equiv\alpha\Mod{\mathfrak{b}}\), also auch congruent mit einer der Zahlen \(\alpha'\), was zu beweisen war.

Auf dieselbe Weise ergiebt sich, dass, wenn \(\eta\) eine \emph{von Null verschiedene Zahl} ist, die Producte \(\eta\alpha'\) ein Restsystem von \(\mathfrak{a}\eta\) nach \(\mathfrak{b}\eta\) bilden, und folglich ist
\[(\mathfrak{a}\eta, \mathfrak{b}\eta)=(\mathfrak{a}, \mathfrak{b}). \tag{4}\]

Ist ferner \(\mathfrak{a}\) ein \emph{Theiler} von \(\mathfrak{b}\), und \(\mathfrak{b}\) ein \emph{Theiler} von \(\mathfrak{c}\), also \((\mathfrak{b}, \mathfrak{a})=(\mathfrak{c}, \mathfrak{b})=1\), so bilden, wenn \(\alpha'\) ein Restsystem von \(\mathfrak{a}\) nach \(\mathfrak{b}\), und \(\beta\)\Sic{d125} ein Restsystem von \(\mathfrak{b}\) nach \(\mathfrak{c}\) durchläuft, die sämmtlichen Summen \(\alpha'+\beta'\) ein Restsystem von \(\mathfrak{a}\) nach \(\mathfrak{c}\), und folglich ist
\[(\mathfrak{a}, \mathfrak{c})=(\mathfrak{a}, \mathfrak{b})(\mathfrak{b}, \mathfrak{c}), \text{ wenn } \mathfrak{a}<\mathfrak{b}<\mathfrak{c}. \tag{5}\]
Denn \(\mathfrak{a}\) besteht aus allen Classen \(\alpha'+\mathfrak{b}\), und jede dieser Classen wieder aus den, allen \(\beta'\) entsprechenden Classen \((\alpha'+\beta')+\mathfrak{c}\), mithin besteht \(\mathfrak{a}\) aus allen Classen \((\alpha'+\beta')+\mathfrak{c}\), wo \(\alpha'\) und \(\beta'\) alle ihre Werthe durchlaufen.

Zu diesen Sätzen, durch deren Verbindung sich viele andere\Fn{Aus drei beliebigen Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) entspringt, wie in der Anmerkung auf S. 499 erwähnt ist, eine Gruppe von 28 Moduln \(\mathfrak{m}\), \(\mathfrak{n} \ldots\); die sämmtlichen Classenanzahlen \((\mathfrak{m}, \mathfrak{n})\) lassen sich aus sieben von ihnen bestimmen; bezeichnet man diese mit \(a\), \(b\), \(c\), \(a_1\), \(b_1\), \(c_1\) und \(d\), so ist z. B.: \[\begin{aligned} &(\mathfrak{b}, \mathfrak{c})=bc_1d, (\mathfrak{c}, \mathfrak{a})=ca_1d, (\mathfrak{a}, \mathfrak{b})=ab_1d, \\ &(\mathfrak{c}, \mathfrak{b})=cb_1d, (\mathfrak{a}, \mathfrak{c})=ac_1d, (\mathfrak{b}, \mathfrak{a})=ba_1d. \end{aligned}\] Hieraus folgt der schon in der zweiten Auflage dieses Werkes (S. 490) angeführte Satz \[(\mathfrak{b}, \mathfrak{c})(\mathfrak{c}, \mathfrak{a})(\mathfrak{a}, \mathfrak{b})=(\mathfrak{c}, \mathfrak{b})(\mathfrak{a}, \mathfrak{c})(\mathfrak{b}, \mathfrak{a}),\] welcher sich aber auch leicht auf kürzerem Wege beweisen lässt.} ableiten lassen, fügen wir noch die folgenden hinzu.

\NFolio{V94}{511}I. \emph{Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei beliebige Moduln, so genügt jede in \(\mathfrak{a}\) enthaltene Zahl \(\alpha\) der Congruenz}
\[(\mathfrak{a}, \mathfrak{b})\alpha\equiv 0\Mod{\mathfrak{a}-\mathfrak{b}}, \tag{6}\]
\emph{also ist \((\mathfrak{a}, \mathfrak{b})\mathfrak{a}>\mathfrak{a}-\mathfrak{b}\).}

Dies leuchtet, wenn \((\mathfrak{a}, \mathfrak{b})=0\) ist, unmittelbar ein. Ist aber \((\mathfrak{a}, \mathfrak{b})=n>0\), und durchläuft \(\alpha'\) ein Restsystem von \(\mathfrak{a}\) nach \(\mathfrak{a}-\mathfrak{b}\), während \(\alpha\) eine bestimmte Zahl in \(\mathfrak{a}\) bedeutet, so bilden die \(n\) Zahlen \(\alpha+\alpha'\), weil sie in \(\mathfrak{a}\) enthalten und incongruent nach \(\mathfrak{a}-\mathfrak{b}\) sind, ebenfalls ein solches Restsystem; jede dieser Zahlen \(\alpha+\alpha'\) ist daher mit einer der Zahlen \(\alpha'\), umgekehrt jede der letzteren mit einer der ersteren congruent; mithin ist auch die Summe \(\sigma\) der Zahlen \(\alpha'\) congruent der Summe \(n\alpha+\sigma\), woraus (6) folgt, was zu beweisen war.

II. \emph{Ist \(\mathfrak{c}>\mathfrak{a}\), und \((\mathfrak{a}, \mathfrak{c})>0\), so giebt es nur eine endliche Anzahl solcher Moduln \(\mathfrak{b}\), welche \(>\mathfrak{a}\) und zugleich \(<\mathfrak{c}\) sind}\Fn{Dass auch die Umkehrung dieses Satzes wahr ist, wird man leicht beweisen, z. B. durch die Betrachtung aller Moduln von der Form \(\mathfrak{c}\), \(\mathfrak{c}+[\alpha]\), \(\mathfrak{c}+[2\alpha]\), \(\mathfrak{c}+[3\alpha] \ldots\), wo \(\alpha\) jede beliebige Zahl in \(\mathfrak{a}\) bedeutet. Man kann auch von dem Begriffe eines \emph{unmittelbaren} oder \emph{nächsten} Theilers von \(\mathfrak{c}\) ausgehen; so soll ein echter Theiler \(\mathfrak{b}\) von \(\mathfrak{c}\) heissen, wenn es ausser \(\mathfrak{b}\) und \(\mathfrak{c}\) keinen Modul giebt, der \(>\mathfrak{b}\) und zugleich \(<\mathfrak{c}\) ist; die erforderliche und hinreichende Bedingung hierfür besteht darin, dass \((\mathfrak{b}, \mathfrak{c})\) eine \emph{Primzahl} ist. Man vergleiche hiermit die Betrachtungen im folgenden \Go{de-V94-s172}{§. 172}.}.

Da nämlich jeder solche Modul \(\mathfrak{b}\) aus gewissen Zahlclassen \(\beta'+\mathfrak{c}\) bestehen muss, welche in \(\mathfrak{a}\) enthalten sind, und unter denen sich immer \(\mathfrak{c}\) selbst befindet, und da die Anzahl \(m\) aller in \(\mathfrak{a}\) enthaltenen Classen \(\alpha'+\mathfrak{c}\) endlich, nämlich \(=(\mathfrak{a}, \mathfrak{c})\) ist, so kann die Anzahl der Moduln \(\mathfrak{b}\) höchstens gleich \(2^{m-1}\) sein, was zu beweisen war.

Wir schliessen diese Betrachtungen mit der Verallgemeinerung zweier in §. 25 und §. 11 bewiesenen Sätze.

III. \emph{Sind \(\varrho\), \(\sigma\) gegebene Zahlen, und \(\mathfrak{a}\), \(\mathfrak{b}\) irgend zwei Moduln, so haben die beiden gleichzeitigen Congruenzen}
\[\omega\equiv\varrho\Mod{\mathfrak{a}}, \quad \omega\equiv\sigma\Mod{\mathfrak{b}} \tag{7}\] \NFolio{V94}{512}\emph{stets und nur dann gemeinsame Wurzeln \(\omega\), wenn}
\[\varrho\equiv\sigma\Mod{\mathfrak{a}+\mathfrak{b}} \tag{8}\]
\emph{ist, und alle diese Wurzeln, d. h. alle den beiden Classen \(\mathfrak{a}+\varrho\), \(\mathfrak{b}+\sigma\) gemeinsamen Zahlen \(\omega\) bilden eine bestimmte Classe in Bezug auf den Modul \(\mathfrak{a}-\mathfrak{b}\).}

In der That, wenn eine Zahl \(\omega\) den Congruenzen (7) genügt, so sind die Zahlen \(\omega-\varrho\), \(\omega-\sigma\), also auch ihre Differenz in \(\mathfrak{a}+\mathfrak{b}\) enthalten, d. h. die Bedingung (8) ist erfüllt. Umgekehrt, wenn dies der Fall ist, so giebt es zufolge der Definition von \(\mathfrak{a}+\mathfrak{b}\) eine Zahl \(\alpha\) in \(\mathfrak{a}\) und eine Zahl \(\beta\) in \(\mathfrak{b}\), deren Summe \(\alpha+\beta=\varrho-\sigma\) ist, und dann erfüllt die Zahl \(\omega=\varrho-\alpha=\sigma+\beta\) die Congruenzen (7). Genügt ferner \(\omega'\) denselben Congruenzen (7), so ist \(\omega'-\omega\) in \(\mathfrak{a}\) und \(\mathfrak{b}\), also in \(\mathfrak{a}-\mathfrak{b}\) enthalten, mithin \(\omega'\equiv\omega\Mod{\mathfrak{a}-\mathfrak{b}}\), und umgekehrt leuchtet ein, dass jede Zahl \(\omega'\) der Classe \(\omega+(\mathfrak{a}-\mathfrak{b})\) auch den Congruenzen (7) genügt, was zu beweisen war\Fn{Schwieriger gestaltet sich die Untersuchung, ob drei oder mehr gegebene Zahlclassen \(\mathfrak{a}+\varrho\), \(\mathfrak{b}+\sigma\), \(\mathfrak{c}+\tau \ldots\) gemeinsame Zahlen besitzen oder nicht; im ersteren Falle kann man diese Classen \emph{einig} nennen, und es leuchtet ein, dass ihre Gemeinheit, d. h. der Inbegriff aller ihnen gemeinsamen Zahlen, eine auf den Modul \(\mathfrak{a}-\mathfrak{b}-\mathfrak{c} \ldots\) bezügliche Classe ist.}.

IV. \emph{Ist \((\mathfrak{a}, \mathfrak{m})>0\), und \(\mathfrak{a}-\mathfrak{m}\) theilbar durch jeden der \(r\) Moduln \(\mathfrak{n}\), so ist die Anzahl aller derjenigen nach \(\mathfrak{m}\) incongruenten Zahlen \(\alpha\) in \(\mathfrak{a}\), die in keinem Modul \(\mathfrak{n}\) enthalten sind, gleich der Summendifferenz}
\[\sum(\mathfrak{n}', \mathfrak{m})-\sum(\mathfrak{n}'', \mathfrak{m}), \tag{9}\]
\emph{wo für \(\mathfrak{n}'\) der Modul \(\mathfrak{a}\) und jedes aus \(\mathfrak{a}\) und einer geraden Anzahl, für \(\mathfrak{n}''\) jedes aus \(\mathfrak{a}\) und einer ungeraden Anzahl von Moduln \(\mathfrak{n}\) gebildete kleinste Vielfache zu setzen ist.}

Denn wenn \(\omega\) irgend eine Zahl in \(\mathfrak{a}\) bedeutet, so ist nach dem Obigen die Classe \((\mathfrak{a}-\mathfrak{m})+\omega\) der Inbegriff aller der Zahlen in \(\mathfrak{a}\), welche \(\equiv\omega\Mod{\mathfrak{m}}\) sind, und \(\mathfrak{a}\) besteht aus \((\mathfrak{a}, \mathfrak{m})\) solchen Classen. Ist nun \(\mathfrak{a}-\mathfrak{m}>\mathfrak{n}\), und \(\omega\) in \(\mathfrak{n}\), also auch in \(\mathfrak{a}-\mathfrak{n}\) enthalten, so gilt dasselbe von allen Zahlen der Classe \((\mathfrak{a}-\mathfrak{m})+\omega\), und da \(\mathfrak{a}-\mathfrak{n}\) aus \((\mathfrak{a}-\mathfrak{n}, \mathfrak{m})\) solchen Classen besteht, so ist \((\mathfrak{a}, \mathfrak{m})-(\mathfrak{a}-\mathfrak{n}, \mathfrak{m})\) die Anzahl derjenigen nach \(\mathfrak{m}\) incongruenten Zahlen in \(\mathfrak{a}\), welche nicht in \(\mathfrak{n}\) enthalten sind. Mithin gilt unser Satz für den Fall \(r=1\), weil es dann nur \NFolio{V94}{513}einen Modul \(\mathfrak{n}'=\mathfrak{a}\), und nur einen Modul \(\mathfrak{n}''=\mathfrak{a}-\mathfrak{n}\) giebt. Nimmt man an, er sei für eine bestimmte Anzahl \(r\) von Moduln \(\mathfrak{n}\) allgemein bewiesen, und der Modul \(\mathfrak{p}\) gehe ebenfalls in \(\mathfrak{a}-\mathfrak{m}\) auf, so darf man \(\mathfrak{a}\) auch durch \(\mathfrak{a}-\mathfrak{p}\) ersetzen, weil \((\mathfrak{a}-\mathfrak{p}, \mathfrak{m})>0\), und weil der Modul \((\mathfrak{a}-\mathfrak{p})-\mathfrak{m}=\mathfrak{a}-\mathfrak{m}\), also durch jeden Modul \(\mathfrak{n}\) theilbar ist; zufolge (9) ist daher die Differenz
\[\sum(\mathfrak{n}'-\mathfrak{p}, \mathfrak{m})-\sum(\mathfrak{n}''-\mathfrak{p}, \mathfrak{m})\]
die Anzahl derjenigen, im Satze mit \(\alpha\) bezeichneten Zahlen, welche in \(\mathfrak{p}\) enthalten sind; zieht man dieselbe von der in (9) angegebenen Anzahl aller Zahlen \(\alpha\) ab, so erhält man die Differenz
\[\{\sum(\mathfrak{n}', \mathfrak{m})+\sum(\mathfrak{n}''-\mathfrak{p}, \mathfrak{m})\}-\{\sum(\mathfrak{n}'', \mathfrak{m})+\sum(\mathfrak{n}'-\mathfrak{p}, \mathfrak{m})\}\]
als Anzahl aller nicht in \(\mathfrak{p}\) enthaltenen Zahlen \(\alpha\), d. h. aller nach \(\mathfrak{m}\) incongruenten Zahlen in \(\mathfrak{a}\), welche in keinem der \((r+1)\) Moduln \(\mathfrak{n}\), \(\mathfrak{p}\) enthalten sind. Vergleicht man diesen Ausdruck mit (9), so ergiebt sich, dass unser Satz auch für die nächstfolgende Anzahl \((r+1)\), mithin allgemein gilt, was zu beweisen war.

Statt die vollständige Induction anzuwenden (wie in §. 11), kann man unseren Satz auch unmittelbar auf folgende Art beweisen. Wir schicken die Bemerkung voraus, dass die Anzahl der Moduln \(\mathfrak{n}'\) immer gleich der der Moduln \(\mathfrak{n}''\), nämlich \(=2^{r-1}\) ist; sondert man nämlich einen bestimmten Modul \(\mathfrak{n}\) aus, und bezeichnet mit \(\mathfrak{o}'\), \(\mathfrak{o}''\) resp. diejenigen \(\mathfrak{n}'\), \(\mathfrak{n}''\), zu deren Bildung \(\mathfrak{n}\) nicht mitwirkt, so besteht das System der Moduln \(\mathfrak{n}'\) aus den Moduln \(\mathfrak{o}'\), \(\mathfrak{o}''-\mathfrak{n}\), ebenso das System der Moduln \(\mathfrak{n}''\) aus den Moduln \(\mathfrak{o}'-\mathfrak{n}\), \(\mathfrak{o}''\), wodurch unsere Behauptung erwiesen ist\Fn{Wenn \(\mathfrak{n}\) in \(\mathfrak{a}\) aufgeht, also \(\mathfrak{o}'-\mathfrak{n}=\mathfrak{o}'\), \(\mathfrak{o}''-\mathfrak{n}=\mathfrak{o}''\) ist, so fällt das System der Moduln \(\mathfrak{n}'\) mit dem der Moduln \(\mathfrak{n}''\) zusammen, und folglich verschwindet die Differenz in (9), was damit übereinstimmt, dass es in diesem Falle selbstverständlich gar keine Zahl \(\alpha\) giebt. Aber man darf nicht umgekehrt aus der letzteren Thatsache schliessen, dass mindestens einer der Moduln \(\mathfrak{n}\) in \(\mathfrak{a}\) aufgeht (vergl. \Go{de-V94-s178}{§. 178}, IX).}. Lässt man nun \(\omega\) ein Restsystem von \(\mathfrak{a}\) nach \(\mathfrak{m}\) durchlaufen, und bezeichnet mit \(\omega'\), \(\omega''\) resp. die Anzahl der Moduln \(\mathfrak{n}'\), \(\mathfrak{n}''\), denen \(\omega\) angehört, so ist offenbar \(\sum\omega'=\sum(\mathfrak{n}', \mathfrak{m})\), \(\sum\omega''=\sum(\mathfrak{n}'', \mathfrak{m})\), also die in (9) angegebene Differenz \(=\sum(\omega'-\omega'')\). Da nun die Anzahl der Zahlen \(\alpha\) offenbar \(=\sum(\alpha'-\alpha'')\) ist, weil \(\alpha'=1\), \(\alpha''=0\), so wird unser Satz bewiesen sein, wenn wir zeigen, dass für jede andere Zahl \(\omega\) die Differenz \(\omega'-\omega''=0\), also \(\omega'=\omega''\) ist \NFolio{V94}{514}(vergl. §. 138). Bezeichnet man mit \(\mathfrak{p}\) diejenigen \(s\) Moduln \(\mathfrak{n}\), denen \(\omega\) angehört, und mit \(\mathfrak{p}'\), \(\mathfrak{p}''\) resp. diejenigen Moduln \(\mathfrak{n}'\), \(\mathfrak{n}''\), welche aus \(\mathfrak{a}\) und nur diesen Moduln \(\mathfrak{p}\) gebildet sind, so gehört \(\omega\) allen diesen Moduln \(\mathfrak{p}'\), \(\mathfrak{p}''\) und keinem anderen Modul \(\mathfrak{n}'\), \(\mathfrak{n}''\) an, und hieraus folgt nach der obigen Bemerkung \(\omega'=\omega''=2^{s-1}\), w. z. b. w.

\Head{\SecMark{V94-s172}{§ 172}§. 172.}
Von diesen allgemeinen Sätzen über die Beziehungen zwischen \emph{beliebigen} Moduln wenden wir uns jetzt zur Betrachtung der besonderen Erscheinungen, welche dann auftreten, wenn diese Moduln zum Theil oder alle \emph{endlich} sind (\Go{de-V94-s168}{§. 168}). Da jeder endliche Modul entweder \emph{eingliedrig} oder (nach (5) in \Go{de-V94-s169}{§. 169}) eine Summe von mehreren eingliedrigen Moduln ist, so gehen wir von dem folgenden Satze aus:

I. \emph{Jedes Vielfache \(\mathfrak{m}\) eines eingliedrigen Moduls \(\mathfrak{n}\) ist ebenfalls eingliedrig, und zwar ist}
\[\mathfrak{m}=(\mathfrak{n}, \mathfrak{m})\mathfrak{n}. \tag{1}\]

Um dies zu beweisen, setzen wir \(\mathfrak{z}=[1]\), \(\mathfrak{n}=\mathfrak{z}\omega\) und bemerken, dass jede in \(\mathfrak{m}\), also auch in \(\mathfrak{n}\) enthaltene Zahl ein Product \(x\omega\) ist, wo \(x\) eine Zahl in \(\mathfrak{z}\) bedeutet, und dass der Inbegriff \(\mathfrak{x}\) aller dieser Zahlen \(x\), welche durch Multiplication mit \(\omega\) in Zahlen des Moduls \(\mathfrak{m}\) verwandelt werden, offenbar ein durch \(\mathfrak{z}\) theilbarer Modul ist; zugleich ist \(\mathfrak{m}=\mathfrak{x}\omega\). Schliessen wir zunächst den Fall aus, wo \(\mathfrak{x}=0\) ist, und bezeichnen wir mit \(a\) die \emph{kleinste positive} Zahl in \(\mathfrak{x}\), so ergiebt sich leicht, dass \(\mathfrak{x}=a\mathfrak{z}\), also \(\mathfrak{m}=a\mathfrak{n}\) ist; denn wenn \(z\) jede Zahl in \(\mathfrak{z}\) bedeutet, so ist \(az\) in \(\mathfrak{x}\) enthalten, also \(a\mathfrak{z}>\mathfrak{x}\); umgekehrt lässt sich jede in \(\mathfrak{x}\) enthaltene Zahl \(x\) (nach §. 4 oder §. 17) in die Form \(x=az+y\) setzen\Fn{Dies ist die Grundlage aller Zahlentheorie.}, wo \(y\) eine der \(a\) Zahlen \(0\), \(1\), \(2 \ldots (a-1)\) bedeutet, und da \(y=x-az\) in \(\mathfrak{x}\) enthalten ist, so muss \(y=0\), \(x=az\), \(\mathfrak{x}>a\mathfrak{z}\), also wirklich \(\mathfrak{x}=a\mathfrak{z}\) sein\Fn{Offenbar ist dies selbst nur ein specieller Fall unseres Satzes.}. Da ferner irgend zwei Zahlen \(z_1\omega\), \(z_2\omega\) des Moduls \(\mathfrak{n}\) dann und nur dann congruent nach \(\mathfrak{m}\) sind, wenn ihre Differenz \((z_1-z_2)\omega\) in \(\mathfrak{m}\), also die Differenz \(z_1-z_2\) in \(\mathfrak{x}=a\mathfrak{z}\) enthalten ist, so bilden die \(a\) Zahlen
\[0, \omega, 2\omega \ldots (a-1)\omega \tag{2}\] \NFolio{V94}{515}ein \emph{Restsystem} von \(\mathfrak{n}\) nach \(\mathfrak{m}\); mithin ist
\[a=(\mathfrak{n}, \mathfrak{m}), \tag{3}\]
und da, wie wir oben gesehen haben, \(\mathfrak{m}=\mathfrak{x}\omega=a\mathfrak{n}\) ist, so ergiebt sich hieraus unser Satz (1). Offenbar gilt derselbe aber auch in dem bisher ausgeschlossenen Falle, wo \(\mathfrak{x}=0\) ist; dann ist nämlich \(\mathfrak{m}=\mathfrak{x}\omega=0\), und da je zwei verschiedenen ganzen rationalen Zahlen \(z_1\), \(z_2\) zwei Zahlen \(z_1\omega\), \(z_2\omega\) des Moduls \(\mathfrak{n}\) entsprechen, welche incongruent nach \(\mathfrak{m}\) sind, so ist (nach \Go{de-V94-s171}{§. 171}) auch \((\mathfrak{n}, \mathfrak{m})=0\), w. z. b. w.

Um zu zeigen, wie nützlich dieser Satz schon in den ersten Anfangsgründen der Zahlentheorie verwendet werden kann, leiten wir aus ihm zunächst den folgenden ab:

II. \emph{Jeder endliche, aus lauter rationalen Zahlen bestehende Modul \(\mathfrak{c}\) ist darstellbar als eingliedriger Modul.}

Besteht nämlich eine Basis von \(\mathfrak{c}\) aus \(m\) ganzen oder gebrochenen rationalen Zahlen \(c_1\), \(c_2 \ldots c_m\), die nicht alle verschwinden\Fn{Im entgegengesetzten Falle ist offenbar \(\mathfrak{c}=0=[0]\).}, so kann man bekanntlich eine natürliche Zahl \(b\) immer so wählen, dass die \(m\) Producte \(bc_1\), \(bc_2 \ldots bc_m\) \emph{ganze} Zahlen werden; da dieselben eine Basis des von Null verschiedenen Moduls \(b\mathfrak{c}\) bilden, so ist letzterer theilbar durch den eingliedrigen Modul \(\mathfrak{z}\), also \(b\mathfrak{c}=a\mathfrak{z}=[a]\), wo \(a\) eine natürliche Zahl bedeutet; setzt man noch \(a=bc\), so ist \(c\) eine positive rationale Zahl, und man erhält \(\mathfrak{c}=[c]\), w. z. b. w.

Nach der Bedeutung unserer Symbole besagt nun die eben bewiesene Gleichung
\[[c_1, c_2 \ldots c_m]=[c] \tag{4}\]
erstens, dass es \(m\) \emph{ganze} rationale Zahlen \(q_1\), \(q_2 \ldots q_m\) giebt, welche der Bedingung
\[c_1q_1+c_2q_2+\cdots+c_mq_m=c \tag{5}\]
genügen, und zweitens, dass
\[c_1=cp_1, c_2=cp_2 \ldots c_m=cp_m, \tag{6}\]
also
\[p_1q_1+p_2q_2+\cdots+p_mq_m=1 \tag{7}\]
ist, wo \(p_1\), \(p_2 \ldots p_m\) ebenfalls \emph{ganze} rationale Zahlen bedeuten. Da der Modul \([c]\) der grösste gemeinsame Theiler der \(m\) Moduln \([c_r]\) ist, so nennen wir die \emph{Zahl \(c\)} auch den \emph{grössten gemeinsamen} \NFolio{V94}{516}\emph{Theiler der \(m\) Zahlen \(c_r\)}, und offenbar ist die gewöhnliche Bedeutung dieses Wortes (§§. 6 und 24) hierin als specieller Fall enthalten. Ja es ist zweckmässig, diese Ausdrucksweise selbst auf den oben ausgeschlossenen Fall zu übertragen, wo die \(m\) Zahlen \(c_r\) sämmtlich verschwinden, und unter deren grösstem gemeinsamen Theiler die Zahl \(c=0\) zu verstehen, wodurch die Gleichung (4) erhalten bleibt.~---

Da, wenn \(\mathfrak{a}\), \(\mathfrak{n}\) irgend welche Moduln bedeuten, immer \((\mathfrak{n},\penalty300  \mathfrak{a})=(\mathfrak{n},\penalty300  \mathfrak{a}-\mathfrak{n})=(\mathfrak{a}+\mathfrak{n},\penalty300  \mathfrak{a})\) ist (\Go{de-V94-s171}{§. 171}), so können wir den in (1) enthaltenen Satz auch so aussprechen:

III. \emph{Ist \(\mathfrak{n}\) ein eingliedriger, und \(\mathfrak{a}\) ein beliebiger Modul, so ist}
\[\mathfrak{a}-\mathfrak{n}=(\mathfrak{n}, \mathfrak{a})\mathfrak{n}=(\mathfrak{a}+\mathfrak{n}, \mathfrak{a})\mathfrak{n}. \tag{8}\]

Derselbe dient zum Beweise des folgenden:

IV. \emph{Ist der letzte der drei Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{n}\) eingliedrig \(=[\omega]\), so kann man einen eingliedrigen Modul \(\mathfrak{n}'=[\alpha']\) so wählen, dass}
\[\mathfrak{a}-(\mathfrak{b}+\mathfrak{n})=(\mathfrak{a}-\mathfrak{b})+\mathfrak{n}' \tag{9}\]
\emph{wird.}

Dies lässt sich in der That immer auf folgende Weise erreichen. Setzen wir zur Abkürzung
\[(\mathfrak{n}, \mathfrak{a}+\mathfrak{b})=(\mathfrak{a}+\mathfrak{b}+\mathfrak{n}, \mathfrak{a}+\mathfrak{b})=a\text{\Sic{d127}} \tag{10}\]
so ist zufolge (8)
\[(\mathfrak{a}+\mathfrak{b})-\mathfrak{n}=a\mathfrak{n}=[a\omega]; \tag{11}\]
da nun \(a\omega\) in \(\mathfrak{a}+\mathfrak{b}\) enthalten ist, so kann man eine Zahl \(\alpha'\) in \(\mathfrak{a}\) und eine Zahl \(\beta'\) in \(\mathfrak{b}\) so wählen, dass
\[a\omega=\alpha'-\beta', \text{ also } \alpha'=\beta'+a\omega \tag{12}\]
wird, und wir wollen beweisen, dass der eingliedrige Modul \(\mathfrak{n}'=[\alpha']\) die Gleichung (9) erfüllt. Hierzu bezeichnen wir deren linke und rechte Seite resp. mit \(\mathfrak{p}\), \(\mathfrak{q}\), und wir haben zu zeigen, dass \(\mathfrak{p}\) durch \(\mathfrak{q}\), und \(\mathfrak{q}\) durch \(\mathfrak{p}\) theilbar ist. Das Erstere ergiebt sich daraus, das\Sic{d126} jede in \(\mathfrak{p}\) enthaltene Zahl von der Form \(\alpha=\beta+\nu\) ist, wo \(\alpha\), \(\beta\), \(\nu\) resp. Zahlen der Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{n}\) bedeuten; denn hieraus folgt zunächst, dass die Zahl \(\alpha-\beta=\nu\) in \((\mathfrak{a}+\mathfrak{b})-\mathfrak{n}\) enthalten, also zufolge (11) und (12) auch \(=x(\alpha'-\beta')\) ist, wo \(x\) eine ganze rationale Zahl bedeutet, und folglich ist die Zahl \(\mu=\alpha-x\alpha'=\beta-x\beta'\) in \(\mathfrak{a}-\mathfrak{b}\) enthalten; mithin ergiebt sich, dass jede in \(\mathfrak{p}\) enthaltene Zahl \(\alpha=\mu+x\alpha'\) auch in \(\mathfrak{q}\) enthalten, also wirklich \(\mathfrak{p}\) \emph{durch} \(\mathfrak{q}\) \emph{theilbar} ist. Umgekehrt leuchtet \NFolio{V94}{517}ein, dass \(\mathfrak{a}-\mathfrak{b}\) durch jeden der beiden Moduln \(\mathfrak{a}\) und \(\mathfrak{b}+\mathfrak{n}\), also auch durch \(\mathfrak{p}\) theilbar, und da dasselbe zufolge (12) von dem Modul \(\mathfrak{n}'=[\alpha']\) gilt, so muss auch der grösste gemeinsame Theiler von \(\mathfrak{a}-\mathfrak{b}\) und \(\mathfrak{n}'\), d. h. \(\mathfrak{q}\) \emph{durch} \(\mathfrak{p}\) \emph{theilbar} sein. Mithin ist \(\mathfrak{p}=\mathfrak{q}\), was zu beweisen war. Hieraus folgt der Satz:

V. \emph{Jedes Vielfache eines \(n\)-gliedrigen Moduls ist ein \(n\)-gliedriger Modul.}

Für eingliedrige Moduln ergiebt sich derselbe aus (1) oder (8). Da ferner, wenn \(n>1\), jeder \(n\)-gliedrige Modul \(\mathfrak{o}=\mathfrak{b}+\mathfrak{n}\) gesetzt werden kann, wo \(\mathfrak{n}\) eingliedrig, \(\mathfrak{b}\) aber \((n-1)\)-gliedrig ist, und da wir annehmen dürfen, der Satz sei schon für jedes Vielfache \(\mathfrak{a}-\mathfrak{b}\) von \(\mathfrak{b}\) bewiesen, so folgt aus (9), dass er auch für jedes Vielfache \(\mathfrak{a}-\mathfrak{o}\) von \(\mathfrak{o}\), also allgemein gilt, w. z. b. w.

Es ist aber von Wichtigkeit, wenn irgend ein \(n\)-gliedriger Modul
\[\mathfrak{o}=[\omega_1, \omega_2 \ldots \omega_n] \tag{13}\]
gegeben ist, die Basis des Vielfachen \(\mathfrak{a}-\mathfrak{o}\) nach den in (10) und (12) enthaltenen Vorschriften wirklich herzustellen. Zu diesem Zweck setzen wir, wenn \(r\) irgend eine Zahl aus der Reihe \(1\), \(2 \ldots n\) ist,
\[\mathfrak{o}_r=[\omega_1, \omega_2 \ldots \omega_r], \tag{14}\]
und wenden den Satz (9) auf das Beispiel \(\mathfrak{b}=\mathfrak{o}_{r-1}\), \(\omega=\omega_r\) an, woraus \(\mathfrak{n}=[\omega_r]\), \(\mathfrak{b}+\mathfrak{n}=\mathfrak{o}_r\) folgt; bezeichnen wir zugleich die Basis \(\alpha'\) des Moduls \(\mathfrak{n}'\) mit \(\alpha_r\), so erhalten wir:
\[\mathfrak{a}-\mathfrak{o}_r=(\mathfrak{a}-\mathfrak{o}_{r-1})+[\alpha_r],\]
und da \(\mathfrak{o}_n=\mathfrak{o}\), \(\mathfrak{o}_0=0\) zu setzen ist, so ergiebt sich:
\[\mathfrak{a}-\mathfrak{o}=\sum[\alpha_r]=[\alpha_1, \alpha_2 \ldots \alpha_n]. \tag{15}\]
Um die Zahlen \(\alpha_r\) zu bestimmen, setzen wir nach (10):
\[(\mathfrak{a}+\mathfrak{o}_r, \mathfrak{a}+\mathfrak{o}_{r-1})=a_r^{(r)}; \tag{16}\]
dann folgt aus (12), weil \(\beta'\) in \(\mathfrak{b}\), d. h. in \(\mathfrak{o}_{r-1}\) enthalten ist, die Darstellung:
\[\alpha_r=a_1^{(r)}\omega_1+a_2^{(r)}\omega_2+\cdots+a_{r-1}^{(r)}\omega_{r-1}+a_r^{(r)}\omega_r, \tag{17}\]
wo alle Coefficienten \(a_s^{(r)}\) ganze rationale Zahlen bedeuten, und \(a_s^{(r)}=0\) ist, wenn \(s>r\). Multiplicirt man die \(n\) Gleichungen (16) mit einander und bedenkt, dass \(\mathfrak{a}+\mathfrak{o}_r\) ein Theiler von \NFolio{V94}{518}\(\mathfrak{a}+\mathfrak{o}_{r-1}\) ist, so ergiebt sich mit Rücksicht auf die Sätze (5), (3), (2) in \Go{de-V94-s171}{§. 171} die wichtige Beziehung:
\[(\mathfrak{a}+\mathfrak{o}, \mathfrak{a})=(\mathfrak{o}, \mathfrak{a})=(\mathfrak{o}, \mathfrak{a}-\mathfrak{o})=a_1'a_2'' \ldots a_n^{(n)}, \tag{18}\]
wo das Product rechter Hand zugleich die \emph{Determinante} der \(n^2\) Coefficienten \(a_s^{(r)}\) ist. Diese Zahl \((\mathfrak{o}, \mathfrak{a})\) ist von Null verschieden, wenn keine der \(n\) Zahlen \(a_r^{(r)}\) in (16) verschwindet, und bedeutet dann die Anzahl der in \(\mathfrak{o}\) enthaltenen, nach \(\mathfrak{a}\) incongruenten Zahlen \(\omega'\); erinnert man sich der Bedeutung des obigen Restsystems (2), und lässt \(x_1\), \(x_2 \ldots x_n\) alle ganzen Zahlen durchlaufen, welche den Bedingungen
\[0\leqq x_r<a_r^{(r)} \tag{19}\]
genügen, so folgt aus den genannten Sätzen des vorigen Paragraphen leicht, dass die entsprechenden Zahlen
\[\omega'=x_1\omega_1+x_2\omega_2+\cdots+x_n\omega_n \tag{20}\]
ein \emph{Restsystem von} \(\mathfrak{o}\) \emph{nach} \(\mathfrak{a}\) bilden\Fn{Vergl. das Beispiel in \Go{de-V94-s159}{§. 159}, S. 445 bis 447.}.~---

Die in (4) enthaltene Zurückführung einer mehrgliedrigen Basis auf eine eingliedrige bildet nur einen besonderen Fall eines sehr wichtigen allgemeinen Satzes, in welchem der Begriff des endlichen Moduls sich mit dem des \emph{irreducibelen Systems} (\Go{de-V94-s164}{§. 164}) verbindet; wir bemerken aber (wie schon am Schluss von \Go{de-V94-s167}{§. 167}), dass dieser letztere Begriff hier und in der Folge stets auf den Körper der \emph{rationalen} Zahlen zu beziehen ist. Unser Satz lautet:

VI. \emph{Jeder endliche, von Null verschiedene Modul besitzt eine irreducibele Basis.}

Um dies zu beweisen, nehmen wir an, es liege ein \(m\)-gliedriger Modul
\[\mathfrak{a}=[\mu_1, \mu_2 \ldots \mu_m] \tag{21}\]
mit einer \emph{reducibelen} Basis vor, welche aus \(m\) Zahlen \(\mu_s\) besteht, die nicht alle verschwinden. Bedeutet nun \(n\) die \emph{grösste} Anzahl von einander unabhängiger Zahlen, die man aus diesen \(m\) Zahlen \(\mu_s\) und folglich (nach \Go{de-V94-s164}{§. 164}) aus dem Modul \(\mathfrak{a}\) auswählen kann, so lassen sie sich sämmtlich in der Form
\[\mu_s=c_1^{(s)}\omega_1+c_2^{(s)}\omega_2+\cdots+c_n^{(s)}\omega_n \tag{22}\]
darstellen, wo die \(n\) Zahlen \(\omega_r\) ein irreducibeles System bilden, \NFolio{V94}{519}und die \(mn\) Coefficienten \(c_r^{(s)}\) ganze rationale Zahlen sind; denn da wir annehmen dürfen, dass z. B. die ersten \(n\) Zahlen \(\mu_1\), \(\mu_2 \ldots \mu_n\) ein irreducibeles System bilden, so ist jede der \(m\) Zahlen \(\mu_s\), weil sie mit jenen ein reducibeles System bildet, von der Form
\[\mu_s=e_1^{(s)}\mu_1+e_2^{(s)}\mu_2+\cdots+e_n^{(s)}\mu_n,\]
wo die \(mn\) Coefficienten \(e_r^{(s)}\) rationale, im Allgemeinen gebrochene Zahlen bedeuten; nun kann man immer eine natürliche Zahl \(c\) so wählen, dass alle Producte \(ce_r^{(s)}\) ganze Zahlen \(c_r^{(s)}\) werden, und wenn man
\[\mu_1=c\omega_1, \mu_2=c\omega_2 \ldots \mu_n=c\omega_n\]
setzt, so nehmen die vorhergehenden Gleichungen wirklich die Form (22) an, und die \(n\) Zahlen \(\omega_r\) bilden ebenfalls ein irreducibeles System. Nachdem dies nachgewiesen ist, leuchtet ein, dass der Modul \(\mathfrak{a}\) durch den \(n\)-gliedrigen Modul (13) theilbar und folglich selbst ein \(n\)-gliedriger Modul von der Form (15) ist, dessen Basis aus \(n\) Zahlen \(\alpha_r\) von der Form (17) besteht und gewiss \emph{irreducibel} ist, weil sonst je \(n\) Zahlen in \(\mathfrak{a}\) ein reducibeles System bilden würden, w. z. b. w.

An den Beweis des vorstehenden Satzes knüpfen wir die folgende Beschreibung eines einfachen Verfahrens\Fn{Die Kenntniss desselben ist unerlässlich für Diejenigen, welche bestimmte Beispiele in der Theorie der Moduln und Ideale zu berechnen haben. Vergl. \Go{de-V94-s176}{§. 176}.}, durch welches man die aus \(m\) \emph{gegebenen} Zahlen \(\mu_s\) von der Form (22) bestehende Basis des Moduls \(\mathfrak{a}\) in eine irreducibele, aus \(n\) Zahlen \(\alpha_r\) von der Form (17) bestehende Basis überführen kann. Die \(m\) Coefficienten \(c_n'\), \(c_n'' \ldots c_n^{(m)}\), mit welchen die letzte Zahl \(\omega_n\) in den \(m\) Gleichungen (22) multiplicirt ist, können gewiss nicht alle verschwinden, weil sonst (nach \Go{de-V94-s164}{§. 164}, III) schon je \(n\) der \(m\) Zahlen \(\mu_s\) ein reducibeles System bilden würden; sind nun von diesen \(m\) Coefficienten \(c_n^{(s)}\) \emph{mindestens zwei} von Null verschieden, z. B. \(c_n'\) und \(c_n''\), und ist (absolut genommen) \(c_n'\geqq c_n''\), so kann man (nach §. 4) die ganze rationale Zahl \(x\) so wählen, dass \(c_n'+xc_n''<c_n''\), also auch \(<c_n'\) wird. Nun bleibt offenbar der Modul \(\mathfrak{a}\) in (21) ungeändert, wenn man das erste Glied \(\mu_1\) seiner Basis durch \(\mu_1+x\mu_2\) ersetzt, alle anderen \(\mu_2\), \(\mu_3 \ldots \mu_m\) aber beibehält, d. h. es ist
\[\mathfrak{a}=[\mu_1, \mu_2 \ldots \mu_m]=[\mu_1+x\mu_2, \mu_2 \ldots \mu_m]; \tag{23}\]
hiermit ist das System der \(mn\) Coefficienten \(c_r^{(s)}\) in (22) nur insofern \NFolio{V94}{520}abgeändert, als an Stelle der \(n\) Coefficienten \(c_r'\) die Coefficienten \(c_r'+xc_r''\) getreten sind, und von diesen ist der letzte \(c_n'+xc_n''\) absolut \emph{kleiner} als der frühere \(c_n'\). Durch wiederholte Anwendung solcher elementaren Transformationen (23) wird man endlich zu einer neuen Basis von \(m\) Gliedern gelangen, von denen \(m-1\) in dem nach (14) mit \(\mathfrak{o}_{n-1}\) zu bezeichnenden Modul enthalten sind, während ein einziges Glied \(\alpha_n\) von der Form (17) ist, und zwar kann man den Coefficienten \(a_n^{(n)}\), welcher offenbar der grösste gemeinsame Theiler der \(m\) Coefficienten \(c_n^{(s)}\) ist, \emph{positiv} annehmen, weil \(\alpha_n\) auch durch \(-\alpha_n\) ersetzt werden darf. In derselben Weise kann man nun, indem man \(\alpha_n\) ungeändert lässt, die übrigen, in \(\mathfrak{o}_{n-1}\) enthaltenen \(m-1\) Glieder der neuen Basis transformiren, bis alle Coefficienten von \(\omega_{n-1}\) mit Ausnahme eines einzigen \(a_{n-1}^{(n-1)}\) verschwinden, welcher in einem Gliede \(\alpha_{n-1}\) auftritt. Durch Fortsetzung dieses Verfahrens gelangt man endlich zu einer Basis von \(m\) Gliedern, unter denen sich \(n\) Zahlen \(\alpha_r\) von der Form (17) befinden, während die übrigen \(m-n\) Glieder \(=0\) sind und deshalb gänzlich unterdrückt werden dürfen.

Nachdem auf diese Weise die Basis (22) wirklich durch eine Kette elementarer Transformationen (23), von denen sich mehrere auch gleichzeitig ausführen lassen, in eine Basis (17) übergeführt ist, in welcher die \(n\) Coefficienten \(a_r^{(r)}\) (nach \Go{de-V94-s164}{§. 164}, III) von Null verschieden sind und als positiv angenommen werden dürfen, während alle Coefficienten \(a_s^{(r)}=0\) sind, in denen \(s>r\), kann man offenbar durch fernere Anwendung von elementaren Transformationen (23) noch erreichen, dass alle anderen Coefficienten, in denen \(s<r\), der Bedingung \(0\leqq a_s^{(r)}<a_s^{(s)}\) genügen, und man überzeugt sich leicht, dass hierdurch das System der Coefficienten \(a_s^{(r)}\) vollständig bestimmt ist, dass also der Modul \(\mathfrak{a}\) nur eine \emph{einzige} solche Basis besitzt. Ausserdem leuchtet ein, dass das ganze Verfahren auch auf den Fall anwendbar ist, wo \(m=n\), also der Modul \(\mathfrak{a}\) schon in (21) durch eine irreducibele Basis dargestellt ist. Ein Beispiel, auf welches wir später (in \Go{de-V94-s176}{§. 176}) zurückkommen werden, möge zur Erläuterung dienen:
\[\begin{aligned} &[21\omega_1, 12\omega_1+3\omega_2, 14\omega_1+7\omega_2, 3\omega_1+6\omega_2] \\ &=[21\omega_1, 12\omega_1+3\omega_2, -10\omega_1+\omega_2, -21\omega_1] \\ &=[21\omega_1, 42\omega_1, -10\omega_1+\omega_2, -21\omega_1] \\ &=[21\omega_1, 0, -10\omega_1+\omega_2, 0] \\ &=[21\omega_1, -10\omega_1+\omega_2]=[21\omega_1, 11\omega_1+\omega_2] \end{aligned}\] \NFolio{V94}{521}Aehnlich findet man:
\[\begin{aligned} &[21\omega_1, 7\omega_1+7\omega_2, 9\omega_1+3\omega_2, -2\omega_1+4\omega_2]=[21\omega_1, 10\omega_1+\omega_2] \\ &[3\omega_1, \omega_1+\omega_2, 2\omega_1+\omega_2, -\omega_1+\omega_2]=[\omega_1, \omega_2] \\ &[7\omega_1, 3\omega_1+\omega_2, 4\omega_1+\omega_2, \omega_1+\omega_2]=[\omega_1, \omega_2] \\ &[\omega_1+2\omega_2, -10\omega_1+\omega_2]=[21\omega_1, 11\omega_1+\omega_2] \\ &[\omega_1-2\omega_2, 10\omega_1+\omega_2]=[21\omega_1, 10\omega_1+\omega_2]. \end{aligned}\]

Wenn nun ein Modul \(\mathfrak{a}\), welcher durch (21) und (22) als Vielfaches des Moduls \(\mathfrak{o}\) in (13) dargestellt wird, durch das angegebene Verfahren in die Form (15) übergeführt ist, so folgt aus (18) auch der Werth der \emph{Classenanzahl} \((\mathfrak{o}, \mathfrak{a})\); aber es ist sehr wichtig, dass man dieselbe auch \emph{unmittelbar} aus den Coefficienten \(c_r^{(s)}\) in (22), nämlich durch die aus ihnen gebildeten \emph{Determinanten} \(n^{\text{ten}}\) Grades bestimmen kann. Bedeutet \(\sigma\) irgend eine Combination von \(n\) der \(m\) Zahlen \(s=1, 2 \ldots m\), so wollen wir mit \(C(\sigma)\) die entsprechende Determinante bezeichnen, welche aus den \(n^2\) zugehörigen Coefficienten \(c_r^{(s)}\) gebildet und natürlich eine ganze rationale Zahl ist; die Anzahl dieser Combinationen \(\sigma\) und Determinanten \(C(\sigma)\) ist bekanntlich
\[=\frac{m(m-1) \ldots (m-n+1)}{1 . 2 \ldots n}.\]
Wie verändern sich nun diese Determinanten bei der in (23) dargestellten Transformation der Basis? Bezeichnet man mit \(\sigma_1\) alle diejenigen Combinationen \(\sigma\), in denen die Zahl \(1\), aber nicht \(2\) auftritt, und mit \(\sigma_2\) alle anderen Combinationen, so leuchtet ein, dass, wenn \(\mu_1\) durch \(\mu_1+x\mu_2\) ersetzt wird, alle Determinanten \(C(\sigma_2)\) ungeändert bleiben, während \(C(\sigma_1)\) in eine Summe von der Form \(C(\sigma_1)+xC(\sigma_2)\) übergeht. Hieraus folgt offenbar, dass der \emph{grösste gemeinsame Theiler \(C\) aller Determinanten \(C(\sigma)\)} vor wie nach der Transformation (23) derselbe ist und folglich bis zum Schlusse des ganzen Verfahrens ungeändert erhalten bleibt. Da nun die letzte Basis aus den \(n\) Zahlen \(\alpha_r\) in (17) und aus \(m-n\) Nullen besteht, so giebt es nur noch eine einzige von Null verschiedene Determinante (18), und folglich ist
\[(\mathfrak{o}, \mathfrak{a})=C. \tag{24}\]

Bei dem Beweise dieses Satzes haben wir eben nur die einfachsten Sätze über Determinanten benutzt; zu demselben Resultate gelangt man auch auf folgendem Wege, der etwas tiefere Kenntnisse voraussetzt. Die doppelte Darstellung desselben Moduls \(\mathfrak{a}\) \NFolio{V94}{522}durch (21) und (15) ist nach der Bedeutung unserer Symbole nur ein kurzer Ausdruck dafür, dass \(m\) Gleichungen
\[\mu_s=p_1^{(s)}\alpha_1+p_2^{(s)}\alpha_2+\cdots+p_n^{(s)}\alpha_n \tag{25}\]
und \(n\) Gleichungen
\[\alpha_r=q_r'\mu_1+q_r''\mu_2+\cdots+q_r^{(m)}\mu_m \tag{26}\]
bestehen, wo alle Coefficienten \(p_r^{(s)}\) und \(q_r^{(s)}\) ganze rationale Zahlen bedeuten\Fn{Das oben beschriebene Verfahren liefert durch Zusammensetzung aller Transformationen (23) und deren Umkehrung immer ein solches System von Coefficienten \(p\), \(q\); die allgemeinste Lösung der Aufgabe, alle solche Systeme zu finden, besteht in der Verallgemeinerung einer Methode, welche von \Name{Gauss} in einigen besonderen Fällen angewendet ist (D. A. artt. 234, 236, 279). Der Fall \(n=1\) ist oben schon in den Gleichungen (4) bis (7) behandelt.}. Da nun die \(n\) Zahlen \(\alpha_r\) ein irreducibeles System bilden, so ergiebt sich durch Substitution von (25) in (26), dass die Summe
\[p_t'q_r'+p_t''q_r''+\cdots+p_t^{(m)}q_r^{(m)}=1 \text{ oder } =0 \tag{27}\]
ist, je nachdem die in der Reihe \(1\), \(2 \ldots n\) enthaltenen Zahlen \(t\), \(r\) gleich oder verschieden sind. Hieraus folgt nach einem bekannten Satze der Determinanten-Theorie die Gleichung
\[\sum P(\sigma)Q(\sigma)=1, \tag{28}\]
wo \(\sigma\) jede Combination von \(n\) der \(m\) Zahlen \(s=1, 2 \ldots m\) durchläuft, und \(P(\sigma)\), \(Q(\sigma)\) die zugehörigen, aus den Coefficienten \(p_r^{(s)}\), \(q_r^{(s)}\) gebildeten Determinanten \(n^{\text{ten}}\) Grades bedeuten; mithin sind die Determinanten \(P(\sigma)\) --- und ebenso die Determinanten \(Q(\sigma)\) --- \emph{Zahlen ohne gemeinsamen Theiler}. Substituirt man ferner (17) in (25), so folgt durch Vergleichung mit (22):
\[c_r^{(s)}=p_1^{(s)}a_r'+p_2^{(s)}a_r''+\cdots+p_n^{(s)}a_r^{(n)}, \tag{29}\]
und hieraus mit Rücksicht auf (18):
\[C(\sigma)=(\mathfrak{o}, \mathfrak{a})P(\sigma), \tag{30}\]
wodurch unser Satz (24) abermals bewiesen ist.

Wir wenden uns nun noch zu dem wichtigen Fall \(m=n\) und sprechen den besonderen, in (24) enthaltenen Satz\Fn{Wenn unter den Elementen \(c_r^{(s)}\) der Determinante \(C\) sich auch \emph{gebrochene} rationale Zahlen befinden, also \(\mathfrak{a}\) \emph{nicht} theilbar durch \(\mathfrak{o}\) ist, so gilt der allgemeinere Satz \((\mathfrak{o}, \mathfrak{a})=\pm(\mathfrak{a}, \mathfrak{o})C\), und zwar ist der umgekehrte Werth von \((\mathfrak{a}, \mathfrak{o})\) vollständig bestimmt als der grösste gemeinsame Theiler der Determinante \(C\) und aller ihrer Unterdeterminanten, zu denen auch die Zahl 1 als Determinante \(0^{\text{ten}}\) Grades zu rechnen ist; dies ergiebt sich leicht aus den obigen Sätzen durch Betrachtung des Moduls \(\mathfrak{a}+\mathfrak{o}\). Ist endlich \(C=0\), so bilden die \(n\) Zahlen \(\mu_s\) ein reducibeles System, und die Gleichung (31) bleibt gültig.} so aus:

\NFolio{V94}{523}VII. \emph{Sind die irreducibelen Basen zweier \(n\)-gliedrigen Moduln}
\[\mathfrak{o}=[\omega_1, \omega_2 \ldots \omega_n], \mathfrak{a}=[\mu_1, \mu_2 \ldots \mu_n]\]
\emph{durch \(n\) Gleichungen von der Form}
\[\mu_s=c_1^{(s)}\omega_1+c_2^{(s)}\omega_2+\cdots+c_n^{(s)}\omega_n\]
\emph{mit einander verbunden, wo die Coefficienten \(c_r^{(s)}\) ganze rationale Zahlen bedeuten, so ist deren Determinante}
\[C=\pm(\mathfrak{o}, \mathfrak{a}). \tag{31}\]

Wir schliessen diesen, der Modultheorie gewidmeten Abschnitt mit der folgenden Betrachtung. Es leuchtet ein, dass jeder von Null verschiedene Modul \(\mathfrak{n}\) --- mag er endlich sein oder nicht --- unendlich viele verschiedene Vielfache \(\mathfrak{m}\) besitzt, und dass man sogar unendliche Ketten von solchen Vielfachen \(\mathfrak{m}\), \(\mathfrak{m}_1\), \(\mathfrak{m}_2 \ldots\) bilden kann, deren jedes ein \emph{echter Theiler} des nächstfolgenden ist; denn wenn \(\omega\) eine beliebige, von Null verschiedene Zahl in \(\mathfrak{n}\) bedeutet, so bilden die Moduln \([\omega]\), \([2\omega]\), \([4\omega]\), \([8\omega] \ldots\) offenbar eine solche Kette. Es wird daher auf den ersten Blick vielleicht auffallen, dass ein \emph{endlicher} Modul \(\mathfrak{n}\) keine unendliche Kette von Vielfachen \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\mathfrak{a}_3 \ldots\) besitzen kann, in welcher jeder Modul ein \emph{echtes Vielfaches} des nächstfolgenden wäre. In der That besteht folgender Satz, von welchem wir bald (in \Go{de-V94-s173}{§. 173}) eine wichtige Anwendung machen werden:

VIII. \emph{Sind alle Moduln der unendlichen Kette \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\mathfrak{a}_3 \ldots\) theilbar durch den endlichen Modul \(\mathfrak{n}\), und ist jeder von ihnen theilbar durch den nächstfolgenden, so sind von einer bestimmten Stelle an alle folgenden Moduln \(\mathfrak{a}_n\), \(\mathfrak{a}_{n+1}\), \(\mathfrak{a}_{n+2} \ldots\) mit einander identisch.}

Denn der grösste gemeinsame Theiler aller dieser Moduln \(\mathfrak{a}\), den man (nach \Go{de-V94-s169}{§. 169}) zweckmässig durch \(\mathfrak{a}_\infty\) bezeichnen kann, ist theilbar durch ihren gemeinsamen Theiler \(\mathfrak{n}\), mithin ebenfalls ein endlicher Modul \([\alpha_1, \alpha_2 \ldots \alpha_m]\), und da jede in \(\mathfrak{a}_\infty\) enthaltene Zahl auch in einem Modul \(\mathfrak{a}_r\) und folglich in allen folgenden \(\mathfrak{a}_{r+1}\), \(\mathfrak{a}_{r+2} \ldots\) enthalten ist, so muss es auch einen solchen Modul \(\mathfrak{a}_n\) geben, welcher die sämmtlichen \(m\) Zahlen \(\alpha_1\), \(\alpha_2 \ldots \alpha_m\) enthält, aus denen \NFolio{V94}{524}die Basis von \(\mathfrak{a}_\infty\) besteht; dann ist \(\mathfrak{a}_\infty\) theilbar durch \(\mathfrak{a}_n\), und da umgekehrt \(\mathfrak{a}_n\) durch \(\mathfrak{a}_\infty\) theilbar ist, so muss \(\mathfrak{a}_n\) und ebenso jeder folgende Modul \(\mathfrak{a}_{n+1}\), \(\mathfrak{a}_{n+2} \ldots\) mit \(\mathfrak{a}_\infty\) identisch sein, w. z. b. w.

\Head{\SecMark{V94-s173}{§ 173}§. 173.}
Wir nennen, wie schon früher (am Schluss von \Go{de-V94-s167}{§. 167}) bemerkt ist, eine Zahl \(\omega\) eine \emph{algebraische Zahl} schlechthin, wenn die hinreichend weit fortgesetzte Reihe der Potenzen \(1\), \(\omega\), \(\omega^2 \ldots \omega^{n-1}\), \(\omega^n\) ein \emph{reducibeles} System bildet, d,\Sic{d128} h. wenn \(\omega\) einer Gleichung von der Form
\[\omega^n+a_1\omega^{n-1}+\cdots+a_{n-1}\omega+a_n=0 \tag{1}\]
genügt, deren Coefficienten \(a_r\) \emph{rationale} Zahlen sind. Indem wir uns jetzt dem eigentlichen Gegenstande unserer Untersuchung zuwenden, theilen wir den unendlichen Körper aller algebraischen Zahlen in zwei wesentlich verschiedene Theile ein: wir nennen eine solche Zahl \(\omega\) eine \emph{ganze algebraische Zahl} oder kürzer eine \emph{ganze Zahl}\Fn{Vergl. \Go{de-V71-s160}{§. 160} der \emph{zweiten} Auflage dieses Werkes (1871); ob dieselben Benennungen schon früher in diesem Sinne gebraucht sind, ist mir nicht bekannt.}, wenn sie einer Gleichung von der Form (1) genügt, deren höchster Coefficient \(=1\), und deren übrige Coefficienten \(a_r\) \emph{ganze} rationale Zahlen sind; jede andere algebraische Zahl soll eine \emph{gebrochene Zahl} heissen.

Vor Allem müssen wir uns versichern, dass der neue, erweiterte Begriff der ganzen Zahl mit dem alten, engeren Sinne desselben Wortes niemals in Widerspruch gerathen kann. Bezeichnen wir auch ferner mit \(\mathfrak{z}\) den Inbegriff \([1]\) aller ganzen rationalen Zahlen, so leuchtet zunächst ein, dass jede solche Zahl \(a\) auch eine ganze algebraische Zahl \(\omega\), nämlich die Wurzel der Gleichung \(\omega-a=0\) ist; wir müssen aber auch umgekehrt beweisen, dass jede ganze algebraische Zahl \(\omega\), welche zugleich dem Körper \(R\) der rationalen Zahlen angehört, auch in \(\mathfrak{z}\) enthalten ist. Dies geschieht leicht auf folgende Weise. Da \(\omega\) eine ganze algebraische Zahl ist, so genügt sie einer Gleichung von der Form (1) mit ganzen rationalen Coefficienten \(a_r\); da sie zugleich rational, also ein Quotient ist, dessen Zähler \(b\) und Nenner \(c\) in \(\mathfrak{z}\) enthalten und zwar relative Primzahlen sind, so \NFolio{V94}{525}ergiebt sich durch Multiplication der Gleichung (1) mit \(c^n\), dass die Potenz \(b^n\), welche ebenfalls relative Primzahl zu \(c\) ist, durch \(c\) theilbar ist; mithin muss \(c=\pm 1\), also \(\omega=\pm b\) sein, w. z. b. w.

Genau auf dieselbe Weise würde sich zeigen lassen, dass jede ganze algebraische Zahl \(\omega\), welche dem in \Go{de-V94-s159}{§. 159} behandelten Körper \(J\) angehört, nothwendig eine ganze complexe Zahl, d. h. in dem Modul \([1, i]\) enthalten ist, und umgekehrt leuchtet ein, dass jede solche ganze complexe Zahl \(\omega=x+yi\) eine Wurzel der Gleichung
\[\omega^2-2x\omega+(x^2+y^2)=0\]
und folglich eine ganze algebraische Zahl ist.

Um jedes Missverständniss zu verhüten, bemerken wir ferner, dass, wenn unter den rationalen Coefficienten \(a_r\) in (1) sich auch gebrochene Zahlen befinden, dennoch \(\omega\) eine ganze Zahl sein, also einer anderen Gleichung mit lauter ganzen Coefficienten genügen kann. So z. B. genügt die Zahl \(\omega=\sqrt{2}=1, 414 \ldots\) der Gleichung
\[\omega^3+1/2\omega^2-2\omega-1=0,\]
in welcher ein Coefficient gebrochen ist; sie genügt aber auch der Gleichung \(\omega^2-2=0\) und ist folglich eine ganze Zahl. Doch werden wir am Schlusse dieses Paragraphen beweisen, dass die Gleichung (1), wenn sie eine ganze Wurzel \(\omega\) besitzt und zugleich \emph{irreducibel} ist, nothwendig lauter \emph{ganze} Coefficienten \(a_r\) haben muss; und aus diesem Satze folgt offenbar wieder das, was wir eben über die ganzen Zahlen der Körper \(R\) und \(J\) bemerkt haben.

Wenn aber \(\omega\) eine gebrochene Zahl ist, und folglich die Coefficienten \(a_r\) der Gleichung (1) nicht alle ganz sind, so kann man eine natürliche Zahl \(c\) so wählen, dass die Producte \(ca_r\), also auch die Producte \(b_r=a_rc^r\) ganze Zahlen werden; multiplicirt man nun (1) mit \(c^n\) und setzt \(c\omega=\beta\), so erhält man
\[\beta^n+b_1\beta^{n-1}+\cdots+b_{n-1}\beta+b_n=0,\]
und folglich ist \(\beta\) eine ganze Zahl. Wir können daher folgenden Satz aussprechen:

I. \emph{Jede gebrochene Zahl lässt sich durch Multiplication mit einer natürlichen Zahl in eine ganze Zahl verwandeln.}

Unsere obige Erklärung einer ganzen Zahl lässt sich nun, wenn man die Begriffe und Bezeichnungen der vorausgeschickten \NFolio{V94}{526}Theorie der \emph{Moduln} zuzieht, in mehrere Formen bringen, die für die nächsten Beweisführungen von grossem Nutzen sind. Setzen wir zur Abkürzung den aus einer \emph{beliebigen} Zahl \(\omega\) gebildeten \(m\)-gliedrigen Modul
\[[\omega^{m-1}, \omega^{m-2} \ldots \omega, 1]=(\omega)_m, \tag{2}\]
so ist \((\omega)_m\) \emph{stets theilbar durch} \((\omega)_{m+1}=[\omega^m]+(\omega)_m\); ist aber \(\omega\) eine \emph{ganze} Zahl, also eine Wurzel einer Gleichung von der Form (1) mit ganzen rationalen Coefficienten \(a_r\), so ist \(\omega^n\) in \((\omega)_n\) enthalten, also \((\omega)_{n+1}\) \emph{theilbar durch} \((\omega)_n\), und folglich
\[(\omega)_n=(\omega)_{n+1}; \tag{3}\]
umgekehrt folgt aus einer solchen Identität (3) offenbar, dass \(\omega\) einer Gleichung (1) mit ganzen rationalen Coefficienten \(a_r\) genügt, also eine \emph{ganze} Zahl ist. Zugleich leuchtet ein, dass dann auch alle folgenden Moduln \((\omega)_{n+2}\), \((\omega)_{n+3} \ldots\) mit \((\omega)_n\) identisch sind.

Ein endlicher, von Null verschiedener Modul \(\mathfrak{a}\) soll im Folgenden eine \emph{Hülle der Zahl} \(\omega\) heissen, wenn \(\mathfrak{a}\omega>\mathfrak{a}\), also \(\omega\) in der \emph{Ordnung} \(\mathfrak{a}^0\) enthalten ist (\Go{de-V94-s170}{§. 170}); dann wird der Charakter einer ganzen Zahl auf die einfachste Weise durch den folgenden Satz\Fn{Vergl. die Anmerkung zu S. 481--482 in der \emph{dritten} Auflage dieses Werkes (1879).} ausgesprochen:

II. \emph{Eine Zahl ist dann und nur dann eine ganze Zahl, wenn sie eine Hülle besitzt.}

Der Beweis des zweiten Theils ergiebt sich leicht aus dem Vorhergehenden; denn wenn \(\omega\) eine ganze Zahl ist, so besteht eine Identität von der Form (3), und da \((\omega)_{n+1}=\omega(\omega)_n+\mathfrak{z}\) stets ein Theiler des Productes \(\omega(\omega)_n\) ist, so ist \((\omega)_n\) eine Hülle von \(\omega\). Um auch den ersten Theil zu beweisen, nehmen wir an, der von Null verschiedene Modul
\[\mathfrak{a}=[\alpha_1, \alpha_2 \ldots \alpha_n]\]
sei eine Hülle der Zahl \(\omega\), d. h. es bestehen \(n\) Gleichungen von der Form
\[\omega\alpha_r=a_{r,1}\alpha_1+a_{r,2}\alpha_2+\cdots+a_{r,n}\alpha_n,\]
wo alle Coefficienten \(a_{r,s}\) ganze rationale Zahlen bedeuten; da nun die \(n\) Zahlen \(\alpha_r\) nicht alle verschwinden, so ergiebt sich durch ihre Elimination bekanntlich die Determinanten-Gleichung
\NFolio{V94}{527}\[\begin{vmatrix} a_{1,1}-\omega & \ldots & a_{1,n} \\ \hdotsfor{3} \\ a_{n,1} & \ldots & a_{n,n}-\omega \end{vmatrix}=0,\]
deren Entwickelung offenbar zu einer Gleichung von der Form (1) mit ganzen rationalen Coefficienten \(a_r\) führt, und folglich ist \(\omega\) eine ganze Zahl, w. z. b. w.

So kurz sich dieser Beweis durch die Zuziehung der Theorie der Determinanten gestaltet, so muss man doch zugestehen, dass diese Theorie dem eigentlichen Inhalte des Satzes gänzlich fern steht; es wird daher hoffentlich nicht überflüssig erscheinen, wenn wir diesen Theil des Satzes und seinen Beweis in die folgende Form einkleiden:

III. \emph{Die Ordnung \(\mathfrak{a}^0\) eines jeden endlichen, von Null verschiedenen Moduls \(\mathfrak{a}\) ist ebenfalls ein solcher Modul und besteht aus lauter ganzen Zahlen \(\omega\).}

Wählt man aus \(\mathfrak{a}\) irgend eine von Null verschiedene Zahl \(\alpha\) und bedenkt, dass nach dem Satze (23) in \Go{de-V94-s170}{§. 170} immer \(\mathfrak{a}\mathfrak{a}^0=\mathfrak{a}\) ist, so folgt \(\alpha\mathfrak{a}^0>\mathfrak{a}\), mithin ist \(\mathfrak{a}^0\) theilbar durch den endlichen Modul \(\mathfrak{a}\alpha^{-1}\) und folglich (nach \Go{de-V94-s172}{§. 172}) ebenfalls ein \emph{endlicher} Modul. Da (nach \Go{de-V94-s170}{§. 170}) jede Ordnung ein Theiler des Moduls \(\mathfrak{z}\) ist, und die in ihr enthaltenen Zahlen sich auch durch Multiplication reproduciren, so sind, wenn \(\omega\) eine Zahl in \(\mathfrak{a}^0\) bedeutet, alle in (2) definirten Moduln \((\omega)_m\) theilbar durch \(\mathfrak{a}^0\), und da zugleich jeder solche Modul \((\omega)_m\) durch den nächstfolgenden \((\omega)_{m+1}\) theilbar ist, so muss nach dem Schlusssatze des vorigen Paragraphen endlich eine Identität von der Form (3) eintreten, und folglich ist \(\omega\) eine ganze Zahl, w. z. b. w.

Hieraus geht auch hervor, dass gleichzeitig mit dem Modul \(\mathfrak{a}\) auch dessen Ordnung \(\mathfrak{a}^0\) eine Hülle der Zahl \(\omega\) ist, weil \(\mathfrak{a}^0\) ein endlicher, von Null verschiedener Modul ist, dessen Zahlen sich durch Multiplication reproduciren, so dass auch \(\omega\mathfrak{a}^0>\mathfrak{a}^0\) ist. Wichtiger ist aber die andere Bemerkung, dass, wenn \(\mathfrak{n}\) einen willkürlichen endlichen, von Null verschiedenen Modul bedeutet, auch das Product \(\mathfrak{a}\mathfrak{n}\) eine Hülle von \(\omega\) ist, weil aus \(\mathfrak{a}\omega>\mathfrak{a}\) auch \(\mathfrak{a}\mathfrak{n}\omega>\mathfrak{a}\mathfrak{n}\) folgt. Sind daher \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) irgend welche ganze Zahlen in endlicher Anzahl, die resp. die Hüllen \(\mathfrak{a}_1\), \(\mathfrak{a}_2 \ldots \mathfrak{a}_n\) besitzen, so ist das Product \(\mathfrak{a}=\mathfrak{a}_1\mathfrak{a}_2 \ldots \mathfrak{a}_n\) eine \emph{gemeinsame} Hülle dieser Zahlen. Hieraus ergeben sich unmittelbar die folgenden Sätze:

\NFolio{V94}{528}IV. \emph{Die ganzen Zahlen reproduciren sich durch Addition, Subtraction und Multiplication.}

Denn je zwei ganze Zahlen \(\alpha_1\), \(\alpha_2\) besitzen eine gemeinsame Hülle \(\mathfrak{a}\) und sind folglich in deren Ordnung \(\mathfrak{a}^0\) enthalten; da nun diese Ordnung \(\mathfrak{a}^0\) (nach III) aus lauter ganzen Zahlen besteht, die sich (nach \Go{de-V94-s170}{§. 170}) durch Addition, Subtraction, Multiplication reproduciren, so sind auch die Zahlen \(\alpha_1+\alpha_2\), \(\alpha_1-\alpha_2\), \(\alpha_1\alpha_2\) in \(\mathfrak{a}^0\) enthalten und folglich ganze Zahlen, w. z. b. w.

V. \emph{Genügt eine Zahl \(\omega\) einer Gleichung von der Form}
\[\omega^n+\alpha_1\omega^{n-1}+\cdots+\alpha_{n-1}\omega+\alpha_n=0, \tag{4}\]
\emph{deren höchster Coefficient \(=1\), und deren übrige Coefficienten \(\alpha_r\) ganze Zahlen sind, so ist auch \(\omega\) eine ganze Zahl.}

Denn wenn \(\mathfrak{a}\) eine gemeinsame Hülle der Coefficienten \(\alpha_r\) ist, so ergiebt sich leicht, dass das Product \(\mathfrak{a}(\omega)_n\) eine Hülle von \(\omega\) ist. In der That, bedeutet \(\alpha\) irgend eine Zahl in \(\mathfrak{a}\), so sind die \(n\) Producte \(\alpha\alpha_r\) in \(\mathfrak{a}\) enthalten, und hieraus folgt nach (4), dass \(\alpha\omega^n\) in \(\mathfrak{a}(\omega)_n\) enthalten, mithin \(\mathfrak{a}\omega^n>\mathfrak{a}(\omega)_n\) ist; da ferner \(\omega(\omega)_n>(\omega)_{n+1}=[\omega^n]+(\omega)_n\) ist, so folgt \(\omega\mathfrak{a}(\omega)_n>\mathfrak{a}(\omega)_{n+1}=\mathfrak{a}\omega^n+\mathfrak{a}(\omega)_n\), also \(\omega\mathfrak{a}(\omega)_n>\mathfrak{a}(\omega)_n\), w. z. b. w.

Als einen speciellen Fall, von welchem oft Gebrauch zu machen ist, erwähnen wir, dass jede Wurzel \(\sqrt[n]{\alpha}\) aus einer ganzen Zahl \(\alpha\) eine ganze Zahl ist. Hierauf beweisen wir den folgenden wichtigen Satz:

VI. \emph{Jeder endliche, von Null verschiedene Modul \(\mathfrak{m}\), der aus ganzen oder gebrochenen algebraischen Zahlen besteht, kann durch Multiplication mit einem Modul \(\mathfrak{n}\), dessen Zahlen aus denen von \(\mathfrak{m}\) auf rationale Weise gebildet sind, in einen Modul \(\mathfrak{m}\mathfrak{n}\) verwandelt werden, welcher aus lauter ganzen Zahlen besteht und ein Theiler des Moduls \(\mathfrak{z}\) ist.}

Ist \(\mathfrak{m}\) \emph{eingliedrig} \(=[\alpha]\), so genügt der Modul \(\mathfrak{n}=[\alpha^{-1}]\) dem Satze, weil \(\mathfrak{m}\mathfrak{n}=\mathfrak{z}\) wird. Liegt ein \emph{zweigliedriger} Modul
\[\mathfrak{m}=[\alpha, \beta] \tag{5}\]
vor, wo \(\alpha\), \(\beta\) algebraische Zahlen und von Null verschieden sind, so besteht, weil ihr Quotient ebenfalls algebraisch ist, eine homogene Gleichung von der Form
\[c_0\alpha^n+c_1\alpha^{n-1}\beta+\cdots+c_{n-1}\alpha\beta^{n-1}+c_n\beta^n=0, \tag{6}\] \NFolio{V94}{529}deren Coefficienten \(c_s\) ganze rationale Zahlen ohne gemeinsamen Theiler sind, was nach unserer Bezeichnung kurz durch
\[[c_0, c_1 \ldots c_{n-1}, c_n]=\mathfrak{z} \tag{7}\]
ausgedrückt wird. Es ist vortheilhaft, die Reihe dieser Coefficienten nach beiden Seiten in der Weise fortzusetzen, dass immer \(c_s=0\) ist, wenn \(s\) grösser als \(n\) oder negativ ist. Sodann bilden wir eine entsprechende Reihe von Zahlen \(\nu_s\), indem wir
\[\beta\nu_{s+1}-\alpha\nu_s=c_s \tag{8}\]
und das Anfangsglied
\[\nu_0=0 \tag{9}\]
setzen; hierdurch sind alle diese Zahlen \(\nu_s\) vollständig bestimmt, und zwar sind sie auf rationale Weise aus \(\alpha\) und \(\beta\) gebildet\Fn{Die leicht herzustellenden Ausdrücke für die Zahlen \(\nu_s\) sind hier völlig entbehrlich.}. Zunächst ergiebt sich, dass auch \(\nu_s=0\) ist, wenn \(s\) grösser als \(n\) oder negativ ist; das Letztere folgt unmittelbar aus (8) und (9), wenn man \(s\) die Zahlen \(-1\), \(-2\), \(-3 \ldots\) durchlaufen lässt; setzt man ferner
\[\gamma_s=\alpha^{n-s+1}\beta^s\nu_s, \text{ also } \gamma_0=0,\]
so wird zufolge (8)
\[c_s\alpha^{n-s}\beta^s=\gamma_{s+1}-\gamma_s,\]
und hieraus ergiebt sich mit Rücksicht auf (6), dass \(\gamma_{n+1}=\gamma_0=0\), also auch \(\nu_{n+1}=0\) ist; setzt man weiter \(s=n+1\), \(n+2 \ldots\), so folgt aus (8), dass auch alle folgenden Zahlen \(\nu_{n+2}\), \(\nu_{n+3} \ldots\) verschwinden. Nun ist leicht zu zeigen, dass der \(n\)-gliedrige Modul
\[\mathfrak{n}=[\nu_1, \nu_2 \ldots \nu_n] \tag{10}\]
die im Satze angegebenen Eigenschaften besitzt. In der That folgt zunächst aus (7) und (8), dass der Modul \(\mathfrak{z}\) \emph{durch} \(\mathfrak{m}\mathfrak{n}\) \emph{theilbar}, also auch \(\mathfrak{n}\) von Null verschieden ist. Multiplicirt man ferner (8) mit \(\nu_{r+1}\), so folgt
\[\beta\nu_{r+1}\nu_{s+1}\equiv\alpha\nu_{r+1}\nu_s\Mod{\mathfrak{n}} \tag{11}\]
und hieraus durch Vertauschung von \(r\) mit \(s\)
\[\alpha\nu_{r+1}\nu_s\equiv\alpha\nu_r\nu_{s+1}\Mod{\mathfrak{n}};\]
mithin sind alle diejenigen Producte \(\alpha\nu_p\nu_q\), in denen die Summe \(p+q\) einen und denselben Werth hat, einander congruent nach \(\mathfrak{n}\), und da unter diesen Producten sich auch solche befinden, die \NFolio{V94}{530}\(=0\) sind (wie z. B. \(\alpha\nu_0\nu_{p+q}\)), so sind sie \emph{alle} in \(\mathfrak{n}\) enthalten, und zufolge (11) gilt dasselbe von \emph{allen} Producten \(\beta\nu_p\nu_q\). Mithin ist der Modul \(\mathfrak{m}\mathfrak{n}^2\) theilbar durch \(\mathfrak{n}\), also \(\mathfrak{m}\mathfrak{n}\) theilbar durch die Ordnung \(\mathfrak{n}^0\) des endlichen, von Null verschiedenen Moduls \(\mathfrak{n}\), und folglich besteht \(\mathfrak{m}\mathfrak{n}\) aus lauter \emph{ganzen} Zahlen, womit unser Satz auch für den Fall eines \emph{zweigliedrigen} Moduls \(\mathfrak{m}\) bewiesen ist.

Wir machen nun, wenn \(m>2\) ist, die Annahme, der Satz sei für jeden endlichen algebraischen Modul \(\mathfrak{m}\) bewiesen, dessen Basis aus weniger als \(m\) Gliedern besteht, und brauchen nur zu zeigen, dass er dann auch für jeden \(m\)-gliedrigen Modul \(\mathfrak{m}\) gilt. Zu diesem Zwecke bedienen wir uns der früher (\Go{de-V94-s170}{§. 170}, (13)) bewiesenen Identität:
\[(\mathfrak{a}+\mathfrak{b}+\mathfrak{c})(\mathfrak{b}\mathfrak{c}+\mathfrak{c}\mathfrak{a}+\mathfrak{a}\mathfrak{b})=(\mathfrak{b}+\mathfrak{c})(\mathfrak{c}+\mathfrak{a})(\mathfrak{a}+\mathfrak{b})\]
in folgender Weise. Wir vertheilen die (von Null verschiedenen) \(m\) Zahlen, aus denen die Basis von \(\mathfrak{m}\) besteht, nach Belieben in drei Gruppen, doch so, dass jede Gruppe wenigstens eine dieser Zahlen enthält, und bezeichnen mit \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) die drei Moduln, deren Basen aus je einer dieser Gruppen bestehen, wodurch
\[\mathfrak{m}=\mathfrak{a}+\mathfrak{b}+\mathfrak{c}\]
wird. Da nun die von Null verschiedenen Moduln \(\mathfrak{b}+\mathfrak{c}\), \(\mathfrak{c}+\mathfrak{a}\), \(\mathfrak{a}+\mathfrak{b}\) nur algebraische Zahlen, nämlich Zahlen des Moduls \(\mathfrak{m}\) enthalten, und ihre Basen aus höchstens \(m-1\) Gliedern bestehen, so kann man nach unserer Annahme drei Moduln \(\mathfrak{a}'\), \(\mathfrak{b}'\), \(\mathfrak{c}'\), deren Zahlen auf rationale Weise aus denen von \(\mathfrak{m}\) gebildet sind, so wählen, dass jeder der drei Moduln \((\mathfrak{b}+\mathfrak{c})\mathfrak{a}'\), \((\mathfrak{c}+\mathfrak{a})\mathfrak{b}'\), \((\mathfrak{a}+\mathfrak{b})\mathfrak{c}'\), und \emph{folglich} auch ihr Product
\[\mathfrak{m}(\mathfrak{b}\mathfrak{c}+\mathfrak{c}\mathfrak{a}+\mathfrak{a}\mathfrak{b})\mathfrak{a}'\mathfrak{b}'\mathfrak{c}'\]
nur ganze Zahlen enthält und zugleich ein Theiler von \(\mathfrak{z}\) wird. Mithin genügt der Modul
\[\mathfrak{n}=(\mathfrak{b}\mathfrak{c}+\mathfrak{c}\mathfrak{a}+\mathfrak{a}\mathfrak{b})\mathfrak{a}'\mathfrak{b}'\mathfrak{c}',\]
dessen Zahlen ebenfalls auf rationale Weise aus denen von \(\mathfrak{m}\) gebildet sind, unserem Satze, w. z. b. w.

Derselbe Satz kann, wie man leicht findet, auch in folgender Weise ausgesprochen werden:

VII. \emph{Aus je \(m\) algebraischen Zahlen \(\mu_r\), die nicht alle verschwinden, kann man auf rationale Weise \(m\) Zahlen \(\nu_s\) ableiten, welche der Gleichung}
\NFolio{V94}{531}\[\mu_1\nu_1+\mu_2\nu_2+\cdots+\mu_m\nu_m=1 \tag{12}\]
\emph{und ausserdem der Bedingung genügen, dass alle \(m^2\) Producte \(\mu_r\nu_s\) ganze Zahlen sind.}

Wir bemerken zugleich, dass, wenn die gegebenen algebraischen Zahlen \(\mu_r\) überhaupt eine Lösung der Gleichung
\[\mu_1\xi_1+\mu_2\xi_2+\cdots+\mu_m\xi_m=1 \tag{13}\]
durch \emph{ganze} Zahlen \(\xi_r\) zulassen, es gewiss auch eine solche Lösung innerhalb des Körpers \(R(\mu_1, \mu_2 \ldots \mu_m)\) giebt; denn wenn man (13) mit jeder der eben mit \(\nu_r\) bezeichneten Zahlen multiplicirt, so ergiebt sich, dass diese Zahlen \(\nu_r\) ebenfalls \emph{ganze} Zahlen sind.

Wir schliessen mit dem folgenden Satze:

VIII. \emph{Jede mit einer ganzen Zahl \(\theta\) conjugirte Zahl ist eine ganze Zahl; bedeutet ferner \(A\) irgend einen Körper, und \(t\) eine Variabele, so hat die zu \(\theta\) gehörige, nach \(A\) irreducibele Function}
\[f(t)=t^n+a_1t^{n-1}+\cdots+a_{n-1}t+a_n,\]
\emph{welche mit \(t-\theta\) verschwindet, lauter ganze Coefficienten \(a_r\).}

Denn weil \(\theta\) eine ganze Zahl ist, so giebt es eine ganze Function \(f_1(t)\), welche mit \(t-\theta\) verschwindet und lauter \emph{ganze rationale} Coefficienten \(c_s\) hat, deren höchster \(=1\) ist. Bedeutet nun \(\pi\) eine Permutation irgend eines Körpers \(M\), in welchem \(\theta\) enthalten ist, so folgt aus \(f_1(\theta)=0\), weil \(c_s\pi=c_s\) ist, auch \(f_1(\theta)\pi=f_1(\theta\pi)=0\), mithin ist jede mit \(\theta\) conjugirte Zahl \(\theta\pi\) eine ganze Zahl. Da ferner (nach den auf den Satz IX in \Go{de-V94-s164}{§. 164} folgenden Bemerkungen) \(f_1(t)\) durch \(f(t)\) theilbar ist, so genügt jede Wurzel \(\eta\) der Gleichung \(f(\eta)=0\) auch der Gleichung \(f_1(\eta)=0\) und ist folglich eine ganze Zahl; mithin müssen (nach IV) auch die in \(A\) enthaltenen Zahlen \(\pm a_r\), welche bekanntlich durch Addition und Multiplication aus diesen \(n\) Wurzeln \(\eta\) gebildet sind, ganze algebraische Zahlen sein, w. z. b. w.

\Head{\SecMark{V94-s174}{§ 174}§. 174.}
Eine ganze Zahl \(\alpha\) heisst \emph{theilbar} durch eine ganze Zahl \(\beta\), wenn \(\alpha=\beta\gamma\), und \(\gamma\) ebenfalls eine ganze Zahl ist, und ebenso übertragen wir die anderen Ausdrucksarten, welche in der Theorie der rationalen Zahlen zur Bezeichnung der Theilbarkeit einer Zahl durch eine andere gebräuchlich sind, auf unser Gebiet \emph{aller} \NFolio{V94}{532}ganzen Zahlen. Zunächst ergeben sich wieder dieselben beiden \emph{Elementarsätze:}

I. \emph{Sind \(\alpha\) und \(\beta\) theilbar durch \(\mu\), so sind auch die Zahlen \(\alpha+\beta\) und \(\alpha-\beta\) theilbar durch \(\mu\).}

II. \emph{Ist \(\varkappa\) theilbar durch \(\lambda\), und \(\lambda\) theilbar durch \(\mu\), so ist auch \(\varkappa\) theilbar durch \(\mu\).}

Die Beweise derselben beruhen offenbar auf der im vorigen Paragraphen bewiesenen Reproduction der ganzen Zahlen durch Addition, Subtraction und Multiplication (vergl. §§. 3, 159).

Unter einer \emph{Einheit} verstehen wir jede ganze Zahl, welche in der Zahl \(1\) und folglich auch in jeder ganzen Zahl aufgeht. Offenbar ist ein Product von beliebig vielen Einheiten immer wieder eine Einheit, und da der reciproke Werth einer Einheit, ferner jede Wurzel aus einer Einheit ebenfalls eine Einheit ist, so reproduciren sich die Einheiten durch Multiplication, Division und Wurzelausziehung. Es giebt unendlich viele Einheiten; denn jede Wurzel einer Gleichung, deren höchster und niedrigster Coefficient Einheiten, und deren übrige Coefficienten beliebige ganze Zahlen sind, ist immer wieder eine Einheit.

Wenn zwei ganze, von Null verschiedene Zahlen \(\alpha\), \(\beta\) gegenseitig durch einander theilbar sind, so sind ihre beiden Quotienten ganze Zahlen und zwar Einheiten, weil ihr Product \(=1\) ist. Es ist folglich \(\beta=\alpha\varepsilon\), wo \(\varepsilon\) eine Einheit bedeutet; umgekehrt, wenn dies der Fall ist, so ist \(1=\varepsilon\varepsilon'\), wo \(\varepsilon'\) ebenfalls eine Einheit bedeutet, und folglich \(\alpha=\beta\varepsilon'\). Zwei solche Zahlen \(\alpha\), \(\beta\) sollen \emph{associirte} Zahlen heissen; aus dieser Definition ergiebt sich sofort, dass zwei mit einer dritten associirte Zahlen auch mit einander associirt sind, und hierauf beruht die Möglichkeit einer Eintheilung aller ganzen Zahlen in Systeme von associirten Zahlen, in der Weise, dass zwei beliebige ganze Zahlen demselben oder zwei verschiedenen Systemen zugetheilt werden, je nachdem sie associirt sind oder nicht. So lange es sich nur um die Theilbarkeit der Zahlen handelt, verhalten sich alle mit einander associirten Zahlen wie eine einzige Zahl; denn, wenn \(\alpha\) durch \(\mu\) theilbar ist, so ist auch jede mit \(\alpha\) associirte Zahl theilbar durch jede mit \(\mu\) associirte Zahl.

Die Definition von relativen Primzahlen kann auf verschiedene Arten gefasst werden; diejenige, welche uns augenblicklich am weitesten führen wird, obwohl sie etwas formell ist und deshalb \NFolio{V94}{533}wohl nicht als die beste bezeichnet werden darf, lautet folgendermaassen: Zwei ganze Zahlen \(\alpha\), \(\beta\) heissen \emph{relative Primzahlen}, wenn es zwei ganze Zahlen \(\xi\), \(\eta\) giebt, welche der Bedingung
\[\alpha\xi+\beta\eta=1\]
genügen\Fn{Zufolge der bei (13) in \Go{de-V94-s173}{§. 173} gemachten Bemerkung können diese ganzen Zahlen \(\xi\), \(\eta\) dem Körper \(R(\alpha, \beta)\) entnommen werden.}. In der That gewinnt man hieraus leicht die folgenden Sätze:

\emph{Ist \(\alpha\) relative Primzahl zu \(\beta\) und zu \(\gamma\), so ist \(\alpha\) auch relative Primzahl zu dem Product \(\beta\gamma\).}

Denn zufolge der Annahme existiren ganze Zahlen \(\xi\), \(\eta\), \(\xi'\), \(\eta'\), welche den Bedingungen
\[\alpha\xi+\beta\eta=1, \quad \alpha\xi'+\gamma\eta'=1\]
genügen, und hieraus folgt durch Multiplication die Existenz von zwei ganzen Zahlen
\[\xi''=\alpha\xi\xi'+\beta\eta\xi'+\gamma\xi\eta', \quad \eta''=\eta\eta',\]
welche der Bedingung
\[\alpha\xi''+(\beta\gamma)\eta''=1\]
genügen, was zu beweisen war. Durch wiederholte Anwendung dieses Satzes ergiebt sich seine Verallgemeinerung:

\emph{Ist jede der Zahlen \(\alpha_1\), \(\alpha_2\), \(\alpha_3 \ldots\) relative Primzahl zu jeder der Zahlen \(\beta_1\), \(\beta_2 \ldots\), so sind die Producte \(\alpha_1\alpha_2\alpha_3 \ldots\) und \(\beta_1\beta_2 \ldots\) relative Primzahlen.}

Multiplicirt man ferner die obige Gleichung, welche ausdrückt, dass \(\alpha\), \(\beta\) relative Primzahlen sind, mit einer beliebigen ganzen Zahl \(\omega\), so erhält man \(\omega=\alpha\omega\xi+\beta\omega\eta\), woraus sich ohne Weiteres die folgenden Sätze ergeben:

\emph{Sind \(\alpha\), \(\beta\) relative Primzahlen, und ist \(\beta\omega\) theilbar durch \(\alpha\), so ist auch \(\omega\) theilbar durch \(\alpha\).}

\emph{Ist \(\omega\) ein gemeinschaftliches Multiplum von zwei relativen Primzahlen \(\alpha\), \(\beta\), so ist \(\omega\) auch durch das Product \(\alpha\beta\) theilbar.}

Es leuchtet ferner ein, dass, wenn \(\alpha\), \(\beta\) relative Primzahlen sind, auch jeder Divisor von \(\alpha\) relative Primzahl zu jedem Divisor von \(\beta\) ist, und so liessen sich noch sehr viele andere Sätze aus den vorhergehenden durch Combination ableiten, die wir aber übergehen, weil sie uns doch keinen wesentlichen Dienst leisten würden. Auf einen Punct müssen wir indessen hier noch aufmerksam \NFolio{V94}{534}machen. Offenbar ergiebt sich aus der obigen Definition auch der folgende Satz:

\emph{Jeder gemeinschaftliche Divisor von zwei relativen Primzahlen ist nothwendig eine Einheit.}

Ob aber auch die Umkehrung dieses Satzes gilt, ob also zwei ganze Zahlen, welche ausser den Einheiten keine gemeinschaftlichen Divisoren besitzen, immer relative Primzahlen im Sinne der obigen Definition sind, dies zu entscheiden sind wir mit den augenblicklich uns zu Gebote stehenden Hülfsmitteln noch nicht im Stande. Erst später (\Go{de-V94-s181}{§. 181}) wird uns dies gelingen, und zwar werden wir folgenden allgemeinen Satz beweisen:

\emph{Zwei beliebige ganze Zahlen \(\alpha\), \(\beta\) besitzen immer einen gemeinschaftlichen Divisor \(\delta\), welcher in der Form \(\alpha\xi+\beta\eta\) darstellbar ist, wo \(\xi\), \(\eta\) ganze Zahlen bedeuten, und diese Zahl \(\delta\) wird folglich durch jeden gemeinschaftlichen Theiler von \(\alpha\) und \(\beta\) theilbar sein.}

Hieraus ergiebt sich dann sofort, dass die eben aufgeworfene Frage zu bejahen ist, und man wird die obige Definition, ohne ihren Inhalt zu ändern, durch folgende einfachere ersetzen können: zwei ganze Zahlen heissen relative Primzahlen, wenn sie ausser den Einheiten keinen gemeinschaftlichen Divisor besitzen.

Wenden wir uns bei dieser vorläufigen Orientirung im Gebiete aller ganzen Zahlen endlich noch zu dem Begriffe der \emph{Primzahl}, so würden wir nach Analogie der Theorie der rationalen Zahlen unter einer Primzahl eine solche ganze Zahl \(\alpha\) verstehen, welche keine Einheit ist, und deren sämmtliche Divisoren entweder Einheiten oder mit \(\alpha\) associirt sind. Allein es folgt aus dem Satze V des vorigen Paragraphen, dass diese Bedingungen einen Widerspruch enthalten, dass also eine solche Zahl gar nicht existiren kann; denn wenn die ganze Zahl \(\alpha\) keine Einheit ist, so ist auch die ganze Zahl \(\sqrt{\alpha}\) keine Einheit, und sie ist auch nicht associirt mit \(\alpha\), aber sie ist ein Divisor von \(\alpha\). Ueberhaupt geht aus dem genannten Satze leicht hervor, dass jede ganze Zahl, die keine Einheit ist, immer und zwar auf unendlich viele wesentlich verschiedene Arten in eine beliebig vorgeschriebene Anzahl von ganzen Factoren zerlegt werden kann, von denen keiner eine Einheit ist. In dem von uns bis jetzt betrachteten, aus \emph{allen} ganzen Zahlen bestehenden Gebiete findet daher eine unbeschränkte Zerlegbarkeit statt.

\NFolio{V94}{535}Das System aller ganzen Zahlen ist ein Theil des Körpers aller algebraischen Zahlen; um nun von diesem Körper, in welchem die ganzen Zahlen eine unbeschränkte Zerlegbarkeit besitzen, zu solchen Gebieten zu gelangen, innerhalb deren die Zerlegbarkeit eine begrenzte ist, müssen wir diejenigen Körper betrachten, welche wir (am Schlusse von \Go{de-V94-s167}{§. 167}) schlechthin \emph{endliche Körper} genannt haben. Mit diesen werden wir uns von jetzt ab ausschliesslich beschäftigen.

\Head{\SecMark{V94-s175}{§ 175}§. 175.}
Es sei \(\Omega\) ein endlicher Körper \(n^{\text{ten}}\) Grades; derselbe besitzt, wie schon früher (am Schlusse von \Go{de-V94-s167}{§. 167}) bemerkt ist, \(n\) und nur \(n\) verschiedene Permutationen \(\pi_1\), \(\pi_2 \ldots \pi_n\), unter denen sich auch die identische Permutation befindet, und wir wollen, wenn \(\omega\) irgend eine Zahl in \(\Omega\) bedeutet, die conjugirten Zahlen \(\omega\pi_1\), \(\omega\pi_2 \ldots \omega\pi_n\) kurz mit \(\omega'\), \(\omega'' \ldots \omega^{(n)}\) bezeichnen. Nach den in \Go{de-V94-s167}{§. 167} aufgestellten Definitionen ist dann
\[S(\omega)=\omega'+\omega''+\cdots+\omega^{(n)} \tag{1}\]
\[N(\omega)=\omega'\omega'' \ldots \omega^{(n)} \tag{2}\]
\[\Delta(\alpha_1, \alpha_2 \ldots \alpha_n)=(\sum\pm\alpha_1'\alpha_2'' \ldots \alpha_n^{(n)})^2 \tag{3}\]
\[\Delta(\omega\alpha_1, \omega\alpha_2 \ldots \omega\alpha_n)=N(\omega)^2\Delta(\alpha_1, \alpha_2 \ldots \alpha_n) \tag{4}\]
wo \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) irgend welche \(n\) Zahlen des Körpers bedeuten, und alle diese Spuren, Normen und Discriminanten sind \emph{rationale} Zahlen. Die Norm von \(\omega\) verschwindet nur dann, wenn \(\omega=0\) ist, und die Discriminante (3) ist stets und nur dann von Null verschieden, wenn die \(n\) Zahlen \(\alpha_r\) ein irreducibeles System und folglich eine Basis von \(\Omega\) bilden, durch welche jede in \(\Omega\) enthaltene Zahl \(\omega\) in der Form
\[\omega=x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n \tag{5}\]
mit \emph{rationalen} Coordinaten \(x_r\) darstellbar ist. Wenn ferner die \(n\) Zahlen \(\beta_1\), \(\beta_2 \ldots \beta_n\) ebenfalls eine Basis von \(\Omega\) bilden, so bestehen \(n\) Gleichungen von der Form:
\[\alpha_r=c_{r,1}\beta_1+c_{r,2}\beta_2+\cdots+c_{r,n}\beta_n \tag{6}\]
mit \emph{rationalen} Coefficienten \(c_{r,s}\), und wenn deren Determinante mit \(C\) bezeichnet wird, so ist
\[\Delta(\alpha_1, \alpha_2 \ldots \alpha_n)=C^2\Delta(\beta_1, \beta_2 \ldots \beta_n). \tag{7}\]

\NFolio{V94}{536}Hieran knüpfen wir die folgende Betrachtung. Setzen wir
\[\mathfrak{a}=[\alpha_1, \alpha_2 \ldots \alpha_n], \mathfrak{b}=[\beta_1, \beta_2 \ldots \beta_n], \tag{8}\]
so sind \(\mathfrak{a}\), \(\mathfrak{b}\) endliche, in \(\Omega\) enthaltene Moduln, deren Basen zugleich Basen von \(\Omega\) sind, und umgekehrt leuchtet ein (nach \Go{de-V94-s172}{§. 172}, VI), dass jeder endliche, in \(\Omega\) enthaltene Modul, unter dessen Zahlen sich auch \(n\) von einander unabhängige befinden, gewiss von der Form (8) ist. Hieraus folgt leicht, dass
\[\mathfrak{a}+\mathfrak{b}, \mathfrak{a}\mathfrak{b}, \mathfrak{a}-\mathfrak{b}, \mathfrak{b}:\mathfrak{a}, \mathfrak{a}^0, \mathfrak{b}^0\]
ebenfalls solche Moduln sind; von den beiden ersten leuchtet dies unmittelbar ein; wählt man ferner eine natürliche Zahl \(m\) so, dass alle Producte \(mc_{r,s}\) ganze Zahlen werden, so sind die \(n\) von einander unabhängigen Producte \(m\alpha_r\) in \(\mathfrak{a}-\mathfrak{b}\) enthalten, mithin hat der Modul \(\mathfrak{a}-\mathfrak{b}\) dieselbe Eigenschaft, weil er als Vielfaches von \(\mathfrak{a}\) zugleich endlich ist; dasselbe gilt auch von dem Quotienten \(\mathfrak{b}:\mathfrak{a}\), weil er das kleinste gemeinsame Vielfache der \(n\) Moduln \(\mathfrak{b}\alpha_r^{-1}\) ist, mithin auch von den Ordnungen \(\mathfrak{a}^0\), \(\mathfrak{b}^0\).

Da die Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) (nach \Go{de-V94-s172}{§. 172}, VII) stets und nur dann mit einander identisch sind, wenn alle Coefficienten \(c_{r,s}\) in (6) ganze Zahlen sind, und ausserdem ihre Determinante \(C=\pm 1\) ist, so folgt aus (7), dass alle Basen eines und desselben Moduls \(\mathfrak{a}\) eine und dieselbe Discriminante besitzen; diese von der Wahl der Basis gänzlich unabhängige Zahl wollen wir daher die \emph{Discriminante des Moduls} \(\mathfrak{a}\) nennen und mit \(\Delta(\mathfrak{a})\) bezeichnen\Fn{Auf dieselbe Weise ergiebt sich aus den Gleichungen (5) und (36) in \Go{de-V94-s167}{§. 167}, dass die zu allen Basen des Moduls \(\mathfrak{a}\) complementären Basen auch Basen eines und desselben Moduls sind, den man deshalb das \emph{Complement von} \(\mathfrak{a}\) nennen und mit \(\mathfrak{a}'\) bezeichnen kann; umgekehrt ist dann \(\mathfrak{a}\) das Complement von \(\mathfrak{a}'\), und \(\Delta(\mathfrak{a})\Delta(\mathfrak{a}')=1\). Verbindet man ferner die dortigen Sätze über complementäre Systeme ebenfalls mit dem Satze VII in \Go{de-V94-s172}{§. 172}, so erhält man die wichtigen Sätze \[(\mathfrak{a}, \mathfrak{b})=(\mathfrak{b}', \mathfrak{a}'), (\mathfrak{a}+\mathfrak{b})'=\mathfrak{a}'-\mathfrak{b}', (\mathfrak{a}\omega)'=\mathfrak{a}'\omega^{-1}, (\mathfrak{a}\mathfrak{b})'=\mathfrak{a}':\mathfrak{b},\] welche in meiner (in \Go{de-V94-s167}{§. 167} citirten) Abhandlung \emph{Ueber die Discriminanten endlicher Körper} weiter verfolgt sind.} Nehmen wir jetzt nur noch an, \(\mathfrak{a}\) sei \emph{theilbar} durch \(\mathfrak{b}\), so sind die Coefficienten \(c_{r,s}\) in (6) ganze Zahlen, und da (nach \Go{de-V94-s172}{§. 172}, VII) ihre Determinante \(C=\pm(\mathfrak{b}, \mathfrak{a})\) ist, so nimmt die Gleichung (7) die Form \(\Delta(\mathfrak{a})=(\mathfrak{b}, \mathfrak{a})^2\Delta(\mathfrak{b})\) an. Sind endlich \(\mathfrak{a}\), \(\mathfrak{b}\) zwei \emph{beliebige} Moduln von der Form (8), so ergiebt sich hieraus, weil \((\mathfrak{a}, \mathfrak{a}-\mathfrak{b})=(\mathfrak{a}, \mathfrak{b})\) ist, der allgemeinste Satz
\NFolio{V94}{537}\[\Delta(\mathfrak{a}-\mathfrak{b})=(\mathfrak{a}, \mathfrak{b})^2\Delta(\mathfrak{a})=(\mathfrak{b}, \mathfrak{a})^2\Delta(\mathfrak{b}), \tag{9}\]
zugleich folgen mit Rücksicht auf (7) und (4) die Sätze\Fn{Vergl. die Anmerkungen auf S. 522, 511.}:
\[\frac{(\mathfrak{b}, \mathfrak{a})}{(\mathfrak{a}, \mathfrak{b})}=\sqrt{\frac{\Delta(\mathfrak{a})}{\Delta(\mathfrak{b})}}=\pm C \tag{10}\]
\[(\mathfrak{b}, \mathfrak{c})(\mathfrak{c}, \mathfrak{a})(\mathfrak{a}, \mathfrak{b})=(\mathfrak{c}, \mathfrak{b})(\mathfrak{a}, \mathfrak{c})(\mathfrak{b}, \mathfrak{a}) \tag{11}\]
\[\frac{(\mathfrak{a}, \mathfrak{a}\omega)}{(\mathfrak{a}\omega, \mathfrak{a})}=\sqrt{\frac{\Delta(\mathfrak{a}\omega)}{\Delta(\mathfrak{a})}}=\pm N(\omega), \tag{12}\]
und wenn \((\mathfrak{a}\omega, \mathfrak{a})=1\), also \(\mathfrak{a}\omega>\mathfrak{a}\), und folglich \(\omega\) eine Zahl der Ordnung \(\mathfrak{a}^0\) ist, so ist \((\mathfrak{a}, \mathfrak{a}\omega)=\pm N(\omega)\).~---

Alle im Körper \(\Omega\) enthaltenen Zahlen sind \emph{algebraisch} und zerfallen daher in \emph{ganze} und \emph{gebrochene} Zahlen. Wir bezeichnen mit \(\mathfrak{o}\) \emph{den Inbegriff aller ganzen Zahlen des Körpers} \(\Omega\), und unsere Aufgabe besteht darin, \emph{die Gesetze der Theilbarkeit der Zahlen} innerhalb dieses Gebietes \(\mathfrak{o}\) zu entwickeln. Da die Summen, Differenzen und Producte von je zwei solchen Zahlen (nach \Go{de-V94-s173}{§. 173}, IV) wieder ganze Zahlen und in \(\Omega\), also auch in \(\mathfrak{o}\) enthalten sind, so ist \(\mathfrak{o}\) ein \emph{Modul}, und \(\mathfrak{o}^2>\mathfrak{o}\), und da alle rationalen Zahlen in \(\Omega\) enthalten sind, also auch \(\mathfrak{z}>\mathfrak{o}\) ist, so ist dieser Modul \(\mathfrak{o}\) (nach \Go{de-V94-s170}{§. 170}) eine \emph{Ordnung}, mithin
\[\mathfrak{o}^2=\mathfrak{o}. \tag{13}\]

Es kommt nun vor allen Dingen darauf an, einen deutlichen Ueberblick über die Ausdehnung dieses Zahlengebietes \(\mathfrak{o}\) zu gewinnen. Zunächst ergiebt sich leicht, dass man immer, und zwar auf unendlich viele Arten, eine \emph{ganze Basis}, d. h. eine Basis von \(\Omega\) finden kann, welche aus lauter \emph{ganzen} Zahlen besteht. Denn wenn man ein beliebiges irreducibeles System von \(n\) Zahlen \(\omega_1\), \(\omega_2 \ldots \omega_n\) aus \(\Omega\) gewählt hat, so giebt es (nach \Go{de-V94-s173}{§. 173}, I) \(n\) natürliche Zahlen \(c_1\), \(c_2 \ldots c_n\) von der Art, dass die \(n\) Producte \(\alpha_r=c_r\omega_r\) ganze Zahlen werden, und offenbar bilden dieselben ebenfalls ein irreducibeles System. Nimmt man dasselbe als Basis von \(\Omega\), so leuchtet ein, dass alle diejenigen Zahlen \(\omega\) in (5), deren Coordinaten \(x_r\) ganze Zahlen sind, d. h. alle Zahlen des Moduls \(\mathfrak{a}\) in (8) gewiss ganze Zahlen sind, also \(\mathfrak{a}\) \emph{durch} \(\mathfrak{o}\) \emph{theilbar} ist; jeden solchen Modul \(\mathfrak{a}\) wollen wir einen \emph{ganzen} Modul nennen.

\NFolio{V94}{538}Da ferner alle mit einer ganzen Zahl conjugirte Zahlen (nach \Go{de-V94-s173}{§. 173}, VIII) ebenfalls ganze Zahlen sind, so ist die rationale und von Null verschiedene Discriminante \(\Delta(\mathfrak{a})\) nothwendig eine \emph{ganze} Zahl, weil sie nach (3) aus lauter ganzen Zahlen \(\alpha_r^{(s)}\) durch Addition, Subtraction und Multiplication gebildet ist. Bedeutet nun \(\omega\) irgend eine Zahl in \(\mathfrak{o}\), so wird sie nach (5) immer in der Form
\[\omega=\frac{m_1\alpha_1+m_2\alpha_2+\cdots+m_n\alpha_n}{m} \tag{14}\]
darstellbar sein, wo \(m\), \(m_1\), \(m_2 \ldots m_n\) ganze rationale Zahlen \emph{ohne gemeinschaftlichen Theiler} bedeuten, deren erste, \(m\), positiv angenommen werden darf; dann ist (nach \Go{de-V94-s172}{§. 172}, III) offenbar \(\mathfrak{a}-[\omega]=[m\omega]\), und wenn man \(\mathfrak{b}=\mathfrak{a}+[\omega]\) setzt, so ist \(m=(\mathfrak{b}, \mathfrak{a})\), und \((\mathfrak{a}, \mathfrak{b})=1\), also zufolge (9):
\[\Delta(\mathfrak{a})=m^2\Delta(\mathfrak{b}); \tag{15}\]
da ferner der Modul \(\mathfrak{b}\) gewiss wieder von der Form (8) und zwar ein ganzer Modul ist, so können wir folgenden Satz aussprechen:

I. \emph{Ist \(\mathfrak{a}\) ein endlicher und ganzer Modul, dessen Basis zugleich eine Basis des Körpers \(\Omega\) bildet, und ist \(m\) der kleinste natürliche Factor, durch welchen eine ganze Zahl \(\omega\) in eine Zahl \(m\omega\) des Moduls \(\mathfrak{a}\) verwandelt wird, so ist die Discriminante \(\Delta(\mathfrak{a})\) theilbar durch \(m^2\), und der Quotient ist die Discriminante \(\Delta(\mathfrak{b})\) des ganzen Moduls \(\mathfrak{b}=\mathfrak{a}+[\omega]\).}

Da nun die Discriminanten aller dieser Moduln \(\mathfrak{a}\), \(\mathfrak{b} \ldots\) ganze rationale Zahlen und von Null verschieden sind, so muss es auch einen solchen Modul \(\mathfrak{a}\) geben, dessen Discriminante \(\Delta(\mathfrak{a})\), absolut genommen, ein \emph{Minimum} ist, und aus dem vorhergehenden Satze leuchtet ein, dass jede ganze Zahl \(\omega\) nothwendig in diesem ganzen Modul \(\mathfrak{a}\) enthalten, und folglich \(\mathfrak{a}=\mathfrak{o}\) sein muss. Wir haben daher den folgenden Fundamentalsatz gewonnen:

II. \emph{Der Inbegriff \(\mathfrak{o}\) aller ganzen Zahlen eines endlichen Körpers \(\Omega\) ist ein endlicher Modul, dessen Basis zugleich eine Basis von \(\Omega\) bildet.}

Nächst dem \emph{Grade \(n\)} ist nun diese Minimal-Discriminante von der grössten Bedeutung für die Beschaffenheit des Körpers \(\Omega\); wir wollen sie deshalb die \emph{Grundzahl} oder auch die \emph{Discriminante von} \(\Omega\) nennen und immer mit \(D\) bezeichnen, also
\[D=\Delta(\mathfrak{o}) \tag{16}\] \NFolio{V94}{539}setzen; für jeden ganzen Modul \(\mathfrak{a}\) von der obigen Beschaffenheit gilt dann zufolge (9) der Satz:
\[\Delta(\mathfrak{a})=D(\mathfrak{o}, \mathfrak{a})^2. \tag{17}\]

Im einfachsten Falle \(n=1\), wo \(\Omega\) der Körper \(R\) der rationalen Zahlen, also \(\mathfrak{o}=\mathfrak{z}=[1]\) ist, hat man \(D=1\) zu setzen.

Zur Erläuterung wollen wir das nächstliegende Beispiel, den Fall eines \emph{quadratischen} Körpers \(\Omega\) betrachten. Jede Wurzel \(\theta\) einer irreducibelen quadratischen Gleichung lässt sich auf die Form \(a+b\sqrt{d}\) bringen, wo \(d\) eine ganze rationale, positive oder negative Zahl bedeutet, welche durch kein Quadrat (ausser \(1\)) theilbar und auch nicht \(=+1\) ist, während \(a\), \(b\) rationale Zahlen sind, deren letztere nicht verschwindet. Alle in \(\Omega\) enthaltenen, d. h. durch \(\theta\) rational darstellbaren Zahlen sind dann von der Form \(\alpha=t+u\sqrt{d}\), wo \(t\), \(u\) willkürliche rationale Zahlen bedeuten. Durch die nicht identische Permutation des Körpers geht \(\sqrt{d}\) in \(-\sqrt{d}\), also \(\alpha\) in die conjugirte Zahl \(\alpha'=t-u\sqrt{d}\) über, welche ebenfalls in \(\Omega\) enthalten ist; mithin ist \(\Omega\) ein Normalkörper (\Go{de-V94-s166}{§. 166}). Die ganzen Zahlen \(1\) und \(\sqrt{d}\) sind von einander unabhängig, und da ihre Discriminante
\[\Delta(1, \sqrt{d})=\begin{vmatrix} 1, & \sqrt{d} \\ 1, & -\sqrt{d} \end{vmatrix}^2=4d\]
durch keine Quadratzahl \(m^2\) ausser \(1\) und \(4\) theilbar ist, so schliessen wir aus den obigen Sätzen, dass die Grundzahl \(D\) des Körpers entweder \(=4d\) oder \(=d\) ist, und das Letztere wird stets und nur dann eintreten, wenn es in \(\Omega\) eine ganze Zahl \(\omega=1/2(x+y\sqrt{d})\) giebt, wo \(x\), \(y\) ganze rationale Zahlen bedeuten, die nicht beide gerade sind. Um diese Möglichkeit zu prüfen, dürfen wir uns diese Zahlen \(x\), \(y\) schon auf ihre kleinsten Reste \(0\) oder \(1\) nach dem Modul \(2\) reducirt denken; offenbar kann \(y\) nicht \(=0\) sein, weil sonst auch \(x=0\) sein müsste, und von den beiden übrigen Zahlen \(\omega=1/2\sqrt{d}\) und \(\omega=1/2(1+\sqrt{d})\) ist die erstere gebrochen, weil ihr Quadrat keine ganze Zahl ist; die letztere genügt der irreducibelen Gleichung
\[\omega^2-\omega+1/4(1-d)=0\]
und ist folglich dann und nur dann eine ganze Zahl, wenn \(d\equiv 1\Mod{4}\) ist. Hieraus ergiebt sich also:
\[\mathfrak{o}=[1, \sqrt{d}], D=4d, \text{ wenn } d\equiv 2 \text{ oder } 3\Mod{4} \tag{18}\]
\[\mathfrak{o}=\left[1, \frac{1+\sqrt{d}}{2}\right], D=d, \text{ wenn } d\equiv 1\Mod{4} \tag{19}\] \NFolio{V94}{540}und in beiden Fällen
\[\mathfrak{o}=\left[1, \frac{D+\sqrt{D}}{2}\right]. \tag{20}\]

Es giebt 61 quadratische Körper, deren Grundzahlen \(D\) absolut genommen kleiner als 100 sind; unter diesen Zahlen \(D\) sind 30 positive Zahlen:
\[\begin{gathered} 5, 8, 12, 13, 17, 21, 24, 28, 29, 33, 37, 40, 41, 44, 53, \\ 56, 57, 60, 61, 65, 69, 73, 76, 77, 85, 88, 89, 92, 93, 97 \end{gathered}\]
und die absoluten Werthe der 31 negativen Zahlen \(D\) sind:
\[\begin{gathered} 3, 4, 7, 8, 11, 15, 19, 20, 23, 24, 31, 35, 39, 40, 43, 47, \\ 51, 52, 55, 56, 59, 67, 68, 71, 79, 83, 84, 87, 88, 91, 95. \end{gathered}\]
Die Grundzahl des Körpers \(J\) (\Go{de-V94-s159}{§. 159}) ist \(=-4\)\Fn{Um schon hier einen Begriff von der Bedeutung der Grundzahl \(D\) zu geben, wollen wir nur darauf aufmerksam machen, dass (zufolge §. 52, I--IV) die natürlichen Primzahlen \(p\), von welchen \(d\) quadratischer Rest ist, immer in arithmetischen Reihen von der kleinsten Differenz \(D\) enthalten sind; diese Zahlen \(p\) verlieren in dem quadratischen Körper \(\Omega\) den eigentlichen Primzahl-Charakter, und dem in \emph{dieser} Form ausgesprochenen Gesetze fügt sich auch die Zahl \(p=2\) (vergl. \Go{de-V94-s186}{§. 186}). Dies aus dem Reciprocitätssatze abgeleitete Gesetz der Vertheilung in arithmetische Reihen hängt wesentlich damit zusammen, dass \(\Omega\) ein Divisor desjenigen Kreistheilungs-Körpers \(R(\theta)\) ist, welcher aus der Gleichung \(\theta^D=1\) entspringt, während aus jeder Gleichung \(\theta^m=1\), deren Grad \(m\) absolut \(<D\), immer ein Körper \(R(\theta)\) entspringt, welcher die Zahl \(\sqrt{d}\) \emph{nicht} enthält.}.

\Head{\SecMark{V94-s176}{§ 176}§. 176.}
Das Gebiet \(\mathfrak{o}\) aller ganzen Zahlen \(\omega\), welche in einem Körper \(\Omega\) vom Grade \(n\) enthalten sind, und mit denen wir uns im Folgenden ausschliesslich beschäftigen, besitzt einige allgemeine Eigenschaften, welche denen der früher behandelten speciellen Gebiete \([1]\) und \([1, i]\) genau entsprechen. Wir wollen diese Analogie zunächst verfolgen, um sodann diejenige wesentlich neue Erscheinung hervorzuheben, welche uns zur Einführung neuer Begriffe nöthigen wird.

Wir wiederholen zunächst, dass die Zahlen \(\omega\), zu denen auch alle ganzen rationalen Zahlen gehören, sich durch Addition, Subtraction und Multiplication reproduciren; wenn ferner von zwei solchen Zahlen \(\lambda\), \(\mu\) die erstere durch die letztere \emph{theilbar} \NFolio{V94}{541}ist (\Go{de-V94-s174}{§. 174}), so ist \(\lambda=\mu\nu\), und die Zahl \(\nu\) gehört demselben Gebiete \(\mathfrak{o}\) an. Zugleich leuchtet ein, dass in \(\mathfrak{o}\) die beiden \emph{Elementarsätze} der Theilbarkeit gelten, die wir früher (\Go{de-V94-s174}{§. 174}, I und II) für das Gebiet aller ganzen algebraischen Zahlen bewiesen haben.

Die Spur \(S(\mu)\) und die Norm \(N(\mu)\) einer Zahl \(\mu\) des Gebietes \(\mathfrak{o}\) sind \emph{ganze} rationale Zahlen, weil sie aus den \(n\) mit \(\mu\) conjugirten Zahlen, die (zufolge \Go{de-V94-s173}{§. 173}, VIII) ebenfalls ganze Zahlen sind, durch Addition und Multiplication gebildet sind. Zugleich folgt aus dem (in \Go{de-V94-s167}{§. 167}, (4) bewiesenen) Satze
\[N(\mu\nu)=N(\mu)N(\nu) \tag{1}\]
der häufig anzuwendende, aber nicht umzukehrende Satz:

I. \emph{Ist \(\lambda\) theilbar durch \(\mu\), so ist auch \(N(\lambda)\) theilbar durch \(N(\mu)\).}

Die Norm besitzt nun eine äusserst wichtige Bedeutung, welche mit dem folgenden Begriffe zusammenhängt. Zwei Zahlen \(\alpha\), \(\beta\) heissen \emph{congruent} in Bezug auf die Zahl \(\mu\), den \emph{Modulus}, wenn ihre Differenz \(\alpha-\beta\) durch \(\mu\) theilbar ist, und wir bezeichnen dies durch die \emph{Congruenz}
\[\alpha\equiv\beta\Mod{\mu}; \tag{2}\]
wir nennen dagegen die Zahlen \(\alpha\), \(\beta\), \(\gamma \ldots\) \emph{incongruent} nach \(\mu\), wenn keine von ihnen mit einer der übrigen congruent ist. Aus der oben erwähnten Reproduction unserer Zahlen \(\omega\) durch Addition, Subtraction und Multiplication folgt, dass man beliebig viele solche Congruenzen, die sich auf einen und denselben Modul \(\mu\) beziehen, addiren, subtrahiren und multipliciren darf, wie Gleichungen (vergl. §. 17). Da nun \emph{der Inbegriff aller durch \(\mu\) theilbaren Zahlen} \(\omega\mu\) offenbar identisch mit dem \emph{Modul} \(\mathfrak{o}\mu\) ist (\Go{de-V94-s170}{§. 170}), so stimmt die Congruenz (2) gänzlich überein mit
\[\alpha\equiv\beta\Mod{\mathfrak{o}\mu}, \tag{3}\]
und folglich ist die Anzahl aller nach \(\mu\) incongruenten Zahlen zugleich die Anzahl \((\mathfrak{o}, \mathfrak{o}\mu)\) aller auf den Modul \(\mathfrak{o}\mu\) bezüglichen Zahlclassen, aus welchen \(\mathfrak{o}\) besteht; da ferner \(\mathfrak{o}\mu>\mathfrak{o}\), also \((\mathfrak{o}\mu, \mathfrak{o})=1\) ist, so folgt aus (12) in \Go{de-V94-s175}{§. 175} der Satz:

II. \emph{Die Anzahl aller nach \(\mu\) incongruenten Zahlen ist}
\[(\mathfrak{o}, \mathfrak{o}\mu)=\pm N(\mu). \tag{4}\]

Hierbei ist vorausgesetzt, dass \(\mu\) und folglich auch \(N(\mu)\) von Null verschieden ist; wenn aber \(\mu\) verschwindet, so ist die \NFolio{V94}{542}Anzahl der incongruenten Zahlen offenbar unendlich gross, und die Gleichung (4) bleibt richtig, wenn \((\mathfrak{o}, \mathfrak{o}\mu)\) wieder \(=0\) gesetzt wird (\Go{de-V94-s171}{§. 171}); doch wollen wir diesen uninteressanten Fall im Folgenden ausschliessen. Die Betrachtung der Moduln von der Form \(\mathfrak{o}\mu\) wird uns auch in der Folge grosse Dienste leisten, und ihre Bedeutung für unsere Aufgabe spricht sich schon in dem folgenden Satze aus:

III. \emph{Die Theilbarkeit der Zahl \(\lambda\) durch die Zahl \(\mu\) ist gleichbedeutend mit der Theilbarkeit des Moduls \(\mathfrak{o}\lambda\) durch den Modul \(\mathfrak{o}\mu\), also mit \(\mathfrak{o}\lambda>\mathfrak{o}\mu\).}

Dies leuchtet unmittelbar ein; denn wenn \(\lambda\) durch \(\mu\) theilbar ist, so ist nach dem zweiten Elementarsatze der Theilbarkeit jede durch \(\lambda\) theilbare, d. h. in \(\mathfrak{o}\lambda\) enthaltene Zahl \(\varkappa\) auch theilbar durch \(\mu\), also in \(\mathfrak{o}\mu\) enthalten, mithin \(\mathfrak{o}\lambda>\mathfrak{o}\mu\); und umgekehrt, wenn \(\mathfrak{o}\lambda>\mathfrak{o}\mu\), so ist jede in \(\mathfrak{o}\lambda\) enthaltene Zahl, also z. B. \(\lambda\) selbst auch in \(\mathfrak{o}\mu\) enthalten, d. h. theilbar durch \(\mu\), w. z. b. w.

Um hiervon sogleich eine Anwendung zu machen, erinnern wir an den für zwei beliebige Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) geltenden Satz \((\mathfrak{a}, \mathfrak{b})\mathfrak{a}>\mathfrak{b}\) (\Go{de-V94-s171}{§. 171}, I); setzen wir \(\mathfrak{a}=\mathfrak{o}\), \(\mathfrak{b}=\mathfrak{o}\mu\), so folgt aus (4) der Satz:

IV. \emph{Die Norm der Zahl \(\mu\) ist theilbar durch \(\mu\).}

Derselbe ergiebt sich aber auch unmittelbar daraus, dass \(N(\mu)\) das Product aus den \(n\) mit \(\mu\) conjugirten, also ganzen Zahlen, und dass eine derselben \(=\mu\) ist; mithin ist
\[N(\mu)=\mu\nu,\tag{5}\]
wo \(\nu\) das Product aus den übrigen \(n-1\) Factoren, also eine ganze Zahl bedeutet, welche wir das \emph{Supplement}\Fn{In den früheren Auflagen habe ich \(\nu\) die zu \(\mu\) \emph{adjungirte} Zahl genannt, was aber unzweckmässig erscheint, weil diesem Worte von \Name{Galois} eine ganz andere Bedeutung beigelegt ist (\Go{de-V94-s160}{§. 160}).} der Zahl \(\mu\) nennen wollen. Da \(N(\mu)\) eine rationale Zahl, und folglich \(NN(\mu)=N(\mu)^n\) ist, so folgt aus (1):
\[N(\nu)=N(\mu)^{n-1}.\tag{6}\]

Wir bemerken noch, dass jeder Zahl \(\mu\) (nach \Go{de-V94-s167}{§. 167}) eine bestimmte Function einer Variabelen \(t\) entspricht, welche durch
\[\begin{aligned}f(t)&=(t-\mu')(t-\mu'')\ldots(t-\mu^{(n)})\\&=t^n+a_1t^{n-1}+\cdots+a_{n-1}t+a_n\end{aligned}\tag{7}\] \NFolio{V94}{543}definirt wird, und deren Coefficienten \(a_r\) in unserem Falle \emph{ganze} rationale Zahlen sind; insbesondere ist
\[S(\mu)=-a_1;\quad N(\mu)=(-1)^na_n,\tag{8}\]
und da \(f(\mu)=0\) ist, so ergiebt sich auch hieraus wieder der Satz IV und zugleich die Darstellung des Supplementes \(\nu\) durch die Gleichung
\[(-1)^{n-1}\nu=\mu^{n-1}+a_1\mu^{n-2}+\cdots+a_{n-1}.\tag{9}\]

Bedeutet \(\varepsilon\) irgend eine (in \(\mathfrak{o}\) enthaltene) \emph{Einheit}, also eine Zahl, welche in allen ganzen Zahlen aufgeht (\Go{de-V94-s174}{§. 174}), so ist \(\mathfrak{o}\) theilbar durch \(\mathfrak{o}\varepsilon\), und folglich
\[\mathfrak{o}\varepsilon=\mathfrak{o},\tag{10}\]
weil \(\mathfrak{o}\varepsilon\) auch theilbar durch \(\mathfrak{o}\) ist; und umgekehrt, wenn eine Zahl \(\varepsilon\) dieser Bedingung (10) genügt, so ist sie offenbar in \(\mathfrak{o}\) enthalten und zwar eine Einheit, weil die in \(\mathfrak{o}\) enthaltene Zahl 1, und folglich jede ganze Zahl durch \(\varepsilon\) theilbar ist\Fn{Allgemein, wenn \(\mathfrak{a}\) irgend ein endlicher, von Null verschiedener Modul, und \(\mathfrak{a}\varepsilon=\mathfrak{a}\) ist, so ist \(\varepsilon\) eine in der Ordnung \(\mathfrak{a}^0\) enthaltene Einheit, und umgekehrt genügt jede solche Einheit \(\varepsilon\) der Bedingung \(\mathfrak{a}\varepsilon=\mathfrak{a}\).}. Zufolge (4) ist diese, für jede in \(\mathfrak{o}\) enthaltene Einheit \(\varepsilon\) charakteristische Bedingung (10) gänzlich gleichbedeutend mit der folgenden
\[N(\varepsilon)=\pm1.\tag{11}\]
Dasselbe ergiebt sich aber auch so: wenn \(\varepsilon\) eine Einheit ist, also in der Zahl 1 aufgeht, so geht (nach I) die ganze rationale Zahl \(N(\varepsilon)\) auch in \(N(1)\), d. h. in 1 auf und ist folglich \(=\pm1\); umgekehrt, wenn eine ganze Zahl \(\varepsilon\) der Bedingung (11) genügt, so geht sie (nach IV) auch in der Zahl 1 auf, und ist folglich eine Einheit.

Betrachten wir jetzt eine Zahl \(\mu\), welche von Null verschieden und auch keine Einheit ist, so ist \(N(\mu)\) absolut \(\geqq2\), und umgekehrt; jede solche Zahl \(\mu\) ist gewiss durch alle Einheiten \(\varepsilon\), und ausserdem durch alle mit \(\mu\) associirten Zahlen \(\varepsilon\mu\) theilbar. Nun sind zwei Fälle möglich: wenn die Zahl \(\mu\) ausser den eben genannten Zahlen \(\varepsilon\) und \(\varepsilon\mu\) keinen anderen Divisor in \(\mathfrak{o}\) besitzt, so heisst \(\mu\) \emph{unzerlegbar} (in \(\mathfrak{o}\), was immer hinzuzudenken ist); sie soll dagegen \emph{zerlegbar} heissen, wenn sie einen von den Zahlen \(\varepsilon\) und \(\varepsilon\mu\) verschiedenen Divisor \(\alpha\) besitzt. In dem letzteren Falle ist \(\mu=\alpha\beta\), und es leuchtet ein, dass auch \(\beta\) weder eine Einheit, noch mit \(\mu\) associirt sein kann, weil sonst \(\alpha\) entweder mit \NFolio{V94}{544}\(\mu\) oder mit 1 associirt wäre; da ferner \(N(\mu)=N(\alpha)N(\beta)\) ist, so folgt, dass (absolut) \(N(\mu)>N(\alpha)>1\) ist. Zerlegt man nun \(\alpha\) und \(\beta\), falls es angeht, weiter in solche Factoren, die keine Einheiten sind, und fährt man so fort, so ergiebt sich aus der angeführten Beschaffenheit der Normen, dass diese Zerlegung nach einer endlichen Anzahl von Schritten ihr Ende finden muss; während also in dem aus \emph{allen} algebraischen Zahlen bestehenden Körper eine unbeschränkte Zerlegbarkeit der ganzen Zahlen stattfindet (\Go{de-V94-s174}{§. 174}), gilt für jeden \emph{endlichen} Körper \(\Omega\) der folgende Satz:

V. \emph{Jede zerlegbare Zahl ist darstellbar als Product aus einer endlichen Anzahl von unzerlegbaren Factoren.}

Diese Operation der Zerlegung einer Zahl \(\mu\) ist vollständig analog derjenigen, welche wir früher bei den Körpern \(R\) und \(J\) (§§. 8 und 159) beschrieben haben; aber in diesen beiden speciellen Fällen besass das Schlussresultat eine grössere Bestimmtheit als dasjenige, zu welchem wir hier gelangt sind, denn wir konnten damals beweisen, dass das System der unzerlegbaren Factoren von \(\mu\) ein im Wesentlichen bestimmtes, einziges war, vorausgesetzt, dass zwei associirte Zahlen als nicht wesentlich verschieden angesehen wurden. Dieser Nachweis gründete sich bei beiden Körpern auf diejenige Eigenschaft ihrer unzerlegbaren Zahlen, welche wir den \emph{Primzahl-Charakter} nennen wollen, die aber bei einem \emph{beliebigen} endlichen Körper \(\Omega\) mit der Unzerlegbarkeit keineswegs nothwendig verbunden ist. Um diesen Unterschied kurz bezeichnen zu können, stellen wir der obigen Eintheilung der Zahlen \(\omega\) in zerlegbare und unzerlegbare Zahlen die folgende gegenüber:

Eine von Null verschiedene Zahl \(\mu\), welche keine Einheit ist, soll eine \emph{Primzahl} (in \(\mathfrak{o}\)) heissen, wenn je zwei durch \(\mu\) nicht theilbare Zahlen \(\omega\) auch ein durch \(\mu\) untheilbares Product besitzen\Fn{Ist also \(\alpha\beta\) theilbar durch die Primzahl \(\mu\), so ist wenigstens einer der beiden Factoren \(\alpha\), \(\beta\) durch \(\mu\) theilbar. --- Aus dieser Definition folgt leicht, dass die kleinste, durch \(\mu\) theilbare natürliche Zahl \(p\) eine Primzahl in \(R\), und dass \(\pm N(\mu)=p^f\) ist; der Exponent \(f\), welcher immer \(>0\) und \(\leqq n\) ist, kann der \emph{Grad} der Primzahl \(\mu\) genannt werden. Die Umkehrung dieses Satzes ist im Allgemeinen nicht gestattet, doch gilt der folgende, ebenfalls leicht zu beweisende Satz: ist \(N(\mu)\) eine Primzahl in \(R\), so ist \(\mu\) eine Primzahl (ersten Grades) in \(\Omega\).}; giebt es aber zwei durch \(\mu\) nicht theilbare Zahlen \(\omega\), \NFolio{V94}{545}deren Product durch \(\mu\) theilbar ist, so soll \(\mu\) eine \emph{zusammengesetzte Zahl} heissen.

Es leuchtet unmittelbar ein, dass jede zerlegbare Zahl gewiss auch eine zusammengesetzte Zahl, also jede Primzahl gewiss eine unzerlegbare Zahl ist. In den beiden speciellen Fällen der Körper \(R\) und \(J\) decken sich nun beide Eintheilungen vollständig, d. h. jede unzerlegbare Zahl ist auch eine Primzahl, und jede zusammengesetzte Zahl ist auch eine zerlegbare Zahl, und man erkennt sofort, dass gerade hierin der Grund liegt, weshalb die Zerlegung einer Zahl in unzerlegbare Factoren eine einzige, völlig bestimmte war (§§. 8 und 159); dieselbe Bestimmtheit der Zerlegungen wird deshalb bei allen Körpern \(\Omega\) vorhanden sein, bei welchen die Begriffe der unzerlegbaren Zahl und der Primzahl sich vollständig decken. Sobald aber eine unzerlegbare Zahl \(\mu\) existirt, welche keine Primzahl, also eine zusammengesetzte Zahl ist, so giebt es zwei durch \(\mu\) nicht theilbare Zahlen \(\alpha\), \(\beta\), deren Product \(\gamma\) durch \(\mu\) theilbar, also von der Form \(\mu\nu\) ist; mag man nun die Zahlen \(\alpha\), \(\beta\), \(\nu\), wenn sie zerlegbar sind, auf irgend welche Weise in unzerlegbare Factoren aufgelöst haben, so entspringen aus den Gleichungen
\[\gamma=\alpha\beta\text{ und }\gamma=\mu\nu\]
\emph{zwei} Zerlegungen derselben Zahl \(\gamma\) in unzerlegbare Factoren, und diese beiden Zerlegungen sind \emph{wesentlich verschieden}, weil unter den Factoren der durch \(\mu\) nicht theilbaren Zahlen \(\alpha\) und \(\beta\) kein einziger mit \(\mu\) associirt sein kann.

Auf eine solche Erscheinung ist \Name{Kummer} bei seinen Untersuchungen über diejenigen Zahlengebiete \(\mathfrak{o}\) gestossen, welche aus dem Problem der Kreistheilung entspringen; aber durch die Einführung seiner \emph{idealen Zahlen} ist es ihm gelungen, die hiermit zusammenhängenden grossen Schwierigkeiten zu überwinden. Diese Schöpfung neuer Zahlen beruht auf einem Gedanken, welcher für unseren obigen Fall sich etwa in folgender Weise darstellen lässt. Wären die Zahlen \(\alpha\), \(\beta\), \(\mu\), \(\nu\), welche durch die Gleichung
\[\alpha\beta=\mu\nu\tag{12}\]
mit einander verbunden sind, ganze \emph{rationale} Zahlen und zwar ohne gemeinschaftlichen Theiler, so würde hieraus nach den in \(R\) herrschenden Gesetzen der Theilbarkeit eine \emph{Zerlegung} dieser Zahlen in rationale Factoren folgen, nämlich
\NFolio{V94}{546}\[\alpha=\alpha_1\alpha_2,\quad \beta=\beta_1\beta_2,\quad \mu=\alpha_1\beta_2,\quad \nu=\beta_1\alpha_2,\tag{13}\]
und zwar würde \(\alpha_1\) relative Primzahl zu \(\beta_1\), und ebenso \(\alpha_2\) relative Primzahl zu \(\beta_2\) sein; selbst wenn man nun diese Zerlegung nicht wirklich ausgeführt hätte, wenn man also die vier ganzen rationalen Zahlen \(\alpha_1\), \(\alpha_2\), \(\beta_1\), \(\beta_2\) noch nicht kännte, so wären dieselben doch \emph{wesentlich} bestimmt, und, was das Wichtigste ist, man wäre mit alleiniger Hülfe der \emph{gegebenen} Zahlen \(\alpha\), \(\beta\), \(\mu\), \(\nu\) völlig im Stande zu entscheiden, ob eine beliebige ganze rationale Zahl \(\omega\) durch eine der unbekannten Zahlen, z. B. durch \(\alpha_1\), \emph{theilbar} ist oder nicht; denn offenbar ist die Congruenz
\[\omega\equiv0\Mod{\alpha_1}\tag{14}\]
völlig gleichbedeutend mit jeder der beiden Congruenzen
\[\beta\omega\equiv0\Mod{\mu},\quad \nu\omega\equiv0\Mod{\alpha}.\tag{15}\]

Wir haben es nun in Wahrheit nicht mit rationalen, sondern mit Zahlen \(\alpha\), \(\beta\), \(\mu\), \(\nu\) zu thun, welche dem Gebiete \(\mathfrak{o}\) angehören, und da die Zahl \(\mu\) unzerlegbar, und keine der Zahlen \(\alpha\), \(\beta\) durch \(\mu\) theilbar ist, so existirt innerhalb \(\mathfrak{o}\) eine Zerlegung von der Form (13) in Wirklichkeit nicht; aber obgleich eine Zahl wie \(\alpha_1\) nicht in \(\mathfrak{o}\) vorhanden ist, so kann man mit \Name{Kummer} doch eine solche Zahl \(\alpha_1\) als einen \emph{idealen} Factor der \emph{wirklichen} Zahl \(\mu\) in die Untersuchung einführen; diese ideale Zahl \(\alpha_1\) tritt zwar niemals isolirt auf, aber in Verbindung mit anderen, ebenfalls idealen Zahlen \(\alpha_2\), \(\beta_2\) kann sie wirkliche Zahlen \(\alpha\), \(\mu\) des Gebietes \(\mathfrak{o}\) erzeugen, und vor allen Dingen lässt sich die \emph{Theilbarkeit} einer beliebigen wirklichen Zahl \(\omega\) durch die ideale Zahl \(\alpha_1\) mit voller Klarheit, nämlich durch jede der beiden obigen Congruenzen (15) definiren.

Eine solche fingirte Zahl \(\alpha_1\) wird man eine \emph{ideale Primzahl} nennen, wenn je zwei durch \(\alpha_1\) nicht theilbare Zahlen ein Product geben, welches ebenfalls durch \(\alpha_1\) nicht theilbar ist; man kann auch \emph{Potenzen} solcher Primzahlen einführen und die Theilbarkeit einer beliebigen wirklichen Zahl \(\omega\) durch \(\alpha_1^r\) so definiren, dass die Congruenz
\[\omega\equiv0\Mod{\alpha_1^r}\]
als gleichbedeutend mit jeder der beiden Congruenzen
\[\beta^r\omega\equiv0\Mod{\mu^r},\quad \nu^r\omega\equiv0\Mod{\alpha^r}\] \NFolio{V94}{547}angesehen wird. Zur Erläuterung möge folgendes einfache, schon in §§. 16, 159 erwähnte Beispiel dienen\Fn{Dasselbe ist ausführlicher behandelt in meiner Abhandlung \emph{Sur la théorie des nombres entiers algébriques} \Go{de-F76-s7}{§§. 7}--12 (Paris 1877; Abdruck aus dem Bulletin des Sciences math. et astron. von Darboux und Hoüel, \(1^{\text{re}}\) série, t. XI, et \(2^{\text{e}}\) série, t. I).}.

Der quadratische Körper \(\Omega\), welcher aus einer Wurzel \(\theta\) der Gleichung
\[\theta^2+5=0\tag{16}\]
entspringt, hat die Grundzahl \(D=-20\), und der endliche Modul
\[\mathfrak{o}=[1, \theta]\tag{17}\]
ist (nach \Go{de-V94-s175}{§. 175}) der Inbegriff aller in \(\Omega\) enthaltenen ganzen Zahlen
\[\omega=x+y\theta,\tag{18}\]
wo \(x\), \(y\) beliebige ganze rationale Zahlen bedeuten. Da hieraus
\[N(\omega)=\omega\omega'=(x+y\theta)(x-y\theta)=x^2+5y^2\tag{19}\]
folgt, so sind die einzigen Einheiten die beiden Zahlen \(\pm1\). Nun sind die vier Zahlen
\[\alpha=3,\quad \beta=7,\quad \mu=1+2\theta,\quad \nu=1-2\theta\tag{20}\]
durch die Gleichung (12) mit einander verbunden, und zwar sind sie alle \emph{unzerlegbar}; denn wäre z. B. \(\alpha=3=\alpha_1\alpha_2\), und keine der beiden ganzen Zahlen \(\alpha_1\), \(\alpha_2\) eine Einheit, so würde aus \(N(\alpha)=9=N(\alpha_1)N(\alpha_2)\) folgen, dass \(N(\alpha_1)=N(\alpha_2)=3\) sein müsste, was aber zufolge (19) unmöglich ist; und ebenso würde sich die Unzerlegbarkeit der drei anderen Zahlen \(\beta\), \(\mu\), \(\nu\) beweisen lassen\Fn{Vergl. §§. 71, 159.}. Man wird daher vier \emph{ideale} Zahlen \(\alpha_1\), \(\alpha_2\), \(\beta_1\), \(\beta_2\) einführen und so definiren, dass eine beliebige Zahl \(\omega\) \emph{theilbar} durch \(\alpha_1\), \(\alpha_2\), \(\beta_1\), \(\beta_2\) heisst, wenn die entsprechende Congruenz
\[\nu\omega\equiv0\Mod{3}\tag{\(\alpha_1\)}\]
\[\mu\omega\equiv0\Mod{3}\tag{\(\alpha_2\)}\]
\[\mu\omega\equiv0\Mod{7}\tag{\(\beta_1\)}\]
\[\nu\omega\equiv0\Mod{7}\tag{\(\beta_2\)}\]
erfüllt ist. Zufolge (18) und (20) ist aber
\[\begin{aligned}\nu\omega&=(x+10y)+(y-2x)\theta\\\mu\omega&=(x-10y)+(y+2x)\theta,\end{aligned}\tag{21}\] \NFolio{V94}{548}und die vorstehenden Congruenzen gehen über in
\[x+y\equiv0\Mod{3}\tag{\(\alpha_1\)}\]
\[x-y\equiv0\Mod{3}\tag{\(\alpha_2\)}\]
\[x-3y\equiv0\Mod{7}\tag{\(\beta_1\)}\]
\[x+3y\equiv0\Mod{7}.\tag{\(\beta_2\)}\]
Setzt man ferner \(\omega_1=x_1+y_1\theta\), so wird \(\omega\omega_1=x_2+y_2\theta\), wo \(x_2=xx_1-5yy_1\), \(y_2=xy_1+yx_1\), mithin z. B.:
\[x_2+y_2\equiv(x+y)(x_1+y_1)\Mod{3};\]
hieraus folgt mit Rücksicht auf \((\alpha_1)\), dass das Product \(\omega\omega_1\) dann und nur dann durch die ideale Zahl \(\alpha_1\) theilbar ist, wenn mindestens einer der beiden Factoren \(\omega\), \(\omega_1\) durch \(\alpha_1\) theilbar ist, und folglich werden wir \(\alpha_1\) eine ideale \emph{Primzahl} nennen; ganz dasselbe gilt, wie man leicht findet, auch für die drei anderen idealen Zahlen \(\alpha_2\), \(\beta_1\), \(\beta_2\). Da ferner die Zahl \(\mu\) theilbar durch \(\alpha_1\), untheilbar durch \(\alpha_2\), und ebenso die Zahl \(\nu\) theilbar durch \(\alpha_2\), untheilbar durch \(\alpha_1\) ist, so sind die beiden idealen Primzahlen \(\alpha_1\), \(\alpha_2\) als \emph{verschieden} anzusehen, und in demselben Sinne sind die Zahlen \(\beta_1\), \(\beta_2\) von einander und von \(\alpha_1\), \(\alpha_2\) verschieden. Nun geht aus \((\alpha_1)\) und \((\alpha_2)\) hervor, dass eine Zahl \(\omega\) dann und nur dann durch die Zahl \(\alpha=3\) theilbar ist, wenn sie sowohl durch \(\alpha_1\) als auch durch \(\alpha_2\) theilbar ist, und da \(\alpha_1\), \(\alpha_2\) für zwei verschiedene ideale Primzahlen zu halten sind, so wird man nach Analogie der Theorie der rationalen Zahlen die Zahl \(\alpha=3\) als \emph{wesentlich} identisch mit dem \emph{Producte} dieser Zahlen \(\alpha_1\), \(\alpha_2\) ansehen, also in diesem Sinne \(\alpha=\alpha_1\alpha_2\) setzen; ebenso würden sich die drei anderen Gleichungen in (13) rechtfertigen lassen, und diese Zerlegungen der Zahlen \(\alpha\), \(\beta\), \(\mu\), \(\nu\) in ideale \emph{Factoren} \(\alpha_1\), \(\alpha_2\), \(\beta_1\), \(\beta_2\) würden in (12) eine schöne \emph{Bestätigung} finden.

Durch die Einführung dieser und unendlich vieler anderen idealen Primzahlen, sowie ihrer Potenzen, gewinnt nun die Theorie dieses Zahlengebietes \(\mathfrak{o}\) eine bewunderungswürdige Einfachheit; in der That gelangt man auf diese Weise zu dem überraschenden Resultate, dass die in der Theorie der rationalen (ebenso der complexen) Zahlen herrschenden allgemeinen Gesetze der Theilbarkeit, welche in unserem Gebiete \(\mathfrak{o}\) ihre Geltung zu verlieren drohten, nun vollständig wieder hergestellt werden; jede Zahl \(\omega\) des Gebietes \(\mathfrak{o}\) kann wie ein Product von völlig bestimmten Potenzen von wirklichen oder idealen Primzahlen angesehen werden, \NFolio{V94}{549}und sie geht dann und nur dann in einer zweiten Zahl auf, wenn diese durch jede solche Potenz theilbar ist.

Mit diesem Versuche, den Grundgedanken der Kummer'schen Schöpfung zu erläutern, müssen wir uns hier begnügen; es würde sich nämlich selbst bei dem einfachen, hier gewählten Beispiele bald zeigen, dass eine völlig klare und strenge Durchführung dieser Untersuchung einige Schwierigkeiten darbietet, die zwar nicht erheblich sind, deren Beseitigung aber doch etwas umständlich ist. In bei weitem höheren Maasse treten solche Schwierigkeiten auf, wenn man zu Körpern höheren Grades übergehen oder gar, was unsere eigentliche Aufgabe ist, die allgemeinen Gesetze der Theilbarkeit ergründen will, welche für \emph{jeden} endlichen Körper \(\Omega\) gelten. Wegen dieser Schwierigkeiten, deren genauere Erörterung uns hier zu weit führen würde\Fn{Vergl. die Einleitung der Schrift \emph{Sur la théorie des nombres entiers algébriques.}}, verzichten wir im Folgenden gänzlich auf die Einführung \emph{idealer Zahlen} und gründen unsere Theorie auf einen anderen Begriff, den Begriff des \emph{Ideals}, worunter immer ein mit gewissen charakteristischen Eigenschaften begabtes System von unendlich vielen \emph{wirklichen} Zahlen verstanden werden soll.

Es wird gut sein, diesen Begriff an unserem obigen Beispiele zu erläutern. Die erforderliche und hinreichende Bedingung dafür, dass eine ganze Zahl \(\omega=x+y\theta\) durch die ideale Primzahl \(\alpha_1\) theilbar ist, besteht nach \((\alpha_1)\) darin, dass \(x\equiv2y\Mod{3}\), also \(x=3z+2y\) ist, wo \(z\) eine beliebige ganze rationale Zahl bedeutet; jede solche Zahl \(\omega\) ist also von der Form \(3z+(2+\theta)y\). Bezeichnet man daher mit \(\mathfrak{a}_1\) den Inbegriff \emph{aller} durch \(\alpha_1\) theilbaren Zahlen \(\omega\), so ist
\[\mathfrak{a}_1=[3, 2+\theta],\tag{22}\]
und ebenso findet man, dass die Inbegriffe aller durch \(\alpha_2\), \(\beta_1\), \(\beta_2\) theilbaren Zahlen resp. die Moduln
\[\mathfrak{a}_2=[3, 1+\theta],\quad \mathfrak{b}_1=[7, 3+\theta],\quad \mathfrak{b}_2=[7, 4+\theta]\tag{22}\]
sind. Bilden wir nun auch die Inbegriffe
\[\begin{aligned}&\mathfrak{o}\alpha=[3, 3\theta],\quad \mathfrak{o}\beta=[7, 7\theta],\\&\mathfrak{o}\mu=[1+2\theta, -10+\theta],\quad \mathfrak{o}\nu=[1-2\theta, 10+\theta]\end{aligned}\tag{23}\]
der durch \(\alpha\), \(\beta\), \(\mu\), \(\nu\) theilbaren Zahlen, von denen die letzteren in (21) dargestellt sind, so ergiebt sich leicht, dass diese acht Moduln durch die Gleichungen
\NFolio{V94}{550}\[\mathfrak{o}\alpha=\mathfrak{a}_1\mathfrak{a}_2,\quad \mathfrak{o}\beta=\mathfrak{b}_1\mathfrak{b}_2,\quad \mathfrak{o}\mu=\mathfrak{a}_1\mathfrak{b}_2,\quad \mathfrak{o}\nu=\mathfrak{b}_1\mathfrak{a}_2\tag{24}\]
mit einander verbunden sind. Zunächst freilich erscheinen die rechts befindlichen Producte von je zwei zweigliedrigen Moduln als die viergliedrigen Moduln
\[\begin{aligned}\mathfrak{a}_1\mathfrak{a}_2&=[9, 3+3\theta, 6+3\theta, -3+3\theta]\\\mathfrak{b}_1\mathfrak{b}_2&=[49, 21+7\theta, 28+7\theta, 7+7\theta]\\\mathfrak{a}_1\mathfrak{b}_2&=[21, 12+3\theta, 14+7\theta, 3+6\theta]\\\mathfrak{b}_1\mathfrak{a}_2&=[21, 7+7\theta, 9+3\theta, -2+4\theta],\end{aligned}\]
aber diese und auch die Moduln \(\mathfrak{o}\mu\), \(\mathfrak{o}\nu\) lassen sich nach der in \Go{de-V94-s172}{§. 172} angegebenen Methode auf zweigliedrige Moduln von der Form \([a, b+c\theta]\) reduciren, wo \(a\), \(b\), \(c\) ganze rationale Zahlen bedeuten; diese Reduction ist in den dortigen Beispielen, wo man nur \(\omega_1=1\), \(\omega_2=\theta\) zu setzen braucht, schon ausgeführt und ergiebt als Resultat die Gleichungen (24). Offenbar bilden nun diese Zerlegungen (24), in welchen nur von wirklich in \(\mathfrak{o}\) enthaltenen Zahlen die Rede ist, einen vollständigen Ersatz für die Zerlegungen (13), die innerhalb dieses Gebietes \(\mathfrak{o}\) schlechterdings unausführbar sind.

\Head{\SecMark{V94-s177}{§ 177}§. 177.}
Das soeben behandelte Beispiel lässt vermuthen, dass die eigenthümlichen Lücken, die bei der Untersuchung über die Theilbarkeit der Zahlen \(\omega\) innerhalb eines Gebietes \(\mathfrak{o}\) auftreten und eine gewisse Unvollständigkeit desselben erkennen lassen, dadurch ausgefüllt werden können, dass man statt der \emph{einzelnen} Zahlen \(\omega\) in \(\mathfrak{o}\) ganze \emph{Systeme} solcher Zahlen einführt. Am nächsten liegt, wenn \(\mu\) eine bestimmte, von Null verschiedene Zahl in \(\mathfrak{o}\) bedeutet, die Betrachtung des schon im vorigen Paragraphen besprochenen Systems \(\mathfrak{m}=\mathfrak{o}\mu\) \emph{aller durch \(\mu\) theilbaren Zahlen \(\omega\mu\)}. Wir heben die dort erwähnten Elementarsätze der Theilbarkeit nochmals als Eigenschaften eines jeden solchen Systems \(\mathfrak{m}\) in folgender Weise hervor:

I. \emph{Das System \(\mathfrak{m}\) besteht aus lauter ganzen Zahlen des Körpers \(\Omega\), und diese Zahlen reproduciren sich durch Addition und Subtraction, d. h. \(\mathfrak{m}\) ist ein durch \(\mathfrak{o}\) theilbarer, also ganzer Modul.}

II. \emph{Ist \(\lambda\) eine in \(\mathfrak{m}\) enthaltene Zahl, so ist jede durch \(\lambda\) theilbare Zahl \(\omega\lambda\) des Körpers \(\Omega\) ebenfalls in \(\mathfrak{m}\) enthalten, d. h. das Product \(\mathfrak{o}\mathfrak{m}\) ist theilbar durch \(\mathfrak{m}\).}

\NFolio{V94}{551}Dieselben beiden Eigenschaften kommen aber nicht bloss solchen Systemen \(\mathfrak{m}\) zu, welche von der Form \(\mathfrak{o}\mu\) sind, sondern z. B. auch dem System \(\mathfrak{m}\) aller in \(\mathfrak{o}\) enthaltenen Wurzeln \(\omega\) einer Congruenz von der Form \(\nu\omega\equiv0\Mod{\alpha}\), wo \(\nu\) und \(\alpha\) bestimmte Zahlen in \(\mathfrak{o}\) bedeuten, und in dem eben behandelten Beispiel hat sich gezeigt, dass es solche Systeme \(\mathfrak{m}\) giebt, welche schlechterdings nicht von der Form \(\mathfrak{o}\mu\) sind, die aber doch einen wesentlichen Dienst leisten, indem sie bei den Untersuchungen über die Theilbarkeit einen gewissen Ersatz für die fehlende (ideale) Zahl \(\mu\) liefern. Diese Erscheinung veranlasst uns, von der Existenz einer Zahl \(\mu\), durch welche ein solches System \(\mathfrak{m}\) erzeugt werden könnte, ganz abzusehen und lediglich an den Eigenschaften I und II festzuhalten, welche an sich einen vollkommen klaren und bestimmten, von der Existenz einer erzeugenden Zahl \(\mu\) unabhängigen Sinn haben. Jedes System \(\mathfrak{m}\), welches diese beiden Eigenschaften besitzt, wollen wir (wegen der im vorigen Paragraphen besprochenen Beziehung zu \Name{Kummer}'s idealen Zahlen) ein \emph{Ideal} des Körpers \(\Omega\) oder des Gebietes \(\mathfrak{o}\) nennen; ist aber \(\mathfrak{m}=\mathfrak{o}\mu\), giebt es also eine Zahl \(\mu\), durch welche das Ideal \(\mathfrak{m}\) in der angegebenen Weise erzeugt wird, so soll \(\mathfrak{m}\) ein \emph{Hauptideal} genannt werden, weil solche Ideale unter den übrigen eine ähnliche oder vielmehr dieselbe Stellung einnehmen, welche z. B. in der Theorie der binären quadratischen Formen den der Hauptclasse angehörigen Formen unter den übrigen zukommt.

Zufolge dieser Definition würde die Zahl Null für sich allein ein Ideal bilden, und manche der im Folgenden zu entwickelnden Sätze würden ihre Gültigkeit auch für diesen besonderen Fall nicht verlieren; da es aber für die Ausdrucksweise lästig sein würde, die etwaigen Ausnahmen immer anzugeben, so wollen wir diesen Fall lieber gänzlich ausschliessen. Die vollständige Definition lautet daher:

III. \emph{Ein Modul \(\mathfrak{m}\) heisst ein Ideal (in \(\mathfrak{o}\)), wenn er von Null verschieden ist und den beiden Bedingungen \(\mathfrak{m}>\mathfrak{o}\), \(\mathfrak{o}\mathfrak{m}>\mathfrak{m}\) genügt.}

Unsere Aufgabe besteht nun darin, aus dieser Erklärung alle Eigenschaften der in \(\mathfrak{o}\) enthaltenen Ideale und alle ihre Beziehungen zu einander abzuleiten. In dieser \emph{Theorie der Ideale} sind (nach \Go{de-V94-s176}{§. 176}, III) jedenfalls die \emph{Gesetze der Theilbarkeit der Zahlen} innerhalb \(\mathfrak{o}\) vollständig enthalten; aber es wird sich auch \NFolio{V94}{552}umgekehrt zeigen, dass diese Theilbarkeitsgesetze nur durch Zuziehung \emph{aller} Ideale gewonnen werden können. Da jedes Ideal ein Modul ist, so benutzen wir hierbei alle Begriffe und Sätze der allgemeinen Theorie der Moduln (\Go{de-V94-s168}{§§. 168}--172); die Theorie der Ideale \(\mathfrak{m}\) wird aber in Folge der zweiten Eigenschaft, nach welcher \(\mathfrak{o}\mathfrak{m}>\mathfrak{m}\) ist, eine bei Weitem bestimmtere Gestalt erhalten.

Wir bemerken zunächst, dass jedes Ideal \(\mathfrak{m}\) zufolge der ersten Eigenschaft \(\mathfrak{m}>\mathfrak{o}\) ein \emph{endlicher} Modul ist (\Go{de-V94-s172}{§. 172}, V), und da es zufolge der zweiten Eigenschaft \(\mathfrak{o}\mathfrak{m}>\mathfrak{m}\) offenbar \(n\) von einander unabhängige Zahlen enthält, so ist jedes Ideal \(\mathfrak{m}\) ein Modul von der Form (8) in \Go{de-V94-s175}{§. 175}. Sodann leuchtet ein, dass diese zweite Eigenschaft, weil \(\mathfrak{z}>\mathfrak{o}\), also \(\mathfrak{m}>\mathfrak{o}\mathfrak{m}\) ist, sich in der schärferen Form
\[\mathfrak{o}\mathfrak{m}=\mathfrak{m}\tag{1}\]
darstellen lässt, und hierin liegt, weil \(\mathfrak{o}\) offenbar selbst ein \emph{Ideal} ist, ein erster Satz über die Multiplication der Ideale, mit welcher wir uns sogleich näher zu beschäftigen haben. Schon hieraus erkennt man, dass dieses in allen Idealen aufgehende Ideal \(\mathfrak{o}\) hier dieselbe Stellung einnimmt, wie die Zahl 1 in der rationalen Zahlentheorie. Wir können hinzufügen, dass \(\mathfrak{o}\) ein \emph{Hauptideal} ist; denn wenn \(\varepsilon=1\) oder irgend eine andere Einheit ist, so ist \(\mathfrak{o}\varepsilon=\mathfrak{o}\) (\Go{de-V94-s176}{§. 176}, (10)). Ferner leuchtet ein, dass ein Hauptideal \(\mathfrak{o}\mu\) stets und nur dann durch ein Ideal \(\mathfrak{m}\) theilbar ist, wenn die Zahl \(\mu\) in \(\mathfrak{m}\) enthalten ist, weil \(\mathfrak{o}\mathfrak{m}>\mathfrak{m}\), und \(\mu\) in \(\mathfrak{o}\mu\) enthalten ist. Aus diesem Grunde wollen wir von jeder in \(\mathfrak{m}\) enthaltenen \emph{Zahl} \(\mu\) (selbst von der Zahl Null) auch sagen, sie sei \emph{theilbar durch} \(\mathfrak{m}\), oder \(\mathfrak{m}\) \emph{gehe in \(\mu\) auf}, oder \(\mathfrak{m}\) sei ein \emph{Theiler von} \(\mu\). Offenbar ist \(\mathfrak{o}\) das \emph{einzige} Ideal, das in einer Einheit \(\varepsilon\) aufgeht, weil \(\mathfrak{o}\varepsilon=\mathfrak{o}\) ist. Ebenso soll ein Ideal \(\mathfrak{m}\) \emph{theilbar durch die Zahl} \(\alpha\) heissen, wenn \(\mathfrak{m}>\mathfrak{o}\alpha\), also jede in \(\mathfrak{m}\) enthaltene Zahl \(\mu\) durch \(\alpha\) theilbar ist; setzt man \(\mu=\alpha\beta\), so erkennt man leicht, dass die Quotienten \(\beta\), welche allen Zahlen \(\mu\) entsprechen, ein \emph{Ideal} \(\mathfrak{b}=\mathfrak{m}\alpha^{-1}\) bilden, mithin \(\mathfrak{m}=\alpha\mathfrak{b}\) ist (vergl. den unten folgenden Satz VII). Nach diesen vorläufigen Bemerkungen wenden wir uns zu den folgenden Hauptsätzen über die Multiplication der Ideale.

IV. \emph{Das Product von zwei Idealen \(\mathfrak{a}\), \(\mathfrak{b}\) ist ein Ideal und zwar ein gemeinsames Vielfaches von \(\mathfrak{a}\), \(\mathfrak{b}\), mithin}
\[\mathfrak{a}\mathfrak{b}>\mathfrak{a}-\mathfrak{b}.\tag{2}\]

\NFolio{V94}{553}Denn weil \(\mathfrak{a}\) und \(\mathfrak{b}\) von Null verschieden sind, so gilt dasselbe von \(\mathfrak{a}\mathfrak{b}\); aus \(\mathfrak{o}\mathfrak{a}=\mathfrak{a}\) folgt ferner \(\mathfrak{o}(\mathfrak{a}\mathfrak{b})=(\mathfrak{o}\mathfrak{a})\mathfrak{b}=\mathfrak{a}\mathfrak{b}\); da endlich \(\mathfrak{a}\) und \(\mathfrak{b}\) durch \(\mathfrak{o}\) theilbar sind, so ist \(\mathfrak{a}\mathfrak{b}\) (nach \Go{de-V94-s170}{§. 170}, I) theilbar durch \(\mathfrak{o}\mathfrak{b}\) und \(\mathfrak{a}\mathfrak{o}\), d. h. durch \(\mathfrak{b}\) und \(\mathfrak{a}\), also auch durch \(\mathfrak{o}\), w. z. b. w.

V. \emph{Jedes Ideal \(\mathfrak{m}\) ist ein eigentlicher Modul, dessen Ordnung \(=\mathfrak{o}\), mithin}
\[\mathfrak{m}\mathfrak{m}^{-1}=\mathfrak{o}.\tag{3}\]

Denn \(\mathfrak{m}\) ist ein endlicher, von Null verschiedener Modul, der aus lauter algebraischen Zahlen besteht; mithin lässt sich \(\mathfrak{m}\) (nach \Go{de-V94-s173}{§. 173}, VI) durch Multiplication mit einem Modul \(\mathfrak{n}\), dessen Zahlen im Körper \(\Omega\) enthalten sind, in einen Modul \(\mathfrak{m}\mathfrak{n}\) verwandeln, welcher \(<\mathfrak{z}\) ist und aus lauter \emph{ganzen} Zahlen des Körpers \(\Omega\) besteht, also \(>\mathfrak{o}\) ist; da nun \(\mathfrak{o}\mathfrak{z}=\mathfrak{o}\mathfrak{o}=\mathfrak{o}\), und \(\mathfrak{o}(\mathfrak{m}\mathfrak{n})=(\mathfrak{o}\mathfrak{m})\mathfrak{n}=\mathfrak{m}\mathfrak{n}\) ist, so folgt aus \(\mathfrak{z}>\mathfrak{m}\mathfrak{n}>\mathfrak{o}\) durch Multiplication mit \(\mathfrak{o}\), dass \(\mathfrak{m}\mathfrak{n}=\mathfrak{o}\) ist, woraus alles Uebrige sich leicht ergiebt. Denn wenn man mit der Ordnung \(\mathfrak{m}^0\) multiplicirt und berücksichtigt, dass stets \(\mathfrak{m}\mathfrak{m}^0=\mathfrak{m}\) ist (\Go{de-V94-s170}{§. 170}, (23)), so erhält man zunächst \(\mathfrak{o}\mathfrak{m}^0=\mathfrak{o}\), also \(\mathfrak{m}^0>\mathfrak{o}\), und da andererseits aus \(\mathfrak{o}\mathfrak{m}>\mathfrak{m}\) auch \(\mathfrak{o}>\mathfrak{m}^0\) folgt, so ist \(\mathfrak{m}^0=\mathfrak{o}\)\Fn{Dies würde sich auch ohne Zuziehung des Satzes VI in \Go{de-V94-s173}{§. 173} leicht beweisen lassen.}. Jedes Ideal \(\mathfrak{m}\) ist also ein Factor seiner Ordnung \(\mathfrak{o}=\mathfrak{m}\mathfrak{n}\), und hieraus folgt (nach \Go{de-V94-s170}{§. 170}, V), dass \(\mathfrak{m}\) ein \emph{eigentlicher} Modul, dass \(\mathfrak{m}^{-1}=\mathfrak{o}\mathfrak{n}\), und \(\mathfrak{m}\mathfrak{m}^{-1}=\mathfrak{o}\) ist, w. z. b. w.

VI. \emph{Sind \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{b}'\) Ideale, und ist \(\mathfrak{a}\mathfrak{b}>\mathfrak{a}\mathfrak{b}'\), so ist \(\mathfrak{b}>\mathfrak{b}'\); aus \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{b}'\) folgt \(\mathfrak{b}=\mathfrak{b}'\), und wenn \(\mathfrak{a}>\mathfrak{a}\mathfrak{b}\), so ist \(\mathfrak{b}=\mathfrak{o}\).}

Dies ergiebt sich unmittelbar durch Multiplication mit \(\mathfrak{a}^{-1}\) mit Rücksicht auf (3) und (1).

VII. \emph{Ist das Ideal \(\mathfrak{m}\) theilbar durch das Ideal \(\mathfrak{a}\), so giebt es ein (und nur ein) Ideal \(\mathfrak{b}\), welches der Bedingung \(\mathfrak{a}\mathfrak{b}=\mathfrak{m}\) genügt, und zwar ist \(\mathfrak{b}=\mathfrak{m}:\mathfrak{a}=\mathfrak{m}\mathfrak{a}^{-1}\).}

Denn der Modul \(\mathfrak{b}=\mathfrak{m}\mathfrak{a}^{-1}\), welcher (nach \Go{de-V94-s170}{§. 170}, VII) auch \(=\mathfrak{m}:\mathfrak{a}\) ist, erfüllt zufolge (3) und (1) die Forderung \(\mathfrak{a}\mathfrak{b}=\mathfrak{m}\) und ist daher auch von Null verschieden; aus \(\mathfrak{m}>\mathfrak{a}\) folgt durch Multiplication mit \(\mathfrak{a}^{-1}\), dass \(\mathfrak{b}>\mathfrak{o}\) ist, und da \(\mathfrak{o}\mathfrak{b}=(\mathfrak{o}\mathfrak{m})\mathfrak{a}^{-1}=\mathfrak{m}\mathfrak{a}^{-1}=\mathfrak{b}\) ist, so ist \(\mathfrak{b}\) ein Ideal, w. z. b. w.

\NFolio{V94}{554}Durch diesen Satz, welcher als eine Umkehrung des Satzes IV angesehen werden kann, ist der wichtige Zusammenhang zwischen den Begriffen der \emph{Theilbarkeit} der Ideale und ihrer \emph{Multiplication} aufgedeckt\Fn{Hierin bestand die grösste Schwierigkeit, welche bei der ersten Begründung der Ideal-Theorie zu überwinden war. Um dieselbe zu würdigen, vergleiche man die zweite und dritte Auflage dieses Werkes und \Go{de-F76-s23}{§. 23} meiner Schrift \emph{Sur la théorie des nombres entiers algébriques} (Paris 1877); denn wenn jetzt durch Zuziehung des Satzes VI in \Go{de-V94-s173}{§. 173} dieser Cardinalpunct schon im Anfange der Theorie gewonnen wird, so lassen die früheren Darstellungen das Wesen desselben deutlicher erkennen, was für gewisse Verallgemeinerungen der Ideal-Theorie sehr wichtig ist.}. Der Kürze halber wollen wir in der Folge unter einem \emph{Factor eines Ideals} \(\mathfrak{m}\) ausschliesslich jeden \emph{Theiler} \(\mathfrak{a}\) von \(\mathfrak{m}\) verstehen, der selbst ein \emph{Ideal} ist. Dann besteht folgender Satz:

VIII. \emph{Die Anzahl der Factoren eines Ideals ist endlich.}

Denn wählt man aus dem Ideal \(\mathfrak{m}\) nach Belieben eine von Null verschiedene Zahl \(\mu\), so ist (nach \Go{de-V94-s176}{§. 176}, II) die Classenanzahl \((\mathfrak{o}, \mathfrak{o}\mu)=\pm N(\mu)>0\), und folglich giebt es (nach \Go{de-V94-s171}{§. 171}, II) nur eine endliche Anzahl von Moduln, welche \(>\mathfrak{o}\) und zugleich \(<\mathfrak{o}\mu\) sind; da aber \(\mathfrak{o}\mu>\mathfrak{m}\), so ist jeder Factor von \(\mathfrak{m}\) ein solcher Modul, und folglich ist auch die Anzahl dieser Factoren endlich, w. z. b. w.

IX. \emph{Jedes Ideal \(\mathfrak{m}\) kann durch Multiplication mit einem Ideal \(\mathfrak{n}\) in ein Hauptideal \(\mathfrak{o}\mu=\mathfrak{m}\mathfrak{n}\) verwandelt werden}\Fn{Vergl. \Go{de-V94-s178}{§. 178}, XI.}.

Denn wenn \(\mu\) wieder irgend eine von Null verschiedene Zahl in \(\mathfrak{m}\) bedeutet, so ist \(\mathfrak{o}\mu>\mathfrak{m}\), woraus der Satz (nach VII) folgt. Da ferner \(N(\mu)\) (nach \Go{de-V94-s176}{§. 176}, IV) durch \(\mu\), also auch durch \(\mathfrak{m}\) theilbar und von Null verschieden ist, so ergiebt sich (aus \Go{de-V94-s172}{§. 172}, I) noch der folgende Satz:

X. \emph{In jedem Ideal \(\mathfrak{m}\) giebt es unendlich viele rationale Zahlen, deren Inbegriff}
\[\mathfrak{m}-\mathfrak{z}=[m]\]
\emph{ist, wo \(m=(\mathfrak{z}, \mathfrak{m})\) die kleinste durch \(\mathfrak{m}\) theilbare natürliche Zahl bedeutet.}

\Head{\SecMark{V94-s178}{§ 178}§. 178.}
Der grösste gemeinsame Theiler \(\mathfrak{a}+\mathfrak{b}\) und das kleinste gemeinsame Vielfache \(\mathfrak{a}-\mathfrak{b}\) von zwei Idealen \(\mathfrak{a}\), \(\mathfrak{b}\) sind ebenfalls \NFolio{V94}{555}\emph{Ideale.} Denn jedenfalls sind die Moduln \(\mathfrak{a}+\mathfrak{b}\) und \(\mathfrak{a}-\mathfrak{b}\) theilbar durch \(\mathfrak{o}\), weil dasselbe von \(\mathfrak{a}\) und \(\mathfrak{b}\) gilt; da nun \(\mathfrak{a}-\mathfrak{b}\) theilbar ist durch \(\mathfrak{a}\) und \(\mathfrak{b}\), so ist \(\mathfrak{o}(\mathfrak{a}-\mathfrak{b})\) theilbar durch \(\mathfrak{o}\mathfrak{a}\) und \(\mathfrak{o}\mathfrak{b}\), d. h. durch \(\mathfrak{a}\) und \(\mathfrak{b}\), also auch durch \(\mathfrak{a}-\mathfrak{b}\); und da das von Null verschiedene Product \(\mathfrak{a}\mathfrak{b}\) (nach \Go{de-V94-s177}{§. 177}, IV) durch \(\mathfrak{a}-\mathfrak{b}\) theilbar ist, so ist \(\mathfrak{a}-\mathfrak{b}\) auch von Null verschieden und folglich ein Ideal. Da ferner \(\mathfrak{o}(\mathfrak{a}+\mathfrak{b})=\mathfrak{o}\mathfrak{a}+\mathfrak{o}\mathfrak{b}=\mathfrak{a}+\mathfrak{b}\), und \(\mathfrak{a}+\mathfrak{b}\) als Theiler des Ideals \(\mathfrak{a}\) oder \(\mathfrak{b}\) gewiss von Null verschieden ist, so ist \(\mathfrak{a}+\mathfrak{b}\) ein Ideal. Dasselbe gilt offenbar von dem gemeinsamen grössten Theiler und kleinsten Vielfachen von beliebig vielen Idealen, und es ergeben sich die folgenden Sätze:

I. \emph{Sind \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) beliebige Ideale, so ist deren kleinstes gemeinsames Vielfaches}
\[\mathfrak{a}-\mathfrak{b}-\mathfrak{c}-\cdots=\mathfrak{a}\mathfrak{a}_1=\mathfrak{b}\mathfrak{b}_1=\mathfrak{c}\mathfrak{c}_1=\ldots,\tag{1}\]
\emph{wo \(\mathfrak{a}_1\), \(\mathfrak{b}_1\), \(\mathfrak{c}_1\ldots\) Ideale bedeuten, deren grösster gemeinsamer Theiler}
\[\mathfrak{a}_1+\mathfrak{b}_1+\mathfrak{c}_1+\cdots=\mathfrak{o}\tag{2}\]
\emph{ist.}

Denn wenn man der Kürze wegen \(\mathfrak{m}=\mathfrak{a}-\mathfrak{b}-\mathfrak{c}-\cdots\) und \(\mathfrak{n}=\mathfrak{a}_1+\mathfrak{b}_1+\mathfrak{c}_1+\cdots\) setzt, so ist das Ideal \(\mathfrak{m}\) theilbar durch \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\), und folglich genügen (nach \Go{de-V94-s177}{§. 177}, VII) die Ideale \(\mathfrak{a}_1=\mathfrak{m}\mathfrak{a}^{-1}\), \(\mathfrak{b}_1=\mathfrak{m}\mathfrak{b}^{-1}\), \(\mathfrak{c}_1=\mathfrak{m}\mathfrak{c}^{-1}\ldots\) den Bedingungen (1); da sie ferner alle durch das Ideal \(\mathfrak{n}\) theilbar sind, so sind auch die Producte \(\mathfrak{a}_1\mathfrak{n}^{-1}\), \(\mathfrak{b}_1\mathfrak{n}^{-1}\), \(\mathfrak{c}_1\mathfrak{n}^{-1}\ldots\) Ideale, und hieraus folgt nach (1), dass \(\mathfrak{m}\mathfrak{n}^{-1}\) (zufolge \Go{de-V94-s177}{§. 177}, IV) durch \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) theilbar, also \(\mathfrak{m}\mathfrak{n}^{-1}>\mathfrak{m}\), \(\mathfrak{m}>\mathfrak{m}\mathfrak{n}\), mithin (nach \Go{de-V94-s177}{§. 177}, VI) \(\mathfrak{n}=\mathfrak{o}\) ist, w. z. b. w.

Aus dem Beweise folgt, dass der in (2) enthaltene Satz auch in der Form
\[(\mathfrak{a}-\mathfrak{b}-\mathfrak{c}-\cdots)^{-1}=\mathfrak{a}^{-1}+\mathfrak{b}^{-1}+\mathfrak{c}^{-1}+\cdots\tag{3}\]
dargestellt werden kann; er bildet das dualistische Gegenstück zu dem Satze
\[(\mathfrak{a}+\mathfrak{b}+\mathfrak{c}+\cdots)^{-1}=\mathfrak{a}^{-1}-\mathfrak{b}^{-1}-\mathfrak{c}^{-1}-\cdots,\tag{4}\]
welcher eine unmittelbare Folge des zweiten Modulsatzes (18) in \Go{de-V94-s170}{§. 170} ist.

II. \emph{Zu je zwei Idealen \(\mathfrak{a}\), \(\mathfrak{b}\) gehören zwei Ideale \(\mathfrak{a}'\), \(\mathfrak{b}'\), welche den Bedingungen}
\[\mathfrak{a}-\mathfrak{b}=\mathfrak{a}\mathfrak{b}'=\mathfrak{b}\mathfrak{a}'\tag{5}\]
\[\mathfrak{a}'+\mathfrak{b}'=\mathfrak{o}\tag{6}\]
\[\mathfrak{a}=(\mathfrak{a}+\mathfrak{b})\mathfrak{a}',\quad \mathfrak{b}=(\mathfrak{a}+\mathfrak{b})\mathfrak{b}'\tag{7}\] \NFolio{V94}{556}\emph{genügen; zugleich ist}
\[(\mathfrak{a}+\mathfrak{b})(\mathfrak{a}-\mathfrak{b})=\mathfrak{a}\mathfrak{b}.\tag{8}\]

Die Gleichungen (5), (6) folgen als specieller Fall aus (1), (2); multiplicirt man (6) mit \(\mathfrak{a}\) oder mit \(\mathfrak{b}\), so folgt (7) aus (5), und wenn man (5) mit \(\mathfrak{a}+\mathfrak{b}\) multiplicirt, so folgt (8) aus (7), w. z. b. w.

Ersetzt man \(\mathfrak{a}\) und \(\mathfrak{b}\) in (8) durch \(\mathfrak{a}\mathfrak{c}\) und \(\mathfrak{b}\mathfrak{c}\), wo \(\mathfrak{c}\) ein beliebiges Ideal bedeutet, und dividirt durch
\[\mathfrak{a}\mathfrak{c}+\mathfrak{b}\mathfrak{c}=(\mathfrak{a}+\mathfrak{b})\mathfrak{c},\tag{9}\]
so folgt aus (8) auch der Satz\Fn{Vergl. die Sätze (8), (9) in \Go{de-V94-s170}{§. 170}. --- Wir bemerken noch, dass die in der Anmerkung zu \Go{de-V94-s171}{§. 171} auf S. 510 erwähnte Gruppe von 28 Moduln, welche aus drei beliebigen \emph{Moduln} \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) entspringt, auf eine Gruppe von 18 Moduln einschrumpft, falls \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) \emph{Ideale} sind, weil gleichzeitig die dortige Classenanzahl \(d=1\) wird.}
\[\mathfrak{a}\mathfrak{c}-\mathfrak{b}\mathfrak{c}=(\mathfrak{a}-\mathfrak{b})\mathfrak{c};\tag{10}\]
derselbe ergiebt sich auch aus (5), wenn man bedenkt, dass zufolge (7) und (9) die Ideale \(\mathfrak{a}'\), \(\mathfrak{b}'\) ungeändert bleiben, wenn man \(\mathfrak{a}\), \(\mathfrak{b}\) durch \(\mathfrak{a}\mathfrak{c}\), \(\mathfrak{b}\mathfrak{c}\) ersetzt.

Zwei Ideale \(\mathfrak{a}\), \(\mathfrak{b}\) heissen \emph{relative Primideale}, wenn ihr grösster gemeinsamer Theiler \(\mathfrak{a}+\mathfrak{b}=\mathfrak{o}\) ist. In diesem Falle sind die eben mit \(\mathfrak{a}'\), \(\mathfrak{b}'\) bezeichneten Ideale (welche zufolge (6) \emph{immer} relative Primideale sind) identisch mit \(\mathfrak{a}\), \(\mathfrak{b}\), und zufolge (8) oder (5) ist \emph{das kleinste gemeinsame Vielfache zweier relativen Primideale zugleich ihr Product;} umgekehrt folgt aus \(\mathfrak{a}-\mathfrak{b}=\mathfrak{a}\mathfrak{b}\), dass \(\mathfrak{a}+\mathfrak{b}=\mathfrak{o}\), dass also \(\mathfrak{a}\), \(\mathfrak{b}\) relative Primideale sind. Offenbar ist \(\mathfrak{o}\) relatives Primideal zu jedem Ideal, also auch zu sich selbst, und kein anderes Ideal hat diese Eigenschaft. Die zunächst folgenden Sätze stimmen vollständig mit denen der rationalen Zahlentheorie überein (§. 5), wobei wir ein- für allemal bemerken, dass mehr als zwei Ideale dann und nur dann relative Primideale heissen sollen, wenn jedes von ihnen relatives Primideal zu jedem der übrigen ist.

III. \emph{Sind \(\mathfrak{a}\), \(\mathfrak{b}\) relative Primideale, und ist \(\mathfrak{c}\) ein beliebiges Ideal, so ist der grösste gemeinschaftliche Theiler der beiden Ideale \(\mathfrak{a}\), \(\mathfrak{b}\mathfrak{c}\) zugleich derjenige der beiden Ideale \(\mathfrak{a}\), \(\mathfrak{c}\), also \(\mathfrak{a}+\mathfrak{b}\mathfrak{c}=\mathfrak{a}+\mathfrak{c}\).}

Denn durch Multiplication von \(\mathfrak{a}+\mathfrak{b}=\mathfrak{o}\) mit \(\mathfrak{c}\) folgt zunächst \(\mathfrak{a}\mathfrak{c}+\mathfrak{b}\mathfrak{c}=\mathfrak{c}\); addirt man \(\mathfrak{a}\) und bedenkt, dass \(\mathfrak{a}\mathfrak{c}>\mathfrak{a}\), also \(\mathfrak{a}\mathfrak{c}+\mathfrak{a}=\mathfrak{a}\) ist, so folgt \(\mathfrak{a}+\mathfrak{b}\mathfrak{c}=\mathfrak{a}+\mathfrak{c}\), w. z. b. w.

\NFolio{V94}{557}IV. \emph{Ist \(\mathfrak{a}\) relatives Primideal zu jedem der beiden Ideale \(\mathfrak{b}\), \(\mathfrak{c}\), so ist \(\mathfrak{a}\) auch relatives Primideal zu deren Producte \(\mathfrak{b}\mathfrak{c}\).}

Dies folgt unmittelbar aus dem vorhergehenden Satze, weil \(\mathfrak{a}+\mathfrak{c}=\mathfrak{o}\) ist. Durch wiederholte Anwendung ergiebt sich (wie in §. 5) der Satz:

V. \emph{Ist jedes der Ideale \(\mathfrak{a}\), \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\mathfrak{a}_3\ldots\) relatives Primideal zu jedem der Ideale \(\mathfrak{b}\), \(\mathfrak{b}_1\), \(\mathfrak{b}_2\ldots\), so sind auch die beiden Producte \(\mathfrak{a}\mathfrak{a}_1\mathfrak{a}_2\mathfrak{a}_3\ldots\) und \(\mathfrak{b}\mathfrak{b}_1\mathfrak{b}_2\ldots\), und ebenso auch irgend zwei Potenzen \(\mathfrak{a}^r\), \(\mathfrak{b}^s\) relative Primideale.}

VI. \emph{Sind \(\mathfrak{a}\), \(\mathfrak{b}\) relative Primideale, und ist \(\mathfrak{b}\mathfrak{c}>\mathfrak{a}\), so ist auch \(\mathfrak{c}>\mathfrak{a}\).}

Dies folgt ebenfalls aus III, weil \(\mathfrak{a}+\mathfrak{b}\mathfrak{c}=\mathfrak{a}\) ist.

VII. \emph{Sind \(\mathfrak{a}\), \(\mathfrak{b}\) relative Primideale, so ist jeder Factor \(\mathfrak{a}'\) von \(\mathfrak{a}\) relatives Primideal zu jedem Factor \(\mathfrak{b}'\) von \(\mathfrak{b}\).}

Denn aus \(\mathfrak{a}>\mathfrak{a}'>\mathfrak{o}\) und \(\mathfrak{b}>\mathfrak{b}'>\mathfrak{o}\) folgt \(\mathfrak{a}+\mathfrak{b}>\mathfrak{a}'+\mathfrak{b}'>\mathfrak{o}\), und da \(\mathfrak{a}+\mathfrak{b}=\mathfrak{o}\) ist, so ist auch \(\mathfrak{a}'+\mathfrak{b}'=\mathfrak{o}\), w. z. b. w.

VIII. \emph{Sind \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) relative Primideale, so ist ihr kleinstes gemeinsames Vielfaches zugleich ihr Product, also}
\[\mathfrak{a}-\mathfrak{b}-\mathfrak{c}-\cdots=\mathfrak{a}\mathfrak{b}\mathfrak{c}\ldots\tag{11}\]

Für zwei relative Primideale \(\mathfrak{a}\), \(\mathfrak{b}\) ist dieser Satz schon oben aus II. abgeleitet. Nehmen wir an, er sei für \(r\) relative Primideale \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) bewiesen, und \(\mathfrak{a}\) sei relatives Primideal zu jedem von ihnen, also auch zu ihrem Producte \(\mathfrak{a}_1=\mathfrak{b}\mathfrak{c}\cdots=\mathfrak{b}-\mathfrak{c}-\cdots\), so ist das kleinste gemeinsame Vielfache aller \((r+1)\) Ideale \(=\mathfrak{a}-\mathfrak{a}_1=\mathfrak{a}\mathfrak{a}_1\), mithin gilt der Satz allgemein, w. z. b. w.

Zugleich leuchtet ein, dass die im Satze I auftretenden \((r+1)\) Ideale \(\mathfrak{a}_1\), \(\mathfrak{b}_1\), \(\mathfrak{c}_1\ldots\) in unserem Falle die aus je \(r\) von den Idealen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) gebildeten Producte sind. --- Aus den vorhergehenden Sätzen ergiebt sich nun der folgende wichtige Existenzsatz\Fn{Auf den ersten Blick könnte es scheinen, als müsste derselbe auch für beliebige \emph{Moduln} gelten. Dies ist wirklich noch wahr, wenn nur \emph{zwei} Moduln \(\mathfrak{c}_1\), \(\mathfrak{c}_2\) vorliegen; denn wählt man aus \(\mathfrak{a}\) zwei Zahlen \(\alpha_1\), \(\alpha_2\), von denen die erste nicht in \(\mathfrak{c}_1\), die zweite nicht in \(\mathfrak{c}_2\) enthalten ist, so hat mindestens eine der drei Zahlen \(\alpha_1\), \(\alpha_2\), \(\alpha_1+\alpha_2\) offenbar die geforderte Eigenschaft. Dass aber schon für \emph{drei} Moduln \(\mathfrak{c}_1\), \(\mathfrak{c}_2\), \(\mathfrak{c}_3\) der Satz nicht allgemein gilt, ergiebt sich leicht aus der Betrachtung des Beispiels \[\mathfrak{a}=[1, \omega],\quad \mathfrak{c}_1=[2, \omega],\quad \mathfrak{c}_2=[1, 2\omega],\quad \mathfrak{c}_3=[2, 1+\omega];\] wo \(\omega\) irgend eine irrationale Zahl bedeutet (vergl. \Go{de-V94-s171}{§. 171}, IV).}:

\NFolio{V94}{558}IX. \emph{Ist das Ideal \(\mathfrak{a}\) durch keins der Ideale \(\mathfrak{c}_1\), \(\mathfrak{c}_2\ldots\) theilbar, so giebt es in \(\mathfrak{a}\) auch eine Zahl \(\alpha\), welche in keinem der Ideale \(\mathfrak{c}\) enthalten ist.}

Wenn nur ein einziges Ideal \(\mathfrak{c}\) vorliegt (oder wenn \(\mathfrak{a}\) ein Hauptideal ist), so versteht sich der Satz von selbst. Wir nehmen an, er sei schon für alle Fälle bewiesen, wo die Anzahl der Ideale \(\mathfrak{c}\) kleiner als \(r\) ist, und zeigen, dass er dann auch für \(r\) Ideale \(\mathfrak{c}_1\), \(\mathfrak{c}_2\ldots\mathfrak{c}_r\), mithin allgemein gilt. Jedem dieser Ideale \(\mathfrak{c}_s\) entspricht ein Ideal \(\mathfrak{b}_s\), welches der Bedingung \(\mathfrak{a}\mathfrak{b}_s=\mathfrak{a}-\mathfrak{c}_s\) genügt und folglich von \(\mathfrak{o}\) verschieden ist; das Ideal \(\mathfrak{a}\) ist durch keins der \(r\) Producte \(\mathfrak{a}\mathfrak{b}_s\) theilbar, und es genügt, die Existenz einer in \(\mathfrak{a}\) enthaltenen Zahl \(\alpha\) nachzuweisen, welche durch keins dieser Producte und folglich auch durch keins der Ideale \(\mathfrak{c}_s\) theilbar ist. Giebt es nun unter den \(r\) Idealen \(\mathfrak{b}_s\) ein Paar, z. B. \(\mathfrak{b}_1\) und \(\mathfrak{b}_2\), deren grösster gemeinschaftlicher Theiler von \(\mathfrak{o}\) verschieden ist, so ist \(\mathfrak{a}\) auch nicht theilbar durch \(\mathfrak{a}(\mathfrak{b}_1+\mathfrak{b}_2)\), und folglich giebt es (nach unserer Annahme) in \(\mathfrak{a}\) eine Zahl \(\alpha\), welche durch keins der \((r-1)\) Ideale \(\mathfrak{a}(\mathfrak{b}_1+\mathfrak{b}_2)\), \(\mathfrak{a}\mathfrak{b}_3\ldots\mathfrak{a}\mathfrak{b}_r\) theilbar ist, mithin die geforderte Eigenschaft besitzt, weil \(\mathfrak{a}\mathfrak{b}_1\) und \(\mathfrak{a}\mathfrak{b}_2\) durch \(\mathfrak{a}(\mathfrak{b}_1+\mathfrak{b}_2)\) theilbar sind. Es bleibt daher nur noch der Fall übrig, wo die \(r\) Ideale \(\mathfrak{b}_s\) relative Primideale sind. Dann ist jedes dieser Ideale \(\mathfrak{b}_s\) relatives Primideal zu dem aus allen übrigen gebildeten Producte \(\mathfrak{b}_s'\), und da \(\mathfrak{b}_s\) von \(\mathfrak{o}\) verschieden ist, so ist \(\mathfrak{b}_s'\) nicht theilbar durch \(\mathfrak{b}_s\), also \(\mathfrak{a}\mathfrak{b}_s'\) auch nicht theilbar durch \(\mathfrak{a}\mathfrak{b}_s\), und es giebt folglich in \(\mathfrak{a}\mathfrak{b}_s'\) eine Zahl \(\alpha_s\), welche nicht durch \(\mathfrak{a}\mathfrak{b}_s\) theilbar ist. Setzt man nun \(\alpha=\alpha_1+\alpha_2+\cdots+\alpha_r\), so ist die Zahl \(\alpha\) wie jede der \(r\) Zahlen \(\alpha_s\) in \(\mathfrak{a}\) enthalten, aber sie kann durch keins der \(r\) Producte \(\mathfrak{a}\mathfrak{b}_s\) theilbar sein; denn weil die Ideale \(\mathfrak{b}_2'\), \(\mathfrak{b}_3'\ldots\mathfrak{b}_r'\) alle durch \(\mathfrak{b}_1\), also die Zahlen \(\alpha_2\), \(\alpha_3\ldots\alpha_r\) alle durch \(\mathfrak{a}\mathfrak{b}_1\) theilbar sind, während das Gegentheil für \(\alpha_1\) gilt, so kann auch \(\alpha\) nicht durch \(\mathfrak{a}\mathfrak{b}_1\), und ebenso wenig kann \(\alpha\) durch eins der übrigen Producte \(\mathfrak{a}\mathfrak{b}_s\) theilbar sein. Mithin hat die Zahl \(\alpha\) die geforderte Eigenschaft, w. z. b. w.

X. \emph{Sind \(\mathfrak{a}\), \(\mathfrak{b}\) irgend zwei Ideale, so kann man eine von Null verschiedene Zahl \(\alpha\) immer so wählen, dass \(\mathfrak{a}\mathfrak{b}+\mathfrak{o}\alpha=\mathfrak{a}\), also \(\mathfrak{a}\mathfrak{b}-\mathfrak{o}\alpha=\mathfrak{b}\alpha\) wird.}

Denn wenn \(\mathfrak{b}=\mathfrak{o}\) ist, so genügt offenbar jede Zahl \(\alpha\) des Ideals \(\mathfrak{a}\) dieser Forderung. Ist aber \(\mathfrak{b}\) von \(\mathfrak{o}\) verschieden, und bezeichnet man mit \(\mathfrak{c}\) alle Ideale, welche \(<\mathfrak{a}\mathfrak{b}\) und zugleich \(>\mathfrak{a}\), \NFolio{V94}{559}aber verschieden von \(\mathfrak{a}\) sind, so giebt es, weil deren Anzahl (nach \Go{de-V94-s177}{§. 177}, VIII) endlich ist, in \(\mathfrak{a}\) eine Zahl \(\alpha\), welche durch keins der Ideale \(\mathfrak{c}\) theilbar ist; mithin ist auch das Ideal \(\mathfrak{a}\mathfrak{b}+\mathfrak{o}\alpha\) verschieden von allen \(\mathfrak{c}\), und da es ebenfalls \(<\mathfrak{a}\mathfrak{b}\) und \(>\mathfrak{a}\) ist, so muss \(\mathfrak{a}\mathfrak{b}+\mathfrak{o}\alpha=\mathfrak{a}\), und nach (8) zugleich \(\mathfrak{a}\mathfrak{b}-\mathfrak{o}\alpha=\mathfrak{b}\alpha\) sein, w. z. b. w.

XI. \emph{Sind \(\mathfrak{a}\), \(\mathfrak{b}\) Ideale, so lässt sich \(\mathfrak{a}\) in ein Hauptideal \(\mathfrak{o}\alpha\) verwandeln durch Multiplication mit einem Ideal \(\mathfrak{m}\), welches relatives Primideal zu \(\mathfrak{b}\) ist.}

Denn setzt man in dem vorigen Satze das durch \(\mathfrak{a}\) theilbare Hauptideal \(\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{m}\), so ist \(\mathfrak{a}\mathfrak{b}+\mathfrak{a}\mathfrak{m}=\mathfrak{a}(\mathfrak{b}+\mathfrak{m})=\mathfrak{a}\), also \(\mathfrak{b}+\mathfrak{m}=\mathfrak{o}\), w. z. b. w.

XII. \emph{Jedes Ideal \(\mathfrak{a}\) ist darstellbar als grösster gemeinsamer Theiler von zwei Hauptidealen.}

Denn wählt man nach Belieben aus \(\mathfrak{a}\) eine von Null verschiedene Zahl \(\mu\), so ist \(\mathfrak{o}\mu=\mathfrak{a}\mathfrak{b}\), und man kann (nach X) die Zahl \(\alpha\) so wählen, dass \(\mathfrak{o}\mu+\mathfrak{o}\alpha=\mathfrak{a}\) wird, w. z. b. w.

XIII. \emph{Zwei von Null verschiedene Zahlen \(\alpha\), \(\beta\) in \(\mathfrak{o}\) sind stets und nur dann relative Primzahlen, wenn die durch sie erzeugten Hauptideale \(\mathfrak{o}\alpha\), \(\mathfrak{o}\beta\) relative Primideale sind, und es giebt dann immer zwei Zahlen \(\xi\), \(\eta\) in \(\mathfrak{o}\), welche der Bedingung}
\[\alpha\xi+\beta\eta=1\tag{12}\]
\emph{genügen.}

Denn wenn \(\mathfrak{o}\alpha+\mathfrak{o}\beta=\mathfrak{o}\) ist, so ist die in \(\mathfrak{o}\) enthaltene Zahl 1 als Summe von zwei in \(\mathfrak{o}\alpha\), \(\mathfrak{o}\beta\) enthaltenen Zahlen, also in der Form (12) darstellbar, d. h. \(\alpha\), \(\beta\) sind relative Primzahlen (\Go{de-V94-s174}{§. 174}). Im entgegengesetzten Falle, wenn \(\mathfrak{o}\alpha+\mathfrak{o}\beta\) verschieden von \(\mathfrak{o}\), also \(\mathfrak{o}\alpha-\mathfrak{o}\beta\) zufolge (8) ein \emph{echter} Theiler von \(\mathfrak{o}\alpha\beta\) ist, giebt es eine durch \(\alpha\) und \(\beta\) theilbare, d. h. eine in \(\mathfrak{o}\alpha-\mathfrak{o}\beta\) enthaltene Zahl \(\omega\), welche nicht durch \(\alpha\beta\) theilbar ist, und folglich können \(\alpha\), \(\beta\) (nach \Go{de-V94-s174}{§. 174}) nicht relative Primzahlen sein, w. z. b. w.

Der zweite Theil dieses Satzes ergiebt sich auch unmittelbar aus der Anmerkung zu \Go{de-V94-s174}{§. 174}; denn zufolge derselben giebt es, wenn \(\alpha\), \(\beta\) relative Primzahlen in \(\mathfrak{o}\) sind, auch zwei \emph{in \(\mathfrak{o}\) enthaltene} Zahlen \(\xi\), \(\eta\), welche die Bedingung (12) erfüllen, und hieraus folgt offenbar \(\mathfrak{o}\alpha+\mathfrak{o}\beta=\mathfrak{o}\). Aber beide Beweise fliessen, wie man leicht sieht, aus derselben Quelle, nämlich aus dem Satze VI in \Go{de-V94-s173}{§. 173}.

\NFolio{V94}{560}Wir bemerken noch, dass wir unter dem grössten gemeinsamen Theiler eines \emph{Ideals \(\mathfrak{m}\) und einer Zahl} \(\alpha\) (selbst wenn letztere \(=0\) sein sollte) immer das Ideal \(\mathfrak{m}+\mathfrak{o}\alpha\) verstehen; und wir sagen, \(\mathfrak{m}\) sei relatives Primideal zu \(\alpha\), oder \(\alpha\) sei relative Primzahl zu \(\mathfrak{m}\), wenn \(\mathfrak{m}+\mathfrak{o}\alpha=\mathfrak{o}\) ist\Fn{Endlich erwähnen wir, dass jeder \emph{Idealbruch}, d. h. jeder Quotient von zwei Idealen, immer ein im Körper \(\Omega\) enthaltener endlicher Modul \(\mathfrak{i}\) von der Ordnung \(\mathfrak{o}\) ist, und dass umgekehrt jeder solche Modul \(\mathfrak{i}\) auf unendlich viele Arten als Idealbruch, und nur auf eine einzige Weise als ein solcher Idealbruch dargestellt werden kann, dessen Zähler und Nenner relative Primideale sind. Jedes Ideal ist ein Idealbruch mit dem Nenner \(\mathfrak{o}\). Der grösste gemeinsame Theiler, das kleinste gemeinsame Vielfache, das Product und der Quotient von irgend zwei Idealbrüchen sind ebenfalls Idealbrüche, und die Gesetze ihrer Bildung stimmen genau mit denen der rationalen Zahlentheorie überein. Die Beweise, welche hauptsächlich auf den in \Go{de-V94-s170}{§. 170} bewiesenen Sätzen über \emph{eigentliche} Moduln beruhen, wird der Leser leicht finden.}. Dann besteht folgender Satz:

XIV. \emph{Ist \(\mathfrak{m}\) relatives Primideal zu der natürlichen Zahl \(k\), so ist die kleinste durch \(\mathfrak{m}\) theilbare natürliche Zahl \(m=(\mathfrak{z}, \mathfrak{m})\) auch relative Primzahl zu \(k\).}

Denn bedeutet \(e\) den grössten gemeinsamen Theiler der Zahlen \(m=em'\) und \(k\), so ist ihr kleinstes gemeinsames Vielfaches \(km'\) theilbar durch \(\mathfrak{m}\) und \(\mathfrak{o}k\), also auch durch \(\mathfrak{m}-\mathfrak{o}k=k\mathfrak{m}\); mithin ist \(m'\) theilbar durch \(\mathfrak{m}\), folglich \(m'=m\), \(e=1\), w. z. b. w.

\Head{\SecMark{V94-s179}{§ 179}§. 179.}
Das Ideal \(\mathfrak{o}\) hat nur den einzigen Factor \(\mathfrak{o}\). Jedes von \(\mathfrak{o}\) verschiedene Ideal \(\mathfrak{p}\) besitzt gewiss zwei verschiedene Factoren, nämlich \(\mathfrak{o}\) und \(\mathfrak{p}\), und es soll ein (absolutes) \emph{Primideal} heissen, wenn es keine anderen Factoren hat. Ein Ideal, welches mehr als zwei verschiedene Factoren besitzt, heisst \emph{zusammengesetzt} (vergl. §. 8). Aus dieser Erklärung ergeben sich die folgenden Sätze.

I. \emph{Ist \(\mathfrak{p}\) ein Primideal, und \(\mathfrak{a}\) irgend ein Ideal, so ist entweder \(\mathfrak{a}\) theilbar durch \(\mathfrak{p}\), oder \(\mathfrak{a}\) und \(\mathfrak{p}\) sind relative Primideale.}

Denn das Ideal \(\mathfrak{a}+\mathfrak{p}\) ist als Factor von \(\mathfrak{p}\) entweder \(=\mathfrak{p}\), oder \(=\mathfrak{o}\), und im ersteren Falle ist \(\mathfrak{a}>\mathfrak{p}\), w. z. b. w.

\NFolio{V94}{561}II. \emph{Geht das Primideal \(\mathfrak{p}\) in dem Producte der Ideale \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) auf, so ist mindestens eins derselben durch \(\mathfrak{p}\) theilbar.}

Denn wenn \(\mathfrak{p}\) in keinem der Ideale \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) aufgeht, so ist \(\mathfrak{p}\) (nach I) relatives Primideal zu jedem derselben, also (nach \Go{de-V94-s178}{§. 178}, V) auch zu ihrem Producte \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\ldots\), und folglich kann letzteres (nach I) auch nicht durch \(\mathfrak{p}\) theilbar sein, w. z. b. w.

III. \emph{Ist \(\mathfrak{m}\) ein zusammengesetztes Ideal, so giebt es zwei durch \(\mathfrak{m}\) nicht theilbare Zahlen \(\alpha\), \(\beta\), deren Product \(\alpha\beta\) durch \(\mathfrak{m}\) theilbar ist.}

Denn \(\mathfrak{m}\) besitzt einen von \(\mathfrak{o}\) und \(\mathfrak{m}\) verschiedenen Factor \(\mathfrak{a}\) und ist folglich \(=\mathfrak{a}\mathfrak{b}\), wo \(\mathfrak{b}\) ein von \(\mathfrak{o}\) verschiedenes Ideal bedeutet; da nun (nach \Go{de-V94-s177}{§. 177}, VI) weder \(\mathfrak{a}\) noch \(\mathfrak{b}\) durch \(\mathfrak{m}\), d. h. durch \(\mathfrak{a}\mathfrak{b}\) theilbar ist, so kann man aus \(\mathfrak{a}\), \(\mathfrak{b}\) Zahlen \(\alpha\), \(\beta\) wählen, die nicht in \(\mathfrak{m}\), deren Product \(\alpha\beta\) aber in \(\mathfrak{a}\mathfrak{b}\), d. h. in \(\mathfrak{m}\) enthalten ist, w. z. b. w.

Mithin ist eine Zahl \(\mu\) dann und nur dann eine \emph{Primzahl} (S. 544), wenn \(\mathfrak{o}\mu\) ein \emph{Primideal} ist.

IV. \emph{Jedes von \(\mathfrak{o}\) verschiedene Ideal \(\mathfrak{a}\) ist durch mindestens ein Primideal theilbar.}

Der Satz ist richtig, wenn \(\mathfrak{a}\) selbst ein Primideal ist. Im entgegengesetzten Falle besitzt \(\mathfrak{a}\) einen von \(\mathfrak{a}\) und \(\mathfrak{o}\) verschiedenen Factor \(\mathfrak{b}\), und wenn dieser noch kein Primideal ist, so besitzt er einen von \(\mathfrak{b}\) und \(\mathfrak{o}\) verschiedenen Factor \(\mathfrak{c}\), und wenn dieser kein Primideal ist, so kann mau\Sic{d129} in derselben Weise fortfahren. Da nun die in dieser Kette auftretenden Ideale \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\), deren jedes ein echtes Vielfaches des folgenden ist, alle von einander verschieden und zugleich Factoren des Ideals \(\mathfrak{a}\) sind, welches (nach \Go{de-V94-s177}{§. 177}, VIII) nur eine endliche Anzahl von Factoren besitzt, so muss diese Kette nothwendig eine endliche sein, sie muss ein letztes Glied \(\mathfrak{p}\) enthalten, und dieses muss, weil sonst die Kette sich noch weiter fortsetzen liesse, ein Primideal sein, w. z. b. w.

V. \emph{Jedes von \(\mathfrak{o}\) verschiedene Ideal \(\mathfrak{a}\) ist entweder ein Primideal, oder es lässt sich, und zwar nur auf eine einzige Weise, als ein Product von Primidealen darstellen.}

Denn \(\mathfrak{a}\) ist durch ein Primideal \(\mathfrak{p}_1\) theilbar, also von der Form \(\mathfrak{p}_1\mathfrak{a}_1\), wo \(\mathfrak{a}_1\) ein Ideal; ist dasselbe \(=\mathfrak{o}\), so ist \(\mathfrak{a}=\mathfrak{p}_1\) ein Primideal. Ist aber \(\mathfrak{a}_1\) verschieden von \(\mathfrak{o}\), so ist wieder \(\mathfrak{a}_1=\mathfrak{p}_2\mathfrak{a}_2\), wo das erste der beiden Ideale \(\mathfrak{p}_2\), \(\mathfrak{a}_2\) ein Primideal bedeutet, und wenn \(\mathfrak{a}_2\) von \(\mathfrak{o}\) verschieden ist, so kann man in derselben \NFolio{V94}{562}Weise fortfahren. Die Kette der Ideale \(\mathfrak{a}\), \(\mathfrak{a}_1\), \(\mathfrak{a}_2\ldots\), deren jedes ein echtes Vielfaches des folgenden ist, muss eine endliche sein, also ein letztes Glied \(\mathfrak{a}_r\) enthalten, und dieses muss \(=\mathfrak{o}\) sein, weil sonst die Kette sich noch fortsetzen liesse. Zugleich ergiebt sich die gewünschte Darstellung
\[\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_r.\tag{1}\]
Um zu zeigen, dass es im Wesentlichen, d. h. abgesehen von der Aufeinanderfolge der Factoren, nur eine einzige solche Darstellung giebt, bemerken wir zunächst, dass jeder der \(r\) Primfactoren \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_r\) offenbar in \(\mathfrak{a}\) aufgeht, und dass umgekehrt jedes in \(\mathfrak{a}\) aufgehende Primideal \(\mathfrak{p}\) nothwendig mit einem dieser \(r\) Primfactoren identisch sein muss; denn da \(\mathfrak{p}\) in dem Producte \(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_r\) aufgeht, so muss (nach II) mindestens einer der Factoren, z. B. \(\mathfrak{p}_1\), durch \(\mathfrak{p}\) theilbar sein, und da \(\mathfrak{p}_1\) als Primideal nur die beiden Factoren \(\mathfrak{p}_1\) und \(\mathfrak{o}\) besitzt, so muss das Primideal \(\mathfrak{p}\), weil es von \(\mathfrak{o}\) verschieden ist, nothwendig \(=\mathfrak{p}_1\) sein. Die in einer solchen Darstellung (1) auftretenden Factoren sind also \emph{die sämmtlichen in dem Ideal \(\mathfrak{a}\) aufgehenden Primideale \(\mathfrak{p}\) und keine anderen.} Ist ferner \(e\) die genaue Anzahl derjenigen von diesen \(r\) Factoren, welche mit einem bestimmten Primideal \(\mathfrak{p}\) identisch sind, so kann man \(\mathfrak{a}=\mathfrak{b}\mathfrak{p}^e\) setzen, wo \(\mathfrak{b}\) entweder \(=\mathfrak{o}\) oder, falls \(e<r\) ist, das Product der übrigen \(r-e\) Primfactoren ist; da die letzteren alle von \(\mathfrak{p}\) verschieden sind, so ist \(\mathfrak{b}\) keinenfalls durch \(\mathfrak{p}\) theilbar, und hieraus folgt (nach \Go{de-V94-s177}{§. 177}, VI), dass \(\mathfrak{a}\) zwar durch \(\mathfrak{p}^e\), aber durch keine höhere Potenz von \(\mathfrak{p}\) theilbar, dass also die \emph{Anzahl \(e\) zugleich der Exponent der höchsten in dem Ideal \(\mathfrak{a}\) aufgehenden Potenz des Primideals \(\mathfrak{p}\) ist.} Mithin sind die in der Darstellung (1) des Ideals \(\mathfrak{a}\) erscheinenden Primfactoren \(\mathfrak{p}\) nicht nur an sich, sondern auch nach der Häufigkeit ihres Auftretens vollständig bestimmt durch \(\mathfrak{a}\) allein, w. z. b. w.

An den Beweis dieses Fundamentalsatzes knüpfen wir noch folgende Bemerkungen. Bezeichnet man jetzt mit \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\ldots\) alle \emph{von einander verschiedenen}, in dem Ideal \(\mathfrak{a}\) aufgehenden Primideale, so nimmt die Darstellung (1) die Form
\[\mathfrak{a}=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\mathfrak{p}_3^{e_3}\ldots\tag{2}\]
an, wo die natürlichen Zahlen \(e_1\), \(e_2\), \(e_3\ldots\) die Häufigkeit des Auftretens für die einzelnen Primfactoren angeben. Es kann gelegentlich, bei der Vergleichung mehrerer Ideale, von Vortheil sein, auch den Exponenten Null zuzulassen, in welchem Falle \NFolio{V94}{563}(nach \Go{de-V94-s177}{§. 177}, V) die Potenz \(\mathfrak{p}^0=\mathfrak{o}\) zu setzen ist; dies bedeutet natürlich, dass das Ideal \(\mathfrak{a}\) durch das Primideal \(\mathfrak{p}\) gar nicht theilbar ist. In jedem Falle erscheint das Ideal \(\mathfrak{a}\) als das Product oder (nach \Go{de-V94-s178}{§. 178}, VIII) auch als das kleinste gemeinschaftliche Vielfache aller in ihm aufgehenden höchsten Primideal-Potenzen \(\mathfrak{p}_1^{e_1}\), \(\mathfrak{p}_2^{e_2}\), \(\mathfrak{p}_3^{e_3}\ldots\), welche ja zugleich auch relative Primideale sind, und es ergiebt sich der Satz

VI. \emph{Ein Ideal \(\mathfrak{a}\) ist dann (und nur dann) durch ein Ideal \(\mathfrak{d}\) theilbar, wenn jede in \(\mathfrak{d}\) aufgehende Primideal-Potenz auch in \(\mathfrak{a}\) aufgeht.}

Denn wenn \(\mathfrak{a}\) ein Vielfaches aller in \(\mathfrak{d}\) aufgehenden Primideal-Potenzen ist, so ist \(\mathfrak{a}\) auch theilbar durch deren kleinstes gemeinsames Vielfaches \(\mathfrak{d}\), w. z. b. w.

Hieraus folgt zugleich, dass jeder Factor \(\mathfrak{d}\) des in (2) dargestellten Ideals \(\mathfrak{a}\) gewiss in der Form
\[\mathfrak{d}=\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\ldots\tag{3}\]
darstellbar ist, wo z. B. \(r_1\) eine der Zahlen \(0\), \(1\), \(2\ldots e_1\) bedeutet; und da je zwei solche Ideale \(\mathfrak{d}\) von der Form (3), die verschiedenen Systemen von Exponenten \(r_1\), \(r_2\), \(r_3\ldots\) entsprechen, auch verschieden sind (nach V), so ist das Product
\[(e_1+1)(e_2+1)(e_3+1)\ldots\tag{4}\]
die Anzahl aller verschiedenen Factoren \(\mathfrak{d}\) des Ideals \(\mathfrak{a}\). Zugleich leuchtet ein, dass die Regeln zur Bestimmung des grössten gemeinsamen Theilers und des kleinsten gemeinsamen Vielfachen von beliebig vielen in der Form (2) dargestellten Idealen vollständig übereinstimmen mit denen der rationalen Zahlentheorie (§. 10).

VII. \emph{Die kleinste durch das Primideal \(\mathfrak{p}\) theilbare natürliche Zahl \(p=(\mathfrak{z}, \mathfrak{p})\) ist eine natürliche Primzahl, und zwar ist \(p\) die einzige durch \(\mathfrak{p}\) theilbare natürliche Primzahl.}

Denn jedenfalls ist \(p>1\), weil sonst \(\mathfrak{p}=\mathfrak{o}\) wäre, und wenn \(p\) ein Product aus zwei kleineren natürlichen Zahlen \(r\), \(s\) wäre, so müsste das in dem Producte \(\mathfrak{o}r.\mathfrak{o}s\) aufgehende Primideal \(\mathfrak{p}\) (zufolge II) auch in einem der Factoren, also auch in einer der Zahlen \(r\), \(s\) aufgehen, was der Definition von \(p\) widersprechen würde; mithin ist \(p\) eine Primzahl, und da \([p]\) der Inbegriff aller durch \(\mathfrak{p}\) theilbaren rationalen Zahlen ist (\Go{de-V94-s177}{§. 177}, X), so kann keine andere natürliche Primzahl durch \(\mathfrak{p}\) theilbar sein, w. z. b. w.

\NFolio{V94}{564}\Head{\SecMark{V94-s180}{§ 180}§. 180.}
Nachdem in den \Go{de-V94-s177}{§§. 177} bis 179 die Theorie der \emph{Theilbarkeit} der Ideale und also auch der Zahlen in \(\mathfrak{o}\) vollständig erledigt ist (vergl. §§. 1 bis 10), wenden wir uns zur Betrachtung der auf Ideale bezüglichen \emph{Zahlclassen und Congruenzen von Zahlen in} \(\mathfrak{o}\). Ist \(\mu\) von Null verschieden, so ist \(\mathfrak{o}\mu\) ein Hauptideal, und wir haben schon (in \Go{de-V94-s176}{§. 176}, II) bewiesen, dass
\[(\mathfrak{o}, \mathfrak{o}\mu)=\pm N(\mu),\tag{1}\]
also von Null verschieden ist. Wählt man nun aus irgend einem Ideal \(\mathfrak{m}\) eine solche Zahl \(\mu\), so folgt aus \(\mathfrak{o}<\mathfrak{m}<\mathfrak{o}\mu\) (nach \Go{de-V94-s171}{§. 171}, (5)), dass \((\mathfrak{o},\penalty300  \mathfrak{m})(\mathfrak{m},\penalty300  \mathfrak{o}\mu)=(\mathfrak{o},\penalty300  \mathfrak{o}\mu)\), mithin auch \((\mathfrak{o}, \mathfrak{m})\) von Null verschieden ist; wir wollen in Rücksicht auf (1) diese Classenanzahl
\[(\mathfrak{o}, \mathfrak{m})=N(\mathfrak{m})\tag{2}\]
setzen und die \emph{Norm des Ideals} \(\mathfrak{m}\) nennen; offenbar ist \(\mathfrak{o}\) das einzige Ideal, dessen Norm \(=1\) ist. Dann geht die Gleichung (1) in
\[N(\mathfrak{o}\mu)=\pm N(\mu)\tag{3}\]
über, und für beliebige Ideale \(\mathfrak{a}\), \(\mathfrak{b}\) gelten die Sätze
\[(\mathfrak{a}, \mathfrak{a}\mathfrak{b})=N(\mathfrak{b})\tag{4}\]
\[N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b}).\tag{5}\]
Denn wählt man (nach \Go{de-V94-s178}{§. 178}, X) eine von Null verschiedene Zahl \(\alpha\) so, dass \(\mathfrak{a}\mathfrak{b}+\mathfrak{o}\alpha=\mathfrak{a}\), \(\mathfrak{a}\mathfrak{b}-\mathfrak{o}\alpha=\mathfrak{b}\alpha\) wird, so folgt (4) aus den in \Go{de-V94-s171}{§. 171} bewiesenen Sätzen (3), (2), (4), weil \((\mathfrak{o}\alpha,\penalty300  \mathfrak{a}\mathfrak{b})=(\mathfrak{a},\penalty300  \mathfrak{a}\mathfrak{b})=(\mathfrak{o}\alpha,\penalty300  \mathfrak{b}\alpha)=(\mathfrak{o},\penalty300  \mathfrak{b})\) wird, und hieraus folgt (5), weil \(\mathfrak{o}<\mathfrak{a}<\mathfrak{a}\mathfrak{b}\), also \((\mathfrak{o},\penalty300  \mathfrak{a}\mathfrak{b})=(\mathfrak{o},\penalty300  \mathfrak{a})(\mathfrak{a},\penalty300  \mathfrak{a}\mathfrak{b})=(\mathfrak{o},\penalty300  \mathfrak{a})(\mathfrak{o},\penalty300  \mathfrak{b})\) ist, was zu beweisen war. Setzt man ferner (wie in \Go{de-V94-s178}{§. 178}, II):
\[\frac{\mathfrak{b}}{\mathfrak{a}+\mathfrak{b}}=\frac{\mathfrak{a}-\mathfrak{b}}{\mathfrak{a}}=\mathfrak{b}',\tag{6}\]
so wird, wenn \(\mathfrak{c}\) ein beliebiges Ideal bedeutet,
\[(\mathfrak{a}\mathfrak{c}, \mathfrak{b}\mathfrak{c})=(\mathfrak{a}, \mathfrak{b})=N(\mathfrak{b}'),\tag{7}\]
weil \((\mathfrak{a}\mathfrak{c}, \mathfrak{b}\mathfrak{c})=(\mathfrak{a}\mathfrak{c}+\mathfrak{b}\mathfrak{c}, \mathfrak{b}\mathfrak{c})\) und \(\mathfrak{b}\mathfrak{c}=(\mathfrak{a}\mathfrak{c}+\mathfrak{b}\mathfrak{c})\mathfrak{b}'\) ist\Fn{Die vorstehenden Sätze gelten auch für die in der Anmerkung zu \Go{de-V94-s178}{§. 178}, S. 560 besprochenen \emph{Idealbrüche} \(\mathfrak{i}\), wenn deren \emph{Norm} durch \[N(\mathfrak{i})=\frac{(\mathfrak{o}, \mathfrak{i})}{(\mathfrak{i}, \mathfrak{o})}\] erklärt wird. Wählt man die ganze Zahl \(\alpha\) so, dass \(\mathfrak{i}\alpha\) ein Ideal wird, so ergiebt sich leicht aus \((\mathfrak{o},\penalty300  \mathfrak{i})=(\mathfrak{o}\alpha,\penalty300  \mathfrak{i}\alpha)=(\mathfrak{o}\alpha+\mathfrak{i}\alpha,\penalty300  \mathfrak{i}\alpha)\) und \((\mathfrak{i},\penalty300  \mathfrak{o})=(\mathfrak{i}\alpha,\penalty300  \mathfrak{o}\alpha)=(\mathfrak{o}\alpha+\mathfrak{i}\alpha,\penalty300  \mathfrak{o}\alpha)\), dass \(N(\mathfrak{i})N(\mathfrak{o}\alpha)=N(\mathfrak{i}\alpha)\), und folglich allgemein \[N(\mathfrak{i})=\frac{N(\mathfrak{b})}{N(\mathfrak{a})}=\frac{(\mathfrak{a}, \mathfrak{b})}{(\mathfrak{b}, \mathfrak{a})}\] ist, wo \(\mathfrak{a}\), \(\mathfrak{b}\) irgend zwei Ideale bedeuten, welche der Bedingung \(\mathfrak{a}\mathfrak{i}=\mathfrak{b}\), d. h. \(\mathfrak{b}:\mathfrak{a}=\mathfrak{i}\) genügen.}.

\NFolio{V94}{565}Nach dem Satze I in \Go{de-V94-s171}{§. 171} ist \(\mathfrak{o}(\mathfrak{o}, \mathfrak{m})>\mathfrak{m}\), d. h. \emph{die Norm \(N(\mathfrak{m})\) des Ideals \(\mathfrak{m}\) ist theilbar durch} \(\mathfrak{m}\), und folglich kann man das Hauptideal
\[\mathfrak{o}N(\mathfrak{m})=\mathfrak{m}\mathfrak{n}\tag{8}\]
setzen, wo \(\mathfrak{n}\) ein Ideal bedeutet; hierin liegt eine Verallgemeinerung des Satzes IV in \Go{de-V94-s176}{§. 176}, und man kann das Ideal
\[\mathfrak{n}=N(\mathfrak{m})\mathfrak{m}^{-1}\tag{9}\]
das \emph{Supplement} von \(\mathfrak{m}\) nennen; da die Norm der rationalen Zahl \(N(\mathfrak{m})\) gleich \(N(\mathfrak{m})^n\) ist, so folgt aus (8), (5) und (3), dass
\[N(\mathfrak{n})=N(\mathfrak{m})^{n-1},\tag{10}\]
mithin \(\mathfrak{m}N(\mathfrak{m})^{n-2}\) das Supplement von \(\mathfrak{n}\) ist.

Die kleinste durch \(\mathfrak{m}\) theilbare natürliche Zahl \(m=(\mathfrak{z}, \mathfrak{m})\) geht jedenfalls in \(N(\mathfrak{m})\) auf, weil \([m]\) der Inbegriff aller in \(\mathfrak{m}\) enthaltenen rationalen Zahlen ist (\Go{de-V94-s177}{§. 177}, X); da andererseits das Ideal \(\mathfrak{o}m\) durch \(\mathfrak{m}\) theilbar, also von der Form \(\mathfrak{m}\mathfrak{q}\) ist, so folgt aus (5) und (3), dass \(N(\mathfrak{m})\) in \(N(\mathfrak{o}m)\), d. h. in \(m^n\) aufgeht, und hieraus ergiebt sich (nach \Go{de-V94-s178}{§. 178}, XIV) der Satz:

I. \emph{Ist \(\mathfrak{m}\) relatives Primideal zu der natürlichen Zahl \(k\), so ist \(N(\mathfrak{m})\) auch relative Primzahl zu \(k\).}

Da ferner die kleinste, durch ein \emph{Primideal} \(\mathfrak{p}\) theilbare natürliche Zahl
\[p=(\mathfrak{z}, \mathfrak{p})\tag{11}\]
immer eine \emph{natürliche Primzahl} ist (\Go{de-V94-s179}{§. 179}, VII), so ist \(N(\mathfrak{p})\) als Divisor von \(p^n\) selbst eine Potenz von \(p\); wir setzen
\[N(\mathfrak{p})=p^f\tag{12}\]
und nennen den Exponenten \(f\), der stets \(>0\) und \(\leqq n\) ist, den \emph{Grad} des Primideals \(\mathfrak{p}\).

Allgemeiner verstehen wir unter dem \emph{Grade eines beliebigen Ideals} \(\mathfrak{m}\) die Anzahl der (gleichen oder verschiedenen) natürlichen Primzahlen, deren Product \(=N(\mathfrak{m})\) ist; dann ist zufolge \NFolio{V94}{566}(5) der Grad eines Productes gleich der Summe der Grade der Factoren, und \(\mathfrak{o}\) ist das einzige Ideal vom Grade Null.

Indem wir nun zu der Betrachtung der \emph{Congruenz} der Zahlen (in \(\mathfrak{o}\)) in Bezug auf ein beliebiges \emph{Ideal} \(\mathfrak{m}\) übergehen, bemerken wir zunächst, dass zwei solche Congruenzen
\[\alpha\equiv\alpha',\quad \beta\equiv\beta'\Mod{\mathfrak{m}}\tag{13}\]
nicht nur (wie in \Go{de-V94-s171}{§. 171}) addirt und subtrahirt, sondern auch multiplicirt (mithin auch potenzirt) werden dürfen; denn weil \(\mathfrak{o}\mathfrak{m}>\mathfrak{m}\) ist, so ist jedes der Producte \((\alpha-\alpha')\beta\), \(\alpha'(\beta-\beta')\), mithin auch deren Summe \(\alpha\beta-\alpha'\beta'\) durch \(\mathfrak{m}\) theilbar, also
\[\alpha\beta\equiv\alpha'\beta'\Mod{\mathfrak{m}}.\tag{14}\]
Setzt man ferner
\[\mathfrak{a}=\mathfrak{m}+\mathfrak{o}\alpha,\quad \mathfrak{m}=\mathfrak{a}\mathfrak{b},\quad \mathfrak{o}\alpha=\mathfrak{a}\mathfrak{a}',\tag{15}\]
so sind \(\mathfrak{b}\) und \(\mathfrak{a}'\) (nach \Go{de-V94-s178}{§. 178}) relative Primideale, und aus einer Congruenz von der Form
\[\alpha\omega\equiv\alpha\omega'\Mod{\mathfrak{m}}\tag{16}\]
folgt stets die Congruenz
\[\omega\equiv\omega'\Mod{\mathfrak{b}};\tag{17}\]
denn weil \(\alpha(\omega-\omega')\) in \(\mathfrak{m}\) enthalten, also \(\mathfrak{a}\mathfrak{a}'(\omega-\omega')>\mathfrak{a}\mathfrak{b}\) ist, so folgt \(\mathfrak{a}'(\omega-\omega')>\mathfrak{b}\), also auch \(\mathfrak{o}(\omega-\omega')>\mathfrak{b}\), was zu zeigen war. Dass umgekehrt aus (17) auch (16) folgt, leuchtet unmittelbar ein.

Ist \(\alpha\) \emph{relative Primzahl zu} \(\mathfrak{m}\), also \(\mathfrak{a}=\mathfrak{o}\), so ist \(\mathfrak{b}=\mathfrak{m}\), mithin darf in diesem Falle die Congruenz (16) ohne Weiteres durch \(\alpha\) dividirt werden. Dasselbe ergiebt sich auch unmittelbar aus \(\mathfrak{o}=\mathfrak{m}+\mathfrak{o}\alpha\); denn da die in \(\mathfrak{o}\) enthaltene Zahl \(1=\mu+\alpha\xi\) ist, wo \(\mu\) in \(\mathfrak{m}\) enthalten, so giebt es in diesem Falle eine Zahl \(\xi\), welche der Congruenz
\[\alpha\xi\equiv1\Mod{\mathfrak{m}}\tag{18}\]
genügt (und umgekehrt folgt hieraus offenbar, dass \(\mathfrak{m}+\mathfrak{o}\alpha=\mathfrak{o}\), also \(\alpha\) relative Primzahl zu \(\mathfrak{m}\) ist); multiplicirt man nun (16) mit \(\xi\), so folgt \(\omega\equiv\omega'\Mod{\mathfrak{m}}\), was zu zeigen war.

Die Anzahl aller in \(\mathfrak{o}\) enthaltenen, auf das Ideal \(\mathfrak{m}\) bezüglichen Zahlclassen \(\mathfrak{m}+\alpha\) ist \(=(\mathfrak{o}, \mathfrak{m})=N(\mathfrak{m})\). Man sieht leicht ein, dass zwei beliebige, nach \(\mathfrak{m}\) congruente Zahlen \(\alpha\), \(\alpha'\) mit \(\mathfrak{m}\) einen und denselben grössten gemeinsamen Theiler haben, dass also aus \(\mathfrak{m}+\alpha=\mathfrak{m}+\alpha'\) auch \(\mathfrak{m}+\mathfrak{o}\alpha=\mathfrak{m}+\mathfrak{o}\alpha'\) folgt; da nämlich \(\alpha-\alpha'\) durch \(\mathfrak{m}\) theilbar ist, so muss jeder Factor \NFolio{V94}{567}von \(\mathfrak{m}\), der in der einen Zahl \(\alpha'\) aufgeht, auch in der anderen aufgehen, weil \(\alpha=(\alpha-\alpha')+\alpha'\) ist. Jede bestimmte Zahlclasse \(\mathfrak{m}+\alpha\) erzeugt daher ein bestimmtes, von der Wahl ihres Repräsentanten \(\alpha\) gänzlich unabhängiges, in \(\mathfrak{m}\) aufgehendes Ideal \(\mathfrak{m}+\mathfrak{o}\alpha\), und wir stellen uns, wenn \(\mathfrak{a}\) ein gegebener Factor von \(\mathfrak{m}=\mathfrak{a}\mathfrak{b}\) ist, die Aufgabe, die \emph{Anzahl} aller Classen \(\mathfrak{m}+\alpha\) zu bestimmen, welche diesen Factor \(\mathfrak{a}\) erzeugen, also der Bedingung \(\mathfrak{m}+\mathfrak{o}\alpha=\mathfrak{a}\) genügen. Im Falle \(\mathfrak{a}=\mathfrak{m}\), \(\mathfrak{b}=\mathfrak{o}\) ist diese Anzahl offenbar \(=1\); ist aber \(\mathfrak{a}\) ein echter Factor von \(\mathfrak{m}\), also \(\mathfrak{b}\) von \(\mathfrak{o}\) verschieden, so wird unsere Frage sofort durch den Satz IV in \Go{de-V94-s171}{§. 171} beantwortet, wenn man dort \(\mathfrak{n}=\mathfrak{a}\mathfrak{p}\) und für \(\mathfrak{p}\) alle in \(\mathfrak{b}\) aufgehenden Primideale setzt. Wir ziehen es aber vor, uns auf die folgenden Betrachtungen zu stützen, die ohnehin aus anderen Gründen unentbehrlich sind.

Zunächst lässt sich die Aufgabe auf den besonders wichtigen speciellen Fall \(\mathfrak{a}=\mathfrak{o}\), \(\mathfrak{b}=\mathfrak{m}\) zurückführen; es handelt sich dann um diejenigen Classen \(\mathfrak{m}+\alpha\), deren Zahlen \emph{relative Primzahlen zu} \(\mathfrak{m}\) sind, und deren \emph{Anzahl} wir immer mit \(\varphi(\mathfrak{m})\) bezeichnen wollen; offenbar hat diese Function genau dieselbe Bedeutung für unser Gebiet \(\mathfrak{o}\), wie die in §. 11 betrachtete Function \(\varphi\) für das Gebiet \(\mathfrak{z}\) der ganzen rationalen Zahlen, und sie geht im Falle \(n=1\) in die letztere über\Fn{Hieraus kann keine Zweideutigkeit entspringen, weil durch das Ideal \(\mathfrak{m}\) auch der Körper \(\Omega\), also die Bedeutung von \(\varphi(\mathfrak{m})\) vollständig bestimmt ist; aus diesem Grunde ersetze ich das in der dritten Auflage (§. 174) gewählte Zeichen \(\psi\) jetzt durch \(\varphi\).}. Bedeutet nun \(\mathfrak{a}\) wieder einen \emph{beliebigen} Factor von \(\mathfrak{m}=\mathfrak{a}\mathfrak{b}\), so ist (in \Go{de-V94-s178}{§. 178}, X) schon die Existenz einer Zahl \(\alpha\) bewiesen, welche der Bedingung \(\mathfrak{m}+\mathfrak{o}\alpha=\mathfrak{a}\) genügt, und es kommt nur darauf an, aus \(\alpha\) \emph{alle} Zahlen \(\alpha'\) zu finden, welche die Bedingung \(\mathfrak{m}+\mathfrak{o}\alpha'=\mathfrak{m}+\mathfrak{o}\alpha\) erfüllen. Da nun eine Modulgleichung von der Form \(\mathfrak{m}+\mathfrak{p}=\mathfrak{m}+\mathfrak{q}\) nur den Inhalt hat, dass jede Zahl in \(\mathfrak{p}\) mit einer Zahl in \(\mathfrak{q}\) congruent ist \(\Mod{\mathfrak{m}}\) und umgekehrt, so wird eine Zahl \(\alpha'\) dann und nur dann unsere Forderung erfüllen, wenn es zwei Zahlen \(\omega\), \(\omega'\) giebt, welche den Congruenzen \(\alpha'\equiv\alpha\omega\), \(\alpha\equiv\alpha'\omega'\Mod{\mathfrak{m}}\) genügen. Hieraus folgt \(\alpha\omega\omega'\equiv\alpha\Mod{\mathfrak{m}}\), also nach (16) und (17) auch \(\omega\omega'\equiv1\Mod{\mathfrak{b}}\), mithin ist \(\omega\) zufolge (18) \emph{relative Primzahl zu} \(\mathfrak{b}\); umgekehrt, wenn Letzteres der Fall ist, und \(\alpha'\equiv\alpha\omega\Mod{\mathfrak{m}}\) gesetzt wird, so kann man nach (18) eine Zahl \(\omega'\) so wählen, dass \(\omega\omega'\equiv1\Mod{\mathfrak{b}}\) wird, woraus durch Multiplication \NFolio{V94}{568}mit \(\alpha\) auch \(\alpha\equiv\alpha'\omega'\Mod{\mathfrak{m}}\) folgt. Man erhält daher alle von uns gesuchten Zahlen \(\alpha'\) und nur solche, wenn man \(\alpha'\equiv\alpha\omega\Mod{\mathfrak{m}}\) setzt, und \(\omega\) alle relativen Primzahlen zu \(\mathfrak{b}\) durchlaufen lässt. Da nun zufolge (16) und (17) die durch zwei solche Zahlen \(\omega\) erzeugten Producte \(\omega\alpha\) dann und nur dann nach \(\mathfrak{m}\) congruent sind, wenn diese Zahlen \(\omega\) nach \(\mathfrak{b}\) congruent sind, so ergiebt sich, \emph{dass die Anzahl der Classen \(\mathfrak{m}+\alpha'\), welche der Bedingung \(\mathfrak{m}+\mathfrak{o}\alpha'=\mathfrak{a}\) genügen, \(=\varphi(\mathfrak{b})\) ist, wo} \(\mathfrak{a}\mathfrak{b}=\mathfrak{m}\) (vergl. §. 13).

Da die Anzahl aller auf \(\mathfrak{m}\) bezüglichen Zahlclassen \(=N(\mathfrak{m})\) ist, so folgt hieraus offenbar (wie in §. 13) der Satz
\[\sum\varphi(\mathfrak{b})=N(\mathfrak{m}),\tag{19}\]
wo \(\mathfrak{b}\) alle verschiedenen Factoren von \(\mathfrak{m}\) durchläuft. Ueberträgt man die in §. 138 enthaltenen Betrachtungen auf unser Gebiet, was keine Schwierigkeit hat, so überzeugt man sich, dass die Function \(\varphi\) durch diesen Satz vollständig bestimmt ist, und ihr allgemeiner Ausdruck leicht gewonnen werden kann. Wir überlassen dies dem Leser und schlagen einen anderen Weg ein, welcher auf der Verallgemeinerung der in §. 25 behandelten Aufgabe, nämlich auf dem folgenden, häufig anzuwendenden Satze beruht.

II. \emph{Ist \(\mathfrak{m}\) das Product aus den relativen Primidealen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\), und sind \(\varrho\), \(\sigma\), \(\tau\ldots\) ebenso viele gegebene Zahlen, so giebt es immer Zahlen \(\omega\), welche den gleichzeitigen Congruenzen}
\[\omega\equiv\varrho\Mod{\mathfrak{a}},\quad \omega\equiv\sigma\Mod{\mathfrak{b}},\quad \omega\equiv\tau\Mod{\mathfrak{c}}\ldots\tag{20}\]
\emph{genügen, und alle diese Zahlen \(\omega\) bilden eine bestimmte Zahlclasse in Bezug auf \(\mathfrak{m}\).}

Handelt es sich nur um zwei relative Primideale \(\mathfrak{a}\), \(\mathfrak{b}\), so folgt dies unmittelbar aus dem Satze III in \Go{de-V94-s171}{§. 171}, weil \(\mathfrak{a}+\mathfrak{b}=\mathfrak{o}\), \(\mathfrak{a}-\mathfrak{b}=\mathfrak{a}\mathfrak{b}\) ist, und hieraus ergiebt sich durch Wiederholung derselben Schlüsse, weil \(\mathfrak{a}\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\ldots\) relative Primideale sind, leicht unser allgemeiner Satz. Derselbe lässt sich aber auch unmittelbar auf folgende Art beweisen. Setzt man (wie in \Go{de-V94-s178}{§. 178}, I und VIII) \(\mathfrak{m}=\mathfrak{a}\mathfrak{a}_1=\mathfrak{b}\mathfrak{b}_1=\mathfrak{c}\mathfrak{c}_1\ldots\), so ist \(\mathfrak{a}_1+\mathfrak{b}_1+\mathfrak{c}_1+\cdots=\mathfrak{o}\), und folglich giebt es in den Idealen \(\mathfrak{a}_1\), \(\mathfrak{b}_1\), \(\mathfrak{c}_1\ldots\) resp. Zahlen \(\alpha_1\), \(\beta_1\), \(\gamma_1\ldots\), welche der Bedingung
\[\alpha_1+\beta_1+\gamma_1+\cdots=1\tag{21}\] \NFolio{V94}{569}genügen. Erfüllt nun eine Zahl \(\omega\) die Congruenzen (20), so folgen daraus durch Multiplication mit \(\alpha_1\), \(\beta_1\), \(\gamma_1\ldots\) die auf \(\mathfrak{m}\) bezüglichen Congruenzen \(\omega\alpha_1\equiv\varrho\alpha_1\), \(\omega\beta_1\equiv\sigma\beta_1\), \(\omega\gamma_1\equiv\tau\gamma_1\ldots\) und durch deren Addition zufolge (21) die Congruenz
\[\omega\equiv\varrho\alpha_1+\sigma\beta_1+\tau\gamma_1+\cdots\Mod{\mathfrak{m}};\tag{22}\]
umgekehrt genügt jede in dieser Form (22) darstellbare Zahl \(\omega\) allen Congruenzen (20), z. B. der ersten von ihnen, weil die Zahlen \(\beta_1\), \(\gamma_1\ldots\) alle durch \(\mathfrak{a}\) theilbar, also zufolge (21) die Zahl \(\alpha_1\equiv1\Mod{\mathfrak{a}}\) ist, w. z. b. w.

Jeder Combination von Classen \(\mathfrak{a}+\varrho\), \(\mathfrak{b}+\sigma\), \(\mathfrak{c}+\tau\ldots\) entspricht daher immer eine bestimmte Classe \(\mathfrak{m}+\omega\) als Inbegriff aller derjenigen Zahlen, welche jenen Classen gemeinsam sind; umgekehrt leuchtet ein, dass jede Classe \(\mathfrak{m}+\omega\) immer aus einer und nur einer solchen Combination entspringt. Da ferner zufolge (20) die Zahl \(\omega\) dann und nur dann relative Primzahl zu \(\mathfrak{m}\) wird, wenn die Zahlen \(\varrho\), \(\sigma\), \(\tau\ldots\) resp. relative Primzahlen zu \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) sind, so ergiebt sich der folgende Satz (vergl. §. 12):

III. \emph{Sind \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) relative Primideale, so ist}
\[\varphi(\mathfrak{a}\mathfrak{b}\mathfrak{c}\ldots)=\varphi(\mathfrak{a})\varphi(\mathfrak{b})\varphi(\mathfrak{c})\ldots\tag{23}\]

Da nun jedes von \(\mathfrak{o}\) verschiedene Ideal entweder eine Potenz eines Primideals oder ein Product aus mehreren solchen Potenzen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) ist, die zugleich relative Primideale sind, während offenbar
\[\varphi(\mathfrak{o})=1\tag{24}\]
ist, so kommt es nur noch darauf an, die Function \(\varphi(\mathfrak{a})\) für den Fall zu bestimmen, dass \(\mathfrak{a}\) durch ein und nur ein Primideal \(\mathfrak{p}\) theilbar ist; da aber eine Zahl \(\varrho\) dann und nur dann relative Primzahl zu \(\mathfrak{a}\) ist, wenn sie nicht durch \(\mathfrak{p}\) theilbar ist, so hat man, um die Anzahl \(\varphi(\mathfrak{a})\) aller dieser Classen \(\mathfrak{a}+\varrho\) zu erhalten, von der Anzahl \((\mathfrak{o}, \mathfrak{a})\) aller Classen die Anzahl \((\mathfrak{p}, \mathfrak{a})\) derjenigen Classen abzuziehen, deren Zahlen durch \(\mathfrak{p}\) theilbar sind, und da \((\mathfrak{o},\penalty300  \mathfrak{p})(\mathfrak{p},\penalty300  \mathfrak{a})=(\mathfrak{o},\penalty300  \mathfrak{a})=N(\mathfrak{a})\) ist, so ergiebt sich
\[\varphi(\mathfrak{a})=N(\mathfrak{a})\left(1-\frac{1}{N(\mathfrak{p})}\right)\tag{25}\]
und hieraus der allgemeine Satz
\[\varphi(\mathfrak{m})=N(\mathfrak{m})\prod\left(1-\frac{1}{N(\mathfrak{p})}\right),\tag{26}\] \NFolio{V94}{570}wo das Productzeichen sich auf alle verschiedenen, in \(\mathfrak{m}\) aufgehenden Primideale \(\mathfrak{p}\) bezieht. Man erkennt leicht, wie hieraus rückwärts sich die Sätze (23) und (19) ableiten lassen (vergl. §§. 12, 14). Unsere Aufgabe ist hiermit gelöst.~---

Bedeutet nun \(\varrho\) irgend eine bestimmte relative Primzahl zu \(\mathfrak{m}\), während \(\varrho'\) ein System von \(\varphi(\mathfrak{m})\) nach \(\mathfrak{m}\) incongruenten Zahlen durchläuft, die relative Primzahlen zu \(\mathfrak{m}\) sind, so sind die Producte \(\varrho\varrho'\) incongruent und ebenfalls relative Primzahlen zu \(\mathfrak{m}\); jede dieser Zahlen \(\varrho\varrho'\) ist daher mit einer der Zahlen \(\varrho'\), und jede der letzteren mit einer der ersteren congruent; mithin ist auch das Product \(\sigma\) der Zahlen \(\varrho'\) congruent dem Producte \(\sigma\varrho^{\varphi(\mathfrak{m})}\) der Zahlen \(\varrho\varrho'\), und da \(\sigma\) ebenfalls relative Primzahl zu \(\mathfrak{m}\) ist, so erhält man den Satz:

IV. \emph{Ist \(\mathfrak{m}\) ein Ideal, und \(\varrho\) relative Primzahl zu \(\mathfrak{m}\), so ist}
\[\varrho^{\varphi(\mathfrak{m})}\equiv1\Mod{\mathfrak{m}}.\tag{27}\]

Derselbe entspricht offenbar dem verallgemeinerten Fermat'schen Satze der rationalen Zahlentheorie (§. 19), und aus ihm folgt unmittelbar der Satz:

V. \emph{Ist \(\mathfrak{p}\) ein Primideal, so genügt jede Zahl \(\omega\) der Congruenz}
\[\omega^{N(\mathfrak{p})}\equiv\omega\Mod{\mathfrak{p}}.\tag{28}\]

Von der unerschöpflichen Reihe von Untersuchungen, welche von diesem Fundamentalsatze ausgehen, dürfen wir des Raumes wegen nur einige Andeutungen geben, die der Leser ohne Schwierigkeit ausführen kann\Fn{Vergl. meine von der Gesellschaft der Wissenschaften zu Göttingen herausgegebenen Abhandlungen \emph{Ueber den Zusammenhang zwischen der Theorie der Ideale und der Theorie der höheren Congruenzen} (Bd. 23, 1878) und \emph{Ueber die Discriminanten endlicher Körper} (Bd. 29, 1882), ferner die Abhandlung von \emph{Stickelberger: Ueber eine Verallgemeinerung der Kreistheilung} (Math. Annalen, Bd. 37).}. Zunächst wird man alle in den §§. 26 bis 31 enthaltenen Sätze über Congruenzen, Potenzreste, primitive Wurzeln auf solche Congruenzen übertragen, deren Coefficienten irgend welche Zahlen unseres Gebietes \(\mathfrak{o}\), und deren Modul ein Primideal \(\mathfrak{p}\) ist. Behalten \(p\) und \(f\) die in (11) und (12) angegebene Bedeutung, so ergiebt sich hieraus in Verbindung mit (28) die in Bezug auf die \emph{Variabele \(t\)} identische Congruenz
\[t^{p^f}-t\equiv\prod(t-\omega)\Mod{\mathfrak{p}},\tag{29}\]
wo das Productzeichen \(\prod\) sich auf alle incongruenten Zahlen \(\omega\) \NFolio{V94}{571}bezieht. Hierzu kommt eine Betrachtung, welche in der Theorie der rationalen Zahlen noch nicht auftreten konnte. Versteht man unter der \emph{Höhe} einer Zahl \(\alpha\) (in Bezug auf \(\mathfrak{p}\)) die \emph{kleinste} natürliche Zahl \(a\), welche der Bedingung
\[\alpha^{p^a}\equiv\alpha\Mod{\mathfrak{p}}\tag{30}\]
genügt, so sind die \(a\) Zahlen
\[\alpha, \alpha^p, \alpha^{p^2}\ldots\alpha^{p^{a-1}}\tag{31}\]
incongruent, und die beiden Congruenzen
\[\alpha^{p^r}\equiv\alpha^{p^s}\Mod{\mathfrak{p}}\text{ und }r\equiv s\Mod{a}\tag{32}\]
sind gleichbedeutend, woraus zugleich folgt, dass die Höhe \(a\) ein \emph{Divisor} des Grades \(f\) ist. Das System aller Zahlen, deren Höhe \(=1\) ist, fällt zusammen mit dem Modul \(\mathfrak{p}+\mathfrak{z}\), d. h. mit dem System aller derjenigen Zahlen, welche einer \emph{rationalen} Zahl congruent sind. Zu den Zahlen von der Höhe \(f\) gehören z. B. alle primitiven Wurzeln von \(\mathfrak{p}\).

Die \(a\) Zahlen (31) oder irgend welche ihnen congruente Zahlen bilden die \emph{Periode} der Zahl \(\alpha\); jede von ihnen hat dieselbe Höhe und erzeugt dieselbe Periode. Nun gilt zufolge der in §. 20 erwähnten Eigenschaft der Binomialcoefficienten für je zwei ganze Zahlen \(\mu\), \(\nu\) die Congruenz
\[(\mu\pm\nu)^p\equiv\mu^p\pm\nu^p\Mod{p};\tag{33}\]
hieraus folgt, dass jede durch Addition und Multiplication gebildete symmetrische Function der Zahlen (31) die Höhe 1 besitzt, und dass folglich eine identische Congruenz von der Form
\[(t-\alpha)(t-\alpha^p)\ldots(t-\alpha^{p^{a-1}})\equiv P(t)\Mod{\mathfrak{p}}\tag{34}\]
besteht, wo \(P(t)\) eine ganze Function von \(t\) mit ganzen \emph{rationalen} Coefficienten bedeutet. In der Theorie \emph{dieser} auf den Modul \(p\) bezogenen Functionen ist \(P(t)\) eine sogenannte \emph{Primfunction}\Fn{Vergl. meine auf S. 61 citirte Abhandlung art. 6.}, weil aus einer Congruenz von der Form
\[P(\alpha)\equiv0\Mod{\mathfrak{p}}\tag{35}\]
durch Potenziren auch \(P(\alpha')\equiv0\Mod{\mathfrak{p}}\) folgt, wo \(\alpha'\) \emph{jede} Zahl der Periode (31) bedeutet. Verbindet man nun in (29) immer diejenigen Factoren \(t-\omega\), welche den zu einer Periode gehörenden Zahlen \(\omega\) entsprechen, zu einer Function \(P(t)\) und \NFolio{V94}{572}bedenkt, dass jede auf \(\mathfrak{p}\) bezügliche Congruenz zwischen rationalen Zahlen auch in Bezug auf den Modul \(p\) gilt, so erhält man eine von der Beschaffenheit des Körpers \(\Omega\) gänzlich unabhängige identische Congruenz von der Form
\[t^{p^f}-t\equiv\prod P(t)\Mod{p};\tag{36}\]
die rechte Seite ist ein Product von lauter solchen Primfunctionen, deren Grade Divisoren von \(f\) sind, und in der Theorie dieser identischen Functionen-Congruenzen wird gezeigt\Fn{A. a. O. art. 19.}, dass in diesem Producte auch jede solche Primfunction einmal auftreten muss.

Bildet man aus einer Zahl \(\alpha\) von der Höhe \(a\) und aus ganzen rationalen Coefficienten \(x\) alle Zahlen \(\nu\) von der Form
\[\nu\equiv x_1\alpha^{a-1}+x_2\alpha^{a-2}+\cdots+x_a\Mod{\mathfrak{p}},\tag{37}\]
so überzeugt man sich leicht, dass dieselben mit allen Wurzeln der Congruenz
\[\nu^{p^a}\equiv\nu\Mod{\mathfrak{p}},\tag{38}\]
also mit allen denjenigen Zahlen zusammenfallen, deren Höhe ein Divisor von \(a\) ist. Der Inbegriff \(\mathfrak{n}\) aller dieser Zahlen \(\nu\), welcher nach \Go{de-V94-s173}{§. 173} auch durch \(\mathfrak{p}+(\alpha)_a\) bezeichnet werden kann, ist eine \emph{Ordnung} (\Go{de-V94-s170}{§. 170}), und ausser diesen, den sämmtlichen Divisoren \(a\) von \(f\) entsprechenden Ordnungen giebt es in \(\mathfrak{o}\) keine andere in \(\mathfrak{p}\) aufgehende Ordnung. Der \emph{Führer} der Ordnung \(\mathfrak{n}\), worunter immer der Quotient \(\mathfrak{n}:\mathfrak{o}\) zu verstehen ist\Fn{Vergl. \Go{de-D82-s7}{§. 7} meiner Abhandlung \emph{Ueber die Discriminanten endlicher Körper} (Göttingen 1882).}, ist \(=\mathfrak{p}\) oder \(=\mathfrak{o}\), je nachdem \(a<f\) oder \(a=f\) ist, weil im letzteren Falle offenbar \(\mathfrak{n}=\mathfrak{o}\) ist. Dass es, wenn \(a\) irgend ein Divisor von \(f\) ist, immer auch Zahlen \(\alpha\) von der Höhe \(a\) giebt, folgt leicht aus den früheren Sätzen, und durch Anwendung der in §. 138 enthaltenen Methode findet man auch den allgemeinen Ausdruck für die Anzahl aller incongruenten solchen Zahlen.

Wir bemerken endlich, dass die oben erwähnte Theorie der \emph{identischen} Congruenzen, in welcher Functionen einer \emph{Variabelen} mit rationalen Coefficienten auf eine natürliche Primzahl \(p\) als Modulus bezogen werden, sich ebenfalls auf Functionen übertragen lässt, deren Coefficienten beliebige Zahlen unseres Gebietes \(\mathfrak{o}\) sind, während als Modulus irgend ein Primideal \(\mathfrak{p}\) auftritt, \NFolio{V94}{573}und da diese Uebertragung für manche tiefere Untersuchung erfordert wird, so empfehlen wir dem Leser, dieselbe durchzuführen.

\Head{\SecMark{V94-s181}{§ 181}§. 181.}
Wir haben gesehen, dass jedes Ideal \(\mathfrak{a}\) durch Multiplication mit einem geeigneten Ideal \(\mathfrak{m}\) in ein Hauptideal \(\mathfrak{a}\mathfrak{m}\) verwandelt werden kann (\Go{de-V94-s177}{§. 177}, IX), und wollen nun zwei Ideale \(\mathfrak{a}\), \(\mathfrak{a}'\) \emph{äquivalent} nennen, wenn beide durch Multiplication mit einem und demselben Factor \(\mathfrak{m}\) in Hauptideale \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\), \(\mathfrak{a}'\mathfrak{m}=\mathfrak{o}\mu'\) übergehen; dann ist \(\mathfrak{a}\mu'=\mathfrak{a}'\mu\), und wenn man die (ganze oder gebrochene) Zahl \(\mu'\mu^{-1}=\eta\) setzt, so wird \(\mathfrak{a}'=\mathfrak{a}\eta\). Umgekehrt, wenn es eine Zahl \(\eta\) giebt, welche dieser Bedingung genügt, so sind die Ideale \(\mathfrak{a}\), \(\mathfrak{a}'\) äquivalent, weil dann aus \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\) auch \(\mathfrak{a}'\mathfrak{m}=\mathfrak{o}\mu'\) folgt, wo \(\mu'=\mu\eta\) gewiss eine ganze Zahl ist. Zugleich ergiebt sich hieraus, dass \emph{jeder} Factor \(\mathfrak{m}\), welcher das eine von zwei äquivalenten Idealen \(\mathfrak{a}\), \(\mathfrak{a}'\) in ein Hauptideal verwandelt, Gleiches auch für das andere Ideal leistet, und dass folglich je zwei Ideale \(\mathfrak{a}'\), \(\mathfrak{a}''\), die mit einem dritten Ideal \(\mathfrak{a}\) äquivalent sind, stets auch mit einander äquivalent sein müssen. Auf diesem Satze beruht die Möglichkeit, alle Ideale in \emph{Idealclassen} einzutheilen; ist \(\mathfrak{a}\) ein bestimmtes Ideal, so hat der Inbegriff \(A\) \emph{aller} mit \(\mathfrak{a}\) äquivalenten Ideale \(\mathfrak{a}\), \(\mathfrak{a}'\), \(\mathfrak{a}''\ldots\) die Eigenschaft, dass je zwei darin enthaltene Ideale \(\mathfrak{a}'\), \(\mathfrak{a}''\) einander äquivalent sind, und wenn \(\mathfrak{a}'\) irgend ein in \(A\) enthaltenes Ideal ist, so ist \(A\) zugleich der Inbegriff aller mit \(\mathfrak{a}'\) äquivalenten Ideale. Ein solches System \(A\) von Idealen nennen wir eine \emph{Idealclasse} oder auch kürzer eine \emph{Classe}, da eine Verwechselung mit Zahlclassen hier nicht zu befürchten ist; jede Classe \(A\) ist durch ein beliebiges in ihr enthaltenes Ideal \(\mathfrak{a}\) vollständig bestimmt, und letzteres kann daher immer als \emph{Repräsentant} der ganzen Classe \(A\) angesehen werden.

Die durch das Ideal \(\mathfrak{o}\) repräsentirte Classe wollen wir mit \(O\) bezeichnen und die \emph{Hauptclasse} nennen, weil sie offenbar aus allen Hauptidealen \(\mathfrak{o}\eta\) besteht.

Sind \(\mathfrak{a}\), \(\mathfrak{a}'\) äquivalent, so gilt dasselbe von \(\mathfrak{a}\mathfrak{b}\), \(\mathfrak{a}'\mathfrak{b}\), weil aus \(\mathfrak{a}'=\mathfrak{a}\eta\) auch \(\mathfrak{a}'\mathfrak{b}=(\mathfrak{a}\mathfrak{b})\eta\) folgt; sind ausserdem \(\mathfrak{b}\), \(\mathfrak{b}'\) äquivalent, so folgt ebenso, dass \(\mathfrak{a}'\mathfrak{b}\), \(\mathfrak{a}'\mathfrak{b}'\), also auch \(\mathfrak{a}\mathfrak{b}\), \(\mathfrak{a}'\mathfrak{b}'\) äquivalent sind. Durchläuft daher \(\mathfrak{a}\) alle Ideale der Classe \(A\), und ebenso \(\mathfrak{b}\) alle Ideale der Classe \(B\), so gehören alle Producte \(\mathfrak{a}\mathfrak{b}\) einer \NFolio{V94}{574}und derselben Classe \(K\) an, die aber noch unendlich viele andere Ideale enthalten kann; diese Classe \(K\) wollen wir mit \(AB\) bezeichnen, und sie soll das \emph{Product} aus \(A\), \(B\) oder die aus \(A\) und \(B\) \emph{zusammengesetzte} Classe heissen. Offenbar ist \(AB=BA\), wo das Gleichheitszeichen die Identität der beiden Classen bedeutet, und aus \((\mathfrak{a}\mathfrak{b})\mathfrak{c}=\mathfrak{a}(\mathfrak{b}\mathfrak{c})\) folgt für drei beliebige Classen der Satz \((AB)C=A(BC)\). Man kann daher dieselben Schlüsse anwenden, wie bei der Multiplication von Zahlen oder Idealen, und beweisen, dass bei der Zusammensetzung von beliebig vielen Classen \(A_1\), \(A_2\ldots A_m\) die Anordnung der successiven Multiplicationen, durch welche jedesmal zwei Classen zu ihrem Producte vereinigt werden, keinen Einfluss auf das Endresultat hat, welches kurz durch \(A_1A_2\ldots A_m\) bezeichnet werden kann (vergl. §. 2). Sind die Ideale \(\mathfrak{a}_1\), \(\mathfrak{a}_2\ldots\mathfrak{a}_m\) Repräsentanten der Classen \(A_1\), \(A_2\ldots A_m\), so ist das Ideal \(\mathfrak{a}_1\mathfrak{a}_2\ldots\mathfrak{a}_m\) ein Repräsentant des Productes \(A_1A_2\ldots A_m\). Sind alle \(m\) Factoren \(=A\), so heisst ihr Product die \emph{\(m^{\text{te}}\) Potenz} von \(A\) und wird mit \(A^m\) bezeichnet; ausserdem setzen wir \(A^1=A\) und \(A^0=O\). Von besonderer Wichtigkeit sind die beiden folgenden Fälle.

Aus \(\mathfrak{o}\mathfrak{a}=\mathfrak{a}\) folgt der für jede Classe \(A\) gültige Satz \(OA=A\).

Da ferner jedes Ideal \(\mathfrak{a}\) durch Multiplication mit einem Ideal \(\mathfrak{m}\) in ein Hauptideal \(\mathfrak{a}\mathfrak{m}\) verwandelt werden kann, so giebt es für jede Classe \(A\) eine zugehörige Classe \(M\), welche der Bedingung \(AM=O\) genügt, und zwar nur eine einzige; denn wenn die Classe \(M'\) ebenfalls die Bedingung \(AM'=O\) erfüllt, so folgt
\[M'=OM'=(AM)M'=(AM')M=OM=M.\]
Diese Classe \(M\) heisst die \emph{entgegengesetzte} oder die \emph{inverse} Classe von \(A\), und sie soll durch \(A^{-1}\) bezeichnet werden; offenbar ist umgekehrt \(A\) die inverse Classe von \(A^{-1}\). Definirt man ferner \(A^{-m}\) als die inverse Classe von \(A^m\), so gelten für beliebige ganze rationale Exponenten \(r\), \(s\) die Sätze:
\[A^rA^s=A^{r+s},\quad (A^r)^s=A^{rs},\quad (AB)^r=A^rB^r.\]

Endlich leuchtet ein, dass aus \(AB=AC\) durch Multiplication mit \(A^{-1}\) stets \(B=C\) folgt.

Um nun tiefer in die Natur der Idealclassen einzudringen, wählen wir eine beliebige, aus \(n\) ganzen Zahlen \(\omega_1\), \(\omega_2\ldots\omega_n\) bestehende Basis von \(\mathfrak{o}\); dann wird jede Zahl
\[\omega=h_1\omega_1+h_2\omega_2+\cdots+h_n\omega_n,\tag{1}\]
welche ganze Coordinaten \(h_1\), \(h_2\cdots+h_n\)\Sic{d130} hat, ebenfalls eine ganze Zahl des Körpers. Legt man den Coordinaten alle ganzen \NFolio{V94}{575}Werthe bei, welche, absolut genommen, einen bestimmten positiven Werth \(k\) nicht überschreiten, so werden offenbar die absoluten Werthe der entsprechenden Zahlen \(\omega\), wenn sie reell sind, oder ihre analytischen Moduln, wenn sie imaginär sind, sämmtlich \(\leqq rk\) sein, wo \(r\) die Summe der absoluten Werthe oder der Moduln von \(\omega_1\), \(\omega_2\ldots\omega_n\) bedeutet und folglich eine von \(k\) gänzlich unabhängige Constante ist. Da ferner die Norm \(N(\omega)\) ein Product aus \(n\) conjugirten Zahlen \(\omega\) von der obigen Form ist, so wird gleichzeitig
\[\pm N(\omega)\leqq Hk^n,\tag{2}\]
wo \(H\) ebenfalls eine lediglich von der Basis abhängige Constante bedeutet. Dann gilt der folgende Satz:

I. \emph{Aus jedem endlichen Modul \(\mathfrak{a}\), dessen Basis zugleich eine Basis des Körpers \(\Omega\) ist, kann man eine ganze, von Null verschiedene Zahl \(\alpha\) so auswählen, dass}
\[\pm N(\alpha)\leqq H(\mathfrak{o}, \mathfrak{a})\tag{3}\]
\emph{wird.}

Denn bestimmt man, da \((\mathfrak{o}, \mathfrak{a})>0\) ist (\Go{de-V94-s175}{§. 175}), die natürliche Zahl \(k\) durch die Bedingungen
\[k^n\leqq(\mathfrak{o}, \mathfrak{a})<(k+1)^n\tag{4}\]
und legt jeder der \(n\) Coordinaten in (1) die sämmtlichen \((k+1)\) Werthe \(0\), \(1\), \(2\ldots k\) bei, so entstehen lauter verschiedene Zahlen \(\omega\), und da ihre Anzahl \(=(k+1)^n\), also \(>(\mathfrak{o}, \mathfrak{a})\) ist, so giebt es unter ihnen mindestens zwei verschiedene \(\beta\), \(\gamma\), welche nach \(\mathfrak{a}\) congruent sind; mithin wird ihre Differenz \(\beta-\gamma\) eine von Null verschiedene, ganze Zahl \(\alpha\) in \(\mathfrak{a}\). Da nun die Coordinaten der Zahlen \(\beta\), \(\gamma\) in der Reihe \(0\), \(1\), \(2\ldots k\) enthalten sind, so überschreiten die Coordinaten dieser Zahl \(\alpha\), absolut genommen, den Werth \(k\) nicht, und hieraus ergiebt sich mit Rücksicht auf (2) und (4) die Gleichung (3), w. z. b. w.

Als eine unmittelbare Folgerung ergiebt sich hieraus der Fundamentalsatz:

II. \emph{In jeder Idealclasse \(M\) giebt es mindestens ein Ideal \(\mathfrak{m}\), dessen Norm die Constante \(H\) nicht überschreitet}\Fn{Vergl. \emph{H. Minkowski: Théorèmes arithmétiques} (Compte rendu der Pariser Akademie vom 26. Januar 1891); \emph{Ueber die positiven quadratischen Formen und über kettenbruchähnliche Algorithmen} (Crelle's Journal, Bd. 107). Aus diesen wichtigen Untersuchungen, welche in weiterer Ausführung demnächst als besonderes Werk (\emph{Geometrie der Zahlen}) erscheinen werden, geht unter Anderem hervor, dass (wenn \(n>1\)) die Constante \(H\) \emph{kleiner} angenommen werden darf, als die Quadratwurzel aus dem absoluten Werthe der Grundzahl \(D\), woraus zugleich folgt, dass \(D\) absolut \(>1\) ist.}, \emph{und folglich ist die Anzahl der Idealclassen endlich.}

\NFolio{V94}{576}Denn wendet man den vorigen Satz auf ein \emph{Ideal} \(\mathfrak{a}\) an, welches nach Belieben aus der inversen Classe \(M^{-1}\) gewählt ist, so wird \(\mathfrak{o}\alpha>\mathfrak{a}\), also \(\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{m}\), wo \(\mathfrak{m}\) ein Ideal der Classe \(M\) bedeutet; zugleich wird \(\pm N(\alpha)=N(\mathfrak{a})N(\mathfrak{m})=(\mathfrak{o}, \mathfrak{a})N(\mathfrak{m})\), also \(N(\mathfrak{m})\leqq H\). Bedenkt man aber, dass es nur eine endliche Anzahl von natürlichen Zahlen giebt, die den Werth \(H\) nicht überschreiten, und dass jedes Ideal \(\mathfrak{m}\) (nach \Go{de-V94-s180}{§. 180}, (8)) ein Factor seiner Norm ist, so ergiebt sich (nach \Go{de-V94-s177}{§. 177}, VIII), dass die Anzahl der Ideale \(\mathfrak{m}\), welche der Bedingung \(N(\mathfrak{m})\leqq H\) genügen, und folglich auch die Anzahl der Idealclassen \(M\) endlich ist, w. z. b. w.

Es leuchtet nun unmittelbar ein, dass Alles, was wir in der Theorie der quadratischen Formen über die Zusammensetzung der ursprünglichen Classen erster Art gesagt haben (§. 149), sich Wort für Wort auf unsere Idealclassen übertragen lässt. Wir heben hier aber nur den einen Satz hervor, dass, wenn \(h\) die \emph{Anzahl aller Classen} bedeutet, jede Idealclasse \(A\) der Bedingung
\[A^h=O\]
genügt. Ist daher \(\mathfrak{a}\) ein beliebiges Ideal, so ist \(\mathfrak{a}^h\) immer ein \emph{Hauptideal;} setzt man nun
\[\mathfrak{a}^h=\mathfrak{o}\mu\]
und
\[\alpha_0^h=\mu,\quad \alpha_0=\sqrt[h]{\mu},\]
so ist \(\alpha_0\) eine ganze algebraische Zahl (\Go{de-V94-s173}{§. 173}, V); gehört dieselbe dem Körper \(\Omega\), also auch dem Gebiete \(\mathfrak{o}\) an, so ist \(\mathfrak{a}\) offenbar ein Hauptideal, nämlich \(=\mathfrak{o}\alpha_0\), und es wird folglich, wenn \(\mathfrak{a}\) kein Hauptideal ist, die Zahl \(\alpha_0\) dem Körper \(\Omega\) gewiss nicht angehören. Nichtsdestoweniger findet auch im letzteren Falle zwischen dem Ideal \(\mathfrak{a}\) und der Zahl \(\alpha_0\) der Zusammenhang statt, dass \(\mathfrak{a}\) der Inbegriff aller derjenigen in \(\mathfrak{o}\) enthaltenen Zahlen ist, welche durch \(\alpha_0\) theilbar sind (\Go{de-V94-s174}{§. 174}). Denn wenn \(\alpha\) in \(\mathfrak{a}\) enthalten, also \(\alpha^h\) durch \(\mathfrak{a}^h\), mithin auch durch \(\mu\) theilbar ist, so ist \(\alpha\) auch theilbar durch \(\sqrt[h]{\mu}=\alpha_0\); und umgekehrt, ist \(\alpha\) eine in \(\mathfrak{o}\) enthaltene und durch \(\alpha_0\) theilbare Zahl, so ist \(\alpha^h\) \NFolio{V94}{577}theilbar durch \(\alpha_0^h=\mu\), also auch durch \(\mathfrak{a}^h\), woraus (nach \Go{de-V94-s179}{§. 179}) leicht folgt, dass \(\alpha\) auch durch \(\mathfrak{a}\) theilbar ist. Nennt man daher eine solche Zahl \(\alpha_0\) eine \emph{ideale Zahl} des Körpers \(\Omega\) im Gegensatze zu den in \(\Omega\) enthaltenen \emph{wirklichen} Zahlen, so kann jedes Ideal \(\mathfrak{a}\) als der Inbegriff aller in \(\mathfrak{o}\) enthaltenen, durch eine wirkliche oder ideale Zahl \(\alpha_0\) theilbaren Zahlen angesehen werden. Hieran knüpfen wir den Beweis des folgenden, schon früher (\Go{de-V94-s174}{§. 174}) angekündigten Satzes:

III. \emph{Zwei beliebige ganze algebraische Zahlen \(\alpha\), \(\beta\) besitzen immer einen gemeinschaftlichen Theiler \(\delta_0\), welcher in der Form \(\alpha\xi_0+\beta\eta_0\) darstellbar ist, wo \(\xi_0\), \(\eta_0\) ebenfalls ganze algebraische Zahlen bedeuten.}

Wir nehmen an, dass beide Zahlen \(\alpha\), \(\beta\) von Null verschieden sind, weil im entgegengesetzten Falle der Satz evident ist. Es giebt nun (nach \Go{de-V94-s164}{§. 164}) immer einen endlichen Körper \(\Omega\), welcher beide Zahlen \(\alpha\), \(\beta\) enthält, und es sei \(\mathfrak{o}\) wieder das System aller ganzen Zahlen dieses Körpers, ferner \(h\) die Anzahl der Idealclassen. Ist \(\mathfrak{d}\) der grösste gemeinschaftliche Theiler der beiden Hauptideale
\[\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{d},\quad \mathfrak{o}\beta=\mathfrak{b}\mathfrak{d},\]
so sind \(\mathfrak{a}\), \(\mathfrak{b}\) relative Primideale, und dasselbe gilt folglich von ihren Potenzen \(\mathfrak{a}^h\), \(\mathfrak{b}^h\). Setzt man nun
\[\mathfrak{d}^h=\mathfrak{o}\gamma,\]
wo \(\gamma\) in \(\mathfrak{o}\) enthalten, so wird, weil \(\alpha^h\) und \(\beta^h\) durch \(\mathfrak{d}^h\) theilbar sind,
\[\alpha^h=\mu\gamma,\quad \beta^h=\nu\gamma,\quad \mathfrak{o}\mu=\mathfrak{a}^h,\quad \mathfrak{o}\nu=\mathfrak{b}^h,\]
wo \(\mu\), \(\nu\) ebenfalls in \(\mathfrak{o}\) enthalten und zwar relative Primzahlen sind (\Go{de-V94-s178}{§. 178}, XIII); es giebt daher in \(\mathfrak{o}\) zwei Zahlen \(\varrho\), \(\sigma\), welche der Bedingung
\[\mu\varrho+\nu\sigma=1\]
genügen. Man definire jetzt die zu \(\mathfrak{d}\) gehörige ideale Zahl \(\delta_0\) und ferner die Zahlen \(\alpha_0\), \(\beta_0\) durch
\[\delta_0=\sqrt[h]{\gamma},\quad \alpha=\alpha_0\delta_0,\quad \beta=\beta_0\delta_0,\]
so wird
\[\gamma=\delta_0^h,\quad \mu=\alpha_0^h,\quad \nu=\beta_0^h,\]
mithin sind \(\alpha_0\), \(\beta_0\) die zu \(\mathfrak{a}\), \(\mathfrak{b}\) gehörigen idealen ganzen Zahlen, und \(\delta_0\) ist ein \emph{gemeinsamer Divisor} der beiden gegebenen Zahlen \(\alpha\), \(\beta\). Setzt man endlich
\NFolio{V94}{578}\[\xi_0=\alpha_0^{h-1}\varrho,\quad \eta_0=\beta_0^{h-1}\sigma,\]
so sind \(\xi_0\), \(\eta_0\) ganze Zahlen, welche den Bedingungen
\[\alpha_0\xi_0+\beta_0\eta_0=1,\quad \alpha\xi_0+\beta\eta_0=\delta_0\]
genügen, was zu beweisen war.

Diese Zahl \(\delta_0\), aber auch jede mit ihr associirte Zahl, verdient den Namen des \emph{grössten gemeinschaftlichen Theilers von} \(\alpha\), \(\beta\), weil jeder gemeinschaftliche Theiler dieser beiden Zahlen in \(\delta_0\) aufgehen muss. Da ferner jedes Ideal \(\mathfrak{d}\) als grösster gemeinschaftlicher Theiler von zwei Hauptidealen \(\mathfrak{o}\alpha\), \(\mathfrak{o}\beta\) darstellbar ist (\Go{de-V94-s178}{§. 178}, XII), so kann unter einer \emph{idealen Zahl} des Körpers \(\Omega\) auch jede Zahl \(\delta_0\) verstanden werden, welche der grösste gemeinschaftliche Theiler von zwei \emph{wirklichen}, d. h. in \(\mathfrak{o}\) enthaltenen Zahlen \(\alpha\), \(\beta\) ist.

Nach dieser Abschweifung kehren wir noch einmal zu der Eintheilung aller Ideale in \emph{Classen} zurück; es giebt nämlich einen Fall, für welchen es zweckmässig sein kann, an Stelle der oben beschriebenen Eintheilung eine andere zu setzen, die noch etwas tiefer eingreift. Zwei Hauptideale \(\mathfrak{o}\mu\), \(\mathfrak{o}\nu\) sind offenbar stets und nur dann identisch, wenn die beiden Zahlen \(\mu\), \(\nu\) associirt, d. h. wenn \(\nu=\varepsilon\mu\) ist, wo \(\varepsilon\) eine Einheit bedeutet. Ist die Norm von \(\mu\) \emph{positiv}, so ist sie zugleich die Norm des Hauptideals \(\mathfrak{o}\mu\). Es kann aber auch der Fall eintreten, dass die Normen \emph{aller} mit einer bestimmten Zahl \(\mu\) associirten Zahlen \(\varepsilon\mu\) \emph{negativ} sind; dies wird immer und nur dann geschehen, wenn es in dem Körper \(\Omega\) Zahlen von negativer Norm, unter diesen aber keine Einheit giebt\Fn{Der Grad \(n\) eines solchen Körpers \(\Omega\) muss, wie leicht zu sehen, eine \emph{gerade} Zahl, und unter den mit \(\Omega\) conjugirten Körpern müssen auch solche sein, welche aus lauter \emph{reellen} Zahlen bestehen. Ein solcher Körper ist z. B. der quadratische Körper, dessen Grundzahl \(=+12\), während der von der Grundzahl \(+8\) diese Eigenschaft nicht besitzt.}. In diesem Falle ist es für manche Untersuchungen zweckmässig, zwei Ideale \(\mathfrak{a}\), \(\mathfrak{a}'\) nur dann \emph{äquivalent} zu nennen, wenn es eine Zahl \(\eta\) von \emph{positiver} Norm giebt, welche der Bedingung \(\mathfrak{a}\eta=\mathfrak{a}'\) genügt, und hierdurch verdoppelt sich offenbar die Anzahl der Idealclassen; die Hauptclasse \(O\) besteht nur noch aus denjenigen Hauptidealen \(\mathfrak{o}\mu\), welche den Zahlen \(\mu\) von positiver Norm entsprechen, während die übrigen Hauptideale eine besondere, sich selbst entgegengesetzte Classe bilden\Fn{Eine noch weiter gehende Beschränkung erhält man durch die Forderung, dass jede mit der erzeugenden Zahl \(\mu\) conjugirte reelle Zahl positiv sein soll.}. Die \NFolio{V94}{579}allgemeinen Sätze über die Zusammensetzung der Classen werden aber hierdurch nicht geändert. Man kann auch leicht beweisen, dass jedes Ideal \(\mathfrak{a}\) in ein Ideal der jetzigen Hauptclasse \(O\) verwandelt werden kann durch Multiplication mit einem Factor \(\mathfrak{m}\), welcher relatives Primideal zu einem beliebig gegebenen Ideal \(\mathfrak{b}\) ist; denn hat man (nach \Go{de-V94-s178}{§. 178}, X) aus \(\mathfrak{a}\) eine Zahl \(\alpha\) so ausgewählt, dass \(\mathfrak{a}\mathfrak{b}+\mathfrak{o}\alpha=\mathfrak{a}\) wird, so hat (nach \Go{de-V94-s180}{§. 180}) jede Zahl \(\mu\), welche \(\equiv\alpha\Mod{\mathfrak{a}\mathfrak{b}}\) ist, dieselbe Eigenschaft, und es braucht nur noch gezeigt zu werden, dass es unter diesen Zahlen \(\mu\) auch solche von positiver Norm giebt; dies erreicht man offenbar, wenn man \(\mu=\alpha+m\) setzt und die durch \(\mathfrak{a}\mathfrak{b}\) theilbare natürliche Zahl \(m\) so gross wählt, dass alle mit \(\mu\) conjugirten reellen Zahlen positiv ausfallen; aus \(\mathfrak{o}(\alpha+m)=\mathfrak{a}\mathfrak{m}\) ergiebt sich dann der verlangte Factor \(\mathfrak{m}\). Den hiermit in erweitertem Umfange bewiesenen Satz kann man offenbar auch so aussprechen:

IV. \emph{In jeder Idealclasse \(M\) giebt es Ideale \(\mathfrak{m}\), die mit einem beliebig gegebenen Ideale keinen gemeinschaftlichen Theiler ausser \(\mathfrak{o}\) haben.}

Zum Schlusse bemerken wir, dass man die Eintheilung der \emph{Ideale} in Classen auf alle \emph{Moduln} von der Form (8) in \Go{de-V94-s175}{§. 175} übertragen kann, indem man zwei solche Moduln \(\mathfrak{a}\), \(\mathfrak{a}'\) \emph{äquivalent} nennt und in dieselbe \emph{Modulclasse} \(A\) aufnimmt, wenn es eine Zahl \(\eta\) giebt, welche der Bedingung \(\mathfrak{a}\eta=\mathfrak{a}'\) genügt. Alle Moduln einer Classe \(A\) haben dieselbe Ordnung \(\mathfrak{n}\), und die Hauptclasse dieser Ordnung besteht aus allen Hauptmoduln \(\mathfrak{n}\eta\), wo \(\eta\) jede von Null verschiedene Zahl des Körpers \(\Omega\) bedeutet. Jede Classe besteht aus unendlich vielen ganzen und gebrochenen Moduln; eine Classe von der Ordnung \(\mathfrak{o}\) besteht aus Idealen und Idealbrüchen (Anm. auf S. 560), und das System der ersteren ist eine Idealclasse im obigen Sinne. Durchlaufen \(\mathfrak{a}\), \(\mathfrak{b}\) resp. alle Moduln der Classen \(A\), \(B\), so bilden die Producte \(\mathfrak{a}\mathfrak{b}\) eine Classe \(AB\), und die Quotienten \(\mathfrak{b}:\mathfrak{a}\) eine Classe \(B:A\), woraus auch die Bedeutung der Zeichen \(A^0\) und \(A^{-1}\) einleuchtet; ebenso bilden die Complemente aller in einer Classe enthaltenen Moduln eine Classe (Anm. auf Seite 536). Je nachdem eine Classe aus lauter eigentlichen oder aus lauter uneigentlichen Moduln besteht (S. 506), heisse sie eine eigentliche oder uneigentliche Classe. \NFolio{V94}{580}Durch das Auftreten der letzteren wird (schon bei Körpern dritten Grades) diese Theorie, welche für gewisse Untersuchungen (z. B. über höhere Reciprocitätsgesetze) doch unerlässlich scheint, nicht wenig erschwert\Fn{In einem gewissen Umfange ist sie behandelt in meiner Schrift: \emph{Ueber die Anzahl der Ideal-Classen in den verschiedenen Ordnungen eines endlichen Körpers} (Braunschweig 1877). Vergl. \Go{de-V94-s187}{§. 187}.}. Schon der Beweis, dass die Anzahl der zu einer bestimmten Ordnung \(\mathfrak{n}\) gehörenden Classen \(A\) endlich ist, muss etwas anders geführt werden, wie oben für die Ideale, etwa in folgender Weise. Greift man nach Belieben aus \(A\) einen durch die Ordnung \(\mathfrak{n}\) theilbaren Modul \(\mathfrak{a}\) heraus, und wendet auf ihn den Satz I an, so wird \(\mathfrak{a}\alpha>\mathfrak{n}\alpha>\mathfrak{a}>\mathfrak{n}>\mathfrak{o}\), also \((\mathfrak{o},\penalty300 \mathfrak{a})=(\mathfrak{o},\penalty300 \mathfrak{n})(\mathfrak{n},\penalty300 \mathfrak{a})\), und da (nach \Go{de-V94-s175}{§. 175}, (12)) zugleich \(\pm N(\alpha)=(\mathfrak{a},\penalty300 \mathfrak{a}\alpha)=(\mathfrak{a},\penalty300 \mathfrak{n}\alpha)(\mathfrak{n}\alpha,\penalty300 \mathfrak{a}\alpha)=(\mathfrak{a},\penalty300 \mathfrak{n}\alpha)(\mathfrak{n},\penalty300 \mathfrak{a})\) ist, so folgt \((\mathfrak{a},\mathfrak{n}\alpha)\leqq H(\mathfrak{o},\mathfrak{n})\); also giebt es in jeder Classe \(A\) der Ordnung \(\mathfrak{n}\) mindestens einen Modul \(\mathfrak{a}'=\mathfrak{a}\alpha^{-1}\), welcher den Bedingungen \(\mathfrak{n}>\mathfrak{a}'\) und \((\mathfrak{a}',\mathfrak{n})\leqq H(\mathfrak{o},\mathfrak{n})\) genügt. Betrachtet man aber eine bestimmte der (in endlicher Anzahl vorhandenen) natürlichen Zahlen \(m\), welche \(\leqq H(\mathfrak{o},\mathfrak{n})\) sind, und bedenkt, dass \((\mathfrak{n}m^{-1},\mathfrak{n})=(\mathfrak{n},\mathfrak{n}m)=m^n>0\) ist, so folgt aus den Sätzen I und II in \Go{de-V94-s171}{§. 171}, dass die Anzahl aller Moduln \(\mathfrak{a}'\), welche den Bedingungen \(\mathfrak{n}>\mathfrak{a}'\) und \((\mathfrak{a}',\mathfrak{n})=m\), also auch \(\mathfrak{a}'>\mathfrak{n}m^{-1}\) genügen, endlich ist. Mithin ist auch die Anzahl der Classen \(A\) von der Ordnung \(\mathfrak{n}\) \emph{endlich}, was zu beweisen war.

\Head{\SecMark{V94-s182}{§ 182}§. 182.}
Die Theorie der Ideale eines Körpers \(\Omega\) hängt unmittelbar zusammen mit der Theorie der \emph{zerlegbaren Formen}, welche demselben Körper entsprechen\Fn{Solche Formen sind zuerst von \Name{Lagrange} betrachtet in der Abhandlung: \emph{Sur la solution des problèmes indéterminés du second degré}. §. VI. Mém. de l'Ac. de Berlin. T. XXIII, 1769. (OEuvres de L. T. II, 1868, p. 375.) --- \emph{Additions aux Élémens d'Algèbre par L. Euler}. §. IX.}; wir beschränken uns hier darauf, diesen Zusammenhang in seinen Grundzügen anzudeuten.

Es sei \(X\) eine ganze homogene Function \(n^{\text{ten}}\) Grades von \(n\) unabhängigen Variabelen \(x_1\), \(x_2\ldots x_n\), und wir wollen annehmen, dieselbe sei eine zerlegbare Form, d. h. sie lasse sich als Product von \(n\) \emph{linearen} Functionen \(u_1\), \(u_2\ldots u_n\) darstellen. Alsdann verstehen wir unter der \emph{Discriminante} der Form \(X\) das Quadrat
\NFolio{V94}{581}\[\left(\sum\pm\frac{\partial u_1}{\partial x_1}\frac{\partial u_2}{\partial x_2}\cdots\frac{\partial u_n}{\partial x_n}\right)^2=\Delta(X)\tag{1}\]
der Functional-Determinante, welche aus den in den Factoren \(u\) auftretenden constanten Coefficienten gebildet ist\Fn{\emph{Hermite: Sur la théorie des formes quadratiques} (Crelle's Journal, Bd. 47, S. 331). --- Die Discriminante der binären quadratischen Form \(ax^2+bxy+cy^2\) ist \(=b^2-4ac\).}. Nun sind zwar, wenn
\[X=u_1u_2\ldots u_n\tag{2}\]
eine solche gegebene zerlegbare Form ist, die Functionen \(u_1\), \(u_2\ldots u_n\) nur bis auf constante Factoren bestimmt, und man könnte sie, ohne \(X\) zu ändern, durch \(c_1u_1\), \(c_2u_2\ldots c_nu_n\) ersetzen, wo \(c_1\), \(c_2\ldots c_n\) beliebige Constanten bedeuten, die nur der Bedingung genügen müssen, dass ihr Product \(=1\) ist; hieraus ergiebt sich aber, dass \(\Delta(X)\) von der Wahl dieser Constanten unabhängig, also durch die Form \(X\) allein vollständig bestimmt ist. Dasselbe folgt auch aus dem Satze
\[X^2\sum\pm\frac{\partial^2\log X}{\partial x_1\partial x_1}\frac{\partial^2\log X}{\partial x_2\partial x_2}\cdots\frac{\partial^2\log X}{\partial x_n\partial x_n}=(-1)^n\Delta(X),\tag{3}\]
welcher aus
\[\begin{gathered}-\frac{\partial^2\log X}{\partial x_r\partial x_s}=\\ \frac{\partial\log u_1}{\partial x_r}\frac{\partial\log u_1}{\partial x_s}+\frac{\partial\log u_2}{\partial x_r}\frac{\partial\log u_2}{\partial x_s}+\cdots+\frac{\partial\log u_n}{\partial x_r}\frac{\partial\log u_n}{\partial x_s}\end{gathered}\]
hervorgeht und leicht in verschiedene andere Formen, z. B.
\[\begin{vmatrix}X&\frac{\partial X}{\partial x_1}&\cdots&\frac{\partial X}{\partial x_n}\\ \frac{\partial X}{\partial x_1}&\frac{\partial^2X}{\partial x_1\partial x_1}&\cdots&\frac{\partial^2X}{\partial x_1\partial x_n}\\ \hdotsfor{4}\\ \frac{\partial X}{\partial x_n}&\frac{\partial^2X}{\partial x_n\partial x_1}&\cdots&\frac{\partial^2X}{\partial x_n\partial x_n}\end{vmatrix}=(-1)^nX^{n-1}\Delta(X)\tag{4}\]
umgewandelt werden kann. Besitzt \(X\) lauter ganze rationale Coefficienten, so wollen wir deren grössten gemeinschaftlichen Theiler \(t\) auch den \emph{Theiler der Form} \(X\) nennen (vergl. §. 61); da sich nun leicht allgemein zeigen lässt, dass der Theiler eines Productes aus beliebigen Formen mit ganzen rationalen Coefficienten gleich dem Producte aus den Theilern der einzelnen \NFolio{V94}{582}Formen ist\Fn{Vergl. \emph{Gauss: D. A.} art. 42 und meine Abhandlung: \emph{Ueber einen arithmetischen Satz von Gauss} (Mittheilungen d. Deutschen math. Ges. in Prag. 1892).}, so folgt aus der vorstehenden Gleichung, dass \(\Delta(X)\) eine ganze rationale, durch \(t^2\) theilbare Zahl ist. Wir bemerken ferner, dass \(\Delta(aX)=a^2\Delta(X)\) ist, wenn \(a\) irgend einen constanten Factor bedeutet.

Wir beschränken uns nun auf die Betrachtung derjenigen zerlegbaren Formen \(X\), welche den \emph{Idealen} des Körpers \(\Omega\) entsprechen und auf die folgende Weise entstehen. Zunächst wählen wir eine bestimmte Basis \(\omega_1\), \(\omega_2\ldots\omega_n\) für das aus allen ganzen Zahlen \(\omega\) des Körpers bestehende Ideal
\[\mathfrak{o}=[\omega_1,\omega_2\ldots\omega_n]\tag{5}\]
und setzen (wie in \Go{de-V94-s175}{§. 175}) die Grundzahl des Körpers, d. h. die Discriminante
\[\Delta(\mathfrak{o})=\Delta(\omega_1,\omega_2\ldots\omega_n)=D.\tag{6}\]

Nach \Go{de-V94-s177}{§. 177} (S. 552) ist jedes Ideal \(\mathfrak{a}\) ein endlicher Modul von der Form
\[\mathfrak{a}=[\alpha_1,\alpha_2\ldots\alpha_n],\tag{7}\]
wo die Zahlen \(\alpha_r\) zugleich eine Basis des Körpers \(\Omega\) bilden. Da dieselben ganze Zahlen sind, so gelten \(n\) Gleichungen von der Form\Fn{Wir bezeichnen in der Folge mit \(\iota\), \(\iota'\), \(\iota''\ldots\) ausschliesslich Summationsbuchstaben, welche die \(n\) Werthe \(1\), \(2\ldots n\) durchlaufen sollen, und ein einfaches Summenzeichen \(\sum\) bezieht sich stets auf \emph{alle} solche, hinter demselben auftretende \(\iota\), \(\iota'\), \(\iota''\ldots\), während \(r\), \(s\ldots\) constante Indices bedeuten.}
\[\alpha_r=\sum a_{r,\iota}\omega_\iota,\tag{8}\]
wo die Coordinaten \(a_{r,s}\) ganze rationale Zahlen sind, und zwar wollen wir die Basiszahlen stets, wie wir ein- für allemal bemerken, so wählen, dass die aus diesen Coordinaten gebildete Determinante einen \emph{positiven} Werth erhält, dass also
\[\sum\pm a_{1,1}a_{2,2}\ldots a_{n,n}=(\mathfrak{o},\mathfrak{a})=N(\mathfrak{a})\tag{9}\]
wird (nach \Go{de-V94-s172}{§. 172}, VII). Aus den vorstehenden Gleichungen folgt ferner (nach \Go{de-V94-s175}{§. 175}, (7) oder (9)), dass die von der Wahl der Basis unabhängige Discriminante
\[\Delta(\mathfrak{a})=\Delta(\alpha_1,\alpha_2\ldots\alpha_n)=DN(\mathfrak{a})^2\tag{10}\]
ist.

\NFolio{V94}{583}Wir führen jetzt ein System von \(n\) unabhängigen \emph{Variabelen} \(x_1\), \(x_2\ldots x_n\) und die homogene lineare Function
\[\alpha=\sum x_\iota\alpha_\iota\tag{11}\]
ein; dann kann man, weil jedes Product \(\alpha_r\omega_s\) in dem Ideal \(\mathfrak{a}\) enthalten ist,
\[\alpha\omega_r=\sum x_{r,\iota}\alpha_\iota=\sum x_{r,\iota}a_{\iota,\iota'}\omega_{\iota'}\tag{12}\]
setzen, wo die \(n^2\) Grössen \(x_{r,s}\) homogene lineare Functionen der Veränderlichen \(x_1\), \(x_2\ldots x_n\) mit \emph{ganzen} rationalen Coefficienten bedeuten; setzt man daher die aus ihnen gebildete Determinante
\[\sum\pm x_{1,1}x_{2,2}\ldots x_{n,n}=X,\tag{13}\]
so ist \(X\) eine ganze homogene Function der \(n\) Variabelen \(x_\iota\), deren Coefficienten ganze rationale Zahlen sind, und wir wollen sagen, diese Form \(X\) \emph{entspreche} der Basis \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) des Ideals \(\mathfrak{a}\). So oft nun die Variabelen \(x_\iota\) rationale Werthe erhalten, wird \(\alpha\) eine Zahl des Körpers \(\Omega\), und aus (12) folgt (nach \Go{de-V94-s167}{§. 167}, (12)), dass die Norm von \(\alpha\) durch Multiplication der beiden aus den Grössen \(x_{\iota,\iota'}\) und \(a_{\iota,\iota'}\) gebildeten Determinanten (9) und (13) entsteht, dass also
\[N(\alpha)=N(\mathfrak{a})X\tag{14}\]
ist; da nun diese Norm das Product der \(n\) mit \(\alpha\) conjugirten Zahlen, welche homogene lineare Functionen der Variabelen \(x_\iota\) sind, und da zufolge (10) die Discriminante dieses Productes \(=DN(\mathfrak{a})^2\) ist, so ergiebt sich, dass \(X\) ebenfalls eine zerlegbare Form, und dass ihre Discriminante
\[\Delta(X)=D\tag{15}\]
ist.

Legt man den Variabelen \(x_\iota\) \emph{ganze} rationale Werthe bei, so wird \(\alpha\) theilbar durch \(\mathfrak{a}\), und umgekehrt wird jede Zahl des Ideals \(\mathfrak{a}\) durch ein und nur ein solches System von Werthen \(x_\iota\) erzeugt; dann ist
\[\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{m},\quad N(\alpha)=N(\mathfrak{a})X=\pm N(\mathfrak{a})N(\mathfrak{m}),\]
mithin
\[X=\pm N(\mathfrak{m})=\pm(\mathfrak{a},\mathfrak{o}\alpha).\tag{16}\]
Ist nun \(k\) eine beliebig gegebene natürliche Zahl, so kann man (nach \Go{de-V94-s178}{§. 178}, XI) die Zahl \(\alpha\) aus dem Ideal \(\mathfrak{a}\) so auswählen, dass \(\mathfrak{m}\) relatives Primideal zu \(k\), also (nach \Go{de-V94-s180}{§. 180}, I) der zugehörige Werth der Form \(X\) \emph{relative Primzahl zu \(k\)} wird, woraus \NFolio{V94}{584}unmittelbar folgt, dass \(X\) eine \emph{ursprüngliche}, d. h. eine solche Form ist, deren Coefficienten keinen gemeinschaftlichen Theiler haben.

Verfährt man bei der Eintheilung der Ideale in Classen nach der schärferen Regel, welche auf S. 578 beschrieben ist --- und dies soll im Folgenden immer geschehen ---, so wird, wenn \(\mathfrak{a}\) der Classe \(A\) angehört, und \(\mathfrak{m}\) jedes beliebige Ideal der inversen Classe \(A^{-1}\) bedeutet, immer eine Zahl \(\alpha\) von \emph{positiver} Norm existiren, welche der Bedingung \(\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{m}\) genügt, und gleichzeitig wird \(X=+N(\mathfrak{m})\); mithin können durch die Form \(X\) die Normen aller in der Classe \(A^{-1}\) enthaltenen Ideale \(\mathfrak{m}\) \emph{dargestellt} werden (vergl. §. 60). Umgekehrt leuchtet ein, dass jeder durch die Form \(X\) darstellbare positive Werth, welcher ganzen rationalen Werthen der Variabelen \(x_\iota\) entspricht, die Norm eines solchen Ideals \(\mathfrak{m}\) ist.

Wählt man für dasselbe Ideal \(\mathfrak{a}\) ein beliebiges anderes System von Basiszahlen \(\beta_1\), \(\beta_2\ldots\beta_n\), die aber ebenfalls der Bedingung genügen, dass die aus ihren Coordinaten gebildete Determinante \emph{positiv} ist, so ist
\[\beta_r=\sum c_{r,\iota}\alpha_\iota;\quad\sum\pm c_{1,1}c_{2,2}\ldots c_{n,n}=+1\tag{17}\]
und die der Basis \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) entsprechende Form \(X\) geht durch die Substitution
\[x_r=\sum c_{\iota,r}y_\iota,\tag{18}\]
deren Coefficienten \(c_{\iota,\iota'}\) ganze rationale Zahlen sind, in eine \emph{äquivalente} Form \(Y\) über, welche der neuen Basis entspricht und eine ganze homogene Function der neuen Variabelen \(y_\iota\) ist. Umgekehrt, wenn \(Y\) mit \(X\) äquivalent ist, d. h. wenn \(X\) durch eine Substitution von der Form (18) mit ganzen rationalen Coefficienten \(c_{\iota,\iota'}\), deren Determinante \(=+1\) ist, in \(Y\) übergeht, so giebt es offenbar eine Basis des Ideals \(\mathfrak{a}\), welcher diese Form \(Y\) entspricht. Allen Basen desselben Ideals \(\mathfrak{a}\) entspricht daher eine bestimmte \emph{Formenclasse}, d. h. ein System von Formen \(X\), \(Y\ldots\) der Art, dass je zwei von ihnen einander äquivalent sind, und wir wollen sagen, dass diese Formenclasse dem Ideale \(\mathfrak{a}\) entspricht. Ist ferner \(\mathfrak{a}'\) ein beliebiges mit \(\mathfrak{a}\) äquivalentes Ideal, so giebt es eine Zahl \(\eta\) von positiver Norm, welche der Bedingung \(\mathfrak{a}\eta=\mathfrak{a}'\) genügt; dann bilden die \(n\) Producte \(\eta\alpha_\iota\) eine Basis von \(\mathfrak{a}'\), und aus (12) geht durch Multiplication mit \(\eta\) \NFolio{V94}{585}hervor, dass die Form \(X\) auch dem Ideal \(\mathfrak{a}'\), mithin die Formenclasse auch allen Idealen der Classe \(A\) entspricht. Jeder Idealclasse entspricht daher eine bestimmte Formenclasse. Die schwierigere Frage aber, ob mehreren verschiedenen Idealclassen eine und dieselbe Formenclasse entsprechen kann, müssen wir der Kürze halber hier unerörtert lassen. Dasselbe gilt von der Aufgabe, \emph{alle} Transformationen der Form \(X\) in sich selbst zu finden, und wir beschränken uns auf die einleuchtende Bemerkung, dass durch jede \emph{Einheit} \(\varepsilon\), deren Norm positiv, also \(=+1\) ist, eine solche Transformation erzeugt wird, weil die \(n\) Zahlen \(\varepsilon\alpha_\iota\) ebenfalls eine Basis des Ideals \(\mathfrak{a}\) bilden (vergl. §§. 62, 83--85).

Die \emph{Composition} der Formen \(X\) entspricht der Multiplication der Ideale. Es seien zwei beliebige Ideale
\[\mathfrak{a}=[\alpha_1,\alpha_2\ldots\alpha_n],\quad\mathfrak{b}=[\beta_1,\beta_2\ldots\beta_n]\tag{19}\]
mit bestimmten Basen \(\alpha_\iota\), \(\beta_\iota\) gegeben, so kann man ihr Product
\[\mathfrak{a}\mathfrak{b}=\mathfrak{c}=[\gamma_1,\gamma_2\ldots\gamma_n]\tag{20}\]
setzen; aus dem Begriffe der Multiplication der Moduln (\Go{de-V94-s170}{§. 170}) folgt aber unmittelbar, dass \(\mathfrak{a}\mathfrak{b}\) ein endlicher Modul ist, welcher die \(n^2\) Producte \(\alpha_\iota\beta_{\iota'}\) zu Basiszahlen hat; zwischen diesen und den \(n\) Basiszahlen \(\gamma_\iota\) desselben Moduls müssen daher (zufolge \Go{de-V94-s172}{§. 172}, (25) bis (30)) Relationen von der Form
\[\alpha_r\beta_s=\sum p_\iota^{r,s}\gamma_\iota,\quad\gamma_r=\sum q_r^{\iota,\iota'}\alpha_\iota\beta_{\iota'}\tag{21}\]
stattfinden, wo die Coefficienten \(p\), \(q\) ganze rationale Zahlen sind; die sämmtlichen Determinanten \(P\), welche sich aus je \(n\) der \(n^2\) Zeilen
\[p_1^{r,s},\quad p_2^{r,s}\ldots p_{n-1}^{r,s},\quad p_n^{r,s}\tag{22}\]
bilden lassen, sind Zahlen ohne gemeinschaftlichen Theiler. Man führe jetzt drei Systeme von je \(n\) Variabelen \(x_\iota\), \(y_\iota\), \(z_\iota\) ein und setze
\[\alpha=\sum x_\iota\alpha_\iota,\quad\beta=\sum y_\iota\beta_\iota,\quad\gamma=\sum z_\iota\gamma_\iota,\tag{23}\]
so wird
\[N(\alpha)=N(\mathfrak{a})X,\quad N(\beta)=N(\mathfrak{b})Y,\quad N(\gamma)=N(\mathfrak{c})Z,\tag{24}\]
wo \(X\), \(Y\), \(Z\) die den obigen Basen der Ideale \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) entsprechenden Formen bedeuten. Macht man nun die Variabelen \(z_\iota\) durch die bilineare Substitution
\[z_r=\sum p_r^{\iota,\iota'}x_\iota y_{\iota'}\tag{25}\]
zu Functionen der Variabelen \(x_\iota\), \(y_\iota\), so wird
\[\gamma=\alpha\beta,\text{ also }N(\gamma)=N(\alpha)N(\beta),\tag{26}\]
und da ausserdem \(N(\mathfrak{c})=N(\mathfrak{a})N(\mathfrak{b})\) ist, so folgt
\[Z=XY,\tag{27}\] \NFolio{V94}{586}d. h. die Form \(Z\) geht durch die Substitution (25) in das Product der beiden Formen \(X\), \(Y\) über, und wir wollen deshalb sagen, die Form \(Z\) sei aus den beiden Formen \(X\), \(Y\) \emph{zusammengesetzt}.

Diese Formen sind durch die Substitution (25) vollständig bestimmt. Aus (26) folgt nämlich zunächst
\[\alpha\beta_r=\sum\frac{\partial z_\iota}{\partial y_r}\gamma_\iota;\tag{28}\]
nun lassen sich die Zahlen \(\gamma_\iota\), weil sie in \(\mathfrak{c}\) und also auch in \(\mathfrak{b}\) enthalten sind, in der Form
\[\gamma_\iota=\sum c_{r,\iota}\beta_\iota\text{\Sic{d131}}\]
darstellen, wo die Coefficienten \(c_{\iota,\iota'}\) ganze rationale Zahlen bedeuten, deren Determinante
\[\sum\pm c_{1,1}c_{2,2}\ldots c_{n,n}=(\mathfrak{b},\mathfrak{c})=N(\mathfrak{a})\]
ist; es wird mithin
\[\alpha\beta_r=\sum\frac{\partial z_\iota}{\partial y_r}c_{\iota,\iota'}\beta_{\iota'},\]
woraus
\[N(\alpha)=N(\mathfrak{a})\sum\pm\frac{\partial z_1}{\partial y_1}\frac{\partial z_2}{\partial y_2}\cdots\frac{\partial z_n}{\partial y_n},\]
also
\[X=\sum\pm\frac{\partial z_1}{\partial y_1}\frac{\partial z_2}{\partial y_2}\cdots\frac{\partial z_n}{\partial y_n}\tag{29}\]
folgt. Auf ganz ähnliche Weise ergiebt sich natürlich aus den Gleichungen
\[\beta\alpha_r=\sum\frac{\partial z_\iota}{\partial x_r}\gamma_\iota\tag{30}\]
die Form
\[Y=\sum\pm\frac{\partial z_1}{\partial x_1}\frac{\partial z_2}{\partial x_2}\cdots\frac{\partial z_n}{\partial x_n}.\tag{31}\]

Unsere obigen Gleichungen (12) und (13) gehen offenbar durch die specielle Annahme \(\mathfrak{b}=\mathfrak{o}\) aus den allgemeinen Gleichungen (28) und (29) hervor. Die in den letzteren auftretenden \(n^2\) Grössen
\[\frac{\partial z_m}{\partial y_s}=\sum p_m^{\iota,s}x_\iota\tag{32}\]
sind homogene lineare Functionen der \(n\) Variabelen \(x_\iota\) mit ganzen rationalen Coefficienten \(p_m^{r,s}\), und zwar sind
\[p_m^{1,s},\quad p_m^{2,s}\ldots p_m^{n-1,s},\quad p_m^{n,s}\tag{33}\]
die in einer und derselben Zeile enthaltenen Coefficienten. Es ist nun von Wichtigkeit, dass umgekehrt die \(n\) Variabelen \(x_\iota\) \NFolio{V94}{587}sich (auf unendlich viele Arten) als homogene lineare Functionen der \(n^2\) Grössen (32) mit \emph{ganzen} rationalen Coefficienten darstellen lassen, oder, was offenbar auf dasselbe hinauskommt, dass die sämmtlichen Determinanten \(R\), welche aus je \(n\) von den \(n^2\) Zeilen (33) gebildet und von den oben mit \(P\) bezeichneten Determinanten wohl zu unterscheiden sind, ebenfalls keinen gemeinschaftlichen Theiler haben. Um dies Letztere zu beweisen, bemerken wir zunächst, dass die Determinanten \(R\) gewiss nicht alle verschwinden; denn betrachtet man z. B. solche \(n\) Zeilen (33), in welchen der Index \(s\) ungeändert bleibt, so ist, wie sich durch Vertauschung der Horizontal- und Verticalreihen unter Berücksichtigung von (21) leicht ergiebt, die entsprechende Determinante
\[\begin{vmatrix}p_1^{1,s}&\ldots&p_1^{n,s}\\ \hdotsfor{3}\\ p_n^{1,s}&\ldots&p_n^{n,s}\end{vmatrix}=\begin{vmatrix}p_1^{1,s}&\ldots&p_n^{1,s}\\ \hdotsfor{3}\\ p_1^{n,s}&\ldots&p_n^{n,s}\end{vmatrix}=\frac{N(\beta_s)}{N(\mathfrak{b})},\]
also von Null verschieden. Bedeutet nun \(e\) den grössten gemeinschaftlichen Theiler aller Determinanten \(R\), so folgt aus unserer allgemeinen Untersuchung über die Reduction eines endlichen Moduls auf eine irreducibele Basis (\Go{de-V94-s172}{§. 172}), dass sich zwei Systeme von ganzen rationalen Zahlen \(h_m^{r,s}\) und \(e_{r,s}\) aufstellen lassen, welche den Bedingungen
\[p_m^{r,s}=\sum h_m^{\iota,s}e_{r,\iota},\quad\sum\pm e_{1,1}e_{2,2}\ldots e_{n,n}=e\]
genügen\Fn{Man braucht nur \(n\) beliebige, aber von einander unabhängige Zahlen \(\alpha_\iota'\) zu wählen und den Modul, dessen Basis aus den \(n^2\) Summen \[\varepsilon_m^{(s)}=\sum p_m^{\iota,s}\alpha_\iota'\] besteht, auf eine irreducibele, also aus \(n\) Zahlen \[\varepsilon_r=\sum e_{\iota,r}\alpha_\iota'\] bestehende Basis zu reduciren, so wird \[\varepsilon_m^{(s)}=\sum h_m^{\iota,s}\varepsilon_\iota,\] und hieraus ergeben sich die obigen Beziehungen. --- Bedeuten \(\mathfrak{a}\), \(\mathfrak{b}\) beliebige \emph{Moduln} von der Form (8) in \Go{de-V94-s175}{§. 175}, und wählt man für die \(n\) Zahlen \(\alpha_\iota'\) die zu \(\alpha_\iota\) \emph{complementären} Zahlen (\Go{de-V94-s167}{§. 167} und \Go{de-V94-s175}{§. 175} Anm.), so wird \(\varepsilon_m^{(s)}=\beta_s\gamma_m'\), wo die Zahlen \(\gamma_\iota'\) complementär zu \(\gamma_\iota\) sind, und hieraus ergiebt sich (nach \Go{de-V94-s172}{§. 172}), dass der grösste gemeinsame Theiler \(e=(\mathfrak{a}',\mathfrak{b}\mathfrak{c}')\) ist, wo \(\mathfrak{a}'\), \(\mathfrak{b}'\), \(\mathfrak{c}'\) die zu \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) complementären Moduln bedeuten; sind aber \(\mathfrak{a}\), \(\mathfrak{b}\) (also auch \(\mathfrak{c}\)) \emph{Idealbrüche} (Anm. zu \Go{de-V94-s178}{§§. 178}, 180), so gilt dasselbe von \(\mathfrak{a}'\), \(\mathfrak{b}'\), \(\mathfrak{c}'\), und aus \Go{de-V94-s170}{§. 170}, VII folgt leicht, dass in diesem Falle \(\mathfrak{a}'=\mathfrak{b}\mathfrak{c}'\), also \(e=1\) ist.}. Hierauf definire man \(n\) Zahlen \(\mu_\iota\) durch die Gleichungen
\NFolio{V94}{588}\[e\alpha_r=\sum e_{r,\iota}\mu_\iota,\]
aus denen durch Umkehrung
\[\mu_r=\sum e_{\iota,r}'\alpha_\iota\]
folgt, wo die Coefficienten \(e_{\iota,\iota'}'\) ganze rationale Zahlen sind, deren Determinante
\[\sum\pm e_{1,1}'e_{2,2}'\ldots e_{n,n}'=e^{n-1}\]
ist, weil
\[\sum e_{\iota,r}'e_{\iota,s}=e\text{ oder }=0\]
ist, je nachdem \(r\), \(s\) gleich oder ungleich sind. Mit Rücksicht auf (21) folgt nun aus den vorstehenden Gleichungen
\[\begin{aligned}\mu_r\beta_s&=\sum e_{\iota',r}'\alpha_{\iota'}\beta_s=\sum e_{\iota',r}'p_\iota^{\iota',s}\gamma_\iota\\&=\sum e_{\iota',r}'h_\iota^{\iota'',s}e_{\iota',\iota''}\gamma_\iota=e\sum h_\iota^{r,s}\gamma_\iota;\end{aligned}\]
mithin ist \(\mathfrak{b}\mu_r\) theilbar durch \(e\mathfrak{c}=e\mathfrak{a}\mathfrak{b}\), also \(\mu_r\) theilbar durch \(e\mathfrak{a}\), und hieraus folgt, dass alle Coefficienten \(e_{\iota,\iota'}'\) durch \(e\) theilbar sind, mithin \(e=1\) ist, was zu beweisen war.

Derselbe Satz gilt selbstverständlich auch für die Determinanten \(S\), welche aus je \(n\) Zeilen von der Form
\[p_m^{r,1},\quad p_m^{r,2}\cdots p_m^{r,n-1},\quad p_m^{r,n}\tag{34}\]
gebildet sind; also lassen sich die \(n\) Variabelen \(y_\iota\) auch als homogene lineare Functionen der \(n^2\) Grössen
\[\frac{\partial z_m}{\partial x_r}=\sum p_m^{r,\iota}y_\iota,\tag{35}\]
und zwar mit \emph{ganzen} rationalen Coefficienten darstellen.

Ganz ähnliche Eigenschaften, wie die linearen Functionen (32) und (35), besitzen auch die aus ihnen gebildeten Determinanten \((n-1)^{\text{ten}}\) Grades, d. h. die Coefficienten, mit welchen sie in den Determinanten (29) und (31) behaftet sind. Das Ideal \(\mathfrak{a}\) besitzt (nach \Go{de-V94-s180}{§. 180}) ein durch die Bedingung \(\mathfrak{o}N(\mathfrak{a})=\mathfrak{a}\mathfrak{a}'\) bestimmtes Supplement\Fn{Dieses Ideal \(\mathfrak{a}'\) und seine Basiszahlen \(\alpha_\iota'\) dürfen natürlich nicht verwechselt werden mit dem in der vorigen Anmerkung erwähnten Complement von \(\mathfrak{a}\) und mit den zu \(\alpha_\iota\) complementären Zahlen.}
\[\mathfrak{a}'=[\alpha_1',\alpha_2'\ldots\alpha_n'],\tag{36}\]
dessen Basis wir beliebig wählen; bedeutet nun \(\alpha\) wieder irgend eine Zahl des Ideals \(\mathfrak{a}\), und setzt man, wie in (16), \(\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{m}\), so folgt, wenn man mit \(\mathfrak{m}'\) das Supplement von \(\mathfrak{m}\) bezeichnet,
\[\mathfrak{o}N(\alpha)=\mathfrak{o}N(\mathfrak{a})N(\mathfrak{m})=\mathfrak{a}\mathfrak{a}'\mathfrak{m}\mathfrak{m}'=\alpha\mathfrak{a}'\mathfrak{m}';\] \NFolio{V94}{589}es ergiebt sich daher von Neuem, dass \(N(\alpha)\) durch \(\alpha\) theilbar ist (\Go{de-V94-s176}{§. 176}, IV), und wenn \(\alpha'\) das durch die Gleichung
\[N(\alpha)=\alpha\alpha'\tag{37}\]
definirte Supplement der Zahl \(\alpha\) bedeutet, so folgt \(\mathfrak{o}\alpha'=\mathfrak{a}'\mathfrak{m}'\), d. h. \(\alpha'\) ist theilbar durch \(\mathfrak{a}'\), also von der Form
\[\alpha'=\sum x_\iota'\alpha_\iota',\tag{38}\]
wo die \(n\) Coefficienten \(x_\iota'\) ganze rationale Zahlen sind, die in bestimmter Weise von den ganzen rationalen Zahlen \(x_\iota\) in (11) oder (23) abhängen. Setzt man nun wieder \(\mathfrak{a}\mathfrak{b}=\mathfrak{c}\) und behält alle hierauf bezüglichen, im Vorhergehenden gebrauchten Bezeichnungen bei, so folgt \(\mathfrak{a}'\mathfrak{c}=\mathfrak{b}N(\mathfrak{a})\); man kann daher, wenn man die Grössen \(x_\iota'\) in (38) als willkürliche Variabele ansieht, \(n\) Gleichungen von der Form
\[\alpha'\gamma_r=N(\mathfrak{a})\sum x_{r,\iota}'\beta_\iota\tag{39}\]
aufstellen, welche den Gleichungen (28) entsprechen; die \(n^2\) Grössen \(x_{\iota,\iota'}'\) sind homogene lineare Functionen der \(n\) Variabelen \(x_\iota'\) mit ganzen rationalen Coefficienten, und umgekehrt lassen sich, wie oben gezeigt ist, die Variabelen \(x_\iota'\) (auf unendlich viele Arten) als ebensolche Functionen von den Grössen \(x_{\iota,\iota'}'\) darstellen. Multiplicirt man aber (39) mit \(\alpha\) unter Berücksichtigung von (37) und (24), so ergiebt sich
\[X\gamma_r=\alpha\sum x_{r,\iota}'\beta_\iota,\tag{40}\]
und hieraus geht mit Rücksicht auf (28) hervor, dass \(x_{m,s}'\) der Coefficient ist, mit welchem das Element (32) in der Determinante (29) multiplicirt wird. Die sämmtlichen Grössen \(x_{\iota,\iota'}'\) und folglich auch die Grössen \(x_\iota'\), welche letzteren offenbar von der Wahl der Basis des Ideals \(\mathfrak{a}'\) abhängen, sind daher ganze homogene Functionen \((n-1)^{\text{ten}}\) Grades von den Variabelen \(x_\iota\) mit ganzen rationalen Coefficienten, und hiermit ist unsere obige Behauptung bewiesen.~---

Auf diese kurze Darstellung der wichtigsten Eigenschaften der Formen \(X\) müssen wir uns hier beschränken; allein wir dürfen nicht unterlassen, darauf aufmerksam zu machen, dass diese Formen \(X\), deren Discriminante \(=D\) ist, nur einen unendlich kleinen Theil aller zerlegbaren Formen bilden, welche dem Körper \(\Omega\) entsprechen, und wir wollen hierüber wenigstens noch Folgendes bemerken. Bedeutet \(\mathfrak{a}\) in (7) einen beliebigen \emph{Modul}, dessen Basis zugleich eine Basis des Körpers \(\Omega\) ist, und verfährt \NFolio{V94}{590}man mit \(\mathfrak{a}\) genau ebenso, wie oben in den Gleichungen (11) bis (16) mit dem Ideal \(\mathfrak{a}\), indem man nur an Stelle von \(\mathfrak{o}\) die \emph{Ordnung} \(\mathfrak{n}\) des Moduls \(\mathfrak{a}\) eintreten lässt, so gelangt man zu einer entsprechenden zerlegbaren Form \(X=\pm(\mathfrak{a},\mathfrak{n}\alpha)\), deren Discriminante \(=D(\mathfrak{o},\mathfrak{n})^2=\Delta(\mathfrak{n})\) ist. Wir nennen die Zahl \((\mathfrak{o},\mathfrak{n})\) den \emph{Index} und den Quotient \(\mathfrak{n}:\mathfrak{o}\) den \emph{Führer der Ordnung} \(\mathfrak{n}\); der letztere ist immer ein \emph{Ideal} und zwar der grösste gemeinsame Theiler aller durch \(\mathfrak{n}\) theilbaren Ideale, und der Index ist immer theilbar durch den Führer\Fn{Vergl. meine auf S. 570 und 580 citirten Schriften, wo das Wort Index in einer specielleren Bedeutung gebraucht ist.}.

\Head{\SecMark{V94-s183}{§ 183}§. 183.}
Von der grössten Wichtigkeit für die Theorie der in einem endlichen Körper \(\Omega\) enthaltenen ganzen Zahlen ist die Frage nach dem Inbegriff aller unter ihnen befindlichen \emph{Einheiten} (\Go{de-V94-s174}{§§. 174}, 176). Im Körper \(R\) der rationalen Zahlen giebt es nur die beiden Einheiten \(\pm1\), und dasselbe gilt für alle quadratischen Körper von \emph{negativer} Grundzahl \(D\), mit Ausnahme der beiden Fälle \(D=-3\) und \(D=-4\), in welchen sechs resp. vier Einheiten vorhanden sind. Bei allen anderen Körpern ist aber die Anzahl der Einheiten stets unendlich gross, und es ist äusserst schwierig gewesen, den Zusammenhang zwischen allen diesen Einheiten genau zu ergründen und in der einfachsten Form darzustellen; für den Fall der quadratischen Körper von \emph{positiver} Grundzahl \(D\) fällt diese Frage im Wesentlichen zusammen mit der Auflösung der Pell'schen Gleichung \(t^2-Du^2=4\), und wir haben schon früher bemerkt, dass die Existenz solcher Lösungen \(t\), \(u\), in welchen \(u\) nicht verschwindet, zuerst von \Name{Lagrange} bewiesen ist. Die Principien, welche diesem Beweise zu Grunde liegen, sind endlich von \Name{Dirichlet} zur höchsten Allgemeinheit erhoben, und ihm gebührt der Ruhm, zuerst eine strenge und vollständige, alle endlichen Körper umfassende Theorie der Einheiten aufgebaut zu haben (vergl. §§. 83, 141). Wir kleiden dieselbe in unsere Ausdrucksweise ein und heben die Hauptmomente im Folgenden so kurz wie möglich hervor.

1. Wir bezeichnen, wie bisher, mit \(\Omega\) einen Körper \(n^{\text{ten}}\) Grades und mit
\NFolio{V94}{591}\[\mathfrak{o}=[\omega_1,\omega_2\ldots\omega_n]\tag{1}\]
den Inbegriff aller in \(\Omega\) enthaltenen ganzen Zahlen
\[\omega=h_1\omega_1+h_2\omega_2+\cdots+h_n\omega_n=\sum h_\iota\omega_\iota,\tag{2}\]
wo die \(n\) Coordinaten \(h_\iota\) alle ganzen rationalen Zahlen durchlaufen. Durch die \(n\) Permutationen des Körpers, die wir wieder mit \(\pi_1\), \(\pi_2\ldots\pi_n\) bezeichnen, geht eine solche Zahl \(\omega\) in die \(n\) conjugirten Zahlen
\[\omega^{(r)}=\sum h_\iota\omega_\iota^{(r)}\tag{3}\]
über, welche homogene lineare Functionen der variabelen Coordinaten \(h_\iota\) sind. Die Coefficienten derselben sind die \(n^2\) Constanten \(\omega_s^{(r)}\), welche durch die Wahl der Basis von \(\mathfrak{o}\) ein- für allemal bestimmt sind. Wir bilden nun, indem wir unter \(M(z)\) stets den analytischen Modul (oder absoluten Betrag) der complexen Zahl \(z\) verstehen, für jede Permutation \(\pi_r\) die Summe
\[M(\omega_1^{(r)})+M(\omega_2^{(r)})+\cdots+M(\omega_n^{(r)})\]
und bezeichnen mit \(c\) die \emph{grösste} von diesen \(n\) Summen; dann leuchtet ein, dass, wenn \(k\) eine positive Grösse und \(\omega\) eine Zahl ist, deren Coordinaten absolut genommen den Werth \(k\) nicht überschreiten, immer
\[M(\omega^{(r)})\leqq ck\tag{4}\]
sein wird.

2. Die aus den \(n^2\) Coefficienten \(\omega_s^{(r)}\) gebildete Determinante
\[\sum\pm\omega_1'\omega_2''\ldots\omega_n^{(n)}=\sqrt{D}\tag{5}\]
ist von Null verschieden (\Go{de-V94-s175}{§. 175}), und wenn man mit \(\varkappa_1\), \(\varkappa_2\ldots\varkappa_n\) die zu \(\omega_1\), \(\omega_2\ldots\omega_n\) complementären Zahlen bezeichnet (\Go{de-V94-s167}{§. 167}), so erhält man durch Umkehrung der Gleichungen (3) die \(n\) Coordinaten
\[h_s=S(\omega\varkappa_s)=\varkappa_s'\omega'+\cdots+\varkappa_s^{(n)}\omega^{(n)}\tag{6}\]
als homogene lineare Functionen der \(n\) Conjugirten \(\omega^{(r)}\); da die Coefficienten \(\varkappa_s^{(r)}\) ebenfalls durch die Basis von \(\mathfrak{o}\) vollständig bestimmt sind, so schliesst man ebenso wie vorher, dass, wenn die \(n\) Moduln \(M(\omega^{(r)})\) eine gegebene Constante \(C\) nicht überschreiten, auch die absoluten Werthe der Coordinaten \(h_s\) eine entsprechende Constante nicht überschreiten können, und da sie \emph{ganze} rationale Zahlen sind, so folgt hieraus offenbar der Satz:

I. \emph{Ist \(C\) eine positive Constante, so giebt es in \(\mathfrak{o}\) nur eine endliche Anzahl von solchen Zahlen \(\omega\), deren Conjugirte sämmtlich der Bedingung \(M(\omega^{(r)})<C\) genügen.}

\NFolio{V94}{592}3. Bedeutet \(\theta\) eine Zahl \(n^{\text{ten}}\) Grades in \(\Omega\), so ist \(\Omega\) der Inbegriff \(R(\theta)\) aller durch \(\theta\) rational darstellbaren Zahlen (\Go{de-V94-s165}{§. 165}, VI), und die \(n\) verschiedenen conjugirten Zahlen \(\theta^{(r)}\) sind die Wurzeln einer irreducibelen Gleichung mit rationalen Coefficienten. Durch die Permutation \(\pi_r\) geht der Körper \(\Omega\) in den Körper \(\Omega^{(r)}=R(\theta^{(r)})\) über, und wir nennen \(\pi_r\) eine \emph{reelle} Permutation, wenn \(\theta^{(r)}\) reell ist, also \(\Omega^{(r)}\) aus lauter reellen Zahlen besteht; zugleich ist \(\omega^{(r)}\) in (3) eine reelle, d. h. eine mit lauter reellen Coefficienten \(\omega_s^{(r)}\) behaftete, lineare Function der Coordinaten \(h_\iota\). Ist aber z. B. \(\theta'\) imaginär \(=p+qi\), so nennen wir \(\pi_1\) eine \emph{imaginäre} Permutation, weil \(\Omega'\) ausser reellen auch imaginäre Zahlen enthält; die \(n\) Constanten \(\omega_\iota'\) können nicht alle reell sein, und es wird folglich die Function \(\omega'\) die Form \(u+vi\) annehmen, wo \(u\), \(v\) reelle lineare Functionen der Coordinaten \(h_\iota\) bedeuten. In diesem Falle giebt es bekanntlich\Fn{Dies beruht darauf, dass die Gleichung \(i^2+1=0\) in Bezug auf jeden reellen Körper irreducibel ist.} unter den conjugirten Zahlen \(\theta^{(r)}\) immer eine zweite \(\theta''=p-qi\), und durch die entsprechende Permutation \(\pi_2\) geht \(\omega\) in \(\omega''=u-vi\) über; wir wollen zwei solche Permutationen \(\pi_1\), \(\pi_2\) (sowie die Körper \(\Omega'\), \(\Omega''\) und die Functionen \(\omega'\), \(\omega''\)) immer ein imaginäres \emph{Paar}, und \(u\), \(v\) das zugehörige reelle Functionen-Paar nennen. Bezeichnen wir die Anzahl dieser Paare mit \((n-\nu)\), so ist \(2(n-\nu)\) die Anzahl der imaginären, und \((2\nu-n)\) diejenige der reellen Permutationen, und \(\nu\) ist die Gesammtanzahl aller imaginären Paare und aller reellen Permutationen. Diese Zahl \(\nu\), welche von der grössten Bedeutung für die Theorie der Einheiten ist, wird offenbar nur dann \(=1\), wenn \(\Omega\) der Körper \(R\) der rationalen Zahlen oder ein quadratischer Körper von negativer Grundzahl ist; da es aber in diesen Fällen, wie oben bemerkt, nur zwei (oder vier oder sechs) Einheiten giebt, so bieten sie kein weiteres Interesse dar, und wir setzen daher im Folgenden voraus, es sei \(\nu\geqq2\). Verbindet man je zwei, einem imaginären Paar entsprechende Zeilen der Determinante (5) durch Addition und Subtraction, so ergiebt sich, dass immer
\[D=(-1)^{n-\nu}(D)\tag{7}\]
ist, wo \((D)\) den absoluten Werth der Grundzahl bedeutet.

4. Wir vertheilen nun die \(n\) Permutationen \(\pi_r\) nach Belieben in zwei Classen, doch so, dass jede dieser Classen wenigstens \NFolio{V94}{593}eine Permutation enthält, und dass die beiden Permutationen eines imaginären Paares in dieselbe Classe fallen\Fn{Diese Bedingungen würden nur in dem ausgeschlossenen Falle \(\nu=1\) sich \emph{nicht} vereinigen lassen.}; dann gilt, wenn \(c\) die obige Bedeutung behält, und allgemein mit \(\alpha\) die zur ersten, mit \(\beta\) die zur zweiten Classe gehörenden Functionen \(\omega^{(r)}\) bezeichnet werden, der folgende Satz:

II. \emph{Ist \(a\) ein beliebig kleiner, \(b\) ein beliebig grosser positiver gegebener Werth, so kann man in \(\mathfrak{o}\) eine Zahl \(\omega\) so wählen, dass alle \(M(\alpha)<a\), alle \(M(\beta)>b\) ausfallen, und dass absolut \(N(\omega)<(3c)^n\) wird.}

Um dies zu beweisen, betrachten wir zunächst nur die Functionen \(\alpha\) der ersten Classe, deren Anzahl wir mit \(\mu\) bezeichnen wollen; indem wir jedes unter ihnen befindliche imaginäre Paar durch das zugehörige reelle Paar ersetzen, jede reelle Function \(\alpha\) aber beibehalten, gelangen wir offenbar zu \(\mu\) reellen homogenen linearen Functionen \(w\), die wir in bestimmter Ordnung mit \(w_1\), \(w_2\ldots w_\mu\) bezeichnen wollen. Ist nun \(k\) eine bestimmte natürliche Zahl, und legt man den Coordinaten \(h_\iota\) alle Werthe aus der Reihe der \((k+1)\) Zahlen \(0\), \(1\), \(2\ldots k\) bei, so erhält man \((k+1)^n\) verschiedene Zahlen \(\omega\) in \(\mathfrak{o}\), für welche alle \(M(\alpha)\leqq ck\) ausfallen, und folglich liegen alle zugehörigen Werthe der \(\mu\) Functionen \(w\) zwischen \(-ck\) und \(+ck\). Das durch diese beiden Zahlen \(\pm ck\) begrenzte reelle Zahlengebiet wollen wir auf folgende Weise in kleinere Intervalle eintheilen. Da \(n>\mu>0\), und \(k>0\) ist, so ergiebt sich leicht\Fn{Ist die Constante \(s>1\), so hat die Function \(\varphi(x)=(x+1)^s-x^s-1\), welche zugleich mit \(x\) verschwindet, eine Derivirte \(\varphi'(x)\), die für \(x\geqq0\) stets positiv ist, und folglich ist \(\varphi(x)>0\) für \(x>0\).}, dass die Differenz
\[(k+1)^{\frac{n}{\mu}}-k^{\frac{n}{\mu}}>1\]
ist, und dass folglich zwischen Minuend und Subtrahend mindestens eine natürliche Zahl \(m\) liegt, welche mithin den Bedingungen
\[(k+1)^n>m^\mu>k^n\tag{8}\]
genügt; setzt man nun zur Abkürzung
\[d=\frac{2ck}{m}<2ck^{1-\frac{n}{\mu}},\tag{9}\]
so zerfällt das obige Zahlgebiet durch Einschaltung der \((m-1)\) Zahlen
\NFolio{V94}{594}\[-ck+d,\quad-ck+2d\ldots\quad-ck+(m-1)d\]
in \(m\) Intervalle von gleicher Breite \(d\), wobei man diese \((m-1)\) Zahlen selbst nach Belieben dem einen oder anderen der beiden benachbarten Intervalle zurechnen kann. Schreiben wir ferner einem reellen Werthe \(w\) die bestimmte \emph{Intervallzahl} \(s\) zu, wenn \(w\) dem von den beiden Zahlen \(-ck+(s-1)d\) und \(-ck+sd\) begrenzten Intervalle angehört, so besitzen die zu einer bestimmten Zahl \(\omega\) gehörenden \(\mu\) Werthe \(w_1(\omega)\), \(w_2(\omega)\ldots w_\mu(\omega)\) ihre entsprechenden Intervallzahlen \(s_1\), \(s_2\ldots s_\mu\), und wir dürfen dies kurz so ausdrücken, dass der Zahl \(\omega\) diese bestimmte \emph{Folge} \(s_1\), \(s_2\ldots s_\mu\) entspricht. Da jede Intervallzahl \(s\) eine der \(m\) Zahlen \(1\), \(2\ldots m\) ist, so ist \(m^\mu\) die Anzahl aller überhaupt denkbaren Folgen, und da dieselbe zufolge (8) \emph{kleiner} ist als die Anzahl \((k+1)^n\) aller von einander verschiedenen Zahlen \(\omega\), welche auf die obige Weise gebildet werden können, so muss es unter den letzteren mindestens zwei verschiedene \(\varkappa\), \(\lambda\) geben, denen \emph{eine und dieselbe} Folge von Intervallzahlen \(s_1\), \(s_2\ldots s_\mu\) entspricht; es werden daher, wenn man die von Null verschiedene, in \(\mathfrak{o}\) enthaltene Zahl \(\varkappa-\lambda=\omega\) setzt, die absoluten Werthe der \(\mu\) Differenzen
\[w_1(\varkappa)-w_1(\lambda)=w_1(\omega)\ldots w_\mu(\varkappa)-w_\mu(\lambda)=w_\mu(\omega)\]
sämmtlich \(\leqq d\) sein, weil jedesmal der Minuend und Subtrahend in dasselbe Intervall fallen. Hieraus folgt für die Werthe der zur ersten Classe gehörigen, mit dieser Zahl \(\omega\) conjugirten Zahlen \(\alpha\), welche entweder mit einer Grösse \(w(\omega)\) übereinstimmen oder von der Form \(w_1(\omega)\pm iw_2(\omega)\) sind, dass \(M(\alpha)\leqq d\sqrt{2}\), also zufolge (9) auch
\[M(\alpha)<3ck^{1-\frac{n}{\mu}}\tag{10}\]
ist. Bedeuten nun \(A\), \(B\) resp. die absoluten Werthe der beiden Producte aus den \(\mu\) Conjugirten \(\alpha\) und aus den \((n-\mu)\) Conjugirten \(\beta\), welche zu der zweiten Classe gehören, so ist \(\pm N(\omega)=AB\), und \(A<(3c)^\mu k^{\mu-n}\); da ferner die Coordinaten der Differenz \(\omega=\varkappa-\lambda\) absolut genommen den Werth \(k\) nicht überschreiten, also \(M(\beta)\leqq ck\), \(B\leqq(ck)^{n-\mu}\) ist, so folgt
\[\pm N(\omega)<(3c)^n.\tag{11}\]
Da endlich \(N(\omega)\) eine von Null verschiedene ganze rationale Zahl ist, so wird \(AB\geqq1\), also \(B>(3c)^{-\mu}k^{n-\mu}\); greift man \NFolio{V94}{595}nun aus der zweiten Classe eine beliebige Zahl \(\beta\) heraus und setzt \(B=B_1M(\beta)\), so ist \(B_1\leqq(ck)^{n-\mu-1}\), mithin
\[M(\beta)>(3c)^{1-n}k.\tag{12}\]
Offenbar kann nun, wie klein auch \(a\), und wie gross auch \(b\) gegeben sein mag, die Zahl \(k\) zufolge (10) und (12) stets so gross gewählt werden, dass alle \(M(\alpha)<a\), alle \(M(\beta)>b\) ausfallen, während zufolge (11) immer \(N(\omega)\) absolut \(<(3c)^n\) wird, w. z. b. w.

5. Aus dem soeben bewiesenen Satze II ergiebt sich, indem man dieselbe Eintheilung der Permutationen \(\pi_r\) in zwei Classen beibehält, dass man eine nie abreissende Kette von auf einander folgenden, von Null verschiedenen ganzen Zahlen
\[\omega=\eta_1,\eta_2,\eta_3\ldots\eta_s,\eta_{s+1}\ldots\tag{13}\]
bilden kann, deren Normen absolut \(<(3c)^n\) sind, und welche ausserdem noch die zweite Eigenschaft besitzen, dass, wenn mit \(a_s\) der kleinste, mit \(b_s\) der grösste der \(n\) Moduln
\[M(\eta_s'),M(\eta_s'')\ldots M(\eta_s^{(n)})\tag{14}\]
bezeichnet wird, die zunächst folgenden Moduln
\[M(\eta_{s+1}'),M(\eta_{s+1}'')\ldots M(\eta_{s+1}^{(n)})\]
stets \(<a_s\) oder \(>b_s\) ausfallen, je nachdem sie zu der ersten oder zweiten Classe gehören; da hieraus \(a_{s+1}<a_s\) und \(b_{s+1}>b_s\) folgt, so leuchtet ein, dass bei einer so gebildeten Kette (13) die einem beliebigen Gliede \(\eta_s\) entsprechenden Moduln (14), je nachdem sie zu der ersten oder zweiten Classe gehören, kleiner resp. grösser sind als alle Moduln aller vorausgehenden Glieder \(\eta_1\), \(\eta_2\ldots\eta_{s-1}\). Da ferner die Normen aller dieser Zahlen \(\eta\) ganze rationale Zahlen und absolut kleiner als die endliche Constante \((3c)^n\) sind, so müssen unendlich viele solche Zahlen \(\eta\) eine und dieselbe, von Null verschiedene Norm \(m\) haben; da (nach \Go{de-V94-s176}{§. 176}, II bis IV) zugleich \(m\) durch \(\eta\) theilbar, also \(\mathfrak{o}m>\mathfrak{o}\eta>\mathfrak{o}\), und \((\mathfrak{o},\mathfrak{o}m)=\pm m^n>0\) ist, so ist (nach \Go{de-V94-s171}{§. 171}, II) die Anzahl dieser Moduln \(\mathfrak{o}\eta\) endlich, und folglich muss es in der Kette (13) auch unendlich viele solche Zahlen \(\eta\) geben, welche einen und denselben Modul \(\mathfrak{o}\eta\) erzeugen; sind \(\varkappa\), \(\lambda\) irgend zwei solche Zahlen, von denen \(\varkappa\) den früheren, \(\lambda\) den späteren Platz in der Kette (13) einnimmt, und setzt man \(\varkappa=\lambda\varepsilon\), so folgt aus \(\mathfrak{o}\varkappa=\mathfrak{o}\lambda\) auch \(\mathfrak{o}\varepsilon=\mathfrak{o}\); mithin ist \(\varepsilon\) eine \emph{Einheit}, und da zugleich \(\varkappa^{(r)}=\lambda^{(r)}\varepsilon^{(r)}\), also auch \(M(\varkappa^{(r)})=M(\lambda^{(r)})M(\varepsilon^{(r)})\) ist, so ergiebt \NFolio{V94}{596}sich mit Rücksicht auf die obige Bemerkung über die conjugirten Moduln der in der Kette (13) enthaltenen Zahlen der folgende Satz:

III. \emph{Es giebt in \(\mathfrak{o}\) eine Einheit von der Art, dass die Moduln der mit ihr conjugirten Zahlen in der ersten Classe \(>1\), in der zweiten Classe \(<1\) ausfallen.}

6. Von jetzt ab wollen wir, wenn unter den Permutationen \(\pi_r\) imaginäre Paare vorhanden sind, von jedem solchen Paar nur die eine beibehalten, die andere gänzlich fallen lassen; es bleiben dann \(\nu\) Permutationen
\[\pi_1,\pi_2\ldots\pi_\nu,\tag{15}\]
und je nachdem eine solche Permutation \(\pi_s\) reell oder imaginär ist, wollen wir
\[c_s=1\text{ oder }c_s=2\tag{16}\]
setzen, so dass
\[c_1+c_2+\cdots+c_\nu=n\tag{17}\]
wird. Bedeutet ferner \(\alpha\) irgend eine von Null verschiedene Zahl des Körpers \(\Omega\), so soll, wenn \(\pi_s\) eine der Permutationen (15) ist, mit \(l_s(\alpha)\) der \emph{reelle} Bestandtheil von \(c_s\log\alpha^{(s)}\) bezeichnet werden, woraus offenbar
\[l_1(\alpha)+l_2(\alpha)+\cdots+l_\nu(\alpha)=\log N((\alpha))\tag{18}\]
folgt, wo \(N((\alpha))\) den absoluten Werth von \(N(\alpha)\) bedeutet; zugleich ist allgemein
\[l_s(\alpha\beta)=l_s(\alpha)+l_s(\beta).\tag{19}\]
Für jede \emph{Einheit} \(\varepsilon\) ergiebt sich aus (18) speciell
\[l_1(\varepsilon)+l_2(\varepsilon)+\cdots+l_\nu(\varepsilon)=0,\tag{20}\]
und der obige Satz III kann offenbar so ausgesprochen werden:

IV. \emph{Vertheilt man die \(\nu\) Permutationen} (15) \emph{nach Belieben in zwei Classen, doch so, dass jede von ihnen mindestens eine Permutation enthält, so giebt es in \(\mathfrak{o}\) immer eine Einheit \(\varepsilon\) von der Art, dass \(l_s(\varepsilon)\) positiv oder negativ ausfällt, je nachdem \(\pi_s\) zu der ersten oder zweiten Classe gehört.}

Betrachtet man jetzt ein System \(S\) von \((\nu-1)\) Einheiten \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{\nu-1}\) und setzt zur Abkürzung \(l_s(\varepsilon_m)=l_{s,m}\), während \(u_1\), \(u_2\ldots u_\nu\) willkürliche Grössen bedeuten, so ist die Determinante
\NFolio{V94}{597}\[\begin{vmatrix}l_{1,1}&\ldots&l_{1,\nu-1},&u_1\\ \hdotsfor{4}\\ l_{\nu,1}&\ldots&l_{\nu,\nu-1},&u_\nu\end{vmatrix}=(u_1+\cdots+u_\nu)S',\tag{21}\]
wo
\[S'=\sum\pm l_{1,1}l_{2,2}\ldots l_{\nu-1,\nu-1};\tag{22}\]
denn wenn man zu der letzten Zeile alle vorhergehenden addirt, so verschwinden zufolge (20) alle ihre Elemente mit Ausnahme des letzten, welches gleich der Summe der Grössen \(u_s\) wird. Die Determinante \(S'\) oder auch deren absoluter Werth, welcher durch das System \(S\) vollständig bestimmt ist, soll der \emph{Regulator} dieses Systems heissen\Fn{Dieser Ausdruck findet sich in verwandter, freilich etwas anderer Bedeutung in §. 4 der Abhandlung von \emph{Eisenstein: Allgemeine Untersuchungen über die Formen dritten Grades mit drei Variabeln, welche der Kreistheilung ihre Entstehung verdanken} (Crelle's Journal, Bd. 28, 29).}. Fügt man zu \(S\) noch eine Einheit \(\varepsilon_\nu\) hinzu und setzt \(u_s=l_s(\varepsilon_\nu)\), so verschwindet zufolge (20) die aus \(\nu\) Einheiten gebildete Determinante (21). Von der grössten Wichtigkeit ist aber der folgende Satz:

V. \emph{Es giebt ein aus \((\nu-1)\) Einheiten \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{\nu-1}\) bestehendes System \(S\), dessen Regulator von Null verschieden ist.}

In der That, da \(\nu\geqq2\) ist, so folgt aus dem obigen Satze IV, wenn man \(\pi_1\) in die erste, alle anderen Permutationen aber in die zweite Classe aufnimmt, die Existenz einer Einheit \(\varepsilon_1\), für welche \(l_{1,1}\) positiv ausfällt, womit der Fall \(\nu=2\) erledigt ist. Wenn aber \(\nu>2\) ist, und \(m\) eine natürliche Zahl bedeutet, die \(<\nu\), aber \(>1\) ist, so wollen wir annehmen, man habe schon \((m-1)\) Einheiten \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{m-1}\) gefunden, die eine positive Determinante
\[D_m=\sum\pm l_{1,1}l_{2,2}\ldots l_{m-1,m-1}\]
erzeugen, und wir wollen mit Hülfe desselben Satzes IV die Existenz einer Einheit \(\varepsilon_m\) beweisen, für welche auch die Determinante
\[E_{m+1}=\sum\pm l_{1,1}l_{2,2}\ldots l_{m-1,m-1}l_{m,m}\]
positiv ausfällt. Hierzu ordnen wir die letztere nach den aus \(\varepsilon_m\) entspringenden Elementen, wodurch sie die Form
\[E_{m+1}=D_1l_{1,m}+\cdots+D_{m-1}l_{m-1,m}+D_ml_{m,m}\]
annimmt, wo \(D_m\) nach unserer Annahme positiv ist, während die übrigen aus \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{m-1}\) gebildeten Determinanten \(D_1\), \(D_2\ldots D_{m-1}\) \NFolio{V94}{598}positiv, negativ oder auch \(=0\) sein können. Bildet man nun wieder zwei Classen und nimmt von den \(m\) Permutationen \(\pi_1\), \(\pi_2\ldots\pi_m\) alle diejenigen in die erste Classe auf, denen positive Werthe \(D_1\), \(D_2\ldots D_m\) entsprechen, also jedenfalls die Permutation \(\pi_m\), während die übrigen und die Permutationen \(\pi_{m+1}\ldots\pi_\nu\), also jedenfalls \(\pi_\nu\), in die zweite Classe fallen, so giebt es nach dem obigen Satze IV eine Einheit \(\varepsilon_m\), für welche \(l_{s,m}\) positiv oder negativ ausfällt, je nachdem \(\pi_s\) zu der ersten oder zweiten Classe gehört; mithin wird die Summe \(E_{m+1}\), da sie mindestens ein positives Glied \(D_ml_{m,m}\) und kein einziges negatives Glied enthält, gewiss positiv, was zu zeigen war. Auf diese Weise kann man offenbar von \(m=2\) bis \(m=\nu-1\) fortschliessen, wodurch man zuletzt ein System \(S\) von \(\nu-1\) Einheiten erhält, dessen Regulator \(S'\) von Null verschieden ist, w. z. b. w.

7. Ein solches, aus \(\nu-1\) \emph{unabhängigen} Einheiten \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{\nu-1}\) bestehendes System \(S\), dessen Regulator \(S'\) von Null verschieden ist, nennen wir ein \emph{vollständiges} System, und wir bilden aus dieser \emph{Basis} \(S\), indem wir die Exponenten \(m_1\), \(m_2\ldots m_{\nu-1}\) alle ganzen rationalen Zahlen von \(-\infty\) bis \(+\infty\) durchlaufen lassen, eine zugehörige \emph{Gruppe} \((S)\) von unendlich vielen Einheiten
\[\sigma=\varepsilon_1^{m_1}\varepsilon_2^{m_2}\ldots\varepsilon_{\nu-1}^{m_{\nu-1}},\tag{23}\]
welche sich durch Multiplication und Division reproduciren\Fn{Die jetzt folgenden Betrachtungen bieten eine vollständige und auf leicht ersichtlichen Gründen beruhende Analogie mit der Theorie der endlichen Moduln dar (\Go{de-V94-s172}{§. 172}).}; dass je zwei verschiedenen Systemen von Exponenten \(m_1\), \(m_2\ldots m_{\nu-1}\) auch zwei verschiedene Einheiten \(\sigma\) entsprechen, dass also nur dann \(\sigma=1\) wird, wenn alle diese Exponenten verschwinden, wird sich aus dem Folgenden beiläufig ergeben.

Ist \(\alpha\) irgend eine von Null verschiedene Zahl des Körpers \(\Omega\), so bezeichnen wir mit \(\alpha(S)\) den Complex aller Producte \(\alpha\sigma\), welche den sämmtlichen Einheiten \(\sigma\) der Gruppe \((S)\) entsprechen, und es leuchtet ein, dass zwei solche Complexe \(\alpha(S)\), \(\beta(S)\) entweder keine einzige gemeinsame Zahl besitzen oder vollständig identisch sind; jede in \(\alpha(S)\) enthaltene Zahl kann an Stelle von \(\alpha\) treten und als Repräsentant dieses Complexes angesehen werden. Um nun von allen diesen Zahlen \(\alpha\sigma\) eine einzige durch besondere Bedingungen herauszuheben, verfahren wir auf folgende \NFolio{V94}{599}Weise (vergl. §. 87). Da die Determinante (21), wenn man die Grössen \(u_s\) durch die in (16), (17) eingeführten Zahlen \(c_s\) ersetzt, den von Null verschiedenen Werth \(nS'\) annimmt, so entspricht jeder von Null verschiedenen Zahl \(\alpha\) des Körpers \(\Omega\) ein \emph{vollständig bestimmtes} System von \(\nu\) reellen Grössen \(e_1(\alpha)\), \(e_2(\alpha)\ldots e_{\nu-1}(\alpha)\) und \(f(\alpha)\), welche den \(\nu\) linearen Gleichungen
\[\begin{gathered}l_{1,1}e_1(\alpha)+\cdots+l_{1,\nu-1}e_{\nu-1}(\alpha)+c_1f(\alpha)=l_1(\alpha)\\ \hdotsfor{1}\\ l_{\nu,1}e_1(\alpha)+\cdots+l_{\nu,\nu-1}e_{\nu-1}(\alpha)+c_\nu f(\alpha)=l_\nu(\alpha)\end{gathered}\tag{24}\]
genügen und zufolge (19) die Eigenschaften
\[e_s(\alpha\beta)=e_s(\alpha)+e_s(\beta),\quad f(\alpha\beta)=f(\alpha)+f(\beta)\tag{25}\]
besitzen. Die \((\nu-1)\) Grössen \(e_s(\alpha)\) wollen wir die \emph{Exponenten} der Zahl \(\alpha\) in Bezug auf die Basis \(S\) nennen, und \(\alpha\) soll eine in Bezug auf \(S\) \emph{reducirte} Zahl heissen, wenn ihre Exponenten sämmtlich \(<1\) und nicht negativ sind. Die Bedeutung der Grösse \(f(\alpha)\) ergiebt sich unmittelbar durch Addition der Gleichungen (24), woraus mit Rücksicht auf (17), (18), (20)
\[nf(\alpha)=\log N((\alpha))\tag{26}\]
folgt; ist \(\varepsilon\) irgend eine Einheit, so ist \(f(\varepsilon)=0\). Da ferner zufolge (19) und (23)
\[l_s(\sigma)=l_{s,1}m_1+l_{s,2}m_2+\cdots+l_{s,\nu-1}m_{\nu-1}\]
und ausserdem \(f(\sigma)=0\) ist, so lehrt die Vergleichung mit (24), dass die in (23) dargestellte Einheit \(\sigma\) der Gruppe \((S)\) die ganzen rationalen Exponenten
\[e_s(\sigma)=m_s\tag{27}\]
besitzt; hieraus folgt zugleich, dass \(\sigma\) wirklich nur auf eine einzige Weise in der Form (23) darstellbar ist, und dass die einzige in \((S)\) enthaltene reducirte Einheit \(=1\) ist, weil ihre Exponenten \(m_s\) sämmtlich verschwinden müssen. Betrachtet man nun irgend eine in dem Complex \(\alpha(S)\) enthaltene Zahl \(\alpha\sigma\), so sind zufolge (25) und (27) ihre Exponenten \(e_s(\alpha\sigma)=e_s(\alpha)+m_s\), und da die ganzen rationalen Zahlen \(m_s\) immer und nur auf eine einzige Weise so gewählt werden können, dass die Exponenten \(e_s(\alpha\sigma)<1\) und nicht negativ werden, so ergiebt sich der Satz:

VI. \emph{In jedem Complex \(\alpha(S)\) giebt es eine und auch nur eine einzige reducirte Zahl.}

Die wichtigste Grundlage für alles Folgende ergiebt sich aber aus den Gleichungen (24), wenn man alle diejenigen reducirten \NFolio{V94}{600}Zahlen \(\alpha\) betrachtet, deren absolute Norm einen gegebenen positiven Werth \(t\) nicht überschreitet; da nämlich die \(\nu-1\) Exponenten \(e_s(\alpha)\) zwischen \(0\) und \(1\) liegen, und zufolge (26) im algebraischen Sinne \(nf(\alpha)\leqq\log t\) ist, so sind die \(\nu\) Grössen \(l_s(\alpha)\) algebraisch kleiner als eine endliche, nur von \(t\) und der Basis \(S\) abhängige Grösse, und folglich sind auch die Moduln aller mit einer solchen Zahl \(\alpha\) conjugirten Zahlen kleiner als eine endliche positive Grösse \(C\), welche ebenfalls nur von \(t\) und \(S\) abhängt. Fügt man jetzt noch die Bedingung hinzu, dass \(\alpha\) eine \emph{ganze} Zahl sein soll, so ergiebt sich hieraus mit Rücksicht auf I. der Satz:

VII. \emph{Ist \(t\) eine gegebene positive Grösse, so giebt es nur eine endliche Anzahl solcher ganzen Zahlen, welche in Bezug auf \(S\) reducirt, und deren absolute Normen \(\leqq t\) sind.}

Mithin ist auch die \emph{Anzahl aller reducirten Einheiten \(\varrho\) endlich}, und das System \emph{aller} Einheiten \(\varepsilon\) des Körpers besteht (zufolge VI) aus ebenso vielen verschiedenen Complexen von der Form \(\varrho(S)\). Hieraus folgt leicht der Satz:

VIII. \emph{Bedeutet \(r\) die Anzahl aller in Bezug auf \(S\) reducirten Einheiten \(\varrho\), und \(\varepsilon\) irgend eine Einheit, so ist \(\varepsilon^r\) in der Gruppe \((S)\) enthalten.}

Denn wenn \(\varrho_1\), \(\varrho_2\ldots\varrho_r\) die \(r\) reducirten Einheiten sind, so kann man die Einheiten
\[\varepsilon\varrho_1=\eta_1\sigma_1,\quad\varepsilon\varrho_2=\eta_2\sigma_2\ldots\varepsilon\varrho_r=\eta_r\sigma_r\tag{28}\]
setzen, wo \(\sigma_1\), \(\sigma_2\ldots\sigma_r\) der Gruppe \((S)\) angehören, während \(\eta_1\), \(\eta_2\ldots\eta_r\) reducirte Einheiten sind; wäre nun z. B. \(\eta_1=\eta_2\), also auch \(\varrho_1\sigma_2=\varrho_2\sigma_1\), so gehörten die beiden verschiedenen Einheiten \(\varrho_1\), \(\varrho_2\) einem und demselben Complex \(\varrho_1(S)=\varrho_2(S)\) an, was (nach VI) unmöglich ist; mithin sind die \(r\) reducirten Einheiten \(\eta\) sämmtlich von einander verschieden, und sie fallen daher in ihrer Gesammtheit, wenn auch in anderer Ordnung, mit den \(r\) Einheiten \(\varrho\) zusammen; multiplicirt man nun die obigen \(r\) Gleichungen (28) und dividirt durch das Product der reducirten Einheiten \(\varrho\) oder \(\eta\), so ergiebt sich \(\varepsilon^r=\sigma_1\sigma_2\ldots\sigma_r\), w. z. b. w.

8. Die Exponenten von \(\varepsilon^r\) sind daher zufolge (27) immer ganze rationale Zahlen, und da zufolge (25) diese Exponenten \(e_s(\varepsilon^r)=re_s(\varepsilon)\) sind, so ergiebt sich, dass die Exponenten \(e_s(\varepsilon)\) einer jeden Einheit \(\varepsilon\) \emph{rationale} Zahlen mit dem gemeinsamen \NFolio{V94}{601}Nenner \(r\) sind. Ist nun \(K\) irgend ein System von \(\nu-1\) Einheiten \(\varkappa\), und setzt man dieselben in (24) für \(\alpha\) ein, so ergiebt sich, weil \(f(\varkappa)=0\) ist, aus der Definition (22) der Regulator
\[K'=kS',\tag{29}\]
wo \(k\) die aus den Exponenten der Einheiten \(\varkappa\) gebildete Determinante, also eine rationale Zahl mit dem Nenner \(r^{\nu-1}\) bedeutet; mithin ist \(K\) dann und nur dann ein vollständiges System, wenn \(k\), also auch die \emph{ganze} Zahl \(kr^{\nu-1}\) von Null verschieden ist. Hieraus folgt zugleich, dass es unter allen vollständigen Systemen auch ein sogenanntes \emph{Fundamentalsystem}, d. h. ein System von absolut \emph{kleinstem} Regulator geben muss, und wir wollen jetzt annehmen, unser obiges System \(S\) sei selbst ein solches Fundamentalsystem. Dann folgt zunächst, dass die Exponenten einer jeden reducirten Einheit \(\varrho\) sämmtlich verschwinden; denn ersetzt man eine der in \(S\) enthaltenen Einheiten, z. B. \(\varepsilon_s\) durch \(\varrho\), während man die übrigen beibehält, so entsteht aus \(S\) ein System \(K\), welches zufolge (29) den Regulator \(K'=e_s(\varrho)S'\) besitzt; wäre nun der Exponent \(e_s(\varrho)\) von Null verschieden und folglich ein positiver echter Bruch, so wäre \(K\) ein vollständiges System, und sein Regulator \(K'\) absolut kleiner als \(S'\), was unmöglich ist; mithin ist \(e_s(\varrho)=0\). Aus dieser Eigenschaft, welche, wie man leicht zeigen könnte, für jedes Fundamentalsystem \(S\) auch charakteristisch ist, folgt zunächst, dass die Exponenten einer jeden Einheit \(\varepsilon\), weil sie in einem Complexe \(\varrho(S)\) enthalten ist, sämmtlich \emph{ganze} rationale Zahlen sind. Ferner folgt hieraus, dass jedes Product aus zwei reducirten Einheiten \(\varrho\), weil seine Exponenten zufolge (25) sämmtlich verschwinden, ebenfalls eine reducirte Einheit ist; behält daher \(r\) die obige Bedeutung, so ist \(\varrho^r\) eine reducirte Einheit, welche (nach VIII) der Gruppe \((S)\) angehört, und hieraus folgt nach einer früheren Bemerkung
\[\varrho^r=1.\tag{30}\]
Da umgekehrt jede in \(\mathfrak{o}\) enthaltene Einheitswurzel \(\varepsilon=\sqrt[m]{1}\) immer eine reducirte Einheit ist, weil die Grössen \(l_s(\varepsilon)\) und \(e_s(\varepsilon)\) sämmtlich verschwinden, so fallen die \(r\) reducirten Einheiten \(\varrho\) mit allen in \(\mathfrak{o}\) enthaltenen Einheitswurzeln zusammen; unter diesen befinden sich immer die beiden Zahlen \(\pm1\), und hieraus folgt offenbar, dass \(r\) stets eine \emph{gerade} Zahl ist, die aber, wie man leicht erkennt, nur dann \(>2\) sein kann, wenn \(n=2\nu\) ist. Da endlich das System aller Einheiten \(\varepsilon\) aus den \(r\) Complexen \NFolio{V94}{602}\(\varrho(S)\) besteht, so haben wir hiermit den folgenden grossen Satz von \Name{Dirichlet}\Fn{Monatsbericht der Berliner Akademie vom 30. März 1846, oder Dirichlet's Werke, Bd. 1, S. 642.} bewiesen:

IX. \emph{Bezeichnet \(\nu\) die Gesammtanzahl der reellen, sowie der Paare von imaginären Permutationen des Körpers \(\Omega\), so giebt es in \(\mathfrak{o}\) immer \(\nu-1\) Fundamentaleinheiten von solcher Beschaffenheit, dass, wenn man dieselben beliebig oft in einander multiplicirt und dividirt und dem so gebildeten allgemeinen Product die sämmtlichen in \(\mathfrak{o}\) enthaltenen Einheitswurzeln \(\varrho\), deren Anzahl \(r\) stets endlich ist, einzeln als Factor zugesellt, alle Einheiten in \(\mathfrak{o}\) und zwar jede nur einmal dargestellt werden.}

Wir fügen diesem Resultate noch einige Bemerkungen hinzu. Es leuchtet ein, dass allen Fundamentalsystemen \(S\) nicht bloss derselbe absolute Minimal-Regulator \(S'\), sondern auch dieselbe Anzahl \(r\) der reducirten Einheiten entspricht; bei den meisten Untersuchungen tritt der aus beiden gebildete Quotient
\[E=\frac{S'}{r}\tag{31}\]
auf\Fn{Im Falle \(\nu=1\) ist \(S'=1\), und \(r\) gleich der Anzahl aller Einheiten in \(\mathfrak{o}\) zu setzen.}, und diese Grösse besitzt für den Körper \(\Omega\) eine Bedeutung von ähnlicher Wichtigkeit wie seine Grundzahl \(D\). Durch Betrachtungen, welche den in der Theorie der endlichen Moduln angewendeten analog sind (\Go{de-V94-s172}{§. 172}), kann man leicht beweisen, dass dieser Quotient auch denselben Werth \(E\) besitzt, wenn \(S\) ein \emph{beliebiges} vollständiges System, und \(r\) die Anzahl der in Bezug auf \(S\) reducirten Einheiten bedeutet; dasselbe wird sich aber auch beiläufig aus der im folgenden Paragraphen enthaltenen Untersuchung ergeben.

Ganz ähnliche Resultate erhält man, wenn man nicht alle Einheiten betrachtet, sondern nur diejenigen, deren Norm \emph{positiv}\Fn{Vergl. die \emph{dritte} Auflage S. 561; bei dem dortigen Ausspruche des Schlusssatzes (S. 567) hätte aber ausdrücklich bemerkt werden sollen, dass im Falle eines ungeraden \(n\) von den beiden einzigen reducirten Einheiten \(+1\) und \(-1\) nur die erstere beizubehalten ist.} ist, oder gar nur diejenigen, welche durch alle reellen Permutationen in \emph{positive} Werthe übergehen; man kann dieselbe Untersuchung entweder von vornherein mit Rücksicht auf solche \NFolio{V94}{603}Nebenbedingungen führen, oder man kann auch nachträglich die etwaigen Modificationen des obigen Resultates leicht ableiten, wenn man bedenkt, dass jedes Quadrat einer Einheit diesen Bedingungen genügt.

Die obige Untersuchung ist ferner so dargestellt, dass sie auch dann gültig bleibt, wenn das Gebiet \(\mathfrak{o}\) \emph{aller} in \(\Omega\) enthaltenen ganzen Zahlen überall durch irgend eine endliche \emph{Ordnung} \(\mathfrak{n}\) ersetzt wird, deren Basis zugleich eine Basis von \(\Omega\) ist\Fn{Vergl. die \emph{zweite} Auflage (\Go{de-V71-s166}{§. 166}) und meine auf S. 580 citirte Festschrift: \emph{Ueber die Anzahl der Ideal-Classen in den verschiedenen Ordnungen eines endlichen Körpers} (1877).}; aber auch für diesen Fall kann man die eintretenden Modificationen leicht nachträglich ableiten, wenn man den \emph{Führer} der Ordnung, d. h. das Ideal \(\mathfrak{k}=\mathfrak{n}:\mathfrak{o}\) betrachtet und bedenkt, dass jede Einheit durch Potenzirung mit dem Exponenten \(\varphi(\mathfrak{k})\) in eine Einheit dieser Ordnung verwandelt wird (\Go{de-V94-s180}{§. 180}, IV).

\Head{\SecMark{V94-s184}{§ 184}§. 184.}
Der eben bewiesene Satz bildet neben der Theorie der Ideale die wichtigste Grundlage für das tiefere Studium der ganzen Zahlen des Körpers \(\Omega\), und er ist unentbehrlich für die wirkliche Bestimmung der \emph{Anzahl der Idealclassen} nach Dirichlet's Principien. Die vollständige und allgemeine Lösung dieser grossen Aufgabe, von welcher die Bestimmung der Classenanzahl der binären quadratischen Formen nur den einfachsten Fall bildet, scheint nach dem heutigen Stande der Wissenschaft noch in weiter Ferne zu liegen, allein mit Hülfe des genannten Satzes gelingt es doch, einen wesentlichen Theil derselben allgemein zu erledigen und die Classenanzahl als Grenzwerth einer unendlichen Reihe darzustellen. Da die entsprechenden Sätze über die quadratischen Formen (§§. 95, 96, 98) hierdurch abermals in ein helleres Licht gesetzt werden, so wollen wir diese Untersuchung im Folgenden ausführen; hierbei kommt es vorzüglich darauf an, den folgenden Hauptsatz zu beweisen, in welchem die Bezeichnungen des vorigen Paragraphen beibehalten sind:

I. \emph{Ist \(\mathfrak{m}\) ein gegebenes Ideal, und bezeichnet man, wenn \(t\) ein beliebiger positiver Werth ist, mit \(T\) die zugehörige Anzahl aller} \NFolio{V94}{604}\emph{derjenigen verschiedenen, durch \(\mathfrak{m}\) theilbaren Hauptideale, deren Normen nicht grösser als \(t\) sind, so wird für unendlich grosse Werthe von \(t\)}
\[\lim\frac{T}{t}=\frac{2^\nu\pi^{n-\nu}E}{N(\mathfrak{m})\sqrt{(D)}}.\tag{1}\]

Wir bemerken zunächst, dass wir hier den Begriff des Hauptideals in seiner ursprünglichen Bedeutung nehmen (\Go{de-V94-s177}{§. 177}), also unter einem Hauptideal jeden Modul von der Form \(\mathfrak{o}\alpha\) verstehen, wo \(\alpha\) jede von Null verschiedene Zahl in \(\mathfrak{o}\) bedeutet, mag ihre Norm positiv oder negativ sein. Um unseren Satz zu beweisen, wählen wir nach Belieben eine bestimmte Basis des Ideals
\[\mathfrak{m}=[\mu_1,\mu_2\ldots\mu_n],\tag{2}\]
ebenso irgend ein vollständiges System \(S\) von \(\nu-1\) Einheiten
\[\varepsilon_1,\varepsilon_2\ldots\varepsilon_{\nu-1},\tag{3}\]
und behalten für dasselbe alle im vorigen Paragraphen benutzten Bezeichnungen bei. Wir erhalten nun gewiss alle durch \(\mathfrak{m}\) theilbaren Hauptideale \(\mathfrak{m}'\), deren Normen den Werth \(t\) nicht überschreiten, wenn wir \(\mathfrak{m}'=\mathfrak{o}\alpha\) und
\[\alpha=a_1\mu_1+a_2\mu_2+\cdots+a_n\mu_n\tag{4}\]
setzen, wo die \(n\) Coordinaten \(a_1\), \(a_2\ldots a_n\) alle diejenigen \emph{ganzen rationalen} Zahlen durchlaufen, welche der Bedingung
\[0<N((\alpha))\leqq t\tag{5}\]
genügen. Auf diese Weise würde aber (abgesehen von dem Falle \(\nu=1\)) jedes solche Ideal \(\mathfrak{m}'\) durch unendlich viele verschiedene Zahlen \(\alpha=\varepsilon\alpha_0\) (und nur durch diese) erzeugt werden, wo \(\alpha_0\) eine bestimmte solche Zahl ist, \(\varepsilon\) aber alle Einheiten durchläuft. Bedeutet nun \(r\) wieder die Anzahl der in Bezug auf \(S\) reducirten Einheiten \(\varrho\), so besteht das System aller dieser Zahlen \(\alpha\) aus \(r\) verschiedenen Complexen \(\varrho\alpha_0(S)\), und da es in jedem solchen Complex eine und nur eine reducirte Zahl \(\alpha\) giebt, so wird, wenn wir zu (4) und (5) noch die \(\nu-1\) Bedingungen
\[0\leqq e_s(\alpha)<1\tag{6}\]
hinzufügen, jedes Ideal \(\mathfrak{m}'\) genau \(r\)-mal erzeugt werden; mithin ist die Anzahl aller derjenigen Zahlen \(\alpha\), welche diesen Bedingungen (4), (5), (6) genügen, \(=rT\), wo \(T\) die im Satze angegebene Bedeutung hat.

Hierauf wenden wir uns zur Betrachtung des stetigen, \(n\)-fach ausgedehnten arithmetischen Raumes \(\mathfrak{R}\); unter einem Puncte \NFolio{V94}{605}desselben verstehen wir jede Folge \(x\) von \(n\) reellen Werthen \(x_1\), \(x_2\ldots x_n\), welche umgekehrt die Coordinaten des Punctes \(x\) heissen sollen\Fn{Nach der Ausdrucksweise meiner in \Go{de-V94-s161}{§. 161} citirten Schrift ist jeder Punct \(x\) eine bestimmte Abbildung des Systems \(Z_n\) der ersten \(n\) natürlichen Zahlen im Körper aller reellen Zahlen, und der Raum \(\mathfrak{R}\) ist der Inbegriff aller dieser Abbildungen \(x\).}. Aus diesem unendlichen Raume \(\mathfrak{R}\) wollen wir durch gewisse Bedingungen, welche den obigen nachgebildet sind, ein durch endliche Grenzen eingeschlossenes Gebiet \(\mathfrak{A}\) ausscheiden. Zunächst bilden wir die, allen \(n\) Permutationen entsprechenden Functionen
\[\begin{gathered}\xi'=x_1\mu_1'+x_2\mu_2'+\cdots+x_n\mu_n'\\ \hdotsfor{1}\\ \xi^{(n)}=x_1\mu_1^{(n)}+x_2\mu_2^{(n)}+\cdots+x_n\mu_n^{(n)}\end{gathered}\tag{7}\]
und unterwerfen den Punct \(x\), indem wir mit \(u\) den absoluten Werth des reellen Productes
\[\xi'\xi''\ldots\xi^{(n)}=\pm u\tag{8}\]
bezeichnen, der ersten Bedingung
\[0<u\leqq1.\tag{9}\]
Ist ferner \(\pi_s\) eine der \(\nu\) Permutationen (15) in \Go{de-V94-s183}{§. 183}, so bezeichnen wir mit \(y_s\) den \emph{reellen} Theil von \(c_s\log\xi^{(s)}\) und bestimmen aus \(y_1\), \(y_2\ldots y_\nu\) abermals \(\nu\) reelle Grössen \(z_1\), \(z_2\ldots z_{\nu-1}\) und \(v\) durch die \(\nu\) linearen Gleichungen
\[\begin{gathered}l_{1,1}z_1+\cdots+l_{1,\nu-1}z_{\nu-1}+c_1v=y_1\\ \hdotsfor{1}\\ l_{\nu,1}z_1+\cdots+l_{\nu,\nu-1}z_{\nu-1}+c_\nu v=y_\nu,\end{gathered}\tag{10}\]
aus welchen durch Addition offenbar
\[nv=y_1+y_2+\cdots+y_\nu=\log u\tag{11}\]
folgt. Hiernach verstehen wir unter dem Gebiete \(\mathfrak{A}\) den Inbegriff aller derjenigen Puncte \(x\), welche der Bedingung (9) und ausserdem den \(\nu-1\) Bedingungen
\[0\leqq z_s<1\tag{12}\]
genügen; mit Rücksicht auf (10) und (11) folgt hieraus, dass die \(\nu\) Grössen \(y_s\) algebraisch kleiner, also die Moduln der \(n\) Grössen \(\xi^{(s)}\) absolut kleiner als eine nur von \(S\) abhängige Constante sind, und aus (7) ergiebt sich weiter, dass auch die Coordinaten \(x_s\) aller in \(\mathfrak{A}\) gelegenen Puncte \(x\) absolut kleiner sind, als eine \NFolio{V94}{606}Constante, welche theils von \(S\), theils von der obigen Basis des Ideals \(\mathfrak{m}\) abhängt.

Zwischen diesem Gebiete \(\mathfrak{A}\) und den vorher betrachteten Grössen \(t\) und \(T\) besteht nun folgende Beziehung. Setzen wir zur Abkürzung die positive Grösse
\[t^{-\frac{1}{n}}=\delta,\tag{13}\]
so erzeugt jede \emph{Zahl} \(\alpha\), welche den Bedingungen (4), (5), (6) genügt, einen \emph{Punct} \(x\), dessen Coordinaten
\[x_1=\delta a_1,\quad x_2=\delta a_2\ldots x_n=\delta a_n\tag{14}\]
aus den ganzen Coordinaten \(a_1\), \(a_2\ldots a_n\) der Zahl \(\alpha\) durch Multiplication mit \(\delta\) entstehen, also dem Modul \([\delta]\) angehören\Sic{d132} da nun zufolge (7), (8), (10), (11) gleichzeitig mit (14) auch
\[\begin{gathered}\xi^{(s)}=\delta\alpha^{(s)},\quad y_s=c_s\log\delta+l_s(\alpha),\\ u=\delta^nN((\alpha)),\quad v=\log\delta+f(\alpha),\quad z_s=e_s(\alpha)\end{gathered}\tag{15}\]
wird, so folgt aus (5) und (6) auch (9) und (12), mithin liegt der Punct \(x\) im Gebiete \(\mathfrak{A}\); und umgekehrt leuchtet ein, dass jeder Punct \(x\) des Gebietes \(\mathfrak{A}\), dessen Coordinaten in \([\delta]\) enthalten sind, auf diese Weise (14) durch eine und nur eine solche Zahl \(\alpha\) erzeugt wird, welche den Bedingungen (4), (5), (6) genügt. Mithin ist die Anzahl \(rT\) dieser Zahlen \(\alpha\) zugleich die Anzahl \(T'\) dieser Puncte \(x\).

Um nun hieraus den gesuchten Grenzwerth abzuleiten, berufen wir uns auf das folgende allgemeine Princip\Fn{Für den Fall \(n=2\) fällt dasselbe mit dem in §. 120 besprochenen geometrischen Satze zusammen.}, welches seinen unmittelbaren Grund in dem Begriffe eines vielfachen Integrals findet und deshalb keines besonderen Beweises bedarf:

Setzt man das über ein reelles, in endliche Grenzen eingeschlossenes Gebiet \(\mathfrak{A}\) ausgedehnte, aus lauter positiven Elementen gebildete \(n\)-fache Integral
\[\int\partial x_1\partial x_2\ldots\partial x_n=(\mathfrak{A}),\tag{16}\]
und bezeichnet man, wenn \(\delta\) eine beliebig kleine positive Grösse ist, mit \(T'\) die zugehörige Anzahl aller derjenigen verschiedenen in \(\mathfrak{A}\) liegenden Puncte \(x\), deren Coordinaten \(x_1\), \(x_2\ldots x_n\) ganze rationale Vielfache von \(\delta\) sind, so wird für unendlich kleine Werthe von \(\delta\)
\[\lim(T'\delta^n)=(\mathfrak{A}).\tag{17}\]

\NFolio{V94}{607}Da in unserem Falle \(T'=rT\) und \(\delta^n=t^{-1}\) ist, so erhalten wir
\[\lim\left(\frac{T}{t}\right)=\frac{(\mathfrak{A})}{r},\tag{18}\]
und es kommt nur noch darauf an, den Werth des Integrals \((\mathfrak{A})\) zu ermitteln. Zu diesem Zweck führen wir an Stelle der Coordinaten \(x_1\), \(x_2\ldots x_n\) ein neues System von \(n\) unabhängigen reellen Variabelen ein, und zwar erwählen wir als solche die schon oben definirten \(\nu\) Grössen \(u\), \(z_1\), \(z_2\ldots z_{\nu-1}\) und ausserdem noch \((n-\nu)\) Grössen \(\varphi_{\nu+1}\), \(\varphi_{\nu+2}\ldots\varphi_n\), welche dadurch vollständig bestimmt sind, dass sie, mit \(i\) multiplicirt, die \emph{imaginären} Bestandtheile der Logarithmen von \(\xi^{(\nu+1)}\), \(\xi^{(\nu+2)}\ldots\xi^{(n)}\) bilden und zugleich den Bedingungen
\[0\leqq\varphi_m<2\pi\tag{19}\]
genügen, wo \(m\) jede der Zahlen \(\nu+1\), \(\nu+2\ldots n\) bedeutet.

Zu jedem Puncte \(x\) des Gebietes \(\mathfrak{A}\) gehört offenbar ein einziges, den Bedingungen (9), (12), (19) genügendes System der neuen Variabelen \(u\), \(z_s\), \(\varphi_m\). Umgekehrt leuchtet ein, dass durch ein solches Werthsystem \(u\), \(z_s\), \(\varphi_m\) die unter den \(n\) Grössen \(\xi'\), \(\xi''\ldots\xi^{(n)}\) befindlichen imaginären Paare vollständig bestimmt sind, während für die übrigen \(\xi^{(s)}\), welche den \((2\nu-n)\) reellen Permutationen \(\pi_s\) entsprechen, nur die absoluten Werthe gegeben werden. Aus diesem Grunde zerfällt unser Gebiet \(\mathfrak{A}\) offenbar in \(2^{2\nu-n}\) Stücke \(\mathfrak{B}\), deren jedes aus allen denjenigen Puncten \(x\) besteht, für welche jede der letztgenannten Grössen \(\xi^{(s)}\) ein unveränderliches Vorzeichen besitzt; betrachtet man daher ein bestimmtes solches Stück \(\mathfrak{B}\), so entspricht zufolge (7) jedem Werthsystem \(u\), \(z_s\), \(\varphi_m\) ein und nur ein bestimmter Punct \(x\) in \(\mathfrak{B}\). Das Integral \((\mathfrak{A})\) ist die Summe aller, den einzelnen Stücken \(\mathfrak{B}\) entsprechenden Integrale \((\mathfrak{B})\), und um für ein bestimmtes solches Stück \(\mathfrak{B}\) die Transformation des Integrals \((\mathfrak{B})\) auszuführen, müssen wir bekanntlich den absoluten Werth der mit
\[\frac{d(x_1\ldots x_{\nu-1},x_\nu,x_{\nu+1}\ldots x_n)}{d(z_1\ldots z_{\nu-1},u,\varphi_{\nu+1}\ldots\varphi_n)}\]
zu bezeichnenden Functional-Determinante der alten Variabelen in Bezug auf die neuen bestimmen. Dies führen wir nach bekannten Sätzen so aus, dass wir bei dem Uebergange von jenen zu diesen noch andere Systeme von Variabelen, und zwar zunächst das der \(n\) Grössen \(\xi'\), \(\xi''\ldots\xi^{(n)}\) einschalten; da zufolge (7) das \NFolio{V94}{608}Quadrat der Functional-Determinante der Grössen \(\xi\) in Bezug auf die Grössen \(x\) die Discriminante des Ideals \(\mathfrak{m}\), also \(=\Delta(\mathfrak{m})=DN(\mathfrak{m})^2\) ist, so folgt
\[\frac{d(x_1\ldots x_n)}{d(\xi'\ldots\xi^{(n)})}=\frac{1}{N(\mathfrak{m})\sqrt{D}}.\]
Hierauf führen wir die \(\nu\) Grössen \(y_s\) und die \((n-\nu)\) Grössen \(\varphi_m\) ein; ist \(\pi_s\) eine reelle Permutation, so ist \(y_s=\log(\pm\xi^{(s)})\), wo \(\pm\) das in diesem Stück \(\mathfrak{B}\) herrschende Vorzeichen von \(\xi^{(s)}\) bedeutet, mithin
\[d\xi^{(s)}=\xi^{(s)}dy_s;\]
bilden aber \(\pi_s\) und \(\pi_m\) ein imaginäres Paar, so ist
\[\log\xi^{(s)}=1/2\,y_s-\varphi_mi,\quad\log\xi^{(m)}=1/2\,y_s+\varphi_mi,\]
also
\[\frac{d(\xi^{(s)},\xi^{(m)})}{d(y_s,\varphi_m)}=i\xi^{(s)}\xi^{(m)},\]
und hieraus folgt mit Rücksicht auf (8)
\[\frac{d(\xi'\ldots\xi^{(\nu)},\xi^{(\nu+1)}\ldots\xi^{(n)})}{d(y_1\ldots y_\nu,\varphi_{\nu+1}\ldots\varphi_n)}=\pm ui^{n-\nu}.\]
Führt man endlich statt der Grössen \(y_s\) die Grössen \(z_s\) und \(u\) ein, so folgt aus (10) und (11) mit Rücksicht auf die Gleichungen (17) und (21) des vorigen Paragraphen
\[\frac{d(y_1\ldots y_{\nu-1},y_\nu)}{d(z_1\ldots z_{\nu-1},u)}=\frac{S'}{u}.\]

Durch Verbindung dieser Uebergänge erhält man
\[\frac{d(x_1\ldots x_{\nu-1},x_\nu,x_{\nu+1}\ldots x_n)}{d(z_1\ldots z_{\nu-1},u,\varphi_{\nu+1}\ldots\varphi_n)}=\frac{S'}{N(\mathfrak{m})\sqrt{(D)}},\]
mithin
\[(\mathfrak{B})=\frac{S'}{N(\mathfrak{m})\sqrt{(D)}}\int\partial z_1\ldots\partial z_{\nu-1}\partial u\partial\varphi_{\nu+1}\ldots\partial\varphi_n,\]
oder wenn man die Integrationen in den durch (9), (12), (19) angegebenen Grenzen ausführt,
\[(\mathfrak{B})=\frac{(2\pi)^{n-\nu}S'}{N(\mathfrak{m})\sqrt{(D)}},\]
wo der Regulator \(S'\) und \(\sqrt{(D)}\) absolut zu nehmen sind. Da jedem der \(2^{2\nu-n}\) Stücke \(\mathfrak{B}\), aus welchen \(\mathfrak{A}\) besteht, ein und derselbe Integralwerth \((\mathfrak{B})\) entspricht, so folgt
\[(\mathfrak{A})=\frac{2^\nu\pi^{n-\nu}S'}{N(\mathfrak{m})\sqrt{(D)}},\]
und zufolge (18) ergiebt sich hieraus der gesuchte Grenzwerth
\NFolio{V94}{609}\[\lim\left(\frac{T}{t}\right)=\frac{2^\nu\pi^{n-\nu}}{N(\mathfrak{m})\sqrt{(D)}}\cdot\frac{S'}{r}.\]
Da dieser Grenzwerth seiner Bedeutung nach von der Auswahl des bei unserem Beweise benutzten vollständigen Einheits-Systems \(S\) gänzlich unabhängig ist, so ergiebt sich beiläufig der auch auf elementare Weise leicht zu beweisende Satz, dass der Quotient \(S':r\) für alle vollständigen Systeme \(S\) einen und denselben absoluten Werth hat; bezeichnet man denselben mit \(E\), so nimmt die letzte Gleichung die Form (1) an, w. z. b. w.

Mit Hülfe dieses Fundamentes lassen sich die nachfolgenden Sätze ohne jede Schwierigkeit ableiten; wir bemerken vorher, dass wir den Begriff der Idealclasse (\Go{de-V94-s181}{§. 181}) im ursprünglichen Sinne nehmen, also zwei Ideale \(\mathfrak{a}\), \(\mathfrak{a}'\) äquivalent nennen und derselben Classe zutheilen, wenn es eine Zahl \(\eta\) (von positiver oder negativer Norm) giebt, welche der Bedingung \(\mathfrak{a}\eta=\mathfrak{a}'\) genügt. Dann gilt folgender Satz:

II. \emph{Ist \(A\) irgend eine Idealclasse, und bezeichnet man, wenn \(t\) ein beliebiger positiver Werth ist, mit \(T\) die Anzahl aller derjenigen in \(A\) enthaltenen Ideale, deren Normen nicht grösser als \(t\) sind, so wird für unendlich grosse Werthe von \(t\)}
\[\lim\frac{T}{t}=\frac{2^\nu\pi^{n-\nu}E}{\sqrt{(D)}}=g.\tag{20}\]

Um dies zu beweisen, wählen wir aus der inversen Classe \(A^{-1}\) nach Belieben ein bestimmtes Ideal \(\mathfrak{m}\); ist nun \(\mathfrak{a}\) ein beliebiges Ideal in \(A\), so ist \(\mathfrak{a}\mathfrak{m}\) ein durch \(\mathfrak{m}\) theilbares Hauptideal \(\mathfrak{m}'\), und umgekehrt ist jedes solches\Sic{d133} Hauptideal \(\mathfrak{m}'\) von der Form \(\mathfrak{a}\mathfrak{m}\), wo \(\mathfrak{a}\) der Classe \(A\) angehört; da ferner je zwei verschiedenen Idealen \(\mathfrak{a}\) auch zwei verschiedene Ideale \(\mathfrak{a}\mathfrak{m}\) entsprechen und umgekehrt, so folgt aus \(N(\mathfrak{a}\mathfrak{m})=N(\mathfrak{a})N(\mathfrak{m})\), dass \(T\) zugleich die Anzahl aller derjenigen verschiedenen, durch \(\mathfrak{m}\) theilbaren Hauptideale \(\mathfrak{a}\mathfrak{m}\) ist, deren Normen nicht grösser als \(tN(\mathfrak{m})\) sind; ersetzt man daher \(t\) in dem Satze I durch \(tN(\mathfrak{m})\), so geht die Gleichung (1) in (20) über, w. z. b. w.

Da dieser Grenzwerth von der Classe \(A\) gänzlich unabhängig ist, und da jedes Ideal einer und nur einer Classe angehört, so folgt hieraus ohne Weiteres der nachstehende Satz:

III. \emph{Bedeutet \(h\) die Anzahl aller Idealclassen, und bezeichnet man, wenn \(t\) ein beliebiger positiver Werth ist, mit \(T\) die Anzahl} \NFolio{V94}{610}\emph{aller derjenigen verschiedenen Ideale, deren Normen nicht grösser als \(t\) sind, so wird für unendlich grosse Werthe von \(t\)}
\[\lim\frac{T}{t}=\frac{2^\nu\pi^{n-\nu}Eh}{\sqrt{(D)}}=gh.\tag{21}\]

Verbindet man hiermit das allgemeine, in §. 118 aufgestellte Princip, so ergiebt sich Folgendes:

IV. \emph{Bedeutet \(s\) eine Variabele, und setzt man die über alle Ideale \(\mathfrak{a}\) ausgedehnte unendliche Reihe}
\[\sum\frac{1}{N(\mathfrak{a})^s}=\Omega(s),\tag{22}\]
\emph{so convergirt dieselbe für alle Werthe \(s>1\), und für unendlich kleine Werthe von \((s-1)\) wird}
\[\lim(s-1)\Omega(s)=gh.\tag{23}\]

Hiermit ist, wenn die Werthe von \(D\) und \(E\) schon gefunden sind, die Classenanzahl \(h\) als Grenzwerth einer unendlichen Reihe dargestellt. Gelingt es, denselben Grenzwerth noch auf eine andere Weise, nämlich unmittelbar aus der Beschaffenheit der im Körper \(\Omega\) auftretenden Ideale \(\mathfrak{a}\) zu bestimmen, so ist damit auch die Classenanzahl \(h\) gefunden; dies ist aber bis jetzt nur in sehr wenigen Fällen geglückt, von denen wir einige in den folgenden Paragraphen betrachten wollen, und vermuthlich befinden wir uns noch sehr weit von einer allgemeinen Lösung dieses grossen Problems. Hier wollen wir nur noch die folgenden Bemerkungen hinzufügen.

Aus den Gesetzen, nach welchen alle Ideale \(\mathfrak{a}\) aus den sämmtlichen Primidealen \(\mathfrak{p}\) durch Multiplication gebildet werden (\Go{de-V94-s179}{§. 179}), ergiebt sich als unmittelbare Folgerung die Identität
\[\sum\psi(\mathfrak{a})=\prod\frac{1}{1-\psi(\mathfrak{p})},\tag{24}\]
wenn die Function \(\psi\) die Eigenschaft
\[\psi(\mathfrak{a}\mathfrak{b})=\psi(\mathfrak{a})\psi(\mathfrak{b})\tag{25}\]
besitzt, und wenn ausserdem die Summe linker Hand einen von der Anordnung ihrer Glieder unabhängigen endlichen Werth besitzt; der Beweis für diese Identität zwischen der Summe und dem unendlichen Producte stimmt vollständig mit demjenigen überein, welchen wir früher (§. 132) für den speciellen Fall \(n=1\) gegeben haben, und kann deshalb hier unterdrückt werden. Für \NFolio{V94}{611}unsere, in (22) definirte Function \(\Omega(s)\) ergiebt sich hieraus die folgende zweite Darstellung
\[\Omega(s)=\prod\frac{1}{1-\frac{1}{N(\mathfrak{p})^s}};\tag{26}\]
bedeuten nun, wenn \(p\) eine beliebige natürliche Primzahl ist, \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_e\) die von einander verschiedenen, in \(p\) aufgehenden Primideale, und \(n_1\), \(n_2\ldots n_e\) deren Grade (§. 179\Sic{d170}), so nimmt diese Gleichung die folgende Gestalt an
\[\Omega(s)=\prod\left(\frac{1}{1-p^{-sn_1}}\cdot\frac{1}{1-p^{-sn_2}}\cdots\frac{1}{1-p^{-sn_e}}\right),\tag{27}\]
wo das Product über alle Primzahlen \(p\) zu erstrecken ist. Bezeichnet man ferner, wenn \(m\) eine beliebige natürliche Zahl ist, mit \(F(m)\) die Anzahl aller derjenigen verschiedenen Ideale, deren Norm \(=m\) ist, so ist offenbar
\[\Omega(s)=\sum\frac{F(m)}{m^s},\tag{28}\]
und man erkennt leicht, dass für je zwei relative Primzahlen \(m'\), \(m''\) stets
\[F(m'm'')=F(m')F(m'')\tag{29}\]
ist, während die unendliche Reihe
\[1+\frac{F(p)}{p^s}+\frac{F(p^2)}{p^{2s}}+\frac{F(p^3)}{p^{3s}}+\cdots\tag{30}\]
mit dem allgemeinen Factor des Productes (27) übereinstimmt. Ausserdem geht aus (21) hervor, dass für unendlich grosse Werthe von \(m\)
\[\lim\frac{F(1)+F(2)+\cdots+F(m)}{m}=gh\tag{31}\]
ist.

Tiefere Untersuchungen, zu denen z. B. die über die Geschlechter der quadratischen Formen (Supplement IV) und die über die Vertheilung der Primideale auf die verschiedenen Idealclassen gehören\Fn{Vergl. die schon in §. 137 citirte Abhandlung von \Name{Dirichlet} (Crelle's Journal, Bd. 21, S. 98).}, knüpfen sich an die Betrachtung allgemeinerer Reihen und Producte, welche aus (24) hervorgehen, wenn man
\[\psi(\mathfrak{a})=\frac{\chi(\mathfrak{a})}{N(\mathfrak{a})^s}\] \NFolio{V94}{612}setzt, wo die Function \(\chi(\mathfrak{a})\) ausser der Eigenschaft (25) noch die andere besitzt, für alle derselben Classe \(A\) angehörenden Ideale \(\mathfrak{a}\) denselben Werth anzunehmen, welcher mithin zweckmässig durch \(\chi(A)\) bezeichnet wird und offenbar immer eine \(h^{\text{te}}\) Wurzel der Einheit ist. Solche Functionen \(\chi\), die man im erweiterten Sinne \emph{Charaktere} nennen kann, existiren immer, und zwar geht aus den am Schlusse des §. 149 erwähnten Sätzen leicht hervor, dass die Classenanzahl \(h\) zugleich die Anzahl aller verschiedenen Charaktere \(\chi_1\), \(\chi_2\ldots\chi_h\) ist, und dass jede Classe \(A\) durch die ihr entsprechenden \(h\) Werthe \(\chi_1(A)\), \(\chi_2(A)\ldots\chi_h(A)\) vollständig charakterisirt, d. h. von allen anderen Classen unterschieden wird. Setzt man noch die über alle Ideale \(\mathfrak{a}\) der Classe \(A\) ausgedehnte Summe
\[\sum\frac{1}{N(\mathfrak{a})^s}=A(s),\]
und bezeichnet mit \(A_1\), \(A_2\ldots A_h\) alle verschiedenen Classen, so nimmt für den Charakter \(\chi\) die Gleichung (24) die Form
\[\chi(A_1)A_1(s)+\cdots+\chi(A_h)A_h(s)=\prod\frac{1}{1-\chi(\mathfrak{p})N(\mathfrak{p})^{-s}}\]
an; auf die Folgerungen, welche sich aus der Betrachtung dieser \(h\) Ausdrücke und deren Logarithmen ergeben, können wir aber hier nicht mehr eingehen.

\Head{\SecMark{V94-s185}{§ 185}§. 185.}
Um den Nutzen und die Bedeutung unserer bisherigen Untersuchungen erkennen zu lassen, deren Resultate nur die ersten Elemente einer allgemeinen Zahlentheorie bilden, wollen wir dieselben auf zwei bestimmte Beispiele anwenden, die zugleich in unmittelbarem Zusammenhange mit dem Hauptgegenstande dieses Werkes stehen. Als erstes Beispiel wählen wir den classischen Fall der Kreistheilung, an welchem \Name{Kummer} zuerst seine Schöpfung der idealen Zahlen mit dem schönsten Erfolge durchgeführt hat\Fn{Die bezüglichen, zuerst in Crelle's Journal (Bdde. 35, 40) veröffentlichten Untersuchungen sind zusammengestellt in der Abhandlung: \emph{Sur la théorie des nombres complexes composés de racines de l'unité et de nombres entiers} (Liouville's Journal, Bd. 16, 1851), und eine Ergänzung derselben findet sich in der Abhandlung: \emph{Ueber die den Gaussischen Perioden der} \emph{Kreistheilung entsprechenden Congruenzwurzeln} (Crelle's Journal, Bd. 53). --- Vergl. \emph{Bachmann: Die Lehre von der Kreistheilung} (Vorl. 17, 18) und meine Anzeige dieses Werkes in Schlömilch's Zeitschrift für Math. u. Phys., Jahrgang 18 (1873), Literaturzeitung S. 14 bis 24, 43.}.

\NFolio{V94}{613}Es sei \(m\) eine natürliche ungerade Primzahl, \(\theta\) eine primitive Wurzel der Gleichung
\[\theta^m=1,\tag{1}\]
und \(n\) der Grad des Körpers \(\Omega\), der aus allen durch \(\theta\) rational darstellbaren Zahlen besteht. Setzen wir (nach §. 139)
\[f(t)=\frac{t^m-1}{t-1}=(t-\theta)(t-\theta^2)\ldots(t-\theta^{m-1}),\tag{2}\]
wo \(t\) eine Variabele bedeutet, so ist \(f(\theta)=0\), und da die Coefficienten dieser Gleichung rational sind, so ist \(n\leqq m-1\). Um \(n\) genau zu bestimmen, setzen wir \(t=1\), wodurch wir
\[m=(1-\theta)(1-\theta^2)\ldots(1-\theta^{m-1})\tag{3}\]
erhalten; da \(\theta\) eine ganze Zahl ist, so gilt dasselbe von den \((m-1)\) Factoren \(1-\theta^r\), und man erkennt leicht, dass dieselben mit einander associirt sind; denn wählt man die positive ganze Zahl \(s\) so, dass \(rs\equiv1\Mod{m}\), also \(1-\theta=1-\theta^{rs}\) wird, so ist gleichzeitig
\[\frac{1-\theta^r}{1-\theta}=1+\theta+\theta^2+\cdots+\theta^{r-1}\]
und
\[\frac{1-\theta}{1-\theta^r}=1+\theta^r+\theta^{2r}+\cdots+\theta^{(s-1)r};\]
mithin ist jede der beiden Zahlen \(1-\theta\) und \(1-\theta^r\) durch die andere theilbar. Setzt man daher
\[1-\theta=\mu,\tag{4}\]
so geht die Gleichung (3) in
\[m=\varepsilon\mu^{m-1}\tag{5}\]
über, wo \(\varepsilon\) eine \emph{Einheit} bedeutet, woraus zugleich hervorgeht, dass \(\mu\) keine Einheit, und folglich jede durch \(\mu\) theilbare \emph{rationale} Zahl auch durch die Primzahl \(m\) theilbar ist. Da alle mit \(\Omega\) conjugirten Körper zufolge (2) imaginär, und folglich alle Normen positiv sind, so folgt hieraus
\[m^n=N(\mu)^{m-1},\]
mithin ist die natürliche Zahl \(N(\mu)\) selbst eine Potenz der Primzahl \(m\); setzt man nun \(N(\mu)=m^a\), so folgt \(n=a(m-1)\), \NFolio{V94}{614}und da, wie oben bemerkt, \(n\leqq m-1\) ist, so ergiebt sich \(a=1\), mithin
\[n=m-1,\quad N(\mu)=m.\tag{6}\]

Die in (2) definirte Function \(f(t)\) ist daher \emph{irreducibel}\Fn{\emph{Gauss: D. A.} art. 341.}, also bilden die \(m-1\) Potenzen \(1\), \(\theta\), \(\theta^2\ldots\theta^{m-2}\) eine Basis des Körpers \(\Omega\), und wir wollen jetzt zeigen, dass
\[\mathfrak{o}=[1,\theta\ldots\theta^{m-2}]=[1,\mu\ldots\mu^{m-2}]\tag{7}\]
ist, wo \(\mathfrak{o}\) wieder das System aller ganzen Zahlen des Körpers \(\Omega\) bedeutet. Zunächst leuchtet aus (4) ein, dass die Potenzen von \(\theta\) und diejenigen der Zahl \(\mu\) jedenfalls Basen eines und desselben ganzen Moduls bilden, den wir vorläufig mit \(\mathfrak{a}\) bezeichnen wollen; um seine Discriminante \(\Delta(\mathfrak{a})\) zu bestimmen, multipliciren wir (2) mit \(t-1\), differentiiren nach \(t\) und setzen \(t=\theta\), \(f'(\theta)=\theta^*\), wodurch wir \((\theta-1)\theta^*=m\theta^{m-1}\) erhalten; da \(N(\theta-1)=m\), und \(\theta\) zufolge (1) eine Einheit ist, so ergiebt sich \(N(\theta^*)=m^{m-2}\) und hieraus (nach \Go{de-V94-s167}{§. 167}, (27))
\[\Delta(\mathfrak{a})=(-1)^{\frac{m-1}{2}}m^{m-2}.\tag{8}\]
Sodann bemerken wir, dass jede durch \(m\) theilbare Zahl des Moduls \(\mathfrak{a}\) auch in \(m\mathfrak{a}\) enthalten ist; denn wenn die in \(\mathfrak{a}\) enthaltene Zahl
\[a_0+a_1\mu+a_2\mu^2+\cdots+a_{m-2}\mu^{m-2}\]
durch \(m\), also durch \(\mu\), \(\mu^2\ldots\mu^{m-1}\) theilbar sein soll, so ergiebt sich schrittweise, dass die ganzen rationalen Zahlen \(a_0\), \(a_1\), \(a_2\ldots a_{m-2}\) durch \(\mu\), also auch durch \(m\) theilbar sein müssen. Hieraus folgt unmittelbar, dass der \emph{kleinste} natürliche Factor \(k\), durch welchen irgend eine ganze Zahl \(\omega\) in eine Zahl \(k\omega\) des Moduls \(\mathfrak{a}\) verwandelt wird, nicht durch \(m\) theilbar sein kann; denn wäre \(k=mh\), so wäre die in \(\mathfrak{a}\) enthaltene Zahl \(k\omega=mh\omega\) zugleich theilbar durch \(m\), also in \(m\mathfrak{a}\) enthalten, mithin wäre das Product \(h\omega\) in \(\mathfrak{a}\) enthalten, was der Bedeutung von \(k\) widerspricht, weil \(h<k\) wäre. Da nun andererseits \(k^2\) (nach dem Satze I in \Go{de-V94-s175}{§. 175}) in der Discriminante \(\Delta(\mathfrak{a})\) aufgehen muss, so folgt aus (8), dass stets \(k=1\), also jede ganze Zahl \(\omega\) in \(\mathfrak{a}\) enthalten, mithin \(\mathfrak{o}=\mathfrak{a}\) ist, w. z. b. w. Zugleich ergiebt sich aus (8) die Grundzahl
\[D=\Delta(\mathfrak{o})=(-1)^{\frac{m-1}{2}}m^{m-2}.\tag{9}\]

\NFolio{V94}{615}Aus (6) folgt ferner, dass \(\mu\) eine \emph{Primzahl}, \(\mathfrak{o}\mu\) ein \emph{Primideal ersten Grades} ist; bedeutet nämlich \(\mathfrak{a}\) irgend ein in \(\mu\) aufgehendes Primideal, so ist \(\mathfrak{o}\mu=\mathfrak{a}\mathfrak{b}\), also \(N(\mathfrak{a})N(\mathfrak{b})=N(\mu)=m\); da aber \(m\) eine natürliche Primzahl, und \(N(\mathfrak{a})>1\) ist, so muss \(N(\mathfrak{a})=m\), \(N(\mathfrak{b})=1\), mithin \(\mathfrak{b}=\mathfrak{o}\), und \(\mathfrak{a}=\mathfrak{o}\mu\) sein, wie behauptet war. Zufolge (5) ist ferner
\[\mathfrak{o}m=(\mathfrak{o}\mu)^{m-1},\tag{10}\]
und hiermit ist die Zerlegung von \(\mathfrak{o}m\) in Primfactoren gefunden.

Die mit \(\theta\) conjugirten Zahlen sind zufolge (2) die \(m-1\) Potenzen \(\theta\), \(\theta^2\ldots\theta^{m-1}\), d. h. alle \emph{primitiven} Wurzeln der Gleichung (1); da dieselben ebenfalls dem Körper \(\Omega\) angehören, so sind alle mit \(\Omega\) conjugirten Körper identisch mit \(\Omega\), d. h. \(\Omega\) ist ein \emph{Normalkörper} (\Go{de-V94-s166}{§. 166}); seine Permutationen lassen sich mit einander zusammensetzen und bilden daher eine \emph{Gruppe}; geht ferner \(\theta\) durch die Permutationen \(\varrho\), \(\sigma\) resp. in \(\theta^r\), \(\theta^s\) über, so geht \(\theta\) sowohl durch \(\varrho\sigma\), als auch durch \(\sigma\varrho\) in \(\theta^{rs}\) über, und folglich ist \(\varrho\sigma=\sigma\varrho\); Normalkörper, deren Permutationen diese Eigenschaft besitzen, werden zweckmässig \emph{Abel'sche Körper} genannt\Fn{\emph{Mémoire sur une classe particulière d'équations résolubles algébriquement} (OEuvres complètes de \Name{Abel}, t. 1, oder Crelle's Journal, Bd. 4). Der wichtige Satz von \Name{Kronecker} (Monatsber. der Berliner Akademie 1853), dass jeder Abel'sche Körper auf rationale Weise aus Einheitswurzeln entsteht, ist vollständig bewiesen von \Name{H. Weber} (\emph{Theorie der Abel'schen Zahlkörper}, Acta Mathematica, Bd. 8 und 9).}. Um eine für das Folgende geeignete Bezeichnung dieser Permutationen zu gewinnen, wählen wir nach Belieben eine bestimmte \emph{primitive Wurzel} \(c\) der Primzahl \(m\) als Basis eines Systems von \emph{Indices} (§. 30); ist \(r\) eine durch \(m\) nicht theilbare ganze rationale Zahl, so setzen wir der Kürze halber
\[\text{Ind. }r=r',\text{ also }r\equiv c^{r'}\Mod{m}\tag{11}\]
und bezeichnen mit \(\pi_{r'}\) diejenige Permutation, durch welche \(\theta\) in \(\theta^r\) übergeht; hierbei darf der Index \(r'\), den wir auch den Index dieser Permutation nennen, durch jede beliebige Zahl ersetzt werden, welche \(\equiv r'\Mod{m-1}\) ist. Gleichzeitig soll die Zahl, in welche eine beliebige Zahl \(\omega\) des Körpers durch \(\pi_{r'}\) übergeht, durch \(\omega_{r'}\) bezeichnet werden; bedeutet daher \(\varphi(t)\) irgend eine ganze Function von \(t\) mit \emph{rationalen} Coefficienten, so ist gleichzeitig
\[\omega=\varphi(\theta)\text{ und }\omega_{r'}=\varphi(\theta^r);\tag{12}\] \NFolio{V94}{616}offenbar ist \(\pi_0\) die identische Permutation, also \(\omega_0=\omega\), und der obige Satz über die Zusammensetzung der Permutationen wird durch \(\pi_{r'}\pi_{s'}=\pi_{s'}\pi_{r'}=\pi_{(rs)'}=\pi_{r'+s'}\), also durch die Gleichung
\[(\omega_{r'})_{s'}=(\omega_{s'})_{r'}=\omega_{(rs)'}=\omega_{r'+s'}\tag{13}\]
ausgedrückt; zugleich leuchtet ein, dass alle Permutationen durch Wiederholung aus der einzigen Permutation \(\pi_{c'}=\pi_1\) entstehen. Setzen wir ferner
\[n=m-1=2\nu,\tag{14}\]
so ist
\[(-1)'\equiv\nu,\quad(-r)'\equiv r'+\nu\Mod{2\nu},\tag{15}\]
und es bilden je zwei Permutationen \(\pi_{r'}\) und \(\pi_{r'+\nu}\), durch welche \(\theta\) in \(\theta^r\) und \(\theta^{-r}\) übergeht, ein imaginäres Paar (\Go{de-V94-s183}{§. 183}, 3).

Wir gehen jetzt zur Bestimmung aller von \(\mathfrak{o}\mu\) verschiedenen Primideale \(\mathfrak{p}\) über und bemerken zunächst, dass aus
\[\theta^r\equiv\theta^s\Mod{\mathfrak{p}}\text{ stets }r\equiv s\Mod{m},\tag{16}\]
also \(\theta^r=\theta^s\) folgt, weil sonst die Zahl \(\theta^r-\theta^s=\theta^r(1-\theta^{s-r})\) associirt mit \(\mu\) und folglich \emph{nicht} theilbar durch \(\mathfrak{p}\) wäre; es sind daher die \(m\) Potenzen
\[1,\theta,\theta^2\ldots\theta^{m-1},\]
oder, was dasselbe sagt, die Zahlen
\[1,\theta_1,\theta_2\ldots\theta_{m-1}\]
sämmtlich \emph{incongruent} nach \(\mathfrak{p}\). Bezeichnen wir nun mit \(p\) die durch \(\mathfrak{p}\) theilbare natürliche Primzahl (\Go{de-V94-s179}{§. 179}, VII), so ist \(p\) verschieden von \(m\), weil \(m\) nur durch das einzige Primideal \(\mathfrak{o}\mu\) theilbar ist; es sei ferner \(f\) der Exponent, zu welchem \(p\) nach dem Modul \(m\) \emph{gehört} (§. 28), d. h. es sei \(f\) die kleinste natürliche Zahl, welche der Congruenz
\[p^f\equiv1\Mod{m},\tag{17}\]
also auch der Congruenz
\[fp'\equiv0\Mod{2\nu}\tag{18}\]
genügt, so ist
\[2\nu=m-1=ef,\tag{19}\]
und \(e\) ist der grösste gemeinschaftliche Theiler von \(p'\) und \(2\nu\) (§§. 29, 30).

Sind nun \(\alpha\), \(\beta\), \(\gamma\ldots\) beliebige ganze Zahlen, so folgt aus einer bekannten Eigenschaft der Binomialcoefficienten (§. 20), dass immer
\NFolio{V94}{617}\[(\alpha+\beta+\gamma+\cdots)^p\equiv\alpha^p+\beta^p+\gamma^p+\cdots\Mod{p}\]
ist; bezeichnet man daher mit \(\varphi(t)\) eine beliebige ganze Function der Variabelen \(t\) mit ganzen \emph{rationalen} Coefficienten \(a\) und bedenkt, dass nach dem Fermat'schen Satze (§. 19) immer \(a^p\equiv a\Mod{p}\) ist, so erhält man den für jede ganze Zahl \(\alpha\) gültigen Satz
\[\varphi(\alpha)^p\equiv\varphi(\alpha^p)\Mod{p}.\tag{20}\]
Wenden wir denselben auf den Fall \(\alpha=\theta\) an, so ergiebt sich mit Rücksicht auf (7) und (12), dass für \emph{jede} in unserem Gebiete \(\mathfrak{o}\) enthaltene Zahl \(\omega\) die Congruenz
\[\omega^p\equiv\omega_{p'}\Mod{p}\tag{21}\]
gilt, aus welcher durch fortgesetzte Erhebung zur \(p^{\text{ten}}\) Potenz nach (13) die allgemeinere Congruenz
\[\omega^{p^r}\equiv\omega_{rp'}\Mod{p}\tag{22}\]
folgt; da nun \(fp'\) zufolge (18) durch \(2\nu\) theilbar, also \(\omega_{fp'}=\omega\) ist, so erhält man das Resultat
\[\omega^{p^f}\equiv\omega\Mod{p}.\tag{23}\]

Hieraus schliessen wir zunächst, dass \(\mathfrak{o}p\) entweder ein Primideal oder ein Product von lauter \emph{verschiedenen} Primidealen ist; nehmen wir nämlich im Gegentheil an, es sei \(p\) durch das Quadrat eines Primideals \(\mathfrak{p}\) theilbar, so ist \(\mathfrak{o}p=\mathfrak{p}^2\mathfrak{q}\), und da \(\mathfrak{p}\mathfrak{q}\) ein \emph{echter} Theiler von \(\mathfrak{o}p\) ist, so giebt es eine Zahl \(\omega\), welche durch \(\mathfrak{p}\mathfrak{q}\), aber nicht durch \(p\) theilbar ist; dann ist \(\omega^2\) und folglich auch \(\omega^{p^f}\) theilbar durch \(\mathfrak{p}^2\mathfrak{q}^2=p\mathfrak{q}\), also auch durch \(p\); allein dies widerspricht der Congruenz (23), weil \(\omega\) nicht durch \(p\) theilbar ist. Unsere Annahme ist daher unzulässig.

Da ferner \(\mathfrak{p}\) in \(p\) aufgeht, so genügt jede ganze Zahl \(\omega\) auch der Congruenz
\[\omega^{p^f}\equiv\omega\Mod{\mathfrak{p}},\tag{24}\]
d. h. die Anzahl der incongruenten Wurzeln \(\omega\) dieser Congruenz vom Grade \(p^f\) ist \(=(\mathfrak{o},\mathfrak{p})=N(\mathfrak{p})\), und folglich ist
\[N(\mathfrak{p})\leqq p^f,\tag{25}\]
weil in Bezug auf ein \emph{Primideal} eine Congruenz \(r^{\text{ten}}\) Grades niemals mehr als \(r\) incongruente Wurzeln haben kann (vergl. §§. 26, 180). Nach dem verallgemeinerten Fermat'schen Satze (\Go{de-V94-s180}{§. 180}, V) ist ferner
\[\theta^{N(\mathfrak{p})}\equiv\theta\Mod{\mathfrak{p}},\] \NFolio{V94}{618}woraus wir nach (16) folgern, dass
\[N(\mathfrak{p})\equiv1\Mod{m}\tag{26}\]
ist. Nun wissen wir (nach \Go{de-V94-s180}{§. 180}, (12)), dass \(N(\mathfrak{p})\) eine Potenz von \(p\) mit positivem Exponenten ist, und da unter allen solchen Potenzen, welche durch \(m\) dividirt den Rest \(1\) lassen, \(p^f\) die kleinste ist, so muss \(N(\mathfrak{p})\geqq p^f\) sein, woraus mit Rücksicht auf (25) folgt, dass
\[N(\mathfrak{p})=p^f\tag{27}\]
ist. Mithin ist der Exponent \(f\), zu welchem die Primzahl \(p\) nach dem Modul \(m\) gehört, zugleich der \emph{Grad} eines jeden in \(p\) aufgehenden Primideals \(\mathfrak{p}\); da ferner
\[N(p)=p^{m-1}=p^{ef}\]
ist, so erhalten wir die Zerlegung
\[\mathfrak{o}p=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e,\tag{28}\]
wo \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_e\) von einander verschiedene Primideale vom Grade \(f\) bedeuten\Fn{Ist \(m\) eine beliebige natürliche Zahl, so hat der aus einer primitiven Wurzel \(\theta\) der Gleichung (1) entspringende Körper \(\Omega\) den Grad \(\varphi(m)\); ist \(p\) eine Primzahl, \(p'\) die höchste in \(m=p'm'\) aufgehende Potenz von \(p\), und gehört \(p\) zum Exponenten \(f\Mod{m'}\), so ist \(\varphi(m')=ef\) (§. 28), und \[\mathfrak{o}p=(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e)^{\varphi(p')},\] wo \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_e\) von einander verschiedene Primideale vom Grade \(f\) bedeuten; ist ferner \(p'>1\), so ist \[\mathfrak{o}(1-\theta^{m'})=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e.\] Vergl. \emph{Kummer: Theorie der idealen Primfactoren der complexen Zahlen, welche aus den Wurzeln der Gleichung \(\omega^n=1\) gebildet sind, wenn \(n\) eine zusammengesetzte Zahl ist} (Abh. d. Berliner Ak. 1856). --- Für alle in einem solchen Körper \(\Omega\) als Divisoren enthaltenen Körper, zu denen auch die quadratischen Körper gehören, habe ich die Bestimmung der Primideale als Resultat einer allgemeinen Untersuchung mitgetheilt, welche ich demnächst zu veröffentlichen gedenke (\emph{Sur la théorie des nombres entiers algébriques}, §. 27, und Compte rendu der Pariser Ak. vom 24. Mai 1880); über specielle Fälle solcher Divisoren vergl. \emph{Eisenstein: Allgemeine Untersuchungen über die Formen dritten Grades mit drei Variabeln, welche der Kreistheilung ihre Entstehung verdanken} (Crelle's Journ. Bd. 28); \emph{Fuchs: Ueber die aus Einheitswurzeln gebildeten complexen Zahlen von periodischem Verhalten, insbesondere die Bestimmung der Klassenanzahl derselben} (Crelle's Journ. Bd. 65); \emph{Bachmann: Die Theorie der complexen Zahlen, welche aus zwei Quadratwurzeln zusammengesetzt sind} (Berlin 1867).}.

Hiermit ist die Natur aller in unserem Körper \(\Omega\) auftretenden Primideale erkannt, und dies Resultat reicht aus für die \NFolio{V94}{619}Bestimmung der Anzahl der Idealclassen; bevor wir aber zu dieser Untersuchung übergehen, wollen wir im Anschluss an \Go{de-V94-s180}{§. 180} noch einige Bemerkungen über die Zerlegungen (10) und (28) hinzufügen, aus welchen sich die Zerlegung der Function (2) in rationale Primfunctionen nach den Moduln \(m\) und \(p\) ergiebt.

Da die Zahl \(\theta\) und alle ihre Potenzen \(\equiv 1\Mod{\mu}\) sind, und da jede auf \(\mu\) bezügliche Congruenz zwischen rationalen Zahlen auch für den Modul \(m\) gilt, so folgt aus (2) die ohnehin evidente identische Congruenz
\[f(t)\equiv(t-1)^{m-1}\Mod{m}.\tag{29}\]

Für jede andere natürliche Primzahl \(p\) und deren Primfactoren \(\mathfrak{p}\) folgt zunächst aus (16), dass der Grad \(f\) von \(\mathfrak{p}\) zugleich die \emph{Höhe} jeder mit \(\theta\) conjugirten Zahl \(\theta_r\) ist, und dass folglich die \(f\) Zahlen \(\theta_{r+p'}\), \(\theta_{r+2p'}\ldots\theta_{r+fp'}\), deren Complex mit dem der Zahlen \(\theta_{r+e}\), \(\theta_{r+2e}\ldots\theta_{r+fe}\) zusammenfällt, eine \emph{Periode} in Bezug auf \(\mathfrak{p}\) bilden (S. 571). Setzt man daher
\[F_r(t)=F_{r+e}(t)=(t-\theta_{r+e})(t-\theta_{r+2e})\ldots(t-\theta_{r+fe}),\tag{30}\]
so wird
\[F_r(t)\equiv P_r(t)\Mod{\mathfrak{p}},\tag{31}\]
wo \(P_r(t)\) eine mit ganzen rationalen Coefficienten behaftete Primfunction in Bezug auf den Modul \(p\) bedeutet. Zufolge (2) ist nun
\[f(t)=F_1(t)F_2(t)\ldots F_e(t),\tag{32}\]
und da jede auf \(\mathfrak{p}\) bezügliche Congruenz zwischen rationalen Zahlen auch für den Modul \(p\) gilt, so ergiebt sich die identische Congruenz\Fn{\emph{Schönemann: Grundzüge einer allgemeinen Theorie der höheren Congruenzen, deren Modul eine reelle Primzahl ist.} §. 50. (Crelle's Journal, Bd. 31). --- \emph{Gauss: Disquisitiones generales de congruentiis}, artt. 360--367 (Werke, Bd. II, 1863).}
\[f(t)\equiv P_1(t)P_2(t)\ldots P_e(t)\Mod{p};\tag{33}\]
zugleich folgt aus (16), dass diese \(e\) Primfunctionen wesentlich verschieden sind. Man findet auch leicht, dass \(\mathfrak{p}\) der grösste gemeinsame Theiler der durch die Zahlen \(p\) und \(P_e(\theta)\) erzeugten Hauptideale ist.

Mit dieser Zerlegung hängt die folgende algebraische Betrachtung nahe zusammen. Die \(f\) Permutationen
\[\pi_e,\ \pi_{2e}\ldots\pi_{fe},\tag{34}\] \NFolio{V94}{620}deren Indices durch \(e\) theilbar sind, und welche alle durch Wiederholung der einzigen Permutation \(\pi_e\) entstehen, bilden eine \emph{Gruppe} (\Go{de-V94-s166}{§. 166}), und der zugehörige Körper \(H\) besteht aus allen denjenigen in \(\Omega\) enthaltenen Zahlen \(\omega\), welche der Bedingung \(\omega_e=\omega\) genügen; zugleich ist \((H,R)=e\), \((\Omega,H)=f\). Die Darstellung aller dieser Zahlen \(\omega\) ergiebt sich sehr leicht, wenn man bedenkt, dass auch die \(n\) Potenzen \(\theta\), \(\theta^2\ldots\theta^{m-1}\), d. h. alle mit \(\theta\) conjugirten Zahlen \(\theta_1\), \(\theta_2\ldots\theta_n\) eine Basis von \(\Omega\), ja auch eine Basis von \(\mathfrak{o}\) bilden, weil \(\theta\) eine Einheit, also \(\mathfrak{o}\theta=\mathfrak{o}\) ist. Jede Zahl \(\omega\) des Körpers \(\Omega\) ist daher von der Form
\[\omega=x^{(1)}\theta_1+x^{(2)}\theta_2+\cdots+x^{(n)}\theta_n,\]
wo die Coordinaten \(x^{(r)}\) willkürliche rationale Zahlen bedeuten, deren Zeiger \(r\) auch durch jede nach \(n\) congruente Zahl ersetzt werden darf. Soll nun \(\omega\) dem Körper \(H\) angehören, also der Bedingung \(\omega_e=\omega\) genügen, so folgt \(x^{(r)}=x^{(r+e)}\), also
\[\omega=x^{(1)}\eta_1+x^{(2)}\eta_2+\cdots+x^{(e)}\eta_e,\tag{35}\]
wo die \(e\) conjugirten Zahlen
\[\eta_r=\eta_{r+e}=\theta_{r+e}+\theta_{r+2e}+\cdots+\theta_{r+fe}\tag{36}\]
die sogenannten \(f\)-gliedrigen \emph{Perioden} bedeuten\Fn{\emph{Gauss: D. A.} artt. 343, 348.}. Zugleich ergiebt sich, dass der Modul
\[\mathfrak{e}=[\eta_1,\eta_2\ldots\eta_e]\tag{37}\]
der Inbegriff aller ganzen Zahlen des Körpers \(H\) ist, und hieraus folgt nach später zu erwähnenden Sätzen\Fn{Vergl. unten (59) und die Anmerkung auf S. 631.}, dass seine Grundzahl \(\Delta(\mathfrak{e})=\pm m^{e-1}\) ist, wo das untere Zeichen gilt, wenn \(f\) ungerade und \(e\equiv 2\Mod{4}\) ist. Bedeutet \(y\) eine Variabele, so ist
\[G(y)=(y-\eta_1)(y-\eta_2)\ldots(y-\eta_e)\tag{38}\]
eine irreducibele Function mit ganzen rationalen Coefficienten, und die Coefficienten der in (30) definirten \(e\) Functionen
\[F_r(t)=t^f-\eta_r t^{f-1}+\cdots\tag{39}\]
sind ganze Zahlen des Körpers \(H\), also in \(\mathfrak{e}\) enthalten\Fn{\emph{Gauss: D. A.} artt. 348, 351.}.

Hieraus ergiebt sich durch Vergleichung mit der Congruenz (31), dass jede der \(e\) Perioden \(\eta_r\) und folglich jede in \(\mathfrak{e}\) enthaltene \NFolio{V94}{621}Zahl in Bezug auf \(\mathfrak{p}\) einer \emph{rationalen} Zahl congruent ist; setzen wir die Primfunction
\[P_r(t)\equiv t^f-\eta_r^0t^{f-1}+\cdots\Mod{p},\tag{40}\]
wo \(\eta_r^0=\eta_{r+e}^0\) rational, so wird
\[\eta_r\equiv\eta_r^0\Mod{\mathfrak{p}},\tag{41}\]
und da jede auf \(\mathfrak{p}\) bezügliche Congruenz zwischen rationalen Zahlen auch für den Modul \(p\) gilt, so ergiebt sich aus (38) die identische Congruenz
\[G(y)\equiv(y-\eta_1^0)(y-\eta_2^0)\ldots(y-\eta_e^0)\Mod{p},\tag{42}\]
auf welche \Name{Kummer} seine Theorie der idealen Zahlen gegründet hat.

Um endlich noch den inneren Zusammenhang zwischen den \(e\) verschiedenen, in \(p\) aufgehenden Primidealen \(\mathfrak{p}\) zu ergründen, schalten wir folgende allgemeine Bemerkungen ein. Ist \(\Omega\) ein beliebiger endlicher Körper, welcher durch die Permutation \(\pi\) in \(\Omega'\) übergeht, und ist \(\mathfrak{a}\) ein beliebiges Ideal in \(\Omega\), so geht aus den Begriffen des Körpers und des Ideals unmittelbar hervor, dass das System \(\mathfrak{a}'\) aller Zahlen, in welche die sämmtlichen Zahlen des Ideals \(\mathfrak{a}\) durch \(\pi\) übergehen, ein Ideal in \(\Omega'\) ist, und dass \(\mathfrak{a}'\) durch die inverse Permutation in \(\mathfrak{a}\) übergeht; zwei solche Ideale \(\mathfrak{a}\), \(\mathfrak{a}'\) nennen wir \emph{conjugirte} Ideale. Dann leuchtet ferner ein, dass \((\mathfrak{a}\mathfrak{b})'=\mathfrak{a}'\mathfrak{b}'\) ist, dass folglich ein Primideal \(\mathfrak{p}\) in ein Primideal \(\mathfrak{p}'\) übergeht, und dass, wenn \(p\) die durch \(\mathfrak{p}\) theilbare natürliche Primzahl bedeutet, \(p\) auch durch \(\mathfrak{p}'\) theilbar ist. Wenden wir dies auf unseren Kreiskörper \(\Omega\) an, der durch alle seine Permutationen \(\pi_s\) in sich selbst übergeht, so folgt, dass jedes der \(e\) Primideale \(\mathfrak{p}\) durch eine solche Permutation \(\pi_s\) immer wieder in eins von diesen Idealen übergehen muss. Nun ergiebt sich zunächst aus (21), dass jede durch \(\mathfrak{p}\) theilbare Zahl \(\omega\) durch die Permutation \(\pi_{p'}\) in eine ebenfalls durch \(\mathfrak{p}\) theilbare Zahl \(\omega_{p'}\) übergeht; mithin geht \(\mathfrak{p}\) durch \(\pi_{p'}\), und folglich durch jede der \(f\) Permutationen (34) in ein Primideal über, welches durch \(\mathfrak{p}\) theilbar, also auch mit \(\mathfrak{p}\) identisch ist. Umgekehrt, wenn \(\mathfrak{p}\) durch die Permutation \(\pi_s\) in sich selbst übergeht, so muss, weil \(P_e(\theta)\) durch \(\mathfrak{p}\) theilbar ist, auch \(P_e(\theta_s)\equiv 0\Mod{\mathfrak{p}}\) sein; da aber die Congruenz \(P_e(\alpha)\equiv 0\Mod{\mathfrak{p}}\) nur die Wurzeln \(\theta_e\), \(\theta_{2e}\ldots\theta_{fe}\) hat, so muss eine von ihnen mit \(\theta_s\) congruent, also zufolge (16) auch mit \(\theta_s\) identisch sein, woraus sich ergiebt, dass die oben genannten \(f\) Permutationen die einzigen sind, durch welche \(\mathfrak{p}\) in \NFolio{V94}{622}sich selbst übergeht. Sodann leuchtet ein, dass \(\mathfrak{p}\) durch je \(f\) Permutationen, deren Indices nach \(e\) congruent sind, in ein und dasselbe Primideal übergeht; umgekehrt, wenn \(\mathfrak{p}\) durch \(\pi_r\) und \(\pi_s\) in dasselbe Primideal übergeht, so geht \(\mathfrak{p}\) durch \(\pi_r\pi_s^{-1}=\pi_{r-s}\) offenbar in sich selbst über, und folglich ist \(r\equiv s\Mod{e}\). Hieraus folgt, dass die \(e\) Ideale \(\mathfrak{p}\) sämmtlich mit einander conjugirt sind, und dass jedes von ihnen in jedes durch \(f\) bestimmte Permutationen übergeht; durch die \(e\) Permutationen \(\pi_1\), \(\pi_2\ldots\pi_e\) geht jedes dieser Ideale in \(e\) verschiedene Ideale über, und wir werden daher am zweckmässigsten mit \(\mathfrak{p}_r\) dasjenige Ideal bezeichnen, in welches \(\mathfrak{p}\) durch \(\pi_r\) übergeht; demgemäss ist \(\mathfrak{p}_{r+e}=\mathfrak{p}_r\) zu setzen, und aus (31) und (41) folgen die Congruenzen
\[F_{r+s}(t)\equiv P_r(t)\Mod{\mathfrak{p}_s}\tag{43}\]
\[\eta_{r+s}\equiv\eta_r^0\Mod{\mathfrak{p}_s}.\tag{44}\]

Es wird gut sein, die vorstehenden Sätze an einem bestimmten Zahlenbeispiele\Fn{Ein überaus reiches Material findet man in dem Werke von \emph{Reuschle: Tafeln complexer Primzahlen, welche aus Wurzeln der Einheit gebildet sind.} 1875.} zu bestätigen; wählen wir zu diesem Zweck \(m=13\), \(p=3\), so ist \(f=3\), \(e=4\). Legen wir ferner die primitive Wurzel \(c=2\) zu Grunde, so wird
\[\begin{array}{llllll}\theta_0=\theta,&\theta_1=\theta^2,&\theta_2=\theta^4,&\theta_3=\theta^8,&\theta_4=\theta^3,&\theta_5=\theta^6,\\ \theta_6=\theta^{12},&\theta_7=\theta^{11},&\theta_8=\theta^9,&\theta_9=\theta^5,&\theta_{10}=\theta^{10},&\theta_{11}=\theta^7,\end{array}\]
also
\[\begin{array}{ll}\eta=\theta+\theta^3+\theta^9,&\eta_1=\theta^2+\theta^6+\theta^5,\\ \eta_2=\theta^4+\theta^{12}+\theta^{10},&\eta_3=\theta^8+\theta^{11}+\theta^7,\end{array}\]
und
\[F_r(t)=t^3-\eta_rt^2+\eta_{r+2}t-1.\]

Man findet ferner leicht die Gleichungen\Fn{\emph{Gauss: D. A.} art. 345.}
\[\begin{aligned}\eta\eta&=\eta_1+2\eta_2\\ \eta\eta_1&=\eta+\eta_1+\eta_3=-1-\eta_2\\ \eta\eta_2&=-3\eta-2\eta_1-3\eta_2-2\eta_3=3+\eta_1+\eta_3\\ \eta\eta_3&=\eta+\eta_2+\eta_3=-1-\eta_1\end{aligned}\]
und hieraus
\[G(y)=y^4+y^3+2y^2-4y+3.\]
Die Wurzeln der Congruenz \(G(y)\equiv 0\Mod{3}\) ergeben sich am kürzesten durch Versuche, und man findet auf diese Weise in Uebereinstimmung mit (42) die identische Congruenz
\NFolio{V94}{623}\[G(y)\equiv y(y-1)(y+1)^2\Mod{3}.\]
Da eine der Wurzeln \(\equiv 0\Mod{3}\) ist, so dürfen wir das in 3 aufgehende Primideal \(\mathfrak{p}\) durch die Congruenz \(\eta\equiv 0\Mod{\mathfrak{p}}\) definiren\Fn{Ebenso folgt aus der Annahme \(\eta\equiv 1\Mod{\mathfrak{p}}\) mit Bestimmtheit \(\eta_1\equiv 0\), \(\eta_2\equiv-1\), \(\eta_3\equiv-1\Mod{\mathfrak{p}}\). Dagegen entsprechen der Annahme \(\eta\equiv-1\Mod{\mathfrak{p}}\) \emph{zwei} verschiedene Systeme, wie aus \(\eta_2\eta_3=-1-\eta\equiv 0\Mod{\mathfrak{p}}\) hervorgeht; entweder ist \(\eta_1\equiv 1\), \(\eta_2\equiv 0\), \(\eta_3\equiv-1\), oder es ist \(\eta_1\equiv-1\), \(\eta_2\equiv-1\)\Sic{d171}, \(\eta_3\equiv 0\ (\text{mod }\mathfrak{p})\).}, woraus durch Substitution in die vorstehenden Ausdrücke für \(\eta^2\), \(\eta\eta_1\), \(\eta\eta_2\), \(\eta\eta_3\) sich \(\eta_1\equiv-1\), \(\eta_2\equiv-1\), \(\eta_3\equiv 1\Mod{\mathfrak{p}}\) ergiebt; zufolge (41) wird daher
\[\eta_0^0\equiv 0,\quad\eta_1^0\equiv-1,\quad\eta_2^0\equiv-1,\quad\eta_3^0\equiv+1\Mod{3}.\]
Ersetzt man ferner die in \(F_r(t)\) auftretenden Coefficienten \(\eta_r\), \(\eta_{r+2}\) resp. durch die nach \(\mathfrak{p}\) congruenten rationalen Zahlen \(\eta_r^0\), \(\eta_{r+2}^0\), so folgt aus (31)
\[P_r(t)\equiv t^3-\eta_r^0t^2+\eta_{r+2}^0t-1\Mod{3},\]
und durch wirkliche Ausführung der Multiplication bestätigt sich die Congruenz (33). Setzt man endlich
\[\varrho=\theta^3-\theta-1\equiv P_0(\theta)\Mod{3},\]
so ist \(\mathfrak{p}\) der grösste gemeinschaftliche Theiler von 3 und \(\mathfrak{o}\varrho\); allein in unserem Falle erkennt man leicht (nach \Go{de-V94-s180}{§. 180}), dass \(\mathfrak{p}=\mathfrak{o}\eta\), also auch \(\mathfrak{p}_r=\mathfrak{o}\eta_r\) ist, weil \(\eta\) durch \(\mathfrak{p}\) theilbar, und ausserdem \(\eta\eta_1\eta_2\eta_3=3\), mithin \(N(\eta)=3^3=N(\mathfrak{p})\) ist. Es muss folglich \(\varrho\) durch \(\eta\) theilbar sein; in der That findet man
\[\varrho=\eta\theta^2(\theta+1)(\theta^4+1),\]
woraus sich sogar ergiebt, dass zufällig \(\varrho\) mit \(\eta\) associirt, also auch \(\mathfrak{o}\varrho=\mathfrak{p}\) ist.~---

Nach dieser Abschweifung kehren wir zu unserem obigen, in den Gleichungen (6), (10), (27), (28) enthaltenen Hauptresultate zurück, welches ausreicht, um mit Hülfe der im vorigen Paragraphen entwickelten Principien einen geschlossenen Ausdruck für die \emph{Anzahl \(h\) der Idealclassen} zu gewinnen. Diese Untersuchung ist ebenfalls von \Name{Kummer} zuerst durchgeführt\Fn{Das\Sic{d134} auch \Name{Dirichlet} dieselbe Aufgabe, aber in anderer Einkleidung gelöst hat, berichtet \Name{Kummer} in seiner ausgezeichneten \emph{Gedächtnissrede auf Gustav Peter Lejeune-Dirichlet} (1860, S. 21 bis 22) mit den Worten: „Für diejenigen zerlegbaren Formen höherer Grade, deren lineäre Factoren keine anderen Irrationalitäten, als Einheitswurzeln für einen Primzahl-Exponenten, enthalten, hat \Name{Dirichlet} während seines Aufenthalts in Italien die Klassenanzahl bestimmt, aber er hat von dieser Arbeit leider nichts veröffentlicht.“}, und \NFolio{V94}{624}sie bietet die überraschendsten Beziehungen zu dem Satze über die arithmetische Progression dar (Supplement VI). Wir setzen, wie im vorigen Paragraphen,
\[\Omega(s)=\sum N(\mathfrak{a})^{-s}=\prod(1-N(\mathfrak{p})^{-s})^{-1}\tag{45}\]
und untersuchen das Verhalten dieser Function für unendlich kleine positive Werthe der Variabelen \(s-1\). Da \(m\) nur durch ein einziges Primideal ersten Grades, und jede andere Primzahl \(p\), wenn sie zum Exponenten \(f\) gehört, durch \(e\) verschiedene Primideale vom Grade \(f\) theilbar ist, wo \(ef=m-1\), so erhalten wir
\[\Omega(s)=(1-m^{-s})^{-1}\prod(1-p^{-sf})^{-e},\]
wo das Product auf alle von \(m\) verschiedenen Primzahlen \(p\) zu erstrecken ist. Der allgemeine Factor dieses Productes lässt sich in folgender Weise umformen. Bezeichnet man, wenn \(m-1\) wieder \(=2\nu\) gesetzt wird, mit \(\alpha\) alle Wurzeln der Gleichung
\[\alpha^{2\nu}=1,\tag{46}\]
ferner mit \(\gamma\) eine primitive Wurzel derselben Gleichung, so ist
\[\alpha=1,\gamma,\gamma^2\ldots\gamma^{2\nu-1};\]
da nun der Index \(p'\) mit \(2\nu\) den grössten gemeinschaftlichen Theiler \(e\) hat, so ist \(\gamma^{p'}\) eine Wurzel \(\delta\) der Gleichung \(\delta^f=1\), und zwar eine primitive; mithin tritt \emph{jede} Wurzel \(\delta\) dieser Gleichung unter den \(2\nu\) Zahlen
\[\alpha^{p'}=1,\quad\gamma^{p'},\quad\gamma^{2p'}\ldots\gamma^{(2\nu-1)p'}\]
genau \(e\) mal auf, und hieraus folgt unmittelbar, dass
\[(1-p^{-sf})^e=\prod(1-\alpha^{p'}p^{-s})\]
ist, wo das Productzeichen sich auf alle \(\alpha\) bezieht. Man erhält daher
\[\Omega(s)=(1-m^{-s})^{-1}\prod(1-\alpha^{p'}p^{-s})^{-1},\]
und dieses Product, in welchem \(\alpha\) und \(p\) alle ihre Werthe durchlaufen müssen, hat, so lange \(s>1\) ist, einen von der Anordnung der Factoren unabhängigen Werth. Bezeichnet man mit \(L(\alpha)\) das Product aller derjenigen Factoren, welche allen Werthen von \(p\), aber einem bestimmten Werthe \(\alpha\) entsprechen, so ist folglich
\[\Omega(s)=(1-m^{-s})^{-1}\prod L(\alpha),\tag{47}\] \NFolio{V94}{625}wo das Productzeichen sich auf alle \(\alpha\) bezieht, und hierin ist nach früheren Sätzen (§§. 132, 133)
\[L(\alpha)=\prod(1-\alpha^{p'}p^{-s})^{-1}=\sum\alpha^{z'}z^{-s},\tag{48}\]
wo \(z\) alle natürlichen Zahlen durchläuft, die nicht durch \(m\) theilbar sind, und wo \(z'\) wieder den Index von \(z\) bedeutet.

Wenn nun die Variabele \(s\) abnehmend sich dem Grenzwerthe 1 nähert, so wächst die Function \(L(1)\) über alle Grenzen und zwar so, dass
\[\lim(s-1)(1-m^{-s})^{-1}L(1)=1\tag{49}\]
wird (§. 117). Ist aber \(\alpha\) verschieden von 1, also eine Wurzel der Gleichung
\[\frac{\alpha^{2\nu}-1}{\alpha-1}=1+\alpha+\alpha^2+\cdots+\alpha^{2\nu-1}=0,\tag{50}\]
so nähert sich, wie wir früher (§. 134) gesehen haben, die Function \(L(\alpha)\) einem endlichen Grenzwerth; da nämlich, wenn die Glieder der Reihe (48) nach wachsenden \(z\) geordnet werden, die Summe von je \(2\nu\) auf einander folgenden Coefficienten \(\alpha^{z'}\) zufolge (50) verschwindet, so convergirt (nach §. 101) diese Reihe für alle \emph{positiven} Werthe von \(s\), und sie ist zugleich eine stetige Function von \(s\); setzt man daher bei dieser Anordnung der Glieder
\[L^0(\alpha)=\sum\alpha^{z'}z^{-1},\tag{51}\]
so ist \(L^0(\alpha)\) endlich und zugleich der Grenzwerth von \(L(\alpha)\). Bis zu diesem Puncte war es leicht, das Verhalten der Reihen \(L(\alpha)\) an der Stelle \(s=1\) zu ergründen; bei dem Beweise des Satzes über die arithmetische Progression musste aber ausserdem gezeigt werden, dass der Grenzwerth \(L^0(\alpha)\) stets von Null verschieden ist, und dies verursachte damals erhebliche Schwierigkeiten. Es ist daher von hohem Interesse, dass dieselbe Thatsache jetzt als eine unmittelbare Folge unserer Untersuchung über die Anzahl \(h\) der Idealclassen erscheint\Fn{Genau dasselbe gilt auch, wenn die Differenz \(m\) der arithmetischen Progression eine zusammengesetzte Zahl ist.}. In der That, da im vorigen Paragraphen allgemein gezeigt ist, dass
\[\lim(s-1)\Omega(s)=gh\]
ist, wo \(g\) einen bestimmten, von Null verschiedenen Werth bedeutet, so erhalten wir zufolge (47) und (49) für unseren Fall
\[gh=\prod L^0(\alpha),\tag{52}\] \NFolio{V94}{626}und da \(h\) immer eine positive ganze Zahl, niemals \(=0\) ist, so kann auch keiner der endlichen Factoren \(L^0(\alpha)\) verschwinden, w. z. b. w.

Nachdem wir auf diesen Zusammenhang unserer Untersuchung mit dem Beweise des Satzes über die arithmetische Progression aufmerksam gemacht haben, wollen wir, was für den letzteren kein weiteres Interesse darbot, die Werthe \(L^0(\alpha)\) in geschlossener Form darstellen. Setzt man, wenn \(x\) eine Variabele bedeutet, zur Abkürzung
\[(\alpha,x)=\sum\alpha^{r'}x^r,\tag{53}\]
wo \(r\) die Werthe \(1,2,3\ldots m-1\) durchlaufen soll, und verfährt man wie damals (§. 134 oder §. 103), indem man in (51) die Grössen \(z^{-1}\) durch bestimmte Integrale ersetzt und die mit (50) übereinstimmende Gleichung
\[(\alpha,1)=0\tag{54}\]
berücksichtigt, so erhält man zunächst
\[L^0(\alpha)=\int_0^1\frac{(\alpha,x)}{1-x^m}\frac{dx}{x}.\tag{55}\]
Da nun
\[x^m-1=(x-1)\prod(x-\theta_s)\]
ist, wo \(s\) ein vollständiges Restsystem nach dem Modul \(2\nu\) durchläuft, so ergiebt sich mit Rücksicht auf (54) durch Zerlegung in Partialbrüche
\[\frac{(\alpha,x)}{x(1-x^m)}=-\frac{1}{m}\sum\frac{(\alpha,\theta_s)}{x-\theta_s}.\]
Hierin lassen sich die Zähler sämmtlich auf \((\alpha,\theta)\) zurückführen; da nämlich \(\theta_s^r=\theta_{s+r'}\) ist, so folgt
\[(\alpha,\theta_s)=\sum\alpha^{r'}\theta_{s+r'},\]
wo \(r'\) ein beliebiges Restsystem nach dem Modul \(2\nu\) zu durchlaufen hat; man darf daher \(r'\) durch \(r'-s\) ersetzen, und erhält so die in der Theorie der Kreistheilung wohlbekannte Relation
\[(\alpha,\theta_s)=\alpha^{-s}\sum\alpha^{r'}\theta_{r'}=\alpha^{-s}(\alpha,\theta).\tag{56}\]
Mithin ist
\[\frac{(\alpha,x)}{x(1-x^m)}=-\frac{(\alpha,\theta)}{m}\sum\frac{\alpha^{-s}}{x-\theta_s},\]
und hierdurch geht die Gleichung (55) in die folgende über
\NFolio{V94}{627}\[L^0(\alpha)=-\frac{(\alpha,\theta)}{m}\sum\alpha^{-s}\int_0^1\frac{dx}{x-\theta_s};\]
es ist ferner
\[\int_0^1\frac{dx}{x-\theta_s}=\log\left(\frac{1-\theta_s}{-\theta_s}\right)=\log(1-\theta_s^{-1})=\log\mu_{s+\nu},\]
und dieser Logarithme ist (nach §. 103, S. 262) dadurch \emph{vollständig bestimmt}, dass sein imaginärer Bestandtheil zwischen den Grenzen \(\pm 1/2\pi i\) liegt. Setzen wir daher zur Abkürzung
\[\psi(\alpha)=-\sum\alpha^{-s}\log\mu_{s+\nu},\tag{57}\]
wo \(s\) ein vollständiges Restsystem nach dem Modul \(2\nu\) durchläuft, so erhalten wir das Resultat
\[L^0(\alpha)=\frac{1}{m}(\alpha,\theta)\psi(\alpha).\tag{58}\]

Um nun, wie es die Gleichung (52) verlangt, das Product der Grössen \(L^0(\alpha)\) für alle Wurzeln \(\alpha\) der Gleichung (50) zu bilden, beginnen wir mit dem Factor \((\alpha,\theta)\) und benutzen hierbei den Hülfssatz
\[(\alpha,\theta)(\alpha^{-1},\theta)=m\alpha^\nu=\pm m;\tag{59}\]
derselbe ergiebt sich leicht aus (56), wenn man mit \(\theta_s\) multiplicirt, \(s\) ein Restsystem nach dem Modul \(2\nu\) durchlaufen lässt und die Summe bildet; man erhält auf diese Weise zunächst
\[(\alpha,\theta)(\alpha^{-1},\theta)=\sum(\alpha,\theta_s)\theta_s=\sum\alpha^u\theta_{s+u}\theta_s=\sum\alpha^u(\theta\theta_u)_s,\]
wo \(u\) ebenfalls ein solches Restsystem durchläuft; je nachdem nun \(u\) mit \(\nu\) congruent ist oder nicht, ist \(\theta\theta_u=1\) oder conjugirt mit \(\theta\), und folglich ist die nach \(s\) genommene Summe \(\sum(\theta\theta_u)_s\) im ersten Falle \(=2\nu=m-1\), in allen übrigen Fällen aber \(=\sum\theta_s=-1\), woraus mit Rücksicht auf (50) der zu beweisende Satz (59) unmittelbar folgt. Für \(\alpha=-1\) ergiebt sich
\[(-1,\theta)^2=m(-1)^\nu,\]
also
\[(-1,\theta)=\sum(-1)^{r'}\theta^r=\sum\left(\frac{r}{m}\right)\theta^r=i^{\nu^2}\sqrt{m},\tag{60}\]
und hierin ist (nach §. 115) die Quadratwurzel \emph{positiv}, wenn, was wir von jetzt ab festsetzen wollen,
\[\theta=e^{\frac{2\pi i}{m}}\tag{61}\] \NFolio{V94}{628}genommen wird. Da nun die Wurzeln \(\alpha\) der Gleichung (50) aus der Zahl \(-1\) und \((\nu-1)\) Paaren von der Form \(\alpha\), \(\alpha^{-1}\) bestehen, so folgt aus (59) und (60) bei gehöriger Beachtung der Factoren \(\alpha^\nu\) das Resultat
\[\prod(\alpha,\theta)=i^\nu m^{\nu-1}\sqrt{m}.\tag{62}\]

Wir wenden uns jetzt zu der näheren Betrachtung des in (58) ferner auftretenden Factors \(\psi(\alpha)\), welcher einen wesentlich verschiedenen Charakter besitzt, je nachdem \(\alpha^\nu=+1\) oder \(=-1\) ist; wir behandeln zuerst den Fall
\[\alpha^\nu=-1.\tag{63}\]
Ersetzt man in (57) den Summations-Buchstaben \(s\) durch \(s-\nu\) und nimmt das Mittel aus dem so entstehenden und dem ursprünglichen Ausdruck, so erhält man
\[\psi(\alpha)=\frac{1}{2}\sum\alpha^{-s}\log\left(\frac{\mu_s}{\mu_{s+\nu}}\right),\]
wo zufolge der obigen Bemerkung die Logarithmen so zu nehmen sind, dass ihr imaginärer Theil zwischen den Grenzen \(\pm\pi i\) liegt; setzt man nun wieder \(s=r'\) und unterwirft \(r\) der Bedingung \(0<r<m\), so ist
\[\frac{\mu_s}{\mu_{s+\nu}}=\frac{1-\theta^r}{1-\theta^{-r}}=-\theta^r=e^{\pi i\left(\frac{2r}{m}-1\right)},\]
mithin
\[\log\left(\frac{\mu_s}{\mu_{s+\nu}}\right)=\pi i\left(\frac{2r}{m}-1\right).\]
Setzt man daher zur Abkürzung
\[\varphi(\alpha)=-\sum r\alpha^{-r'},\tag{64}\]
wo \(r\) die Werthe \(1,2,3\ldots(m-1)\) zu durchlaufen hat, so erhält man mit Rücksicht auf (50) das Resultat
\[\psi(\alpha)=-\frac{\pi i}{m}\varphi(\alpha).\tag{65}\]

Offenbar ist \(\varphi(\alpha)\) eine ganze algebraische Zahl; bezieht man daher das Productzeichen \(\prod'\) auf alle Wurzeln \(\alpha\) der Gleichung (63), so ist \(\prod'\varphi(\alpha)\) als symmetrische Function dieser Wurzeln\Fn{Will man sich hierauf nicht berufen, so leuchtet doch ein, dass das fragliche Product rational ist, weil man es als eine Norm oder als ein Product mehrerer Normen in denjenigen Körpern ansehen kann, welche den Wurzeln der Gleichung (63) entsprechen.} \NFolio{V94}{629}eine ganze \emph{rationale} Zahl, und wir wollen zeigen, dass dieselbe positiv und ausserdem durch \((2m)^{\nu-1}\) theilbar ist. Das Erstere leuchtet sofort ein, wenn \(\nu\) gerade ist, weil in diesem Falle die Wurzeln der Gleichung (63) aus imaginären Paaren von der Form \(\alpha\), \(\alpha^{-1}\) bestehen; ist ferner \(\nu\) ungerade, also \(m\equiv 3\Mod{4}\), so tritt ausser solchen Paaren noch die reelle Wurzel \(\alpha=-1\) auf, also auch der reelle Factor
\[\varphi(-1)=-\sum r(-1)^{-r'}=-\sum\left(\frac{r}{m}\right)r,\]
welcher aber nach einer früheren Untersuchung (§. 104, S. 264) einen positiven Werth hat. Um auch die zweite Behauptung zu erweisen, bilden wir das Product
\[c\varphi(\alpha)=-\alpha\sum(cr)\alpha^{-(cr)'},\]
wo \(c\) wieder die Basis unseres Index-Systems bedeutet; reducirt man hierin die Producte \(cr\) auf ihre kleinsten positiven Reste nach \(m\), so stimmen dieselben im Complex wieder mit den Zahlen \(r\) überein, woraus offenbar folgt, dass \((c-\alpha)\varphi(\alpha)\) durch \(m\) theilbar, mithin
\[\prod'(c-\alpha).\prod'\varphi(\alpha)\equiv 0\Mod{m^\nu}\]
ist; hierin ist der erste Factor
\[\prod'(c-\alpha)=c^\nu+1\equiv 0\Mod{m};\]
wählt man aber die Zahl \(c\) so, dass sie eine primitive Wurzel auch von \(m^2\) wird (§. 128), so ist \(c^{2\nu}-1\) und folglich auch \(c^\nu+1\) nicht durch \(m^2\) theilbar, und hieraus folgt, dass \(\prod'\varphi(\alpha)\) durch \(m^{\nu-1}\) theilbar ist\Fn{Natürlich ist dies Resultat von der bei dem Beweise gemachten speciellen Annahme über \(c\) gänzlich unabhängig.}. Ganz ähnlich ergiebt sich die Theilbarkeit durch \(2^{\nu-1}\); durchläuft nämlich \(u\) diejenigen \(\nu\) Werthe \(r\), deren Indices \(u'\equiv 0,-1,-2\cdots-(\nu-1)\Mod{2\nu}\) sind, so durchläuft die Zahl \((m-u)\), deren Index \(\equiv u'+\nu\Mod{2\nu}\), die übrigen Werthe \(r\), und man erhält
\[\varphi(\alpha)=-\sum(2u-m)\alpha^{-u'};\]
da aber
\[\sum\alpha^{-u'}=1+\alpha+\cdots+\alpha^{\nu-1}=\frac{1-\alpha^\nu}{1-\alpha}=\frac{2}{1-\alpha},\]
also
\[\varphi(\alpha)=\frac{2m}{1-\alpha}-2\sum u\alpha^{-u'}\] \NFolio{V94}{630}ist, so folgt, dass \((1-\alpha)\varphi(\alpha)\) durch 2 theilbar ist, und hieraus ergiebt sich, dass \(\prod'\varphi(\alpha)\) durch \(2^{\nu-1}\) theilbar ist, weil \(\prod'(1-\alpha)=1^\nu+1=2\) ist. Nachdem hiermit unsere obigen Behauptungen bewiesen sind, können wir
\[\prod'\varphi(\alpha)=(2m)^{\nu-1}a\tag{66}\]
setzen, wo \(a\) eine \emph{natürliche Zahl}\Fn{Dieselbe ist von Kummer mit \(P'(m)\) bezeichnet.} bedeutet, und hiermit ergiebt sich zugleich
\[\prod'\psi(\alpha)=\frac{(-2\pi i)^\nu a}{2m}.\tag{67}\]

Wir haben jetzt den Ausdruck \(\psi(\alpha)\) für den zweiten Fall zu untersuchen, in welchem \(\alpha^\nu=+1\) oder vielmehr
\[\frac{\alpha^\nu-1}{\alpha-1}=1+\alpha+\alpha^2+\cdots+\alpha^{\nu-1}=0\tag{68}\]
ist (im Falle \(m=3\), \(\nu=1\) giebt es keine solche Zahl \(\alpha\), also auch keinen solchen Factor \(\psi(\alpha)\)). Lässt man \(u\) ein vollständiges Restsystem nach dem Modul \(\nu\) durchlaufen, so bilden diese Zahlen \(u\) in Verbindung mit den Zahlen \(u+\nu\) ein vollständiges System von incongruenten Zahlen \(s\) in Bezug auf den Modul \(2\nu\), und aus der Definition (57) folgt daher in unserem Falle
\[\psi(\alpha)=-\sum\alpha^{-u}\log(\mu_u\mu_{u+\nu}),\tag{69}\]
wo die imaginären Theile der Logarithmen wieder zwischen den Grenzen \(\pm\pi i\) liegen; da aber die Producte \(\mu_u\mu_{u+\nu}\) positiv sind, so folgt hieraus, dass die Logarithmen \emph{reell} sind. Bezieht sich nun das Productzeichen \(\prod''\) auf alle Wurzeln \(\alpha\) der Gleichung (68), so ergiebt sich zunächst, dass \(\prod''\psi(\alpha)\) \emph{positiv} ist; dies leuchtet sofort ein, wenn \(\nu\) ungerade ist, weil in diesem Falle die genannten Wurzeln aus imaginären Paaren von der Form \(\alpha\), \(\alpha^{-1}\) bestehen; ist ferner \(\nu\) gerade, also \(m\equiv 1\Mod{4}\), so tritt ausser solchen Paaren noch die reelle Wurzel \(\alpha=-1\) auf, also auch der reelle Factor
\[\psi(-1)=-\sum(-1)^{-s}\log\mu_{s+\nu}=-\sum\left(\frac{r}{m}\right)\log(1-\theta^{-r}),\]
welcher aber nach einer früheren Untersuchung (§. 104, S. 267) einen positiven Werth hat. Setzt man nun nach Belieben
\[\tau=\frac{\mu_1}{\mu}\text{ oder }=\frac{(\mu\theta^\nu)_1}{\mu\theta^\nu},\tag{70}\] \NFolio{V94}{631}welcher letztere Werth der Bedingung \(\tau_\nu=\tau\) genügt, also \emph{reell} ist, so ist \(\tau\) eine \emph{Einheit} in \(\Omega\), weil \(\mu\) und \(\mu_1\) associirt sind, und wir wollen beweisen, dass das positive Product
\[\prod''\psi(\alpha)=T'\tag{71}\]
ist, wo \(T'\) den \emph{Regulator} des aus den \(\nu-1\) conjugirten Einheiten
\[\tau_0,\tau_1\ldots\tau_{\nu-2}\tag{72}\]
bestehenden Systems \(T\) bedeutet (S. 597).

Hierzu setzen wir im Anschluss an die in \Go{de-V94-s183}{§. 183} (S. 596) eingeführte Bezeichnung den reellen Logarithmus
\[\log(\omega_u\omega_{u+\nu})=l_u(\omega),\tag{73}\]
wo \(u\) auch durch jede nach \(\nu\) congruente Zahl ersetzt werden darf; dann ist allgemein
\[l_u(\omega_v)=l_{u+v}(\omega),\]
und wenn man zur Abkürzung
\[l_u(\mu)=\lambda_u\]
setzt, so folgt aus (70)
\[l_u(\tau_v)=l_{u+v}\left(\frac{\mu_1}{\mu}\right)=\lambda_{u+v+1}-\lambda_{u+v}.\]
Multiplicirt man nun das Product der \(\nu-1\) Factoren
\[\psi(\alpha)=-\sum\lambda_u\alpha^{-u}\]
noch mit dem von Null verschiedenen Factor
\[\psi(1)=-(\lambda_0+\lambda_1+\cdots+\lambda_{\nu-1})=-\log N(\mu)=-\log m,\]
so wird nach einem sehr bekannten Satze\Fn{Vergl. \emph{Baltzer: Theorie und Anwendung der Determinanten}, §. 11, 2. (vierte Auflage, 1875).} der Determinanten-Theorie das Product
\[\begin{aligned}\psi(1)\prod''\psi(\alpha)&=(-1)^\nu\begin{vmatrix}\lambda_0,&\lambda_1&\ldots&\lambda_{\nu-2},&\lambda_{\nu-1}\\ \lambda_{\nu-1},&\lambda_0&\ldots&\lambda_{\nu-3},&\lambda_{\nu-2}\\ \hdotsfor{5}\\ \lambda_2,&\lambda_3&\ldots&\lambda_0,&\lambda_1\\ \lambda_1,&\lambda_2&\ldots&\lambda_{\nu-1},&\lambda_0\end{vmatrix}\\ &=\begin{vmatrix}\lambda_1-\lambda_0,&\lambda_2-\lambda_1&\ldots&\lambda_{\nu-1}-\lambda_{\nu-2},&-\lambda_{\nu-1}\\ \lambda_0-\lambda_{\nu-1},&\lambda_1-\lambda_0&\ldots&\lambda_{\nu-2}-\lambda_{\nu-3},&-\lambda_{\nu-2}\\ \hdotsfor{5}\\ \lambda_3-\lambda_2,&\lambda_4-\lambda_3&\ldots&\lambda_1-\lambda_0,&-\lambda_1\\ \lambda_2-\lambda_1,&\lambda_3-\lambda_2&\ldots&\lambda_0-\lambda_{\nu-1},&-\lambda_0\end{vmatrix}\end{aligned}\]
\NFolio{V94}{632}\[=\begin{vmatrix}l_0(\tau_0),&l_0(\tau_1)&\ldots&l_0(\tau_{\nu-2}),&-\lambda_{\nu-1}\\ l_{\nu-1}(\tau_0),&l_{\nu-1}(\tau_1)&\ldots&l_{\nu-1}(\tau_{\nu-2}),&-\lambda_{\nu-2}\\ \hdotsfor{5}\\ l_2(\tau_0),&l_2(\tau_1)&\ldots&l_2(\tau_{\nu-2}),&-\lambda_1\\ l_1(\tau_0),&l_1(\tau_1)&\ldots&l_1(\tau_{\nu-2}),&-\lambda_0\end{vmatrix}\]
und da diese Determinante (nach \Go{de-V94-s183}{§. 183}, S. 597) gleich \(\psi(1)T'\) ist, so ergiebt sich hieraus die zu beweisende Gleichung (71).

Bezeichnet man nun wieder mit \(S\) ein System von \(\nu-1\) \emph{Fundamentaleinheiten}, und mit \(\sigma\) die in der entsprechenden Gruppe \((S)\) enthaltenen Einheiten, so lässt sich jede Einheit \(\tau_0\), \(\tau_1\ldots\tau_{\nu-2}\) in die Form \(\varrho\sigma\) setzen, wo \(\varrho\) eine der \(r\) reducirten Einheiten bedeutet und eine Wurzel der Gleichung \(\varrho^r=1\) ist; man kann folglich die positive Grösse
\[T'=bS'\tag{74}\]
setzen, wo \(S'\) den positiven Regulator des Systems \(S\), und \(b\) eine \emph{natürliche Zahl}\Fn{Zur Bestimmung dieser Zahl nach (74) ist die Kenntniss eines Fundamentalsystems \(S\) erforderlich, welches aber bis jetzt, selbst in den einfachsten Fällen, nur durch äusserst beschwerliche Rechnungen zu erlangen ist.} bedeutet (\Go{de-V94-s183}{§. 183}, 8). Unter den \(r\) reducirten Einheiten \(\varrho\) befinden sich jedenfalls die \(2m\) Einheiten
\[\pm 1,\pm\theta,\pm\theta^2\ldots\pm\theta^{m-1},\]
weil ihre in Bezug auf \(S\) genommenen \emph{Exponenten} sämmtlich verschwinden, und da \((-\theta)^r=1\) sein muss, so ist \(r\) jedenfalls theilbar durch \(2m\). Wir wollen nun zeigen, dass \(r=2m\) ist, dass also ausser den genannten keine andere Einheitswurzel \(\varrho\) in \(\Omega\) existirt. Dies ist eigentlich eine unmittelbare Folge der allgemeinen Gesetze, welche die algebraische Verwandtschaft der Körper beherrschen, auf die wir uns hier jedoch nicht berufen wollen. Zu demselben Ziele gelangt man leicht, wenn man gemäss (7) die ganze Zahl \(\varrho=F(\theta)\) setzt, woraus \(\varrho^{-1}=F(\theta^{-1})\) folgt, und die Gleichung \(F(\theta)F(\theta^{-1})=1\) nach Ausführung der Multiplication näher untersucht. Wir ziehen hier aber folgenden Weg vor, bei welchem wir uns auf die Theorie der Ideale stützen. Ist \(p\) irgend eine in \(r\) aufgehende Primzahl, und \(pq\) die höchste Potenz von \(p\), welche in \(r\) aufgeht, so befinden sich unter den Wurzeln \(\varrho\) der Gleichung \(\varrho^r=1\) auch die primitiven Wurzeln \(\varrho\) der Gleichung \(\varrho^{pq}=1\); bezeichnet man eine bestimmte von ihnen mit \(\varrho\), so sind alle in der Form \(\varrho^s\) enthalten, wo \(s\) alle \NFolio{V94}{633}durch \(p\) nicht theilbaren Zahlen durchläuft, die nach dem Modul \(pq\) incongruent sind, und wenn \(t\) eine Variabele bedeutet, so ist (nach §. 139)
\[\frac{t^{pq}-1}{t^q-1}=\prod(t-\varrho^s).\]
Setzt man hierin \(t=1\), so ergiebt sich, wie im Anfange dieses Paragraphen, dass
\[p=\delta(1-\varrho)^{(p-1)q}\]
ist, wo \(\delta\) eine Einheit bedeutet; ist daher \(\mathfrak{p}\) ein in \(p\) aufgehendes Primideal, so geht \(\mathfrak{p}\) auch in \(1-\varrho\) auf, und folglich ist \(p\) durch \(\mathfrak{p}^{(p-1)q}\) theilbar. Wenn nun \(p\) von \(m\) verschieden ist, so ist \(p\), wie wir oben gesehen haben, durch kein Quadrat eines Primideals theilbar, und folglich muss \((p-1)q=1\), also \(p=2\), \(q=1\) sein; mithin ist \(r\) durch keine von \(m\) verschiedene ungerade Primzahl, und auch nicht durch 4 theilbar; und ebenso ergiebt sich für den Fall \(p=m\), dass \(q=1\) ist, also \(r\) nicht durch \(m^2\) theilbar sein kann, weil \(\mathfrak{o}m\) die \((m-1)^{\text{te}}\) Potenz eines Primideals ist. Da nun \(r\), wie oben bemerkt, durch \(2m\) theilbar ist, so folgt hieraus offenbar, dass
\[r=2m\tag{75}\]
ist, wie behauptet war. Behält daher \(E\) dieselbe Bedeutung, wie in den beiden vorhergehenden Paragraphen, so ist
\[S'=2mE,\tag{76}\]
und folglich\Fn{Offenbar ist \(2mb\) die Anzahl der in Bezug auf das System \(T\) reducirten Einheiten.}
\[\prod''\psi(\alpha)=2mbE.\tag{77}\]

Durch Zusammensetzung der in (58), (62), (67) und (77) erhaltenen Resultate ergiebt sich nun leicht der Werth des auf alle Wurzeln \(\alpha\) der Gleichung (50) ausgedehnten Productes
\[\prod L^0(\alpha)=\frac{1}{m^{2\nu-1}}\prod(\alpha,\theta)\prod'\psi(\alpha)\prod''\psi(\alpha),\]
und hierdurch nimmt die Gleichung (52) mit Rücksicht auf (9) folgende Form an
\[gh=\frac{(2\pi)^\nu Eab}{m^{\nu-1}\sqrt{m}}=\frac{(2\pi)^\nu Eab}{\sqrt{(D)}};\tag{78}\]
da ferner (nach \Go{de-V94-s184}{§. 184}, II)
\[g=\frac{(2\pi)^\nu E}{\sqrt{(D)}}\tag{79}\] \NFolio{V94}{634}ist, so erhalten wir das von Kummer gefundene Endresultat
\[h=ab,\tag{80}\]
wo \(a\), \(b\) natürliche Zahlen bedeuten, die durch die Gleichungen (66) und (74) definirt sind.

\Head{\SecMark{V94-s186}{§ 186}§. 186.}
Als zweites und letztes Beispiel, auf welches wir unsere allgemeine Idealtheorie anwenden wollen, wählen wir das der \emph{quadratischen Körper}, weil dasselbe mit dem Hauptgegenstande dieses Werkes, der Theorie der binären quadratischen Formen, im engsten Zusammenhange steht. Wir haben schon früher (\Go{de-V94-s175}{§. 175}) die Grundzahl \(D\) eines solchen Körpers \(\Omega\) bestimmt und gezeigt, dass, wenn
\[\theta=\frac{D+\sqrt{D}}{2},\quad\mathfrak{o}=[1,\theta]\tag{1}\]
gesetzt wird, \(\mathfrak{o}\) das System aller in \(\Omega\) enthaltenen ganzen Zahlen ist. Um nun alle Primideale dieses Körpers zu finden, erinnern wir wieder daran, dass zu jedem solchen Ideal \(\mathfrak{p}\) eine bestimmte, durch \(\mathfrak{p}\) theilbare natürliche Primzahl \(p\) gehört, welche von allen durch \(\mathfrak{p}\) theilbaren natürlichen Zahlen die kleinste ist, woraus unmittelbar folgt, dass die \(p\) Zahlen \(0,1,2\ldots(p-1)\) jedenfalls incongruent nach \(\mathfrak{p}\) sind; da ferner \(N(\mathfrak{p})\) ein Divisor von \(p^2=N(p)\), also entweder \(=p\) oder \(=p^2\) ist, so ist \(\mathfrak{p}\) ein Ideal ersten oder zweiten Grades, und es leuchtet ein, dass im ersten Falle \(\mathfrak{o}p=\mathfrak{p}\mathfrak{p}'\), also ein Product von zwei Primidealen ersten Grades, im zweiten Falle aber \(\mathfrak{o}p=\mathfrak{p}\) ein Primideal zweiten Grades ist, also \(p\) auch im Körper \(\Omega\) den Charakter einer Primzahl behält. Wir wollen nun beweisen, dass der erste oder zweite Fall eintritt, je nachdem \(D\) \emph{quadratischer Rest oder Nichtrest von} \(4p\) ist.

In der That, nehmen wir an, es finde der erste Fall \(\mathfrak{o}p=\mathfrak{p}\mathfrak{p}'\) statt, so bilden, weil \((\mathfrak{o},\mathfrak{p})=N(\mathfrak{p})=p\) ist, die Zahlen \(0,1,2\ldots(p-1)\) ein vollständiges Restsystem nach \(\mathfrak{p}\), und folglich giebt es eine \emph{rationale} Zahl \(t\), welche der Bedingung
\[t\equiv\theta\Mod{\mathfrak{p}}\tag{2}\]
genügt; setzt man daher, indem man (wie in \Go{de-V94-s175}{§. 175}) die zu einer Zahl \(\omega\) conjugirte Zahl mit \(\omega'\) bezeichnet,
\NFolio{V94}{635}\[\pi=\theta-t=\frac{r+\sqrt{D}}{2},\quad\pi'=\theta'-t=\frac{r-\sqrt{D}}{2},\tag{3}\]
\[N(\pi)=\pi\pi'=\frac{r^2-D}{4},\tag{4}\]
wo
\[r=D-2t\tag{5}\]
ebenfalls eine ganze rationale Zahl bedeutet, so ist \(\pi\) durch \(\mathfrak{p}\), mithin \(N(\pi)\) durch \(N(\mathfrak{p})\), also durch \(p\) theilbar, und hieraus folgt, dass
\[r^2\equiv D\Mod{4p},\tag{6}\]
also \(D\) quadratischer Rest von \(4p\) ist. Umgekehrt, wenn die vorstehende Congruenz durch eine ganze rationale Zahl \(r\) befriedigt wird, so ist \(r\equiv D\Mod{2}\), und folglich sind die obigen, aus \(r\) oder \(t\) gebildeten Zahlen \(\pi\), \(\pi'\) \emph{ganze} Zahlen, deren Product durch \(p\) theilbar ist; da aber zufolge (1) keiner der beiden Factoren \(\pi\), \(\pi'\) durch \(p\) theilbar ist, so kann \(\mathfrak{o}p\) kein Primideal sein, und folglich ist \(\mathfrak{o}p\) gewiss ein Product von zwei Primidealen ersten Grades, womit unser Satz vollständig bewiesen ist.

Wir können noch hinzufügen, dass, wenn wir für den Fall \(\mathfrak{o}p=\mathfrak{p}\mathfrak{p}'\) die vorstehenden Bezeichnungen beibehalten, die Zahl \(\pi'\) immer durch \(\mathfrak{p}'\) theilbar ist. Da nämlich \(\pi\) durch \(\mathfrak{p}\), aber nicht durch \(p\) theilbar ist, so kann man \(\mathfrak{o}\pi=\mathfrak{p}\mathfrak{q}\) setzen, wo das Ideal \(\mathfrak{q}\) nicht durch \(\mathfrak{p}'\) theilbar ist; da ferner \(\pi\pi'\) durch \(p\), also \(\mathfrak{p}\mathfrak{q}\pi'\) durch \(\mathfrak{p}\mathfrak{p}'\), mithin \(\mathfrak{q}\pi'\) durch \(\mathfrak{p}'\) theilbar ist, so muss \(\pi'\) durch das Primideal \(\mathfrak{p}'\) theilbar sein, wie behauptet war\Fn{Man findet auch leicht, dass \(\mathfrak{p}=[p,\pi]\), \(\mathfrak{p}'=[p,\pi']\) ist, und wir empfehlen dem Leser, die Gleichung \(\mathfrak{p}\mathfrak{p}'=\mathfrak{o}p\) durch wirkliche Ausführung der Multiplication zu verificiren, wobei es darauf ankommt, den viergliedrigen Modul \([p^2,\penalty300 p\pi,\penalty300 p\pi',\penalty300 \pi\pi']\) nach \Go{de-V94-s172}{§. 172} auf einen zweigliedrigen zu reduciren (vergl. \Go{de-V94-s187}{§. 187}).}.

Es ist nun noch von Wichtigkeit zu untersuchen, unter welcher Bedingung die in diesem Falle auftretenden Factoren \(\mathfrak{p}\), \(\mathfrak{p}'\) mit einander identisch sind, also \(\mathfrak{o}p=\mathfrak{p}^2\) wird; da unter dieser Annahme beide Zahlen \(\pi\), \(\pi'\) durch \(\mathfrak{p}\) theilbar sind, so gilt dasselbe von der Zahl \(r=\pi+\pi'\), und da \(r\) \emph{rational} ist, so muss \(r\) auch durch \(p\) theilbar sein, woraus mit Rücksicht auf (6) folgt, \emph{dass \(p\) in \(D\) aufgeht.} Umgekehrt, wenn \(p\) eine in der Grundzahl \(D\) aufgehende Primzahl ist, so folgt zunächst, dass \(D\) auch quadratischer Rest von \(4p\) ist; ist nämlich \(p=2\), so ist \NFolio{V94}{636}\(D\) (nach \Go{de-V94-s175}{§. 175}) durch 4 theilbar, und folglich wird die Congruenz (6) durch \(r=0\) oder durch \(r=2\) befriedigt; ist aber \(p\) ungerade, so geschieht dasselbe durch \(r=0\) oder \(r=p\), je nachdem \(D\equiv 0\) oder \(\equiv 1\Mod{4}\) ist. Mithin ist \(\mathfrak{o}p\) ein Product von zwei Primidealen ersten Grades \(\mathfrak{p}\), \(\mathfrak{p}'\); behält man die obigen Bezeichnungen bei und berücksichtigt, dass \(r\) jedenfalls durch \(p\) theilbar ist, so folgt, dass die durch \(\mathfrak{p}\) theilbare Zahl \(\pi=r-\pi'\) auch durch \(\mathfrak{p}'\) theilbar ist; wäre nun \(\mathfrak{p}'\) verschieden von \(\mathfrak{p}\), so müsste \(\pi\) durch \(\mathfrak{p}\mathfrak{p}'\), also auch durch \(p\) theilbar sein, was nicht der Fall ist; mithin ist \(\mathfrak{p}'=\mathfrak{p}\), und folglich \(\mathfrak{o}p=\mathfrak{p}^2\). Wir können daher das Resultat unserer bisherigen Untersuchung so aussprechen:

\emph{Bedeutet \(p\) eine natürliche Primzahl, so ist \(\mathfrak{o}p\) stets und nur dann das Quadrat eines Primideals vom ersten Grade, wenn \(p\) in der Grundzahl \(D\) aufgeht; ist aber \(D\) nicht theilbar durch \(p\), so ist \(\mathfrak{o}p\) ein Product von zwei verschiedenen Primidealen ersten Grades, oder \(\mathfrak{o}p\) ist selbst ein Primideal zweiten Grades, je nachdem \(D\) quadratischer Rest oder Nichtrest von \(4p\) ist}\Fn{Hierzu bemerken wir Folgendes. Sind die Primideale eines Normalkörpers bekannt, so gilt dasselbe, wie demnächst an einem anderen Orte gezeigt werden soll, auch für jeden Divisor dieses Körpers. Nun ist, wie wir schon in der Schlussbemerkung zu \Go{de-V94-s175}{§. 175} gesagt haben, unser quadratischer Körper \(\Omega\) ein Divisor desjenigen Normalkörpers, welcher aus einer primitiven \(D^{\text{ten}}\) Wurzel der Einheit entspringt, und da die Ideale dieses Kreistheilungs-Körpers nach den in \Go{de-V94-s185}{§. 185} (S. 618) angegebenen Sätzen bekannt sind, so folgt daraus auch die Bestimmung der Ideale des quadratischen Körpers \(\Omega\), aber in einer anderen als der obigen Form, nämlich so, dass die Zerlegung von \(\mathfrak{o}p\) in Primideale sich unmittelbar aus der Zahlclasse ergiebt, welcher die Zahl \(p\) nach dem Modul \(D\) angehört. Aus der Vergleichung beider Formen ergiebt sich abermals ein Beweis des Reciprocitätssatzes.}.

Die Zahl \(p=2\) bietet den ersten, zweiten oder dritten Fall dar, je nachdem \(D\equiv 0\Mod{4}\), \(\equiv 1\Mod{8}\), oder \(\equiv 5\Mod{8}\) ist, und hieraus erklärt sich das eigenthümliche Verhalten der Zahl 2 in der Theorie der quadratischen Reste (§. 36). Ist \(p\) ungerade, so kommt, weil stets \(D^2\equiv D\Mod{4}\) ist, die Bedingung (6) darauf hinaus, dass \(D\) quadratischer Rest von \(p\) ist, und folglich wird der erste, zweite oder dritte Fall eintreten, je nachdem
\[\left(\frac{D}{p}\right)=0,\quad=+1,\text{ oder }=-1\] \NFolio{V94}{637}ist. Um aber \emph{alle} Fälle zusammenzufassen, wollen wir ein anderes Symbol einführen und
\[(D,p)=0,\quad=+1,\text{ oder }=-1\tag{7}\]
setzen, je nachdem die Primzahl \(p\) den ersten, zweiten oder dritten Fall darbietet; für jede ungerade Primzahl \(p\) ist daher
\[(D,p)=\left(\frac{D}{p}\right).\]
Wir definiren ferner
\[(D,1)=1,\tag{8}\]
und wenn
\[m=pp'p''\ldots\]
ein Product von beliebig vielen Primzahlen \(p\), \(p'\), \(p''\ldots\) ist, so setzen wir entsprechend
\[(D,m)=(D,p)(D,p')(D,p'')\ldots,\tag{9}\]
woraus der allgemeine Satz
\[(D,m'm'')=(D,m')(D,m'')\tag{10}\]
folgt\Fn{Eine erfolgreiche Verallgemeinerung dieses Symbols findet sich in der Abhandlung von \emph{H. Weber: Zahlentheoretische Untersuchungen aus dem Gebiete der elliptischen Functionen} (Nachr. v. d. Göttinger Ges. d. W., 18. Januar 1893).}.

Indem wir die bei der allgemeinen Untersuchung über die Anzahl \(h\) der Idealclassen benutzten Bezeichnungen beibehalten (\Go{de-V94-s184}{§. 184}), setzen wir
\[\Omega(s)=\sum N(\mathfrak{a})^{-s}=\prod(1-N(\mathfrak{p})^{-s})^{-1};\tag{11}\]
fassen wir die Factoren des Productes zusammen, welche von den verschiedenen in einer und derselben natürlichen Primzahl \(p\) aufgehenden Primidealen \(\mathfrak{p}\) herrühren, so ist dieser Beitrag gleich
\[(1-p^{-s})^{-1},\quad(1-p^{-s})^{-2},\quad(1-p^{-2s})^{-1},\]
je nachdem der erste, zweite oder dritte der obigen Fälle eintritt; mit Benutzung des eben eingeführten Symbols (7) kann man aber diese drei Ausdrücke in der gemeinschaftlichen Form des Productes
\[(1-p^{-s})^{-1}(1-(D,p)p^{-s})^{-1}\]
zusammenfassen, und hieraus folgt mit Rücksicht auf (10), dass
\[\begin{aligned}\Omega(s)&=\prod(1-p^{-s})^{-1}\prod(1-(D,p)p^{-s})^{-1}\\ &=\sum\frac{1}{m^s}\cdot\sum\frac{(D,m)}{m^s}\end{aligned}\tag{12}\] \NFolio{V94}{638}ist, wo \(m\) in jeder der beiden Summen alle natürlichen Zahlen durchlaufen muss. Multiplicirt man mit der positiven Grösse \(s-1\) und lässt dieselbe unendlich klein werden, so ergiebt sich hieraus
\[gh=\lim\sum\frac{(D,m)}{m^s},\tag{13}\]
wo \(g\) die frühere Bedeutung hat; ordnet man die Glieder der Reihe nach wachsenden \(m\), so folgt aus dem Reciprocitätssatze (vergl. §. 52), dass die Summe von je \((D)\) auf einander folgenden Coefficienten \((D,m)\) verschwindet; mithin convergirt die Reihe für alle positiven Werthe \(s\), und da sie zugleich eine stetige Function von \(s\) ist (§. 101), so erhalten wir
\[gh=\sum\frac{(D,m)}{m}.\tag{14}\]

Den Werth von \(g\) haben wir früher allgemein bestimmt (\Go{de-V94-s184}{§. 184}), aber er nimmt je nach dem Vorzeichen der Grundzahl \(D\) verschiedene Formen an. Ist \(D\) \emph{negativ}, so ist \(\nu=1\), und \(E\) ist der umgekehrte Werth der Anzahl \(r\) aller in \(\Omega\) enthaltenen Einheiten, welche \(=6\) für \(D=-3\), \(=4\) für \(D=-4\), und \(=2\) in allen anderen Fällen ist; es wird daher
\[g=\frac{2\pi}{r\sqrt{-D}},\]
mithin
\[h=\frac{r\sqrt{-D}}{2\pi}\sum\frac{(D,m)}{m}.\tag{15}\]

Ist aber \(D\) \emph{positiv}, so ist \(\nu=2\); die Anzahl \(r\) der reducirten Einheiten \(\pm 1\) ist \(=2\), mithin
\[E=\frac{1}{2}\log\varepsilon=\frac{1}{2}\log\left(\frac{T+U\sqrt{D}}{2}\right),\]
wo \(\varepsilon\) die \emph{Fundamentaleinheit} bedeutet, also \(T\), \(U\) die kleinsten natürlichen Zahlen sind, welche der Pell'schen Gleichung
\[T^2-DU^2=\pm 4\]
genügen; es wird daher
\[g=\frac{2\log\varepsilon}{\sqrt{D}}\]
und folglich
\[h=\frac{\sqrt{D}}{2\log\varepsilon}\sum\frac{(D,m)}{m}.\tag{16}\]

\NFolio{V94}{639}Nimmt man aber für diesen Fall die auf S. 578 beschriebene feinere Eintheilung in Idealclassen an, nach welcher zwei Ideale \(\mathfrak{a}\), \(\mathfrak{a}_1\) nur dann derselben Classe zugetheilt werden, wenn es eine Zahl \(\eta\) von \emph{positiver} Norm giebt, welche der Bedingung \(\mathfrak{a}\eta=\mathfrak{a}_1\) genügt, so bestimmt sich die Anzahl \(h_1\) dieser Idealclassen auf folgende Weise. Bedeuten \(T_1\), \(U_1\) die kleinsten natürlichen Zahlen, welche der Bedingung
\[T_1^2-DU_1^2=+4\]
genügen, so ist
\[\varepsilon_1=\frac{T_1+U_1\sqrt{D}}{2}\]
die kleinste unter allen denjenigen Einheiten von \emph{positiver} Norm, welche positiv und \(>1\) sind. Ist nun \(N(\varepsilon)=-1\), also \(\varepsilon_1=\varepsilon^2\), so stimmt die jetzige Eintheilung in Idealclassen mit der früheren völlig überein, also ist \(h_1=h\); ist aber \(N(\varepsilon)=+1\), also \(\varepsilon_1=\varepsilon\), so giebt es gar keine Einheit von negativer Norm, und folglich ist \(h_1=2h\), weil z. B. die Zahl \(\sqrt{D}\) eine negative Norm besitzt. Für \emph{beide} Fälle ergiebt sich daher aus (16) die gemeinsame Bestimmung
\[h_1=\frac{\sqrt{D}}{\log\varepsilon_1}\sum\frac{(D,m)}{m}.\tag{17}\]

Vergleicht man die so gewonnenen Resultate (15) und (17) mit denen des fünften Abschnitts (§§. 97, 99), so wird man sich bei genauer Berücksichtigung der damals und jetzt angewendeten Bezeichnungen leicht überzeugen, dass, je nachdem die Grundzahl \(D\equiv 0\) oder \(\equiv 1\Mod{4}\) ist, die Anzahl unserer Idealclassen vollständig übereinstimmt mit der Classenanzahl der (positiven) ursprünglichen Formen erster Art für die \emph{Determinante} \(1/4D\), oder mit derjenigen der (positiven) ursprünglichen Formen zweiter Art für die \emph{Determinante \(D\)}. Diese Uebereinstimmung ist eine nothwendige Folge des Umstandes, dass in unserem Falle der quadratischen Körper, wie man leicht finden wird, jede bestimmte Classe von eigentlich äquivalenten Formen der \emph{Discriminante \(D\)} auch nur einer einzigen Idealclasse entspricht (vergl. \Go{de-V94-s182}{§. 182}, S. 584 bis 585 und den Schluss von \Go{de-V94-s187}{§. 187}).

Die Eintheilung der binären quadratischen Formen in \emph{Geschlechter} (Supplement IV) lässt sich ebenfalls leicht auf die Ideale übertragen, und sowohl diese Untersuchung wie der auf die Abzählung der zweiseitigen Classen gestützte Beweis des Reciprocitätssatzes (§§. 152 bis 154) gewinnt in der neuen Einkleidung \NFolio{V94}{640}eine weit einfachere Gestalt, deren Herstellung wir jedoch dem Leser überlassen müssen. Dagegen wollen wir im Folgenden noch die allgemeine Theorie der \emph{Moduln} für quadratische Körper hinzufügen, weil dieselbe die Composition der binären quadratischen Formen in sich schliesst und für viele andere Untersuchungen, z. B. für die Theorie der complexen Multiplication der elliptischen Functionen\Fn{Dieselbe ist im Wesentlichen von \Name{Kronecker} geschaffen und in zahlreichen Schriften behandelt, deren Sammlung bevorsteht. Vergl. die Abhandlung von \emph{Hermite: Sur la théorie des équations modulaires et la résolution de l'équation du cinquième degré} (1859), ferner die Werke von \emph{H. Weber: Elliptische Functionen und algebraische Zahlen} (1890) und von \Name{F. Klein} und \emph{R. Fricke: Vorlesungen über die Theorie der elliptischen Modulfunctionen} (1890 bis 1892).} von grosser Bedeutung ist.

\Head{\SecMark{V94-s187}{§ 187}§. 187.}
Jeder endliche Modul, dessen Zahlen sämmtlich dem quadratischen Körper \(\Omega\) angehören, lässt sich (nach \Go{de-V94-s172}{§. 172}, VI) immer auf eine Basis zurückführen, welche aus höchstens \emph{zwei} Zahlen besteht, und wir wollen im Folgenden unter einem \emph{Modul}, falls das Gegentheil nicht ausdrücklich bemerkt wird, immer einen solchen zweigliedrigen Modul
\[\mathfrak{m}=[\alpha,\beta]\tag{1}\]
verstehen, dessen Basiszahlen \(\alpha\), \(\beta\) wirklich von einander unabhängig sind und folglich zugleich eine Basis des Körpers \(\Omega\) bilden. Es ist nun zweckmässig, jede solche beliebig gegebene Basis so umzuformen, dass die eine der beiden Basiszahlen eine \emph{positive rationale} Zahl \(m\) wird. Um die Möglichkeit dieser Umformung darzuthun, bemerken wir, dass, weil die Zahl 1 in \(\Omega\) enthalten ist, es immer zwei bestimmte rationale Zahlen \(x\), \(y\) giebt, welche der Bedingung \(x\alpha+y\beta=1\) genügen; stellt man dieselben als Brüche mit demselben Nenner dar und sondert aus den Zählern den grössten gemeinschaftlichen Theiler ab, so nimmt diese Gleichung die Form
\[m=p\alpha+q\beta\]
an, wo \(p\), \(q\) relative Primzahlen bedeuten, und \(m\) eine positive, ganze oder gebrochene rationale Zahl ist; bestimmt man ferner zwei ganze rationale Zahlen \(r\), \(s\) so, dass
\NFolio{V94}{641}\[ps-qr=\pm 1\]
wird, und setzt hierauf
\[m\omega=r\alpha+s\beta,\]
so leuchtet ein, dass die Zahlen \(m\), \(m\omega\) ebenfalls eine irreducibele Basis von \(\mathfrak{m}\) bilden und dass folglich
\[\mathfrak{m}=[m,m\omega]=m[1,\omega]\tag{2}\]
ist. Da \(\omega\) gewiss irrational ist, so ist \([m]\) der Inbegriff aller in \(\mathfrak{m}\) enthaltenen rationalen Zahlen, und \(m\) ist als die \emph{kleinste positive} unter ihnen vollständig bestimmt.

Die Zahl \(\omega\) ist die eine Wurzel einer irreducibelen quadratischen Gleichung
\[a\omega^2-b\omega+c=0,\tag{3}\]
wo \(a\), \(b\), \(c\) ganze rationale Zahlen ohne gemeinschaftlichen Theiler bedeuten, und diese sind durch \(\omega\) vollständig bestimmt, wenn wir festsetzen, dass \(a\) immer \emph{positiv} sein soll. Bedeutet \(D\) wieder die Grundzahl des Körpers \(\Omega\), und setzen wir, wie im vorigen Paragraphen,
\[\theta=\frac{D+\sqrt{D}}{2},\quad\mathfrak{o}=[1,\theta],\tag{4}\]
so ist \(a\omega\) als ganze Zahl von der Form
\[a\omega=h+k\theta=\frac{b+k\sqrt{D}}{2}=\frac{b+\sqrt{d}}{2},\tag{5}\]
wo \(h\), \(k\) ganze rationale Zahlen bedeuten, und
\[d=b^2-4ac=\Delta(1,a\omega)=Dk^2\tag{6}\]
ist. Da \(\omega\) ohne Aenderung von \(\mathfrak{m}\) durch \(-\omega\) ersetzt werden kann, so wollen wir für die Folge immer festsetzen, dass \(k\) \emph{positiv} sein soll. Man sieht leicht, dass hierdurch, wenn ein gegebener Modul \(\mathfrak{m}\) vorliegt, die Zahl \(\omega\) so weit und nur so weit bestimmt ist, dass sie durch \(\omega_0=\omega+z\) ersetzt werden kann, wo \(z\) jede beliebige ganze rationale Zahl bedeutet; dies hat aber keinen Einfluss auf die Zahlen \(a\), \(k\) und \(d\), die mithin vollständig bestimmt sind, während \(b\) in \(b_0=2az+b\), und \(c\) in \(c_0=az^2+bz+c\) übergeht; da mithin \(b_0\) alle Individuen einer bestimmten rationalen \emph{Zahlclasse} nach dem Modul \(2a\) durchläuft, so kann man, wenn man will, \(\omega_0\) durch die Bedingung vollständig bestimmen, dass \(0\leqq b_0<2a\) sein soll, was aber keinen wesentlichen Nutzen gewährt. Dagegen ist es bisweilen vortheilhaft, \(\omega_0\) so zu wählen, dass \(c_0\) relative Primzahl zu \(a\) wird; um dies zu erreichen, kann \NFolio{V94}{642}man, wenn \(r\) das Product aller gleichzeitig in \(a\) und in \(c\) aufgehenden Primzahlen, und \(s\) das Product aller übrigen in \(a\) aufgehenden Primzahlen bedeutet, \(z\) so wählen, dass \(z\equiv 1\Mod{r}\) und zugleich \(z\equiv 0\Mod{s}\) wird, was (nach §. 25) stets möglich ist.

Unter der \emph{Ordnung} \(\mathfrak{m}^0\) des Moduls \(\mathfrak{m}\), die wir kürzer mit \(\mathfrak{n}\) bezeichnen wollen, verstehen wir, wie früher (\Go{de-V94-s170}{§. 170}), den Inbegriff aller Zahlen \(\nu\), für welche \(\mathfrak{m}\nu\) durch \(\mathfrak{m}\) theilbar wird. Aus dieser Definition folgt offenbar, dass, wenn \(\eta\) eine beliebige von Null verschiedene Zahl bedeutet, \(\mathfrak{n}\) zugleich die Ordnung des Moduls \(\eta\mathfrak{m}\) ist; behalten wir daher die vorhergehenden Bezeichnungen bei, so sind die gesuchten Zahlen \(\nu\) alle diejenigen, für welche \([\nu,\nu\omega]\) durch \([1,\omega]\) theilbar wird, und hierzu ist erforderlich und hinreichend, dass die beiden Zahlen \(\nu\) und \(\nu\omega\) in \([1,\omega]\) enthalten sind. Es muss daher zunächst \(\nu=x+y\omega\) sein, wo \(x\), \(y\) ganze rationale Zahlen bedeuten; dann ist \(\nu\omega=x\omega+y\omega^2\), und da \(x\omega\) in \([1,\omega]\) enthalten ist, so muss dasselbe auch von \(y\omega^2\) gelten; zufolge (3) ist aber
\[y\omega^2=\frac{y(b\omega-c)}{a},\]
mithin müssen die beiden Producte \(by\), \(cy\) durch \(a\) theilbar sein; da aber die Zahlen \(a\), \(b\), \(c\) keinen gemeinschaftlichen Theiler haben, so folgt hieraus, dass \(y\) durch \(a\) theilbar, also \(y=az\), \(\nu=x+za\omega\) sein muss, wo \(z\) ebenfalls eine ganze rationale Zahl bedeutet; und da umgekehrt jede solche Zahl \(x+za\omega\) die geforderte Eigenschaft besitzt, so erhalten wir das Resultat
\[\mathfrak{n}=[1,a\omega]=[1,k\theta]=\mathfrak{o}k+[1].\tag{7}\]

Jede Ordnung \(\mathfrak{n}\) ist daher ein Modul, welcher nur \emph{ganze} Zahlen und unter diesen auch die Zahl 1, mithin alle ganzen rationalen Zahlen enthält (vergl. \Go{de-V94-s173}{§. 173}, III); umgekehrt leuchtet ein, dass ein jeder solche Modul \(\mathfrak{n}\) (in unserem Falle der quadratischen Körper) auch gewiss eine Ordnung, nämlich die Ordnung von \(\mathfrak{n}\) selbst ist. Für die \emph{Discriminante}, den \emph{Index} und \emph{Führer} der Ordnung \(\mathfrak{n}\) (S. 590) ergeben sich ferner aus (4), (6) und (7) leicht die Ausdrücke
\[\Delta(\mathfrak{n})=d,\quad(\mathfrak{o},\mathfrak{n})=k,\quad\frac{\mathfrak{n}}{\mathfrak{o}}=\mathfrak{o}k,\tag{8}\]
und es leuchtet ein, dass jede Ordnung \(\mathfrak{n}\) durch ihren Index \(k\) vollständig bestimmt ist.

\NFolio{V94}{643}Offenbar ist der Modul \(\mathfrak{m}\) stets und nur dann ein \emph{Ideal}, wenn er durch \(\mathfrak{o}\) theilbar, und \(\mathfrak{n}=\mathfrak{o}\), also \(k=1\), und \(m\) eine ganze, durch \(a\) theilbare Zahl ist. Dies führt dazu, den Begriff der \emph{Norm} auch auf beliebige Moduln \(\mathfrak{m}\) zu übertragen, und zwar wollen wir hier\Fn{Vergl. die beiden folgenden Anmerkungen.} darunter den Quotienten
\[N(\mathfrak{m})=\frac{(\mathfrak{n},\mathfrak{m})}{(\mathfrak{m},\mathfrak{n})}\tag{9}\]
verstehen, welcher sich in der That, wenn \(\mathfrak{m}\) ein Ideal ist, auf den der früheren Definition entsprechenden Werth \((\mathfrak{o},\mathfrak{m})\) reducirt (\Go{de-V94-s180}{§. 180}). Da die Basiszahlen von \(\mathfrak{m}\) mit denen von \(\mathfrak{n}\) durch die linearen Gleichungen
\[m=m.1+0.a\omega,\quad m\omega=0.1+\frac{m}{a}\cdot a\omega\]
verbunden sind, so ergiebt sich (nach \Go{de-V94-s175}{§. 175}, (10)) das Resultat
\[N(\mathfrak{m})=\begin{vmatrix}m,&0\\ 0,&\frac{m}{a}\end{vmatrix}=\frac{m^2}{a}.\tag{10}\]

Bezeichnet man allgemein, wenn \(\alpha\) eine beliebige Zahl des Körpers \(\Omega\) ist, mit \(\alpha'\) die conjugirte Zahl, in welche \(\alpha\) durch die nicht identische Permutation des Körpers übergeht, so ist
\[a(\omega+\omega')=b,\quad a\omega\omega'=c;\tag{11}\]
durchläuft \(\mu\) alle Zahlen des Moduls \(\mathfrak{m}\), so bilden die Zahlen \(\mu'\) einen mit \(\mathfrak{m}\) \emph{conjugirten} Modul \(m[1,\omega']\), den wir mit \(\mathfrak{m}'\) bezeichnen wollen; halten wir aber an der obigen Vorschrift für die Wahl der Basiszahlen fest, so haben wir
\[\mathfrak{m}'=m[1,-\omega']\tag{12}\]
zu setzen, und da
\[a(-\omega')^2-(-b)(-\omega')+c=0\]
ist, so geschieht der Uebergang von \(\mathfrak{m}\) zu \(\mathfrak{m}'\) lediglich dadurch, dass \(b\) durch \(-b\) ersetzt wird, während \(m\), \(a\), \(c\), \(k\), \(d\) unverändert bleiben. Ebenso ist natürlich \(\mathfrak{m}\) conjugirt mit \(\mathfrak{m}'\), und beide Moduln haben dieselbe Ordnung \(\mathfrak{n}=\mathfrak{n}'\) und dieselbe Norm; sie sind aber nur dann mit einander identisch, wenn \(b\) durch \(a\) theilbar, also \(b\equiv 0\) oder \(\equiv a\Mod{2a}\) ist, und in diesem Falle kann \(\mathfrak{m}\) ein \emph{zweiseitiger} Modul genannt werden (vergl. §. 58).

Jede in dem Modul \(\mathfrak{m}\) enthaltene Zahl \(\mu\) ist von der Form
\[\mu=m(x+y\omega),\tag{13}\] \NFolio{V94}{644}wo \(x\), \(y\) ganze rationale Zahlen bedeuten; hieraus folgt
\[N(\mu)=\mu\mu'=m^2(x+y\omega)(x+y\omega'),\]
und wenn man die Multiplication ausführt, so ergiebt sich
\[N(\mu)=N(\mathfrak{m})(ax^2+bxy+cy^2);\tag{14}\]
jedem Modul \(\mathfrak{m}\) \emph{entspricht} daher, wenn man die obigen Regeln für die Wahl der Basis festhält, eine \emph{ursprüngliche} binäre quadratische Form \((a,\frac{1}{2}b,c)\) oder vielmehr eine bestimmte Schaar von unendlich vielen solchen parallelen Formen, in welchen \(b\) alle Individuen einer bestimmten Zahlclasse nach dem positiven Modul \(2a\) durchläuft, und deren Discriminante \(b^2-4ac\) zugleich die Discriminante \(d\) der Ordnung \(\mathfrak{n}\) ist; dem conjugirten Modul \(\mathfrak{m}'\) entspricht die \emph{entgegengesetzte} Schaar \((a,-\frac{1}{2}b,c)\). Offenbar entspricht dieselbe Schaar \((a,\frac{1}{2}b,c)\) allen und nur allen Moduln von der Form \(\mathfrak{m}n\), wo \(n\) jede von Null verschiedene \emph{rationale} Zahl bedeutet. Da ferner die Zahlen \(1\), \(a\omega\) eine Basis der Ordnung \(\mathfrak{n}\) bilden, und
\[a\omega\mu=m(-cy+(ax+by)\omega)\]
\[\begin{vmatrix}x,&y\\ -cy,&ax+by\end{vmatrix}=ax^2+bxy+cy^2\]
ist, so stimmt diese Form \((a,\frac{1}{2}b,c)\) genau mit derjenigen überein, welche nach der auf S. 590 gegebenen Vorschrift dem Modul \(\mathfrak{m}\) entspricht.

Indem wir uns jetzt zur \emph{Multiplication} der Moduln wenden, erinnern wir zunächst an die beiden allgemeinen, in \Go{de-V94-s170}{§. 170} (S. 505) bewiesenen Sätze
\[\mathfrak{m}\mathfrak{n}=\mathfrak{m},\quad\mathfrak{n}^2=\mathfrak{n},\tag{15}\]
welche sich auch leicht durch die wirkliche Multiplication aus (2) und (7) ergeben. Von besonderer Wichtigkeit ist die Bildung des Productes \(\mathfrak{m}\mathfrak{m}'\) aus zwei conjugirten Moduln; durch Multiplication von (2) und (12) erhält man zunächst
\[\mathfrak{m}\mathfrak{m}'=m^2[1,\omega,\omega',\omega\omega'];\]
addirt man die zweite Basiszahl zur dritten, so folgt aus (11)
\[\mathfrak{m}\mathfrak{m}'=\frac{m^2}{a}[a,a\omega,b,c],\]
und da \([a,b,c]=[1]\) ist, so erhalten wir das Resultat\Fn{Es ist wohl von Nutzen, hier zu bemerken, dass schon bei Körpern dritten Grades ein ähnlicher Satz nicht in voller Allgemeinheit gilt, und dasselbe ist von mehreren der nachfolgenden Sätze zu sagen.}
\NFolio{V94}{645}\[\mathfrak{m}\mathfrak{m}'=\frac{m^2}{a}[1,a\omega]=\mathfrak{n}N(\mathfrak{m});\tag{16}\]
mithin ist \(\mathfrak{m}\) (nach \Go{de-V94-s170}{§. 170}, V) ein \emph{eigentlicher} Modul, und zugleich ergiebt sich
\[\mathfrak{m}'=\mathfrak{m}^{-1}N(\mathfrak{m}).\tag{17}\]

Wir betrachten jetzt ein Product aus zwei beliebigen Moduln \(\mathfrak{m}\), \(\mathfrak{m}_1\) und setzen
\[\mathfrak{m}\mathfrak{m}_1=\mathfrak{m}_2;\tag{18}\]
da \(\mathfrak{m}_2\) aus allen Zahlen \(\mu_2\) von der Form \(\sum\mu\mu_1\) besteht, so besteht der conjugirte Modul \(\mathfrak{m}_2'\) aus allen Zahlen \(\mu_2'\) von der Form \(\sum\mu'\mu_1'\), und folglich ist
\[\mathfrak{m}'\mathfrak{m}_1'=\mathfrak{m}_2'=(\mathfrak{m}\mathfrak{m}_1)'.\]
Durch Multiplication dieser beiden Gleichungen erhält man zufolge (16)
\[\mathfrak{n}\mathfrak{n}_1N(\mathfrak{m})N(\mathfrak{m}_1)=\mathfrak{n}_2N(\mathfrak{m}_2),\]
wo \(\mathfrak{n}_1\), \(\mathfrak{n}_2\) die Ordnungen von \(\mathfrak{m}_1\), \(\mathfrak{m}_2\) bedeuten; da nun das Product \(\mathfrak{n}\mathfrak{n}_1\) nur \emph{ganze} Zahlen und offenbar auch die Zahl 1 enthält, so ist es nach dem Obigen wieder eine Ordnung; die vorstehende Gleichung liefert daher, wenn man auf die beiderseits auftretenden \emph{rationalen} Zahlen achtet, zunächst den Satz\Fn{Will man auch bei Körpern höheren Grades den Begriff der Norm \(N(\mathfrak{m})\) jedes endlichen Moduls \(\mathfrak{m}\), dessen Basis zugleich eine Basis des Körpers ist, so fassen, dass der Satz (19) allgemein gilt, und dass, falls \(\mathfrak{m}\) ein Ideal ist, \(N(\mathfrak{m})\) die alte Bedeutung \((\mathfrak{o},\mathfrak{m})\) behält, so \emph{muss} man, weil \(N(\mathfrak{o})=1\) und \(\mathfrak{o}\mathfrak{m}\) ein Idealbruch ist, die obige Definition (9) durch \[N(\mathfrak{m})=N(\mathfrak{o}\mathfrak{m})=\frac{(\mathfrak{o},\mathfrak{o}\mathfrak{m})}{(\mathfrak{o}\mathfrak{m},\mathfrak{o})}\] ersetzen (vergl. die Anm. auf S. 564--565). Dass schon bei Körpern dritten Grades diese beiden Definitionen \emph{nicht} übereinstimmen, lehrt folgendes einfache Beispiel. Ist \(\alpha^3=2\), so ist \(\mathfrak{o}=[1,\alpha,\alpha^2]\) der Inbegriff aller ganzen Zahlen des aus \(\alpha\) gebildeten Körpers \(R(\alpha)\); ist nun \(m\) eine ungerade Zahl und \(>1\), ferner \(\mathfrak{m}=[m,\alpha,\alpha^2]\), so wird \(\mathfrak{o}\mathfrak{m}=\mathfrak{o}\), also \((\mathfrak{o},\mathfrak{o}\mathfrak{m})=(\mathfrak{o}\mathfrak{m},\mathfrak{o})=1\); andererseits ist die Ordnung \(\mathfrak{m}^0=[1,m\alpha,m\alpha^2]\), also \(\mathfrak{m}+\mathfrak{m}^0=\mathfrak{o}\), \((\mathfrak{m}^0,\mathfrak{m})=(\mathfrak{o},\mathfrak{m})=m\), \((\mathfrak{m},\mathfrak{m}^0)=(\mathfrak{o},\mathfrak{m}^0)=m^2\), woraus unsere Behauptung einleuchtet; die dem Modul \(\mathfrak{m}\) entsprechende zerlegbare Form (S. 590) ist auch nicht ursprünglich, sondern sie besitzt den Theiler \(m\). Man findet ferner \(\mathfrak{m}^{-1}=\mathfrak{m}\mathfrak{m}^{-1}=\mathfrak{m}^0:\mathfrak{o}=\mathfrak{o}m\), also ist \(\mathfrak{m}\) ein uneigentlicher Modul (S. 506). Da zugleich \(\mathfrak{m}^2=\mathfrak{o}\), also \((\mathfrak{m}\mathfrak{m})^0\) nicht \(=\mathfrak{m}^0\mathfrak{m}^0=\mathfrak{m}^0\), sondern \(=\mathfrak{o}\) ist, so gilt auch der obige Satz (20) nicht allgemein für Körper höheren Grades.}
\[N(\mathfrak{m})N(\mathfrak{m}_1)=N(\mathfrak{m}_2)=N(\mathfrak{m}\mathfrak{m}_1),\tag{19}\] \NFolio{V94}{646}mithin auch den folgenden
\[\mathfrak{n}\mathfrak{n}_1=\mathfrak{n}_2;\tag{20}\]
die Norm eines Productes ist daher gleich dem Producte aus den Normen der Factoren, und ebenso ist die Ordnung eines Productes gleich dem Producte aus den Ordnungen der Factoren (vergl. \Go{de-V94-s170}{§. 170}, VIII).

Da die Zahl 1 in jeder Ordnung enthalten ist, so ist das Product \(\mathfrak{n}\mathfrak{n}_1\) ein gemeinschaftlicher Theiler von \(\mathfrak{n}\) und \(\mathfrak{n}_1\) und zwar, wie wir jetzt zeigen wollen, ihr \emph{grösster} gemeinschaftlicher Theiler. Bedeuten \(k\), \(k_1\), \(k_2\) die Indices der Ordnungen \(\mathfrak{n}\), \(\mathfrak{n}_1\), \(\mathfrak{n}_2\), so ist \(\mathfrak{n}=[1,k\theta]\), \(\mathfrak{n}_1=[1,k_1\theta]\), und folglich
\[\mathfrak{n}\mathfrak{n}_1=[1,k\theta,k_1\theta,kk_1\theta^2];\]
da aber \(\theta^2=D\theta-D_1\) ist, wo \(D_1\) eine ganze rationale Zahl, so kann die letzte Basiszahl \(kk_1\theta^2\), weil sie eine Summe von Vielfachen der beiden ersten ist, weggelassen werden, und man erhält
\[\mathfrak{n}\mathfrak{n}_1=[1,k\theta,k_1\theta]=\mathfrak{n}+\mathfrak{n}_1,\tag{21}\]
wie behauptet war. Da nun dasselbe Product zufolge (20) auch \(=[1,k_2\theta]\) ist, so folgt, dass der Index \(k_2\) des Productes der grösste gemeinschaftliche Theiler der Indices \(k\), \(k_1\) der Factoren ist. Bedeuten ferner \(d\), \(d_1\), \(d_2\) die Discriminanten von \(\mathfrak{n}\), \(\mathfrak{n}_1\), \(\mathfrak{n}_2\), so ist \(d=Dk^2\), \(d_1=Dk_1^2\), \(d_2=Dk_2^2\), und folglich ist die Discriminante des Productes auch der grösste gemeinschaftliche Theiler von den Discriminanten der Factoren.

Die letzten Sätze ergeben sich auch auf folgende Weise, wobei wir den Buchstaben \(m_1\), \(\omega_1\), \(a_1\), \(b_1\), \(c_1\) und \(m_2\), \(\omega_2\), \(a_2\), \(b_2\), \(c_2\) dieselbe Bedeutung für die Moduln \(\mathfrak{m}_1\) und \(\mathfrak{m}_2\) beilegen, welche \(m\), \(\omega\), \(a\), \(b\), \(c\) für \(\mathfrak{m}\) haben. Dann ist zufolge (20)
\[[1,a_2\omega_2]=[1,a\omega][1,a_1\omega_1]=[1,a\omega,a_1\omega_1,aa_1\omega\omega_1],\]
und es gelten daher (nach \Go{de-V94-s172}{§. 172}) vier Gleichungen von der Form
\[\begin{aligned}1&=1.1+0.a_2\omega_2\\ a\omega&=f.1+e.a_2\omega_2\\ a_1\omega_1&=f_1.1+e_1.a_2\omega_2\\ aa_1\omega\omega_1&=f_2.1+e_2.a_2\omega_2,\end{aligned}\tag{22}\]
wo die acht Coefficienten rechts solche ganze rationale Zahlen sind, dass die sechs aus ihnen gebildeten Determinanten
\[e,e_1,e_2,fe_1-ef_1,fe_2-ef_2,f_1e_2-e_1f_2\]
keinen gemeinschaftlichen Theiler haben; da aber jeder gemeinschaftliche \NFolio{V94}{647}Theiler der drei ersten auch in den folgenden aufgeht, so folgt, dass \(e\), \(e_1\), \(e_2\) keinen gemeinschaftlichen Theiler haben. Zufolge (22) ist ferner
\[(f+ea_2\omega_2)(f_1+e_1a_2\omega_2)=f_2+e_2a_2\omega_2,\]
also
\[ee_1(a_2\omega_2)^2-(e_2-ef_1-e_1f)(a_2\omega_2)+ff_1-f_2=0;\]
vergleicht man dies mit der Gleichung
\[(a_2\omega_2)^2-b_2(a_2\omega_2)+a_2c_2=0,\]
so ergiebt sich
\[e_2=ef_1+e_1f+ee_1b_2,\quad f_2=ff_1-ee_1a_2c_2;\tag{23}\]
aus der ersten dieser beiden Gleichungen folgt, dass jeder gemeinschaftliche Theiler von \(e\), \(e_1\) auch in \(e_2\) aufgeht; da aber oben gezeigt ist, dass diese drei Zahlen keinen gemeinschaftlichen Theiler haben, so sind \(e\), \(e_1\) \emph{relative Primzahlen.} Ersetzt man nun in (22) die Grössen \(a\omega\), \(a_1\omega_1\), \(a_2\omega_2\) gemäss (5) durch
\[\frac{b+k\sqrt{D}}{2},\quad\frac{b_1+k_1\sqrt{D}}{2},\quad\frac{b_2+k_2\sqrt{D}}{2},\]
so ergiebt sich
\[k=ek_2,\quad k_1=e_1k_2,\quad(\mathfrak{n}_1,\mathfrak{n})=e,\quad(\mathfrak{n},\mathfrak{n}_1)=e_1,\tag{24}\]
also auch
\[d=d_2e^2,\quad d_1=d_2e_1^2,\tag{25}\]
und ausserdem
\[f=\frac{b-b_2e}{2},\quad f_1=\frac{b_1-b_2e_1}{2};\tag{26}\]
ebenso erhält man aus der letzten der Gleichungen (22), oder indem man die vorstehenden Ausdrücke in (23) substituirt,
\[e_2=\frac{be_1+b_1e}{2},\quad f_2=\frac{bb_1+d_2ee_1-2b_2e_2}{4}.\tag{27}\]
Aus (24) und (25) folgt abermals, dass \(k_2\) der grösste gemeinschaftliche Theiler von \(k\), \(k_1\), und ebenso \(d_2\) derjenige von \(d\), \(d_1\) ist.

Sind also die beiden Moduln \(\mathfrak{m}\), \(\mathfrak{m}_1\) gegeben, so findet man die Zahlen \(e\), \(e_1\), \(k_2\), \(d_2\) aus (24) und (25) durch die Bedingung, dass \(e\), \(e_1\) relative Primzahlen sein müssen, und hiermit ist auch \(e_2\) zufolge (27) gefunden. Wir wollen nun dazu übergehen, den Modul \(\mathfrak{m}_2\) vollständig zu bestimmen, indem wir auch die Zahlen \(m_2\), \(a_2\), \(b_2\), \(c_2\) aus den Daten ableiten. Da das Product \(mm_1\) in \(\mathfrak{m}_2\) und folglich auch in \([m_2]\) enthalten ist, so kann man zunächst
\NFolio{V94}{648}\[mm_1=pm_2,\quad m_2=\frac{mm_1}{p}\tag{28}\]
setzen, wo \(p\) eine \emph{natürliche} Zahl bedeutet; ersetzt man nun die im Satze (19) auftretenden Normen durch ihre Ausdrücke gemäss (10), so erhält man
\[aa_1=p^2a_2,\quad a_2=\frac{aa_1}{p^2},\tag{29}\]
mithin ist die Bestimmung von \(m_2\) und \(a_2\) auf diejenige von \(p\) zurückgeführt. Ersetzt man ferner die Moduln \(\mathfrak{m}\), \(\mathfrak{m}_1\), \(\mathfrak{m}_2\) durch ihre Ausdrücke gemäss (2), so nimmt die Gleichung \(\mathfrak{m}_2=\mathfrak{m}\mathfrak{m}_1\) die Form
\[[1,\omega_2]=p[1,\omega][1,\omega_1]=p[1,\omega_1,\omega,\omega\omega_1]\tag{30}\]
an; man kann daher (nach \Go{de-V94-s172}{§. 172})
\[\begin{aligned}p&=p.1+0.\omega_2\\ p\omega_1&=p'.1+q'.\omega_2\\ p\omega&=p''.1+q''.\omega_2\\ p\omega\omega_1&=p'''.1+q'''.\omega_2\end{aligned}\tag{31}\]
setzen, wo die acht Coefficienten rechter Hand solche ganze rationale Zahlen sind, dass die sechs aus ihnen gebildeten Determinanten
\[pq',pq'',pq''',p'q''-q'p'',p'q'''-q'p''',p''q'''-q''p''',\]
also jedenfalls auch die drei Zahlen \(q'\), \(q''\), \(q'''\) keinen gemeinschaftlichen Theiler haben\Fn{Hieraus folgt in Verbindung mit der aus (31) leicht abzuleitenden Gleichung \(q'\omega+q''\omega_1'=q'''=q'\omega'+q''\omega_1\) ein für die Theorie der complexen Multiplication der elliptischen Functionen sehr wichtiger Satz (vergl. meinen Aufsatz (§. 7) \emph{über die Theorie der elliptischen Modul-Functionen} in Crelle's Journal, Bd. 83).}. Substituirt man nun in (31) für \(\omega\), \(\omega_1\), \(\omega\omega_1\) die aus (22) folgenden Ausdrücke, so erhält man die Gleichungen
\[\begin{aligned}p(f_1+e_1a_2\omega_2)&=a_1(p'+q'\omega_2)\\ p(f+ea_2\omega_2)&=a(p''+q''\omega_2)\\ p(f_2+e_2a_2\omega_2)&=aa_1(p'''+q'''\omega_2),\end{aligned}\]
welche, weil \(\omega_2\) irrational ist, in die folgenden zerfallen
\[pe_1a_2=a_1q',\quad pea_2=aq'',\quad pe_2a_2=aa_1q'''\tag{32}\]
\[pf_1=a_1p',\quad pf=ap'',\quad pf_2=aa_1p'''.\tag{33}\]
Substituirt man in (32) für \(a_2\) den in (29) angegebenen Ausdruck, so erhält man
\NFolio{V94}{649}\[ae_1=pq',\quad a_1e=pq'',\quad e_2=pq''',\tag{34}\]
und da \(q'\), \(q''\), \(q'''\), wie oben bemerkt, keinen gemeinschaftlichen Theiler haben, so ist \(p\) offenbar als grösster (positiver) gemeinschaftlicher Theiler der drei bekannten Zahlen \(ae_1\), \(a_1e\), \(e_2\) vollständig bestimmt, und dasselbe gilt mithin von den drei Zahlen \(q'\), \(q''\), \(q'''\), sowie von den beiden Zahlen \(m_2\), \(a_2\), welche sich aus (28) und (29) ergeben. Multiplicirt man ferner die Gleichungen (33) mit \(2a\), \(2a_1\), \(2\), und ersetzt \(aa_1\) durch \(p^2a_2\), so erhält man mit Rücksicht auf (34), wenn man für \(f_1\), \(f\), \(f_2\) die in (26) und (27) angegebenen Ausdrücke substituirt, die Gleichungen
\[\begin{gathered}\frac{ab_1}{p}-q'b_2=2a_2p',\quad\frac{a_1b}{p}-q''b_2=2a_2p'',\\ \frac{bb_1+d_2ee_1}{2p}-q'''b_2=2a_2p''',\end{gathered}\]
also die Congruenzen
\[\left.\begin{aligned}q'b_2&\equiv\frac{ab_1}{p}\\ q''b_2&\equiv\frac{a_1b}{p}\\ q'''b_2&\equiv\frac{bb_1+d_2ee_1}{2p}\end{aligned}\right\}\Mod{2a_2},\tag{35}\]
durch welche die Zahl \(b_2\) nach dem Modul \(2a_2\) vollständig bestimmt ist, weil \(q'\), \(q''\), \(q'''\) keinen gemeinschaftlichen Theiler haben (vergl. §. 145); und hieraus ergiebt sich endlich auch \(c_2\) durch die Gleichung
\[c_2=\frac{b_2^2-d_2}{4a_2}.\tag{36}\]

Hiermit ist die Bestimmung des Productes \(\mathfrak{m}_2\) aus den beiden Factoren \(\mathfrak{m}\), \(\mathfrak{m}_1\) vollendet, und wir haben nur noch die folgende Bemerkung hinzuzufügen. Da die \emph{Existenz} des Moduls \(\mathfrak{m}_2=\mathfrak{m}\mathfrak{m}_1\) von vornherein gewiss ist, so müssen wir schliessen, dass die in (26), (27), (29), (35) und (36) in Form von Brüchen auftretenden Zahlen in Wahrheit \emph{ganze} Zahlen, dass ferner die drei Congruenzen (35) wirklich mit einander vereinbar sind, und dass die so erhaltenen Zahlen \(a_2\), \(b_2\), \(c_2\) keinen gemeinschaftlichen Theiler haben; dies Alles würde sich auch auf directem Wege leicht beweisen lassen, was wir jedoch dem Leser überlassen wollen\Fn{Vergl. \emph{Arndt: Auflösung einer Aufgabe in der Composition der quadratischen Formen} (Crelle's Journal, Bd. 56).}.

\NFolio{V94}{650}Wir bezeichnen nun mit \(x\), \(y\) und \(x_1\), \(y_1\) zwei Systeme von unabhängigen Variabelen und bilden die bilinearen Functionen
\[\begin{aligned}x_2&=pxx_1+p'xy_1+p''yx_1+p'''yy_1\\ y_2&=\phantom{pxx_1+{}}q'xy_1+q''yx_1+q'''yy_1;\end{aligned}\tag{37}\]
setzt man ferner
\[\mu=m(x+y\omega),\quad\mu_1=m_1(x_1+y_1\omega_1),\quad\mu_2=m_2(x_2+y_2\omega_2),\]
so folgt aus (28) und (31), dass \(\mu_2=\mu\mu_1\), also für rationale Werthe der Variabelen auch \(N(\mu_2)=N(\mu)N(\mu_1)\) ist; ersetzt man diese Normen durch ihre Ausdrücke gemäss (14) und berücksichtigt (19), so ergiebt sich
\[\begin{gathered}a_2x_2^2+b_2x_2y_2+c_2y_2^2\\ =(ax^2+bxy+cy^2)(a_1x_1^2+b_1x_1y_1+c_1y_1^2);\end{gathered}\tag{38}\]
man sagt daher, die Form \((a_2,\frac{1}{2}b_2,c_2)\) gehe durch die bilineare Substitution (37) in das Product der beiden Formen \((a,\frac{1}{2}b,c)\) und \((a_1,\frac{1}{2}b_1,c_1)\) über, und nennt die erste Form \emph{zusammengesetzt} aus den beiden letzteren\Fn{Vergl. §. 146. Die allgemeinste Art der Composition der binären quadratischen Formen, wie sie von \Name{Gauss} dargestellt ist (\emph{D. A.} artt. 235, 236), erhält man, wenn man statt der speciellen Darstellungsform (2) der Moduln die allgemeinere Form (1) zu Grunde legt; dies ist in \Go{de-V71-s170}{§. 170} der \emph{zweiten} Auflage dieses Werkes (1871) geschehen, wo ich auch für die quadratischen Formen schon den Ausdruck \((a,1/2b,c)\) statt \((a,b,c)\) gewählt habe (vergl. die Anmerkung auf S. 388 und eine Mittheilung von \Name{Kronecker} im Sitzungsbericht der Berliner Akademie vom 30. Juli 1885).}; offenbar ist (38) in Folge von (37) eine Identität, welche für beliebige Werthe der unabhängigen Variabelen gilt.~---

Die vorstehende Darstellung der Multiplication der Moduln bildet zugleich die Grundlage für die Behandlung der umgekehrten Aufgabe, alle Moduln \(\mathfrak{m}\) zu finden, welche der Bedingung \(\mathfrak{m}\mathfrak{m}_1=\mathfrak{m}_2\) genügen, wo \(\mathfrak{m}_1\) und \(\mathfrak{m}_2\) \emph{gegebene} Moduln bedeuten. Wir beschränken uns aber hier darauf, einige Hauptpuncte dieser äusserst wichtigen Untersuchung hervorzuheben, und überlassen die weitere Ausführung dem Leser. Aus (20) folgt, dass, wenn die Aufgabe lösbar sein soll, die Ordnung \(\mathfrak{n}_1\) des Moduls \(\mathfrak{m}_1\) durch die Ordnung \(\mathfrak{n}_2\) des Moduls \(\mathfrak{m}_2\) theilbar sein muss; diese \emph{erforderliche} Bedingung, welche im Folgenden stets als erfüllt vorausgesetzt wird und auch durch \(\mathfrak{n}_1\mathfrak{n}_2=\mathfrak{n}_2\) oder \(k_1=e_1k_2\) ausgedrückt werden kann, ist aber auch \emph{hinreichend}, und es giebt dann immer \emph{unendlich viele} Moduln \(\mathfrak{m}\), welche die Bedingung \NFolio{V94}{651}\(\mathfrak{m}\mathfrak{m}_1=\mathfrak{m}_2\) erfüllen. Zunächst findet man nach (16) oder (17) durch Multiplication mit \(\mathfrak{m}_1'\) oder \(\mathfrak{m}_1^{-1}\) leicht den Hauptsatz, dass es immer einen und nur einen solchen Modul \(\mathfrak{m}\) giebt, dessen Ordnung \(=\mathfrak{n}_2\) ist; bezeichnet man diesen gegebenen Modul \(\mathfrak{m}_2\mathfrak{m}_1^{-1}\) der Kürze halber wieder mit \(\mathfrak{m}_2\), so wird zugleich die allgemeine Aufgabe auf den speciellen Fall zurückgeführt, in welchem \(\mathfrak{m}_1=\mathfrak{n}_1\) ist, und man braucht sich nur noch mit der Lösung der Gleichung \(\mathfrak{m}\mathfrak{n}_1=\mathfrak{m}_2\) zu beschäftigen. Die Ordnung \(\mathfrak{n}\) des Moduls \(\mathfrak{m}\) muss so beschaffen sein, dass \(\mathfrak{n}_2=\mathfrak{n}\mathfrak{n}_1\) der grösste gemeinschaftliche Theiler von \(\mathfrak{n}\) und \(\mathfrak{n}_1\), also \(k=ek_2\) wird, wo \(e\) relative Primzahl zu \(e_1\) ist; nachdem man für den Modul \(\mathfrak{m}\) eine solche Ordnung \(\mathfrak{n}\), also auch eine solche Zahl \(e\) \emph{willkürlich} gewählt hat, leuchtet ein, dass stets \(\mathfrak{m}\mathfrak{n}_1=\mathfrak{m}\mathfrak{n}_2\) ist, und es kommt daher nur darauf an, alle Moduln \(\mathfrak{m}\) von dieser Ordnung \(\mathfrak{n}\) zu finden, welche der Bedingung \(\mathfrak{m}\mathfrak{n}_2=\mathfrak{m}_2\) genügen. Um nachzuweisen, dass \emph{mindestens ein} solcher Modul \(\mathfrak{m}\) existirt, wähle man die in \(\mathfrak{m}_2=m_2[1,\omega_2]\) auftretende Zahl \(\omega_2\) so, dass \(c_2\) relative Primzahl zu \(a_2\) wird, was nach einer früheren Bemerkung stets möglich ist; setzt man alsdann die vorher gewählte Zahl \(e=pq''\), wo \(q''\) den grössten Divisor von \(e\) bedeutet, welcher relative Primzahl zu \(a_2\) ist, so findet man leicht, dass der Modul \(\mathfrak{m}=m_2[p,q''\omega_2]\) der Bedingung \(\mathfrak{m}\mathfrak{n}_2=\mathfrak{m}_2\) genügt, und dass \(\mathfrak{n}\) seine Ordnung ist. Um aus diesem einen Modul \(\mathfrak{m}\) alle anderen zu finden, benutze man den schon vorher bewiesenen Satz, dass, wenn \(\mathfrak{b}\), \(\mathfrak{c}\) zwei beliebige Moduln von gleicher Ordnung \(\mathfrak{n}\) sind, es immer einen und nur einen Modul \(\mathfrak{a}=\mathfrak{c}\mathfrak{b}^{-1}\) von derselben Ordnung \(\mathfrak{n}\) giebt, welcher der Bedingung \(\mathfrak{a}\mathfrak{b}=\mathfrak{c}\) genügt; hierdurch wird die \emph{vollständige} Lösung unserer Gleichung \(\mathfrak{m}\mathfrak{n}_2=\mathfrak{m}_2\) auf den speciellen Fall \(\mathfrak{m}_2=\mathfrak{n}_2\), also auf die Aufgabe zurückgeführt, alle Moduln \(\mathfrak{m}\) von der Ordnung \(\mathfrak{n}\) zu finden, welche der Bedingung
\[\mathfrak{m}\mathfrak{n}_2=\mathfrak{n}_2\tag{39}\]
genügen. Da nun, wenn \(\mathfrak{o}\) die frühere Bedeutung hat, immer \(\mathfrak{o}\mathfrak{n}_2=\mathfrak{o}\) ist, so genügt ein solcher Modul \(\mathfrak{m}\) gewiss auch der Bedingung
\[\mathfrak{m}\mathfrak{o}=\mathfrak{o};\tag{40}\]
diese Moduln, zu welchen offenbar \(\mathfrak{n}\) selbst gehört, sind von besonderer Wichtigkeit, und wir wollen jeden Modul \(\mathfrak{m}\) von der Ordnung \(\mathfrak{n}\), welcher diese letzte Bedingung erfüllt, aus einem \NFolio{V94}{652}sogleich anzugebenden Grunde eine \emph{Wurzel der Ordnung} \(\mathfrak{n}\) nennen; es ist zweckmässig, zunächst \emph{alle} diese Wurzeln von \(\mathfrak{n}\) zu bestimmen, worauf es keine Schwierigkeit haben wird, diejenigen von ihnen auszusondern, welche auch die Bedingung (39) erfüllen.

Da die Zahl 1 in \(\mathfrak{o}\) enthalten, also immer \(\mathfrak{m}>\mathfrak{m}\mathfrak{o}\) ist (\Go{de-V94-s170}{§. 170}, (22)), so folgt aus (40) zuuächst\Sic{d135}
\[\mathfrak{m}>\mathfrak{o},\tag{41}\]
also besteht jede Wurzel \(\mathfrak{m}\) aus lauter ganzen Zahlen. Da ferner \(\mathfrak{n}=\mathfrak{m}:\mathfrak{m}\), und allgemein \((\mathfrak{c}:\mathfrak{a}):\mathfrak{b}=\mathfrak{c}:\mathfrak{a}\mathfrak{b}\) ist (\Go{de-V94-s170}{§. 170}, (17)), so folgt aus (8) und (40) auch \(\mathfrak{o}k=\mathfrak{n}:\mathfrak{o}=(\mathfrak{m}:\mathfrak{m}):\mathfrak{o}=\mathfrak{m}:\mathfrak{m}\mathfrak{o}=\mathfrak{m}:\mathfrak{o}\), also
\[\frac{\mathfrak{m}}{\mathfrak{o}}=\mathfrak{o}k,\tag{42}\]
mithin (nach \Go{de-V94-s170}{§. 170}, (14)) auch
\[\mathfrak{o}k>\mathfrak{m}.\tag{43}\]
Da ausserdem \((\mathfrak{o},\mathfrak{o}k)=N(k)=k^2>0\) ist, so folgt aus (41) und (43), dass die Anzahl der Wurzeln \(\mathfrak{m}\) der Ordnung \(\mathfrak{n}\) \emph{endlich} ist (\Go{de-V94-s171}{§. 171}, II); diese Anzahl wollen wir mit \(l\) bezeichnen. Aus der Definition (40) folgt ferner unmittelbar, dass diese \(l\) Wurzeln insofern eine \emph{Gruppe} bilden, als jedes Product aus zwei solchen Wurzeln wieder eine Wurzel derselben Ordnung \(\mathfrak{n}\) ist, und hieraus ergiebt sich durch die schon oft angewendete Schlussweise (vergl. §. 149), dass für jede Wurzel \(\mathfrak{m}\) der Ordnung \(\mathfrak{n}\) der Satz
\[\mathfrak{m}^l=\mathfrak{n}\tag{44}\]
gilt. Umgekehrt, sobald unter den Potenzen \(\mathfrak{m}\), \(\mathfrak{m}^2\), \(\mathfrak{m}^3\ldots\) eines Moduls \(\mathfrak{m}\) sich eine \emph{Ordnung} \(\mathfrak{n}=\mathfrak{m}^r\) vorfindet, so ist \(\mathfrak{n}\) zufolge (20) auch die Ordnung von \(\mathfrak{m}\); da ferner die \(r^{\text{te}}\) Potenz einer jeden in \(\mathfrak{m}\) enthaltenen Zahl auch in \(\mathfrak{n}\) enthalten, also eine ganze Zahl ist, so besteht \(\mathfrak{m}\) (nach \Go{de-V94-s173}{§. 173}, V) aus lauter ganzen Zahlen; mithin ist \(\mathfrak{m}\mathfrak{o}\) ein \emph{Ideal}, und da \((\mathfrak{m}\mathfrak{o})^r=\mathfrak{n}\mathfrak{o}^r=\mathfrak{o}\) ist, so folgt auch \(\mathfrak{m}\mathfrak{o}=\mathfrak{o}\), also ist \(\mathfrak{m}\) eine Wurzel der Ordnung \(\mathfrak{n}\), womit zugleich die eingeführte Benennung gerechtfertigt ist.

Der oben aus der allgemeinen Modultheorie (\Go{de-V94-s170}{§. 170}) abgeleitete Satz (43) bestätigt sich auch durch die Rechnung, wenn man für \(\mathfrak{m}\) die in (2), (3), (5) eingeführten Bezeichnungen beibehält. Setzt man noch \(m\omega=\alpha\), so sind die Basiszahlen des Moduls
\[\mathfrak{m}=[m,\alpha]\tag{45}\] \NFolio{V94}{653}zufolge (41) ganze Zahlen, und aus (40), (19) und (10) ergiebt sich \(N(\mathfrak{m})=1\), also \(a=m^2\); hieraus folgt weiter, dass \(b\) \emph{durch \(m\) theilbar}, mithin \(c\) relative Primzahl zu \(m\) ist; da aber \(c=aN(\omega)=N(\alpha)=\alpha\alpha'\) ist, so sind die Basiszahlen \(m\), \(\alpha\) ebenfalls \emph{relative Primzahlen}, was auch unmittelbar aus (40), nämlich aus
\[\mathfrak{o}m+\mathfrak{o}\alpha=\mathfrak{o}\tag{46}\]
folgt; da nach (7) ausserdem
\[\mathfrak{n}=[1,m\alpha]\tag{47}\]
ist, so geht \(m\) in dem Index \(k\) auf, und wenn
\[\alpha=t+u\theta\tag{48}\]
gesetzt wird, so ist \(k=um\), \(k\theta=-tm+m\alpha\), woraus wirklich (43) und zugleich
\[(\mathfrak{o},\mathfrak{m})=(\mathfrak{m},\mathfrak{o}k)=k\tag{49}\]
folgt. Umgekehrt, wenn eine natürliche Zahl \(m\) relative Primzahl zu der irrationalen Zahl \(\alpha\) (also auch zu deren Norm \(c\)) ist, so hat, wie man leicht findet, der Modul (45) die Ordnung (47), und aus (46) folgt (40), mithin ist \(\mathfrak{m}\) eine Wurzel von \(\mathfrak{n}\)\Fn{Zugleich ist \(\mathfrak{m}[1,\alpha]=[1,\alpha]\), und damit \(\mathfrak{m}\) auch der Bedingung (39) genüge, ist erforderlich und hinreichend, dass die Ordnung \([1,\alpha]\) durch die Ordnung \(\mathfrak{n}_2\) theilbar sei.}.

Um nun die Anzahl \(l\) zu bestimmen, ist es zweckmässig, die Darstellung (45) in eine andere Form zu bringen, aus welcher man die wahre Natur und die gegenseitigen Beziehungen der Wurzeln \(\mathfrak{m}\) noch deutlicher erkennen wird. Hierzu bemerke man, dass unter den in \(\mathfrak{m}\) enthaltenen Zahlen sich auch solche finden, die relative Primzahlen zu \(k\) sind; denn weil \(\alpha=t+u\theta\) schon relative Primzahl zu \(m\) ist, und folglich \(m\), \(t\), \(u\) keinen gemeinschaftlichen Theiler haben, so kann man die ganze rationale Zahl \(z\) so wählen, dass \(t+mz\) relative Primzahl zu \(u\) wird, und hieraus folgt, dass die Zahl \(\alpha+mz\) (welche auch statt \(\alpha\) als zweite Basiszahl von \(\mathfrak{m}\) dienen könnte) relative Primzahl zu \(m\) und \(u\), also auch zu \(k=mu\) ist. Wählt man nun aus \(\mathfrak{m}\) nach Belieben eine Zahl \(\varrho\), welche relative Primzahl zu \(k\) ist, so sind auch die \(k\) Zahlen \(\varrho\), \(2\varrho\), \(3\varrho\ldots k\varrho\) in \(\mathfrak{m}\) enthalten, und da sie incongruent nach \(k\) sind, so bilden sie zufolge (49) ein \emph{Restsystem} von \(\mathfrak{m}\) nach \(\mathfrak{o}k\), und hieraus folgt mit Rücksicht auf (43) die neue Darstellung
\NFolio{V94}{654}\[\mathfrak{m}=[k,k\theta,\varrho]=\mathfrak{o}k+[\varrho].\tag{50}\]
Umgekehrt, wenn \(\varrho=r+s\theta\) eine beliebige relative Primzahl zu \(k\) ist, so findet man durch Reduction des vorstehenden Moduls \(\mathfrak{m}\) auf eine zweigliedrige Basis \(m\), \(\alpha\), dass \(k=mu\), und \(\alpha=t+u\theta\) relative Primzahl zu \(m\) ist, woraus nach dem Obigen folgt, dass \(\mathfrak{m}\) eine Wurzel der Ordnung \(\mathfrak{n}=[1,k\theta]\) ist. Jede Wurzel \(\mathfrak{m}\) der Ordnung \(\mathfrak{n}\) ist also durch eine beliebige in ihr enthaltene Zahl \(\varrho\) vollständig bestimmt, welche relative Primzahl zum Index \(k\) ist, und man kann daher diese Wurzel \(\mathfrak{m}\) zweckmässig durch das Symbol \(\mathfrak{n}_\varrho\) bezeichnen; ist \(\sigma\) ebenfalls relative Primzahl zu \(k\), so gilt dasselbe von \(\varrho\sigma\), und da dieses Product in dem Producte \(\mathfrak{n}_\varrho\mathfrak{n}_\sigma\) enthalten ist, so ergiebt sich
\[\mathfrak{n}_\varrho\mathfrak{n}_\sigma=\mathfrak{n}_{\varrho\sigma},\tag{51}\]
worin das Gesetz der Multiplication der Wurzeln von \(\mathfrak{n}\) seinen einfachsten Ausdruck findet. Sollen ferner die beiden Zahlen \(\varrho\) und \(\sigma\) eine und dieselbe Wurzel \(\mathfrak{n}_\varrho=\mathfrak{n}_\sigma\) erzeugen, so ist erforderlich und hinreichend, dass \(\sigma\equiv r\varrho\), \(\varrho\equiv s\sigma\Mod{k}\) sei, wo \(r\), \(s\) ganze rationale Zahlen bedeuten; hieraus folgt aber \(rs\equiv 1\Mod{k}\), also muss \(r\) relative Primzahl zu \(k\) sein; und umgekehrt, wenn \(\sigma\equiv r\varrho\Mod{k}\) ist, wo \(r\) eine ganze rationale Zahl bedeutet, welche relative Primzahl zu \(k\) ist, so ist gewiss \(\mathfrak{n}_\sigma=\mathfrak{n}_\varrho\). Es giebt mithin (nach §. 18) in Bezug auf \(k\) immer genau \(\varphi(k)\) verschiedene Zahlclassen, welche aus lauter Zahlen \(\varrho\) bestehen, die relative Primzahlen zu \(k\) sind und alle eine und dieselbe Wurzel \(\mathfrak{n}_\varrho\) der Ordnung \(\mathfrak{n}\) erzeugen; bezeichnet man daher (nach \Go{de-V94-s180}{§. 180}) mit \(\varphi(\mathfrak{o}k)\) die Anzahl aller nach \(k\) incongruenten Zahlen \(\varrho\) in \(\mathfrak{o}\), welche relative Primzahlen zu \(k\) sind, so ergiebt sich für die Anzahl \(l\) aller verschiedenen Wurzeln \(\mathfrak{n}_\varrho\) der Ordnung \(\mathfrak{n}\) der Ausdruck
\[l=\frac{\varphi(\mathfrak{o}k)}{\varphi(k)}.\tag{52}\]
Hierin ist nun
\[\varphi(k)=k\prod\left(1-\frac{1}{p}\right),\]
wo das Product über alle verschiedenen, in \(k\) aufgehenden rationalen Primzahlen \(p\) auszudehnen ist; andererseits ist (nach \Go{de-V94-s180}{§. 180}, (26))
\[\varphi(\mathfrak{o}k)=k^2\prod\left(1-\frac{1}{N(\mathfrak{p})}\right),\] \NFolio{V94}{655}wo das Productzeichen sich auf alle verschiedenen, in \(k\) aufgehenden Primideale \(\mathfrak{p}\) bezieht; ordnet man die Factoren nach den rationalen Primzahlen \(p\), in denen diese Primideale aufgehen, und legt dem Symbol \((D,p)\) die im vorigen Paragraphen festgesetzte Bedeutung bei, so erhält man
\[\varphi(\mathfrak{o}k)=k^2\prod\left(1-\frac{1}{p}\right)\left(1-\frac{(D,p)}{p}\right)\]
und folglich
\[l=k\prod\left(1-\frac{(D,p)}{p}\right).\tag{53}\]

Nachdem hiermit die Anzahl aller Wurzeln \(\mathfrak{m}\) der Ordnung \(\mathfrak{n}\) bestimmt ist, findet man leicht die Anzahl aller derjenigen unter ihnen, welche der obigen Bedingung (39) genügen, wo \(\mathfrak{n}_2\) eine gegebene, in \(\mathfrak{n}\) aufgehende Ordnung bedeutet; multiplicirt man nämlich alle \(l\) Wurzeln der Ordnung \(\mathfrak{n}\) mit \(\mathfrak{n}_2\), so werden alle \(l_2\) Wurzeln von \(\mathfrak{n}_2\), und zwar jede gleich oft erzeugt; mithin ist die gesuchte Anzahl \(=l:l_2\), und nach der obigen Untersuchung ist dies zugleich die Anzahl aller verschiedenen Moduln \(\mathfrak{m}\) von der Ordnung \(\mathfrak{n}\), welche der ursprünglich vorgelegten Bedingung \(\mathfrak{m}\mathfrak{m}_1=\mathfrak{m}_2\) genügen.

Die binären Formen \((a,\penalty300 \frac{1}{2}b,\penalty300 c)=(m^2,\penalty300 \frac{1}{2}mb_0,\penalty300 c)\), welche nach (14) den Wurzeln \(\mathfrak{m}=[m,\alpha]\) der Ordnung \(\mathfrak{n}\) entsprechen, stimmen offenbar mit denjenigen überein, auf welche wir früher (§§. 150, 151) bei der Bestimmung der Anzahl der Formen-Classen von beliebiger Ordnung geführt sind. Den Grund dieser Uebereinstimmung erkennt man leicht, wenn man nach \Go{de-V94-s181}{§. 181} (S. 579) die Moduln, ebenso wie die Ideale, in \emph{Classen} eintheilt und die feinere Bestimmung hinzufügt, dass zwei Moduln \(\mathfrak{m}\), \(\mathfrak{m}_1\) nur dann äquivalent heissen und in dieselbe Classe aufgenommen werden sollen, wenn es eine Zahl \(\eta\) von \emph{positiver} Norm giebt, welche der Bedingung \(\mathfrak{m}\eta=\mathfrak{m}_1\) genügt. Denn wenn man die oben festgesetzten Bezeichnungen und Regeln für die Wahl der Basis eines Moduls \(\mathfrak{m}=m[1,\omega]\), sowie für die Bildung der zugehörigen Form \((a,\frac{1}{2}b,c)\) beibehält, so entsprechen je zwei äquivalenten Moduln auch zwei \emph{eigentlich} äquivalente Formen (§. 56), und umgekehrt; beides ergiebt sich leicht daraus, dass die Aequivalenz der Moduln \(\mathfrak{m}=m[1,\omega]\), \(\mathfrak{m}_1=m_1[1,\omega_1]\) in der Existenz einer Zahl \(\eta\) von positiver Norm besteht, welche der Bedingung \([\eta,\eta\omega]=[1,\omega_1]\) genügt, und dass sowohl diese Bedingung wie die eigentliche Aequivalenz der zugehörigen Formen \((a,\frac{1}{2}b,c)\), \NFolio{V94}{656}\((a_1,\frac{1}{2}b_1,c_1)\) mit der Existenz von vier ganzen rationalen Zahlen \(p\), \(q\), \(r\), \(s\) zusammenfällt, welche die Gleichungen
\[\begin{gathered}\eta=p+q\omega_1,\quad\eta\omega=r+s\omega_1,\quad\omega=\frac{r+s\omega_1}{p+q\omega_1},\\ ps-qr=+1\end{gathered}\tag{54}\]
befriedigen\Fn{Vergl. meine auf S. 648 citirte Schrift (§. 1).}. Mithin entsprechen die Modul- und Formen-Classen sich gegenseitig und eindeutig. Bezeichnet man nun, wie früher, mit \(O\) die Hauptclasse der Ideale, so erzeugt jede Modulclasse \(M\) eine Idealclasse \(MO\); umgekehrt, wenn \(A\) eine beliebige Idealclasse, und \(\mathfrak{n}\) eine beliebige Ordnung ist, so folgt aus unserer obigen Untersuchung über die umgekehrte Aufgabe der Multiplication der Moduln, dass es immer mindestens eine Classe \(M\) von der Ordnung \(\mathfrak{n}\) giebt, welche diese Idealclasse \(A\) erzeugt, und zwar findet man leicht, dass jede Idealclasse \(A\) durch gleich viele Modulclassen \(M\) von der Ordnung \(\mathfrak{n}\) erzeugt wird. Bezeichnet man daher mit \(h'\) die Anzahl der verschiedenen Modulclassen \(M\) für die Ordnung \(\mathfrak{n}\), mit \(h\) die Anzahl der Idealclassen, so ist \(h'=rh\), wo \(r\) die Anzahl derjenigen Classen \(M\) bedeutet, welche der Bedingung \(MO=O\) genügen und folglich durch Wurzeln der Ordnung \(\mathfrak{n}\) repräsentirt werden. Bezeichnet man nun mit \(\lambda\) die Anzahl aller derjenigen von diesen \(l\) Wurzeln, welche der Hauptclasse der Ordnung \(\mathfrak{n}\) angehören, also mit \(\mathfrak{n}\) äquivalent sind, so findet man ebenso leicht, dass jede solche Classe \(M\) durch \(\lambda\) verschiedene Wurzeln repräsentirt wird, dass also \(l=r\lambda\), mithin
\[\frac{h'}{h}=\frac{l}{\lambda}=\frac{k}{\lambda}\prod\left(1-\frac{(D,p)}{p}\right)\tag{55}\]
ist (vergl. §. 151). Bedeutet aber \(\mathfrak{m}=[m,\alpha]\) eine solche mit \(\mathfrak{n}\) äquivalente Wurzel von \(\mathfrak{n}\), so ist \(\mathfrak{m}=\mathfrak{n}\eta\), woraus folgt, dass \(\eta\) in \(\mathfrak{m}\) enthalten, also eine ganze Zahl und zwar eine \emph{Einheit} (von positiver Norm) ist, weil sie in den beiden relativen Primzahlen \(m\), \(\alpha\) aufgehen muss; und da umgekehrt einleuchtet, dass jeder Einheit \(\eta\) ein mit \(\mathfrak{n}\) äquivalenter Modul \(\mathfrak{n}\eta\) entspricht, welcher eine Wurzel von \(\mathfrak{n}\) ist, so ist \(\lambda\) die Anzahl aller derjenigen Einheiten \(\eta\), denen \emph{verschiedene} Moduln \(\mathfrak{n}\eta\) entsprechen. Da nun alle Einheiten \(\eta\), mag ihre Anzahl endlich oder unendlich, also die Grundzahl \(D\) negativ oder positiv sein, in der Form \(\pm\varepsilon^s\) enthalten sind, wo \(\varepsilon\) eine bestimmte Einheit, und \(s\) jede ganze \NFolio{V94}{657}rationale Zahl bedeutet, so ergiebt sich leicht, dass \(\lambda\) der kleinste positive Exponent ist, welcher bewirkt, dass die Potenz \(\varepsilon^\lambda\) eine in der Ordnung \(\mathfrak{n}\) enthaltene Zahl wird. Hiermit ist vermöge (55) für jede Ordnung \(\mathfrak{n}\) das Verhältniss der Classenanzahl \(h'\) zu der Anzahl \(h\) der Idealclassen gefunden, und man überzeugt sich leicht, dass die früher (in §§. 97, 99, 100, 151) gewonnenen Resultate mit dem jetzigen vollständig übereinstimmen\Fn{Dieselbe Aufgabe habe ich für beliebige Körper in der auf S. 580 citirten Festschrift behandelt.}.

\selectlanguage{german}\frenchspacing
\UnitStart{N94}{1}{1894b. Zur Theorie der Ideale}{1}
\Source{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen}, mathematisch-physikalische Klasse (1894), pp.~272–277}
\NFolio{N94}{272}\ChapTitle{Zur Theorie der Ideale.}
\Center{Von \Name{R. Dedekind} in Braunschweig, ausw. Mitglied.}
\Center{Vorgelegt am 10. September 1894.}
Nachdem es mir in den Jahren 1869 und 1870 endlich gelungen war, durch Einführung neuer Begriffe die letzten Schwierigkeiten zu überwinden, welche sich meinen früheren Versuchen, eine strenge und ausnahmelose Theorie der Ideale zu begründen, entgegengestellt hatten, diente mir die hiermit gewonnene Grundlage in den nächstfolgenden Jahren theils zur Untersuchung specieller, insbesondere der cubischen Körper, theils zur Erforschung der allgemeinen Gesetze, welche die Beziehungen zwischen den Idealen verschiedener Körper beherrschen. Die letztere Frage, welche im Wesentlichen auf die Betrachtung derjenigen Körper zurückkommt, die ich \Name{Galois}'sche Körper oder Normalkörper genannt habe, bot keine erheblichen Schwierigkeiten dar und konnte daher bald zu einem vollständigen Abschlusse gebracht werden. Von der Veröffentlichung dieser Untersuchung bin ich immer durch andere Beschäftigungen abgezogen, und nur gelegentlich habe ich ihrer Erwähnung gethan, z. B. im \Go{de-F76-s27}{§ 27} meiner Schrift \Sp{Sur la théorie des nombres entiers algébriques} (1877), wo ich den Satz ausgesprochen habe, daß aus den Idealen eines Normalkörpers die Ideale eines jeden in ihm als Divisor enthaltenen Körpers nach bestimmten Gesetzen abgeleitet werden können, und wo auch an einem sehr einfachen Beispiele die Kraft dieser von mir gefundenen Gesetze dargelegt ist\Fn{Vergl. auch Compte rendu der Pariser Akademie vom 24. Mai 1880, und die Anmerkung auf S. 618 der vierten Auflage von \Name{Dirichlet}'s Vorlesungen über Zahlentheorie (1894).}. Dies hat Herrn \Name{Frobenius}, wie er mir in einem Schreiben vom 3. Juni 1882 aus Zürich mittheilte, zur selbständigen \NFolio{N94}{273}Durchforschung des Gegenstandes angeregt, durch welche er, wie sich bald herausstellte, zu einer nahezu vollständigen Uebereinstimmung mit mir gelangt war; da er zugleich wegen einer Nebenfrage eine Mittheilung meiner Resultate wünschte, so verfaßte ich in der Eile eine kurze Uebersicht derselben und fügte sie am 8. Juni meiner Antwort bei. Obgleich nun vor Kurzem Herr \Name{Hilbert} seine auf denselben Gegenstand bezügliche Untersuchung in diesen Nachrichten (7. Juli 1894) veröffentlicht hat, so erlaube ich mir doch, die eben erwähnte Uebersicht, weil in ihr die Zerlegungen der Ideale noch allgemeiner ausgeführt sind\Fn{Auch die auf S. 235 von Herrn \Name{Hilbert} aufgestellten Sätze über Partial-Discriminanten --- von welchen die folgende Uebersicht unmittelbar gar nicht handelt --- scheinen die Allgemeinheit derjenigen Resultate nicht ganz zu erreichen, zu welchen ich durch die am Schlusse der Einleitung zu meiner Abhandlung \Sp{Ueber die Discriminanten endlicher Körper} (1882) erwähnte Untersuchung gelangt war; auf diese gedenke ich später einzugehen. Dagegen ist mir die von Herrn \Name{Hilbert} ausgeführte weitere Zerlegung der von ihm mit \(g_t\), von mir mit \(X\) bezeichneten Gruppe neu gewesen.}, ohne jeden Zusatz, nur mit Auslassung einiger unwesentlichen Worte jetzt mitzutheilen.~---

\Head{\SecMark{N94-h2195}{Einige Sätze aus der Untersuchung der Beziehungen zwischen den Idealen in verschiedenen Körpern}Einige Sätze aus der Untersuchung der Beziehungen zwischen den Idealen in verschiedenen Körpern.}
\Head{\SecMark{N94-h2196}{I. Ideale in Normalkörpern}I. \Sp{Ideale in Normalkörpern}.}
\Head{\SecMark{N94-h2197}{Bezeichnungen:}Bezeichnungen:}
\(\Omega\) ein Normalkörper vom Grade \(n\).

\(\Phi\) die Gruppe aller \(n\) Permutationen \(\varphi\), durch welche \(\Omega\) in sich selbst übergeht. --- Bedeutet \(z\) irgend ein System von Zahlen des Körpers \(\Omega\) oder auch eine einzelne solche Zahl, so bezeichne ich durch das Symbol \(z\varphi\) das durch die Permutation \(\varphi\) aus \(z\) hervorgehende System\Fn{Die im Originale benutzte Bezeichnung \(z|\varphi\) ersetze ich hier durch die einfachere, welche ich in \Go{de-V94-s161}{§ 161} der vierten Auflage von \Name{Dirichlet}'s Vorlesungen über Zahlentheorie (1894) eingeführt habe.}.

\(\mathfrak{o}\) das Gebiet aller ganzen Zahlen \(\omega\) des Körpers \(\Omega\). --- Wenn ich in einer Gleichung oder Congruenz den Buchstaben \(\omega\) benutze, so will ich damit sagen, daß sie für \Sp{jede} in \(\mathfrak{o}\) enthaltenen\Sic{d076} Zahl \(\omega\), also gewissermaßen \Sp{identisch} gilt.

\(\mathfrak{p}\) ein Primideal des Körpers \(\Omega\).

\(p\) die durch \(\mathfrak{p}\) theilbare positive rationale Primzahl.

\NFolio{N94}{274}\(X\) die Gruppe aller derjenigen \(g\) Permutationen \(\chi\), für welche (identisch)
\[\omega\chi\equiv\omega\Mod{\mathfrak{p}}.\]
\Sp{Dann giebt es} eine Permutation \(\psi_0\) (oder vielmehr genau \(g\) solche Permutationen \(\chi\psi_0\)), für welche
\[\omega^p\equiv\omega\psi_0\Mod{\mathfrak{p}}.\]
Daraus folgen die Eigenschaften:
\[\psi_0^{-1}X\psi_0=X, \text{ d. h. } X\psi_0=\psi_0X,\]
und der \Sp{Grad} von \(\mathfrak{p}\) ist der kleinste positive Exponent \(f\), für welchen
\[X\psi_0^f=X, \text{ d. h. } \psi_0^f \text{ in } X \text{ enthalten.}\]
Also
\[N(\mathfrak{p})=p^f.\]
Ferner ist die Gruppe (Bezeichnungsweise von \Name{Galois})
\[\Psi=X+X\psi_0+X\psi_0^2+\cdots+X\psi_0^{f-1} \text{ (vom Grade } fg\text{)}\]
der Inbegriff aller derjenigen Permutationen \(\psi\), welche der Bedingung
\[\mathfrak{p}\psi=\mathfrak{p}\]
genügen (d. h. die Gruppe, zu welcher \(\mathfrak{p}\) \Sp{gehört}). Setzt man endlich
\[\Phi=\Psi\varphi_1+\Psi\varphi_2+\cdots+\Psi\varphi_e, \text{ also } n=efg,\]
so entspricht jedem dieser \(e\) Complexe \(\Psi\varphi_s\) ein mit \(\mathfrak{p}\) \Sp{conjugirtes} Primideal
\[\mathfrak{p}_s=\mathfrak{p}\varphi_s;\]
diese \(e\) Primideale
\[\mathfrak{p}_1, \mathfrak{p}_2\cdots\mathfrak{p}_e\]
sind verschieden von einander, und es ist
\[\begin{aligned}\mathfrak{o}p&=(\mathfrak{p}_1\mathfrak{p}_2\cdots\mathfrak{p}_e)^g\\N(\mathfrak{p}_s)&=p^f \text{ (unabhängig von } s\text{).}\end{aligned}\]
Wird \(\mathfrak{p}\) durch \(\mathfrak{p}_s\) ersetzt, so ist \(X\), \(\psi_0\), \(\Psi\) zu ersetzen durch \(X_s=\varphi_s^{-1}X\varphi_s\), \(\psi_{s,0}=\varphi_s^{-1}\psi_0\varphi_s\), \(\Psi_s=\varphi_s^{-1}\Psi\varphi_s\).~---

\Head{\SecMark{N94-h2204}{II. Ideale in den Divisoren eines Normalkörpers }II. \Sp{Ideale in den Divisoren eines Normalkörpers} \(\Omega\).}
\noindent Kennt man die (in I. erörterte) Constitution aller Primideale \(\mathfrak{p}\) des Normalkörpers \(\Omega\), so folgt daraus für jeden in \(\Omega\) als \NFolio{N94}{275}Divisor enthaltenen Körper \(\Omega'\) durch alleinige Anwendung von Gruppen-Zerlegungen (also gewissermaßen aus rein \Sp{algebraischen} Principien) die vollständige Kenntniß aller Primideale \(\mathfrak{p}'\) in \(\Omega'\). Die Bezeichnungen in I. werden beibehalten. Bekannt ist:

\(\Omega'\) \Sp{gehört} zu einer Permutations-Gruppe \(\Phi'\), bestehend aus allen denjenigen \(m\) (in \(\Phi\) enthaltenen) Permutationen \(\varphi'\), die \Sp{jede} in \(\Omega'\) enthaltene Zahl \Sp{ungeändert} lassen; dann ist
\[n=mn',\]
und \(n'\) ist der Grad von \(\Omega'\) (umgekehrt, wenn \(\Phi'\) eine in \(\Phi\) enthaltene Gruppe ist, so giebt es immer einen und nur einen zugehörigen Körper \(\Omega'\)). Es wird daher das erstrebte Ziel lediglich durch Vergleichung von \(\Phi'\) mit den in I. betrachteten Permutationen und Gruppen erreicht. Dazu dient zunächst Folgendes, was weniger oder zum Theil gar nicht bekannt scheint.

Bedeutet \(\varphi_r\) eine \Sp{bestimmte} Permutation, so bezeichne ich mit \(\Psi\varphi_r\Phi'\) den Complex aller von einander verschiedenen Permutationen von der Form \(\psi\varphi_r\varphi'\), wo \(\psi\), \(\varphi'\) resp. alle in den Gruppen \(\Psi\), \(\Phi'\) enthaltenen Permutationen durchlaufen; ist \(h_r\) der \Sp{Grad} des größten gemeinschaftlichen Theilers \(\Psi_r'\) der Gruppen \(\varphi_r^{-1}\Psi\varphi_r=\Psi_r\) und \(\Phi'\) (d. h. besteht \(\Psi_r'\) aus \(h_r\) Permutationen), so werden immer je \(h_r\) Producte \(\psi\varphi_r\varphi'\) identisch, und das Product aus den Graden der Gruppen \(\Psi\), \(\Phi'\) (hier \(fg\) und \(m\)) ist daher das \(h_r\)-fache von der Anzahl der in \(\Psi\varphi_r\Phi'\) enthaltenen Permutationen. Da ferner zwei solche Complexe \(\Psi\varphi_r\Phi'\), \(\Psi\varphi_s\Phi'\) entweder ganz identisch sind, oder keine einzige gemeinschaftliche Permutation haben, \Sp{so kann man setzen}:
\[\Phi=\Psi\varphi_1\Phi'+\Psi\varphi_2\Phi'+\cdots+\Psi\varphi_{e'}\Phi'.\]
Dies ist, beiläufig gesagt, die Grundlage für die Untersuchung der algebraischen Reciprocität zwischen zwei \Sp{beliebigen} endlichen Körpern, nämlich denen, welche zu den Gruppen \(\Psi\) und \(\Phi'\) gehören (Einwirkung zweier \Sp{beliebigen} irreducibelen Gleichungen auf einander, Zerlegung jeder in \(e'\) Factoren). Zugleich ist
\[\Phi=\Phi'\varphi_1^{-1}\Psi+\cdots+\Phi'\varphi_{e'}^{-1}\Psi.\]

Diese allgemeine Zerlegung einer Gruppe \(\Phi\) nach zwei \NFolio{N94}{276}in ihr enthaltenen Gruppen \(\Psi\), \(\Phi'\) giebt für \Sp{unseren} Fall Alles, was wir wünschen; durch folgende Bestimmungen.

Es sei \(\varphi_r\) eine bestimmte der in der obigen Zerlegung benutzten \(e'\) Permutationen \(\varphi_1\), \(\varphi_2\ldots\varphi_{e'}\), und \(\mathfrak{p}_r=\mathfrak{p}\varphi_r\), \(\mathfrak{p}_r'\) das durch \(\mathfrak{p}_r\) theilbare Primideal in \(\Omega'\), \(g_r\) der Grad des grössten gemeinsamen Theilers \(X_r'\) von \(X_r=\varphi_r^{-1}X\varphi_r\) und \(\Phi'\), daher \(a_r\) definirt durch \(g=a_rg_r\), \Sp{so ist}
\[\mathfrak{o}'p=\mathfrak{p}_1'^{a_1}\mathfrak{p}_2'^{a_2}\ldots\mathfrak{p}_{e'}'^{a_{e'}}, \text{ wo }\]
\(\mathfrak{o}'\) das System aller ganzen Zahlen des Körpers \(\Omega'\).

Die Anzahl \(e'\) der Complexe \(\Psi\varphi_r\Phi'\), aus denen \(\Phi\) besteht, ist daher zugleich die Anzahl aller von einander verschiedenen, in \(p\) aufgehenden Primideale \(\mathfrak{p}_1'\), \(\mathfrak{p}_2'\ldots\mathfrak{p}_{e'}'\) des Körpers \(\Omega'\), und die Zerlegung von \(p\) in diesem Körper ist gefunden; die Bestimmung der Normen dieser Primideale \(\mathfrak{p}'\) und ihre Zerlegung in \(\Omega\) folgt jetzt. Es sei, wie oben, \(\Psi_r'\) der größte gemeinsame Theiler der Gruppen \(\Psi_r=\varphi_r^{-1}\Psi\varphi_r\) und \(\Phi'\), \(h_r\) der Grad von \(\Psi_r'\), folglich
\[\Phi'=\Psi_r'\varphi_{r,1}'+\Psi_r'\varphi_{r,2}'+\cdots+\Psi_r'\varphi_{r,e_r}';\quad m=h_re_r,\]
\(\mathfrak{p}_{r,s}=\mathfrak{p}_r\varphi_{r,s}'\), \Sp{so ist}
\[\begin{gathered}\mathfrak{o}\mathfrak{p}_r'=(\mathfrak{p}_{r,1}\mathfrak{p}_{r,2}\cdots\mathfrak{p}_{r,e_r})^{g_r}\\e_1+e_2+\cdots+e_{e'}=e.\end{gathered}\]
Hiermit ist die \Sp{Zerlegung} erledigt (die letzte Gleichung folgt daraus, daß \(e_rfg\) die Anzahl der in \(\Psi\varphi_r\Phi'\) enthaltenen Permutationen ist). Endlich: da \(X_r'\) auch der größte gemeinsame Theiler von \(X_r\) und \(\Psi_r'\) ist (weil \(X_r\) Divisor von \(\Psi_r\)), so ist \(h_r\) theilbar durch \(g_r\), also \(f_r\) definirt durch \(h_r=f_rg_r\), und nach der obigen Regel besteht der Complex \(X_r\Psi_r'\) aus \(f_rg\) Permutationen, welche alle in \(\Psi_r\) enthalten sind (weil \(X_r\) und \(\Psi_r'\) Divisoren von \(\Psi_r\)), und da dieser Complex \(X_r\Psi_r'\) zugleich eine \Sp{Gruppe} ist (weil \(X_r\psi_r=\psi_rX_r\)), so ist \(fg\) (als Grad von \(\Psi_r\)) \Sp{theilbar} durch \(f_rg\) (als Grad von \(X_r\Psi_r'\)), mithin \(f_r'\) definirt durch \(f=f_rf_r'\). \Sp{Dann ist}
\[N'(\mathfrak{p}_r')=(\mathfrak{o}',\mathfrak{p}_r')=p^{f_r'}\] \NFolio{N94}{277}und
\[\mathfrak{N}(\mathfrak{p}_{r,s})=\mathfrak{p}_r'^{f_r} \text{ (unabhängig von } s\text{),}\]
wo \(\mathfrak{N}\) das Symbol für die \Sp{in Bezug auf} \(\Omega'\) genommene \Sp{Partialnorm} von Zahlen oder Idealen des Körpers \(\Omega\) bedeutet. --- Sind \(\Omega\), \(\Omega'\) zwei \Sp{beliebige} endliche Körper, so gehört zu jedem Ideal \(\mathfrak{a}\) des Körpers \(\Omega\) ein bestimmtes Ideal \(\mathfrak{a}'=\mathfrak{N}(\mathfrak{a})\) des Körpers \(\Omega'\), die Partialnorm von \(\mathfrak{a}\) \Sp{nach} \(\Omega'\), und es ist \(\mathfrak{N}(\mathfrak{a}\mathfrak{b})=\mathfrak{N}(\mathfrak{a})\mathfrak{N}(\mathfrak{b})\).~---

\Head{\SecMark{N94-h2211}{III. Verallgemeinerung}III. \Sp{Verallgemeinerung}.}
Dieselben Sätze gelten \Sp{ohne nennenswerthe Wortänderung}, wenn man an Stelle des Körpers \(R\) der \Sp{rationalen} Zahlen einen \Sp{beliebigen} endlichen Körper \(P\) setzt, und unter \(\Omega\) einen endlichen Körper versteht, welcher \(P\) als einen Divisor enthält und zwar ein \Sp{Normalkörper in Bezug auf} \(P\) ist (d. h. daß \(\Omega\) durch alle diejenigen Permutationen, welche \Sp{jede} Zahl in \(P\) \Sp{ungeändert} lassen, in \Sp{sich selbst} übergeht). Für die Zerlegung der Primideale \(p\) des Körpers \(P\) in Primideale \(\mathfrak{p}\) des Körpers \(\Omega\) gelten genau dieselben Gesetze wie in I. Sind ferner alle \Sp{diese} Zerlegungen bekannt, so erhält man daraus nach den in II. angegebenen Gesetzen sowohl die Zerlegung jedes Primideals \(p\) in Primideale \(\mathfrak{p}'\) eines Körpers \(\Omega'\), welcher Multiplum von \(P\) und Divisor von \(\Omega\) ist, als auch die Zerlegung dieser Primideale \(\mathfrak{p}'\) in Primideale \(\mathfrak{p}\) des Körpers \(\Omega\). Und diese Verallgemeinerung kann noch weiter getrieben werden.~---

8. Juni 1882.

\selectlanguage{german}\frenchspacing
\UnitStart{N95a}{1}{1895a. Begründung der Idealtheorie}{1}
\Source{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen}, mathematisch-physikalische Klasse (1895), pp.~106–113}
\NFolio{N95a}{106}\ChapTitle{Ueber die Begründung der Idealtheorie.}
\Center{Von \Name{R. Dedekind} in Braunschweig, ausw. Mitglied.}
\Center{(Vorgelegt in der Sitzung vom 26. Januar 1895.)}
Von mehreren Seiten bin ich aufgefordert, meine Ansicht zu äußern über die kürzlich in diesen Nachrichten (1894. Nr. 4) von Herrn \Name{Hurwitz} veröffentlichte Begründung der Idealtheorie und über deren Beziehungen zu der in der vierten Auflage von Dirichlet's Zahlentheorie (welche ich im Folgenden mit D. bezeichnen will) enthaltenen Darstellung desselben Gegenstandes. Wenn ich nun hierauf erkläre, daß ich der letzteren, also der meinigen den Vorzug gebe, so glaube ich diese Meinung ganz unbefangen aussprechen zu dürfen, weil ich schon im Februar 1887 denselben Weg wie Herr \Name{Hurwitz} mit demselben Erfolge eingeschlagen habe, und weil ich erst von hieraus im November 1888 mit Hülfe neuer Beweismittel zu derjenigen Darstellung gelangt bin, welche ich später (1893) in das Werk von \Name{Dirichlet} aufgenommen habe. Ich erlaube mir im Folgenden diesen Hergang etwas genauer zu beschreiben, weil die hierbei auftretende Einkleidung eines und desselben Grundgedankens in äußerlich verschiedene Formen wohl von allgemeinerem Interesse ist.

In \Go{de-V79-s172}{§. 172} der dritten Auflage der Zahlentheorie und ebenso in \Go{de-F76-s23}{§. 23} meiner Schrift Sur la théorie des nombres entiers algébriques habe ich hervorgehoben, daß die größte Schwierigkeit, welche bei der Begründung der Idealtheorie zu überwinden war, in dem Beweise des folgenden Satzes bestand:

1. Ist das Ideal \(\mathfrak{c}\) theilbar\Fn{Dieses Wort gebrauche ich, wie bisher immer, in dem Sinne, daß jede Zahl des Ideals \(\mathfrak{c}\) auch in \(\mathfrak{a}\) enthalten ist; ich muß, um Verwirrung zu vermeiden, hierauf aufmerksam machen, weil Herr \Name{Hurwitz} in seinem Aufsatze (II. 5) mit demselben Worte gerade die im Nachsatze ausgesprochene Beziehung zwischen \(\mathfrak{c}\) und \(\mathfrak{a}\) bezeichnet.} durch das Ideal \(\mathfrak{a}\), so giebt es \NFolio{N95a}{107}ein Ideal \(\mathfrak{b}\), welches der Bedingung \(\mathfrak{a}\mathfrak{b}=\mathfrak{c}\) genügt (vergl. D. S. 553. VII).

Daß dieser Satz, durch welchen der Zusammenhang zwischen der Theilbarkeit und der Multiplication der Ideale festgestellt wird, bei der damaligen Darstellung erst nahezu am Schlusse der Theorie beweisbar wurde, machte sich in der drückendsten Weise fühlbar, besonders dadurch, daß einige der wichtigsten Sätze nur allmälich durch schrittweise Befreiung von beschränkenden Voraussetzungen zu der ihnen zukommenden Allgemeinheit erhoben werden konnten. Ich bin daher im Laufe der Jahre öfter auf diesen Cardinalpunct mit der Absicht zurückgekommen, einen einfachen, unmittelbar an den Begriff der ganzen Zahl anknüpfenden Beweis des Satzes 1. oder eines der drei folgenden Sätze zu gewinnen, welche, wie man leicht erkennt, von gleicher Bedeutung für die Begründung der Theorie sind:

2. Jedes Ideal \(\mathfrak{m}\) kann durch Multiplication mit einem Ideal \(\mathfrak{n}\) in ein Hauptideal verwandelt werden (vergl. D. S. 554. IX).

3. Jeder endliche, von Null verschiedene Modul \(\mathfrak{m}\)\Sic{d077} der aus ganzen oder gebrochenen algebraischen Zahlen besteht, kann durch Multiplication mit einem Modul \(\mathfrak{n}\), dessen Zahlen aus denen von \(\mathfrak{m}\) auf rationale Weise gebildet sind, in einen Modul \(\mathfrak{m}\mathfrak{n}\) verwandelt werden, welcher die Zahl 1 enthält und aus lauter ganzen Zahlen besteht (vergl. D. S. 528. VI).

4. Aus je \(m\) algebraischen Zahlen \(\mu_r\), die nicht alle verschwinden, kann man auf rationale Weise \(m\) Zahlen \(\nu_s\) ableiten, welche der Gleichung
\[\mu_1\nu_1+\mu_2\nu_2+\cdots+\mu_m\nu_m=1\]
und außerdem der Bedingung genügen, daß alle \(m^2\) Producte \(\mu_r\nu_s\) ganze Zahlen sind (vergl. D. S. 530. VII).

Wenn nun auch diese vier Sätze insofern vollständig gleichwerthig sind, als jeder von ihnen ohne jede Schwierigkeit aus jedem der drei übrigen abgeleitet werden kann\Fn{Um dies einzusehen, braucht man nur die hinter den Sätzen bemerkten Citate zu verfolgen und zu bedenken, daß jeder endliche algebraische Modul \(\mathfrak{m}\) durch Multiplication mit einer geeigneten, von Null verschiedenen Zahl in einen ganzen Modul, und jeder von Null verschiedene ganze Modul eines endlichen Körpers durch Multiplication mit jedem Ideal in ein Ideal verwandelt wird.}, so geschieht es doch in solchen Fällen nicht selten, daß der eine Satz durch seine einfachere Fassung einem directen Beweise leichter zugänglich wird als die anderen. In dem vorliegenden Beispiele zeichnet sich offenbar \NFolio{N95a}{108}der Satz 4. oder auch der Satz 3., welcher sich von jenem nur äußerlich durch die Benutzung des Modul-Begriffs unterscheidet, an Einfachheit vor den Sätzen 1. und 2. aus, in welchen der complicirtere Begriff des Ideals auftritt. Es ist mir dann auch bald gelungen, den Satz 3. wenigstens für \Sp{zweigliedrige} Moduln \(\mathfrak{m}\), also den Satz 4. für den Fall \(m=2\) zu beweisen, und zwar stimmt dieser Beweis, auf welchen ich unten zurückkommen werde, wesentlich mit demjenigen überein, welchen ich später in das Werk von \Name{Dirichlet} (D. S. 529) aufgenommen habe. Aber es gelang mir damals nicht, diese Methode auf drei- und mehrgliedrige Moduln \(\mathfrak{m}\) auszudehnen.

Eine neue Anregung zur Beschäftigung mit diesem Gegenstande empfing ich im Frühjahr 1882 durch die große Abhandlung „Grundzüge einer arithmetischen Theorie der algebraischen Größen“ von \Name{Leopold Kronecker}. Das Studium derselben veranlaßte mich, eine Reihe von „bunten Bemerkungen“ aufzuschreiben, von denen Nr. 20 sich auf den für mich wichtigsten §. 14, also auf die Begründung der Idealtheorie bezieht. Obgleich ich mich mit dem hier auftretenden „methodischen Hülfsmittel der unbestimmten Coefficienten“ nicht befreunden konnte, so suchte ich doch in das Wesen der Methode einzudringen, um wo möglich daraus einen Nutzen für meine Auffassung der Theorie zu ziehen, weil in dem hier gewonnenen Resultate auch der obige Satz 3. oder 4. offenbar enthalten ist. Nun schien und scheint mir noch heute in der Beweisführung \Name{Kronecker}'s eine Lücke oder wenigstens eine zweifelhafte Stelle zu sein; setzt man unter sonstiger Beibehaltung der dortigen Bezeichnungen der Kürze wegen
\[(x+u'x'+u''x''+\cdots)G=F\tag{1}\]
und
\[(x+v'x'+v''x''+\cdots)G=Q,\tag{2}\]
so ist \(G\) eine ganze Function der unbestimmten Größen \(u\), während \(Q\) außerdem von den unbestimmten Größen \(v\) abhängt, und wenn ich die etwas dunkele Stelle richtig verstehe, so soll bewiesen werden, daß alle Coefficienten dieser Function \(Q\) \Sp{ganze} Größen des hier betrachteten Bereichs \((\mathfrak{R})\) sind. Nun wird zwar gezeigt, daß \(Q\) einer Gleichung von der Form
\[Q^n+C_1Q^{n-1}+\cdots+C_{n-1}Q+C_n=0\tag{3}\]
genügt, wo \(C_1\), \(C_2\ldots C_n\) ebenfalls ganze und zwar solche ganze Functionen der Variabelen \(u\), \(v\) bedeuten, deren Coefficienten ganze \NFolio{N95a}{109}Größen in \((\mathfrak{R})\) sind; aber es bedarf meiner Ansicht nach doch noch eines besonderen Beweises, daß sich hieraus die oben bezeichnete Eigenschaft der Coefficienten von \(Q\) als nothwendige Folge ergiebt; ich habe wenigstens in den vorausgehenden §§. 1--13 keine Stelle gefunden, aus welcher dies hervorgeht. Für den vorzugsweise mich interessirenden Fall, wo der Bereich \((\mathfrak{R})\) der Körper aller algebraischen Zahlen ist, also keine Variabelen enthält, gelang es mir auch einen solchen Beweis zu finden, den ich hier aber nur andeuten will, weil er in der Folge nicht weiter verwendet wird. Man sieht leicht ein, daß der fragliche Satz zufolge (3) auf den folgenden zurückkommt: „Wenn eine ganze rationale Function \(Q\) von Variabelen stets eine ganze (algebraische) Zahl wird, sobald diese Variabelen ganze Zahlen werden, so ist auch jeder Coefficient der Function \(Q\) eine ganze Zahl.“ Und diesen Satz bewies ich, freilich auf eine ziemlich künstliche Weise, indem ich für die Variabelen beliebige Wurzeln der Einheit einsetzte. Durch diese Vervollständigung der Beweisführung von \Name{Kronecker} war nun, wie schon oben bemerkt, auch zugleich für den Satz 3. ein Beweis gewonnen, welcher von meiner bisherigen Idealtheorie unabhängig war und folglich zu einer neuen Begründung derselben dienen konnte. Aber dieser Weg entspricht durchaus nicht meinen Wünschen, theils weil die Benutzung der Functionen von Variabelen mir immer als ein der Sache fremdes Hülfsmittel erscheint, theils weil die Durchführung aller Beweise ohne Zweifel einen größeren Raum erfordert, als in meiner damaligen Theorie.

So ruhte diese Frage mehrere Jahre ohne jeden Fortschritt, und sie kam erst auf's Neue in Bewegung, als mein Freund H. \Name{Weber} mir am 10. Februar 1887 von Marburg aus eine von ihm ausgearbeitete „Theorie der algebraischen Zahlen nach \Name{Kronecker}“ zuschickte, in welcher die Hauptsätze ausführlich und vollständig bewiesen wurden. Bei angestrengtem Nachdenken über diese Darstellung fand ich nun am 15. Februar den folgenden Satz, durch welchen nach meiner Ansicht die Theorie von \Name{Kronecker} noch eine wesentliche Vereinfachung gewinnt:

5. Wenn das Product \(GH\) aus zwei ganzen rationalen Functionen \(G\), \(H\) von beliebig vielen unabhängigen Variabelen \(u\) lauter \Sp{ganze} Coefficienten hat, so ist auch jedes Einzel-Product aus jedem Coefficienten von \(G\) und jedem Coefficienten von \(H\) eine \Sp{ganze} Größe.

Um nämlich zu beweisen, daß die oben mit \(Q\) bezeichnete Function lauter ganze Coefficienten hat, braucht man nicht mehr, wie es bei \Name{Kronecker} geschieht, die Gleichung (3) zu bilden, \NFolio{N95a}{110}welcher \(Q\) genügt, sondern dies folgt jetzt \Sp{unmittelbar} daraus, daß das Product \(F\) in (1) lauter ganze Coefficienten hat, also auch jedes Product aus jeder Größe \(x\), \(x'\), \(x''\ldots\) und aus jedem Coefficienten der Function \(G\) ganz ist.

Diese Bemerkung und ein vollständiger Beweis des Satzes 5. bildeten den Hauptinhalt meiner am 20. Februar 1887 abgesendeten Antwort an H. \Name{Weber}; dieser Beweis ist später in \Go{de-G92-s3}{§. 3} meiner Abhandlung „Ueber einen arithmetischen Satz von \Name{Gauss}“ veröffentlicht, welche sich in den Mittheilungen der Deutschen mathematischen Gesellschaft in Prag (1892) findet, und auf S. 7 daselbst, ebenso auch in der Vorrede zur vierten Auflage von \Name{Dirichlet}'s Zahlentheorie, habe ich auch die Wichtigkeit des Satzes 5. für die Theorie von \Name{Kronecker} besonders betont. Herr \Name{Hurwitz}, dem diese Abhandlung erst nach Abschluß seiner Arbeit bekannt geworden ist, knüpft an denselbeu\Sic{d078} Satz 5. an, für welchen er einen anderen Beweis giebt, und leitet daraus den Satz 2. ab. Ebenso weise ich in meinem Briefe vom 20. Februar 1887 wieder darauf hin, daß der zur Abkürzung \Sp{meiner} Idealtheorie brauchbare Satz 3. eine unmittelbare Folge des Satzes 5. ist, aber dies geschieht mit dem ausdrücklichen Zusatz, ich würde mir zehnmal überlegen, wie eine solche Abkürzung durchzuführen sei, ohne den einheitlichen Charakter der Theorie zu stören!

Hiermit komme ich zum letzten Theile meiner Erzählung. Ich erinnere zunächst an eine schöne Stelle der Disquisitiones Arithmeticae, die schon in meiner Jugend den tiefsten Eindruck auf mich gemacht hat. Im Art. 76 berichtet \Name{Gauss}, daß der Wilson'sche Satz zuerst von \Name{Waring} bekannt gemacht ist, und fährt fort: Sed neuter demonstrare potuit, et cel. Waring fatetur demonstrationem eo difficiliorem videri, quod nulla \Sp{notatio} fingi possit, quae numerum primum exprimat. --- At nostro quidem judicio hujusmodi veritates ex notionibus potius quam ex notationibus hauriri debebant. --- In diesen letzten Worten liegt, wenn sie im allgemeinsten Sinne genommen werden, der Ausspruch eines großen wissenschaftlichen Gedankens, die Entscheidung für das Innerliche im Gegensatz zu dem Aeußerlichen. Dieser Gegensatz wiederholt sich auch in der Mathematik auf fast allen Gebieten; man denke nur an die Functionen-Theorie, an \Name{Riemann}'s Definition der Functionen durch innerliche charakteristische Eigenschaften, aus welchen die äußerlichen Darstellungs-Formen mit Nothwendigkeit entspringen. Aber auch auf dem bei Weitem enger begrenzten und einfacheren Gebiete der Idealtheorie kommen beide Richtungen zur Geltung, und ich habe mich an verschiedenen \NFolio{N95a}{111}Stellen meiner oben erwähnten Schrift Sur la théorie des nombres entiers algébriques (am Schluß von \Go{de-F76-s12}{§. 12} und namentlich in der Einleitung) so ausführlich über die Anforderungen ausgesprochen, die ich mir damals wie heute bei dem Aufbau der Theorie stellte, daß ich nicht mehr darauf zurückzukommen brauche. Hiernach wird man es auch erklärlich finden, daß ich meiner Definition des Ideals durch eine charakteristische innerliche Eigenschaft den Vorzug gebe vor derjenigen durch eine äußerliche Darstellungsform, von welcher Herr \Name{Hurwitz} in seiner Abhandlung (II. 1.) ausgeht. Aus denselben Gründen konnte der oben erwähnte Beweis des Satzes 3., welcher sich auf den Satz 5. stützt, mich noch nicht völlig befriedigen, weil durch die Einmischung der Functionen von Variabelen die Reinheit der Theorie nach meiner Ansicht getrübt wird, und ich will jetzt berichten, auf welchem Wege es mir gelungen ist, das erstrebte Ziel zu erreichen.

Der am 15. Februar 1887 von mir gefundene Beweis des Satzes 5. geht so zu Werke (vergl. \Go{de-G92-s3}{§. 3} der Prager Abhandlung), daß zunächst der folgende sehr specielle Fall bewiesen wird, in welchem der eine Factor eine lineare Function ist:

6. Hat die ganze Function
\[f(x)=c_0x^n+c_1x^{n-1}+\cdots+c_n\]
lauter ganze Coefficienten, so gilt dasselbe von der ganzen Function
\[\frac{f(x)}{x-\omega}=a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n,\]
wo \(\omega\) eine Wurzel der Gleichung \(f(\omega)=0\) bedeutet.

Vergleicht man aber den Beweis dieses speciellen Satzes mit dem zu Anfang erwähnten, viel früher gefundenen Beweise (D. S. 529) des speciellen Falles des Satzes 3., in welchem \(\mathfrak{m}\) ein \Sp{zweigliedriger} Modul \([\alpha,\beta]\) ist, so erkennt man leicht ihre vollständige Identität; denn wenn man \(\alpha=\beta\omega\) setzt, so stimmt die Reihe der \(n\) Producte \(\beta\nu_r\), welche in dem letzteren auftreten, mit den obigen Coefficienten \(a_r\) überein\Fn{Es ist dies dieselbe Zahlenreihe, welche mir schon früher bei verschiedenen Gelegenheiten gute Dienste geleistet hatte (vergl. z. B. den Schluß von \Go{de-D82-s8}{§. 8} meiner Abhandlung Ueber die Discriminanten endlicher Körper oder D. \Go{de-V94-s167}{§. 167}).}. Da nun der vollständige Beweis des Satzes 5. (für Functionen von einer Variabelen, deren Betrachtung hier genügt) sich lediglich durch eine wiederholte Anwendung des speciellen Satzes 6. ergiebt, so lag die Vermuthung \NFolio{N95a}{112}nahe, daß auch der allgemeine Satz 3. oder 4. durch wiederholte Anwendung des speciellen Falles, wo \(\mathfrak{m}\) ein zweigliedriger Modul, oder \(m=2\) ist, sich würde ableiten lassen. Bei erneuter Beschäftigung mit dieser Frage ergab sich dies in der That am 22. October 1888, und zwar auf folgende unerwartet einfache Weise durch die vollständige Induction.

Ist \(n\) eine natürliche Zahl, und nimmt man an, der Satz 4. sei schon für alle Fälle bewiesen, wo \(m<n+2\), so kann man aus \(n+2\) gegebenen algebraischen Zahlen
\[\alpha, \beta, \mu_1, \mu_2\ldots\mu_n\]
auf rationale Weise \(2n+4\) Zahlen
\[\begin{aligned}&\alpha', \beta'\\&\alpha'', \nu_1, \nu_2\ldots\nu_n\\&\beta'', \varrho_1, \varrho_2\ldots\varrho_n\end{aligned}\]
ableiten, welche den drei Gleichungen
\[\begin{aligned}&\alpha\alpha'+\beta\beta'=1\\&\alpha\alpha''+\mu_1\nu_1+\cdots+\mu_n\nu_n=1\\&\beta\beta''+\mu_1\varrho_1+\cdots+\mu_n\varrho_n=1\end{aligned}\tag{4}\]
und zugleich den Bedingungen genügen, daß alle Producte
\[\begin{aligned}&\alpha\alpha', \alpha\beta', \beta\alpha', \beta\beta'\\&\alpha\alpha'', \alpha\nu_r, \mu_r\alpha'', \mu_r\nu_s\\&\beta\beta'', \beta\varrho_r, \mu_r\beta'', \mu_r\varrho_s\end{aligned}\tag{5}\]
ganze Zahlen werden, wo \(r\), \(s\) beliebige Zahlen aus der Reihe \(1\), \(2\ldots n\) bedeuten. Setzt man nun
\[\alpha'''=\alpha\alpha'\alpha'',\quad \beta'''=\beta\beta'\beta'',\quad \sigma_r=\alpha\alpha'\nu_r+\beta\beta'\varrho_r,\]
so sind auch diese \(n+2\) Zahlen aus den gegebenen auf rationale Weise gebildet; zufolge (4) befriedigen sie die Gleichung
\[\alpha\alpha'''+\beta\beta'''+\mu_1\sigma_1+\cdots+\mu_n\sigma_n=1,\]
und zufolge (5) sind alle Producte
\[\begin{aligned}&\alpha\alpha''', \alpha\beta''', \alpha\sigma_r\\&\beta\alpha''', \beta\beta''', \beta\sigma_r\\&\mu_r\alpha''', \mu_r\beta''', \mu_r\sigma_s\end{aligned}\] \NFolio{N95a}{113}ganze Zahlen, weil sie in der Form
\[\begin{aligned}&\alpha\alpha'\cdot\alpha\alpha'',\quad \alpha\beta'\cdot\beta\beta'',\quad \alpha\alpha'\cdot\alpha\nu_r+\alpha\beta'\cdot\beta\varrho_r\\&\alpha\alpha''\cdot\beta\alpha',\quad \beta\beta'\cdot\beta\beta'',\quad \alpha\nu_r\cdot\beta\alpha'+\beta\beta'\cdot\beta\varrho_r\\&\alpha\alpha'\cdot\mu_r\alpha'',\quad \beta\beta'\cdot\mu_r\beta'',\quad \alpha\alpha'\cdot\mu_r\nu_s+\beta\beta'\cdot\mu_r\varrho_s\end{aligned}\]
darstellbar sind, w. z. b. w.

Hiermit war endlich das, was ich so lange gesucht hatte, ein wirklich sachgemäßer Beweis der Sätze 3. und 4., also auch die Grundlage für die Neugestaltung meiner Idealtheorie gefunden. Indessen war ich auch mit diesem Inductionsbeweise noch nicht ganz zufrieden, weil in ihm die mechanische Rechnung vorherrscht, und bei längerem Nachdenken über den eigentlichen Grund seines Erfolges entdeckte ich am 9. November 1888 den allgemeinen Modulsatz
\[(\mathfrak{a}+\mathfrak{b}+\mathfrak{c})(\mathfrak{b}\mathfrak{c}+\mathfrak{c}\mathfrak{a}+\mathfrak{a}\mathfrak{b})=(\mathfrak{b}+\mathfrak{c})(\mathfrak{c}+\mathfrak{a})(\mathfrak{a}+\mathfrak{b}),\]
woraus die schließliche Form des Beweises entsprang (D. S. 530). Ich bemerke beiläufig, daß statt des dortigen Moduls
\[\mathfrak{n}=(\mathfrak{b}\mathfrak{c}+\mathfrak{c}\mathfrak{a}+\mathfrak{a}\mathfrak{b})\mathfrak{a}'\mathfrak{b}'\mathfrak{c}'\]
auch der Modul
\[\mathfrak{n}=\mathfrak{a}\mathfrak{b}'\mathfrak{c}'+\mathfrak{b}\mathfrak{c}'\mathfrak{a}'+\mathfrak{c}\mathfrak{a}'\mathfrak{b}'\]
hätte gewählt werden können, dessen Bau wohl etwas einfacher ist und sich genauer an den vorstehenden Inductionsbeweis anschließt; doch ziehe ich die erstere Wahl vor, weil bei der letzteren der Beweis, daß der Modul \(\mathfrak{z}=[1]\) durch \(\mathfrak{m}\mathfrak{n}\) theilbar ist, sich weniger einfach gestaltet.

Bedenkt man nun, mit wie wenigen Schritten man jetzt (D. \Go{de-V94-s173}{§. 173}) von dem Begriffe der ganzen Zahl zu dem Satze 3. und hiermit zur vollen Beherrschung der Idealtheorie gelangt, so kann, wie ich meine, gar kein Zweifel darüber bestehen, daß dieser Weg vor allen Dingen sachgemäßer, aber zugleich auch einfacher und bei Weitem kürzer ist, als der im Februar 1887 gefundene, welcher zunächst zu dem Functionen-Satze 5. und erst von diesem zu dem Zahlen-Satze 3. oder (wie in der Abhandlung des Herrn \Name{Hurwitz}) zu dem gleichwerthigen Satze 2. führt. Hierin bestehen die Gründe, auf denen mein im Eingange dieser Mittheilung ausgesprochenes Urtheil beruht.

Braunschweig, am 14. Januar 1895.

\selectlanguage{german}\frenchspacing
\UnitStart{N95b}{1}{1895b. Erweiterung eines Symbols}{1}
\Source{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen}, mathematisch-physikalische Klasse (1895), pp.~183–208}
\NFolio{N95b}{183}\ChapTitle{Ueber eine Erweiterung des Symbols \((\mathfrak{a},\mathfrak{b})\) in der Theorie der Moduln.}
\Center{Von \Name{R. Dedekind} in Braunschweig, ausw. Mitglied.}
\Center{(Vorgelegt am 11. Mai 1895 vom vorsitzenden Secretär.)}
Am Schlusse des Vorwortes zu meiner Abhandlung Ueber die Discriminanten endlicher Körper, welche der Königl. Gesellschaft am 5. August 1882 vorgelegt und in den Bd. 29 der Abhandlungen aufgenommen ist, habe ich hervorgehoben, daß alle in ihr gewonnenen Resultate einer wichtigen Verallgemeinerung fähig sind, zu welcher man dadurch gelangt, daß man den endlichen Körper \(\Omega\) nicht nur auf den Körper der rationalen Zahlen, sondern auch auf jeden in \(\Omega\) als Divisor enthaltenen Körper bezieht, wobei neben den gewöhnlichen Normen, Discriminanten, Spuren auch partielle oder relative, auf diesen Körper bezügliche Normen u. s. w. einzuführen, und gewisse rationale Zahlen durch Ideale dieses Körpers zu ersetzen sind. Die Durchführung dieser Verallgemeinerung erfordert, wie ich damals bemerkt habe, einige vorbereitende Untersuchungen, welche aber auch ein selbständiges Interesse darbieten, und unter diesen befindet sich die in der Ueberschrift genannte Erweiterung des in der Modultheorie auftretenden Symbols \((\mathfrak{a},\mathfrak{b})\), welche den Hauptgegenstand der folgenden Mittheilung bildet. Hierbei muß ich die Kenntniß des letzten Supplementes der vierten Auflage (1894) von \Name{Dirichlet}'s Vorlesungen über Zahlentheorie voraussetzen, welche ich kurz mit D. citiren werde.

\Head{\SecMark{N95b-s1}{§ 1}§ 1.}
Der Grundgedanke unserer Untersuchung ist der folgende. Aus dem Begriffe eines Moduls (D. \Go{de-V94-s168}{§ 168}) ergiebt sich eine unmittelbare Beziehung desselben zu dem Körper \(R\) der rationalen Zahlen, welche darin besteht, daß jede Zahl \(\alpha\) eines Moduls \(\mathfrak{a}\) durch Multiplication mit jeder ganzen rationalen Zahl \(a\) immer in \NFolio{N95b}{184}eine Zahl \(a\alpha\) desselben Moduls \(\mathfrak{a}\) verwandelt wird; bezeichnet man mit \(\mathfrak{z}\) den Inbegriff \([1]\) aller ganzen Zahlen des Körpers \(R\), so kann man diese Eigenschaft auch so aussprechen (D. S. 500), daß das Product \(\mathfrak{z}\mathfrak{a}\) stets theilbar durch \(\mathfrak{a}\) ist. Auf dieser Eigenschaft beruht ein großer Theil der allgemeinen Modultheorie. Ersetzen wir nun den Körper \(R\) durch einen beliebig gewählten endlichen Körper \(Z\), der aber ungeändert beibehalten wird, und bezeichnen wir mit \(z\) den Inbegriff aller in ihm enthaltenen ganzen Zahlen, so soll im Folgenden die Theorie aller derjenigen Moduln \(\mathfrak{a}\) entwickelt werden, welche die Eigenschaft besitzen, daß \(z\mathfrak{a}\) \Sp{durch} \(\mathfrak{a}\) \Sp{theilbar} ist. In unseren Zeichen wird dies durch
\[z\mathfrak{a}>\mathfrak{a} \text{ oder } z>\mathfrak{a}^0\tag{1}\]
ausgedrückt, wo \(\mathfrak{a}^0\) die Ordnung des Moduls \(\mathfrak{a}\) bedeutet (D. S. 505). Da in \(z\) auch die Zahl 1 enthalten, also immer \(\mathfrak{a}>z\mathfrak{a}\) ist, so ist diese Eigenschaft auch gleichbedeutend mit
\[z\mathfrak{a}=\mathfrak{a}.\tag{2}\]
Man kann sie auch so aussprechen, daß jede auf den Modul \(\mathfrak{a}\) bezügliche Congruenz mit jeder ganzen Zahl des Körpers \(Z\) multiplicirt werden darf (D. S. 508). Wenn nun der Modul \(\mathfrak{b}\) dieselbe Eigenschaft besitzt, so ergiebt sich aus den allgemeinen Sätzen (D. S. 502, 500, 504)
\[z(\mathfrak{a}+\mathfrak{b})=z\mathfrak{a}+z\mathfrak{b},\quad z(\mathfrak{a}-\mathfrak{b})>z\mathfrak{a}-z\mathfrak{b},\tag{3}\]
\[z(\mathfrak{a}\mathfrak{b})=(z\mathfrak{a})\mathfrak{b},\quad z\left(\frac{\mathfrak{b}}{\mathfrak{a}}\right)>\frac{z\mathfrak{b}}{\mathfrak{a}},\tag{4}\]
daß auch die vier Moduln \(\mathfrak{a}+\mathfrak{b}\), \(\mathfrak{a}-\mathfrak{b}\), \(\mathfrak{a}\mathfrak{b}\) und \(\mathfrak{b}:\mathfrak{a}\) von derselben Beschaffenheit sind. Mit Rücksicht auf diese Reproduction durch alle Modul-Operationen wollen wir der Kürze wegen ein für allemal festsetzen, daß unter einem \Sp{Modul} schlechthin, falls nicht das Gegentheil ausdrücklich bemerkt wird, im Folgenden stets ein solcher Modul \(\mathfrak{a}\) verstanden werden soll, welcher die durch (1) oder (2) ausgedrückte Eigenschaft besitzt.~---

Wir betrachten zunächst alle diejenigen \Sp{endlichen, von Null verschiedenen Moduln, deren Zahlen dem Körper} \(Z\) \Sp{angehören}. Zu der Bezeichnung dieser Moduln soll in der Regel die zweite Hälfte des lateinischen Alphabetes dienen, während die Buchstaben der ersten Hälfte meistens \Sp{Zahlen} des Körpers \(Z\) bedeuten. Da die Ordnung \(x^0\) eines solchen Moduls \(x\) aus lauter ganzen Zahlen besteht (D. S. 527), welche offenbar in \(Z\), also auch in \(z\) enthalten sind, so ist \(x^0>z\), und da zufolge \NFolio{N95b}{185}(1) auch \(z>x^0\) ist, so folgt \(x^0=z\), mithin ist jeder solche Modul \(x\) ein \Sp{Idealbruch} (D. S. 560. Anm.). Dieser Fall ist so wichtig für unsere Untersuchung, daß ich noch einige Worte zur Erläuterung hinzufügen will. Wenn \(x\) ein \Sp{ganzer} Modul, also \(x>z\) ist, so ist er offenbar ein \Sp{Ideal} (D. S. 551); hierbei bemerke ich ein für allemal, daß immer nur von solchen Idealen und Idealbrüchen die Rede sein wird, welche \Sp{im Körper} \(Z\) \Sp{enthalten} sind, was also künftig stets hinzuzudenken ist. Wenn aber der endliche Modul \(x\) auch gebrochene Zahlen enthält, so kann man eine von Null verschiedene ganze Zahl \(a\) des Körpers \(Z\) so wählen, daß alle Basiszahlen von \(x\) durch Multiplication mit \(a\) in ganze Zahlen verwandelt werden, und folglich \(xa\) ein Ideal \(y\) wird; allgemeiner, es giebt unendlich viele Paare von Idealen \(u\), \(v\) (z. B. \(u=za\), \(v=y\)), welche der Bedingung \(xu=v\) genügen, woraus \(x=v:u=vu^{-1}\), also auch \(x^{-1}=z:x=uv^{-1}=u:v\), und \(xx^{-1}=z\) folgt (D. S. 553, 506, 507). Unter allen diesen Paaren \(u\), \(v\) giebt es ein einziges, welches aus zwei \Sp{relativen Primidealen} \(u_0\), \(v_0\) besteht (D. S. 556), und jedes Paar ist von der Form \(u=wu_0\), \(v=wv_0\), wo \(w=u+v\) ein willkürliches Ideal bedeutet; zugleich leuchtet ein, daß \(u_0=z-x^{-1}\) der Inbegriff aller oben mit \(a\) bezeichneten Zahlen (einschließlich \(a=0\)), und ebenso \(v_0=z-x\), ferner \(u_0^{-1}=z+x\), \(v_0^{-1}=z+x^{-1}\) ist.~---

Aus den soeben betrachteten Moduln \(x\) bilden wir jetzt alle Moduln \(\mathfrak{p}\) von der allgemeineren Form
\[\mathfrak{p}=x\alpha,\tag{5}\]
wo \(\alpha\) jede beliebige, von Null verschiedene Zahl innerhalb oder außerhalb \(Z\) bedeutet. Diese Moduln \(\mathfrak{p}\) wollen wir kurz \Sp{einfache} Moduln nennen, weil sie für unsere Untersuchung genau dieselbe Bedeutung besitzen, wie die von Null verschiedenen \Sp{eingliedrigen} Moduln für die allgemeine Modultheorie (D. S. 494), und weil sie mit diesen letzteren zusammenfallen, wenn \(Z\) der Körper \(R\) der rationalen Zahlen ist.\Fn{Die Wahl des Buchstaben \(\mathfrak{p}\) soll also keineswegs an Primideale erinnern.} Jeder einfache Modul \(\mathfrak{p}\) ist offenbar ein endlicher, von Null verschiedener Modul, in welchem jedes Zahlenpaar ein nach \(Z\) \Sp{reducibeles} System bildet (D. S. 466), und man überzeugt sich leicht, daß hierdurch umgekehrt der gemeinsame Charakter aller einfachen Moduln auf invariante Weise bestimmt ist. Offenbar läßt sich aber jeder einfache Modul \(\mathfrak{p}\) auf unendlich viele verschiedene Arten in der Form (5) darstellen; ist nämlich \(y\) irgend ein mit \(x\) \Sp{äquivalenter} Idealbruch (D. S. 579), \NFolio{N95b}{186}also \(x=yc\), wo \(c\) irgend eine von Null verschiedene Zahl in \(Z\) bedeutet, so wird \(\mathfrak{p}=y\beta\), wo \(\beta=c\alpha\); man darf daher bei der Darstellung (5) auch immer annehmen, dass \(x\) ein ganzer Idealbruch, d. h. ein Ideal ist.

Zugleich leuchtet ein, daß jeder einfache Modul \(\mathfrak{p}\) ein \Sp{eigentlicher} Modul (D. S. 506), dass nämlich
\[\mathfrak{p}^0=z=\mathfrak{p}\mathfrak{p}^{-1},\quad \mathfrak{p}^{-1}=x^{-1}\alpha^{-1}\tag{6}\]
ist, und ebenso, daß Producte und Quotienten von einfachen Moduln wieder einfache Moduln sind. Hieraus folgt auch leicht, daß immer
\[(\mathfrak{a}-\mathfrak{b})\mathfrak{p}=\mathfrak{a}\mathfrak{p}-\mathfrak{b}\mathfrak{p}\tag{7}\]
ist; denn nach der allgemeinen Modultheorie (D. S. 502) ist die linke Seite theilbar durch die rechte, und ebenso ist \((\mathfrak{a}\mathfrak{p}-\mathfrak{b}\mathfrak{p})\mathfrak{p}^{-1}\) theilbar durch den Modul \(\mathfrak{a}\mathfrak{p}\mathfrak{p}^{-1}-\mathfrak{b}\mathfrak{p}\mathfrak{p}^{-1}\), d. h. durch \(\mathfrak{a}-\mathfrak{b}\), woraus durch Multiplication mit \(\mathfrak{p}\) folgt, daß auch die rechte Seite unserer Gleichung (7) durch die linke theilbar ist, w. z. b. w. Auf dieselbe Weise ergiebt sich, daß aus \(\mathfrak{a}\mathfrak{p}>\mathfrak{b}\mathfrak{p}\) stets \(\mathfrak{a}>\mathfrak{b}\), und aus \(\mathfrak{a}\mathfrak{p}=\mathfrak{b}\mathfrak{p}\) stets \(\mathfrak{a}=\mathfrak{b}\) folgt.

\Head{\SecMark{N95b-s2}{§ 2}§ 2.}
Wir wenden uns jetzt zum Beweise von Sätzen, auf denen die Einführung eines neuen Symbols beruht, und bei welchen die Analogie zwischen unseren einfachen Moduln und den eingliedrigen Moduln der allgemeinen Theorie noch deutlicher hervortritt (vergl. D. S. 514).

I. \Sp{Jedes von Null verschiedene Vielfache} \(\mathfrak{q}\) \Sp{eines einfachen Moduls} \(\mathfrak{p}\) \Sp{ist ein einfacher Modul von der Form}
\[\mathfrak{q}=u\mathfrak{p},\tag{8}\]
\Sp{wo} \(u\) \Sp{ein Ideal bedeutet, dessen Norm}
\[(z,u)=N(u)=(\mathfrak{p},\mathfrak{q})\tag{9}\]
\Sp{ist}.

Denn aus der Theilbarkeit von \(\mathfrak{q}\) durch \(\mathfrak{p}\) folgt durch Multiplication mit \(\mathfrak{p}^{-1}\), daß der von Null verschiedene Modul \(\mathfrak{q}\mathfrak{p}^{-1}\) durch \(z\) theilbar, also ein Ideal \(u\) ist, woraus sich (8) ergiebt; da ferner \(\mathfrak{p}\) von der Form (5) ist, wo \(x\) als ein Ideal angenommen werden darf, so ergiebt sich nach bekannten Sätzen (D. S. 510, 564)
\[(\mathfrak{p},\mathfrak{q})=(x\alpha,ux\alpha)=(x,ux)=N(u),\]
w. z. b. w.

\NFolio{N95b}{187}Wir bemerken zunächst, daß das in (8) auftretende Ideal \(u\) durch \(\mathfrak{p}\) und \(\mathfrak{q}\) vollständig bestimmt ist, weil aus (8) durch Multiplication mit \(\mathfrak{p}^{-1}\) wieder \(u=\mathfrak{q}\mathfrak{p}^{-1}\) folgt. Bedeutet ferner \(\pi\) irgend eine von Null verschiedene Zahl in \(\mathfrak{p}\), so ist \(z\pi>\mathfrak{p}\), also \(z\pi=u\mathfrak{p}\), wo \(u=\pi\mathfrak{p}^{-1}\) ein Ideal; offenbar entsprechen allen Zahlen \(\pi\) lauter äquivalente Ideale \(u\) (D. S. 573), und umgekehrt, wenn das Ideal \(u'\) mit \(u\) äquivalent, also \(u'=cu\) ist, wo \(c\) eine Zahl des Körpers \(Z\) bedeutet, so ist die Zahl \(\pi'=c\pi\) in \(\mathfrak{p}\) enthalten, und \(u'=\pi'\mathfrak{p}^{-1}\); man kann daher (D. S. 579) die Zahl \(\pi\) aus \(\mathfrak{p}\) auch immer so auswählen, daß \(\pi\mathfrak{p}^{-1}\) \Sp{relatives Primideal} zu irgend einem gegebenen Ideale wird.

Sodann benutzen wir den vorstehenden Satz, um für einen beliebigen Modul \(\mathfrak{m}\) und einen \Sp{einfachen} Modul \(\mathfrak{p}\) ein neues Symbol \((\mathfrak{p};\mathfrak{m})\) zu erklären, in welchem wir die beiden Moduln nicht durch ein Komma, sondern durch ein Semikolon von einander trennen. Hierbei sind zwei Fälle zu unterscheiden, je nachdem \((\mathfrak{p},\mathfrak{m})>0\) oder \(=0\) ist (D. S. 509). Da immer \((\mathfrak{p},\mathfrak{m})\mathfrak{p}\) durch \(\mathfrak{p}-\mathfrak{m}\) theilbar ist (D. S. 511), so ist im \Sp{ersten} Falle auch \(\mathfrak{p}-\mathfrak{m}\) ein von Null verschiedenes Vielfache \(\mathfrak{q}\) von \(\mathfrak{p}\), und wir definiren \((\mathfrak{p};\mathfrak{m})\) gemäß (8) als das durch die Gleichung
\[\mathfrak{p}-\mathfrak{m}=(\mathfrak{p};\mathfrak{m})\mathfrak{p}\tag{10}\]
vollständig bestimmte Ideal\Fn{Ist \(x\) ein Idealbruch, so ist z. B. \((z;x)=v_0\), \((x;z)=u_0\), wo \(u_0\) und \(v_0\) dieselbe Bedeutung für \(x\) haben, wie in \Go{de-N95b-s1}{§ 1}.}
\[(\mathfrak{p};\mathfrak{m})=(\mathfrak{p}-\mathfrak{m})\mathfrak{p}^{-1},\tag{11}\]
und da immer \((\mathfrak{p},\mathfrak{m})=(\mathfrak{p},\mathfrak{p}-\mathfrak{m})\) ist (D. S. 510), so folgt aus (9) auch
\[(\mathfrak{p},\mathfrak{m})=N(\mathfrak{p};\mathfrak{m}).\tag{12}\]
Da umgekehrt, wenn \(\mathfrak{p}-\mathfrak{m}\) von Null verschieden ist, zufolge (8) und (9) dasselbe auch von \((\mathfrak{p},\mathfrak{m})\) gilt, so tritt der \Sp{zweite} Fall \((\mathfrak{p},\mathfrak{m})=0\) stets und nur dann ein, wenn \(\mathfrak{p}-\mathfrak{m}=0\) ist, und dann wollen wir auch
\[(\mathfrak{p};\mathfrak{m})=0\tag{13}\]
setzen, weil hierdurch die Gleichungen (10), (11), (12) erhalten bleiben. In allen Fällen ist offenbar
\[(\mathfrak{p};\mathfrak{m})=(\mathfrak{p};\mathfrak{p}-\mathfrak{m}).\tag{14}\]
Ebenso geht aus (10) hervor, daß die Gleichung
\[(\mathfrak{p};\mathfrak{m})=z \text{ gleichbedeutend mit } \mathfrak{p}>\mathfrak{m}\tag{15}\] \NFolio{N95b}{188}ist. Multiplicirt man ferner (10) mit einem beliebigen \Sp{einfachen} Modul \(\mathfrak{p}'\), so folgt mit Rücksicht auf (7) der in allen Fällen geltende Satz
\[(\mathfrak{p}\mathfrak{p}';\mathfrak{m}\mathfrak{p}')=(\mathfrak{p};\mathfrak{m}).\tag{16}\]

Durch wiederholte Anwendung des Satzes I und der daraus gezogenen Folgerungen ergiebt sich der Satz

II. \Sp{Sind} \(\mathfrak{a}\), \(\mathfrak{b}\) \Sp{beliebige Moduln, so ist} \((\mathfrak{a},\mathfrak{b})\) \Sp{entweder} \(=0\) \Sp{oder die Norm eines Ideals} \(u\).

Ist nämlich \((\mathfrak{a},\mathfrak{b})=1\), also \(\mathfrak{a}>\mathfrak{b}\), so wird dem Satze durch \(u=z\) genügt. Ist aber \((\mathfrak{a},\mathfrak{b})>1\), so kann man aus \(\mathfrak{a}\) immer ein System \(\mathfrak{P}\) von einfachen Moduln \(\mathfrak{p}_1\), \(\mathfrak{p}_2,\ldots\mathfrak{p}_n\) in endlicher Anzahl \(n\) so auswählen, daß
\[\mathfrak{a}=(\mathfrak{a}-\mathfrak{b})+\mathfrak{p}_1+\mathfrak{p}_2+\cdots+\mathfrak{p}_n\tag{17}\]
wird; denn wenn z. B. die Zahlen \(\alpha_1\), \(\alpha_2,\ldots\alpha_s\), wo \(s=(\mathfrak{a},\mathfrak{b})\), ein \Sp{Restsystem} von \(\mathfrak{a}\) nach \(\mathfrak{b}\) bilden (D. S. 509), so ist offenbar auch \(\mathfrak{a}=(\mathfrak{a}-\mathfrak{b})+z\alpha_1+z\alpha_2+\cdots+z\alpha_s\), und dies ist nur ein specieller Fall der allgemeinen Darstellung (17). Setzt man nun, wenn \(\nu\) irgend eine der Zahlen \(1\), \(2,\ldots n\) bedeutet,
\[\mathfrak{a}_{\nu-1}=(\mathfrak{a}-\mathfrak{b})+\mathfrak{p}_\nu+\mathfrak{p}_{\nu+1}+\cdots+\mathfrak{p}_n\tag{18}\]
und außerdem \(\mathfrak{a}_n=\mathfrak{a}-\mathfrak{b}\), so ist \(\mathfrak{a}_0=\mathfrak{a}\) und
\[\mathfrak{a}_{\nu-1}=\mathfrak{p}_\nu+\mathfrak{a}_\nu<\mathfrak{a}_\nu,\tag{19}\]
also nach bekannten Sätzen (D. S. 510)
\[(\mathfrak{a},\mathfrak{b})=(\mathfrak{a}_0,\mathfrak{a}_n)=(\mathfrak{a}_0,\mathfrak{a}_1)(\mathfrak{a}_1,\mathfrak{a}_2)\ldots(\mathfrak{a}_{n-1},\mathfrak{a}_n)\]
und mit Rücksicht auf (12)
\[(\mathfrak{a}_{\nu-1},\mathfrak{a}_\nu)=(\mathfrak{p}_\nu+\mathfrak{a}_\nu,\mathfrak{a}_\nu)=(\mathfrak{p}_\nu,\mathfrak{a}_\nu)=N(\mathfrak{p}_\nu;\mathfrak{a}_\nu).\]
Setzt man daher das Idealproduct
\[(\mathfrak{p}_1;\mathfrak{a}_1)(\mathfrak{p}_2;\mathfrak{a}_2)\ldots(\mathfrak{p}_n;\mathfrak{a}_n)=u,\tag{20}\]
so folgt aus dem bekannten Satze über die Norm eines Productes (D. S. 564) das Resultat
\[(\mathfrak{a},\mathfrak{b})=N(u),\tag{21}\]
w. z. b. w.

Es liegt nun die Vermuthung sehr nahe, daß das in (20) gebildete Idealproduct \(u\), dessen Norm \(=(\mathfrak{a},\mathfrak{b})\), sowohl von der \Sp{Reihenfolge} der in der Darstellung (17) des Moduls \(\mathfrak{a}\) auftretenden einfachen Moduln \(\mathfrak{p}_\nu\) als auch von der \Sp{Auswahl des Systems} \(\mathfrak{P}\) dieser Moduln gänzlich unabhängig, also invariant \NFolio{N95b}{189}durch \(\mathfrak{a}\) und \(\mathfrak{b}\) bestimmt ist. Um dies zu beweisen, schicken wir folgenden Hülfssatz voraus:

III. \Sp{Sind} \(\mathfrak{p}\), \(\mathfrak{q}\) \Sp{einfache Moduln, und setzt man zur Abkürzung}
\[\mathfrak{p}'=\mathfrak{p}-(\mathfrak{q}+\mathfrak{m}),\quad \mathfrak{q}'=\mathfrak{q}-(\mathfrak{p}+\mathfrak{m}),\tag{22}\]
\Sp{wo} \(\mathfrak{m}\) \Sp{ein beliebiger Modul, so ist}
\[\mathfrak{q}'(\mathfrak{p}-\mathfrak{m})=\mathfrak{p}'(\mathfrak{q}-\mathfrak{m}).\tag{23}\]

Dies ergiebt sich ziemlich leicht aus dem in der allgemeinen Modultheorie (D. S. 499) bewiesenen, für je drei Moduln \(\mathfrak{m}\), \(\mathfrak{p}\), \(\mathfrak{q}\) gültigen Satze
\[(\mathfrak{p}+\mathfrak{m})-(\mathfrak{q}+\mathfrak{m})=\mathfrak{p}'+\mathfrak{m}=\mathfrak{q}'+\mathfrak{m},\tag{24}\]
woraus wir die für unseren Zweck hinreichenden Folgerungen
\[\mathfrak{p}'>\mathfrak{q}'+\mathfrak{m},\quad \mathfrak{q}'>\mathfrak{p}'+\mathfrak{m}\tag{25}\]
ziehen. Nehmen wir nun zunächst an, die Moduln \(\mathfrak{p}-\mathfrak{m}\) und \(\mathfrak{q}-\mathfrak{m}\) seien beide von Null verschieden, so gilt dasselbe auch von \(\mathfrak{p}'\) und \(\mathfrak{q}'\), weil zufolge (22) offenbar \(\mathfrak{p}-\mathfrak{m}>\mathfrak{p}'\) und \(\mathfrak{q}-\mathfrak{m}>\mathfrak{q}'\) ist; da ferner \(\mathfrak{p}'>\mathfrak{p}\) und \(\mathfrak{q}'>\mathfrak{q}\), so sind (nach dem Satze I) auch \(\mathfrak{p}'\), \(\mathfrak{q}'\), \(\mathfrak{p}-\mathfrak{m}\), \(\mathfrak{q}-\mathfrak{m}\) einfache Moduln, und man kann daher
\[\mathfrak{p}-\mathfrak{m}=p\mathfrak{p}',\quad \mathfrak{q}-\mathfrak{m}=q\mathfrak{q}'\tag{26}\]
setzen, wo \(p\), \(q\) Ideale bedeuten, deren \Sp{Identität} wir jetzt beweisen wollen. Aus der ersten der durch (25) ausgedrückten Theilbarkeiten ergiebt sich durch Multiplication mit \(q\) zunächst \(q\mathfrak{p}'>q\mathfrak{q}'+q\mathfrak{m}\); beide Moduln \(q\mathfrak{q}'\), \(q\mathfrak{m}\) sind aber durch \(\mathfrak{m}\) theilbar, der erstere zufolge (26), und der letztere, weil \(q>z\) ist; mithin ist auch \(q\mathfrak{p}'>\mathfrak{m}\), und da ferner \(q\mathfrak{p}'>\mathfrak{p}'>\mathfrak{p}\), so ist \(q\mathfrak{p}'\) ein gemeinsames Vielfaches von \(\mathfrak{m}\) und \(\mathfrak{p}\), also auch theilbar durch \(\mathfrak{p}-\mathfrak{m}\), d. h. \(q\mathfrak{p}'>p\mathfrak{p}'\), und hieraus ergiebt sich \(q>p\), weil \(\mathfrak{p}'\) ein einfacher Modul ist. Zufolge der Symmetrie ist ebenso \(p>q\), also wirklich
\[p=q,\tag{27}\]
und der Satz (23) ist daher eine unmittelbare Folge von (26), w. z. b. w. Dieser Satz gilt aber auch dann, wenn man die obige Annahme fallen läßt, daß \(\mathfrak{p}-\mathfrak{m}\) und \(\mathfrak{q}-\mathfrak{m}\) beide von Null verschieden sind. Dies leuchtet unmittelbar ein, wenn beide Moduln \(=0\) sind. Wenn ferner \(\mathfrak{p}-\mathfrak{m}=0\), aber \(\mathfrak{q}-\mathfrak{m}\), also auch \(\mathfrak{q}'\) von Null verschieden ist, so behält das Ideal \(q\) seine Bedeutung, und der obige Beweis für die Theilbarkeit von \(q\mathfrak{p}'\) durch \(\mathfrak{p}-\mathfrak{m}\) bleibt \NFolio{N95b}{190}bestehen, mithin ist \(\mathfrak{p}'=0\), und der Satz (23) auch jetzt richtig, w. z. b. w.

Drückt man die in (23) auftretenden Moduln gemäß (10) aus, so nimmt unser Satz folgende Form an:

IV. \Sp{Sind} \(\mathfrak{p}\), \(\mathfrak{q}\) \Sp{einfache Moduln, während} \(\mathfrak{m}\) \Sp{einen beliebigen Modul bedeutet, so ist}
\[(\mathfrak{q};\mathfrak{p}+\mathfrak{m})(\mathfrak{p};\mathfrak{m})=(\mathfrak{p};\mathfrak{q}+\mathfrak{m})(\mathfrak{q};\mathfrak{m}).\tag{28}\]

Mit Hülfe desselben beweisen wir leicht, daß die \Sp{Reihenfolge}, nach welcher aus den in (17) auftretenden einfachen Moduln \(\mathfrak{p}_\nu\) die Moduln \(\mathfrak{a}_\nu\) in (18), (19) und die Ideale \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)\) gebildet werden, keinen Einfluß auf deren Product \(u\) in (20) ausübt. In der That, ändert man diese Reihenfolge nur soweit ab, daß zwei Nachbaren \(\mathfrak{p}_{\mu-1}\) und \(\mathfrak{p}_\mu\) ihre Plätze mit einander vertauschen, alle übrigen \(\mathfrak{p}_\nu\) ihren Platz behaupten, so bleiben auch alle Moduln \(\mathfrak{a}_\nu\) mit einziger Ausnahme von \(\mathfrak{a}_{\mu-1}\) ungeändert, welcher in
\[(\mathfrak{a}-\mathfrak{b})+\mathfrak{p}_{\mu-1}+\mathfrak{p}_{\mu+1}+\cdots+\mathfrak{p}_n=\mathfrak{p}_{\mu-1}+\mathfrak{a}_\mu\]
übergeht; zugleich bleiben alle Factoren des Productes \(u\) in (20) ungeändert mit Ausnahme von
\[(\mathfrak{p}_{\mu-1};\mathfrak{a}_{\mu-1}) \text{ und } (\mathfrak{p}_\mu;\mathfrak{a}_\mu),\]
welche resp. in
\[(\mathfrak{p}_\mu;\mathfrak{p}_{\mu-1}+\mathfrak{a}_\mu) \text{ und } (\mathfrak{p}_{\mu-1};\mathfrak{a}_\mu)\]
übergehen; da aber \(\mathfrak{a}_{\mu-1}=\mathfrak{p}_\mu+\mathfrak{a}_\mu\) ist, so folgt aus (28), wenn man \(\mathfrak{q}=\mathfrak{p}_{\mu-1}\), \(\mathfrak{p}=\mathfrak{p}_\mu\), \(\mathfrak{m}=\mathfrak{a}_\mu\) setzt, daß das Product der beiden ersteren Moduln mit dem der beiden letzteren identisch ist, also das Product \(u\) ungeändert bleibt. Dasselbe gilt daher auch für \Sp{jede} Abänderung der Reihenfolge, weil eine solche bekanntlich immer durch fortgesetzte Vertauschung von zwei Nachbaren hervorgebracht werden kann, und wir dürfen daher sagen, das Idealproduct \(u\) entspreche dem \Sp{Systeme} \(\mathfrak{P}\) der \(n\) einfachen Moduln \(\mathfrak{p}_\nu\), welche in der Darstellung (17) des Moduls \(\mathfrak{a}\) auftreten.

Noch leichter läßt sich nun zeigen, daß das Ideal \(u\) auch von der \Sp{Auswahl} des Systems \(\mathfrak{P}\) unabhängig ist. Nehmen wir nämlich einmal an, es reiche schon das System \(\mathfrak{P}_1\) der \(n-1\) einfachen Moduln \(\mathfrak{p}_2\), \(\mathfrak{p}_3\ldots\mathfrak{p}_n\) zu einer solchen Darstellung von \(\mathfrak{a}\) aus, es sei also
\[\mathfrak{a}=(\mathfrak{a}-\mathfrak{b})+\mathfrak{p}_2+\mathfrak{p}_3+\cdots+\mathfrak{p}_n,\tag{29}\]
so wird, wenn man zu \(\mathfrak{P}_1\) einen \Sp{beliebigen}, durch \(\mathfrak{a}\) theilbaren einfachen Modul \(\mathfrak{p}_1\) hinzufügt, ein System \(\mathfrak{P}\) von \(n\) einfachen \NFolio{N95b}{191}Moduln \(\mathfrak{p}_\nu\) entstehen, welches der Bedingung (17) genügt, weil \(\mathfrak{a}+\mathfrak{p}_1=\mathfrak{a}\) ist. Behält man nun die früheren Bezeichnungen bei, so entspricht dem System \(\mathfrak{P}_1\) das Idealproduct
\[u_1=(\mathfrak{p}_2;\mathfrak{a}_2)(\mathfrak{p}_3;\mathfrak{a}_3)\ldots(\mathfrak{p}_n;\mathfrak{a}_n),\]
und folglich ist \(u=(\mathfrak{p}_1;\mathfrak{a}_1)u_1\); da aber zufolge (29) schon \(\mathfrak{a}_1=\mathfrak{a}\), also auch \(\mathfrak{p}_1>\mathfrak{a}_1\) ist, so folgt aus (15), daß \((\mathfrak{p}_1;\mathfrak{a}_1)=z\), mithin \(u_1=u\) ist. Dasselbe ergiebt sich auch daraus, daß zufolge (21) gewiß \(N(u)=N(u_1)\), also \(N(\mathfrak{p}_1;\mathfrak{a}_1)=1\) ist. Nennen wir der Kürze halber, indem wir die beiden Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) festhalten, jedes System \(\mathfrak{P}\) von \(n\) einfachen Moduln \(\mathfrak{p}_\nu\), welches der Bedingung (17) genügt, ein \Sp{vollständiges} System, so können wir das eben gewonnene Resultat offenbar so aussprechen, daß ein solches System \(\mathfrak{P}\) durch Aufnahme von beliebig vielen einfachen, durch \(\mathfrak{a}\) theilbaren Moduln in ein ebenfalls vollständiges System \(\mathfrak{R}\) übergeht, und daß beiden Systemen \(\mathfrak{P}\) und \(\mathfrak{R}\) ein und dasselbe Idealproduct \(u\) entspricht. Ist nun \(\mathfrak{Q}\) ebenfalls ein vollständiges System, und bezeichnet man mit \(\mathfrak{R}\) das aus \(\mathfrak{P}\) und \(\mathfrak{Q}\) zusammengesetzte System, welches aus \(\mathfrak{P}\) durch Hinzufügung von \(\mathfrak{Q}\), aus \(\mathfrak{Q}\) durch Hinzufügung von \(\mathfrak{P}\) entsteht, so leuchtet ein, daß auch den beiden Systemen \(\mathfrak{P}\), \(\mathfrak{Q}\) ein und dasselbe Idealproduct \(u\) entspricht, w. z. b. w.

Ist \(\mathfrak{a}\) selbst ein \Sp{einfacher} Modul, so wird die Darstellung (17) durch \(n=1\), \(\mathfrak{p}_1=\mathfrak{a}\) erfüllt, d. h. \(\mathfrak{a}\) selbst bildet ein vollständiges System, und das ihm entsprechende Idealproduct \(u\) reducirt sich auf den einzigen Factor \((\mathfrak{a};\mathfrak{a}-\mathfrak{b})\), welcher nach (14) mit \((\mathfrak{a};\mathfrak{b})\) identisch ist. Wir wollen daher, wenn \(\mathfrak{a}\) und \(\mathfrak{b}\) wieder beliebige Moduln bedeuten, welche der Bedingung \((\mathfrak{a},\mathfrak{b})>1\) genügen, das \Sp{invariante}, von der Darstellung (17) gänzlich unabhängige Idealproduct \(u\) in (20) auch mit dem Symbol \((\mathfrak{a};\mathfrak{b})\) bezeichnen; es wird daher
\[(\mathfrak{a};\mathfrak{b})=(\mathfrak{p}_1;\mathfrak{a}_1)(\mathfrak{p}_2;\mathfrak{a}_2)\ldots(\mathfrak{p}_n;\mathfrak{a}_n),\tag{30}\]
wo \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_n\) einfache Moduln bedeuten, welche der Bedingung (17) genügen, während \(\mathfrak{a}_1\), \(\mathfrak{a}_2\ldots\mathfrak{a}_n\) durch (18) oder (19) bestimmt sind; die Bedeutung jedes Factors von \((\mathfrak{a};\mathfrak{b})\) ist früher in (11) erklärt. Zufolge (21) ist zugleich
\[(\mathfrak{a},\mathfrak{b})=N(\mathfrak{a};\mathfrak{b}).\tag{31}\]

Wir betrachten nun noch die beiden, bis jetzt ausgeschlossenen Fälle, wo \((\mathfrak{a},\mathfrak{b})=1\) oder \(=0\) ist. Der \Sp{erstere} Fall tritt dann und nur dann ein, wenn \(\mathfrak{a}>\mathfrak{b}\) ist (also immer für \(\mathfrak{a}=0\)); soll \NFolio{N95b}{192}nun das Gesetz (31) bestehen bleiben, so müssen wir definiren
\[(\mathfrak{a};\mathfrak{b})=z, \text{ wenn } (\mathfrak{a},\mathfrak{b})=1.\tag{32}\]
Aber man kann auch (mit einziger Ausnahme des Falles \(\mathfrak{a}=0\)) die Definition (30) anwenden; denn jedes beliebig ausgewählte System \(\mathfrak{P}\) von einfachen, durch \(\mathfrak{a}\) theilbaren Moduln \(\mathfrak{p}_\nu\) ist im obigen Sinne ein vollständiges System, und da nach (15) jeder Factor \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)=z\) wird, weil \(\mathfrak{a}_\nu=\mathfrak{a}\) ist, so folgt aus (30) auch (32). Soll endlich das Gesetz (31) auch im \Sp{zweiten} Falle erhalten bleiben, so müssen wir definiren
\[(\mathfrak{a};\mathfrak{b})=0, \text{ wenn } (\mathfrak{a},\mathfrak{b})=0,\tag{33}\]
und man überzeugt sich leicht, daß dies mit (13) und auch mit (30) verträglich ist, wenn in diesem Falle überhaupt eine Darstellung von der Form (17) existirt.

Die Wahl der Bezeichnung \((\mathfrak{a};\mathfrak{b})\), in welche freilich die nothwendige Beziehung auf den Körper \(Z\) oder das Ideal \(z\) nicht aufgenommen ist, rechtfertigt sich zunächst dadurch, daß \((\mathfrak{a};\mathfrak{b})\), wenn \(Z\) der Körper \(R\) der \Sp{rationalen} Zahlen, also \(z\) das System \(\mathfrak{z}\) aller ganzen rationalen Zahlen ist, mit \((\mathfrak{a},\mathfrak{b})\) oder vielmehr mit dem eingliedrigen Modul \(\mathfrak{z}(\mathfrak{a},\mathfrak{b})\) zusammenfällt; dies folgt unmittelbar aus (31) oder auch aus (11) und (30). Außerdem gelten aber für das neue Symbol \((\mathfrak{a};\mathfrak{b})\), wie wir jetzt beweisen wollen, auch dieselben Hauptsätze (D. S. 510, 511), wie für das alte Symbol \((\mathfrak{a},\mathfrak{b})\)\Fn{Vergl. auch \Go{de-W82-s6}{§ 6} der von H. \Name{Weber} und mir verfaßten Abhandlung Theorie der algebraischen Functionen einer Veränderlichen (Crelle's Journal Bd. 92).}.

\Head{\SecMark{N95b-s3}{§ 3}§ 3.}
Die Darstellung (17) und das daraus abgeleitete Idealproduct in (20) oder (30) bleibt offenbar ungeändert, wenn \(\mathfrak{a}\) festgehalten, aber \(\mathfrak{b}\) durch \(\mathfrak{a}-\mathfrak{b}\) ersetzt wird; hieraus folgt unmittelbar der Satz
\[(\mathfrak{a};\mathfrak{b})=(\mathfrak{a};\mathfrak{a}-\mathfrak{b}).\tag{34}\]

Aus der Darstellung (17) folgt ferner durch Addition von \(\mathfrak{b}\), weil \((\mathfrak{a}-\mathfrak{b})+\mathfrak{b}=\mathfrak{b}=(\mathfrak{a}+\mathfrak{b})-\mathfrak{b}\) ist, die Darstellung
\[\mathfrak{a}+\mathfrak{b}=\mathfrak{b}+\mathfrak{p}_1+\mathfrak{p}_2+\cdots+\mathfrak{p}_n,\]
welche für die beiden Moduln \(\mathfrak{a}+\mathfrak{b}\), \(\mathfrak{b}\) dieselbe Bedeutung hat, wie (17) für \(\mathfrak{a}\), \(\mathfrak{b}\); wir bilden daher, wie in (18), die entsprechende Kette \NFolio{N95b}{193}der Moduln
\[\mathfrak{a}_{\nu-1}'=\mathfrak{b}+\mathfrak{p}_\nu+\mathfrak{p}_{\nu+1}+\cdots+\mathfrak{p}_n,\quad \mathfrak{a}_n'=\mathfrak{b}\]
und erhalten nach (30) zunächst
\[(\mathfrak{a}+\mathfrak{b};\mathfrak{b})=(\mathfrak{p}_1;\mathfrak{a}_1')(\mathfrak{p}_2;\mathfrak{a}_2')\ldots(\mathfrak{p}_n;\mathfrak{a}_n').\]
Zwischen den beiden Ketten der Moduln \(\mathfrak{a}_\nu\) und \(\mathfrak{a}_\nu'\) besteht nun die durch die beiden Gleichungen
\[\mathfrak{a}_\nu'=\mathfrak{b}+\mathfrak{a}_\nu,\quad \mathfrak{a}_\nu=\mathfrak{a}-\mathfrak{a}_\nu'\]
ausgedrückte Correspondenz (vergl. D. S. 499 Anm.); die erste ergiebt sich unmittelbar aus (18) durch Addition von \(\mathfrak{b}\), und aus ihr folgt die zweite; da nämlich \(\mathfrak{a}_\nu>\mathfrak{a}\) ist, so gilt nach einem Satze der allgemeinen Modultheorie (D. S. 498) die Gleichung
\[(\mathfrak{a}-\mathfrak{b})+\mathfrak{a}_\nu=\mathfrak{a}-(\mathfrak{b}+\mathfrak{a}_\nu),\]
welche mit der zu beweisenden zusammenfällt, weil \(\mathfrak{a}-\mathfrak{b}>\mathfrak{a}_\nu\) ist. Da ferner \(\mathfrak{p}_\nu>\mathfrak{a}\) ist, so folgt hieraus weiter
\[\mathfrak{p}_\nu-\mathfrak{a}_\nu=\mathfrak{p}_\nu-\mathfrak{a}-\mathfrak{a}_\nu'=\mathfrak{p}_\nu-\mathfrak{a}_\nu',\]
also nach (14) oder (34) auch
\[(\mathfrak{p}_\nu;\mathfrak{a}_\nu)=(\mathfrak{p}_\nu;\mathfrak{a}_\nu'),\]
und wir erhalten den Satz
\[(\mathfrak{a};\mathfrak{b})=(\mathfrak{a}+\mathfrak{b};\mathfrak{b}).\tag{35}\]

Aus der Darstellung (17) folgt ferner durch Multiplication mit einem beliebigen \Sp{einfachen} Modul \(\mathfrak{p}\) und mit Rücksicht auf (7) die Darstellung
\[\mathfrak{a}\mathfrak{p}=(\mathfrak{a}\mathfrak{p}-\mathfrak{b}\mathfrak{p})+\mathfrak{p}\mathfrak{p}_1+\mathfrak{p}\mathfrak{p}_2+\cdots+\mathfrak{p}\mathfrak{p}_n;\]
der Kette der Moduln \(\mathfrak{a}_\nu\) entspricht jetzt die Kette der Moduln \(\mathfrak{a}_\nu\mathfrak{p}\), und hieraus ergiebt sich mit Rücksicht auf (16) der Satz
\[(\mathfrak{a}\mathfrak{p};\mathfrak{b}\mathfrak{p})=(\mathfrak{a};\mathfrak{b}).\tag{36}\]

Da ferner \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)\mathfrak{p}_\nu=\mathfrak{p}_\nu-\mathfrak{a}_\nu>\mathfrak{a}_\nu\), und auch \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)\mathfrak{a}_\nu>\mathfrak{a}_\nu\) ist, weil \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)>z\), so folgt aus (19) durch Multiplication mit \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)\), daß auch \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)\mathfrak{a}_{\nu-1}>\mathfrak{a}_\nu\), und da \(\mathfrak{a}_0=\mathfrak{a}\) und \(\mathfrak{a}_n=\mathfrak{a}-\mathfrak{b}\), so ergiebt sich aus (30) der Satz
\[(\mathfrak{a};\mathfrak{b})\mathfrak{a}>\mathfrak{a}-\mathfrak{b}.\tag{37}\]

Ist endlich \(\mathfrak{a}<\mathfrak{b}\), und \(\mathfrak{b}<\mathfrak{c}\), so ergiebt sich auch leicht der Satz
\[(\mathfrak{a};\mathfrak{c})=(\mathfrak{a};\mathfrak{b})(\mathfrak{b};\mathfrak{c}),\tag{38}\]
wenn man die Darstellung (17), in welcher \(\mathfrak{a}-\mathfrak{b}=\mathfrak{b}\) ist, mit einer \NFolio{N95b}{194}Darstellung von der Form
\[\mathfrak{b}=\mathfrak{c}+\mathfrak{q}_1+\mathfrak{q}_2+\cdots+\mathfrak{q}_s\]
verbindet, wo \(\mathfrak{q}_1\), \(\mathfrak{q}_2\ldots\mathfrak{q}_s\) einfache Moduln bedeuten.

Die Beweise aller vorstehenden Sätze (34) bis (38) stützen sich auf die Annahme der Existenz von solchen Darstellungen (17); aber man überzeugt sich mit Rücksicht auf (32) und (33) leicht, daß die Sätze auch dann gültig bleiben, wenn diese Annahme nicht erfüllt ist.

\Head{\SecMark{N95b-s4}{§ 4}§ 4.}
Wir wenden uns nun zu der Untersuchung der Beziehungen, welche zwischen unserem Symbole \((\mathfrak{a};\mathfrak{b})\) und gewissen \Sp{Determinanten} bestehen und denjenigen ganz ähnlich sind, welche für das alte Symbol \((\mathfrak{a},\mathfrak{b})\) gelten (D. S. 521--523).

Hierbei gehen wir, indem wir \((\mathfrak{a},\mathfrak{b})>0\) voraussetzen, wieder von der Darstellung (17) des Moduls \(\mathfrak{a}\) aus und betrachten jedes System \(L\) von \(n\) Zahlen \(\pi_1\), \(\pi_2\ldots\pi_n\), welche resp. in \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_n\), also auch in \(\mathfrak{a}\) enthalten sind und zugleich der Congruenz
\[\pi_1+\pi_2+\cdots+\pi_n\equiv0\Mod{\mathfrak{b}}\tag{39}\]
genügen. Aus je \(n\) solchen Lösungen \(L'\), \(L''\ldots L^{(n)}\) dieser Congruenz bilden wir, indem wir die in ihnen auftretenden Zahlen \(\pi_\nu\) mit entsprechenden Accenten versehen, die Determinante
\[\lambda=\sum\pm\pi_1'\pi_2''\ldots\pi_n^{(n)},\tag{40}\]
welche offenbar, wie jedes ihrer Glieder, in dem einfachen Modul
\[\mathfrak{p}=\mathfrak{p}_1\mathfrak{p}_2\cdots\mathfrak{p}_n\tag{41}\]
enthalten ist. Da \((\mathfrak{a},\mathfrak{b})\mathfrak{a}>\mathfrak{b}\) ist (D. S. 511), und folglich, wenn \(\alpha_\nu\) eine willkürliche Zahl in \(\mathfrak{p}_\nu\) bedeutet, die Zahl \(\pi_\nu=(\mathfrak{a},\mathfrak{b})\alpha_\nu\) für sich allein eine Lösung \(L^{(\nu)}\) der Congruenz (39) bildet, während die übrigen Glieder verschwinden, so leuchtet ein, daß unter den Determinanten \(\lambda\) sich auch solche befinden, welche von Null verschieden sind. Da außerdem \(z\lambda>\mathfrak{p}\) ist, so erzeugt (nach \Go{de-N95b-s2}{§ 2}. I) jede von Null verschiedene Determinante \(\lambda\) ein \Sp{Ideal} \(\lambda\mathfrak{p}^{-1}\), und wir wollen beweisen, daß \Sp{das Ideal} \((\mathfrak{a};\mathfrak{b})\) \Sp{der größte gemeinsame Theiler aller dieser Ideale} \(\lambda\mathfrak{p}^{-1}\) ist, was wir in unseren Zeichen (D. S. 496) durch
\[(\mathfrak{a};\mathfrak{b})=\sum\lambda\mathfrak{p}^{-1} \text{ oder } (\mathfrak{a};\mathfrak{b})\mathfrak{p}=\sum z\lambda\tag{42}\]
ausdrücken können.

Hierzu wenden wir die vollständige Induction an, indem wir die Darstellung (17) in die beiden folgenden
\NFolio{N95b}{195}\[\mathfrak{a}=\mathfrak{a}_1+\mathfrak{p}_1\tag{43}\]
\[\mathfrak{a}_1=(\mathfrak{a}-\mathfrak{b})+\mathfrak{p}_2+\mathfrak{p}_3+\cdots+\mathfrak{p}_n\tag{44}\]
zerlegen, welche, weil \(\mathfrak{a}-\mathfrak{a}_1=\mathfrak{a}_1\) und \(\mathfrak{a}_1-\mathfrak{b}=\mathfrak{a}-\mathfrak{b}\) ist, für die Modulpaare \(\mathfrak{a}\), \(\mathfrak{a}_1\) und \(\mathfrak{a}_1\), \(\mathfrak{b}\) dieselbe Bedeutung haben, wie die Darstellung (17) für das Modulpaar \(\mathfrak{a}\), \(\mathfrak{b}\); aus (30) folgt zugleich
\[(\mathfrak{a};\mathfrak{b})=(\mathfrak{p}_1;\mathfrak{a}_1)(\mathfrak{a}_1;\mathfrak{b}).\tag{45}\]
Unser Beweis setzt sich nun aus den folgenden fünf Hauptpuncten zusammen.

1. Betrachten wir zunächst, um den Fall \(n=1\) zu erledigen, nur das Modulpaar \(\mathfrak{a}\), \(\mathfrak{a}_1\), also die Darstellung (43), so sind nach (39) alle diejenigen in \(\mathfrak{p}_1\) enthaltenen Zahlen \(\pi_1\) zu bilden, welche der Congruenz \(\pi_1\equiv0\Mod{\mathfrak{a}_1}\) genügen, d. h. alle Zahlen \(\pi_1\) des einfachen Moduls
\[\mathfrak{n}=\mathfrak{p}_1-\mathfrak{a}_1=(\mathfrak{p}_1;\mathfrak{a}_1)\mathfrak{p}_1=(\mathfrak{a};\mathfrak{a}_1)\mathfrak{p}_1;\tag{46}\]
da nun jede aus einem einzigen Elemente \(\pi_1\) gebildete Determinante ersten Grades \(=\pi_1\) ist, und außerdem zufolge der Eigenschaft (2) \Sp{jeder} Modul
\[\mathfrak{n}=\sum z\pi_1\tag{47}\]
ist, wo \(\pi_1\) alle Zahlen in \(\mathfrak{n}\) durchläuft, so leuchtet für diesen Fall \(n=1\) die Richtigkeit des Satzes (42) ein.

2. Dem Verfahren des Inductionsbeweises gemäß nehmen wir jetzt an, unser Satz sei für das in der Darstellung (44) auftretende Modulpaar \(\mathfrak{a}_1\), \(\mathfrak{b}\) bewiesen, und wir haben zu zeigen, daß hieraus seine Richtigkeit auch für das Modulpaar \(\mathfrak{a}\), \(\mathfrak{b}\) folgt. Nach der obigen Vorschrift besteht diese Annahme im Folgenden. Man betrachte jedes System \(M\) von \((n-1)\) Zahlen \(\varrho_2\), \(\varrho_3\ldots\varrho_n\), welche resp. in \(\mathfrak{p}_2\), \(\mathfrak{p}_3\ldots\mathfrak{p}_n\) enthalten sind und zugleich der Congruenz
\[\varrho_2+\varrho_3+\cdots+\varrho_n\equiv0\Mod{\mathfrak{b}}\tag{48}\]
genügen; aus je \((n-1)\) solchen Lösungen \(M''\), \(M'''\ldots M^{(n)}\) bilde man die Determinante
\[\mu=\sum\pm\varrho_2''\varrho_3'''\ldots\varrho_n^{(n)},\tag{49}\]
so wird
\[(\mathfrak{a}_1;\mathfrak{b})=\sum\mu\mathfrak{q}^{-1} \text{ oder } (\mathfrak{a}_1;\mathfrak{b})\mathfrak{q}=\sum z\mu,\tag{50}\]
wo zur Abkürzung
\[\mathfrak{q}=\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_n, \text{ also } \mathfrak{p}=\mathfrak{q}\mathfrak{p}_1\tag{51}\]
gesetzt ist.

\NFolio{N95b}{196}3. Wenden wir uns nun zu dem Modulpaare \(\mathfrak{a}\), \(\mathfrak{b}\), also zu der aus (43) und (44) zusammengesetzten Darstellung (17) und zu der ihr entsprechenden Congruenz (39), so bemerken wir vor allen Dingen, daß der Inbegriff aller in der letzteren auftretenden Zahlen \(\pi_1\) identisch ist mit dem obigen Modul \(\mathfrak{n}\) in (46). Da nämlich die Zahlen \(\pi_\nu\) in \(\mathfrak{p}_\nu\), also auch in \(\mathfrak{a}\) enthalten sind, so gilt die auf den Modul \(\mathfrak{b}\) bezügliche Congruenz (39) von selbst auch für den Modul \(\mathfrak{a}-\mathfrak{b}\) und ist daher gleichbedeutend mit einer Gleichung von der Form
\[\pi_1=\sigma-\pi_2-\pi_3-\cdots-\pi_n,\]
wo \(\sigma\) eine Zahl des Moduls \(\mathfrak{a}-\mathfrak{b}\) bedeutet; hieraus geht aber mit Rücksicht auf (44) hervor, daß die in \(\mathfrak{p}_1\) enthaltene Zahl \(\pi_1\) auch in \(\mathfrak{a}_1\), also auch in \(\mathfrak{n}=\mathfrak{p}_1-\mathfrak{a}_1\) enthalten ist; und da umgekehrt jede in \(\mathfrak{n}\), also gleichzeitig in \(\mathfrak{p}_1\) und \(\mathfrak{a}_1\) enthaltene Zahl \(\pi_1\) gewiß von der vorstehenden Form ist, aus welcher wieder die Congruenz (39) folgt, so ergiebt sich hieraus die oben behauptete Identität aller in der Congruenz (39) auftretenden Zahlen \(\pi_1\) mit allen in 1. betrachteten Zahlen \(\pi_1\) des Moduls \(\mathfrak{n}\), und folglich gilt für diese Zahlen \(\pi_1\) auch wieder die Gleichung (47).

4. Nun leuchtet ein, daß jede Lösung \(M\) der Congruenz (48) auch als eine Lösung \(L\) der Congruenz (39) aufgefaßt werden kann, in welcher \(\pi_1=0\) ist. Combinirt man daher je \((n-1)\) Lösungen der Congruenz (48), denen die Determinante \(\mu\) in (49) entspricht, mit jeder Lösung \(L\) der Congruenz (39), so entspricht diesem System von \(n\) Lösungen zufolge (40) eine Determinante \(\lambda=\pi_1\mu\). Unter den sämmtlichen Moduln \(z\lambda\) befinden sich daher auch alle Moduln von der Form \(z\pi_1\cdot z\mu\), und folglich ist der größte gemeinsame Theiler \(\sum z\lambda\) der ersteren auch ein Theiler der letzteren, also auch ihres größten gemeinsamen Theilers, und da der letztere, weil die Factoren \(\pi_1\), \(\mu\) gänzlich unabhängig von einander sind, von der Form
\[\sum z\pi_1\cdot z\mu=\sum z\pi_1\cdot\sum z\mu\]
ist, so ergiebt sich zufolge (47) das Resultat
\[\sum z\lambda<\mathfrak{n}\sum z\mu,\]
welches mit Rücksicht auf (45), (46), (50), (51) die Form
\[\sum\lambda\mathfrak{p}^{-1}<(\mathfrak{a};\mathfrak{b})\tag{52}\]
annimmt.

5. Schwieriger ist der Beweis, daß das Ideal linker Hand auch durch das zur Rechten theilbar ist. Nach einer früheren Bemerkung (\Go{de-N95b-s2}{§ 2}. I) kann man aus dem einfachen Modul \(\mathfrak{n}\) eine Zahl \(\omega_1\) so auswählen, daß \(u=\omega_1\mathfrak{n}^{-1}\) relatives Primideal zu \((\mathfrak{a};\mathfrak{b})\) wird, \NFolio{N95b}{197}und hierauf kann man aus \(u\) eine Zahl \(a\) wählen, welche \Sp{relative Primzahl zu} \((\mathfrak{a};\mathfrak{b})\) ist, weil jedes Ideal \(u\) sich durch Multiplication mit einem Ideal \(v\), welches relatives Primideal zu \((\mathfrak{a};\mathfrak{b})\) ist, in ein Hauptideal \(za=uv\) verwandeln läßt (D. S. 559); zugleich wird \(a\mathfrak{n}=v\omega_1>z\omega_1\), und folglich wird jede Zahl \(\pi_1\) des Moduls \(\mathfrak{n}\) durch Multiplication mit \(a\) in eine Zahl
\[a\pi_1=c\omega_1\tag{53}\]
verwandelt, wo \(c\) ebenso wie \(a\) in \(z\) enthalten ist. Da ferner \(\omega_1\) eine Zahl in \(\mathfrak{n}\) ist, so giebt es zufolge 3. in den Moduln \(\mathfrak{p}_2\), \(\mathfrak{p}_3\ldots\mathfrak{p}_n\) resp. Zahlen \(\omega_2\), \(\omega_3\ldots\omega_n\), welche die Congruenz
\[\omega_1+\omega_2+\omega_3+\cdots+\omega_n\equiv0\Mod{\mathfrak{b}}\tag{54}\]
erfüllen, also mit \(\omega_1\) eine particuläre Lösung der Congruenz (39) bilden. Betrachtet man nun jede Lösung \(L\) der letzteren, bestimmt aus der in ihr enthaltenen Zahl \(\pi_1\) gemäß (53) die zugehörige ganze Zahl \(c\) und setzt
\[\varrho_\nu=a\pi_\nu-c\omega_\nu,\tag{55}\]
so ist \(\varrho_1=0\), und die \(n-1\) Zahlen \(\varrho_2\), \(\varrho_3\ldots\varrho_n\), welche resp. in \(\mathfrak{p}_2\), \(\mathfrak{p}_3\ldots\mathfrak{p}_n\) enthalten sind, bilden, wie sich durch Multiplication der Congruenzen (39), (54) mit den ganzen Zahlen \(a\), \(c\) und Subtraction ergiebt, eine Lösung \(M\) der Congruenz (48). Betrachtet man nun wieder je \(n\) Lösungen \(L'\), \(L''\ldots L^{(n)}\) der Congruenz (39), welche die Determinante \(\lambda\) in (40) erzeugen, und versieht die nach (53) und (55) daraus abgeleiteten Zahlen \(c\) und Lösungen \(M\) mit entsprechenden Accenten, so ist nach bekannten Sätzen
\[\begin{aligned}a^n\lambda&=\begin{vmatrix}c'\omega_1, & a\pi_2' & \ldots & a\pi_n'\\c''\omega_1, & a\pi_2'' & \ldots & a\pi_n''\\\hdotsfor{4}\\c^{(n)}\omega_1, & a\pi_2^{(n)} & \ldots & a\pi_n^{(n)}\end{vmatrix}=\begin{vmatrix}a\pi_1', & \varrho_2' & \ldots & \varrho_n'\\a\pi_1'', & \varrho_2'' & \ldots & \varrho_n''\\\hdotsfor{4}\\a\pi_1^{(n)}, & \varrho_2^{(n)} & \ldots & \varrho_n^{(n)}\end{vmatrix}\\&=a(\pi_1'\mu'+\pi_1''\mu''+\cdots+\pi_1^{(n)}\mu^{(n)}),\end{aligned}\]
wo \(\mu'\), \(\mu''\ldots\mu^{(n)}\) Determinanten \(\mu\) von der Form (49) bedeuten, also zufolge (50) in \((\mathfrak{a}_1;\mathfrak{b})\mathfrak{q}\) enthalten sind; da ferner die Factoren \(\pi_1\) in \(\mathfrak{n}=(\mathfrak{p}_1;\mathfrak{a}_1)\mathfrak{p}_1\), also die Producte \(\pi_1\mu\) und \(a\pi_1\mu\) zufolge (45), (51) in \((\mathfrak{a};\mathfrak{b})\mathfrak{p}\) enthalten sind, so ergiebt sich aus der vorstehenden Gleichung zunächst \(a^n\lambda\mathfrak{p}^{-1}>(\mathfrak{a};\mathfrak{b})\) und folglich, weil \(a^n\) wie \(a\) relative Primzahl zu \((\mathfrak{a};\mathfrak{b})\) ist, auch \(\lambda\mathfrak{p}^{-1}>(\mathfrak{a};\mathfrak{b})\), mithin auch
\[\sum\lambda\mathfrak{p}^{-1}>(\mathfrak{a};\mathfrak{b}),\tag{56}\]
woraus mit Rücksicht auf (52) der Satz (42) folgt, w. z. b. w.~---

Dieser Satz kommt nun meistens in der Weise zur Anwendung, \NFolio{N95b}{198}daß die in der Darstellung (17) auftretenden einfachen Moduln \(\mathfrak{p}_\nu\) gemäß (5) in der Form
\[\mathfrak{p}_\nu=x_\nu\alpha_\nu\tag{57}\]
ausgedrückt sind, wo \(x_\nu\) einen Idealbruch, \(\alpha_\nu\) eine von Null verschiedene Zahl bedeutet, und hiermit nimmt die Darstellung (17) folgende Form an:
\[\mathfrak{a}=(\mathfrak{a}-\mathfrak{b})+x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n.\tag{58}\]
Zugleich geht die Congruenz (39), wenn man \(\pi_\nu=a_\nu\alpha_\nu\) setzt, in
\[a_1\alpha_1+a_2\alpha_2+\cdots+a_n\alpha_n\equiv0\Mod{\mathfrak{b}}\tag{59}\]
über, wo \(a_1\), \(a_2\ldots a_n\) Zahlen bedeuten, welche resp. in den Idealbrüchen \(x_1\), \(x_2\ldots x_n\) enthalten sind. Bildet man nun aus je \(n\) solchen, durch Accente unterschiedenen Lösungen der Congruenz (59) die Determinante
\[A=\sum\pm a_1'a_2''\ldots a_n^{(n)}\tag{60}\]
und setzt zur Abkürzung
\[X=x_1x_2\ldots x_n,\tag{61}\]
so nimmt unser Satz (42) mit Rücksicht auf (40) und (41) die Form
\[(\mathfrak{a};\mathfrak{b})X=\sum zA\tag{62}\]
an, in welcher nur Zahlen und Idealbrüche des Körpers \(Z\) auftreten.~---

Bevor wir weiter gehen, wollen wir bemerken, daß der Satz (42) offenbar auch als \Sp{Definition} des Symbols \((\mathfrak{a};\mathfrak{b})\) dienen könnte. Da die Ideale \(\lambda\mathfrak{p}^{-1}\) von der \Sp{Reihenfolge} der einfachen Moduln \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_n\) im Systeme \(\mathfrak{P}\) gänzlich unabhängig sind, so besitzt diese Definition vor der früheren (in \Go{de-N95b-s2}{§ 2}) den Vorzug, daß die Invarianz leichter nachweisbar ist; denn durch Betrachtungen, welche den bei dem obigen Beweise angewendeten ganz ähnlich sind, ergiebt sich sofort, daß der größte gemeinsame Theiler aller dem Systeme \(\mathfrak{P}\) entsprechenden Ideale \(\lambda\mathfrak{p}^{-1}\) sich nicht ändert, wenn zu \(\mathfrak{P}\) noch irgend ein durch \(\mathfrak{a}\) theilbarer einfacher Modul hinzugefügt wird, und hieraus folgt wie früher (\Go{de-N95b-s2}{§ 2}), daß dieser größte gemeinsame Theiler auch von der \Sp{Auswahl} des vollständigen Systemes \(\mathfrak{P}\) unabhängig ist. Auch kann man offenbar der Definition schon \Sp{vor} diesem Nachweise die völlige Invarianz verleihen, wenn man \((\mathfrak{a};\mathfrak{b})\) als den größten gemeinsamen Theiler aller Ideale \(\lambda\mathfrak{p}^{-1}\) erklärt, welche \Sp{allen} vollständigen Systemen \(\mathfrak{P}\) entsprechen.

Unsere frühere Definition von \((\mathfrak{a};\mathfrak{b})\) hat dagegen den Vorzug, daß sie der Determinanten \(\lambda\) gar nicht bedarf und sich nur auf \NFolio{N95b}{199}die Bildung von Moduln stützt; will man ihr ferner von vornherein den Charakter der Invarianz verleihen, so wird man wieder \((\mathfrak{a};\mathfrak{b})\) als den größten gemeinsamen Theiler aller Producte
\[\frac{\mathfrak{p}_1-\mathfrak{a}_1}{\mathfrak{p}_1}\cdot\frac{\mathfrak{p}_2-\mathfrak{a}_2}{\mathfrak{p}_2}\cdots\frac{\mathfrak{p}_n-\mathfrak{a}_n}{\mathfrak{p}_n}\]
erklären, die \Sp{allen} zur Darstellung (17) tauglichen Folgen von einfachen Moduln \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_n\) entsprechen. Immerhin bleibt die eine wie die andere Definition von \((\mathfrak{a};\mathfrak{b})\) hinsichtlich ihrer Einfachheit außerordentlich weit zurück hinter der Definition des alten Symbols \((\mathfrak{a},\mathfrak{b})\), welche sich unmittelbar auf die Betrachtung der in den Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) enthaltenen Zahlen stützt (D. S. 509). Nachdem ich seit vielen Jahren eine ähnliche Vereinfachung vergeblich gesucht habe, kann ich nur noch den Wunsch aussprechen, daß es einem Anderen gelingen möge, eine solche zu finden.

\Head{\SecMark{N95b-s5}{§ 5}§ 5.}
Wir wenden uns jetzt zu denjenigen Sätzen, welche vorzugsweise von \Sp{endlichen} Moduln handeln. Hierbei werden wir öfter den der allgemeinen Modultheorie angehörenden Satz
\[(\varrho+\sigma)\mathfrak{m}>\varrho\mathfrak{m}+\sigma\mathfrak{m}\tag{63}\]
anzuwenden haben, welcher offenbar für je zwei Zahlen \(\varrho\), \(\sigma\) und jeden Modul \(\mathfrak{m}\) gilt; denn wenn \(\mu\) jede Zahl des Moduls \(\mathfrak{m}\) bedeutet, so ist jede Zahl des Moduls linker Hand von der Form \((\varrho+\sigma)\mu=\varrho\mu+\sigma\mu\), also auch in dem Modul rechter Hand enthalten\Fn{Vergl. D. S. 501, wo dieser fast selbstverständliche Satz doch hätte erwähnt werden sollen.}; auch leuchtet ein, daß derselbe Satz für Summen von beliebig vielen Gliedern gilt. Nach dieser Vorbemerkung stellen wir den folgenden Satz auf, welcher die Grundlage für unsere Untersuchung bildet (vergl. D. S. 516).

I. \Sp{Ist der letzte der drei Moduln} \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) \Sp{einfach, so kann man}
\[(\mathfrak{c}+\mathfrak{a})-\mathfrak{b}=\mathfrak{q}+(\mathfrak{a}-\mathfrak{b})\tag{64}\]
\Sp{setzen, wo} \(\mathfrak{q}\) \Sp{ein einfacher Modul oder} \(=0\) \Sp{ist}.

Um dies zu beweisen, setzen wir zur Abkürzung\Fn{Diese Bezeichnung der Moduln durch Accente und Indices entnehme ich einer noch nicht veröffentlichten Arbeit über die aus drei beliebigen Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) entspringende Gruppe von 28 Moduln, welche sich in neun verschiedene Stufen vertheilen (vergl. D. Anm. auf S. 499, 510).}
\NFolio{N95b}{200}\[\mathfrak{a}''=(\mathfrak{c}+\mathfrak{a})-(\mathfrak{a}+\mathfrak{b})\tag{65}\]
\[\mathfrak{b}_1=\mathfrak{a}''-\mathfrak{b}=(\mathfrak{c}+\mathfrak{a})-\mathfrak{b}\tag{66}\]
\[\mathfrak{c}_1=\mathfrak{a}''-\mathfrak{c}=\mathfrak{c}-(\mathfrak{a}+\mathfrak{b}).\tag{67}\]
Nach einem Satze der allgemeinen Modultheorie (D. S. 499) ist dann
\[\mathfrak{a}''=\mathfrak{c}_1+\mathfrak{a}=\mathfrak{b}_1+\mathfrak{a},\tag{68}\]
und die zu beweisende Gleichung (64) lautet
\[\mathfrak{b}_1=\mathfrak{q}+(\mathfrak{a}-\mathfrak{b}).\tag{69}\]
Wir bemerken nun zunächst, daß es immer zwei Zahlen \(\varrho\), \(\sigma\) giebt, welche den drei Bedingungen
\[\varrho+\sigma=1,\quad \varrho\mathfrak{c}_1>\mathfrak{b}_1,\quad \sigma\mathfrak{c}_1>\mathfrak{a}\tag{70}\]
genügen; dies leuchtet unmittelbar ein, falls \(\mathfrak{c}_1=0\) ist, weil dann die beiden letzten Bedingungen von selbst erfüllt sind; im entgegengesetzten Falle ist \(\mathfrak{c}_1\) (nach \Go{de-N95b-s2}{§ 2}. I) als Vielfaches von \(\mathfrak{c}\) ebenfalls einfach, und da aus (68) sich \(\mathfrak{c}_1>\mathfrak{b}_1+\mathfrak{a}\), also \(z>\mathfrak{b}_1\mathfrak{c}_1^{-1}+\mathfrak{a}\mathfrak{c}_1^{-1}\) ergiebt, so kann man die in \(z\) enthaltene Zahl \(1=\varrho+\sigma\) setzen, wo die Zahlen \(\varrho\), \(\sigma\) resp. in \(\mathfrak{b}_1\mathfrak{c}_1^{-1}\), \(\mathfrak{a}\mathfrak{c}_1^{-1}\) enthalten sind und folglich den Bedingungen (70) genügen. Wie nun auch diese Zahlen übrigens gewählt sein mögen, so ergiebt sich leicht, daß der Modul
\[\mathfrak{q}=\varrho\mathfrak{c}_1,\tag{71}\]
welcher offenbar einfach oder \(=0\) ist, unserem Satze (69) genügt. Wendet man nämlich den Hüfssatz\Sic{d079} (63) auf den Fall \(\mathfrak{m}=\mathfrak{c}_1\) an mit Rücksicht auf (70), so folgt \(\mathfrak{c}_1>\mathfrak{q}+\mathfrak{a}\), und da zufolge (70) auch \(\mathfrak{q}>\mathfrak{b}_1\) ist, so ergiebt sich aus (68), daß
\[\mathfrak{a}''=\mathfrak{c}_1+\mathfrak{a}>\mathfrak{q}+\mathfrak{a}>\mathfrak{b}_1+\mathfrak{a}=\mathfrak{a}'',\]
also
\[\mathfrak{a}''=\mathfrak{q}+\mathfrak{a},\]
und folglich nach (66)
\[\mathfrak{b}_1=\mathfrak{a}''-\mathfrak{b}=(\mathfrak{q}+\mathfrak{a})-\mathfrak{b}\]
ist; bedenkt man aber, daß \(\mathfrak{q}>\mathfrak{b}_1>\mathfrak{b}\) ist, so folgt hieraus nach einem Satze der allgemeinen Modultheorie (D. S. 498) auch die Gleichung (69), w. z. b. w. Hieraus folgt unmittelbar der Satz

II. \Sp{Jedes Vielfache einer Summe von} \(n\) \Sp{einfachen Moduln ist darstellbar als Summe von höchstens} \(n\) \Sp{einfachen Moduln}.

Dies ist nämlich für den Fall \(n=1\) schon früher (\Go{de-N95b-s2}{§ 2}. I) bewiesen, und wenn der Satz für jedes Vielfache \(\mathfrak{a}-\mathfrak{b}\) einer Summe \(\mathfrak{a}\) \NFolio{N95b}{201}von \(n\) einfachen Moduln gilt, so gilt er nach dem vorhergehenden Satze auch für jedes Vielfache \((\mathfrak{c}+\mathfrak{a})-\mathfrak{b}\) einer Summe \(\mathfrak{c}+\mathfrak{a}\) von \((n+1)\) einfachen Moduln, also allgemein, w. z. b. w.

Es verlohnt sich aber der Mühe, nach den Vorschriften des vorhergehenden Satzes die Form irgend eines Vielfachen \(\mathfrak{a}-\mathfrak{b}\) einer Summe
\[\mathfrak{a}=\mathfrak{p}_1+\mathfrak{p}_2+\cdots+\mathfrak{p}_n\tag{72}\]
von \(n\) einfachen Moduln \(\mathfrak{p}_\nu\) wirklich herzustellen. Da immer \(\mathfrak{a}=\mathfrak{a}+(\mathfrak{a}-\mathfrak{b})\) ist, so können wir die in unserer früheren Untersuchung (\Go{de-N95b-s2}{§ 2}) benutzten Bezeichnungen (17), (18) auch auf unseren Fall anwenden; setzen wir außerdem zur Abkürzung
\[\mathfrak{a}_{\nu-1}'=\mathfrak{p}_\nu+\mathfrak{p}_{\nu+1}+\cdots+\mathfrak{p}_n=\mathfrak{p}_\nu+\mathfrak{a}_\nu',\quad \mathfrak{a}_0'=\mathfrak{a},\quad \mathfrak{a}_n'=0,\tag{73}\]
so wird (zufolge D. S. 498), weil \(\mathfrak{a}_\nu'>\mathfrak{a}\) ist,
\[\mathfrak{a}_\nu=(\mathfrak{a}-\mathfrak{b})+\mathfrak{a}_\nu'=\mathfrak{a}-(\mathfrak{b}+\mathfrak{a}_\nu'),\quad \mathfrak{a}_\nu+\mathfrak{b}=\mathfrak{b}+\mathfrak{a}_\nu',\]
also, weil \(\mathfrak{p}_\nu>\mathfrak{a}\) ist,
\[\mathfrak{p}_\nu-\mathfrak{a}_\nu=\mathfrak{p}_\nu-(\mathfrak{b}+\mathfrak{a}_\nu')=\mathfrak{p}_\nu-(\mathfrak{a}_\nu+\mathfrak{b}).\]
Ersetzen wir daher die in dem vorhergehenden Satz I und seinem Beweise auftretenden Moduln und Zahlen \(\mathfrak{a}\), \(\mathfrak{c}\), \(\mathfrak{q}\), \(\varrho\), \(\sigma\) resp. durch \(\mathfrak{a}_\nu'\), \(\mathfrak{p}_\nu\), \(\mathfrak{q}_\nu\), \(\varrho_\nu\), \(\sigma_\nu\), so wird zufolge (66), (67), (70)
\[\mathfrak{b}_1=\mathfrak{a}_{\nu-1}'-\mathfrak{b},\quad \mathfrak{c}_1=\mathfrak{p}_\nu-\mathfrak{a}_\nu=(\mathfrak{p}_\nu;\mathfrak{a}_\nu)\mathfrak{p}_\nu\tag{74}\]
\[\varrho_\nu+\sigma_\nu=1,\quad \mathfrak{q}_\nu=\varrho_\nu\mathfrak{c}_1>\mathfrak{b}_1,\quad \sigma_\nu\mathfrak{c}_1>\mathfrak{a}_\nu'\tag{75}\]
und zufolge (69) erhält man
\[\mathfrak{a}_{\nu-1}'-\mathfrak{b}=\mathfrak{q}_\nu+(\mathfrak{a}_\nu'-\mathfrak{b}),\]
woraus, weil \(\mathfrak{a}_n'-\mathfrak{b}=0\) ist, die Darstellung
\[\mathfrak{a}-\mathfrak{b}=\mathfrak{q}_1+\mathfrak{q}_2+\cdots+\mathfrak{q}_n\tag{76}\]
folgt.

Nehmen wir ferner an, die einfachen Moduln \(\mathfrak{p}_\nu\) seien nach (5) in der Form
\[\mathfrak{p}_\nu=x_\nu\alpha_\nu\tag{77}\]
gegeben, wo \(x_\nu\) einen Idealbruch und \(\alpha_\nu\) eine von Null verschiedene Zahl bedeutet, so kann man immer eine Zahl \(c_\nu^{(\nu)}\) des Körpers \(Z\) und einen Idealbruch \(y_\nu\) so wählen, daß
\[y_\nu c_\nu^{(\nu)}=(\mathfrak{p}_\nu;\mathfrak{a}_\nu)x_\nu,\tag{78}\]
also zufolge (74), (77)
\[\mathfrak{c}_1=y_\nu c_\nu^{(\nu)}\alpha_\nu\tag{79}\] \NFolio{N95b}{202}wird; ist nämlich \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)\) von Null verschieden, so kann man z. B. \(c_\nu^{(\nu)}=1\) setzen, während im Falle \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)=0\) auch \(c_\nu^{(\nu)}=0\) wird, \(y_\nu\) aber willkürlich, z. B. \(=z\) gewählt werden kann. Ist nun irgend eine Wahl von \(c_\nu^{(\nu)}\) und \(y_\nu\) getroffen, und setzt man mit Rücksicht auf (75)
\[\beta_\nu=c_\nu^{(\nu)}\alpha_\nu\varrho_\nu=c_\nu^{(\nu)}\alpha_\nu-c_\nu^{(\nu)}\alpha_\nu\sigma,\text{\Sic{d080}}\tag{80}\]
so wird
\[\mathfrak{q}_\nu=\varrho_\nu\mathfrak{c}_1=y_\nu\beta_\nu.\tag{81}\]
Da nach (75) ferner \(\sigma_\nu\mathfrak{c}_1>\mathfrak{a}_\nu'\), also nach (79), (73), (77)
\[y_\nu c_\nu^{(\nu)}\alpha_\nu\sigma_\nu>x_{\nu+1}\alpha_{\nu+1}+\cdots+x_n\alpha_n,\]
mithin
\[zc_\nu^{(\nu)}\alpha_\nu\sigma_\nu>y_\nu^{-1}x_{\nu+1}\alpha_{\nu+1}+\cdots+y_\nu^{-1}x_n\alpha_n\]
ist, so kann man die Zahl
\[-c_\nu^{(\nu)}\alpha_\nu\sigma_\nu=c_{\nu+1}^{(\nu)}\alpha_{\nu+1}+\cdots+c_n^{(\nu)}\alpha_n\]
und folglich nach (80)
\[\beta_\nu=c_\nu^{(\nu)}\alpha_\nu+c_{\nu+1}^{(\nu)}\alpha_{\nu+1}+\cdots+c_n^{(\nu)}\alpha_n\tag{82}\]
setzen, wo die Zahlen \(c_\mu^{(\nu)}\) in \(y_\nu^{-1}x_\mu\) enthalten sind, also den Bedingungen
\[y_\nu c_\mu^{(\nu)}>x_\mu\tag{83}\]
genügen, was zufolge (78) auch für den Fall \(\mu=\nu\) gilt. Bildet man endlich das Product der \(n\) Gleichungen (78), und setzt zur Abkürzung
\[X=x_1x_2\ldots x_n,\quad Y=y_1y_2\ldots y_n\tag{84}\]
\[C=c_1'c_2''\ldots c_n^{(n)},\tag{85}\]
so ergiebt sich zufolge (30) der in allen Fällen gültige Satz
\[(\mathfrak{a};\mathfrak{b})X=YC,\tag{86}\]
und die Gleichungen (72), (76) gehen zufolge (77), (81) in
\[\mathfrak{a}=x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n\tag{87}\]
\[\mathfrak{a}-\mathfrak{b}=y_1\beta_1+y_2\beta_2+\cdots+y_n\beta_n\tag{88}\]
über.

\NFolio{N95b}{203}Zur Erläuterung bemerken wir noch, daß die in den Gleichungen (81), (82), (83) enthaltene Darstellung von \(\mathfrak{q}_\nu\) sich zwar einfacher schon aus der einen Bedingung \(\mathfrak{q}_\nu>\mathfrak{b}_1=\mathfrak{a}_{\nu-1}'-\mathfrak{b}\) in (75) ergiebt: aber hieraus würde auch mit Zuziehung der beiden anderen Bedingungen (75) die wichtige Beziehung (78), also auch der Satz (86) nicht nachträglich gefolgert werden können, wenigstens nicht ohne die neu hinzutretende Voraussetzung, daß das System der \(n\) Zahlen \(\alpha_\nu\) in Bezug auf den Körper \(Z\) \Sp{irreducibel} ist (D. S. 466). Diese Bemerkung möge zugleich den Uebergang bilden zu dem folgenden Fundamentalsatze (vergl. D. S. 518):

III. \Sp{Wenn aus dem endlichen Modul} \(\mathfrak{a}\) \Sp{sich} \(n\) \Sp{und nicht mehr Zahlen so auswählen lassen, daß sie ein nach} \(Z\) \Sp{irreducibeles System bilden, so ist} \(\mathfrak{a}\) \Sp{darstellbar als Summe von} \(n\) \Sp{einfachen Moduln}.

Um dies zu beweisen, wählen wir aus \(\mathfrak{a}\) ein nach \(Z\) irreducibeles System von \(n\) Zahlen \(\alpha_1\), \(\alpha_2\ldots\alpha_n\); dann ist jede beliebige Zahl \(\alpha\) in \(\mathfrak{a}\) von der Form
\[\alpha=h_1\alpha_1+h_2\alpha_2+\cdots+h_n\alpha_n,\]
wo die Coefficienten \(h_\nu\) Zahlen des Körpers \(Z\) bedeuten (D. S. 467). Da ferner \(\mathfrak{a}\) ein endlicher Modul, also von der Form
\[\mathfrak{a}=[\alpha_1',\alpha_2'\ldots\alpha_m']\]
ist (D. S. 494), so kann man, nachdem jede der \(m\) Basiszahlen \(\alpha_\mu'\) in der eben angegebenen Form
\[\alpha_\mu'=h_1^{(\mu)}\alpha_1+h_2^{(\mu)}\alpha_2+\cdots+h_n^{(\mu)}\alpha_n\]
dargestellt ist, bekanntlich eine von Null verschiedene Zahl \(a\) so wählen, daß alle \(mn\) Producte \(ah_\nu^{(\mu)}\) ganze Zahlen des Körpers \(Z\), also in \(z\) enthalten sind. Setzt man nun \(\alpha_\nu=a\omega_\nu\) und
\[\mathfrak{o}=z\omega_1+z\omega_2+\cdots+z\omega_n,\]
so leuchtet ein, daß die \(m\) Basiszahlen \(\alpha_\mu'\) in \(\mathfrak{o}\) enthalten sind; mithin ist \(\mathfrak{a}\) theilbar durch \(\mathfrak{o}\), und da \(\mathfrak{o}\) eine Summe von \(n\) einfachen Moduln ist, so gilt (nach dem vorhergehenden Satze II) dasselbe auch von \(\mathfrak{a}\), w. z. b. w.

Es braucht kaum bemerkt zu werden, daß \(\mathfrak{a}\) auch nicht als Summe von weniger als \(n\) einfachen Moduln darstellbar ist, weil sonst je \(n\) Zahlen in \(\mathfrak{a}\) ein nach \(Z\) reducibeles System bilden würden (D. S. 468). Wir schließen unsere Untersuchung mit dem Beweise des folgenden Satzes (vergl. D. S. 521--523):

\NFolio{N95b}{204}IV. \Sp{Sind die beiden endlichen Moduln} \(\mathfrak{a}\), \(\mathfrak{b}\), \Sp{als Summen von einfachen Moduln in der Form}
\[\mathfrak{a}=\sum^{\nu}x_\nu\alpha_\nu=x_1\alpha_1+\cdots+x_n\alpha_n\tag{89}\]
\[\mathfrak{b}=\sum^{\mu}y_\mu\beta_\mu=y_1\beta_1+\cdots+y_m\beta_m\tag{90}\]
\Sp{dargestellt, wo} \(x_\nu\), \(y_\mu\) \Sp{Idealbrüche}, \(\alpha_\nu\), \(\beta_\mu\) \Sp{von Null verschiedene Zahlen bedeuten, so bestehen die erforderlichen und hinreichenden Bedingungen für die Theilbarkeit}
\[\mathfrak{b}>\mathfrak{a}\tag{91}\]
\Sp{in} \(m\) \Sp{Gleichungen von der Form}
\[\beta_\mu=\sum^{\nu}c_{\mu,\nu}\alpha_\nu=c_{\mu,1}\alpha_1+\cdots+c_{\mu,n}\alpha_n,\tag{92}\]
\Sp{wo die} \(mn\) \Sp{Zahlen} \(c_{\mu,\nu}\) \Sp{den Bedingungen}
\[y_\mu c_{\mu,\nu}>x_\nu\tag{93}\]
\Sp{genügen. Ist ferner das System der} \(n\) \Sp{Zahlen} \(\alpha_\nu\) \Sp{irreducibel nach} \(Z\), \Sp{und setzt man}
\[X=x_1x_2\ldots x_n,\tag{94}\]
\Sp{so wird}
\[(\mathfrak{a};\mathfrak{b})X=\sum Y_\sigma C_\sigma,\tag{95}\]
\Sp{wo die Modul-Summe auf alle Combinationen} \(\sigma\) \Sp{von je} \(n\) \Sp{Zahlen} \(\mu=1'\), \(2'\ldots n'\) \Sp{aus der Reihe} \(1\), \(2\ldots m\) \Sp{zu erstrecken, und entsprechend}
\[Y_\sigma=y_{1'}y_{2'}\ldots y_{n'}\tag{96}\]
\[C_\sigma=\sum\pm c_{1',1}c_{2',2}\ldots c_{n',n}\tag{97}\]
\Sp{gesetzt ist}.

Der erste Theil dieses Satzes ist leicht zu beweisen. Soll nämlich die Theilbarkeit (91) gelten, so muß auch \(y_\mu\beta_\mu>\mathfrak{a}\), also
\[z\beta_\mu>\mathfrak{a}y_\mu^{-1}=\sum^{\nu}y_\mu^{-1}x_\nu\alpha_\nu\]
sein, und hieraus folgt die Existenz von Zahlen \(c_{\mu,\nu}\), welche den Bedingungen (92), (93) genügen; und umgekehrt, wenn dieselben erfüllt sind, so folgt aus dem Hülfssatze (63), daß
\NFolio{N95b}{205}\[y_\mu\beta_\mu=y_\mu\sum^{\nu}c_{\mu,\nu}\alpha_\nu>\sum^{\nu}y_\mu c_{\mu,\nu}\alpha_\nu>\sum^{\nu}x_\nu\alpha_\nu=\mathfrak{a},\]
also auch \(\mathfrak{b}>\mathfrak{a}\) ist, was zu zeigen war. Den Beweis des zweiten Theiles kann man auf verschiedene Art führen; entweder transformirt man (nach II) den Modul \(\mathfrak{b}\) in eine Summe von höchstens \(n\) einfachen Moduln und benutzt den dort bewiesenen Satz (86), oder man stützt sich unmittelbar auf den in \Go{de-N95b-s4}{§ 4} enthaltenen Determinanten-Satz (62). Indem wir die Durchführung der ersteren Beweisart dem Leser überlassen (vergl. D. S. 519--523), wenden wir uns sofort zu der letzteren und betrachten alle Lösungen \(L\) der mit (59) übereinstimmenden Congruenz
\[a_1\alpha_1+a_2\alpha_2+\cdots+a_n\alpha_n\equiv0\Mod{\mathfrak{b}}\tag{98}\]
durch \(n\) Zahlen \(a_\nu\), welche resp. den Idealbrüchen \(x_\nu\) angehören. Nun ist zufolge (90) diese Congruenz gleichbedeutend mit der Existenz von \(m\) Zahlen \(b_\mu\), welche resp. in den Idealbrüchen \(y_\mu\) enthalten sind und der Gleichung
\[\sum^{\nu}a_\nu\alpha_\nu=\sum^{\mu}b_\mu\beta_\mu\tag{99}\]
genügen, und diese zerfällt zufolge (92) und vermöge der Irreducibilität des Systems der \(n\) Zahlen \(\alpha_\nu\) in \(n\) Gleichungen von der Form
\[a_\nu=\sum^{\mu}b_\mu c_{\mu,\nu};\tag{100}\]
und umgekehrt folgt aus (92), (93), (90), daß jedes beliebige System von \(m\) aus den Idealbrüchen \(y_\mu\) gewählten Zahlen \(b_\mu\) vermöge (100) ein System von \(n\) Zahlen \(a_\nu\) erzeugt, welche resp. den Idealbrüchen \(x_\nu\) angehören und zugleich eine Lösung \(L\) der Congruenz (98) bilden. Betrachtet man nun (wie in \Go{de-N95b-s4}{§ 4}) irgend ein System von \(n\) solchen Lösungen \(L'\), \(L''\ldots L^{(n)}\), die wir ebenso wie die zugehörigen Zahlen \(a_\nu\), \(b_\mu\) durch Accente unterscheiden, so folgt aus (100), daß die aus den \(n^2\) Zahlen \(a_\nu^{(\nu')}\) gebildete Determinante
\[A=\sum^{\sigma}B_\sigma C_\sigma\tag{101}\]
ist, wo die Summe sich über alle im Satze genannten Combinationen \(\sigma\) erstreckt, und jede Determinante \(B_\sigma\) auf dieselbe Weise aus den Zahlen \(b_\mu^{(\nu)}\) gebildet ist, wie \(C_\sigma\) aus den Zahlen \(c_{\mu,\nu}\) in (97). Da nun jede Zahl \(b_\mu^{(\nu)}\) in \(y_\mu\) enthalten ist, so ist jedes Glied der Determinante \(B_\sigma\) und folglich diese selbst in dem Producte \(Y_\sigma\) enthalten, welches in (96) erklärt ist, also \(zB_\sigma>Y_\sigma\), mithin \NFolio{N95b}{206}ergiebt sich aus (101) mit Rücksicht auf den Hülfssatz (63)
\[zA>\sum^{\sigma}zB_\sigma C_\sigma>\sum^{\sigma}Y_\sigma C_\sigma,\tag{102}\]
also zufolge (62) auch
\[(\mathfrak{a};\mathfrak{b})X>\sum^{\sigma}Y_\sigma C_\sigma.\tag{103}\]

Wenn alle Determinanten \(C_\sigma\) verschwinden (wohin auch der Fall \(m<n\) gehört), so bilden bekanntlich (D. S. 469) je \(n\) der \(m\) Zahlen \(\beta_\mu\) in (92) und folglich auch je \(n\) Zahlen des Moduls \(\mathfrak{b}\) in (90) ein nach \(Z\) reducibeles System; da aber allgemein \((\mathfrak{a},\mathfrak{b})\mathfrak{a}>\mathfrak{b}\) ist (D. S. 511), so muß in diesem Falle gewiß \((\mathfrak{a},\mathfrak{b})=0\) sein, weil sonst irgend ein in \(\mathfrak{a}\) enthaltenes irreducibeles System von \(n\) Zahlen \(\alpha_\nu'\), wie es zufolge (89) gewiß existirt, durch Multiplication mit \((\mathfrak{a},\mathfrak{b})\) in ein ebenfalls irreducibeles System von \(n\) Zahlen in \(\mathfrak{b}\) verwandelt würde; mithin ist zufolge (33) auch \((\mathfrak{a};\mathfrak{b})=0\). Dies folgt aber auch unmittelbar aus (103), und unser Satz (95) ist also in diesem Falle richtig.

Wenn aber die Determinanten \(C_\sigma\) nicht alle verschwinden, so ist die in \(Z\) enthaltene Modul-Summe
\[e=\sum^{\sigma}Y_\sigma C_\sigma\tag{104}\]
auch von Null verschieden, also (nach \Go{de-N95b-s1}{§ 1}) ein Idealbruch, und zufolge (102) ist \(Ae^{-1}\) stets (falls \(A\) nicht verschwindet) ein Ideal. Bedeutet nun \(p\) irgend ein gegebenes Primideal, so folgt aus
\[\sum^{\sigma}Y_\sigma C_\sigma e^{-1}=z,\]
daß es mindestens eine Combination \(\sigma\) giebt --- sie mag aus den \(n\) ersten Indices \(\nu=1\), \(2\ldots n\) bestehen --- für welche das zugehörige Ideal \(Y_\sigma C_\sigma e^{-1}\) \Sp{nicht} durch \(p\) theilbar ist. Für jeden solchen Index \(\nu\) bilden wir nun nach (100) eine Lösung \(L^{(\nu)}\) der Congruenz (98), indem wir die sämmtlichen \(m\) Zahlen \(b_\mu=0\) setzen mit einziger Ausnahme der Zahl \(b_\nu\), für welche wir eine noch näher zu bestimmende Zahl \(b_\nu^{(\nu)}\) des Idealbruchs \(y_\nu\) wählen; dieses System von \(m\) Zahlen \(b_\mu\) erzeugt nach (100) eine aus den \(n\) Zahlen
\[a_1^{(\nu)}=b_\nu^{(\nu)}c_{\nu,1},\quad a_2^{(\nu)}=b_\nu c_{\nu,2}\ldots a_n^{(\nu)}=b_\nu^{(\nu)}c_{\nu,n}\text{\Sic{d081}}\]
bestehende Lösung \(L^{(\nu)}\) der Congruenz (98), und wenn man ebenso mit jedem der \(n\) Indices \(1\), \(2\ldots n\) der Combination \(\sigma\) verfährt, so erhält man \(n\) Lösungen \(L'\), \(L''\ldots L^{(n)}\) der Congruenz (98), denen \NFolio{N95b}{207}nach (101) die aus einem einzigen Gliede bestehende Determinante
\[A=B_\sigma C_\sigma\]
entspricht, wo
\[B_\sigma=b_1'b_2''\ldots b_n^{(n)},\quad C_\sigma=\sum\pm c_{1,1}c_{2,2}\ldots c_{n,n}.\]
Nun kann man aber (nach \Go{de-N95b-s2}{§ 2}. I) jede Zahl \(b_\nu^{(\nu)}\) aus dem entsprechenden einfachen Modul oder Idealbruch \(y_\nu\) so auswählen, daß das Ideal \(b_\nu^{(\nu)}y_\nu^{-1}\) und folglich auch das Product \(B_\sigma Y_\sigma^{-1}\) dieser \(n\) Ideale \Sp{nicht} durch \(p\) theilbar wird; bezeichnet man dasselbe mit \(q\), so wird \(B_\sigma=qY_\sigma\)\Sic{d172}, also
\[Ae^{-1}=B_\sigma C_\sigma e^{-1}=q\cdot Y_\sigma C_\sigma e^{-1},\]
und folglich ist auch das Ideal \(Ae^{-1}\) \Sp{nicht} theilbar durch das Primideal \(p\). Hiermit ist offenbar bewiesen, daß \(z=\sum Ae^{-1}\) der größte gemeinsame Theiler \Sp{aller} Ideale \(Ae^{-1}\), also auch
\[\sum zA=e\]
ist, und dies ist zufolge (62) und (104) nur eine andere Form für unseren Satz (95), w. z. b. w.

In dem Falle \(m=n\), welcher in den Anwendungen am häufigsten auftritt, nimmt unser Satz (95) offenbar die Form
\[(\mathfrak{a};\mathfrak{b})X=YC\tag{105}\]
an, wo
\[Y=y_1y_2\ldots y_n\tag{106}\]
und
\[C=\sum\pm c_{1,1}c_{2,2}\ldots c_{n,n}\tag{107}\]
ist (vergl. D. S. 523).~---

Nachdem hiermit die wichtigsten der auf das neue Symbol \((\mathfrak{a};\mathfrak{b})\) bezüglichen Sätze bewiesen sind, bemerken wir endlich noch Folgendes. Es ist schon oben (am Schlusse von \Go{de-N95b-s2}{§ 2}) erwähnt, daß in dieses Symbol eigentlich die Beziehung der Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) auf den Körper \(Z\) oder auf das System \(z\) aller in \(Z\) enthaltenen ganzen Zahlen aufgenommen werden müßte; am einfachsten würde man zu diesem Zweck das Zeichen \((\mathfrak{a};\mathfrak{b})\) etwa durch \((\mathfrak{a},\mathfrak{b},z)\) ersetzen, wo \(\mathfrak{a}\), \(\mathfrak{b}\) immer solche Moduln bedeuten, welche die Eigenschaft (2) besitzen. In der gegenwärtigen Abhandlung konnte dies der Kürze halber unterbleiben, weil alle Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) ausschließlich auf diesen einzigen Körper \(Z\) bezogen wurden. Die \NFolio{N95b}{208}genauere Bezeichnung \((\mathfrak{a},\mathfrak{b},z)\) wird aber nothwendig, wenn mehrere solche Körper betrachtet werden. Nehmen wir z. B. an, es sei \(Z\) Divisor eines endlichen Körpers \(\Omega\), und \(\mathfrak{o}\) das System aller in \(\Omega\) enthaltenen ganzen Zahlen, so wird jeder Modul \(\mathfrak{a}\), welcher der Bedingung \(\mathfrak{o}\mathfrak{a}=\mathfrak{a}\) genügt, auch die Eigenschaft (2) besitzen, weil \(z>\mathfrak{o}\) ist. Zwei solche Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) erzeugen also ein Ideal \((\mathfrak{a},\mathfrak{b},\mathfrak{o})\) des Körpers \(\Omega\) und zugleich ein Ideal \((\mathfrak{a},\mathfrak{b},z)\) des Körpers \(Z\), und unser Satz (31) ist nur ein specieller Fall des allgemeinen Satzes
\[(\mathfrak{a},\mathfrak{b},z)=\mathfrak{N}(\mathfrak{a},\mathfrak{b},\mathfrak{o}),\tag{108}\]
wo \(\mathfrak{N}\) das Zeichen für die in Bezug auf \(Z\) genommene \Sp{Partialnorm} von Zahlen oder Idealen des Körpers \(\Omega\) bedeutet. Die ausführliche Darstellung dieser, ebenfalls in der Einleitung erwähnten Untersuchungen muß aber einer besonderen Abhandlung vorbehalten bleiben.

Braunschweig, 4. Februar 1895.

\selectlanguage{german}\frenchspacing
\UnitStart{G97}{1}{1897a. Theiler, die Normaltheiler sind}{1}
\Source{\emph{Mathematische Annalen} 48 (1897), pp.~548–561}
\NFolio{G97}{548}\ChapTitle{Ueber Gruppen, deren sämmtliche Theiler Normaltheiler sind.}
\Center{Von R. \Name{Dedekind} in Braunschweig.}
Die vorliegende Untersuchung, welche ich in den ersten Herbstwochen des Jahres 1895 begonnen und beendet habe, ist durch die Frage nach allen denjenigen endlichen Zahlenkörpern veranlasst, deren sämmtliche Divisoren Normalkörper sind. Ist \(R\) die Gruppe aller Permutationen \(\varphi\) eines Normalkörpers \(\Omega\), so gehört bekanntlich zu jeder Gruppe \(S\), welche ein Theiler von \(R\) ist, ein bestimmter Körper \(\Omega'\), nämlich der Inbegriff aller derjenigen Zahlen in \(\Omega\), welche durch jede Permutation der Gruppe \(S\) in sich selbst übergehen, und umgekehrt gehört jeder Divisor von \(\Omega\), d. h. jeder in \(\Omega\) enthaltene Körper \(\Omega'\) zu einer bestimmten in \(R\) als Theiler enthaltenen Gruppe \(S\); die Bedingung aber, dass \(\Omega'\) wieder ein Normalkörper ist, besteht darin, dass \(S\) ein \emph{Normaltheiler}\Fn{Diese Benennung, welche H. \Name{Weber} in seinem \emph{Lehrbuch der Algebra} (Bd. I, 1895, S. 511) eingeführt hat, scheint mir aus mehreren Gründen zweckmässiger, als die sonst gebräuchlichen eines \emph{ausgezeichneten} oder \emph{invarianten} oder \emph{eigentlichen} Theilers, welche letztere Bezeichnung ich in meinen Göttinger Vorlesungen (1857--1858) im Anschluss an eine Ausdrucksweise von \Name{Galois} benutzt habe. Sind \(R\), \(S\) irgend zwei verwandte, d. h. solche Gruppen, die ein gemeinsames Multiplum besitzen, und bedeutet \(\varphi\) jedes Element von \(R\), so empfiehlt es sich aus algebraischen Gründen, den grössten gemeinsamen Theiler aller Gruppen \(\varphi^{-1}S\varphi\) die \emph{Norm} von \(S\) in Bezug auf \(R\) zu nennen.} von \(R\), also immer
\[\varphi^{-1}S\varphi=S, \quad S\varphi=\varphi S\tag{1}\]
ist, wo \(\varphi\) jedes beliebige Element der Gruppe \(R\) bedeutet. Der auf die Gruppentheorie bezügliche Theil der obigen Frage kommt daher auf die Aufgabe zurück, die allgemeinste Form einer Gruppe \(R\) zu finden, deren sämmtliche Theiler \(S\) Normaltheiler von \(R\) sind.

Zu diesen Gruppen \(R\) gehören offenbar alle \Name{Abel}'schen, d. h. diejenigen Gruppen, deren Elemente sämmtlich mit einander permutabel sind; ihr Bau darf als hinreichend bekannt vorausgesetzt werden, und es handelt sich daher nur noch um die Form der nicht Abel'schen \NFolio{G97}{549}Gruppen \(R\), welche ich im Folgenden \emph{Hamilton'sche} Gruppen nennen werde. Die einfachste oder kleinste solche Gruppe \(R\) ist nämlich diejenige Gruppe achten Grades, welche sechs verschiedene Elemente vierten Grades enthält und welche wegen ihrer innigen Beziehungen zu Hamilton's berühmter Zahlenschöpfung die \emph{Quaterniongruppe \(Q\)} heissen mag. Sodann ergiebt sich das durch seine enge Umgrenzung überraschende Resultat, dass die allgemeinste Hamilton'sche Gruppe die Form
\[R=PQ\tag{2}\]
besitzt, wo \(P\) die Abel'sche Gruppe aller derjenigen Elemente in \(R\) bedeutet, welche mit jedem Element von \(R\) permutabel sind; diese Gruppe \(P\) unterliegt nur den beiden Bedingungen, dass sie kein einziges Element vierten Grades, wohl aber das in der Quaterniongruppe \(Q\) befindliche Element zweiten Grades enthält.

\Head{\SecMark{G97-s1}{§ 1. Die Quaterniongruppe Q}§ 1.}
\Head{Die Quaterniongruppe \(Q\).}
Man kann dieselbe (wie in der Einleitung) als \emph{Gruppe achten Grades} definiren, \emph{welche sechs verschiedene Elemente vierten Grades enthält;} die letzteren bilden offenbar drei Paare von je zwei reciproken Elementen und mögen mit \(\alpha\), \(\alpha^{-1}\), \(\beta\), \(\beta^{-1}\), \(\gamma\), \(\gamma^{-1}\) bezeichnet werden; ausser dem Hauptelemente \(1\) muss \(Q\) endlich noch ein Element \(\varepsilon\) vom zweiten Grade enthalten. Es ist also
\[\varepsilon^2=1,\tag{3}\]
\[\alpha^2=\alpha^{-2}=\beta^2=\beta^{-2}=\gamma^2=\gamma^{-2}=\varepsilon,\tag{4}\]
\[\varepsilon\alpha=\alpha\varepsilon=\alpha^{-1}, \quad \varepsilon\beta=\beta\varepsilon=\beta^{-1}, \quad \varepsilon\gamma=\gamma\varepsilon=\gamma^{-1},\tag{5}\]
\[\varepsilon\alpha^{-1}=\alpha^{-1}\varepsilon=\alpha, \quad \varepsilon\beta^{-1}=\beta^{-1}\varepsilon=\beta, \quad \varepsilon\gamma^{-1}=\gamma^{-1}\varepsilon=\gamma.\tag{6}\]
Da nun das Product \(\beta\gamma\) keine Potenz von \(\beta\) oder \(\gamma\) sein kann (weil sonst \(\gamma=\beta^{\pm 1}\) wäre), so muss es mit einem der beiden übrigen Elemente \(\alpha^{\pm 1}\) identisch sein. Offenbar dürfen wir die Bezeichnung der Elemente von \(Q\) so \emph{wählen}, dass \(\beta\gamma=\alpha\) wird; da hieraus \(\beta\gamma\alpha=\alpha^2=\beta^2\) und \(\alpha\beta\gamma=\alpha^2=\gamma^2\) folgt, so ergiebt sich
\[\beta\gamma=\alpha, \quad \gamma\alpha=\beta, \quad \alpha\beta=\gamma.\tag{7}\]
Aus \((\beta\gamma)(\gamma\beta)=\beta(\gamma^2)\beta=\beta(\beta^2)\beta=\beta^4=1\) folgt ferner, dass \(\beta\gamma\) und \(\gamma\beta\) reciproke Elemente sind; aus (7) ergiebt sich daher
\[\gamma\beta=\alpha^{-1}, \quad \alpha\gamma=\beta^{-1}, \quad \beta\alpha=\gamma^{-1}.\tag{8}\]
Aus (7) und (8) folgen auch die Producte der reciproken Elemente
\[\gamma^{-1}\beta^{-1}=\alpha^{-1}, \quad \alpha^{-1}\gamma^{-1}=\beta^{-1}, \quad \beta^{-1}\alpha^{-1}=\gamma^{-1},\tag{9}\]
\[\beta^{-1}\gamma^{-1}=\alpha, \quad \gamma^{-1}\alpha^{-1}=\beta, \quad \alpha^{-1}\beta^{-1}=\gamma.\tag{10}\] \NFolio{G97}{550}Da ferner
\[\alpha\alpha^{-1}=\alpha^{-1}\alpha=\beta\beta^{-1}=\beta^{-1}\beta=\gamma\gamma^{-1}=\gamma^{-1}\gamma=1,\tag{11}\]
so ergeben sich aus den vorhergehenden Gleichungen auch die Producte
\[\gamma\beta^{-1}=\gamma^{-1}\beta=\alpha, \quad \beta\gamma^{-1}=\beta^{-1}\gamma=\alpha^{-1},\tag{12}\]
\[\alpha\gamma^{-1}=\alpha^{-1}\gamma=\beta, \quad \gamma\alpha^{-1}=\gamma^{-1}\alpha=\beta^{-1},\tag{13}\]
\[\beta\alpha^{-1}=\beta^{-1}\alpha=\gamma, \quad \alpha\beta^{-1}=\alpha^{-1}\beta=\gamma^{-1}.\tag{14}\]

Die Compositionstabelle der Quaterniongruppe ist daher die folgende:
\[\begin{array}{c||c|c|c|c|c|c|c|c} & 1 & \varepsilon & \alpha^{-1} & \alpha & \beta^{-1} & \beta & \gamma^{-1} & \gamma\\ \hline\hline 1 & 1 & \varepsilon & \alpha^{-1} & \alpha & \beta^{-1} & \beta & \gamma^{-1} & \gamma\\ \hline \varepsilon & \varepsilon & 1 & \alpha & \alpha^{-1} & \beta & \beta^{-1} & \gamma & \gamma^{-1}\\ \hline \alpha & \alpha & \alpha^{-1} & 1 & \varepsilon & \gamma^{-1} & \gamma & \beta & \beta^{-1}\\ \hline \alpha^{-1} & \alpha^{-1} & \alpha & \varepsilon & 1 & \gamma & \gamma^{-1} & \beta^{-1} & \beta\\ \hline \beta & \beta & \beta^{-1} & \gamma & \gamma^{-1} & 1 & \varepsilon & \alpha^{-1} & \alpha\\ \hline \beta^{-1} & \beta^{-1} & \beta & \gamma^{-1} & \gamma & \varepsilon & 1 & \alpha & \alpha^{-1}\\ \hline \gamma & \gamma & \gamma^{-1} & \beta^{-1} & \beta & \alpha & \alpha^{-1} & 1 & \varepsilon\\ \hline \gamma^{-1} & \gamma^{-1} & \gamma & \beta & \beta^{-1} & \alpha^{-1} & \alpha & \varepsilon & 1 \end{array}\]
wo das durch die Zeile \(\varphi\) und Spalte \(\psi\) bestimmte Feld das Product \(\varphi\psi\) enthält.~---

Statt von der obigen Definition der Quaterniongruppe \(Q\) kann man auch von der folgenden ausgehen: \emph{die Gruppe \(Q\) wird durch zwei nicht permutabele Elemente \(\alpha\), \(\beta\) erzeugt, welche den Bedingungen}
\[\beta\alpha\beta=\alpha, \quad \alpha\beta\alpha=\beta\tag{15}\]
\emph{genügen.} Führt man nämlich das dritte Element \(\gamma=\alpha\beta\) ein, so nehmen diese Bedingungen die Form (7) an, woraus alle anderen Relationen leicht folgen. Durch Multiplication der ersten Gleichung (7) mit \(\alpha\) ergiebt sich zunächst \(\alpha^2=\beta\gamma\alpha=\alpha\beta\gamma\); mit Rücksicht auf die zweite und dritte Gleichung (7) kann man daher das vierte Element \(\varepsilon\) durch
\[\varepsilon=\alpha^2=\beta^2=\gamma^2\]
einführen, welches folglich mit \(\alpha\), \(\beta\), \(\gamma\) permutabel ist; die aus (7) folgende Gleichung
\[(\beta\gamma)(\gamma\alpha)(\alpha\beta)=\alpha\beta\gamma\]
ist daher identisch mit \(\varepsilon^3=\varepsilon\), also mit (3), und hieraus folgen offenbar die übrigen Gleichungen, also alle Compositionen der Tabelle. Da \NFolio{G97}{551}wir ferner angenommen haben, dass die beiden erzeugenden Elemente \(\alpha\), \(\beta\) nicht permutabel sind, so ist \(\gamma=\alpha\beta\) verschieden von \(\gamma^{-1}=\beta\alpha\), mithin \(\varepsilon=\gamma^2\) verschieden von \(1\), d. h. \(\varepsilon\) ist vom zweiten, und \(\alpha\), \(\beta\), \(\gamma\), \(\alpha^{-1}\), \(\beta^{-1}\), \(\gamma^{-1}\) sind vom vierten Grade; man überzeugt sich auch leicht, dass alle diese Elemente von einander verschieden sind.~---

Mag man aber von der einen oder der anderen Definition ausgehen und so zu der obigen Tabelle gelangen, so ist hiermit die \emph{Existenz} der Gruppe \(Q\) noch nicht vollständig erwiesen; es muss bekanntlich noch gezeigt werden, dass sowohl aus \(\varphi\psi=\varphi\chi\), wie aus \(\psi\varphi=\chi\varphi\) immer \(\psi=\chi\) folgt, und dass ausserdem das Associationsgesetz \((\varphi\psi)\chi=\varphi(\psi\chi)\) gilt. Die erstere Eigenschaft ergiebt sich zwar leicht aus dem Anblick der Tabelle, welche in jeder Zeile, wie in jeder Spalte lauter verschiedene Elemente enthält; aber die Verification des Associationsgesetzes, wenn sie sich auch auf manche Art abkürzen lässt, würde doch schon ziemlich lästig sein. In solchen Fällen pflegt das einfachste Verfahren, um die Existenz einer durch erzeugende Elemente definirten Gruppe nachzuweisen, darin zu bestehen, dass man dieselbe als Theiler einer schon bekannten Gruppe \(G\) darstellt, weil dann die beiden obigen Gesetze von selbst erfüllt sind. Für unser Beispiel genügt es die symmetrische Gruppe \(G\) aller \(\Pi(8)\) Versetzungen von acht verschiedenen Dingen \(a\), \(b\), \(c\), \(d\), \(a'\), \(b'\), \(c'\), \(d'\) zu betrachten; benutzt man die bekannte Bezeichnung der Cykeln und setzt
\[\begin{aligned} \alpha&=(dad'a')(cbc'b'),\\ \beta&=(dbd'b')(aca'c'),\\ \gamma&=(dcd'c')(bab'a'),\\ \varepsilon&=(aa')(bb')(cc')(dd'), \end{aligned}\tag{16}\]
so erfüllen die beiden nicht permutabelen Elemente \(\alpha\), \(\beta\) der Gruppe \(G\) wirklich die beiden Bedingungen (15), und folglich muss die von ihnen erzeugte Gruppe, welche ein Theiler von \(G\) ist, mit unserem System \(Q\) der acht verschiedenen Elemente \(1\), \(\varepsilon\), \(\alpha\), \(\beta\), \(\gamma\), \(\alpha^{-1}\), \(\beta^{-1}\), \(\gamma^{-1}\) identisch sein.

Diese Gruppe \(Q\), deren Existenz hiermit gesichert ist, verdient den Namen der Quaterniongruppe zunächst wegen der augenscheinlichen Analogie zwischen der Composition der drei Elemente vierten Grades \(\alpha\), \(\beta\), \(\gamma\) und der Multiplication der drei Hamilton'schen imaginären Einheiten \(i\), \(j\), \(k\); es findet aber, wie ich schon im Februar 1886 erkannt habe, eine noch tiefer liegende Beziehung zwischen der Gruppe \(Q\) und Hamilton's Quaternionen statt, von welcher demnächst an einem anderen Orte gehandelt werden soll. Damals habe ich auch schon Normalkörper gebildet, deren Permutationsgruppe mit \(Q\) identisch ist; ein einfaches Beispiel, welches unendlich viele Specialfälle umfasst, liefert die Gleichung
\NFolio{G97}{552}\[\omega^2=r(2+\sqrt{2})(3+\sqrt{6}),\]
wo \(r\) irgend eine von Null verschiedene rationale Zahl bedeutet; jede Wurzel \(\omega\) einer solchen Gleichung erzeugt einen Quaternionkörper, d. h. einen Normalkörper achten Grades mit der Gruppe \(Q\), und man kann beweisen, dass auf diese Weise \emph{jeder} Quaternionkörper entsteht, der die Quadratwurzeln aus \(2\) und \(3\) enthält.

Dass aber diese Gruppe \(Q\), welche ausserdem schon in ganz anderen Untersuchungen aufgetreten ist, die in der Einleitung angegebene wichtige Bedeutung für alle Hamilton'schen Gruppen besitzt, habe ich erst im Herbste 1895 erkannt, und die Darlegung dieser Bedeutung bildet den ausschliesslichen Gegenstand der vorliegenden Abhandlung.

Man überzeugt sich zunächst leicht, dass \(Q\) keine anderen Theiler als Normaltheiler besitzt. Bezeichnet man der Kürze halber die durch irgend welche Elemente \(\varphi\), \(\psi\), \(\chi\ldots\) erzeugte Gruppe mit dem Symbol \([\varphi,\penalty300  \psi,\penalty300  \chi,\penalty300  \ldots]\), so dass z. B. \([\varphi]\) die aus allen Potenzen von \(\varphi\) bestehende cyklische oder reguläre Gruppe oder Periode bedeutet, so hat \(Q\) offenbar nur die folgenden sechs Theiler
\[[1], \quad [\varepsilon], \quad [\alpha], \quad [\beta], \quad [\gamma], \quad [\alpha, \beta]=Q;\tag{17}\]
dass \([1]\) und \(Q\) Normaltheiler von \(Q\) sind, ist eine allgemeine Eigenschaft aller Gruppen; dasselbe gilt von \([\varepsilon]\), weil \(\varepsilon\) mit allen Elementen von \(Q\) permutabel ist, und auch z. B. von \([\alpha]\), weil
\[Q=[\alpha]+[\alpha]\beta\tag{18}\]
und
\[\beta^{-1}[\alpha]\beta=[\alpha^{-1}]=[\alpha]\tag{19}\]
ist. Also ist \(Q\) im Sinne der Einleitung wirklich eine Hamilton'sche Gruppe.

\Head{\SecMark{G97-s2}{§ 2. Kennzeichen der Hamilton'schen Gruppen}§ 2.}
\Head{Kennzeichen der Hamilton'schen Gruppen.}
Um die allgemeine Form aller Hamilton'schen Gruppen zu finden, ist es zweckmässig, aus ihrer Definition, wie sie in der Einleitung gegeben ist, einfachere charakteristische Kennzeichen abzuleiten, welche in den folgenden Sätzen enthalten sind; dass dieselben auch für die Abel'schen Gruppen gelten, welche also, wenn auch nur vorläufig, als ein specieller Fall der Hamilton'schen Gruppen anzusehen sind, braucht kaum bemerkt zu werden\Fn{Man könnte vielleicht beide Arten von Gruppen unter dem gemeinsamen Namen von \emph{Normalgruppen} zusammenfassen.}.

\NFolio{G97}{553}I. \emph{Die erforderliche und hinreichende Bedingung dafür, dass \(R\) eine Hamilton'sche Gruppe ist, besteht darin, dass, wenn \(\varphi\), \(\psi\) irgend welche Elemente von \(R\) bedeuten, das Element \(\varphi^{-1}\psi\varphi\) eine Potenz von \(\psi\), also in der Periode \([\psi]\) enthalten ist.}

Denn wenn \(R\) eine Hamilton'sche (oder Abel'sche) Gruppe ist, so muss \(\varphi^{-1}[\psi]\varphi=[\psi]\), also \(\varphi^{-1}\psi\varphi\) eine Potenz von \(\psi\) sein. Umgekehrt, wenn diese Bedingung durch alle Elemente \(\varphi\), \(\psi\) einer Gruppe \(R\) erfüllt wird, und \(S\) irgend eine in \(R\) enthaltene Gruppe bedeutet, so wird, wenn \(\psi\) alle Elemente von \(S\) durchläuft, \(\varphi^{-1}\psi\varphi\) als Potenz von \(\psi\) ebenfalls in \(S\) enthalten sein; mithin ist die aus den Elementen \(\varphi^{-1}\psi\varphi\) bestehende Gruppe \(\varphi^{-1}S\varphi\) ein Theiler von \(S\) und folglich \(=S\), w. z. b. w.

Dieses Kennzeichen lässt sich in einer für unseren Zweck noch bequemeren Form ausdrücken, wenn man das durch die Bedingung
\[\psi\varphi=\varphi\psi\varepsilon\tag{20}\]
definirte Element
\[\varepsilon=(\psi^{-1}\varphi^{-1}\psi)\varphi=\psi^{-1}(\varphi^{-1}\psi\varphi)\tag{21}\]
einführt, welches wir der Kürze halber den \emph{Commutator der Elemente \(\varphi\), \(\psi\)} nennen wollen\Fn{Ohne auf die Bedeutung dieses Begriffes für die allgemeine Gruppentheorie näher einzugehen, will ich nur den Satz erwähnen, dass der grösste in einem Normalkörper von der Gruppe \(G\) enthaltene Abel'sche Körper zu derjenigen Gruppe gehört, welche durch alle in \(G\) enthaltenen Commutatoren erzeugt wird.}; der vorige Satz geht dann, weil
\[[\varphi^{-1}]\varphi=[\varphi]\varphi=[\varphi] \text{ und } \psi^{-1}[\psi]=[\psi]\]
ist, offenbar in den folgenden über:

II. \emph{Die erforderliche und hinreichende Bedingung dafür, dass \(R\) eine Hamilton'sche Gruppe ist, besteht darin, dass der Commutator \(\varepsilon\) von je zwei in \(R\) enthaltenen Elementen \(\varphi\), \(\psi\) ein gemeinsames Element ihrer Perioden \([\varphi]\), \([\psi]\) und folglich auch mit allen Elementen der durch \(\varphi\) und \(\psi\) erzeugten Gruppe \([\varphi, \psi]\) permutabel ist.}

Die nächsten Folgerungen, welche sich hieraus mit Zuziehung der bekannten, für je zwei Elemente \(\varrho\), \(\sigma\) einer beliebigen Gruppe und für jede ganze rationale Zahl \(s\) gültigen Identität
\[\varrho^{-1}\sigma^s\varrho=(\varrho^{-1}\sigma\varrho)^s\tag{22}\]
ergeben, bilden den folgenden Satz:

III. \emph{Ist \(\varepsilon\) der Commutator der Elemente \(\varphi\), \(\psi\) einer Hamilton'schen Gruppe, so ist}
\[\psi^n\varphi^m=\varphi^m\psi^n\varepsilon^{mn},\tag{23}\]
\[(\varphi^m\psi^n)^t=\varphi^{mt}\psi^{nt}\varepsilon^{\frac{1}{2}mnt(t-1)},\tag{24}\]
\emph{und die durch \(\varphi\) und \(\psi\) erzeugte Gruppe ist}
\[[\varphi, \psi]=[\varphi][\psi]=[\psi][\varphi].\tag{25}\] \NFolio{G97}{554}\emph{Setzt man ferner}
\[\varphi_1=\varphi^m\psi^n, \quad \psi_1=\varphi^r\psi^s,\tag{26}\]
\emph{so ist}
\[\varepsilon_1=\varepsilon^{ms-nr}\tag{27}\]
\emph{der Commutator der Elemente \(\varphi_1\), \(\psi_1\).}

Wendet man nämlich die Identität (22) auf das Beispiel \(\varrho=\varphi\), \(\sigma=\psi\), \(s=n\) an, so wird \(\varrho^{-1}\sigma\varrho=\varphi^{-1}\psi\varphi=\psi\varepsilon\), und weil \(\psi\) zufolge II mit \(\varepsilon\) permutabel ist, so erhält man
\[\varphi^{-1}\psi^n\varphi=(\psi\varepsilon)^n=\psi^n\varepsilon^n,\]
also
\[\psi^{-n}\varphi^{-1}\psi^n=\varepsilon^n\varphi^{-1};\]
setzt man daher in (22) jetzt \(\varrho=\psi^n\), \(\sigma=\varphi^{-1}\), \(s=m\), so wird \(\varrho^{-1}\sigma\varrho=\varepsilon^n\varphi^{-1}\), und weil \(\varepsilon^n\) mit \(\varphi^{-1}\) permutabel ist, so erhält man
\[\psi^{-n}\varphi^{-m}\psi^n=(\varepsilon^n\varphi^{-1})^m=\varepsilon^{mn}\varphi^{-m},\]
also die Gleichung (23), und hieraus folgt leicht durch vollständige Induction der Satz (24); denn wenn derselbe für eine bestimmte ganze rationale Zahl \(t\) gilt (wie z. B. für \(t=0\)), so folgt durch Multiplication mit \(\varphi^m\psi^n\) oder mit dem reciproken Element \(\psi^{-n}\varphi^{-m}\) unter Zuziehung von (23), dass er auch für die beiden benachbarten Zahlen \(t\pm 1\) gilt. Aus (23) und (26) folgt ferner
\[\begin{aligned} \varphi_1\psi_1&=\varphi^m(\psi^n\varphi^r)\psi^s=\varphi^{m+r}\psi^{n+s}\varepsilon^{nr},\\ \psi_1\varphi_1&=\varphi^r(\psi^s\varphi^m)\psi^n=\varphi^{m+r}\psi^{n+s}\varepsilon^{ms}, \end{aligned}\]
und da \(\varepsilon\) Potenz von \(\psi\) ist, so sind alle Producte \(\varphi_1\psi_1\) von je zwei in dem Complex \([\varphi][\psi]\) enthaltenen Elementen \(\varphi_1\), \(\psi_1\) in demselben Complex enthalten, woraus (25) folgt; zugleich ergiebt sich aus den beiden vorstehenden Gleichungen auch der Commutator \(\varepsilon_1\) in der Form (27), w. z. b. w.

\Head{\SecMark{G97-s3}{§ 3. Eigenschaften zweier nicht permutabelen Elemente einer Hamilton'schen Gruppe}§ 3.}
\Head{Eigenschaften zweier nicht permutabelen Elemente einer Hamilton'schen Gruppe.}
Die zuletzt erhaltenen Resultate sind offenbar nur dann von Interesse, wenn die beiden Elemente \(\varphi\), \(\psi\) \emph{nicht} permutabel sind, was wir im Folgenden annehmen; ihr Commutator \(\varepsilon\) ist dann verschieden von dem Hauptelement \(1\) der Hamilton'schen Gruppe \(R\); bedeutet daher \(e\) den Grad des Elementes \(\varepsilon\) und der Periode \([\varepsilon]\), so ist
\[e>1, \quad \varepsilon^e=1.\tag{28}\]
Wählt man nun die Exponenten \(m\), \(n\) des Elementes \(\varphi_1\) in (26) so, dass \(m\), \(n\), \(e\) \emph{keinen gemeinsamen Theiler} haben, so kann man die Exponenten \(r\), \(s\) des anderen Elementes \(\psi_1\) so bestimmen, dass \NFolio{G97}{555}\(ms-nr\equiv 1\Mod{e}\) wird; nach (27) folgt hieraus \(\varepsilon_1=\varepsilon\), und da der Commutator \(\varepsilon_1\) der Elemente \(\varphi_1\), \(\psi_1\) nach Satz II eine Potenz von \(\varphi_1\) ist, so ergiebt sich nach (24) die \emph{Existenz} einer ganzen Zahl \(t\), welche der Bedingung
\[\varphi^{mt}\psi^{nt}\varepsilon^{\frac{1}{2}mnt(t-1)}=\varepsilon\tag{29}\]
genügt.

Um diesen Existenzsatz für unseren Zweck zu verwerthen, wird es nöthig, die Perioden \([\varphi]\), \([\psi]\) und deren grössten gemeinsamen Theiler \(D\), welcher bekanntlich selbst eine Periode ist, genauer zu betrachten. Da die Periode \([\varepsilon]\) nach Satz II ein gemeinsamer Theiler von \([\varphi]\), \([\psi]\), also auch ein Theiler von \(D\) ist, so ist der Grad von \(D\) theilbar durch \(e\), also von der Form \(de\). Da ferner jedes Element in \(D\) von der Form \(\varphi^m\) und zugleich eine Potenz von \(\psi\), also auch mit \(\psi\) permutabel ist, so folgt aus (23), wenn man dort \(n=1\) setzt, dass \(\varepsilon^m=1\), also \emph{\(m\) durch \(e\) theilbar} sein muss; alle Elemente von \(D\) sind daher Potenzen von \(\varphi^e\), und da offenbar auf dieselbe Weise folgt, dass sie auch Potenzen von \(\psi^e\) sein müssen, so ist der grösste gemeinsame Theiler \(D\) der Perioden \([\varphi]\), \([\psi]\) zugleich derjenige der Perioden \([\varphi^e]\), \([\psi^e]\); bezeichnet man daher die Grade der letzteren, weil sie durch den von \(D\) theilbar sein müssen, mit \(ade\), \(bde\), so sind \(ade^2\), \(bde^2\) die Grade von \([\varphi]\), \([\psi]\), und zufolge (25) ist nach einem bekannten Satze \(abde^3\) der Grad von \([\varphi, \psi]\), woraus beiläufig folgt, dass der Grad einer Hamilton'schen Gruppe nicht kleiner als \emph{acht} sein kann. Zugleich ergeben sich folgende Darstellungen unserer Gruppen:
\[[\varepsilon]=[\varphi^{ade}]=[\psi^{bde}],\tag{30}\]
\[\begin{aligned} D&=[\varphi^{ae}]=[\psi^{be}]\\ &=[\varepsilon](1+\varphi^{ae}+\varphi^{2ae}+\cdots+\varphi^{(d-1)ae})\\ &=[\varepsilon](1+\psi^{be}+\psi^{2be}+\cdots+\psi^{(d-1)be}), \end{aligned}\tag{31}\]
\[[\varphi]=D(1+\varphi+\varphi^2+\cdots+\varphi^{ae-1}),\tag{32}\]
\[[\psi]=D(1+\psi+\psi^2+\cdots+\psi^{be-1}),\tag{33}\]
\[\begin{aligned} [\varphi, \psi]&=[\varphi][\psi]=[\psi][\varphi]\\ &=[\varphi](1+\psi+\psi^2+\cdots+\psi^{be-1})\\ &=[\psi](1+\varphi+\varphi^2+\cdots+\varphi^{ae-1}) \end{aligned}\tag{34}\]
und aus den beiden ersten Darstellungen von \(D\) folgt die Existenz von zwei ganzen Zahlen \(h\), \(k\), welche den Bedingungen
\[\varphi^{ae}=\psi^{bek}, \quad \psi^{be}=\varphi^{aeh}, \quad hk\equiv 1\Mod{de}\tag{35}\]
genügen.

Wir wenden uns nun dazu, den Existenzsatz (29) zur Geltung zu bringen; statt dies in voller Allgemeinheit durchzuführen, ziehen \NFolio{G97}{556}wir es vor, ihn auf zwei specielle Beispiele von Zahlenpaaren \(m\), \(n\) anzuwenden, was bequemer und ebenso erfolgreich ist.

\Sp{Erstes Beispiel}. Bedeutet \(c\) den grössten gemeinsamen Theiler der beiden Zahlen
\[a=ca', \quad b=cb',\tag{36}\]
so setzen wir
\[m=-ha', \quad n=b';\]
dann haben die Zahlen \(m\), \(n\), \(e\) zufolge (35), (36) keinen gemeinsamen Theiler, und es giebt daher zufolge (29) eine ganze Zahl \(t\), welche der Bedingung
\[\varphi^{-ha't}\psi^{b't}\varepsilon^{-\frac{1}{2}ha'b't(t-1)}=\varepsilon\]
genügt. Da \(\varepsilon\) Potenz von \(\varphi\) ist, so muss \(\psi^{b't}\) in \(D\) enthalten, also \(b't\) zufolge (31) theilbar sein durch \(be=b'ce\); mithin wird \(t=ceu\), wo \(u\) eine ganze Zahl bedeutet, und da nach (35), (36) hieraus
\[\psi^{b't}=\psi^{beu}=\varphi^{aehu}=\varphi^{ha't}\]
folgt, so geht die obige Bedingung für \(t\) in
\[\varepsilon^{-\frac{1}{2}ha'b'ceu(ceu-1)}=\varepsilon,\]
also in die Congruenz
\[-\frac{1}{2}ha'b'ceu(ceu-1)\equiv 1\Mod{e}\]
über. Da unter den Factoren der linken Seite sich auch die Zahl \(e\) befindet, so ergiebt sich durch Multiplication mit \(2\) das Resultat
\[2\equiv 0\Mod{e},\]
also zufolge (28)
\[e=2, \quad \varepsilon^2=1,\tag{37}\]
und hierdurch geht die vorstehende Congruenz in
\[ha'b'cu\equiv 1\Mod{2}\]
über, woraus mit Rücksicht auf (36) auch
\[1\equiv h\equiv a'\equiv b'\equiv c\equiv a\equiv b\Mod{2}\tag{38}\]
folgt. Die Grade von \([\varphi]\), \([\psi]\) sind \(4ad\), \(4bd\), und zufolge (30) ist
\[\varepsilon=\varphi^{2ad}=\psi^{2bd}.\tag{39}\]
Der Grad der Gruppe \([\varphi, \psi]\) ist \(=8abd\).~---

\Sp{Zweites Beispiel}. Setzen wir
\[m=a(d-h), \quad n=b,\]
so haben die Zahlen \(m\), \(n\), \(e\) zufolge (37), (38) keinen gemeinsamen Theiler, und ausserdem ist zufolge (38) das Product
\NFolio{G97}{557}\[mn\equiv d-1\Mod{2};\]
es giebt daher zufolge (29) eine ganze Zahl \(t\), welche der Bedingung
\[\varphi^{a(d-h)t}\psi^{bt}\varepsilon^{\frac{1}{2}(d-1)t(t-1)}=\varepsilon\]
genügt. Da \(\varepsilon\) Potenz von \(\varphi\) ist, so muss \(\psi^{bt}\) in \(D\) enthalten, also \(bt\) zufolge (31) theilbar sein durch \(be=2b\); mithin wird \(t=2u\), wo \(u\) wieder eine ganze Zahl bedeutet, also \(\frac{1}{2}t(t-1)\equiv u\Mod{2}\); mit Rücksicht auf (35), (39) wird zugleich
\[\begin{gathered} \psi^{bt}=\psi^{2bu}=\varphi^{2ahu}=\varphi^{aht},\\ \varphi^{a(d-h)t}\psi^{bt}=\varphi^{adt}=\varphi^{2adu}=\varepsilon^u, \end{gathered}\]
mithin kommt die obige Bedingung für \(t\) auf
\[\varepsilon^{du}=\varepsilon\]
zurück, woraus
\[d\equiv 1\Mod{2}\tag{40}\]
folgt.~---

Die in (37), (38), (39), (40) gewonnenen fundamentalen Resultate fassen wir zusammen in den folgenden Satz:

IV. \emph{Die Grade von je zwei nicht permutabelen Elementen \(\varphi\), \(\psi\) einer Hamilton'schen Gruppe sind \(\equiv 4\Mod{8}\); bezeichnet man dieselben resp. mit \(8r+4\), \(8s+4\), so ist der durch \(\psi\varphi=\varphi\psi\varepsilon\) definirte Commutator}
\[\varepsilon=\varphi^{4r+2}=\psi^{4s+2},\tag{41}\]
\emph{also vom Grade zwei.}

\Head{\SecMark{G97-s4}{§ 4. Allgemeine Form der Hamilton'schen Gruppen}§ 4.}
\Head{Allgemeine Form der Hamilton'schen Gruppen.}
Mit Hülfe der eben gewonnenen Grundlage gelingt es nun ohne Schwierigkeit, die allgemeine Form aller Hamilton'schen (nicht Abel'schen) Gruppen \(R\) zu finden.

Diejenigen Elemente \(\pi\) einer solchen (oder auch jeder anderen) Gruppe \(R\), welche mit jedem Element \(\omega\) von \(R\) permutabel sind, bilden bekanntlich eine Gruppe, weil aus \(\pi'\omega=\omega\pi'\) und \(\pi''\omega=\omega\pi''\) auch \((\pi'\pi'')\omega=\omega(\pi'\pi'')\) folgt; diese, offenbar Abel'sche Gruppe soll im Folgenden durchweg mit \(P\) bezeichnet werden. Da \(R\) eine Hamilton'sche, also nicht Abel'sche Gruppe ist, so muss \(P\) ein \emph{echter} Theiler von \(R\), d. h. verschieden von \(R\) sein, und es giebt mindestens zwei Elemente \(\varphi\), \(\psi\), welche nicht mit einander permutabel und folglich auch nicht in \(P\) enthalten sind. Behalten wir für diese Elemente die Bezeichnungen unseres letzten Satzes IV bei und setzen wir
\NFolio{G97}{558}\[\alpha=\varphi^{2r+1}, \quad \beta=\psi^{2s+1},\]
so ist
\[\alpha^4=\beta^4=1,\]
und für den Commutator \(\varepsilon\) der Elemente \(\varphi\), \(\psi\), welcher vom zweiten Grade ist, ergiebt sich
\[\varepsilon=\alpha^2=\beta^2, \quad \varepsilon^2=1;\]
wendet man ferner den Satz (23) auf das Beispiel \(m=2r+1\), \(n=2s+1\) an, so folgt
\[\beta\alpha=\alpha\beta\varepsilon,\]
d. h. \(\varepsilon\) ist auch der Commutator der Elemente \(\alpha\), \(\beta\), welche folglich nicht mit einander, wohl aber mit \(\varepsilon\) permutabel sind. Da nun aus der letzten Gleichung auch
\[\begin{aligned} \beta\alpha\beta&=\alpha\beta\varepsilon\beta=\alpha\beta^2\varepsilon=\alpha\varepsilon^2=\alpha,\\ \alpha\beta\alpha&=\alpha^2\beta\varepsilon=\varepsilon\beta\varepsilon=\beta\varepsilon^2=\beta \end{aligned}\]
folgt, so ergiebt sich aus dem Vergleiche mit (15) in \Go{de-G97-s1}{§ 1}, dass \(\alpha\), \(\beta\) die erzeugenden Elemente einer \emph{Quaterniongruppe \(Q\)} sind. Es gilt daher der folgende Satz:

V. \emph{In jeder Hamilton'schen Gruppe \(R\) ist mindestens eine Quaterniongruppe \(Q\) als Theiler enthalten.}

Wir untersuchen nun im Folgenden die Beziehungen zwischen den beiden in \(R\) enthaltenen Gruppen \(P\), \(Q\), wobei wir für die letztere alle in \Go{de-G97-s1}{§ 1} benutzten Bezeichnungen beibehalten, und gelangen so zu der folgenden Reihe von Sätzen.

VI. \emph{Der Grad jedes nicht in \(P\) enthaltenen Elementes \(\varphi\) von \(R\) ist \(\equiv 4\Mod{8}\).}

Dies folgt unmittelbar aus IV, weil es mindestens ein mit \(\varphi\) nicht permutabeles Element \(\psi\) in \(R\) giebt.

VII. \emph{Das Quadrat jedes Elementes \(\omega\) von \(R\) ist in \(P\) enthalten.}

Denn wenn \(\omega\) in \(P\) enthalten ist, so gilt dasselbe auch von \(\omega^2\), weil \(P\) eine Gruppe ist. Wenn aber das Element \(\omega\) nicht in \(P\) enthalten ist, so ist nach VI sein Grad \(\equiv 4\Mod{8}\), also der seines Quadrates \(\equiv 2\Mod{4}\), woraus nach VI folgt, dass \(\omega^2\) in \(P\) enthalten ist, w. z. b. w.

VIII. \emph{Jedes Element \(\omega\) der Gruppe \(R\) ist permutabel mit wenigstens einem der drei Elemente \(\alpha\), \(\beta\), \(\gamma\) der Gruppe \(Q\), und zwar entweder nur mit einem einzigen oder mit allen dreien.}

Ist nämlich \(\omega\) nicht permutabel mit \(\alpha\), so muss das von \(\alpha\) verschiedene Element \(\omega^{-1}\alpha\omega=\alpha^{-1}\) sein, weil es bekanntlich denselben Grad \(4\) wie \(\alpha\) hat und ausserdem nach Satz I (in \Go{de-G97-s2}{§ 2}) eine Potenz von \(\alpha\) \NFolio{G97}{559}ist; ebenso muss, wenn dasselbe Element \(\omega\) auch mit \(\beta\) nicht permutabel ist, \(\omega^{-1}\beta\omega=\beta^{-1}\) sein; da nun \(\gamma=\alpha\beta\) ist, so folgt hieraus
\[\omega^{-1}\gamma\omega=\omega^{-1}\alpha\beta\omega=\omega^{-1}\alpha\omega.\omega^{-1}\beta\omega=\alpha^{-1}\beta^{-1}=\gamma,\]
also \(\gamma\omega=\omega\gamma\), d. h. \(\omega\) ist mit wenigstens einem der drei Elemente \(\alpha\), \(\beta\), \(\gamma\) permutabel. Ist aber \(\omega\) mit zweien von ihnen, z. B. mit \(\alpha\) und mit \(\beta\) permutabel, so ist es auch mit deren Product \(\gamma\), also mit allen dreien permutabel, w. z. b. w.

IX. \emph{Der Grad eines mit \(\alpha\), \(\beta\), \(\gamma\) permutabelen Elementes \(\omega\) kann nicht durch vier theilbar sein, und der Inbegriff aller dieser Elemente \(\omega\) ist die Gruppe \(P\).}

Den ersten Theil dieses Satzes beweisen wir auf indirectem Wege, indem wir annehmen, der Grad eines mit \(\alpha\), \(\beta\) (also auch mit \(\gamma\)) permutabelen Elementes \(\omega\) sei theilbar durch vier. Dann giebt es unter den Potenzen von \(\omega\), welche alle ebenfalls mit \(\alpha\), \(\beta\) permutabel sind, auch zwei Elemente \emph{vierten} Grades \(\varrho\) (und \(\varrho^{-1}\)); nach der Fundamentaleigenschaft I der Hamilton'schen Gruppe \(R\) ist nun \(\beta^{-1}(\varrho\alpha)\beta\) eine Potenz \((\varrho\alpha)^n\) von \(\varrho\alpha\); weil aber \(\varrho\) permutabel mit \(\beta\) ist, so folgt \(\beta^{-1}(\varrho\alpha)\beta=\varrho\beta^{-1}\alpha\beta=\varrho\alpha^{-1}\), und weil \(\varrho\) permutabel mit \(\alpha\) ist, so folgt \((\varrho\alpha)^n=\varrho^n\alpha^n\); mithin ist \(\varrho\alpha^{-1}=\varrho^n\alpha^n\), also \(\varrho^{1-n}=\alpha^{1+n}\). Dass dies aber \emph{unmöglich} ist, ergiebt sich, wenn man die vier Fälle \(n\equiv 0,\penalty300  1,\penalty300  2,\penalty300  3\Mod{4}\) durchgeht; im ersten und dritten Falle wäre nämlich \(\varrho=\alpha\), was dem Umstande widerspricht, dass \(\beta\) mit \(\varrho\), aber nicht mit \(\alpha\) permutabel ist; im zweiten oder vierten Fall wäre \(1=\alpha^2\) oder \(\varrho^2=1\), während doch \(\alpha\) und \(\varrho\) vom vierten Grade sind. Unsere obige Annahme führt daher zu einem Widerspruch, und folglich ist der erste Theil des Satzes bewiesen. Es muss daher jedes mit \(\alpha\), \(\beta\), \(\gamma\) permutabele Element \(\omega\) in der Gruppe \(P\) enthalten sein, weil nach Satz VI der Grad eines jeden, in \(P\) nicht enthaltenen Elementes durch vier theilbar ist, und da umgekehrt jedes Element der Gruppe \(P\) zufolge ihrer Definition mit \(\alpha\), \(\beta\), \(\gamma\) permutabel ist, so ergiebt sich auch der zweite Theil des Satzes, w. z. b. w.

X. \emph{Der Inbegriff aller derjenigen Elemente \(\omega\), welche nur mit \(\alpha\), nicht mit \(\beta\), \(\gamma\) permutabel sind, ist der Complex \(P\alpha\).}

Der Grad eines solchen Elementes \(\omega\), welches nicht mit \(\beta\) permutabel, also auch nicht in der Gruppe \(P\) enthalten ist, hat nach Satz IV die Form \(8p+4\), und zufolge (41) wird der Commutator der beiden Elemente \(\omega\), \(\beta\) durch die Potenzen
\[\omega^{4p+2}=\beta^2=\varepsilon=\alpha^2\]
dargestellt; wenn ferner \(\omega\) mit \(\alpha\), also auch mit \(\alpha^{-1}\) permutabel ist, so folgt hieraus
\[(\omega\alpha^{-1})^{4p+2}=\omega^{4p+2}\alpha^{-(4p+2)}=\alpha^2\alpha^{-2}=1;\]
mithin ist der Grad des Elementes \(\omega\alpha^{-1}\) nicht theilbar durch vier, und \NFolio{G97}{560}hieraus folgt nach Satz VI, dass dieses Element in \(P\), also \(\omega\) in dem Complex \(P\alpha\) enthalten ist. Umgekehrt, wenn \(\omega=\pi\alpha\) irgend ein Element in \(P\alpha\), also \(\pi\) mit allen Elementen permutabel ist, so ist \(\omega\alpha=\pi\alpha^2=\alpha\omega\), ferner \(\omega\beta=\pi\alpha\beta\), und
\[\beta\omega=\beta\pi\alpha=\pi\beta\alpha=\pi\alpha\beta\varepsilon=\omega\beta\varepsilon;\]
mithin ist jedes Element \(\omega\) in \(P\alpha\) permutabel mit \(\alpha\), aber nicht permutabel mit \(\beta\), w. z. b. w.

XI. \emph{Jede Hamilton'sche Gruppe \(R\) ist von der Form}
\[R=PQ=P+P\alpha+P\beta+P\gamma,\tag{42}\]
\emph{wo \(Q\) eine in \(R\) enthaltene Quaterniongruppe}
\[Q=(1+\varepsilon)(1+\alpha+\beta+\gamma),\tag{43}\]
\emph{und \(P\) die Abel'sche Gruppe der mit allen Elementen von \(R\) permutabelen Elemente bedeutet; diese Gruppe \(P\) enthält kein einziges Element vierten Grades, wohl aber das in \(Q\) befindliche Element zweiten Grades \(\varepsilon\), welches zugleich der Commutator von je zwei nicht permutabelen Elementen der Gruppe \(R\) ist.}

Denn aus den drei vorhergehenden Sätzen folgt, dass jedes Element \(\omega\) der Gruppe \(R\) in einem und nur in einem der vier Complexe \(P\), \(P\alpha\), \(P\beta\), \(P\gamma\) enthalten ist; die Behauptungen über \(P\) folgen aus IX und VII, weil \(\varepsilon=\alpha^2\) ist. Da endlich die Elemente von \(P\) mit allen Elementen von \(R\), ferner die Elemente von \(P\alpha\) nach X mit \(\alpha\) und folglich auch mit allen Elementen desselben Complexes \(P\alpha\) permutabel sind, so gehören zwei nicht permutabele Elemente auch zwei verschiedenen der drei Complexe \(P\alpha\), \(P\beta\), \(P\gamma\) an; wählt man nun z. B. aus \(P\alpha\), \(P\beta\) nach Belieben die beiden Elemente \(\varphi'=\pi'\alpha\), \(\varphi''=\pi''\beta\), wo also \(\pi'\), \(\pi''\) in \(P\) enthalten sind, so ergiebt sich
\[\varphi'\varphi''=\pi'\pi''\alpha\beta, \quad \varphi''\varphi'=\pi'\pi''\beta\alpha=\pi'\pi''\alpha\beta\varepsilon=\varphi'\varphi''\varepsilon,\]
mithin sind diese Elemente \(\varphi'\), \(\varphi''\) nicht permutabel, und ihr Commutator ist \(=\varepsilon\), w. z. b. w.

XII. \emph{Wenn in einer Gruppe \(G\) eine Quaterniongruppe \(Q\) und eine Abel'sche Gruppe \(P\) enthalten ist, deren Elemente mit denen von \(Q\) permutabel sind, wenn ferner \(P\) das in \(Q\) befindliche Element zweiten Grades \(\varepsilon\), aber kein einziges Element vierten Grades enthält, so ist das Product \(PQ\) eine Hamilton'sche Gruppe \(R\).}

Aus der Permutabilität der Elemente von \(P\) mit denen von \(Q\) folgt zunächst, dass \(PQ\) eine Gruppe \(R\) ist; wählt man für \(Q\) wieder die bisherige Bezeichnung (43), so ist \(R\) von der Form (42), weil die Periode \([\varepsilon]=1+\varepsilon\) der grösste gemeinsame Theiler von \(P\), \(Q\) ist. Dass \(R\) keine Abel'sche Gruppe ist, folgt daraus, dass ihre Elemente \(\alpha\), \(\beta\) nicht permutabel sind. Um zu zeigen, dass \(R\) eine Hamilton'sche Gruppe ist, haben wir nach Satz I in \Go{de-G97-s2}{§ 2} für je zwei Elemente \(\varphi\), \(\psi\) \NFolio{G97}{561}nachzuweisen, dass \(\varphi^{-1}\psi\varphi\) eine Potenz von \(\psi\) ist. Wenn nun wenigstens eins dieser beiden Elemente in \(P\) enthalten ist, oder wenn sie beide demselben Complex \(P\alpha\) oder \(P\beta\) oder \(P\gamma\) angehören, so sind sie permutabel, und folglich ist \(\varphi^{-1}\psi\varphi=\psi\). Wenn aber z. B. \(\psi=\pi\alpha\) in \(P\alpha\), und \(\varphi=\pi'\beta\) in \(P\beta\) enthalten ist, so wird
\[\varphi^{-1}\psi\varphi=\beta^{-1}\pi\alpha\beta=\pi\beta^{-1}\alpha\beta=\pi\alpha^{-1};\]
da nun der Grad von \(\pi\) nicht durch vier theilbar ist, weil sonst unter den (in \(P\) enthaltenen) Potenzen von \(\pi\) auch zwei Elemente vierten Grades wären, so ist der Grad von \(\pi^2\) eine ungerade Zahl \(2m+1\), also \(\pi^{-(4m+1)}=\pi\), mithin \(\varphi^{-1}\psi\varphi=\pi\alpha^{-1}=\psi^{-(4m+1)}\), w. z. b. w.

Hiermit ist das am Schlusse der Einleitung ausgesprochene Resultat der Untersuchung in allen Theilen begründet.

\Sp{Braunschweig}, 9. August 1896.

\selectlanguage{german}\frenchspacing
\UnitStart{Z97}{1}{1897b. Zerlegungen von Zahlen}{1}
\Source{\emph{Festschrift der Herzoglichen Technischen Hochschule zu Braunschweig} (1897), pp.~1–40; here after the \emph{Gesammelte mathematische Werke} II (1931), pp.~103–147}
\NFolio{Z97}{103}\ChapTitle{Über Zerlegungen von Zahlen durch ihre größten gemeinsamen Teiler.}
Liegt ein endliches System von natürlichen Zahlen vor, und bildet man alle größten gemeinsamen Teiler von zwei oder mehreren dieser Zahlen, so werden die letzteren hierdurch auf mannigfaltige Weise in Faktoren zerlegt. Obgleich nun diese Faktoren im allgemeinen bekanntlich keine Primzahlen sind, so leisten sie doch für manche Untersuchungen ausreichende Dienste, und es verlohnt sich daher wohl der Mühe, die hierbei auftretenden Gesetze im Zusammenhang darzustellen. Dies ist der nächste Gegenstand des vorliegenden Aufsatzes, doch soll zugleich die ursprüngliche Aufgabe soviel wie möglich verallgemeinert und auch auf Gebiete übertragen werden, in denen es gar keine Zerlegungen in eigentliche Primfaktoren gibt. Hierbei verliert zwar die Untersuchung ihr arithmetisches Gepräge fast ganz, so daß sie mathematische Kenntnisse kaum noch voraussetzt, aber zugleich treten die Gesetze und ihre Gründe deutlicher hervor, und ich darf hoffen, daß in dieser Hinsicht meine Arbeit doch einigen Mathematikern willkommen sein mag.

\Head{\SecMark{Z97-s1}{§ 1. Drei Zahlen}§ 1.}
\Head{Drei Zahlen.}
Sind \(a\), \(b\), \(c\) drei gegebene natürliche Zahlen, so will ich den größten gemeinsamen Teiler
\[\left\{\begin{array}{ccccc} \text{der} & \text{Zahlen} & b, c & \text{mit} & a_1, \\ \text{„} & \text{„} & c, a & \text{„} & b_1, \\ \text{„} & \text{„} & a, b & \text{„} & c_1, \\ \text{„} & \text{„} & a, b, c & \text{„} & d \end{array}\right. \tag{1}\] \NFolio{Z97}{104}bezeichnen, dann kann man, weil \(d\) offenbar auch der größte gemeinsame Teiler von je zwei der drei Zahlen \(a_1\), \(b_1\), \(c_1\) ist,
\[a_1 = da', \quad b_1 = db', \quad c_1 = dc' \tag{2}\]
setzen, wo \(a'\), \(b'\), \(c'\) relative Primzahlen sind, womit in üblicher Weise ausgedrückt sein soll, daß je zwei äußerlich verschiedene dieser Zahlen, z. B. \(b'\), \(c'\), relative Primzahlen sind. Hieraus folgt, daß \(db'c'\) das kleinste gemeinsame Vielfache der Zahlen \(b_1\), \(c_1\) ist, und da \(a\) zufolge 1\Sic{d153} durch beide teilbar ist, so erhält man die Zerlegungen
\[a = db'c'a'', \quad b = dc'a'b'', \quad c = da'b'c'', \tag{3}\]
wo \(a''\), \(b''\), \(c''\) ebenfalls natürliche Zahlen sind. Die drei gegebenen Zahlen \(a\), \(b\), \(c\) erscheinen daher als Produkte von je vier der sieben Zahlen \(d\), \(a'\), \(b'\), \(c'\), \(a''\), \(b''\), \(c''\), welche wir die \Sp{Kerne des Systems} \(a\), \(b\), \(c\) nennen wollen (vgl. \Go{de-Z97-s7}{§ 7}). Zugleich ergibt sich aus der Bedeutung von \(a_1\), \(b_1\), \(c_1\), daß jedes der drei Paare
\[c'b'' \text{ und } b'c'', \quad a'c'' \text{ und } c'a'', \quad b'a'' \text{ und } a'b''\]
aus zwei relativen Primzahlen besteht; hierin liegt zunächst wieder, daß die drei Zahlen \(a'\), \(b'\), \(c'\) relative Primzahlen sind; dasselbe gilt offenbar von den drei Zahlen \(a''\), \(b''\), \(c''\), und außerdem besteht jedes der drei Paare
\[a' \text{ und } a'', \quad b' \text{ und } b'', \quad c' \text{ und } c''\]
aus zwei relativen Primzahlen, während die anderen Paare, wie \(a'\) und \(b''\), diese Eigenschaft nicht zu besitzen brauchen. Ist z. B.
\[a = 420, \quad b = 800, \quad c = 216,\]
so findet man
\[\begin{array}{llll} a_1 = 8, & b_1 = 12, & c_1 = 20, & d = 4, \\ a' = 2, & b' = 3, & c' = 5, & \\ a'' = 7, & b'' = 20, & c'' = 9. & \end{array}\]

Zufolge (2) und (3) lassen sich die sieben Kerne \(d\), \(a'\), \(b'\), \(c'\), \(a''\), \(b''\), \(c''\) durch die drei gegebenen Zahlen \(a\), \(b\), \(c\) und die aus ihnen gebildeten vier größten gemeinsamen Teiler \(a_1\), \(b_1\), \(c_1\), \(d\) in folgender Weise darstellen:
\[\left\{\begin{gathered} d = d, \\ a' = \frac{a_1}{d}, \quad b' = \frac{b_1}{d}, \quad c' = \frac{c_1}{d}, \\ a'' = \frac{ad}{b_1c_1}, \quad b'' = \frac{bd}{c_1a_1}, \quad c'' = \frac{cd}{a_1b_1}. \end{gathered}\right. \tag{4}\] \NFolio{Z97}{105}Diese Kerne bleiben, mit Ausnahme von \(d\), ungeändert, wenn man \(a\), \(b\), \(c\) durch drei beliebige, ihnen proportionale Zahlen ersetzt, welche auch \Sp{gebrochen} sein dürfen, falls man unter dem größten gemeinsamen Teiler von rationalen Zahlen \(u\), \(v\), \(w\ldots\) immer diejenige positive rationale Zahl \(e\) versteht, für welche die Quotienten
\[\frac{u}{e}, \quad \frac{v}{e}, \quad \frac{w}{e}\cdots\]
ganze Zahlen ohne gemeinsamen Teiler werden\Fn{\Name{Dirichlets} Vorlesungen über Zahlentheorie, 4. Aufl., \Go{de-V94-s172}{§ 172}, S. 515; dies Werk soll künftig mit D. zitiert werden.}.

Ersetzt man aber die drei Zahlen \(a\), \(b\), \(c\) durch drei ihnen umgekehrt proportionale Zahlen, z. B. durch \(bc\), \(ca\), \(ab\) oder durch \(a^{-1}\), \(b^{-1}\), \(c^{-1}\), so vertauscht sich \(a'\) mit \(a''\), \(b'\) mit \(b''\), \(c'\) mit \(c''\); diese Erscheinung steht in unmittelbarem Zusammenhang mit dem Dualismus zwischen den Begriffen des größten gemeinsamen Teilers und des kleinsten gemeinsamen Vielfachen\Fn{Vgl. D. \Go{de-V94-s178}{§ 178}, S. 555.}. Für jetzt mögen indessen folgende Bemerkungen genügen. Bezeichnet man das kleinste gemeinsame Vielfache
\[\left\{\begin{array}{ccccc} \text{der} & \text{Zahlen} & b, c & \text{mit} & a_2, \\ \text{„} & \text{„} & c, a & \text{„} & b_2, \\ \text{„} & \text{„} & a, b & \text{„} & c_2, \\ \text{„} & \text{„} & a, b, c & \text{„} & m, \end{array}\right. \tag{5}\]
so erhält man nach bekannten Regeln
\[\left\{\begin{aligned} a_2 &= \frac{bc}{a_1} = da'b'c'b''c'', \\ b_2 &= \frac{ca}{b_1} = da'b'c'c''a'', \\ c_2 &= \frac{ab}{c_1} = da'b'c'a''b''. \end{aligned}\right. \tag{6}\]
Da ferner nach dem Obigen \(a''\) relative Primzahl zu \(a'b''c''\) ist, so haben die Zahlen \(a\) und \(a_2\) zufolge (3) und (6) den größten gemeinsamen Teiler \(db'c'\), und da \(m\) zufolge (5) ihr kleinstes gemeinsames Vielfaches, also \(m \cdot db'c' = aa_2\) ist, so ergibt sich
\[m = da'b'c'a''b''c'' = \frac{abcd}{a_1b_1c_1}. \tag{7}\]

\NFolio{Z97}{106}\Head{\SecMark{Z97-s2}{§ 2. Vier Zahlen}§ 2.}
\Head{Vier Zahlen.}
Hat man mehr als drei gegebene Zahlen zu betrachten, so wird eine andere Bezeichnungsweise zweckmäßig, deren Gebrauch jetzt erörtert werden soll. Die gegebenen Zahlen seien
\[(1,0), (2,0), (3,0), (4,0)\ldots, \tag{1}\]
und man bezeichne den größten gemeinsamen Teiler
\[\begin{gathered} \left\{\begin{array}{ccl} \text{der} & \text{Zahlen} & (1,0), (2,0) \text{ mit } (12,0), \\ \text{„} & \text{„} & (1,0), (2,0), (3,0) \text{ mit } (123,0), \\ \text{„} & \text{„} & (1,0), (2,0), (3,0), (4,0) \text{ mit } (1234,0) \end{array}\right. \\ \text{usw.,} \end{gathered} \tag{2}\]
wobei natürlich alle Ziffern miteinander vertauscht werden dürfen. Beschränken wir uns auf den nächsten Fall, wo \Sp{vier} Zahlen gegeben sind, so entstehen auf diese Weise elf größte gemeinsame Teiler, nämlich sechs von der Form \((12,0)\), vier von der Form \((123,0)\) und einer von der Form \((1234,0)\). Dieser letzte ist offenbar zugleich der größte gemeinsame Teiler von je zweien der Form \((123,0)\), \((124,0)\), und folglich kann man
\[\left\{\begin{aligned} (123,0) &= (1234,0) (123,4), \\ (124,0) &= (1234,0) (124,3), \\ (134,0) &= (1234,0) (134,2), \\ (234,0) &= (1234,0) (234,1) \end{aligned}\right. \tag{3}\]
setzen, wo die vier ganzen Zahlen
\[(123,4), (124,3), (134,2), (234,1) \tag{4}\]
relative Primzahlen sind. Hieraus folgt z. B., daß das Produkt
\[(1234,0) (123,4) (124,3)\]
das kleinste gemeinsame Vielfache der beiden Zahlen \((123,0)\), \((124,0)\) ist; da andererseits diese letzteren Zahlen beide Teiler von \((1,0)\) und \((2,0)\), also auch Teiler von deren größtem gemeinsamen Teiler \((12,0)\) sind, so muß der letztere auch durch das vorstehende Produkt teilbar sein. Man erhält daher die Zerlegungen
\[\left\{\begin{aligned} (12,0) &= (1234,0) (123,4) (124,3) (12,34), \\ (13,0) &= (1234,0) (123,4) (134,2) (13,24), \\ (14,0) &= (1234,0) (124,3) (134,2) (14,23), \\ (23,0) &= (1234,0) (123,4) (234,1) (23,14), \\ (24,0) &= (1234,0) (124,3) (234,1) (24,13), \\ (34,0) &= (1234,0) (134,2) (234,1) (34,12), \end{aligned}\right. \tag{5}\] \NFolio{Z97}{107}in welchen sechs neue ganze Zahlen
\[\left\{\begin{aligned} &(12,34), (13,24), (14,23), \\ &(34,12), (24,13), (23,14) \end{aligned}\right. \tag{6}\]
auftreten. Setzt man nun
\[a = (12,0), \quad b = (13,0), \quad c = (14,0),\]
und wendet man auf diese drei Zahlen die Betrachtungen und Bezeichnungen des \Go{de-Z97-s1}{§ 1} an mit Rücksicht auf (2), (3), (5), so ergibt sich
\[\begin{array}{llll} a_1 = (134,0), & b_1 = (124,0), & c_1 = (123,0), & d = (1234,0), \\ a' = (134,2), & b' = (124,3), & c' = (123,4), & \\ a'' = (12,34), & b'' = (13,24), & c'' = (14,23), & \end{array}\]
also
\[m = (1234,0) (123,4) (124,3) (134,2) (12,34) (13,24) (14,23).\]
Da nun die Zahl \((1,0)\) zufolge (2) durch jede der drei Zahlen \(a\), \(b\), \(c\), also auch durch deren kleinstes gemeinsames Vielfaches \(m\) teilbar ist, so erhält man schließlich die folgenden Zerlegungen:
\[\left\{\begin{aligned} (1,0) &= (1234,0) (123,4) (124,3) (134,2) (12,34) (13,24) (14,23) (1,234), \\ (2,0) &= (1234,0) (123,4) (124,3) (234,1) (12,34) (23,14) (24,13) (2,134), \\ (3,0) &= (1234,0) (123,4) (134,2) (234,1) (13,24) (23,14) (34,12) (3,124), \\ (4,0) &= (1234,0) (124,3) (134,2) (234,1) (14,23) (24,13) (34,12) (4,123), \end{aligned}\right. \tag{7}\]
in welchen abermals vier neue ganze Zahlen:
\[(1,234), (2,134), (3,124), (4,123) \tag{8}\]
auftreten,\Sic{d154} Aus (3), (5), (7) ergeben sich umgekehrt die Darstellungen der in (4), (6), (8) bezeichneten vierzehn Zahlen durch die fünfzehn in (1) und (2) definierten Zahlen; man erhält z. B.
\[(123,4) = \frac{(123,0)}{(1234,0)}, \tag{9}\]
\[(12,34) = \frac{(12,0) (1234,0)}{(123,0) (124,0)}, \tag{10}\]
\[(1,234) = \frac{(1,0) (123,0) (124,0) (134,0)}{(12,0) (13,0) (14,0) (1234,0)}. \tag{11}\]
Fügen wir zu diesen Gleichungen noch die selbstverständliche
\[(1234,0) = (1234,0) \tag{12}\]
hinzu, und nennen wir (wie in \Go{de-Z97-s1}{§ 1}) die fünfzehn Zahlen (4), (6), (8), (12) die \Sp{Kerne} des Systems (1) der vier gegebenen Zahlen, so erscheint jede der letzteren in (7) als Produkt von acht Kernen, und ebenso erscheinen in den Gleichungen (5), (3), (12) die aus den gegebenen \NFolio{Z97}{108}Zahlen gebildeten größten gemeinsamen Teiler (2) als Produkte von Kernen, während umgekehrt die fünfzehn Kerne in den Gleichungen (9), (10), (11), (12) durch die fünfzehn Zahlen (1) und (2) ausgedrückt sind.

\Head{\SecMark{Z97-s3}{§ 3. Kombinationen}§ 3.}
\Head{Kombinationen.}
Um diese Betrachtungen auf ein beliebiges System von \(n\) gegebenen Zahlen
\[(1,0), (2,0) \cdots (n,0)\]
auszudehnen, und um ihnen zugleich eine viel allgemeinere Bedeutung unterzulegen, ist es nötig, einige Bemerkungen über die \Sp{Kombinationen} \(\alpha\), \(\beta\), \(\gamma\cdots\) vorauszuschicken, welche sich aus dem System der \(n\) verschiedenen \Sp{Elemente}
\[1, 2, \cdots, n\]
bilden lassen. Die letzteren, welche hier nicht als Zahlen, sondern nur als Unterscheidungszeichen aufzufassen sind und durch irgendwelche andere Zeichen ersetzt werden dürften, bilden zugleich die Kombinationen \Sp{ersten Grades}. Jedes System \(\alpha\) von \(r\) verschiedenen solchen Elementen heißt bekanntlich eine Kombination \(r\)ten Grades; hierbei kommt es auf die Reihenfolge, in welcher die Elemente des Systems \(\alpha\) genannt oder geschrieben werden, gar nicht an, und man kann die Kombination selbst (wie in \Go{de-Z97-s2}{§ 2}) am einfachsten durch die natürliche Folge ihrer Elemente bezeichnen, so daß z. B. 235 die aus den drei Elementen 2, 3, 5 bestehende Kombination bedeutet; wenn freilich \(n > 9\) ist, so müssen die Elemente einer Kombination deutlicher voneinander getrennt werden. Eine Kombination \(\alpha\) ist also bestimmt, wenn über jedes der \(n\) Elemente \(1,\penalty300  2,\penalty300  \cdots,\penalty300  n\) die Entscheidung getroffen ist, ob es in \(\alpha\) aufgenommen wird oder nicht; läßt man daher --- was bekanntlich sehr zweckmäßig ist --- auch die leere Kombination 0ten Grades zu, welche gar kein Element enthält und im folgenden immer mit 0 bezeichnet werden soll, so ist \(2^n\) die Anzahl aller verschiedenen Kombinationen. Wenn jedes Element von \(\alpha\) auch Element der Kombination \(\beta\) ist, so heißt \(\alpha\) ein \Sp{Teil} von \(\beta\), und wenn zugleich \(\beta\) auch ein Teil von \(\alpha\) ist, so ist \(\alpha\) identisch mit \(\beta\), was immer durch \(\alpha = \beta\) ausgedrückt wird. Die Kombination 0 ist ein Teil von \Sp{jeder} Kombination.

Unter der \Sp{Summe} \(\alpha + \beta\) von zwei Kombinationen \(\alpha\), \(\beta\) soll die Kombination verstanden werden, welche aus allen in \(\alpha\) oder in \(\beta\) \NFolio{Z97}{109}(oder in beiden) enthaltenen Elementen \Sp{besteht}, während ihr \Sp{Durchschnitt} \(\alpha - \beta\) aus denjenigen Elementen bestehen soll, welche beiden Kombinationen \(\alpha\), \(\beta\) gemeinsam angehören; ist kein solches gemeinsames Element vorhanden, also \(\alpha - \beta = 0\), so sollen \(\alpha\), \(\beta\) \Sp{fremde} Kombinationen heißen. Die Kombination 0 ist fremd zu \Sp{jeder} Kombination.

Um diese einfachen Begriffe durch ein Beispiel zu erläutern, wähle ich die drei Kombinationen
\[\alpha = 2347, \quad \beta = 1357, \quad \gamma = 1267;\]
dann wird
\[\begin{array}{lll} \beta + \gamma = 123567, & \gamma + \alpha = 123467, & \alpha + \beta = 123457, \\ \beta - \gamma = 17, & \gamma - \alpha = 27, & \alpha - \beta = 37. \end{array}\]

Man überzeugt sich nun ohne weiteres, daß für diese beiden Operationen \(\pm\) die folgenden sechs \Sp{Fundamentalgesetze} gelten, deren Inbegriff wir mit \(A\) bezeichnen wollen:
\[\alpha + \beta = \beta + \alpha, \tag{1'}\]
\[\alpha - \beta = \beta - \alpha, \tag{1''}\]
\[(\alpha + \beta) + \gamma = \alpha + (\beta + \gamma), \tag{2'}\]
\[(\alpha - \beta) - \gamma = \alpha - (\beta - \gamma), \tag{2''}\]
\[\alpha + (\alpha - \beta) = \alpha, \tag{3'}\]
\[\alpha - (\alpha + \beta) = \alpha. \tag{3''}\]

Die vier\Sic{d176} Doppelgesetze (1), (2) spricht man bekanntlich so aus\Sic{d155} daß jede der beiden Operationen symmetrisch (kommutativ) und assoziativ ist, und hieraus folgt (vgl. D. § 2), daß die Bildung der Summe oder des Durchschnitts von drei oder mehr Kombinationen von der Reihenfolge ganz unabhängig ist, nach welcher man immer ein Paar der vorhandenen Kombinationen auswählt, um daraus die Summe oder den Durchschnitt zu bilden. Durch das letzte Doppelgesetz (3) treten aber die beiden Operationen in eine dualistische Verbindung, aus welcher zunächst
\[\alpha + \alpha = \alpha, \tag{4'}\]
\[\alpha - \alpha = \alpha \tag{4''}\]
\Sp{folgt}; denn \((4')\) geht unmittelbar aus \((3')\) hervor, wenn man \(\beta\) durch \((\alpha + \beta)\) ersetzt und \((3'')\) berücksichtigt, und in ähnlicher Weise folgt \((4'')\) aus \((3'')\).

Nun leuchtet freilich die Wahrheit dieses abgeleiteten Doppelgesetzes (4) auch unmittelbar aus dem Begriff der Operationen \(\pm\) ein, \NFolio{Z97}{110}aber diese Ableitbarkeit ist doch an sich nicht ohne Bedeutung. Ganz anders verhält es sich nämlich mit dem folgenden Doppelgesetz:
\[(\alpha - \beta) + (\alpha - \gamma) = \alpha - (\beta + \gamma), \tag{5'}\]
\[(\alpha + \beta) - (\alpha + \gamma) = \alpha + (\beta - \gamma), \tag{5''}\]
welches aus den obigen sechs Fundamentalgesetzen \(A\) schlechterdings \Sp{nicht} ableitbar ist, wie später (in \Go{de-Z97-s4}{§ 4}) noch weiter besprochen werden soll; hier ist es vielmehr erforderlich, nochmals auf die Bedeutung der Symbole zurückzugehen. Bedeutet \(\mu\) die linke, \(\nu\) die rechte Seite der Gleichung \((5')\), so haben wir zu zeigen, daß jedes Element \(\mu'\) von \(\mu\) auch in \(\nu\), und ebenso, daß jedes Element \(\nu'\) von \(\nu\) auch in \(\mu\) enthalten ist. Zufolge des Summenbegriffes ist \(\mu'\) in \((\alpha - \beta)\) oder in \((\alpha - \gamma)\) enthalten, und da der Satz zufolge \((1')\) symmetrisch in bezug auf \(\beta\), \(\gamma\) ist, so dürfen wir das erstere annehmen; dann ist \(\mu'\) gemeinsames Element von \(\alpha\) und \(\beta\), und da jedes Element von \(\beta\) auch in \((\beta + \gamma)\) enthalten ist, so ist \(\mu'\) auch in dem Durchschnitt \(\nu\) der Kombinationen \(\alpha\) und \((\beta + \gamma)\) enthalten. Umgekehrt, jedes Element \(\nu'\) dieses Durchschnittes \(\nu\) ist gewiß in \(\alpha\) und außerdem in \(\beta\) oder \(\gamma\), also in einem der beiden Durchschnitte \((\alpha - \beta)\), \((\alpha - \gamma)\), mithin auch in deren Summe \(\mu\) enthalten, w. z. b. w.

Auf ganz ähnliche Weise ließe sich der Satz \((5'')\) beweisen, was wir dem Leser überlassen; aber es ist bemerkenswert, daß dieser Satz schon eine \Sp{notwendige} Folge des Satzes \((5')\) und der Gesetze \(A\) ist. Ersetzt man nämlich \(\alpha\), \(\beta\), \(\gamma\) in \((5')\) bzw. durch \(\alpha + \gamma\), \(\alpha\), \(\beta\), so folgt
\[[(\alpha + \gamma) - \alpha] + [(\alpha + \gamma) - \beta] = (\alpha + \gamma) - (\alpha + \beta),\]
was zufolge \(A\) zunächst die Form
\[(\alpha + \beta) - (\alpha + \gamma) = \alpha + [\beta - (\alpha + \gamma)] \tag{6''}\]
annimmt; da ferner aus \((5')\), wenn \(\alpha\) mit \(\beta\) vertauscht wird, sich
\[\beta - (\alpha + \gamma) = (\alpha - \beta) + (\beta - \gamma)\]
ergibt, so geht vermöge \(A\) die rechte Seite von \((6'')\) in
\[\alpha + [(\alpha - \beta) + (\beta - \gamma)] = [\alpha + (\alpha - \beta)] + (\beta - \gamma) = \alpha + (\beta - \gamma)\]
über, womit der Satz \((5'')\) bewiesen ist.

Da das System \(A\) in dem Sinne dualistisch ist, daß es sich durch die Vertauschung der beiden Operationen \(\pm\) vollständig reproduziert, so ist offenbar der Satz \((5')\) umgekehrt eine notwendige Folge von \((5'')\) \NFolio{Z97}{111}und \(A\); wollte man dies, was aber nicht mehr nötig ist, auf dieselbe Weise wie oben dartun, so würde der Weg über den Zwischensatz
\[(\alpha - \beta) + (\alpha - \gamma) = \alpha - [\beta + (\alpha - \gamma)] \tag{6'}\]
führen, welcher das Gegenstück zu dem Satz \((6'')\) bildet.

Auf die allgemeinen Beziehungen zwischen den Gesetzen \(A\) und den vier Sätzen (5), (6) werde ich im folgenden \Go{de-Z97-s4}{§ 4} noch näher eingehen, obgleich diese Untersuchung für unseren eigentlichen Gegenstand nicht erforderlich ist. Dagegen werden wir später (in \Go{de-Z97-s7}{§§ 7}, 8) Gebrauch zu machen haben von dem folgenden

\Sp{Satz. Genügen die vier Kombinationen} \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) \Sp{der Bedingung}
\[\alpha + \beta = \gamma + \delta, \tag{7}\]
\Sp{so gibt es immer drei Kombinationen} \(\varrho\), \(\sigma\), \(\omega\), \Sp{welche den Bedingungen}
\[\beta = \varrho + \omega, \quad \delta = \sigma + \omega, \tag{8}\]
\[\alpha + \varrho = \gamma + \sigma = \alpha + \gamma \tag{9}\]
\Sp{genügen}.

Der \Sp{Beweis} ergibt sich unmittelbar aus den obigen Sätzen, ohne daß es nötig wäre, auf die Bedeutung unserer Zeichen zurückzukommen. Setzt man nämlich
\[\varrho = \beta - \gamma, \quad \sigma = \alpha - \delta, \quad \omega = \beta - \delta\]
und
\[\tau = \alpha - \gamma,\]
so fließen aus dem Satze \((5')\) in Verbindung mit der Annahme (7) und mit dem Satze \((3'')\) die Relationen
\[\begin{aligned} \sigma + \tau &= \alpha - (\gamma + \delta) = \alpha - (\alpha + \beta) = \alpha, \\ \varrho + \omega &= \beta - (\gamma + \delta) = \beta - (\alpha + \beta) = \beta, \\ \varrho + \tau &= \gamma - (\alpha + \beta) = \gamma - (\gamma + \delta) = \gamma, \\ \sigma + \omega &= \delta - (\alpha + \beta) = \delta - (\gamma + \delta) = \delta, \end{aligned}\]
deren zweite und vierte mit (8) übereinstimmen, während aus den beiden anderen folgt, daß jede der drei in (9) auftretenden Kombinationen \(= \varrho + \sigma + \tau\) ist, w. z. b. w.

Der Vollständigkeit wegen erwähnen wir ferner, daß offenbar immer
\[\alpha + 0 = \alpha, \quad \alpha - 0 = 0 \tag{10}\]
ist, und um die späteren Untersuchungen nicht zu unterbrechen, fügen wir noch folgende Bemerkungen hinzu. Nennt man eine Kombination \NFolio{Z97}{112}\Sp{paar} oder \Sp{unpaar}, je nachdem ihr \Sp{Grad} gerade oder ungerade ist, so besitzt jede Kombination \(\alpha\), deren Grad \(r > 0\) ist, offenbar ebenso viele paare wie unpaare Teile, nämlich \(2^{r-1}\); die ersteren, zu denen immer die Kombination 0 gehört, sollen mit \(\alpha''\), die letzteren mit \(\alpha'\) bezeichnet werden. Die Kombination 0 dagegen besitzt nur einen einzigen, und zwar paaren Teil, nämlich 0 selbst. Sind nun \(\alpha\), \(\beta\) irgend zwei \Sp{fremde} Kombinationen, ist also \(\alpha - \beta = 0\), so leuchtet ein, daß die paaren Teile \((\alpha + \beta)''\) der Summe \((\alpha + \beta)\) mit allen Kombinationen von der Form \(\alpha'' + \beta''\) und von der Form \(\alpha' + \beta'\), und daß die unpaaren Teile \((\alpha + \beta)'\) mit allen Kombinationen von der Form \(\alpha' + \beta''\) und von der Form \(\alpha'' + \beta'\) übereinstimmen; auch ist jeder Teil von \(\alpha + \beta\) nur in einer dieser vier Formen, und zwar nur auf eine einzige Weise darstellbar. Ist ferner \(\beta = 0\), so fallen die Formen aus, in welchen \(\beta'\) auftritt.

\Head{\SecMark{Z97-s4}{§ 4. Bemerkungen über Dualgruppen}§ 4.}
\Head{Bemerkungen über Dualgruppen.}
Die im vorhergehenden \Go{de-Z97-s3}{§ 3} enthaltenen Betrachtungen sind ihrem größten Teile nach keineswegs neu; da eine Kombination nichts anderes als ein System von Elementen ist, so gehören sie in die allgemeine \Sp{Systemlehre}, welche wohl am vollständigsten in dem umfassenden und durch eine Fülle origineller Betrachtungen fesselnden Werke \Sp{Die Algebra der Logik} von E. \Name{Schröder}, behandelt ist. Zur Erleichterung der Vergleichung mache ich darauf aufmerksam, daß der Durchschnitt \(\alpha - \beta\) der Systeme \(\alpha\), \(\beta\) in diesem Werke das \Sp{Produkt} von \(\alpha\), \(\beta\) genannt und demgemäß mit \(\alpha\beta\) bezeichnet wird; diese Ausdrucks- und Bezeichnungsweise mag manche Vorzüge besitzen, doch schien mir die meinige für den gegenwärtigen Zweck hauptsächlich deshalb geeigneter, weil hier eine Übereinstimmung mit der in der Modul- und Idealtheorie von mir eingeführten Bezeichnungsart wünschenswert war. Hiernach entsprechen die in \Go{de-Z97-s3}{§ 3} mit (1), (2), (3), (4), (5) bezeichneten Doppelsätze bzw. den Doppelsätzen (12), (13), (23), (14), (27) auf S. 254, 255, 276, 259, 282 im ersten Bande des genannten Werkes; im folgenden wird meine Bezeichnung der Sätze beibehalten, und unter \(A\) ist immer das System der Doppelsätze (1), (2), (3) zu verstehen, deren notwendige Folge der Doppelsatz (4) ist.

Auf S. 292 bis 293 zeigt Herr \Name{Schröder} ebenfalls, aber auf etwas andere Weise, als es hier in \Go{de-Z97-s3}{§ 3} geschehen ist, daß jeder der \NFolio{Z97}{113}beiden Sätze (5) auf den anderen vermöge des Systems \(A\) zurückführbar ist. Von besonderem Interesse ist aber die zuerst auf S. 286 ausgesprochene, später auf S. 643 und abermals auf S. 686 bewiesene Behauptung, \Sp{daß keiner der beiden Sätze} (5) \Sp{eine notwendige Folge des Systems} \(A\) \Sp{ist}.

Seit vielen Jahren habe ich mich ebenfalls mit diesen Fragen beschäftigt; doch hat mich hierzu nicht das Studium der Logik, sondern die Theorie derjenigen Zahlensysteme veranlaßt, welche ich \Sp{Moduln} nenne\Fn{Vgl. S. 442, 479, 493 der zweiten, dritten, vierten Auflage von \Name{Dirichlets} Vorlesungen über Zahlentheorie.}. Bei dem Bestreben, diese Theorie auf die kleinste Anzahl von Grundgesetzen zurückzuführen, habe ich ebenfalls --- nicht ohne große Anstrengung --- die eben erwähnte Tatsache erkannt, und da der von mir eingeschlagene Weg vielleicht noch einiges Neue enthält, auch wohl etwas einfacher zu sein scheint als die von Herrn \Name{Schröder} gegebenen Beweise, die er selbst als nicht mühelose bezeichnet, so erlaube ich mir, aus einer größeren, halb vollendeten Abhandlung einige Betrachtungen hier mitzuteilen, obgleich sie für den vorliegenden Aufsatz nicht erforderlich sind. Zuvor bemerke ich, daß selbstverständlich die Priorität für die Entdeckung der genannten Tatsache durchaus Herrn \Name{Schröder} gebührt; auch muß ich gestehen, daß es mir noch nicht gelungen ist, die späteren Bände seines großen Werkes vollständig durchzuarbeiten, und so muß ich um Nachsicht bitten, wenn manche der folgenden Betrachtungen, bei welchen ich die leicht zu findenden Beweise größtenteils unterdrücke, schon bekannt sein sollten. Ich beginne mit der folgenden Erklärung.

Ein System \(\mathfrak{A}\) von irgendwelchen Dingen \(\alpha\), \(\beta\), \(\gamma\cdots\) soll eine \Sp{Dualgruppe} heißen, wenn es zwei Operationen \(\pm\) gibt, welche aus je zwei Dingen \(\alpha\), \(\beta\) zwei ebenfalls in \(\mathfrak{A}\) enthaltene Dinge \(\alpha \pm \beta\) erzeugen und zugleich den Bedingungen \(A\) genügen.

Um zu zeigen, wie verschiedenartig die Gebiete sind, auf welche dieser Begriff angewendet werden kann, erwähne ich folgende Beispiele:

1. Das nächste und überall unentbehrliche Beispiel liefert die oben erwähnte Systemlehre der Logik; bedeuten die Dinge \(\alpha\), \(\beta\), \(\gamma\cdots\) endliche oder unendliche Systeme (Kombinationen) von Elementen, und bezeichnet man mit \(\alpha + \beta\) die logische Summe, mit \(\alpha - \beta\) den Durchschnitt (das logische Produkt \(\alpha\beta\) nach \Name{Schröder}) von \(\alpha\), \(\beta\), so bildet der Inbegriff \(\mathfrak{A}\) aller Systeme \(\alpha\), \(\beta\), \(\gamma\cdots\) eine Dualgruppe.

\NFolio{Z97}{114}2. Der Inbegriff \(\mathfrak{A}\) aller Zahlensysteme \(\alpha\), \(\beta\), \(\gamma\cdots\), welche ich \Sp{Moduln} nenne, bildet eine Dualgruppe, wenn unter \(\alpha + \beta\) der größte gemeinsame Teiler, unter \(\alpha - \beta\) das kleinste gemeinsame Vielfache der beiden Moduln \(\alpha\), \(\beta\) verstanden wird. Dies Beispiel ist keineswegs in dem vorigen enthalten; denn hier enthält der Modul \(\alpha + \beta\) außer den in \(\alpha\) oder \(\beta\) enthaltenen Zahlen (im allgemeinen) noch unendlich viele andere Zahlen (Elemente), während \(\alpha - \beta\) auch hier der Durchschnitt der Systeme \(\alpha\), \(\beta\), d. h. der Inbegriff aller den Moduln \(\alpha\), \(\beta\) gemeinsamen Zahlen ist.

3. Einen speziellen Fall der Moduln bilden die \Sp{Ideale}\Fn{Vgl. S. 452, 508, 551 der zweiten, dritten, vierten Auflage von \Name{Dirichlets} Zahlentheorie.} \(\alpha\), \(\beta\), \(\gamma\cdots\) eines endlichen Körpers, und da die daraus erzeugten Ideale \(\alpha \pm \beta\) demselben Körper angehören, so ist der Inbegriff \(\mathfrak{A}\) aller dieser Ideale eine Dualgruppe.

4. Ist \(\omega\) eine endliche oder unendliche\Fn{Vgl. \Go{de-Z97-s5}{§ 5} dieses Aufsatzes.} \Name{Abel}sche oder auch \Name{Galois}sche Gruppe, so bildet der Inbegriff \(\mathfrak{A}\) aller Gruppen \(\alpha\), \(\beta\), \(\gamma\cdots\), welche als Teiler in \(\omega\) enthalten sind (und zu denen auch \(\omega\) selbst gehört), eine Dualgruppe, wenn unter \(\alpha + \beta\) das kleinste gemeinsame Vielfache, unter \(\alpha - \beta\) der größte gemeinsame Teiler der beiden Gruppen \(\alpha\), \(\beta\) verstanden wird.

5. Der Inbegriff \(\mathfrak{A}\) aller Zahlensysteme \(\alpha\), \(\beta\), \(\gamma\cdots\), welche ich \Sp{Körper}\Fn{Vgl. S. 424, 435, 452 der zweiten, dritten, vierten Auflage von \Name{Dirichlets} Zahlentheorie.} nenne, bildet eine Dualgruppe, wenn unter \(\alpha + \beta\) das kleinste gemeinsame Multiplum, unter \(\alpha - \beta\) der größte gemeinsame Divisor der beiden Körper \(\alpha\), \(\beta\) verstanden wird.

6. Als letztes Beispiel mag das folgende dienen. Unter einem Punkte \(\alpha\) des reellen Zahlenraumes von \(n\) Dimensionen sei jede Folge von \(n\) reellen Zahlen \(\alpha_1\), \(\alpha_2 \cdots \alpha_n\) verstanden, welche umgekehrt die erste, zweite \(\cdots\) \(n\)te Koordinate des Punktes \(\alpha\) heißen mögen; definiert man nun für je zwei Punkte \(\alpha\), \(\beta\) die Punkte \(\alpha \pm \beta\) dadurch, daß die Koordinate \((\alpha + \beta)_r\) die algebraisch größte, die Koordinate \((\alpha - \beta)_r\) die algebraisch kleinste der beiden Koordinaten \(\alpha_r\), \(\beta_r\) sein soll, so bildet der \Sp{Raum} \(\mathfrak{A}\) als Inbegriff aller Punkte \(\alpha\), \(\beta\), \(\gamma\cdots\) eine Dualgruppe.

\NFolio{Z97}{115}Wir wenden uns nun zur Untersuchung über die Gültigkeit der in \Go{de-Z97-s3}{§ 3} mit (5) und (6) bezeichneten Doppelsätze innerhalb der allgemeinen Theorie der Dualgruppen. Es ist dort schon gezeigt, daß die beiden Sätze \((5')\) und \((5'')\) vermöge der Grundgesetze \(A\) wechselseitig auseinander folgen; dieses Doppelgesetz (5) gilt zufolge \Go{de-Z97-s3}{§ 3} wirklich in dem ersten der eben aufgeführten Beispiele, in der Systemlehre der Logik; es gilt\Fn{Dies folgt leicht aus D. \Go{de-V94-s178}{§ 178}.} aber auch in dem dritten Beispiel, in der aus allen Idealen eines endlichen Körpers bestehenden Dualgruppe; aus diesem Grunde will ich diesen Doppelsatz (5) hier das \Sp{Idealgesetz} nennen, und jede Dualgruppe, in welcher dies Gesetz gilt\Sic{d156} mag eine Dualgruppe vom \Sp{Idealtypus} heißen.

Von ebenso großer Wichtigkeit sind aber auch die in \Go{de-Z97-s3}{§ 3} mit \((6')\) und \((6'')\) bezeichneten Sätze, sowie der folgende, bisher noch nicht erwähnte Satz
\[[\alpha + (\beta - \gamma)] - (\beta + \gamma) = [\alpha - (\beta + \gamma)] + (\beta - \gamma), \tag{\(M\)}\]
welcher symmetrisch in bezug auf \(\beta\), \(\gamma\) und zugleich sein eigenes dualistisches Gegenstück ist. Ich bemerke zunächst, daß je zwei dieser drei Sätze \((6')\), \((6'')\), \((M)\) äquivalent sind, d. h. wechselseitig vermöge der Grundgesetze \(A\) auseinander folgen. Bezeichnet man nämlich kurz mit \((\lambda, \mu, \nu)\) eine Substitution, welche darin besteht, daß die drei Dinge \(\alpha\), \(\beta\), \(\gamma\) bzw. durch die drei Dinge \(\lambda\), \(\mu\), \(\nu\) ersetzt werden, so überzeugt man sich leicht, daß
\[\begin{array}{lclcl} (6') & \text{durch} & (\alpha + \gamma, \beta, \alpha) & \text{in} & (6''), \\ (6'') & \text{„} & (\alpha - \gamma, \beta, \alpha) & \text{„} & (6'), \\ (6') & \text{„} & (\beta + \gamma, \alpha, \beta - \gamma) & \text{„} & (M), \\ (M) & \text{„} & (\beta, \alpha, \alpha - \gamma) & \text{„} & (6'), \\ (6'') & \text{„} & (\beta - \gamma, \alpha, \beta + \gamma) & \text{„} & (M), \\ (M) & \text{„} & (\beta, \alpha, \alpha + \gamma) & \text{„} & (6'') \end{array}\]
übergeht. Dieses dreiförmige Gesetz gilt\Fn{Vgl. D. \Go{de-V94-s169}{§ 169}; die dortigen Sätze (7), (8), \((8')\) stimmen bzw. überein mit den obigen \((M)\), \((6'')\), \((6')\); zuerst erwähnt sind sie auf S. 17 meiner Schrift: Über die Anzahl der Idealklassen in den verschiedenen Ordnungen eines endlichen Körpers (Braunschweig 1877).} nun wirklich in dem zweiten der obigen Beispiele, in der aus allen Moduln bestehenden Dualgruppe; ich will es daher das \Sp{Modulgesetz} nennen, und jede Dualgruppe, in welcher es herrscht, mag eine Dualgruppe vom \Sp{Modultypus} heißen.

\NFolio{Z97}{116}Da ferner in \Go{de-Z97-s3}{§ 3} die Sätze \((6')\), \((6'')\) lediglich vermöge der Grundgesetze \(A\) aus den Sätzen \((5'')\), \((5')\) abgeleitet sind, so leuchtet die Wahrheit der folgenden Behauptung ein:

\Sp{Jede Dualgruppe vom Idealtypus besitzt auch den Modultypus}.

Hiernach entspringen naturgemäß die beiden Fragen:

\Sp{Gibt es Dualgruppen, welche den Modultypus nicht besitzen}?

\Sp{Gibt es Dualgruppen vom Modultypus, welche den Idealtypus nicht besitzen}?

Daß diese Fragen beide zu \Sp{bejahen} sind, habe ich --- nicht ohne Mühe --- dadurch entschieden, daß ich mir die bestimmte Aufgabe stellte, jedesmal die \Sp{kleinste} Dualgruppe aufzusuchen, welche die fragliche Eigenschaft hat. Die auf diese Weise gefundenen Gruppen bestehen aus je \Sp{fünf verschiedenen} Dingen, \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), und sind in den beiden folgenden Tabellen dargestellt:
\[\begin{array}{c||c|c|c|c|c} \hline\hline & \alpha & \beta & \gamma & \delta & \varepsilon \\ \hline\hline \alpha & & \delta & \gamma & \delta & \alpha \\ \hline \beta & \varepsilon & & \delta & \delta & \beta \\ \hline \gamma & \alpha & \varepsilon & & \delta & \gamma \\ \hline \delta & \alpha & \beta & \gamma & & \delta \\ \hline \varepsilon & \varepsilon & \varepsilon & \varepsilon & \varepsilon & \end{array} \quad \begin{array}{c||c|c|c|c|c} \hline\hline & \alpha & \beta & \gamma & \delta & \varepsilon \\ \hline\hline \alpha & & \delta & \delta & \delta & \alpha \\ \hline \beta & \varepsilon & & \delta & \delta & \beta \\ \hline \gamma & \varepsilon & \varepsilon & & \delta & \gamma \\ \hline \delta & \alpha & \beta & \gamma & & \delta \\ \hline \varepsilon & \varepsilon & \varepsilon & \varepsilon & \varepsilon & \end{array}\]

Zur Erläuterung dienen folgende Bemerkungen. Bedeutet \((\mu, \nu)\) den Buchstaben, welcher sich im Durchschnittsfeld der Zeile \(\mu\) und der Spalte \(\nu\) findet, so hätten die Felder der Diagonale eigentlich mit den Buchstaben \((\mu, \mu) = \mu\) besetzt werden sollen; des deutlicheren Überblickes wegen sind sie aber leer gelassen, um die oberhalb und unterhalb der Diagonale gelegenen Hälften der Tabellen für das Auge leichter zu trennen; in der oberen Hälfte finden sich die Buchstaben \((\mu, \nu) = \mu + \nu = \nu + \mu\), in der unteren die Buchstaben \((\mu, \nu) = \mu - \nu = \nu - \mu\). Die durch die richtigen Buchstaben \((\mu, \mu) = \mu\) \NFolio{Z97}{117}\(= \mu + \mu = \mu - \mu\) besetzt zu denkenden Diagonalfelder gehören sowohl zu der oberen wie zu der unteren Hälfte. Die Tabellen enthalten daher für beide Operationen \(\pm\) die vollständige Anweisung zu ihrer Ausführung.

Die genaue Prüfung ergibt, daß in beiden Tabellen die Grundgesetze \(A\), in der zweiten auch die Gesetze \((6')\), \((6'')\) erfüllt sind; das System \(\mathfrak{A}\) der fünf Dinge \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) bildet daher in beiden Beispielen eine Dualgruppe, und die zweite dieser beiden Dualgruppen besitzt den Modultypus. Aus der ersten Tabelle folgt nun
\[\begin{gathered} (\alpha + \beta) - (\alpha + \gamma) = \delta - \gamma = \gamma, \\ \alpha + [\beta - (\alpha + \gamma)] = \alpha + (\beta - \gamma) = \alpha + \varepsilon = \alpha, \end{gathered}\]
mithin gilt in der ersten Dualgruppe das Modulgesetz \((6'')\) \Sp{nicht}. Aus der zweiten Tabelle folgt
\[\begin{gathered} (\alpha + \beta) - (\alpha + \gamma) = \delta - \delta = \delta, \\ \alpha + (\beta - \gamma) = \alpha + \varepsilon = \alpha, \end{gathered}\]
mithin gilt in der zweiten Dualgruppe das Idealgesetz \((5'')\) \Sp{nicht}. Hiermit sind die obigen Behauptungen gerechtfertigt.

Die eben dem Leser überlassene Prüfung, ob die durch die Tabellen definierten Operationen \(\pm\) innerhalb eines Systems \(\mathfrak{A}\) den Grundgesetzen \(A\), eventuell auch dem Modulgesetz genügen, erweist sich bei der wirklichen Ausführung schon bei diesen einfachen Beispielen, wo das System \(\mathfrak{A}\) endlich ist und nur aus fünf verschiedenen Dingen besteht, als ziemlich mühsam. Dies veranlaßt mich, hier noch eine \Sp{Transformation der Grundgesetze} \(A\) zu besprechen, durch welche deren Prüfung im allgemeinen wohl etwas erleichtert wird, und die zugleich ein neues Licht auf das Wesen der Dualgruppen wirft.

Ist \(\alpha\) ein bestimmtes Ding in einer Dualgruppe \(\mathfrak{A}\), so will ich mit \(\alpha'\) das \Sp{System} aller in der Form \(\alpha + \omega\) darstellbaren Dinge \(\alpha_1\) bezeichnen\Fn{Diese Systeme \(\alpha'\) und die später folgenden Systeme \(\alpha''\) dürfen nicht mit den in \Go{de-Z97-s3}{§ 3} erklärten unpaaren und paaren Teilen einer Kombination \(\alpha\) verwechselt werden.}, wo \(\omega\) jedes Ding in \(\mathfrak{A}\) bedeuten kann. Diese Systeme von der Form \(\alpha'\) besitzen die folgenden sechs charakteristischen Eigenschaften, in welchen die beiden Operationen \(\pm\) gar nicht mehr auftreten:

I. Jedem Dinge \(\alpha\) in \(\mathfrak{A}\) entspricht ein vollständig bestimmter Teil \(\alpha'\) von \(\mathfrak{A}\).

\NFolio{Z97}{118}II. Das Ding \(\alpha\) ist in \(\alpha'\) enthalten.

III. Aus \(\alpha' = \beta'\) folgt \(\alpha = \beta\).

IV. Ist das Ding \(\alpha_1\) in \(\alpha'\) enthalten, so ist das System \(\alpha_1'\) ein Teil von \(\alpha'\).

V. Der Durchschnitt von je zwei Systemen \(\alpha'\), \(\beta'\) (d. h. der Inbegriff aller ihnen gemeinsamen Dinge) ist selbst wieder ein System \(\nu'\).

VI. Für je zwei Dinge \(\alpha\), \(\beta\) in \(\mathfrak{A}\) gibt es ein Ding \(\mu\) in \(\mathfrak{A}\), welches den beiden folgenden Bedingungen genügt: \(\alpha'\) und \(\beta'\) sind Teile von \(\mu'\), und wenn \(\alpha'\), \(\beta'\) Teile von einem System \(\mu_2'\) sind, so ist auch \(\mu'\) ein Teil von \(\mu_2'\).

Daß wirklich diese Eigenschaften eine unmittelbare Folge der Grundgesetze \(A\) und der obigen Definition der Systeme \(\alpha'\) sind, wird der Leser ohne jede Mühe finden, und zwar wird V. durch \(\nu = \alpha + \beta\), und VI. durch \(\mu = \alpha - \beta\) erfüllt.

Läßt man nun die Erinnerung an die Operationen \(\pm\) gänzlich fallen, und nimmt man lediglich an, es gelten in einem System \(\mathfrak{A}\) die vorstehenden sechs Eigenschaften, so kann man den Systemen \(\alpha'\) eine zweite Klasse von Systemen \(\alpha''\) innerhalb \(\mathfrak{A}\) gegenüberstellen, deren Erklärung die folgende ist. Bedeutet \(\alpha\) irgendein Ding in \(\mathfrak{A}\), so gibt es zufolge II. mindestens ein Ding \(\alpha_2\) von der Art, daß \(\alpha\) in \(\alpha_2'\) enthalten ist, und mit \(\alpha''\) soll der Inbegriff aller dieser Dinge \(\alpha_2\) bezeichnet werden. Man wird sich leicht überzeugen, daß diese Systeme \(\alpha''\) (wenn man zugleich \(\alpha_1\), \(\nu\), \(\mu\), \(\mu_2\) bzw. durch \(\alpha_2\), \(\mu\), \(\nu\), \(\nu_1\) ersetzt) genau \Sp{dieselben} sechs Eigenschaften besitzen wie die Systeme \(\alpha'\), und rückwärts ergibt sich aus den Systemen \(\alpha''\), falls diese gegeben sind, auf dieselbe Weise wieder die Konstruktion der Systeme \(\alpha'\).

Wenn nun in \(\mathfrak{A}\) eine der beiden Klassen von Systemen \(\alpha'\), \(\alpha''\) und folglich auch die andere gegeben ist, so kann man in \(\mathfrak{A}\) zwei Operationen \(\pm\) eindeutig dadurch definieren, daß \(\alpha + \beta = \nu\), \(\alpha - \beta = \mu\) gesetzt wird, wo \(\nu\), \(\mu\) die in V., VI. angegebene Bedeutung haben, und man zeigt leicht, daß diese Operationen die Grundgesetze \(A\) einer \Sp{Dualgruppe} \(\mathfrak{A}\) erfüllen, und daß die Systeme \(\alpha'\), \(\alpha''\) bzw. die Inbegriffe aller in den Formen \(\alpha + \omega\), \(\alpha - \omega\) darstellbaren Dinge \(\alpha_1\), \(\alpha_2\) sind.

Aus diesem Kreislauf von den Operationen \(\pm\) zu den Systemen \(\alpha'\), \(\alpha''\), und zurück von diesen zu jenen ergibt sich einerseits, daß in einer Dualgruppe \(\mathfrak{A}\) nur die \Sp{eine} der beiden Operationen \(\pm\) durch \NFolio{Z97}{119}eine (endliche oder unendliche) Tabelle gegeben zu sein braucht, daß die \Sp{andere} hierdurch zugleich vollständig bestimmt ist. Dasselbe ergibt sich übrigens auch ohne die Einführung der Systeme \(\alpha'\), \(\alpha''\) leicht aus den Grundgesetzen \(A\); nimmt man nämlich an, eine dritte Operation \(|\) erfülle für sich allein und in Verbindung mit der Operation \(+\) dieselben Gesetze \(A\) wie die Operation \(-\), so ergibt sich, wie der Leser sogleich finden wird, daß immer \(\alpha | \beta = \alpha - \beta\), also die Operation \(|\) identisch mit \(-\) sein muß.

Andererseits lehrt dieser Kreislauf, daß eine Dualgruppe \(\mathfrak{A}\) statt durch eine Tabelle, in welcher die Resultate der Operationen \(\pm\) oder vielmehr nur eine dieser Operationen dargestellt sind, auch auf ganz andere Art, nämlich durch Angabe aller Systeme \(\alpha'\), oder aller Systeme \(\alpha''\) vollständig definiert werden kann.

So z. B. tritt an die Stelle der beiden obigen Tabellen (oder deren Hälften) je eine Hälfte der beiden folgenden Tabellen:
\[\begin{array}{c||l|l} \hline\hline \omega & \omega' & \omega'' \\ \hline\hline \alpha & \alpha, \gamma, \delta & \alpha, \varepsilon \\ \hline \beta & \beta, \delta & \beta, \varepsilon \\ \hline \gamma & \gamma, \delta & \alpha, \gamma, \varepsilon \\ \hline \delta & \delta & \alpha, \beta, \gamma, \delta, \varepsilon \\ \hline \varepsilon & \alpha, \beta, \gamma, \delta, \varepsilon & \varepsilon \end{array} \quad \begin{array}{c||l|l} \hline\hline \omega & \omega' & \omega'' \\ \hline\hline \alpha & \alpha, \delta & \alpha, \varepsilon \\ \hline \beta & \beta, \delta & \beta, \varepsilon \\ \hline \gamma & \gamma, \delta & \gamma, \varepsilon \\ \hline \delta & \delta & \alpha, \beta, \gamma, \delta, \varepsilon \\ \hline \varepsilon & \alpha, \beta, \gamma, \delta, \varepsilon & \varepsilon \end{array}\]

Diese Tabellen ergeben nun, ohne die Feder zu gebrauchen, durch den bloßen Anblick der Zeilen die Bestätigung der obigen sechs Eigenschaften, also den Beweis, daß die beiden Systeme \(\mathfrak{A}\) wirklich Dualgruppen sind, und es ist wohl anzunehmen, daß auch bei komplizierteren Beispielen unsere zweite Art der Darstellung von Dualgruppen Vorzüge vor der früheren Art besitzen wird. Auch die Prüfung, ob eine Dualgruppe den Modultypus oder gar den Idealtypus besitzt, läßt sich wohl erleichtern, doch kann ich hierauf nicht mehr eingehen\Fn{Vgl. D. \Go{de-V94-s169}{§ 169}, S. 499, Anmerkung.}.

Zum Schluß erwähne ich noch folgendes. Ist \(\alpha_1\) in der Form \(\alpha + \omega\) darstellbar, also in dem System \(\alpha'\) enthalten, so folgt \(\alpha + \alpha_1\) \NFolio{Z97}{120}\(= \alpha_1\) und hieraus \(\alpha - \alpha_1 = \alpha - (\alpha + \alpha_1) = \alpha\); umgekehrt folgt auch \(\alpha + \alpha_1 = \alpha_1\) aus \(\alpha - \alpha_1 = \alpha\), und \(\alpha\) ist in dem System \(\alpha_1''\) enthalten. Diese Beziehung zwischen zwei Dingen \(\alpha\), \(\alpha_1\) einer Dualgruppe \(\mathfrak{A}\) tritt so häufig auf, daß eine noch kürzere Bezeichnung derselben wünschenswert ist. In der aus allen \Sp{Moduln} bestehenden Dualgruppe \(\mathfrak{A}\) habe ich hierfür die doppelte Bezeichnung\Fn{D. \Go{de-V94-s169}{§ 169}, S. 495. Vgl. auch das oben zitierte Werk von \Name{Schröder}, S. 270, Satz (20).}
\[\alpha > \alpha_1, \quad \alpha_1 < \alpha\]
eingeführt, die freilich bei der Übertragung auf andere Beispiele von Dualgruppen dem Sinne, welcher sonst den Zeichen \(>\), \(<\) beigelegt wird, oft widersprechen mag, aber für die \Sp{allgemeine} Theorie doch ganz unbedenklich ist. Aus der großen Anzahl von Sätzen über den Gebrauch dieser Zeichen erwähne ich erstens, daß aus \(\alpha_1 < \alpha\) und \(\alpha < \alpha_2\), was bequem in \(\alpha_1 < \alpha < \alpha_2\) zusammengezogen werden kann, stets \(\alpha_1 < \alpha_2\) folgt, und zweitens, daß aus \(\alpha_1 < \alpha\) und \(\alpha_1 > \alpha\) immer \(\alpha_1 = \alpha\) folgt. Nun ist oben gezeigt, daß es Dualgruppen gibt, in welchen weder das Idealgesetz (5), noch das Modulgesetz (6) herrscht; dagegen gelten in \Sp{jeder} Dualgruppe die folgenden Gesetze:
\[\begin{aligned} (\alpha - \beta) + (\alpha - \gamma) &> \alpha - [\beta + (\alpha - \gamma)], \\ (\alpha + \beta) - (\alpha + \gamma) &< \alpha + [\beta - (\alpha + \gamma)] \end{aligned}\]
und
\[\begin{aligned} \alpha - [\beta + (\alpha - \gamma)] &> \alpha - (\beta + \gamma), \\ \alpha + [\beta - (\alpha + \gamma)] &< \alpha + (\beta - \gamma), \end{aligned}\]
also auch die beiden folgenden\Fn{Vgl. Satz (25) auf S. 280 des Werkes von \Name{Schröder}.}:
\[\begin{aligned} (\alpha - \beta) + (\alpha - \gamma) &> \alpha - (\beta + \gamma), \\ (\alpha + \beta) - (\alpha + \gamma) &< \alpha + (\beta - \gamma). \end{aligned}\]
Die Herstellung der leicht zu findenden Beweise muß ich aber dem Leser überlassen.

\Head{\SecMark{Z97-s5}{§ 5. Abelsche Gruppe G}§ 5.}
\Head{\Name{Abel}sche Gruppe \(\mathfrak{G}\).}
Nach dieser Abschweifung kehren wir zu der Aufgabe zurück, die wir in den \Go{de-Z97-s1}{§§ 1} und 2 für natürliche oder allgemeiner für (positive) rationale Zahlen behandelt haben. Diese Aufgabe soll aber jetzt in doppelter Weise verallgemeinert werden, zunächst dadurch, daß statt \NFolio{Z97}{121}drei oder vier Zahlen beliebig viele in endlicher Anzahl \(n\) gegeben sein sollen, wobei uns die in \Go{de-Z97-s3}{§ 3} enthaltenen Betrachtungen über Kombinationen nützliche Dienste leisten werden. Die zweite Art der Verallgemeinerung besteht darin, daß wir an Stelle der rationalen Zahlen die Elemente \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\cdots\) einer endlichen oder unendlichen \Sp{Abelschen Gruppe} \(\mathfrak{G}\) treten lassen. Wir setzen also voraus, es gäbe eine der Multiplikation der Zahlen ähnliche Operation, welche aus je zwei Elementen \(\mathfrak{a}\), \(\mathfrak{b}\) der Gruppe \(\mathfrak{G}\) ein in derselben enthaltenes Element \(\mathfrak{a}\mathfrak{b}\) erzeugt; wir nennen diese Gruppenoperation unbedenklich eine \Sp{Multiplikation} und das erzeugte Element \(\mathfrak{a}\mathfrak{b}\) das \Sp{Produkt} aus den \Sp{Faktoren} \(\mathfrak{a}\), \(\mathfrak{b}\). Über diese Operation machen wir drei Annahmen, deren \Sp{erste} darin besteht, daß das Kommutations- und Assoziationsgesetz
\[\mathfrak{a}\mathfrak{b} = \mathfrak{b}\mathfrak{a}, \quad (\mathfrak{a}\mathfrak{b})\mathfrak{c} = \mathfrak{a}(\mathfrak{b}\mathfrak{c}) \tag{1}\]
erfüllt ist. Wir setzen \Sp{zweitens} voraus, es gäbe in \(\mathfrak{G}\) ein Element \(\mathfrak{o}\), welches der Zahl 1 bei der Multiplikation der Zahlen insofern entspricht, daß die Gleichung
\[\mathfrak{a}\mathfrak{o} = \mathfrak{a} \tag{2}\]
für jedes Element \(\mathfrak{a}\) der Gruppe \(\mathfrak{G}\) gilt; es kann nur ein einziges solches Element \(\mathfrak{o}\) geben, weil, wenn \(\mathfrak{p}\) dieselbe Eigenschaft besitzt, \(\mathfrak{o}\mathfrak{p}\) sowohl \(= \mathfrak{p}\) wie \(= \mathfrak{o}\) sein muß; dieses Element \(\mathfrak{o}\) heißt das \Sp{Hauptelement} der Gruppe \(\mathfrak{G}\). Unsere \Sp{dritte} und letzte Annahme besteht darin, daß zu jedem Element \(\mathfrak{a}\) der Gruppe \(\mathfrak{G}\) ein \Sp{reziprokes}, mit \(\mathfrak{a}^{-1}\) zu bezeichnendes Element von \(\mathfrak{G}\) gehört, welches der Bedingung
\[\mathfrak{a}\mathfrak{a}^{-1} = \mathfrak{o} \tag{3}\]
genügt; es kann nur ein einziges solches Element geben, weil, falls \(\mathfrak{a}\mathfrak{q} = \mathfrak{o}\) angenommen wird, das Produkt \(\mathfrak{q}\mathfrak{a}\mathfrak{a}^{-1}\) sowohl \(= (\mathfrak{q}\mathfrak{a})\mathfrak{a}^{-1} = \mathfrak{a}^{-1}\) wie \(= \mathfrak{q}(\mathfrak{a}\mathfrak{a}^{-1}) = \mathfrak{q}\) ist. Offenbar ist \(\mathfrak{a}\) das reziproke Element von \(\mathfrak{a}^{-1}\), ferner \(\mathfrak{o}^{-1} = \mathfrak{o}\).

Wir können nun auch eine der Gruppenoperation entgegengesetzte \Sp{Division} einführen; dies ist zwar für unseren Zweck nicht durchaus erforderlich, aber die Schreibweise mancher Formeln wird dadurch für das Auge übersichtlicher. Wir definieren daher den aus dem \Sp{Zähler} \(\mathfrak{a}\) und dem \Sp{Nenner} \(\mathfrak{b}\) gebildeten \Sp{Bruch} oder \Sp{Quotienten} durch
\[\mathfrak{a} : \mathfrak{b} = \frac{\mathfrak{a}}{\mathfrak{b}} = \mathfrak{a}\mathfrak{b}^{-1}, \tag{4}\] \NFolio{Z97}{122}woraus
\[\left(\frac{\mathfrak{a}}{\mathfrak{b}}\right)\mathfrak{b} = \mathfrak{a} \tag{5}\]
folgt. Zugleich leuchtet ein, daß alle Regeln der Multiplikation\Sic{d157} Division, Erweiterung und Hebung von Zahlbrüchen sich auf diese neuen Brüche übertragen, und daß jedes Element \(\mathfrak{a}\) der Gruppe auch als Bruch \((\mathfrak{a} : \mathfrak{o})\) angesehen werden kann.

Es wird im folgenden oft von Produkten \(\prod\mathfrak{a}\) die Rede sein, wo das Produktzeichen \(\prod\) sich auf alle \(m\) Elemente \(\mathfrak{a} = \mathfrak{a}_1\), \(\mathfrak{a}_2 \cdots \mathfrak{a}_m\) bezieht, welche unter einer gemeinsamen Form enthalten sind oder gewissen Bedingungen genügen; ein solches Produkt ist also erklärt durch
\[\prod\mathfrak{a} = \mathfrak{a}_1\mathfrak{a}_2 \cdots \mathfrak{a}_m. \tag{6}\]
Es kommt aber auch vor, daß die Anzahl \(m\) der fraglichen Elemente \(\mathfrak{a}\) auf 1 oder 0 herabsinkt, und wir wollen festsetzen, daß unter \(\prod\mathfrak{a}\) im ersten Falle immer das einzige Element \(\mathfrak{a}_1\) selbst, im letzteren Falle immer das Hauptelement \(\mathfrak{o}\) der Gruppe zu verstehen ist.

Dieselbe Regel soll auch für die Potenz \(\mathfrak{a}^m\) gelten, d. h. für ein Produkt aus lauter \Sp{gleichen} Faktoren \(\mathfrak{a}\), deren Anzahl der \Sp{Exponent} \(m\) ist; es wird daher \(\mathfrak{a}^1 = \mathfrak{a}\), und \(\mathfrak{a}^0 = \mathfrak{o}\) zu setzen sein. Versteht man ferner unter einer Potenz \(\mathfrak{a}^{-m}\) mit \Sp{negativem} Exponenten \((-m)\) die \(m\)te Potenz von \(\mathfrak{a}^{-1}\), so gelten für Produkte und Quotienten von Potenzen dieselben Regeln, wie in der Arithmetik.

Nach diesen Vorbereitungen wenden wir uns zu unserem eigentlichen Gegenstand. Wir bezeichnen, wie in \Go{de-Z97-s3}{§ 3}, mit \(\alpha\), \(\beta\), \(\gamma\cdots\) alle Kombinationen, welche sich aus den \(n\) Unterscheidungszeichen
\[1, 2, \cdots, n \tag{7}\]
bilden lassen, und deren Anzahl \(= 2^n\) ist. Für jede solche Kombination \(\alpha\) wählen wir \Sp{willkürlich} aus unserer \Name{Abel}schen Gruppe \(\mathfrak{G}\) ein Element, welches wir durch
\[(\alpha, 0) \tag{8}\]
bezeichnen wollen\Fn{Eine Beschränkung in der Freiheit dieser Wahl wird erst später in \Go{de-Z97-s7}{§ 7} eintreten.}. Nachdem dies geschehen ist, definieren wir für jedes Paar von Kombinationen \(\alpha\), \(\beta\) ein zugehöriges Element \((\alpha, \beta)\) der Gruppe \(\mathfrak{G}\) durch
\[(\alpha, \beta) = \frac{\prod(\alpha + \beta'', 0)}{\prod(\alpha + \beta', 0)}, \tag{9}\] \NFolio{Z97}{123}wo das Produktzeichen \(\prod\) sich im Zähler auf alle (in \Go{de-Z97-s3}{§ 3} definierten) \Sp{paaren} Teile \(\beta''\), im Nenner auf alle \Sp{unpaaren} Teile \(\beta'\) der Kombination \(\beta\) bezieht\Fn{Beispiele solcher Quotienten finden sich am Schlusse von \Go{de-Z97-s2}{§ 2}.}.

Wir bemerken zunächst, daß nach den obigen Festsetzungen über den Gebrauch des Zeichens \(\prod\) das in (9) definierte Element \((\alpha, \beta)\), falls \(\beta = 0\) sein sollte, von selbst mit dem in (8) gewählten oder gegebenen Element \((\alpha, 0)\) identisch wird, weil es in diesem Falle gar kein unpaares \(\beta'\) und nur ein einziges paares \(\beta'' = 0\) gibt. Ist ferner \(\varepsilon\) ein \Sp{Kombinationselement}, d. h. eine der \(n\) Kombinationen \Sp{ersten} Grades (7), so gibt es ein einziges unpaares \(\varepsilon' = \varepsilon\) und ein einziges paares \(\varepsilon'' = 0\), und aus der Definition (9) fließt der Satz
\[(\alpha, 0) = (\alpha + \varepsilon, 0) (\alpha, \varepsilon), \tag{10}\]
welcher nur ein spezieller Fall der späteren Sätze (12) und (13) ist. Wir stellen nun einige auf die Quotienten (9) bezügliche Sätze auf.

\Sp{Satz} I. \Sp{Ist} \(\alpha - \beta\) \Sp{von} 0 \Sp{verschieden, haben also} \(\alpha\) \Sp{und} \(\beta\) \Sp{mindestens ein Element} \(\varepsilon\) \Sp{gemeinsam, so ist}
\[(\alpha, \beta) = \mathfrak{o}. \tag{11}\]

\Sp{Beweis}. Denn wenn man \(\beta = \varepsilon + \omega\) setzt, wo \(\omega\) das Element \(\varepsilon\) nicht enthält, so bestehen die paaren Teile \(\beta''\) der Kombination \(\beta\) teils aus allen paaren Teilen \(\omega''\) der Kombination \(\omega\), teils aus allen Kombinationen von der Form \(\varepsilon + \omega'\), wo \(\omega'\) jeden unpaaren Teil von \(\omega\) bedeutet; ebenso bestehen die unpaaren Teile \(\beta'\) von \(\beta\) teils aus diesen Kombinationen \(\omega'\), teils aus allen Kombinationen \(\varepsilon + \omega''\). Bedenkt man nun, daß \(\varepsilon\) auch in \(\alpha\) enthalten, also \(\alpha + \varepsilon = \alpha\) ist, so bestehen die Kombinationen \(\alpha + \beta''\) aus allen \(\alpha + \omega''\) und allen \(\alpha + \omega'\), und ebenso bestehen die Kombinationen \(\alpha + \beta'\) aus allen \(\alpha + \omega'\) und allen \(\alpha + \omega''\); mithin ist das System der Kombinationen \(\alpha + \beta''\) identisch mit dem der Kombinationen \(\alpha + \beta'\), und zufolge der Definition (9) wird \((\alpha, \beta) = \mathfrak{o}\), w. z. b. w.

\Sp{Satz} II. \Sp{Ist} \(\varepsilon\) \Sp{eine Kombination ersten Grades, so ist}
\[(\alpha, \beta) = (\alpha + \varepsilon, \beta) (\alpha, \beta + \varepsilon). \tag{12}\]

\Sp{Beweis}. Falls \(\varepsilon\) in \(\beta\) enthalten, also \(\beta + \varepsilon = \beta\) ist, leuchtet der Satz unmittelbar ein, weil nach dem vorhergehenden Satze \((\alpha + \varepsilon, \beta) = \mathfrak{o}\) ist. Im entgegengesetzten Falle sind die paaren Teile \((\beta + \varepsilon)''\) \NFolio{Z97}{124}teils \(= \beta''\), teils \(= \varepsilon + \beta'\), und die unpaaren Teile \((\beta\ \varepsilon)' +\)\Sic{d158} teils \(= \beta'\), teils \(= \varepsilon + \beta''\); die Definition (9) gibt daher
\[(\alpha, \beta + \varepsilon) = \frac{\prod(\alpha + \beta'', 0) \prod(\alpha + \varepsilon + \beta', 0)}{\prod(\alpha + \beta', 0) \prod(\alpha + \varepsilon + \beta'', 0)},\]
woraus durch Vergleichung mit (9) und mit
\[(\alpha + \varepsilon, \beta) = \frac{\prod(\alpha + \varepsilon + \beta'', 0)}{\prod(\alpha + \varepsilon + \beta', 0)}\]
die Gleichung (12) folgt, w. z. b. w.

\Sp{Satz} III. \Sp{Sind} \(\alpha\), \(\beta\), \(\gamma\) \Sp{beliebige Kombinationen, so ist}
\[(\alpha, \beta) = \prod(\alpha + \gamma_1, \beta + \gamma_2), \tag{13}\]
\Sp{wo das Produktzeichen} \(\prod\) \Sp{sich auf alle verschiedenen Paare von Kombinationen} \(\gamma_1\), \(\gamma_2\) \Sp{bezieht, die den Bedingungen}
\[\gamma_1 + \gamma_2 = \gamma, \quad \gamma_1 - \gamma_2 = 0 \tag{14}\]
\Sp{genügen}.

\Sp{Beweis}. Der Satz gilt für \(\gamma = 0\), weil in diesem Falle \(\gamma\) nur eine einzige Zerlegung \(\gamma_1 = 0\), \(\gamma_2 = 0\) besitzt; er gilt nach dem vorhergehenden Satze auch, wenn \(\gamma\) ein Kombinationselement ist, weil dann \(\gamma\) nur die beiden Zerlegungen \(\gamma_1 = \gamma\), \(\gamma_2 = 0\) und \(\gamma_1 = 0\)\Sic{d159} \(\gamma_2 = \gamma\) besitzt. Der Induktionsbeweis wird daher vollendet sein, wenn wir annehmen, der Satz gelte für jede Kombination \(\gamma\) vom Grade \(r\), und hieraus seine Gültigkeit für jede Kombination \(\delta\) vom Grade \(r + 1\) ableiten. Offenbar kann man \(\delta = \gamma + \varepsilon\) setzen, wo \(\varepsilon\) ein beliebig gewähltes Element von \(\delta\) bedeutet, während \(\gamma\) die aus den übrigen \(r\) Elementen von \(\delta\) bestehende Kombination ist. Behalten nun \(\gamma_1\), \(\gamma_2\) ihre obige Bedeutung, so zerfallen alle Paare \(\delta_1\), \(\delta_2\), welche den Bedingungen \(\delta_1 + \delta_2 = \delta\), \(\delta_1 - \delta_2 = 0\) genügen, in zwei verschiedene Arten, je nachdem das Element \(\varepsilon\) in \(\delta_1\) oder \(\delta_2\) aufgenommen wird; im ersten Falle ist \(\delta_1 = \varepsilon + \gamma_1\), \(\delta_2 = \gamma_2\), im zweiten \(\delta_1 = \gamma_1\), \(\delta_2 = \varepsilon + \gamma_2\), und folglich wird das auf alle Paare \(\delta_1\), \(\delta_2\) ausgedehnte Produkt
\[\prod(\alpha + \delta_1, \beta + \delta_2) = \prod(\alpha + \varepsilon + \gamma_1, \beta + \gamma_2) \prod(\alpha + \gamma_1, \beta + \varepsilon + \gamma_2).\]
Da nach unserer Annahme der Satz (13) für jede Kombination \(\gamma\) vom Grade \(r\) gilt, so ist auch
\[\begin{aligned} (\alpha + \varepsilon, \beta) &= \prod(\alpha + \varepsilon + \gamma_1, \beta + \gamma_2), \\ (\alpha, \beta + \varepsilon) &= \prod(\alpha + \gamma_1, \beta + \varepsilon + \gamma_2), \end{aligned}\] \NFolio{Z97}{125}woraus mit Rücksicht auf den vorhergehenden Satz (12) sich
\[\prod(\alpha + \delta_1, \beta + \delta_2) = (\alpha, \beta)\]
ergibt, w. z. b. w.

Beispiele zu diesem, im folgenden sehr häufig anzuwendenden Satze, den wir kurz den \Sp{Produktsatz} nennen wollen, findet man in den Gleichungen (3), (5), (7) des \Go{de-Z97-s2}{§ 2}. Wir wollen noch bemerken, daß der Satz zufolge I auch dann gilt, wenn man die zweite der Bedingungen (14) fallen läßt; doch würde diese Verallgemeinerung nur eine scheinbare und kaum von Nutzen sein.

\Sp{Satz} IV. \Sp{Sind} \(\alpha\), \(\beta\), \(\gamma\) \Sp{beliebige Kombinationen, so ist}
\[(\alpha, \beta + \gamma) = \frac{\prod(\alpha + \gamma'', \beta)}{\prod(\alpha + \gamma', \beta)}, \tag{15}\]
\Sp{wo} \(\gamma''\) \Sp{alle paaren}, \(\gamma'\) \Sp{alle unpaaren Teile von} \(\gamma\) \Sp{durchläuft}.

\Sp{Beweis}. Der Satz gilt offenbar für \(\gamma = 0\), weil es dann nur ein einziges \(\gamma'' = 0\) und gar kein \(\gamma'\) gibt, also der Nenner \(= \mathfrak{o}\) wird. Gilt der Satz für jede Kombination \(\gamma\) vom Grade \(r\), und setzt man irgendeine Kombination \(\delta\) vom Grade \(r + 1\) wieder in die Form \(\gamma + \varepsilon\), wo \(\varepsilon\) ein Element von \(\delta\) bedeutet, so bestehen die paaren Teile \(\delta''\) teils aus den Kombinationen \(\gamma''\), teils aus den Kombinationen \(\varepsilon + \gamma'\), und die unpaaren Teile \(\delta'\) bestehen aus den Kombinationen \(\gamma'\) und \(\varepsilon + \gamma''\); mithin wird
\[\begin{aligned} \prod(\alpha + \delta'', \beta) &= \prod(\alpha + \gamma'', \beta) \prod(\alpha + \varepsilon + \gamma', \beta), \\ \prod(\alpha + \delta', \beta) &= \prod(\alpha + \gamma', \beta) \prod(\alpha + \varepsilon + \gamma'', \beta), \end{aligned}\]
also nach unserer Induktionsannahme
\[\frac{\prod(\alpha + \delta'', \beta)}{\prod(\alpha + \delta', \beta)} = \frac{(\alpha, \beta + \gamma)}{(\alpha + \varepsilon, \beta + \gamma)},\]
und da die rechte Seite zufolge (12), wenn dort \(\beta\) durch \(\beta + \gamma\) ersetzt wird, \(= (\alpha, \beta + \gamma + \varepsilon) = (\alpha, \beta + \delta)\) ist, so gilt unser Satz auch für jede Kombination \(\delta\) vom Grade \(r + 1\), also allgemein, w. z. b. w.

\Sp{Satz} V. \Sp{Sind} \(\alpha\), \(\beta\), \(\gamma\) \Sp{beliebige Kombinationen, so ist}
\[(\alpha + \gamma, \beta) = \frac{\prod(\alpha, \beta + \gamma'')}{\prod(\alpha, \beta + \gamma')}, \tag{16}\]
\Sp{wo} \(\gamma''\) \Sp{alle paaren}, \(\gamma'\) \Sp{alle unpaaren Teile von} \(\gamma\) \Sp{durchläuft}.

\NFolio{Z97}{126}Den auf dieselbe Weise wie im vorigen Satze zu führenden Induktionsbeweis dürfen wir dem Leser überlassen. Als einen bemerkenswerten speziellen Fall wollen wir aber noch den Satz
\[(\alpha, \beta) = \frac{\prod(0, \beta + \alpha'')}{\prod(0, \beta + \alpha')} \tag{17}\]
hervorheben, der sich aus (16) ergibt, wenn man \(\alpha\), \(\gamma\) bzw. durch \(0\), \(\alpha\) ersetzt; hieraus geht nämlich hervor, daß die durch (9) definierten Elemente \((0, \omega)\) unserer \Name{Abel}schen Gruppe \(\mathfrak{G}\) \Sp{unabhängige} Funktionen von den willkürlich gewählten oder gegebenen Elementen \((\omega, 0)\) sind, insofern die letzteren und überhaupt alle \((\alpha, \beta)\) sich durch die ersteren ausdrücken lassen.

\Head{\SecMark{Z97-s6}{§ 6. Ganze Elemente in G}§ 6.}
\Head{Ganze Elemente in \(\mathfrak{G}\).}
Auch die im vorhergehenden \Go{de-Z97-s5}{§ 5} enthaltenen Sätze sind nur als Vorbereitungen für unser eigentliches Ziel anzusehen, welches darin besteht, die in den \Go{de-Z97-s1}{§§ 1} und 2 beschriebenen Zahlenbildungen soweit wie möglich zu verallgemeinern. Zu ihrer Übertragung auf die \Name{Abel}sche Gruppe \(\mathfrak{G}\) fehlt aber bis jetzt immer noch das wesentlichste Moment, nämlich die Unterscheidung der \Sp{ganzen} und \Sp{nicht ganzen} Elemente dieser Gruppe, also auch der Begriff der \Sp{Teilbarkeit} und eine \Sp{Operation}, welche der Bildung des größten gemeinsamen Teilers von zwei Zahlen entspricht. Der Kürze wegen beginnen wir, weil daraus alles andere folgt, mit dem zuletzt genannten Punkte und machen die neue \Sp{Annahme}, es gäbe in unserer \Name{Abel}schen Gruppe \(\mathfrak{G}\) außer der eigentlichen Gruppenoperation (der Multiplikation), welche aus je zwei Elementen \(\mathfrak{a}\), \(\mathfrak{b}\) deren Produkt \(\mathfrak{a}\mathfrak{b}\) erzeugt, noch eine zweite Operation \(+\), die wir unbedenklich \Sp{Addition} nennen wollen, und welche aus \(\mathfrak{a}\), \(\mathfrak{b}\) ein Element \(\mathfrak{a} + \mathfrak{b}\) derselben Gruppe \(\mathfrak{G}\), die \Sp{Summe} der \Sp{Glieder} \(\mathfrak{a}\), \(\mathfrak{b}\) erzeugt; und zwar setzen wir voraus, daß diese Operation \(+\) für sich allein und in Verbindung mit der Gruppenoperation den vier folgenden Fundamentalgesetzen
\[\mathfrak{a} + \mathfrak{a} = \mathfrak{a}, \tag{1}\]
\[\mathfrak{a} + \mathfrak{b} = \mathfrak{b} + \mathfrak{a}, \tag{2}\]
\[(\mathfrak{a} + \mathfrak{b}) + \mathfrak{c} = \mathfrak{a} + (\mathfrak{b} + \mathfrak{c}), \tag{3}\]
\[(\mathfrak{a} + \mathfrak{b})\mathfrak{c} = \mathfrak{a}\mathfrak{c} + \mathfrak{b}\mathfrak{c} \tag{4}\] \NFolio{Z97}{127}gehorcht, deren Inbegriff wir kurz mit \(G\) bezeichnen wollen. Diese Gesetze herrschen, wenn die Operation \(+\) als Bildung des größten gemeinsamen Teilers gedeutet wird, tatsächlich in der Theorie der rationalen Zahlen, ebenso auch in der allgemeineren Theorie der Moduln\Fn{Vgl. D. \Go{de-V94-s169}{§ 169}, S. 496 und \Go{de-V94-s170}{§ 170}, S. 502. --- Die Moduln \(\mathfrak{a}\) bilden aber in ihrer Gesamtheit keine \Name{Abel}sche Gruppe; denn wenn es auch einen Modul \(\mathfrak{o} = [1]\) gibt, welcher der Bedingung (2) in \Go{de-Z97-s5}{§ 5} genügt (D. \Go{de-V94-s170}{§ 170}, S. 500), so gibt es doch im allgemeinen keine reziproken Moduln \(\mathfrak{a}^{-1}\), welche der Bedingung (3) in \Go{de-Z97-s5}{§ 5} genügen.}, und mit gewissen Vorbehalten kann man behaupten, daß sie umgekehrt das Wesen der genannten Bildung erschöpfen.

Indem wir die aus (2) und (3) fließenden bekannten Folgerungen übergehen (D. § 2), bemerken wir, daß zufolge (4), wenn \(\mathfrak{c}\) durch \(\mathfrak{c}^{-1}\) ersetzt wird, auch die Regeln der Buchstabenrechnung für die Addition von Brüchen gelten; durch das Gesetz (1) treten aber wesentliche Vereinfachungen ein, und wir heben namentlich die beiden folgenden, leicht zu beweisenden Sätze
\[(\mathfrak{a} + \mathfrak{b} + \mathfrak{c})(\mathfrak{b}\mathfrak{c} + \mathfrak{c}\mathfrak{a} + \mathfrak{a}\mathfrak{b}) = (\mathfrak{b} + \mathfrak{c})(\mathfrak{c} + \mathfrak{a})(\mathfrak{a} + \mathfrak{b}), \tag{5}\]
\[(\mathfrak{a} + \mathfrak{b})^m = \mathfrak{a}^m + \mathfrak{a}^{m-1}\mathfrak{b} + \cdots + \mathfrak{a}\mathfrak{b}^{m-1} + \mathfrak{b}^m \tag{6}\]
hervor (D. \Go{de-V94-s170}{§ 170}, S. 503), von denen wir sogleich Gebrauch machen werden. Multipliziert man die rechte Seite in (6), wo \(m \geqq 0\) ist, mit \((\mathfrak{a}^m + \mathfrak{b}^m)\), so wird sie \(= (\mathfrak{a} + \mathfrak{b})^{2m}\), mithin ist in unserer Gruppe auch \((\mathfrak{a} + \mathfrak{b})^m = \mathfrak{a}^m + \mathfrak{b}^m\).

Vor allem müssen wir darauf aufmerksam machen, daß durch die Annahme der Existenz der Operation \(+\) innerhalb der \Name{Abel}schen Gruppe \(\mathfrak{G}\) die Allgemeinheit der letzteren eine wesentliche \Sp{Beschränkung} erlitten hat; dies leuchtet unmittelbar ein durch den folgenden

\Sp{Satz: Die einzige in} \(\mathfrak{G}\) \Sp{als Teiler enthaltene endliche Gruppe besteht aus dem Hauptelement} \(\mathfrak{o}\).

\Sp{Beweis}. Ist \(\mathfrak{H}\) eine aus \(h\) Elementen \(\mathfrak{a}\) bestehende Teilgruppe in \(\mathfrak{G}\), so ist bekanntlich \(\mathfrak{a}^h = \mathfrak{o}\); aus (6) ergibt sich ferner
\[(\mathfrak{a} + \mathfrak{o})^{h-1} = \mathfrak{a}^{h-1} + \mathfrak{a}^{h-2} + \cdots + \mathfrak{a} + \mathfrak{o},\]
also
\[\mathfrak{a}(\mathfrak{a} + \mathfrak{o})^{h-1} = \mathfrak{o} + \mathfrak{a}^{h-1} + \cdots + \mathfrak{a}^2 + \mathfrak{a} = (\mathfrak{a} + \mathfrak{o})^{h-1},\]
mithin \(\mathfrak{a} = \mathfrak{o}\), w. z. b. w.

Eine \Name{Abel}sche Gruppe \(\mathfrak{G}\), in welcher die Operation \(+\) existiert, muß daher, falls sie nicht aus einem einzigen Element \(\mathfrak{o}\) bestehen soll --- welchen interesselosen Fall wir ausschließen wollen ---, jedenfalls \NFolio{Z97}{128}eine \Sp{unendliche} Gruppe sein. Eine unmittelbare Folge hiervon ist auch der

\Sp{Satz: Ist} \(\mathfrak{a}\) \Sp{von} \(\mathfrak{o}\) \Sp{verschieden, so folgt aus} \(\mathfrak{a}^r = \mathfrak{a}^s\) \Sp{immer} \(r = s\).

\Sp{Beweis}. Denn wenn man annimmt, es sei z. B. \(r > s\), so folgt \(\mathfrak{a}^{r-s} = \mathfrak{o}\), und die Potenzen \(\mathfrak{o}\), \(\mathfrak{a}\), \(\mathfrak{a}^2 \cdots \mathfrak{a}^{r-s-1}\), mögen sie verschieden oder teilweise einander gleich sein, bilden jedenfalls eine endliche Gruppe, woraus im Widerspruch mit unserer Annahme folgen würde, daß \(\mathfrak{a} = \mathfrak{o}\) ist.

Betrachten wir nun die denkbar einfachste \Sp{unendliche Abel}sche Gruppe \(\mathfrak{G}\), welche aus allen Potenzen \(\mathfrak{a}^r\) eines von \(\mathfrak{o}\) verschiedenen Elementes \(\mathfrak{a}\) besteht, so wollen wir uns die Frage stellen: kann es in einer solchen Gruppe \(\mathfrak{G}\) eine Operation \(+\) geben, die den obigen Gesetzen \(\mathfrak{G}\)\Sic{d160} gehorcht? Gesetzt, es sei der Fall, so muß es eine ganze Zahl \(e\) geben, welche der Bedingung
\[\mathfrak{o} + \mathfrak{a} = \mathfrak{a}^e \tag{7}\]
genügt. Falls nun diese Zahl \(e\) \Sp{positiv} ist, so addieren wir unter Beachtung von (1) auf beiden Seiten alle Potenzen \(\mathfrak{a}^r\), deren Exponenten \(r\) der Bedingung \(1 \leqq r \leqq e\) genügen, und erhalten
\[\mathfrak{o} + \mathfrak{a} + \cdots + \mathfrak{a}^e = \mathfrak{a} + \cdots + \mathfrak{a}^e,\]
also
\[(\mathfrak{o} + \mathfrak{a})^e = \mathfrak{a}(\mathfrak{o} + \mathfrak{a})^{e-1}, \quad \mathfrak{o} + \mathfrak{a} = \mathfrak{a},\]
mithin muß \(e = 1\) sein. Ist \(m \geqq 0\), so folgt hieraus
\[\mathfrak{a}^m = (\mathfrak{o} + \mathfrak{a})^m = \mathfrak{o} + \mathfrak{a} + \cdots + \mathfrak{a}^m,\]
also zufolge (1) auch
\[\mathfrak{o} + \mathfrak{a}^m = \mathfrak{a}^m,\]
und hieraus ergibt sich das allgemeine Gesetz
\[\mathfrak{a}^r + \mathfrak{a}^s = \mathfrak{a}^h, \tag{8}\]
wo \(h\) die \Sp{algebraisch größte} der beiden ganzen rationalen Zahlen \(r\), \(s\) bedeutet. Sieht man umgekehrt dieses Gesetz als Definition der Operation \(+\) innerhalb der Potenzengruppe \(\mathfrak{G}\) an, so leuchtet ein, daß hierdurch die Gesetze \(G\) wirklich erfüllt sind. Auf ähnliche Weise läßt sich auch die zweite Annahme behandeln, daß der in (7) auftretende Exponent \(e\) \Sp{nicht positiv} ist; doch kann dieser Fall kürzer auf den vorigen zurückgeführt werden. Bedenkt man nämlich, daß unsere Gruppe \(\mathfrak{G}\) auch als Inbegriff aller Potenzen des reziproken Elementes \(\mathfrak{b} = \mathfrak{a}^{-1}\) aufgefaßt werden kann, wodurch (7) die Form \NFolio{Z97}{129}\(\mathfrak{o} + \mathfrak{b} = \mathfrak{b}^{1-e}\) annimmt, so muß der nach der jetzigen Annahme \Sp{positive} Exponent \(1 - e = 1\), also \(e = 0\) sein, und aus dem obigen Gesetz \(\mathfrak{b}^r + \mathfrak{b}^s = \mathfrak{b}^h\) ergibt sich für diesen Fall das Gesetz
\[\mathfrak{a}^r + \mathfrak{a}^s = \mathfrak{a}^k, \tag{9}\]
wo \(k\) die \Sp{algebraisch kleinste} der Zahlen \(r\), \(s\) bedeutet. In der aus allen Potenzen eines Elementes \(\mathfrak{a}\) bestehenden unendlichen \Name{Abel}schen Gruppe \(\mathfrak{G}\) gibt es daher \Sp{zwei verschiedene Operationen} \(+\), deren jede zufolge ihrer Definition (8) oder (9) den vier Gesetzen \(G\) genügt.

Nachdem das Wesen dieser Gesetze durch das vorstehende Beispiel der Potenzengruppe einigermaßen erläutert ist, will ich noch zwei Beispiele von \Name{Abel}schen Gruppen \(\mathfrak{G}\) anführen, in welchen es außer der Gruppenoperation (Multiplikation) auch Operationen \(+\) (Additionen) gibt, welche den genannten Gesetzen gehorchen. Das System aller \Sp{Idealbrüche} \(\mathfrak{a}\) eines endlichen Körpers \(\Omega\), unter denen auch die \Sp{Ideale} als \Sp{ganze} Idealbrüche enthalten sind, bildet eine \Name{Abel}sche Gruppe \(\mathfrak{G}\), insofern ihre Multiplikation (die Gruppenoperation) die in \Go{de-Z97-s5}{§ 5} angegebenen Gesetze (1), (2), (3) erfüllt (D. \Go{de-V94-s178}{§ 178}, S. 560, Anmerkung); ferner ist der größte gemeinsame Teiler \(\mathfrak{a} + \mathfrak{b}\) von je zwei solchen Idealbrüchen \(\mathfrak{a}\), \(\mathfrak{b}\) ebenfalls in \(\mathfrak{G}\) enthalten, und die hierdurch definierte Operation \(+\) genügt, weil die Idealbrüche zugleich Moduln sind, auch den obigen Gesetzen \(G\). Dieses Beispiel besitzt noch die besondere Eigenschaft, daß jedes Element \(\mathfrak{a}\) der Gruppe \(\mathfrak{G}\) stets und nur auf eine einzige Weise als Produkt von Potenzen \(\mathfrak{p}^r\) darstellbar ist, deren Basen \(\mathfrak{p}\) gewisse ausgezeichnete Elemente der Gruppe \(\mathfrak{G}\), nämlich die \Sp{Primideale} des Körpers \(\Omega\) sind, während die Exponenten \(r\) alle ganzen rationalen Zahlen durchlaufen können; um nun zu zeigen, daß diese Eigenschaft nicht etwa, wie man vermuten könnte, den tieferen Grund für die Existenz der Operation \(+\) in der Gruppe \(\mathfrak{G}\) bildet, will ich noch ein \Sp{zweites} Beispiel anführen, dem die genannte Eigenschaft fehlt.

Ist \(a\) eine bestimmte von Null verschiedene \Sp{algebraische Zahl}\Fn{Vgl. S. 427, 452, 524 der zweiten, dritten, vierten Auflage von \Name{Dirichlets} Zahlentheorie.} und \(\mathfrak{o}\) das System aller \Sp{algebraischen Einheiten}\Fn{Daselbst, S. 439, 457, 532.}, so bilden alle mit \(a\) \Sp{assoziierten} Zahlen, d. h. alle Produkte von der \NFolio{Z97}{130}Form \(ae\), wo \(e\) alle Einheiten durchläuft, ein System \(\mathfrak{a}\), welches ungeändert bleibt, wenn \(a\) selbst durch irgendeine in \(\mathfrak{a}\) enthaltene Zahl \(ae\) ersetzt wird; dies beruht darauf, daß die Produkte und Quotienten von irgend zwei Einheiten ebenfalls Einheiten sind. Jede in \(\mathfrak{a}\) enthaltene Zahl kann daher als Repräsentant oder erzeugende Zahl von \(\mathfrak{a}\) angesehen werden. Offenbar ist \(\mathfrak{o}\) selbst ein solches System, als dessen Repräsentant die Zahl 1 oder jede andere Einheit gelten kann. Ist \(\mathfrak{b}\) ebenfalls ein solches, durch die Zahl \(b\) erzeugtes System, so leuchtet ein, daß alle aus je einem Faktor des Systems \(\mathfrak{a}\) und je einem Faktor des Systems \(\mathfrak{b}\) gebildeten Produkte dem durch das Produkt \(ab\) erzeugten System angehören; nennen wir dieses letztere System (dessen Zahlen umgekehrt immer, und zwar auf unendlich viele Arten als solche Produkte von Zahlen aus \(\mathfrak{a}\) und \(\mathfrak{b}\) dargestellt werden können) das \Sp{Produkt} der Systeme \(\mathfrak{a}\), \(\mathfrak{b}\), und bezeichnen wir dasselbe mit \(\mathfrak{a}\mathfrak{b}\), so bildet der Inbegriff aller dieser Systeme \(\mathfrak{a}\) vermöge dieser Operation der Multiplikation offenbar eine Abelsche Gruppe \(\mathfrak{G}\), deren Hauptelement das System \(\mathfrak{o}\) aller Einheiten ist, während das zu \(\mathfrak{a}\) reziproke Element \(\mathfrak{a}^{-1}\) durch die Zahl \(a^{-1}\) erzeugt wird. Auf einem viel tiefer liegenden Grunde beruht aber die Möglichkeit, in diese Gruppe \(\mathfrak{G}\) eine zweite Operation \(+\) einzuführen, welche den Gesetzen \(G\) gehorcht. Ich habe bewiesen\Fn{Vgl. S. 465, 541, 577 der zweiten, dritten, vierten Auflage von \Name{Dirichlets} Zahlentheorie.} daß je zwei algebraische Zahlen \(a\), \(b\) einen sogenannten größten gemeinsamen Teiler \(d\) besitzen, welcher dadurch charakterisiert ist\Sic{d161} daß es vier \Sp{ganze}\Fn{Daselbst, S. 437, 452, 524.} algebraische Zahlen \(a'\), \(b'\), \(x\), \(y\) gibt, welche den Bedingungen
\[a = da', \quad b = db', \quad ax + by = d \tag{10}\]
genügen; dieser Satz ist zwar nur für den damals allein wichtigen Fall bewiesen, wo \(a\) und \(b\) (also auch \(d\)) \Sp{ganze} Zahlen sind; da aber zwei beliebige algebraische Zahlen \(a\), \(b\) durch Multiplikation mit einem von Null verschiedenen Faktor \(m\) stets in ganze Zahlen \(ma\), \(mb\) verwandelt werden können\Fn{Daselbst, S. 439, 493, 525.}, so leuchtet die allgemeine Gültigkeit des Satzes sofort ein, wenn man den größten gemeinsamen Teiler der ganzen Zahlen \(ma\), \(mb\) mit \(md\) bezeichnet. Aus der Form der charakteristischen Gleichungen (10) ergibt sich ferner, daß \NFolio{Z97}{131}zu zwei gegebenen Zahlen \(a\), \(b\) immer unendlich viele solche Zahlen \(d\) gehören, deren Inbegriff das in der obigen Weise durch irgendeine von ihnen erzeugte System \(\mathfrak{d}\) ist, und dieses System \(\mathfrak{d}\) bleibt auch ungeändert, wenn \(a\), \(b\) durch irgendwelche Zahlen der ihnen entsprechenden Systeme \(\mathfrak{a}\), \(\mathfrak{b}\) ersetzt werden. Das Element \(\mathfrak{d}\) unserer Gruppe \(\mathfrak{G}\) ist daher durch die Elemente \(\mathfrak{a}\), \(\mathfrak{b}\) vollständig bestimmt, und folglich wird eine neue Operation \(+\) durch die Festsetzung \(\mathfrak{a} + \mathfrak{b} = \mathfrak{d}\) eindeutig erklärt; daß dieselbe den vier Gesetzen \(G\) genügt, wird der Leser ohne Mühe aus den Gleichungen (10) ableiten. Ich bemerke aber zum Schluß, daß in dieser Gruppe \(\mathfrak{G}\) eine Darstellung aller Elemente \(\mathfrak{a}\) als Produkte von Potenzen von festen Primelementen nicht vorhanden ist (vgl. D., \Go{de-V94-s174}{§ 174}).

Wir verlassen diese Beispiele und wenden uns zur Betrachtung irgendeiner Abelschen Gruppe \(\mathfrak{G}\), in welcher es eine Addition \(+\) mit den obigen Eigenschaften gibt. Indem wir nun eine Reihe von Benennungen einführen, die denen der Zahlentheorie nachgebildet sind, bemerken wir vor allen Dingen, daß dieselben sich stets auf diese eine Operation \(+\) beziehen; dies muß deshalb hervorgehoben werden, weil es, wie sich bald zeigen wird, in jeder solchen Gruppe \(\mathfrak{G}\) mindestens \Sp{zwei verschiedene} solche Operationen \(+\) gibt (vgl. das obige Beispiel der aus allen Potenzen \(\mathfrak{a}^r\) bestehenden Gruppe auf S. 128).

Wir nennen ein Element \(\mathfrak{a}\) der Gruppe \(\mathfrak{G}\) \Sp{ganz}, wenn \(\mathfrak{a} + \mathfrak{o} = \mathfrak{o}\) ist, im entgegengesetzten Falle \Sp{gebrochen}. Dann ergibt sich zunächst, daß alle Produkte und Summen von ganzen Elementen ebenfalls ganz sind; denn durch Addition der beiden Gleichungen \(\mathfrak{a} + \mathfrak{o} = \mathfrak{o}\), \(\mathfrak{b} + \mathfrak{o} = \mathfrak{o}\) erhält man \((\mathfrak{a} + \mathfrak{b}) + \mathfrak{o} = \mathfrak{o}\); multipliziert man ferner die erste mit \(\mathfrak{b}\), so folgt \(\mathfrak{a}\mathfrak{b} + \mathfrak{b} = \mathfrak{b}\), und wenn man auf beiden Seiten \(\mathfrak{o}\) addiert, so ergibt sich \(\mathfrak{a}\mathfrak{b} + \mathfrak{o} = \mathfrak{o}\), w. z. b. w.

Das (ganze oder gebrochene) Element \(\mathfrak{a}\) soll \Sp{teilbar} durch \(\mathfrak{b}\) heißen, wenn \(\mathfrak{a} + \mathfrak{b} = \mathfrak{b}\) ist; dies kommt offenbar darauf hinaus, daß \(\mathfrak{a}\mathfrak{b}^{-1}\) ein \Sp{ganzes} Element \(\mathfrak{g}\), also \(\mathfrak{a} = \mathfrak{b}\mathfrak{g}\) ist; wir nennen zugleich \(\mathfrak{a}\) ein \Sp{Vielfaches} von \(\mathfrak{b}\), und \(\mathfrak{b}\) einen Teiler von \(\mathfrak{a}\), und es leuchtet ein, daß die durch das Hauptelement \(\mathfrak{o}\) teilbaren Elemente, und nur diese ganz sind. Benutzt man (wie in der Modultheorie) für diese Teilbarkeit die doppelte Bezeichnung
\[\mathfrak{a} > \mathfrak{b}, \quad \mathfrak{b} < \mathfrak{a},\]
so findet man leicht, daß aus \(\mathfrak{a} > \mathfrak{b}\) und \(\mathfrak{b} > \mathfrak{c}\) auch \(\mathfrak{a} > \mathfrak{c}\), und daß aus \(\mathfrak{a} > \mathfrak{b}\) und \(\mathfrak{b} > \mathfrak{a}\) auch \(\mathfrak{a} = \mathfrak{b}\) folgt.

\NFolio{Z97}{132}Die Summe \(\mathfrak{a} + \mathfrak{b}\) von zwei beliebigen Elementen \(\mathfrak{a}\), \(\mathfrak{b}\) ist immer ein gemeinsamer Teiler derselben, und jeder gemeinsame Teiler \(\mathfrak{n}\) von \(\mathfrak{a}\), \(\mathfrak{b}\) ist ein Teiler von der Summe \(\mathfrak{a} + \mathfrak{b}\), weil aus \(\mathfrak{a} + \mathfrak{n} = \mathfrak{n}\) und \(\mathfrak{b} + \mathfrak{n} = \mathfrak{n}\) durch Addition auch \((\mathfrak{a} + \mathfrak{b}) + \mathfrak{n} = \mathfrak{n}\) folgt; der Analogie wegen kann man daher die Summe \(\mathfrak{a} + \mathfrak{b}\) auch den \Sp{größten} gemeinsamen Teiler von \(\mathfrak{a}\), \(\mathfrak{b}\) nennen.

Zwei Elemente \(\mathfrak{a}\), \(\mathfrak{b}\) sollen \Sp{fremd}\Fn{Dieses Wort wird hier in ganz anderem Sinne gebraucht wie bei den Kombinationen in \Go{de-Z97-s3}{§ 3}, nämlich analog dem Begriff der relativen Primzahlen in der Zahlentheorie.} heißen, wenn ihre Summe \(\mathfrak{a} + \mathfrak{b} = \mathfrak{o}\) ist; zwei solche Elemente \(\mathfrak{a}\), \(\mathfrak{b}\) sind offenbar stets \Sp{ganze} Elemente, und \(\mathfrak{o}\) ist ihr einziger \Sp{ganzer} gemeinsamer Teiler.

Ist \(\mathfrak{a}\) fremd zu \(\mathfrak{b}\) und zu \(\mathfrak{c}\), so ist \(\mathfrak{a}\) auch fremd zu \(\mathfrak{b}\mathfrak{c}\); multipliziert man nämlich die erste der beiden Gleichungen \(\mathfrak{a} + \mathfrak{b} = \mathfrak{o}\), \(\mathfrak{a} + \mathfrak{c} = \mathfrak{o}\), aus deren letzter auch \(\mathfrak{c} + \mathfrak{o} = \mathfrak{o}\), also \(\mathfrak{a}\mathfrak{c} + \mathfrak{a} = \mathfrak{a}\) folgt, mit \(\mathfrak{c}\), so erhält man \(\mathfrak{a}\mathfrak{c} + \mathfrak{b}\mathfrak{c} = \mathfrak{c}\), und wenn man auf beiden Seiten \(\mathfrak{a}\) addiert, so folgt \((\mathfrak{a} + \mathfrak{a}\mathfrak{c}) + \mathfrak{b}\mathfrak{c} = \mathfrak{a} + \mathfrak{c}\), also \(\mathfrak{a} + \mathfrak{b}\mathfrak{c} = \mathfrak{o}\), w. z. b. w.

Umgekehrt, wenn \(\mathfrak{a}\) fremd zu dem Produkt \(\mathfrak{b}\mathfrak{c}\) der beiden \Sp{ganzen} Elemente \(\mathfrak{b}\), \(\mathfrak{c}\) ist, so ist \(\mathfrak{a}\) auch fremd zu jedem der beiden Faktoren \(\mathfrak{b}\), \(\mathfrak{c}\); denn aus der letzten der drei Annahmen \(\mathfrak{a} + \mathfrak{b}\mathfrak{c} = \mathfrak{o}\), \(\mathfrak{b} + \mathfrak{o} = \mathfrak{o}\), \(\mathfrak{c} + \mathfrak{o} = \mathfrak{o}\) folgt \(\mathfrak{b} = \mathfrak{b}\mathfrak{c} + \mathfrak{b}\), also \(\mathfrak{a} + \mathfrak{b} = (\mathfrak{a} + \mathfrak{b}\mathfrak{c}) + \mathfrak{b} = \mathfrak{o} + \mathfrak{b} = \mathfrak{o}\), w. z. b. w.

Durch wiederholte Anwendung dieser beiden Sätze ergibt sich der allgemeinere: zwei Produkte \(\mathfrak{p}\), \(\mathfrak{q}\) sind gewiß fremd, wenn jeder Faktor von \(\mathfrak{p}\) fremd zu jedem Faktor von \(\mathfrak{q}\) ist, und umgekehrt folgt das letztere auch aus dem ersteren, wenn zugleich alle diese Faktoren ganz sind.

Sind \(\mathfrak{a}\), \(\mathfrak{b}\) beliebige Elemente, so sind die aus ihnen gebildeten Elemente
\[\mathfrak{a}' = \frac{\mathfrak{a}}{\mathfrak{a} + \mathfrak{b}}, \quad \mathfrak{b}' = \frac{\mathfrak{b}}{\mathfrak{a} + \mathfrak{b}}\]
immer fremd, d. h. es ist \(\mathfrak{a}' + \mathfrak{b}' = \mathfrak{o}\); man kann daher
\[\mathfrak{a} = (\mathfrak{a} + \mathfrak{b})\mathfrak{a}', \quad \mathfrak{b} = (\mathfrak{a} + \mathfrak{b})\mathfrak{b}'\]
setzen, und jeder Quotient \((\mathfrak{a} : \mathfrak{b})\), also auch jedes Element \(\mathfrak{a} = (\mathfrak{a} : \mathfrak{o})\), kann folglich in der Form \((\mathfrak{a}' : \mathfrak{b}')\), d. h. als Quotient von zwei fremden Elementen \(\mathfrak{a}'\), \(\mathfrak{b}'\) dargestellt werden; daß es nur eine einzige solche Darstellung gibt, ist leicht zu beweisen.

\NFolio{Z97}{133}Indem wir eine Reihe anderer, ebenso leicht zu beweisender Sätze über fremde Elemente übergehen, wenden wir uns zur Betrachtung der \Sp{gemeinsamen Vielfachen} \(\mathfrak{c}\) von zwei Elementen \(\mathfrak{a}\), \(\mathfrak{b}\), wobei wir die eben festgesetzte Bedeutung von \(\mathfrak{a}'\), \(\mathfrak{b}'\) beibehalten. Aus den Annahmen \(\mathfrak{c} + \mathfrak{a} = \mathfrak{a}\), \(\mathfrak{c} + \mathfrak{b} = \mathfrak{b}\) folgt durch Multiplikation mit \(\mathfrak{b}\), \(\mathfrak{a}\) bzw. \(\mathfrak{b}\mathfrak{c} + \mathfrak{a}\mathfrak{b} = \mathfrak{a}\mathfrak{b}\), \(\mathfrak{a}\mathfrak{c} + \mathfrak{a}\mathfrak{b} = \mathfrak{a}\mathfrak{b}\), und hieraus durch Addition \((\mathfrak{a} + \mathfrak{b})\mathfrak{c} + \mathfrak{a}\mathfrak{b} = \mathfrak{a}\mathfrak{b}\), oder wenn man durch \((\mathfrak{a} + \mathfrak{b})\) dividiert und
\[\mathfrak{m} = \frac{\mathfrak{a}\mathfrak{b}}{\mathfrak{a} + \mathfrak{b}} = \mathfrak{a}\mathfrak{b}' = \mathfrak{b}\mathfrak{a}' = (\mathfrak{a} + \mathfrak{b})\mathfrak{a}'\mathfrak{b}'\]
setzt, \(\mathfrak{c} + \mathfrak{m} = \mathfrak{m}\), d. h. \(\mathfrak{c}\) ist teilbar durch \(\mathfrak{m}\); da nun fremde Elemente \(\mathfrak{a}'\), \(\mathfrak{b}'\) stets ganz sind, so ist \(\mathfrak{m}\) ebenfalls teilbar durch \(\mathfrak{a}\) und \(\mathfrak{b}\), mithin sind die gemeinsamen Vielfachen \(\mathfrak{c}\) von \(\mathfrak{a}\), \(\mathfrak{b}\) identisch mit den sämtlichen Vielfachen dieses Elementes \(\mathfrak{m}\), welches daher nach Analogie mit der Zahlentheorie das \Sp{kleinste} gemeinsame Vielfache von \(\mathfrak{a}\), \(\mathfrak{b}\) heißen mag. Wir wollen nun die Bildung dieses Elementes \(\mathfrak{m}\) aus den Elementen \(\mathfrak{a}\), \(\mathfrak{b}\) als eine neue \Sp{Operation} \(-\) in unsere Gruppe einführen; dieselbe wird also definiert durch
\[\mathfrak{a} - \mathfrak{b} = \frac{\mathfrak{a}\mathfrak{b}}{\mathfrak{a} + \mathfrak{b}} \tag{11}\]
oder, was dasselbe sagt, durch
\[\mathfrak{a} - \mathfrak{b} = (\mathfrak{a}^{-1} + \mathfrak{b}^{-1})^{-1}, \tag{12}\]
und zugleich gilt der Satz
\[(\mathfrak{a} + \mathfrak{b})(\mathfrak{a} - \mathfrak{b}) = \mathfrak{a}\mathfrak{b}. \tag{13}\]

Vor allem bemerken wir, daß diese neue Operation --- für sich allein und in Verbindung mit der Gruppenoperation --- den vier folgenden Gesetzen
\[\mathfrak{a} - \mathfrak{a} = \mathfrak{a}, \tag{1'}\]
\[\mathfrak{a} - \mathfrak{b} = \mathfrak{b} - \mathfrak{a}, \tag{2'}\]
\[(\mathfrak{a} - \mathfrak{b}) - \mathfrak{c} = \mathfrak{a} - (\mathfrak{b} - \mathfrak{c}), \tag{3'}\]
\[(\mathfrak{a} - \mathfrak{b})\mathfrak{c} = \mathfrak{a}\mathfrak{c} - \mathfrak{b}\mathfrak{c} \tag{4'}\]
gehorcht, welche vollständig den Gesetzen \(G\) entsprechen, und deren Inbegriff wir mit \(G'\) bezeichnen wollen. Die Beweise von \((1')\) und \((2')\) liegen auf der Hand. Ferner ergibt sich aus der Definition
\[(\mathfrak{a} - \mathfrak{b}) - \mathfrak{c} = \frac{(\mathfrak{a} - \mathfrak{b})\mathfrak{c}}{(\mathfrak{a} - \mathfrak{b}) + \mathfrak{c}},\] \NFolio{Z97}{134}und wenn man den Bruch rechter Hand unter Beachtung von (13) durch \((\mathfrak{a} + \mathfrak{b})\) erweitert, so erhält man
\[(\mathfrak{a} - \mathfrak{b}) - \mathfrak{c} = \frac{\mathfrak{a}\mathfrak{b}\mathfrak{c}}{\mathfrak{b}\mathfrak{c} + \mathfrak{c}\mathfrak{a} + \mathfrak{a}\mathfrak{b}} = (\mathfrak{a}^{-1} + \mathfrak{b}^{-1} + \mathfrak{c}^{-1})^{-1},\]
woraus wegen der Symmetrie \((3')\) folgt. Ebenso ergibt sich die Gleichung \((4')\), weil jede ihrer beiden Seiten, wenn sie mit \((\mathfrak{a} + \mathfrak{b})\mathfrak{c} = (\mathfrak{a}\mathfrak{c} + \mathfrak{b}\mathfrak{c})\) multipliziert wird, dasselbe Produkt \(\mathfrak{a}\mathfrak{b}\mathfrak{c}^2\) gibt.

Es erscheint also hier die schon oben angekündigte merkwürdige Tatsache, daß, wenn es in einer \Name{Abel}schen Gruppe \(\mathfrak{G}\) eine Operation \(+\) gibt, welche den Gesetzen \(G\) gehorcht, daraus immer eine zweite Operation \(-\) abgeleitet werden kann, welche genau dieselben Gesetze befolgt. Es fragt sich daher: können diese beiden Operationen \(\pm\) vielleicht identisch sein? Nehmen wir an, zwei Elemente \(\mathfrak{a}\), \(\mathfrak{b}\) genügen der Bedingung \(\mathfrak{a} - \mathfrak{b} = \mathfrak{a} + \mathfrak{b}\), woraus durch Multiplikation mit \((\mathfrak{a} + \mathfrak{b})\) auch \(\mathfrak{a}\mathfrak{b} = (\mathfrak{a} + \mathfrak{b})^2 = \mathfrak{a}^2 + \mathfrak{a}\mathfrak{b} + \mathfrak{b}^2\) folgt, so erhält man durch Addition von \(\mathfrak{a}^2\) und von \(\mathfrak{b}^2\) die beiden Gleichungen \(\mathfrak{a}(\mathfrak{a} + \mathfrak{b}) = (\mathfrak{a} + \mathfrak{b})^2\) und \(\mathfrak{b}(\mathfrak{a} + \mathfrak{b}) = (\mathfrak{a} + \mathfrak{b})^2\), mithin \(\mathfrak{a} = \mathfrak{b} = \mathfrak{a} + \mathfrak{b}\); da also für je zwei \Sp{verschiedene} Elemente \(\mathfrak{a}\), \(\mathfrak{b}\) auch \((\mathfrak{a} - \mathfrak{b})\) verschieden von \((\mathfrak{a} + \mathfrak{b})\) wird, so sind die beiden Operationen \(\pm\) \Sp{nicht} identisch miteinander; aus (12) geht aber zugleich hervor, daß sie sich vollständig miteinander vertauschen, wenn jedes Element \(\mathfrak{a}\) der Gruppe \(\mathfrak{G}\) durch das reziproke Element \(\mathfrak{a}^{-1}\) ersetzt wird (vgl. das oben angeführte Beispiel der einfachen Potenzengruppe). Hierbei wollen wir auch bemerken, daß der Satz (12), auf eine beliebige Anzahl von Elementen ausgedehnt, in der doppelten Form\Fn{Vgl. D. \Go{de-V94-s178}{§ 178}, S. 555.}
\[(\mathfrak{a} - \mathfrak{b} - \mathfrak{c} - \cdots)^{-1} = \mathfrak{a}^{-1} + \mathfrak{b}^{-1} + \mathfrak{c}^{-1} + \cdots, \tag{14}\]
\[(\mathfrak{a} + \mathfrak{b} + \mathfrak{c} + \cdots)^{-1} = \mathfrak{a}^{-1} - \mathfrak{b}^{-1} - \mathfrak{c}^{-1} - \cdots \tag{15}\]
dargestellt werden kann, was durch vollständige Induktion leicht zu beweisen ist.

Es erscheint ferner die andere merkwürdige Tatsache, daß zwischen den beiden Operationen \(\pm\) auch die Beziehungen
\[\mathfrak{a} + (\mathfrak{a} - \mathfrak{b}) = \mathfrak{a}, \tag{16}\]
\[\mathfrak{a} - (\mathfrak{a} + \mathfrak{b}) = \mathfrak{a} \tag{17}\]
bestehen, welche schon daraus folgen, daß \(\mathfrak{a} - \mathfrak{b}\) durch \(\mathfrak{a}\), und \(\mathfrak{a}\) durch \(\mathfrak{a} + \mathfrak{b}\) teilbar ist; man kann sie aber auch dadurch beweisen, \NFolio{Z97}{135}daß man die linke Seite der ersten Gleichung mit \((\mathfrak{a} + \mathfrak{b})\), die der zweiten mit \((\mathfrak{a} - \mathfrak{b})\) multipliziert, wodurch zufolge (13) bzw. die Produkte \(\mathfrak{a}(\mathfrak{a} + \mathfrak{b})\), \(\mathfrak{a}(\mathfrak{a} - \mathfrak{b})\) entstehen. Offenbar stimmen nun die sechs Gesetze (2), (3), \((2')\), \((3')\), (16), (17), in welchen die eigentliche Gruppenoperation gar nicht auftritt, genau mit den sechs Gesetzen \(A\) des \Go{de-Z97-s3}{§ 3} überein, welche dann die Grundlage für die Betrachtungen des \Go{de-Z97-s4}{§ 4} gebildet haben; wir können daher sagen, daß unsere \Name{Abel}sche Gruppe \(\mathfrak{G}\), wenn man von der Multiplikation ihrer Elemente ganz absieht und nur die beiden Operationen \(\pm\) in das Auge faßt, auch eine \Sp{Dualgruppe} ist, und wir wollen zum Schluß noch zeigen, daß dieselbe den \Sp{Idealtypus} besitzt, d. h., daß in ihr das Doppelgesetz (5) des \Go{de-Z97-s3}{§ 3} gilt:
\[(\mathfrak{a} - \mathfrak{b}) + (\mathfrak{a} - \mathfrak{c}) = \mathfrak{a} - (\mathfrak{b} + \mathfrak{c}), \tag{18}\]
\[(\mathfrak{a} + \mathfrak{b}) - (\mathfrak{a} + \mathfrak{c}) = \mathfrak{a} + (\mathfrak{b} - \mathfrak{c}). \tag{19}\]
Dies ergibt sich aus der Definition der Operation \(-\) durch die folgenden Rechnungen:
\[\begin{aligned} (\mathfrak{a} - \mathfrak{b}) + (\mathfrak{a} - \mathfrak{c}) &= \frac{\mathfrak{a}\mathfrak{b}}{\mathfrak{a} + \mathfrak{b}} + \frac{\mathfrak{a}\mathfrak{c}}{\mathfrak{a} + \mathfrak{c}} = \frac{\mathfrak{a}(\mathfrak{b}\mathfrak{c} + \mathfrak{c}\mathfrak{a} + \mathfrak{a}\mathfrak{b})}{(\mathfrak{a} + \mathfrak{b})(\mathfrak{c} + \mathfrak{a})}, \\ \mathfrak{a} - (\mathfrak{b} + \mathfrak{c}) &= \frac{\mathfrak{a}(\mathfrak{b} + \mathfrak{c})}{\mathfrak{a} + \mathfrak{b} + \mathfrak{c}}, \\ (\mathfrak{a} + \mathfrak{b}) - (\mathfrak{a} + \mathfrak{c}) &= \frac{(\mathfrak{a} + \mathfrak{b})(\mathfrak{c} + \mathfrak{a})}{\mathfrak{a} + \mathfrak{b} + \mathfrak{c}}, \\ \mathfrak{a} + (\mathfrak{b} - \mathfrak{c}) &= \mathfrak{a} + \frac{\mathfrak{b}\mathfrak{c}}{\mathfrak{b} + \mathfrak{c}} = \frac{\mathfrak{b}\mathfrak{c} + \mathfrak{c}\mathfrak{a} + \mathfrak{a}\mathfrak{b}}{\mathfrak{b} + \mathfrak{c}}, \end{aligned}\]
und aus dem obigen Satze (5) folgt die Identität der beiden ersten und ebenso die der beiden letzten Ausdrücke, w. z. b. w.

\Head{\SecMark{Z97-s7}{§ 7. Lösung der Aufgabe}§ 7.}
\Head{Lösung der Aufgabe.}
Wir kehren jetzt zurück zu der in \Go{de-Z97-s1}{§§ 1} und 2 für rationale Zahlen behandelten Aufgabe, um dieselbe auf ein beliebig gegebenes System von \(n\) Elementen
\[\mathfrak{a}_1, \mathfrak{a}_2 \cdots \mathfrak{a}_n \tag{1}\]
der in den \Go{de-Z97-s5}{§§ 5} und 6 betrachteten \Name{Abel}schen Gruppe \(\mathfrak{G}\) zu übertragen. Es handelt sich darum, diejenigen Zerlegungen dieser Elemente \NFolio{Z97}{136}in Faktoren zu finden, welche sich aus der Bildung der größten gemeinsamen Teiler
\[\begin{array}{l} \mathfrak{a}_1 + \mathfrak{a}_2, \quad \mathfrak{a}_1 + \mathfrak{a}_3 \cdots, \\ \mathfrak{a}_1 + \mathfrak{a}_2 + \mathfrak{a}_3, \quad \mathfrak{a}_1 + \mathfrak{a}_2 + \mathfrak{a}_4 \cdots, \\ \mathfrak{a}_1 + \mathfrak{a}_2 + \mathfrak{a}_3 + \mathfrak{a}_4 \cdots, \\ \hdotsfor{1} \end{array}\]
von irgendwelchen Kombinationen aus diesen Elementen ableiten lassen; diese größten gemeinsamen Teiler sind, da ihre Bildung als stets ausführbar angenommen wird, ebenfalls als gegeben anzusehen.

Zu diesem Zwecke benutzen wir die in \Go{de-Z97-s5}{§ 5} beschriebene Bezeichnungsweise, indem wir zunächst die \(n\) \Sp{gegebenen} Elemente (1) der Reihe nach mit den Zeichen
\[(1,0), (2,0) \cdots (n, 0) \tag{2}\]
belegen. Während nun in \Go{de-Z97-s5}{§ 5} auch alle anderen Elemente von der Form \((\alpha, 0)\), wo \(\alpha\) jede beliebige Kombination aus den \(n\) Unterscheidungszeichen \(1, 2 \cdots n\) bedeutet, als \Sp{willkürlich} wählbar oder gegeben angesehen werden durften, so wollen wir jetzt diese Wahlfreiheit gänzlich aufheben, indem wir festsetzen, daß
\[(\alpha, 0) = (\varepsilon_1, 0) + (\varepsilon_2, 0) + \cdots \tag{3}\]
sein soll, wo \(\varepsilon_1\), \(\varepsilon_2 \cdots\) die sämtlichen Kombinationen \Sp{ersten} Grades bedeuten, deren Summe die Kombination \(\alpha\) ist; es wird also \((\alpha, 0)\) definiert als der größte gemeinsame Teiler aller derjenigen in der Reihe (2) enthaltenen Gruppenelemente \((\varepsilon, 0)\), welche den in \(\alpha\) enthaltenen Kombinationselementen \(\varepsilon\) entsprechen; falls \(\alpha\) selbst vom ersten Grade ist, so besteht die Summe (3) aus einem einzigen Gliede, welches das entsprechende Element in der Reihe (2) ist. Hiermit sind alle Elemente \((\alpha, 0)\) durch (2) vollständig \Sp{gegeben}, mit Ausnahme des Elementes \((0,0)\), das vorläufig noch \Sp{willkürlich} bleiben mag.

Aus diesen Elementen \((\alpha, 0)\), deren Anzahl \(= 2^n\) ist, bilden wir nun nach der Definition (9) in \Go{de-Z97-s5}{§ 5}, also durch Multiplikation und Division, alle Elemente von der Form \((\alpha, \beta)\); diese sind daher, \Sp{wenn} \(\alpha\) \Sp{von} 0 \Sp{verschieden ist}, ebenfalls durch die \(n\) Elemente (2) vollständig \Sp{gegeben}, während in allen Ausdrücken von der Form \((0, \beta)\) auch das Element \((0, 0)\) auftritt. Dann gelten die in \Go{de-Z97-s5}{§ 5} bewiesenen Sätze I bis V, und von diesen gibt der allgemeine \Sp{Produktsatz} III die \Sp{vollständige Lösung unserer Aufgabe}. Die Beschaffenheit \NFolio{Z97}{137}dieser Lösung wollen wir aber durch die folgenden Sätze deutlich machen, welche aus der Definition (3) fließen.

\Sp{Satz} I. \Sp{Sind die Kombinationen} \(\alpha\), \(\beta\) \Sp{von} 0 \Sp{verschieden und} \(\omega\) \Sp{beliebig, so ist}
\[(\alpha, \omega) + (\beta, \omega) = (\alpha + \beta, \omega). \tag{4}\]

\Sp{Beweis}. Zunächst leuchtet ein, daß dieser Satz für \(\omega = 0\) gilt. Denn wenn \(\varepsilon\) alle Elemente der Kombination \(\alpha\), ebenso \(\eta\) alle Elemente der Kombination \(\beta\) durchläuft, so ist \((\alpha, 0)\) zufolge (3) die Summe aller \((\varepsilon, 0)\), ebenso ist \((\beta, 0)\) die Summe aller \((\eta, 0)\), und \((\alpha + \beta, 0)\) ist die Summe aller \((\theta, 0)\), wo \(\theta\) alle Elemente der Kombination \((\alpha + \beta)\) durchläuft. Nun tritt zwar, wenn \(\alpha\) und \(\beta\) gemeinsame Elemente \(\varepsilon = \eta\) besitzen, das Glied \((\varepsilon, 0) = (\eta, 0)\) auf der linken Seite der zu beweisenden Gleichung (4) sowohl in der Summe \((\alpha, 0)\) wie in der Summe \((\beta, 0)\) auf, allein zufolge des Satzes \(\mathfrak{a} + \mathfrak{a} = \mathfrak{a}\) braucht ein solches Glied nur einmal gezählt zu werden, und da die Elemente von \(\alpha\) und die von \(\beta\) zugleich alle Elemente \(\theta\) der Summe \((\alpha + \beta)\) erschöpfen, so ergibt sich die Wahrheit des Satzes für diesen Fall \(\omega = 0\). Wir nehmen nun an, der Satz sei für alle Kombinationen \(\omega\) vom Grade \(r\) bewiesen, und wollen zeigen, daß er dann (falls \(r < n\) ist) auch für jede Kombination vom Grade \((r + 1)\) gilt. Jede solche Kombination läßt sich in die Form \(\omega + \varepsilon\) setzen, wo \(\varepsilon\) jetzt irgendeine Kombination ersten Grades bedeutet, welche in der Kombination \(\omega\) vom Grade \(r\) nicht enthalten ist. Setzen wir ferner zur Abkürzung
\[(\alpha, \omega) = \mathfrak{a}, \quad (\beta, \omega) = \mathfrak{b}, \quad (\varepsilon, \omega) = \mathfrak{c},\]
so folgt aus unserer Induktionshypothese
\[\begin{aligned} (\alpha + \varepsilon, \omega) &= \mathfrak{a} + \mathfrak{c}, & (\beta + \varepsilon, \omega) &= \mathfrak{b} + \mathfrak{c}, \\ (\alpha + \beta, \omega) &= \mathfrak{a} + \mathfrak{b}, & (\alpha + \beta + \varepsilon, \omega) &= \mathfrak{a} + \mathfrak{b} + \mathfrak{c}, \end{aligned}\]
und aus dem speziellen Produktsatz II in \Go{de-Z97-s5}{§ 5} ergibt sich
\[\begin{gathered} \mathfrak{a} = (\mathfrak{a} + \mathfrak{c})(\alpha, \omega + \varepsilon), \quad \mathfrak{b} = (\mathfrak{b} + \mathfrak{c})(\beta, \omega + \varepsilon), \\ \mathfrak{a} + \mathfrak{b} = (\mathfrak{a} + \mathfrak{b} + \mathfrak{c})(\alpha + \beta, \omega + \varepsilon). \end{gathered}\]
Hieraus folgt weiter
\[\begin{gathered} (\mathfrak{a} + \mathfrak{c})(\mathfrak{b} + \mathfrak{c})\{(\alpha, \omega + \varepsilon) + (\beta, \omega + \varepsilon)\} = \mathfrak{a}(\mathfrak{b} + \mathfrak{c}) + \mathfrak{b}(\mathfrak{a} + \mathfrak{c}) \\ = \mathfrak{b}\mathfrak{c} + \mathfrak{c}\mathfrak{a} + \mathfrak{a}\mathfrak{b}; \end{gathered}\]
multipliziert man diese Gleichung mit der vorhergehenden, und dividiert man die Produktgleichung durch die Gleichung (5) in \Go{de-Z97-s6}{§ 6}, nämlich durch
\[(\mathfrak{b} + \mathfrak{c})(\mathfrak{c} + \mathfrak{a})(\mathfrak{a} + \mathfrak{b}) = (\mathfrak{a} + \mathfrak{b} + \mathfrak{c})(\mathfrak{b}\mathfrak{c} + \mathfrak{c}\mathfrak{a} + \mathfrak{a}\mathfrak{b}),\] \NFolio{Z97}{138}so erhält man
\[(\alpha, \omega + \varepsilon) + (\beta, \omega + \varepsilon) = (\alpha + \beta, \omega + \varepsilon),\]
d. h. unser Satz gilt auch für jede Kombination \((\omega + \varepsilon)\) vom Grade \((r + 1)\), also allgemein, w. z. b. w.

\Sp{Satz} II. \Sp{Sind die Kombinationen} \(\alpha\), \(\beta\) \Sp{von} 0 \Sp{verschieden, so ist} \((\alpha, \beta)\) \Sp{ein ganzes Element der Gruppe} \(\mathfrak{G}\).

\Sp{Beweis}. Ist \(\beta\) von 0 verschieden, so sind die Elemente \((\beta, \beta)\) und \((\alpha + \beta, \beta)\) nach Satz I in \Go{de-Z97-s5}{§ 5} beide \(= \mathfrak{o}\), und da, wenn \(\alpha\) ebenfalls von 0 verschieden ist, nach dem eben bewiesenen Satze \((\alpha,\penalty300  \beta) + (\beta,\penalty300  \beta) = (\alpha + \beta,\penalty300  \beta)\) ist, so ergibt sich \((\alpha, \beta) + \mathfrak{o} = \mathfrak{o}\), w. z. b. w.

\Sp{Satz} III. \Sp{Genügen die vier Kombinationen} \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) \Sp{der Bedingung} \(\alpha + \beta = \gamma + \delta\), \Sp{und sind außerdem die Durchschnitte} \(\alpha - \delta\) \Sp{und} \(\beta - \gamma\) \Sp{beide von} 0 \Sp{verschieden, so sind} \((\alpha, \beta)\) \Sp{und} \((\gamma, \delta)\) \Sp{fremde Elemente, in Zeichen}
\[(\alpha, \beta) + (\gamma, \delta) = \mathfrak{o}. \tag{5}\]

\Sp{Beweis}. Wenn die Bedingung \(\alpha + \beta = \gamma + \delta\) erfüllt ist, so wird nach einem in \Go{de-Z97-s3}{§ 3} bewiesenen Satze (S. 111)
\[\begin{gathered} \beta = \varrho + \omega, \quad \delta = \sigma + \omega, \\ \alpha + \varrho = \gamma + \sigma = \alpha + \gamma, \end{gathered}\]
wo zur Abkürzung
\[\beta - \gamma = \varrho, \quad \alpha - \delta = \sigma, \quad \beta - \delta = \omega\]
gesetzt ist. Wir wenden jetzt den allgemeinen Produktsatz III des \Go{de-Z97-s5}{§ 5} auf die beiden Elemente \((\alpha, \omega)\), \((\gamma, \omega)\) an, indem wir die dort mit \(\gamma\) bezeichnete Kombination einmal durch \(\varrho\), das andere Mal durch \(\sigma\) ersetzen; in den so erhaltenen Gleichungen
\[\begin{aligned} (\alpha, \omega) &= \prod(\alpha + \varrho_1, \omega + \varrho_2), \\ (\gamma, \omega) &= \prod(\gamma + \sigma_1, \omega + \sigma_2) \end{aligned}\]
bezieht sich das erste Produktzeichen auf alle Zerlegungen \(\varrho = \varrho_1 + \varrho_2\) mit der Bedingung \(\varrho_1 - \varrho_2 = 0\), das zweite auf alle Zerlegungen \(\sigma = \sigma_1 + \sigma_2\) mit der Bedingung \(\sigma_1 - \sigma_2 = 0\). Da nun nach unserer Annahme die beiden Durchschnitte \(\varrho\), \(\sigma\) (also auch \(\alpha\), \(\beta\), \(\gamma\), \(\delta\)) von 0 verschieden sind, so besteht jedes dieser beiden Produkte aus mindestens zwei Faktoren, und zwar sind die Faktoren \((\alpha + \varrho, \omega)\) und \((\gamma + \sigma, \omega)\), welche den Zerlegungen \(\varrho_1 = \varrho\), \(\varrho_2 = 0\) und \(\sigma_1 = \sigma\), \(\sigma_2 = 0\) entsprechen, identisch mit \((\alpha + \gamma, \omega)\); bezeichnen wir daher die Produkte aller \Sp{übrigen} Faktoren bzw. mit \(\mathfrak{p}\) und \(\mathfrak{q}\), so wird
\[(\alpha, \omega) = (\alpha + \gamma, \omega)\mathfrak{p}, \quad (\gamma, \omega) = (\alpha + \gamma, \omega)\mathfrak{q};\] \NFolio{Z97}{139}da ferner, wie schon bemerkt, auch \(\alpha\), \(\gamma\) von 0 verschieden sind, so ist \((\alpha + \gamma, \omega)\) nach Satz I die Summe der beiden vorstehenden Elemente, mithin
\[\mathfrak{p} + \mathfrak{q} = \mathfrak{o},\]
d. h. die genannten Produkte \(\mathfrak{p}\), \(\mathfrak{q}\) sind \Sp{fremd} zueinander. Nun war \(\mathfrak{p}\) das Produkt aus allen denjenigen Faktoren \((\alpha + \varrho_1, \omega + \varrho_2)\), in welchen \(\varrho_2\) von 0 verschieden ist, und da letzteres auch von \(\alpha\), also auch von \(\alpha + \varrho_1\) und \(\omega + \varrho_2\) gilt, so ist (nach Satz II) jeder solche Faktor \((\alpha + \varrho_1, \omega + \varrho_2)\) ein \Sp{ganzes} Element der Gruppe, und dasselbe gilt offenbar von jedem Faktor \((\gamma + \sigma_1, \omega + \sigma_2)\) des Produktes \(\mathfrak{q}\), weil \(\gamma\) und \(\sigma_2\), also auch \(\gamma + \sigma_1\) und \(\omega + \sigma_2\), von 0 verschieden sind. Da aber das Produkt \(\mathfrak{p}\) der ganzen Faktoren \((\alpha + \varrho_1, \omega + \varrho_2)\), wie oben gezeigt ist, fremd zu dem Produkt \(\mathfrak{q}\) der ganzen Faktoren \((\gamma + \sigma_1, \omega + \sigma_2)\) ist, so folgt nach einem in \Go{de-Z97-s6}{§ 6} bewiesenen Satze (S. 132)\Sic{d163} daß auch jeder der Faktoren von \(\mathfrak{p}\) fremd zu jedem der Faktoren von \(\mathfrak{q}\) ist; unter den ersteren befindet sich aber der der Zerlegung \(\varrho_1 = 0\), \(\varrho_2 = \varrho\) entsprechende Faktor \((\alpha, \omega + \varrho) = (\alpha, \beta)\) und unter den letzteren befindet sich der der Zerlegung \(\sigma_1 = 0\)\Sic{d162} \(\sigma_2 = \sigma\) entsprechende Faktor \((\gamma, \omega + \sigma) = (\gamma, \delta)\); mithin ist \((\alpha, \beta)\) fremd zu \((\gamma, \delta)\), w. z. b. w.

\Sp{Satz} IV. \Sp{Sind die Kombinationen} \(\alpha\), \(\beta\) \Sp{von} 0 \Sp{verschieden und} \(\omega\) \Sp{beliebig, so ist}
\[(\omega, \alpha) + (\omega, \beta) = (\omega, \alpha + \beta). \tag{6}\]

\Sp{Beweis}. Nach dem allgemeinen Produktsatz III des \Go{de-Z97-s5}{§ 5} können wir
\[\begin{aligned} (\omega, \alpha) &= \prod(\omega + \beta_1, \alpha + \beta_2), \\ (\omega, \beta) &= \prod(\omega + \alpha_1, \beta + \alpha_2) \end{aligned}\]
setzen, wo sich das erste Produktzeichen auf alle Zerlegungen \(\beta = \beta_1 + \beta_2\) mit der Bedingung \(\beta_1 - \beta_2 = 0\), das zweite auf alle Zerlegungen \(\alpha = \alpha_1 + \alpha_2\) mit der Bedingung \(\alpha_1 - \alpha_2 = 0\) bezieht. Da \(\alpha\), \(\beta\) nach unserer Annahme von 0 verschieden sind, so besteht jedes dieser beiden Produkte aus mindestens zwei Faktoren, und zwar sind die den beiden Zerlegungen \(\beta_1 = 0\), \(\beta_2 = \beta\) und \(\alpha_1 = 0\), \(\alpha_2 = \alpha\) entsprechenden Faktoren identisch mit \((\omega, \alpha + \beta)\); bezeichnen wir daher die Produkte aller \Sp{übrigen} Faktoren bzw. mit \(\mathfrak{p}\) und \(\mathfrak{q}\), so wird
\[(\omega, \alpha) = (\omega, \alpha + \beta)\mathfrak{p}, \quad (\omega, \beta) = (\omega, \alpha + \beta)\mathfrak{q}.\] \NFolio{Z97}{140}Vergleichen wir nun irgendeinen Faktor \((\omega + \beta_1, \alpha + \beta_2)\) von \(\mathfrak{p}\) mit irgendeinem Faktor \((\omega + \alpha_1, \beta + \alpha_2)\) von \(\mathfrak{q}\), so genügen die vier in ihnen auftretenden Kombinationen zunächst der Bedingung
\[(\omega + \beta_1) + (\alpha + \beta_2) = (\omega + \alpha_1) + (\beta + \alpha_2),\]
weil jede dieser beiden Summen \(= \omega + \alpha + \beta\) ist; da ferner \(\beta_1\) ein von 0 verschiedener Teil von \(\beta\), und \(\alpha_1\) ein von 0 verschiedener Teil von \(\alpha\) ist, so sind auch die Durchschnitte
\[(\omega + \beta_1) - (\beta + \alpha_2), \quad (\omega + \alpha_1) - (\alpha + \beta_2)\]
beide von 0 verschieden. Aus diesen Eigenschaften der vier Kombinationen folgt aber (nach Satz III), daß jeder Faktor \((\omega + \beta_1, \alpha + \beta_2)\) von \(\mathfrak{p}\) fremd zu jedem Faktor \((\omega + \alpha_1, \beta + \alpha_2)\) von \(\mathfrak{q}\) ist; nach einem in \Go{de-Z97-s6}{§ 6} bewiesenen Satze (S. 132) ist daher auch \(\mathfrak{p}\) fremd zu \(\mathfrak{q}\), also
\[\mathfrak{p} + \mathfrak{q} = \mathfrak{o},\]
und hieraus folgt durch Addition der beiden letzten Darstellungen von \((\omega, \alpha)\) und \((\omega, \beta)\) die Gleichung (6), w. z. b. w.

\Sp{Satz} V. \Sp{Ist die Kombination} \(\alpha\) \Sp{von} 0 \Sp{verschieden}, \(\omega\) \Sp{beliebig, so ist} \((\omega, \alpha)\) \Sp{die Summe aller} \((\omega, \varepsilon)\), \Sp{wo} \(\varepsilon\) \Sp{alle in} \(\alpha\) \Sp{enthaltenen Kombinationen ersten Grades durchläuft}.

Dies ist offenbar eine unmittelbare Folge des vorhergehenden Satzes IV. Vergleicht man den speziellen Fall \(\omega = 0\) mit der obigen Definition (3) der Elemente \((\alpha, 0)\), so zeigt sich, daß die schon am Schluß von \Go{de-Z97-s5}{§ 5} hervorgehobene Analogie zwischen den Elementen \((\alpha, 0)\) und \((0, \alpha)\) auch nach unseren jetzigen Beschränkungen hinsichtlich der Wahl dieser Elemente bestehen bleibt.

\Sp{Satz} VI. \Sp{Ist die Kombination} \(\alpha\) \Sp{von} 0 \Sp{verschieden}, \(\omega\) \Sp{beliebig, so ist der Quotient}
\[\frac{(\omega, 0)}{(\omega, \alpha)} \tag{7}\]
\Sp{das kleinste gemeinsame Vielfache aller Elemente} \((\omega + \varepsilon, 0)\), \Sp{wo} \(\varepsilon\) \Sp{alle in} \(\alpha\) \Sp{enthaltenen Kombinationen ersten Grades} \(\varepsilon_1\), \(\varepsilon_2 \cdots\) \Sp{durchläuft}.

\Sp{Beweis}. Nach dem speziellen Produktsatz (10) des \Go{de-Z97-s5}{§ 5} ist \((\omega,\penalty300  0) = (\omega + \varepsilon,\penalty300  0)(\omega,\penalty300  \varepsilon)\), also
\[(\omega, 0)(\omega + \varepsilon, 0)^{-1} = (\omega, \varepsilon).\]
Bezeichnet man nun das im Satze genannte kleinste gemeinsame Vielfache
\[(\omega + \varepsilon_1, 0) - (\omega + \varepsilon_2, 0) - \cdots\] \NFolio{Z97}{141}zur Abkürzung mit \(\mathfrak{m}\), und wendet man den Satz (14) des \Go{de-Z97-s6}{§ 6} an, so folgt
\[\mathfrak{m}^{-1}=(\omega+\varepsilon_1, 0)^{-1}+(\omega+\varepsilon_2, 0)^{-1}+\cdots,\]
also
\[(\omega, 0)\mathfrak{m}^{-1}=(\omega, \varepsilon_1)+(\omega, \varepsilon_2)+\cdots,\]
und da nach dem vorhergehenden Satze V diese Summe \(=(\omega, \alpha)\) ist, so ergibt sich
\[(\omega, 0)\mathfrak{m}^{-1}=(\omega, \alpha),\quad \mathfrak{m}=\frac{(\omega, 0)}{(\omega, \alpha)},\]
w. z. b. w.

Hiermit sind wohl die wichtigsten Eigenschaften der Ausdrücke \((\alpha, \beta)\) erschöpft, welche zuerst in \Go{de-Z97-s5}{§ 5} durch die Gleichung (9) eingeführt, jetzt aber durch die Definition (3) sämtlich auf die \(n\) gegebenen Elemente (2) und, falls \(\alpha=0\) ist, auf \((0,0)\) zurückgeführt sind. Von diesen Ausdrücken \((\alpha, \beta)\), deren Anzahl \(=4^n\) ist, bieten diejenigen, in welchen \(\alpha-\beta\) von \(0\) verschieden ist, gar kein Interesse dar, weil sie nach Satz I in \Go{de-Z97-s5}{§ 5} alle \(=\mathfrak{o}\) sind; wir wollen daher nur noch die übrigen betrachten, in denen \(\alpha-\beta=0\), und deren Anzahl \(=3^n\) ist. Von diesen wollen wir vorläufig auch alle diejenigen \Sp{ausschließen}, in denen \(\alpha=0\) ist, also nur solche Elemente \((\alpha, \beta)\) beibehalten, die durch das System (2) ohne Zuziehung des Elementes \((0, 0)\) gegeben sind. Bezeichnen wir nun mit \(\nu\) immer die aus allen \(n\) Zeichen \(1\), \(2\cdots n\) bestehende Kombination, und nennen wir jedes Element \((\nu_1, \nu_2)\), welches der Bedingung \(\nu_1+\nu_2=\nu\) genügt, einen \Sp{Kern} [sc. des in (2) gegebenen Systems], so ergibt sich aus dem allgemeinen Produktsatz III des \Go{de-Z97-s5}{§ 5}, daß jedes andere Element \((\alpha, \beta)\) als ein \Sp{Produkt von lauter Kernen} darstellbar ist; wählt man nämlich dort für \(\gamma\) diejenige Kombination, welche aus allen in \((\alpha+\beta)\) fehlenden Kombinationselementen besteht, so leuchtet ein, daß alle Faktoren des Produktes
\[(\alpha, \beta)=\prod(\alpha+\gamma_1, \beta+\gamma_2)\tag{8}\]
Kerne sind, weil \((\alpha+\gamma_1)+(\beta+\gamma_2)=\alpha+\beta+\gamma=\nu\) ist. Die Anzahl aller Kerne [zu denen \((0, \nu)\) nicht gehört] ist \(=2^n-1\), und wenn \(a\), \(b\), \(c\) die Grade der Kombinationen \(\alpha\), \(\beta\), \(\gamma\) bedeuten, so ist \(a+b+c=n\), und \(2^c\) ist die Anzahl aller Kernfaktoren von \((\alpha, \beta)\). Von besonderer Wichtigkeit für diese Darstellungen, unter denen sich offenbar auch die in der Überschrift dieses Aufsatzes genannten Zerlegungen der \(n\) gegebenen Elemente (2) befinden, ist ferner unser \NFolio{Z97}{142}obiger Satz III, weil er lehrt, wann zwei Kerne \Sp{gewiß} zueinander \Sp{fremd} sind. Für den Fall \(n=4\) geben die Gleichungen (3), (5), (7) des \Go{de-Z97-s2}{§ 2} die Kernzerlegungen der Elemente \((\alpha, 0)\); die übrigen Elemente \((\alpha, \beta)\) und ihre Zerlegungen, wie z. B.
\[(1,2)=(134,2)(13,24)(14,23)(1,234),\]
sind damals absichtlich gar nicht erwähnt, um die Aufmerksamkeit nicht von der Hauptsache, der Herstellung der Zerlegungen (7), abzulenken. Schließlich ist zu bemerken, daß zufolge des obigen Satzes II alle Kerne mit Ausnahme von \((\nu, 0)\) gewiß \Sp{ganze} Elemente der Gruppe \(\mathfrak{G}\) sind, was für \((\nu, 0)\) dann, und nur dann gilt, wenn die gegebenen Elemente (2) sämtlich ganz sind.

Nun noch einige Worte über die Bedeutung der Elemente von der Form \((0, \alpha)\)! Sie läßt sich am einfachsten aussprechen, wenn man für das bisher willkürliche Element \((0, 0)\) das \Sp{Hauptelement} \(\mathfrak{o}\) der Gruppe \(\mathfrak{G}\) wählt. Aus dem Satze VI geht dann, wenn \(\omega=0\) gesetzt wird, das spezielle, der Definition (3) dualistisch entsprechende Resultat hervor, daß \((0, \alpha)^{-1}\) das kleinste gemeinsame Vielfache aller Elemente \((\varepsilon, 0)\) ist, wo \(\varepsilon\) alle in \(\alpha\) enthaltenen Kombinationen ersten Grades durchläuft. Wendet man aber auch auf diese Elemente \((0, \alpha)\) die Zerlegung (8) an, so ergibt sich
\[\mathfrak{o}=(0, 0)=\prod(\nu_1, \nu_2),\quad (0, \alpha)=\prod(\gamma_1, \alpha+\gamma_2);\]
in der ersten dieser beiden Formeln findet sich das \Sp{Produkt aller Kerne} multipliziert mit \((0, \nu)\), und folglich ist dieses Produkt das kleinste gemeinsame Vielfache aller \(n\) Elemente (2); auch die Faktoren des zweiten Produktes sind mit Ausnahme von \((0, \nu)\) lauter Kerne, und wenn man die erste Gleichung durch die zweite dividiert, so stellt sich auch das obengenannte kleinste gemeinsame Vielfache \((0, \alpha)^{-1}\) als Produkt von lauter Kernen dar, worauf wir aber hier nicht weiter eingehen wollen.

\Head{\SecMark{Z97-s8}{§ 8. Endliche Dualgruppen in G}§ 8.}
\Head{Endliche Dualgruppen in \(\mathfrak{G}\).}
Wir wollen zum Schluß noch eine Anwendung von den besprochenen Zerlegungen machen. In \Go{de-Z97-s6}{§ 6} ist gezeigt, daß die \Name{Abel}sche Gruppe \(\mathfrak{G}\), wenn es außer der Gruppenoperation (Multiplikation) in ihr noch eine Addition \(+\) gibt, welche den dort angegebenen Gesetzen \(G\) gehorcht, keine \Sp{endliche} Gruppe (außer \(\mathfrak{o}\)) als Teiler \NFolio{Z97}{143}enthalten kann, wobei natürlich als Operation der Teilgruppe dieselbe Multiplikation angesehen wurde. Dieselbe Gruppe \(\mathfrak{G}\) besitzt nun aber in bezug auf die beiden Operationen \(\pm\) auch den Charakter einer \Sp{Dualgruppe} vom \Sp{Idealtypus}, und sie kann, so aufgefaßt, sehr wohl \Sp{endliche Dualgruppen} als Teiler enthalten. Nehmen wir wie in \Go{de-Z97-s7}{§ 7} an, es sei ein System von \(n\) Elementen
\[(1,0), (2,0)\cdots(n, 0)\tag{1}\]
der Gruppe \(\mathfrak{G}\) gegeben, und bilden wir aus ihnen durch stets wiederholte Anwendung beider Operationen \(\pm\) immer neue Elemente, welche dem gegebenen System hinzugefügt werden, so wird, wie wir beweisen wollen, diese Bildung nach einer endlichen Anzahl von Schritten ihr Ende finden, insofern die Operationen \(\pm\) aus je zwei Elementen, welche in dem so entstandenen System \(\mathfrak{P}\) enthalten sind, nur noch solche Elemente erzeugen, welche schon in \(\mathfrak{P}\) enthalten sind. Zugleich wird sich ergeben, daß alle Elemente dieser endlichen Dualgruppe \(\mathfrak{P}\) sich durch die in \Go{de-Z97-s7}{§ 7} betrachteten \Sp{Kerne} des Systems (1) ausdrücken lassen. Am kürzesten gelangt man \Sp{synthetisch} zum Ziele, indem man umgekehrt von der gemeinsamen Form dieser Ausdrücke ausgeht, deren Auffindung mir erst nach längerem Nachdenken gelungen ist.

Ich erinnere zunächst an die in der Gleichung (8) des \Go{de-Z97-s7}{§ 7} enthaltene Darstellung jedes Elementes von der Form \((\alpha, 0)\), wo \(\alpha\), wie immer im folgenden, von \(0\) verschieden sein soll, als Produkt von lauter Kernen; stellt man die Kombination \(\beta\), welche aus allen in \(\alpha\) fehlenden Elementen besteht, auf alle verschiedenen Arten als Summe \(\beta_1+\beta_2\) von zwei fremden Kombinationen \(\beta_1\), \(\beta_2\) dar, so wird
\[(\alpha, 0)=\prod(\alpha+\beta_1, \beta_2),\tag{2}\]
und alle Faktoren \((\alpha+\beta_1, \beta_2)\) sind offenbar Kerne, weil \((\alpha+\beta_1)+\beta_2=\alpha+\beta=\nu\) ist, wo \(\nu\) wieder die aus allen \(n\) Elementen \(1\), \(2\cdots n\) bestehende Kombination bedeutet; der Zerlegung \(\beta_1=0\), \(\beta_2=\beta\) entspricht der Kern \((\alpha, \beta)\), und ebenso wird der Kern \((\nu, 0)\) durch die Zerlegung \(\beta_1=\beta\), \(\beta_2=0\) erzeugt.

Unter einem \Sp{vollständigen Produkt} \(\mathfrak{p}\) verstehe ich nun jedes Produkt aus lauter verschiedenen\Fn{Dies Wort ist hier und im folgenden immer nur im Sinne der äußerlichen Bezeichnung aufzufassen; es kann sehr wohl geschehen, daß in bestimmten Beispielen zwei äußerlich verschiedene Elemente einander gleich werden.} Kernen \(\mathfrak{k}\), welches folgende Eigenschaft besitzt: wenn unter den Faktoren \(\mathfrak{k}\) sich der Kern \((\alpha, \beta)\) befindet, \NFolio{Z97}{144}so enthält \(\mathfrak{p}\) auch alle anderen Kernfaktoren \((\alpha+\beta_1, \beta_2)\) des Elementes \((\alpha, 0)\) in (2). Unser Ziel besteht darin, zu beweisen, daß die obengenannte Dualgruppe \(\mathfrak{P}\) nichts anderes ist als der Inbegriff aller dieser vollständigen Produkte \(\mathfrak{p}\). Hierzu führen die folgenden Betrachtungen.

Zunächst überzeugt man sich leicht, daß das Produkt \((\alpha, 0)\) in (2) selbst die genannte Eigenschaft besitzt; denn wenn man aus seinen Faktoren \(\mathfrak{k}\) einen bestimmten Kern \((a+\beta_1, \beta_2)\)\Sic{d164} herausgreift und die Kombination \(\beta_2\) auf alle Arten als Summe \(\beta_3+\beta_4\) von zwei fremden Kombinationen \(\beta_3\), \(\beta_4\) darstellt, so erhält man
\[(\alpha+\beta_1, 0)=\prod(\alpha+\beta_1+\beta_3, \beta_4);\]
offenbar befinden sich aber alle Faktoren dieses Produktes auch unter den Faktoren \(\mathfrak{k}\) des Produktes (2), und folglich ist \((\alpha, 0)\) wirklich ein vollständiges Produkt.

Aber diese Elemente \((\alpha, 0)\) sind keineswegs die einzigen vollständigen Produkte; wählen wir z. B. \(n=4\) und betrachten das aus sechs verschiedenen Kernen \((\alpha, \beta)\) gebildete Produkt
\[\mathfrak{p}=(1234,0)(123,4)(124,3)(134,2)(12,34)(13,24),\]
so erhält man nach (2) für die Elemente \((\alpha, 0)\) die Zerlegungen
\[\begin{aligned}(1234,0)&=(1234,0),\\ (123,0)&=(1234,0)(123,4),\\ (124,0)&=(1234,0)(124,3),\\ (134,0)&=(1234,0)(134,2),\\ (12,0)&=(1234,0)(123,4)(124,3)(12,34),\\ (13,0)&=(1234,0)(123,4)(134,2)(13,24),\end{aligned}\]
und da alle rechts auftretenden Kerne auch Faktoren des Produktes \(\mathfrak{p}\) sind, so ist letzteres vollständig, während z. B. das Produkt
\[(1234,0)(134,2)(12,34)\]
unvollständig ist, weil unter seinen Faktoren die beiden in \((12,0)\) enthaltenen Kerne \((123,4)\), \((124,3)\) fehlen.

Die wichtigste Grundlage für unsere Untersuchung bildet aber der folgende

\Sp{Satz I}. \Sp{Sind} \(\mathfrak{p}\), \(\mathfrak{q}\) \Sp{vollständige Produkte, so gilt dasselbe auch von} \(\mathfrak{p}\pm\mathfrak{q}\), \Sp{und zwar ist} \(\mathfrak{p}+\mathfrak{q}\) \Sp{das Produkt aller derjenigen verschiedenen Kerne, welche beiden Produkten} \(\mathfrak{p}\), \(\mathfrak{q}\) \NFolio{Z97}{145}\Sp{gemeinsam sind, und} \(\mathfrak{p}-\mathfrak{q}\) \Sp{ist das Produkt aller verschiedenen Kernfaktoren von} \(\mathfrak{p}\mathfrak{q}\).

\Sp{Beweis}. Wir teilen die in den Produkten \(\mathfrak{p}\), \(\mathfrak{q}\) auftretenden Kerne in drei Arten ein, in solche \((\eta, \vartheta)\), welche beiden gemeinsam sind, ferner in solche \((\alpha, \beta)\), welche nur in \(\mathfrak{p}\), nicht in \(\mathfrak{q}\) auftreten, endlich in solche \((\gamma, \delta)\), welche nur in \(\mathfrak{q}\), nicht in \(\mathfrak{p}\) auftreten; setzen wir zur Abkürzung die drei entsprechenden Produkte
\[\prod(\eta, \vartheta)=\mathfrak{r},\quad \prod(\alpha, \beta)=\mathfrak{m},\quad \prod(\gamma, \delta)=\mathfrak{n},\]
so wird
\[\mathfrak{p}=\mathfrak{r}\mathfrak{m},\quad \mathfrak{q}=\mathfrak{r}\mathfrak{n}.\]
Wir vergleichen zunächst jeden Faktor \((\alpha, \beta)\) von \(\mathfrak{m}\) mit jedem Faktor \((\gamma, \delta)\) von \(\mathfrak{n}\) und setzen \(\beta-\gamma=\varrho\), \(\alpha-\delta=\sigma\). Macht man nun die Annahme, es sei \(\sigma=0\), so folgt aus dem in \Go{de-Z97-s3}{§ 3}, S. 111 bewiesenen Satze, daß \(\beta=\varrho+\delta\), \(\gamma=\alpha+\varrho\) ist; mithin ist \((\gamma, \delta)=(\alpha+\varrho, \delta)\) ein Kernfaktor von \((\alpha, 0)\), er muß daher, weil \((\alpha, \beta)\) ein Faktor des vollständigen Produktes \(\mathfrak{p}\) ist, ebenfalls Faktor von \(\mathfrak{p}\) sein; dies widerspricht aber der obigen Definition von \((\gamma, \delta)\), und folglich ist unsere obige Annahme \(\sigma=0\) unzulässig. Da aus denselben Gründen auch der Durchschnitt \(\varrho=\beta-\gamma\) von \(0\) verschieden und außerdem \(\alpha+\beta=\gamma+\delta=\nu\) ist, so folgt (nach Satz III in \Go{de-Z97-s7}{§ 7}), daß jeder Faktor \((\alpha, \beta)\) von \(\mathfrak{m}\) \Sp{fremd} zu jedem Faktor \((\gamma, \delta)\) von \(\mathfrak{n}\), mithin auch
\[\mathfrak{m}+\mathfrak{n}=\mathfrak{o},\quad \mathfrak{p}+\mathfrak{q}=\mathfrak{r}(\mathfrak{m}+\mathfrak{n})=\mathfrak{r}\]
ist. Betrachtet man nun irgendeinen Faktor \((\eta, \vartheta)\) von \(\mathfrak{r}\) und zerlegt \((\eta, 0)\) in seine Kernfaktoren nach (2), so muß jeder solche Faktor, weil \((\eta, \vartheta)\) den beiden vollständigen Produkten \(\mathfrak{p}\), \(\mathfrak{q}\) gemeinsam ist, ebenfalls gemeinsamer Faktor von \(\mathfrak{p}\), \(\mathfrak{q}\), also auch Faktor von \(\mathfrak{r}\) sein, und folglich ist \(\mathfrak{r}\) ein \Sp{vollständiges} Produkt, womit die Behauptungen des Satzes über \(\mathfrak{p}+\mathfrak{q}\) erwiesen sind. Der andere Teil des Satzes ergibt sich leicht aus
\[\mathfrak{p}-\mathfrak{q}=\frac{\mathfrak{p}\mathfrak{q}}{\mathfrak{p}+\mathfrak{q}}=\mathfrak{r}\mathfrak{m}\mathfrak{n}=\mathfrak{p}\mathfrak{n}=\mathfrak{q}\mathfrak{m};\]
denn jeder Faktor \((\lambda, \mu)\) dieses Produktes \(\mathfrak{r}\mathfrak{m}\mathfrak{n}\) ist entweder in \(\mathfrak{p}\) oder in \(\mathfrak{q}\) enthalten, mithin ist auch jeder Kernfaktor von \((\lambda, 0)\) ebenfalls Faktor von \(\mathfrak{p}\) oder \(\mathfrak{q}\), also gewiß Faktor von \(\mathfrak{p}-\mathfrak{q}\), und da auch alle Faktoren \((\lambda, \mu)\) verschieden sind, so ist auch \(\mathfrak{p}-\mathfrak{q}\) ein \Sp{vollständiges} Produkt, w. z. b. w.

\NFolio{Z97}{146}Durch wiederholte Anwendung dieses Satzes ergibt sich ohne weiteres, daß er auch für beliebig viele vollständige Produkte \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\cdots\) gilt; sowohl ihr größter gemeinsamer Teiler \(\mathfrak{p}_1+\mathfrak{p}_2+\mathfrak{p}_3+\cdots\) wie ihr kleinstes gemeinsames Vielfaches \(\mathfrak{p}_1-\mathfrak{p}_2-\mathfrak{p}_3-\cdots\) sind wieder vollständige Produkte; der erstere ist das Produkt aller derjenigen verschiedenen Kerne, welche allen Produkten \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\cdots\) gemeinsam sind, und das letztere ist das Produkt aller verschiedenen, in dem Produkt \(\mathfrak{p}_1\mathfrak{p}_2\mathfrak{p}_3\cdots\) auftretenden Kerne. Hieraus ergibt sich sofort der

\Sp{Satz II}. \Sp{Jedes vollständige Produkt} \(\mathfrak{p}\) \Sp{von Kernen} \((\alpha, \beta)\) \Sp{ist das kleinste gemeinsame Vielfache aller ihnen entsprechenden Elemente} \((\alpha, 0)\).

\Sp{Beweis}. Jedes Element \((\alpha, 0)\) ist, wie schon oben bemerkt, ein vollständiges Produkt (2), mithin ist ihr kleinstes gemeinsames Vielfaches \(\mathfrak{a}\) (nach der eben bewiesenen Regel) das Produkt aller in dem Produkt \(\prod(\alpha, 0)\) auftretenden verschiedenen Kerne \(\mathfrak{k}\); alle diese Kerne \(\mathfrak{k}\) müssen aber auch in \(\mathfrak{p}\) auftreten, weil \(\mathfrak{p}\) als vollständiges Produkt zugleich mit \((\alpha, \beta)\) auch alle Kernfaktoren \(\mathfrak{k}\) von \((\alpha, 0)\) zu Faktoren hat. Da umgekehrt jeder in \(\mathfrak{p}\) auftretende Kern \((\alpha, \beta)\) auch ein Faktor des Elementes \((\alpha, 0)\), also einer der Kerne \(\mathfrak{k}\) ist, und da alle diese Kerne \((\alpha, \beta)\) auch verschieden sind, so folgt \(\mathfrak{p}=\mathfrak{a}\), w. z. b. w.

Wir kehren nun zu der Dualgruppe \(\mathfrak{P}\) zurück, welche aus den gegebenen \(n\) Elementen (1) durch wiederholte Anwendung der beiden Operationen \(\pm\) entstehen soll. Durch die Operation \(+\) werden zunächst alle Elemente von der Form \((\alpha, 0)\) erzeugt, und diese sind, wie oben bemerkt, lauter vollständige Produkte; wendet man sodann auf beliebig viele Elemente \((\alpha, 0)\) des so erzeugten Systems die Operation \(-\) an, so erhält man (nach Satz I) immer wieder vollständige Produkte, und zwar entstehen auf diese Weise (nach Satz II) \Sp{alle} vollständigen Produkte; endlich leuchtet ein, daß hiermit die Bildung des Systems \(\mathfrak{P}\) schon vollendet ist, weil der Inbegriff aller vollständigen Produkte (nach Satz I) die charakteristischen Eigenschaften einer \Sp{Dualgruppe} besitzt\Fn{Vgl. D. \Go{de-V94-s169}{§ 169}, S. 499, Anmerkung. --- Die daselbst erwähnte, aus drei Moduln erzeugte Dualgruppe von 28 Moduln, welche den Idealtypus nicht besitzt, erfordert zu ihrer Bildung eine mehrmals abwechselnde Anwendung der beiden Operationen.}.

\NFolio{Z97}{147}Die Anzahl der in dieser Gruppe \(\mathfrak{P}\) enthaltenen Elemente scheint mit der Anzahl \(n\) der gegebenen Elemente (1) sehr rasch zu wachsen; sie ist \(=18\) im Falle \(n=3\), und (wenn ich nicht irre) \(=166\) im Falle \(n=4\); einen allgemeinen Ausdruck für diese Anzahl zu finden, habe ich noch nicht versucht. Dagegen leuchtet ein, daß die Elemente von \(\mathfrak{P}\), d. h. die vollständigen Produkte \(\mathfrak{p}\) sich nach der Anzahl der in ihnen auftretenden Kerne in \((2^n-1)\) Stufen verteilen, und daß jede folgende Stufe die \Sp{nächsten} Vielfachen von den Elementen der vorhergehenden Stufe enthält. Endlich will ich bemerken, daß diejenigen Elemente von \(\mathfrak{P}\), welche auf \Sp{symmetrische} Weise aus den Elementen (1) gebildet sind, in einfachen Beziehungen zu den \Sp{symmetrischen Funktionen} stehen, welche aus den Elementen (1) auf dieselbe Weise wie in der Algebra zusammengesetzt sind\Fn{Vgl. D. \Go{de-V94-s170}{§ 170}, S. 503, Anmerkung.}; doch kann ich auf die Darstellung dieser Beziehungen hier nicht mehr eingehen.

\selectlanguage{german}\frenchspacing
\UnitStart{M00}{1}{1900a. Dualgruppe aus drei Moduln}{1}
\Source{\emph{Mathematische Annalen} 53 (1900), pp.~371–403}
\NFolio{M00}{371}\ChapTitle{Ueber die von drei Moduln erzeugte Dualgruppe.}
\Center{Von R. \Name{Dedekind} in Braunschweig.}
In der vierten Auflage von Dirichlet's Vorlesungen über Zahlentheorie (die im Folgenden mit D. citirt werden soll) habe ich gelegentlich (in den Anmerkungen auf S. 499, 510, 556) die Dualgruppe erwähnt, die aus drei beliebigen Moduln durch fortgesetzte Bildung der gemeinsamen grössten Theiler und kleinsten Vielfachen erzeugt wird und im Allgemeinen aus 28 verschiedenen Moduln besteht. Da die Gesetze dieser Gruppe sich auf ganz andere Gebiete übertragen lassen und oft eine nützliche Hülfe gewähren, so sollen dieselben im Folgenden dargestellt werden; daran schliessen sich verschiedene Untersuchungen über allgemeinere Dualgruppen.\Fn{Vergl. \Go{de-Z97-s4}{§ 4} meines Aufsatzes Ueber Zerlegungen von Zahlen durch ihre grössten gemeinsamen Theiler in der Festschrift unserer Technischen Hochschule für die Naturforscher-Versammlung 1897.}

\Head{\SecMark{M00-s1}{§ 1. Allgemeine Eigenschaften der Dualgruppen}§ 1.}
\Head{Allgemeine Eigenschaften der Dualgruppen.}
Bezeichnet man (wie in D. \Go{de-V94-s169}{§ 169}) mit \(\mathfrak{a}+\mathfrak{b}\) den grössten gemeinsamen Theiler (oder die Summe), mit \(\mathfrak{a}-\mathfrak{b}\) das kleinste gemeinsame Vielfache (oder den Durchschnitt) der beiden \emph{Moduln} \(\mathfrak{a}\), \(\mathfrak{b}\), so gilt für jede einzelne dieser beiden Operationen \(\pm\) zunächst das commutative und associative Gesetz
\[\mathfrak{a}+\mathfrak{b}=\mathfrak{b}+\mathfrak{a}, \quad \mathfrak{a}-\mathfrak{b}=\mathfrak{b}-\mathfrak{a}, \tag{1}\]
\[(\mathfrak{a}+\mathfrak{b})+\mathfrak{c}=\mathfrak{a}+(\mathfrak{b}+\mathfrak{c}), \quad (\mathfrak{a}-\mathfrak{b})-\mathfrak{c}=\mathfrak{a}-(\mathfrak{b}-\mathfrak{c}) \tag{2}\]
mit den bekannten Folgerungen, die sich auf eine beliebige endliche Anzahl von Elementen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\cdots\) beziehen (D. § 2).

Die beiden Operationen \(\pm\) sind ferner durch die beiden Gesetze
\[\mathfrak{a}+(\mathfrak{a}-\mathfrak{b})=\mathfrak{a}, \quad \mathfrak{a}-(\mathfrak{a}+\mathfrak{b})=\mathfrak{a} \tag{3}\] \NFolio{M00}{372}mit einander verbunden, und hieraus folgt ohne Zuziehung von (1), (2) auch
\[\mathfrak{a}+\mathfrak{a}=\mathfrak{a}, \quad \mathfrak{a}-\mathfrak{a}=\mathfrak{a}; \tag{4}\]
bezeichnet man nämlich die erste und zweite Hälfte einer Doppelgleichung \((n)\) resp. mit \((n')\) und \((n'')\), so ergiebt sich \((4')\), wenn man \(\mathfrak{b}\) in \((3')\) durch \(\mathfrak{a}+\mathfrak{b}\) ersetzt, mit Rücksicht auf \((3'')\), und ebenso ergiebt sich \((4'')\), wenn man \(\mathfrak{b}\) in \((3'')\) durch \(\mathfrak{a}-\mathfrak{b}\) ersetzt und \((3')\) beachtet.

Wenn zwei Operationen \(\pm\) aus je zwei Elementen \(\mathfrak{a}\), \(\mathfrak{b}\) eines (endlichen oder unendlichen) Systems \(\mathfrak{G}\) zwei Elemente \(\mathfrak{a}\pm\mathfrak{b}\) desselben Systems \(\mathfrak{G}\) erzeugen und zugleich den Gesetzen (1), (2), (3) genügen, so soll \(\mathfrak{G}\) in Bezug auf dieses Operationspaar \(\pm\) eine \emph{Dualgruppe} heissen, wie auch sonst diese Elemente beschaffen sein mögen. Die Gesammtheit aller Moduln ist daher eine Dualgruppe bezüglich der beiden Operationen, welche in der Bildung des grössten gemeinsamen Theilers und des kleinsten gemeinsamen Vielfachen bestehen\Fn{Andere Beispiele von Dualgruppen findet man in der oben erwähnten Schrift (1897). Vergl. den Schluss (\Go{de-M00-s8}{§ 8}) der gegenwärtigen Abhandlung.}. Zunächst betrachten wir aber einige Eigenschaften, welche \emph{jeder} Dualgruppe \(\mathfrak{G}\) zukommen.

Zufolge (4) bildet jedes Element \(\mathfrak{a}\) einer Dualgruppe \(\mathfrak{G}\) für sich allein eine Dualgruppe.

Für zwei beliebige Elemente \(\mathfrak{a}\), \(\mathfrak{b}\) ergiebt sich aus (2) und (4), wenn man \(\mathfrak{b}\), \(\mathfrak{c}\) resp. durch \(\mathfrak{a}\), \(\mathfrak{b}\) ersetzt,
\[\mathfrak{a}+(\mathfrak{a}+\mathfrak{b})=\mathfrak{a}+\mathfrak{b}, \quad \mathfrak{a}-(\mathfrak{a}-\mathfrak{b})=\mathfrak{a}-\mathfrak{b}; \tag{5}\]
ersetzt man ferner \(\mathfrak{c}\) in \((2')\) durch \((\mathfrak{a}-\mathfrak{b})\), in \((2'')\) durch \((\mathfrak{a}+\mathfrak{b})\), so folgt mit Rücksicht auf (3) auch
\[(\mathfrak{a}+\mathfrak{b})+(\mathfrak{a}-\mathfrak{b})=\mathfrak{a}+\mathfrak{b}, \quad (\mathfrak{a}-\mathfrak{b})-(\mathfrak{a}+\mathfrak{b})=\mathfrak{a}-\mathfrak{b}; \tag{6}\]
mithin bilden die vier Elemente \(\mathfrak{a}\), \(\mathfrak{b}\), \((\mathfrak{a}+\mathfrak{b})\), \((\mathfrak{a}-\mathfrak{b})\) gewiss eine Dualgruppe, und es fragt sich nur, wie viele von ihnen \emph{verschieden} sind.

Nimmt man an, es sei \(\mathfrak{a}+\mathfrak{b}=\mathfrak{a}-\mathfrak{b}\), also auch \(\mathfrak{a}+(\mathfrak{a}+\mathfrak{b})=\mathfrak{a}+(\mathfrak{a}-\mathfrak{b})\), so folgt aus \((5')\) und \((3')\) auch \(\mathfrak{a}+\mathfrak{b}=\mathfrak{a}\), und da die Annahme symmetrisch in Bezug auf \(\mathfrak{a}\), \(\mathfrak{b}\) ist, so folgt ebenso \(\mathfrak{a}+\mathfrak{b}=\mathfrak{b}\), also \(\mathfrak{a}=\mathfrak{b}\); und umgekehrt, wenn \(\mathfrak{a}=\mathfrak{b}\) ist, so sind alle vier Elemente identisch mit einander.

Machen wir jetzt die (allgemeinere) Annahme, es sei \(\mathfrak{a}+\mathfrak{b}\) identisch mit einem der beiden Elemente \(\mathfrak{a}\), \(\mathfrak{b}\), also z. B. \(\mathfrak{a}+\mathfrak{b}=\mathfrak{a}\), so folgt aus \((3'')\) durch Vertauschung von \(\mathfrak{a}\) mit \(\mathfrak{b}\) auch \(\mathfrak{a}-\mathfrak{b}=\mathfrak{b}\), und umgekehrt, wenn Letzteres der Fall ist, so ergiebt sich aus \((3')\) auch \(\mathfrak{a}+\mathfrak{b}=\mathfrak{a}\). Da dieser Fall sehr häufig auftritt, so übertragen wir die in der Modultheorie übliche Ausdrucks- und Bezeichnungsweise (D. \Go{de-V94-s169}{§ 169}) auf alle Dualgruppen \(\mathfrak{G}\) \NFolio{M00}{373}und sagen\Fn{Für besondere Dualgruppen \(\mathfrak{G}\), deren Elemente schon eine bestimmte Bedeutung haben, kann diese Ausdrucksweise höchst unpassend erscheinen; man wird dann ganz andere, dem Gegenstande entsprechende Namen und Zeichen wählen, wodurch das Wesen der Gesetze offenbar nicht geändert wird.}: das Element \(\mathfrak{b}\) ist \emph{theilbar} durch das Element \(\mathfrak{a}\), zugleich heisst \(\mathfrak{b}\) ein \emph{Vielfaches} von \(\mathfrak{a}\), und \(\mathfrak{a}\) ein \emph{Theiler} von \(\mathfrak{b}\); diese Theilbarkeit wird durch \(\mathfrak{a}<\mathfrak{b}\) oder \(\mathfrak{b}>\mathfrak{a}\) bezeichnet, und es ist daher jede der vier Aussagen
\[\mathfrak{a}+\mathfrak{b}=\mathfrak{a}, \quad \mathfrak{a}-\mathfrak{b}=\mathfrak{b}, \quad \mathfrak{a}<\mathfrak{b}, \quad \mathfrak{b}>\mathfrak{a} \tag{7}\]
gleichbedeutend mit jeder der drei übrigen; zwei solche Elemente \(\mathfrak{a}\), \(\mathfrak{b}\) bilden für sich allein eine Dualgruppe. Es ist zweckmässig, hierbei den Fall \(\mathfrak{a}=\mathfrak{b}\) nicht auszuschliessen; wenn aber \(\mathfrak{a}\) und \(\mathfrak{b}\) verschieden sind, so soll \(\mathfrak{b}\) ein \emph{echtes} Vielfaches von \(\mathfrak{a}\) und zugleich \(\mathfrak{a}\) ein \emph{echter} Theiler von \(\mathfrak{b}\) heissen.

Ist endlich keines der beiden Elemente \(\mathfrak{a}\), \(\mathfrak{b}\) durch das andere theilbar, so besteht die durch sie erzeugte Dualgruppe aus vier verschiedenen Elementen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{a}+\mathfrak{b}\), \(\mathfrak{a}-\mathfrak{b}\).

Für die durch (7) charakterisirte Theilbarkeit von \(\mathfrak{b}\) durch \(\mathfrak{a}\) ergeben sich durch alleinige Anwendung der Grundgesetze (1), (2), (3) die folgenden Sätze, deren Beweise der Leser leicht finden wird.

I. Immer ist \(\mathfrak{a}<\mathfrak{a}\), \(\mathfrak{a}>\mathfrak{a}\).

II. Aus \(\mathfrak{a}<\mathfrak{b}\) und \(\mathfrak{a}>\mathfrak{b}\) folgt \(\mathfrak{a}=\mathfrak{b}\).

III. Aus \(\mathfrak{a}<\mathfrak{b}\) und \(\mathfrak{b}<\mathfrak{c}\), was kurz in \(\mathfrak{a}<\mathfrak{b}<\mathfrak{c}\) zusammengefasst wird, folgt \(\mathfrak{a}<\mathfrak{c}\).

IV. Immer ist \(\mathfrak{a}+\mathfrak{b}<\mathfrak{a}\) und \(\mathfrak{a}<\mathfrak{a}-\mathfrak{c}\), also auch \(\mathfrak{a}+\mathfrak{b}<\mathfrak{a}-\mathfrak{c}\).

V. Aus \(\mathfrak{a}<\mathfrak{b}\), \(\mathfrak{a}'<\mathfrak{b}'\) folgt \(\mathfrak{a}+\mathfrak{a}'<\mathfrak{b}+\mathfrak{b}'\) und \(\mathfrak{a}-\mathfrak{a}'<\mathfrak{b}-\mathfrak{b}'\).

VI. Aus \(\mathfrak{a}<\mathfrak{b}\), \(\mathfrak{a}'<\mathfrak{b}\) folgt \(\mathfrak{a}-\mathfrak{a}'<\mathfrak{b}\), d. h. jedes gemeinsame Vielfache \(\mathfrak{b}\) von \(\mathfrak{a}\), \(\mathfrak{a}'\) ist theilbar durch \(\mathfrak{a}-\mathfrak{a}'\), und aus \(\mathfrak{a}<\mathfrak{b}\), \(\mathfrak{a}<\mathfrak{b}'\) folgt \(\mathfrak{a}<\mathfrak{b}+\mathfrak{b}'\), d. h. jeder gemeinsame Theiler \(\mathfrak{a}\) von \(\mathfrak{b}\), \(\mathfrak{b}'\) ist Theiler von \(\mathfrak{b}+\mathfrak{b}'\). Wegen der Analogie mit der Zahlen- und Modultheorie heisst daher \(\mathfrak{a}-\mathfrak{a}'\) das \emph{kleinste} gemeinsame Vielfache von \(\mathfrak{a}\), \(\mathfrak{a}'\), und \(\mathfrak{b}+\mathfrak{b}'\) heisst der \emph{grösste} gemeinsame Theiler von \(\mathfrak{b}\), \(\mathfrak{b}'\). Diese Ausdrucksweise dehnen wir auch auf mehr als zwei Elemente aus, und durch wiederholte Anwendung des Vorhergehenden ergiebt sich der Satz: ist jedes der Elemente \(\mathfrak{a}'\), \(\mathfrak{a}''\), \(\mathfrak{a}'''\cdots\) ein Theiler von jedem der Elemente \(\mathfrak{b}'\), \(\mathfrak{b}''\), \(\mathfrak{b}'''\cdots\), so ist
\[\mathfrak{a}'-\mathfrak{a}''-\mathfrak{a}'''-\cdots<\mathfrak{b}'+\mathfrak{b}''+\mathfrak{b}'''+\cdots,\]
d. h. das kleinste gemeinsame Vielfache der Elemente \(\mathfrak{a}\) ist ein Theiler des grössten gemeinsamen Theilers der Elemente \(\mathfrak{b}\).

\NFolio{M00}{374}VII. Ist \(\mathfrak{d}\) ein Theiler von \(\mathfrak{m}\), also \(\mathfrak{d}<\mathfrak{m}\), und \(\mathfrak{p}\) ein beliebiges Element, so ist
\[(\mathfrak{p}+\mathfrak{m})-\mathfrak{d}<(\mathfrak{p}-\mathfrak{d})+\mathfrak{m};\]
denn jedes der beiden Elemente \(\mathfrak{p}+\mathfrak{m}\), \(\mathfrak{d}\) ist ein Theiler von jedem der beiden Elemente \(\mathfrak{p}-\mathfrak{d}\), \(\mathfrak{m}\).

\Head{\SecMark{M00-s2}{§ 2. Die von drei Moduln erzeugte Dualgruppe D}§ 2.}
\Head{Die von drei Moduln erzeugte Dualgruppe \(\mathfrak{D}\).}
Hier ist nun der Ort, um eine besondere Eigenschaft der \emph{Moduln} und der aus ihnen durch die Operationen \(\pm\) erzeugten Dualgruppen hervorzuheben, durch welche die letzteren sich vor anderen Dualgruppen von allgemeinerem Charakter auszeichnen. In der Modultheorie gilt nämlich an Stelle des letzten Satzes VII der bei weitem schärfere Satz (D. \Go{de-V94-s169}{§ 169}, S. 498):

VIII. Ist der Modul \(\mathfrak{d}\) ein Theiler des Moduls \(\mathfrak{m}\), also \(\mathfrak{d}<\mathfrak{m}\), und \(\mathfrak{p}\) ein beliebiger Modul, so ist
\[(\mathfrak{p}+\mathfrak{m})-\mathfrak{d}=(\mathfrak{p}-\mathfrak{d})+\mathfrak{m}.\]

Aber dieses \emph{Modulgesetz} ist, wie ich in \Go{de-Z97-s4}{§ 4} meines in der Einleitung citirten Aufsatzes bewiesen habe\Fn{Vergl. den Beweis des Satzes IX in \Go{de-M00-s6}{§ 6} des gegenwärtigen Aufsatzes.}, schlechterdings nicht ableitbar aus den Grundgesetzen (1), (2), (3) und bildet daher eine für die Modultheorie wesentliche \emph{Ergänzung} derselben. Wir formen dieses Gesetz zunächst in folgender Weise um. Sind \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) \emph{drei beliebige Moduln}, und ersetzt man \(\mathfrak{p}\), \(\mathfrak{d}\), \(\mathfrak{m}\) resp. durch \(\mathfrak{a}\), \(\mathfrak{b}+\mathfrak{c}\), \(\mathfrak{b}-\mathfrak{c}\), so ist die Bedingung \(\mathfrak{d}<\mathfrak{m}\) erfüllt, und es ergiebt sich
\[(\mathfrak{a}+(\mathfrak{b}-\mathfrak{c}))-(\mathfrak{b}+\mathfrak{c})=(\mathfrak{a}-(\mathfrak{b}+\mathfrak{c}))+(\mathfrak{b}-\mathfrak{c}), \tag{8}\]
und umgekehrt folgt hieraus wieder das Modulgesetz VIII, wenn man \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) resp. durch \(\mathfrak{p}\), \(\mathfrak{d}\), \(\mathfrak{m}\) ersetzt und die Annahme \(\mathfrak{d}<\mathfrak{m}\) hinzufügt.

Hierauf wenden wir uns zu dem in der Ueberschrift bezeichneten Gegenstande, nämlich zur Beschreibung der aus drei beliebigen \emph{Moduln} \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) durch die Operationen \(\pm\) erzeugten Dualgruppe \(\mathfrak{D}\). Dieselbe ist endlich und besteht aus 28 Moduln, die im Allgemeinen von einander verschieden sind. Vier von diesen Moduln sind symmetrisch aus \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) gebildet und sollen gemeinsam mit \(\mathfrak{d}\) bezeichnet, aber durch Accente und Indices von einander unterschieden werden, deren Bedeutung später einleuchten wird:
\[\mathfrak{d}''''=\mathfrak{a}+\mathfrak{b}+\mathfrak{c}, \quad \mathfrak{d}_4=\mathfrak{a}-\mathfrak{b}-\mathfrak{c}, \tag{9}\]
\[\mathfrak{d}'=(\mathfrak{b}+\mathfrak{c})-(\mathfrak{c}+\mathfrak{a})-(\mathfrak{a}+\mathfrak{b}), \quad \mathfrak{d}_1=(\mathfrak{b}-\mathfrak{c})+(\mathfrak{c}-\mathfrak{a})+(\mathfrak{a}-\mathfrak{b}). \tag{10}\]
Die übrigen 24 Moduln haben die Eigenschaft, durch alle Vertauschungen \NFolio{M00}{375}von \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) nur drei verschiedene Formen anzunehmen, und diejenigen acht Moduln, welche (wie z. B. \(\mathfrak{a}\) selbst) durch Vertauschung von \(\mathfrak{b}\) mit \(\mathfrak{c}\) nicht geändert werden, sollen gemeinsam mit \(\mathfrak{a}\) und zugehörigen Accenten und Indices bezeichnet werden, woraus die Bedeutung der mit \(\mathfrak{b}\) und \(\mathfrak{c}\) bezeichneten 16 Moduln von selbst erhellt. Da die drei Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) durch sich selbst erklärt sind, so bleiben nur die folgenden 21 Definitionen:
\[\left\{\begin{aligned} \mathfrak{a}'''&=\mathfrak{b}+\mathfrak{c}, & \mathfrak{a}_3&=\mathfrak{b}-\mathfrak{c}\\ \mathfrak{b}'''&=\mathfrak{c}+\mathfrak{a}, & \mathfrak{b}_3&=\mathfrak{c}-\mathfrak{a}\\ \mathfrak{c}'''&=\mathfrak{a}+\mathfrak{b}, & \mathfrak{c}_3&=\mathfrak{a}-\mathfrak{b} \end{aligned}\right\}, \tag{11}\]
\[\left\{\begin{aligned} \mathfrak{a}''&=(\mathfrak{c}+\mathfrak{a})-(\mathfrak{a}+\mathfrak{b}), & \mathfrak{a}_2&=(\mathfrak{c}-\mathfrak{a})+(\mathfrak{a}-\mathfrak{b})\\ \mathfrak{b}''&=(\mathfrak{a}+\mathfrak{b})-(\mathfrak{b}+\mathfrak{c}), & \mathfrak{b}_2&=(\mathfrak{a}-\mathfrak{b})+(\mathfrak{b}-\mathfrak{c})\\ \mathfrak{c}''&=(\mathfrak{b}+\mathfrak{c})-(\mathfrak{c}+\mathfrak{a}), & \mathfrak{c}_2&=(\mathfrak{b}-\mathfrak{c})+(\mathfrak{c}-\mathfrak{a}) \end{aligned}\right\}, \tag{12}\]
\[\left\{\begin{aligned} \mathfrak{a}'&=\mathfrak{a}+(\mathfrak{b}-\mathfrak{c}), & \mathfrak{a}_1&=\mathfrak{a}-(\mathfrak{b}+\mathfrak{c})\\ \mathfrak{b}'&=\mathfrak{b}+(\mathfrak{c}-\mathfrak{a}), & \mathfrak{b}_1&=\mathfrak{b}-(\mathfrak{c}+\mathfrak{a})\\ \mathfrak{c}'&=\mathfrak{c}+(\mathfrak{a}-\mathfrak{b}), & \mathfrak{c}_1&=\mathfrak{c}-(\mathfrak{a}+\mathfrak{b}) \end{aligned}\right\}, \tag{13}\]
\[\left\{\begin{aligned} \mathfrak{a}_0&=(\mathfrak{a}+(\mathfrak{b}-\mathfrak{c}))-(\mathfrak{b}+\mathfrak{c})=(\mathfrak{a}-(\mathfrak{b}+\mathfrak{c}))+(\mathfrak{b}-\mathfrak{c})\\ \mathfrak{b}_0&=(\mathfrak{b}+(\mathfrak{c}-\mathfrak{a}))-(\mathfrak{c}+\mathfrak{a})=(\mathfrak{b}-(\mathfrak{c}+\mathfrak{a}))+(\mathfrak{c}-\mathfrak{a})\\ \mathfrak{c}_0&=(\mathfrak{c}+(\mathfrak{a}-\mathfrak{b}))-(\mathfrak{a}+\mathfrak{b})=(\mathfrak{c}-(\mathfrak{a}+\mathfrak{b}))+(\mathfrak{a}-\mathfrak{b}) \end{aligned}\right\}. \tag{14}\]

Hier sind überall, wie schon in (9) und (10), die beiden Formen neben einander gestellt, welche durch Vertauschung der beiden Operationen \(\pm\) aus einander hervorgehen, und hiermit ist immer eine Vertauschung eines oberen Accentes mit dem entsprechenden unteren Index verbunden; die Doppeldefinitionen (14) beruhen auf dem oben hervorgehobenen Modulgesetz (8).

Wir haben nun zu zeigen, dass der Complex \(\mathfrak{D}\) dieser 28 Moduln wirklich eine Dualgruppe ist, dass also, wenn \(\mathfrak{m}\), \(\mathfrak{n}\) irgend zwei dieser Moduln bedeuten, auch die beiden Moduln \(\mathfrak{m}\pm\mathfrak{n}\) in \(\mathfrak{D}\) enthalten sind. Zufolge (4) brauchen wir nur solche Paare zu betrachten, die aus zwei verschiedenen\Fn{Weiter unten wird durch ein Beispiel bewiesen, dass die 28 Moduln wirklich alle von einander verschieden sein \emph{können}, und der Kürze halber nennen wir sie auch hier \emph{verschieden}, obgleich sie z. B. in dem Falle \(\mathfrak{a}=\mathfrak{b}=\mathfrak{c}\) alle \(=\mathfrak{a}\) sind.} Moduln \(\mathfrak{m}\), \(\mathfrak{n}\) bestehen, und deren Anzahl \(=14\cdot 27=378\) ist. Es ist zweckmässig, zunächst diejenigen 261 Paare auszusondern, in welchen der eine Modul, z. B. \(\mathfrak{m}\) durch den anderen \(\mathfrak{n}\) theilbar ist, so dass \(\mathfrak{m}+\mathfrak{n}=\mathfrak{n}\), \(\mathfrak{m}-\mathfrak{n}=\mathfrak{m}\) wird, was wir wieder durch \(\mathfrak{m}>\mathfrak{n}\) oder \(\mathfrak{n}<\mathfrak{m}\) bezeichnen. Des Raumes wegen begnügen wir uns, von diesen 261 Theilbarkeiten nur die 48 \emph{ursprünglichen}, d. h. diejenigen aufzuschreiben, \NFolio{M00}{376}aus welchen die übrigen 213 nach dem obigen Satze III in \Go{de-M00-s1}{§ 1} sich ableiten lassen:
\[\mathfrak{d}''''<\mathfrak{a}''', \mathfrak{b}''', \mathfrak{c}'''; \quad \mathfrak{d}_4>\mathfrak{a}_3, \mathfrak{b}_3, \mathfrak{c}_3, \tag{15}\]
\[\left\{\begin{aligned} \mathfrak{a}'''&<\mathfrak{b}'', \mathfrak{c}''; & \mathfrak{a}_3&>\mathfrak{b}_2, \mathfrak{c}_2\\ \mathfrak{b}'''&<\mathfrak{c}'', \mathfrak{a}''; & \mathfrak{b}_3&>\mathfrak{c}_2, \mathfrak{a}_2\\ \mathfrak{c}'''&<\mathfrak{a}'', \mathfrak{b}''; & \mathfrak{c}_3&>\mathfrak{a}_2, \mathfrak{b}_2 \end{aligned}\right\}, \tag{16}\]
\[\left\{\begin{aligned} \mathfrak{a}''&<\mathfrak{d}', \mathfrak{a}'; & \mathfrak{a}_2&>\mathfrak{d}_1, \mathfrak{a}_1\\ \mathfrak{b}''&<\mathfrak{d}', \mathfrak{b}'; & \mathfrak{b}_2&>\mathfrak{d}_1, \mathfrak{b}_1\\ \mathfrak{c}''&<\mathfrak{d}', \mathfrak{c}'; & \mathfrak{c}_2&>\mathfrak{d}_1, \mathfrak{c}_1 \end{aligned}\right\}, \tag{17}\]
\[\left\{\begin{aligned} \mathfrak{d}'&<\mathfrak{a}_0, \mathfrak{b}_0, \mathfrak{c}_0; & \mathfrak{d}_1&>\mathfrak{a}_0, \mathfrak{b}_0, \mathfrak{c}_0\\ \mathfrak{a}'&<\mathfrak{a}, \mathfrak{a}_0; & \mathfrak{a}_1&>\mathfrak{a}, \mathfrak{a}_0\\ \mathfrak{b}'&<\mathfrak{b}, \mathfrak{b}_0; & \mathfrak{b}_1&>\mathfrak{b}, \mathfrak{b}_0\\ \mathfrak{c}'&<\mathfrak{c}, \mathfrak{c}_0; & \mathfrak{c}_1&>\mathfrak{c}, \mathfrak{c}_0 \end{aligned}\right\}. \tag{18}\]

Die Theilbarkeiten (15) folgen unmittelbar aus der Vergleichung von (9) mit (11), ebenso ergiebt sich (16) aus (11) und (12). Von den Theilbarkeiten (17) folgen die auf \(\mathfrak{d}'\) und \(\mathfrak{d}_1\) bezüglichen aus dem Vergleich von (10) mit (12), die übrigen aus (12) und (13) nach dem Satze VI in \Go{de-M00-s1}{§ 1}. Von den Theilbarkeiten (18) fliessen die auf \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) bezüglichen unmittelbar aus (13); da ferner \(\mathfrak{a}_0=\mathfrak{a}'-(\mathfrak{b}+\mathfrak{c})=\mathfrak{a}_1+(\mathfrak{b}-\mathfrak{c})\) ist, so folgt z. B. \(\mathfrak{a}'<\mathfrak{a}_0<\mathfrak{a}_1\); da endlich \(\mathfrak{d}'=\mathfrak{a}''-(\mathfrak{b}+\mathfrak{c})\) und \(\mathfrak{d}_1=\mathfrak{a}_2+(\mathfrak{b}-\mathfrak{c})\), zufolge (17) aber auch \(\mathfrak{a}''<\mathfrak{a}'\) und \(\mathfrak{a}_2>\mathfrak{a}_1\) ist, so ergiebt sich \(\mathfrak{d}'<\mathfrak{a}_0<\mathfrak{d}_1\), womit (18) vollständig bewiesen ist.

Fügt man zu diesen ursprünglichen Theilbarkeiten noch diejenigen hinzu, welche aus ihnen nach Satz III in \Go{de-M00-s1}{§ 1} ableitbar sind, und bezeichnet man mit \(\varphi(\mathfrak{m})\) die Anzahl aller so erhaltenen Theiler \(\mathfrak{n}\) von \(\mathfrak{m}\), welche von \(\mathfrak{m}\) und von einander verschieden sind, so ergiebt sich successive
\[\begin{aligned} \varphi(\mathfrak{d}'''')&=0, & \varphi(\mathfrak{a}''')&=1, & \varphi(\mathfrak{a}'')&=3, & \varphi(\mathfrak{d}')&=7,\\ \varphi(\mathfrak{a}')&=4, & \varphi(\mathfrak{a})&=5, & \varphi(\mathfrak{a}_0)&=9, & \varphi(\mathfrak{d}_1)&=14,\\ \varphi(\mathfrak{a}_1)&=11, & \varphi(\mathfrak{a}_2)&=17, & \varphi(\mathfrak{a}_3)&=21, & \varphi(\mathfrak{d}_4)&=27; \end{aligned}\]
rechnet man noch die entsprechenden Anzahlen für die mit \(\mathfrak{b}\), \(\mathfrak{c}\) bezeichneten Moduln hinzu, so wird die Summe aller \(\varphi(\mathfrak{m})=261\), und dies ist also die Anzahl aller auf diesem Wege gewonnenen Theilbarkeiten \(\mathfrak{m}>\mathfrak{n}\). Dass hiermit auch \emph{alle} Theilbarkeiten innerhalb der allgemeinen Gruppe \(\mathfrak{D}\) erschöpft sind, ergiebt sich zugleich aus dem Folgenden.

Wir wenden uns jetzt zu den übrigen Paaren \(\mathfrak{m}\), \(\mathfrak{n}\), um die entsprechenden Moduln \(\mathfrak{m}\pm\mathfrak{n}\) anzugeben; des Raumes und des leichteren Ueberblicks wegen begnügen wir uns, nur 29 solche Paare zu betrachten, \NFolio{M00}{377}aus denen die übrigen durch Vertauschungen von \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) hervorgehen; unter diesen 29 dualistischen Formelpaaren sind 19 Repräsentanten von je 3, und 10 Repräsentanten von je 6 Formelpaaren, woraus sich ihre Gesammtanzahl \(=3\cdot 19+6\cdot 10=117\) ergiebt.
\[\left\{\begin{aligned} \mathfrak{a}+\mathfrak{a}'''&=\mathfrak{d}'''', & \mathfrak{a}-\mathfrak{a}_3&=\mathfrak{d}_4\\ \mathfrak{a}'+\mathfrak{a}'''&=\mathfrak{d}'''', & \mathfrak{a}_1-\mathfrak{a}_3&=\mathfrak{d}_4\\ \mathfrak{a}''+\mathfrak{a}'''&=\mathfrak{d}'''', & \mathfrak{a}_2-\mathfrak{a}_3&=\mathfrak{d}_4\\ \mathfrak{b}'''+\mathfrak{a}'''&=\mathfrak{d}'''', & \mathfrak{b}_3-\mathfrak{a}_3&=\mathfrak{d}_4 \end{aligned}\right\}, \tag{19}\]
\[\left\{\begin{aligned} \mathfrak{b}+\mathfrak{c}&=\mathfrak{a}''', & \mathfrak{b}-\mathfrak{c}&=\mathfrak{a}_3\\ \mathfrak{b}+\mathfrak{c}'&=\mathfrak{a}''', & \mathfrak{b}-\mathfrak{c}_1&=\mathfrak{a}_3\\ \mathfrak{b}'+\mathfrak{c}'&=\mathfrak{a}''', & \mathfrak{b}_1-\mathfrak{c}_1&=\mathfrak{a}_3\\ \mathfrak{b}+\mathfrak{c}''&=\mathfrak{a}''', & \mathfrak{b}-\mathfrak{c}_2&=\mathfrak{a}_3\\ \mathfrak{b}'+\mathfrak{c}''&=\mathfrak{a}''', & \mathfrak{b}_1-\mathfrak{c}_2&=\mathfrak{a}_3\\ \mathfrak{b}''+\mathfrak{c}''&=\mathfrak{a}''', & \mathfrak{b}_2-\mathfrak{c}_2&=\mathfrak{a}_3 \end{aligned}\right\}, \tag{20}\]
\[\left\{\begin{aligned} \mathfrak{a}+\mathfrak{b}_1&=\mathfrak{a}'', & \mathfrak{a}-\mathfrak{b}'&=\mathfrak{a}_2\\ \mathfrak{a}+\mathfrak{b}_0&=\mathfrak{a}'', & \mathfrak{a}-\mathfrak{b}_0&=\mathfrak{a}_2\\ \mathfrak{a}'+\mathfrak{b}_1&=\mathfrak{a}'', & \mathfrak{a}_1-\mathfrak{b}'&=\mathfrak{a}_2\\ \mathfrak{a}'+\mathfrak{b}_0&=\mathfrak{a}'', & \mathfrak{a}_1-\mathfrak{b}_0&=\mathfrak{a}_2\\ \mathfrak{a}+\mathfrak{d}'&=\mathfrak{a}'', & \mathfrak{a}-\mathfrak{d}_1&=\mathfrak{a}_2\\ \mathfrak{a}'+\mathfrak{d}'&=\mathfrak{a}'', & \mathfrak{a}_1-\mathfrak{d}_1&=\mathfrak{a}_2 \end{aligned}\right\}, \tag{21}\]
\[\left\{\begin{aligned} \mathfrak{a}_1+\mathfrak{b}_1&=\mathfrak{d}', & \mathfrak{a}'-\mathfrak{b}'&=\mathfrak{d}_1\\ \mathfrak{a}_0+\mathfrak{b}_1&=\mathfrak{d}', & \mathfrak{a}_0-\mathfrak{b}'&=\mathfrak{d}_1\\ \mathfrak{a}_0+\mathfrak{b}_0&=\mathfrak{d}', & \mathfrak{a}_0-\mathfrak{b}_0&=\mathfrak{d}_1 \end{aligned}\right\}, \tag{22}\]
\[\left\{\begin{aligned} \mathfrak{a}+\mathfrak{a}_3&=\mathfrak{a}', & \mathfrak{a}-\mathfrak{a}'''&=\mathfrak{a}_1\\ \mathfrak{a}+\mathfrak{b}_2&=\mathfrak{a}', & \mathfrak{a}-\mathfrak{b}''&=\mathfrak{a}_1\\ \mathfrak{a}+\mathfrak{d}_1&=\mathfrak{a}', & \mathfrak{a}-\mathfrak{d}'&=\mathfrak{a}_1\\ \mathfrak{a}+\mathfrak{a}_0&=\mathfrak{a}', & \mathfrak{a}-\mathfrak{a}_0&=\mathfrak{a}_1 \end{aligned}\right\}, \tag{23}\]
\[\left\{\begin{aligned} \mathfrak{a}_1+\mathfrak{a}_3&=\mathfrak{a}_0, & \mathfrak{a}'-\mathfrak{a}'''&=\mathfrak{a}_0\\ \mathfrak{a}_1+\mathfrak{b}_2&=\mathfrak{a}_0, & \mathfrak{a}'-\mathfrak{b}''&=\mathfrak{a}_0\\ \mathfrak{a}_1+\mathfrak{d}_1&=\mathfrak{a}_0, & \mathfrak{a}'-\mathfrak{d}'&=\mathfrak{a}_0 \end{aligned}\right\}, \tag{24}\]
\[\left\{\begin{aligned} \mathfrak{a}_2+\mathfrak{a}_3&=\mathfrak{d}_1, & \mathfrak{a}''-\mathfrak{a}'''&=\mathfrak{d}'\\ \mathfrak{a}_2+\mathfrak{b}_2&=\mathfrak{d}_1, & \mathfrak{a}''-\mathfrak{b}''&=\mathfrak{d}' \end{aligned}\right\}, \tag{25}\]
\[\mathfrak{b}_3+\mathfrak{c}_3=\mathfrak{a}_2, \quad \mathfrak{b}'''-\mathfrak{c}'''=\mathfrak{a}''. \tag{26}\]

\NFolio{M00}{378}Der Beweis dieser 29 Doppelsätze, welche hier in acht Gruppen (19) bis (26) getheilt sind, ist nun keineswegs so mühselig, wie man auf den ersten Blick befürchten könnte. Zunächst ergiebt sich aus dem dualistischen Charakter der Grundgesetze (1), (2), (3) und des specifischen Modulgesetzes VIII oder (8), sowie aus der entsprechenden Bezeichnung durch obere Accente und untere Indices in den Definitionen (9) bis (14), dass von jedem Doppelsatze nur der erste, auf die Operation \(+\) bezügliche Theil bewiesen zu werden braucht, weil hieraus durch gänzliche Vertauschung von \(+\) mit \(-\) der zweite Theil von selbst hervorgeht. Sodann überzeugt man sich leicht, dass von den in einer Gruppe vereinigten Sätzen immer nur der \emph{erste} \(\mathfrak{m}+\mathfrak{n}=\mathfrak{p}\) besonders zu beweisen ist, weil die übrigen die gemeinsame Form \(\mathfrak{m}'+\mathfrak{n}'=\mathfrak{p}\) haben, wo \(\mathfrak{m}'\), \(\mathfrak{n}'\) zufolge der schon bewiesenen Theilbarkeiten (15) bis (18) den Bedingungen \(\mathfrak{m}>\mathfrak{m}'>\mathfrak{p}\), \(\mathfrak{n}>\mathfrak{n}'>\mathfrak{p}\) genügen, woraus nach den Sätzen V und III\Sic{d173} in \Go{de-M00-s1}{§ 1} wirklich \(\mathfrak{m}'+\mathfrak{n}'=\mathfrak{p}\) folgt. Hiernach erledigt sich unser Beweis durch die folgenden Betrachtungen.

Der erste Satz in der Gruppe \((19')\) folgt unmittelbar aus den Definitionen \((9')\) und \((11')\) von \(\mathfrak{d}''''\) und \(\mathfrak{a}'''\).

Die ersten Sätze in den fünf Gruppen \((20')\), \((23')\), \((24')\), \((25')\), \((26')\) erscheinen nur als Wiederholungen der Definitionen \((11')\), \((13')\), \((14'')\), \((10'')\), \((12'')\), wenn man die Definitionen \((11'')\), \((13'')\), \((12'')\) beachtet.

Stützt man sich hierauf, so ergeben sich endlich auch die ersten Sätze in den beiden Gruppen \((21')\), \((22')\) auf folgende Weise aus dem unter der Voraussetzung \(\mathfrak{d}<\mathfrak{m}\) geltenden Modulgesetze VIII
\[(\mathfrak{p}-\mathfrak{d})+\mathfrak{m}=(\mathfrak{p}+\mathfrak{m})-\mathfrak{d}.\]
Setzt man nämlich \(\mathfrak{p}=\mathfrak{b}\), \(\mathfrak{d}=\mathfrak{c}+\mathfrak{a}=\mathfrak{b}'''\), \(\mathfrak{m}=\mathfrak{a}\), so ist die Voraussetzung \(\mathfrak{d}<\mathfrak{m}\) erfüllt, und zufolge der schon bewiesenen Sätze \((23'')\), \((26'')\) wird \(\mathfrak{p}-\mathfrak{d}=\mathfrak{b}-\mathfrak{b}'''=\mathfrak{b}_1\), also \((\mathfrak{p}-\mathfrak{d})+\mathfrak{m}=\mathfrak{b}_1+\mathfrak{a}\), ferner \(\mathfrak{p}+\mathfrak{m}=\mathfrak{b}+\mathfrak{a}=\mathfrak{c}'''\), \((\mathfrak{p}+\mathfrak{m})-\mathfrak{d}=\mathfrak{c}'''-\mathfrak{b}'''=\mathfrak{a}''\), wodurch \((21')\) bewiesen ist. Setzt man aber \(\mathfrak{p}=\mathfrak{a}\), \(\mathfrak{d}=\mathfrak{b}+\mathfrak{c}=\mathfrak{a}'''\), \(\mathfrak{m}=\mathfrak{b}-(\mathfrak{c}+\mathfrak{a})=\mathfrak{b}_1\), so ist zufolge IV in \Go{de-M00-s1}{§ 1} die Voraussetzung \(\mathfrak{d}<\mathfrak{m}\) erfüllt, und zufolge der schon bewiesenen Sätze \((23'')\), \((21')\), \((25'')\) wird \(\mathfrak{p}-\mathfrak{d}=\mathfrak{a}-\mathfrak{a}'''=\mathfrak{a}_1\), also \((\mathfrak{p}-\mathfrak{d})+\mathfrak{m}=\mathfrak{a}_1+\mathfrak{b}_1\), ferner \(\mathfrak{p}+\mathfrak{m}=\mathfrak{a}+\mathfrak{b}_1=\mathfrak{a}''\), \((\mathfrak{p}+\mathfrak{m})-\mathfrak{d}=\mathfrak{a}''-\mathfrak{a}'''=\mathfrak{d}'\), wodurch auch \((22')\) bewiesen ist.

Hiermit ist der vollständige Beweis erbracht, dass je zwei Moduln \(\mathfrak{m}\), \(\mathfrak{n}\) unseres Systems \(\mathfrak{D}\) immer zwei in demselben Systeme enthaltene Moduln \(\mathfrak{m}\pm\mathfrak{n}\) erzeugen; mithin bilden diese 28 Moduln wirklich eine \emph{Dualgruppe} \(\mathfrak{D}\). Die Gesammtheit aller Erzeugnisse \(\mathfrak{m}\pm\mathfrak{n}\) ist in der beigefügten \emph{Tabelle} (S. 380, 381) dargestellt, zu deren Erläuterung ich nur Folgendes bemerke. Je nachdem das Kreuzungsfeld der Zeile \(\mathfrak{m}\) mit der Spalte \(\mathfrak{n}\) in die rechte obere oder in die linke untere Hälfte fällt, enthält dasselbe \NFolio{M00}{379}den Modul \(\mathfrak{m}+\mathfrak{n}\) oder den Modul \(\mathfrak{m}-\mathfrak{n}\), und um die Trennung zwischen diesen beiden Hälften für das Auge recht deutlich zu machen, sind die den Fällen \(\mathfrak{m}=\mathfrak{n}=\mathfrak{m}\pm\mathfrak{n}\) entsprechenden Diagonalfelder leer gelassen; die durch stärkere Linien bewirkte Theilung der Tabelle in Rechtecke von verschiedener Grösse entspricht der später (in \Go{de-M00-s5}{§ 5}) zu betrachtenden Eintheilung aller 28 Moduln in neun verschiedene \emph{Stufen}.

Aber nun könnte die Frage aufgeworfen werden, ob nicht in der Natur der Moduln gewisse, bis jetzt verborgen gebliebene Eigenschaften liegen, vermöge deren einige, äusserlich zwar verschieden gebildete Moduln dieser Gruppe \(\mathfrak{D}\) doch immer mit einander identisch sein müssen. Dass diese Frage zu \emph{verneinen} ist, dass also diese 28 Moduln im Allgemeinen wirklich von einander verschieden sind, ergiebt sich aus dem folgenden \emph{Beispiel von zweigliedrigen Moduln} (D. \Go{de-V94-s168}{§ 168}, S. 494). Es seien \(a\), \(b\), \(c\), \(d\) vier natürliche Zahlen, alle \(>1\) und so beschaffen, dass je zwei der drei Zahlen \(a\), \(b\), \(c\) relative Primzahlen sind, und dass \(d\) relative Primzahl zu dem Product \((b-c)(c-a)(a-b)\) ist (die kleinsten Zahlen dieser Art sind \(a=2\), \(b=3\), \(c=d=5\)); bedeutet ferner \(\omega\) eine irrationale Zahl, und setzt man
\[\mathfrak{a}=[ad, 1+bc\omega], \quad \mathfrak{b}=[bd, 1+ca\omega], \quad \mathfrak{c}=[cd, 1+ab\omega],\]
so wird:
\[\begin{gathered} \begin{aligned} \mathfrak{d}''''&=[1, \omega], & \mathfrak{d}_4&=abcd[1, \omega],\\ \mathfrak{d}'&=[1, abc\omega], & \mathfrak{d}_1&=d[1, abc\omega],\\ \mathfrak{a}'''&=[1, a\omega], & \mathfrak{a}_3&=bcd[1, a\omega],\\ \mathfrak{a}''&=[1, bc\omega], & \mathfrak{a}_2&=ad[1, bc\omega],\\ \mathfrak{a}'&=[d, 1+bc\omega], & \mathfrak{a}_1&=a[d, 1+bc\omega], \end{aligned}\\ \mathfrak{a}_0=[d, a+abc\omega], \end{gathered}\]
woraus die übrigen 14 Moduln durch Vertauschungen von \(a\), \(b\), \(c\) hervorgehen. Der allgemeine Satz, aus welchem diese Bestimmungen folgen, und auf den ich bei einer anderen Gelegenheit zurückkommen werde, lautet: Sind \(p\), \(p_1\), \(p_2\), \(q\), \(q_1\), \(q_2\) sechs (ganze oder gebrochene) rationale Zahlen, von denen wir \(p\), \(p_2\), \(q\), \(q_2\) als positiv voraussetzen wollen, und setzt man
\[\mathfrak{p}=[p, p_1+p_2\omega], \quad \mathfrak{q}=[q, q_1+q_2\omega],\]
so wird
\[\mathfrak{p}+\mathfrak{q}=[d, d_1+d_2\omega], \quad \mathfrak{p}-\mathfrak{q}=[m, m_1+m_2\omega],\]
wo die sechs Zahlen \(d\), \(d_1\), \(d_2\), \(m\), \(m_1\), \(m_2\), von denen man \(d\), \(d_2\), \(m\), \(m_2\) positiv wählen kann, durch folgende Regeln bestimmt werden:

\NFolio{M00}{380}\Center{Tabelle der grössten gemeinsamen Theiler (\(+\)) und der kleinsten gemeinsamen Vielfachen (\(-\)) in der Dualgruppe von 28 Moduln, welche durch drei beliebige Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) erzeugt wird.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{||c||c!{\vrule width 1.1pt}c|c|c!{\vrule width 1.1pt}c|c|c!{\vrule width 1.1pt}c|c|c|c!{\vrule width 1.1pt}c|c|c|} \hline\hline & \mathfrak{d}'''' & \mathfrak{a}''' & \mathfrak{b}''' & \mathfrak{c}''' & \mathfrak{a}'' & \mathfrak{b}'' & \mathfrak{c}'' & \mathfrak{d}' & \mathfrak{a}' & \mathfrak{b}' & \mathfrak{c}' & \mathfrak{a} & \mathfrak{b} & \mathfrak{c}\\ \hline\hline \mathfrak{d}'''' &  & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}''''\\ \noalign{\hrule height 1.1pt} \mathfrak{a}''' & \mathfrak{a}''' &  & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{d}'''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{d}'''' & \mathfrak{a}''' & \mathfrak{a}'''\\ \hline \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{c}'' &  & \mathfrak{d}'''' & \mathfrak{b}''' & \mathfrak{d}'''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{d}'''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{d}'''' & \mathfrak{b}'''\\ \hline \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{b}'' & \mathfrak{a}'' &  & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{d}'''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{d}'''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{d}''''\\ \noalign{\hrule height 1.1pt} \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{d}' & \mathfrak{a}'' & \mathfrak{a}'' &  & \mathfrak{c}''' & \mathfrak{b}''' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{c}''' & \mathfrak{b}''' & \mathfrak{a}'' & \mathfrak{c}''' & \mathfrak{b}'''\\ \hline \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{d}' & \mathfrak{b}'' & \mathfrak{d}' &  & \mathfrak{a}''' & \mathfrak{b}'' & \mathfrak{c}''' & \mathfrak{b}'' & \mathfrak{a}''' & \mathfrak{c}''' & \mathfrak{b}'' & \mathfrak{a}'''\\ \hline \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' &  & \mathfrak{c}'' & \mathfrak{b}''' & \mathfrak{a}''' & \mathfrak{c}'' & \mathfrak{b}''' & \mathfrak{a}''' & \mathfrak{c}''\\ \noalign{\hrule height 1.1pt} \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' &  & \mathfrak{a}'' & \mathfrak{b}'' & \mathfrak{c}'' & \mathfrak{a}'' & \mathfrak{b}'' & \mathfrak{c}''\\ \hline \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}_0 & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 &  & \mathfrak{c}''' & \mathfrak{b}''' & \mathfrak{a}' & \mathfrak{c}''' & \mathfrak{b}'''\\ \hline \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}_0 & \mathfrak{b}' & \mathfrak{b}_0 & \mathfrak{b}' & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{d}_1 &  & \mathfrak{a}''' & \mathfrak{c}''' & \mathfrak{b}' & \mathfrak{a}'''\\ \hline \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}' & \mathfrak{c}_0 & \mathfrak{d}_1 & \mathfrak{d}_1 &  & \mathfrak{b}''' & \mathfrak{a}''' & \mathfrak{c}'\\ \noalign{\hrule height 1.1pt} \mathfrak{a} & \mathfrak{a} & \mathfrak{a}_1 & \mathfrak{a} & \mathfrak{a} & \mathfrak{a} & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a} & \mathfrak{a}_2 & \mathfrak{a}_2 &  & \mathfrak{c}''' & \mathfrak{b}'''\\ \hline \mathfrak{b} & \mathfrak{b} & \mathfrak{b} & \mathfrak{b}_1 & \mathfrak{b} & \mathfrak{b}_1 & \mathfrak{b} & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_2 & \mathfrak{b} & \mathfrak{b}_2 & \mathfrak{c}_3 &  & \mathfrak{a}'''\\ \hline \mathfrak{c} & \mathfrak{c} & \mathfrak{c} & \mathfrak{c} & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c} & \mathfrak{c}_1 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c} & \mathfrak{b}_3 & \mathfrak{a}_3 &\\ \hline \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{a}_1 & \mathfrak{b}_2 & \mathfrak{c}_2\\ \hline \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{d}_1 & \mathfrak{b}_0 & \mathfrak{d}_1 & \mathfrak{a}_2 & \mathfrak{b}_1 & \mathfrak{c}_2\\ \hline \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{c}_0 & \mathfrak{a}_2 & \mathfrak{b}_2 & \mathfrak{c}_1\\ \noalign{\hrule height 1.1pt} \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{a}_2 & \mathfrak{b}_2 & \mathfrak{c}_2\\ \hline \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_1 & \mathfrak{c}_3 & \mathfrak{b}_3\\ \hline \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_2 & \mathfrak{b}_1 & \mathfrak{b}_2 & \mathfrak{c}_3 & \mathfrak{b}_1 & \mathfrak{a}_3\\ \hline \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_1 & \mathfrak{b}_3 & \mathfrak{a}_3 & \mathfrak{c}_1\\ \noalign{\hrule height 1.1pt} \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{c}_3 & \mathfrak{b}_3\\ \hline \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{c}_3 & \mathfrak{b}_2 & \mathfrak{a}_3\\ \hline \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{b}_3 & \mathfrak{a}_3 & \mathfrak{c}_2\\ \noalign{\hrule height 1.1pt} \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{d}_4 & \mathfrak{a}_3 & \mathfrak{a}_3\\ \hline \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{d}_4 & \mathfrak{b}_3\\ \hline \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{d}_4\\ \noalign{\hrule height 1.1pt} \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4\\ \hline\hline - & \mathfrak{d}'''' & \mathfrak{a}''' & \mathfrak{b}''' & \mathfrak{c}''' & \mathfrak{a}'' & \mathfrak{b}'' & \mathfrak{c}'' & \mathfrak{d}' & \mathfrak{a}' & \mathfrak{b}' & \mathfrak{c}' & \mathfrak{a} & \mathfrak{b} & \mathfrak{c}\\ \hline\hline \end{array}\]\par\endgroup

\noindent \NFolio{M00}{381}\[\begin{array}{c|c|c!{\vrule width 1.1pt}c|c|c|c!{\vrule width 1.1pt}c|c|c!{\vrule width 1.1pt}c|c|c!{\vrule width 1.1pt}c||c||} \hline\hline \mathfrak{a}_0 & \mathfrak{b}_0 & \mathfrak{c}_0 & \mathfrak{d}_1 & \mathfrak{a}_1 & \mathfrak{b}_1 & \mathfrak{c}_1 & \mathfrak{a}_2 & \mathfrak{b}_2 & \mathfrak{c}_2 & \mathfrak{a}_3 & \mathfrak{b}_3 & \mathfrak{c}_3 & \mathfrak{d}_4 & +\\ \hline\hline \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}''''\\ \noalign{\hrule height 1.1pt} \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}'''\\ \hline \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}'''\\ \hline \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}'''\\ \noalign{\hrule height 1.1pt} \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}''\\ \hline \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}''\\ \hline \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}''\\ \noalign{\hrule height 1.1pt} \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}'\\ \hline \mathfrak{a}' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}'\\ \hline \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}'\\ \hline \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}'\\ \noalign{\hrule height 1.1pt} \mathfrak{a}' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}' & \mathfrak{a} & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a} & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a} & \mathfrak{a} & \mathfrak{a} & \mathfrak{a}\\ \hline \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b}'' & \mathfrak{b} & \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b} & \mathfrak{b}' & \mathfrak{b} & \mathfrak{b}' & \mathfrak{b} & \mathfrak{b} & \mathfrak{b}\\ \hline \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c} & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c} & \mathfrak{c} & \mathfrak{c} & \mathfrak{c}' & \mathfrak{c} & \mathfrak{c}\\ \hline & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0\\ \hline \mathfrak{d}_1 &  & \mathfrak{d}' & \mathfrak{b}_0 & \mathfrak{d}' & \mathfrak{b}_0 & \mathfrak{d}' & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0\\ \hline \mathfrak{d}_1 & \mathfrak{d}_1 &  & \mathfrak{c}_0 & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0\\ \noalign{\hrule height 1.1pt} \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 &  & \mathfrak{a}_0 & \mathfrak{b}_0 & \mathfrak{c}_0 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1\\ \hline \mathfrak{a}_1 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 &  & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{a}_1 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1\\ \hline \mathfrak{b}_2 & \mathfrak{b}_1 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{c}_3 &  & \mathfrak{d}' & \mathfrak{b}_0 & \mathfrak{b}_1 & \mathfrak{b}_0 & \mathfrak{b}_1 & \mathfrak{b}_0 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1\\ \hline \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_1 & \mathfrak{c}_2 & \mathfrak{b}_3 & \mathfrak{a}_3 &  & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_0 & \mathfrak{c}_1 & \mathfrak{c}_1\\ \noalign{\hrule height 1.1pt} \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{c}_3 & \mathfrak{b}_3 &  & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2\\ \hline \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{c}_3 & \mathfrak{b}_2 & \mathfrak{a}_3 & \mathfrak{c}_3 &  & \mathfrak{d}_1 & \mathfrak{b}_2 & \mathfrak{d}_1 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2\\ \hline \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{b}_3 & \mathfrak{a}_3 & \mathfrak{c}_2 & \mathfrak{b}_3 & \mathfrak{a}_3 &  & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{d}_1 & \mathfrak{c}_2 & \mathfrak{c}_2\\ \noalign{\hrule height 1.1pt} \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{d}_4 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{d}_4 & \mathfrak{a}_3 & \mathfrak{a}_3 &  & \mathfrak{c}_2 & \mathfrak{b}_2 & \mathfrak{a}_3 & \mathfrak{a}_3\\ \hline \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{d}_4 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{d}_4 & \mathfrak{b}_3 & \mathfrak{d}_4 &  & \mathfrak{a}_2 & \mathfrak{b}_3 & \mathfrak{b}_3\\ \hline \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{d}_4 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 &  & \mathfrak{c}_3 & \mathfrak{c}_3\\ \noalign{\hrule height 1.1pt} \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 &  & \mathfrak{d}_4\\ \hline\hline \mathfrak{a}_0 & \mathfrak{b}_0 & \mathfrak{c}_0 & \mathfrak{d}_1 & \mathfrak{a}_1 & \mathfrak{b}_1 & \mathfrak{c}_1 & \mathfrak{a}_2 & \mathfrak{b}_2 & \mathfrak{c}_2 & \mathfrak{a}_3 & \mathfrak{b}_3 & \mathfrak{c}_3 & \mathfrak{d}_4 &\\ \hline\hline \end{array}\]

\noindent \NFolio{M00}{382}\[\begin{gathered} [d_2]=[p_2, q_2], \quad [dd_2]=[pp_2, pq_2, qp_2, qq_2, p_1q_2-q_1p_2],\\ \frac{p_2}{d_2}d_1\equiv p_1, \quad \frac{q_2}{d_2}d_1\equiv q_1\Mod{d} \end{gathered}\]
und
\[\begin{gathered} \left[\frac{1}{m}\right]=\left[\frac{1}{p}, \frac{1}{q}\right], \quad dd_2mm_2=pp_2qq_2,\\ \frac{m}{p}m_1\equiv Ap_1, \quad \frac{m}{q}m_1\equiv Bq_1\Mod{m}, \end{gathered}\]
wo
\[A=(\mathfrak{p}, \mathfrak{q})=\frac{qq_2}{dd_2}=\frac{mm_2}{pp_2}, \quad B=(\mathfrak{q}, \mathfrak{p})=\frac{pp_2}{dd_2}=\frac{mm_2}{qq_2}.\]
Den Beweis dieses Satzes unterdrücke ich der Kürze halber, und ebenso überlasse ich es dem Leser, die Verschiedenheit der obigen 28 Moduln zu bestätigen, wobei es offenbar nur darauf ankommt zu zeigen, dass in den Theilbarkeiten (15) bis (18) nirgends eine Identität auftritt, dass sie also \emph{echte} Theilbarkeiten sind (D. \Go{de-V94-s169}{§ 169}, S. 496).

\Head{\SecMark{M00-s3}{§ 3. Das Symbol (m, n) in der Dualgruppe D}§ 3.}
\Head{Das Symbol \((\mathfrak{m}, \mathfrak{n})\) in der Dualgruppe \(\mathfrak{D}\).}
Ist die Anzahl der nach dem Modul \(\mathfrak{n}\) incongruenten Zahlen des Moduls \(\mathfrak{m}\) endlich, so wird sie durch das Symbol \((\mathfrak{m}, \mathfrak{n})\) bezeichnet, während im entgegengesetzten Falle \((\mathfrak{m}, \mathfrak{n})=0\) gesetzt wird (D. \Go{de-V94-s171}{§ 171}, S. 509--510). Zufolge dieser Bedeutung des Symbols gelten für je zwei Moduln \(\mathfrak{m}\), \(\mathfrak{n}\) zunächst die beiden Sätze
\[(\mathfrak{m}, \mathfrak{n})=(\mathfrak{m}+\mathfrak{n}, \mathfrak{n}), \tag{27}\]
\[(\mathfrak{m}, \mathfrak{n})=(\mathfrak{m}, \mathfrak{m}-\mathfrak{n}), \tag{28}\]
die wir jetzt auf unsere, durch drei beliebige Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) erzeugte Dualgruppe \(\mathfrak{D}\) anwenden wollen. Hierbei wählen wir für \(\mathfrak{m}\), \(\mathfrak{n}\) immer das \emph{letzte} Modulpaar, welches in den Sätzen (19) bis (26) des \Go{de-M00-s2}{§ 2} auftritt. Auf diese Weise ergiebt sich aus (19) und (26), wenn man \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) zweckmässig vertauscht,
\[\begin{aligned} (\mathfrak{d}'''', \mathfrak{a}''')&=(\mathfrak{b}''', \mathfrak{a}''')=(\mathfrak{b}''', \mathfrak{c}''),\\ (\mathfrak{a}_3, \mathfrak{d}_4)&=(\mathfrak{a}_3, \mathfrak{b}_3)=(\mathfrak{c}_2, \mathfrak{b}_3), \end{aligned}\]
hierauf aus (20) und (25)
\[\begin{aligned} (\mathfrak{b}''', \mathfrak{c}'')&=(\mathfrak{a}'', \mathfrak{c}'')=(\mathfrak{a}'', \mathfrak{d}'),\\ (\mathfrak{c}_2, \mathfrak{b}_3)&=(\mathfrak{c}_2, \mathfrak{a}_2)=(\mathfrak{d}_1, \mathfrak{a}_2), \end{aligned}\]
hierauf aus (21) und (24)
\[\begin{aligned} (\mathfrak{a}'', \mathfrak{d}')&=(\mathfrak{a}', \mathfrak{d}')=(\mathfrak{a}', \mathfrak{a}_0),\\ (\mathfrak{d}_1, \mathfrak{a}_2)&=(\mathfrak{d}_1, \mathfrak{a}_1)=(\mathfrak{a}_0, \mathfrak{a}_1), \end{aligned}\] \NFolio{M00}{383}endlich aus (23)
\[\begin{aligned} (\mathfrak{a}', \mathfrak{a}_0)&=(\mathfrak{a}, \mathfrak{a}_0)=(\mathfrak{a}, \mathfrak{a}_1),\\ (\mathfrak{a}_0, \mathfrak{a}_1)&=(\mathfrak{a}_0, \mathfrak{a})=(\mathfrak{a}', \mathfrak{a}). \end{aligned}\]
Wendet man auf diese Kette von Gleichungen alle Vertauschungen von \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) an, so ergiebt sich, dass man sechs Zahlen \(a'\), \(b'\), \(c'\), \(a_1\), \(b_1\), \(c_1\) in folgender Weise durch je sechs Gleichungen definiren kann:
\[\left\{\begin{aligned} a'&=(\mathfrak{d}'''', \mathfrak{a}''')=(\mathfrak{b}''', \mathfrak{c}'')=(\mathfrak{c}''', \mathfrak{b}'')=(\mathfrak{a}'', \mathfrak{d}')=(\mathfrak{a}', \mathfrak{a}_0)=(\mathfrak{a}, \mathfrak{a}_1)\\ b'&=(\mathfrak{d}'''', \mathfrak{b}''')=(\mathfrak{c}''', \mathfrak{a}'')=(\mathfrak{a}''', \mathfrak{c}'')=(\mathfrak{b}'', \mathfrak{d}')=(\mathfrak{b}', \mathfrak{b}_0)=(\mathfrak{b}, \mathfrak{b}_1)\\ c'&=(\mathfrak{d}'''', \mathfrak{c}''')=(\mathfrak{a}''', \mathfrak{b}'')=(\mathfrak{b}''', \mathfrak{a}'')=(\mathfrak{c}'', \mathfrak{d}')=(\mathfrak{c}', \mathfrak{c}_0)=(\mathfrak{c}, \mathfrak{c}_1) \end{aligned}\right\}, \tag{29}\]
\[\left\{\begin{aligned} a_1&=(\mathfrak{a}_3, \mathfrak{d}_4)=(\mathfrak{c}_2, \mathfrak{b}_3)=(\mathfrak{b}_2, \mathfrak{c}_3)=(\mathfrak{d}_1, \mathfrak{a}_2)=(\mathfrak{a}_0, \mathfrak{a}_1)=(\mathfrak{a}', \mathfrak{a})\\ b_1&=(\mathfrak{b}_3, \mathfrak{d}_4)=(\mathfrak{a}_2, \mathfrak{c}_3)=(\mathfrak{c}_2, \mathfrak{a}_3)=(\mathfrak{d}_1, \mathfrak{b}_2)=(\mathfrak{b}_0, \mathfrak{b}_1)=(\mathfrak{b}', \mathfrak{b})\\ c_1&=(\mathfrak{c}_3, \mathfrak{d}_4)=(\mathfrak{b}_2, \mathfrak{a}_3)=(\mathfrak{a}_2, \mathfrak{b}_3)=(\mathfrak{d}_1, \mathfrak{c}_2)=(\mathfrak{c}_0, \mathfrak{c}_1)=(\mathfrak{c}', \mathfrak{c}) \end{aligned}\right\}. \tag{30}\]

In ganz ähnlicher Weise folgt aus (21) und (24)
\[\begin{aligned} (\mathfrak{a}'', \mathfrak{a}')&=(\mathfrak{d}', \mathfrak{a}')=(\mathfrak{d}', \mathfrak{a}_0),\\ (\mathfrak{a}_1, \mathfrak{a}_2)&=(\mathfrak{a}_1, \mathfrak{d}_1)=(\mathfrak{a}_0, \mathfrak{d}_1), \end{aligned}\]
und aus (22)
\[\begin{aligned} (\mathfrak{d}', \mathfrak{a}_0)&=(\mathfrak{b}_0, \mathfrak{a}_0)=(\mathfrak{b}_0, \mathfrak{d}_1),\\ (\mathfrak{a}_0, \mathfrak{d}_1)&=(\mathfrak{a}_0, \mathfrak{b}_0)=(\mathfrak{d}', \mathfrak{b}_0), \end{aligned}\]
und wenn man in diesen Gleichungen alle Vertauschungen von \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) vornimmt, so ergiebt sich, dass man eine siebente Zahl \(d\) definiren kann durch die zwölf Gleichungen
\[\left\{\begin{aligned} d&=(\mathfrak{a}'', \mathfrak{a}')=(\mathfrak{b}'', \mathfrak{b}')=(\mathfrak{c}'', \mathfrak{c}')=(\mathfrak{d}', \mathfrak{a}_0)=(\mathfrak{d}', \mathfrak{b}_0)=(\mathfrak{d}', \mathfrak{c}_0)\\ &=(\mathfrak{a}_1, \mathfrak{a}_2)=(\mathfrak{b}_1, \mathfrak{b}_2)=(\mathfrak{c}_1, \mathfrak{c}_2)=(\mathfrak{a}_0, \mathfrak{d}_1)=(\mathfrak{b}_0, \mathfrak{d}_1)=(\mathfrak{c}_0, \mathfrak{d}_1) \end{aligned}\right\}. \tag{31}\]
Offenbar enthalten die Gleichungen (29), (30), (31) alle diejenigen 48 Symbole \((\mathfrak{m}, \mathfrak{n})\), in welchen die Moduln \(\mathfrak{m}\), \(\mathfrak{n}\) eine der 48 in (15) bis (18) aufgestellten \emph{ursprünglichen} Theilbarkeiten \(\mathfrak{m}<\mathfrak{n}\) darbieten.

Die sämmtlichen in unserer Dualgruppe \(\mathfrak{D}\) auftretenden Symbole \((\mathfrak{m}, \mathfrak{n})\), deren Anzahl \(=28\cdot 28=784\) ist, zerfallen nun in drei Classen, je nachdem die Theilbarkeit \(\mathfrak{m}>\mathfrak{n}\) oder \(\mathfrak{m}<\mathfrak{n}\) oder keine solche Theilbarkeit besteht. Aus der Definition des Symbols folgt unmittelbar (D. S. 510), dass alle 289 Symbole der ersten Classe, zu denen wir auch die 28 Symbole \((\mathfrak{m}, \mathfrak{m})\) rechnen, \(=1\) sind\Fn{Stützt man sich nicht auf die Definition des Symbols, sondern nur auf die beiden Sätze (27), (28), so ergiebt sich zwar, dass alle Symbole der ersten Classe denselben Werth haben; dass aber dieser Werth \(=1\) ist, folgt erst aus dem dritten Satze (32), wenn man ausserdem noch die Voraussetzung hinzufügt, dass das Symbol \((\mathfrak{a}, \mathfrak{b})\) nicht für alle Modulpaare \(\mathfrak{a}\), \(\mathfrak{b}\) verschwindet. Aehnliches gilt für das in den Göttinger Nachrichten (1895. Heft 2) erklärte Modulsymbol \((\mathfrak{a}; \mathfrak{b})\). --- Vergl. \Go{de-M00-s8}{§ 8} des gegenwärtigen Aufsatzes.}. Die 234 Symbole der dritten Classe lassen \NFolio{M00}{384}sich vermöge der Sätze (27), (28) auf zwei Arten durch Symbole der zweiten Classe ausdrücken. Unter den 261 Symbolen dieser zweiten Classe befinden sich zunächst die 48 Symbole (29), (30), (31), deren Werthe wir durch die sieben Zahlen \(d\), \(a'\), \(b'\), \(c'\), \(a_1\), \(b_1\), \(c_1\) bezeichnet haben, und die übrigen 213 Symbole, in welchen die Theilbarkeit \(\mathfrak{m}<\mathfrak{n}\) keine ursprüngliche, sondern eine abgeleitete ist, lassen sich als Producte dieser Zahlen darstellen; hierzu reichen aber die beiden Sätze (27), (28) nicht aus, sondern dies geht aus einem dritten Satze (D. S. 510) hervor, welcher darin besteht, dass aus \(\mathfrak{p}<\mathfrak{q}<\mathfrak{r}\) stets
\[(\mathfrak{p}, \mathfrak{r})=(\mathfrak{p}, \mathfrak{q})(\mathfrak{q}, \mathfrak{r}) \tag{32}\]
folgt.

Wir begnügen uns, das hiernach einzuschlagende Verfahren an denjenigen Symbolen \((\mathfrak{m}, \mathfrak{n})\) der dritten Classe durchzuführen, in denen \(\mathfrak{m}\), \(\mathfrak{n}\) mit zwei der drei Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) übereinstimmen. Aus (27) und \((11')\) folgt zunächst
\[(\mathfrak{b}, \mathfrak{c})=(\mathfrak{a}''', \mathfrak{c});\]
nach \((16')\), \((17')\), \((18')\) ist aber
\[\mathfrak{a}'''<\mathfrak{c}''<\mathfrak{c}'<\mathfrak{c},\]
mithin ergiebt sich durch zweimalige Anwendung von (32)
\[(\mathfrak{b}, \mathfrak{c})=(\mathfrak{a}''', \mathfrak{c}'')(\mathfrak{c}'', \mathfrak{c}')(\mathfrak{c}', \mathfrak{c});\]
vertauscht man hierin \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) mit einander und drückt man die Factoren rechter Hand durch die kürzeren Zeichen in (29), (30), (31) aus, so erhält man
\[\left\{\begin{aligned} (\mathfrak{b}, \mathfrak{c})&=b'dc_1, & (\mathfrak{c}, \mathfrak{b})&=c'db_1\\ (\mathfrak{c}, \mathfrak{a})&=c'da_1, & (\mathfrak{a}, \mathfrak{c})&=a'dc_1\\ (\mathfrak{a}, \mathfrak{b})&=a'db_1, & (\mathfrak{b}, \mathfrak{a})&=b'da_1 \end{aligned}\right\}. \tag{33}\]

Zu \emph{demselben} Resultate gelangt man aber auch, wenn man den Satz (28) statt (27) anwendet; man erhält zunächst \((\mathfrak{b}, \mathfrak{c})=(\mathfrak{b}, \mathfrak{a}_3)\), und da \(\mathfrak{b}<\mathfrak{b}_1<\mathfrak{b}_2<\mathfrak{a}_3\) ist, so folgt
\[(\mathfrak{b}, \mathfrak{c})=(\mathfrak{b}, \mathfrak{b}_1)(\mathfrak{b}_1, \mathfrak{b}_2)(\mathfrak{b}_2, \mathfrak{a}_3),\]
was mit \((33')\) identisch ist. Auch in allen anderen Beispielen würde sich zeigen, dass die verschiedenen Wege, welche man zur Darstellung eines Symbols \((\mathfrak{m}, \mathfrak{n})\) durch die sieben Zahlen \(d\), \(a'\), \(b'\), \(c'\), \(a_1\), \(b_1\), \(c_1\) einschlagen kann, immer zu identischen Resultaten führen, dass also keine Relationen zwischen diesen Zahlen bestehen; doch wollen wir auf den Beweis dieser Behauptung hier nicht eingehen.

\NFolio{M00}{385}Aus den Darstellungen (33), welchen man auch die Form
\[\left\{\begin{aligned} (\mathfrak{b}, \mathfrak{c})&=(\mathfrak{b}, \mathfrak{b}''')(\mathfrak{c}'', \mathfrak{c}), & (\mathfrak{c}, \mathfrak{b})&=(\mathfrak{c}, \mathfrak{c}''')(\mathfrak{b}'', \mathfrak{b})\\ (\mathfrak{c}, \mathfrak{a})&=(\mathfrak{c}, \mathfrak{c}''')(\mathfrak{a}'', \mathfrak{a}), & (\mathfrak{a}, \mathfrak{c})&=(\mathfrak{a}, \mathfrak{a}''')(\mathfrak{c}'', \mathfrak{c})\\ (\mathfrak{a}, \mathfrak{b})&=(\mathfrak{a}, \mathfrak{a}''')(\mathfrak{b}'', \mathfrak{b}), & (\mathfrak{b}, \mathfrak{a})&=(\mathfrak{b}, \mathfrak{b}''')(\mathfrak{a}'', \mathfrak{a}) \end{aligned}\right\} \tag{34}\]
oder die Form
\[\left\{\begin{aligned} (\mathfrak{b}, \mathfrak{c})&=(\mathfrak{b}, \mathfrak{b}_2)(\mathfrak{c}_3, \mathfrak{c}), & (\mathfrak{c}, \mathfrak{b})&=(\mathfrak{c}, \mathfrak{c}_2)(\mathfrak{b}_3, \mathfrak{b})\\ (\mathfrak{c}, \mathfrak{a})&=(\mathfrak{c}, \mathfrak{c}_2)(\mathfrak{a}_3, \mathfrak{a}), & (\mathfrak{a}, \mathfrak{c})&=(\mathfrak{a}, \mathfrak{a}_2)(\mathfrak{c}_3, \mathfrak{c})\\ (\mathfrak{a}, \mathfrak{b})&=(\mathfrak{a}, \mathfrak{a}_2)(\mathfrak{b}_3, \mathfrak{b}), & (\mathfrak{b}, \mathfrak{a})&=(\mathfrak{b}, \mathfrak{b}_2)(\mathfrak{a}_3, \mathfrak{a}) \end{aligned}\right\} \tag{35}\]
geben kann, fliesst auch der Satz
\[(\mathfrak{b}, \mathfrak{c})(\mathfrak{c}, \mathfrak{a})(\mathfrak{a}, \mathfrak{b})=(\mathfrak{c}, \mathfrak{b})(\mathfrak{a}, \mathfrak{c})(\mathfrak{b}, \mathfrak{a}), \tag{36}\]
welchen ich zuerst in der \emph{zweiten} Auflage von Dirichlet's Vorlesungen über Zahlentheorie erwähnt habe (Anmerkung auf S. 490). Daselbst findet sich auch (in etwas abweichender Ausdrucksweise) die folgende Bemerkung. Nennt man zwei Moduln \(\mathfrak{a}\), \(\mathfrak{b}\) \emph{verwandt}, wenn \((\mathfrak{a}, \mathfrak{b})\) und \((\mathfrak{b}, \mathfrak{a})\) von Null verschieden sind (im Sinne von D. \Go{de-V94-s171}{§ 171}, S. 509), so sind je zwei mit \(\mathfrak{a}\) verwandte Moduln \(\mathfrak{b}\), \(\mathfrak{c}\) auch mit einander verwandt. Dies ergiebt sich unmittelbar daraus, dass alle Factoren, welche in den vorstehenden Ausdrücken (33) oder (34) oder (35) von \((\mathfrak{b}, \mathfrak{c})\) und \((\mathfrak{c}, \mathfrak{b})\) auftreten, auch Factoren von mindestens einem der vier Symbole \((\mathfrak{a}, \mathfrak{b})\), \((\mathfrak{b}, \mathfrak{a})\), \((\mathfrak{a}, \mathfrak{c})\), \((\mathfrak{c}, \mathfrak{a})\) sind. Man kann daher alle Moduln in \emph{Familien} eintheilen, indem man je zwei Moduln in dieselbe oder in verschiedene Familien aufnimmt, je nachdem sie mit einander verwandt sind oder nicht; jede Familie ist durch jeden in ihr enthaltenen Modul als Repräsentanten vollständig bestimmt.~---

\Head{\SecMark{M00-s4}{§ 4. Idealgruppen}§ 4.}
\Head{Idealgruppen.}
In \Go{de-M00-s2}{§ 2} ist gezeigt, dass die 28 Moduln, aus denen unsere Dualgruppe \(\mathfrak{D}\) besteht, im Allgemeinen von einander verschieden sind; wir wollen jetzt einen besonders bemerkenswerthen Fall anführen, in welchem die Anzahl der verschiedenen Moduln erheblich geringer ist. Dies tritt immer dann ein, wenn die drei erzeugenden Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) und folglich auch die übrigen Moduln der Gruppe \(\mathfrak{D}\) \emph{Ideale} (oder auch Idealbrüche) eines endlichen Körpers \(\Omega\) sind, weil dann sehr einfache Beziehungen zwischen den beiden durch \(\pm\) bezeichneten Operationen und der \emph{Multiplication} der Moduln bestehen (D. \Go{de-V94-s178}{§ 178}); alle Moduln der Gruppe, von denen höchstens 18 verschieden sein können, lassen sich, wie man leicht \NFolio{M00}{386}findet, in folgender Weise durch \(\mathfrak{d}''''\) und sechs vollständig bestimmte Ideale \(\mathfrak{p}'\), \(\mathfrak{q}'\), \(\mathfrak{r}'\), \(\mathfrak{p}_1\), \(\mathfrak{q}_1\), \(\mathfrak{r}_1\) ausdrücken:
\[\left\{\begin{array}{ccc} \mathfrak{a}=\mathfrak{q}'\mathfrak{r}'\mathfrak{p}_1\mathfrak{d}'''', & \mathfrak{b}=\mathfrak{r}'\mathfrak{p}'\mathfrak{q}_1\mathfrak{d}'''', & \mathfrak{c}=\mathfrak{p}'\mathfrak{q}'\mathfrak{r}_1\mathfrak{d}''''\\ \mathfrak{a}'''=\mathfrak{p}'\mathfrak{d}'''', & \mathfrak{b}'''=\mathfrak{q}'\mathfrak{d}'''', & \mathfrak{c}'''=\mathfrak{r}'\mathfrak{d}''''\\ \mathfrak{a}''=\mathfrak{a}'=\mathfrak{q}'\mathfrak{r}'\mathfrak{d}'''', & \mathfrak{b}''=\mathfrak{b}'=\mathfrak{r}'\mathfrak{p}'\mathfrak{d}'''', & \mathfrak{c}''=\mathfrak{c}'=\mathfrak{p}'\mathfrak{q}'\mathfrak{d}''''\\ \multicolumn{3}{c}{\mathfrak{d}'=\mathfrak{a}_0=\mathfrak{b}_0=\mathfrak{c}_0=\mathfrak{d}_1=\mathfrak{p}'\mathfrak{q}'\mathfrak{r}'\mathfrak{d}''''}\\ \mathfrak{a}_1=\mathfrak{a}_2=\mathfrak{p}_1\mathfrak{d}_1, & \mathfrak{b}_1=\mathfrak{b}_2=\mathfrak{q}_1\mathfrak{d}_1, & \mathfrak{c}_1=\mathfrak{c}_2=\mathfrak{r}_1\mathfrak{d}_1\\ \mathfrak{a}_3=\mathfrak{q}_1\mathfrak{r}_1\mathfrak{d}_1, & \mathfrak{b}_3=\mathfrak{r}_1\mathfrak{p}_1\mathfrak{d}_1, & \mathfrak{c}_3=\mathfrak{p}_1\mathfrak{q}_1\mathfrak{d}_1\\ \multicolumn{3}{c}{\mathfrak{d}_4=\mathfrak{p}_1\mathfrak{q}_1\mathfrak{r}_1\mathfrak{d}_1} \end{array}\right\}; \tag{37}\]
jedes der drei Paare von Producten
\[\mathfrak{q}'\mathfrak{r}_1\text{ und }\mathfrak{r}'\mathfrak{q}_1, \quad \mathfrak{r}'\mathfrak{p}_1\text{ und }\mathfrak{p}'\mathfrak{r}_1, \quad \mathfrak{p}'\mathfrak{q}_1\text{ und }\mathfrak{q}'\mathfrak{p}_1\]
besteht aus zwei relativen Primidealen, und wenn \(N\) die Norm im Körper \(\Omega\) bedeutet, so gehen die Gleichungen (29), (30), (31) in
\[\left\{\begin{array}{ccc} a'=N(\mathfrak{p}'), & b'=N(\mathfrak{q}'), & c'=N(\mathfrak{r}')\\ a_1=N(\mathfrak{p}_1), & b_1=N(\mathfrak{q}_1), & c_1=N(\mathfrak{r}_1)\\ & d=1 & \end{array}\right\} \tag{38}\]
über.

Wir wollen die drei in diesem Falle auftretenden Specialgesetze\Fn{Sie entsprechen in gewisser Weise dem Operationsgebiet, das in \Name{Schröder}'s \emph{Algebra der Logik} (Bd. 1, S. 291) als der \emph{identische Calcul} bezeichnet wird, im Gegensatze zu dem \emph{logischen Calcul}, dem unsere allgemeinen Dualgruppen entsprechen.} \(\mathfrak{a}''=\mathfrak{a}'\), \(\mathfrak{a}_2=\mathfrak{a}_1\), \(\mathfrak{d}'=\mathfrak{d}_1\), d. h. die Gesetze
\[(\mathfrak{c}+\mathfrak{a})-(\mathfrak{a}+\mathfrak{b})=\mathfrak{a}+(\mathfrak{b}-\mathfrak{c}), \quad (\mathfrak{c}-\mathfrak{a})+(\mathfrak{a}-\mathfrak{b})=\mathfrak{a}-(\mathfrak{b}+\mathfrak{c}), \tag{39}\]
\[(\mathfrak{b}+\mathfrak{c})-(\mathfrak{c}+\mathfrak{a})-(\mathfrak{a}+\mathfrak{b})=(\mathfrak{b}-\mathfrak{c})+(\mathfrak{c}-\mathfrak{a})+(\mathfrak{a}-\mathfrak{b}) \tag{40}\]
noch etwas näher betrachten und beweisen, dass, wenn in irgend einer Dualgruppe \(\mathfrak{J}\) ausser den Grundgesetzen (1), (2), (3) noch eins dieser Specialgesetze allgemein gilt, gewiss auch das Modulgesetz VIII und die beiden anderen Gesetze gelten. In der That folgt VIII (unter der Voraussetzung \(\mathfrak{d}<\mathfrak{m}\)) aus \((39')\) oder \((39'')\) oder (40), wenn man \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) resp. durch \(\mathfrak{m}\), \(\mathfrak{d}\), \(\mathfrak{p}\) oder \(\mathfrak{d}\), \(\mathfrak{m}\), \(\mathfrak{p}\) oder \(\mathfrak{p}\), \(\mathfrak{d}\), \(\mathfrak{m}\) ersetzt; mithin gelten in \(\mathfrak{J}\) auch alle Sätze (19) bis (26). Nimmt man nun an, es gelte das erste Specialgesetz \(\mathfrak{a}''=\mathfrak{a}'\), also auch \(\mathfrak{b}''=\mathfrak{b}'\), so folgt daraus das zweite \(\mathfrak{a}_2=\mathfrak{a}_1\) und das dritte \(\mathfrak{d}_1=\mathfrak{d}'\), weil zufolge \((21'')\), \((23'')\), \((22'')\), \((25'')\) resp. \(\mathfrak{a}_2=\mathfrak{a}-\mathfrak{b}'\), \(\mathfrak{a}_1=\mathfrak{a}-\mathfrak{b}''\), \(\mathfrak{d}_1=\mathfrak{a}'-\mathfrak{b}'\), \(\mathfrak{d}'=\mathfrak{a}''-\mathfrak{b}''\) ist. Ebenso folgt umgekehrt das erste Gesetz aus dem zweiten, weil \(\mathfrak{a}''=\mathfrak{a}+\mathfrak{b}_1\), \NFolio{M00}{387}\(\mathfrak{a}'=\mathfrak{a}+\mathfrak{b}_2\), und aus dem dritten, weil \(\mathfrak{a}''=\mathfrak{a}+\mathfrak{d}'\), \(\mathfrak{a}'=\mathfrak{a}+\mathfrak{d}_1\) ist. Hiermit ist unsere Behauptung offenbar erwiesen, und wir können jedes der drei äquivalenten Gesetze (39), (40) als das \emph{Idealgesetz} bezeichnen; jede Dualgruppe \(\mathfrak{J}\) vom Idealtypus ist auch eine Gruppe vom Modultypus, während umgekehrt, wie aus dem Beispiele der zweigliedrigen Moduln in \Go{de-M00-s2}{§ 2} erhellt, durchaus nicht jede Gruppe vom Modultypus auch den Idealtypus besitzt.~---

\Head{\SecMark{M00-s5}{§ 5. Das Kettengesetz in der Dualgruppe D}§ 5.}
\Head{Das Kettengesetz in der Dualgruppe \(\mathfrak{D}\).}
Die nun folgenden Betrachtungen sind dazu bestimmt, das Wesen des Modulgesetzes VIII noch tiefer zu ergründen und dessen Folgen für alle Dualgruppen \(\mathfrak{M}\) vom Modultypus zu entwickeln, durch welche diese sich unter den allgemeinen Dualgruppen \(\mathfrak{G}\) auszeichnen. Hierzu führen wir die folgenden, für \emph{jede} Dualgruppe \(\mathfrak{G}\) gültigen Benennungen ein. Ein Element \(\mathfrak{d}\) soll in \(\mathfrak{G}\) ein \emph{nächster Theiler}\Fn{Vergl. D. \Go{de-V94-s171}{§ 171}, S. 511, wo in der Anmerkung diese Benennung für die aus \emph{allen Moduln} bestehende Dualgruppe eingeführt ist.} des Elementes \(\mathfrak{m}\) heissen, wenn erstens \(\mathfrak{d}<\mathfrak{m}\), zweitens \(\mathfrak{d}\) verschieden von \(\mathfrak{m}\), also ein \emph{echter} Theiler von \(\mathfrak{m}\) ist, und wenn es drittens in \emph{dieser} Gruppe \(\mathfrak{G}\) ausser \(\mathfrak{d}\) und \(\mathfrak{m}\) kein Element giebt, das ein Theiler von \(\mathfrak{m}\) und zugleich ein Vielfaches von \(\mathfrak{d}\) ist; zugleich soll \(\mathfrak{m}\) ein \emph{nächstes Vielfaches} von \(\mathfrak{d}\) in \(\mathfrak{G}\) heissen. Nach dieser Erklärung ist es also, wie wir hervorheben müssen, sehr wohl möglich, dass ein Element \(\mathfrak{d}\), welches in \(\mathfrak{G}\) ein nächster Theiler des Elementes \(\mathfrak{m}\) ist, in einer grösseren Dualgruppe \(\mathfrak{H}\), welche ausser den Elementen von \(\mathfrak{G}\) noch andere Elemente enthält, zwar immer ein echter, aber doch kein nächster Theiler von \(\mathfrak{m}\) ist; so lange es sich aber nur um die Elemente einer einzigen bestimmten Gruppe \(\mathfrak{G}\) handelt, wollen wir unbedenklich den Zusatz „in \(\mathfrak{G}\)“ fortlassen.

Nehmen wir als Beispiel unsere aus drei beliebigen Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) erzeugte Gruppe \(\mathfrak{D}\) und setzen wir voraus, dass alle 28 Moduln dieser Gruppe \emph{verschieden} sind, so leuchtet ein, dass in den 48 ursprünglichen Theilbarkeiten (15) bis (18) sich alle und nur solche Paare von Moduln \(\mathfrak{d}\), \(\mathfrak{m}\) finden, von denen der eine \(\mathfrak{d}\) ein nächster Theiler des anderen \(\mathfrak{m}\) in \(\mathfrak{D}\) ist. Die vier Moduln \(\mathfrak{d}''''\), \(\mathfrak{d}'\), \(\mathfrak{d}_1\), \(\mathfrak{d}_4\) bilden aber für sich eine Dualgruppe \(\mathfrak{E}\), und jeder von ihnen ist in \(\mathfrak{E}\), aber nicht in \(\mathfrak{D}\), ein nächster Theiler des folgenden. Ebenso bilden die vier Moduln \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{a}'''\), \(\mathfrak{a}_3\) für sich eine Gruppe \(\mathfrak{A}\), und \(\mathfrak{b}\), \(\mathfrak{c}\) sind in \(\mathfrak{A}\), aber nicht in \(\mathfrak{D}\), nächste Vielfache von \(\mathfrak{a}'''\) und nächste Theiler von \(\mathfrak{a}_3\).

\NFolio{M00}{388}Unter einer \emph{Kette} der Dualgruppe \(\mathfrak{G}\) wollen wir eine endliche Folge von mindestens zwei Elementen in \(\mathfrak{G}\) verstehen, deren jedes ein nächster Theiler des nächstfolgenden Elementes ist; diese Elemente sollen die \emph{Glieder} der Kette, und das erste und letzte Glied sollen resp. der \emph{Anfang} und das \emph{Ende} der Kette heissen; die um eins verminderte Anzahl der Glieder nennen wir die \emph{Länge} der Kette. Wenn zwei Ketten denselben Anfang und dasselbe Ende haben, so mögen sie \emph{äquivalent} heissen, und wenn alle Glieder einer Kette \(\mathfrak{H}\) auch Glieder einer Kette \(\mathfrak{K}\) sind, so nennen wir \(\mathfrak{H}\) eine \emph{Theilkette} von \(\mathfrak{K}\).

Nehmen wir als Beispiel wieder unsere aus 28 verschiedenen Moduln bestehende Gruppe \(\mathfrak{D}\), so leuchtet ein, dass alle in ihr vorhandenen Ketten sich ebenfalls aus den Theilbarkeiten (15) bis (18) ergeben müssen. Wir wollen nur einige von ihnen betrachten. Es giebt zwei verschiedene äquivalente Ketten
\[\mathfrak{d}''''\mathfrak{b}'''\mathfrak{a}''\mathfrak{a}'\mathfrak{a}\text{ und }\mathfrak{d}''''\mathfrak{c}'''\mathfrak{a}''\mathfrak{a}'\mathfrak{a},\]
welche vom Anfang \(\mathfrak{d}''''\) zum Ende \(\mathfrak{a}\) führen, während acht verschiedene äquivalente Ketten
\[\begin{array}{ll} \mathfrak{d}''''\mathfrak{b}'''\mathfrak{a}''\mathfrak{a}'\mathfrak{a}_0, & \mathfrak{d}''''\mathfrak{c}'''\mathfrak{a}''\mathfrak{a}'\mathfrak{a}_0,\\ \mathfrak{d}''''\mathfrak{b}'''\mathfrak{a}''\mathfrak{d}'\mathfrak{a}_0, & \mathfrak{d}''''\mathfrak{c}'''\mathfrak{a}''\mathfrak{d}'\mathfrak{a}_0,\\ \mathfrak{d}''''\mathfrak{c}'''\mathfrak{b}''\mathfrak{d}'\mathfrak{a}_0, & \mathfrak{d}''''\mathfrak{a}'''\mathfrak{b}''\mathfrak{d}'\mathfrak{a}_0,\\ \mathfrak{d}''''\mathfrak{a}'''\mathfrak{c}''\mathfrak{d}'\mathfrak{a}_0, & \mathfrak{d}''''\mathfrak{b}'''\mathfrak{c}''\mathfrak{d}'\mathfrak{a}_0 \end{array}\]
den Anfang \(\mathfrak{d}''''\) und das Ende \(\mathfrak{a}_0\) haben. Man überzeugt sich ferner leicht, dass jede von \(\mathfrak{d}''''\) nach \(\mathfrak{d}_4\) führende Kette einen und nur einen der sechs Moduln \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{a}_0\), \(\mathfrak{b}_0\), \(\mathfrak{c}_0\) als Glied enthalten muss, und aus der Symmetrie der Gruppe \(\mathfrak{D}\) folgt, dass die Anzahl aller dieser verschiedenen äquivalenten Ketten \(=3\cdot 2^2+3\cdot 8^2=204\) ist; in diesen Ketten sind alle anderen als Theilketten enthalten.

Die wichtigste Erscheinung in dieser Modulgruppe \(\mathfrak{D}\) besteht aber darin, dass \emph{je zwei äquivalente Ketten auch dieselbe Gliederanzahl, also auch dieselbe Länge besitzen.} Um dieses \emph{Kettengesetz} in \(\mathfrak{D}\) thatsächlich nachzuweisen, vertheilen wir die 28 Moduln in neun verschiedenen\Sic{d065} \emph{Stufen} \(S_n\), wo \(n\) die ganzen Zahlen von \(-4\) bis \(+4\) durchläuft, und zwar soll bestehen die Stufe
\[\left\{\begin{array}{llllll} S_{-4} & \text{aus} & \mathfrak{d}'''', & S_4 & \text{aus} & \mathfrak{d}_4\\ S_{-3} & \text{„} & \mathfrak{a}''', \mathfrak{b}''', \mathfrak{c}''', & S_3 & \text{„} & \mathfrak{a}_3, \mathfrak{b}_3, \mathfrak{c}_3\\ S_{-2} & \text{„} & \mathfrak{a}'', \mathfrak{b}'', \mathfrak{c}'', & S_2 & \text{„} & \mathfrak{a}_2, \mathfrak{b}_2, \mathfrak{c}_2\\ S_{-1} & \text{„} & \mathfrak{d}', \mathfrak{a}', \mathfrak{b}', \mathfrak{c}', & S_1 & \text{„} & \mathfrak{d}_1, \mathfrak{a}_1, \mathfrak{b}_1, \mathfrak{c}_1\\ \multicolumn{6}{c}{S_0\text{ aus }\mathfrak{a}, \mathfrak{b}, \mathfrak{c}, \mathfrak{a}_0, \mathfrak{b}_0, \mathfrak{c}_0} \end{array}\right\}. \tag{41}\] \NFolio{M00}{389}Betrachtet man nun zwei beliebige aufeinander folgende Stufen \(S_{n-1}\) und \(S_n\), so lehrt ein Blick auf die Theilbarkeiten (15) bis (18), \emph{dass die nächsten Vielfachen eines beliebigen Elementes der Stufe \(S_{n-1}\) sämmtlich in der Stufe \(S_n\) enthalten sind}, woraus von selbst folgt, \emph{dass auch die nächsten Theiler eines beliebigen Elementes der Stufe \(S_n\) sämmtlich der Stufe \(S_{n-1}\) angehören.} Hat man sich hiervon überzeugt, so leuchtet die Wahrheit des obigen Kettengesetzes unmittelbar ein; denn, wenn der Anfang einer Kette in der Stufe \(S_m\), ihr Ende in der Stufe \(S_{m+n}\) liegt, so ist offenbar ihre \emph{Länge} \(=n\).

\Head{\SecMark{M00-s6}{§ 6. Beziehung zwischen dem Modul- und dem Kettengesetz}§ 6.}
\Head{Beziehung zwischen dem Modul- und dem Kettengesetz.}
Durch die Wahl der Bezeichnung in der Gruppe \(\mathfrak{D}\) von 28 Moduln erscheint das eben besprochene Kettengesetz so selbstverständlich, dass man versucht sein könnte zu glauben, es müsse in \emph{jeder} Dualgruppe herrschen. Um dieser Meinung sogleich entgegenzutreten, stellen wir folgenden Satz auf:

IX. Wenn in einer Dualgruppe \(\mathfrak{H}\) das Modulgesetz VIII nicht allgemein gilt, so ist in \(\mathfrak{H}\) eine aus fünf verschiedenen Elementen bestehende Dualgruppe \(\mathfrak{G}\) enthalten, in welcher weder das Modulgesetz noch das Kettengesetz gilt.

\Sp{Beweis}. Wir wollen zunächst den auch sonst nützlichen Satz beweisen, dass drei Elemente \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) einer beliebigen Dualgruppe \(\mathfrak{H}\), welche eine Theilbarkeit
\[\mathfrak{b}<\mathfrak{c}, \quad \mathfrak{b}+\mathfrak{c}=\mathfrak{b}, \quad \mathfrak{b}-\mathfrak{c}=\mathfrak{c}\]
darbieten, im Allgemeinen eine aus \emph{neun} Elementen bestehende Dualgruppe \(\mathfrak{H}'\) erzeugen; dieselbe enthält ausser \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) noch sechs Elemente, die wir wie in (11) und (13) durch
\[\begin{aligned} \mathfrak{b}_3&=\mathfrak{a}-\mathfrak{c}, & \mathfrak{c}'''&=\mathfrak{a}+\mathfrak{b},\\ \mathfrak{b}'''&=\mathfrak{a}+\mathfrak{c}, & \mathfrak{c}_3&=\mathfrak{a}-\mathfrak{b},\\ \mathfrak{b}_1&=\mathfrak{b}-(\mathfrak{a}+\mathfrak{c}), & \mathfrak{c}'&=\mathfrak{c}+(\mathfrak{a}-\mathfrak{b}) \end{aligned}\]
definiren. Zunächst ergeben sich die folgenden 11 \emph{ursprünglichen} Theilbarkeiten
\[\begin{aligned} \mathfrak{c}'''&<\mathfrak{b}, \mathfrak{b}'''; & \mathfrak{b}_3&>\mathfrak{c}, \mathfrak{c}_3,\\ \mathfrak{b}&<\mathfrak{b}_1; & \mathfrak{c}&>\mathfrak{c}',\\ \mathfrak{b}'''&<\mathfrak{a}, \mathfrak{b}_1; & \mathfrak{c}_3&>\mathfrak{a}, \mathfrak{c}',\\ \mathfrak{b}_1&<\mathfrak{c}'; & \mathfrak{c}'&>\mathfrak{b}_1, \end{aligned}\] \NFolio{M00}{390}deren letzte mit dem Satze VII in \Go{de-M00-s1}{§ 1} übereinstimmt, wenn dort die Elemente \(\mathfrak{p}\), \(\mathfrak{d}\), \(\mathfrak{m}\) resp. durch \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) ersetzt werden; die übrigen folgen mit Rücksicht auf \(\mathfrak{b}<\mathfrak{c}\) unmittelbar aus den Definitionen. Es giebt nur sechs Paare von Elementen, welche keine Theilbarkeit darbieten; die beiden Paare \(\mathfrak{a}\), \(\mathfrak{c}\) und \(\mathfrak{a}\), \(\mathfrak{b}\) erzeugen durch die Operationen \(\pm\) die oben definirten Elemente \(\mathfrak{b}_3\), \(\mathfrak{b}'''\), \(\mathfrak{c}'''\), \(\mathfrak{c}_3\); für die übrigen vier Paare ergiebt sich aus den Definitionen:
\[\begin{aligned} \mathfrak{b}+\mathfrak{b}'''&=\mathfrak{c}''', & \mathfrak{c}-\mathfrak{c}_3&=\mathfrak{b}_3,\\ \mathfrak{b}-\mathfrak{b}'''&=\mathfrak{b}_1, & \mathfrak{c}+\mathfrak{c}_3&=\mathfrak{c}', \end{aligned}\]
\[\mathfrak{a}+\mathfrak{c}'=\mathfrak{b}''', \quad \mathfrak{a}-\mathfrak{b}_1=\mathfrak{c}_3, \tag{42}\]
\[\mathfrak{a}+\mathfrak{b}_1=\mathfrak{b}''', \quad \mathfrak{a}-\mathfrak{c}'=\mathfrak{c}_3 \tag{43}\]
und zwar folgen die Sätze (43) aus den Sätzen (42) mit Rücksicht auf \(\mathfrak{b}_1<\mathfrak{c}'\), \(\mathfrak{b}'''<\mathfrak{b}_1\), \(\mathfrak{c}_3>\mathfrak{c}'\).

Hiermit ist bewiesen, dass die neun Elemente
\[\mathfrak{c}''', \mathfrak{b}, \mathfrak{b}''', \mathfrak{b}_1, \mathfrak{a}, \mathfrak{c}', \mathfrak{c}_3, \mathfrak{c}, \mathfrak{b}_3\]
wirklich eine in \(\mathfrak{H}\) enthaltene Dualgruppe \(\mathfrak{H}'\) bilden, und wir wollen ihre Constitution, weil sie für manche Untersuchungen wichtig ist, in der folgenden Tabelle darstellen.
\[\begin{array}{||c||c|c|c|c|c|c|c|c|c||c||} \hline\hline  & \mathfrak{c}''' & \mathfrak{b} & \mathfrak{b}''' & \mathfrak{b}_1 & \mathfrak{a} & \mathfrak{c}' & \mathfrak{c}_3 & \mathfrak{c} & \mathfrak{b}_3 & +\\ \hline\hline \mathfrak{c}''' &  & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}'''\\ \hline \mathfrak{b} & \mathfrak{b} &  & \mathfrak{c}''' & \mathfrak{b} & \mathfrak{c}''' & \mathfrak{b} & \mathfrak{b} & \mathfrak{b} & \mathfrak{b} & \mathfrak{b}\\ \hline \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}_1 &  & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}'''\\ \hline \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 &  & \mathfrak{b}''' & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1\\ \hline \mathfrak{a} & \mathfrak{a} & \mathfrak{c}_3 & \mathfrak{a} & \mathfrak{c}_3 &  & \mathfrak{b}''' & \mathfrak{a} & \mathfrak{b}''' & \mathfrak{a} & \mathfrak{a}\\ \hline \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}_3 &  & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}'\\ \hline \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 &  & \mathfrak{c}' & \mathfrak{c}_3 & \mathfrak{c}_3\\ \hline \mathfrak{c} & \mathfrak{c} & \mathfrak{c} & \mathfrak{c} & \mathfrak{c} & \mathfrak{b}_3 & \mathfrak{c} & \mathfrak{b}_3 &  & \mathfrak{c} & \mathfrak{c}\\ \hline \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 &  & \mathfrak{b}_3\\ \hline\hline - & \mathfrak{c}''' & \mathfrak{b} & \mathfrak{b}''' & \mathfrak{b}_1 & \mathfrak{a} & \mathfrak{c}' & \mathfrak{c}_3 & \mathfrak{c} & \mathfrak{b}_3 & \\ \hline\hline \end{array}\]

Das Durchschnittsfeld der Zeile \(\mathfrak{m}\) und der Spalte \(\mathfrak{n}\) enthält das Element \(\mathfrak{m}+\mathfrak{n}\) oder \(\mathfrak{m}-\mathfrak{n}\), je nachdem dieses Feld der rechten oberen oder der linken unteren Hälfte der Tabelle angehört; die Diagonalfelder, \NFolio{M00}{391}welche den Fällen \(\mathfrak{m}=\mathfrak{n}=\mathfrak{m}\pm\mathfrak{n}\) entsprechen, sind zur Erleichterung des Ueberblicks leer gelassen.

Wenn in der Dualgruppe \(\mathfrak{H}\) das Modulgesetz VIII herrscht, so ist \(\mathfrak{b}_1=\mathfrak{c}'\), und die durch \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) erzeugte Dualgruppe \(\mathfrak{H}'\) besteht also aus höchstens \emph{acht} Elementen. Dasselbe ergiebt sich aus der Constitution der oben betrachteten Gruppe \(\mathfrak{D}\) von 28 Moduln; denn aus der jetzigen Annahme \(\mathfrak{b}<\mathfrak{c}\) folgen leicht die 20 Identitäten
\[\begin{array}{cc} \multicolumn{2}{c}{\mathfrak{c}''=\mathfrak{c}'=\mathfrak{d}'=\mathfrak{a}_0=\mathfrak{b}_0=\mathfrak{c}_0=\mathfrak{d}_1=\mathfrak{b}_1=\mathfrak{b}_2,}\\ \mathfrak{a}'''=\mathfrak{b}''=\mathfrak{b}'=\mathfrak{b}; & \mathfrak{c}=\mathfrak{c}_1=\mathfrak{c}_2=\mathfrak{a}_3,\\ \mathfrak{b}'''=\mathfrak{a}''=\mathfrak{a}'; & \mathfrak{a}_1=\mathfrak{a}_2=\mathfrak{c}_3,\\ \mathfrak{d}''''=\mathfrak{c}'''; & \mathfrak{b}_3=\mathfrak{d}_4. \end{array}\]

Wenn aber, wie wir im Folgenden annehmen wollen, in der Dualgruppe \(\mathfrak{H}\) das Modulgesetzt\Sic{d066} VIII \emph{nicht} allgemein gilt, so dürfen wir voraussetzen, die obigen drei Elemente \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) seien mit Berücksichtigung der Bedingung \(\mathfrak{b}<\mathfrak{c}\) aus \(\mathfrak{H}\) so ausgewählt, dass \(\mathfrak{b}_1\) \emph{verschieden von} \(\mathfrak{c}'\), also \(\mathfrak{b}_1\) ein \emph{echter} Theiler von \(\mathfrak{c}'\) ist. Wir wollen nun zeigen, dass in diesem Falle die fünf Elemente
\[\mathfrak{b}''', \mathfrak{b}_1, \mathfrak{a}, \mathfrak{c}', \mathfrak{c}_3,\]
welche zufolge der mittleren 25 Felder der obigen Tabelle offenbar für sich eine Dualgruppe \(\mathfrak{G}\) bilden\Fn{Denn je zwei Elemente \(\mathfrak{m}\), \(\mathfrak{n}\) in \(\mathfrak{G}\) erzeugen zwei in \(\mathfrak{G}\) enthaltene Elemente \(\mathfrak{m}\pm\mathfrak{n}\), und ausserdem gelten die Grundgesetze (1), (2), (3) für alle Elemente der Dualgruppe \(\mathfrak{H}\), also auch für alle Elemente von \(\mathfrak{G}\). Dieser Schluss beruht also auf der \emph{Hypothese}, dass wirklich eine Dualgruppe \(\mathfrak{H}\) existirt, in welcher das Modulgesetz nicht allgemein gilt, und es bleibt daher immer noch zweifelhaft, ob diese Hypothese unseres durchaus richtigen Satzes IX an sich zulässig ist, weil sie vielleicht den Grundgesetzen (1), (2), (3) einer jeden Dualgruppe widersprechen könnte. Dieser Zweifel, welcher für den allgemeinen Begriff der Dualgruppe von Bedeutung ist, wird nur dadurch beseitigt, dass für das System \(\mathfrak{G}\), in welchem die Zeichen \(\pm\) durch die obige Tabelle und die Annahme der Gesetze (1) und (4) vollständig erklärt sind, auch die Gesetze (2) und (3) als identisch erfüllt nachgewiesen werden. Dies ist in \Go{de-Z97-s4}{§ 4} meiner in der Einleitung citirten Schrift (1897) wirklich geschehen; in der That geht die erste der beiden dort auf S. 14 angeführten Dualgruppen in unsere Gruppe \(\mathfrak{G}\) über, wenn man \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) resp. durch \(\mathfrak{c}'\), \(\mathfrak{a}\), \(\mathfrak{b}_1\), \(\mathfrak{b}'''\), \(\mathfrak{c}_3\) ersetzt. Der auf S. 17 daselbst gegebene Beweis besteht aber nicht in der unmittelbaren Verification aller Identitäten (2) und (3), sondern er beruht auf einer allgemeinen Transformation der Grundgesetze (1), (2), (3) in eine ganz andere Gestalt, in welcher die Operationen \(\pm\) selbst gar nicht mehr auftreten. Ich bemerke hierbei, dass für \emph{endliche} Dualgruppen \(\mathfrak{A}\) die dortige Eigenschaft VI auf S. 15 durch die folgende einfachere ersetzt werden kann: Für je zwei Dinge \(\alpha\), \(\beta\) in \(\mathfrak{A}\) giebt es mindestens ein Ding \(\mu_2\) in \(\mathfrak{A}\) von der Art, dass \(\alpha\), \(\beta\) beide in dem System \(\mu_2'\) enthalten sind.}, gewiss von einander \emph{verschieden} sind; \NFolio{M00}{392}hierbei stützen wir uns auf die Identitäten (42), (43) und auf die schon vorher aufgestellten Theilbarkeiten
\[\mathfrak{b}'''<\mathfrak{a}<\mathfrak{c}_3, \tag{44}\]
\[\mathfrak{b}'''<\mathfrak{b}_1<\mathfrak{c}'<\mathfrak{c}_3 \tag{45}\]
und behaupten zunächst, dass
\[\text{weder }\mathfrak{b}_1<\mathfrak{a}\text{ noch }\mathfrak{a}<\mathfrak{c}' \tag{46}\]
sein kann. Wäre nämlich \(\mathfrak{b}_1<\mathfrak{a}\), so würde aus \((43')\), \((42'')\), \((43'')\), \((42')\) der Reihe nach \(\mathfrak{b}_1=\mathfrak{b}'''\), \(\mathfrak{a}=\mathfrak{c}_3\), \(\mathfrak{c}'<\mathfrak{a}\), \(\mathfrak{c}'=\mathfrak{b}'''\), also auch \(\mathfrak{b}_1=\mathfrak{c}'\) folgen, und zu demselben Widerspruch mit unserer Voraussetzung würde die Annahme \(\mathfrak{a}<\mathfrak{c}'\) führen, weil hieraus nach \((43'')\), \((42')\), \((43')\), \((42'')\) sich \(\mathfrak{c}'=\mathfrak{c}_3\), \(\mathfrak{a}=\mathfrak{b}'''\), \(\mathfrak{a}<\mathfrak{b}_1\), \(\mathfrak{b}_1=\mathfrak{c}_3\) ergeben würde. Da ferner \(\mathfrak{b}_1<\mathfrak{c}'\) ist, so folgt aus (46) offenbar, dass keins der beiden Elemente \(\mathfrak{b}_1\), \(\mathfrak{c}'\) ein Theiler oder ein Vielfaches von \(\mathfrak{a}\) sein kann, und hieraus ergiebt sich weiter, dass in (44) und (45) nur \emph{echte} Theilbarkeiten auftreten; wäre nämlich \(\mathfrak{b}'''=\mathfrak{a}\) oder \(\mathfrak{a}=\mathfrak{c}_3\), so würde aus (45) entsprechend \(\mathfrak{a}<\mathfrak{c}'\) oder \(\mathfrak{b}_1<\mathfrak{a}\) folgen, und wäre \(\mathfrak{b}'''=\mathfrak{b}_1\) oder \(\mathfrak{c}'=\mathfrak{c}_3\), so würde aus (44) entsprechend \(\mathfrak{b}_1<\mathfrak{a}\) oder \(\mathfrak{a}<\mathfrak{c}'\) folgen, was Alles im Widerspruch mit (46) steht. Wir schliessen hieraus, dass alle fünf Elemente der Dualgruppe \(\mathfrak{G}\) wirklich von einander verschieden sind, weil auch jede der beiden Annahmen \(\mathfrak{a}=\mathfrak{b}_1\) oder \(\mathfrak{a}=\mathfrak{c}'\) durch (46) verboten ist.

In dieser Dualgruppe \(\mathfrak{G}\) gilt das \emph{Modulgesetz} VIII \emph{nicht}, denn sonst müsste, weil \(\mathfrak{b}_1<\mathfrak{c}'\) ist, auch \((\mathfrak{a}-\mathfrak{b}_1)+\mathfrak{c}'=(\mathfrak{a}+\mathfrak{c}')-\mathfrak{b}_1\) sein, während doch aus (42) folgt, dass
\[(\mathfrak{a}-\mathfrak{b}_1)+\mathfrak{c}'=\mathfrak{c}_3+\mathfrak{c}'=\mathfrak{c}'\text{ und }(\mathfrak{a}+\mathfrak{c}')-\mathfrak{b}_1=\mathfrak{b}'''-\mathfrak{b}_1=\mathfrak{b}_1\]
ist. Wir behaupten endlich, dass die drei Elemente \(\mathfrak{b}'''\), \(\mathfrak{a}\), \(\mathfrak{c}_3\) in (44) und ebenso die vier Elemente \(\mathfrak{b}'''\), \(\mathfrak{b}_1\), \(\mathfrak{c}'\), \(\mathfrak{c}_3\) in (45) eine \emph{Kette} in \(\mathfrak{G}\) bilden; wäre nämlich \(\mathfrak{b}'''\) kein \emph{nächster} Theiler von \(\mathfrak{a}\), oder \(\mathfrak{c}_3\) kein \emph{nächstes} Vielfaches von \(\mathfrak{a}\), so müsste mindestens eins der beiden anderen Elemente \(\mathfrak{b}_1\), \(\mathfrak{c}'\) ein Theiler oder ein Vielfaches von \(\mathfrak{a}\) sein, was, wie schon erwähnt, zufolge (46) unmöglich ist, und aus demselben Grunde folgt offenbar, dass auch die vier Elemente in (45) eine Kette bilden. Da nun beide Ketten denselben Anfang \(\mathfrak{b}'''\) und dasselbe Ende \(\mathfrak{c}_3\), aber verschiedene Länge besitzen, so gilt in der Gruppe \(\mathfrak{G}\) auch das \emph{Kettengesetz nicht.}

Den hiermit bewiesenen Satz IX können wir offenbar auch so aussprechen:

X. Wenn in einer Dualgruppe \(\mathfrak{H}\) und in allen ihren Theilgruppen das Kettengesetz gilt, so gilt in ihr auch das Modulgesetz.

Hierzu ist Folgendes wohl zu bemerken. Man könnte es vielleicht für erlaubt halten, die strenge Prämisse dieses Satzes dahin abzuschwächen, \NFolio{M00}{393}dass die Gültigkeit des Kettengesetzes nur für die Gruppe \(\mathfrak{H}\) selbst vorausgesetzt wird; von dieser irrigen Meinung wird man aber sogleich zurückkommen, wenn man sich erinnert, dass die Definitionen eines nächsten Theilers und einer Kette in \(\mathfrak{H}\) sich wesentlich auf die Betrachtung aller Elemente von \(\mathfrak{H}\) und nur dieser Elemente stützen (\Go{de-M00-s5}{§ 5}). Man kann sich in der That leicht überzeugen, dass das Kettengesetz in einer Dualgruppe \(\mathfrak{H}\) gültig und doch in einer Theilgruppe \(\mathfrak{G}\) von \(\mathfrak{H}\) ungültig sein kann. Das einfachste Beispiel dieser Erscheinung erhält man, wenn man zu den fünf verschiedenen Elementen \(\mathfrak{m}=\mathfrak{b}'''\), \(\mathfrak{b}_1\), \(\mathfrak{a}\), \(\mathfrak{c}'\), \(\mathfrak{c}_3\), aus denen die eben betrachtete Dualgruppe \(\mathfrak{G}\) besteht, noch ein von ihnen verschiedenes sechstes Element \(\mathfrak{n}\) hinzufügt und für dasselbe die Operationen \(\pm\) gemäss (4) und (1) durch \(\mathfrak{n}\pm\mathfrak{n}=\mathfrak{n}\), \(\mathfrak{m}\pm\mathfrak{n}=\mathfrak{n}\pm\mathfrak{m}\), und zwar im Einzelnen durch
\[\begin{aligned} \mathfrak{n}+\mathfrak{b}'''&=\mathfrak{b}''', & \mathfrak{n}+\mathfrak{b}_1&=\mathfrak{b}''', & \mathfrak{n}+\mathfrak{a}&=\mathfrak{a}, & \mathfrak{n}+\mathfrak{c}'&=\mathfrak{b}''', & \mathfrak{n}+\mathfrak{c}_3&=\mathfrak{n},\\ \mathfrak{n}-\mathfrak{b}'''&=\mathfrak{n}, & \mathfrak{n}-\mathfrak{b}_1&=\mathfrak{c}_3, & \mathfrak{n}-\mathfrak{a}&=\mathfrak{n}, & \mathfrak{n}-\mathfrak{c}'&=\mathfrak{c}_3, & \mathfrak{n}-\mathfrak{c}_3&=\mathfrak{c}_3, \end{aligned}\]
definirt. Die genaue Prüfung (vergl. die letzte Anmerkung) ergiebt dann, dass diese sechs Elemente wirklich eine Dualgruppe \(\mathfrak{H}\) bilden, und dass in derselben das Kettengesetz gilt, weil das einzige Paar äquivalenter verschiedener Ketten aus den beiden Ketten \(\mathfrak{b}'''\mathfrak{a}\mathfrak{n}\mathfrak{c}_3\) und \(\mathfrak{b}'''\mathfrak{b}_1\mathfrak{c}'\mathfrak{c}_3\) besteht, welche dieselbe Länge 3 besitzen.~---

Nennen wir jede Dualgruppe \(\mathfrak{M}\), in welcher das Modulgesetz VIII allgemein gilt, eine \emph{Modulgruppe}, auch wenn ihre Elemente keine Moduln sind, so wollen wir nun umgekehrt zeigen, dass in jeder solchen Gruppe auch das Kettengesetz gilt. Dies geschieht durch die folgende Reihe von Sätzen.

XI. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei beliebige Elemente einer Modulgruppe \(\mathfrak{M}\), so besteht zwischen der Gruppe aller derjenigen Elemente \(\mathfrak{b}'\) in \(\mathfrak{M}\), welche den Bedingungen
\[\mathfrak{a}+\mathfrak{b}<\mathfrak{b}'<\mathfrak{b} \tag{47}\]
genügen, und der Gruppe aller derjenigen Elemente \(\mathfrak{a}_1\) in \(\mathfrak{M}\), welche den Bedingungen
\[\mathfrak{a}<\mathfrak{a}_1<\mathfrak{a}-\mathfrak{b} \tag{48}\]
genügen, eine gegenseitige eindeutige Correspondenz, welche durch jede der beiden, wechselseitig aus einander folgenden Beziehungen
\[\mathfrak{a}_1=\mathfrak{a}-\mathfrak{b}', \tag{49}\]
\[\mathfrak{b}'=\mathfrak{b}+\mathfrak{a}_1 \tag{50}\]
ausgedrückt wird (D. \Go{de-V94-s169}{§ 169}, S. 499, Anmerkung).

\Sp{Beweis}. Unsere Behauptung besteht darin, dass aus (47) und (49) sich (48) und (50) ergiebt, und umgekehrt. Aus (47) folgt zunächst \NFolio{M00}{394}\(\mathfrak{a}-(\mathfrak{a}+\mathfrak{b})<\mathfrak{a}-\mathfrak{b}'<\mathfrak{a}-\mathfrak{b}\), was zufolge (3) und (49) mit (48) übereinstimmt, und da \(\mathfrak{b}'<\mathfrak{b}\) ist, so folgt nach dem Modulgesetz VIII auch \((\mathfrak{a}+\mathfrak{b})-\mathfrak{b}'=(\mathfrak{a}-\mathfrak{b}')+\mathfrak{b}\), was nach (47) und (49) mit (50) übereinstimmt. Umgekehrt folgt aus (48) und (50) zunächst \(\mathfrak{a}+\mathfrak{b}<\mathfrak{a}_1+\mathfrak{b}<(\mathfrak{a}-\mathfrak{b})+\mathfrak{b}\), also (47), und da \(\mathfrak{a}<\mathfrak{a}_1\) ist, so folgt nach dem Modulgesetz auch \((\mathfrak{a}-\mathfrak{b})+\mathfrak{a}_1=(\mathfrak{a}_1+\mathfrak{b})-\mathfrak{a}\), was zufolge (48) und (50) mit (49) übereinstimmt, w. z. b. w.

XII. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) Elemente einer Modulgruppe \(\mathfrak{M}\), und ist \(\mathfrak{a}+\mathfrak{b}\) ein nächster Theiler von \(\mathfrak{b}\), so ist \(\mathfrak{a}\) ein nächster Theiler von \(\mathfrak{a}-\mathfrak{b}\), und umgekehrt.

\Sp{Beweis}. Ist \(\mathfrak{a}+\mathfrak{b}\) ein nächster, also auch ein echter Theiler von \(\mathfrak{b}\), so folgt zunächst, dass \(\mathfrak{a}\) auch ein echter Theiler von \(\mathfrak{a}-\mathfrak{b}\) ist, weil aus \(\mathfrak{a}=\mathfrak{a}-\mathfrak{b}\) auch \(\mathfrak{a}+\mathfrak{b}=\mathfrak{b}\) folgen würde; genügt nun ein in \(\mathfrak{M}\) enthaltenes Element \(\mathfrak{a}_1\) den Bedingungen (48), so gehört auch das entsprechende Element \(\mathfrak{b}'\) in (50) der Gruppe \(\mathfrak{M}\) an, und da zugleich (47) und (49) gilt, so ist \emph{entweder} \(\mathfrak{b}'=\mathfrak{a}+\mathfrak{b}\), also \(\mathfrak{a}_1=(\mathfrak{a}+\mathfrak{b})-\mathfrak{a}=\mathfrak{a}\), \emph{oder} \(\mathfrak{b}'=\mathfrak{b}\), also \(\mathfrak{a}_1=\mathfrak{a}-\mathfrak{b}\); mithin ist wirklich \(\mathfrak{a}\) ein nächster Theiler von \(\mathfrak{a}-\mathfrak{b}\). Umgekehrt, wenn Letzteres der Fall, also \(\mathfrak{a}\) auch ein echter Theiler von \(\mathfrak{a}-\mathfrak{b}\) ist, so folgt zunächst, dass \(\mathfrak{a}+\mathfrak{b}\) auch ein echter Theiler von \(\mathfrak{b}\) ist, weil aus \(\mathfrak{a}+\mathfrak{b}=\mathfrak{b}\) auch \(\mathfrak{a}=\mathfrak{a}-\mathfrak{b}\) folgen würde; genügt nun ein in \(\mathfrak{M}\) enthaltenes Element \(\mathfrak{b}'\) den Bedingungen (47), so gehört auch das durch (49) definirte Element \(\mathfrak{a}_1\) der Gruppe \(\mathfrak{M}\) an, und da zugleich (48) und (50) gilt, so ist \emph{entweder} \(\mathfrak{a}_1=\mathfrak{a}\), also \(\mathfrak{b}'=\mathfrak{a}+\mathfrak{b}\), \emph{oder} \(\mathfrak{a}_1=\mathfrak{a}-\mathfrak{b}\), also \(\mathfrak{b}'=(\mathfrak{a}-\mathfrak{b})+\mathfrak{b}=\mathfrak{b}\); mithin ist wirklich \(\mathfrak{a}+\mathfrak{b}\) ein nächster Theiler von \(\mathfrak{b}\), w. z. b. w.

XIII. Ist \(\mathfrak{d}\) ein nächster Theiler von \(\mathfrak{m}\) in der Modulgruppe \(\mathfrak{M}\), und \(\mathfrak{p}\) ein beliebiges Element in \(\mathfrak{M}\), so ist \emph{entweder} \(\mathfrak{p}+\mathfrak{d}=\mathfrak{p}+\mathfrak{m}\) und \(\mathfrak{p}-\mathfrak{d}\) ein nächster Theiler von \(\mathfrak{p}-\mathfrak{m}\), \emph{oder} es ist \(\mathfrak{p}-\mathfrak{d}=\mathfrak{p}-\mathfrak{m}\) und \(\mathfrak{p}+\mathfrak{d}\) ein nächster Theiler von \(\mathfrak{p}+\mathfrak{m}\).

\Sp{Beweis}. Aus der Annahme \(\mathfrak{d}<\mathfrak{m}\) folgt nach dem Modulgesetz VIII, dass man ein Element \(\mathfrak{q}\) in der doppelten Form
\[\mathfrak{q}=(\mathfrak{p}+\mathfrak{m})-\mathfrak{d}=(\mathfrak{p}-\mathfrak{d})+\mathfrak{m}\]
definiren kann; dasselbe ist offenbar in \(\mathfrak{M}\) enthalten und genügt den Bedingungen \(\mathfrak{d}<\mathfrak{q}<\mathfrak{m}\), mithin muss, weil \(\mathfrak{d}\) ein nächster Theiler von \(\mathfrak{m}\) ist, einer und nur einer der beiden Fälle \(\mathfrak{q}=\mathfrak{d}\) oder \(\mathfrak{q}=\mathfrak{m}\) eintreten. Im \emph{ersten} Falle ist \(\mathfrak{d}=(\mathfrak{p}-\mathfrak{d})+\mathfrak{m}\), und da \(\mathfrak{p}+(\mathfrak{p}-\mathfrak{d})=\mathfrak{p}\) ist, so folgt hieraus \(\mathfrak{p}+\mathfrak{d}=\mathfrak{p}+\mathfrak{m}\); setzt man nun \(\mathfrak{a}=\mathfrak{p}-\mathfrak{d}\), \(\mathfrak{b}=\mathfrak{m}\), so wird \(\mathfrak{a}+\mathfrak{b}=\mathfrak{d}\), \(\mathfrak{a}-\mathfrak{b}=\mathfrak{p}-\mathfrak{d}-\mathfrak{m}=\mathfrak{p}-\mathfrak{m}\); es ist daher \(\mathfrak{a}+\mathfrak{b}\) ein nächster Theiler von \(\mathfrak{b}\), also nach dem vorigen Satze auch \(\mathfrak{p}-\mathfrak{d}\) ein nächster Theiler von \(\mathfrak{p}-\mathfrak{m}\). Im \emph{zweiten} Falle ist \(\mathfrak{m}=(\mathfrak{p}+\mathfrak{m})-\mathfrak{d}\), \NFolio{M00}{395}und da \(\mathfrak{p}-(\mathfrak{p}+\mathfrak{m})=\mathfrak{p}\) ist, so folgt \(\mathfrak{p}-\mathfrak{m}=\mathfrak{p}-\mathfrak{d}\); setzt man jetzt \(\mathfrak{a}=\mathfrak{d}\), \(\mathfrak{b}=\mathfrak{p}+\mathfrak{m}\), so wird \(\mathfrak{a}+\mathfrak{b}=\mathfrak{p}+\mathfrak{m}+\mathfrak{d}=\mathfrak{p}+\mathfrak{d}\), \(\mathfrak{a}-\mathfrak{b}=\mathfrak{m}\); es ist daher \(\mathfrak{a}\) ein uächster\Sic{d068} Theiler von \(\mathfrak{a}-\mathfrak{b}\), also nach dem vorigen Satze auch \(\mathfrak{p}+\mathfrak{d}\) ein nächster Theiler von \(\mathfrak{p}+\mathfrak{m}\), w. z. b. w.

XIV. Wenn ein Element \(\mathfrak{d}\) einer Modulgruppe \(\mathfrak{M}\) zwei verschiedene nächste Vielfache \(\mathfrak{a}\), \(\mathfrak{b}\) besitzt, so ist \(\mathfrak{a}+\mathfrak{b}=\mathfrak{d}\), und \(\mathfrak{a}-\mathfrak{b}\) ist ein nächstes Vielfaches von \(\mathfrak{a}\) und von \(\mathfrak{b}\). Besitzt ein Element \(\mathfrak{m}\) zwei verschiedene nächste Theiler \(\mathfrak{a}\), \(\mathfrak{b}\), so ist \(\mathfrak{a}-\mathfrak{b}=\mathfrak{m}\), und \(\mathfrak{a}+\mathfrak{b}\) ist ein nächster Theiler von \(\mathfrak{a}\) und von \(\mathfrak{b}\).

\Sp{Beweis}. Zufolge der \emph{ersten} Annahme ist \(\mathfrak{d}\) ein gemeinsamer Theiler von \(\mathfrak{a}\), \(\mathfrak{b}\), also auch ein Theiler vou\Sic{d067} \(\mathfrak{a}+\mathfrak{b}\), mithin
\[\mathfrak{d}<\mathfrak{a}+\mathfrak{b}<\mathfrak{a}, \quad \mathfrak{d}<\mathfrak{a}+\mathfrak{b}<\mathfrak{b};\]
wäre nun \(\mathfrak{a}+\mathfrak{b}\) verschieden von \(\mathfrak{d}\), so müsste, weil \(\mathfrak{d}\) ein nächster Theiler von \(\mathfrak{a}\) und von \(\mathfrak{b}\) ist, \(\mathfrak{a}+\mathfrak{b}=\mathfrak{a}\) und zugleich \(\mathfrak{a}+\mathfrak{b}=\mathfrak{b}\), also auch \(\mathfrak{a}=\mathfrak{b}\) sein, was unserer Annahme widerspricht; mithin ist \(\mathfrak{a}+\mathfrak{b}=\mathfrak{d}\) ein nächster Theiler von \(\mathfrak{a}\) und \(\mathfrak{b}\), woraus nach XII folgt, dass \(\mathfrak{b}\) und \(\mathfrak{a}\) nächste Theiler von \(\mathfrak{a}-\mathfrak{b}\) sind. Zufolge der \emph{zweiten} Annahme ist \(\mathfrak{m}\) ein gemeinsames Vielfaches von \(\mathfrak{a}\), \(\mathfrak{b}\), also auch ein Vielfaches von \(\mathfrak{a}-\mathfrak{b}\), mithin
\[\mathfrak{a}<\mathfrak{a}-\mathfrak{b}<\mathfrak{m}, \quad \mathfrak{b}<\mathfrak{a}-\mathfrak{b}<\mathfrak{m};\]
wäre nun \(\mathfrak{a}-\mathfrak{b}\) verschieden von \(\mathfrak{m}\), so müsste, weil \(\mathfrak{a}\) und \(\mathfrak{b}\) nächste Theiler von \(\mathfrak{m}\) sind, \(\mathfrak{a}-\mathfrak{b}=\mathfrak{a}=\mathfrak{b}\) sein, was unserer Annahme widerspricht; mithin ist \(\mathfrak{a}-\mathfrak{b}=\mathfrak{m}\) ein nächstes Vielfaches von \(\mathfrak{a}\) und \(\mathfrak{b}\), woraus nach XII folgt, dass \(\mathfrak{a}+\mathfrak{b}\) ein nächster Theiler von \(\mathfrak{b}\) und \(\mathfrak{a}\) ist, w. z. b. w.

Um alle wesentlich verschiedenen Beispiele zu diesem Satze zu finden, welche unsere obige Gruppe \(\mathfrak{D}\) von 28 verschiedenen Moduln darbietet, braucht man nur die \emph{letzten} Sätze in (19) bis (26) mit den Theilbarkeiten in (15) bis (18) zu vergleichen; so erhält man
\[\begin{aligned} \mathfrak{a}'''+\mathfrak{b}'''&=\mathfrak{d}'''', & \mathfrak{a}'''-\mathfrak{b}'''&=\mathfrak{c}'',\\ \mathfrak{a}''+\mathfrak{b}''&=\mathfrak{c}''', & \mathfrak{a}''-\mathfrak{b}''&=\mathfrak{d}',\\ \mathfrak{a}'+\mathfrak{d}'&=\mathfrak{a}'', & \mathfrak{a}'-\mathfrak{d}'&=\mathfrak{a}_0,\\ \mathfrak{a}_0+\mathfrak{b}_0&=\mathfrak{d}', & \mathfrak{a}_0-\mathfrak{b}_0&=\mathfrak{d}_1,\\ \mathfrak{a}+\mathfrak{a}_0&=\mathfrak{a}', & \mathfrak{a}-\mathfrak{a}_0&=\mathfrak{a}_1,\\ \mathfrak{a}_1+\mathfrak{d}_1&=\mathfrak{a}_0, & \mathfrak{a}_1-\mathfrak{d}_1&=\mathfrak{a}_2,\\ \mathfrak{a}_2+\mathfrak{b}_2&=\mathfrak{d}_1, & \mathfrak{a}_2-\mathfrak{b}_2&=\mathfrak{c}_3,\\ \mathfrak{a}_3+\mathfrak{b}_3&=\mathfrak{c}_2, & \mathfrak{a}_3-\mathfrak{b}_3&=\mathfrak{d}_4. \end{aligned}\]

Wir wollen ferner bemerken, dass die im \emph{ersten} Theile des Satzes aufgestellte Behauptung \(\mathfrak{a}+\mathfrak{b}=\mathfrak{d}\) offenbar für \emph{jede} Dualgruppe gilt, \NFolio{M00}{396}während die auf \(\mathfrak{a}-\mathfrak{b}\) bezügliche Behauptung wesentlich auf der Voraussetzung des Modulgesetzes beruht; betrachten wir z. B. die Dualgruppe \(\mathfrak{G}\), welche wir bei dem Beweise des Satzes IX gebildet haben, so sind die beiden Elemente \(\mathfrak{a}\), \(\mathfrak{b}_1\) nächste Vielfache von \(\mathfrak{b}'''=\mathfrak{a}+\mathfrak{b}_1\), aber nur \(\mathfrak{a}\), nicht \(\mathfrak{b}_1\), ist ein nächster Theiler von \(\mathfrak{c}_3=\mathfrak{a}-\mathfrak{b}_1\). Ebenso gilt im \emph{zweiten} Theile nur die Behauptung \(\mathfrak{a}-\mathfrak{b}=\mathfrak{m}\) allgemein für \emph{jede} Dualgruppe, während die auf \(\mathfrak{a}+\mathfrak{b}\) bezügliche wieder auf dem Modulgesetz beruht.

XV. Wenn in der Modulgruppe \(\mathfrak{M}\) eine Kette \(\mathfrak{K}\) aus den \(n+1\) Gliedern
\[\mathfrak{k}_0\mathfrak{k}_1\mathfrak{k}_2\cdots\mathfrak{k}_{n-1}\mathfrak{k}_n \tag{51}\]
besteht, und wenn ein Element \(\mathfrak{p}\) der Gruppe \(\mathfrak{M}\) den Bedingungen
\[\mathfrak{k}_0<\mathfrak{p}<\mathfrak{k}_n \tag{52}\]
genügt, so giebt es in \(\mathfrak{M}\) mindestens eine mit \(\mathfrak{K}\) äquivalente Kette \(\mathfrak{P}\), in welcher das Glied \(\mathfrak{p}\) auftritt.

\Sp{Beweis}. Durchläuft \(\mathfrak{k}\) alle Elemente der Kette \(\mathfrak{K}\), und bildet man alle Elemente \(\mathfrak{p}\pm\mathfrak{k}\), so erhält man zufolge (52) die beiden Reihen
\[\mathfrak{p}+\mathfrak{k}_0=\mathfrak{k}_0, \mathfrak{p}+\mathfrak{k}_1\cdots\mathfrak{p}+\mathfrak{k}_{n-1}, \mathfrak{p}+\mathfrak{k}_n=\mathfrak{p}, \tag{53}\]
\[\mathfrak{p}-\mathfrak{k}_0=\mathfrak{p}, \mathfrak{p}-\mathfrak{k}_1\cdots\mathfrak{p}-\mathfrak{k}_{n-1}, \mathfrak{p}-\mathfrak{k}_n=\mathfrak{k}_n. \tag{54}\]
Sieht man die zweite als eine Fortsetzung der ersten an, so entsteht eine Gesammtreihe \(\mathfrak{P}'\), in welcher offenbar jedes Element ein Theiler des folgenden ist. Sind zwei solche auf einander folgende Elemente \emph{verschieden}, so folgt aus dem Satze XIII, dass das erste ein \emph{nächster} Theiler des folgenden ist; behält man daher von mehreren \emph{gleichen} auf einander folgenden Elementen immer nur eins bei, so entsteht aus \(\mathfrak{P}'\) eine \emph{Kette} \(\mathfrak{P}\), deren Anfang \(=\mathfrak{k}_0\), deren Ende \(=\mathfrak{k}_n\) ist, und in welcher das Glied \(\mathfrak{p}\) auftritt, w. z. b. w.

\Sp{Zusatz}. Diese Kette \(\mathfrak{P}\) hat \emph{dieselbe Länge \(n\)} wie \(\mathfrak{K}\). Um dies zu beweisen, vertheilen wir die \(n\) Indices \(0\), \(1\), \(2\cdots(n-1)\) in zwei getrennte Classen, deren erste alle diejenigen \(p\) Indices \(r\) enthält, für welche \(\mathfrak{p}+\mathfrak{k}_r\) verschieden von \(\mathfrak{p}+\mathfrak{k}_{r+1}\) wird, während die zweite Classe aus allen übrigen \(q\) Indices \(s\) besteht, für welche also \(\mathfrak{p}+\mathfrak{k}_s=\mathfrak{p}+\mathfrak{k}_{s+1}\) ist; dann ist \(p+q=n\), und offenbar ist \(p+1\) die Anzahl aller verschiedenen, in der Reihe (53) enthaltenen Elemente. Aus dem Satze XIII (welcher bei dem vorhergehenden Beweise von XV nur theilweise benutzt ist) folgt aber, dass gleichzeitig \(\mathfrak{p}-\mathfrak{k}_r=\mathfrak{p}-\mathfrak{k}_{r+1}\), und dass \(\mathfrak{p}-\mathfrak{k}_s\) verschieden von \(\mathfrak{p}-\mathfrak{k}_{s+1}\) ist; mithin ist \(q+1\) die Anzahl aller verschiedenen, in der Reihe (54) enthaltenen Elemente. Da ferner \(\mathfrak{p}\) das einzige Element ist, welches in beiden Reihen zugleich auftritt, so ist die Anzahl aller in der Kette \(\mathfrak{P}\) enthaltenen Elemente \(=(p+1)+(q+1)-1=n+1\), w. z. b. w.

\NFolio{M00}{397}Bezeichnet man die auf einander folgenden Elemente dieser Kette \(\mathfrak{P}\) mit
\[\mathfrak{p}_0\mathfrak{p}_1\cdots\mathfrak{p}_{n-1}\mathfrak{p}_n,\]
so ist \(\mathfrak{p}_0=\mathfrak{k}_0\), \(\mathfrak{p}_n=\mathfrak{k}_n\), und zugleich leuchtet aus der Bedeutung von \(p\) ein, dass \(\mathfrak{p}_p=\mathfrak{p}\) ist.

Um diese durch ein Element \(\mathfrak{p}\) bewirkte Transformation einer Kette \(\mathfrak{K}\) in eine äquivalente Kette \(\mathfrak{P}\) durch Beispiele zu erläutern, kehren wir zu der oben behandelten, aus 28 verschiedenen Moduln bestehenden Gruppe \(\mathfrak{D}\) zurück und betrachten die aus neun Elementen
\[\mathfrak{d}''''\mathfrak{b}'''\mathfrak{a}''\mathfrak{a}'\mathfrak{a}\mathfrak{a}_1\mathfrak{a}_2\mathfrak{b}_3\mathfrak{d}_4\]
bestehende Kette \(\mathfrak{K}\) von der Länge acht. Wählen wir \(\mathfrak{p}=\mathfrak{c}'\), so bestehen die beiden Reihen (53), (54) aus den Elementen
\[\begin{array}{lllllllll} \mathfrak{d}'''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{c}'' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}'\\ \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}_0 & \mathfrak{d}_1 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{b}_3 & \mathfrak{d}_4 \end{array}\]
und die Kette \(\mathfrak{P}\) wird
\[\mathfrak{d}''''\mathfrak{b}'''\mathfrak{c}''\mathfrak{c}'\mathfrak{c}_0\mathfrak{d}_1\mathfrak{a}_2\mathfrak{b}_3\mathfrak{d}_4;\]
zugleich ist \(p=3\), \(q=5\). Wählen wir aber \(\mathfrak{p}=\mathfrak{b}\) und dieselbe Kette \(\mathfrak{K}\), so bestehen die beiden Reihen (53), (54) aus den Elementen
\[\begin{array}{lllllllll} \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}\\ \mathfrak{b} & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_2 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{d}_4 & \mathfrak{d}_4 \end{array}\]
und die Kette \(\mathfrak{P}\) wird
\[\mathfrak{d}''''\mathfrak{c}'''\mathfrak{b}''\mathfrak{b}'\mathfrak{b}\mathfrak{b}_1\mathfrak{b}_2\mathfrak{c}_3\mathfrak{d}_4;\]
zugleich ist \(p=q=4\).

Aus den beiden vorhergehenden Sätzen XIV und XV ergiebt sich nun leicht das \emph{Kettengesetz}, d. h. der Satz

XVI. In jeder Modulgruppe \(\mathfrak{M}\) haben je zwei äquivalente Ketten dieselbe Länge.

\Sp{Beweis}. Um die Methode der vollständigen Induction anzuwenden, sprechen wir den zu beweisenden Satz so aus: Wenn eine Kette \(\mathfrak{K}\) der Modulgruppe \(\mathfrak{M}\) die Länge \(m\) hat, so hat jede mit \(\mathfrak{K}\) äquivalente Kette \(\mathfrak{H}\) dieselbe Länge \(m\). Die Wahrheit dieses Satzes für den Fall \(m=1\) ergiebt sich daraus, dass eine Kette \(\mathfrak{K}\) von der Länge 1 nur mit sich selbst äquivalent ist; besteht nämlich \(\mathfrak{K}\) aus den beiden Elementen \(\mathfrak{a}\), \(\mathfrak{b}\), so ist \(\mathfrak{a}\) ein nächster Theiler \Sic{d069}\(\mathfrak{b}\), und da jedes Element \(\mathfrak{h}\) einer Kette \(\mathfrak{K}\)\Sic{d070} ein Vielfaches von ihrem Anfang und zugleich ein Theiler von ihrem Ende ist, so muss, wenn \(\mathfrak{H}\) mit \(\mathfrak{K}\) äquivalent ist, \(\mathfrak{a}<\mathfrak{h}<\mathfrak{b}\), mithin \(\mathfrak{h}=\mathfrak{a}\) oder \(\mathfrak{h}=\mathfrak{b}\) sein, woraus die Identität von \(\mathfrak{H}\) und \(\mathfrak{K}\) folgt. Nach dem Wesen der Inductionsmethode machen wir nun die \emph{Hypothese}, dass, wenn \(n\) eine bestimmte natürliche Zahl bedeutet, unser Satz schon für jede Kette \(\mathfrak{K}\) bewiesen sei, deren Länge \(m=n\) ist, und haben zu zeigen, dass er dann \NFolio{M00}{398}gewiss auch für jede Kette \(\mathfrak{K}\) gelten muss, deren Länge \(m=n+1\) ist. Es sei also \(\mathfrak{K}\) eine aus den Gliedern
\[\mathfrak{a}\mathfrak{k}_1\mathfrak{k}_2\cdots\mathfrak{k}_{n-1}\mathfrak{k}_n\mathfrak{b}\]
bestehende Kette von der Länge \(n+1\), und irgend eine mit \(\mathfrak{K}\) äquivalente Kette \(\mathfrak{H}\) möge aus den \(e+2\) Gliedern
\[\mathfrak{a}\mathfrak{h}_1\mathfrak{h}_2\cdots\mathfrak{h}_{e-1}\mathfrak{h}_e\mathfrak{b}\]
bestehen; wir sollen beweisen, dass \(e=n\) ist. Unterdrücken wir in beiden Ketten \(\mathfrak{K}\), \(\mathfrak{H}\) den gemeinsamen Anfang \(\mathfrak{a}\), so entsteht aus \(\mathfrak{K}\) eine Theilkette \(\mathfrak{K}_1\) von der Länge \(n\), deren Anfang und Ende resp. die Elemente \(\mathfrak{k}_1\), \(\mathfrak{b}\) sind, und ebenso entspringt aus \(\mathfrak{H}\) eine Theilkette \(\mathfrak{H}_1\) von der Länge \(e\), deren Anfang und Ende resp. die Elemente \(\mathfrak{h}_1\), \(\mathfrak{b}\) sind. Falls nun \(\mathfrak{k}_1=\mathfrak{h}_1\) ist, so sind diese beiden Ketten \(\mathfrak{K}_1\), \(\mathfrak{H}_1\) äquivalent, und da die Länge der ersteren \(=n\) ist, so muss nach unserer Hypothese auch \(\mathfrak{H}_1\) dieselbe Länge haben, woraus wirklich \(e=n\) folgt. Im entgegengesetzten Falle, wenn die beiden Elemente \(\mathfrak{k}_1\), \(\mathfrak{h}_1\) \emph{verschieden} sind, schliessen wir aus dem Satze XIV, dass sie als nächste Vielfache desselben Elementes \(\mathfrak{a}\) auch \emph{nächste} Theiler desselben Elementes \(\mathfrak{k}_1-\mathfrak{h}_1\) sind, das wir mit \(\mathfrak{p}\) bezeichnen wollen. Da \(\mathfrak{k}_1\) und \(\mathfrak{h}_1\) auch Theiler desselben Elementes \(\mathfrak{b}\) sind, so genügt \(\mathfrak{p}\) offenbar den Bedingungen \(\mathfrak{k}_1<\mathfrak{p}<\mathfrak{b}\), und folglich giebt es nach dem Satze XV eine mit \(\mathfrak{K}_1\) äquivalente Kette \(\mathfrak{P}\), in welcher \(\mathfrak{p}\) als Glied auftritt, und welche nach unserer Hypothese dieselbe Länge \(n\) besitzen muss wie \(\mathfrak{K}_1\) (das Letztere würde auch aus dem \emph{Zusatze} zu XV folgen, den wir aber bei diesem Beweise nicht zu benutzen brauchen). Da ferner, wie schon bemerkt, \(\mathfrak{k}_1\) ein nächster Theiler von \(\mathfrak{p}\) ist, so muss in dieser Kette \(\mathfrak{P}\) das Glied \(\mathfrak{p}\) unmittelbar auf \(\mathfrak{k}_1\) folgen; die Kette \(\mathfrak{P}\) hat daher die Form
\[\mathfrak{k}_1\mathfrak{p}\cdots\mathfrak{b}.\]
Nun ist, wie oben bemerkt, auch \(\mathfrak{h}_1\) ein nächster Theiler von \(\mathfrak{p}\); ersetzen wir daher den Anfang \(\mathfrak{k}_1\) der Kette \(\mathfrak{P}\) durch \(\mathfrak{h}_1\), so entsteht abermals eine \emph{Kette}
\[\mathfrak{h}_1\mathfrak{p}\cdots\mathfrak{b},\]
welche dieselbe Länge \(n\) besitzt wie \(\mathfrak{P}\) und mit der Kette \(\mathfrak{H}_1\) äquivalent ist; nach unserer Hypothese muss daher die Länge \(e\) dieser Kette \(\mathfrak{H}_1\) ebenfalls \(=n\) sein, w. z. b. w.

\Head{\SecMark{M00-s7}{§ 7. Stufen in endlichen Modulgruppen}§ 7.}
\Head{Stufen in endlichen Modulgruppen.}
Nachdem durch die Sätze X und XVI die Beziehung zwischen dem Modulgesetze und dem Kettengesetze nachgewiesen ist, fügen wir noch einige Bemerkungen über \emph{endliche Modulgruppen} hinzu, deren Beweise der \NFolio{M00}{399}Leser leicht finden wird. Unter den Elementen \(\mathfrak{m}\) einer solchen Gruppe \(\mathfrak{M}\) giebt es offenbar ein und nur ein Element \(\mathfrak{p}\), welches ein Theiler von allen \(\mathfrak{m}\), und ebenso giebt es ein und nur ein Element \(\mathfrak{q}\), welches ein Vielfaches von allen \(\mathfrak{m}\) ist. Wenn \(\mathfrak{m}\) verschieden von \(\mathfrak{q}\) ist, so giebt es in \(\mathfrak{M}\) mindestens ein nächstes Vielfaches von \(\mathfrak{m}\), und wenn \(\mathfrak{m}\) verschieden von \(\mathfrak{p}\) ist, so giebt es in \(\mathfrak{M}\) mindestens einen nächsten Theiler von \(\mathfrak{m}\). Wenn ferner \(\mathfrak{a}\) ein echter Theiler von \(\mathfrak{b}\) ist, so giebt es immer mindestens eine Kette, deren Anfang \(\mathfrak{a}\), und deren Ende \(\mathfrak{b}\) ist. Hierauf können wir alle Elemente der Gruppe \(\mathfrak{M}\) in eine Reihe getrennter, auf einander folgender \emph{Stufen} \(S\) eintheilen; die unterste oder niedrigste Stufe soll aus dem einzigen Element \(\mathfrak{p}\) bestehen, und diese Stufe wollen wir mit \(S_p\) bezeichnen, wo \(p\) eine beliebig gewählte ganze rationale Zahl ist; wenn ferner \(\mathfrak{m}\) ein von \(\mathfrak{p}\) verschiedenes Element, also ein echtes Vielfaches von \(\mathfrak{p}\) ist, und wenn \(h\) die gemeinsame Länge aller Ketten bedeutet, deren Anfang \(\mathfrak{p}\) und deren Ende \(\mathfrak{m}\) ist, so nennen wir die Summe \(m=p+h\) die \emph{Stufenzahl} von \(\mathfrak{m}\) und nehmen \(\mathfrak{m}\) in die Stufe \(S_m\) auf; ebenso nennen wir \(p\) die Stufenzahl des Elementes \(\mathfrak{p}\); ist \(k\) die Länge aller von \(\mathfrak{p}\) nach \(\mathfrak{q}\) führenden Ketten, und \(q=p+k\), so besteht die oberste oder höchste Stufe \(S_q\) offenbar aus dem einzigen Elemente \(\mathfrak{q}\), und \(k+1\) ist die Anzahl aller verschiedenen Stufen. Ist \(\mathfrak{m}\) ein Element der Stufe \(S_m\), und \(m<q\), so finden sich alle nächsten Vielfachen von \(\mathfrak{m}\) in der Stufe \(S_{m+1}\), und wenn \(m>p\) ist, so finden sich alle nächsten Theiler von \(\mathfrak{m}\) in der Stufe \(S_{m-1}\). Bezeichnet man die Stufenzahl \(m\) des Elementes \(\mathfrak{m}\) allgemein mit \(s(\mathfrak{m})\), so gilt für je zwei Elemente \(\mathfrak{a}\), \(\mathfrak{b}\) der Satz
\[s(\mathfrak{a})+s(\mathfrak{b})=s(\mathfrak{a}+\mathfrak{b})+s(\mathfrak{a}-\mathfrak{b}), \tag{55}\]
dessen Beweis wir ausführen wollen. Falls eins der beiden Elemente, z. B. \(\mathfrak{a}\) ein Theiler des andern \(\mathfrak{b}\) ist, so leuchtet der Satz von selbst ein, weil dann \(\mathfrak{a}+\mathfrak{b}=\mathfrak{a}\), \(\mathfrak{a}-\mathfrak{b}=\mathfrak{b}\) ist. Wenn aber keins der beiden Elemente durch das andere theilbar, also \(\mathfrak{a}+\mathfrak{b}\) ein echter Theiler von \(\mathfrak{b}\) ist, so giebt es mindestens eine von \(\mathfrak{a}+\mathfrak{b}\) nach \(\mathfrak{b}\) führende Kette \(\mathfrak{N}\), und wenn \(n\) ihre Länge bedeutet, so ist offenbar \(s(\mathfrak{b})=s(\mathfrak{a}+\mathfrak{b})+n\); da nun jedes Element \(\mathfrak{b}'\) dieser Kette den Bedingungen \(\mathfrak{a}+\mathfrak{b}<\mathfrak{b}'<\mathfrak{b}\) genügt, so ist immer \(\mathfrak{a}+\mathfrak{b}'=\mathfrak{a}+\mathfrak{b}\); sind daher \(\mathfrak{d}\), \(\mathfrak{m}\) irgend zwei auf einander folgende Glieder dieser Kette, so ist auch \(\mathfrak{a}+\mathfrak{d}=\mathfrak{a}+\mathfrak{m}\), woraus nach Satz XIII folgt, dass \(\mathfrak{a}-\mathfrak{d}\) ein nächster Theiler von \(\mathfrak{a}-\mathfrak{m}\) ist; mithin bilden die \(n+1\) Elemente \(\mathfrak{a}_1=\mathfrak{a}-\mathfrak{b}'\) eine Kette, deren Anfang \(\mathfrak{a}-(\mathfrak{a}+\mathfrak{b})=\mathfrak{a}\), und deren Ende \(\mathfrak{a}-\mathfrak{b}\) ist; hieraus folgt offenbar, dass \(s(\mathfrak{a}-\mathfrak{b})=s(\mathfrak{a})+n\) ist, und wenn man hiermit das obige Resultat \(s(\mathfrak{b})=s(\mathfrak{a}+\mathfrak{b})+n\) verbindet, so ergiebt sich der zu beweisende Satz (55), dessen Zusammenhang mit dem Satze XI einleuchtet.

\NFolio{M00}{400}Alles dies bestätigt sich an dem früher behandelten Beispiele der aus 28 verschiedenen Moduln bestehenden Gruppe \(\mathfrak{D}\); hier ist \(\mathfrak{p}=\mathfrak{d}''''\), \(\mathfrak{q}=\mathfrak{d}_4\), \(k=8\), und da wir in (41) die Zahl \(p=-4\) gewählt haben, so ist \(q=+4\). Doch muss man nicht glauben, dass die \emph{Symmetrie}, welche hier in dem Bau von je zwei, gleichweit vom Anfang und Ende entfernten Stufen \(S_{\pm m}\) auftritt, eine allgemeine Eigenschaft aller Modulgruppen \(\mathfrak{M}\) ist. Es bilden z. B. die in dieser Gruppe enthaltenen fünf Elemente \(\mathfrak{d}_1\), \(\mathfrak{b}_2\), \(\mathfrak{c}_2\), \(\mathfrak{a}_3\), \(\mathfrak{d}_4\) für sich eine Modulgruppe mit vier Stufen \(S'\), von denen
\[\begin{array}{lll} S_1' & \text{aus} & \mathfrak{d}_1,\\ S_2' & \text{„} & \mathfrak{b}_2, \mathfrak{c}_2,\\ S_3' & \text{„} & \mathfrak{a}_3,\\ S_4' & \text{„} & \mathfrak{d}_4 \end{array}\]
besteht; die vier ersten Elemente bilden für sich eine symmetrische Modulgruppe mit den drei Stufen \(S_1'\), \(S_2'\), \(S_3'\)\Sic{d072} aber diese Symmetrie wird durch das Hinzutreten des fünften Elementes \(\mathfrak{d}_4\) gestört.

\Head{\SecMark{M00-s8}{§ 8. Beziehung zwischen dem Modulgesetz und dem Symbol (m, n)}§ 8.}
\Head{Beziehung zwischen dem Modulgesetz und dem Symbol \((\mathfrak{m}, \mathfrak{n})\).}
Wir wollen nun noch den Zusammenhang besprechen, welcher zwischen dem Modulgesetz VIII und den Symbolgesetzen (27), (28), (32) besteht. Wir haben die letzteren schon in \Go{de-M00-s3}{§ 3} durch die Bemerkung vervollständigt, dass nach der Bedeutung, welche das Symbol \((\mathfrak{m}, \mathfrak{n})\) in der Modultheorie besitzt, aus der Theilbarkeit \(\mathfrak{m}>\mathfrak{d}\) immer \((\mathfrak{m}, \mathfrak{d})=1\) folgt; wir fügen jetzt noch hinzu, dass zufolge derselben Bedeutung auch umgekehrt aus \((\mathfrak{m}, \mathfrak{d})=1\) immer die Theilbarkeit \(\mathfrak{m}>\mathfrak{d}\) folgt, dass also die beiden Aussagen
\[(\mathfrak{m}, \mathfrak{d})=1\text{ und }\mathfrak{m}>\mathfrak{d} \tag{56}\]
völlig \emph{gleichbedeutend} sind (D. \Go{de-V94-s171}{§ 171}, S. 510).

Nehmen wir nun an, in irgend einer Dualgruppe \(\mathfrak{H}\) entspreche je zwei Elementen \(\mathfrak{m}\), \(\mathfrak{n}\) ein mit \((\mathfrak{m}, \mathfrak{n})\) bezeichneter und zwar von Null verschiedener Zahlwerth, und dieses Symbol gehorche den Gesetzen (27), (28)\Sic{d071} (32) und (56), so wollen wir beweisen, \emph{dass in dieser Dualgruppe \(\mathfrak{H}\) auch das Modulgesetz} VIII \emph{herrscht.} In der That, wählen wir aus \(\mathfrak{H}\) drei Elemente \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) aus, welche der Bedingung \(\mathfrak{b}<\mathfrak{c}\) genügen, so erzeugen dieselben, wie aus dem Beweise des Satzes IX in \Go{de-M00-s6}{§ 6} hervorgeht, eine aus höchstens neun Elementen bestehende Dualgruppe \(\mathfrak{H}'\), und wenn wir die dortigen Identitäten (42), (43) mit den Symbolgesetzen (27), (28) combiniren, so ergiebt sich
\NFolio{M00}{401}\[\begin{aligned} (\mathfrak{b}''', \mathfrak{b}_1)&=(\mathfrak{a}+\mathfrak{b}_1, \mathfrak{b}_1)=(\mathfrak{a}, \mathfrak{b}_1)=(\mathfrak{a}, \mathfrak{a}-\mathfrak{b}_1)=(\mathfrak{a}, \mathfrak{c}_3),\\ (\mathfrak{b}''', \mathfrak{c}')&=(\mathfrak{a}+\mathfrak{c}', \mathfrak{c}')=(\mathfrak{a}, \mathfrak{c}')=(\mathfrak{a}, \mathfrak{a}-\mathfrak{c}')=(\mathfrak{a}, \mathfrak{c}_3) \end{aligned}\]
also
\[(\mathfrak{b}''', \mathfrak{b}_1)=(\mathfrak{b}''', \mathfrak{c}');\]
da ferner nach (45) auch \(\mathfrak{b}'''<\mathfrak{b}_1<\mathfrak{c}'\) ist, so folgt aus dem Symbolgesetz (32)
\[(\mathfrak{b}''', \mathfrak{c}')=(\mathfrak{b}''', \mathfrak{b}_1)(\mathfrak{b}_1, \mathfrak{c}'),\]
also auch
\[(\mathfrak{b}''', \mathfrak{b}_1)(\mathfrak{b}_1, \mathfrak{c}')=(\mathfrak{b}''', \mathfrak{b}_1),\]
und da nach unserer Annahme die Zahl \((\mathfrak{b}''', \mathfrak{b}_1)\) von Null verschieden ist, so ergiebt sich \((\mathfrak{b}_1, \mathfrak{c}')=1\), was nach (56) gleichbedeutend mit \(\mathfrak{b}_1>\mathfrak{c}'\) ist; da endlich auch \(\mathfrak{b}_1<\mathfrak{c}'\) ist, so folgt \(\mathfrak{b}_1=\mathfrak{c}'\), also ist in der Dualgruppe \(\mathfrak{H}\) die Identität
\[\mathfrak{b}-(\mathfrak{a}+\mathfrak{c})=\mathfrak{c}+(\mathfrak{a}-\mathfrak{b})\]
eine nothwendige Folge der Annahme \(\mathfrak{b}<\mathfrak{c}\). Dies ist aber nichts Anderes als das Modulgesetz VIII, welches mithin in jeder Dualgruppe \(\mathfrak{H}\) herrschen muss, für welche die obigen Voraussetzungen gelten.~---

Nachdem dieser Zusammenhang erkannt ist, liegt es nahe, eine besonders wichtige Classe von Dualgruppen \(\mathfrak{H}\) zu betrachten, in welchen die genannten Symbolgesetze wenigstens theilweise erfüllt sind, ich meine die Dualgruppen \(\mathfrak{H}\), deren Elemente die sämmtlichen Theilgruppen einer gewöhnlichen endlichen \emph{Galois'schen Gruppe} \(\mathfrak{g}\) sind. Die Elemente \(\alpha\), \(\beta\), \(\gamma\), \(\cdots\) einer solchen Gruppe \(\mathfrak{g}\) reproduciren sich bekanntlich durch eine Operation, welche in der Regel wie eine Multiplication bezeichnet wird und dem associativen Gesetz \((\alpha\beta)\gamma=\alpha(\beta\gamma)\) gehorcht; ausserdem wird vorausgesetzt, dass sowohl aus \(\alpha\gamma=\beta\gamma\), wie aus \(\gamma\alpha=\gamma\beta\) immer \(\alpha=\beta\) folgt. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) irgend welche Complexe von Elementen in \(\mathfrak{g}\), und bezeichnet man allgemein mit \(\mathfrak{a}\mathfrak{b}\) den Complex aller in der Form \(\alpha\beta\) enthaltenen Elemente, wo \(\alpha\), \(\beta\) resp. alle Elemente in \(\mathfrak{a}\), \(\mathfrak{b}\) durchlaufen, so ist \(\mathfrak{a}\) dann und nur dann eine \emph{Gruppe}, ein \emph{Theiler} von \(\mathfrak{g}\), wenn \(\mathfrak{a}\mathfrak{a}=\mathfrak{a}\) ist. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) zwei solche Theilgruppen von \(\mathfrak{g}\), so ist ihr grösster gemeinsamer Theiler oder ihr Durchschnitt (d. h. der Inbegriff aller ihnen gemeinsamen Elemente) wieder eine \emph{Gruppe}, die wir hier, um mit unserer bisherigen Ausdrucksweise im Einklang zu bleiben, durch \(\mathfrak{a}+\mathfrak{b}\) bezeichnen wollen; aus demselben Grunde soll das Zeichen \(\mathfrak{a}-\mathfrak{b}\) diejenige \emph{Gruppe} bedeuten, welche durch fortgesetzte Multiplication aus allen Elementen von \(\mathfrak{a}\), \(\mathfrak{b}\) erzeugt wird\Fn{Es ist also \(\mathfrak{a}-\mathfrak{b}=\mathfrak{a}\mathfrak{b}\mathfrak{a}\mathfrak{b}\mathfrak{a}\cdots=\mathfrak{b}\mathfrak{a}\mathfrak{b}\mathfrak{a}\cdots\), wenn diese Producte hinreichend weit fortgesetzt werden.} und das kleinste gemeinsame Vielfache von \(\mathfrak{a}\), \(\mathfrak{b}\) heisst; sie ist der Durchschnitt aller derjenigen Theilgruppen von \(\mathfrak{g}\), welche (wie z. B. \(\mathfrak{g}\) \NFolio{M00}{402}selbst) gemeinsame \emph{Vielfache} von \(\mathfrak{a}\), \(\mathfrak{b}\) sind, d. h. welche sowohl \(\mathfrak{a}\) als \(\mathfrak{b}\) zum Theiler haben. Offenbar genügen diese beiden Operationen \(\pm\) den Grundgesetzen (1), (2), (3), mithin ist der Inbegriff \(\mathfrak{H}\) aller in \(\mathfrak{g}\) als Theiler enthaltenen Gruppen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\cdots\) eine \emph{Dualgruppe} im Sinne von \Go{de-M00-s1}{§ 1}, auf welche wir auch die Bedeutung der Theilbarkeitszeichen \(<\) und \(>\) übertragen wollen.

Hierzu tritt nun Folgendes. Ist die Gruppe \(\mathfrak{a}\) ein Theiler von \(\mathfrak{g}\), und sind \(\beta\), \(\gamma\) irgend zwei Elemente in \(\mathfrak{g}\), so sind die beiden Complexe \(\mathfrak{a}\beta\), \(\mathfrak{a}\gamma\) entweder vollständig identisch, oder sie haben kein einziges gemeinsames Element, und wenn \(\mathfrak{b}\) ebenfalls eine Theilgruppe von \(\mathfrak{g}\) bedeutet, so wollen wir durch das \emph{Gruppen-Symbol} \((\mathfrak{a}, \mathfrak{b})\) die Anzahl aller von einander verschiedenen Complexe \(\mathfrak{a}\beta\) bezeichnen, die allen Elementen \(\beta\) der Gruppe \(\mathfrak{b}\) entsprechen, und aus welchen offenbar der Complex \(\mathfrak{a}\mathfrak{b}\) besteht\Fn{Vergl. \Go{de-C00-s9}{§ 9} meiner Abhandlung: Ueber die Anzahl der Idealclassen in reinen cubischen Zahlkörpern (Crelle's Journal Bd. 121, S. 77).}. Man überzeugt sich nun leicht, dass für dieses Gruppensymbol, welches immer eine natürliche, also von Null verschiedene Zahl ist, die \emph{drei} Gesetze (27), (32) und (56) gelten, während man dasselbe von dem \emph{vierten} Symbolgesetze (28) nicht allgemein behaupten kann. Offenbar sind nämlich alle Elemente des Complexes \(\mathfrak{a}\mathfrak{b}\) in der Gruppe \(\mathfrak{a}-\mathfrak{b}\) enthalten, aber im Allgemeinen wird die letztere noch \emph{andere} Elemente enthalten, und da der Complex \(\mathfrak{a}\mathfrak{b}\) schon aus \((\mathfrak{a}, \mathfrak{b})\) verschiedenen Complexen \(\mathfrak{a}\beta\) besteht, so wird im Allgemeinen \((\mathfrak{a}, \mathfrak{a}-\mathfrak{b})\) \emph{grösser als} \((\mathfrak{a}, \mathfrak{b})\) sein; der Fall \((\mathfrak{a}, \mathfrak{b})=(\mathfrak{a}, \mathfrak{a}-\mathfrak{b})\) tritt daher immer und nur dann ein, wenn der Complex \(\mathfrak{a}\mathfrak{b}\) eine \emph{Gruppe}, also \(=\mathfrak{a}-\mathfrak{b}\) ist, und das charakteristische Merkmal hierfür besteht in der Identität \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\). Wenn also je zwei Theiler \(\mathfrak{a}\), \(\mathfrak{b}\) der Gruppe \(\mathfrak{g}\) in diesem Sinne \emph{permutabel} sind, so gelten in der Dualgruppe \(\mathfrak{H}\) alle vier Symbolgesetze (27), (28), (32), (56), und hieraus folgt nach der vorhergehenden Betrachtung, dass in \(\mathfrak{H}\) das Modulgesetz VIII, also auch das Kettengesetz herrscht.\Fn{Doch lehrt schon das Beispiel der Gruppe \(\mathfrak{g}\), welche aus den sechs Vertauschungen von drei Dingen besteht, dass dieser Satz nicht umgekehrt werden darf.}

Dies bestätigt sich leicht auf folgende Weise. Da nach der jetzigen Voraussetzung immer \(\mathfrak{a}-\mathfrak{b}=\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\) ist, so nimmt das aus der Annahme \(\mathfrak{d}<\mathfrak{m}\) zu beweisende Gesetz VIII die Gestalt \((\mathfrak{p}+\mathfrak{m})\mathfrak{d}=\mathfrak{p}\mathfrak{d}+\mathfrak{m}\) an. Nun steht jedes Element des Durchschnittes \(\mathfrak{p}\mathfrak{d}+\mathfrak{m}\) unter der doppelten Form \(\pi\delta=\mu\), wo \(\pi\), \(\delta\), \(\mu\) resp. Elemente der Gruppen \(\mathfrak{p}\), \(\mathfrak{d}\), \(\mathfrak{m}\) bedeuten, und da \(\mathfrak{d}\) nach Voraussetzung ein Theiler von \(\mathfrak{m}\), also \(\delta\) auch Element von \(\mathfrak{m}\) ist, so gilt dasselbe bekanntlich auch von \(\pi\); mithin ist \(\pi\) in dem Durchschnitte \(\mathfrak{p}+\mathfrak{m}\), also \(\mu\) in der Gruppe \((\mathfrak{p}+\mathfrak{m})\mathfrak{d}\) enthalten; folglich ist die Gruppe \(\mathfrak{p}\mathfrak{d}+\mathfrak{m}\) ein Theiler der Gruppe \((\mathfrak{p}+\mathfrak{m})\mathfrak{d}\), und \NFolio{M00}{403}da nach dem Satze VII umgekehrt \((\mathfrak{p}+\mathfrak{m})\mathfrak{d}\) gewiss ein Theiler von \(\mathfrak{p}\mathfrak{d}+\mathfrak{m}\) ist, so sind beide Gruppen mit einander identisch, w. z. b. w. Offenbar stimmt dieser Beweis mutatis mutandis vollständig mit dem Beweise des entsprechenden Satzes in der Modultheorie überein (D. \Go{de-V94-s169}{§ 169}, S. 498--499).

Zu den Gruppen \(\mathfrak{g}\), deren sämmtliche Theiler \(\mathfrak{a}\), \(\mathfrak{b}\) diese Eigenschaft \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\) besitzen, gehören augenscheinlich alle Abel'schen Gruppen, ferner diejenigen, welche ich Hamilton'sche Gruppen genannt habe\Fn{Mathematische Annalen Bd. 48, S. 548.}, ausserdem aber noch unendlich viele andere, von denen ich hier nur die beiden einfachsten Beispiele anführen will. Benutzt man die bekannte Bezeichnung der cyklischen Vertauschungen von beliebigen verschiedenen Dingen \(0\), \(1\), \(2\), \(3\cdots\), so wird die erste Gruppe \(\mathfrak{g}\) vom Grade 16 erzeugt durch die Elemente achten und zweiten Grades
\[\alpha=(01234567), \quad \beta=(04)(26),\]
welche der Bedingung \(\beta\alpha=\alpha^5\beta\) genügen. Ebenso wird die zweite Gruppe \(\mathfrak{g}\) vom Grade 27 erzeugt durch die Elemente neunten und dritten Grades
\[\alpha=(012345678), \quad \beta=(174)(258),\]
welche der Bedingung \(\beta\alpha=\alpha^4\beta\) genügen. Die allgemeine Theorie aller dieser Gruppen mit permutabelen Theilern werde ich in einem besonderen Aufsatze behandeln.

\Sp{Braunschweig}, den 8. Januar 1900.

\selectlanguage{german}\frenchspacing
\UnitStart{C00}{1}{1900b. Reine kubische Zahlkörper}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 121 (1900), pp.~40–123}
\NFolio{C00}{40}\ChapTitle{Ueber die Anzahl der Idealklassen in reinen kubischen Zahlkörpern.}
\Center{Von \Name{R. Dedekind} in Braunschweig.}
Die vorliegende Abhandlung ist im Laufe des Winters 1897/98 durch Umarbeitung eines aus dem Jahre 1871 oder 1872 stammenden Entwurfes entstanden; ihr Hauptergebniss habe ich (Februar 1873) in meiner Anzeige\Fn{\Name{Schlömilch}s Zeitschrift für Mathematik und Physik, Jahrgang 18; 1873. Literaturzeitung S. 22, 43.} der Vorlesungen über die Kreistheilung von \Name{P. Bachmann} bei Besprechung des kubischen Reciprocitätsgesetzes mit den folgenden Worten kurz angedeutet: „Bedeutet \(k\) eine ganze rationale Zahl, deren Kubikwurzel irrational ist, so entspringt aus der Gleichung \(x^3=k\) ein reiner kubischer Körper, dessen Grundzahl die Form \(D=-3g^2\) hat, wo \(g\) eine aus \(k\) leicht abzuleitende ganze Zahl ist. Fragt man nun nach allen in \(k\) nicht aufgehenden Primzahlen \(p\) von der Form \(3n+1\), von welchen die gegebene Zahl \(k\) kubischer Rest ist, so gelangt man mit Hülfe des Reciprocitätssatzes zu folgendem interessanten Resultat, welches im Wesentlichen schon \Name{Gauss} bekannt gewesen ist (und sich auf beliebige kubische Körper ausdehnen lässt): Die sämmtlichen nicht äquivalenten, ursprünglichen positiven quadratischen Formen \(ax^2+bxy+cy^2\), in welchen \(b^2-4ac=D\), zerfallen in drei Abtheilungen von gleich vielen Individuen, deren erste eine Gruppe bildet, durch deren Formen alle und nur solche Primzahlen \(p\) dargestellt werden, von welchen \(k\) kubischer Rest ist. Mit Hülfe desselben wird die Bestimmung der Anzahl der Idealklassen des kubischen Körpers auf einen bekannten Theil der Theorie der Thetafunctionen zurückgeführt.“ Zur Vergleichung bemerke ich, dass die hier gebrauchten Zeichen \(k\), \(x\), \(g\) in der folgenden Abhandlung resp. durch \(\partial\), \(\Theta\), \(k\) ersetzt sind; der Satz über die für den kubischen Körper charakteristische Drittelung der Gruppe der quadratischen Formen von der Discriminante \(D\) findet sich in \Go{de-C00-s11}{§ 11}. Die \NFolio{C00}{41}eingeklammerten Worte, welche sich auf die Ausdehnung dieses Satzes auf alle kubischen Körper beziehen, habe ich damals, weil ich im Besitze des Beweises zu sein glaubte, dem Manuscripte der Anzeige gleich nachgeschickt, ihre Einfügung an der bezeichneten Stelle ist aber über dem grossen Leipziger Setzerstrike versäumt, und sie sind erst im folgenden Hefte der Literaturzeitung (S. 43) abgedruckt. Durch Ueberhäufung mit Amtsgeschäften wurde ich in jener Zeit für mehrere Jahre an jeder wissenschaftlichen Thätigkeit gehindert, und erst später habe ich erkannt, dass die mir zu Gebote stehenden Mittel zum Beweise der Allgemeingültigkeit des Satzes nicht ausreichten. Seitdem bin ich nur vorübergehend und ohne den gewünschten Erfolg zu dieser Untersuchung zurückgekehrt; doch zweifle ich auch heute nicht an der Wahrheit des Satzes, den ich in allen Beispielen bestätigt gefunden habe, und ich glaube auch, dass für Körper von negativer Grundzahl die jetzt mehr ausgebildete Theorie der complexen Multiplication der elliptischen Functionen zum Beweise wohl ausreichen wird; vielleicht wird, wenn dies gelingt, hierdurch auch ein Weg zur Lösung des grossen Räthsels gebahnt, welche algebraische Zahlkörper den Klassen der binären quadratischen Formen (oder Moduln) von positiver Discriminante entsprechen. Meine bisherigen, auf diese Fragen bezüglichen Versuche gedenke ich in einer Abhandlung über die Invarianten beliebiger kubischer Körper mitzutheilen. Die gegenwärtige Abhandlung, welche sich ausschliesslich mit den reinen kubischen Körpern beschäftigt, verfolgt lediglich das in der oben erwähnten Anzeige vom Jahre 1873 angedeutete Ziel und endigt mit der Einmündung der Untersuchung in die Theorie der complexen Multiplication. Ich erwähne schliesslich, dass die Theorie der reinen kubischen Körper meines Wissens bisher nur von \Name{A. Markoff} behandelt ist; seine Abhandlung\Fn{Mémoires de l'Académie impériale des sciences de St.-Pétersbourg, VII\(^{\text{e}}\) série, tome 38.} „Sur les nombres entiers dépendants d'une racine cubique d'un nombre entier ordinaire“ beschränkt sich im Wesentlichen auf die (von mir in \Go{de-C00-s1}{§§ 1}--5 behandelte) Bestimmung der in dem Körper vorhandenen Ideale, wobei die Auffassung von \Name{Zolotareff} zu Grunde gelegt ist; ausserdem giebt sie am Schlusse eine sehr werthvolle Tabelle von Einheiten (vergl. unten \Go{de-C00-s13}{§ 13}).

\NFolio{C00}{42}\Head{\SecMark{C00-s1}{§ 1. Reine kubische Zahlkörper}§ 1.}
\Head{Reine kubische Zahlkörper.}
Ist die rationale Zahl \(\partial\) nicht die dritte Potenz einer rationalen Zahl, so sind die drei Kubikwurzeln \(\Theta=\sqrt[3]{\partial}\) irrational, und es kann auch keine von ihnen die Wurzel einer quadratischen Gleichung \(\Theta^2+m\Theta+n=0\) mit rationalen Coefficienten \(m\), \(n\) sein; multiplicirt man nämlich mit \(\Theta\), so würde hieraus \((n-m^2)\Theta+(\partial-mn)=0\), also, weil \(\Theta\) irrational ist, \(n=m^2\) und \(\partial=mn=m^3\) folgen, was im Widerspruch mit unserer Annahme über \(\partial\) steht. Mithin ist jede der drei Wurzeln \(\Theta\) eine algebraische Zahl dritten Grades (vergl. \Go{de-V94-s167}{§ 167}. S. 492 der vierten Auflage von \Name{Dirichlet}s Zahlentheorie, die ich mit D. citiren werde). Im Folgenden bezeichnen wir mit \(\Theta\) die \emph{reelle} Kubikwurzel aus \(\partial\), mit \(\Theta'\), \(\Theta''\) die beiden \emph{imaginären} Wurzeln
\[\Theta'=\Theta\varrho, \quad \Theta''=\Theta\varrho^2\]
wo \(\varrho\) eine imaginäre dritte Einheitswurzel, also
\[\varrho^2+\varrho+1=0\]
ist.

Aus dem Körper \(R\) der rationalen Zahlen entsteht durch Adjunction der Zahl \(\Theta\) der \emph{reine kubische Zahlkörper} \(K=R(\Theta)\) vom Grade \((K,R)=3\); er besteht aus allen Zahlen von der Form
\[\varkappa=x_1\Theta^2+x_2\Theta+x_3,\]
wo \(x_1\), \(x_2\), \(x_3\) beliebige Zahlen in \(R\) bedeuten, und jede Zahl \(\varkappa\) kann auch nur auf eine einzige Art in dieser Form dargestellt werden, weil die drei Potenzen \(\Theta^2\), \(\Theta\), \(1\) eine irreducibele Basis von \(K\) bilden (D. \Go{de-V94-s164}{§ 164}. S. 472). Die beiden Körper \(R\) und \(K\) sind die einzigen Divisoren von \(K\); denn wenn der Körper \(L\) in \(K\) enthalten ist, so folgt (nach D. \Go{de-V94-s164}{§ 164}. S. 473), dass \((K,\penalty300 L)(L,\penalty300 R)=(K,\penalty300 R)=3\), also entweder \((K,L)=3\), \((L,R)=1\), \(L=R\) oder \((K,L)=1\), \((L,R)=3\), \(L=K\) ist. Betrachtet man nun irgend eine in \(K\) enthaltene Zahl \(\varkappa\) von der obigen Form, so ist der von ihr erzeugte Körper \(R(\varkappa)\) jedenfalls Divisor von \(K\), und zwar tritt der Fall \(R(\varkappa)=R\) immer und nur dann ein, wenn \(\varkappa\) rational, also \(x_1=x_2=0\) ist; jede irrationale Zahl \(\varkappa\) des Körpers \(K\) erzeugt daher stets denselben Körper \(R(\varkappa)=K\) und ist folglich eine algebraische Zahl dritten Grades.

Diese Schlüsse sind offenbar unabhängig von der Voraussetzung, dass \(\Theta\) reell ist, und gelten daher ebenso für die beiden reinen kubischen Körper \(K'=R(\Theta')\) und \(K''=R(\Theta'')\). Bedeutet z. B. \(\varkappa'\) eine irrationale Zahl des Körpers \(K'\), so ist \(R(\varkappa')=K'\), und folglich kann \(\varkappa'\) nicht reell sein, \NFolio{C00}{43}weil sonst \(K'\) aus lauter reellen Zahlen bestehen würde, während doch die imaginäre Zahl \(\Theta'=\Theta\varrho\) in \(K'\) enthalten ist; mithin enthalten die Körper \(K'\), \(K''\) ausser den rationalen nur imaginäre Zahlen, während \(K\) nur aus reellen Zahlen besteht. Die beiden Körper \(K'\), \(K''\) sind aber nicht allein von \(K\), sondern auch von einander verschieden; denn wäre \(K'=K''\), so müsste die Zahl \(\Theta''=\Theta'\varrho\), also auch die Zahl \(\varrho=\Theta'':\Theta'\) in \(K'\) enthalten sein, was nach dem Obigen nicht angeht, weil \(\varrho\) eine algebraische Zahl zweiten Grades ist.

Der Körper \(K\) besitzt drei Permutationen (D. \Go{de-V94-s165}{§ 165}), durch welche er in die drei conjugirten Körper \(K\), \(K'\), \(K''\) übergeht; jede in \(K\) enthaltene Zahl \(\varkappa\) von der obigen Form
\[\varkappa=x_1\Theta^2+x_2\Theta+x_3\]
geht durch die erste, die identische Permutation in sich selbst, durch die zweite und dritte in die conjugirten Zahlen \(\varkappa'=x_1\Theta'^2+x_2\Theta'+x_3\) und \(\varkappa''=x_1\Theta''^2+x_2\Theta''+x_3\) über; ist \(\varkappa'=u+vi\), wo \(u\), \(v\) reelle Zahlen bedeuten, während \(i=\sqrt{-1}\) ist, so ist \(\varkappa''=u-vi\).

\Head{\SecMark{C00-s2}{§ 2. Invarianten des Körpers K}§ 2.}
\Head{Invarianten des Körpers \(K\).}
Jede von Null verschiedene rationale Zahl \(\partial\) kann offenbar immer und nur auf eine einzige Weise in der Form
\[\partial=ab^2c^3\]
dargestellt werden, wo \(c\) rational ist, und \(a\), \(b\) natürliche Zahlen bedeuten, deren Product \(ab\) durch kein Primzahl-Quadrat theilbar ist; da in unserem Falle \(\partial\) nicht die dritte Potenz einer rationalen Zahl ist, so ist ausserdem
\[ab>1.\]
Setzt man nun \(\Theta=c\alpha\), so wird die positive Zahl \(\alpha=\sqrt[3]{ab^2}\), und da \(\alpha\) irrational und in \(K\) enthalten ist, so ist auch \(K=R(\alpha)\); da ferner \(\alpha^2=\sqrt[3]{a^2b^4}=b\sqrt[3]{a^2b}\) ist, so wird, wenn man \(\sqrt[3]{a^2b}=\beta\) setzt,
\[\begin{gathered}\alpha^2=b\beta, \quad \beta^2=a\alpha, \quad \alpha\beta=ab;\\ \alpha^3=ab^2, \quad \beta^3=a^2b,\end{gathered}\]
und die allgemeine Form aller in \(K\) enthaltenen Zahlen \(\varkappa\) ist:
\[\varkappa=z+x\alpha+y\beta,\]
wo \(z\), \(x\), \(y\) beliebige Zahlen in \(R\) bedeuten.

\NFolio{C00}{44}Die mit \(\alpha\) und die mit \(\beta\) conjugirten Zahlen \(\alpha'\), \(\alpha''\) und \(\beta'\), \(\beta''\) ergeben sich aus
\[c\alpha=\Theta, \quad c\alpha'=\Theta'=\Theta\varrho=c\alpha\varrho, \quad c\alpha''=\Theta''=\Theta\varrho^2=c\alpha\varrho^2\]
und aus
\[ab=\alpha\beta=\alpha'\beta'=\alpha''\beta'',\]
nämlich
\[\alpha'=\alpha\varrho, \quad \alpha''=\alpha\varrho^2, \quad \beta'=\beta\varrho^2, \quad \beta''=\beta\varrho,\]
und hieraus folgt allgemein
\[\varkappa'=z+x\alpha\varrho+y\beta\varrho^2, \quad \varkappa''=z+x\alpha\varrho^2+y\beta\varrho\]
oder
\[\varkappa'=(x\alpha-z)\varrho+(y\beta-z)\varrho^2, \quad \varkappa''=(x\alpha-z)\varrho^2+(y\beta-z)\varrho.\]
Für das Supplement und die Norm der Zahl \(\varkappa\) erhält man daher (nach D. \Go{de-V94-s176}{§ 176}. S. 542 und \Go{de-V94-s167}{§ 167}. S. 486) die Darstellungen
\[\begin{aligned}\varkappa'\varkappa''&=(x\alpha-z)^2-(x\alpha-z)(y\beta-z)+(y\beta-z)^2\\ &=(z^2-abxy)+(ay^2-zx)\alpha+(bx^2-zy)\beta\end{aligned}\]
und
\[N(\varkappa)=\varkappa\varkappa'\varkappa''=z^3-3abzxy+ab^2x^3+a^2by^3.\]

Wir stellen uns jetzt die Aufgabe, alle diejenigen Zahlen \(\varkappa\) in \(K\) zu finden, deren dritte Potenz \emph{rational} ist. Nehmen wir an, es sei \(\varkappa^3=e\), wo \(e\) eine rationale Zahl bedeutet, so folgt auch \(\varkappa'^3=e\), also muss
\[\varkappa'=\varkappa \text{ oder } \varkappa'=\varkappa\varrho \text{ oder } \varkappa'=\varkappa\varrho^2\]
sein; da aber allgemein
\[\begin{aligned}\varkappa'-\varkappa&=(1-\varrho^2)(x\alpha\varrho-y\beta),\\ \varkappa'-\varkappa\varrho&=(1-\varrho)(z-y\beta\varrho),\\ \varkappa'-\varkappa\varrho^2&=(\varrho^2-\varrho)(z\varrho-x\alpha),\end{aligned}\]
und ausserdem die Zahl \(\varrho\) nicht in \(K\) enthalten ist, so muss im ersten, zweiten, dritten Falle entsprechend
\[\begin{array}{lll}x=y=0, & \varkappa=z, & e=z^3,\\ z=y=0, & \varkappa=x\alpha, & e=ab^2x^3,\\ z=x=0, & \varkappa=y\beta, & e=a^2by^3\end{array}\]
sein. Im ersten Falle ist \(\varkappa\) rational, also \(R(\varkappa)=R\), und dasselbe gilt auch für den zweiten und dritten Fall, wenn \(x\), resp. \(y=0\) ist; in allen diesen Fällen ist \(e\) die dritte Potenz einer rationalen Zahl. Soll also die Zahl \(\varkappa\) \NFolio{C00}{45}(ebenso wie \(\Theta\)) die Kubikwurzel aus einer rationalen Zahl \(e\) sein, welche (wie \(\partial\)) nicht die dritte Potenz einer rationalen Zahl ist, so geschieht dies nur im zweiten oder dritten Falle, wenn \(x\), resp. \(y\) von Null verschieden gewählt wird, und gleichzeitig wird \(R(\varkappa)=K\); vergleicht man ferner die Formen \(e=ab^2x^3\), \(e=ba^2y^3\) der Zahl \(e\) mit der Form \(\partial=ab^2c^3\), so ergiebt sich, dass alle diese irrationalen Zahlen \(\varkappa\) des Körpers \(K\), deren dritte Potenz \(e\) rational ist, auf \emph{dasselbe Paar} \(a\), \(b\) oder \(b\), \(a\) führen. Wir nennen daher diese beiden natürlichen Zahlen \(a\), \(b\), durch welche der reine kubische Körper \(K\) vollständig bestimmt ist, die \emph{Invarianten des Körpers \(K\)}.

Da der Körper \(K\) durch Vertauschung von \(a\) mit \(b\) nicht geändert wird, so kann man, um alle reinen kubischen Körper \(K\) und jeden nur einmal zu erhalten, so verfahren: man betrachte alle natürlichen Zahlen,
\[\begin{array}{r|r|r|r|r|r|r|r|r}\text{Nr.} & ab & a & b & ab^2 & a^2b & k & k'' & h\\ \hline\hline 1 & 2 & 2 & 1 & 2 & 4 & 6 & 1 & 1\\ 2 & 3 & 3 & 1 & 3 & 9 & 9 & 1 & 1\\ 3 & 5 & 5 & 1 & 5 & 25 & 15 & 2 & 1\\ 4 & 6 & 6 & 1 & 6 & 36 & 18 & 3 & 1\\ 5 & 6 & 3 & 2 & 12 & 18 & 18 & 3 & 1\\ 6 & 7 & 7 & 1 & 7 & 49 & 21 & 2 & 3\\ (7) & 10 & 10 & 1 & 10 & 100 & 10 & 2 & 1\\ 8 & 10 & 5 & 2 & 20 & 50 & 30 & 6 & 3\\ 9 & 11 & 11 & 1 & 11 & 121 & 33 & 4 & 2\\ 10 & 13 & 13 & 1 & 13 & 169 & 39 & 4 & 3\\ 11 & 14 & 14 & 1 & 14 & 196 & 42 & 6 & 3\\ (12) & 14 & 7 & 2 & 28 & 98 & 14 & 2 & 3\\ 13 & 15 & 15 & 1 & 15 & 225 & 45 & 6 & 2\\ 14 & 15 & 5 & 3 & 45 & 75 & 45 & 6 & 1\\ (15) & 17 & 17 & 1 & 17 & 289 & 17 & 2 & 1\\ (16) & 19 & 19 & 1 & 19 & 361 & 19 & 2 & 3\\ 17 & 21 & 21 & 1 & 21 & 441 & 63 & 6 & 3\\ 18 & 21 & 7 & 3 & 63 & 147 & 63 & 6 & 6\\ 19 & 22 & 22 & 1 & 22 & 484 & 66 & 12 & 3\\ (20) & 22 & 11 & 2 & 44 & 242 & 22 & 4 & 1\\ 21 & 23 & 23 & 1 & 23 & 529 & 69 & 8 & 1\end{array}\] \NFolio{C00}{46}welche \(>1\) und durch kein Primzahl-Quadrat theilbar sind, und zerlege jede auf alle Arten in zwei Factoren \(a\), \(b\), von denen \(a\) der grössere ist; bezeichnet man dann mit \(\alpha\) und \(\beta\) die positiven Kubikwurzeln aus \(ab^2\) und \(a^2b\), so ist \(R(\alpha)=R(\beta)\) ein reeller reiner kubischer Körper \(K\), zu welchem jedesmal zwei conjugirte imaginäre reine kubische Körper \(K'\), \(K''\) gehören. Hier folgt der Anfang einer solchen Tabelle (s. S. 45) aller reinen kubischen Körper \(K\); die in ihr auftretenden Spalten \(k\) und \(k''\) werden später (\Go{de-C00-s3}{§§ 3}, 4, 9) erklärt werden, und \(h\) bedeutet die Anzahl der Idealklassen des Körpers.

\Head{\SecMark{C00-s3}{§ 3. Die in 3ab aufgehenden Primideale}§ 3.}
\Head{Die in \(3ab\) aufgehenden Primideale.}
Es sei \(\mathfrak{o}\) die Hauptordnung des Körpers \(K\), d. h. der Inbegriff aller in ihm enthaltenen \emph{ganzen} algebraischen Zahlen, und
\[\Delta(\mathfrak{o})=D\]
die Discriminante oder Grundzahl von \(K\) (D. \Go{de-V94-s175}{§ 175}. S. 538). Um \(\mathfrak{o}\) und \(D\) zu bestimmen, betrachten wir zunächst den Modul
\[\mathfrak{n}=[1,\alpha,\beta],\]
d. h. den Inbegriff aller derjenigen Zahlen \(\varkappa=z+x\alpha+y\beta\), welche durch beliebige \emph{ganze} rationale Zahlen \(z\), \(x\), \(y\) erzeugt werden; da die Basiszahlen \(1\), \(\alpha\), \(\beta\) ganze (algebraische) Zahlen sind, so gilt dasselbe von allen diesen Zahlen \(\varkappa\), d. h. der Modul \(\mathfrak{n}\) ist theilbar durch den Modul \(\mathfrak{o}\), was in Zeichen durch \(\mathfrak{n}>\mathfrak{o}\) oder \((\mathfrak{n},\mathfrak{o})=1\) ausgedrückt wird (D. \Go{de-V94-s171}{§ 171}. S. 510); zugleich ist
\[\Delta(\mathfrak{n})=D(\mathfrak{o},\mathfrak{n})^2,\]
wo \((\mathfrak{o},\mathfrak{n})\) die Anzahl der nach dem Modul \(\mathfrak{n}\) incongruenten Zahlen in \(\mathfrak{o}\) bedeutet (D. \Go{de-V94-s175}{§ 175}. S. 539). Zufolge der Definition der Discriminante eines Moduls (D. \Go{de-V94-s175}{§ 175}. S. 536) ist nun \(\Delta(\mathfrak{n})\) das Quadrat der Determinante
\[\begin{vmatrix}1, & \alpha, & \beta\\ 1, & \alpha', & \beta'\\ 1, & \alpha'', & \beta''\end{vmatrix}=\begin{vmatrix}1, & \alpha, & \beta\\ 1, & \alpha\varrho, & \beta\varrho^2\\ 1, & \alpha\varrho^2, & \beta\varrho\end{vmatrix}=3\alpha\beta(\varrho^2-\varrho),\]
und da \(\alpha\beta=ab\), und \((\varrho^2-\varrho)^2=-3\) ist, so ergiebt sich
\[\Delta(\mathfrak{n})=-3(3ab)^2;\]
aus der Vergleichung mit der obigen Form von \(\Delta(\mathfrak{n})\) folgt, dass die Anzahl \((\mathfrak{o},\mathfrak{n})\) ein Divisor von \(3ab\), also
\[3ab=k(\mathfrak{o},\mathfrak{n}), \quad D=-3k^2\] \NFolio{C00}{47}ist, wo \(k\) eine natürliche Zahl bedeutet. Die Bestimmung dieser für alles Folgende sehr wichtigen Zahl \(k\) wird erleichtert, wenn wir vorher alle in \(3ab\) aufgehenden Primideale des Körpers \(K\) aufsuchen, unter welchen sich jedenfalls auch alle in der Grundzahl \(D\) aufgehenden Primideale befinden; mit dieser ohnehin unerlässlichen Aufgabe wollen wir uns daher jetzt beschäftigen.

Betrachten wir zunächst ein in \(a\) aufgehendes Primideal \(\mathfrak{p}\), so muss die durch \(\mathfrak{p}\) theilbare natürliche Primzahl \(p\), welche zugleich die kleinste in \(\mathfrak{p}\) enthaltene natürliche Zahl ist (D. \Go{de-V94-s179}{§ 179}. S. 563), ebenfalls in \(a\) aufgehen, und da \(ab\) nicht durch \(p^2\) theilbar ist, so wird
\[\alpha^3=ab^2=pq,\]
wo \(q\) nicht durch \(p\), also auch nicht durch \(\mathfrak{p}\) theilbar ist; da nun \(\mathfrak{p}\) in \(p\), \(pq\), \(\alpha^3\), also auch in \(\alpha\) aufgeht, so muss \(\mathfrak{p}^3\) in \(pq\), also auch in \(p\) aufgehen; nach einem allgemeinen, aus der Betrachtung der Normen folgenden Satze kann aber die Anzahl der (gleichen oder verschiedenen) Primideale, deren Product \(=\mathfrak{o}p\) ist, nicht grösser als der Grad des Körpers, in unserem Falle also nicht grösser als 3 sein; mithin ist
\[\mathfrak{o}p=\mathfrak{p}^3, \quad N(\mathfrak{p})=(\mathfrak{o},\mathfrak{p})=p,\]
d. h. \(\mathfrak{o}p\) ist die dritte Potenz eines Primideals \(\mathfrak{p}\) vom ersten Grade (D. \Go{de-V94-s180}{§ 180}. S. 565). Ganz dasselbe gilt offenbar für alle in \(b\) aufgehenden natürlichen Primzahlen \(p\) und Primideale \(\mathfrak{p}\).

Ein anderer Weg, um zu dem vorstehenden Resultate zu gelangen, stützt sich auf die Multiplication und Reduction der endlichen Moduln (D. \Go{de-V94-s170}{§ 170}. S. 502 und \Go{de-V94-s172}{§ 172}. S. 519); wir wollen ihn kurz andeuten, seine nähere Ausführung aber, weil sie keine Schwierigkeit darbietet, dem Leser überlassen. Jeder natürliche Divisor \(m\) von \(ab\) hat die Form \(m=a_1b_1\), wo \(a_1\) Divisor von \(a\), \(b_1\) Divisor von \(b\) ist; betrachtet man nun den Modul
\[\mathfrak{m}=[m,\alpha,\beta],\]
so findet man leicht
\[\mathfrak{m}^2=[m,a_1\alpha,b_1\beta], \quad \mathfrak{m}^3=m\mathfrak{n};\]
da nun \(\mathfrak{o}\mathfrak{n}=\mathfrak{o}\) ist, weil \(\mathfrak{n}\) die Zahl 1 enthält, so ergiebt sich
\[\mathfrak{o}m=(\mathfrak{o}\mathfrak{m})^3,\]
wo \(\mathfrak{o}\mathfrak{m}\) offenbar ein Ideal ist. Als specieller Fall entspringt hieraus für das oben mit \(\mathfrak{p}\) bezeichnete Primideal die Darstellung
\[\mathfrak{p}=\mathfrak{o}[p,\alpha,\beta].\]

\NFolio{C00}{48}Unsere Aufgabe, alle in \(3ab\) aufgehenden Primideale zu finden, ist durch das Vorstehende offenbar erledigt, wenn \(ab\) durch 3 theilbar ist; im entgegengesetzten Falle, wo
\[a^2\equiv b^2\equiv 1\Mod{3},\]
kommt es aber noch darauf an, die Zerlegung von \(\mathfrak{o}3\) in Primideale zu finden, und hierbei werden wir auf eine wichtige Eintheilung aller reinen kubischen Körper \(K\) in zwei verschiedene Arten geführt werden. Hierzu betrachten wir die irrationale ganze Zahl
\[\mu=\alpha-a,\]
welche zufolge \(\alpha^3=ab^2\) der irreducibelen Gleichung
\[\mu^3+3a\mu^2+3a^2\mu+a(a^2-b^2)=0\]
genügt. Da der Coefficient \(3a^2\) von \(\mu\) im dritten Gliede nicht durch 9 theilbar ist, so kann \(\mu\) \emph{nicht durch} 3 \emph{theilbar} sein (D. \Go{de-V94-s173}{§ 173}. S. 531), aber das erste Glied \(\mu^3\) ist durch 3 theilbar, weil dies von allen folgenden Gliedern gilt. Aus der Existenz einer durch 3 nicht theilbaren Zahl \(\mu\), deren dritte Potenz durch 3 theilbar ist, folgt bekanntlich, dass \(\mathfrak{o}3\) nicht ein Product von lauter verschiedenen Primidealen, sondern durch das Quadrat eines Primideals \(\mathfrak{p}\) theilbar ist; setzt man demgemäss
\[\mathfrak{o}3=\mathfrak{p}^2\mathfrak{p}_1,\]
so folgt aus der Betrachtung der Normen leicht, dass \(\mathfrak{p}\) und \(\mathfrak{p}_1\) Primideale ersten Grades sind; denn wenn man \(N(\mathfrak{p})=3^m\), \(N(\mathfrak{p}_1)=3^n\) setzt, wo \(m\geqq 1\), \(n\geqq 0\), so folgt \(N(\mathfrak{o}3)=3^3=3^{2m+n}\), also \(3=2m+n\), mithin \(m=n=1\); es ist daher
\[N(\mathfrak{p})=N(\mathfrak{p}_1)=3,\]
und folglich ist auch \(\mathfrak{p}_1\) ein Primideal. Aber nun entsteht die Frage, ob \(\mathfrak{p}_1\) identisch mit \(\mathfrak{p}\) ist oder nicht; hierauf antwortet der folgende

\textbf{Satz:} \emph{Die in der Zerlegung \(\mathfrak{o}3=\mathfrak{p}^2\mathfrak{p}_1\) auftretenden Primideale ersten Grades \(\mathfrak{p}\), \(\mathfrak{p}_1\) sind gleich oder verschieden, je nachdem \(a^2-b^2\) untheilbar oder theilbar durch \(9\) ist.}

Zum Beweise benutzen wir die obige kubische Gleichung, welche zufolge \(\mu+a=\alpha\) die Form
\[\mu^3+3a\alpha\mu+a(a^2-b^2)=0\]
annimmt, und bezeichnen mit \(r\) den Exponenten der höchsten in \((a^2-b^2)\) \NFolio{C00}{49}aufgehenden Potenz von 3, welcher jedenfalls \(\geqq 1\) ist, während \(a\) und \(\alpha\) relative Primzahlen zu 3 sind. Ist nun \emph{erstens} \(\mathfrak{p}=\mathfrak{p}_1\), also \(\mathfrak{o}3=\mathfrak{p}^3\), und \(\mathfrak{p}^s\) die höchste in \(\mu\) aufgehende Potenz von \(\mathfrak{p}\), so ist \(1\leqq s\leqq 2\), weil \(\mu\) durch \(\mathfrak{p}\), aber nicht durch 3 theilbar ist, und die Exponenten der höchsten in \(\mu^3\), \(3a\alpha\mu\), \(a(a^2-b^2)\) aufgehenden Potenzen von \(\mathfrak{p}\) sind der Reihe nach \(3s\), \(3+s\), \(3r\). Die beiden ersteren sind von einander verschieden, weil \(3+s\) nicht durch 3 theilbar ist, und da der kleinere von ihnen zufolge der obigen Gleichung mit dem dritten \(3r\) übereinstimmen muss, so ergiebt sich \(3r=3s<3+s\leqq 5\), also \(r=s=1\), mithin ist \((a^2-b^2)\) \emph{nicht durch} 9, und \(\mu\) \emph{nicht durch \(\mathfrak{p}^2\) theilbar}. Ist aber \emph{zweitens} \(\mathfrak{p}\) verschieden von \(\mathfrak{p}_1\), also \(\mathfrak{o}3=\mathfrak{p}^2\mathfrak{p}_1\) nicht theilbar durch \(\mathfrak{p}_1^2\), so ist \(\mathfrak{p}_1^r\) die höchste in \((a^2-b^2)\) aufgehende Potenz von \(\mathfrak{p}_1\); da nun \(\mu^3\) durch 3, also \(\mu\) gewiss durch \(\mathfrak{p}_1\) theilbar ist, so sind die Zahlen \(\mu^3\), \(3a\alpha\mu\) mindestens durch \(\mathfrak{p}_1^2\) theilbar; zufolge der obigen Gleichung muss daher auch \((a^2-b^2)\) durch \(\mathfrak{p}_1^2\) theilbar sein, mithin ist \(r\geqq 2\), also \((a^2-b^2)\) \emph{theilbar durch} 9. --- Die beiden einander ausschliessenden Annahmen über \(\mathfrak{p}\) und \(\mathfrak{p}_1\), welche alle Fälle erschöpfen, führen also zu zwei Folgerungen über die Zahl \((a^2-b^2)\), welche ebenfalls einander ausschliessen und alle Fälle erschöpfen; mithin muss umgekehrt \(\mathfrak{p}=\mathfrak{p}_1\) oder \(\mathfrak{p}\) von \(\mathfrak{p}_1\) verschieden sein, je nachdem \((a^2-b^2)\) untheilbar oder theilbar durch 9 ist, w. z. b. w.

An den vorstehenden Satz knüpfen wir noch die folgenden Bemerkungen. Obgleich derselbe nur für den Fall ausgesprochen und bewiesen ist, wo \(ab\) nicht durch 3 theilbar ist, so umfasst er doch offenbar auch den schon vorher erledigten Fall, wo \(ab\) durch 3 theilbar ist, weil dann ebenfalls \(\mathfrak{o}3=\mathfrak{p}^3\), und \(a^2-b^2\) nicht einmal durch 3, geschweige durch 9 theilbar ist. Wir theilen daher \emph{alle} reinen kubischen Körper \(K\) nach dem Verhalten der Zahl 3 in zwei \emph{Arten} ein und nennen \(K\) einen Körper \emph{erster} oder \emph{zweiter} Art, je nachdem \(a^2-b^2\) untheilbar oder theilbar durch 9 ist, oder --- was nach dem Vorstehenden hiermit gleichbedeutend ist --- je nachdem die in der Zerlegung \(\mathfrak{o}3=\mathfrak{p}^2\mathfrak{p}_1\) auftretenden Primideale \(\mathfrak{p}\), \(\mathfrak{p}_1\) gleich oder verschieden sind.

Hierauf wollen wir den Fall eines Körpers \(K\) von \emph{zweiter} Art noch etwas näher betrachten; dann kann man
\[a^2\equiv b^2\equiv 1-3c\Mod{9}\]
setzen, wo \(c\) eine nach dem Modul 3 bestimmte ganze rationale Zahl \NFolio{C00}{50}bedeutet. Da das Product \(a^2-b^2\) der beiden Factoren \(a\pm b\) durch 9 theilbar, ihre Summe \(2a\) aber untheilbar durch 3 ist, so können sie nicht beide durch 3 theilbar sein, und folglich muss einer von ihnen durch 9 theilbar sein; mithin ist
\[a\equiv\pm b\Mod{9},\]
und umgekehrt folgt hieraus, dass \(K\) ein Körper zweiter Art ist. Unter den 21 Körpern der Tabelle am Schlusse von \Go{de-C00-s2}{§ 2} sind daher die 5 durch Einklammerung ihrer Nummern (7), (12), (15), (16), (20) kenntlich gemachten Körper von zweiter, die übrigen 16 von erster Art. Wir wollen nun darauf ausgehen, die beiden in 3 aufgehenden Primideale \(\mathfrak{p}\), \(\mathfrak{p}_1\) deutlich zu unterscheiden. Da die dritte Potenz der Zahl \(\mu=\alpha-a\) durch 3 theilbar ist, so muss \(\mu\) durch \(\mathfrak{p}\mathfrak{p}_1\), also \(\mu^2\) durch \(\mathfrak{p}^2\mathfrak{p}_1^2=3\mathfrak{p}_1\), mithin auch durch 3 theilbar sein; nun ist aber
\[\begin{aligned}\mu^2&=(\alpha-a)^2=\alpha^2-2a\alpha+a^2=b\beta-2a\alpha+a^2\\ &=(1+a\alpha+b\beta)+(a^2-1-3a\alpha),\end{aligned}\]
und da der zweite eingeklammerte Bestandtheil offenbar durch 3 theilbar ist, so gilt dasselbe auch von dem ersten; setzen wir daher
\[\gamma=\frac{1+a\alpha+b\beta}{3},\]
so ist \(\gamma\) eine \emph{ganze} Zahl; durch Einführung derselben geht die obige Gleichung, weil \(a^2-1\equiv-3c\Mod{9}\) ist, in die Congruenz
\[\mu^2\equiv 3(\gamma-c-a\alpha)\Mod{9}\]
über, und da die Zahlen \(\mu^2\) und 9 durch \(3\mathfrak{p}_1\) theilbar sind, so folgt \(\gamma\equiv c+a\alpha\Mod{\mathfrak{p}_1}\); da ferner \(\mu=\alpha-a\) durch \(\mathfrak{p}_1\) theilbar, also \(\alpha\equiv a\), \(a\alpha\equiv a^2\equiv 1\Mod{\mathfrak{p}_1}\) ist, so ergiebt sich
\[\gamma\equiv c+1\Mod{\mathfrak{p}_1}.\]

Um eine ähnliche Congruenz für das andere Primideal \(\mathfrak{p}\) zu erhalten, setze man die kubische Gleichung, deren Wurzel \(\mu\) ist, in die Form
\[\mu(\mu^2+3a\alpha)+a(a^2-b^2)=0;\]
da \(a^2-b^2\) durch 9, also durch \(\mathfrak{p}^4\) theilbar ist, so folgt hieraus die Congruenz
\[\mu(\mu^2+3a\alpha)\equiv 0\Mod{\mathfrak{p}^4};\]
nun ist \(\mu\) zwar durch \(\mathfrak{p}\mathfrak{p}_1\), aber nicht durch \(\mathfrak{p}^2\) theilbar (weil sonst \(\mu\) durch \(\mathfrak{p}^2\mathfrak{p}_1\), also durch 3 theilbar wäre), mithin
\[\mu^2+3a\alpha\equiv 0\Mod{\mathfrak{p}^3};\] \NFolio{C00}{51}vergleicht man dies mit der obigen Congruenz
\[\mu^2+3a\alpha\equiv 3(\gamma-c)\Mod{9},\]
welche, weil 9 durch \(\mathfrak{p}^4\) theilbar ist, auch für den Modul \(\mathfrak{p}^3\) gilt, so folgt\Sic{d004} dass \(3(\gamma-c)\) durch \(\mathfrak{p}^3\) theilbar ist, und da 3 zwar durch \(\mathfrak{p}^2\), aber nicht durch \(\mathfrak{p}^3\) theilbar ist, so ergiebt sich die gesuchte Congruenz
\[\gamma\equiv c\Mod{\mathfrak{p}}.\]

Besonders hervorzuheben ist aber noch das obige Resultat, dass es in jedem Körper zweiter Art eine ganze Zahl \(\gamma\) giebt, welche \emph{nicht} in dem Modul \(\mathfrak{n}\) enthalten ist; hieraus folgt, dass die Hauptordnung \(\mathfrak{o}\) ein \emph{echter} Theiler von \(\mathfrak{n}\), also \((\mathfrak{o},\mathfrak{n})>1\) ist.

\Head{\SecMark{C00-s4}{§ 4. Die Grundzahl D}§ 4.}
\Head{Die Grundzahl \(D\).}
Mit Hülfe der eben geführten Untersuchung über die in \(3ab\) aufgehenden Primideale gelingt es nun ohne Schwierigkeit, die Hauptordnung \(\mathfrak{o}\) jedes reinen kubischen Körpers \(K\) und hiermit seine Grundzahl \(D\), sowie die in den Gleichungen
\[3ab=k(\mathfrak{o},\mathfrak{n}), \quad D=-3k^2\]
auftretenden natürlichen Zahlen \(k\) und \((\mathfrak{o},\mathfrak{n})\) zu bestimmen. Nach einem allgemeinen Satze der Modultheorie (D. \Go{de-V94-s171}{§ 171}. I. S. 511) ist \(\mathfrak{o}(\mathfrak{o},\mathfrak{n})>\mathfrak{n}\), d. h. jede Zahl des Moduls \(\mathfrak{o}\) wird durch Multiplication mit \((\mathfrak{o},\mathfrak{n})\) in eine Zahl des Moduls \(\mathfrak{n}\) verwandelt. Bedeutet daher \(\omega\) jede beliebige \emph{ganze} Zahl des Körpers \(K\), d. h. jede in \(\mathfrak{o}\) enthaltene Zahl, so wird \((\mathfrak{o},\mathfrak{n})\omega\), also auch \(k(\mathfrak{o},\mathfrak{n})\omega=3ab\omega\) in dem Modul \(\mathfrak{n}\) enthalten sein, und folglich ist
\[3ab\omega=z+x\alpha+y\beta,\]
wo \(z\), \(x\), \(y\) \emph{ganze rationale} Zahlen bedeuten; um daher alle Zahlen \(\omega\) zu finden, haben wir alle Systeme \(z\), \(x\), \(y\) zu suchen, für welche
\[z+x\alpha+y\beta\equiv 0\Mod{3ab}\]
wird. Bedeutet nun zunächst \(p\) eine in \(a\) aufgehende natürliche Primzahl, so ist, wie in \Go{de-C00-s3}{§ 3} gezeigt ist, \(\mathfrak{o}p=\mathfrak{p}^3\), und da \(\alpha^3=ab^2\), \(\beta^3=a^2b\) ist, so leuchtet ein, dass \(\mathfrak{p}\) die höchste in \(\alpha\), und \(\mathfrak{p}^2\) die höchste in \(\beta\) aufgehende Potenz des Primideals \(\mathfrak{p}\) ist. Aus der Congruenz
\[z+x\alpha+y\beta\equiv 0\Mod{\mathfrak{p}^3}\]
folgt daher zunächst \(z\equiv 0\Mod{\mathfrak{p}}\), mithin muss \(z\) als rationale Zahl auch \NFolio{C00}{52}durch \(p\), also durch \(\mathfrak{p}^3\) theilbar sein (D. \Go{de-V94-s179}{§ 179}. S. 563), und hierdurch kommt die vorstehende Congruenz auf
\[x\alpha+y\beta\equiv 0\Mod{\mathfrak{p}^3}\]
zurück. Aus dieser Congruenz folgt wieder \(x\alpha\equiv 0\Mod{\mathfrak{p}^2}\), und da \(\alpha\) nicht durch \(\mathfrak{p}^2\) theilbar ist, so muss die rationale Zahl \(x\) durch \(\mathfrak{p}\), also auch durch \(p\) theilbar sein. Hierdurch reducirt sich unsere Congruenz auf \(y\beta\equiv 0\Mod{\mathfrak{p}^3}\), und da \(\beta\) nicht durch \(\mathfrak{p}^3\) theilbar ist, so muss auch die rationale Zahl \(y\) durch \(\mathfrak{p}\), also auch durch \(p\) theilbar sein. Mithin sind alle drei Zahlen \(z\), \(x\), \(y\) durch \(p\) theilbar.

Offenbar gilt ganz dasselbe für jede in \(b\), also für jede in \(ab\) aufgehende natürliche Primzahl \(p\), und da \(ab\) ein Product von lauter verschiedenen Primzahlen \(p\) ist, so müssen die ganzen rationalen Zahlen \(z\), \(x\), \(y\) alle durch \(ab\) theilbar, also von der Form
\[z=abw, \quad x=abu, \quad y=abv\]
sein, wo \(w\), \(u\), \(v\) wieder ganze rationale Zahlen bedeuten; zugleich wird
\[3\omega=w+u\alpha+v\beta,\]
mithin ist \(\mathfrak{o}3>\mathfrak{n}\), d. h. jede ganze Zahl \(\omega\) wird schon durch Multiplication mit 3 in eine Zahl des Moduls \(\mathfrak{n}\) verwandelt.

Ist nun \(ab\) theilbar durch 3, gehört also die Zahl 3 zu den eben betrachteten Primzahlen \(p\), so müssen auch die Zahlen \(w\), \(u\), \(v\) durch 3 theilbar sein, mithin ist jede Zahl \(\omega\) auch in \(\mathfrak{n}\) enthalten, d. h. es ist \(\mathfrak{o}=\mathfrak{n}\), \((\mathfrak{o},\mathfrak{n})=1\), \(k=3ab\). Betrachten wir ferner den anderen Fall, in welchem \(K\) ebenfalls ein Körper \emph{erster} Art, also \(a^2\equiv b^2\equiv 1\Mod{3}\), aber \(a^2-b^2\) nicht durch 9 theilbar ist, so ist (nach \Go{de-C00-s3}{§ 3}) auch jetzt \(\mathfrak{o}3=\mathfrak{p}^3\), und die Zahl \(\mu=\alpha-a\) ist durch \(\mathfrak{p}\), aber nicht durch \(\mathfrak{p}^2\) theilbar. Multiplicirt man nun mit \(b\) und bedenkt, dass \(b\beta=\alpha^2=(\mu+a)^2\) ist, so wird
\[\begin{aligned}3b\omega&=bw+bu(\mu+a)+v(\mu+a)^2\\ &=x_0+x_1\mu+x_2\mu^2,\end{aligned}\]
wo die Zahlen
\[x_0=bw+abu+a^2v, \quad x_1=bu+2av, \quad x_2=v\]
ebenfalls ganze rationale Zahlen sind und der Congruenz
\[x_0+x_1\mu+x_2\mu^2\equiv 0\Mod{\mathfrak{p}^3}\]
genügen; da aber \(\mathfrak{p}\) und \(\mathfrak{p}^2\) die höchsten resp. in \(\mu\) und \(\mu^2\) aufgehenden \NFolio{C00}{53}Potenzen von \(\mathfrak{p}\) sind, so ergiebt sich ebenso wie oben, dass die Zahlen \(x_0\), \(x_1\), \(x_2\) der Reihe nach durch \(\mathfrak{p}\), also auch durch 3 theilbar sind, und hieraus folgt offenbar, dass auch die Zahlen \(v\), \(u\), \(w\) der Reihe nach durch 3 theilbar sind; mithin ist auch in diesem Falle jede Zahl \(\omega\) in dem Modul \(\mathfrak{n}\) enthalten, und es gilt folglich der

\textbf{Satz.} \emph{Ist \(K\) ein Körper erster Art, so ist}
\[\begin{gathered}\mathfrak{o}=\mathfrak{n}=[1,\alpha,\beta],\\ k=3ab, \quad D=-3k^2.\end{gathered}\]

Zugleich ergiebt sich für diesen Fall, wie der Leser aus \Go{de-C00-s3}{§ 3} leicht ableiten wird, die folgende Darstellung aller in der Grundzahl \(D\) aufgehenden Primideale \(\mathfrak{p}\). Geht \(\mathfrak{p}\) in \(ab\) auf, so ist
\[\mathfrak{p}=[p,\alpha,\beta],\]
wo \(p\) wieder die durch \(\mathfrak{p}\) theilbare natürliche Primzahl bedeutet; geht aber \(\mathfrak{p}\) nicht in \(ab\) auf, ist also \(p=3\), und \(ab\) nicht theilbar durch 3, so ist
\[\mathfrak{p}=[3,\alpha-a,\beta-b].\]

Hierauf wenden wir uns zu den Körpern \(K\) von \emph{zweiter} Art, also zu den Körpern \(K\), welche durch die Congruenz \(a\equiv\pm b\Mod{9}\) charakterisirt sind, woraus zugleich folgt, dass \(ab\) nicht durch 3 theilbar ist. Wir haben schon am Schlusse von \Go{de-C00-s3}{§ 3} hervorgehoben, dass in diesem Falle die Hauptordnung \(\mathfrak{o}\) ein echter Theiler des Moduls \(\mathfrak{n}\), also \((\mathfrak{o},\mathfrak{n})>1\) ist; da ferner in dem gegenwärtigen \Go{de-C00-s4}{§ 4} bewiesen ist, dass der Modul \(\mathfrak{n}\) immer ein Theiler des Hauptideals \(\mathfrak{o}3\) ist, so ist nach zwei allgemeinen Sätzen der Modul- und Idealtheorie (D. \Go{de-V94-s171}{§ 171}. S. 510 und \Go{de-V94-s180}{§ 180}. S. 564)
\[(\mathfrak{o},\mathfrak{n})(\mathfrak{n},\mathfrak{o}3)=(\mathfrak{o},\mathfrak{o}3)=N(\mathfrak{o}3)=N(3)=3^3,\]
also ist \((\mathfrak{o},\mathfrak{n})\) eine der Potenzen \(3\), \(3^2\), \(3^3\); zufolge \Go{de-C00-s3}{§ 3} ist aber auch \(3ab=k(\mathfrak{o},\mathfrak{n})\), und da \(ab\) nicht durch 3 theilbar ist, so ergiebt sich \((\mathfrak{o},\mathfrak{n})=3\), \(k=ab\). Es ist nun auch leicht, die Hauptordnung \(\mathfrak{o}\) als endlichen Modul darzustellen. Zu diesem Zweck erinnern wir an das in \Go{de-C00-s3}{§ 3} gewonnene Resultat, dass die in \(\mathfrak{n}\) nicht enthaltene Zahl
\[\gamma=\frac{1+a\alpha+b\beta}{3}\]
eine ganze Zahl, also in \(\mathfrak{o}\) enthalten ist; setzen wir daher
\[\mathfrak{o}_1=\mathfrak{n}+[\gamma]=[1,\alpha,\beta,\gamma],\]
so ist der Modul \(\mathfrak{o}_1\) ein Vielfaches von \(\mathfrak{o}\) und zugleich ein Theiler von \(\mathfrak{n}\) \NFolio{C00}{54}(nämlich der grösste gemeinsame Theiler von \(\mathfrak{n}\) und \([\gamma]\)), und hieraus folgt nach dem schon vorher benutzten Modulsatze
\[(\mathfrak{o},\mathfrak{o}_1)(\mathfrak{o}_1,\mathfrak{n})=(\mathfrak{o},\mathfrak{n})=3;\]
da endlich die in \(\mathfrak{o}_1\) enthaltene Zahl \(\gamma\) nicht in \(\mathfrak{n}\) enthalten, also \(\mathfrak{o}_1\) ein \emph{echter} Theiler von \(\mathfrak{n}\), mithin \((\mathfrak{o}_1,\mathfrak{n})>1\) ist, so folgt\Fn{Diese Folgerung \((\mathfrak{o}_1,\mathfrak{n})=3\) bestätigt sich leicht durch die Bemerkung, dass die drei Zahlen \(0\), \(\gamma\), \(2\gamma\) offenbar ein Restsystem von \(\mathfrak{o}_1\) nach \(\mathfrak{n}\) bilden (D. \Go{de-V94-s171}{§ 171}. S. 509).}, dass \((\mathfrak{o}_1,\mathfrak{n})=3\), \((\mathfrak{o},\mathfrak{o}_1)=1\), also \(\mathfrak{o}=\mathfrak{o}_1\) sein muss, womit die gesuchte Darstellung von \(\mathfrak{o}\) gefunden ist. Bedenkt man noch, dass \(1=3\gamma-a\alpha-b\beta\) ist, so leuchtet ein, dass \(\mathfrak{o}\) auch als dreigliedriger Modul \([\gamma,\alpha,\beta]\) darstellbar ist. Das Resultat unserer Untersuchung besteht daher in dem folgenden

\textbf{Satz.} \emph{Ist \(K\) ein Körper zweiter Art, so ist}
\[\begin{gathered}\mathfrak{o}=\mathfrak{n}+[\gamma]=[1,\alpha,\beta,\gamma]=[\gamma,\alpha,\beta],\\ k=ab, \quad D=-3k^2.\end{gathered}\]

Auch für diesen Fall lässt sich die Darstellung der in \(D\) aufgehenden Primideale \(\mathfrak{p}\) in Form von endlichen Moduln leicht aus \Go{de-C00-s3}{§ 3} ableiten; da sie aber für den weiteren Verlauf unserer Untersuchung nicht erforderlich ist, so begnügen wir uns, die Resultate kurz anzugeben. Geht die durch \(\mathfrak{p}\) theilbare natürliche Primzahl \(p\) in \(ab\) auf, so ist
\[\mathfrak{p}=[p\gamma,\alpha,\beta]=\mathfrak{o}[p,\alpha,\beta];\]
ist aber \(p=3\), so findet man für die in der Zerlegung \(\mathfrak{o}3=\mathfrak{p}^2\mathfrak{p}_1\) auftretenden Primideale \(\mathfrak{p}\), \(\mathfrak{p}_1\) und deren Product die Darstellungen
\[\begin{aligned}\mathfrak{p}\mathfrak{p}_1&=[3,\alpha-a,\beta-b],\\ \mathfrak{p}&=\mathfrak{p}\mathfrak{p}_1+[\gamma-c]=[3,\gamma-c,\alpha-a,\beta-b],\\ \mathfrak{p}_1&=\mathfrak{p}\mathfrak{p}_1+[\gamma-c-1]=[3,\gamma-c-1,\alpha-a,\beta-b],\end{aligned}\]
und das Product \(\mathfrak{p}\mathfrak{p}_1\) ist zugleich der \emph{Führer der Ordnung} \(\mathfrak{n}\), d. h. der Quotient \(\mathfrak{n}:\mathfrak{o}\) oder auch der grösste gemeinsame Theiler aller in der Ordnung \(\mathfrak{n}\) enthaltenen Ideale (D. \Go{de-V94-s180}{§ 180}. S. 572).~---

Nachdem in allen Fällen gezeigt ist, wie die Grundzahl \(D=-3k^2\) von den beiden Invarianten \(a\), \(b\) abhängt, bemerken wir zum Schluss, dass --- im Gegensatz zu der Theorie der quadratischen Körper --- der reine kubische Körper \(K\) oder vielmehr das System der drei conjugirten Körper \(K\), \(K'\), \(K''\) offenbar durch die gemeinsame Grundzahl \(D\) im allgemeinen \NFolio{C00}{55}noch nicht vollständig bestimmt ist; so z. B. tritt in den beiden Zeilen 4 und 5 der Tabelle (\Go{de-C00-s2}{§ 2}) derselbe Werth \(k=18\) auf, mithin haben die beiden gänzlich verschiedenen Körpersysteme \(K\), \(K'\), \(K''\), von denen das eine durch \(\sqrt[3]{6}\), das andere durch \(\sqrt[3]{12}\) erzeugt wird, dieselbe Grundzahl \(D=-2^2\cdot 3^5\), und Aehnliches wiederholt sich in den Zeilen 13, 14 und in den Zeilen 17, 18 der Tabelle. Dass dieselbe Erscheinung auch bei Körpern zweiter Art auftritt, zeigt die Vergleichung des Invariantenpaars \(a=34=2\cdot 17\), \(b=7\) mit dem Invariantenpaar \(a=119=7\cdot 17\), \(b=2\), denen derselbe Werth \(k=ab=2\cdot 7\cdot 17\), also dieselbe Grundzahl \(D=-3\cdot 2^2\cdot 7^2\cdot 17^2\) entspricht, weil in beiden Fällen \(a\equiv b\Mod{9}\) ist.

\Head{\SecMark{C00-s5}{§ 5. Die in der Grundzahl nicht aufgehenden Primideale}§ 5.}
\Head{Die in der Grundzahl nicht aufgehenden Primideale.}
Wir wenden uns jetzt zu der Aufgabe, auch alle diejenigen natürlichen Primzahlen \(p\), welche \emph{nicht} in der Grundzahl \(D\) aufgehen, in ihre idealen Primfactoren \(\mathfrak{p}\) zu zerlegen. Um die Körper von erster und zweiter Art gemeinsam zu behandeln, erinnern wir daran, dass (nach \Go{de-C00-s4}{§ 4}) jede ganze Zahl \(\omega\) in \(K\) durch Multiplication mit 3 jedenfalls in eine Zahl des Moduls \(\mathfrak{n}=[1,\alpha,\beta]\) verwandelt wird; da \(p\equiv\pm 1\Mod{3}\), so ist also auch das Product \((1\mp p)\omega\), welches \(\equiv\omega\Mod{p}\) ist, in \(\mathfrak{n}\) enthalten, und man kann daher immer
\[\omega\equiv z+x\alpha+y\beta\Mod{p}\]
setzen, wo \(z\), \(x\), \(y\) \emph{ganze} rationale Zahlen bedeuten. Durchläuft jede von ihnen ein bestimmtes System von \(p\) incongruenten Zahlen \(\Mod{p}\), so nimmt der Ausdruck rechter Hand \(p^3\) verschiedene Werthe \(\nu\) an, und jede in \(\mathfrak{n}\) enthaltene Zahl ist wenigstens einer dieser Zahlen \(\nu\) congruent \(\Mod{p}\); zufolge der vorstehenden Congruenz ist aber auch jede ganze, d. h. jede in \(\mathfrak{o}\) enthaltene Zahl \(\omega\) mit einer Zahl \(\nu\) congruent, und da die Anzahl \((\mathfrak{o},\mathfrak{o}p)\) aller nach \(p\) incongruenten Zahlen \(\omega\) ebenfalls \(=N(\mathfrak{o}p)=N(p)=p^3\) ist, so ergiebt sich, dass die genannten Zahlen \(\nu\) sämmtlich incongruent \(\Mod{p}\) sind und folglich ein Restsystem von \(\mathfrak{o}\) nach \(\mathfrak{o}p\) bilden (D. \Go{de-V94-s180}{§ 180}. S. 564); es kann daher auch \emph{nur dann} \(\omega\equiv 0\Mod{p}\) werden, wenn \(z\equiv x\equiv y\equiv 0\Mod{p}\) ist.\Fn{In der Zeichensprache der Modul- und Idealtheorie (D. \Go{de-V94-s169}{§ 169}. S. 496, 498 und \Go{de-V94-s171}{§ 171}. S. 510 und \Go{de-V94-s180}{§ 180}. S. 564) drücken sich diese Beziehungen zwischen \(\mathfrak{o}\), \(\mathfrak{n}\) und \(p\) auf folgende Weise aus: \(\mathfrak{n}+\mathfrak{o}p=\mathfrak{o}\), \(\mathfrak{n}-\mathfrak{o}p=\mathfrak{n}p\), also \((\mathfrak{n},\penalty300 \mathfrak{o}p)=(\mathfrak{n},\penalty300 \mathfrak{n}p)=(\mathfrak{o},\penalty300 \mathfrak{o}p)=N(p)=p^3\).}

\NFolio{C00}{56}Benutzt man nun den für alle ganzen algebraischen Zahlen \(\xi\), \(\eta\), \(\zeta\ldots\) geltenden Satz (D. \Go{de-V94-s185}{§ 185}. S. 617)
\[(\xi+\eta+\zeta+\cdots)^p\equiv\xi^p+\eta^p+\zeta^p+\cdots\Mod{p}\]
und bedenkt, dass nach \Name{Fermat} für jede ganze \emph{rationale} Zahl \(z\) immer \(z^p\equiv z\Mod{p}\) ist, so ergiebt sich
\[\omega^p\equiv z+x\alpha^p+y\beta^p\Mod{p}\]
und durch Wiederholung dieses Verfahrens allgemein
\[\omega^{p^n}\equiv z+x\alpha^{p^n}+y\beta^{p^n}\Mod{p},\]
wo \(n\) jede natürliche Zahl bedeutet. Das Verhalten der Primzahl \(p\) ist nun ganz verschieden, je nachdem \(p\equiv+1\) oder \(p\equiv-1\Mod{3}\) ist; wir trennen daher unsere Untersuchung in zwei Haupttheile und betrachten zuerst den einfacheren Fall
\[p=3m-1\equiv-1\Mod{3}. \tag{I.}\]

Dann ist \(p^2-1=(p+1)(p-1)=3m(p-1)\), und da \(ab\) nicht durch \(p\) theilbar ist, so folgt aus dem Satze von \Name{Fermat}
\[\begin{aligned}\alpha^{p^2-1}&=(ab^2)^{m(p-1)}\equiv 1\Mod{p}\\ \beta^{p^2-1}&=(a^2b)^{m(p-1)}\equiv 1\Mod{p},\end{aligned}\]
also
\[\alpha^{p^2}\equiv\alpha, \quad \beta^{p^2}\equiv\beta\Mod{p},\]
und folglich genügt jede ganze Zahl \(\omega\) des Körpers \(K\) der Congruenz
\[\omega^{p^2}\equiv\omega\Mod{p}.\]

Hieraus folgt \emph{erstens}, dass \(p\) durch kein Primidealquadrat theilbar sein kann; denn wenn in irgend einem endlichen Körper jede ganze Zahl \(\omega\) einer Congruenz von der Form
\[\omega\equiv\lambda\omega^2+\mu\omega^3+\nu\omega^4+\cdots\Mod{\mathfrak{a}}\]
genügt, wo \(\mathfrak{a}\) ein bestimmtes Ideal, und \(\lambda\), \(\mu\), \(\nu\ldots\) bestimmte ganze Zahlen dieses Körpers sind, so müsste, wenn \(\mathfrak{a}\) durch das Quadrat eines Primideals \(\mathfrak{p}\) theilbar wäre, jede durch \(\mathfrak{p}\) theilbare Zahl \(\omega\) auch durch \(\mathfrak{p}^2\) theilbar, d. h. es müsste \(\mathfrak{p}\) selbst durch \(\mathfrak{p}^2\) theilbar sein, was unmöglich ist.

Da ferner die Anzahl der incongruenten Wurzeln \(\omega\) der obigen Congruenz \(=(\mathfrak{o},\mathfrak{o}p)=p^3\), also grösser als ihr Grad \(p^2\) ist, so folgt \emph{zweitens} (D. \Go{de-V94-s180}{§ 180}. S. 570), dass \(\mathfrak{o}p\) selbst kein Primideal, also ein Product von zwei \NFolio{C00}{57}oder drei verschiedenen Primidealen ist. Im letzteren Falle müssten diese drei Primideale, weil das Product ihrer Normen \(=N(\mathfrak{o}p)=p^3\) ist (D. \Go{de-V94-s180}{§ 180}. S. 564), alle vom ersten Grade sein, es müsste daher (D. \Go{de-V94-s180}{§ 180}. V. S. 570), wenn \(\omega\) jede ganze Zahl bedeutet, \(\omega^p-\omega\) durch jedes dieser Primideale, also auch durch ihr Product \(\mathfrak{o}p\) theilbar sein; nun ist aber z. B. \(\alpha^{p-2}=\alpha^{3(m-1)}=(ab^2)^{m-1}\), und \(\alpha^2=b\beta\), also \(\alpha^p=g\beta\), wo \(g\) eine ganze rationale Zahl bedeutet, mithin ist die in \(\mathfrak{n}\) enthaltene Zahl \(\alpha-\alpha^p=\alpha-g\beta\) \emph{nicht} durch \(p\) theilbar, und folglich unsere Annahme unzulässig. Das Resultat unserer Untersuchung besteht also darin, dass \(\mathfrak{o}p\) ein Product von zwei verschiedenen Primidealen \(\mathfrak{p}\), \(\mathfrak{p}_1\) ist; offenbar muss das eine vom ersten, das andere vom zweiten Grade sein, und wir können daher
\[\mathfrak{o}p=\mathfrak{p}\mathfrak{p}_1, \quad N(\mathfrak{p})=p, \quad N(\mathfrak{p}_1)=p^2\]
setzen. --- Hierauf wenden wir uns zu dem Falle
\[p=3m+1\equiv+1\Mod{3}. \tag{II.}\]

Dann hat bekanntlich (D. § 31. S. 73) die Congruenz \(u^3\equiv 1\Mod{p}\) drei incongruente rationale Wurzeln \(u\equiv 1\), \(r\), \(r^2\), wo
\[r^2+r+1\equiv 0\Mod{p}\]
ist; bedeutet ferner \(c\) irgend eine durch \(p\) nicht theilbare ganze rationale Zahl, so ist \(c^{p-1}=c^{3m}\equiv 1\Mod{p}\), und folglich \(c^m\equiv r^e\Mod{p}\), wo der Exponent \(e\) nach dem Modul 3 bestimmt ist; je nachdem \(e\) durch 3 theilbar oder untheilbar ist, ist die Zahl \(c\) \emph{kubischer Rest} oder \emph{Nichtrest} von \(p\), d. h. die Congruenz \(w^3\equiv c\Mod{p}\) hat im ersten Falle drei incongruente Wurzeln \(w\), im letzteren gar keine.

Wendet man dies auf die Zahl \(c=ab^2\) an und bedenkt, dass \((ab^2)(a^2b)=(ab)^3\) ist, so kann man gleichzeitig
\[(ab^2)^m\equiv r^e, \quad (a^2b)^m\equiv r^{2e}\Mod{p}\]
setzen, und hieraus folgt
\[\left.\begin{aligned}\alpha^p\equiv\alpha r^e, \quad \alpha^{p^2}\equiv\alpha r^{2e}, \quad \alpha^{p^3}\equiv\alpha\\ \beta^p\equiv\beta r^{2e}, \quad \beta^{p^2}\equiv\beta r^e, \quad \beta^{p^3}\equiv\beta\end{aligned}\right\}\Mod{p},\]
mithin genügt jede ganze Zahl \(\omega\) der Congruenz
\[\omega^{p^3}\equiv\omega\Mod{p}.\]

Hieraus folgt wieder \emph{erstens}, dass \(p\) durch kein Primidealquadrat theilbar ist. Wir wollen \emph{zweitens} beweisen, dass \(p\) durch kein Primideal \NFolio{C00}{58}zweiten Grades \(\mathfrak{p}\) theilbar sein kann; wäre dies nämlich der Fall, so müsste (D. \Go{de-V94-s180}{§ 180}. V. S. 570) jede ganze Zahl \(\omega\) ausser der vorstehenden auch den Congruenzen \(\omega^{p^2}\equiv\omega\Mod{\mathfrak{p}}\), \(\omega^{p^3}\equiv\omega^p\Mod{\mathfrak{p}}\), mithin auch der Congruenz \(\omega^p\equiv\omega\Mod{\mathfrak{p}}\) genügen; dann wäre aber die Anzahl \((\mathfrak{o},\mathfrak{p})=N(\mathfrak{p})=p^2\) der incongruenten Wurzeln \(\omega\) dieser letzten Congruenz grösser als ihr Grad \(p\), was unmöglich ist (D. \Go{de-V94-s180}{§ 180}. S. 570), und folglich ist unsere Annahme, \(p\) sei durch ein Primideal zweiten Grades theilbar, unzulässig.

Es bleiben daher nur zwei Fälle übrig: entweder ist \(\mathfrak{o}p\) ein Product von drei verschiedenen Primidealen ersten Grades \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), oder \(\mathfrak{o}p\) ist selbst ein Primideal dritten Grades. Im ersteren Falle ist \(\omega^p-\omega\) für jede ganze Zahl \(\omega\) durch jedes der drei Primideale \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), also auch durch ihr Product \(\mathfrak{o}p\) theilbar; wendet man dies auf die Zahl \(\omega=\alpha\) an, so folgt, dass \(\alpha(1-r^e)\) durch \(p\) theilbar ist, und da \(\alpha\) relative Primzahl zu \(p\) ist, so ergiebt sich \(r^e\equiv 1\Mod{p}\), also \(e\equiv 0\Mod{3}\), d. h. die Zahl \(ab^2\) (und ebenso \(a^2b\)) ist kubischer Rest von \(p\). Umgekehrt, wenn dies der Fall, also \(e\) durch 3 theilbar ist, so folgt \(\alpha^p\equiv\alpha\), \(\beta^p\equiv\beta\Mod{p}\), also auch allgemein \(\omega^p\equiv\omega\Mod{p}\), und es kann daher \(\mathfrak{o}p\) kein Primideal sein, weil sonst die Anzahl \((\mathfrak{o},\mathfrak{o}p)=p^3\) der incongruenten Wurzeln \(\omega\) dieser Congruenz grösser als ihr Grad \(p\) wäre. Das Resultat unserer Untersuchung besteht also hierin: Es ist
\[\mathfrak{o}p=\mathfrak{p}\mathfrak{p}_1\mathfrak{p}_2, \quad N(\mathfrak{p})=N(\mathfrak{p}_1)=N(\mathfrak{p}_2)=p,\]
wo \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) drei verschiedene Primideale bedeuten, oder es ist \(\mathfrak{o}p\) selbst ein Primideal dritten Grades, je nachdem die Zahl \(ab^2\) \emph{kubischer Rest oder Nichtrest von \(p\)} ist.

\Head{\SecMark{C00-s6}{§ 6. Die Dirichletsche Idealfunction}§ 6.}
\Head{Die \Name{Dirichlet}sche Idealfunction.}
Das Ziel, welches wir in der gegenwärtigen Abhandlung zu erreichen suchen, besteht in der \emph{Bestimmung der Anzahl \(h\) der Idealklassen im Körper \(K\)}. Die hierzu führende, von \Name{Dirichlet} vorgezeichnete Methode stützt sich bekanntlich (D. \Go{de-V94-s184}{§ 184}. S. 609--611) auf die Betrachtung der Function
\[J=\sum\frac{1}{N(\mathfrak{a})^s}=\prod\frac{1}{1-\frac{1}{N(\mathfrak{p})^s}},\]
wo \(\mathfrak{a}\) in der Summe alle Ideale, und \(\mathfrak{p}\) in dem Producte alle Primideale des Körpers durchläuft, und zwar kommt Alles darauf an zu untersuchen, \NFolio{C00}{59}wie sich diese Function \(J\) der Variabelen \(s\) für unendlich kleine positive Werthe von \(s-1\) verhält. Bezieht sich nämlich das Grenzzeichen lim auf diese Annäherung der Variabelen \(s\) an die Zahl 1, so wird
\[\lim(s-1)J=gh,\]
wo \(h\) die Klassenanzahl der Ideale, und \(g\) eine wesentlich von der Grundzahl \(D\) und von den Einheiten des Körpers abhängende Constante bedeutet, deren allgemeiner Ausdruck
\[g=\frac{2^\nu\pi^{n-\nu}E}{\sqrt{(D)}}\]
jetzt für unseren Fall eines reinen kubischen Körpers \(K\) zu specialisiren ist. Der Nenner \(\sqrt{(D)}\) ist die positive Quadratwurzel aus dem absoluten Werthe \((D)\) der Grundzahl \(D=-3k^2\), also \(\sqrt{(D)}=k\sqrt{3}\), wo \(\sqrt{3}\) positiv, und \(k=3ab\) oder \(=ab\) ist, je nachdem \(K\) ein Körper erster oder zweiter Art ist. Das Zeichen \(\pi\) hat die gewöhnliche Bedeutung der \Name{Ludolf}schen Zahl \(3{,}14159\ldots\), und \(n\) ist der Grad des Körpers \(K\), also \(n=3\). Die Zahl \(\nu\) ist dadurch bestimmt, dass \((2\nu-n)\) die Anzahl der reellen, also \(2(n-\nu)\) die Anzahl der imaginären unter den mit \(K\) conjugirten Körpern \(K\), \(K'\), \(K''\) ist; mithin ist \(\nu=2\). Die Constante \(E\) bestimmt sich durch \(rE=S'\), wo \(r\) die Anzahl 2 aller in dem (reellen) Körper \(K\) enthaltenen Einheitswurzeln \(\pm 1\), und \(S'\) den Regulator eines Fundamentalsystems \(S\) von \((\nu-1)\) Einheiten in \(K\) bedeutet (D. \Go{de-V94-s183}{§ 183}. S. 597, 602); da \(\nu=2\) ist, so besteht \(S\) aus einer einzigen Einheit \(\varepsilon>1\), und der Regulator \(S'\) ist \(=\log\varepsilon\), mithin \(E=\frac{1}{2}\log\varepsilon\) (und alle Einheiten in \(K\) haben die Form \(\pm\varepsilon^m\), wo \(m\) alle ganzen rationalen Zahlen durchläuft). Durch das Eintragen aller dieser Werthe in den obigen Ausdruck erhalten wir
\[g=\frac{2\pi\log\varepsilon}{k\sqrt{3}},\]
mithin
\[\lim(s-1)J=h\frac{2\pi\log\varepsilon}{k\sqrt{3}}.\]

Für die Bildung der Function \(J\), zu welcher wir jetzt übergehen, legen wir die Productform zu Grunde; durchläuft \(p\) alle natürlichen Primzahlen, und bezeichnen wir mit \(F(p)\) denjenigen Factor von \(J\), welcher von allen verschiedenen in \(p\) aufgehenden Primidealen \(\mathfrak{p}\) herrührt, so wird
\[J=\prod F(p);\] \NFolio{C00}{60}setzen wir ferner zur Abkürzung
\[P_n=\frac{1}{1-\frac{1}{p^{ns}}},\]
wo \(n\) irgend eine natürliche Zahl bedeutet, so ergeben sich (nach \Go{de-C00-s3}{§§ 3}, 5) die folgenden Regeln zur Bestimmung des Factors \(F(p)\).

1) Geht \(p\) in \(k\) auf, so ist \(\mathfrak{o}p=\mathfrak{p}^3\), wo \(\mathfrak{p}\) ein Primideal ersten Grades, also \(N(\mathfrak{p})=p\), mithin \(F(p)=P_1\).

2) Geht \(p\) nicht in \(k\), aber in \(D\) auf, so ist \(p=3\) und \(K\) ein Körper zweiter Art; dann ist \(\mathfrak{o}p=\mathfrak{o}3=\mathfrak{p}^2\mathfrak{p}_1\), wo \(\mathfrak{p}\) und \(\mathfrak{p}_1\) zwei verschiedene Primideale ersten Grades bedeuten, also \(N(\mathfrak{p})=N(\mathfrak{p}_1)=3=p\), mithin \(F(p)=P_1^2\).

3) Geht \(p\) nicht in \(D\) auf, und ist \(p\equiv-1\Mod{3}\), so ist \(\mathfrak{o}p=\mathfrak{p}\mathfrak{p}_1\), \(N(\mathfrak{p})=p\), \(N(\mathfrak{p}_1)=p^2\), mithin \(F(p)=P_1P_2\).

4) Geht \(p\) nicht in \(D\) auf, ist ferner \(p\equiv+1\Mod{3}\), und \(ab^2\) kubischer Rest von \(p\), so ist \(\mathfrak{o}p=\mathfrak{p}\mathfrak{p}_1\mathfrak{p}_2\), \(N(\mathfrak{p})=N(\mathfrak{p}_1)=N(\mathfrak{p}_2)=p\), mithin \(F(p)=P_1^3\).

5) Geht \(p\) nicht in \(D\) auf, ist ferner \(p\equiv+1\Mod{3}\) und \(ab^2\) kubischer Nichtrest von \(p\), so ist \(\mathfrak{o}p\) ein Primideal dritten Grades, mithin \(F(p)=P_3\).

\Head{\SecMark{C00-s7}{§ 7. Der quadratische Körper von der Grundzahl -3}§ 7.}
\Head{Der quadratische Körper von der Grundzahl \(-3\).}
Aus der Vergleichung der beiden letzten Regeln für die Primzahlen \(p\), welche \(\equiv+1\Mod{3}\) sind und nicht in \(D\) aufgehen, leuchtet ein, dass zur Bildung unserer Function \(J\) die \emph{Theorie der kubischen Reste} durchaus erforderlich ist. \Name{Gauss} hat sich seit dem Jahre 1805 mit dieser Theorie und derjenigen der biquadratischen Reste beschäftigt\Fn{Vergl. Bd. II seiner Werke, S. 50, 67, 102, 161, 165, 166, 171.} und hierbei bald die überaus folgenreiche Entdeckung gemacht, dass, um dieselben auf einen gleichen Grad von Vollkommenheit zu erheben wie die Lehre von den quadratischen Resten, das Gebiet der höheren Arithmetik, in welcher bis dahin nur rationale ganze Zahlen betrachtet waren, durch die Einführung von neuen ganzen Zahlen erweitert werden muss, welche aus dritten oder vierten Wurzeln der Einheit gebildet sind, und hiermit war zugleich der Grund für die allgemeine Theorie der ganzen algebraischen Zahlen gelegt. \Name{Gauss} hat aber von seinen Untersuchungen nur die auf die biquadratischen Reste bezüglichen theilweise veröffentlicht, und die in seinem Nachlass vorgefundenen \NFolio{C00}{61}Aufzeichnungen über die aus dritten Wurzeln der Einheit gebildeten Zahlen sind wegen ihrer Unvollständigkeit nicht in die Herausgabe seiner Werke aufgenommen\Fn{Vergl. unten \Go{de-C00-s11}{§ 11}.}. Den in diesem Zahlengebiete \(Q\) (dem quadratischen Körper von der Grundzahl \(-3\)) geltenden Reciprocitätssatz für die kubischen Reste hat zuerst \Name{Jacobi}\Fn{Ueber die Kreistheilung und ihre Anwendung auf die Zahlentheorie (Monatsberichte der Berliner Akademie vom Jahre 1837, wieder abgedruckt in \Name{Crelle}s Journal, Bd. 30; 1846).} bekannt gemacht und in seinen Vorlesungen bewiesen; derselbe, aus der Theorie der Kreistheilung gezogene Beweis ist später von \Name{Eisenstein}\Fn{Beweis des Reciprocitätssatzes für die kubischen Reste in der Theorie der aus dritten Wurzeln der Einheit zusammengesetzten complexen Zahlen (\Name{Crelle}s Journal Bd. 27; 1844). --- Nachtrag zum kubischen Reciprocitätssatze für die aus dritten Wurzeln der Einheit zusammengesetzten complexen Zahlen. Kriterien des kubischen Charakters der Zahl 3 und ihrer Theiler (\Name{Crelle}s Journal Bd. 28; 1844).}, der ihn ohne Zweifel unabhängig von \Name{Jacobi} gefunden hat, zuerst veröffentlicht. Da dieser Gegenstand seitdem von mehreren Autoren\Fn{Vergl. namentlich \Name{Bachmann}: Die Lehre von der Kreistheilung und ihre Beziehungen zur Zahlentheorie. Leipzig, 1872 (Vorlesungen 14 und 15).} behandelt und als hinreichend bekannt anzusehen ist, so begnügen wir uns, die wichtigsten, für unsere Untersuchung nothwendigen Thatsachen kurz in Erinnerung zu bringen.

Der durch die imaginäre dritte Einheitswurzel \(\varrho\) erzeugte quadratische Körper \(Q\) von der Grundzahl \(-3\) besteht aus allen Zahlen \(\omega\) von der Form \(x+y\varrho\), wo \(x\), \(y\) rationale Zahlen bedeuten, und jede solche Zahl \(\omega\) geht durch die nicht identische Permutation des Körpers in die conjugirte Zahl \(\omega'=x+y\varrho^2=x-y-y\varrho\) über. Da von den Zahlen des reinen kubischen Körpers \(K\) im Folgenden gar nicht mehr die Rede sein wird, so bezeichnen wir die Norm \(\omega\omega'=x^2-xy+y^2\) unbedenklich mit \(N(\omega)\), und ebenso setzen wir die aus allen \emph{ganzen} Zahlen \(\omega\) bestehende Hauptordnung \([1,\varrho]=\mathfrak{o}\). Die sechs Einheiten des Körpers sind die Zahlen \(\pm 1\), \(\pm\varrho\), \(\pm\varrho^2\), die wir gemeinsam immer mit \(\sigma\) bezeichnen. Alle Ideale des Körpers sind Hauptideale, d. h. jede von 0 und den Einheiten \(\sigma\) verschiedene ganze Zahl ist entweder eine Primzahl \(\pi\) des Körpers, oder sie ist zusammengesetzt, und im letzteren Falle kann sie stets und wesentlich nur auf eine einzige Art als Product von lauter Primzahlen \(\pi\) dargestellt werden, wobei die sechs mit einer Zahl \(\omega\) associirten Zahlen \(\sigma\omega\) als nicht wesentlich \NFolio{C00}{62}verschieden angesehen werden. Das System aller Primzahlen \(\pi\) ergiebt sich in folgender Weise aus der Betrachtung der durch sie theilbaren natürlichen Primzahlen \(p\). Die Zahl \(p=3=(1-\varrho)(1-\varrho^2)=-\varrho^2(1-\varrho)^2\) ist wesentlich das Quadrat der Primzahl ersten Grades \(\pi=1-\varrho\); ist \(p\equiv+1\Mod{3}\), so ist \(p=\pi\pi'=N(\pi)=N(\pi')\) das Product von zwei conjugirten, wesentlich verschiedenen Primzahlen ersten Grades \(\pi\) und \(\pi'\); ist \(p\equiv-1\Mod{3}\), so ist \(p\) selbst eine Primzahl zweiten Grades \(\pi\) in \(Q\), also \(N(\pi)=p^2\). Mit Ausnahme des ersten dieser drei Fälle ist daher immer \(N(\pi)\equiv+1\Mod{3}\).

Ist \(\mu\) irgend eine von 0 verschiedene Zahl in \(\mathfrak{o}\), so ist \(N(\mu)\) die Anzahl \((\mathfrak{o},\mathfrak{o}\mu)\) aller nach \(\mu\) incongruenten Zahlen in \(\mathfrak{o}\); bezeichnen wir ferner mit \(\varphi'(\mu)\) die Anzahl derjenigen incongruenten Zahlen \(\omega\), welche relative Primzahlen zu \(\mu\) sind, so ist \(\varphi'(\sigma)=1\) und, wenn \(\mu\) keine Einheit ist,
\[\varphi'(\mu)=N(\mu)\prod\left(1-\frac{1}{N(\pi)}\right),\]
wo \(\pi\) alle wesentlich verschiedenen, in \(\mu\) aufgehenden Primzahlen durchläuft; zugleich ist
\[\omega^{\varphi'(\mu)}\equiv 1\Mod{\mu}.\]

Ist \(\pi\) eine \emph{von \((1-\varrho)\) verschiedene Primzahl}, also \(N(\pi)=3m+1\), \(\varphi'(\pi)=3m\), so genügt jede durch \(\pi\) nicht theilbare Zahl \(\omega\) der Congruenz
\[\omega^{3m}-1=(\omega^m-1)(\omega^m-\varrho)(\omega^m-\varrho^2)\equiv 0\Mod{\pi},\]
und da bekanntlich keine der drei Congruenzen
\[\omega^m\equiv\varrho^e\Mod{\pi},\]
wo \(e\equiv 0,1,2\Mod{3}\) zu setzen ist, mehr als \(m\) incongruente Wurzeln \(\omega\) haben kann, so muss jede von ihnen genau \(m\) solche Wurzeln haben. Diejenigen \(m\) Zahlen \(\omega\), für welche \(e\equiv 0\Mod{3}\) wird, sind die \emph{kubischen Reste der Primzahl \(\pi\)}, d. h. für jede dieser Zahlen \(\omega\) (und nur für diese) giebt es eine oder vielmehr drei incongruente Wurzeln \(\xi\) der Congruenz \(\xi^3\equiv\omega\Mod{\pi}\). Die übrigen \(2m\) Zahlen \(\omega\) sind die \emph{kubischen Nichtreste} von \(\pi\), und sie vertheilen sich in gleicher Anzahl \(m\) auf die beiden Fälle \(e\equiv 1,2\Mod{3}\). In allen Fällen nennen wir die durch \(\omega\) vollständig bestimmte Einheitswurzel \(\varrho^e\) den \emph{kubischen Charakter} oder kurz den \emph{Charakter} der Zahl \(\omega\) in Bezug auf die Primzahl \(\pi\) und setzen nach \Name{Jacobi}
\[\left(\frac{\omega}{\pi}\right)=\varrho^e,\] \NFolio{C00}{63}weil hier und in der Folge eine Verwechselung mit dem Symbol von \Name{Legendre} in der Theorie der \emph{quadratischen} Reste nicht zu befürchten ist.\Fn{Von dieser Ausdrucks- und Bezeichnungsweise weicht die von \Name{Eisenstein} benutzte ein wenig ab.} Unser Symbol wird also vollständig erklärt durch
\[\left(\frac{\omega}{\pi}\right)^3=1, \quad \left(\frac{\omega}{\pi}\right)\equiv\omega^m\Mod{\pi},\]
wo \(m\) die obige Bedeutung hat. Hieraus folgt zunächst, dass der Werth des Symbols ungeändert bleibt, wenn die Primzahl \(\pi\) durch eine associirte Zahl \(\sigma\pi\), oder wenn \(\omega\) durch eine nach \(\pi\) congruente Zahl ersetzt wird, und da für je zwei durch \(\pi\) nicht theilbare Zahlen \(\omega_1\), \(\omega_2\) offenbar das Gesetz
\[\left(\frac{\omega_1\omega_2}{\pi}\right)=\left(\frac{\omega_1}{\pi}\right)\left(\frac{\omega_2}{\pi}\right)\]
gilt, so fällt das Symbol, als Function aller durch \(\pi\) nicht theilbaren Zahlen \(\omega\) angesehen, unter den allgemeinen Begriff eines \emph{Charakters einer Abelschen Gruppe}, welche letztere hier von den \(3m\) Zahlklassen \(\omega\Mod{\pi}\) gebildet wird (D. \Go{de-V94-s184}{§ 184}. S. 612); diejenigen \(m\) Zahlklassen, welche aus den kubischen Resten von \(\pi\), also aus den Zahlen \(\omega\) bestehen, deren Charakter \(=1\) ist, bilden ebenfalls eine Gruppe, d. h. sie reproduciren sich durch Multiplication. Da \(\pm 1=(\pm 1)^3\), so ist stets
\[\left(\frac{\pm 1}{\pi}\right)=1.\]

Bedenkt man ferner, dass jede Potenz \(\varrho^e\) durch die nicht identische Permutation des Körpers in \(\varrho^{2e}\), also die obige Congruenz \(\omega^m\equiv\varrho^e\Mod{\pi}\) in die Congruenz \(\omega'^m\equiv\varrho^{2e}\Mod{\pi'}\) übergeht, so ergiebt sich aus der Definition des Symboles das Gesetz
\[\left(\frac{\omega'}{\pi'}\right)=\left(\frac{\omega}{\pi}\right)^2.\]

Wenden wir dies auf den Fall an, wo \(\omega\) eine \emph{rationale} Zahl \(c\), also \(c'=c\) ist, so ergiebt sich
\[\left(\frac{c}{\pi'}\right)=\left(\frac{c}{\pi}\right)^2.\]
Ist nun erstens die durch \(\pi\) theilbare natürliche Primzahl \(p\equiv-1\Mod{3}\), so sind \(\pi\) und \(\pi'\) associirt mit \(p=p'\), mithin
\[\left(\frac{c}{p}\right)=1, \text{ wenn } p\equiv-1\Mod{3};\] \NFolio{C00}{64}dasselbe ergiebt sich auch daraus, dass in diesem Falle \(3m=(p+1)(p-1)\), also \(m\) theilbar durch \(p-1\), und folglich \(c^m\equiv 1\Mod{p}\) ist. Wenn aber zweitens \(p=3m+1\equiv+1\Mod{3}\) ist, so sind \(\pi\), \(\pi'\) zwei wesentlich verschiedene Primzahlen ersten Grades, und es ist entweder
\[\left(\frac{c}{\pi}\right)=\left(\frac{c}{\pi'}\right)=1,\]
oder
\[\left(\frac{c}{\pi}\right)=\varrho, \quad \left(\frac{c}{\pi'}\right)=\varrho^2\]
oder
\[\left(\frac{c}{\pi}\right)=\varrho^2, \quad \left(\frac{c}{\pi'}\right)=\varrho.\]
Im ersten dieser drei Fälle, und nur in diesem, ist \(c\) kubischer Rest von \(\pi\), also \(c^m\equiv 1\Mod{\pi}\), und da hieraus offenbar auch \(c^m\equiv 1\Mod{p}\) folgt, so ist (nach \Go{de-C00-s5}{§ 5}. II) die Zahl \(c\) auch kubischer Rest von \(p\) im Körper der rationalen Zahlen; und umgekehrt, wenn Letzteres der Fall ist, so leuchtet unmittelbar ein, dass \(c\) auch im Körper \(Q\) kubischer Rest von \(\pi\) (und \(\pi'\)) ist; mithin tritt der erste der drei obigen Fälle dann und nur dann ein, wenn \(c\) im Körper der rationalen Zahlen kubischer Rest von \(p\) ist.~---

An dieser Stelle brechen wir die Aufzählung der für uns wichtigen Eigenschaften des Körpers \(Q\) vorläufig ab, um sie später wieder aufzunehmen. Das Vorstehende reicht nämlich schon aus, um die in \Go{de-C00-s6}{§ 6} begonnene Darstellung der Idealfunction \(J\) des reinen kubischen Körpers \(K\) wesentlich zu vereinfachen. Zu diesem Zwecke führen wir, wenn die Invarianten \(a\), \(b\) des Körpers \(K\) und die daraus abgeleiteten Zahlen \(k\) und \(D=-3k^2\) ihre frühere Bedeutung (\Go{de-C00-s3}{§§ 3}, 4) behalten, für jede Primzahl \(\pi\) des quadratischen Körpers \(Q\) eine \emph{Function} \(\psi(\pi)\) ein, welche für alles Folgende von der grössten Wichtigkeit ist; bedeutet \(p\) wieder die durch \(\pi\) theilbare natürliche Primzahl, so definiren\Fn{Die hier für die Primzahlen \(\pi\), später für alle ganzen Zahlen \(\omega\) des Körpers \(Q\) erklärte Function \(\psi\) hängt offenbar unsymmetrisch, aber so von den Invarianten \(a\), \(b\) des Körpers \(K\) ab, dass sie durch deren Vertauschung in ihr Quadrat übergeht.} wir auf folgende Weise:

I. Geht \(\pi\), also auch \(p\) in \(k\) auf, so setzen wir
\[\psi(\pi)=0.\]

II. Geht \(\pi\), also auch \(p\) nicht in \(k\), wohl aber in \(D\) auf, so ist \(p=3\), also \(\pi\) associirt mit \((1-\varrho)\), und der Körper \(K\) ist von zweiter Art; in diesem Falle setzen wir
\[\psi(\pi)=1.\]

\NFolio{C00}{65}III. In den übrigen, also in allen denjenigen Fällen, wo \(\pi\), also auch \(p\) nicht in \(D\) aufgeht, setzen wir
\[\psi(\pi)=\left(\frac{ab^2}{\pi}\right),\]
wo das Symbol rechter Hand die oben angegebene Bedeutung hat, also eine Potenz von \(\varrho\) ist.

Aus dieser Definition folgen offenbar für alle Primzahlen \(\pi\) zunächst die beiden Sätze
\[\psi(\sigma\pi)=\psi(\pi), \quad \psi(\pi')=\psi(\pi)^2. \tag{IV.}\]

Man überzeugt sich ferner leicht, dass in allen fünf Fällen, welche am Schlusse von \Go{de-C00-s6}{§ 6} aufgezählt sind, die dort erklärte Function \(F(p)\) durch den Ausdruck
\[F(p)=\frac{1}{1-\frac{1}{p^s}}\cdot\prod\frac{1}{1-\frac{\psi(\pi)}{N(\pi)^s}}\]
dargestellt wird, wo das Productzeichen \(\prod\) sich auf alle \emph{wesentlich verschiedenen}, in \(p\) aufgehenden Primzahlen \(\pi\) bezieht. Um dies zu beweisen, bezeichnen wir den Ausdruck rechter Hand vorläufig mit \(F_1(p)\); gehen wir die fünf Fälle am Schlusse von \Go{de-C00-s6}{§ 6} unter Beibehaltung der dortigen Bedeutung von \(P_n\) einzeln durch, so ergiebt sich Folgendes:

1) Zufolge der Definition I ist \(\psi(\pi)=0\) für jede in \(p\) aufgehende Primzahl, mithin \(F_1(p)=P_1\).

2) Zufolge der Definition II ist \(\psi(\pi)=1\) für die wesentlich einzige in \(p\) aufgehende Primzahl \(\pi=\sigma(1-\varrho)\), und da \(N(\pi)=3=p\) ist, so wird \(F_1(p)=P_1^2\).

3) Die wesentlich einzige in \(p\) aufgehende Primzahl \(\pi\) ist \(p\) selbst; zufolge der Definition III und weil \(p\equiv-1\Mod{3}\) ist, wird daher
\[\psi(\pi)=\left(\frac{ab^2}{p}\right)=1,\]
und da \(N(\pi)=p^2\) ist, so wird \(F_1(p)=P_1P_2\).

4) In diesem (wie in dem folgenden) Falle ist \(p\) durch zwei wesentlich verschiedene Primzahlen \(\pi\), \(\pi'\) theilbar, deren Normen \(N(\pi)=N(\pi')=p\) sind; da ferner \(ab^2\) kubischer Rest von \(p\), also auch von \(\pi\) und \(\pi'\) ist, so ist zufolge der Definition III:
\[\psi(\pi)=\left(\frac{ab^2}{\pi}\right)=1, \quad \psi(\pi')=\left(\frac{ab^2}{\pi'}\right)=1,\]
mithin wird \(F_1(p)=P_1^3\).

\NFolio{C00}{66}5) Da in diesem Falle \(ab^2\) kubischer Nichtrest von \(p\), also auch von \(\pi\), \(\pi'\) ist, so folgt aus der Definition III entweder
\[\psi(\pi)=\left(\frac{ab^2}{\pi}\right)=\varrho, \quad \psi(\pi')=\left(\frac{ab^2}{\pi'}\right)=\varrho^2\]
oder
\[\psi(\pi)=\left(\frac{ab^2}{\pi}\right)=\varrho^2, \quad \psi(\pi')=\left(\frac{ab^2}{\pi'}\right)=\varrho,\]
mithin wird in beiden Fällen
\[F_1(p)=\frac{1}{1-\frac{1}{p^s}}\cdot\frac{1}{1-\frac{\varrho}{p^s}}\cdot\frac{1}{1-\frac{\varrho^2}{p^s}}=P_3.\]

Nachdem hiermit für alle Fälle die Identität \(F(p)=F_1(p)\) bewiesen ist, ergiebt sich für die Idealfunction \(J=\prod F(p)\), wo \(p\) alle natürlichen Primzahlen durchläuft, die folgende Zerlegung
\[J=GH;\]
hier ist
\[G=\prod\frac{1}{1-\frac{1}{p^s}}=\sum\frac{1}{n^s},\]
wo sich das Productzeichen \(\prod\) auf alle natürlichen Primzahlen \(p\), das Summenzeichen \(\sum\) auf alle natürlichen Zahlen \(n\) bezieht, während
\[H=\prod\frac{1}{1-\frac{\psi(\pi)}{N(\pi)^s}}\]
ist, wo das Productzeichen \(\prod\) sich auf alle \emph{wesentlich verschiedenen} Primzahlen \(\pi\) des Körpers \(Q\) bezieht. Wir wollen nun dieses unendliche Product \(H\) ebenfalls in Form einer unendlichen Reihe darstellen.

Sobald eine Function \(\psi(\pi)\) für alle \emph{Primzahlen} \(\pi\) in \(Q\) und zwar so definirt ist, dass für alle sechs mit \(\pi\) associirten Primzahlen \(\sigma\pi\) immer \(\psi(\sigma\pi)=\psi(\pi)\) wird, so lässt sich die Function \(\psi\) stets zu einer Function \(\psi(\omega)\) \emph{jeder} ganzen Zahl \(\omega\) in \(Q\) so erweitern, dass für je zwei solche Zahlen \(\omega_1\), \(\omega_2\) das Gesetz
\[\psi(\omega_1\omega_2)=\psi(\omega_1)\psi(\omega_2) \tag{V.}\]
gilt; schliesst man noch die beiden leicht zu behandelnden, für uns aber gänzlich interesselosen singulären Fälle aus, wo die gegebenen Zahlen \(\psi(\pi)\) alle \(=1\), oder alle \(=0\) sind, so kann eine solche Erweiterung der \NFolio{C00}{67}Function \(\psi\) auch nur auf eine einzige Weise ausgeführt werden. Soll nämlich das Gesetz V bestehen, so muss zunächst \(\psi(0)=\psi(0)\psi(\pi)\), mithin
\[\psi(0)=0 \tag{VI.}\]
sein; da ferner nach unserer Voraussetzung \(\psi(\sigma\pi)=\psi(\pi)\) ist, so muss \(\psi(\sigma)\psi(\pi)=\psi(\pi)\), also
\[\psi(\sigma)=1, \tag{VII.}\]
und folglich auch immer
\[\psi(\sigma\omega)=\psi(\omega) \tag{VIII.}\]
sein. Wählt man nun aus jedem System von sechs associirten Primzahlen eine bestimmte nach Belieben aus und nennt dieselbe etwa eine \emph{primäre} Primzahl, so ist jede zusammengesetzte Zahl \(\omega\) von der Form
\[\omega=\sigma\pi_1\pi_2\pi_3\ldots,\]
wo \(\sigma\) eine bestimmte Einheit, und wo das System der primären Primzahlen \(\pi_1\), \(\pi_2\), \(\pi_3\ldots\) ebenfalls vollständig bestimmt ist; nach dem obigen Gesetze, welches offenbar für eine beliebige Anzahl von Factoren gelten muss, ist dann
\[\psi(\omega)=\psi(\pi_1)\psi(\pi_2)\psi(\pi_3)\ldots, \tag{IX.}\]
und folglich ist die geforderte Erweiterung der Function \(\psi\) nur auf eine einzige Weise möglich. Dass aber umgekehrt die durch die vorstehenden Bestimmungen VI, VII, IX erhaltene Function \(\psi\) auch dem obigen Multiplicationsgesetze V genügt, leuchtet unmittelbar ein. Zugleich ergiebt sich aus IV für unsere Function \(\psi\) der Satz
\[\psi(\omega')=\psi(\omega)^2. \tag{X.}\]

Entwickelt man nun jeden Factor des unendlichen Productes \(H\), in welchem \(\pi\) ausschliesslich alle primären Primzahlen durchläuft, in eine geometrische Reihe
\[\frac{1}{1-\frac{\psi(\pi)}{N(\pi)^s}}=1+\frac{\psi(\pi)}{N(\pi)^s}+\frac{\psi(\pi)^2}{N(\pi)^{2s}}+\frac{\psi(\pi)^3}{N(\pi)^{3s}}+\ldots,\]
so nimmt die letztere zufolge der Erweiterung unserer Function \(\psi\) die Form
\[1+\frac{\psi(\pi)}{N(\pi)^s}+\frac{\psi(\pi^2)}{N(\pi^2)^s}+\frac{\psi(\pi^3)}{N(\pi^3)^s}+\cdots=\sum\frac{\psi(\pi^n)}{N(\pi^n)^s}\]
an, wo \(n\) den Werth 0 und alle natürlichen Zahlen durchläuft. Multiplicirt \NFolio{C00}{68}man ferner alle diese, den primären Primzahlen \(\pi\) entsprechenden Reihen, so erhält man
\[H=\sum\frac{\psi(\omega)}{N(\omega)^s},\]
wo \(\omega\) jede Zahl von der Form
\[\omega=\pi_1^{n_1}\pi_2^{n_2}\pi_3^{n_3}\cdots\]
einmal durchläuft, in welcher \(\pi_1\), \(\pi_2\), \(\pi_3\ldots\) von einander verschiedene primäre Primzahlen, und \(n_1\), \(n_2\), \(n_3\ldots\) ganze, nicht negative Zahlen bedeuten. Bedenkt man endlich, dass je zwei verschiedene solche Zahlen \(\omega\) auch nicht associirt sind, und dass zu jeder Zahl \(\omega\) sechs associirte Zahlen \(\mu=\sigma\omega\) gehören, denen dieselbe Norm \(N(\mu)=N(\omega)\) und derselbe Werth \(\psi(\mu)=\psi(\omega)\) zukommt, so erhält man das Resultat
\[6H=\sum\frac{\psi(\mu)}{N(\mu)^s},\]
wo das Summenzeichen sich auf \emph{alle} von Null verschiedenen ganzen Zahlen \(\mu\) des Körpers \(Q\) bezieht.

Aus der Definition der Function \(\psi\) geht hervor, dass \(\psi(\mu)\) immer und nur dann \(=0\) ist, wenn \(\mu\) durch eine in der Zahl \(k\) aufgehende Primzahl \(\pi\) theilbar ist; lässt man alle diese verschwindenden Glieder weg, so ist die obige Summe nur noch auf alle diejenigen Zahlen \(\mu\) auszudehnen, welche \emph{relative Primzahlen zu der Zahl \(k\)} sind, und \(\psi(\mu)\) ist immer eine Potenz von \(\varrho\). Um aber die allgemeine Form aller Zahlen \(\mu\) zu finden, für welche \(\psi(\mu)\) einen vorgeschriebenen Werth 1 oder \(\varrho\) oder \(\varrho^2\) besitzt, bedürfen wir des kubischen Reciprocitätssatzes.

\Head{\SecMark{C00-s8}{§ 8. Der kubische Reciprocitätssatz}§ 8.}
\Head{Der kubische Reciprocitätssatz.}
Indem wir die in \Go{de-C00-s7}{§ 7} begonnene Aufzählung der für unsere Untersuchung wichtigen Eigenschaften des Körpers \(Q\) wieder aufnehmen, schreiten wir zunächst zu einer schon von \Name{Jacobi} empfohlenen und auch von \Name{Eisenstein} benutzten Erweiterung des Symbols
\[\left(\frac{\omega}{\mu}\right)\]
für alle Fälle, wo \(\mu\) \emph{relative Primzahl zu} \(3\omega\) ist, während bisher \(\mu\) als Primzahl \(\pi\) vorausgesetzt war; diese Erweiterung ist genau auf dieselbe \NFolio{C00}{69}Weise durchzuführen wie diejenige der Function \(\psi\) in \Go{de-C00-s7}{§ 7}. Wir setzen daher
\[\left(\frac{\omega}{\sigma}\right)=1,\]
wo \(\sigma\) wieder jede Einheit bedeutet; ist ferner die zusammengesetzte Zahl
\[\mu=\pi_1\pi_2\pi_3\ldots\]
als Product von lauter Primzahlen \(\pi_1\), \(\pi_2\), \(\pi_3\ldots\) dargestellt, so setzen wir
\[\left(\frac{\omega}{\mu}\right)=\left(\frac{\omega}{\pi_1}\right)\left(\frac{\omega}{\pi_2}\right)\left(\frac{\omega}{\pi_3}\right)\cdots,\]
und diese Definition ist eine durchaus eindeutige, weil das vorstehende Product ungeändert bleibt, wenn die Primzahlen \(\pi\) durch associirte Primzahlen \(\sigma\pi\) ersetzt werden. Aus den früher erwähnten Eigenschaften des einfachen Symbols ergeben sich offenbar für das neue Symbol die Gesetze
\[\begin{gathered}\left(\frac{\omega}{\mu}\right)^3=1, \quad \left(\frac{\omega}{\sigma\mu}\right)=\left(\frac{\omega}{\mu}\right), \quad \left(\frac{\pm 1}{\mu}\right)=1, \quad \left(\frac{\omega'}{\mu'}\right)=\left(\frac{\omega}{\mu}\right)^2,\\ \left(\frac{\omega_1\omega_2}{\mu}\right)=\left(\frac{\omega_1}{\mu}\right)\left(\frac{\omega_2}{\mu}\right), \quad \left(\frac{\omega}{\mu_1\mu_2}\right)=\left(\frac{\omega}{\mu_1}\right)\left(\frac{\omega}{\mu_2}\right),\end{gathered}\]
und wenn \(\mu_0\) das Product aller wesentlich verschiedenen, in \(\mu\) aufgehenden Primzahlen \(\pi\) oder auch irgend eine durch dieses Product theilbare Zahl (z. B. \(\mu\)) bedeutet, so folgt aus
\[\omega_1\equiv\omega_2\Mod{\mu_0}\text{ auch }\left(\frac{\omega_1}{\mu}\right)=\left(\frac{\omega_2}{\mu}\right).\]
Unser Symbol ist daher, als Function des Zählers \(\omega\) angesehen, auch jetzt ein \emph{Charakter} der \Name{Abel}schen Gruppe, welche von den \(\varphi'(\mu)\) Zahlklassen \(\omega\Mod{\mu}\) gebildet wird.

Ist nun der Nenner \(\mu\) des Symbols associirt mit der dritten Potenz einer Zahl \(\nu\) (in \(Q\)), so leuchtet ein, dass für \emph{alle} \(\varphi'(\mu)\) Zahlklassen \(\omega\) das Symbol den Werth 1 hat, weil aus \(\mu=\sigma\nu^3\) auch
\[\left(\frac{\omega}{\mu}\right)=\left(\frac{\omega}{\sigma\nu^3}\right)=\left(\frac{\omega}{\nu^3}\right)=\left(\frac{\omega}{\nu}\right)^3=1\]
folgt. In jedem \emph{anderen} Falle giebt es aber unter den höchsten in \(\mu\) aufgehenden Primzahlpotenzen \(\pi^e\) mindestens eine, deren Exponent \(e\) nicht durch 3 theilbar ist, und man kann nach \Go{de-C00-s7}{§ 7} einen kubischen Nichtrest \(\lambda\) der Primzahl \(\pi\) so wählen, dass
\[\left(\frac{\lambda}{\pi}\right)=\varrho^e\] \NFolio{C00}{70}wird; setzt man nun \(\mu=\nu\pi^e\), so ist \(\nu\) relative Primzahl zu \(\pi^e\), und man kann bekanntlich eine Zahl \(\omega_1\Mod{\mu}\) durch die Congruenzen
\[\omega_1\equiv 1\Mod{\nu}, \quad \omega_1\equiv\lambda\Mod{\pi^e}\]
bestimmen; dann ist \(\omega_1\) relative Primzahl zu \(\mu\), und aus den obigen Sätzen ergiebt sich
\[\left(\frac{\omega_1}{\mu}\right)=\left(\frac{\omega_1}{\nu}\right)\left(\frac{\omega_1}{\pi}\right)^e=\left(\frac{1}{\nu}\right)\left(\frac{\lambda}{\pi}\right)^e=\varrho^{e^2}=\varrho;\]
bezeichnet man nun mit \(\omega_0\) alle diejenigen nach \(\mu\) incongruenten Zahlen, welche der Bedingung
\[\left(\frac{\omega_0}{\mu}\right)=1\]
genügen und offenbar für sich eine Gruppe bilden, so folgt leicht, dass
\[\left(\frac{\omega}{\mu}\right)=1\text{ oder }\varrho\text{ oder }\varrho^2\]
wird, je nachdem
\[\omega\equiv\omega_0\text{ oder }\omega_0\omega_1\text{ oder }\omega_0\omega_1^2\Mod{\mu}\]
ist, und jede dieser drei Arten von Zahlen besteht aus \(\frac{1}{3}\varphi'(\mu)\) Zahlklassen \(\omega\Mod{\mu}\).~---

Die durch die Primzahl \((1-\varrho)\) nicht theilbaren Zahlen \(\mu\) zerfallen in Bezug auf die vier Moduln \(1-\varrho\), \((1-\varrho)^2\), \((1-\varrho)^3\), \((1-\varrho)^4\) resp. in 2, 6, 18, 54 Zahlklassen, welche auf folgende Weise dargestellt werden können
\[\begin{gathered}\mu\equiv\pm 1\Mod{1-\varrho}, \quad \mu\equiv\sigma\Mod{3},\\ \mu\equiv\sigma\cdot 4^m\Mod{3-3\varrho}, \quad \mu\equiv\sigma\cdot 4^m\cdot(4-3\varrho)^n\Mod{9},\end{gathered}\]
wo \(\sigma\) jede Einheit, und jeder der Exponenten \(m\), \(n\) die Zahlen 0, 1, 2 durchläuft; aus der letzten Darstellung gehen die anderen successive hervor, weil \(4-3\varrho\equiv 1\Mod{3-3\varrho}\), \(4\equiv 1\Mod{3}\), \(\sigma\equiv\pm 1\Mod{1-\varrho}\) ist; zugleich wird
\[N(\mu)=\mu\mu'\equiv 4^{2m}\equiv 1+6m\Mod{9}.\]

Legen wir diese Darstellung der Zahlen \(\mu\) zu Grunde, so nehmen die zuerst von \Name{Eisenstein} aufgestellten und bewiesenen sogenannten \emph{Ergänzungssätze} folgende Formen an:
\[\begin{gathered}\left(\frac{\varrho}{\mu}\right)=\varrho^{\frac{N(\mu)-1}{3}}=\varrho^{2m}, \quad \left(\frac{1-\varrho}{\mu}\right)=\varrho^{m+n},\\ \left(\frac{\varrho-\varrho^2}{\mu}\right)=\varrho^n, \quad \left(\frac{3}{\mu}\right)=\varrho^{2n};\end{gathered}\] \NFolio{C00}{71}der erste dieser vier Sätze folgt sehr leicht aus der ursprünglichen Definition des kubischen Charakters in Bezug auf eine Primzahl \(\pi\), während der zweite eine tiefer liegende Begründung erfordert, die man am angegebenen Orte findet; durch Multiplication ergiebt sich hieraus der dritte und endlich durch Quadriren der vierte Satz, weil \((\varrho-\varrho^2)^2=-3\) ist. Aus diesen Sätzen folgt, dass die vier vorstehenden Symbole ungeändert bleiben, wenn die Zahl \(\mu\) durch irgend eine nach dem Modul 9 congruente Zahl ersetzt wird; für das erste Symbol gilt dies sogar schon dann, wenn diese Congruenz in Bezug auf den Modul \((3-3\varrho)\) stattfindet.~---

Wir wenden uns endlich zu dem von \Name{Eisenstein} bewiesenen allgemeinen \emph{Reciprocitätssatze}. Da jede durch \((1-\varrho)\) untheilbare Zahl mit einer und nur einer der sechs Einheiten \(\sigma\) nach dem Modul 3 congruent ist, so finden sich unter den sechs mit ihr associirten Zahlen immer zwei Zahlen \(\mu\)\Sic{d005} welche der Bedingung \(\mu\equiv\pm 1\Mod{3}\) oder, was dasselbe sagt, der Bedingung \(\mu^2\equiv 1\Mod{3}\) genügen; für je zwei \emph{relative Primzahlen} \(\mu\), \(\nu\), welche zugleich diese Bedingung \(\mu^2\equiv\nu^2\equiv 1\Mod{3}\) erfüllen, gilt dann das Gesetz
\[\left(\frac{\mu}{\nu}\right)=\left(\frac{\nu}{\mu}\right);\]
falls aber die Zahlen \(\mu\), \(\nu\) die genannte Bedingung nicht erfüllen, so findet zwischen den beiden vorstehenden Symbolen eine Beziehung statt, welche mit Hülfe des ersten der obigen vier Ergänzungssätze immer leicht abzuleiten ist.

Wir benutzen jetzt die vorstehenden Sätze zu einer wesentlichen Umformung unserer in \Go{de-C00-s7}{§ 7} erklärten Function \(\psi(\mu)\) unter der Voraussetzung, dass \(\mu\) \emph{relative Primzahl zu \(k\)} ist. Hierbei müssen wir die beiden Fälle unterscheiden, wo der reine kubische Körper \(K\) von erster oder zweiter Art ist (\Go{de-C00-s3}{§ 3}).

Im \emph{ersten} Falle ist \(k=3ab\), und da \(ab\) durch 3, aber nicht durch 9 theilbar sein kann, so bezeichnen wir mit \(3^u\), \(3^v\) die höchsten in \(a\), \(b\) aufgehenden Potenzen von 3 und setzen
\[a=3^u\cdot a_1, \quad b=3^v\cdot b_1,\]
wo entweder \(u=v=0\), oder \(u=1\), \(v=0\) oder \(u=0\), \(v=1\) ist, während \(a_1\) und \(b_1\) nicht durch 3 theilbar sind. Ist nun \(\mu\) relative Primzahl zu \(k\), und stellen wir dieselbe in der Form \(\mu=\pi_1\pi_2\pi_3\ldots\) als Product von lauter \NFolio{C00}{72}Primzahlen \(\pi\) dar (von denen keine in \(D=-3k^2\) aufgehen kann), so folgt aus den Definitionen III und IX in \Go{de-C00-s7}{§ 7} zunächst
\[\psi(\mu)=\left(\frac{ab^2}{\pi_1}\right)\left(\frac{ab^2}{\pi_2}\right)\left(\frac{ab^2}{\pi_3}\right)\cdots=\left(\frac{ab^2}{\mu}\right)=\left(\frac{3}{\mu}\right)^{u+2v}\left(\frac{a_1b_1^2}{\mu}\right);\]
wählt man nun eine Einheit \(\sigma\) so, dass \(\sigma\mu\equiv\pm 1\Mod{3}\) wird und bedenkt, dass auch \(a_1b_1^2\equiv\pm 1\Mod{3}\) ist, so folgt aus dem allgemeinen Reciprocitätssatze
\[\left(\frac{a_1b_1^2}{\mu}\right)=\left(\frac{a_1b_1^2}{\sigma\mu}\right)=\left(\frac{\sigma\mu}{a_1b_1^2}\right),\]
und wir erhalten das Resultat
\[\begin{gathered}\psi(\mu)=\left(\frac{3}{\mu}\right)^{u+2v}\left(\frac{\sigma\mu}{a_1b_1^2}\right),\\ \sigma\mu\equiv\pm 1\Mod{3}, \quad k=3ab=3^{1+u+v}\cdot a_1b_1.\end{gathered} \tag{XI.}\]

In\Sic{d006} \emph{zweiten} Falle, wo \(K\) von zweiter Art, also \(k=ab\equiv\pm 1\Mod{3}\), und \(a^2\equiv b^2\Mod{9}\), also auch \(ab^2\equiv a^3\equiv\pm 1\Mod{9}\) ist, ergiebt sich aus den obigen Ergänzungssätzen (wo \(\mu\), \(\sigma\), \(m\), \(n\), resp. durch \(ab^2\), \(\pm 1\), \(0\), \(0\) zu ersetzen sind)
\[\left(\frac{\varrho}{ab^2}\right)=1, \quad \left(\frac{1-\varrho}{ab^2}\right)=1\]
und, weil jede Einheit \(\sigma=\pm\varrho^r\) ist, auch
\[\left(\frac{\sigma}{ab^2}\right)=1.\]
Ist nun \(\mu\) relative Primzahl zu \(k\), so kann man stets
\[\mu=\sigma(1-\varrho)^r\nu\]
setzen, wo \(\sigma\) eine Einheit, und \(\nu\equiv 1\Mod{3}\), also \(\nu\) relative Primzahl zu \(3k\), mithin auch zu \(D\) ist; aus den vorstehenden Gleichungen ergiebt sich mit Hülfe des Reciprocitätssatzes
\[\left(\frac{\mu}{ab^2}\right)=\left(\frac{\sigma}{ab^2}\right)\left(\frac{1-\varrho}{ab^2}\right)^r\left(\frac{\nu}{ab^2}\right)=\left(\frac{\nu}{ab^2}\right)=\left(\frac{ab^2}{\nu}\right).\]
Gehen wir jetzt zur Bestimmung von \(\psi(\mu)\) über, so folgt aus der obigen Darstellung von \(\mu\) mit Rücksicht auf V, VII, II in \Go{de-C00-s7}{§ 7} zunächst \(\psi(\mu)=\psi(\nu)\); stellt man ferner die Zahl \(\nu\) als Product \(\pi_1\pi_2\pi_3\ldots\) von lauter Primzahlen dar, von denen keine in \(D\) aufgehen kann, so folgt aus III und IX in \Go{de-C00-s7}{§ 7}
\[\psi(\nu)=\left(\frac{ab^2}{\pi_1}\right)\left(\frac{ab^2}{\pi_2}\right)\left(\frac{ab^2}{\pi_3}\right)\cdots=\left(\frac{ab^2}{\nu}\right),\]
und wir erhalten daher das einfache Resultat
\[\psi(\mu)=\left(\frac{\mu}{ab^2}\right), \text{ wenn } k=ab. \tag{XII.}\]

\NFolio{C00}{73}Aus diesen Darstellungen XI und XII der Function \(\psi(\mu)\) ergeben sich die folgenden wichtigen Sätze.

XIII. \emph{Die Function \(\psi(\mu)\) hat für alle Zahlen \(\mu\), welche derselben Zahlklasse in Bezug auf den Modul \(k\) angehören, einen und denselben Werth.}

Dies leuchtet für den zweiten Fall unmittelbar aus XII ein, weil \(k\) durch jede in \(ab^2\) aufgehende Primzahl \(\pi\) theilbar ist, mithin aus \(\mu_1\equiv\mu\Mod{k}\) auch
\[\left(\frac{\mu_1}{ab^2}\right)=\left(\frac{\mu}{ab^2}\right),\]
also \(\psi(\mu_1)=\psi(\mu)\) folgt. Dasselbe ergiebt sich für den ersten Fall auf folgende Weise aus XI. Da \(k=3ab\) ist, so folgt aus \(\mu_1\equiv\mu\Mod{k}\) auch \(\mu_1\equiv\mu\Mod{3}\); ist daher die Einheit \(\sigma\) so gewählt, dass \(\sigma\mu\equiv\pm 1\Mod{3}\) wird, so ist auch \(\sigma\mu_1\equiv\pm 1\Mod{3}\), also
\[\psi(\mu_1)=\left(\frac{3}{\mu_1}\right)^{u+2v}\left(\frac{\sigma\mu_1}{a_1b_1^2}\right);\]
da nun \(\sigma\mu_1\equiv\sigma\mu\Mod{k}\), und \(k\) durch jede in \(a_1b_1^2\) aufgehende Primzahl \(\pi\) theilbar ist, so folgt
\[\left(\frac{\sigma\mu_1}{a_1b_1^2}\right)=\left(\frac{\sigma\mu}{a_1b_1^2}\right)\]
und hieraus, falls \(u+2v=0\) ist, \(\psi(\mu_1)=\psi(\mu)\); wenn aber \(u+2v>0\), also \(k\) durch 9 theilbar ist, so ist auch \(\mu_1\equiv\mu\Mod{9}\), also
\[\left(\frac{3}{\mu_1}\right)=\left(\frac{3}{\mu}\right),\]
mithin ist auch in diesem Falle \(\psi(\mu_1)=\psi(\mu)\), w. z. b. w.

XIV. \emph{Ist \(\mu\equiv r\Mod{k}\), wo \(r\) eine rationale relative Primzahl zu \(k\) bedeutet, so ist \(\psi(\mu)=1\).}

Bedeutet \(\mu'\) wie früher die mit \(\mu\) conjugirte Zahl, so folgt aus unserer Annahme auch \(\mu'\equiv r\), also\Fn{Aus \(\mu\equiv\mu'\Mod{k}\) folgt umgekehrt, dass \(\mu\) einer rationalen Zahl congruent ist \(\Mod{k}\).} \(\mu\equiv\mu'\Mod{k}\), mithin zufolge XIII auch \(\psi(\mu)=\psi(\mu')\); da ferner nach X in \Go{de-C00-s7}{§ 7} stets \(\psi(\mu')=\psi(\mu)^2\) ist, so folgt \(\psi(\mu)=1\), w. z. b. w.

XV. \emph{Ist \(p\) eine in \(k\) aufgehende natürliche Primzahl, und \(k=pq\), so giebt es immer eine relative Primzahl \(\mu\) zu \(k\), welche den beiden Bedingungen}
\[\mu\equiv 1\Mod{q}, \quad \psi(\mu)=\varrho\]
\emph{genügt.}

\NFolio{C00}{74}Bei dem Beweise haben wir eine Reihe von Fällen zu unterscheiden, und wir wollen zunächst den Fall \(p=3\) betrachten, welcher nur dann eintreten kann, wenn der kubische Körper \(K\) von erster Art ist; wir haben für den Beweis also die Darstellung XI der Function \(\psi\) zu benutzen und dabei zu berücksichtigen, dass \(q=ab=3^{u+v}\cdot a_1b_1\) ist; sodann müssen wir die drei Fälle trennen, welche die beiden dort mit \(u\), \(v\) bezeichneten Zahlen darbieten können.

Ist erstens \(u=v=0\), also \(a_1=a\), \(b_1=b\), so ist \(ab\equiv\pm 1\Mod{3}\), aber es kann \emph{nicht} \(ab^2\equiv\pm 1\Mod{9}\) sein, weil hieraus \(a^2b^4\equiv 1\), also auch \(a^2\equiv b^2\Mod{9}\) folgen würde, was unmöglich ist, weil der Körper \(K\) von erster, nicht von zweiter Art ist. Man kann daher
\[ab^2\equiv\pm 4^m\Mod{9}\]
setzen, wo \(m\) nicht durch 3 theilbar ist, und nach dem ersten Ergänzungssatze ist zugleich
\[\left(\frac{\varrho}{ab^2}\right)=\varrho^{2m}.\]
Da nun \(q=ab\) relative Primzahl zu 3 ist, so giebt es bekanntlich immer Zahlen \(\mu\), welche den beiden Congruenzen
\[\mu\equiv 1\Mod{q}, \quad \mu\equiv\varrho^m\Mod{3}\]
genügen, und jede solche Zahl \(\mu\) ist offenbar relative Primzahl zu \(k=3q\). Zufolge der ersten dieser beiden Congruenzen ist die erste, im Satze an die Zahl \(\mu\) gestellte Forderung erfüllt, und da \(q=ab\) durch jede in \(ab^2\) aufgehende Primzahl \(\pi\) theilbar ist, so folgt zugleich
\[\left(\frac{\mu}{ab^2}\right)=\left(\frac{1}{ab^2}\right)=1.\]
Aus der zweiten der vorstehenden Congruenzen folgt ferner, dass die Einheit \(\sigma=\varrho^{2m}\) die in XI geforderte Bedingung \(\sigma\mu\equiv 1\Mod{3}\) erfüllt, mithin wird
\[\psi(\mu)=\left(\frac{\sigma\mu}{ab^2}\right)=\left(\frac{\sigma}{ab^2}\right)\left(\frac{\mu}{ab^2}\right)=\left(\frac{\varrho^{2m}}{ab^2}\right)=\varrho^{4m^2}=\varrho,\]
d. h. die Zahl \(\mu\) genügt auch der zweiten, im Satze an sie gestellten Forderung, w. z. b. w.

Ist zweitens \(u=1\), \(v=0\), also \(a=3a_1\), \(b=b_1\), \(k=9a_1b\), \(q=3a_1b\), so giebt es, weil \(a_1b\) relative Primzahl zu 9 ist, Zahlen \(\mu\), welche den beiden Congruenzen
\[\mu\equiv 1\Mod{a_1b}, \quad \mu\equiv(4-3\varrho)^2\Mod{9}\] \NFolio{C00}{75}genügen, und jede solche Zahl \(\mu\) ist relative Primzahl zu \(k\). Aus der zweiten Congruenz folgt \(\mu\equiv 1\Mod{3}\), und hieraus in Verbindung mit der ersten Congruenz auch \(\mu\equiv 1\Mod{q}\), also ist die erste, im Satze an \(\mu\) gestellte Forderung erfüllt. Zugleich ergiebt sich, dass die in XI auftretende Einheit \(\sigma=1\) gewählt werden kann, und es wird folglich
\[\psi(\mu)=\left(\frac{3}{\mu}\right)\left(\frac{\mu}{a_1b^2}\right).\]
Da jede in \(a_1b^2\) aufgehende Primzahl \(\pi\) auch in dem Modul \(a_1b\) der ersten Congruenz aufgeht, so ist
\[\left(\frac{\mu}{a_1b^2}\right)=\left(\frac{1}{a_1b^2}\right)=1,\]
und da aus der zweiten Congruenz in Verbindung mit dem vierten Ergänzungssatze (wo \(n=2\) zu setzen ist)
\[\left(\frac{3}{\mu}\right)=\varrho^4=\varrho\]
folgt, so wird auch \(\psi(\mu)=\varrho\), wie gefordert war.

Ist drittens \(u=0\), \(v=1\), also \(a=a_1\), \(b=3b_1\), \(k=9ab_1\), \(q=3ab_1\), so werden die Forderungen des Satzes erfüllt, wenn man \(\mu\) durch die beiden Congruenzen
\[\mu\equiv 1\Mod{ab_1}, \quad \mu\equiv 4-3\varrho\Mod{9}\]
bestimmt. Den Beweis, welcher auf dieselbe Weise wie im vorigen Falle zu führen ist, dürfen wir dem Leser überlassen.

Nachdem hiermit der Fall \(p=3\) erledigt ist, nehmen wir jetzt an, es sei \(p\) verschieden von 3. Um die hierbei auftretenden Unterfälle so viel wie möglich zusammenzufassen, setzen wir \(e=1\) oder \(=2\), je nachdem \(p\) in \(a\) oder in \(b\) aufgeht; dann ist \(p^e\) die höchste in \(ab^2\) aufgehende Potenz von \(p\). Da \(p\) im Körper \(Q\) entweder eine Primzahl oder ein Product von zwei verschiedenen Primzahlen ist, so kann es in \(Q\) keine Zahl geben, deren dritte Potenz mit \(p\) associirt wäre, und hieraus folgt nach einer früheren Bemerkung (S. 70),\Sic{d007} die Existenz einer relativen Primzahl \(\omega\) zu \(p\), welche der Bedingung
\[\left(\frac{\omega}{p}\right)=\varrho\]
genügt. Mag nun der kubische Körper \(K\) von erster oder zweiter, mag also \(k\) durch 3 theilbar sein oder nicht, immer sind die beiden Factoren \(p\), \(q\) \NFolio{C00}{76}der Zahl \(k=pq\) relative Primzahlen, mithin giebt es immer Zahlen \(\mu\), welche den beiden Congruenzen
\[\mu\equiv 1\Mod{q}, \quad \mu\equiv\omega^e\Mod{p}\]
genügen, und jede solche Zahl \(\mu\) ist relative Primzahl zu \(k\). Durch die erste Congruenz ist die erste, im Satze an \(\mu\) gestellte Forderung erfüllt, wir haben daher nur noch zu zeigen, dass \(\psi(\mu)=\varrho\) ist, und hierzu müssen wir die beiden Hauptfälle von einander trennen.

Ist \(k=3ab\), so haben wir die Darstellung XI zu Grunde zu legen. Da \(q\) durch 3, im Falle \(u+2v>0\) sogar durch 9 theilbar ist, so folgt aus der ersten Congruenz und aus dem vierten Ergänzungssatz zunächst
\[\left(\frac{3}{\mu}\right)^{u+2v}=1,\]
und da ausserdem die Einheit \(\sigma=1\) der Bedingung \(\sigma\mu\equiv 1\Mod{3}\) genügt, so wird
\[\psi(\mu)=\left(\frac{\mu}{a_1b_1^2}\right)=\left(\frac{\mu}{c}\right)\left(\frac{\mu}{p}\right)^e,\]
wo \(a_1b_1^2=cp^e\) gesetzt, also \(c\) nicht durch \(p\) theilbar ist. Jede in \(c\) aufgehende Primzahl \(\pi\) geht daher auch in \(q\) auf, und da \(\mu\equiv 1\Mod{q}\) ist, so folgt
\[\left(\frac{\mu}{c}\right)=\left(\frac{1}{c}\right)=1.\]
Aus der zweiten, bisher nicht benutzten Congruenz \(\mu\equiv\omega^e\Mod{p}\) folgt ferner
\[\left(\frac{\mu}{p}\right)=\left(\frac{\omega^e}{p}\right)=\left(\frac{\omega}{p}\right)^e=\varrho^e, \quad \left(\frac{\mu}{p}\right)^e=\varrho,\]
mithin ist auch \(\psi(\mu)=\varrho\), w. z. b. w.

Ist aber \(k=ab\), so haben wir die Darstellung XII anzuwenden. Setzen wir jetzt \(ab^2=cp^e\), so ist \(c\) nicht theilbar durch \(p\), und es wird wie in dem vorigen Fall
\[\psi(\mu)=\left(\frac{\mu}{ab^2}\right)=\left(\frac{\mu}{c}\right)\left(\frac{\mu}{p}\right)^e=\left(\frac{1}{c}\right)\left(\frac{\omega}{p}\right)^{e^2}=\varrho.\]

Der hiermit vollständig bewiesene Satz lässt sich allgemeiner in folgender Weise aussprechen.

XVI. \emph{Ist \(k=mn\), wo \(m\), \(n\) natürliche Zahlen bedeuten, deren erstere \(m<k\) ist, so giebt es relative Primzahlen \(\mu\) zu \(k\), welche den Bedingungen}
\[\mu\equiv 1\Mod{m}, \quad \psi(\mu)=\varrho\]
\emph{genügen.}

\NFolio{C00}{77}Da nämlich \(n>1\) ist, so giebt es mindestens eine in \(n\), also auch in \(k\) aufgehende natürliche Primzahl \(p\), und wenn man \(k=pq\) setzt, so ist \(q\) theilbar durch \(m\); nach dem vorigen Satze giebt es aber Zahlen \(\mu\), welche den Bedingungen \(\mu\equiv 1\Mod{q}\), \(\psi(\mu)=\varrho\) genügen, und da aus der ersteren auch \(\mu\equiv 1\Mod{m}\) folgt, so ist unser Satz bewiesen.

\Head{\SecMark{C00-s9}{§ 9. Die Function ψ als Gruppencharakter}§ 9.}
\Head{Die Function \(\psi\) als Gruppencharakter.}
Mit Hülfe der im Vorstehenden bewiesenen Eigenschaften der Function \(\psi\) wird es gelingen, die am Schlusse von \Go{de-C00-s7}{§ 7} betrachtete Summe \(H\) so umzuformen, dass die Bestimmung der Anzahl \(h\) der Idealklassen im Körper \(K\) auf die Theorie der complexen Multiplication der elliptischen Functionen zurückgeführt wird. Hierbei werde ich öfter ein Symbol benutzen, welches mir seit Jahren bei meinen Studien in der Gruppen- und Körpertheorie nützliche Dienste geleistet hat. Sind \(\mathfrak{A}\), \(\mathfrak{B}\) Complexe von Elementen einer Gruppe \(\mathfrak{K}\) (in welcher die Gruppenoperation wie eine Multiplication bezeichnet wird), so soll das Zeichen \(\mathfrak{A}\mathfrak{B}\) den Inbegriff aller verschiedenen Elemente bedeuten, welche in der Form \(\alpha\beta\) darstellbar sind, wo \(\alpha\) jedes Element von \(\mathfrak{A}\), ebenso \(\beta\) jedes Element von \(\mathfrak{B}\) durchläuft. Sind \(\mathfrak{A}\), \(\mathfrak{B}\) selbst Gruppen, also Theiler von \(\mathfrak{K}\) (was durch \(\mathfrak{A}\mathfrak{A}=\mathfrak{A}\), \(\mathfrak{B}\mathfrak{B}=\mathfrak{B}\) ausgedrückt wird), so soll das Symbol \((\mathfrak{A},\mathfrak{B})\) die \emph{Anzahl} der von einander verschiedenen Complexe \(\mathfrak{A}\beta\) bedeuten, welche allen Elementen \(\beta\) der Gruppe \(\mathfrak{B}\) entsprechen, und aus welchen der Complex \(\mathfrak{A}\mathfrak{B}\) besteht\Fn{Ist \(\mathfrak{K}\) die Gruppe aller Permutationen eines Normalkörpers \(C\), und sind \(A\), \(B\) die zu den Gruppen \(\mathfrak{A}\), \(\mathfrak{B}\) gehörigen Körper (so dass z. B. \(A\) der Inbegriff aller derjenigen Zahlen in \(C\) ist, welche durch jede Permutation der Gruppe \(\mathfrak{A}\) in sich selbst übergehen), so ist das Gruppensymbol \((\mathfrak{A},\mathfrak{B})\) identisch mit dem Symbol \((A,B)\), welches ich in der Körpertheorie gebrauche (D. \Go{de-V94-s164}{§ 164}. S. 471).}. Dann ist immer \((\mathfrak{A},\mathfrak{B})=(\mathfrak{D},\mathfrak{B})\), wo \(\mathfrak{D}\) den grössten gemeinsamen Theiler der beiden Gruppen \(\mathfrak{A}\), \(\mathfrak{B}\) bedeutet. Wenn ferner der Complex \(\mathfrak{A}\mathfrak{B}\) selbst eine Gruppe ist (was durch \(\mathfrak{A}\mathfrak{B}=\mathfrak{B}\mathfrak{A}\) ausgedrückt wird und immer dann eintritt, wenn \(\mathfrak{K}\) eine \Name{Abel}sche Gruppe ist), so ist zugleich \((\mathfrak{A},\mathfrak{B})=(\mathfrak{A},\mathfrak{A}\mathfrak{B})\). Endlich erwähne ich noch den Satz \((\mathfrak{E},\penalty300 \mathfrak{G})=(\mathfrak{E},\penalty300 \mathfrak{F})(\mathfrak{F},\penalty300 \mathfrak{G})\), welcher immer gilt, wenn die Gruppe \(\mathfrak{E}\) ein Theiler der Gruppe \(\mathfrak{F}\), und diese ein Theiler der Gruppe \(\mathfrak{G}\) ist.~---

Nachdem dies vorausgeschickt ist, beschäftigen wir uns mit der \Name{Abel}schen Gruppe \(\mathfrak{K}\), deren Elemente diejenigen \(\varphi'(k)\) Zahlklassen \(\Mod{k}\) sind, \NFolio{C00}{78}in welche die sämmtlichen, im Körper \(Q\) enthaltenen, relativen Primzahlen zu \(k\) zerfallen. Bezeichnen wir mit \(\mathfrak{o}\) wieder den Inbegriff aller ganzen Zahlen \(\omega\), während \(\mu\) eine bestimmte relative Primzahl zu \(k\) bedeutet, so wollen wir die aus allen Zahlen von der Form \(\mu+\omega k\) bestehende Zahlklasse kurz die Klasse \(\mu\) nennen, wobei der Repräsentant \(\mu\) durch jede andere Zahl derselben Klasse ersetzt werden darf. Die Gruppenoperation besteht in der Multiplication dieser Klassen: multiplicirt man jede Zahl der Klasse \(\mu_1\) mit jeder Zahl der Klasse \(\mu_2\), so sind alle Producte in derselben Klasse \(\mu_1\mu_2\) enthalten, welche deshalb auch das Product jener beiden Klassen \(\mu_1\) und \(\mu_2\) heissen mag. Die Klasse 1 ist das Hauptelement unserer Gruppe \(\mathfrak{K}\) und bildet für sich allein eine Gruppe; mit Benutzung des oben erklärten Symbols wird daher \((1,\mathfrak{K})=\varphi'(k)\). Um diese Zahl (den Grad der Gruppe \(\mathfrak{K}\)) zu bestimmen, haben wir den in \Go{de-C00-s7}{§ 7} angegebenen Satz anzuwenden; da \(k\) rational, also \(N(k)=k^2\) ist, so erhalten wir
\[\varphi'(k)=k^2\prod\left(1-\frac{1}{N(\pi)}\right),\]
wo \(\pi\) alle wesentlich verschiedenen, in \(k\) aufgehenden Primzahlen \(\pi\) des Körpers \(Q\) durchläuft. Bedeutet nun \(p\) jede in \(k\) aufgehende natürliche Primzahl, und bezeichnet man zur Abkürzung mit \(p_0\) diejenige der drei Zahlen \(0\), \(\pm 1\), welche der Bedingung \(p_0\equiv p\Mod{3}\) genügt\Fn{Offenbar ist \(p_0\) identisch mit dem hier zu vermeidenden Symbol \(\left(\frac{p}{3}\right)\) von \Name{Legendre} und mit meinem Symbol \((-3,p)\) (D. S. 637, 655).}, so liefern die in \(p\) aufgehenden Primzahlen \(\pi\) zu dem vorstehenden Producte den Beitrag
\[\left(1-\frac{1}{p}\right)\left(1-\frac{p_0}{p}\right),\]
und folglich wird
\[\varphi'(k)=\varphi(k)\varphi''(k),\]
wo
\[\varphi(k)=k\prod\left(1-\frac{1}{p}\right), \quad \varphi''(k)=k\prod\left(1-\frac{p_0}{p}\right)\]
gesetzt ist.

Hier bedeutet \(\varphi(k)\) wie üblich die Anzahl derjenigen nach \(k\) incongruenten \emph{rationalen} Zahlen, welche relative Primzahlen zu \(k\) sind, also die Anzahl derjenigen Zahlklassen unserer Gruppe \(\mathfrak{K}\), in welchen sich auch \NFolio{C00}{79}rationale Zahlen \(r\) befinden; dieselben bilden offenbar für sich eine Gruppe, einen Theiler von \(\mathfrak{K}\), den wir mit \(\mathfrak{R}\) bezeichnen wollen, und die Bedeutung der obigen Zerlegung von \(\varphi'(k)\) kann durch
\[(1,\mathfrak{R})=\varphi(k), \quad (\mathfrak{R},\mathfrak{K})=\varphi''(k)\]
ausgedrückt werden, weil \((1,\penalty300 \mathfrak{K})=(1,\penalty300 \mathfrak{R})(\mathfrak{R},\penalty300 \mathfrak{K})\) ist. Wir wollen schon jetzt bemerken, dass für alle hier in Betracht kommenden Zahlen \(k\), die nach \Go{de-C00-s4}{§ 4} aus den Invarianten \(a\), \(b\) des kubischen Körpers \(K\) abzuleiten sind, \(\varphi''(k)\) \emph{durch} 9 \emph{theilbar} ist. Da nämlich \(k=3ab\) oder \(=ab\) ist, je nachdem \(K\) von erster oder zweiter Art ist, und da \(ab\) durch kein Primzahlquadrat \(p^2\) theilbar ist, so wird \(k=c\prod p\), wo \(c=3\) oder \(=1\) ist, je nachdem \(ab\) durch 3 theilbar ist oder nicht, mithin
\[\varphi''(k)=c\prod(p-p_0).\]
Da nun jeder Factor \((p-p_0)\) durch 3 theilbar ist, so leuchtet unsere Behauptung für alle die Fälle ein, wo \(k\) durch mindestens zwei verschiedene Primzahlen \(p\) theilbar ist. Wenn aber \(k\) nur durch eine einzige Primzahl \(p\) theilbar, also \(\varphi''(k)=c(p-p_0)\) ist, so sind zwei Fälle zu unterscheiden. Ist \(K\) von erster Art, also \(k=3ab\), so ist \(p=3\), \(p_0=0\), und da \(ab>1\) ist, so muss \(ab=3\), \(k=9\), \(c=3\), also \(\varphi''(k)=3\cdot 3=9\) sein. Ist aber \(K\) von zweiter Art, also \(a^2\equiv b^2\Mod{9}\), so ist \(k=ab=p\) verschieden von 3, also \(p_0^2=1\), \(c=1\), und der Symmetrie halber dürfen wir annehmen, es sei \(a=p\), \(b=1\); hieraus folgt \(a^2-b^2=(p-p_0)(p+p_0)\equiv 0\Mod{9}\), und da von den beiden Factoren \((p-p_0)\), \((p+p_0)\) nur der erste durch 3 theilbar ist, so folgt \(\varphi''(k)=p-p_0\equiv 0\Mod{9}\). Nachdem hiermit unsere Behauptung für alle Fälle erwiesen ist, wollen wir, wo es bequem erscheint,
\[\varphi''(k)=9k''\]
setzen; die Werthe der hierdurch erklärten natürlichen Zahl \(k''\) sind für die ersten 21 Körper \(K\) in der vorletzten Spalte der Tabelle am Schlusse von \Go{de-C00-s2}{§ 2} angegeben.

Wir kehren nun zur Betrachtung der Function \(\psi(\mu)\) zurück, wo \(\mu\) jede in \(Q\) enthaltene relative Primzahl zu \(k\) bedeutet. Da \(\psi(\mu)\) nach Satz XIII in \Go{de-C00-s8}{§ 8} für alle Zahlen \(\mu\), welche derselben Klasse \(\Mod{k}\) angehören, einen und denselben Werth hat, so können wir die Function \(\psi\) von den \emph{Zahlen} \(\mu\) auf die \emph{Klassen} \(\mu\) übertragen, welche die Elemente der Gruppe \(\mathfrak{K}\) bilden, und da (nach V in \Go{de-C00-s7}{§ 7}) für je zwei solche Klassen \(\mu_1\), \(\mu_2\) und deren Product \(\mu_1\mu_2\) das Gesetz \(\psi(\mu_1\mu_2)=\psi(\mu_1)\psi(\mu_2)\) gilt, so ist \(\psi\) \NFolio{C00}{80}ein \emph{Charakter der Gruppe} \(\mathfrak{K}\) (D. \Go{de-V94-s184}{§ 184}. S. 612). Ausserdem wissen wir (vergl. den Schluss von \Go{de-C00-s7}{§ 7}), dass \(\psi(\mu)\) immer eine Potenz von \(\varrho\) ist, also keine anderen Werthe als \(1\), \(\varrho\), \(\varrho^2\) annehmen kann; zufolge VII in \Go{de-C00-s7}{§ 7} ist nun gewiss \(\psi(1)=1\), und da aus dem Satze XV oder XVI in \Go{de-C00-s8}{§ 8} (weil immer \(k>1\) ist) beiläufig folgt, dass es eine Zahl \(\tau\) giebt, für welche \(\psi(\tau)=\varrho\), also auch \(\psi(\tau^2)=\varrho^2\) wird, so nimmt \(\psi(\mu)\) wirklich alle drei Werthe \(1\), \(\varrho\), \(\varrho^2\) an. Bezeichnen wir nun mit \(\mu_0\) alle diejenigen Klassen, welche der Bedingung \(\psi(\mu_0)=1\) genügen, so folgt aus dem Multiplicationsgesetz des Charakters \(\psi\), dass diese Klassen eine \emph{Gruppe}\Fn{Vertauscht man die beiden Invarianten \(a\), \(b\) des Körpers \(K\) miteinander, wodurch die Function \(\psi\) in ihr Quadrat übergeht (\Go{de-C00-s7}{§ 7}, Anm. auf S. 64), so bleibt diese Gruppe \(\psi_0\) ungeändert, d. h. sie ist ebenfalls eine Invariante des Körpers \(K\).} bilden, welche wir im Folgenden stets mit \(\psi_0\) bezeichnen wollen. Behält ferner \(\tau\) die eben festgesetzte Bedeutung, so leuchtet ein, dass alle in dem Complex \(\psi_0\tau\) enthaltenen Klassen \(\mu_1=\mu_0\tau\) der Bedingung \(\psi(\mu_1)=\varrho\) genügen; umgekehrt, wenn \(\mu_1\) der Repräsentant einer solchen Klasse ist, für welche \(\psi(\mu_1)=\varrho\) wird, so kann man immer, weil \(\tau\) relative Primzahl zu \(k\) ist, eine Zahl \(\mu\) so bestimmen, dass \(\mu\tau\equiv\mu_1\Mod{k}\) wird, und da hieraus \(\psi(\mu_1)=\psi(\mu\tau)=\psi(\mu)\psi(\tau)\), also \(\psi(\mu)=1\) folgt, so ist die Klasse \(\mu\) in der Gruppe \(\psi_0\) der Klassen \(\mu_0\) enthalten, mithin ist der Complex \(\psi_0\tau\) der Inbegriff aller verschiedenen Klassen \(\mu_1\), welche der Bedingung \(\psi(\mu_1)=\varrho\) genügen. Genau ebenso ergiebt sich, dass der Complex \(\psi_0\tau^2\) der Inbegriff aller verschiedenen Klassen \(\mu_2\) ist, für welche \(\psi(\mu_2)=\varrho^2\) wird, und da jeder der drei Complexe \(\psi_0\), \(\psi_0\tau\), \(\psi_0\tau^2\) aus gleich vielen verschiedenen Klassen besteht, so ist
\[(1,\psi_0)=\frac{1}{3}\varphi'(k)=3k''\varphi(k), \quad (\psi_0,\mathfrak{K})=3,\]
weil jede Klasse der Gruppe \(\mathfrak{K}\) einem und nur einem dieser drei Complexe angehören muss\Fn{Ist \(\psi\) ein beliebiger Charakter einer beliebigen \Name{Abel}schen Gruppe \(\mathfrak{K}\), bedeutet ferner \(\psi_0\) die Gruppe aller derjenigen Elemente von \(\mathfrak{K}\), für welche \(\psi=1\) wird, und setzt man \((\psi_0,\mathfrak{K})=n\), so ist \(n\) zugleich die Anzahl aller verschiedenen Werthe von \(\psi\), und diese Werthe \(\psi\) sind die sämmtlichen Wurzeln der Gleichung \(\psi^n=1\); zugleich ist \(\mathfrak{K}=\psi_0\mathfrak{P}\), wo \(\mathfrak{P}\) eine Periode, d. h. eine Gruppe bedeutet, welche aus den Potenzen eines einzigen Elementes \(\tau\) besteht. Umgekehrt, wenn \(\mathfrak{K}=\mathfrak{H}\mathfrak{P}\) ist, wo \(\mathfrak{H}\) und \(\mathfrak{P}\) Gruppen bedeuten, deren letztere \(\mathfrak{P}\) eine Periode ist, so giebt es, wenn \((\mathfrak{H},\mathfrak{K})=(\mathfrak{H},\mathfrak{P})=n\) gesetzt wird, genau \(\varphi(n)\) verschiedene Charaktere \(\psi\) der Gruppe \(\mathfrak{K}\), welche der Bedingung \(\psi_0=\mathfrak{H}\) genügen. --- Ist ferner \(\mathfrak{A}\) eine in \(\mathfrak{K}\) enthaltene Gruppe, so ist die über alle Elemente \(\alpha\) von \(\mathfrak{A}\) ausgedehnte Summe \(\sum\psi(\alpha)\) immer und nur dann \(=0\), wenn \(\mathfrak{A}\) kein Theiler von \(\psi_0\) ist.}.

\NFolio{C00}{81}Nach dem Satze XIV in \Go{de-C00-s8}{§ 8} ist nun gewiss \(\psi(\mu)=1\), wenn \(\mu\) einer rationalen Zahl \(r\) congruent ist \(\Mod{k}\), d. h. wenn \(\mu\) einer der \(\varphi(k)\) Zahlklassen der oben mit \(\mathfrak{R}\) bezeichneten Gruppe angehört; mithin ist \(\mathfrak{R}\) ein Theiler der Gruppe \(\psi_0\), und für alle \(\varphi(k)\) Klassen eines Complexes \(\mathfrak{R}\nu\) hat der Charakter \(\psi\) denselben Werth \(\psi(\nu)\). Dies wollen wir jetzt auf die am Schlusse von \Go{de-C00-s7}{§ 7} betrachtete Summe
\[6H=\sum\frac{\psi(\mu)}{N(\mu)^s}\]
anwenden, wo \(\mu\) alle relativen Primzahlen zu \(k\) durchläuft. Da die Gesammtgruppe \(\mathfrak{K}\) aller \(\varphi'(k)\) Zahlklassen \(\mu\) aus \(\varphi''(k)\) Complexen von der Form \(\mathfrak{R}\nu\) besteht, so wollen wir zur Abkürzung
\[S(\mathfrak{R}\nu)=\sum\frac{1}{N(\mu)^s}\]
setzen, wo \(\mu\) alle Zahlen der in dem Complex \(\mathfrak{R}\nu\) enthaltenen \(\varphi(k)\) Klassen durchläuft; dann wird offenbar
\[6H=\sum\psi(\nu)S(\mathfrak{R}\nu),\]
wo die Summe \(\sum\) auf ein System von \(\varphi''(k)\) geeignet gewählten Zahlen \(\nu\) auszudehnen ist, der Art, dass die entsprechenden Complexe \(\mathfrak{R}\nu\) alle Zahlklassen der Gruppe \(\mathfrak{K}\) erschöpfen. Die weitere Umformung des vorstehenden Ausdrucks bildet den Hauptgegenstand unserer ferneren Untersuchungen.

\Head{\SecMark{C00-s10}{§ 10. Die Wurzeln der Ordnung [1,kρ]}§ 10.}
\Head{Die Wurzeln der Ordnung \([1,k\varrho]\).}
Betrachtet man einen bestimmten Klassencomplex von der Form \(\mathfrak{R}\nu\), so ist die eben definirte entsprechende Summe \(S(\mathfrak{R}\nu)\) über alle und nur diejenigen Zahlen \(\mu\) auszudehnen, welche \(\equiv r\nu\Mod{k}\) sind, wo \(r\) jede rationale Zahl bedeutet, welche \emph{relative Primzahl zu \(k\)} ist. Das System aller dieser Zahlen \(\mu\) bildet einen \emph{Theil} des Systems aller derjenigen Zahlen \(\lambda\), welche \(\equiv x\nu\Mod{k}\) sind, wo \(x\) \emph{jede} ganze rationale Zahl bedeutet; jede solche Zahl \(\lambda\) ist also von der Form \(\omega k+x\nu\), wo \(\omega\) alle Zahlen in \(\mathfrak{o}\) (d. h. alle ganzen Zahlen des Körpers \(Q\)), und \(x\) alle Zahlen des Moduls \([1]\) durchläuft, und umgekehrt ist jede in dieser Form darstellbare Zahl \(\lambda\equiv x\nu\Mod{k}\). Das durch \(k\) und \(\nu\) vollständig bestimmte System dieser Zahlen \(\lambda\), welches wir kurz mit \(k_\nu\) bezeichnen wollen, ist offenbar ein endlicher \emph{Modul}, und wenn man die in der Modultheorie übliche (auch oben in \Go{de-C00-s3}{§§ 3}, 4, benutzte) Bezeichnung anwendet, so wird
\[k_\nu=[k,k\varrho,\nu]=\mathfrak{o}k+[\nu];\] \NFolio{C00}{82}wir wollen vorläufig diese Form eines dreigliedrigen Moduls beibehalten und erst später die Zurückführung auf einen zweigliedrigen Modul mit irreducibeler Basis betrachten. Die Theorie dieser Moduln \(k_\nu\), welche ich \emph{die Wurzeln der Ordnung} \(k_1=\mathfrak{o}k+[1]=[1, k\varrho]\) genannt habe, ist in \Name{Dirichlet}s Vorlesungen über Zahlentheorie ausführlich dargestellt (§ 181. S. 622--627 der dritten, und \Go{de-V94-s187}{§ 187}. S. 651--657 der vierten Auflage), und ich werde mich später auf diese Darstellung berufen; für unseren nächsten Schritt ist aber diese Theorie noch entbehrlich. Offenbar sind zwei solche Moduln \(k_\mu\), \(k_\nu\) stets und nur dann identisch, wenn die beiden Zahlen \(\mu\), \(\nu\) (die immer als relative Primzahlen zu \(k\) vorausgesetzt werden) denselben Klassencomplex \(\mathfrak{R}\mu=\mathfrak{R}\nu\) erzeugen, und folglich ist die Anzahl \(\varphi''(k)\) aller verschiedenen, in \(\mathfrak{K}\) enthaltenen Complexe \(\mathfrak{R}\nu\) zugleich die Anzahl aller verschiedenen Moduln \(k_\nu\). Setzen wir nun zur Abkürzung
\[S(k_\nu)=\sum\frac{1}{N(\lambda)^s},\]
wo \(\lambda\) \emph{alle} Zahlen des Moduls \(k_\nu\) \emph{mit einziger Ausnahme der Zahl Null} und zwar jede solche Zahl nur einmal durchläuft, so enthält diese Summe alle Glieder der in \Go{de-C00-s9}{§ 9} mit \(S(\mathfrak{R}\nu)\) bezeichneten Summe und ausserdem unendlich viele andere Glieder; aber wir wollen beweisen, dass trotzdem
\[6H=\sum\psi(\nu)S(\mathfrak{R}\nu)=\sum\psi(\nu)S(k_\nu)\]
ist, wo die zweite Summe \(\sum\) auf alle \(\varphi''(k)\) verschiedenen Moduln \(k_\nu\) auszudehnen ist.

Um den Gang des Beweises, welcher auf dem Satze XVI in \Go{de-C00-s8}{§ 8} beruht, nicht zu unterbrechen, schicken wir folgende Betrachtungen über gewisse Theiler der Gruppe \(\mathfrak{K}\) voraus. Ist \(k=mn\), wo \(m\), \(n\) natürliche Zahlen bedeuten, so ist jede relative Primzahl \(\mu\) zu \(k\) von selbst auch relative Primzahl zu \(m\), und wir wollen den Inbegriff aller derjenigen von diesen Zahlen \(\mu\), welche \(\equiv 1\Mod{m}\) sind, mit \(\mathfrak{N}\) bezeichnen; derselbe besteht offenbar aus einer gewissen Anzahl von Zahlklassen \(\Mod{k}\), welche eine Gruppe, einen Theiler der Gruppe \(\mathfrak{K}\) bilden. Umgekehrt, wenn eine gegebene Zahl \(\omega\) relative Primzahl zu \(m\) ist, so folgt hieraus im Allgemeinen zwar noch nicht, dass \(\omega\) auch zu \(k\) relative Primzahl ist, aber man überzeugt sich leicht\Fn{Die Congruenz \(\omega_1\equiv\omega\Mod{m}\) ist (nach D. \Go{de-V94-s180}{§ 180}. II. S. 568) vereinbar mit \(\omega_1\equiv 1\Mod{\varkappa}\), wo \(\varkappa\) das Product aller Primzahlen \(\pi\) bedeutet, die in \(k\), aber nicht in \(m\) aufgehen.}, dass es immer Zahlen giebt, welche \(\equiv\omega\Mod{m}\) und zugleich \NFolio{C00}{83}relative Primzahlen zu \(k\) sind, und wenn \(\omega_1\) irgend eine bestimmte solche Zahl bedeutet, so wird ihre Gesammtheit durch den in der Gruppe \(\mathfrak{K}\) enthaltenen Klassencomplex \(\mathfrak{N}\omega_1\) dargestellt; wendet man daher das in \Go{de-C00-s9}{§ 9} erklärte Gruppensymbol an, so so\Sic{d008}wird
\[(1, \mathfrak{N})=\frac{\varphi'(k)}{\varphi'(m)},\quad (\mathfrak{N}, \mathfrak{K})=\varphi'(m),\]
weil zu jeder der \(\varphi'(m)\) Zahlklassen \(\omega\Mod{m}\) ein und nur ein Complex \(\mathfrak{N}\omega_1\) gehört, und weil \((1,\penalty300  \mathfrak{N})(\mathfrak{N},\penalty300  \mathfrak{K})=(1,\penalty300  \mathfrak{K})=\varphi'(k)\) ist.\Fn{Dieselben Sätze wiederholen sich in der Zahlentheorie jedes endlichen Körpers \(\Omega\) bei der Vergleichung der Zahlklassen, die sich auf irgend ein Ideal \(\mathfrak{k}\) beziehen, mit den Zahlklassen, die sich auf ein in \(\mathfrak{k}\) aufgehendes Ideal \(\mathfrak{m}\) beziehen. Ist \(\Omega\) der Körper der rationalen Zahlen, so bilden die entsprechenden Sätze eine wesentliche Grundlage für die gesammte Theorie der Kreistheilung.}

Bedeutet nun \(\mathfrak{R}\) wie bisher die Gruppe aller derjenigen \(\varphi(k)\) Klassen in \(\mathfrak{K}\), in welchen sich auch rationale Zahlen \(r\) befinden, so leuchtet ein, dass die Gruppe \(\mathfrak{R}\mathfrak{N}\) aus lauter solchen Klassen besteht, deren Zahlen nach dem Modul \(m\) mit rationalen Zahlen congruent sind; umgekehrt, wenn \(\mu\) relative Primzahl zu \(k\) und zugleich \(\equiv z\Mod{m}\) ist, wo \(z\) rational, so ist \(z\) gewiss relative Primzahl zu \(m\), man kann daher eine ebenfalls rationale Zahl \(r\), welche zugleich relative Primzahl zu \(k\) ist, so wählen, dass \(r\equiv z\Mod{m}\), also auch \(\mu\equiv r\Mod{m}\) wird, und hieraus folgt nach dem Obigen, dass \(\mu\) in einer Klasse des Complexes \(\mathfrak{N}r\), also auch in einer Klasse der Gruppe \(\mathfrak{R}\mathfrak{N}\) enthalten ist. Mithin ist diese Gruppe \(\mathfrak{R}\mathfrak{N}\) der \emph{Inbegriff} aller derjenigen Klassen in \(\mathfrak{K}\), deren Zahlen nach dem Modul \(m\) mit rationalen Zahlen congruent sind, und es ist auch leicht, den Grad dieser Gruppe, d. h. die Anzahl \((1, \mathfrak{R}\mathfrak{N})\) der in ihr enthaltenen Klassen zu bestimmen. Da nämlich \(\varphi(m)\) die Anzahl derjenigen nach \(m\) incongruenten rationalen Zahlen \(z\) ist, welche relative Primzahlen zu \(m\) sind, und da jeder dieser Zahlen \(z\) ein Complex \(\mathfrak{N}r\) von \((1, \mathfrak{N})\) Klassen in \(\mathfrak{R}\mathfrak{N}\) entspricht, deren Zahlen \(\mu\equiv z\Mod{m}\) sind, so ist
\[(1, \mathfrak{R}\mathfrak{N})=\varphi(m)(1, \mathfrak{N})=\varphi(m)\frac{\varphi'(k)}{\varphi'(m)}=\frac{\varphi'(k)}{\varphi''(m)}.\]
Da ferner \((1,\penalty300  \mathfrak{R})(\mathfrak{R},\penalty300  \mathfrak{R}\mathfrak{N})=(1,\penalty300  \mathfrak{R}\mathfrak{N})\), und \((1, \mathfrak{R})=\varphi(k)\) ist, so ergiebt sich zugleich
\[(\mathfrak{R}, \mathfrak{R}\mathfrak{N})=\frac{\varphi'(k)}{\varphi(k)\varphi''(m)}=\frac{\varphi''(k)}{\varphi''(m)}.\]
Zu denselben Resultaten gelangt man auch, wenn man bedenkt, dass \NFolio{C00}{84}\((\mathfrak{R},\penalty300  \mathfrak{R}\mathfrak{N})=(\mathfrak{R},\penalty300  \mathfrak{N})=(\mathfrak{D},\penalty300  \mathfrak{N})\) ist, wo \(\mathfrak{D}\) den grössten gemeinsamen Theiler der Gruppen \(\mathfrak{R}\), \(\mathfrak{N}\) bedeutet; denn jede in \(\mathfrak{D}\) enthaltene Klasse wird durch eine rationale Zahl \(r\) repräsentirt, welche relative Primzahl zu \(k\) und zugleich \(\equiv 1\Mod{m}\) ist, mithin ist ihre Anzahl
\[(1, \mathfrak{D})=\frac{\varphi(k)}{\varphi(m)},\]
und da
\[(1, \mathfrak{D})(\mathfrak{D}, \mathfrak{N})=(1, \mathfrak{N})=\frac{\varphi'(k)}{\varphi'(m)}\]
sein muss, so ergiebt sich für \((\mathfrak{D}, \mathfrak{N})\), also für \((\mathfrak{R}, \mathfrak{R}\mathfrak{N})\) wieder der obige Ausdruck.

Aus der eben festgestellten Bedeutung der Gruppe \(\mathfrak{R}\mathfrak{N}\) ziehen wir endlich noch folgenden Schluss. Ist \(\omega\) wieder eine gegebene relative Primzahl zu \(m\), und bedeutet \(\omega_1\) wie oben eine bestimmte relative Primzahl zu \(k\), welche \(\equiv\omega\Mod{m}\) ist, so war \(\mathfrak{N}\omega_1\) der Complex aller der Klassen in \(\mathfrak{K}\), deren Zahlen ebenfalls \(\equiv\omega\Mod{m}\) sind; ebenso leuchtet jetzt ein, dass \(\mathfrak{R}\mathfrak{N}\omega_1\) der Complex aller der Klassen in \(\mathfrak{K}\) ist, deren Zahlen \(\equiv z\omega\Mod{m}\) sind, wo \(z\) alle rationalen relativen Primzahlen zu \(m\) durchläuft.

Nach diesen Vorbereitungen wenden wir uns zum Beweise des oben ausgesprochenen Satzes über die Umformung der Summe \(6H\). Wir heben zunächst die charakteristische Eigenschaft aller in den Moduln \(k_\nu\) enthaltenen Zahlen \(\lambda\) hervor, welche darin besteht, dass \emph{der grösste gemeinsame Theiler von \(k\) und \(\lambda\) immer eine natürliche Zahl} ist. Da nämlich \(\lambda\equiv x\nu\Mod{k}\), und \(x\) rational, ferner \(\nu\) relative Primzahl zu \(k\) ist, so ist der rationale (positiv genommene) grösste gemeinsame Theiler \(n\) der beiden rationalen Zahlen \(k\), \(x\) auch derjenige von \(k\) und \(x\nu\), also (nach D. \Go{de-V94-s180}{§ 180}. S. 566) auch derjenige von \(k\) und \(\lambda\); setzt man daher \(k=mn\), so wird \(\lambda=\omega n\), wo \(\omega\) \emph{relative Primzahl zu \(m\)} ist.

Umgekehrt, wenn eine solche Zahl \(\lambda=\omega n\) gegeben ist, so suchen wir alle Moduln \(k_\nu\), in denen \(\lambda\) enthalten ist. Die erforderliche und hinreichende Bedingung dafür, dass \(\lambda\) in \(k_\nu\) enthalten sei, besteht in der Existenz einer rationalen Zahl \(x\), welche der Congruenz \(x\nu\equiv\lambda=\omega n\Mod{k}\) genügt, und da \(k=mn\), und \(\nu\) relative Primzahl zu \(k\) ist, so muss zunächst \(x\) durch \(n\) theilbar, also \(x=ny\) sein; hieraus folgt \(y\nu\equiv\omega\Mod{m}\), und weil \(\omega\) relative Primzahl zu \(m\) ist, so gilt dasselbe auch von der rationalen Zahl \(y\); es giebt daher rationale Zahlen \(z\), welche der Congruenz \(yz\equiv 1\Mod{m}\) \NFolio{C00}{85}genügen, und hieraus folgt \(\nu\equiv z\omega\Mod{m}\); zufolge der obigen Bemerkung muss daher \(\nu\) einer Klasse des Complexes \(\mathfrak{R}\mathfrak{N}\omega_1\) angehören, wo \(\omega_1\) wieder eine relative Primzahl zu \(k\) bedeutet, welche \(\equiv\omega\Mod{m}\) ist, und umgekehrt leuchtet ein, dass dann die Zahl \(\lambda\) wirklich in dem Modul \(k_\nu\) enthalten ist, weil aus \(\nu\equiv z\omega\Mod{m}\) rückwärts \(y\nu\equiv\omega\Mod{m}\), \(x\nu\equiv\omega n=\lambda\Mod{k}\) folgt, wo \(yz\equiv 1\Mod{m}\) und \(x=ny\) ist. Mithin ist der Complex \(\mathfrak{R}\mathfrak{N}\omega_1\) der \emph{Inbegriff} aller derjenigen Zahlklassen \(\nu\), welche die Eigenschaft haben, dass die gegebene Zahl \(\lambda=\omega n\) in dem Modul \(k_\nu\) enthalten ist\Fn{Dasselbe ergiebt sich auch aus dem leicht zu beweisenden Satze \(\mathfrak{o}n-k_\nu=nm_\nu\), wo \(\mathfrak{o}n-k_\nu\) das kleinste gemeinsame Vielfache der beiden Moduln \(\mathfrak{o}n\), \(k_\nu\) und \(m_\nu=\mathfrak{o}m+[\nu]=k_\nu m_1\) ist.}, und die Anzahl dieser verschiedenen Moduln \(k_\nu\), d. h. die Anzahl der in dem Complexe \(\mathfrak{R}\mathfrak{N}\omega_1\) enthaltenen verschiedenen Complexe \(\mathfrak{R}\nu\), ist \(=(\mathfrak{R}, \mathfrak{R}\mathfrak{N})=\varphi''(k):\varphi''(m)\). Wir haben nun zwei wesentlich verschiedene Fälle zu betrachten.

Ist die gegebene Zahl \(\lambda\) selbst relative Primzahl zu \(k\), so ist \(n=1\), \(m=k\), \(\mathfrak{N}=1\); die Zahl \(\lambda\) tritt daher nur in einem einzigen Modul \(k_\nu=k_\lambda\) auf und erzeugt nur ein einziges, mit dem Coefficienten \(\psi(\lambda)\) behaftetes Glied \(N(\lambda)^{-s}\), und dieses Glied findet sich ebenso in der ersten, wie in der zweiten Summe, deren Identität wir zu beweisen haben.

Ist aber \(\lambda\) \emph{nicht} relative Primzahl zu \(k\), ist also \(n>1\), \(m<k\), so liefert \(\lambda\) gar keinen Beitrag zu der ersten Summe; da aber die Zahl \(\lambda\) in \((\mathfrak{R}, \mathfrak{R}\mathfrak{N})\) verschiedenen Moduln \(k_\nu\) enthalten ist, so liefert sie zu der zweiten Summe ebensoviele Beiträge \(\psi(\nu)N(\lambda)^{-s}\); um daher auch für diesen Fall die Identität der beiden Summen und hiermit unseren Satz zu beweisen, brauchen wir nur noch zu zeigen, dass die über alle diese Moduln \(k_\nu\) erstreckte Summe \(\sum\psi(\nu)=0\) ist. Hierzu berufen wir uns auf den Satz XVI in \Go{de-C00-s8}{§ 8}, den wir nach unserer jetzigen Bezeichnung offenbar so aussprechen können, dass es in der Gruppe \(\mathfrak{N}\) eine Zahlklasse \(\mu\) giebt, für welche \(\psi(\mu)=\varrho\), also \emph{nicht} \(=1\) wird. Die Gruppe \(\mathfrak{N}\) ist daher \emph{kein Theiler}\Fn{Vergl. den Schluss der zweiten Anmerkung zu \Go{de-C00-s9}{§ 9} auf S. 80, worin das Wesen des obigen Beweises enthalten ist.} der in \Go{de-C00-s9}{§ 9} definirten Gruppe \(\psi_0\), und folglich ist der grösste gemeinsame Theiler \(\mathfrak{E}\) dieser beiden Gruppen ein \emph{echter} Theiler von \(\mathfrak{N}\), d. h. \(\mathfrak{E}\) ist verschieden von \(\mathfrak{N}\), mithin \((\mathfrak{E},\penalty300  \mathfrak{N})=(\psi_0,\penalty300  \mathfrak{N})=(\psi_0,\penalty300  \psi_0\mathfrak{N})>1\), und da \((\psi_0,\penalty300  \psi_0\mathfrak{N})(\psi_0\mathfrak{N},\penalty300  \mathfrak{K})=(\psi_0,\penalty300  \mathfrak{K})=3\) sein muss, so folgt \((\mathfrak{E}, \mathfrak{N})=3\), (und \NFolio{C00}{86}\((\psi_0\mathfrak{N}, \mathfrak{K})=1\), also \(\psi_0\mathfrak{N}=\mathfrak{K}\)). Mithin besteht die Gruppe \(\mathfrak{N}\) aus den drei verschiedenen Complexen \(\mathfrak{E}\), \(\mathfrak{E}\mu\), \(\mathfrak{E}\mu^2\), und für die in ihnen enthaltenen Klassen nimmt der Charakter \(\psi\) resp. die Werthe \(1\), \(\varrho\), \(\varrho^2\) an, während \(\psi(\mu^3)=\psi(\mu)^3=1\), also \(\mathfrak{E}\mu^3=\mathfrak{E}\) ist. Bedenkt man ferner, dass die Gruppe \(\mathfrak{R}\) (nach \Go{de-C00-s9}{§ 9}) ein Theiler der Gruppe \(\psi_0\), also die Gruppe \(\mathfrak{R}\mathfrak{E}\) ein gemeinsamer Theiler der beiden Gruppen \(\psi_0\), \(\mathfrak{R}\mathfrak{N}\) ist\Fn{Offenbar ist \(\mathfrak{R}\mathfrak{E}\) der \emph{grösste} gemeinsame Theiler von \(\psi_0\), \(\mathfrak{R}\mathfrak{N}\), und dieser Satz gilt allgemein für irgend welche Theiler \(\psi_0\), \(\mathfrak{R}\), \(\mathfrak{N}\) einer beliebigen \Name{Abel}schen Gruppe \(\mathfrak{K}\), wenn \(\mathfrak{R}\) Theiler von \(\psi_0\), und \(\mathfrak{E}\) der grösste gemeinsame Theiler von \(\psi_0\), \(\mathfrak{N}\) ist. Bedient man sich einer kürzlich von mir vorgeschlagenen Ausdrucksweise (\Go{de-Z97-s4}{§ 4} des Aufsatzes „Ueber Zerlegungen von Zahlen durch ihre grössten gemeinsamen Theiler“ in der Festschrift zur Braunschweiger Naturforscher-Versammlung 1897), so ist diese Eigenschaft so auszusprechen, dass die sämmtlichen Theiler einer beliebigen \Name{Abel}schen Gruppe immer eine Dualgruppe vom Modultypus bilden.}, so ergiebt sich ebenso, dass die Gruppe \(\mathfrak{R}\mathfrak{N}\) aus den drei verschiedenen Complexen \(\mathfrak{R}\mathfrak{E}\), \(\mathfrak{R}\mathfrak{E}\mu\), \(\mathfrak{R}\mathfrak{E}\mu^2\), und folglich der Complex \(\mathfrak{R}\mathfrak{N}\omega_1\) aus den drei verschiedenen Complexen \(\mathfrak{R}\mathfrak{E}\omega_1\), \(\mathfrak{R}\mathfrak{E}\mu\omega_1\), \(\mathfrak{R}\mathfrak{E}\mu^2\omega_1\) besteht. Zerlegt man nun die Gruppe \(\mathfrak{R}\mathfrak{E}\) in lauter verschiedene Complexe von der Form \(\mathfrak{R}\varepsilon\) (deren Anzahl offenbar \(=\varphi''(k):3\varphi''(m)\) ist), so ist hiermit auch der Complex \(\mathfrak{R}\mathfrak{N}\omega_1\) in lauter verschiedene Complexe \(\mathfrak{R}\nu\) zerlegt, und zwar hat \(\nu\) alle Klassen \(\varepsilon\omega_1\), \(\varepsilon\mu\omega_1\), \(\varepsilon\mu^2\omega_1\) zu durchlaufen, welche den verschiedenen Klassen \(\varepsilon\) entsprechen. Hiermit sind zugleich alle Moduln \(k_\nu\) gefunden, in denen die Zahl \(\lambda\) enthalten ist; vereinigt man nun immer die drei Klassen \(\nu\), welche derselben Klasse \(\varepsilon\) entsprechen, und bedenkt man, dass \(\psi(\varepsilon\omega_1)=\psi(\omega_1)\), \(\psi(\varepsilon\mu\omega_1)=\varrho\psi(\omega_1)\), \(\psi(\varepsilon\mu^2\omega_1)=\varrho^2\psi(\omega_1)\), und folglich die Summe dieser drei Werthe \(=0\) ist, so ergiebt sich, dass auch die über alle Klassen \(\nu\) erstreckte Summe \(\sum\psi(\nu)=0\) ist, und hiermit ist unser obiger Satz vollständig bewiesen.~---

\Head{\SecMark{C00-s11}{§ 11. Binäre quadratische Formen}§ 11.}
\Head{Binäre quadratische Formen.}
Die sämmtlichen \(\varphi''(k)\) verschiedenen Moduln \(k_\nu=\mathfrak{o}k+[\nu]\) sind (nach D. \Go{de-V94-s187}{§ 187}. S. 651--657) dadurch vollständig charakterisirt, dass sie die Ordnung \(k_1=[1, k\varrho]\) haben und der Bedingung \(\mathfrak{o}k_\nu=\mathfrak{o}\) genügen, und da \(k_\mu k_\nu=k_{\mu\nu}\) ist, so bilden sie hinsichtlich ihrer Multiplication eine \emph{Abelsche Gruppe}. Da ferner unsere Function \(\psi\) für alle diejenigen in einem solchen Modul \(k_\nu\) enthaltenen Zahlen, welche relative Primzahlen zu \(k\) sind, denselben \NFolio{C00}{87}Werth besitzt, so kann man sie von den Zahlen oder Zahlklassen \(\nu\) auf die Moduln \(k_\nu\) eindeutig übertragen, indem man \(\psi(k_\nu)=\psi(\nu)\) setzt; aus der Eigenschaft \(\psi(\mu\nu)=\psi(\mu)\psi(\nu)\) folgt dann \(\psi(k_\mu k_\nu)=\psi(k_{\mu\nu})=\psi(\mu\nu)=\psi(k_\mu)\psi(k_\nu)\), mithin ist \(\psi\) jetzt auch ein \emph{Charakter} der eben genannten Gruppe aller Moduln \(k_\nu\). Zugleich wird
\[6H=\sum\psi(k_\nu)S(k_\nu),\]
wo die Summe \(\sum\) über alle \(\varphi''(k)\) Moduln \(k_\nu\) auszudehnen ist, und hier ist
\[S(k_\nu)=\sum\frac{1}{N(\lambda)^s},\]
wo \(\lambda\) alle Zahlen des Moduls \(k_\nu\) (mit Ausnahme der Null) zu durchlaufen hat.

Bezeichnet man nun die Moduln \(k_\nu\) mit \(\mathfrak{k}_0\), \(\mathfrak{k}_1\), \(\mathfrak{k}_2\), je nachdem \(\psi(k_\nu)=\psi(\nu)=1\), \(\varrho\), \(\varrho^2\) ist, so nimmt der obige Ausdruck die Form
\[6H=\sum S(\mathfrak{k}_0)+\varrho\sum S(\mathfrak{k}_1)+\varrho^2\sum S(\mathfrak{k}_2)\]
an, wo die erste, zweite, dritte Summe resp. über alle Moduln \(\mathfrak{k}_0\), \(\mathfrak{k}_1\), \(\mathfrak{k}_2\) auszudehnen ist. Die Moduln \(\mathfrak{k}_0\) bilden für sich eine \emph{Gruppe,} welche offenbar der Gruppe \(\psi_0\) in \Go{de-C00-s9}{§ 9} entspricht, und wenn man wieder \(\varphi''(k)=9k''\) setzt (wie in \Go{de-C00-s9}{§ 9}), so ist ihre Anzahl \(=3k''\), und ebenso gross ist die der Moduln \(\mathfrak{k}_1\), wie die der Moduln \(\mathfrak{k}_2\).

Da zwischen den in \Go{de-C00-s6}{§§ 6}, 7 erklärten Functionen \(J\), \(G\), \(H\) der Variabeln \(s\) die Relation \(J=GH\) besteht, und da \(J\) und \(G\) durchaus \emph{reell} sind, so gilt dasselbe auch für \(H\); hieraus folgt, dass in dem vorstehenden Ausdruck \(\sum S(\mathfrak{k}_1)=\sum S(\mathfrak{k}_2)\), und folglich
\[6H=\sum S(\mathfrak{k}_0)-\sum S(\mathfrak{k}_1)\]
sein muss. Dasselbe bestätigt sich leicht auf folgende Weise. Ist \(\nu\) relative Primzahl zu der rationalen Zahl \(k\), so gilt dasselbe von der mit \(\nu\) conjugirten Zahl \(\nu'\), und die beiden Moduln \(k_\nu=\mathfrak{o}k+[\nu]\), \(k_{\nu'}=\mathfrak{o}k+[\nu']\) sind ebenfalls mit einander \emph{conjugirt,} d. h. jede Zahl \(\lambda\) des Moduls \(k_\nu\) ist conjugirt mit einer Zahl \(\lambda'\) des Moduls \(k_{\nu'}\), und umgekehrt. Da nun \(N(\lambda)=N(\lambda')\), so ist auch \(S(k_\nu)=S(k_{\nu'})\); da ferner \(\psi(\nu')=\psi(\nu)^2\) ist (nach \Go{de-C00-s7}{§ 7}. X), so wird, je nachdem \(k_\nu\) ein Modul \(\mathfrak{k}_0\), \(\mathfrak{k}_1\), \(\mathfrak{k}_2\) ist, \(k_{\nu'}\) ein Modul \(\mathfrak{k}_0\), \(\mathfrak{k}_2\), \(\mathfrak{k}_1\) sein\Fn{Dasselbe ergiebt sich auch aus dem Satze \(k_\nu k_{\nu'}=k_{\nu\nu'}=k_1\), welcher daraus folgt, dass die Zahl \(\nu\nu'\) rational ist, also einer Klasse der Gruppe \(\mathfrak{R}\) angehört (vergl. D. S. 645, 653).}; die Moduln \(\mathfrak{k}_2\) sind daher die sämmtlichen mit den Moduln \(\mathfrak{k}_1\) conjugirten Moduln, und folglich ist \(\sum S(\mathfrak{k}_1)=\sum S(\mathfrak{k}_2)\), w. z. b. w.

\NFolio{C00}{88}Eine zweite Vereinfachung ergiebt sich aus der Betrachtung der \emph{äquivalenten} Moduln \(k_\nu\). Die sämmtlichen mit der Ordnung \(k_1\) äquivalenten Moduln \(k_\mu\) sind (nach D. S. 655) von der Form \(\sigma k_1\), wo \(\sigma\) alle Einheiten \(\pm 1\), \(\pm\varrho\), \(\pm\varrho^2\) durchläuft, und da jeder Modul durch Multiplication mit \((-1)\) in sich selbst übergeht, so sind nur die drei Moduln
\[k_1=\mathfrak{o}k+[1],\quad \varrho k_1=\mathfrak{o}k+[\varrho]=k_\varrho,\quad \varrho^2k_1=\mathfrak{o}k+[\varrho^2]=k_{\varrho^2}\]
zu betrachten; diese drei äquivalenten Moduln sind aber wirklich von einander \emph{verschieden, weil \(k>1\) ist,} und weil folglich die drei Klassencomplexe \(\mathfrak{R}\), \(\mathfrak{R}\varrho\), \(\mathfrak{R}\varrho^2\) verschieden sind. Bezeichnet man mit \(\mathfrak{S}\) die Gruppe der durch die sechs Einheiten \(\sigma\) repräsentirten Klassen (welche alle verschieden sind, weil \(k>2\) ist), so haben \(\mathfrak{R}\) und \(\mathfrak{S}\) die beiden Klassen \(\pm 1\) gemein, und die Gruppe \(\mathfrak{R}\mathfrak{S}\) besteht aus den drei Complexen \(\mathfrak{R}\), \(\mathfrak{R}\varrho\), \(\mathfrak{R}\varrho^2\); zugleich ist \((\mathfrak{R}\mathfrak{S}, \mathfrak{K})=3k''\), und man erkennt leicht, dass jedem Complex \(\mathfrak{R}\mathfrak{S}\nu\) ein Tripel von drei verschiedenen Moduln
\[k_\nu,\quad k_{\nu\varrho}=\varrho k_\nu,\quad k_{\nu\varrho^2}=\varrho^2k_\nu\]
entspricht, welche mit einander, aber mit keinem anderen Modul äquivalent sind. Da nun, wenn \(\lambda\) alle Zahlen in \(k_\nu\) durchläuft, \(\varrho\lambda\) alle Zahlen in \(\varrho k_\nu\), und \(\varrho^2\lambda\) alle Zahlen in \(\varrho^2k_\nu\) durchläuft, so folgt \(S(k_\nu)=S(k_{\nu\varrho})=S(k_{\nu\varrho^2})\), weil \(N(\lambda)=N(\varrho\lambda)=N(\varrho^2\lambda)\) ist; da ausserdem \(\psi(\sigma)=1\), also \(\psi(k_\nu)=\psi(k_{\nu\varrho})=\psi(k_{\nu\varrho^2})\) ist, so gehören je drei solche äquivalente Moduln entweder alle zu den Moduln \(\mathfrak{k}_0\), oder alle zu den Moduln \(\mathfrak{k}_1\), oder alle zu den Moduln \(\mathfrak{k}_2\). Behält man daher von je drei Moduln \(k_\nu\), \(k_{\nu\varrho}\), \(k_{\nu\varrho^2}\) immer nur einen bei, so geht unsere obige Gleichung in
\[2H=\sum{}'S(\mathfrak{k}_0)-\sum{}'S(\mathfrak{k}_1)\]
über, wo die Summationen \(\sum{}'\) auf alle \emph{nicht äquivalenten} Moduln \(\mathfrak{k}_0\), \(\mathfrak{k}_1\) auszudehnen sind; jede dieser beiden Summen besteht daher aus \(k''\) Gliedern.

Die Anzahl aller nicht äquivalenten Ordnungswurzeln \(k_\nu\) ist daher \(=3k''\), und ebenso gross ist (nach D. S. 656) die Anzahl aller derjenigen nicht äquivalenten endlichen Moduln \(\mathfrak{m}\) des Körpers \(Q\), deren Ordnung \(\mathfrak{m}^0=k_1=[1, k\varrho]\) ist. Dies beruht wesentlich darauf, dass alle Ideale (und Idealbrüche) des Körpers \(Q\) (d. h. alle Moduln von der Ordnung \(\mathfrak{o}\)) nur eine einzige Klasse bilden, also äquivalent sind, oder dass, was dasselbe sagt, je zwei Zahlen \(\eta\), \(\theta\) des Körpers \(Q\) stets (und zwar auf sechs verschiedene Arten) in die Form \(\eta=\alpha\delta\), \(\theta=\beta\delta\) gesetzt werden können, wo \NFolio{C00}{89}\(\alpha\), \(\beta\) ganze relative Primzahlen bedeuten\Fn{Dass \(\alpha\), \(\beta\) hier und im Folgenden eine ganz andere Bedeutung haben, wie in \Go{de-C00-s2}{§§ 2}--5, kann wohl keine Störung verursachen.}; ist nun \(\mathfrak{m}\) irgend ein endlicher Modul von der Ordnung \(\mathfrak{m}^0=k_1\), so enthält er gewiss zwei von einander unabhängige Zahlen und ist folglich (nach D. \Go{de-V94-s172}{§ 172}. VI) ein zweigliedriger Modul \(\mathfrak{m}=[\eta, \theta]=\delta[\alpha, \beta]=\delta\mathfrak{k}\); der mit \(\mathfrak{m}\) äquivalente Modul \(\mathfrak{k}=[\alpha, \beta]\) hat (nach D. \Go{de-V94-s181}{§ 181}. S. 579 oder \Go{de-V94-s187}{§ 187}. S. 655) dieselbe Ordnung \(\mathfrak{k}^0=\mathfrak{m}^0=k_1\), und da zugleich \(\mathfrak{o}\mathfrak{k}=\mathfrak{o}\alpha+\mathfrak{o}\beta=\mathfrak{o}\) ist, so ist \(\mathfrak{k}\) eine der Wurzeln \(k_\nu\) der Ordnung \(k_1\), w. z. b. w.

Um nun die dem Modul \(k_\nu\) entsprechende Summe \(S(k_\nu)=\sum N(\lambda)^{-s}\) zu bilden, wo \(\lambda\) alle Zahlen in \(k_\nu\) (mit Ausnahme der Null) durchläuft, ist es zweckmässig, die dreigliedrige Basis des Moduls
\[k_\nu=\mathfrak{o}k+[\nu]=[k, k\varrho, \nu]\]
durch eine irreducibele, also aus \emph{zwei} Zahlen \(\alpha\), \(\beta\) bestehende Basis zu ersetzen, was bekanntlich auf unendlich viele Arten geschehen kann (D. \Go{de-V94-s172}{§ 172}. S. 517--523). Wir bemerken zuvor, dass \(k_\nu\) ein Theiler von \(\mathfrak{o}k\) ist und, weil \(\nu\) relative Primzahl zu \(k\) ist, aus \(k\) Zahlklassen \(\Mod{k}\) besteht, deren Repräsentanten die Zahlen \(0\), \(\nu\), \(2\nu\ldots(k-1)\nu\) sind; nach der Bezeichnung der Modultheorie ist daher
\[(k_\nu, \mathfrak{o}k)=k,\]
und da \(\mathfrak{o}\) ein Theiler von \(k_\nu\), also \((\mathfrak{o},\penalty300  k_\nu)(k_\nu,\penalty300  \mathfrak{o}k)=(\mathfrak{o},\penalty300  \mathfrak{o}k)=N(k)=k^2\) ist, so folgt auch
\[(\mathfrak{o}, k_\nu)=k.\]
Setzt man nun
\[k_\nu=[\alpha, \beta],\]
so folgt aus \(\mathfrak{o}k_\nu=\mathfrak{o}\), dass \(\alpha\), \(\beta\) relative Primzahlen sind, und wenn man
\[\alpha=a_1+a_2\varrho,\quad \beta=b_1+b_2\varrho\]
setzt, wo \(a_1\), \(a_2\), \(b_1\), \(b_2\) ganze rationale Zahlen bedeuten, so ist (nach D. \Go{de-V94-s172}{§ 172}. VII. S. 523) die Determinante \(a_1b_2-b_1a_2=\pm(\mathfrak{o}, k_\nu)=\pm k\). Da nun der Modul \(k_\nu\) durch Vertauschung der beiden Basiszahlen \(\alpha\), \(\beta\) nicht geändert wird, so dürfen und wollen wir festsetzen, dass \emph{immer}
\[a_1b_2-b_1a_2=+k\] \NFolio{C00}{90}sein soll, und demgemäss soll \(\alpha\) die \emph{erste,} \(\beta\) die \emph{zweite Basiszahl} von \(k_\nu\) heissen; zufolge dieser Bezeichnung wird gleichzeitig
\[k_\nu=[\alpha, \beta]=[-\alpha, -\beta]=[\beta, -\alpha]=[-\beta, \alpha],\]
und die allgemeinste Darstellung ist
\[k_\nu=[\alpha_1, \beta_1],\quad \alpha_1=a\alpha+c\beta,\quad \beta_1=b\alpha+d\beta,\]
wo \(a\), \(b\), \(c\), \(d\) vier ganze rationale Zahlen bedeuten, die der Bedingung
\[ad-bc=+1\]
genügen\Fn{Die Zahlen \(a\), \(b\) sind natürlich nicht zu verwechseln mit den Invarianten des kubischen Körpers \(K\) in \Go{de-C00-s2}{§§ 2}--9.}. Führt man die mit \(\alpha\), \(\beta\) conjugirten Zahlen \(\alpha'\), \(\beta'\) ein, so ist der mit \(k_\nu\) conjugirte Modul
\[k_{\nu'}=[\alpha', -\beta'].\]
Benutzt man ferner die bekannte Bezeichnung für die Zusammensetzung der Substitutionen (D. § 55. S. 134), so wird
\[\left(\begin{matrix}\alpha, & \beta\\ \alpha', & \beta'\end{matrix}\right)=\left(\begin{matrix}1, & \varrho\\ 1, & \varrho^2\end{matrix}\right)\left(\begin{matrix}a_1, & b_1\\ a_2, & b_2\end{matrix}\right),\]
und wenn man die Determinanten nimmt, so drückt sich die obige Unterscheidung zwischen der ersten und zweiten Basiszahl durch die Gleichung
\[\alpha\beta'-\beta\alpha'=k(\varrho^2-\varrho)=-k(1+2\varrho)=-k\sqrt{-3}\]
aus, welche zugleich lehrt, wie aus \(\alpha\), \(\beta\) rückwärts die Zahl \(k\), also auch die Ordnung \(k_1=[1, k\varrho]\) des Moduls \([\alpha, \beta]\) zu bestimmen ist.

Zufolge dieser letzten Bemerkung gilt auch die folgende Umkehrung: wenn zwei relative Primzahlen \(\alpha\), \(\beta\) der vorstehenden Bedingung \(\alpha\beta'-\beta\alpha'=k(\varrho^2-\varrho)\) genügen, so ist der Modul \(\mathfrak{k}=[\alpha, \beta]\) gewiss eine Wurzel der Ordnung \(k_1=[1, k\varrho]\). Da nämlich \(\alpha\beta'-\beta\alpha'\) nicht verschwindet, so folgt zunächst, dass die Basis \(\alpha\), \(\beta\) irreducibel ist, mithin besitzt \(\mathfrak{k}\) (nach D. S. 642) eine Ordnung \(\mathfrak{k}^0\) von der Form \([1, m\varrho]\), wo \(m\) eine natürliche Zahl ist; da ferner \(\alpha\), \(\beta\) relative Primzahlen sind, so folgt \(\mathfrak{o}\mathfrak{k}=\mathfrak{o}\), mithin ist \(\mathfrak{k}\) (nach D. S. 651--652) eine Wurzel der Ordnung \(\mathfrak{k}^0\), und hieraus folgt nach der obigen Untersuchung, dass \(\alpha\beta'-\beta\alpha'=m(\varrho^2-\varrho)\), also \(m=k\), \(\mathfrak{k}^0=[1, k\varrho]\), mithin \(\mathfrak{k}\) einer der Moduln \(k_\nu\) ist, w. z. b. w.

Hat man nun eine bestimmte Basis \(\alpha\), \(\beta\) des Moduls \(k_\nu\) gewählt, so ist jede in \(k_\nu\) enthaltene Zahl \(\lambda\) stets und nur auf eine einzige Weise in der Form
\[\lambda=\alpha x+\beta y\] \NFolio{C00}{91}darstellbar, wo \(x\) als erste und \(y\) als zweite Variabele unabhängig von einander alle ganzen rationalen Zahlen durchlaufen; zugleich wird
\[N(\lambda)=\lambda\lambda'=(\alpha x+\beta y)(\alpha'x+\beta'y)=Ax^2+Bxy+Cy^2,\]
wo zur Abkürzung
\[A=\alpha\alpha',\quad B=\alpha\beta'+\beta\alpha',\quad C=\beta\beta'\]
gesetzt ist, und dem Modul \(k_\nu\) entspricht die Summe
\[S(k_\nu)=\sum\frac{1}{(Ax^2+Bxy+Cy^2)^s},\]
welche über alle Paare \(x\), \(y\) mit Ausnahme des Paares \(0\), \(0\) auszudehnen ist.

Offenbar sind \(A\), \(C\) positive und, wie auch \(B\), ganze rationale Zahlen, und da \(\alpha\) relative Primzahl zu \(\beta\), also auch \(\alpha'\) relative Primzahl zu \(\beta'\) ist, so können \(A\), \(B\), \(C\) \emph{keinen gemeinsamen Theiler} haben; denn wenn \(\pi\) eine in \(A\) und \(C\) aufgehende Primzahl des Körpers \(Q\) bedeutet, so sind von den vier Zahlen \(\alpha\), \(\beta'\), \(\alpha'\), \(\beta\) entweder nur die beiden ersten oder nur die beiden letzten durch \(\pi\) theilbar, und in beiden Fällen kann \(\pi\) nicht in \(B\) aufgehen. Da ferner
\[B^2-4AC=(\alpha\beta'-\beta\alpha')^2=-3k^2=D\]
ist, so entspricht jeder Basis \(\alpha\), \(\beta\) des Moduls \(k_\nu\) eine bestimmte \emph{positive, ursprüngliche, binäre quadratische Form \((A, \frac{1}{2}B, C)\), deren Discriminante\Fn{Vergl. D. § 145. Anmerkung auf S. 388--389.} die Grundzahl \(D\) des kubischen Körpers \(K\) ist} (\Go{de-C00-s4}{§ 4}). Ersetzt man aber \(\alpha\), \(\beta\) durch die oben angegebene allgemeinste Basis \(\alpha_1\), \(\beta_1\), und bezeichnet man mit \(x_1\), \(y_1\) die zugehörigen Variabelen, welche wieder alle ganzen rationalen Zahlen durchlaufen, so folgt aus der doppelten Darstellung
\[\lambda=\alpha x+\beta y=\alpha_1x_1+\beta_1y_1,\]
dass die alten und neuen Variabelen durch die Gleichungen
\[x=ax_1+by_1,\quad y=cx_1+dy_1\]
verbunden sind; mithin geht die Form \((A, \frac{1}{2}B, C)\) durch die Substitution \(\left(\begin{smallmatrix}a, & b\\ c, & d\end{smallmatrix}\right)\) in diejenige Form über, welche der neuen Basis \(\alpha_1\), \(\beta_1\) entspricht. Alle diese Formen sind daher eigentlich äquivalent (D. § 56. S. 136) und bilden die sämmtlichen Individuen einer bestimmten \emph{Formenklasse} \(\mathfrak{F}_\nu\), welche \NFolio{C00}{92}dem Modul \(k_\nu\) entspricht. Dieselbe Formenklasse entspricht aber auch den beiden anderen, mit \(k_\nu\) äquivalenten Moduln
\[k_{\nu\varrho}=\varrho k_\nu=[\alpha\varrho, \beta\varrho],\quad k_{\nu\varrho^2}=\varrho^2k_\nu=[\alpha\varrho^2, \beta\varrho^2],\]
weil die Zahlen \(A\), \(B\), \(C\) offenbar ungeändert bleiben, wenn \(\alpha\), \(\beta\) resp. durch \(\alpha\varrho\), \(\beta\varrho\) oder durch \(\alpha\varrho^2\), \(\beta\varrho^2\) ersetzt werden; es ist daher \(\mathfrak{F}_\nu=\mathfrak{F}_{\nu\varrho}=\mathfrak{F}_{\nu\varrho^2}\).

Umgekehrt, wenn irgend eine positive ursprüngliche Form \((A, \frac{1}{2}B, C)\) von der Discriminante
\[B^2-4AC=D=-3k^2\]
gegeben ist, so fragen wir, ob es eine Basis \(\alpha\), \(\beta\) eines Moduls \(k_\nu=[\alpha, \beta]\) giebt, welcher diese Form im obigen Sinne entspricht. Um dies zu untersuchen, betrachten wir die beiden conjugirten, offenbar ganzen Zahlen
\[\Theta=\frac{B+k\sqrt{-3}}{2}=\frac{B+k}{2}+k\varrho,\quad \Theta'=\frac{B-k\sqrt{-3}}{2}=\frac{B-k}{2}-k\varrho,\]
welche mit \(A\), \(B\), \(C\), \(k\) durch die Gleichungen
\[\Theta+\Theta'=B,\quad \Theta\Theta'=AC,\quad \Theta'-\Theta=-k(1+2\varrho)\]
verbunden sind. Soll nun die gegebene Form der Basis \(\alpha\), \(\beta\) entsprechen, so ist erforderlich und hinreichend, dass \(\alpha\), \(\beta\) relative Primzahlen sind, welche den obigen Bedingungen \(\alpha\beta'-\beta\alpha'=-k(1+2\varrho)\), \(\alpha\alpha'=A\), \(\alpha\beta'+\beta\alpha'=B\), \(\beta\beta'=C\), also den Bedingungen
\[\alpha\alpha'=A,\quad \beta\alpha'=\Theta,\quad \alpha\beta'=\Theta',\quad \beta\beta'=C\]
genügen. Durch die beiden ersten, und ebenso durch die beiden letzten dieser vier Bedingungen ist zunächst das Verhältniss der beiden gesuchten relativen Primzahlen \(\alpha\), \(\beta\) aus den gegebenen Zahlen \(A\), \(\Theta\), \(\Theta'\), \(C\) vollständig zu bestimmen in den beiden Formen
\[\frac{\beta}{\alpha}=\frac{\Theta}{A}=\frac{C}{\Theta'}\]
welche vermöge der Relation \(AC=\Theta\Theta'\) mit einander übereinstimmen. Offenbar giebt es immer nur sechs verschiedene solche Paare von relativen Primzahlen \(\alpha\), \(\beta\); denn die beiden gegebenen Zahlen \(A\), \(\Theta\) besitzen im Körper \(Q\) sechs verschiedene associirte grösste gemeinsame Theiler \(\gamma\), und jeder von ihnen liefert ein entsprechendes Zahlenpaar
\[\alpha=\frac{A}{\gamma},\quad \beta=\frac{\Theta}{\gamma}.\]
Hat man nun eine bestimmte Wahl über \(\gamma\), also auch über \(\alpha\), \(\beta\) getroffen, \NFolio{C00}{93}so folgt aus \(C\alpha=\Theta'\beta\), dass \(C\) durch \(\beta\), ebenso \(\Theta'\) durch \(\alpha\) theilbar ist; wir haben daher eine Zerlegung von der Form
\[A=\alpha\gamma,\quad \Theta=\beta\gamma,\quad \Theta'=\alpha\delta,\quad C=\beta\delta,\]
wo \(\delta\) ein durch die Wahl von \(\gamma\) bestimmter, grösster gemeinsamer Theiler von \(\Theta'\), \(C\) ist. Durch den Uebergang zu den conjugirten Zahlen ergiebt sich hieraus die zweite Zerlegung
\[A=\alpha'\gamma',\quad \Theta=\alpha'\delta',\quad \Theta'=\beta'\gamma',\quad C=\beta'\delta',\]
mithin muss \(\alpha'\) als gemeinsamer Theiler von \(A\), \(\Theta\) ein Theiler von \(\gamma\) sein, und wenn man \(\gamma=\alpha'\varepsilon\) setzt, so folgt aus \(A=\alpha\alpha'\varepsilon\), dass \(\varepsilon=\varepsilon'\) eine natürliche Zahl ist, weil dasselbe von \(\alpha\alpha'\) und von dem ersten Coefficienten \(A\) der positiven Form \((A, \frac{1}{2}B, C)\) gilt; aus der doppelten Darstellung von \(\Theta\) folgt ferner \(\beta\gamma=\beta\alpha'\varepsilon=\alpha'\delta'\), also \(\delta'=\beta\varepsilon\), \(\delta=\beta'\varepsilon\), und die beiden obigen Zerlegungen fliessen zusammen in die folgende
\[A=\alpha\alpha'\varepsilon,\quad \Theta=\beta\alpha'\varepsilon,\quad \Theta'=\alpha\beta'\varepsilon,\quad C=\beta\beta'\varepsilon.\]
Die natürliche Zahl \(\varepsilon\) ist daher gemeinsamer Theiler von \(A\), \(C\), \(\Theta\), \(\Theta'\), also auch von \(B=\Theta+\Theta'\), und da \((A, \frac{1}{2}B, C)\) eine ursprüngliche Form ist, so folgt \(\varepsilon=1\), also
\[A=\alpha\alpha',\quad \Theta=\beta\alpha',\quad \Theta'=\alpha\beta',\quad C=\beta\beta'.\]
Jedes der auf die obige Weise aus den gegebenen Zahlen \(A\), \(\Theta\) abgeleiteten sechs Paare von relativen Primzahlen \(\alpha\), \(\beta\) ist daher wirklich eine Basis eines Moduls \(k_\nu\), der die gegebene Form \((A, \frac{1}{2}B, C)\) entspricht, und ausser diesen Basen giebt es keine andere. Bezeichnet man eine bestimmte von ihnen mit \(\alpha\), \(\beta\), so haben sie die gemeinsame Form \(\alpha\sigma\), \(\beta\sigma\), wo \(\sigma\) alle sechs Einheiten \(\pm 1\), \(\pm\varrho\), \(\pm\varrho^2\) durchläuft, und sie liefern immer drei verschiedene, aber äquivalente Moduln
\[k_\nu=[\alpha, \beta],\quad k_{\nu\varrho}=[\alpha\varrho, \beta\varrho],\quad k_{\nu\varrho^2}=[\alpha\varrho^2, \beta\varrho^2].\]
Das hiermit gewonnene Resultat können wir so aussprechen:

\emph{Jedem Tripel von äquivalenten Moduln \(k_\nu\), \(k_{\nu\varrho}\), \(k_{\nu\varrho^2}\) entspricht eine bestimmte Klasse \(\mathfrak{F}_\nu\) von eigentlich äquivalenten quadratischen Formen der Discriminante \(D=-3k^2\), und umgekehrt entspricht jede solche Formenklasse immer einem und nur einem solchen Tripel von Moduln. Die gemeinsame Anzahl der Modultripel und Formenklassen ist \(=3k''\).}

Jeder Basis \(\alpha\), \(\beta\) des Moduls \(k_\nu\) entspricht, wie oben bemerkt, eine Basis \(\alpha'\), \(-\beta'\) des mit \(k_\nu\) conjugirten Moduls \(k_{\nu'}\); ersetzt man aber \(\alpha\), \(\beta\) resp. \NFolio{C00}{94}durch \(\alpha'\), \(-\beta'\), so gehen die drei Zahlen \(A\), \(B\), \(C\) resp. in \(A\), \(-B\), \(C\) über, also entsprechen diesen Basen der Moduln \(k_\nu\), \(k_{\nu'}\) die beiden \emph{entgegengesetzten} Formen \((A, \frac{1}{2}B, C)\) und \((A, -\frac{1}{2}B, C)\); zugleich ist \(k_{\nu'\varrho^2}\) mit \(k_{\nu'\varrho}\)\Sic{d009}, und ebenso \(k_{\nu'\varrho}\) mit \(k_{\nu\varrho^2}\) conjugirt, und zwei solchen conjugirten Tripeln entsprechen zwei \emph{entgegengesetzte Formenklassen} \(\mathfrak{F}_\nu\) und \(\mathfrak{F}_{\nu'}\).

Hinsichtlich der Auswahl der Basen \(\alpha\), \(\beta\) und der entsprechenden Formen \((A, \frac{1}{2}B, C)\) erwähnen wir zwei verschiedene Regeln, deren jede sich durch besondere Vorzüge empfiehlt. Die eine besteht darin, dass man (nach D. \Go{de-V94-s187}{§ 187}. S. 652--655) für die erste Basiszahl \(\alpha\) eine natürliche Zahl \(m\) wählt; setzt man dann die zweite Basiszahl \(\beta=t+n\varrho\), so wird immer \(mn=k\), und die entsprechende Form hat die Coefficienten
\[A=m^2,\quad B=m(2t-n),\quad C=t^2-tn+n^2;\]
diese Formen bilden einen speciellen Fall derjenigen Formen, welche \Name{Gauss} in den Artikeln 254, 255 der Disquisitiones Arithmeticae betrachtet (vergl. D. §§ 150, 151). Nach der zweiten Regel wählt man die Basis immer so, dass ihr eine sogenannte \emph{reducirte} Form \((A, \frac{1}{2}B, C)\) entspricht, in welcher absolut genommen \(B\leqq A\leqq C\), und welche aus der ersten Form leicht abzuleiten ist (Art. 171 der Disqu. Arithm. oder D. \Go{de-V94-s164}{§ 164}).

Wir erinnern noch daran, dass (nach D. \Go{de-V94-s187}{§ 187}) der \emph{Multiplication der Moduln}, welche durch \(k_\mu k_\nu=k_{\mu\nu}\) ausgedrückt wird, die \emph{Composition der Formenklassen} \(\mathfrak{F}_\mu\mathfrak{F}_\nu=\mathfrak{F}_{\mu\nu}\) entspricht, und knüpfen hieran die folgende Betrachtung. Da jeder Formenklasse \(\mathfrak{F}_\nu\) ein und nur ein Tripel von Moduln \(k_\nu\), \(k_{\nu\varrho}\), \(k_{\nu\varrho^2}\) entspricht, welche denselben Charakter \(\psi(\nu)\) haben, so kann man diesen Charakter eindeutig auf die Formenklasse übertragen, indem man \(\psi(\mathfrak{F}_\nu)=\psi(k_\nu)=\psi(\nu)\) setzt, und da hieraus \(\psi(\mathfrak{F}_\mu\mathfrak{F}_\nu)=\psi(\mathfrak{F}_\mu)\psi(\mathfrak{F}_\nu)\) folgt, so ist jetzt \(\psi\) ein \emph{Charakter der Abelschen Gruppe} \(\mathfrak{H}\), welche aus den \(3k''\) Formenklassen \(\mathfrak{F}\) besteht. Wir haben oben mit \(\mathfrak{k}_0\) alle diejenigen Moduln \(k_\nu\) bezeichnet, deren Charakter \(\psi(k_\nu)=1\) ist; sie bilden eine aus \(k''\) Tripeln bestehende Gruppe, und ebenso bilden die zugehörigen \(k''\) Formenklassen eine \emph{Gruppe} \(\mathfrak{G}\), welche wieder der Gruppe \(\psi_0\) in \Go{de-C00-s9}{§ 9} entspricht; zugleich ist \((\mathfrak{G}, \mathfrak{H})=3\), und wenn man mit \(\mathfrak{F}_\tau\) eine bestimmt gewählte Formenklasse bezeichnet, deren Charakter \(=\varrho\) ist, so besteht die Gesammtgruppe \(\mathfrak{H}\) der \(3k''\) Formenklassen aus den drei Complexen \(\mathfrak{G}\), \(\mathfrak{G}\mathfrak{F}_\tau=\mathfrak{G}_1\), \(\mathfrak{G}\mathfrak{F}_\tau^2=\mathfrak{G}_2\), denen resp. die Charaktere \(1\), \(\varrho\), \(\varrho^2\) zukommen. In welcher Beziehung steht nun diese Gruppe \(\mathfrak{G}\) zu unserem kubischen Körper \(K\)? \NFolio{C00}{95}Um diese Frage zu beantworten, betrachten wir alle diejenigen in \(D\) nicht aufgehenden natürlichen Primzahlen \(p\), welche \(\equiv 1\Mod{3}\) sind, von welchen also die Grundzahl \(D\) quadratischer Rest ist. Im quadratischen Körper \(Q\) ist daher \(p=\pi\pi'\), wo \(\pi\), \(\pi'\) zwei conjugirte, wesentlich verschiedene Primzahlen bedeuten, die nicht in \(3k\) aufgehen; diese Primzahlen sind resp. in den beiden conjugirten Moduln \(k_\pi\), \(k_{\pi'}\) enthalten, und da \(p=N(\pi)=N(\pi')\) ist, so ist \(p\) \emph{darstellbar} durch jede in den beiden entgegengesetzten Formenklassen \(\mathfrak{F}_\pi\), \(\mathfrak{F}_{\pi'}\) enthaltene Form \((A, \frac{1}{2}B, C)\). Da umgekehrt (nach D. § 60) jede solche Form, durch welche \(p\) darstellbar ist, mit einer Form \((p, \frac{1}{2}r, q)\) äquivalent ist, wo \(r^2=D+4pq\equiv D\Mod{4p}\), und da die letztere Form, wie oben gezeigt ist, immer nur drei äquivalenten Moduln \(k_\nu=[\alpha, \beta]\) entspricht, wo \(\alpha\alpha'=p\), also \(\alpha\) mit \(\pi\) oder \(\pi'\) associirt und folglich auch relative Primzahl zu \(k\) ist, so muss \(k_\nu=k_{\sigma\pi}\) oder \(=k_{\sigma\pi'}\) sein, mithin gehört die Form \((p, \frac{1}{2}r, q)\) einer der beiden Formenklassen \(\mathfrak{F}_\pi\), \(\mathfrak{F}_{\pi'}\) an, und die natürliche Primzahl \(p\) ist daher \emph{ausschliesslich} darstellbar durch die Formen dieser beiden Klassen (vergl. D. §§ 86, 87). Nun gehört die Formenklasse \(\mathfrak{F}_\pi\) dem Complexe \(\mathfrak{G}\), \(\mathfrak{G}_1\), \(\mathfrak{G}_2\), und gleichzeitig gehört die Formenklasse \(F_{\pi'}\)\Sic{d010} dem Complexe \(\mathfrak{G}\), \(\mathfrak{G}_2\), \(\mathfrak{G}_1\) an, je nachdem \(\psi(\pi)=1\), \(\varrho\), \(\varrho^2\) ist; nach der Definition der Function \(\psi\) in \Go{de-C00-s7}{§ 7} tritt aber der erste dieser drei Fälle dann und nur dann ein, wenn \(ab^2\) \emph{kubischer Rest der natürlichen Primzahl \(p\)} ist, wo \(a\), \(b\) die Invarianten des kubischen Körpers \(K\) bedeuten. Wollen wir diesen Körper \(K\) nicht ausdrücklich erwähnen, so besteht das hiermit gewonnene Resultat in dem folgenden

\textbf{Satz.} \emph{Ist mindestens eine der beiden natürlichen Zahlen \(a\), \(b>1\), und \(ab\) durch kein Quadrat einer natürlichen Primzahl theilbar, setzt man ferner \(k=3ab\) oder \(=ab\), je nachdem \((a^2-b^2)\) durch \(9\) untheilbar oder theilbar ist, so ist die Anzahl aller nicht äquivalenten, positiven, ursprünglichen binären quadratischen Formen \((A, \frac{1}{2}B, C)\) von der Discriminante \(B^2-4AC=D=-3k^2\) immer ein Vielfaches \(3k''\) von \(3\), und ein Drittel der durch diese Formen vertretenen Formenklassen bildet eine Compositionsgruppe \(\mathfrak{G}\), welche durch die folgende Eigenschaft charakterisirt ist: Bedeutet \(p\) jede natürliche Primzahl, welche \(\equiv 1\Mod{3}\) ist und nicht in \(D\) aufgeht, so sind durch die \(k''\) Formen der Gruppe \(\mathfrak{G}\) alle und nur solche Primzahlen \(p\) darstellbar, von denen \(ab^2\), also auch \(a^2b\) kubischer Rest ist, während durch die Formen der übrigen \(2k''\) Klassen alle und nur solche Primzahlen \(p\) darstellbar sind, von denen \(ab^2\) kubischer Nichtrest ist.}

\NFolio{C00}{96}Wollen wir aber die Bedeutung der quadratischen Formen für den kubischen Körper \(K\) hervorheben, so erinnern wir uns daran, dass (nach \Go{de-C00-s5}{§ 5}) die natürliche Primzahl \(p\), je nachdem \(ab^2\) kubischer Rest oder Nichtrest von \(p\) ist, im Körper \(K\) durch drei verschiedene Primideale ersten Grades theilbar oder selbst eine Primzahl dritten Grades ist, und erhalten den folgenden\Fn{Die Form, in welcher ich diesen Fundamentalsatz hier ausspreche, ist so gewählt, dass sie, wie ich glaube, für \emph{alle} kubischen Körper ohne Ausnahme, selbst für die Kreiskörper gilt; den allgemeinen Beweis dieses Satzes zu finden, ist mir aber bisher nicht gelungen. Dagegen bietet die Zerlegung aller anderen Primzahlen \(p\) in Primideale keine erhebliche Schwierigkeit dar.}

\textbf{Satz.} \emph{Bedeutet \(D\) die Grundzahl eines kubischen Körpers \(K\), so ist die Anzahl der Klassen, in welche die ursprünglichen binären quadratischen Formen von der Discriminante \(D\) zerfallen, ein Vielfaches von \(3\), und ein Drittel dieser Klassen bildet eine durch folgende Eigenschaft charakterisirte Compositionsgruppe \(\mathfrak{G}\): Bedeutet \(p\) jede, in \(D\) nicht aufgehende, natürliche Primzahl, von welcher \(D\) quadratischer Rest ist, so wird \(p\) im Körper \(K\) durch drei verschiedene Primideale theilbar oder selbst eine Primzahl sein, je nachdem \(p\) durch eine Form der Gruppe \(\mathfrak{G}\) darstellbar ist oder nicht.}

Auf einem der Papiere aus dem Nachlasse von \Name{Gauss}, welche mir --- wahrscheinlich im Jahre 1860 --- zur Ansicht, aber nicht zur Herausgabe mitgetheilt wurden, befand sich eine Bemerkung über kubische Reste, welche nach meiner Abschrift folgendermassen lautet:

\Center{\emph{Obseruatio venustissima inductione facta.}}
\(2\) \emph{est Residuum vel non residuum cubicum numeri primi \(p\) formae \(3n+1\), prout \(p\) repraesentabilis est per formam}
\[\begin{gathered}xx+27yy\\ \text{\emph{vel} }4xx+2xy+7yy.\end{gathered}\]

\(3\) \emph{est Residuum vel non residuum, prout \(p\) repraesentabilis est per}
\[\begin{gathered}xx+243yy\text{ \emph{aut} }4xx+2xy+61yy\\ \text{\emph{vel} }7xx+6xy+36yy\text{ \emph{aut} }9xx+6xy+28yy.\end{gathered}\]
\[\begin{array}{ccc}5\text{ \emph{est Residuum}} & & \text{\emph{Nonresiduum}}\\ \left.\begin{array}{r}(1, 0, 675)\\ (25, 0, 27)\\ (13, 1, 52)\\ (4, 1, 169)\end{array}\right\} & \begin{array}{c}\text{\emph{si}}\\ p\\ \text{\emph{reprae-}}\\ \text{\emph{senta-}}\\ \text{\emph{tur per}}\end{array} & \left\{\begin{array}{r}(7, 2, 97)\\ (9, 3, 76)\\ (19, 3, 36)\\ (25, 5, 28)\\ (25, 10, 31)\\ (27, 9, 28)\end{array}\right.\end{array}\]

\NFolio{C00}{97}In diesen Sätzen muss man ohne Zweifel die frühesten Entdeckungen erblicken, die \Name{Gauss} auf dem Gebiete der kubischen (und biquadratischen) Reste gemacht hat, und durch welche er bald darauf zu der Erweiterung des Begriffes der ganzen Zahl geführt ist (vergl. \Go{de-C00-s7}{§ 7}).

Noch bevor dieses merkwürdige Fragment mir bekannt geworden war, hatte ich den \emph{ersten} dieser drei Sätze bei dem Versuche gefunden, die Methode, durch welche \Name{Gauss} den biquadratischen Charakter der Zahl \(2\) bestimmt (Theoria residuorum biquadraticorum I. Art. 15--23), auf die Theorie der kubischen Reste zu übertragen. Der Beweis, den ich am 7. Januar 1858 in einer algebraischen Vorlesung zu Göttingen vorgetragen habe, ergiebt sich in der That sehr einfach aus Art. 358 der Disquisitiones Arithmeticae; behält man nämlich die dortige Bezeichnung bei, bedeutet also \(n\) eine natürliche Primzahl, welche \(\equiv 1\Mod{3}\) ist, so zeigt \Name{Gauss}, dass immer
\[4n=MM+27NN\]
und gleichzeitig, wenn \(M\equiv 1\Mod{3}\) gewählt wird,
\[9a=n+1+M\]
ist, wo \(a-1=(\mathfrak{K}\mathfrak{K})\) die Anzahl derjenigen incongruenten kubischen Reste \(z\) von \(n\) bedeutet, welche die Eigenschaft besitzen, dass auch \((z+1)\) kubischer Rest von \(n\) ist. Setzt man nun \(z+1\equiv z_1\Mod{n}\) und bedenkt, dass die Zahl \((-1)\) immer kubischer Rest von \(n\) ist, so folgt aus \(-z_1+1\equiv -z\Mod{n}\), dass die Zahl \((-z_1)\) dieselbe Eigenschaft wie \(z\) besitzt. Man kann daher alle diese \((a-1)\) Zahlklassen \(z\) in eine Reihe von Paaren \(z\) und \((-z-1)\) ordnen, und folglich wird \(a-1\) eine gerade Zahl sein, wenn nicht etwa der Fall vorkommt, dass die beiden Zahlen derselben Klasse angehören, also \(2z\equiv -1\Mod{n}\) ist; dies geschieht immer und nur dann, wenn die Zahl \(2\) selbst ein kubischer Rest von \(n\) ist, und da es in diesem Falle auch nur für eine einzige Klasse \(z\) geschieht, so ergiebt sich, dass \(a\) gerade oder ungerade ist, je nachdem die Zahl \(2\) kubischer Rest oder Nichtrest von \(n\) ist\Fn{Aus der Bedeutung der \Name{Gauss}schen Zahlen \(b=(\mathfrak{K}\mathfrak{K}')\), \(c=(\mathfrak{K}\mathfrak{K}'')\), welche nicht beide ungerade sein können, ergiebt sich allgemeiner, dass die Zahl \(2\) dem Complex \(\mathfrak{K}\) oder \(\mathfrak{K}'\) oder \(\mathfrak{K}''\) angehört, je nachdem \(a\equiv b\equiv c\equiv 0\) oder \(a+1\equiv b+1\equiv c\equiv 0\) oder \(a+1\equiv b\equiv c+1\equiv 0\Mod{2}\) ist.}. Da ferner immer \(a\equiv M\equiv N\Mod{2}\) ist, so folgt, dass die Primzahl \NFolio{C00}{98}\(n\) im ersten Falle und nur in diesem durch die Hauptform \((1, 0, 27)=xx+27yy\) darstellbar ist; wenn aber \(2\) kubischer Nichtrest von \(n\) ist, so muss \(n\) durch die beiden anderen reducirten Formen \((4, \pm 1, 7)=4xx\pm 2xy+7yy\) der Determinante \(-27\) oder der Discriminante \(-108\) darstellbar sein. Hiermit ist der obige Satz vollständig bewiesen, und man überzeugt sich leicht, dass er mit unserer allgemeinen Theorie übereinstimmt, weil die Invarianten des durch die Zahl \(\sqrt[3]{2}\) erzeugten kubischen Körpers \(K_1\) die Zahlen \(2\) und \(1\) sind, woraus \(k=6\), \(k''=1\) folgt.

Unterhalb \(100\) giebt es nur zwei Primzahlen \(n\) oder \(p\), von denen die Zahl \(2\) kubischer Rest ist, nämlich
\[31=2^2+27\cdot 1^2,\quad 43=4^2+27\cdot 1^2,\]
und wenn \(t\) eine willkürliche Zahl bedeutet, so ist
\[\begin{aligned}t^3-2&\equiv(t-4)(t-7)(t+11)\Mod{31},\\ t^3-2&\equiv(t+9)(t+11)(t-20)\Mod{43},\end{aligned}\]
wie man leicht mit Hülfe des Canon Arithmeticus von \Name{Jacobi} findet.

Gehen wir jetzt zu den beiden anderen Sätzen über, um sie ebenfalls mit unserer Theorie zu vergleichen, so ist es auch hier zweckmässig, zu jeder der von \Name{Gauss} angegebenen reducirten Formen, falls sie nicht eine zweiseitige (eine forma anceps) ist, die entgegengesetzte Form hinzuzufügen. In dem \emph{zweiten} Satze, der von dem kubischen Charakter der Zahl \(3\) handelt, ist das Formensystem der \emph{Determinante} \(-243\) ausserdem noch durch die beiden oben fehlenden Formen \((13, \pm 2, 19)\) zu ergänzen, und wir wollen (wie im folgenden \Go{de-C00-s12}{§ 12}) zur Abkürzung
\[\begin{array}{rrr}(1, 0, 243)=(00), & (7, -3, 36)=(10), & (7, 3, 36)=(20),\\ (4, 1, 61)=(01), & (9, 3, 28)=(11), & (13, -2, 19)=(21),\\ (4, -1, 61)=(02), & (13, 2, 19)=(12), & (9, -3, 28)=(22)\end{array}\]
setzen. Die Bedeutung dieser Bezeichnung ist folgende. Jede Form \((yz)\), wo die beiden Zahlen \(y\), \(z\) durch beliebige nach dem Modul \(3\) congruente Zahlen ersetzt werden dürfen, soll auch als Zeichen für die durch sie repräsentirte Formenklasse angesehen werden; dann ist die aus den Klassen \((y_1z_1)\) und \((y_2z_2)\) zusammengesetzte Klasse
\[(y_1z_1)(y_2z_2)=(yz),\quad\text{ wo }y\equiv y_1+y_2,\quad z\equiv z_1+z_2\Mod{3},\]
also auch
\[(yz)=(10)^y(01)^z,\quad (10)^3=(01)^3=(00),\] \NFolio{C00}{99}und der Satz von \Name{Gauss} besteht darin, dass die Zahl \(3\) kubischer Rest oder Nichtrest der natürlichen Primzahl \(p\) ist, je nachdem \(p\) durch eine der drei Formen \((00)\), \((01)\), \((02)\) darstellbar ist oder nicht. Die kleinsten durch die Formen \((00)\), \((01)\) darstellbaren Primzahlen sind
\[307=8^2+243.1^2,\quad 61=4.0^2+2.0.1+61.1^2,\]
und es ist
\[\begin{aligned}t^3-3&\equiv(t+79)(t+113)(t+115)\Mod{307}\\ t^3-3&\equiv(t-4)(t-5)(t+9)\Mod{61}.\end{aligned}\]

Vergleichen wir nun diesen zweiten Satz von \Name{Gauss} mit unserer Theorie, so ergiebt sich Folgendes. Die Invarianten des durch die Zahl \(\sqrt[3]{3}\) erzeugten Körpers \(K_2\) sind die Zahlen \(3\), \(1\), und da folglich \(k=9\), \(k''=1\) ist, so müssen schon die drei reducirten Formen
\[(1, \frac{1}{2}, 61),\quad (7, \pm\frac{3}{2}, 9)\]
der \emph{Discriminante} \(-243\) die Entscheidung über den kubischen Charakter der Zahl \(3\) geben; die oben mit \(\mathfrak{G}\) bezeichnete Gruppe besteht allein aus der Hauptklasse \((1, \frac{1}{2}, 61)\), und die Zahl \(3\) ist daher kubischer Rest von allen und nur von denjenigen Primzahlen \(p\), welche durch diese Form darstellbar sind. In der That ist wieder
\[307=7^2+7.2+61.2^2,\quad 61=0^2+0.1+61.1^2\]
und man erkennt leicht, dass der Satz von \Name{Gauss} vollständig mit dem unsrigen übereinstimmt. Dies beruht auf den allgemeinen Sätzen über den Zusammenhang zwischen den Formen verschiedener \emph{Ordnung;} jede Gruppe \(\mathfrak{G}\) innerhalb der Gesammtgruppe \(\mathfrak{H}\) aller Formen der Discriminante \(D\) liefert eine entsprechende Gruppe \(\mathfrak{G}'\) innerhalb der Gesammtgruppe \(\mathfrak{H}'\) aller Formen, deren Discriminante \(D'\) irgend ein quadratisches Vielfaches \(De^2\) von \(D\) ist, und zwar bleibt die Anzahl \((\mathfrak{G}', \mathfrak{H}')\) invariant \(=(\mathfrak{G}, \mathfrak{H})\), weil jede Formenklasse der Discriminante \(D\) sich in gleich viele Formenklassen der Discriminante \(D'\) zertheilt\Fn{Vergl. D. §§ 150, 151, 187 und die obige Anmerkung zu \Go{de-C00-s10}{§ 10} auf S. 83.}. Jede solche, aus einer Gruppe \(\mathfrak{G}\) \emph{abgeleitete} Gruppe \(\mathfrak{G}'\) ist daran kenntlich, dass sie die Gruppe aller derjenigen Formenklassen der Discriminante \(D'\) in sich enthält, welche durch Composition mit der Hauptklasse der Discriminante \(D\) diese selbe Hauptklasse erzeugen. In unserem Falle ist \(e=2\), \(D=-3(9)^2\), \(D'=-3(18)^2\), und je drei Formenklassen \((yz)\) \NFolio{C00}{100}der letzteren Discriminante liefern durch Composition mit der Klasse \((1, \frac{1}{2}, 61)\) eine Klasse der Discriminante \(D\), was in leicht verständlicher Weise durch
\[\begin{aligned}\{(00), (01), (02)\}(1, \frac{1}{2}, 61)&=(1, \frac{1}{2}, 61)\\ \{(10), (11), (12)\}(1, \frac{1}{2}, 61)&=(7, -\frac{3}{2}, 9)\\ \{(20), (21), (22)\}(1, \frac{1}{2}, 61)&=(7, \frac{3}{2}, 9)\end{aligned}\]
oder durch
\[(yz)(1, \frac{1}{2}, 61)=(7, -\frac{3}{2}, 9)^y\]
bezeichnet werden kann.

Aus demselben Grunde könnte man in umgekehrter Weise den \emph{ersten} Satz von \Name{Gauss} so umformen, dass zur Entscheidung über den kubischen Charakter der Zahl \(2\) die Formen der Discriminante \(D=-3(6)^2\) durch je drei Formen der Discriminante \(D'=-3(18)^2\) ersetzt werden; in der That ist
\[\begin{aligned}\{(00), (11), (22)\}(1, 0, 27)&=(1, 0, 27)\\ \{(01), (12), (20)\}(1, 0, 27)&=(4, -1, 7)\\ \{(02), (10), (21)\}(1, 0, 27)&=(4, 1, 7)\end{aligned}\]
oder
\[(yz)(1, 0, 27)=(4, -1, 7)^{2y+z},\]
und die Zahl \(2\) ist kubischer Rest oder Nichtrest einer Primzahl \(p\), je nachdem letztere darstellbar oder nicht darstellbar durch eine der drei Formen \((00)\), \((11)\), \((22)\) ist; so z. B. werden die beiden oben genannten Primzahlen \(31\) und \(43\), von denen \(2\) kubischer Rest ist, durch die Form \((11)=(9, 3, 28)\) dargestellt:
\[31=9.1^2+6.1.(-1)+28.(-1)^2,\quad 43=9.1^2+6.1.1+28.1^2.\]

Ganz ähnlich verhält es sich mit dem \emph{dritten} Satz von \Name{Gauss}, wo zur Entscheidung über die Zahl \(5\) die \(18\) Formen der Discriminante \(D'=-3(30)^2\) benutzt werden, während nach unserer Theorie schon die \(6\) Formen der Discriminante \(D=-3(15)^2\) hierzu ausreichen. Um die Composition der ersteren \(18\) Formen mit einander übersichtlich darzustellen (wie bei dem zweiten Satze), wollen wir sie gemeinsam durch \((yz)\) bezeichnen, wo \(z\) wieder nach dem Modul \(3\), aber \(y\) jetzt nach dem Modul \(6\) zu nehmen ist; setzen wir
\[(10)=(7, 2, 97),\quad (01)=(4, 1, 169),\quad (yz)=(10)^y(01)^z,\]
so wird
\[(60)=(03)=(00),\] \NFolio{C00}{101}ferner
\[\begin{array}{rrr}(00)=(1, 0, 675), & (01)=(4, 1, 169), & (02)=(4, -1, 169)\\ (10)=(7, 2, 97), & (11)=(27, -9, 28), & (12)=(25, 5, 28)\\ (20)=(19, 3, 36), & (21)=(25, 10, 31), & (22)=(9, -3, 76)\\ (30)=(25, 0, 27), & (31)=(13, 1, 52), & (32)=(13, -1, 52)\\ (40)=(19, -3, 36), & (41)=(9, 3, 76), & (42)=(25, -10, 31)\\ (50)=(7, -2, 97), & (51)=(25, -5, 28), & (52)=(27, 9, 28)\end{array}\]
und die Composition dieser Formenklassen mit der Hauptklasse \((1, \frac{1}{2}, 169)\) kann durch
\[\begin{aligned}\{(00), (01), (02)\}(1, \frac{1}{2}, 169)&=(1, \frac{1}{2}, 169)\\ \{(10), (11), (12)\}(1, \frac{1}{2}, 169)&=(7, -\frac{5}{2}, 25)\\ \{(20), (21), (22)\}(1, \frac{1}{2}, 169)&=(9, -\frac{3}{2}, 19)\\ \{(30), (31), (32)\}(1, \frac{1}{2}, 169)&=(13, \frac{1}{2}, 13)\\ \{(40), (41), (42)\}(1, \frac{1}{2}, 169)&=(9, \frac{3}{2}, 19)\\ \{(50), (51), (52)\}(1, \frac{1}{2}, 169)&=(7, \frac{5}{2}, 25)\end{aligned}\]
oder kurz durch
\[(yz)(1, \frac{1}{2}, 169)=(7, -\frac{5}{2}, 25)^y\]
dargestellt werden. Die Zahl \(5\) ist dann und nur dann kubischer Rest der Primzahl \(p\), wenn \(p\) durch eine der beiden zweiseitigen Formen
\[(1, \frac{1}{2}, 169),\quad (13, \frac{1}{2}, 13)\]
darstellbar ist; offenbar ist \(13\) die kleinste solche Primzahl, und sie ist darstellbar durch die Formen \((31)\), \((32)\); zugleich ist
\[t^3-5\equiv(t+2)(t+5)(t+6)\Mod{13}.\]

Die \(18\) Formen \((yz)\) der Discriminante \(D'=-3(30)^2\) geben, weil je sechs von ihnen aus einer Form der Discriminante \(D=-3(6)^2\) entstehen, auch wieder die Entscheidung über den kubischen Charakter der Zahl \(2\); aus
\[(10)(1, 0, 27)=(01)(1, 0, 27)=(4, 1, 7)\]
folgt
\[(yz)(1, 0, 27)=(4, 1, 7)^{y+z},\]
mithin entspricht der Hauptklasse \((1, 0, 27)\) die Gruppe der sechs Klassen \((00)\), \((12)\), \((21)\), \((30)\), \((42)\), \((51)\), welche die Potenzen der Klasse \((12)\) oder \((51)\) sind, und die Zahl \(2\) ist dann und nur dann kubischer Rest der Primzahl \(p\), wenn \(p\) durch eine Form dieser Gruppe darstellbar ist; so z. B. wird die oben angeführte Primzahl \(43\) durch die beiden Formen \((12)\), \NFolio{C00}{102}\((51)\), und ebenso die Primzahl \(31\) durch die beiden Formen \((21)\), \((42)\) dargestellt.~---

Wir haben an den drei Sätzen von \Name{Gauss} soeben gezeigt, wie der kubische Charakter einer Zahl \(ab^2\), der nach unserer Theorie von den Formen der Discriminante \(D=-3k^2\) abhängt, auch durch die Formen jeder Discriminante \(D'=De^2=-3(ke)^2\) bestimmt werden kann, welche ein quadratisches Vielfaches von \(D\) ist. Aus der Definition der Function \(\psi\) in \Go{de-C00-s7}{§ 7} und aus dem Satze XVI in \Go{de-C00-s8}{§ 8} folgt aber auch, wie der Leser leicht finden wird, dass die Grundzahl \(D\) des kubischen Körpers \(K\) wirklich die absolut \emph{kleinste} Discriminante ist, deren Formen die fragliche Entscheidung geben, und hierin liegt eine wesentliche Vervollständigung des oben in doppelter Form ausgesprochenen allgemeinen Satzes. Noch wichtiger ist aber der Umstand, dass die in \Go{de-C00-s10}{§ 10} bewiesene Umformung der Function \(H\) \emph{nicht} mehr gelten würde, wenn man statt der Moduln \(k_\nu\), denen die Formenklassen \(\mathfrak{F}_\nu\) von der Discriminante \(D\) entsprechen, solche Moduln \((ke)_\nu\) einführen wollte, denen Formen von absolut grösserer Discriminante \(D'=De^2\) entsprechen; auch dies beruht auf dem Satze XVI in \Go{de-C00-s8}{§ 8}, doch wollen wir uns hier begnügen, die Thatsache an den folgenden Beispielen nachzuweisen.

\Head{\SecMark{C00-s12}{§ 12. Beispiele}§ 12.}
\Head{Beispiele.}
Wir haben schon am Schlusse von \Go{de-C00-s4}{§ 4} hervorgehoben, dass ein (reeller) reiner kubischer Körper \(K\) durch seine Grundzahl \(D=-3k^2\) im Allgemeinen noch nicht vollständig bestimmt ist, dass es also verschiedene Körper \(K\) geben kann, welche demselben Werthe der natürlichen Zahl \(k\) entsprechen. Zu allen diesen Körpern \(K\) gehört dann auch dasselbe System von Moduln \(k_\nu\) des quadratischen Körpers \(Q\) (in \Go{de-C00-s10}{§ 10}) und dasselbe System \(\mathfrak{H}\) von binären Formen (in \Go{de-C00-s11}{§ 11}); aber diese Körper \(K\) werden sich immer von einander unterscheiden durch die zugehörige Function \(\psi\) (in \Go{de-C00-s7}{§ 7}) und folglich durch die Gruppe \(\mathfrak{G}\) (in \Go{de-C00-s11}{§ 11}), welche aus einem Drittel der Gruppe \(\mathfrak{H}\) besteht. Zufolge der Tabelle in \Go{de-C00-s2}{§ 2} tritt dieser Fall zuerst für den Werth \(k=18\) ein, welchem die beiden durch die Zahlen \(\sqrt[3]{6}\) und \(\sqrt[3]{12}\) erzeugten Körper \(K_4\) und \(K_5\) entsprechen, und da die Zahl \(18\) durch die beiden ersten in der Tabelle auftretenden Werthe \(6\) und \(9\) von \(k\) theilbar ist, so wird die Untersuchung des Falles \(k=18\) zugleich die Theorie der durch die Zahlen \(\sqrt[3]{2}\) und \(\sqrt[3]{3}\) erzeugten Körper \(K_1\) und \(K_2\) umfassen, mit \NFolio{C00}{103}welchen wir uns eben schon in \Go{de-C00-s11}{§ 11} beschäftigt haben; die Durchführung dieses Beispiels wird daher besonders lehrreich sein.

Zunächst kommt es nach \Go{de-C00-s9}{§ 9} darauf an, im quadratischen Körper \(Q\) alle ganzen Zahlen \(\mu\) übersichtlich darzustellen, welche relative Primzahlen zum Modul \(k=18\) sind; da \(2\) und \(3\) die einzigen in \(18\) aufgehenden natürlichen Primzahlen sind, so erhalten wir
\[\begin{gathered}\varphi(k)=\varphi(18)=18(1-\frac{1}{2})(1-\frac{1}{3})=6,\\ \varphi''(k)=9k''=\varphi''(18)=18(1-\frac{-1}{2})(1-\frac{0}{3})=27,\end{gathered}\]
also \(k''=3\), und die Anzahl der incongruenten Zahlen \(\mu\) ist
\[\varphi'(k)=\varphi(k)\varphi''(k)=\varphi'(18)=162=2\cdot 3^4.\]
Die Gruppe \(\mathfrak{K}\) dieser Zahlklassen \(\mu\) lässt sich durch
\[\mu\equiv 5^w\varrho^x(4-3\varrho)^y(1+9\varrho)^z\Mod{18}\]
darstellen, wo der Exponent \(w\) nach dem Modul \(6\), die Exponenten \(x\), \(y\), \(z\) aber nach dem Modul \(3\) zu nehmen sind, weil
\[5^6\equiv\varrho^3\equiv(4-3\varrho)^3\equiv(1+9\varrho)^3\equiv 1\Mod{18}\]
ist. Dass diese Darstellung vollständig und wesentlich nur auf eine einzige Weise möglich ist, erkennt man leicht daraus, dass sie aus den beiden folgenden Darstellungen
\[\begin{gathered}\mu\equiv(-1)^w\varrho^x\cdot 4^w(4-3\varrho)^y\Mod{9},\\ \mu\equiv\varrho^{x+y+2z}\Mod{2}\end{gathered}\]
zusammengesetzt ist; die erstere stimmt mit der in \Go{de-C00-s8}{§ 8}. S. 70 angegebenen überein und dient dazu, um aus der gegebenen Zahl \(\mu\) die Exponenten \(w\Mod{6}\), \(x\Mod{3}\) und \(y\Mod{3}\) zu bestimmen, während aus der letzteren Darstellung sich die Zahl \(z\Mod{3}\) ergiebt; zugleich folgt aus \Go{de-C00-s8}{§ 8}. S. 70 die Bestimmung
\[\left(\frac{3}{\mu}\right)=\varrho^{2y}.\]
Setzen wir ferner
\[\sigma=\varrho^{2x},\]
so genügt diese Einheit der Bedingung \(\sigma\mu\equiv\pm 1\Mod{3}\), und zugleich wird
\[\sigma\mu\equiv\varrho^{y+2z}\Mod{2};\]
da nun die Zahl \(2\) auch im Körper \(Q\) eine Primzahl, und \(N(2)=4=3\cdot 1+1\) ist, so folgt aus der Definition das\Sic{d011} kubischen Charakters in \Go{de-C00-s7}{§ 7} auch
\[\left(\frac{\sigma\mu}{2}\right)=\varrho^{y+2z}.\] \NFolio{C00}{104}Endlich bemerken wir, dass aus der obigen Darstellung der Zahlen \(\mu\Mod{18}\) auch die Darstellung
\[\mu'\equiv 5^w\varrho^{2x}(4-3\varrho)^{2y}(1+9\varrho)^{2z}\Mod{18}\]
der conjugirten Zahlen \(\mu'\) folgt, weil \(4-3\varrho^2\equiv(4-3\varrho)^2\), und \(1+9\varrho^2\equiv(1+9\varrho)^2\Mod{18}\) ist.

Gehen wir nun dazu über, nach den Regeln in \Go{de-C00-s10}{§§ 10}, 11 die \(27\) Moduln \(k_\mu\) zu bestimmen, so ist zunächst zu bemerken, dass die Gruppe \(\mathfrak{R}\) derjenigen Klassen, welche auch rationale Zahlen enthalten, aus den \(6\) Klassen
\[5^w\equiv 1, 5, 7, 17, 13, 11\Mod{18},\]
und die Gruppe \(\mathfrak{R}\mathfrak{S}\) (in \Go{de-C00-s11}{§ 11}. S. 88) aus den \(18\) Klassen \(5^w\varrho^x\) besteht. Wir werden daher alle Moduln \(k_\mu\) und jeden nur einmal erhalten, wenn wir in der obigen Darstellung immer \(w=0\) setzen, während jede der Zahlen \(x\), \(y\), \(z\) ihre drei Werthe durchlaufen muss. Da ferner diese \(27\) Moduln in \(9\) Tripel von der Form \(k_\mu\), \(k_{\mu\varrho}\), \(k_{\mu\varrho^2}\) zerfallen, welche je einem Complex \(\mathfrak{R}\mathfrak{S}\mu\) entsprechen, und da für unseren Zweck von je drei solchen äquivalenten Moduln nur einer erforderlich ist, so dürfen wir auch \(x=0\) setzen und erhalten die folgende, sogleich zu erläuternde Tabelle:
\[\begin{array}{c|c|r|l|l|l|c|c|c|c}y & z & \mu & (18)_\mu & 9_\mu & 6_\mu & \psi_1 & \psi_2 & \psi_4 & \psi_5\\ \hline\hline 0 & 0 & 1 & 1,18\varrho & 1,9\varrho & 1,6\varrho & 1 & 1 & 1 & 1\\ 1 & 0 & 4+15\varrho & 6,2+3\varrho & 3,2+3\varrho & 2,3\varrho & \varrho & \varrho^2 & 1 & \varrho\\ 2 & 0 & 7+3\varrho & 6,1+3\varrho & 3,1+3\varrho & 2,1+3\varrho & \varrho^2 & \varrho & 1 & \varrho^2\\ 0 & 1 & 1+9\varrho & 2,1+9\varrho & 1,9\varrho & 2,1+3\varrho & \varrho^2 & 1 & \varrho^2 & \varrho\\ 1 & 1 & 13+6\varrho & 3,1+6\varrho & 3,2+3\varrho & 1,6\varrho & 1 & \varrho^2 & \varrho^2 & \varrho^2\\ 2 & 1 & 16+3\varrho & 6,4+3\varrho & 3,1+3\varrho & 2,3\varrho & \varrho & \varrho & \varrho^2 & 1\\ 0 & 2 & 10+9\varrho & 2,9\varrho & 1,9\varrho & 2,3\varrho & \varrho & 1 & \varrho & \varrho^2\\ 1 & 2 & 13+15\varrho & 6,5+3\varrho & 3,2+3\varrho & 2,1+3\varrho & \varrho^2 & \varrho^2 & \varrho & 1\\ 2 & 2 & 7+12\varrho & 3,2+6\varrho & 3,1+3\varrho & 1,6\varrho & 1 & \varrho & \varrho & \varrho\end{array}\]

Die Zahlen \(y\), \(z\) der beiden ersten Spalten bestimmen in Verbindung mit \(w=x=0\) die Zahlenklasse \(\mu\Mod{18}\) der dritten Spalte, und in der folgenden Spalte ist für den zugehörigen Modul \((18)_\mu=[18, 18\varrho, \mu]\) eine zweigliedrige Basis angegeben, deren erstes Glied eine natürliche Zahl ist; diese Basis ist nach bekannten Regeln (D. \Go{de-V94-s172}{§ 172}. S. 519--520) immer \NFolio{C00}{105}leicht zu finden. Die \(9\) Moduln \((18)_\mu\) bilden eine Gruppe, und das Gesetz ihrer Multiplication ergiebt sich aus ihrer Darstellung
\[(18)_\mu=[6, 2+3\varrho]^y[2, 1+9\varrho]^z.\]
Die binären quadratischen Formen \((A, \frac{1}{2}B, C)\) von der Discriminante \(-3(18)^2\), welche den hier angegebenen Modulbasen entsprechen (\Go{de-C00-s11}{§ 11}), sind nicht reducirt, aber es hat (nach D. § 64) keine Schwierigkeit, die ihnen äquivalenten reducirten Formen herzustellen, und diese letzteren sind mit denjenigen identisch, welche wir in \Go{de-C00-s11}{§ 11} bei der Besprechung des \emph{zweiten} Satzes von \Name{Gauss} mit \((yz)\) bezeichnet haben. In der fünften und sechsten Spalte findet man zweigliedrige Basen für die durch die Zahl \(\mu\) bestimmten Moduln
\[\begin{aligned}9_\mu&=[9, 9\varrho, \mu]=(18)_\mu[1, 9\varrho]=(18)_\mu 9_1,\\ 6_\mu&=[6, 6\varrho, \mu]=(18)_\mu[1, 6\varrho]=(18)_\mu 6_1,\end{aligned}\]
und die ihnen entsprechenden Formenklassen von den Discriminanten \(-3\cdot 9^2\) und \(-3\cdot 6^2\) ergeben sich durch Composition der Formen \((yz)\) mit den Formen \((1, \frac{1}{2}, 61)\) und \((1, 0, 27)\), wie ebenfalls schon in \Go{de-C00-s11}{§ 11} besprochen ist.

Die vier letzten Spalten enthalten endlich die Werthe der Charaktere \(\psi(\mu)\) für die durch \(\sqrt[3]{2}\), \(\sqrt[3]{3}\), \(\sqrt[3]{6}\), \(\sqrt[3]{12}\) erzeugten reinen kubischen Körper \(K_1\), \(K_2\), \(K_4\), \(K_5\), welche den Zeilen \(1\), \(2\), \(4\), \(5\) der Tabelle in \Go{de-C00-s2}{§ 2} entsprechen. Da alle vier Körper von erster Art sind, so ist die Formel XI in \Go{de-C00-s8}{§ 8} (S. 72) anzuwenden, also
\[\psi(\mu)=\left(\frac{3}{\mu}\right)^{u+2v}\left(\frac{\sigma\mu}{a_1b_1^2}\right),\]
wo die Einheit \(\sigma\) der Bedingung \(\sigma\mu\equiv\pm 1\Mod{3}\) genügen muss, und wo die Zahlen \(u\), \(v\), \(a_1\), \(b_1\) aus den Invarianten \(a\), \(b\) des Körpers \(K\) so zu bestimmen sind, dass
\[a=3^u\cdot a_1,\quad b=3^v\cdot b_1,\]
und \(a_1\), \(b_1\) nicht durch \(3\) theilbar werden. Die Einheit \(\sigma\) ist oben schon für jede Zahl \(\mu\) bestimmt, und zugleich ist
\[\left(\frac{3}{\mu}\right)=\varrho^{2y},\quad \left(\frac{\sigma\mu}{2}\right)=\varrho^{y+2z};\] \NFolio{C00}{106}hieraus ergeben sich für unsere vier Körper die folgenden Bestimmungen:
\[\begin{gathered}\text{Körper }K_1;\quad k=6;\quad k''=1.\\ a=2, b=1;\quad u=0, v=0;\quad a_1=2, b_1=1,\\ \psi_1(\mu)=\left(\frac{\sigma\mu}{2}\right)=\varrho^{y+2z}.\end{gathered}\]
\[\begin{gathered}\text{Körper }K_2;\quad k=9;\quad k''=1.\\ a=3, b=1;\quad u=1, v=0;\quad a_1=1, b_1=1;\\ \psi_2(\mu)=\left(\frac{3}{\mu}\right)=\varrho^{2y}.\end{gathered}\]
\[\begin{gathered}\text{Körper }K_4;\quad k=18;\quad k''=3.\\ a=6, b=1;\quad u=1, v=0;\quad a_1=2, b_1=1;\\ \psi_4(\mu)=\left(\frac{3}{\mu}\right)\left(\frac{\sigma\mu}{2}\right)=\varrho^{2z}.\end{gathered}\]
\[\begin{gathered}\text{Körper }K_5;\quad k=18;\quad k''=3.\\ a=3, b=2;\quad u=1, v=0;\quad a_1=1, b_1=2;\\ \psi_5(\mu)=\left(\frac{3}{\mu}\right)\left(\frac{\sigma\mu}{4}\right)=\left(\frac{3}{\mu}\right)\left(\frac{\sigma\mu}{2}\right)^2=\varrho^{y+z}.\end{gathered}\]

Nachdem hiermit die vier letzten Spalten unserer Tabelle ausgefüllt sind, ergeben sich aus diesen Werthen von \(\psi\) die (nicht äquivalenten) Moduln \(\mathfrak{k}_0\), \(\mathfrak{k}_1\), \(\mathfrak{k}_2\), für welche \(\psi(\mathfrak{k}_0)=1\), \(\psi(\mathfrak{k}_1)=\varrho\), \(\psi(\mathfrak{k}_2)=\varrho^2\), und deren gemeinsame Anzahl \(=k''\) ist:
\[\begin{gathered}\text{Körper }K_1.\\ \mathfrak{k}_0=[1, 6\varrho],\quad \mathfrak{k}_1=[2, 3\varrho],\quad \mathfrak{k}_2=[2, 1+3\varrho].\end{gathered}\]
\[\begin{gathered}\text{Körper }K_2.\\ \mathfrak{k}_0=[1, 9\varrho],\quad \mathfrak{k}_1=[3, 1+3\varrho],\quad \mathfrak{k}_2=[3, 2+3\varrho]\end{gathered}\]
\[\begin{gathered}\text{Körper }K_4.\\ \begin{aligned}\mathfrak{k}_0&=[1, 18\varrho], [6, 1+3\varrho], [6, 2+3\varrho]\\ \mathfrak{k}_1&=[2, 9\varrho], [3, 2+6\varrho], [6, 5+3\varrho]\\ \mathfrak{k}_2&=[2, 1+9\varrho], [3, 1+6\varrho], [6, 4+3\varrho].\end{aligned}\end{gathered}\]
\[\begin{gathered}\text{Körper }K_5.\\ \begin{aligned}\mathfrak{k}_0&=[1, 18\varrho], [6, 4+3\varrho], [6, 5+3\varrho]\\ \mathfrak{k}_1&=[2, 1+9\varrho], [3, 2+6\varrho], [6, 2+3\varrho]\\ \mathfrak{k}_2&=[2, 9\varrho], [3, 1+6\varrho], [6, 1+3\varrho].\end{aligned}\end{gathered}\]

Die zu diesen \(15\) Moduln gehörigen reducirten quadratischen Formen sind schon früher angegeben, und hiermit sind zugleich die beiden ersten Sätze von \Name{Gauss} in \Go{de-C00-s11}{§ 11} durch unsere allgemeine Theorie bestätigt. Um \NFolio{C00}{107}nun für die hier betrachteten vier Körper \(K_1\), \(K_2\), \(K_4\), \(K_5\) auch die entsprechenden Functionen \(H_1\), \(H_2\), \(H_4\), \(H_5\) zu bestimmen, welche in \Go{de-C00-s11}{§ 11} (S. 88) in der Form
\[2H=\sum{}'S(\mathfrak{k}_0)-\sum{}'S(\mathfrak{k}_1)\]
dargestellt sind, setzen wir zur Abkürzung
\[\begin{aligned}U&=S[1, 18\varrho]=\sum(x^2+243y^2)^{-s},\\ U_1&=S[3, 1+6\varrho]=S[3, 2+6\varrho]=\sum(9x^2+6xy+28y^2)^{-s},\\ U_2&=S[2, 9\varrho]=S[2, 1+9\varrho]=\sum(4x^2+2xy+61y^2)^{-s},\\ U_4&=S[6, 1+3\varrho]=S[6, 2+3\varrho]=\sum(7x^2+6xy+36y^2)^{-s},\\ U_5&=S[6, 4+3\varrho]=S[6, 5+3\varrho]=\sum(13x^2+4xy+19y^2)^{-s},\end{aligned}\]
ferner
\[\begin{aligned}V_1&=S[1, 6\varrho]=\sum(x^2+27y^2)^{-s},\\ W_1&=S[2, 3\varrho]=S[2, 1+3\varrho]=\sum(4x^2+2xy+7y^2)^{-s},\\ V_2&=S[1, 9\varrho]=\sum(x^2+xy+61y^2)^{-s},\\ W_2&=S[3, 1+3\varrho]=S[3, 2+3\varrho]=\sum(7x^2+3xy+9y^2)^{-s}\end{aligned}\]
und erhalten
\[\begin{aligned}2H_1&=V_1-W_1,\quad 2H_2=V_2-W_2,\\ 2H_4&=(U+2U_4)-(U_1+U_2+U_5),\\ 2H_5&=(U+2U_5)-(U_1+U_2+U_4).\end{aligned}\]

Wir wollen jetzt, wie wir schon am Schlusse von \Go{de-C00-s11}{§ 11} angekündigt haben, diese Beispiele benutzen, um noch einmal auf die in \Go{de-C00-s10}{§ 10} bewiesene Umformung der Function \(H\) zurückzukommen. Wir haben dort, wenn \(k_\nu\) irgend eine Wurzel der Ordnung \(k_1=[1, k\varrho]\) bedeutet, mit \(S(k_\nu)\) die Summe der Grössen \(N(\lambda)^{-s}\) bezeichnet, wo \(\lambda\) \emph{alle} (von Null verschiedenen) Zahlen des Moduls \(k_\nu\) durchläuft; wir wollen jetzt unter dem Zeichen \(k_\nu^*\) den Inbegriff aller derjenigen von diesen Zahlen \(\lambda\) verstehen, welche \emph{relative Primzahlen zu \(k\)} sind, und wollen den von diesen Zahlen herrührenden Theil der Summe \(S(k_\nu)\) mit \(S(k_\nu^*)\) bezeichnen; offenbar ist diese letztere Summe identisch mit der am Schlusse von \Go{de-C00-s9}{§ 9} erklärten Summe \(S(\mathfrak{R}\nu)\), und der in \Go{de-C00-s10}{§ 10} bewiesene Satz lautet
\[6H=\sum\psi(\nu)S(k_\nu^*)=\sum\psi(\nu)S(k_\nu),\]
wo \(k_\nu\) alle Wurzeln der Ordnung \(k_1\) durchläuft. Wir haben dann in \Go{de-C00-s11}{§ 11} die zweite Summe durch die Betrachtung der Paare von conjugirten Moduln und der Tripel von äquivalenten Moduln vereinfacht, und da dieselbe \NFolio{C00}{108}Vereinfachung offenbar auch für die erste Summe gilt, so nimmt der vorstehende Satz die folgende Form an
\[2H=\sum{}'S(\mathfrak{k}_0^*)-\sum{}'S(\mathfrak{k}_1^*)=\sum{}'S(\mathfrak{k}_0)-\sum{}'S(\mathfrak{k}_1),\]
wo die Summationen nur auf alle nicht äquivalenten Moduln \(\mathfrak{k}_0\), \(\mathfrak{k}_1\) auszudehnen sind. Diese beiden Ausdrücke für \(2H\) unterscheiden sich dadurch von einander, dass in beiden Bestandtheilen des ersten Ausdruckes nur solche Glieder \(N(\lambda)^{-s}\) auftreten, in welchen \(\lambda\), also auch \(N(\lambda)\) relative Primzahl zu \(k\) ist, während in beiden Bestandtheilen des zweiten Ausdruckes auch solche Glieder \(N(\lambda)^{-s}\) auftreten, in welchen \(N(\lambda)\) \emph{nicht} relative Primzahl zu \(k\) ist, und der Satz besteht also darin, dass diese letzteren Glieder sich gegenseitig aufheben. Dies wollen wir jetzt wenigstens an unseren Beispielen bestätigen.

Es ist in \Go{de-C00-s10}{§ 10} schon gezeigt, dass der grösste gemeinsame Theiler von \(k\) und irgend einer in \(k_\nu\) enthaltenen Zahl \(\lambda\) immer mit einer natürlichen Zahl \(n\) associirt ist, und wenn man \(k=mn\) setzt, so überzeugt man sich leicht, dass der Inbegriff aller der in \(k_\nu\) enthaltenen Zahlen \(\lambda\), welchen dieselbe Zahl \(n\) entspricht, \(=n\cdot m_\nu^*\), d. h. der Inbegriff aller mit \(n\) multiplicirten Zahlen des Systems \(m_\nu^*\) ist, und hieraus ergiebt sich offenbar der allgemeine Satz
\[S(k_\nu)=\sum\frac{S(m_\nu^*)}{n^{2s}},\]
wo das Summenzeichen sich auf alle Zerlegungen \(k=mn\) bezieht; multiplicirt man mit \(k^{2s}\), so erhält man
\[k^{2s}S(k_\nu)=\sum m^{2s}S(m_\nu^*),\]
wo \(m\) alle natürlichen Divisoren von \(k\) durchläuft, und hieraus folgt nach bekannten Regeln (D. § 138. S. 362), wie umgekehrt die Summen von der Form \(S(k_\nu^*)\) sich durch Summen von der Form \(S(m_\nu)\) darstellen lassen.

Um diesen Satz auf unsere Beispiele anzuwenden, betrachten wir auch die Moduln \(3_\nu\), \(2_\nu\), welche je ein Tripel bilden, und den Modul \(1_\nu=[1, \varrho]\) und setzen
\[\begin{aligned}X&=S[1, 3\varrho]=\sum(x^2+xy+7y^2)^{-s}\\ Y&=S[1, 2\varrho]=\sum(x^2+3y^2)^{-s}\\ Z&=S[1, \varrho]=\sum(x^2+xy+y^2)^{-s}.\end{aligned}\]

\NFolio{C00}{109}Bezeichnen wir ferner, falls \(S(m_\nu)=M\) gesetzt ist, mit \(M^*\) immer die Summe \(S(m_\nu^*)\), so erhalten wir die Relationen
\[\begin{gathered}Z=Z^*,\quad Y=Y^*+2^{-2s}Z^*,\quad X=X^*+3^{-2s}Z^*,\\ \begin{aligned}V_1-V_1^*&=W_1-W_1^*=3^{2s}T,\\ V_2-V_2^*&=W_2-W_2^*=3^{-2s}X,\\ U-U^*&=3^{-2s}V_1^*+2^{-2s}V_2^*+T,\\ U_1-U_1^*&=3^{-2s}V_1^*+2^{-2s}W_2^*+T,\\ U_2-U_2^*&=3^{-2s}W_1^*+2^{-2s}V_2^*+T,\\ U_4-U_4^*&=U_5-U_5^*=3^{-2s}W_1^*+2^{-2s}W_2^*+T,\end{aligned}\end{gathered}\]
wo zur Abkürzung
\[T=6^{-2s}X^*+9^{-2s}Y^*+(18)^{-2s}Z^*\]
gesetzt ist, und hieraus folgt
\[\begin{aligned}2H_1&=V_1-W_1=V_1^*-W_1^*,\\ 2H_2&=V_2-W_2=V_2^*-W_2^*,\\ 2H_4&=(U+2U_4)-(U_1+U_2+U_5)\\ &=(U^*+2U_4^*)-(U_1^*+U_2^*+U_5^*)\\ 2H_5&=(U+2U_5)-(U_1+U_2+U_4),\\ &=(U^*+2U_5^*)-(U_1^*+U_2^*+U_4^*),\end{aligned}\]
wodurch die in \Go{de-C00-s10}{§ 10} bewiesene Umformung bestätigt wird.

Bei der Besprechung des zweiten Satzes von \Name{Gauss} über den kubischen Charakter der Zahl \(3\) haben wir bemerkt, dass derselbe vollständig mit unserer Theorie übereinstimmt, obgleich \Name{Gauss} die Darstellung der Primzahlen \(p\) durch quadratische Formen von der Discriminante \(-3.(18)^2\) benutzt, während schon die Darstellung durch quadratische Formen von der Discriminante \(-3.9^2\) dieselbe Entscheidung liefert; jede der letzteren Formen löst sich gewissermassen in drei Formen der höheren Discriminante auf. Ganz dasselbe gilt von dem ersten Satze über den kubischen Charakter der Zahl \(2\); jede der von \Name{Gauss} (in Uebereinstimmung mit unserer Theorie) betrachteten Formen der Discriminante \(-3.6^2\) könnte durch drei entsprechende Formen der höheren Discriminante \(-3.(18)^2\) ersetzt werden. Aber um so wichtiger ist es hervorzuheben, dass die Wahl der einen oder der anderen Discriminante durchaus \emph{nicht} freisteht, wenn es sich um die Herstellung der Function
\[2H=\sum{}'S(\mathfrak{k}_0)-\sum{}'S(\mathfrak{k}_1)\] \NFolio{C00}{110}handelt. In der That, wollte man (nach \Go{de-C00-s11}{§ 11}) die Formen von den Discriminanten \(-3.6^2\) und \(-3.9^2\) durch je drei entsprechende Formen der Discriminante \(-3.(18)^2\) ersetzen, so würde man für \(2H_1\) und \(2H_2\) die beiden Ausdrücke
\[\begin{aligned}P_1&=(U+2U_1)-(U_2+U_4+U_5),\\ P_2&=(U+2U_2)-(U_1+U_4+U_5)\end{aligned}\]
erhalten, die aber von den oben gefundenen Ausdrücken \((V_1-W_1)\) und \((V_2-W_2)\) wesentlich \emph{verschieden} sind. Behält man von den Gliedern \(N(\lambda)^{-s}\) dieser Summen nur diejenigen bei, in denen \(N(\lambda)\) relative Primzahl zu \(18\) ist, so erhält man die beiden entsprechenden Ausdrücke
\[\begin{aligned}P_1^*&=(U^*+2U_1^*)-(U_2^*+U_4^*+U_5^*),\\ P_2^*&=(U^*+2U_2^*)-(U_1^*+U_4^*+U_5^*),\end{aligned}\]
und aus den obigen Formeln ergiebt sich
\[\begin{aligned}P_1&=P_1^*+3.3^{-2s}(V_1^*-W_1^*),\\ P_2&=P_2^*+3.2^{-2s}(V_2^*-W_2^*).\end{aligned}\]
Hieraus folgt zunächst, dass \(P_1\), \(P_2\) resp. verschieden sind von \(P_1^*\), \(P_2^*\); ferner leuchtet aus der ersten Gleichung ein, dass \(P_1\) auch von \(2H_1\), d. h. von \((V_1^*-W_1^*)\) verschieden ist, weil sonst das Aggregat \(P_1^*\) auch solche Glieder \(N(\lambda)^{-s}\) enthalten müsste, in denen \(N(\lambda)\) durch \(3\) theilbar ist, was nicht der Fall ist; dass aber auch \(P_2\) verschieden von \(2H_2\), d. h. von \((V_2^*-W_2^*)\) ist, folgt aus der zweiten Gleichung erst dann, wenn man aus \Go{de-C00-s6}{§§ 6}, 7 noch die Thatsache hinzuzieht, dass \(H_2\) von der Form \((1-2^{-2s})^{-1}M\) ist, wo \(M\) nur solche Glieder \(N(\lambda)^{-s}\) enthält, in denen \(N(\lambda)\) relative Primzahl zu \(2\) ist.

Um nun den Zusammenhang zwischen den Functionen \(H_1\), \(P_1\), \(P_1^*\) und den zwischen \(H_2\), \(P_2\), \(P_2^*\) vollständig aufzuklären, wollen wir bemerken, dass ausser dem obigen Satze über die Zerlegung der Summe \(k^{2s}S(k_\nu)\) in Summen von der Form \(m^{2s}S(m_\nu^*)\) noch eine Reihe von Relationen zwischen unseren Summen \(S(m_\nu)\) besteht, die mit der Transformation der elliptischen Functionen nahe zusammenhängen, und denen ebensoviele Relationen zwischen den Summen \(S(m_\nu^*)\) entsprechen. Für unseren Zweck genügt es, den einfachsten Fall dieses allgemeinen Satzes zu betrachten, der sich in sehr verschiedenen Einkleidungen darstellen lässt; wir wählen die folgende. Sind \(\alpha\), \(\beta\) zwei Constanten von irrationalem Verhältniss, und \(p\) eine natürliche \NFolio{C00}{111}Primzahl, so bilden wir zwei Systeme von je \((p+1)\) zweigliedrigen Moduln; das erste System \(\mathfrak{M}_1\) soll aus den \((p+1)\) Moduln
\[[\alpha, \beta],\quad [p\alpha, p\beta],\quad [p\alpha, p\beta],\quad \ldots[p\alpha, p\beta]\]
bestehen, welche mit Ausnahme des ersten \([\alpha, \beta]\) sämmtlich mit \([p\alpha, p\beta]\) identisch sind, während das zweite System \(\mathfrak{M}_2\) aus den \((p+1)\) Moduln
\[[\alpha, p\beta],\quad [p\alpha, \beta],\quad [p\alpha, \alpha+\beta],\quad \ldots[p\alpha, (p-1)\alpha+\beta]\]
bestehen soll, welche mit Ausnahme des ersten \([\alpha, p\beta]\) von der Form \([p\alpha, c\alpha+\beta]\) sind, wo \(c\) die \(p\) Zahlen \(0\), \(1\), \(2\ldots(p-1)\) durchläuft. Alle in diesen \((2p+2)\) Moduln enthaltenen Zahlen \(\lambda\) sind von der Form \(\lambda=x\alpha+y\beta\), wo \(x\), \(y\) ganze rationale Zahlen bedeuten, und jede solche Zahl \(\lambda\) tritt, wie der Leser leicht finden wird, ebenso oft in den Moduln des Systems \(\mathfrak{M}_1\) wie in den Moduln des Systems \(\mathfrak{M}_2\) auf; sind nämlich beide Zahlen \(x\), \(y\) durch \(p\) theilbar, so ist \(\lambda\) in allen \((p+1)\) Moduln des Systems \(\mathfrak{M}_1\) und in allen \((p+1)\) Moduln des Systems \(\mathfrak{M}_2\) enthalten; ist aber mindestens eine der beiden Zahlen \(x\), \(y\) untheilbar durch \(p\), so ist \(\lambda\) in einem einzigen Modul des Systems \(\mathfrak{M}_1\) und in einem einzigen Modul des Systems \(\mathfrak{M}_2\) enthalten. Man kann daher sagen, dass \(\mathfrak{M}_1\) und \(\mathfrak{M}_2\) denselben Gehalt von Zahlen \(\lambda\) besitzen, wobei zugleich die Häufigkeit des Auftretens dieser Zahlen berücksichtigt werden soll. Wir nehmen jetzt ferner an, dass das Verhältniss der Constanten \(\alpha\), \(\beta\) \emph{nicht reell} ist, und setzen wie früher \(N(\lambda)=\lambda\lambda'=(x\alpha+y\beta)(x\alpha'+y\beta')\), wo \(\lambda'\) die mit \(\lambda\) conjugirte complexe Zahl bedeutet, und
\[S[\alpha, \beta]=\sum N(\lambda)^{-s},\]
wo \(\lambda\) alle von Null verschiedenen Zahlen des Moduls \([\alpha, \beta]\) einfach durchläuft, während die Constante \(s>1\) ist; dann folgt aus der obigen Uebereinstimmung der Systeme \(\mathfrak{M}_1\), \(\mathfrak{M}_2\) der \emph{Satz}
\[S[\alpha, \beta]+pS[p\alpha, p\beta]=S[\alpha, p\beta]+\sum S[p\alpha, c\alpha+\beta],\]
wo das Summenzeichen \(\sum\) sich auf die \(p\) Zahlen \(c\) bezieht; die linke Seite dieser Gleichung lässt sich offenbar auch in der Form
\[(1+p.p^{-2s})S[\alpha, \beta]\]
darstellen, und die Beispiele \(p=2\), \(p=3\) liefern die beiden folgenden Sätze
\[\begin{gathered}(1+2.2^{-2s}(S[\alpha, \beta]=S[\alpha, 2\beta]+S[2\alpha, \beta]+S[2\alpha, \alpha+\beta],\\ (1+3.3^{-2s}(S[\alpha, \beta]=S[\alpha, 3\beta]+S[3\alpha, \beta]+S[3\alpha, \alpha+\beta]+S[3\alpha, 2\alpha+\beta].\end{gathered}\text{\Sic{d012}\Sic{d013}}\]

\NFolio{C00}{112}Wendet man den ersten Satz auf die vier Moduln
\[[\alpha, \beta]=[1, \varrho],\quad [1, 3\varrho],\quad [1, 9\varrho],\quad [3, 1+3\varrho],\]
den zweiten auf die fünf Moduln
\[[\alpha, \beta]=[1, \varrho],\quad [1, 2\varrho],\quad [1, 3\varrho],\quad [1, 6\varrho],\quad [2, 3\varrho]\]
an, und berücksichtigt die Identitäten
\[\begin{gathered}[2, \varrho]=\varrho[1, 2\varrho],\quad [2, 1+\varrho]=\varrho^2[1, 2\varrho],\\{} [3, \varrho]=\varrho[1, 3\varrho],\quad [3, 1+\varrho]=\varrho^2[1, 3\varrho],\quad [3, 2+\varrho]=(2+\varrho)[1, \varrho],\\{} [3, 2\varrho]=\varrho[2, 1+3\varrho],\quad [3, 2+2\varrho]=\varrho^2[2, 3\varrho],\quad [3, 1+2\varrho]=(1+2\varrho)[1, 2\varrho],\\{} [3, 3\varrho]=3[1, \varrho],\quad [3, 6\varrho]=3[1, 2\varrho],\quad [6, 3\varrho]=3\varrho[1, 2\varrho],\end{gathered}\]
so erhält man die folgenden neun Relationen
\[\begin{aligned}&(1+2.2^{-2s})Z=3Y;\quad (1+3.3^{-2s}-3^{-s})Z=3X,\\ &(1+3.3^{-2s}-3^{-s})Y=(1+2.2^{-2s})X=V_1+2W_1,\\ &(1+3.3^{-2s})X-3^{-2s}Z=V_2+2W_2,\\ &(1+3.3^{-2s})V_1-3^{-2s}Y=U+2U_1,\\ &(1+3.3^{-2s})W_1-3^{-2s}Y=U_2+U_4+U_5,\\ &(1+2.2^{-2s})V_2=U+2U_2,\\ &(1+2.2^{-2s})W_2=U_1+U_4+U_5,\end{aligned}\]
von denen aber nur acht von einander unabhängig sind.

Drückt man nun jede Summe \(M\) nach den obigen Formeln durch Summen von der Form \(M^*\) aus, so ergeben sich für die letzteren die einfacheren Relationen
\[\begin{aligned}&(1-2^{-2s})Z^*=3Y^*;\quad (1-3^{-s})Z^*=3X^*,\\ &(1-3^{-s})Y^*=(1-2^{-2s})X^*=V_1^*+2W_1^*;\quad X^*=V_2^*+2W_2^*,\\ &V_1^*=U^*+2U_1^*;\quad W_1^*=U_2^*+U_4^*+U_5^*,\\ &(1-2^{-2s})V_2^*=U^*+2U_2^*;\quad (1-2^{-2s})W_2^*=U_1^*+U_4^*+U_5^*.\end{aligned}\]

Wir wollen bemerken, dass man diese letzteren Relationen auch auf einem ganz anderen Wege ableiten kann, bei welchem der leicht zu beweisende Hülfssatz zur Anwendung kommt, dass, wenn \(\mu\) (ebenso wie \(\nu\)) relative Primzahl zu \(k\) ist, der Inbegriff der durch \(\mu\) theilbaren Zahlen in \(k_\nu\) identisch mit \(\mu.k_{\nu\mu'}\) ist, wo \(\mu'\) wieder die mit \(\mu\) conjugirte Zahl bedeutet. Ist nun \(p\) eine natürliche Primzahl, und \(\nu\) relative Primzahl zu \(pk\), so kann man jede der \(\varphi(k)\) Zahlklassen \(\Mod{k}\), aus welchen das System \(k_\nu^*\) besteht, in \(p^2\) Zahlklassen \(\Mod{pk}\) zerlegen, welche sich, wenn \NFolio{C00}{113}\(p\) in \(k\) aufgeht, in Systeme von der Form \((pk)_\mu^*\) zusammenfassen lassen, während im entgegengesetzten Falle auch noch die Zahlen in \(k_\nu^*\) zu gruppiren sind, welche nicht relative Primzahlen zu \(p\) sind. Für unseren Zweck genügt es, die Resultate für die beiden Primzahlen \(p=2\), \(p=3\) anzugeben. Ist \(k\) gerade, so \emph{besteht} das System \(k_\nu^*\) aus den beiden Systemen
\[(2k)_\nu^*,\quad (2k)_{\nu(1+k\varrho)}^*,\]
d. h. jede in \(k_\nu^*\) enthaltene Zahl findet sich in einem und nur einem dieser beiden Systeme, und umgekehrt sind alle Zahlen dieser beiden Systeme auch in \(k_\nu^*\) enthalten. Ist aber \(k\) ungerade, so besteht \(k_\nu^*\) aus den vier Systemen
\[2.k_\nu^*,\quad (2k)_\nu^*,\quad (2k)_{\nu(1+k\varrho)}^*,\quad (2k)_{\nu(1+k\varrho^2)}^*,\]
deren erstes der Inbegriff aller mit \(2\) multiplicirten Zahlen des Systems \(k_\nu^*\) ist. Wenn ferner \(k\) durch \(3\) theilbar ist, so besteht \(k_\nu^*\) aus den drei Systemen
\[(3k)_\nu^*,\quad (3k)_{\nu(1+k\varrho)}^*,\quad (3k)_{\nu(1+k\varrho^2)}^*,\]
und wenn \(k\) nicht durch \(3\) theilbar ist, so besteht \(k_\nu^*\) aus den vier Systemen
\[(1-\varrho).k_{\nu(2+\varrho)}^*,\quad (3k)_\nu^*,\quad (3k)_{\nu(3+k\varrho)}^*,\quad (3k)_{\nu(3+k\varrho^2)}^*.\]
Der erste dieser vier Sätze kann hier nicht zur Anwendung kommen, weil \(18\) nicht durch \(4\) theilbar ist; wendet man aber den zweiten, dritten, vierten Satz resp. auf die Beispiele
\[\begin{aligned}k_\nu&=[1, \varrho],\quad [1, 3\varrho],\quad [1, 9\varrho],\quad [3, 1+3\varrho],\\ k_\nu&=[1, 3\varrho],\quad [1, 6\varrho],\quad [2, 3\varrho],\\ k_\nu&=[1, \varrho],\quad [1, 2\varrho]\end{aligned}\]
an und bildet die entsprechenden Summen \(S(k_\nu^*)\), so erhält man die obigen neun Relationen zwischen den Functionen \(M^*\), von denen die eine aus den übrigen folgt.

Aus den letzten vier dieser Relationen ergeben sich nun für die oben mit \(P_1^*\), \(P_2^*\) bezeichneten Aggregate die Ausdrücke
\[P_1^*=V_1^*-W_1^*,\quad P_2^*=(1-2^{-2s})(V_2^*-W_2^*),\]
deren Form sich dadurch erklärt, dass jede relative Primzahl zu \(6\) auch relative Primzahl zu \(18\) ist, während die relativen Primzahlen zu \(9\) nicht alle auch relative Primzahlen zu \(18\) sind. Berücksichtigt man noch die oben gefundenen Beziehungen zwischen \(P_1^*\), \(P_2^*\) und \(P_1\), \(P_2\), so vervollständigen \NFolio{C00}{114}sich unsere früheren Ausdrücke für die beiden Functionen \(2H_1\), \(2H_2\) in folgender Weise
\[\begin{gathered}2H_1=V_1-W_1=V_1^*-W_1^*=P_1^*=\frac{P_1}{1+3.3^{-2s}},\\ 2H_2=V_2-W_2=V_2^*-W_2^*=\frac{P_2^*}{1-2^{-2s}}=\frac{P_2}{1+2.2^{-2s}},\end{gathered}\]
und hiermit ist unsere Absicht, diese Functionen durch die Formen der Discriminante \(-3(18)^2\) darzustellen, wirklich erreicht.

\Head{\SecMark{C00-s13}{§ 13. Der Grenzsatz von Kronecker}§ 13.}
\Head{Der Grenzsatz von \Name{Kronecker}.}
Nachdem wir durch die vorhergehenden Beispiele die Bildung des Charakters \(\psi\), der Moduln \(k_\nu\), und hiermit auch der Function
\[2H=\sum{}'S(\mathfrak{k}_0)-\sum{}'S(\mathfrak{k}_1)\]
hinreichend erläutert haben, wenden wir uns zur Lösung der Aufgabe, welche wir uns in \Go{de-C00-s6}{§ 6} gestellt haben. Es handelt sich darum, die Anzahl \(h\) der Idealklassen des reinen kubischen Körpers \(K\) durch die wirkliche Ausführung des in der Gleichung
\[h\frac{2\pi\log\varepsilon}{k\sqrt{3}}=\lim(s-1)J\]
angedeuteten Grenzprocesses zu bestimmen, welcher darin besteht, dass die positive Variabele \((s-1)\) unendlich klein wird. In \Go{de-C00-s7}{§ 7} ist die \Name{Dirichlet}sche Idealfunction \(J\) in die beiden Factoren \(G\), \(H\) zerlegt, von denen der erste die über alle natürlichen Zahlen \(n\) ausgedehnte Summe
\[G=\sum\frac{1}{n^s}\]
ist, während der zweite Factor \(H\) nach manchen Umformungen in \Go{de-C00-s11}{§ 11} die obige Gestalt angenommen hat. Da nun bekanntlich
\[\lim(s-1)G=1\]
ist, so wird
\[h\frac{2\pi\log\varepsilon}{k\sqrt{3}}=\lim H,\]
und dieser Grenzwerth lässt sich mit Hülfe eines berühmten Satzes von \Name{Kronecker} leicht bestimmen. Da die Anzahl \(k''\) der nicht äquivalenten Moduln \(\mathfrak{k}_0\) mit der der Moduln \(\mathfrak{k}_1\) übereinstimmt, so genügt hierzu schon der Ausdruck für den Grenzwerth der Differenz
\[\sum(Ax^2+Bxy+Cy^2)^{-s}-\sum(A_1x^2+B_1xy+C_1y^2)^{-s},\] \NFolio{C00}{115}wo \((A, \frac{1}{2}B, C)\), \((A_1, \frac{1}{2}B_1, C_1)\) irgend zwei positive Formen von derselben negativen Discriminante \(D=B^2-4AC\) bedeuten. Die Darstellung dieses Grenzwerthes durch Thetafunctionen hat \Name{Kronecker} zuerst im Monatsbericht der Berliner Akademie vom 22. Januar 1863 ohne Beweis mitgetheilt. Es lag nun nahe, diesen ersten Satz als Ausfluss eines zweiten aufzufassen, durch welchen das Verhalten der von einer einzelnen Form \((A, \frac{1}{2}B, C)\) erzeugten Summe
\[\sum(Ax^2+Bxy+Cy^2)^{-s}\]
für unendlich kleine positive Werthe von \((s-1)\) genauer ermittelt wird. Bekanntlich hat \Name{Dirichlet} zuerst bewiesen, dass diese Function unendlich gross wird wie
\[\frac{2\pi}{(s-1)\sqrt{-D}},\]
und hierin besteht eine wesentliche Grundlage seiner Methode, die Klassenanzahl der Formen von der negativen Discriminante \(D\) zu bestimmen. Jetzt kam es darauf an, einen Schritt weiter zu gehen, nämlich den endlichen Grenzwerth der Differenz
\[\sum(Ax^2+Bxy+Cy^2)^{-s}-\frac{2\pi}{(s-1)\sqrt{-D}}\]
zu ermitteln. Diese Aufgabe ist zuerst für beliebige reelle Coefficienten \(A\), \(B\), \(C\) von \Name{H. Weber} in einem an mich gerichteten Briefe vom 12. October 1881 vollständig gelöst, dessen Inhalt er später veröffentlicht hat im Bd. 33 der Mathematischen Annalen (1889) und in § 113 seines Werkes „Elliptische Functionen und Algebraische Zahlen“ (1891). Inzwischen ist aber auch \Name{Kronecker} in zahlreichen Aufsätzen über die elliptischen Functionen auf diesen Gegenstand zurückgekommen; schon im Sitzungsberichte der Berliner Akademie vom 30. Juli 1885 findet sich seine, von der \Name{Weber}schen wesentlich verschiedene Ableitung des fraglichen Grenzwerthes, zunächst für rationale Coefficienten, und endlich hat er im Sitzungsberichte vom 21. Februar 1889 den Satz auch auf Formen mit complexen Coefficienten ausgedehnt. Wir beschränken uns hier auf Formen mit reellen Coefficienten und stellen den Satz in der für unseren Zweck geeigneten Form folgendermassen dar.

Es seien \(\alpha\) und \(\beta=\alpha\omega\) irgend zwei complexe Constanten von imaginärem Verhältniss \(\omega\), und zwar setzen wir fest, dass der reelle Theil von \(i\omega\) \emph{negativ} sei; bezeichnen wir immer mit \(\alpha'\) die mit \(\alpha\) conjugirte \NFolio{C00}{116}complexe Zahl und mit \(N(\alpha)\) das stets positive Product \(\alpha\alpha'\), so können wir dies auch durch die Bedingung
\[\Delta=i(\alpha\beta'-\beta\alpha')=i(\omega'-\omega)N(\alpha)>0\]
ausdrücken, und wir nennen zugleich \(\alpha\) die erste, \(\beta\) die zweite Basiszahl des binären Moduls \(\mathfrak{k}=[\alpha, \beta]=\alpha[1, \omega]\), dessen Zahlen von der Form \(\lambda=\alpha x+\beta y\) sind, wo \(x\), \(y\) alle ganzen rationalen Zahlen durchlaufen. Sind \(\alpha_1\) und \(\beta_1=\alpha_1\omega_1\) ebenfalls eine erste und zweite Basiszahl desselben Moduls \(\mathfrak{k}=[\alpha, \beta]=[\alpha_1, \beta_1]\), so bestehen zwischen diesen beiden Basen Relationen von der Form
\[\alpha_1=a\alpha+c\beta,\quad \beta_1=b\alpha+d\beta\]
wo \(a\), \(b\), \(c\), \(d\) vier ganze rationale Zahlen bedeuten, die der Bedingung
\[ad-bc=+1\]
genügen (vergl. \Go{de-C00-s11}{§ 11}). Hieraus geht hervor, dass die oben mit \(\Delta\) bezeichnete positive Grösse eine Invariante des Moduls \(\mathfrak{k}\), d. h. unabhängig von der Wahl seiner Basis ist. Bedient man sich ferner einer in der Theorie der elliptischen Modulfunctionen üblichen Ausdrucksweise\Fn{Vergl. meinen Aufsatz in diesem Journal, Bd. 83, und meine Erläuterungen zum Fragment XXVIII in der zweiten Auflage von \Name{Riemann}s Werken (1892). Eine ausführliche Darstellung der ganzen Theorie findet man in dem oben citirten Werke von \Name{H. Weber} und in den Vorlesungen über die Theorie der elliptischen Modulfunctionen von \Name{F. Klein} und \Name{R. Fricke} (1890--1892).}, so gehören die durch die Gleichung.\Sic{d014}
\[\omega_1=\frac{b+d\omega}{a+c\omega}\]
verbundenen Zahlen \(\omega\), \(\omega_1\) derselben \emph{Klasse äquivalenter Zahlen} an, und diese Klasse ist also ebenfalls eine Invariante des Moduls \(\mathfrak{k}\), oder vielmehr eine Invariante der \emph{Modul-Klasse}, welche aus allen mit \(\mathfrak{k}\) äquivalenten Moduln besteht. Von hervorragender Wichtigkeit für die eben genannte Theorie ist die Function
\[\eta(\omega)=e^{\frac{\pi i\omega}{12}}\prod(1-e^{2\pi i\omega n}),\]
wo \(n\) in dem Producte \(\prod\) alle natürlichen Zahlen durchläuft; das Gesetz ihrer linearen Transformation wird durch die Gleichung
\[\eta(\omega_1)=r(a+c\omega)^{\frac{1}{2}}\eta(\omega)\] \NFolio{C00}{117}ausgedrückt, wo \(r^{24}=1\), und \(\omega_1\) die obige Bedeutung hat; berücksichtigt man noch, dass \(\eta(-\omega')\) die mit \(\eta(\omega)\) conjugirte Grösse, und dass
\[\omega_1'-\omega_1=\frac{\omega'-\omega}{(a+c\omega)(a+c\omega')}\]
ist, so ergiebt sich hieraus leicht, dass die Grösse
\[H(\omega)=H(-\omega')=\eta(\omega)\eta(-\omega')\sqrt{i(\omega'-\omega)},\]
wo die Quadratwurzel immer positiv genommen werden soll, für alle mit \(\omega\) äquivalenten Zahlen einen und denselben positiven Werth besitzt, welcher mithin eine Invariante der aus allen diesen Zahlen bestehenden Klasse ist. Durchläuft nun \(\lambda\) alle von Null verschiedenen Zahlen des Moduls \(\mathfrak{k}\), und bezeichnen wir (wie in \Go{de-C00-s10}{§§ 10}, 11, 12) mit \(S(\mathfrak{k})\) die Summe aller entsprechenden Potenzen \(N(\lambda)^{-s}\), so besteht der Satz von \Name{Kronecker} darin, dass
\[S(\mathfrak{k})=\frac{2\pi}{\Delta}\left\{\frac{1}{s-1}-2\Gamma'(1)-\log\Delta-2\log H(\omega)\right\}+(0)\]
ist, wo die Function \((0)\) gleichzeitig mit \((s-1)\) \emph{unendlich klein} wird, während \(-\Gamma'(1)=0{,}5772\ldots\) die bekannte \Name{Euler}sche Constante ist.

Um nun diesen Satz auf unsere Moduln \(\mathfrak{k}=k_\nu\) anzuwenden, bemerken wir zunächst, dass die obige Unterscheidung zwischen der ersten und zweiten Basiszahl mit der in \Go{de-C00-s11}{§ 11} festgesetzten übereinstimmt, wenn wir jetzt noch annehmen, dass dort unter \(\varrho\) immer diejenige Kubikwurzel der Einheit verstanden wird, für welche
\[1+2\varrho=\sqrt{-3}=i\sqrt{3}\]
wird, wo \(\sqrt{3}\) \emph{positiv} zu nehmen ist; behält man die dortigen Bezeichnungen bei, so wird zugleich
\[\Delta=i(\alpha\beta'-\beta\alpha')=k\sqrt{3}\]
und
\[\omega=\frac{\beta}{\alpha}=\frac{b_1+b_2\varrho}{a_1+a_2\varrho}=\frac{B+ik\sqrt{3}}{2A},\]
wo \((A, \frac{1}{2}B, C)\) wieder die der Basis \(\alpha\), \(\beta\) entsprechende binäre quadratische Form bedeutet. Hat man nun für jeden der \(k''\) Moduln \(\mathfrak{k}_0\) und für jeden der \(k''\) Moduln \(\mathfrak{k}_1\) nach Belieben eine Basis \(\alpha\), \(\beta\) gewählt, und bezeichnet man mit \(\omega_0\), \(\omega_1\) die entsprechenden Werthe von \(\omega\), so liefert der Satz von \Name{Kronecker} das Resultat
\[\lim H=\frac{2\pi}{k\sqrt{3}}\left\{\sum{}'\log H(\omega_1)-\sum{}'\log H(\omega_0)\right\},\] \NFolio{C00}{118}und hieraus ergiebt sich die Bestimmung der Anzahl \(h\) der Idealklassen im Körper \(K\) durch die Gleichung
\[\varepsilon^h=\frac{\prod H(\omega_1)}{\prod H(\omega_0)},\]
wo \(\varepsilon\) die Fundamentaleinheit des Körpers \(K\) bedeutet, und wo die Productzeichen \(\prod\) im Nenner und Zähler sich auf alle nicht äquivalenten Zahlen \(\omega_0\), \(\omega_1\) beziehen.

Mit diesem Resultate, in welchem der Zusammenhang zwischen den reinen kubischen Körpern und den aus der complexen Multiplication der elliptischen Functionen entspringenden algebraischen Zahlkörpern enthalten ist, brechen wir die gegenwärtige Abhandlung ab; doch fügen wir noch die folgenden Bemerkungen hinzu, die sich auf die wirkliche Berechnung der Klassenanzahl \(h\) beziehen. Für diesen Zweck ist, wie wir gestehen müssen, die Brauchbarkeit des gewonnenen Resultates noch an gewisse Bedingungen gebunden, die zur Zeit keineswegs als allgemein erfüllt anzusehen sind. Vor Allem ist zu bemerken, dass hierzu die Kenntniss der \emph{Fundamentaleinheit} \(\varepsilon\) des Körpers \(K\) erforderlich ist; nun haben sich zwar verschiedene ausgezeichnete Mathematiker damit beschäftigt, die zuerst von \Name{Jacobi}\Fn{Allgemeine Theorie der kettenbruchähnlichen Algorithmen, in welchen jede Zahl aus drei vorhergehenden gebildet wird (dieses Journal, Bd. 69).} angegebene und an einigen Beispielen durchgeführte Methode zu vervollkommnen, aber ein einfacher und zugleich nachweislich unfehlbarer Weg zur Gewinnung von \(\varepsilon\), der sich mit der Lösung der \Name{Pell}schen Gleichung in der Theorie der quadratischen Körper vergleichen liesse, ist meines Wissens bisher noch immer nicht gefunden. Für die Beispiele der in \Go{de-C00-s2}{§ 2} aufgestellten Tabelle ist es freilich ohne grosse Mühe möglich, die Aufgabe zu lösen, und zwar gelingt dies meistens durch die Zerlegung einiger wenigen Zahlen des Körpers in ihre idealen Primfactoren; für Diejenigen, welche solche Berechnungen anstellen mögen, bemerke ich Folgendes. Giebt man den Buchstaben \(a\), \(b\), \(\alpha\), \(\beta\) wieder dieselbe Bedeutung wie in \Go{de-C00-s2}{§ 2}, so findet man leicht, dass jede im Körper \(K\) enthaltene Zahl
\[\varkappa=z+x\alpha+y\beta,\]
von deren rationalen Coordinaten \(z\), \(x\), \(y\) höchstens eine verschwindet, auch als Quotient in den Formen
\[\varkappa=\frac{y_1\alpha-bx_1}{bx-y\alpha}=\frac{x_1\beta-ay_1}{ay-x\beta}=\frac{z_1-y_1\beta}{z-x\alpha}=\frac{z_1-x_1\alpha}{z-y\beta}\] \NFolio{C00}{119}darstellbar ist, wo
\[z_1=z^2-abxy,\quad x_1=ay^2-zx,\quad y_1=bx^2-zy\]
die Coordinaten ihres Supplementes
\[\varkappa'\varkappa''=z_1+x_1\alpha+y_1\beta\]
bedeuten. Hierdurch wird man veranlasst, nur solche Zahlen \(\varkappa\) zu betrachten, in welchen eine der Coordinaten \(x\), \(y\) verschwindet, während die beiden anderen ganze Zahlen ohne gemeinsamen Theiler sind; eine solche Zahl \(\varkappa\) ist nur durch Primideale \emph{ersten} Grades theilbar, und \(\varkappa\) kann auch nicht durch zwei verschiedene, in derselben natürlichen Primzahl \(p\) aufgehende Primideale theilbar sein, ausgenommen den Fall \(p=3\) bei den Körpern zweiter Art, wo \(\mathfrak{o}3=\mathfrak{p}^2\mathfrak{p}_1\), und wo jede Zahl \(\varkappa\) entweder relative Primzahl zu \(3\) oder theilbar durch \(\mathfrak{p}\mathfrak{p}_1\), aber niemals theilbar durch \(\mathfrak{p}^2\) ist. Auf Grund dieser Eigenschaften schliesst man aus der Norm von \(\varkappa\), welche die leicht zu berechnende Form \(z^3+ab^2x^3\) oder \(z^3+a^2by^3\) hat, sofort auf die Zerlegung des Ideals \(\mathfrak{o}\varkappa\) in seine Primfactoren. Um zu bewirken, dass eine solche Zahl \(\varkappa\) durch ein in der natürlichen Primzahl \(p\) aufgehendes Primideal ersten Grades \(\mathfrak{p}\) theilbar wird, braucht man nur mit Hülfe des Canon Arithmeticus die beiden rationalen Zahlen \(u\), \(v\) zu bestimmen, für welche \(\alpha\equiv u\), \(\beta\equiv v\Mod{\mathfrak{p}}\), also \(u^3\equiv ab^2\), \(v^3\equiv a^2b\), \(uv\equiv ab\Mod{p}\) wird; dann ist der Modul \([p, \alpha-u, \beta-v]\) das kleinste gemeinsame Vielfache \(\mathfrak{p}-\mathfrak{n}\) von \(\mathfrak{p}\) und der Ordnung \(\mathfrak{n}=[1, \alpha, \beta]\), und unter den in ihm enthaltenen Zahlen \(\varkappa\) wird man vorzugsweise diejenigen wählen, deren Coordinaten so klein wie möglich sind. In allen Beispielen der Tabelle in \Go{de-C00-s2}{§ 2} und einigen anderen, die ich untersucht habe, findet man bald, dass aus wenigen so zerlegten Zahlen \(\varkappa\) sich zwei Producte von verschiedenem Absolutwerth bilden lassen, welche aus denselben Primidealen zusammengesetzt sind, deren Quotient folglich eine irrationale Einheit ist. Die Aufsuchung der Fundamentaleinheit \(\varepsilon\), welche hierdurch bekanntlich in endliche Grenzen eingeschlossen ist, kann freilich noch ziemlich mühselig sein, obgleich die Anzahl der anzustellenden Versuche durch Zuziehung gewisser Congruenzen sich noch beschränken lässt.

Am Schlusse der in der Einleitung erwähnten Abhandlung giebt Herr \Name{Markoff} eine werthvolle Tabelle von Einheiten für diejenigen \(52\) aus \(\alpha=\sqrt[3]{ab^2}\) gebildeten Körper, in welchen \(ab^2\leqq 70\) ist (von den \(54\) in der Tabelle angegebenen Einheiten treten zwei je zweimal auf, die eine bei \NFolio{C00}{120}\(ab^2=12\) und \(ab^2=18\), die andere bei \(ab^2=20\) und \(ab^2=50\)); dass der von ihm eingeschlagene Weg der Berechnung mit dem eben beschriebenen wesentlich übereinstimmt, geht theils aus der Darstellungsform dieser Einheiten hervor, theils aus der in \Go{de-C00-s5}{§ 5} (S. 20) enthaltenen Bemerkung: „Ne nous arrêtant pas aux méthodes sûres mais fatigantes pour déterminer l'unité complexe fondamentale nous remarquons, que pour les valeurs petites de \(a\) et \(b\) il est facile de trouver les unités complexes par le tâtonnement en considérant plusieurs nombres \(\xi\) composés des mêmes facteurs premiers“. Unter diesen \(52\) Körpern befinden sich auch alle in meiner Tabelle (\Go{de-C00-s2}{§ 2}) angegebenen \(21\) Körper (\(ab\leqq 23\)), und die in diesem Umfange angestellte Vergleichung mit meinen Rechnungen hat ergeben, dass die von Herrn \Name{Markoff} gefundenen Einheiten sämmtlich fundamental sind mit einziger Ausnahme des Beispiels \(ab^2=28\), in welchem die von ihm angegebene Einheit das Quadrat der Fundamentaleinheit ist.

Während die von Herrn \Name{Markoff} und mir angewandte Methode auf der Zerlegung der Zahlen in ihre idealen Primfactoren beruht, hat Herr \Name{Mehmke} schon seit dem Jahre 1885 den zuerst von \Name{Jacobi} angegebenen, später von Herrn \Name{Bachmann}\Fn{Zur Theorie von \Name{Jacobi}s Kettenbruch-Algorithmen (dieses Journal Bd. 75. 1873). Vergl. \Name{Fr. Meyer}: Ueber kettenbruchähnliche Algorithmen (Verhandlungen des Mathematiker-Congresses in Zürich 1897).} behandelten Algorithmus der Annäherung wieder aufgenommen und durch gewisse Modificationen zu vervollkommnen gesucht, worüber er mir brieflich in den Jahren 1889--1893 interessante Mittheilungen gemacht hat, die mir die Veröffentlichung seiner Methoden sehr wünschenswerth erscheinen lassen; mit bestem Danke erwähne ich einer von ihm berechneten Tabelle von \(39\) Einheiten, unter denen sich acht auf die Beispiele \(ab^2=76\), \(124\), \(126\), \(140\), \(198\), \(207\), \(234\), \(350\) beziehen, also nicht in der \Name{Markoff}schen Tabelle enthalten sind.

Die weiter unten zu benutzenden Fundamentaleinheiten \(\varepsilon\) der in \Go{de-C00-s12}{§ 12} mit \(K_1\), \(K_2\), \(K_4\), \(K_5\) bezeichneten Körper und ihre reciproken Werthe \(\varepsilon^{-1}\) sind die folgenden:
\[\begin{aligned}\varepsilon_1&=1+\alpha+\beta, & \varepsilon_1^{-1}&=-1+\alpha\\ \varepsilon_2&=4+3\alpha+2\beta, & \varepsilon_2^{-1}&=-2+\beta\\ \varepsilon_4&=109+60\alpha+33\beta, & \varepsilon_4^{-1}&=1-6\alpha+3\beta\\ \varepsilon_5&=55+24\alpha+21\beta, & \varepsilon_5^{-1}&=1+3\alpha-3\beta.\end{aligned}\]

Wenden wir uns jetzt zu der Berechnung der Function \(H(\omega)\), welche \NFolio{C00}{121}für alle einander äquivalenten Zahlen \(\omega\) denselben Werth besitzt, so ist es vortheilhaft, für den Repräsentanten einer solchen Klasse immer die in derselben enthaltene \emph{reducirte} Zahl \(\omega\) zu wählen, welche den Bedingungen
\[-1\leqq\omega+\omega'\leqq+1,\quad \omega\omega'\geqq 1\]
genügt, weil dann der analytische Modul (oder absolute Betrag) von \(e^{2\pi i\omega}\) bekanntlich so klein wie möglich wird; da es ohnehin feststeht, dass \(h\) eine \emph{ganze} Zahl ist, so genügt in der Regel die \emph{Annäherung}
\[\begin{gathered}\eta(\omega)=e^{\frac{\pi i\omega}{12}},\quad \eta(-\omega')=e^{-\frac{\pi i\omega'}{12}},\\ H(\omega)=e^{-\frac{\pi i(\omega'-\omega)}{12}}\sqrt{i(\omega'-\omega)}.\end{gathered}\]
Setzt man wie oben
\[\omega=\frac{B+ik\sqrt{3}}{2A},\quad -\omega'=\frac{-B+ik\sqrt{3}}{2A},\quad i(\omega'-\omega)=\frac{k\sqrt{3}}{A},\]
wo \((A, \frac{1}{2}B, C)\) die der reducirten Zahl \(\omega\) entsprechende reducirte Form von der Discriminante \(B^2-4AC=D=-3k^2\) bedeutet, so wird
\[\log H(\omega)=-\frac{\pi k\sqrt{3}}{12A}-\frac{1}{2}\log A+\frac{1}{2}\log(k\sqrt{3});\]
setzt man hierin für \(\omega\) die \(k''\) Werthe \(\omega_0\) und die \(k''\) Werthe \(\omega_1\) ein und bezeichnet die entsprechenden Werthe von \(A\) mit \(A_0\) und \(A_1\), so ergiebt sich
\[h\log\varepsilon=\frac{\pi k\sqrt{3}}{12}\left\{\sum\frac{1}{A_0}-\sum\frac{1}{A_1}\right\}+\frac{1}{2}\left\{\sum\log A_0-\sum\log A_1\right\};\]
führt man endlich statt der natürlichen Logarithmen log die gemeinen Logarithmen Log ein, und setzt zur Abkürzung
\[M=\frac{\pi\sqrt{3}}{12}\text{Log }e=0{,}1969308\ldots,\quad \text{Log }M=0{,}2943137\ldots-1,\]
so erhält man die Annäherung
\[h\text{ Log }\varepsilon=Mk\left\{\sum\frac{1}{A_0}-\sum\frac{1}{A_1}\right\}+\frac{1}{2}\left\{\sum\text{Log }A_0-\sum\text{Log }A_1\right\},\]
welche, wie gesagt, zur Berechnung der ganzen Zahl \(h\) in der Regel vollständig ausreicht\Fn{Nach einer oberflächlichen Schätzung ist für jede reducirte Zahl \(\omega\) der absolute Betrag der Differenz \(\text{Log }\eta(\omega)-\frac{\pi i\omega}{12}\text{Log }e\) immer \(<0{,}0018943\).}. Um eine Probe für die Genauigkeit dieser Formel zu machen, deren rechte Seite mit \(\mathfrak{M}\) bezeichnet werden möge, wollen wir sie \NFolio{C00}{122}auf die vier Körper \(K_1\), \(K_2\), \(K_4\), \(K_5\) anwenden, für welche die Werthe der Zahlen \(A_0\), \(A_1\) in \Go{de-C00-s12}{§ 12} angegeben sind; die hiernach zu berechnenden Werthe von \(\mathfrak{M}\) sind dann mit den obigen Werthen der Fundamentaleinheiten \(\varepsilon\) zu vergleichen.
\[\begin{gathered}\text{Körper }K_1.\\ k=6,\quad k''=1;\quad A_0=1;\quad A_1=4;\quad \mathfrak{M}=0{,}5851586;\\ \varepsilon=3{,}8473221,\quad \text{Log }\varepsilon=0{,}5851585.\end{gathered}\]
\[\begin{gathered}\text{Körper }K_2.\\ k=9,\quad k''=1;\quad A_0=1;\quad A_1=7;\quad \mathfrak{M}=1{,}0966315;\\ \varepsilon=12{,}4869164,\quad \text{Log }\varepsilon=1{,}0964550.\end{gathered}\]
\[\begin{gathered}\text{Körper }K_4.\\ k=18,\quad k''=3;\quad A_0=1, 7, 7;\quad A_1=4, 9, 13;\quad \mathfrak{M}=2{,}5147929;\\ \varepsilon=326{,}9908336,\quad \text{Log }\varepsilon=2{,}5145356.\end{gathered}\]
\[\begin{gathered}\text{Körper }K_5.\\ k=18,\quad k''=3;\quad A_0=1, 13, 13;\quad A_1=4, 7, 9;\quad \mathfrak{M}=2{,}2169007;\\ \varepsilon=164{,}9818558,\quad \text{Log }\varepsilon=2{,}2174362.\end{gathered}\]

In allen diesen Beispielen schliesst man aus der obigen Näherungsformel \(h\text{ Log }\varepsilon=\mathfrak{M}\) mit Sicherheit, dass die Klassenanzahl \(h=1\) ist, weil \(\mathfrak{M}\) nahezu mit \(\text{Log }\varepsilon\) übereinstimmt.

Auf dieselbe Weise habe ich die Klassenanzahl \(h\) für alle Körper der Tabelle in \Go{de-C00-s2}{§ 2} und ausserdem für die drei Beispiele \(ab^2=35\), \(53\), \(91\) berechnet, denen die Werthe \(h=3\), \(1\), \(9\) entsprechen.

Bedenkt man, dass für diese Bestimmungsart der Klassenanzahl \(h\) ausser der Kenntniss der Fundamentaleinheit \(\varepsilon\) auch die Aufstellung der Moduln \(\mathfrak{k}\) und ihrer Charaktere \(\psi\) erforderlich ist, welche für grössere Werthe von \(ab\) immer zeitraubender wird, so kann man dem oben gewonnenen Resultate nur einen sehr geringen oder gar keinen \emph{praktischen} Werth beilegen. Auf Grund des schönen Satzes von Herrn \Name{Minkowski}\Fn{Théorèmes arithmétiques (Compte rendu der Pariser Akademie vom 26. Januar 1891).}, dass es in jeder Idealklasse mindestens ein Ideal giebt, dessen Norm absolut kleiner ist als die Quadratwurzel aus der Grundzahl des Körpers, gestaltet sich die Berechnung von \(h\) viel kürzer; die oben beschriebene Zerlegung der \NFolio{C00}{123}Zahlen \(\varkappa\) von der Form \(z+x\alpha\) oder \(z+y\beta\) in ihre idealen Primfactoren liefert (in allen \(24\) von mir behandelten Beispielen) so viele Aequivalenzen zwischen den fraglichen Idealen, dass sie sich wirklich in \(h\) Klassen einordnen, und es kommt nur noch darauf an zu zeigen, dass diese Klassen auch von einander verschieden sind, was meistens keine Schwierigkeit macht; in den Fällen, wo \(ab\) durch Primzahlen \(p\) von der Form \(3m+1\) theilbar ist, dient hierzu namentlich die Bemerkung, dass \(N(z+x\alpha+y\beta)\equiv z^3\Mod{ab}\), also die Norm jedes Hauptideals kubischer Rest von jeder solchen Primzahl \(p\) ist, worauf zugleich die Eintheilung der Idealklassen in \emph{Geschlechter} beruht. Ich bemerke schliesslich, dass auch Herr \Name{Markoff} in § 6 seiner Abhandlung für einige Beispiele die Klassenanzahl \(h\) auf ganz ähnliche Weise bestimmt hat.

\ShortRule
Ich habe im Vorworte leider versäumt, die kürzlich in der Vierteljahrsschrift der Naturforschenden Gesellchaft\Sic{d015} in Zürich (1897, Jahrgang 42) veröffentlichte nachgelassene Abhandlung: „Zur Theorie der zerlegbaren Formen, insbesondere der kubischen“ von \Name{Arnold Meyer} zu erwähnen; sie ist schon im Jahre 1870 verfasst und bietet, abgesehen von der Ermittelung der Idealzahlen, nur wenige Berührungspunkte mit meiner Arbeit dar.

\ShortRule
\Head{\SecMark{C00-h2800}{Inhalt}Inhalt.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlcr} & & & \text{Seite}\\ \text{Vorwort} & & \text{---} & 40\\ \text{§ 1.} & \text{Reine kubische Zahlkörper} & \text{---} & 42\\ \text{§ 2.} & \text{Invarianten des Körpers \(K\)} & \text{---} & 43\\ \text{§ 3.} & \text{Die in \(3ab\) aufgehenden Primideale} & \text{---} & 46\\ \text{§ 4.} & \text{Die Grundzahl \(D\)} & \text{---} & 51\\ \text{§ 5.} & \text{Die in der Grundzahl nicht aufgehenden Primideale} & \text{---} & 55\\ \text{§ 6.} & \text{Die \Name{Dirichlet}sche Idealfunction} & \text{---} & 58\\ \text{§ 7.} & \text{Der quadratische Körper von der Grundzahl \(-3\)} & \text{---} & 60\\ \text{§ 8.} & \text{Der kubische Reciprocitätssatz} & \text{---} & 68\\ \text{§ 9.} & \text{Die Function \(\psi\) als Gruppencharakter} & \text{---} & 77\\ \text{§ 10.} & \text{Die Wurzeln der Ordnung \([1, k\varrho]\)} & \text{---} & 81\\ \text{§ 11.} & \text{Binäre quadratische Formen} & \text{---} & 86\\ \text{§ 12.} & \text{Beispiele} & \text{---} & 102\\ \text{§ 13.} & \text{Der Grenzsatz von \Name{Kronecker}} & \text{---} & 114\end{array}\]\par\endgroup

\selectlanguage{german}\frenchspacing
\UnitStart{P01}{1}{1901a. Permutationen der algebraischen Zahlen}{1}
\Source{\emph{Festschrift zur Feier des hundertfünfzigjährigen Bestehens der Königlichen Gesellschaft der Wissenschaften zu Göttingen}, Abhandlungen der mathematisch-physikalischen Klasse (Berlin: Weidmann, 1901), pp.~1–17}
\NFolio{P01}{1}\ChapTitle{Ueber die Permutationen des Körpers aller algebraischen Zahlen.}
\Center{Von \Name{R. Dedekind.}}
\NFolio{P01}{3}Die vorliegende, rein algebraische Untersuchung verfolgt das Ziel, gewisse Sätze, die sich auf endliche Körper beziehen, auf unendliche Körper auszudehnen; um aber ihren Gegenstand genauer zu bezeichnen, ist es nöthig, an die Bedeutung der in der Ueberschrift gewählten Ausdrücke und an einige Sätze zu erinnern, welche sich auf dieselben beziehen. Eine ausführliche Entwickelung dieser Begriffe und der Beweise findet man in der vierten Auflage (1894) von \Name{Dirichlet}'s Vorlesungen über Zahlentheorie (Supplement XI), die ich im Folgenden mit D. citiren werde; hier beschränke ich mich in den beiden ersten Paragraphen darauf, aus dieser Darstellung mit Uebergehung der Beweise nur das zu entlehnen, was für unseren Zweck unerlässlich ist.

\Head{\SecMark{P01-s1}{§ 1. Körper und irreducibele Systeme}§ 1.}
\Head{Körper und irreducibele Systeme.}
Ein System \(A\) von reellen oder complexen Zahlen heisst ein \Sp{Körper} (D. \Go{de-V94-s160}{§ 160}), wenn die Summen, Differenzen, Producte und Quotienten von je zwei dieser Zahlen demselben System \(A\) angehören. Der kleinste Körper \(R\) besteht aus allen rationalen, der grösste Körper \(Z\) aus allen complexen Zahlen. Ein Körper \(A\) heisst \Sp{Divisor} eines Körpers \(B\), und zugleich heisst \(B\) ein \Sp{Multiplum} von \(A\), wenn jede in \(A\) enthaltene Zahl auch dem Körper \(B\) angehört; der Körper \(R\) ist ein gemeinsamer Divisor, der Körper \(Z\) ein gemeinsames Multiplum aller Körper \(A\). Ist \(B\) Multiplum von \(A\) und Divisor von \(C\), so ist \(A\) Divisor von \(C\). Jedes bestimmte System von Körpern \(A\), mag ihre Anzahl endlich oder unendlich sein, besitzt einen bestimmten \Sp{grössten} gemeinsamen Divisor \(D\); dieser Körper besteht aus denjenigen Zahlen, welche allen diesen Körpern \(A\) gemeinsam angehören, und jeder gemeinsame Divisor dieser Körper \(A\) ist Divisor von \(D\). Dasselbe Körpersystem besitzt ein bestimmtes \Sp{kleinstes} gemeinsames Multiplum \(M\); dieser Körper \(M\) ist der grösste gemeinsame Divisor aller derjenigen Körper, welche (wie z. B. \(Z\)) gemeinsame Multipla der Körper \(A\) sind.

Ein endliches System \(T\) von \(m\) Zahlen \(t_1\), \(t_2 \ldots t_m\) heisst \Sp{reducibel in Bezug auf den Körper} \(A\), wenn es \(m\) Zahlen \(a_1\), \(a_2 \ldots a_m\) in \(A\) giebt, welche der Bedingung
\[a_1 t_1 + a_2 t_2 + \ldots + a_m t_m = 0\]
genügen und nicht alle verschwinden; im entgegengesetzten Falle heisst das System \(T\) \Sp{irreducibel nach} \(A\) (D. \Go{de-V94-s164}{§ 164}).

\NFolio{P01}{4}Eine Zahl \(t\) heisst \Sp{algebraisch in Bezug auf den Körper} \(A\), wenn es eine natürliche Zahl \(n\) giebt, für welche die \(n + 1\) Potenzen
\[1, t, t^2 \ldots t^{n-1}, t^n\]
ein nach \(A\) reducibeles System bilden; die kleinste Zahl \(n\), für welche dies eintritt, heisst der \Sp{Grad} von \(t\), und wir sagen, \(t\) sei eine algebraische Zahl \(n^{\text{ten}}\) Grades in Bezug auf \(A\). Offenbar ist eine solche Zahl \(t\) die Wurzel einer (irreducibelen) Gleichung
\[t^n + a_1 t^{n-1} + \ldots + a_{n-1} t + a_n = 0,\]
deren Coefficienten \(a_1\), \(a_2 \ldots a_n\) Zahlen des Körpers \(A\) sind, während die \(n\) Potenzen
\[1, t, t^2 \ldots t^{n-1}\]
ein nach \(A\) irreducibeles System bilden. Man überzeugt sich leicht (D. \Go{de-V94-s164}{§ 164}. IX), dass der Inbegriff \(U\) aller Zahlen \(u\) von der Form
\[u = x_1 t^{n-1} + x_2 t^{n-2} + \ldots + x_{n-1} t + x_n,\]
wo \(x_1\), \(x_2 \ldots x_{n-1}\), \(x_n\) willkürliche Zahlen in \(A\) bedeuten, wieder ein Körper und zwar ein Multiplum von \(A\) ist; diesen Körper \(U\) bezeichnen wir mit \(A(t)\), und wir sagen, er entstehe aus \(A\) durch \Sp{Adjunction} von \(t\). Je \(n + 1\) Zahlen dieses Körpers \(A(t)\) bilden ein nach \(A\) reducibeles System, mithin ist jede Zahl \(u\) algebraisch in Bezug auf \(A\), und ihr Grad nicht grösser als \(n\); ist dieser Grad \(= n\), so ist \(A(u)\) identisch mit \(A(t)\).

Ein Körper \(B\) heisst \Sp{endlich} in Bezug auf den Körper \(A\) und vom \Sp{Grade} \(n\), wenn es in \(B\) ein aus \(n\) Zahlen bestehendes, nach \(A\) irreducibeles System giebt, während je \(n + 1\) Zahlen des Körpers \(B\) ein nach \(A\) reducibeles System bilden; diesen Grad \(n\), welcher immer eine natürliche Zahl ist, bezeichnen wir durch das \Sp{Symbol} \((B, A)\). Dann sind alle Zahlen in \(B\) algebraisch in Bezug auf \(A\), darunter giebt es auch (unendlich viele) Zahlen \(t\), deren Grad \(= n\) ist (D. \Go{de-V94-s165}{§ 165}. VI), und der durch Adjunction einer solchen Zahl \(t\) aus \(A\) entstehende Körper \(A(t)\) ist das kleinste gemeinsame Multiplum \(M\) der beiden Körper \(A\), \(B\); mithin besteht der Satz
\[(B, A) = (M, A).\tag{1}\]

Wenn \(B\) selbst ein Multiplum von \(A\), also \(M = B\) ist, so heisst \(B\) ein \Sp{endliches Multiplum} von \(A\); ist zugleich der Körper \(C\) ein endliches Multiplum von \(B\), so ist \(C\) auch ein endliches Multiplum von \(A\), und es gilt der Satz (D. \Go{de-V94-s164}{§ 164}. X)
\[(C, A) = (C, B)(B, A).\tag{2}\]

Dass ein Körper \(D\) Divisor eines Körpers \(M\) ist, wird durch \((D, M) = 1\) vollständig ausgedrückt.

Ist aber \(B\) \Sp{nicht endlich} in Bezug auf \(A\), giebt es also in \(B\), wie gross auch die natürliche Zahl \(m\) gewählt sein mag, immer \(m\) Zahlen, die ein nach \(A\) irreducibeles System bilden, so wollen wir \((B, A) = \infty\) setzen\Fn{Vergl. den Schluss von D. \Go{de-V94-s164}{§ 164}, wo für diesen Fall \((B, A) = 0\) gesetzt wird, was aber für die jetzige Untersuchung weniger vortheilhaft ist.}, wodurch wir erreichen, dass die beiden Sätze (1) und (2) allgemein gelten, der letztere natürlich unter der früheren Annahme, dass \(B\) Multiplum von \(A\) und Divisor von \(C\) ist.

\NFolio{P01}{5}\Head{\SecMark{P01-s2}{§ 2. Permutationen eines Körpers}§ 2.}
\Head{Permutationen eines Körpers.}
Eine Abbildung \(\varphi\) des Körpers \(A\), durch welche jede in \(A\) enthaltene Zahl \(a\) in eine entsprechende Zahl \(a\varphi\) übergeht, heisst eine \Sp{Permutation von} \(A\), wenn sie den vier Gesetzen
\[(u + v)\varphi = u\varphi + v\varphi, (u - v)\varphi = u\varphi - v\varphi, (uv)\varphi = (u\varphi)(v\varphi), \left(\frac{u}{v}\right)\varphi = \frac{u\varphi}{v\varphi}\]
gehorcht, wo \(u\), \(v\) willkürliche Zahlen in \(A\) bedeuten (D. \Go{de-V94-s161}{§ 161}); wir sagen auch, die Permutation \(\varphi\) beziehe sich auf den Körper \(A\), und nennen den letzteren kurz den \Sp{Körper von} \(\varphi\), um hierdurch auszudrücken, dass die Abbildung \(\varphi\) auf keine ausserhalb \(A\) liegende Zahl wirken soll. Ist ferner \(T\) irgend ein Theil von \(A\), d. h. ein System von Zahlen \(t\), die alle in \(A\) enthalten sind, so bezeichnen wir mit \(T\varphi\) den Inbegriff aller Bilder \(t\varphi\) dieser Zahlen \(t\). Die Zahl \(t\varphi\) heisst \Sp{conjugirt mit} \(t\).

Aus dieser Definition folgt leicht, dass das Zahlensystem \(A\varphi\) wieder ein \Sp{Körper} ist, und dass je zwei verschiedene Zahlen des Körpers \(A\) durch \(\varphi\) in zwei verschiedene Zahlen des \Sp{conjugirten} Körpers \(A\varphi\) übergehen; aus diesem Grunde lässt sich die Permutation \(\varphi\) eindeutig umkehren, und wenn man mit \(\varphi^{-1}\) diejenige Abbildung des Körpers \(A\varphi\) bezeichnet, durch welche jede in \(A\varphi\) enthaltene Zahl \(a\varphi\) in \(a\) übergeht, so leuchtet ein, dass diese \Sp{Umkehrung} \(\varphi^{-1}\) eine \Sp{Permutation} von \(A\varphi\), und \((A\varphi)\varphi^{-1} = A\) ist.

Jeder Körper \(A\) besitzt mindestens eine, nämlich die sogenannte \Sp{identische} Permutation, durch welche jede seiner Zahlen in sich selbst übergeht; wir wollen sie im Folgenden mit \(A_0\) bezeichnen. Ist \(\varphi\) eine beliebige Permutation von \(A\), und \(r\) eine \Sp{rationale}, also auch in \(A\) enthaltene Zahl, so ist \(r\varphi = r\), woraus zugleich folgt, dass der Körper \(R\) der rationalen Zahlen nur eine einzige, die identische Permutation \(R_0\) besitzt.

Ist der Körper \(A\) ein Divisor des Körpers \(B\), so ist in jeder Permutation \(\psi\) von \(B\) eine entsprechende Permutation \(\varphi\) von \(A\) enthalten, welche für jede Zahl \(a\) des Körpers \(A\) durch \(a\varphi = a\psi\) definirt wird, woraus zugleich folgt, dass der Körper \(A\varphi = A\psi\), also ein Divisor des Körpers \(B\psi\) ist. Diese Permutation \(\varphi\) heisst \Sp{der auf} \(A\) \Sp{bezügliche Divisor von} \(\psi\), und umgekehrt heisst \(\psi\) \Sp{ein auf} \(B\) \Sp{bezügliches Multiplum von} \(\varphi\) (D. \Go{de-V94-s163}{§ 163}). Im Falle \(A = B\) ist offenbar \(\varphi = \psi\); ist aber \(A\) verschieden von \(B\), also ein sogenannter \Sp{echter} Divisor von \(B\), so ist auch \(\varphi\) wesentlich verschieden von \(\psi\), weil die Wirkungsgebiete beider Permutationen verschieden sind. Die einzige Permutation \(R_0\) des Körpers \(R\) der rationalen Zahlen ist gemeinsamer Divisor \Sp{aller} Körperpermutationen, und jeder Divisor einer identischen Permutation ist ebenfalls eine identische Permutation. Ist die Permutation \(\varphi\) des Körpers \(A\) ein Divisor der Permutation \(\psi\), und letztere ein Divisor der Permutation \(\chi\), so ist \(\varphi\) zugleich der auf \(A\) bezügliche Divisor von \(\chi\).

Aus der unendlichen Menge von Sätzen, zu welchen diese Begriffe führen, wollen wir hier nur zwei besonders wichtige hervorheben; um sie bequem aussprechen \NFolio{P01}{6}zu können, schicken wir noch folgende Erklärung voraus (D. \Go{de-V94-s161}{§ 161}). Ist \(\mathfrak{P}\) ein (endliches oder unendliches) System von Permutationen \(\psi\) beliebiger Körper \(B\), so geht eine in dem grössten gemeinsamen Divisor dieser Körper \(B\) enthaltene Zahl \(t\) durch jede Permutation \(\psi\) in eine entsprechende Zahl \(t\psi\) über, und sie heisst \(n\)\Sp{-werthig zu} \(\mathfrak{P}\), wenn \(n\) die Anzahl der von einander verschiedenen Werthe ist, welche sich unter diesen Zahlen \(t\psi\) finden; offenbar ist jede rationale Zahl einwerthig zu \(\mathfrak{P}\). Hiernach lautet unser erster, leicht zu beweisender Satz (D. \Go{de-V94-s163}{§ 163}) so:

I. Ist \(\mathfrak{P}\) ein System von Körper-Permutationen \(\psi\), so bildet die Gesammtheit aller zu \(\mathfrak{P}\) \Sp{einwerthigen} Zahlen einen Körper \(A\); die Permutationen \(\psi\) haben alle einen und denselben auf \(A\) bezüglichen Divisor \(\varphi\), und jeder gemeinsame Divisor der Permutationen \(\psi\) ist Divisor dieser Permutation \(\varphi\).

Diesen Körper \(A\), welcher durch das System \(\mathfrak{P}\) vollständig bestimmt ist, wollen wir kurz \Sp{den Körper von} \(\mathfrak{P}\) nennen, und seine Permutation \(\varphi\) soll der \Sp{grösste} gemeinsame Divisor der Permutationen \(\psi\) oder kürzer \Sp{der Rest von} \(\mathfrak{P}\) heissen; besteht das System \(\mathfrak{P}\) nur aus einer einzigen Permutation \(\psi\), so ist offenbar auch im früheren Sinne \(A\) der Körper von \(\psi\), und \(\varphi = \psi\).

Während die Existenz der Divisoren einer gegebenen Körper-Permutation unmittelbar einleuchtet, so liegt die umgekehrte Frage viel tiefer; sie wird wenigstens theilweise durch den folgenden zweiten Satz (D. \Go{de-V94-s165}{§ 165}, III) beantwortet:

II. Ist der Körper \(B\) ein \Sp{endliches} Multiplum des Körpers \(A\), und \(\varphi\) eine Permutation von \(A\), so ist der Grad \((B, A)\) auch die Anzahl aller verschiedenen Permutationen \(\psi\) von \(B\), welche Multipla von \(\varphi\) sind; zugleich ist \(A\) der Körper, und \(\varphi\) der Rest des Systems \(\mathfrak{P}\) dieser Permutationen \(\psi\).

Das bekannteste Beispiel zu diesem Satze ergiebt sich aus der Betrachtung des Körpers \(Z\) aller Zahlen und des Körpers \(X\) aller reellen Zahlen. Offenbar ist \(Z = X(i)\), wo \(i\) eine Wurzel der quadratischen Gleichung \(i^2 + 1 = 0\) bedeutet; die beiden Zahlen \(1\), \(i\) bilden ein nach \(X\) irreducibeles System, jede Zahl in \(Z\) ist auf eine einzige Weise in der Form \(x_1 + i x_2\) darstellbar, wo \(x_1\), \(x_2\) in \(X\) enthalten sind, und folglich ist \((Z, X) = 2\). Bedeutet nun \(\varphi\) die identische Permutation von \(X\), so giebt es wirklich zwei und nur zwei verschiedene Permutationen \(\psi\) von \(Z\), die Multipla von \(\varphi\) sind; die eine ist die identische Permutation von \(Z\), während die andere durch \((x_1 + i x_2)\psi = x_1 - i x_2\) definirt ist.

\Head{\SecMark{P01-s3}{§ 3. Permutationen des Körpers aller algebraischen Zahlen}§ 3.}
\Head{Permutationen des Körpers aller algebraischen Zahlen.}
Der zuletzt hervorgehobene Hauptsatz II setzt voraus, dass der Körper \(B\) ein \Sp{endliches} Multiplum des Körpers \(A\) ist; lässt man diese Voraussetzung fallen, so scheint mir die Beantwortung der Frage, ob jede Permutation \(\varphi\) von \(A\) mindestens ein auf \(B\) bezügliches Multiplum \(\psi\) besitzt, auf die grössten Schwierigkeiten zu stossen. Nehmen wir z. B. den reellen quadratischen Körper \(A = R(\sqrt{2})\), welcher aus dem rationalen Körper \(R\) durch Adjunction von \(\sqrt{2}\) entsteht, so besitzt \(A\) eine nicht identische Permutation \(\varphi\), durch welche \(\sqrt{2}\) in \(-\sqrt{2}\) übergeht, und da \(A\) ein \NFolio{P01}{7}Divisor des Körpers \(X\) aller reellen Zahlen ist, so entsteht die Frage: giebt es ein auf \(X\) bezügliches Multiplum von \(\varphi\)? Ich weiss es nicht, doch glaube ich, dass diese Frage zu verneinen ist; die Zahlen des reellen Körpers \(X\) scheinen mir durch die Stetigkeit so unlöslich mit einander verbunden zu sein, dass ich vermuthe, er könne ausser der identischen gar keine andere Permutation besitzen, und hieraus würde folgen, dass der Körper \(Z\) aller Zahlen nur die beiden, am Schlusse von \Go{de-P01-s2}{§ 2} genannten Permutationen besitzt. Nach einigen vergeblichen Versuchen, hierüber Gewissheit zu erlangen, habe ich diese Untersuchung aufgegeben; um so mehr würde es mich erfreuen, wenn ein anderer Mathematiker mir eine entscheidende Antwort auf diese Frage mittheilen wollte.

Dieselbe Frage kann aber vollständig beantwortet werden, wenn man sich auf das unstetige Gebiet \(H\) aller algebraischen Zahlen beschränkt. Unter einer \Sp{algebraischen Zahl} schlechthin wird hier jede Zahl \(t\) verstanden, welche algebraisch in Bezug auf den rationalen Körper \(R\), also die Wurzel einer Gleichung
\[t^n + a_1 t^{n-1} + a_2 t^{n-2} + \ldots + a_{n-1} t + a_n = 0\]
mit \Sp{rationalen} Coefficienten \(a_1\), \(a_2 \ldots a_{n-1}\), \(a_n\) ist. Der Inbegriff \(H\) aller dieser Zahlen \(t\) ist bekanntlich ein \Sp{Körper}, und unter einem \Sp{algebraischen Körper} schlechthin verstehen wir jeden Divisor von \(H\); offenbar ist \(H\) kein endliches Multiplum von \(R\), also \((H, R) = \infty\). Wir erwähnen ferner, dass jede mit einer algebraischen Zahl \(t\) \Sp{conjugirte} Zahl \(t\psi\) (\Go{de-P01-s2}{§ 2}) ebenfalls algebraisch ist; denn weil die rationalen Coefficienten \(a_1\), \(a_2 \ldots a_n\) durch jede Permutation \(\psi\) in sich selbst übergehen, so muss \(t\psi\) derselben Gleichung genügen, deren Wurzel \(t\) ist. Hierauf schreiten wir zum Beweise des folgenden Existenz-Satzes:

III. Ist \(\varphi\) eine Permutation eines algebraischen Körpers \(A\), so besitzt der Körper \(H\) aller algebraischen Zahlen mindestens eine Permutation \(\omega\), welche Multiplum von \(\varphi\) ist.

Ist \(H\) ein endliches Multiplum von \(A\), so ist unser Satz eine unmittelbare Folge des oben (in \Go{de-P01-s2}{§ 2}) erwähnten Hauptsatzes II; wir beschränken uns daher im Folgenden auf den entgegengesetzten Fall \((H, A) = \infty\), während \((A, R)\) endlich oder auch unendlich sein kann. Der Beweis beruht dann hauptsächlich auf einer wichtigen Eigenschaft des Körpers \(H\), welche zuerst von G. \Name{Cantor}\Fn{Ueber eine Eigenschaft des Inbegriffes aller reellen algebraischen Zahlen (\Name{Crelle}'s Journal, Bd. 77). Diesen, auf den Körper \(H\) ausgedehnten Satz hatte ich ebenfalls gefunden, aber ich zweifelte an seiner Fruchtbarkeit, bis ich durch den schönen Beweis der Existenz von transcendenten Zahlen, den \Name{Cantor} in § 2 seiner Abhandlung geführt hat, eines Besseren belehrt wurde.} hervorgehoben ist und darin besteht, dass alle Zahlen dieses Körpers \(H\) sich in eine einfach unendliche Reihe
\[h_1, h_2, h_3 \ldots h_r, h_{r+1} \ldots\tag{\(h\)}\]
anordnen lassen, in der Art, dass jeder natürlichen Zahl \(r\) eine bestimmte algebraische Zahl \(h_r\), und dass umgekehrt jeder algebraischen Zahl \(t\) eine (und nur eine) natürliche Zahl \(r\) entspricht, für welche \(h_r = t\) wird. Eine solche Anordnung (Abbildung \NFolio{P01}{8}des Körpers \(H\) durch die Reihe der natürlichen Zahlen \(r\)) lässt sich auf unendlich viele verschiedene Arten herstellen; unserem Beweise legen wir eine bestimmte solche Anordnung \((h)\), gleichgültig welche, zu Grunde und wir nennen die natürliche Zahl \(r\) den \Sp{Index} der algebraischen Zahl \(h_r\).

Da nun \((H, A) = \infty\) vorausgesetzt wird, so ist \(A\) ein echter Divisor von \(H\), d. h. es giebt in \(H\), also in der Reihe \((h)\) Zahlen, welche \Sp{nicht} in \(A\) enthalten sind; unter allen diesen Zahlen giebt es eine völlig bestimmte Zahl \(t = h_r\), welche den \Sp{kleinsten} Index \(r\) hat, und wir wollen diese Zahl \(r\) auch den \Sp{Index des Körpers} \(A\) nennen; ist \(r > 1\), so sind die der Zahl \(t\) vorausgehenden \(r - 1\) Zahlen \(h_1\), \(h_2 \ldots h_{r-1}\) alle in \(A\) enthalten. Da nun die Zahl \(t\) auch algebraisch in Bezug auf \(A\) ist, so entsteht (nach \Go{de-P01-s1}{§ 1}) aus \(A\) durch Adjunction von \(t\) ein Körper
\[A_1 = A(t),\]
welcher ein \Sp{endliches} Multiplum von \(A\) und zugleich ein Divisor von \(H\) ist. Der Kürze halber wollen wir diesen Körper \(A\)\Sic{d085}, welcher durch \(A\) und die zu Grunde gelegte Anordnung \((h)\) völlig bestimmt ist, das \Sp{nächste} Multiplum von \(A\) nennen. Der Körper \(H\) kann aber kein endliches Multiplum von \(A_1\) sein, weil sonst [nach (2) in \Go{de-P01-s1}{§ 1}] \(H\) auch ein endliches Multiplum von \(A\) wäre, mithin ist \((H, A_1) = \infty\); man kann daher auf \(A_1\) dieselbe Betrachtung anwenden wie eben auf \(A\), und so entspringt, indem man auf dieselbe Weise fortfährt, aus dem Körper \(A\) eine offenbar unendliche Kette \((A)\) von Körpern
\[A, A_1, A_2 \ldots A_s, A_{s+1} \ldots,\tag{\(A\)}\]
in der jedes folgende Glied \(A_{s+1}\) das nächste Multiplum des vorhergehenden \(A_s\) ist, während sie alle zugleich Divisoren von \(H\) sind. Da ferner der Körper \(A_1 = A(t)\) ausser den schon in \(A\) enthaltenen Zahlen \(h_1\), \(h_2 \ldots h_{r-1}\) auch noch die neue Zahl \(t = h_r\) enthält, so ist sein Index \(\geqq r + 1\), und durch Wiederholung desselben Schlusses ergiebt sich, dass der Körper \(A_s\) gewiss alle diejenigen Zahlen der Reihe \((h)\) enthält, deren Index \(< r + s\) ist. Da nun jede algebraische Zahl einen bestimmten endlichen Index hat, so kann man, wenn eine oder mehrere solche Zahlen \(u\), \(v \ldots\) in endlicher Anzahl gegeben sind, die natürliche Zahl \(s\) immer so gross wählen, dass alle diese Zahlen in dem Körper \(A_s\), mithin auch in allen folgenden Körpern \(A_{s+1}\), \(A_{s+2} \ldots\) enthalten sind.

Wir nehmen jetzt an, es sei irgend eine Permutation \(\varphi\) des Körpers \(A\) gegeben. Da die Zahl \(t = h_r\) nicht in \(A\) enthalten, also der endliche Grad \((A_1, A) \geqq 2\) ist, so giebt es nach dem für endliche Multipla geltenden Hauptsatze II (in \Go{de-P01-s2}{§ 2}) immer mehrere verschiedene Permutationen \(\psi\) des Körpers \(A_1 = A(t)\), welche Multipla von \(\varphi\) sind, und jede dieser Permutationen \(\psi\) ist vollständig bestimmt durch die conjugirte Zahl \(t\psi\), in welche die Zahl \(t\) durch \(\psi\) übergeht. An sich wäre es für unseren Beweis ganz gleichgültig, welche von diesen Permutationen \(\psi\), deren Anzahl \(= (A_1, A)\) ist, wir auswählen wollen; um aber Alles auf völlig bestimmte Regeln zu bringen, verfahren wir folgendermaassen. Da die Zahlen \(t\psi\) (wie oben erwähnt ist) ebenfalls algebraisch, also in der Reihe \((h)\) enthalten und ausserdem alle von \NFolio{P01}{9}einander verschieden sind, so setzen wir fest, dass von den Permutationen \(\psi\) immer diejenige gewählt werden soll, für welche der Index von \(t\psi\) so klein wie möglich ausfällt; diese Permutation von \(A_1\), welche durch \(\varphi\) und die Anordnung \((h)\) völlig bestimmt ist, wollen wir mit \(\varphi_1\) bezeichnen und das \Sp{nächste Multiplum} der gegebenen Permutation \(\varphi\) nennen. Offenbar kann man nun mit dieser Permutation \(\varphi_1\) des Körpers \(A_1\) genau so verfahren, wie eben mit der Permutation \(\varphi\) des Körpers \(A\), und durch beständige Fortsetzung dieser Bildung entspringt aus der gegebenen Permutation \(\varphi\) eine unendliche Kette
\[\varphi, \varphi_1, \varphi_2 \cdots \varphi_s, \varphi_{s+1} \cdots,\tag{\(\varphi\)}\]
in der allgemein \(\varphi_s\) eine Permutation von \(A_s\), und \(\varphi_{s+1}\) das nächste Multiplum von \(\varphi_s\) ist.

Nachdem die beiden Ketten \((A)\) und \((\varphi)\) der Körper \(A_s\) und ihrer Permutationen \(\varphi_s\) gebildet sind, gestaltet sich der Beweis unseres Satzes III sehr einfach. Wir definiren eine \Sp{Abbildung} \(\omega\) des Körpers \(H\) auf folgende Weise. Ist \(u\) irgend eine algebraische Zahl, so giebt es nach einer früheren Bemerkung in der Kette \((A)\) auch solche Körper \(A_s\), in denen die Zahl \(u\) enthalten ist, und wenn \(n\) die \Sp{kleinste} Zahl \(s\) bedeutet, für welche dies eintritt, so setzen wir fest, dass \(u\) durch die Abbildung \(\omega\) in das Bild
\[u\omega = u\varphi_n\]
übergehen soll; hierdurch ist die Abbildung \(\omega\) des Körpers \(H\) vollständig bestimmt, und wir wollen jetzt beweisen, dass sie eine \Sp{Permutation von} \(H\) und zugleich ein \Sp{Multiplum von} \(\varphi\) ist. Zunächst bemerken wir, dass die Zahl \(u\) des Körpers \(A_n\) auch in allen folgenden Körpern \(A_{n+1}\), \(A_{n+2} \ldots\) der Kette \((A)\), also allgemein in \(A_s\) enthalten ist, wenn \(s \geqq n\) genommen wird, und da \(\varphi_s\) zugleich ein Multiplum von \(\varphi_n\) ist, so folgt aus der Definition von \(\omega\) auch
\[u\omega = u\varphi_s.\]
Bedeutet nun \(v\) ebenfalls eine algebraische Zahl, so kann man \(s\) so gross wählen, dass beide Zahlen \(u\), \(v\) und folglich auch deren Summe, Differenz, Product und Quotient demselben Körper \(A_s\) angehören, und hieraus folgt, wie eben bemerkt ist, auch
\[\begin{aligned} & u\omega = u\varphi_s, v\omega = v\varphi_s \\ & (u + v)\omega = (u + v)\varphi_s, (u - v)\omega = (u - v)\varphi_s, \\ & (uv)\omega = (uv)\varphi_s, \left(\frac{u}{v}\right)\omega = \left(\frac{u}{v}\right)\varphi_s; \end{aligned}\]
da nun \(\varphi_s\) eine \Sp{Permutation} des Körpers \(A_s\) ist, also den in \Go{de-P01-s2}{§ 2} angegebenen Grundgesetzen gehorcht, so ergiebt sich unmittelbar, dass die Abbildung \(\omega\) des Körpers \(H\) denselben Grundgesetzen gehorcht, also eine \Sp{Permutation von} \(H\) ist. Bedeutet ferner \(a\) irgend eine Zahl des Körpers \(A\), so ist zufolge der Definition von \(\omega\) auch \(a\omega = a\varphi\), also ist \(\omega\) ein Multiplum von \(\varphi\), w. z. b. w.

\Head{\SecMark{P01-s4}{§ 4. Verallgemeinerung}§ 4.}
\Head{Verallgemeinerung.}
Wir wollen nun den eben bewiesenen Satz III durch die folgenden Bemerkungen vervollständigen und verallgemeinern, wobei wir unter \(H\) immer den aus \NFolio{P01}{10}\Sp{allen} algebraischen Zahlen bestehenden Körper verstehen. Zunächst erkennt man leicht, dass der Satz bestehen bleibt, wenn der Körper \(H\) durch irgend einen algebraischen Körper \(B\) ersetzt wird, der ein Multiplum des Körpers \(A\) ist. Wenn nämlich \(\varphi\) wieder eine Permutation von \(A\) ist, so giebt es, wie wir jetzt wissen, mindestens eine Permutation \(\omega\) von \(H\), welche Multiplum von \(\varphi\) ist; bedeutet nun \(\psi\) den auf \(B\) bezüglichen Divisor von \(\omega\), so ist \(\varphi\) nach einer früheren Bemerkung (\Go{de-P01-s2}{§ 2}) zugleich der auf \(A\) bezügliche Divisor von \(\psi\). Es gilt daher der folgende Satz:

IV. Ist der Körper \(A\) ein Divisor des algebraischen Körpers \(B\), so besitzt jede Permutation \(\varphi\) von \(A\) mindestens ein auf \(B\) bezügliches Multiplum.

Dies ist, falls \(B\) ein \Sp{endliches} Multiplum von \(A\) ist, offenbar nur ein specieller Fall des Satzes II (in \Go{de-P01-s2}{§ 2}), welcher zugleich die schärfere Bestimmung enthält, dass der Grad \((B, A)\) die genaue Anzahl aller verschiedenen Permutationen \(\psi\) ist. Wir können nun auch leicht beweisen, dass im entgegengesetzten Falle, wenn \(B\) \Sp{kein endliches} Multiplum von \(A\) ist, die Anzahl der Permutationen \(\psi\) von \(B\), welche Multipla derselben Permutation \(\varphi\) von \(A\) sind, \Sp{unendlich gross}, also wieder \(= (B, A)\) ist, wenn wir die am Schluss von \Go{de-P01-s1}{§ 1} festgesetzte Bedeutung des Symbols beibehalten. Hierzu führt die Betrachtung derjenigen Körper \(A'\), welche (wie z. B. \(A\) selbst) \Sp{endliche} Multipla von \(A\) und zugleich Divisoren von \(B\) sind. Da jeder solche Körper \(A'\) verschieden von \(B\), also ein echter Divisor von \(B\) ist, so giebt es in \(B\) gewiss solche Zahlen \(t\), die nicht in \(A'\) enthalten sind, und folglich entsteht aus \(A'\) durch Adjunction einer solchen algebraischen Zahl \(t\) ein Körper \(A'' = A'(t)\), der ein \Sp{endliches} Multiplum von \(A'\), also auch von \(A\), und zugleich wieder ein Divisor von \(B\) ist; da ferner \((A'', A') \geqq 2\), also \((A'',\penalty300  A) = (A'',\penalty300  A')(A',\penalty300  A) \geqq 2(A' A)\)\Sic{d086} ist, so leuchtet ein, dass, wenn \(m\) eine gegebene, beliebig grosse natürliche Zahl bedeutet, unter allen Körpern \(A'\) es auch solche giebt, für welche \((A' A) \geqq m\)\Sic{d087} ist. Nach dem Satze II (in \Go{de-P01-s2}{§ 2}) besitzt ein solcher Körper \(A'\) gewiss mindestens \(m\) verschiedene Permutationen
\[\varphi'_1, \varphi'_2 \cdots \varphi'_m,\]
welche Multipla der gegebenen Permutation \(\varphi\) von \(A\) sind, und da \(A'\) ein Divisor von \(B\) ist, so besitzt nach dem eben bewiesenen Satze IV jede dieser \(m\) Permutationen \(\varphi'\) mindestens ein auf \(B\) bezügliches Multiplum \(\psi\); die so erhaltenen \(m\) Permutationen
\[\psi_1, \psi_2 \cdots \psi_m\]
sind folglich auch Multipla von \(\varphi\), und sie sind alle von einander verschieden, weil jede Permutation \(\psi\) von \(B\) nur einen einzigen, völlig bestimmten, auf \(A'\) bezüglichen Divisor \(\varphi'\) besitzt. Da \(m\) beliebig gross genommen werden kann, so ergiebt sich, dass die Anzahl aller verschiedenen Permutationen \(\psi\) von \(B\), welche Multipla derselben Permutation \(\varphi\) von \(A\) sind, unendlich gross, also \(= (B, A)\) ist, w. z. b. w.

Unter derselben Voraussetzung wollen wir endlich noch zeigen, dass auch der letzte Theil des Satzes II (in \Go{de-P01-s2}{§ 2}) bestehen bleibt. Das System \(\mathfrak{P}\) aller Permutationen \(\psi\) von \(B\), welche Multipla der Permutation \(\varphi\) von \(A\) sind, besitzt (nach dem Satze I in \Go{de-P01-s2}{§ 2}) einen bestimmten grössten gemeinsamen Divisor oder Rest \(\chi\), und da \(\varphi\) ein gemeinsamer Divisor aller Permutationen \(\psi\), also auch Divisor von \NFolio{P01}{11}\(\chi\) ist, so ist der Körper \(C\) dieser Permutation \(\chi\) ein Multiplum von \(A\) und zugleich Divisor von \(B\). Machen wir nun die \Sp{Annahme}, \(C\) sei verschieden von \(A\), also \((C, A) \geqq 2\), so besitzt \(C\), wie eben bewiesen ist, mindestens eine von \(\chi\) \Sp{verschiedene} Permutation \(\chi'\), welche ebenfalls Multiplum von \(\varphi\) ist; da ferner \(C\) Divisor von \(B\) ist, so hat \(B\) mindestens eine Permutation \(\psi'\), welche Multiplum von \(\chi'\), also auch von \(\varphi\) ist und folglich auch dem System \(\mathfrak{P}\) angehört; mithin muss \(\chi\) als Rest von \(\mathfrak{P}\) auch Divisor von \(\psi'\) sein; es besässe daher \(\psi'\) zwei verschiedene, auf denselben Körper \(C\) bezügliche Divisoren \(\chi\), \(\chi'\), was unmöglich ist. Unsere obige \Sp{Annahme}, die Körper \(A\), \(C\) seien verschieden, ist daher unzulässig, und hieraus folgt offenbar, dass \(\chi = \varphi\) ist. Hiernach können wir den obigen Satz IV in folgender Weise vervollständigen:

V. Ist der Körper \(A\) ein Divisor des algebraischen Körpers \(B\), und \(\varphi\) eine Permutation von \(A\), so ist der Grad \((B, A)\), mag er endlich oder unendlich sein, die Anzahl aller verschiedenen Permutationen \(\psi\) von \(B\), welche Multipla von \(\varphi\) sind; zugleich ist \(A\) der Körper, und \(\varphi\) der Rest des Systems \(\mathfrak{P}\) dieser Permutationen \(\psi\).

\Head{\SecMark{P01-s5}{§ 5. Gruppen von Permutationen}§ 5.}
\Head{Gruppen von Permutationen.}
Aus dem Vorhergehenden folgt unmittelbar, dass der Körper \(H\), welcher aus allen algebraischen Zahlen besteht, unendlich viele verschiedene Permutationen \(\omega\) besitzt. Da nun jede in \(H\) enthaltene Zahl \(t\) durch eine Permutation \(\omega\) wieder in eine algebraische Zahl \(t\omega\) übergeht, so ist der mit \(H\) conjugirte Körper \(H\omega\) gewiss ein Divisor von \(H\), aber wir können leicht zeigen, dass immer \(H\omega = H\) ist. Denn betrachtet man wieder irgend eine mit rationalen Coefficienten behaftete Gleichung, deren Wurzel eine gegebene algebraische Zahl \(t\) ist, und bezeichnet mit \(t_1\), \(t_2 \ldots t_m\) alle diejenigen \(m\) Wurzeln dieser Gleichung, die von einander verschieden sind, so gehören dieselben auch dem Körper \(H\) an und sie gehen (wie in \Go{de-P01-s2}{§ 2} erwähnt ist), durch \(\omega\) in ebenso viele \Sp{verschiedene} Zahlen \(t_1\omega\), \(t_2\omega \ldots t_m\omega\) über; da die letzteren aber derselben Gleichung genügen, so muss eine von ihnen mit der gegebenen Zahl \(t\) übereinstimmen, mithin ist jede Zahl \(t\) des Körpers \(H\) auch in \(H\omega\) enthalten, woraus offenbar die obige Behauptung \(H\omega = H\) folgt. Diese Eigenschaft des Körpers \(H\), durch jede seiner Permutationen in sich selbst überzugehen, bezeichnen wir dadurch, dass wir ihn einen \Sp{Normalkörper} nennen (vergl. D. \Go{de-V94-s166}{§ 166}). Eine unmittelbare Folge, oder vielmehr nur eine andere Ausdrucksform dieser Eigenschaft besteht darin, dass die Umkehrung \(\omega^{-1}\) einer jeden Permutation \(\omega\) von \(H\) ebenfalls eine Permutation von \(H\) ist (\Go{de-P01-s2}{§ 2}).

Es ist nun an der Zeit, noch einen Begriff aus der allgemeinen Theorie der Körper-Permutationen in Erinnerung zu bringen, nämlich den ihrer \Sp{Zusammensetzung} (D. \Go{de-V94-s162}{§ 162}). Hierbei beschränken wir uns der Kürze halber auf den folgenden speciellen Fall\Fn{Ich will hier beiläufig bemerken, dass man die Resultante \(\varphi\psi\) auch ganz allgemein erklären kann, wenn \(\varphi\), \(\psi\) Permutationen von zwei \Sp{beliebigen} Körpern \(A\), \(B\) sind; es giebt einen und nur einen Divisor \(A'\) von \(A\), welcher durch \(\varphi\) in den grössten gemeinsamen Divisor von \(A\varphi\) und \(B\) übergeht, und die Resultante \(\varphi\psi\) wird als Permutation dieses Körpers \(A'\) durch \(x(\varphi\psi) = (x\varphi)\psi\) definirt, wo \(x\) jede Zahl in \(A'\) bedeutet. Die beiden Sätze \((\varphi\psi)^{-1} = \psi^{-1}\varphi^{-1}\) und \((\varphi\psi)\chi = \varphi(\psi\chi)\) behalten ihre Gültigkeit, während andere Sätze gewisse Modificationen erfordern.}. Es sei \(M\) ein beliebiger Körper, und \(\mathfrak{E}\) der Inbegriff \NFolio{P01}{12}aller derjenigen Permutationen \(\varepsilon\) von \(M\), durch welche \(M\) \Sp{in sich selbst} übergeht, welche also der Bedingung \(M\varepsilon = M\) genügen; es giebt immer wenigstens eine solche, nämlich die identische Permutation \(M_0\) von \(M\), und jede Umkehrung \(\varepsilon^{-1}\) ist ebenfalls in \(\mathfrak{E}\) enthalten. Je zwei (gleiche oder verschiedene) solche Permutationen \(\varphi\), \(\psi\) erzeugen eine \Sp{Resultante} \(\varphi\psi\), welche für jede in \(M\) enthaltene Zahl \(x\) durch
\[x(\varphi\psi) = (x\varphi)\psi\]
definirt wird und ebenfalls eine in \(\mathfrak{E}\) enthaltene Permutation von \(M\) ist. Hieraus folgen die beiden Sätze
\[(\varphi\psi)^{-1} = \psi^{-1}\varphi^{-1}, (\varphi\psi)\chi = \varphi(\psi\chi),\]
wo \(\chi\) ebenfalls jede in \(\mathfrak{E}\) enthaltene Permutation bedeutet, und die Resultante \(\varphi\varphi^{-1}\) ist die identische Permutation \(M_0\). Ein in \(\mathfrak{E}\) enthaltenes System \(\mathfrak{A}\) von Permutationen \(\alpha\) heisst eine \Sp{Gruppe}, wenn 1. die Resultanten von je zwei Permutationen \(\alpha\) und 2. alle Umkehrungen \(\alpha^{-1}\) demselben System \(\mathfrak{A}\) angehören, und sie heisst endlich oder unendlich, je nachdem die Anzahl der Permutationen \(\alpha\) endlich oder unendlich ist; im ersteren Falle findet man leicht, dass die Bedingung 2. schon eine nothwendige Folge der Bedingung 1. ist. Der Inbegriff \(\mathfrak{E}\) ist selbst eine Gruppe, und ebenso bildet die identische Permutation \(M_0\) für sich allein eine Gruppe, welche in jeder Gruppe \(\mathfrak{A}\) enthalten ist. Für endliche Gruppen gilt nun der folgende Fundamentalsatz (D. \Go{de-V94-s166}{§ 166}. I):

VI. Besteht eine endliche Gruppe \(\mathfrak{A}\) aus \(n\) Permutationen des Körpers \(M\), und ist \(A\) der Körper von \(\mathfrak{A}\), so ist \((M, A) = n\), also \(M\) ein endliches Multiplum von \(A\), und der Rest von \(\mathfrak{A}\) ist die identische Permutation \(A_0\) von \(A\). Zugleich folgt aus dem Satze II (in \Go{de-P01-s2}{§ 2}), dass die Gruppe \(\mathfrak{A}\) auch der Inbegriff aller auf \(M\) bezüglichen Multipla von \(A_0\) ist.

Man überzeugt sich leicht, dass dieser Satz VI in Verbindung mit dem Satze II (in \Go{de-P01-s2}{§ 2}) die Theorie von \Name{Galois} vollständig in sich schliesst. Um dies etwas näher auszuführen, nehmen wir an, die obige Gruppe \(\mathfrak{E}\) sei \Sp{endlich}, woraus natürlich auch die Endlichkeit jeder in \(\mathfrak{E}\) enthaltenen Gruppe \(\mathfrak{A}\) folgt. Bedeutet \(E\) den Körper der Gruppe \(\mathfrak{E}\), und \(E_0\) seine identische Permutation, so ist \(M\) nach VI ein endliches Multiplum von \(E\), der Rest von \(\mathfrak{E}\) ist \(E_0\), und umgekehrt ist \(\mathfrak{E}\) der Inbegriff aller auf \(M\) bezüglichen Multipla von \(E_0\). Der Kern der Theorie von \Name{Galois} besteht nun darin, dass einerseits die Körper \(A\), welche Divisoren von \(M\) und zugleich Multipla von \(E\) sind, und andererseits die in \(\mathfrak{E}\) enthaltenen Gruppen \(\mathfrak{A}\) sich gegenseitig eindeutig entsprechen. \Sp{Erstens} besitzt jede solche Gruppe \(\mathfrak{A}\) einen bestimmten Körper \(A\), welcher aus allen zu \(\mathfrak{A}\) einwerthigen Zahlen des Körpers \(M\) besteht, also ein Divisor von \(M\) ist, und da jede in \(E\) enthaltene, also zu \(\mathfrak{E}\) einwerthige Zahl auch einwerthig zu \(\mathfrak{A}\) ist, so ist \(A\) auch Multiplum von \(E\). Da ferner \(\mathfrak{A}\) nach VI der \NFolio{P01}{13}Inbegriff aller auf \(M\) bezüglichen Multipla der identischen Permutation \(A_0\) von \(A\) ist, so haben zwei verschiedene Gruppen \(\mathfrak{A}\) auch zwei verschiedene Körper \(A\). Wir haben daher \Sp{zweitens} nur noch zu zeigen, dass umgekehrt jeder Körper \(A\), welcher Divisor von \(M\) und Multiplum von \(E\) ist, auch wirklich der Körper einer in \(\mathfrak{E}\) enthaltenen Gruppe \(\mathfrak{A}\) ist. Zunächst folgt aus dem in § 2\Sic{d088} erwähnten Satze \((M,\penalty300  E) = (M,\penalty300  A)(A,\penalty300  E)\), dass \(M\) ein endliches Multiplum von \(A\) ist; mithin ist der Grad \((M, A)\) nach dem Satze II (in \Go{de-P01-s2}{§ 2}) auch die Anzahl aller derjenigen Permutationen \(\alpha\) von \(M\), welche Multipla der identischen Permutation \(A_0\) von \(A\) sind, und zugleich ist \(A\) der Körper, \(A_0\) der Rest des Systems \(\mathfrak{A}\) dieser Permutationen \(\alpha\). Wir brauchen also nur noch zu beweisen, dass dieses System \(\mathfrak{A}\) eine in \(\mathfrak{E}\) enthaltene Gruppe ist. Da \(A\) Multiplum von \(E\), also \(E_0\) der auf \(E\) bezügliche Divisor von \(A_0\) ist, so ist jede Permutation \(\alpha\) auch Multiplum von \(E_0\) und folglich in der Gruppe \(\mathfrak{E}\) enthalten. Bedeutet ferner \(x\) jede Zahl des Körpers \(A\), so ist \(x = xA_0 = x\alpha\), also auch \(x\alpha^{-1} = x\), und wenn \(\alpha_1\), \(\alpha_2\) zwei solche Permutationen \(\alpha\) sind, so folgt hieraus auch \(x(\alpha_1\alpha_2) = (x\alpha_1)\alpha_2 = x\alpha_2 = x\), also gehört die Resultante \(\alpha_1\alpha_2\) demselben System \(\mathfrak{A}\) an, welches folglich eine Gruppe ist, w. z. b. w.

Aus der hiermit nachgewiesenen Correspondenz zwischen den Körpern \(A\) und den Gruppen \(\mathfrak{A}\) fliessen unmittelbar die übrigen Sätze der Theorie von \Name{Galois}, welche von den Beziehungen zwischen mehreren solchen Körpern \(A\) und von den entsprechenden Beziehungen zwischen den zugehörigen Gruppen \(\mathfrak{A}\) handeln (D. \Go{de-V94-s166}{§ 166}). Auf alles dies brauchen wir, weil es hinreichend bekannt ist, hier nicht einzugehen, und wir haben auch das Vorstehende nur deshalb wieder in Erinnerung gebracht, um jetzt auf das abweichende Verhalten \Sp{unendlicher} Permutationsgruppen aufmerksam zu machen.

\Head{\SecMark{P01-s6}{§ 6. Unendliche Gruppen von Permutationen}§ 6.}
\Head{Unendliche Gruppen von Permutationen.}
Wir haben gesehen, dass der aus allen algebraischen Zahlen bestehende Körper \(H\) unendlich viele Permutationen \(\omega\) besitzt, und dass er durch jede von ihnen in sich selbst übergeht; diese Permutationen \(\omega\) bilden daher eine \Sp{unendliche Gruppe}, die wir mit \(\mathfrak{G}\) bezeichnen wollen, und wir fragen, ob wohl auch hier eine gegenseitig eindeutige Correspondenz zwischen den algebraischen Körpern \(A\) (den Divisoren von \(H\)) und den in \(\mathfrak{G}\) enthaltenen Gruppen \(\mathfrak{A}\) besteht.

Geht man von irgend einem algebraischen Körper \(A\) aus, und bezeichnet mit \(A_0\) dessen identische Permutation, so giebt es nach dem Satze V (in \Go{de-P01-s4}{§ 4}), welcher hier den Satz II (in \Go{de-P01-s2}{§ 2}) vollständig ersetzt, immer Permutationen \(\alpha\) des Körpers \(H\), welche Multipla von \(A_0\) sind; mag ihre Anzahl \((H, A)\) endlich oder unendlich sein, immer ist \(A\) der Körper, und \(A_0\) der Rest des Systems \(\mathfrak{A}\) dieser Permutationen \(\alpha\). Da ferner \(A_0\) eine identische Permutation ist, so findet man leicht (wie zuletzt in \Go{de-P01-s5}{§ 5}), dass dieses in \(\mathfrak{G}\) enthaltene System \(\mathfrak{A}\) eine Gruppe ist; wir wollen sie die \Sp{Identitätsgruppe des Körpers} \(A\) nennen. Da ferner, wie schon bemerkt, \(A\) der Körper von \(\mathfrak{A}\) ist, so folgt, dass zwei verschiedene Körper \(A\) auch zwei verschiedene \NFolio{P01}{14}Identitätsgruppen \(\mathfrak{A}\) haben. Die oben aufgeworfene Frage würde daher zu bejahen sein, wenn man beweisen könnte, dass jede in \(\mathfrak{G}\) enthaltene Gruppe \(\mathfrak{A}\) die Identitätsgruppe eines Körpers \(A\) ist, was ja für \Sp{endliche} Gruppen \(\mathfrak{A}\) nach dem Satze VI (in \Go{de-P01-s5}{§ 5}) wirklich der Fall ist. Nun hat zwar auch jede \Sp{unendliche} Gruppe \(\mathfrak{A}\) einen bestimmten Körper \(A\), der Divisor von \(H\), also algebraisch ist, und da in \(\mathfrak{A}\) immer die identische Permutation von \(H\) enthalten ist, so ist der Rest von \(\mathfrak{A}\) gewiss die identische Permutation \(A_0\) dieses Körpers \(A\), also enthält \(\mathfrak{A}\) nur solche Permutationen \(\alpha\) von \(H\), welche auch in der Identitätsgruppe \(\mathfrak{A}'\) des Körpers \(A\) enthalten sind; aber es fehlt der Nachweis, dass umgekehrt jede in \(\mathfrak{A}'\) enthaltene Permutation \(\alpha'\), d. h. jedes auf \(H\) bezügliche Multiplum von \(A_0\) auch in der gegebenen Gruppe \(\mathfrak{A}\) enthalten ist, oder anders ausgedrückt, dass die Körper zweier verschiedenen Gruppen auch verschieden sind. Dies habe ich Anfangs für sehr wahrscheinlich gehalten, und erst nach mehreren vergeblichen Versuchen, es zu beweisen, ist es mir gelungen, mich von der Unrichtigkeit dieser Vermuthung durch ein Beispiel zu überzeugen, welches ich zum Schlusse dieser Arbeit jetzt noch mittheilen will.

Dieses Beispiel bezieht sich nicht auf den vollen Körper \(H\), sondern auf die einfachste Klasse \Sp{unendlicher Kreiskörper}. Ist \(p\) eine bestimmte natürliche Primzahl, so entspricht jeder natürlichen Zahl \(n\) eine bestimmte Einheitswurzel
\[u_n = \cos\frac{2\pi}{p^n} + i\sin\frac{2\pi}{p^n},\tag{1}\]
und wir wollen mit \(P_n\) den durch sie erzeugten Kreiskörper \(R(u_n)\) vom Grade \(\varphi(p^n) = (p - 1)p^{n-1}\) bezeichnen, während \(P_0\) der Körper \(R\) der rationalen Zahlen ist. Aus
\[u_n = u_{n+1}^p\tag{2}\]
folgt, dass in der unendlichen Kette von Körpern
\[P_0, P_1, P_2, P_3 \ldots\]
jedes Glied \(P_n\) Divisor des nächstfolgenden \(P_{n+1}\), also auch jedes folgenden Gliedes \(P_{n+s}\) ist.

Wenn irgend eine Kette von Körpern \(P_n\) vorliegt, welche diese letztere Eigenschaft besitzt, so kann ihr kleinstes gemeinsames Multiplum \(M\) keine anderen als solche Zahlen \(t\) enthalten, die schon mindestens einem Körper \(P_n\) und also auch allen folgenden Körpern \(P_{n+s}\) angehören; denn der Inbegriff aller dieser Zahlen \(t\) bildet, wie man leicht findet, wirklich einen Körper, welcher offenbar ein Divisor von \(M\), zugleich aber auch Multiplum aller \(P_n\), also auch Multiplum von \(M\), mithin \(= M\) ist; man kann daher dieses Multiplum \(M\) zweckmässig auch mit \(P\infty\) bezeichnen. Ist nun \(\varepsilon\) irgend eine Permutation von \(M\) und \(\varepsilon_n\) der auf \(P_n\) bezügliche Divisor von \(\varepsilon\), so entsteht eine unendliche Kette von Permutationen
\[\varepsilon_0, \varepsilon_1, \varepsilon_2, \varepsilon_3 \cdots,\]
in der jedes Glied \(\varepsilon_n\) Divisor aller folgenden Glieder \(\varepsilon_{n+s}\) ist. Umgekehrt, wenn eine bestimmte Kette von Permutationen \(\varepsilon_n\) der Körper \(P_n\) vorliegt, welche diese letztere Eigenschaft besitzt, so folgt aus der oben besprochenen Constitution des \NFolio{P01}{15}Körpers \(M\) leicht (wie in \Go{de-P01-s3}{§ 3}), dass es eine und nur eine Permutation \(\varepsilon\) von \(M\) giebt, welche Multiplum aller dieser Permutationen \(\varepsilon_n\) ist.

Wenden wir dies auf unseren Fall der Kreiskörper \(P_n = R(u_n)\) an, und bezeichnen mit \(\mathfrak{E}\) den Inbegriff aller Permutationen \(\varepsilon\) ihres kleinsten Multiplums \(M = P\infty\), so ist der auf \(P_n\) bezügliche Divisor \(\varepsilon_n\) von \(\varepsilon\) völlig bestimmt durch die mit \(u_n\) conjugirte Zahl \(u_n\varepsilon_n = u_n\varepsilon\), und diese ist bekanntlich immer eine Potenz von \(u_n\), deren Exponent eine durch \(p\) nicht theilbare Zahl ist und durch jede nach dem Modul \(p^n\) congruente Zahl ersetzt werden darf; bezeichnen wir diese Zahl mit \((n, \varepsilon)\), so wird daher
\[u_n\varepsilon_n = u_n\varepsilon = u_n^{(n, \varepsilon)},\tag{3}\]
und da aus (2) auch
\[u_n\varepsilon = (u_{n+1}\varepsilon)^p,\]
also
\[u_n^{(n, \varepsilon)} = u_{n+1}^{p(n+1, \varepsilon} = u_n^{(n+1, \varepsilon)}\text{\Sic{d089}}\]
folgt, so ist
\[(n, \varepsilon) \equiv (n + 1, \varepsilon) \Mod{p^n},\tag{4}\]
und diese Congruenz drückt aus, dass \(\varepsilon_n\) Divisor von \(\varepsilon_{n+1}\) ist. Umgekehrt, wenn eine Kette von solchen, durch \(p\) nicht theilbaren Zahlen \((n, \varepsilon)\) vorliegt, welche den Bedingungen (4) genügen, so folgt aus den obigen allgemeinen Bemerkungen, dass ihr eine und nur eine Permutation \(\varepsilon\) von \(M\) entspricht, welche durch (3) bestimmt ist. Hierbei darf man festsetzen, dass \((n, \varepsilon)\) positiv und kleiner als \(p^n\) sein soll, und wenn man \((n + 1, \varepsilon) = (n, \varepsilon) + c_n p^n\) setzt, so wird \(0 \leqq c_n < p\); jede willkürlich gewählte unendliche Reihe von solchen Zahlen \(c_1\), \(c_2\), \(c_3 \ldots\) liefert in Verbindung mit jeder der \(p - 1\) Zahlen \((1, \varepsilon)\) eine bestimmte Permutation \(\varepsilon\), und hieraus folgt, dass der Inbegriff \(\mathfrak{E}\) aller \(\varepsilon\) in gewissem Sinne eine \Sp{stetige} Mannigfaltigkeit bildet, worauf wir hier nicht weiter eingehen.

Bekanntlich geht der Körper \(P_n\) durch jede Permutation in sich selbst über, es ist also \(P_n\varepsilon = P_n\varepsilon_n = P_n\), und hieraus folgt offenbar auch \(M\varepsilon = M\), mithin bildet der Inbegriff \(\mathfrak{E}\) (nach \Go{de-P01-s5}{§ 5}) eine \Sp{Gruppe}. Sind \(\varepsilon\), \(\varepsilon'\), also auch \(\varepsilon\varepsilon'\) in \(\mathfrak{E}\) enthalten, so folgt aus (3)
\[u_n(\varepsilon\varepsilon') = (u_n\varepsilon)\varepsilon' = (u_n\varepsilon')^{(n, \varepsilon)} = u_n^{(n, \varepsilon)(n, \varepsilon')},\]
also
\[(n, \varepsilon\varepsilon') \equiv (n, \varepsilon)(n, \varepsilon') \Mod{p^n},\tag{5}\]
und da die rechte Seite sich durch Vertauschung von \(\varepsilon\), \(\varepsilon'\) nicht ändert, so folgt, dass
\[\varepsilon\varepsilon' = \varepsilon'\varepsilon,\tag{6}\]
also \(\mathfrak{E}\) eine \Name{Abel}'sche Gruppe ist.

Jede Permutation \(\varepsilon\) erzeugt durch wiederholte Zusammensetzung mit sich selbst und ihrer Umkehrung \(\varepsilon^{-1}\) die Reihe aller \Sp{Potenzen} \(\varepsilon^r\), welche eine Gruppe bilden, die wir mit \([\varepsilon]\) bezeichnen wollen. Von einigem Interesse ist nun die Frage, ob es ausser der identischen Permutation \(M_0\) von \(M\), welche für sich allein eine Gruppe bildet, noch andere endliche, d. h. solche Permutationen \(\alpha\) giebt, die eine \Sp{endliche} \NFolio{P01}{16}Gruppe \([\alpha]\) erzeugen. Bedeutet \(m\) die Anzahl der in einer solchen Gruppe \([\alpha]\) enthaltenen verschiedenen Permutationen \(\alpha^r\), so ist bekanntlich \(\alpha^m = M_0\), und umgekehrt, wenn eine natürliche Zahl \(m\) diese Bedingung erfüllt, so folgt hieraus, dass \(\alpha\) endlich ist. Diese Forderung drückt sich nach (3), (4), (5) dadurch aus, dass \(\alpha\) für jede natürliche Zahl \(n\) den Bedingungen
\[(n, \alpha)^m \equiv 1, (n, \alpha) \equiv (n + 1, \alpha) \Mod{p^n}\tag{7}\]
genügen muss. Schliesst man den Fall \(p = 2\) aus, so ergiebt die genaue Untersuchung, welche keine erheblichen Schwierigkeiten darbietet, dass es nur \(p - 1\) endliche Permutationen \(\alpha\) giebt; diese sind durch
\[(n, \alpha) \equiv (1, \alpha)^{p^{n-1}} \Mod{p^n}\tag{8}\]
bestimmt, und man erhält sie alle, wenn man \((1, \alpha)\) irgend ein vollständiges System nach \(p\) incongruenter Zahlen durchlaufen lässt, welche nicht durch \(p\) theilbar sind; die entsprechenden Zahlen \((n, \alpha)\) bilden alle \(p - 1\) Wurzeln \(x_n\) der Congruenz
\[x_n^{p-1} \equiv 1 \Mod{p^n},\tag{9}\]
und hieraus folgt, dass diese \(p - 1\) Permutationen \(\alpha\) die Bedingung
\[\alpha^{p-1} = M_0\tag{10}\]
erfüllen. Sie bilden eine Gruppe \(\mathfrak{A}\), und wenn man für \((1, \alpha)\) eine primitive Wurzel der Primzahl \(p\) wählt, so ist diese Gruppe \(\mathfrak{A} = [\alpha]\). Bedeutet ferner \(A\) den Körper von \(\mathfrak{A}\), so folgt aus dem Satze VI (in \Go{de-P01-s5}{§ 5}), dass \((M, A) = p - 1\), also \(M\) ein endliches Multiplum von \(A\) ist.\Fn{In dem oben ausgeschlossenen Falle \(p = 2\) findet man leicht, dass es \Sp{zwei} endliche Permutationen von \(M\) giebt, nämlich die identische und eine andere, durch welche jede Einheitswurzel \(u_n\) in \(u_n^{-1}\) übergeht.}

Es ist nun auch nicht schwer, alle endlichen und unendlichen Divisoren des Körpers \(M\) aufzufinden und die zugehörigen, in \(\mathfrak{E}\) enthaltenen Identitätsgruppen zu bestimmen. Der Kürze wegen verzichten wir hierauf, und wir wollen nur noch zum Schlusse an einem Beispiele den oben versprochenen Nachweis liefern, dass nicht jede in \(\mathfrak{E}\) enthaltene Gruppe eine Identitätsgruppe ist, oder anders ausgedrückt, dass zwei verschiedene Gruppen denselben Körper haben können.

Wir bezeichnen mit \(g\) eine bestimmt gewählte primitive Wurzel aller Potenzen der (ungeraden) Primzahl \(p\) und definiren eine Permutation \(\beta\) unseres Körpers \(M\) durch die für jede natürliche Zahl \(n\) geltende Congruenz
\[(n, \beta) \equiv g \Mod{p^n},\]
wodurch die Existenz-Bedingung (4) erfüllt ist. Bedeutet \(\beta_n\) wieder den auf \(P_n\) bezüglichen Divisor von \(\beta\), so ist also
\[u_n\beta_n = u_n^g, u_n\beta_n^r = u_n^{g^r},\]
und da die Potenzen
\[g, g^2, g^3 \ldots g^{\varphi(p^n)}\] \NFolio{P01}{17}nach dem Modul \(p^n\) ein vollständiges System incongruenter, durch \(p\) nicht theilbarer Zahlen bilden, so erschöpfen die Potenzen
\[\beta_n, \beta_n^2, \beta_n^3 \ldots \beta_n^{\varphi(p^n)}\]
\Sp{alle} Permutationen des endlichen Körpers \(P_n\); mithin muss nach einem bekannten Satze (oder nach II in \Go{de-P01-s2}{§ 2}) jede in \(P_n\) enthaltene Zahl \(t\), welche der Bedingung \(t\beta = t\), also auch den Bedingungen \(t\beta^r = t\) genügt, \Sp{rational} sein, also dem Körper \(R\) angehören. Wir kehren nun zu der Permutation \(\beta\) des Körpers \(M\) zurück, betrachten die aus allen Potenzen von \(\beta\) bestehende Gruppe \(\mathfrak{B} = [\beta]\) und suchen deren Körper, d. h. den Inbegriff \(B\) aller zu \(\mathfrak{B}\) einwerthigen Zahlen \(t\) des Körpers \(M\); diese Einwerthigkeit wird schon vollständig durch die Forderung \(t\beta = t\) ausgedrückt, weil hieraus auch \(t\beta^{-1} = t\) und allgemein \(t\beta^r = t\) folgt. Da nun, wie früher bemerkt, jede Zahl \(t\) des unendlichen Körpers \(M\) gewiss auch einem endlichen Körper \(P_n\) angehört, woraus \(t\beta = t\beta_n\) folgt, so muss \(t\) auch der Bedingung \(t\beta_n = t\) genügen und folglich rational sein, mithin ist \(B = R\). Andererseits leuchtet aber ein, dass die Identitätsgruppe von \(R\), d. h. der Inbegriff aller auf \(M\) bezüglichen Multipla der identischen Permutation \(R_0\) die volle Gruppe \(\mathfrak{E}\) aller Permutationen \(\varepsilon\) von \(M\), und dass \(R\) der Körper dieser Gruppe \(\mathfrak{E}\) ist, weil jede zu \(\mathfrak{E}\) einwerthige Zahl auch einwerthig zu \(\mathfrak{B}\) sein muss. Dass endlich die in \(\mathfrak{E}\) enthaltene Gruppe \(\mathfrak{B}\) \Sp{verschieden} von \(\mathfrak{E}\) ist, ergiebt sich schon daraus, dass von den oben gefundenen \(p - 1\) endlichen Permutationen \(\alpha\) nur eine einzige, nämlich die identische Permutation \(M_0\) in \(\mathfrak{B}\) enthalten ist. Also haben die beiden verschiedenen Gruppen \(\mathfrak{B}\) und \(\mathfrak{E}\) denselben Körper \(R\), w. z. b. w.

\selectlanguage{german}\frenchspacing
\UnitStart{N91}{1}{after 1901. Zusatz zur Abhandlung von 1901}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), p.~291}
\ChapTitle{\Ours{Zusatz zu der Abhandlung von 1901}}
\NFolio{N91}{291}\Head{\SecMark{N91-h2861}{Bestimmung der Divisoren von M und ihrer Identitätsgruppen}Bestimmung der Divisoren von \(M\) und ihrer Identitätsgruppen.}
Wir suchen jetzt alle Divisoren \(D\) von \(M\). Enthält \(D\) eine Zahl \(\mu\) vom Exponenten \(p^s\) (wo \(s\geqq 1\))\Fn{Jede Zahl \(\mu\) in \(M\) hat einen bestimmten Exponenten \(p^s\), d. h. sie ist in \(P_s\), aber nicht in \(P_{s-1}\) enthalten.}, so ist \(D\) als Multiplum von \(R(\mu)=A_s\cdot Q_e\)\Fn{Bezeichnet man, wenn \(e\) jeden Divisor von \(p-1=e\cdot f\) bedeutet, mit \(Q_e\) den in \(P_1\) enthaltenen Körper vom Grade \(e\), so sind \Sp{alle endlichen} Körper, die in \(M\) enthalten sind, von der Form \[A_s\cdot Q_e\quad [s=1,2,\cdots],\] wo \(A_s\) der Durchschnitt des Körpers \(A\) mit \(P_s\) ist.} auch Multiplum von \(A_s\). \Sp{Gibt} es daher in \(D\) Zahlen \(\mu\), deren Exponent \(p^s\) \Sp{jeden gegebenen Wert übertrifft}, so ist \(D\) gemeinsames Multiplum \Sp{aller} \(A_s\) und folglich auch ein Multiplum von \(A\), mithin
\[\begin{aligned}(M,A)&=(M,D)\cdot(D,A)=p-1,\\(D,A)&=e,\quad (M,D)=f;\quad p-1=e\cdot f\end{aligned}\]
und folglich (leicht)
\[D=A\cdot Q_e.\]

\Sp{Im entgegengesetzten Fall} ist \(D\) kein Multiplum von \(A\); dann gibt es eine Zahl \(s\) von der Art, daß \(A_s\) Divisor von \(D\), aber \(A_{s+1}\) \Sp{nicht} Divisor von \(D\) ist; mithin sind die Exponenten aller in \(D\) enthaltenen Zahlen \(\leqq p^s\), d. h. \(D\) ist Divisor von \(P_s=A_s\cdot P_1\), also \(D\) ein endlicher Körper,
\[D=A_s\cdot Q_e.\quad \text{[Im Falle }s=0\text{ ist }D=R.]\]

\Head{\SecMark{N91-h2864}{Identitätsgruppen der Unterkörper von M}Identitätsgruppen der Unterkörper von \(M\).}
\begingroup\predisplaypenalty=10000\noindent \[\text{Körper }M_{s,e}=A_s\cdot Q_e;\quad p-1=e\cdot f.\]\par\endgroup

Identitätsgruppe \(\mathfrak{E}_{s,e}\): Alle Permutationen \(\varepsilon\) von \(M\), die Multipla der identischen Permutation von \(A_s\cdot Q_e\) sind.
\[\begin{aligned}u_n\varepsilon=u_n^{(n,\varepsilon)};\quad &(n,\varepsilon)\equiv(1,\varepsilon)^{p^{n-1}}\Mod{p^n},\\&(s,\varepsilon)^f\equiv 1\Mod{p^s}.\end{aligned}\]
\[\text{Körper }A\cdot Q_e;\quad \text{Identitätsgruppe }\mathfrak{E}_{\infty,e}:\]
\[\begin{gathered}u_n\varepsilon=u_n^{(n,\varepsilon)};\quad (n,\varepsilon)\equiv(1,\varepsilon)^{p^{n-1}}\Mod{p^n},\\(1,\varepsilon)^f\equiv 1\Mod{p}.\end{gathered}\]

\selectlanguage{german}\frenchspacing
\UnitStart{L01}{1}{1901b. Gauss in seiner Vorlesung}{1}
\Source{\emph{Festschrift zur Feier des hundertfünfzigjährigen Bestehens der Königlichen Gesellschaft der Wissenschaften zu Göttingen}, Beiträge zur Gelehrtengeschichte Göttingens (Berlin: Weidmann, 1901), pp.~45–59}
\NFolio{L01}{45}\ChapTitle{Gauss in seiner Vorlesung über die Methode der kleinsten Quadrate.}
\Center{\Sp{Erinnerungen}}
\Center{von \Name{R. Dedekind}.}
\Center{Hierzu ein Portrait von Gauss aus dem Jahre 1840.}
\noindent \NFolio{L01}{47}Als geborener Braunschweiger habe ich schon früh von Gauss sprechen hören, und ich glaubte gern an seine Grösse, ohne zu wissen, worin sie bestand. Um so tieferen Eindruck machte es auf mich, als ich zuerst von seiner geometrischen Darstellung der imaginären oder, wie man zu jener Zeit wohl noch sagte, der unmöglichen Grössen hörte. Ich war damals als Student auf dem Collegium Carolinum (der heutigen technischen Hochschule) ein wenig in die höhere Mathematik eingedrungen, und bald darauf, als Gauss im Juli 1849 sein 50jähriges Doctor-Jubiläum feierte, sandte unser Lehrkörper einen von dem geistreichen Philologen Petri verfassten Glückwunsch an ihn, worin mir der Passus, er habe das Unmögliche möglich gemacht, ganz besonders gefiel. Zu Ostern 1850 kam ich nach Göttingen, und hier wuchs mein Verständniss schon etwas mehr, als ich im Seminar durch eine kurze, aber sehr interessante Vorlesung von Stern in die Elemente der Zahlentheorie eingeführt wurde und den Reciprocitätssatz kennen lernte. Auf meinen Wegen nach oder von der Sternwarte, wo ich eine Vorlesung des trefflichen Professors Goldschmidt über populäre Astronomie hörte, begegnete ich zuweilen Gauss und erfreute mich des Anblicks seiner stattlichen, Ehrfurcht gebietenden Erscheinung, und sehr oft sah ich ihn in grösster Nähe auf seinem festen Platze im Litterarischen Museum, das er regelmässig besuchte, um Zeitungen zu lesen.

Zu Anfang des folgenden Wintersemesters hielt ich mich für reif, seine Vorlesung über die Methode der kleinsten Quadrate zu hören, und so betrat ich, mit dem Testirbuch ausgerüstet und nicht ohne Herzklopfen, zum ersten Male sein Wohnzimmer, wo ich ihn an seinem Schreibtisch sitzend fand. Meine Meldung schien ihn wenig zu erfreuen, ich hatte auch wohl gehört, dass er sich ungern entschloss, Vorlesungen zu halten; nachdem er seinen Namen in das Buch eingetragen hatte, sagte er nach kurzem Schweigen: „Sie wissen \NFolio{L01}{48}vielleicht, dass es immer sehr zweifelhaft ist, ob meine Vorlesungen zu Stande kommen; wo wohnen Sie? bei dem Barbier Vogel? Nun, das trifft sich ja glücklich, denn der ist auch mein Barbier, durch ihn werde ich Sie benachrichtigen.“

Einige Tage darauf trat dann Vogel, eine stadtbekannte Persönlichkeit, ganz erfüllt von der Wichtigkeit seiner Mission bei mir ein, um zu bestellen, dass sich noch mehrere Zuhörer gemeldet hätten, und dass Herr Geh. Hofrath Gauss die Vorlesung halten würde.

Wir waren neun Studenten, von denen ich A. Ritter (später Professor der Mechanik in Hannover und Aachen) und Moritz Cantor (später Professor in Heidelberg) nach und nach näher kennen lernte; wir alle kamen sehr regelmässig, es hat wohl selten einer von uns gefehlt, obgleich der Weg nach der Sternwarte im Winter bisweilen nicht angenehm war. Das Auditorium war durch ein Vorzimmer von Gauss' Arbeitszimmer getrennt und ziemlich klein. Wir sassen an einem Tisch, dessen Längsseiten für je drei, aber nicht für vier Personen bequemen Platz darboten. Der Thür gegenüber am oberen Ende sass Gauss in mässiger Entfernung vom Tische, und wenn wir vollzählig waren, so mussten zwei von uns, die zuletzt kamen, ganz in seine Nähe rücken und ihr Heft auf den Schooss nehmen. Gauss trug ein leichtes schwarzes Käppchen, einen ziemlich langen braunen Gehrock, graue Beinkleider; er sass meist in bequemer Haltung, etwas gebeugt vor sich niedersehend, mit über dem Leib gefalteten Händen. Er sprach ganz frei, sehr deutlich, einfach und schlicht; wenn er aber einen neuen Gesichtspunkt hervorheben wollte, wobei er ein besonders charakteristisches Wort gebrauchte, so erhob er wohl plötzlich den Kopf, wandte sich zu einem seiner Nachbaren und blickte ihn während der nachdrücklichen Rede ernst mit seinen schönen, durchdringenden blauen Augen an. Das war unvergesslich. Seine Sprache war fast ganz dialektfrei, nur bisweilen kamen Anklänge an unsere stadt-braunschweigische Mundart; beim Zählen z. B., wobei er auch den Gebrauch der Finger nicht verschmähte, sagte er nicht eins, zwei, drei, sondern eine, zweie, dreie u. s. f., wie man es noch jetzt bei uns auf dem Markte hören kann. Ging er von einer principiellen Erörterung zur Entwicklung mathematischer Formeln über, so erhob er sich, und in stattlicher, ganz aufrechter Haltung schrieb er an einer neben ihm stehenden Tafel mit der ihm eigenen schönen Handschrift, wobei es ihm immer durch Sparsamkeit und zweckmässige Anordnung gelang, mit dem ziemlich kleinen Raume auszukommen. Für die Zahlenbeispiele, auf deren sorgfältige Durchführung \NFolio{L01}{49}er besonderen Werth legte, brachte er die erforderlichen Data auf kleinen Zetteln mit.

Indem ich nun zu dem Inhalt der (wöchentlich dreistündigen) Vorlesung übergehe, beziehe ich mich auf einen Brief von Gauss an Schumacher aus dem Jahre 1844, welcher im Band VIII von Gauss' Werken (S. 147--148) abgedruckt ist; er berichtet dort, dass seine Vorlesung aus drei Theilen besteht, von denen der erste eine nur auf Principien der Zweckmässigkeit basirte Begründungsart und die eigentliche praktische Anwendung der Methode der kleinsten Quadrate giebt, während der zweite und dritte Theil die beiden wesentlich verschiedenen Begründungsarten der Methode durch die Wahrscheinlichkeitsrechnung behandelt, wie sie in der Theoria motus corporum coelestium und in der Theoria combinationis observationum dargestellt sind. Denselben Weg schlug Gauss auch zu meiner Zeit ein, und ich möchte hier Einiges aus dem ersten Theile mittheilen, was, wie ich glaube, weniger bekannt ist als der Inhalt der anderen Theile; freilich kann ich es auch hierbei nicht vermeiden, sehr bekannte Dinge mit einzuflechten. Den Zweck der Methode der kleinsten Quadrate und ihre elementare Begründung stellte Gauss ungefähr so dar.

Es liegt eine Reihe von Beobachtungen (Messungen) vor, die dazu dienen sollen, gewisse unbekannte Grössen \(x\), \(y\), \(z \ldots\) zahlenmässig zu bestimmen; die unmittelbaren Gegenstände dieser Beobachtungen können diese Unbekannten selbst, allgemeiner aber gewisse Functionen von ihnen sein, d. h. Grössen \(V\), \(V'\), \(V'' \ldots\), welche sich streng berechnen lassen würden, wenn die Werthe von \(x\), \(y\), \(z \ldots\) schon bekannt wären. Werden nun für diese Functionen durch unmittelbare Beobachtungen die Werthe \(M\), \(M'\), \(M'' \ldots\) gefunden, so erhält man ein entsprechendes System von sogenannten Beobachtungsgleichungen \(V = M\), \(V' = M'\), \(V'' = M'' \ldots\), aus denen die unbekannten Elemente \(x\), \(y\), \(z \ldots\) ermittelt werden sollen; dies ist natürlich nur dann möglich, wenn die Anzahl der Beobachtungen mindestens eben so gross ist, wie die der unbekannten Elemente. Da aber alle unsere Messungen nur einen begrenzten Genauigkeitsgrad besitzen, also Fehlern unterworfen sind, so sucht man deren schädlichen Einfluss durch Vermehrung der Anzahl der Beobachtungen zu bekämpfen, und dann fragt sich, wie soll man ein solches, mit unbekannten Fehlern \(M - V\), \(M' - V'\), \(M'' - V'' \ldots\) behaftetes, überzähliges System von Beobachtungsgleichungen \(V = M\), \(V' = M'\), \(V'' = M'' \ldots\) behandeln, um die unvermeidlichen Widersprüche zwischen ihnen auszugleichen und so die plausibelsten Werthe der unbekannten Elemente \(x\).\Sic{d063} \(y\), \(z \ldots\) \NFolio{L01}{50}zu finden? Hierbei wird vorausgesetzt, dass diese Beobachtungen gleiche Zuverlässigkeit besitzen, d. h., dass wir keinen Grund haben, einer von ihnen grösseres Zutrauen zu schenken als den übrigen. Macht man eine bestimmte Hypothese über die Werthe \(x\), \(y\), \(z \ldots\) und berechnet daraus die entsprechenden Werthe der Functionen \(V\), \(V'\), \(V'' \ldots\), so erhält man ein entsprechendes System von Fehlern \(M - V\), \(M' - V'\), \(M'' - V'' \ldots\), aber es fragt sich, welchen Maassstab soll man zu Grunde legen, um nach Beschaffenheit dieser Fehler einer solchen Hypothese den Vorzug vor einer anderen zuzuerkennen?

Hier könnte man, da die Beobachtungen wegen ihrer gleichen Zuverlässigkeit eine gleichmässige Behandlung verdienen, zunächst an die algebraische Summe der Fehler denken, um nach ihrer Kleinheit die Brauchbarkeit einer Hypothese zu beurtheilen, und dies würde geradezu dahin führen, die Hypothese für die beste zu erklären, für welche diese Summe gleich Null wird. Allein man sieht sofort, dass dies nicht als allgemeines Princip gelten kann, weil, sobald die Anzahl der unbekannten Elemente mindestens gleich zwei ist, unendlich viele verschiedene Hypothesen dieser Forderung genügen würden, und ausserdem würde eine Hypothese, bei welcher grosse Fehler durch die entgegengesetzten Vorzeichen sich in der Summe aufheben, für ebenso gut gelten, als eine andere, in welcher die einzelnen Fehler absolut genommen kleiner sind.

Dies kann uns veranlassen, nur die absoluten Werthe der Fehler zu betrachten und die Hypothese für die beste zu erklären, für welche deren Summe so klein wie möglich ausfällt. Allein auch gegen dieses Princip lassen sich mehrere triftige Einwände erheben, nämlich:

a) Es verstösst gegen den mathematischen Sinn, dass hierbei die negativen Fehler auf andere Weise in die Rechnung eintreten sollen als die positiven.

b) Die Behandlung wird bei einer grösseren Anzahl unbekannter Elemente \(x\), \(y\), \(z \ldots\) bald sehr verwickelt.

c) Selbst im einfachsten Falle, wo nur eine einzige unbekannte Grösse auftritt, und diese zugleich der unmittelbare Gegenstand der sämmtlichen Beobachtungen ist, führt dieses Princip zu Resultaten, denen wir unseren Beifall nicht schenken können. Hätte man z. B. vier Beobachtungen \(x = 900\), \(x = 903\), \(x = 917\), \(x = 921\) gemacht, so würde jeder zwischen 903 und 917 liegende Werth \(x\) für gleich brauchbar gelten müssen, weil für alle diese Werthe \(x\) die Summe der absoluten Fehler denselben kleinsten Werth \((x - 900) + (x - 903) + (917 - x) + (921 - x) = 35\) erhalten würde; dieselbe Erscheinung tritt immer auf, \NFolio{L01}{51}wenn die Anzahl der Beobachtungen gerade ist, während bei einer ungeraden Anzahl immer der in der Mitte liegende Werth \(x\) für den besten gelten müsste, so dass die übrigen Beobachtungen auch hier gar keinen Einfluss auf die Bestimmung von \(x\) ausüben würden.

d) Von besonderem Gewicht ist endlich der Einwand, dass nach diesem Princip bei einer grösseren Anzahl von Beobachtungen ein grosser Fehler keinen stärkeren Einfluss auf das Resultat ausüben würde, als eine Reihe kleiner Fehler, deren absolute Werthe dieselbe Summe besitzen, während doch die Hypothese, welcher die letztere Erscheinung entspricht, nach unserem Gefühl gewiss den Vorzug vor der ersteren verdient.

Aus allen diesen Gründen ist dieses Princip zu verwerfen, und wir müssen einen anderen Maassstab suchen, durch welchen diese Mängel beseitigt werden, zumal die Wahl dieses Maassstabes ganz unserer Willkür überlassen ist. Hierzu führt uns von selbst der letztgenannte Einwand; die Rücksicht darauf, dass ein Fehler, welcher \(a\)-mal so gross ist als ein Fehler, der \(a\)-mal vorkommt, stärker ins Gewicht fallen muss, als diese \(a\) einzelnen Fehler, veranlasst uns, statt der Fehler selbst ihre \Sp{Quadrate} zu nehmen und die Brauchbarkeit einer Hypothese nach der Kleinheit der ihr entsprechenden Summe der Fehlerquadrate zu schätzen. So gewinnen wir den Grundsatz der sogenannten \Sp{Methode der kleinsten Quadrate}, nach welchem diejenige Hypothese über die Werthe der unbekannten Grössen \(x\), \(y\), \(z \ldots\) als die beste gelten soll, für welche die Summe der Fehlerquadrate so klein wie möglich wird. Durch die Wahl dieses Maassstabes weichen wir den obigen Einwänden a und d aus, ebenso gestaltet sich der unter b erwähnte Uebelstand weit besser, und die unter c bemerkte Erscheinung wird ganz unmöglich. Wollte man, um den Einwand d zu beseitigen, eine noch höhere Potenz der Fehler einführen, so müsste dieselbe jedenfalls eine paare sein, um dem ersten Vorwurfe zu begegnen; aber dann werden die Rechnungen so ausserordentlich verwickelt, dass diese Behandlung die Mühe nicht lohnen würde.

Nach dieser sehr einleuchtenden, nur auf Principien der Zweckmässigkeit beruhenden Begründung der Methode ging Gauss sofort zur Bildung der sogenannten Normalgleichungen über, die durch partielle Differentiation der Summe
\[\Omega = (V - M)^2 + (V' - M')^2 + (V'' - M'')^2 + \ldots\]
der Fehlerquadrate in Bezug auf jede der unbekannten Grössen \(x\), \(y\), \(z \ldots\) gewonnen werden. Der Kürze wegen will ich hier
\NFolio{L01}{52}\[d\Omega = 2(Xdx + Ydy + Zdz + \ldots)\]
setzen, dann giebt die Forderung des Minimums von \(\Omega\) die auf \(x\), \(y\), \(z \ldots\) bezüglichen Normalgleichungen
\[X = 0,\quad Y = 0,\quad Z = 0 \ldots,\]
die von Gauss vollständig entwickelt dargestellt wurden.

Der zunächst behandelte und wichtigste Hauptfall ist der, wo die Grössen \(V\), \(V'\), \(V', \ldots\)\Sic{d064}, also auch \(X\), \(Y\), \(Z \ldots\) \Sp{lineare} Functionen von \(x\), \(y\), \(z \ldots\) sind. Zuerst wurde natürlich der specielle Fall vorgeführt, wo eine einzige unbekannte Grösse \(x\) durch wiederholte unmittelbare Messungen bestimmt werden soll, und wo die entsprechende Normalgleichung zu der altbekannten Regel des arithmetischen Mittels führt. Ein dazu gehöriges Zahlenbeispiel --- Bestimmung der Polhöhe von Lauenburg aus 11 Beobachtungen --- benutzte Gauss, um uns auf gewisse Rechnungsvortheile aufmerksam zu machen. Da alle beobachteten Werthe natürlich dieselbe Anzahl 53 der Grade aufwiesen und erst in den Minuten zwischen 21 und 22 schwankten, so wäre es ja thöricht, bei der Bildung des arithmetischen Mittels diese, so weit mit einander übereinstimmenden Werthe wirklich zu addiren und ihre Summe nachher durch ihre Anzahl zu dividiren; statt dessen ist es offenbar vortheilhafter, etwa \(53^\circ 21'\) oder \(53^\circ 22'\) als genäherten Werth von \(x\) anzusehen, also \(x = 53^\circ 21' + t''\) oder \(x = 53^\circ 22' + u''\) zu setzen, und nur das arithmetische Mittel dieser Correctionen \(t\) oder \(u\) in Sekunden zu berechnen. Das war freilich sehr einleuchtend, aber Gauss verschmähte es nicht, eine solche scheinbare Kleinigkeit hervorzuheben, weil in ihr der Keim eines allgemeinen Princips enthalten war, und ebenso verfuhr er in den folgenden Aufgaben mit einer oder mehreren Unbekannten; immer wurde die allgemeine Regel an bestimmten Zahlenbeispielen durchgeführt, die zu ähnlichen Bemerkungen Veranlassung gaben. Von allen diesen Aufgaben glaube ich hier die letzte (fünfte) mittheilen zu dürfen, weil sie wohl auch heute noch einiges Interesse darbietet.

Es handelt sich um die als nahezu gleich zuverlässig anzusehenden Messungen der Höhendifferenzen (in Metern) von den folgenden fünf Punkten: \(P\) (Boden der Göttinger Sternwarte), \(Q\) (Meridianzeichen der Wehnder Papiermühle), \(R\) (Fläche des Postamentes auf dem Hohenhagen), \(S\) (östlicher Abhang des Hils, eine Viertelstunde von Ammensen), \(T\) (Brocken, Marmorplatte des vormaligen, im Hause gelegenen Thurms). Bedeuten diese Zeichen zugleich die Höhen der entsprechenden Punkte, so liegen folgende sieben Beobachtungen vor:
\NFolio{L01}{53}\[\begin{array}{rcrcr} Q & = & P & + & 64{,}334 \\ R & = & P & + & 349{,}366 \\ R & = & Q & + & 283{,}596 \\ S & = & Q & + & 206{,}580 \\ S & = & R & - & 76{,}108 \\ T & = & R & + & 648{,}427 \\ T & = & S & + & 719{,}612 \end{array}\]

In diesen Gleichungen treten thatsächlich nur vier Unbekannte auf, nämlich die relativen Höhen \(Q - P\), \(R - P\), \(S - P\), \(T - P\) über Göttingen; denn absolute Höhen können natürlich hieraus nicht gefunden werden. Nun wird man sich zunächst durch geschickte Combinationen genäherte Werthe für diese Unbekannten verschaffen und hierauf
\[\begin{array}{rcrcrcr} Q & = & P & + & 64{,}334 & + & q \\ R & = & P & + & 348{,}648 & + & r \\ S & = & P & + & 271{,}727 & + & s \\ T & = & P & + & 994{,}207 & + & t \end{array}\]
setzen, wo \(q\), \(r\), \(s\), \(t\) die Correctionen dieser Näherungswerthe bedeuten. Führt man sie als neue Unbekannte ein und drückt sie in Millimetern aus, so nehmen die obigen sieben Beobachtungsgleichungen folgende Form an:
\[\begin{array}{rrcrcrcr} & 0 & + & q & & & = & 0 \\ - & 718 & + & r & & & = & 0 \\ + & 718 & - & q & + & r & = & 0 \\ + & 813 & - & q & + & s & = & 0 \\ - & 813 & - & r & + & s & = & 0 \\ - & 2868 & - & r & + & t & = & 0 \\ + & 2868 & - & s & + & t & = & 0 \end{array}\]
und die vier Normalgleichungen lauten:
\[\begin{array}{rcrrcrcrcrcr} 0 & = & - & 1531 & + & 3q & - & r & - & s & & \\ 0 & = & + & 3681 & - & q & + & 4r & - & s & - & t \\ 0 & = & - & 2868 & - & q & - & r & + & 3s & - & t \\ 0 & = & & & & & - & r & - & s & + & 2t \end{array}\]

Nach einigen Bemerkungen über die direkte Auflösung dieser Gleichungen durch zweckmässige Anordnung der successiven Eliminationen theilte uns Gauss eine indirekte Auflösungsmethode mit, einen Kunstgriff, durch den man sich die beschwerliche Eliminationsarbeit, \NFolio{L01}{54}wie er sagte, oft erleichtern könne. Derselbe besteht wesentlich darin, die constanten Glieder durch fortgesetzte Substitutionen auf immer kleinere absolute Werthe herabzudrücken, und dieser Process beginnt in unserem Beispiele auf folgende Weise. Ignorirt man in der zweiten Gleichung, welche das grösste constante Glied (3681) enthält, die Unbekannten \(q\), \(s\), \(t\) neben dem Gliede \(4r\), welches den grössten Coefficienten (4) hat, und vernachlässigt Bruchtheile, so erhält man für \(r\) den Werth \(-920\); man betrachtet ihn als eine Annäherung und führt eine Correction \(r'\) als neue Unbekannte ein, indem man \(r = -920 + r'\) setzt; die unbekannten Glieder werden hierdurch nur insofern berührt, dass \(r'\) an Stelle von \(r\) tritt, während die constanten Glieder in \(-611\), \(+1\), \(-1948\), \(+920\) übergehen. Indem man nach derselben Regel fortfährt, wird man in der dritten Gleichung die Unbekannten \(q\), \(r'\), \(t\) ignoriren und \(s = +649 + s'\) setzen, wodurch die constanten Glieder in \(-1260\), \(-648\), \(-1\), \(+271\) übergehen. Offenbar kommt es immer nur darauf an, die neue Substitution zu notiren, wobei man die Accente der neuen Unbekannten füglich unterdrücken darf, und die neuen Werthe der constanten Glieder zu berechnen; den ganzen Mechanismus kann man in leicht verständlicher Weise durch eine Tabelle darstellen, deren Anfang hier folgen mag:
\[\begin{array}{r|r|r|r|r|r} & r & s & q & r & s \\ & -920 & +649 & +420 & +267 & +229 \\ \hline\hline -1531 & -611 & -1260 & 0 & -267 & -496 \\ \hline +3681 & +1 & -648 & -1068 & 0 & -229 \\ \hline -2868 & -1948 & -1 & -421 & -688 & -1 \\ \hline 0 & +920 & +271 & +271 & +4 & -225 \end{array}\]

Hat man 73 solche Operationen gemacht, so sind die constanten Theile so klein geworden, dass sie durch eine neue Substitution nicht mehr vermindert werden können, und es genügt dann, jede der ursprünglichen Unbekannten durch Addition ihrer successiven Näherungswerthe zu berechnen:
\[\begin{aligned} q & = +420 \ldots \\ r & = -920 + 267 \ldots \\ s & = +649 + 229 \ldots \\ t & = \ldots \end{aligned}\]

\NFolio{L01}{55}Noch viel kürzer wird die Arbeit, wenn man mit diesem Kunstgriff einen zweiten verbindet, welcher in Folgendem besteht. Man führt noch eine neue Unbekannte \(p\) ein, indem man den Anfangspunkt verlegt und \(q\), \(r\), \(s\), \(t\) durch \(q - p\), \(r - p\), \(s - p\), \(t - p\) ersetzt; behandelt man die hierdurch umgeformten Beobachtungsgleichungen wieder nach der Methode der kleinsten Quadrate, so erhält man die folgenden fünf Normalgleichungen:
\[\begin{array}{rcrrcrcrcrcrcr} 0 & = & + & 718 & + & 2p & - & q & - & r & & & & \\ 0 & = & - & 1531 & - & p & + & 3q & - & r & - & s & & \\ 0 & = & + & 3681 & - & p & - & q & + & 4r & - & s & - & t \\ 0 & = & - & 2868 & & & - & q & - & r & + & 3s & - & t \\ 0 & = & & & & & & & - & r & - & s & + & 2t, \end{array}\]
von denen die vier letzten in die früheren übergehen, wenn \(p = 0\) gesetzt wird. Sie haben zwei merkwürdige Eigenschaften, deren Grund man leicht erkennt: erstens ist die Summe der constanten Glieder, und ebenso die Summe der Coefficienten jeder einzelnen Unbekannten gleich Null, und zweitens ist auch die Summe der Coefficienten aller Unbekannten in jeder einzelnen Gleichung gleich Null. Zufolge der ersten Eigenschaft ist jede Gleichung eine identische Folge der vier anderen, und es ist daher unmöglich, bestimmte Werthe der fünf Unbekannten aus ihnen abzuleiten. Wendet man aber die oben beschriebene indirekte Auflösungsmethode an, so wird man finden, dass dieselbe jetzt viel schneller zum Abschluss kommt, und ausserdem ergiebt sich aus dem Umstande, dass die Summe der constanten Glieder stets gleich Null bleiben muss, eine überaus angenehme Controlle der fortlaufenden Rechnung, deren Anfang wieder durch die folgende Tabelle dargestellt werden mag:
\[\begin{array}{r|r|r|r|r} & r & s & p & q \\ & -920 & +649 & -819 & +147 \\ \hline\hline +718 & +1638 & +1638 & 0 & -147 \\ \hline -1531 & -611 & -1260 & -441 & 0 \\ \hline +3681 & +1 & -648 & +171 & +24 \\ \hline -2868 & -1948 & -1 & -1 & -148 \\ \hline 0 & +920 & +271 & +271 & +271 \end{array}\]

Nach etwa 20 Operationen schliesst diese Rechnung ab und liefert bestimmte Werthe der fünf Unbekannten, aus denen sich schliesslich \NFolio{L01}{56}die eigentlichen Unbekannten \(q - p\), \(r - p\), \(s - p\), \(t - p\) ergeben. In der Vorlesung wurden natürlich nur die ersten Schritte dieses wie des früheren Processes wirklich ausgeführt. Ueber die Vorzüge und Nachtheile dieser indirekten Auflösungsmethode gegenüber der gewöhnlichen durch successive Elimination der Unbekannten muss ich mich jeder Bemerkung enthalten; es genügt mir, durch die Mittheilung dieses Beispiels wieder darauf hinzuweisen, wie unablässig Gauss bemüht war, auch bei dem praktischen Rechnen sinnreiche Kunstgriffe zu erfinden.~---

Hierauf folgte die Behandlung des Falles, wo die Beobachtungsgleichungen \(V = M \ldots\) die Unbekannten nicht mehr, wie bisher, in linearer Form enthalten. Die Einführung genäherter Werthe, welche früher nur als ein die Zahlenrechnungen vereinfachender Kunstgriff auftrat, wird hier zu dem Princip ausgebildet, durch welches dieser Fall auf den früheren der linearen Gleichungen zurückzuführen ist, indem man die kleinen Correctionen als neue Unbekannte behandelt und deren Producte bei der Entwickelung nach dem Satze von Taylor vernachlässigt. Als Beispiel diente die Pothenot'sche Aufgabe in der praktischen Geometrie, speciell die Ortsbestimmung von Rosdorf bei Göttingen aus sechs Einschnitten.~---

Nun ging Gauss zu einer ebenfalls elementar gehaltenen Entwickelung des Begriffes der \Sp{Präcision} einer Beobachtungsmethode über. Wenn die vorliegenden Beobachtungen \(V = M\), \(V' = M' \ldots\) nicht mehr, wie bisher vorausgesetzt wurde, gleiche Zuverlässigkeit besitzen, so muss man sie als auf verschiedene Maassstäbe bezogen ansehen und jede Gleichung mit einem entsprechenden, die gleiche Zuverlässigkeit wiederherstellenden Coefficienten \(k\) multipliciren. Die hieraus nach der Methode der kleinsten Quadrate abgeleiteten Normalgleichungen enthalten diese (relativen) \Sp{Präcisionen} \(k\) nur in ihren Quadraten, und diese heissen die entsprechenden \Sp{Gewichte} \(p\) der Beobachtungen.

Diese Betrachtung giebt zugleich ein Mittel an die Hand, die Zuverlässigkeit der durch die Methode der kleinsten Quadrate gewonnenen Resultate im Vergleich mit der Zuverlässigkeit der gegebenen Beobachtungen zu bestimmen. Das Princip, auf welches sich diese Ableitung gründet, ist das der \Sp{Consequenz}. Man denkt sich zu der ursprünglich vorhandenen Gruppe von Beobachtungen, die wieder als gleich zuverlässig vorausgesetzt werden, und deren Präcision \(= 1\) angenommen wird, eine beliebige Anzahl anderer Beobachtungen von derselben Präcision hinzu, wodurch die zuerst gefundenen \NFolio{L01}{57}plausibelsten Werthe der Unbekannten \(x\), \(y\), \(z \ldots\) in andere Werthe übergehen werden. Um diese zu finden, kann man nun zwei verschiedene Wege einschlagen, welche aber nothwendig zu denselben Resultaten führen müssen. Der erste Weg besteht darin, dass man nach der Methode der kleinsten Quadrate sämtliche Beobachtungsgleichungen beider Gruppen gleichzeitig behandelt, der zweite darin, dass man die allein aus der ersten Gruppe (der wirklich gegebenen Beobachtungen) abgeleiteten Resultate mit gewissen, noch unbestimmt gelassenen Präcisions-Coefficienten \(k\) multiplicirt und hierauf mit der zweiten, hinzugedachten Gruppe von Beobachtungen combinirt. Durch die Forderung, dass die auf diesen beiden verschiedenen Wegen erhaltenen Schlussresultate mit einander übereinstimmen müssen, ergeben sich dann die Werthe der Präcisionen \(k\) und ihrer Quadrate, der Gewichte \(p\).

Diese allgemeine Anleitung zur Gewichtsbestimmung der durch die Methode der kleinsten Quadrate gewonnenen Resultate wurde zunächst an den einfachsten Fällen durchgeführt, wo die (immer als linear vorausgesetzten) Beobachtungsgleichungen nur eine Unbekannte enthalten. Um aber für eine beliebige Anzahl \(n\) von Unbekannten \(x\), \(y \ldots\), deren \Sp{letzte} \(z\) sein möge, die Regel allgemein auszudrücken (wobei die uns damals noch wenig geläufige Sprache der Determinanten-Theorie gänzlich vermieden wurde), beschrieb Gauss zunächst ein Verfahren zur Auflösung der auf \(x\), \(y \ldots z\) bezüglichen Normalgleichungen \(X = 0\), \(Y = 0 \ldots Z = 0\), welches er mit dem Namen der \Sp{rechten} Elimination belegte (vergl. Disquisitiones circa elementa elliptica Palladis). Man eliminire die erste Unbekannte \(x\) aus allen \(n\) Gleichungen, indem man nur die erste, auf \(x\) bezügliche Normalgleichung \(X = 0\) mit geeigneten Coefficienten multiplicirt und von den folgenden, unveränderten Normalgleichungen abzieht, welche dadurch in \(Y' = 0 \ldots Z' = 0\) übergehen und frei von \(x\) sind; nun eliminire man ebenso die zweite Unbekannte \(y\) aus allen diesen \((n - 1)\) Gleichungen, indem man nur die erste Gleichung \(Y' = 0\) mit geeigneten Coefficienten multiplicirt und von allen folgenden abzieht; fährt man so fort, so gelangt man schliesslich zu einer Gleichung von der Form \(H(z - C) = 0\), in welcher nur noch die letzte Unbekannte \(z\) auftritt, und wo \(H\), \(C\) bekannte Werthe bedeuten, die sich aus dem Verlaufe dieser rechten Elimination mit Bestimmtheit ergeben. Die Auflösung der Normalgleichungen liefert also für \(z\) den plausibelsten Werth \(C\), und die Regel von Gauss besteht darin, dass der Coefficient \(H\) zugleich das \Sp{Gewicht} dieses Resultates \(z = C\) darstellt, d. h. also: \NFolio{L01}{58}In der Methode der kleinsten Quadrate wird das Gewicht jedes einzelnen Resultates für eine Unbekannte durch den Coefficienten dargestellt, welchen diese Unbekannte bei rechter Elimination in der letzten Gleichung erhält.

Bei dem Beweise dieses Satzes, den ich hier des Raumes wegen mit einer kleinen Aenderung der Bezeichnung wiedergebe, beschränkte sich Gauss auf den Fall von drei Unbekannten \(x\), \(y\), \(z\). Durch die rechte Elimination von \(x\), \(y\) werden offenbar zwei Coefficienten \(\alpha\), \(\beta\) gewonnen, welche bewirken, dass \Sp{identisch}
\[\alpha X + \beta Y + Z = H(z - C)\]
wird. Denkt man sich nun zu den wirklich vorhandenen \(m\) Beobachtungsgleichungen, denen die Normalgleichungen \(X = 0\), \(Y = 0\), \(Z = 0\) mit dem Resultate \(z = C\) entsprechen, noch eine Beobachtung \(z = D\) von derselben Präcision hinzu und schlägt den oben beschriebenen ersten Weg ein, bei welchem alle \((m + 1)\) Beobachtungen gleichzeitig behandelt werden, so bleiben offenbar die auf \(x\), \(y\) bezüglichen Normalgleichungen \(X = 0\), \(Y = 0\) ungeändert bestehen, während die dritte \(Z = 0\) in \(Z + (z - D) = 0\) übergeht; zufolge der obigen Identität ergiebt sich daher \(z\) jetzt aus der Gleichung
\[H(z - C) + (z - D) = 0.\]
Schlägt man aber den zweiten Weg ein, indem man das aus den \(m\) wirklich vorhandenen Beobachtungen durch die Methode der kleinsten Quadrate gewonnene Resultat \(z = C\) mit einer noch unbestimmten Präcision \(k\) multiplicirt und nun nach derselben Methode mit der hinzugedachten Beobachtung \(z = D\) combinirt, so erhält man, wenn das unbekannte Gewicht \(kk = p\) gesetzt wird, die einzige Normalgleichung
\[p(z - C) + (z - D) = 0,\]
und durch den Vergleich mit dem Resultate des ersten Weges folgt \(p = H\), w. z. b. w.

In nahem Zusammenhange mit der eben beschriebenen \Sp{rechten} Elimination steht die successive identische Umformung der Summe \(\Omega\) der Fehlerquadrate in eine Reihe von Quadraten linearer Functionen \(A\), \(B\), \(C \ldots\), die so gewählt werden, dass \(x\) nur in \(A\), \(y\) nur in \(A\) und \(B\), \(z\) nur in \(A\), \(B\), \(C\) u. s. f. auftritt. Der zuletzt verbleibende constante Bestandtheil stellt dann das Minimum von \(\Omega\) dar, und die plausibelsten Werthe der Unbekannten \(x\), \(y\), \(z \ldots\) ergeben sich aus den Gleichungen \(A = 0\), \(B = 0\), \(C = 0 \ldots\) in umgekehrter Folge.~---

\NFolio{L01}{59}Mit dieser Darstellung schloss Gauss am 24. Januar 1851 den ersten Theil seiner Vorlesung, durch den er uns mit dem Wesen der Methode der kleinsten Quadrate vollkommen vertraut gemacht hatte. Es folgte nun eine überaus klare und durch originelle Beispiele erläuterte Entwickelung der Grundbegriffe und der Hauptsätze der Wahrscheinlichkeitsrechnung, die als Einleitung zu der zweiten und dritten Begründungsart der Methode diente, worauf ich hier nicht mehr eingehen darf. Ich kann nur sagen, dass wir diesem ausgezeichneten Vortrage, in welchem auch einige Beispiele aus der Theorie der bestimmten Integrale behandelt wurden, mit immer steigendem Interesse gefolgt sind. Aber es schien uns auch, als ob Gauss selbst, der vorher wenig Neigung gezeigt hatte die Vorlesung zu halten, im Laufe derselben doch einige Freude an seiner Lehrthätigkeit empfand. So kam es am 13. März zum Schluss, Gauss erhob sich, wir alle mit ihm, und er entliess uns mit den freundlichen Abschiedsworten: „Es bleibt mir nur noch übrig, Ihnen zu danken für die grosse Regelmässigkeit und Aufmerksamkeit, mit der Sie meinem, doch wohl recht trocken zu nennenden Vortrage gefolgt sind.“ Seitdem ist nun ein halbes Jahrhundert verflossen, aber dieser angeblich trockene Vortrag steht mir unvergesslich in der Erinnerung als einer der schönsten, die ich je gehört habe.

\selectlanguage{german}\frenchspacing
\UnitStart{T05}{1}{1905. Trilineare Formen und Komposition}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 129 (1905), pp.~1–34}
\NFolio{T05}{1}\ChapTitle{Über binäre trilineare Formen und die Komposition der binären quadratischen Formen.}
\Center{Von Herrn \Name{R. Dedekind}.}
Bei der Besprechung der in lineare Faktoren zerlegbaren Formen, welche zu einem endlichen algebraischen Zahlkörper gehören, habe ich bemerkt, daß die drei Formen, deren eine durch eine bilineare Substitution in das Produkt der beiden anderen übergeht, im wesentlichen, d. h. abgesehen von konstanten Faktoren, umgekehrt durch diese Substitution bestimmt sind.\Fn{\Name{Dirichlet}s Vorlesungen über Zahlentheorie, vierte Auflage, \Go{de-V94-s182}{§ 182}, S. 586.} In dem einfachsten Falle der binären quadratischen Formen ist diese Tatsache zwar nicht ausdrücklich von \Name{Gauß} ausgesprochen, aber sie ist vollständig in der Schlußbemerkung des Art. 235 der Disquisitiones Arithmeticae enthalten, in welchem die Transformation einer Form in ein Produkt aus zwei Formen durch eine bilineare Substitution in der allgemeinsten Weise behandelt wird. Bei meinem ersten Studium dieser Untersuchung erregte die genannte Tatsache meine besondere Aufmerksamkeit, und ich erkannte bald, daß mit einer solchen gegebenen Substitution immer zwei andere Substitutionen und drei quadratische Formen von der Art verbunden sind, daß jede der drei Formen durch eine ihr entsprechende Substitution in das Produkt der beiden anderen Formen übergeht. Hat man sich hiervon überzeugt, was bei zweckmäßiger Wahl der Bezeichnung keine Schwierigkeit darbietet, so wird die Lösung des allgemeinen von \Name{Gauß} behandelten Problems in hohem Grade vereinfacht. Da dies noch nicht bekannt zu sein scheint, so wage ich es, meine Untersuchung zu veröffentlichen \NFolio{T05}{2}und dem Andenken an meinen großen Lehrer \Name{Dirichlet} zu widmen, der selbst eine Ehre darein gesetzt hat, durch eine Reihe von Abhandlungen das Verständnis des von ihm am höchsten bewunderten Werkes von \Name{Gauß} zu erleichtern.

\Head{\SecMark{T05-s1}{§ 1}§ 1.}
Wir betrachten im Folgenden drei Paare von unabhängigen Variabeln
\[(x_1, y_1), (x_2, y_2), (x_3, y_3)\]
und zwei Reihen von je vier willkürlichen Konstanten
\[\begin{aligned} \alpha&=\alpha_0, \alpha_1, \alpha_2, \alpha_3,\\ \beta&=\beta_0, \beta_1, \beta_2, \beta_3. \end{aligned}\]
Bedeutet \(r\), \(s\), \(t\), wie immer im folgenden, irgend eine Permutation der drei Indizes 1, 2, 3 (während der Index 0 ungeändert bleibt), so dürfen wir jeden aus den Variabeln und Konstanten gebildeten Ausdruck, der in bezug auf die beiden Indizes \(s\), \(t\) \emph{symmetrisch} ist, als eine durch den Index \(r\) bestimmte Größe ansehen und demgemäß bezeichnen. In diesem Sinne bilden wir drei binäre quadratische Formen \(F_1\), \(F_2\), \(F_3\) durch die gemeinsame Definition
\[\left\{\begin{aligned} F_r&=F_r(x_r, y_r)=A_r x_r^2+B_r x_r y_r+C_r y_r^2\\ &=(\beta_s x_r+\alpha_t y_r)(\beta_t x_r+\alpha_s y_r)-(\alpha_r x_r+\beta_0 y_r)(\alpha_0 x_r+\beta_r y_r), \end{aligned}\right. \tag{1.}\]
wo also
\[\left\{\begin{aligned} A_r&=\beta_s\beta_t-\alpha_0\alpha_r, \quad C_r=\alpha_s\alpha_t-\beta_0\beta_r,\\ B_r&=\alpha_s\beta_s+\alpha_t\beta_t-\alpha_r\beta_r-\alpha_0\beta_0. \end{aligned}\right. \tag{2.}\]

Wir wollen beweisen, \emph{daß diese drei Formen ein und dieselbe Diskriminante}
\[D=B_1^2-4A_1C_1=B_2^2-4A_2C_2=B_3^2-4A_3C_3 \tag{3.}\]
\emph{haben, und daß jede von ihnen durch eine entsprechende bilineare Substitution in das Produkt der beiden anderen Formen übergeht.}

Das erstere folgt leicht aus einem bekannten Satze über partiale Determinanten. Bildet man aus zwei Reihen von je vier Größen
\[\begin{aligned} &p, p', p'', p''',\\ &q, q', q'', q''' \end{aligned}\] \NFolio{T05}{3}die sechs Determinanten
\[\left\{\begin{aligned} P&=pq'-qp', & Q&=pq''-qp'', & R&=pq'''-qp''',\\ U&=p''q'''-q''p''', & T&=p'q'''-q'p''', & S&=p'q''-q'p'', \end{aligned}\right. \tag{4.}\]
so genügen die drei letzteren den beiden Gleichungen
\[Up'-Tp''+Sp'''=0, \quad Uq'-Tq''+Sq'''=0;\]
multipliziert man die erste mit \(-q\), die zweite mit \(p\) und addiert, so erhält man den in Rede stehenden Satz
\[PU-QT+RS=0. \tag{5.}\]
Wenden wir ihn auf das Beispiel
\[\left\{\begin{aligned} p&=\beta_r, & p'&=\alpha_s, & p''&=\alpha_t, & p'''&=\beta_0,\\ q&=-\alpha_0, & q'&=-\beta_t, & q''&=-\beta_s, & q'''&=-\alpha_r \end{aligned}\right. \tag{6.}\]
an, so wird zufolge (2.):
\[\left\{\begin{aligned} P&=-A_s, & Q&=-A_t, & R&=-\frac{1}{2}(B_t+B_s),\\ U&=-C_s, & T&=-C_t, & S&=-\frac{1}{2}(B_t-B_s), \end{aligned}\right. \tag{7.}\]
also
\[A_sC_s-A_tC_t+\frac{1}{4}(B_t+B_s)(B_t-B_s)=0\]
oder
\[B_s^2-4A_sC_s=B_t^2-4A_tC_t,\]
womit unsere Behauptung über die Diskriminanten der drei Formen bewiesen ist. Wir bemerken zugleich, daß diese gemeinsame Diskriminante \(D\), die eine homogene Funktion vierten Grades von den acht Konstanten \(\alpha\), \(\beta\) ist, nicht identisch verschwindet; denn wenn man z. B. \(\alpha_0=\beta_0=0\), alle anderen sechs Konstanten \(\alpha\), \(\beta=1\) setzt, so werden alle neun Koeffizienten \(A_r\), \(B_r\), \(C_r\) gleich 1, also \(D=-3\).

Um auch die zweite Behauptung zu beweisen, setzen wir zur Abkürzung
\[\frac{\partial F_r}{\partial x_r}=2A_rx_r+B_ry_r=2u_r, \quad \frac{\partial F_r}{\partial y_r}=B_rx_r+2C_ry_r=2v_r, \tag{8.}\]
woraus
\[u_rx_r+v_ry_r=F_r \tag{9.}\] \NFolio{T05}{4}folgt, und nehmen die Konstanten (6.) zu Koeffizienten der beiden bilinearen, in bezug auf \(s\), \(t\) symmetrischen Funktionen
\[\left\{\begin{aligned} X_r&=\beta_rx_sx_t+\alpha_sx_sy_t+\alpha_ty_sx_t+\beta_0y_sy_t,\\ Y_r&=-\alpha_0x_sx_t-\beta_tx_sy_t-\beta_sy_sx_t-\alpha_ry_sy_t. \end{aligned}\right. \tag{10.}\]
Eliminiert man der Reihe nach jedes der vier Produkte \(x_sx_t\), \(x_sy_t\), \(y_sx_t\), \(y_sy_t\), so erhält man mit Rücksicht auf (4.), (7.), (8.) die Gleichungen
\[\begin{aligned} \alpha_0X_r+\beta_rY_r&=-A_sx_sy_t-A_ty_sx_t-\frac{1}{2}(B_t+B_s)y_sy_t=-y_su_t-u_sy_t,\\ \beta_tX_r+\alpha_sY_r&=A_sx_sx_t-\frac{1}{2}(B_t-B_s)y_sx_t-C_ty_sy_t=-y_sv_t+u_sx_t,\\ \beta_sX_r+\alpha_tY_r&=A_tx_sx_t+\frac{1}{2}(B_t-B_s)x_sy_t-C_sy_sy_t=x_su_t-v_sy_t,\\ \alpha_rX_r+\beta_0Y_r&=\frac{1}{2}(B_t+B_s)x_sx_t+C_tx_sy_t+C_sy_sx_t=x_sv_t+v_sx_t, \end{aligned}\]
die man mit Benutzung der bekannten Bezeichnung für die Multiplikation von zwei binären Substitutionen auch in der Form
\[\begin{pmatrix} \beta_sX_r+\alpha_tY_r, & \alpha_rX_r+\beta_0Y_r\\ \alpha_0X_r+\beta_rY_r, & \beta_tX_r+\alpha_sY_r \end{pmatrix}=\begin{pmatrix} x_s, & v_s\\ -y_s, & u_s \end{pmatrix}\begin{pmatrix} u_t, & v_t\\ -y_t, & x_t \end{pmatrix}\]
darstellen kann, und da bekanntlich die Determinante des Produktes von zwei Substitutionen das Produkt aus deren Determinanten ist, so ergibt sich aus der Definition (1.) der Formen \(F_r=F_r(x_r, y_r)\) und aus (9.) das Resultat
\[F_r(X_r, Y_r)=F_sF_t, \tag{11.}\]
womit auch unsere zweite Behauptung bewiesen ist.

Man erkennt übrigens leicht, daß dieser zweite Satz (11.) den ersten (3.) über die Diskriminanten in sich schließt. Sieht man nämlich \(x_s\), \(y_s\) als Konstanten an, so nimmt die obige bilineare Substitution (10.) die Form einer einfachen binären Substitution
\[\begin{aligned} X_r&=(\beta_rx_s+\alpha_ty_s)x_t+(\alpha_sx_s+\beta_0y_s)y_t,\\ Y_r&=-(\alpha_0x_s+\beta_sy_s)x_t-(\beta_tx_s+\alpha_ry_s)y_t \end{aligned}\]
an, deren Determinante zufolge (1.) gleich \(-F_s\) ist, und durch diese Substitution geht die Form
\[F_r(X_r, Y_r)=AX_r^2+B_rX_rY_r+C_rY_r^2\text{\Sic{d095}}\] \NFolio{T05}{5}nach dem Satze (11.) in die Form
\[F_sF_t(x_t, y_t)=F_sA_tx_t^2+F_sB_tx_ty_t+F_sC_ty_t^2\]
über. Nach dem bekannten \emph{Fundamentalsatz} über die Transformation einer binären quadratischen Form durch eine einfache lineare Substitution ist aber die Diskriminante der neuen Form gleich der der alten, multipliziert mit dem Quadrate der Substitutionsdeterminante. Bezeichnet man nun mit \(D_1\), \(D_2\), \(D_3\) die Diskriminanten der Formen \(F_1\), \(F_2\), \(F_3\), so ist in unserem Falle die Diskriminante der neuen Form
\[(F_sB_t)^2-4(F_sA_t)(F_sC_t)=D_tF_s^2,\]
und da \(D_r\) die Diskriminante der alten Form, und \(-F_s\) die Substitutionsdeterminante ist, so folgt \(D_tF_s^2=D_r(-F_s)^2\), also \(D_t=D_r\), was zu beweisen war.

Die acht Konstanten \(\alpha\), \(\beta\) bilden daher immer die Koeffizienten von drei verwandten binären bilinearen Substitutionen, deren Zusammenhang wesentlich in der Identität
\[y_1X_1-x_1Y_1=y_2X_2-x_2Y_2=y_3X_3-x_3Y_3 \tag{12.}\]
besteht, und erzeugen zugleich drei quadratische Formen, deren jede durch eine dieser Substitutionen in das Produkt der beiden anderen übergeht.

Indem wir uns vorbehalten, auf diese Identität später (in \Go{de-T05-s4}{§ 4}) zurückzukommen, beschließen wir diese Betrachtungen mit einer Bemerkung, die sich auf den Fall bezieht, wo die bisher willkürlichen acht Konstanten \(\alpha\), \(\beta\) \emph{ganze rationale Zahlen} sind. Dann sind auch die Koeffizienten der drei Formen \(F_1\), \(F_2\), \(F_3\) und deren Diskriminante \(D\) ganze Zahlen; wir wollen annehmen, daß keine dieser Formen identisch verschwindet, und wollen mit \(M_r\) \emph{den Teiler der Form} \(F_r\), d. h. den positiven größten gemeinsamen Teiler ihrer Koeffizienten \(A_r\), \(B_r\), \(C_r\) bezeichnen. Bedeutet ferner \(K_r\) den größten gemeinsamen Teiler von \(M_s\), \(M_t\), also auch den der sechs Koeffizienten \(A_s\), \(B_s\), \(C_s\), \(A_t\), \(B_t\), \(C_t\), so folgt aus (3.) auch \(B_s\equiv B_t(\text{mod } 2K_r)\), mithin ist \(K_r\) auch gemeinsamer Teiler der sechs partialen Determinanten (7.) und zwar der \emph{größte}, weil umgekehrt jeder gemeinsame Teiler dieser Determinanten offenbar auch in \(B_s\), \(B_t\), also in \(M_s\), \(M_t\), \(K_r\) aufgeht.

Entwickelt man nun beide Seiten der in bezug auf die vier Variabeln \(x_s\), \(y_s\), \(x_t\), \(y_t\) identischen Gleichung (11.) durch Auflösung aller die Variabeln einschließenden Klammern, so leuchtet ein, daß alle Koeffizienten der linken \NFolio{T05}{6}Seite durch \(M_r\) teilbar sind, während offenbar das Produkt \(M_sM_t\) der größte gemeinsame Teiler der neun Koeffizienten der rechten Seite ist; mithin ist \emph{\(M_sM_t\) teilbar durch \(M_r\)}, also
\[M_2M_3=M_1N_1, \quad M_3M_1=M_2N_2, \quad M_1M_2=M_3N_3, \tag{13.}\]
wo \(N_1\), \(N_2\), \(N_3\) ebenfalls natürliche Zahlen bedeuten; dann ist zugleich
\[M_1^2=N_2N_3, \quad M_2^2=N_3N_1, \quad M_3^2=N_1N_2, \tag{14.}\]
und wenn z. B. \(M_2\), \(M_3\) \emph{relative Primzahlen} sind, also \(K_1=1\), so folgt
\[M_1=M_2M_3, \quad N_1=1, \quad N_2=M_3^2, \quad N_3=M_2^2. \tag{15.}\]

\Head{\SecMark{T05-s2}{§ 2}§ 2.}
Nach dieser Vorbereitung wenden wir uns zu der Aufgabe, welche \Name{Gauß} im Art. 235 der Disquisitiones Arithmeticae behandelt hat. Ich will aber vorher bemerken, daß ich hier wie schon früher\Fn{Zuerst in \Go{de-V71-s169}{§§ 169}, 170 der zweiten Auflage (1871) von \Name{Dirichlet}s Vorlesungen über Zahlentheorie.} statt der von \Name{Gauß} zugrunde gelegten Formen \(ax^2+2bxy+cy^2\), deren zweiter Koeffizient den Faktor 2 enthält, immer Formen \(f(x, y)=ax^2+bxy+cy^2\) betrachte, wo \(a\), \(b\), \(c\) \emph{beliebige Konstanten} bedeuten, die nur der Beschränkung unterliegen sollen, daß die aus ihnen gebildete \emph{Diskriminante} \(\partial=b^2-4ac\) der Form \(f=f(x, y)\) von Null verschieden ist.

Sind nun \(f_1=f_1(x_1, y_1)\), \(f_2=f_2(x_2, y_2)\), \(f_3=f_3(x_3, y_3)\) drei solche Formen mit den Diskriminanten \(\partial_1\), \(\partial_2\), \(\partial_3\), so besteht die Untersuchung darin, alle Folgerungen aus der \emph{Annahme} zu ziehen, daß die erste Form \(f_1\) durch eine bilineare Substitution in das Produkt \(f_2f_3\) der beiden anderen Formen übergeht; bezeichnet man daher mit \(X_1\), \(Y_1\) zwei bilineare Funktionen der beiden Paare \((x_2, y_2)\), \((x_3, y_3)\), so wird diese Annahme durch die Identität
\[f_1(X_1, Y_1)=f_2f_3\]
ausgedrückt; um aber die Symmetrie so viel wie möglich zu bewahren, fügen wir dem Produkte noch einen von Null verschiedenen konstanten Faktor \(k_1\) hinzu und setzen also
\[f_1(X_1, Y_1)=k_1f_2f_3. \tag{16.}\]

\NFolio{T05}{7}Aus den acht Koeffizienten \(\alpha\), \(\beta\) der bilinearen Funktionen, die wir (gemäß (10.) in \Go{de-T05-s1}{§ 1}) in die Form
\[\left\{\begin{aligned} X_1&=\beta_1x_2x_3+\alpha_2x_2y_3+\alpha_3y_2x_3+\beta_0y_2y_3,\\ Y_1&=-\alpha_0x_2x_3-\beta_3x_2y_3-\beta_2y_2x_3-\alpha_1y_2y_3 \end{aligned}\right. \tag{17.}\]
setzen, bilden wir nach \Go{de-T05-s1}{§ 1} die drei Formen \(F_1\), \(F_2\), \(F_3\); dann besteht das \emph{Endresultat} der Untersuchung wesentlich darin, daß diese Formen sich beziehungsweise von den Formen \(f_1\), \(f_2\), \(f_3\) nur um konstante, von Null verschiedene Faktoren \(n_1\), \(n_2\), \(n_3\) unterscheiden, daß also identisch
\[F_1=n_1f_1, \quad F_2=n_2f_2, \quad F_3=n_3f_3 \tag{18.}\]
ist.

Um dies in aller Kürze zu beweisen, verfahre man ebenso wie bei dem \emph{zweiten} Beweise des Diskriminantensatzes (3.) in \Go{de-T05-s1}{§ 1}. Sieht man in den Gleichungen (17.) erst \(x_2\), \(y_2\), dann \(x_3\), \(y_3\) als Konstanten an, so nehmen sie die Gestalt von einfachen linearen Substitutionen an, deren Determinanten resp. \(-F_2\), \(-F_3\) sind, und der Fundamentalsatz über solche Transformationen einer Form \(f_1\) ergibt zufolge der Annahme (16.) die beiden Gleichungen
\[\partial_1(-F_2)^2=\partial_3(k_1f_2)^2, \quad \partial_1(-F_3)^2=\partial_2(k_1f_3)^2,\]
und da \(k_1\), \(\partial_1\), \(\partial_2\), \(\partial_3\) nach unserer Annahme von Null verschieden sind, so folgen hieraus die beiden letzten Gleichungen (18.), wo \(n_2\), \(n_3\) von Null verschiedene Konstanten bedeuten. Multipliziert man diese beiden Gleichungen mit einander, so geht die Annahme (16.) mit Rücksicht auf den Satz (11.) in \Go{de-T05-s1}{§ 1} in die Gleichung
\[k_1F_1(X_1, Y_1)=n_2n_3f_1(X_1, Y_1)\]
über, welche identisch in bezug auf die vier Variabeln \(x_2\), \(y_2\), \(x_3\), \(y_3\) bestehen muß. Da nun \(\partial_2\) nicht Null ist, also auch die Form \(f_2\) nicht identisch verschwindet, so gilt dasselbe auch von der Form \(F_2=n_2f_2\); man kann daher den Variabeln \(x_2\), \(y_2\) in (17.) solche Werte beilegen, daß \(F_2\) einen von Null verschiedenen Wert erhält, und folglich kann man hierauf \(x_3\), \(y_3\) immer so wählen, daß \(X_1\), \(Y_1\) beliebig vorgeschriebene Werte \(x_1\), \(y_1\) annehmen; man darf daher in der vorstehenden Gleichung \(X_1\), \(Y_1\) durch die unabhängigen Variabeln \(x_1\), \(y_1\) ersetzen, und folglich gilt auch die erste der Identitäten (18.), was zu beweisen war.

\NFolio{T05}{8}\emph{Umgekehrt}, wenn zwischen drei Formen \(f_1\), \(f_2\), \(f_3\) und den in \Go{de-T05-s1}{§ 1} definierten Formen \(F_1\), \(F_2\), \(F_3\) die drei Identitäten (18.) bestehen, wo \(n_1\), \(n_2\), \(n_3\) von Null verschiedene Konstanten bedeuten, so folgen aus dem Satze (11.) in \Go{de-T05-s1}{§ 1} die drei Identitäten
\[f_r(X_r, Y_r)=k_rf_sf_t, \tag{19.}\]
wo
\[k_r=\frac{n_sn_t}{n_r}, \tag{20.}\]
d. h. jede der drei Formen \(f_1\), \(f_2\), \(f_3\) geht durch eine bilineare Substitution in das mit einer Konstanten multiplizierte Produkt der beiden anderen Formen über.

Die drei Gleichungen (18.), aus denen unmittelbar die Relationen
\[D=\partial_1n_1^2=\partial_2n_2^2=\partial_3n_3^2 \tag{21.}\]
zwischen den Diskriminanten der sechs Formen \(F_r\), \(f_r\) folgen, schließen diejenigen neun Gleichungen in sich, welche \Name{Gauß} in der Schlußbemerkung des Art. 235 mit \(\Omega\) bezeichnet, und die als Grundlage für die in den Artikeln 236--241 folgenden Untersuchungen dienen. Die Gleichungen (18.), bei deren Ableitung wir gar keine Voraussetzung über die besondere Natur der Koeffizienten der Formen \(f_1\), \(f_2\), \(f_3\) und der bilinearen Funktionen \(X_1\), \(Y_1\) gemacht haben, enthalten den \emph{algebraischen} Teil der Untersuchung; wir wollen jetzt annehmen, alle diese Koeffizienten seien \emph{ganze rationale Zahlen}, und wollen die \emph{zahlentheoretischen} Folgerungen aus der Annahme (16.) ziehen, die bei \Name{Gauß} schon im Laufe seiner Untersuchung auftreten.

Aus (18.) folgt zunächst, daß \(n_1\), \(n_2\), \(n_3\) ganze oder gebrochene \emph{rationale} Zahlen sind, mithin haben zufolge (21.) die Diskriminanten \(D\), \(\partial_1\), \(\partial_2\), \(\partial_3\) \emph{dasselbe Vorzeichen, und sie verhalten sich wie Quadrate von ganzen Zahlen} (Conclusio prima bei \Name{Gauß}). Bezeichnen wir ferner mit \(m_r\) den Teiler der Form \(f_r\) und (wie in \Go{de-T05-s1}{§ 1}) mit \(M_r\) den der Form \(F_r\), so ist zufolge (18.)
\[M_1=\varepsilon_1m_1n_1, \quad M_2=\varepsilon_2m_2n_2, \quad M_3=\varepsilon_3m_3n_3, \tag{22.}\]
wo
\[\varepsilon_1^2=\varepsilon_2^2=\varepsilon_3^2=1, \tag{23.}\]
also \(\varepsilon_1n_1\), \(\varepsilon_2n_2\), \(\varepsilon_3n_3\) positiv sind.

Jetzt kehren wir, indem wir die Symmetrie aufgeben, zu der eigentlichen Annahme von \Name{Gauß} zurück, daß nämlich \(f_1\) durch die bilineare Substitution \NFolio{T05}{9}(17.) in das Produkt \(f_2f_3\) selbst übergeht, daß also
\[f_1(X_1, Y_1)=f_2f_3, \tag{24.}\]
mithin
\[k_1=1, \quad n_1=n_2n_3, \quad \varepsilon_1=\varepsilon_2\varepsilon_3 \tag{25.}\]
ist, woraus nach (21.), (22.) auch
\[\partial_2=\partial_1n_3^2, \quad \partial_3=\partial_1n_2^2, \tag{26.}\]
\[\partial_2m_3^2=\partial_1M_3^2, \quad \partial_3m_2^2=\partial_1M_2^2 \tag{27.}\]
folgt. Bedeutet daher \(K_1\) wieder den größten gemeinsamen Teiler von \(M_2\), \(M_3\) (wie in \Go{de-T05-s1}{§ 1}), so ist \(\partial_1K_1^2\) \emph{der größte gemeinsame Teiler der beiden Produkte} \(\partial_2m_3^2\), \(\partial_3m_2^2\) (Conclusio secunda et quarta bei \Name{Gauß}).

Nach der Definition von \Name{Gauß} heißt nun die Form \(f_1\) \emph{zusammengesetzt (composita) aus den beiden Formen \(f_2\), \(f_3\)}, wenn \(K_1=1\) ist, also \(M_2\), \(M_3\) \emph{relative Primzahlen} sind. Beschränken wir uns jetzt auf diesen Fall, so folgt aus (27.), daß \emph{die Diskriminante \(\partial_1\) der aus \(f_2\), \(f_3\) zusammengesetzten Form \(f_1\) der größte gemeinsame Teiler von \(\partial_2m_3^2\), \(\partial_3m_2^2\)} ist. Da ferner nach (15.) in \Go{de-T05-s1}{§ 1} aus der jetzigen Annahme auch \(M_1=M_2M_3\) folgt, so ergibt sich aus (22.), (25.) auch \(m_1=m_2m_3\), d. h. \emph{der Teiler \(m_1\) der zusammengesetzten Form \(f_1\) ist das Produkt aus den Teilern \(m_2\), \(m_3\) der Formen \(f_2\), \(f_3\)} (Conclusio quinta bei \Name{Gauß}).

Hiermit ist der wesentliche Inhalt des Art. 235 der Disquisitiones Arithmeticae erschöpft. Die daselbst zum Ziele führenden Rechnungen, die zum großen Teil nur angedeutet sind, und deren wirkliche Ausführung dem Leser überlassen ist, glaube ich in der hier vorliegenden Darstellung erheblich vereinfacht zu haben. Da diese Vereinfachung hauptsächlich auf der in \Go{de-T05-s1}{§ 1} vorausgeschickten Einführung der mit einer jeden bilinearen Substitution verbundenen drei Formen \(F_1\), \(F_2\), \(F_3\) und auf deren symmetrischer Behandlung beruht, welche mit geringer Rechnung zu dem Hauptsatze (11.) führt, so war es eben wegen dieser Symmetrie nicht möglich, die Bezeichnungen von \Name{Gauß} beizubehalten. Zur Erleichterung einer Vergleichung bemerke ich folgendes. \Name{Gauß} untersucht die Transformation einer Form \(F\) in das Produkt von zwei Formen \(f\), \(f'\), deren Variable entsprechend bezeichnet sind, durch die bilineare Substitution
\[\begin{aligned} X&=pxx'+p'xy'+p''yx'+p'''yy',\\ Y&=qxx'+q'xy'+q''yx'+q'''yy' \end{aligned}\] \NFolio{T05}{10}und gebraucht die Zeichen \(P\), \(Q\), \(R\), \(S\), \(T\), \(U\) in derselben Bedeutung wie in Gleichung (4.). Um daher von dieser Bezeichnung zu der meinigen in (24.) überzugehen, hat man \(F\), \(f\), \(f'\) resp. durch \(f_1\), \(f_2\), \(f_3\) zu ersetzen, und die vorstehende bilineare Substitution geht in (17.) über, wenn die Koeffizienten \(p\), \(p'\ldots q'''\) wie in (6.) ausgedrückt werden, wobei die Indizes \(r\), \(s\), \(t\) resp. durch 1, 2, 3 zu ersetzen sind. Beachtet man nun die Vorzeichen der hieraus entspringenden Ausdrücke (7.), so erkennt man, daß man die in den neun Schlußgleichungen \(\Omega\) bei \Name{Gauß} auftretenden beiden Zahlen \(n\), \(n'\) resp. durch \(-n_3\), \(-n_2\) zu ersetzen hat, um diese Gleichungen \(\Omega\) in Übereinstimmung mit unseren Gleichungen (18.) zu bringen, in denen zufolge (25.) \(n_1=n_2n_3\) ist. Dies ist deshalb erwähnenswert, weil \Name{Gauß} auf die Vorzeichen der Zahlen \(n\), \(n'\) eine wichtige Unterscheidung hinsichtlich der \emph{Art} gründet, wie die Formen \(f\), \(f'\) in die Transformation oder Komposition \(F=ff'\) eintreten, worauf wir hier aber nicht näher eingehen können.

\Head{\SecMark{T05-s3}{§ 3}§ 3.}
Der Satz (11.) in \Go{de-T05-s1}{§ 1}, auf welchem alles andere beruht, ist dort wohl auf dem kürzesten Wege hergeleitet, nämlich durch unmittelbare Rechnung mit den acht Konstanten \(\alpha\), \(\beta\), aus denen die Koeffizienten der sechs bilinearen Funktionen (10.) und die der drei quadratischen Formen (1.) gebildet sind. Man kann aber zu demselben Resultate und zu einem tieferen Einblick in den Gegenstand der Untersuchung auf einem ganz anderen Wege gelangen, wobei diese Konstanten \(\alpha\), \(\beta\) gar nicht explizite in die Rechnung eintreten, sondern die in (12.) angeführte binäre trilineare Form als alleiniger Ausgangspunkt der Untersuchung dient. Der Weg, den ich hierbei einschlage, beruht auf der freiesten Ausnutzung der totalen Differentiation in der Auffassung, wie ich sie mir seit vielen Jahren gebildet und gelegentlich auch befreundeten Mathematikern mitgeteilt habe.\Fn{Vergl. \Go{de-V71-s159}{§ 159} der zweiten Auflage (1871) von \Name{Dirichlet}s Vorlesungen über Zahlentheorie und meinen Aufsatz: Zur Theorie der aus \(n\) Haupteinheiten gebildeten komplexen Größen (Göttinger Nachrichten 1885), wo von dieser Auffassung Gebrauch gemacht ist.} Da dieselbe nicht nur in der reinen Analysis, sondern auch in der Geometrie, Mechanik, in der mathematischen Physik nützlich verwendet werden kann und noch nicht so allgemein bekannt zu sein scheint, wie sie es wohl verdient, so will \NFolio{T05}{11}ich wenigstens das, was für unseren Zweck erforderlich ist, zunächst besprechen.

Ich betrachte einen analytischen Raum, in welchem jeder Punkt durch die Werte von \(n\) unabhängigen Variabeln (Koordinaten) \(x_1, x_2, \ldots x_n\) bestimmt ist, und bezeichne mit \(\Phi\) den Inbegriff aller derjenigen Funktionen \(\varphi\) dieser Variabeln, welche partielle Derivierte von beliebig hoher Ordnung besitzen und zugleich der Bedingung
\[\frac{\partial}{\partial x_r}\left(\frac{\partial\varphi}{\partial x_s}\right)=\frac{\partial}{\partial x_s}\left(\frac{\partial\varphi}{\partial x_r}\right) \tag{28.}\]
genügen. Dann soll das Zeichen \(d\) eine \emph{Operation} bedeuten, welche aus jeder solchen Funktion \(\varphi\) eine entsprechende, ebenfalls in \(\Phi\) enthaltene Funktion \(d\varphi\) in der Weise erzeugt, daß das bekannte \emph{Grundgesetz} der totalen Differentiation erfüllt wird, d. h. jede zwischen \(m\) solchen Funktionen \(\varphi_1, \varphi_2, \ldots \varphi_m\) bestehende Identität
\[F(\varphi_1, \varphi_2, \ldots \varphi_m)=0 \tag{29.}\]
soll die Identität
\[\frac{\partial F}{\partial\varphi_1}d\varphi_1+\frac{\partial F}{\partial\varphi_2}d\varphi_2+\cdots+\frac{\partial F}{\partial\varphi_m}d\varphi_m=0 \tag{30.}\]
zur Folge haben.

Daß solche Operationen \(d\) überhaupt möglich sind, geht aus der gewöhnlichen Auffassung der Differentiale als unendlich kleiner Änderungen der Variablen hervor; wir müssen aber jetzt feststellen, in welchem Umfange solche Operationen \(d\) in der obigen allgemeinsten Auffassung existieren, und wodurch sie vollständig bestimmt werden. Die letztere Frage läßt sich sofort beantworten; denn wenn \(\varphi\) irgend eine in dem System \(\Phi\) enthaltene Funktion ist, so besteht zwischen ihr und den \(n\) unabhängigen Variablen \(x_1, x_2, \ldots x_n\) eine Identität, die wir in der Form
\[\varphi=f(x_1, x_2, \ldots x_n) \tag{31.}\]
darstellen dürfen, und hieraus soll nach der obigen Definition der Operation \(d\) die Identität
\[d\varphi=\frac{\partial\varphi}{\partial x_1}dx_1+\frac{\partial\varphi}{\partial x_2}dx_2+\cdots+\frac{\partial\varphi}{\partial x_n}dx_n=\sum^r\frac{\partial\varphi}{\partial x_r}dx_r \tag{32.}\]
folgen; mithin ist die Operation \(d\) vollständig bestimmt, sobald in jedem \NFolio{T05}{12}Punkte unseres Raumes die Werte der \(n\) Funktionen
\[dx_1, dx_2, \ldots dx_n \tag{33.}\]
gegeben sind. Umgekehrt, hat man diese \(n\) Funktionen \emph{willkürlich} aus \(\Phi\) gewählt, und bildet man daraus nach (32.) für jede Funktion \(\varphi\) eine zugehörige Funktion \(d\varphi\) (welche für \(\varphi=x_r\) offenbar mit der gewählten Funktion \(dx_r\) übereinstimmt), so ist leicht zu zeigen, daß die hierdurch bestimmte Operation \(d\) wirklich der obigen Grundforderung genügt. Denn durch partielle Derivation in bezug auf die Variable \(x_r\) ergibt sich aus der oben angenommenen Identität (29.) bekanntlich
\[\frac{\partial F}{\partial\varphi_1}\frac{\partial\varphi_1}{\partial x_r}+\frac{\partial F}{\partial\varphi_2}\frac{\partial\varphi_2}{\partial x_r}+\cdots+\frac{\partial F}{\partial\varphi_m}\frac{\partial\varphi_m}{\partial x_r}=0;\]
multipliziert man mit \(dx_r\) und summiert, indem man \(r\) die Indizes \(1, 2, \ldots n\) durchlaufen läßt, so ergibt sich mit Rücksicht auf (32.) die zu beweisende Gleichung (30.).

Aus dem in (29.), (30.) ausgedrückten Grundgesetz einer solchen Operation \(d\) leuchtet auch unmittelbar ihre \emph{Invarianz} ein, d. h. sie bleibt dieselbe, wenn statt der Koordinaten \(x\) ein anderes System von \(n\) von einander unabhängigen Funktionen \(y\) zur Ortsbestimmung gewählt wird, wobei die ihnen entsprechenden Funktionen \(dy\) gemäß (32.) aus den Funktionen \(dx\) zu bestimmen sind. Auch versteht sich von selbst, daß zufolge desselben Gesetzes alle Regeln der gewöhnlichen Differentiation, wie
\[d(\varphi_1\pm\varphi_2)=d\varphi_1\pm d\varphi_2, \quad d(\varphi_1\varphi_2)=\varphi_2d\varphi_1+\varphi_1d\varphi_2\]
ihre volle Geltung behalten.

Unter den vielen verschiedenen Namen, welche man je nach der Beschaffenheit des Anwendungsgebietes einer solchen Operation \(d\) beilegen möchte,\Fn{Immer von einer Differentiation erster Ordnung oder Variation erster Ordnung zu sprechen, ist zu unbequem. \Name{Sophus Lie} gebraucht für seine Symbole \(X(f)\), die mit den Vektoren identisch sind, den Namen \emph{infinitesimale Transformation} (Theorie der Transformationsgruppen; Abschnitt 1, Kapitel 3, § 13, S. 54).} will ich hier den in einem solchen Gebiete eingebürgerten, freilich in viel speziellerer Bedeutung gebrauchten Namen \emph{Vektor} wählen, während die durch \(d\) erzeugten Funktionen \(d\varphi\) unbedenklich Differentiale genannt werden können. Die partielle Derivation \(\frac{\partial}{\partial x_r}\) in bezug auf die Variable \(x_r\) \NFolio{T05}{13}ist offenbar der spezielle Vektor \(d\), für welchen die Differentiale (33.) mit Ausnahme von \(dx_r\), welches \(=1\) ist, identisch verschwinden. Es ist auch zweckmäßig, den Vektor \emph{Null} einzuführen, und durch \(d=0\) anzudeuten, daß \emph{alle} \(n\) Funktionen (33.), also auch alle \(d\varphi\) identisch verschwinden; eine Verwirrung ist hierbei nicht zu befürchten, weil aus dem Zusammenhang sich immer ergeben wird, ob von der Zahl oder dem Vektor Null die Rede ist.

Da ein Vektor \(d\) aus jedem Element \(\varphi\) des Systems \(\Phi\) ein ebenfalls in \(\Phi\) enthaltenes Element \(d\varphi\) erzeugt, so fällt diese Operation unter den viel allgemeineren Begriff einer \emph{Abbildung des Systems \(\Phi\) in sich selbst.} Solche Abbildungen, die im folgenden ausschließlich durch Buchstaben \(e\) (mit Akzenten oder Indizes) bezeichnet werden sollen, gestatten sehr mannigfaltige Verbindungen und symbolische Rechnungen, die ich jetzt erkläre, um sie später auf unsere Vektoren anzuwenden. Eine Abbildung \(e\) von \(\Phi\) in in\Sic{d096}sich selbst erzeugt aus jedem Element \(\varphi\) des Systems \(\Phi\) ein mit \(e\varphi\) zu bezeichnendes Bild, welches wieder eine in \(\Phi\) enthaltene Funktion ist, und die Abbildungen \(e\), \(e'\) gelten stets und nur dann für eine und dieselbe --- was durch \(e=e'\) ausgedrückt wird ---, wenn für \emph{jede} Funktion \(\varphi\) die Identität \(e\varphi=e'\varphi\) besteht. Aus je zwei Abbildungen \(e_1\), \(e_2\) entspringt eine als Produkt \(e_1e_2\) zu bezeichnende Abbildung, welche durch die für jede Funktion \(\varphi\) geltende Identität \((e_1e_2)\varphi=e_1(e_2\varphi)=e_1e_2\varphi\) erklärt wird und von dem Produkte \(e_2e_1\) wohl zu unterscheiden ist; ersetzt man aber in dieser Definition die willkürliche Funktion \(\varphi\) durch \(e_3\varphi\), wo \(e_3\) eine beliebige Abbildung bedeutet, so ergibt sich unmittelbar die Geltung des Assoziationsgesetzes
\[(e_1e_2)e_3=e_1(e_2e_3)=e_1e_2e_3,\]
und hieraus folgt in bekannter Weise die bestimmte Bedeutung eines aus \(m\) Abbildungen in vorgeschriebener Folge gebildeten Produktes \(e_1e_2\ldots e_m\). Zwei Abbildungen \(e_1\), \(e_2\) heißen \emph{permutabel}, wenn \(e_1e_2=e_2e_1\) ist.

Ebenso sollen Summe und Differenz \((e_1\pm e_2)\) und, wenn \(\lambda\) eine Funktion in \(\Phi\) ist, das Produkt \(\lambda e\) durch
\[(e_1\pm e_2)\varphi=e_1\varphi\pm e_2\varphi \text{ und } (\lambda e)\varphi=\lambda(e\varphi)=\lambda e\varphi\]
erklärt werden, und eine symbolische Gleichung von der Form
\[e=\lambda_1e_1+\lambda_2e_2+\cdots+\lambda_me_m=\sum^{\iota}\lambda_{\iota}e_{\iota}, \tag{34.}\]
wo die \(\lambda_{\iota}\) Funktionen in \(\Phi\) sind, soll bedeuten, daß für \emph{jede} Funktion \(\varphi\) \NFolio{T05}{14}die Identität
\[e\varphi=\sum^{\iota}\lambda_{\iota}e_{\iota}\varphi \tag{35.}\]
besteht. Ersetzt man \(\varphi\) durch \(e'\varphi\), wo \(e'\) eine beliebige Abbildung bedeutet, so ergibt sich, daß die symbolische Gleichung
\[\lambda ee'=\sum^{\iota}\lambda\lambda_{\iota}e_{\iota}e', \tag{36.}\]
wo \(\lambda\) eine Funktion bedeutet, eine notwendige Folge der Gleichung (34.) ist, d. h. man darf eine solche Gleichung gliedweise von links mit einer Funktion \(\lambda\), von rechts mit einer Funktion \(\varphi\) oder einer Abbildung \(e'\) multiplizieren; ebenso darf man solche Gleichungen addieren und subtrahieren, wie wenn die Abbildungen \(e\) Größen wären. Da ferner ein \emph{Vektor} \(d\) alle Regeln der gewöhnlichen Differentiation befolgt, so ergibt sich aus (35.) ebenso, daß auch die symbolische Gleichung
\[de=\sum^{\iota}\lambda_{\iota}de_{\iota}+\sum^{\iota}d\lambda_{\iota}e_{\iota} \tag{37.}\]
eine Folge von (34.) ist.

Wir betrachten im folgenden nur solche Abbildungen \(e\), welche entweder selbst Vektoren oder Produkte von mehreren Vektoren sind. Hat man ein System von \(m\) Vektoren \(d_1, d_2, \ldots d_m\) und ebenso vielen Funktionen \(\lambda_1, \lambda_2, \ldots \lambda_m\), so ergibt sich aus der Gleichung (32.), wenn man sie für jeden Vektor \(d_{\iota}\) in Anspruch nimmt und von links mit \(\lambda_{\iota}\) multipliziert, daß jede Abbildung von der Form
\[d=\lambda_1d_1+\lambda_2d_2+\cdots+\lambda_md_m=\sum^{\iota}\lambda_{\iota}d_{\iota} \tag{38.}\]
wieder ein \emph{Vektor} ist; einen solchen Vektor \(d\) nennen wir \emph{abhängig} von den \(m\) Vektoren \(d_{\iota}\), und ebenso sagen wir, daß diese \(m\) Vektoren \(d_{\iota}\) \emph{von einander abhängig} seien oder ein \emph{reduzibles System} bilden, falls es \(m\) Funktionen \(\lambda_{\iota}\) gibt, die nicht alle identisch verschwinden, und für welche der vorstehende Vektor \(d=0\) wird. Offenbar tritt dieser Fall immer ein, wenn \(m>n\) ist; ist aber \(m\leqq n\), so wird er dadurch charakterisiert, daß alle Determinanten \(m\)-ten Grades, die man aus den \(m\) Zeilen und aus \(m\) Spalten des Systems
\[\begin{array}{llll} d_1x_1, & d_1x_2, & \ldots & d_1x_n\\ d_2x_1, & d_2x_2, & \ldots & d_2x_n\\ \hdotsfor{4}\\ d_mx_1, & d_mx_2, & \ldots & d_mx_n \end{array}\] \NFolio{T05}{15}bilden kann, identisch verschwinden. Wir sagen ferner, die \(m\) Vektoren \(d_{\iota}\) in (38.) seien \emph{von einander unabhängig} oder sie bilden ein \emph{irreduzibles System}, wenn die Forderung \(d=0\) nur durch das identische Verschwinden aller \(m\) Funktionen \(\lambda_{\iota}\) erfüllt wird. Bilden \(n\) Vektoren \(d_1, d_2, \ldots d_n\) ein solches irreduzibles System, so läßt sich \emph{jeder} Vektor \(d\) in der Form
\[d=\lambda_1d_1+\lambda_2d_2+\ldots+\lambda_nd_n=\sum^r\lambda_rd_r \tag{39.}\]
darstellen, wo die \(r\)\Sic{d097} Funktionen \(\lambda_r\) durch \(d\) vollständig bestimmt sind. Ein solches System bilden offenbar die \(n\) partiellen Derivationen \(\frac{\partial}{\partial x_r}\), und die vorstehende Gleichung geht dann in
\[d=\sum^r dx_r\frac{\partial}{\partial x_r}\]
über, die mit (32.) übereinstimmt.

Wir wollen jetzt zwei beliebige Vektoren \(d_1\), \(d_2\) betrachten und die daraus entspringenden Produkte \(d_1d_2\) und \(d_2d_1\) mit einander vergleichen. Zufolge (32.) ist
\[d_2\varphi=\sum^r\frac{\partial\varphi}{\partial x_r}d_2x_r, \quad d_1\frac{\partial\varphi}{\partial x_r}=\sum^s\frac{\partial}{\partial x_s}\left(\frac{\partial\varphi}{\partial x_r}\right)d_1x_s,\]
wo \(r\), \(s\) die Indizes \(1, 2, \ldots n\) durchlaufen, und da jeder Vektor die Regeln der totalen Differentiation befolgt, so wird
\[d_1d_2\varphi=\sum^r\frac{\partial\varphi}{\partial x_r}d_1d_2x_r+\sum^{r,s}\frac{\partial}{\partial x_s}\left(\frac{\partial\varphi}{\partial x_r}\right)d_1x_sd_2x_r\]
und ebenso durch Vertauschung von \(d_1\), \(d_2\)
\[d_2d_1\varphi=\sum^r\frac{\partial\varphi}{\partial x_r}d_2d_1x_r+\sum^{r,s}\frac{\partial}{\partial x_s}\left(\frac{\partial\varphi}{\partial x_r}\right)d_2x_sd_1x_r;\]
vertauscht man in der letzten Doppelsumme die beiden von einander unabhängigen Summationsbuchstaben \(r\), \(s\) mit einander, so ergibt sich aus der Annahme (28.) ihre Identität mit der Doppelsumme, welche in der Darstellung von \(d_1d_2\varphi\) auftritt; durch Subtraktion erhält man daher die Gleichung
\[(d_1d_2-d_2d_1)\varphi=\sum^r\frac{\partial\varphi}{\partial x_r}(d_1d_2-d_2d_1)x_r,\]
in welcher nur die Derivierten \emph{erster} Ordnung der willkürlichen Funktion \(\varphi\) auftreten. Definiert man daher eine neue Operation oder Abbildung \((d_1, d_2)\) durch
\[(d_1, d_2)=d_1d_2-d_2d_1=-(d_2, d_1), \tag{40.}\] \NFolio{T05}{16}so wird
\[(d_1, d_2)\varphi=\sum^r\frac{\partial\varphi}{\partial x_r}(d_1, d_2)x_r, \tag{41.}\]
und durch Vergleichung mit (32.) ergibt sich der wichtige Satz, daß diese Abbildung \((d_1, d_2)\) wieder ein \emph{Vektor} ist. Dieser Satz ist meines Wissens zuerst von \Name{Jacobi} gefunden (in § 23 der nachgelassenen Abhandlung Nova methodus, aequationes differentiales partiales primi ordinis inter numerum variabilium quemcunque propositas integrandi; dieses Journal Bd. 60) und bildet eine wesentliche Grundlage seiner Untersuchungen über die partiellen Differentialgleichungen. Ich bemerke ausdrücklich, daß die von ihm mit \(A\), \(B\) bezeichneten Operationen vollständig identisch mit unseren Vektoren sind; daß aber diese Operationen nicht nur die Gesetze der totalen Differentiation befolgen, sondern daß gerade in dieser, alles andere einschließenden Eigenschaft ihr ganzes Wesen besteht, scheint nirgends deutlich erkannt und in aller Schärfe ausgesprochen zu sein.

Daß zwei Vektoren \(d_1\), \(d_2\) \emph{permutabel} sind, daß also \(d_1d_2=d_2d_1\) ist, wird jetzt durch \((d_1, d_2)=0\) ausgedrückt. Wir betrachten nun drei beliebige Vektoren \(d_1\), \(d_2\), \(d_3\) und bilden daraus die Abbildung
\[(d_1; d_2, d_3)=d_1(d_2, d_3)-(d_2, d_3)d_1=-(d_1; d_3, d_2), \tag{42.}\]
welche zufolge des eben erhaltenen Fundamentalsatzes ebenfalls ein \emph{Vektor} ist; verfährt man nach den bei (34.), (36.), (37.) angegebenen Regeln, so so\Sic{d098}erhält man
\[(d_1; d_2, d_3)=(d_1d_2d_3+d_3d_2d_1)-(d_2d_3d_1+d_1d_3d_2),\]
und hieraus ergibt sich durch zyklische Vertauschung und Addition der Satz\Fn{Derselbe Satz findet sich in dem angeführten Werke von \emph{Lie} (Abschnitt 1, Kapitel 5, § 26).}
\[(d_1; d_2, d_3)+(d_2; d_3, d_1)+(d_3; d_1, d_2)=0. \tag{43.}\]

Wenden wir dieselben Regeln auf die Gleichung (38.) an, die wir wieder in der Form
\[d=\sum^{\iota}\lambda_{\iota}d_{\iota} \tag{44.}\]
darstellen, und bezeichnen wir mit \(d'\) einen beliebigen Vektor, so erhalten wir
\[dd'=\sum^{\iota}\lambda_{\iota}d_{\iota}d', \quad d'd=\sum\lambda_{\iota}d'd_{\iota}+\sum d'\lambda_{\iota}d_{\iota};\] \NFolio{T05}{17}subtrahiert man die erste Gleichung von der zweiten und wendet die Symbolik (40.) an, so ergibt sich die Vektorgleichung
\[(d', d)=\sum^{\iota}\lambda_{\iota}(d', d_{\iota})+\sum^{\iota}d'\lambda_{\iota}d_{\iota} \tag{45.}\]
als eine notwendige Folge von (44.).

Bezeichnet man die aus einem Vektor \(d\) durch Wiederholung entspringenden Abbildungen \(dd\), \(ddd\ldots\) resp. mit \(d^2\), \(d^3\ldots\), so gelten auch für diese Operationen die gewöhnlichen Regeln der Differentiation, z. B.
\[d^2\varphi=\sum^r\frac{\partial\varphi}{\partial x_r}d^2x_r+\sum^{r,s}\frac{\partial^2\varphi}{\partial x_r\partial x_s}dx_rdx_s.\]
Genügen die \(n\) Differentiale \(dx_r\) den partiellen Differentialgleichungen \(d^2x_r=0\) (was z. B. immer dann eintritt, wenn sie \emph{konstant} sind), so folgt
\[d^2\varphi=\sum^{r,s}\frac{\partial^2\varphi}{\partial x_r\partial x_s}dx_rdx_s,\]
und wenn man für \(\varphi\) eine ganze homogene Funktion zweiten Grades \(F=F(x_1, x_2, \ldots x_n)\) wählt, so wird
\[d^2F=2F(dx_1, dx_2, \ldots dx_n). \tag{46.}\]

Im Falle \(n=2\) wollen wir mit \(x\), \(y\) die unabhängigen Variabeln und mit \(d\) einen Vektor bezeichnen, der den Bedingungen \(d^2x=d^2y=0\) genügt. Betrachten wir nun eine binäre quadratische Form
\[F=F(x, y)=Ax^2+Bxy+Cy^2 \tag{47.}\]
und setzen deren Diskriminante
\[B^2-4AC=D, \tag{48.}\]
so wird
\[\left\{\begin{aligned} dF&=(2Ax+By)dx+(Bx+2Cy)dy\\ &=x(2Adx+Bdy)+y(Bdx+2Cdy) \end{aligned}\right. \tag{49.}\]
und
\[\frac{1}{2}d^2F=Adx^2+Bdxdy+Cdy^2=F(dx, dy). \tag{50.}\]
Diese Gleichungen lassen sich, wenn man die Multiplikation der binären Substitutionen benutzt, auch in der Form
\[\begin{pmatrix} 2F, & dF\\ dF, & d^2F \end{pmatrix}=\begin{pmatrix} x, & y\\ dx, & dy \end{pmatrix}\begin{pmatrix} 2A, & B\\ B, & 2C \end{pmatrix}\begin{pmatrix} x, & dx\\ y, & dy \end{pmatrix} \tag{51.}\] \NFolio{T05}{18}darstellen, und aus dem Satze über die Determinante eines Produktes von Substitutionen ergibt sich
\[dF^2-2Fd^2F=D(xdy-ydx)^2. \tag{52.}\]
Es braucht aber kaum gesagt zu werden, daß dies nichts anderes ist als der bekannte, auch in \Go{de-T05-s1}{§ 1} benutzte Fundamentalsatz für die Transformation einer binären quadratischen Form \(F\) von der Diskriminante \(D\) durch eine binäre Substitution \(\begin{pmatrix} x, & dx\\ y, & dy \end{pmatrix}\), und daß der vorstehende Beweis ganz unabhängig von der hier vorgetragenen Theorie der Vektoren ist; der Satz sollte nur im Anschluß an diese Theorie in einer solchen Form dargestellt werden, wie wir ihn demnächst gebrauchen werden.

\Head{\SecMark{T05-s4}{§ 4}§ 4.}
Wir kehren jetzt zu der in \Go{de-T05-s1}{§ 1} geführten Untersuchung zurück, um sie in anderer Form zu wiederholen und fortzusetzen. Wir betrachten, wie dort, drei Paare von unabhängigen Variabeln \((x_1, y_1)\), \((x_2, y_2)\), \((x_3, y_3)\), die wir kurz die Paare \(z_1\), \(z_2\), \(z_3\) nennen, und wollen in diesem sechsfach ausgedehnten analytischen Raume die Eigenschaften einer \emph{binären trilinearen Form} \(H\) untersuchen, d. h. einer ganzen Funktion, welche in bezug auf jedes der drei Paare homogen vom ersten Grade ist. Hieraus folgt zunächst
\[H=x_1\frac{\partial H}{\partial x_1}+y_1\frac{\partial H}{\partial y_1}=x_2\frac{\partial H}{\partial x_2}+y_2\frac{\partial H}{\partial y_2}=x_3\frac{\partial H}{\partial x_3}+y_3\frac{\partial H}{\partial y_3}. \tag{53.}\]

Bezeichnen wir (wie in \Go{de-T05-s1}{§ 1}) mit \(r\), \(s\), \(t\) irgend eine Permutation der drei Indizes 1, 2, 3, so können wir drei \emph{Vektoren} \(d_1\), \(d_2\), \(d_3\) durch die gemeinsame Definition
\[d_r\varphi=\frac{\partial\varphi}{\partial x_r}\frac{\partial H}{\partial y_r}-\frac{\partial\varphi}{\partial y_r}\frac{\partial H}{\partial x_r} \tag{54.}\]
einführen, wo \(\varphi\), wie immer im folgenden, jede willkürliche Funktion der sechs Variabeln bedeuten soll. Zufolge (32.) ist daher
\[d_rx_r=\frac{\partial H}{\partial y_r}, \quad d_ry_r=-\frac{\partial H}{\partial x_r} \tag{55.}\]
und
\[d_rx_s=d_ry_s=d_rx_t=d_ry_t=0; \tag{56.}\]
für den Vektor \(d_r\) verhalten sich daher die Paare \(z_s\), \(z_t\) wie Konstanten, \NFolio{T05}{19}während \(d_rx_r\), \(d_ry_r\) bilineare Funktionen dieser beiden Paare, also konstant in bezug auf das Paar \(z_r\) sind. Ist daher \(\varphi\) homogen in bezug auf jedes einzelne Paar und zwar vom Grade \(m_r\) in bezug auf \(z_r\), so ist \(d_r\varphi\) homogen von den Graden \(m_r-1\), \(m_s+1\), \(m_t+1\) in bezug auf die Paare \(z_r\), \(z_s\), \(z_t\). Aus (54.) folgt zunächst
\[d_rH=0, \tag{57.}\]
und zufolge (55.) nehmen die Gleichungen (53.) die Form
\[H=y_sd_sx_s-x_sd_sy_s \tag{58.}\]
an.

Um nun den in (40.) erklärten Vektor \((d_r, d_s)=-(d_s, d_r)\) zu bilden, entwickeln wir die Gleichung (57.), indem wir die Operation \(d_r\) an dem Ausdruck (58.) mit Rücksicht auf (56.) vollziehen, woraus \(y_sd_rd_sx_s=x_sd_rd_sy_s\) folgt; setzt man diese durch \(x_s\) und \(y_s\), also auch durch \(x_sy_s\) teilbare ganze Funktion \(=x_sy_sF_{r,s}\), so wird
\[d_rd_sx_s=x_sF_{r,s}, \quad d_rd_sy_s=y_sF_{r,s}. \tag{59.}\]
Da nun \(d_sx_s\), \(d_sy_s\) bilineare Funktionen von \(z_r\), \(z_t\), also \(d_rd_sx_s\) und \(d_rd_sy_s\) homogen vom ersten Grade in bezug auf \(z_s\), vom zweiten Grade in bezug auf \(z_t\) und frei von \(z_r\) sind, so ist \(F_{r,s}\) \emph{eine binäre quadratische Form des Paares} \(z_t\) mit konstanten Koeffizienten. Zufolge (56.) ist nun
\[d_sd_rx_s=d_sd_ry_s=0,\]
mithin können wir die Gleichungen (59.) durch
\[(d_r, d_s)x_s=x_sF_{r,s}, \quad (d_r, d_s)y_s=y_sF_{r,s}\]
ersetzen; vertauscht man \(r\) mit \(s\), wodurch \((d_r, d_s)\) in \((d_s, d_r)=-(d_r, d_s)\) übergeht, so folgt hieraus
\[(d_r, d_s)x_r=-x_rF_{s,r}, \quad (d_r, d_s)y_r=-y_rF_{s,r},\]
wo \(F_{s,r}\) ebenfalls eine quadratische Form des Paares \(z_t\) bedeutet. Da ferner die Variabeln \(x_t\), \(y_t\) sich für beide Vektoren \(d_r\), \(d_s\) wie Konstanten verhalten, so ist \((d_r, d_s)x_t=0\), \((d_r, d_s)y_t=0\).

Hiermit ist der Vektor \((d_r, d_s)\) vollständig bestimmt, und zufolge (32.) wird
\[(d_r, d_s)\varphi=F_{r,s}\left(x_s\frac{\partial\varphi}{\partial x_s}+y_s\frac{\partial\varphi}{\partial y_s}\right)-F_{s,r}\left(x_r\frac{\partial\varphi}{\partial x_r}+y_r\frac{\partial\varphi}{\partial y_r}\right). \tag{60.}\]

\NFolio{T05}{20}Dies Resultat gibt Veranlassung, drei neue, von der Form \(H\) ganz unabhängige \emph{Vektoren} \(e_1\), \(e_2\), \(e_3\) durch die gemeinsame Erklärung
\[e_r\varphi=x_r\frac{\partial\varphi}{\partial x_r}+y_r\frac{\partial\varphi}{\partial x_r}\text{\Sic{d099}} \tag{61.}\]
einzuführen, woraus
\[e_rx_r=x_r, \quad e_ry_r=y_r \tag{62.}\]
und
\[e_rx_s=e_ry_s=e_rx_t=e_ry_t=0 \tag{63.}\]
folgt. Daß eine Funktion \(\varphi\) \emph{homogen} in bezug auf das Paar \(z_r\) und zwar vom Grade \(m_r\) ist, wird jetzt durch \(e_r\varphi=m_r\varphi\) ausgedrückt; die Gleichungen (53.) lauten daher
\[e_rH=H, \tag{64.}\]
und die Gleichung (60.) geht über in
\[(d_r, d_s)\varphi=F_{r,s}e_s\varphi-F_{s,r}e_r\varphi.\]

Setzt man nun \(\varphi=H\) und bedenkt, daß zufolge (57.) auch \((d_r, d_s)H=0\) ist, so erhält man \((F_{r,s}-F_{s,r})H=0\), und da wir annehmen, daß die Form \(H\) nicht identisch verschwindet, so ergibt sich \(F_{r,s}=F_{s,r}\) (was übrigens auch in dem ausgeschlossenen Fall \(H=0\) gelten würde, weil zufolge (55.), (59.) dann beide Formen \(F_{r,s}\), \(F_{s,r}\) identisch verschwinden); wir dürfen daher diese quadratische Form des Paares \(z_t\) einfacher durch \(F_t=F_t(x_t, y_t)\) bezeichnen, und zugleich nimmt die vorhergehende Gleichung die Form
\[(d_r, d_s)\varphi=F_t(e_s\varphi-e_r\varphi) \tag{65.}\]
an, welche nach (34.) symbolisch auch durch
\[(d_r, d_s)=F_t(e_s-e_r) \tag{66.}\]
ausgedrückt werden kann, und die Gleichungen (59.) lauten jetzt
\[d_rd_sx_s=x_sF_t, \quad d_rd_sy_s=y_sF_t. \tag{67.}\]

Daß übrigens die durch die erste Gleichung (59.) vollständig definierte Größe \(F_{r,s}\),\Sic{d100} symmetrisch in bezug auf \(r\), \(s\) ist, hätte man schon dort leicht zeigen können; denn setzt man in (54.) die willkürliche Funktion
\[\varphi=d_sx_s=\frac{\partial H}{\partial y_s},\] \NFolio{T05}{21}so erhält man
\[x_sF_{r,s}=\frac{\partial^2H}{\partial x_r\partial y_s}\frac{\partial H}{\partial y_r}-\frac{\partial^2H}{\partial y_r\partial y_s}\frac{\partial H}{\partial x_r},\]
und da die hier auftretenden Derivierten zweiter Ordnung ebenso wie \(F_{r,s}\) nur noch die beiden Variabeln \(x_t\), \(y_t\) enthalten, so ergibt sich die genannte Symmetrie durch partielle Derivation nach \(x_s\), und wir erhalten für die Form \(F_{r,s}=F_{s,r}=F_t\) den Ausdruck
\[F_t=\frac{\partial^2H}{\partial x_r\partial y_s}\frac{\partial^2H}{\partial y_r\partial x_s}-\frac{\partial^2H}{\partial y_r\partial y_s}\frac{\partial^2H}{\partial x_r\partial x_s}. \tag{68.}\]
Um jetzt den Zusammenhang der gegenwärtigen Untersuchung mit der in \Go{de-T05-s1}{§ 1} deutlich zu machen, bemerke ich Folgendes. Identifiziert man die Form \(H\) mit der dort in (12.) dargestellten Funktion, so sind die Konstanten \(\alpha_0\), \(\beta_0\), \(\alpha_r\), \(\beta_r\) resp. die Koeffizienten von \(x_1x_2x_3\), \(y_1y_2y_3\), \(x_ry_sy_t\), \(y_rx_sx_t\); die in (55.) erklärten Größen \(d_rx_r\), \(d_ry_r\) sind identisch mit den Funktionen \(X_r\), \(Y_r\) in (10.), und der vorstehende Ausdruck für \(F_t\) stimmt vollständig mit der dortigen Definition (1.) der drei Formen \(F_1\), \(F_2\), \(F_3\) überein.~---

Den Satz (65.) wenden wir jetzt auf zwei Beispiele an. Setzt man zuerst \(\varphi=F_s\), so folgt
\[d_rd_sF_s=2F_sF_t, \tag{69.}\]
weil \(d_rF_s=0\), \(e_sF_s=2F_s\), \(e_rF_s=0\) ist. Setzt man zweitens \(\varphi=d_tx_t\) und bedenkt, daß diese Funktion bilinear in bezug auf die beiden Paare \(z_r\), \(z_s\), daß also
\[e_sd_tx_t=e_rd_tx_t=d_tx_t \tag{70.}\]
ist, so erhält man \(d_rd_sd_tx_t=d_sd_rd_tx_t\); zufolge (67.) ist aber \(d_sd_tx_t=x_tF_r\) und \(d_rd_tx_t=x_tF_s\), mithin wird \(d_r(x_tF_r)=d_s(x_tF_s)\), und da \(x_t\) für beide Vektoren \(d_r\), \(d_s\) konstant ist, so folgt der wichtige Satz
\[d_rF_r=d_sF_s. \tag{71.}\]

Diese Funktion ist also symmetrisch in bezug auf alle drei Indizes 1, 2, 3 und offenbar eine neue trilineare Form, die wir mit \(H'\) bezeichnen und \emph{die zu \(H\) adjungierte Form} nennen wollen; es ist also
\[H'=d_1F_1=d_2F_2=d_3F_3, \tag{72.}\]
und der Satz (69.) geht in
\[d_rH'=d_r^2F_r=2F_sF_t \tag{73.}\] \NFolio{T05}{22}über. Da zufolge (55.) der Vektor \(d_r\) den Bedingungen \(d_r^2x_r=d_r^2y_r=0\) genügt, so können wir hier die am Schlusse von \Go{de-T05-s3}{§ 3} bewiesenen Sätze (50.), (52.) anwenden. Zufolge (50.) läßt sich die Gleichung (73.) auch in der Form
\[F_r(d_rx_r, d_ry_r)=F_sF_t \tag{74.}\]
darstellen, und dies Resultat ist offenbar vollständig identisch mit dem Hauptsatze (11.) in \Go{de-T05-s1}{§ 1}, welcher dort auf ganz anderem Wege bewiesen ist. Bezeichnet man ferner mit \(D_r\) die Diskriminante der Form \(F_r\), so folgt aus (52.) die Gleichung
\[d_rF_r^2-2F_rd_r^2F_r=D_r(x_rd_ry_r-y_rdx_r)^2,\text{\Sic{d101}}\]
welche zufolge (72.), (73.), (58.) die Form
\[H'^2-4F_rF_sF_t=D_rH^2\]
annimmt; da \(F_rF_sF_t=F_1F_2F_3\) und \(H\), \(H'\) symmetrisch in bezug auf die Indizes 1, 2, 3 sind, so folgt hieraus, daß die Formen \(F_1\), \(F_2\), \(F_3\) dieselbe Diskriminante
\[D=D_1=D_2=D_3 \tag{75.}\]
besitzen, was mit dem Satze (3.) in \Go{de-T05-s1}{§ 1} übereinstimmt, und zugleich ergibt sich, daß zwischen den beiden trilinearen Formen \(H\), \(H'\) und den drei quadratischen Formen \(F_1\), \(F_2\), \(F_3\) die Identität
\[H'^2-DH^2=4F_1F_2F_3 \tag{76.}\]
besteht.

Der Satz (71.), auf welchem die Einführung der zu \(H\) adjungierten Form \(H'\) beruht, läßt sich auf einem zwar nicht kürzeren, aber mehr symmetrischen Wege beweisen, den ich hier noch andeuten will. Aus den Definitionen (55.), (56.), (62.), (63.) ergibt sich leicht die Vektoridentität
\[(d_t, e_r)=-d_t; \tag{77.}\]
vertauscht man \(r\) mit \(s\) und subtrahiert, so folgt \((d_t, e_s-e_r)=0\), d. h. die beiden Vektoren \(d_t\) und \((e_s-e_r)\) sind permutabel. Unterwirft man daher die Gleichung (66.) nach der in (45.) angegebenen Regel dem Vektor \(d_t\) und benutzt das in (42.) erklärte Symbol, so erhält man
\[(d_t; d_r, d_s)=d_tF_t(e_s-e_r), \tag{78.}\] \NFolio{T05}{23}und aus dem Satze (43.) folgt
\[(d_2F_2-d_3F_3)e_1+(d_3F_3-d_1F_1)e_2+(d_1F_1-d_2F_2)e_3=0;\]
da aber die drei Vektoren \(e_1\), \(e_2\), \(e_3\) zufolge ihrer Definition (62.), (63.) offenbar ein irreduzibles System bilden, so müssen die drei Differenzen \((d_rF_r-d_sF_s)\) identisch verschwinden, wie zu beweisen war.

Ich bemerke endlich noch Folgendes. Wenn für eine partikuläre Form \(H\) die Form \(F_1\) identisch verschwindet, so muß zufolge (72.), (74.) auch \(H'\) und mindestens eine der beiden Formen \(F_2\), \(F_3\) identisch verschwinden. Man findet leicht, daß das Verschwinden der beiden Formen \(F_1\), \(F_2\) stets und nur dann eintritt, wenn \(H=h_{1,2}h_3\) ist, wo \(h_{1,2}\) eine bilineare Funktion der Paare \(z_1\), \(z_2\), und \(h_3\) eine lineare Funktion des Paares \(z_3\) bedeutet. Verschwinden alle drei Formen \(F_1\), \(F_2\), \(F_3\), so ist \(H=h_1h_2h_3\) ein Produkt von drei linearen Faktoren, und umgekehrt.

\Head{\SecMark{T05-s5}{§ 5}§ 5.}
Es liegt nahe, die eben geführte Untersuchung von der Form \(H\) auf die zu ihr adjungierte Form \(H'\) zu übertragen. Bezeichnet man mit \(d_r'\), \(F_r'\) die Vektoren und quadratischen Formen, die hierbei aus den auf \(H\) bezüglichen Vektoren und Formen \(d_r\), \(F_r\) hervorgehen, während die in (61.) erklärten Vektoren \(e_r\) ihre von \(H\) gänzlich unabhängige Bedeutung behalten, so ist
\[d_r'\varphi=\frac{\partial\varphi}{\partial x_r}\frac{\partial H'}{\partial y_r}-\frac{\partial\varphi}{\partial y_r}\frac{\partial H'}{\partial x_r}; \tag{79.}\]
hieraus folgt zunächst die mit (57.) analoge Gleichung
\[d_r'H'=0, \tag{80.}\]
und durch den Vergleich mit (54.), (73.) ergibt sich
\[d_r'H=-d_rH'=-2F_sF_t; \tag{81.}\]
ebenso entspricht der Gleichung (64.) die Gleichung
\[e_rH'=H'. \tag{82.}\]

Sodann bemerken wir, daß die drei Vektoren \(d_r\), \(e_r\), \(d_r'\) gewiß ein \emph{reduzibles} System bilden, weil die beiden Paare \(z_s\), \(z_t\) sich gegen sie wie \NFolio{T05}{24}Konstanten verhalten; es muß also eine Identität von der Form
\[\lambda d_r+\lambda'd_r'+\mu e_r=0\]
bestehen, wo \(\lambda\), \(\lambda'\), \(\mu\) Funktionen bedeuten, die nicht alle verschwinden; unterwirft man dieser Identität die beiden Formen \(H\), \(H'\) und berücksichtigt (57.), (64.), (80.), (81.), (82.), so folgt
\[\lambda'(-2F_sF_t)+\mu H=0, \quad \lambda(2F_sF_t)+\mu H'=0,\]
mithin wird
\[-H'd_r+Hd_r'+2F_sF_te_r=0. \tag{83.}\]

Wendet man dieses Resultat auf die Funktion \(F_r\) an und bedenkt, daß \(d_rF_r=H'\), \(e_rF_r=2F_r\) ist, so folgt
\[-H'^2+Hd_r'F_r+4F_rF_sF_t=0,\]
und zufolge (76.) ergibt sich
\[d_r'F_r=DH. \tag{84.}\]

Überträgt man jetzt den Satz (66.) auf die Form \(H'\), so erhält man
\[(d_r', d_s')=F_t'(e_s-e_r),\]
was als Definition der quadratischen Form \(F_t'\) angesehen werden kann. Läßt man diesen Vektor auf die Form \(F_s\) wirken, so wird die rechte Seite \(=2F_sF_t'\); da ferner \(d_r'F_s=0\), \(d_s'F_s=DH\), also \((d_r', d_s')F_s=d_r'd_s'F_s=Dd_r'H=D(-2F_sF_t)\) ist, so folgt
\[F_t'=-DF_t; \tag{85.}\]
die gemeinsame Diskriminante \(D'\) der drei Formen \(F_1'\), \(F_2'\), \(F_3'\) ist daher
\[D'=D^3, \tag{86.}\]
und die vorhergehende Vektoridentität wird
\[(d_r', d_s')=-DF_t(e_s-e_r)=-D(d_r, d_s). \tag{87.}\]

Endlich folgt aus der Definition (72.) der zu \(H\) adjungierten Form \(H'\), daß \emph{die zu \(H'\) adjungierte Form} \(=d_t'F_t'=-Dd_t'F_t=-D^2H\), also \emph{die mit \((-D^2)\) multiplizierte erste Form \(H\)} ist, und hiermit leuchtet ein, daß die Identität (76.) bei dem Übergang von \(H\) zu \(H'\) sich nur mit \((-D^3)\) multipliziert.~---

\NFolio{T05}{25}Die Form \(H\) und ihre Adjungierte \(H'\) bilden die Basis einer Schar von unendlich vielen trilinearen Formen
\[H''=Hp+H'q, \tag{88.}\]
wo \(p\), \(q\) zwei \emph{willkürliche Konstanten} bedeuten. Behandelt man eine solche Form \(H''\) ebenso wie \(H\) in \Go{de-T05-s4}{§ 4} und definiert drei ihr entsprechende Vektoren \(d_r''\) durch
\[d_r''\varphi=\frac{\partial\varphi}{\partial x_r}\frac{\partial H''}{\partial y_r}-\frac{\partial\varphi}{\partial y_r}\frac{\partial H''}{\partial x_r}, \tag{89.}\]
so wird offenbar
\[d_r''H_r''=0, \quad d_r''=pd_r+qd_r',\text{\Sic{d102}} \tag{90.}\]
und aus den für die Vektoren \(d_r\), \(d_r'\) gefundenen Resultaten ergibt sich
\[d_r''H=-2F_sF_tq, \quad d_r''H'=+2F_sF_tp, \tag{91.}\]
\[d_r''F_r=H'p+DHq, \tag{92.}\]
also
\[(d_r'', d_s'')F_s=d_r''d_s''F_s=2F_sF_tm, \tag{93.}\]
wo
\[m=p^2-Dq^2. \tag{94.}\]

Die aus der Form \(H''\) entspringenden quadratischen Formen \(F_1''\), \(F_2''\), \(F_3''\) sind nach (66.) durch die Vektoridentität
\[(d_r'', d_s'')=F_t''(e_s-e_r)\]
zu erklären, und aus (93.) folgt
\[F_t''=mF_t, \tag{95.}\]
\[(d_r'', d_s'')=mF_t(e_s-e_r)=m(d_r, d_s). \tag{96.}\]

Die Trias der zu den trilinearen Formen \(H''\) der Schar (88.) gehörenden quadratischen Formen ist daher \emph{invariant}, wenn man von gemeinsamen konstanten Faktoren \(m\) absieht. Drei solche Formen (95.) besitzen die gemeinsame Diskriminante
\[D''=Dm^2,\]
und für die zu \(H''\) adjungierte Form \(H'''=d_r''F_r''\) findet man nach (95.), (92.) den Ausdruck
\[H'''=m(H'p+DHq); \tag{97.}\]
diese Form ist daher ebenfalls in der Schar (88.) enthalten.

\NFolio{T05}{26}Um endlich die aus (76.) hervorgehende Identität
\[H'''^2-D''H''^2=4F_1''F_2''F_3'' \tag{98.}\]
zu bestätigen, wollen wir die \emph{Quadratwurzeln} aus den Diskriminanten \(D\) und \(D''=Dm^2\) einführen und ihren Zusammenhang immer so bestimmen, daß
\[\sqrt{D''}=m\sqrt{D} \tag{99.}\]
wird; dann folgt aus (88.), (97.) die Gleichung
\[H'''+H''\sqrt{D''}=m(p+q\sqrt{D})(H'+H\sqrt{D}); \tag{100.}\]
ersetzt man hierin \(\sqrt{D}\) durch \(-\sqrt{D}\), also auch \(\sqrt{D''}\) durch \(-\sqrt{D''}\), und multipliziert beide Gleichungen mit einander, so folgt
\[H'''^2-D''H''^2=m^3(H'^2-DH^2),\]
was zufolge (76.), (95.) mit der zu beweisenden Gleichung (98.) übereinstimmt.~---

Der in (96.) erhaltene Satz gibt noch zu folgenden Bemerkungen Veranlassung. Entwickelt man den Vektor \((d_r'', d_s'')\) nach den in \Go{de-T05-s3}{§ 3} angegebenen Regeln aus der Definition (90.), so wird
\[(d_r'', d_s'')=p^2(d_r, d_s)+pq\{(d_r, d_s')+(d_r', d_s)\}+q^2(d_r', d_s');\]
die Vergleichung mit (96.), wo \(m=p^2-Dq^2\), ergibt daher wieder den Satz (87.), und da der mit \(pq\) multiplizierte Vektor verschwinden muß, so erhält man den neuen Satz, daß der Vektor
\[(d_r, d_s')=(d_s, d_r'), \tag{101.}\]
also symmetrisch in bezug auf die beiden Indizes \(r\), \(s\) ist. Dasselbe Resultat ergibt sich auch, wenn man nach der in \Go{de-T05-s3}{§ 3} angegebenen Regel (45.) die Identität (83.) dem Vektor \(d_s\) unterwirft und hierbei die Sätze (66.), (77.) benutzt; auf diese Weise erhält man den symmetrischen Ausdruck
\[H(d_s, d_r')=F_t\{2F_rd_r-H'e_r+2F_sd_s-H'e_s\}, \tag{102.}\]
der sich aber noch einfacher darstellen läßt.

Führt man nämlich noch drei Vektoren \(\delta_1\), \(\delta_2\), \(\delta_3\) durch die gemeinsame Erklärung
\[\delta_r\varphi=\frac{\partial\varphi}{\partial x_r}\frac{\partial F_r}{\partial y_r}-\frac{\partial\varphi}{\partial y_r}\frac{\partial F_r}{\partial x_r} \tag{103.}\] \NFolio{T05}{27}ein,\Fn{Ich bemerke beiläufig, daß hieraus \(\delta_r^2x_r=Dx_r\), \(\delta_r^2y_r=Dy_r\) folgt.} so folgt unmittelbar
\[\delta_rF_r=0; \tag{104.}\]
vergleicht man ferner (103.) mit den Definitionen (54.), (79.) und berücksichtigt (72.), (84.), so erhält man
\[\delta_rH=-d_rF_r=-H', \quad \delta_rH'=-d_r'F_r=-DH. \tag{105.}\]
Die drei Vektoren \(\delta_r\), \(d_r\), \(e_r\) bilden offenbar wieder ein \emph{reduzibles} System, und wenn man ähnlich verfährt, wie bei der Herleitung des Satzes (83.), indem man die beiden vorstehenden Ausdrücke für \(\delta_rF_r\), \(\delta_rH\) benutzt, so ergibt sich
\[H\delta_r=2F_rd_r-H'e_r, \tag{106.}\]
wodurch die Gleichung (102.) in
\[(d_s, d_r')=F_t(\delta_r+\delta_s)=(d_r, d_s') \tag{107.}\]
übergeht. Eliminiert man aus den beiden Gleichungen (83.), (106.) einmal \(d_r\), dann \(e_r\), mit Rücksicht auf (76.), so erhält man noch zwei ähnliche Relationen, die sich aber auch aus (104.), (105.) ableiten ließen; das System dieser vier Gleichungen, durch welche die Abhängigkeit von je drei der vier Vektoren \(e_r\), \(d_r\), \(d_r'\), \(\delta_r\) ausgedrückt wird, ist das folgende:
\[\left\{\begin{array}{rrrrl} * & DHd_r & -H'd_r' & +2F_sF_t\delta_r & =0,\\ -DHe_r & * & +2F_rd_r' & -H'\delta_r & =0,\\ H'e_r & -2F_rd_r & * & +H\delta_r & =0,\\ -2F_sF_te_r & +H'd_r & -Hd_r' & * & =0. \end{array}\right. \tag{108.}\]

\Head{\SecMark{T05-s6}{§ 6}§ 6.}
Da jede binäre quadratische Form ein Produkt von zwei linearen Faktoren ist, so folgt aus (76.), daß jede der beiden konjugierten trilinearen Formen
\[U=\frac{1}{2}(H'+H\sqrt{D}), \quad V=\frac{1}{2}(H'-H\sqrt{D}), \tag{109.}\]
deren Produkt
\[UV=F_1F_2F_3 \tag{110.}\] \NFolio{T05}{28}ist, und welche als spezielle Fälle in der Schar der Formen (88.) enthalten sind, ein Produkt von drei linearen Faktoren ist. Wir nehmen im folgenden an, daß \(H\) eine allgemeine Form ist, d. h. daß ihre acht Koeffizienten \(\alpha\), \(\beta\) willkürliche Konstanten sind, und bezeichnen mit
\[\lambda_r=x_r+\omega_ry_r, \quad \mu_r=x_r+\omega_r'y_r \tag{111.}\]
lineare Funktionen des Paares \(z_r\), in denen die Variable \(x_r\) den Koeffizient\Sic{d103} 1 hat. Bezeichnet man ferner die Koeffizienten der Formen \(F_r\) wie in (1.), so kann man zufolge (110.) gleichzeitig
\[U=L\lambda_1\lambda_2\lambda_3, \quad V=M\mu_1\mu_2\mu_3 \tag{112.}\]
und
\[F_r=A_r\lambda_r\mu_r \tag{113.}\]
setzen, wo \(L\), \(M\) Konstanten sind, die der Bedingung
\[LM=A_1A_2A_3 \tag{114.}\]
genügen,\Fn{Bezeichnet man die den Koeffizienten \(\alpha\), \(\beta\) der Form \(H\) entsprechenden Koeffizienten von \(H'\) mit \(\alpha'\), \(\beta'\), so ist offenbar \(2L=\alpha_0'+\alpha_0\sqrt{D}\), \(2M=\alpha_0'-\alpha_0\sqrt{D}\).} und die Konstanten \(\omega_r\), \(\omega_r'\) sind als Wurzeln einer quadratischen Gleichung in ihrem Komplex durch
\[A_r(\omega_r+\omega_r')=B_r, \quad A_r\omega_r\omega_r'=C_r \tag{115.}\]
bestimmt; es kommt darauf an, sie genau von einander zu unterscheiden.

Läßt man die Form \(H''\) in (88.) mit der Form \(U\) in (109.) zusammenfallen, indem man \(2p=\sqrt{D}\), \(2q=1\) setzt, und behält für diese spezielle Form \(H''=U\) die Vektorbezeichnung \(d_r''\) bei, so verschwindet die Konstante \(m\) in (94.), mithin verschwinden zufolge (95.) auch die drei quadratischen Formen \(F_r''\) identisch, was mit den am Schluß von \Go{de-T05-s4}{§ 4} gemachten Bemerkungen vollständig übereinstimmt. Aus der Definition von \(d_r''\) und aus (112.) ergibt sich sodann
\[d_r''x_r=\frac{\partial U}{\partial y_r}=L\lambda_s\lambda_t\omega_r, \quad d_r''y_r=-\frac{\partial U}{\partial x_r}=-L\lambda_s\lambda_t,\]
und hieraus folgen die beiden Gleichungen
\[d_r''\lambda_r=0, \quad d_r''\mu_r=L\lambda_s\lambda_t(\omega_r-\omega_r'),\]
deren erste auch eine unmittelbare Folge der Gleichung \(d_r''H''=d_r''U=0\) \NFolio{T05}{29}ist. Zufolge (113.) wird daher
\[d_r''F_r=A_r\lambda_rd_r''\mu_r=A_rU(\omega_r-\omega_r'),\]
und da andererseits die Gleichung (92.) in
\[d_r''F_r=\frac{1}{2}(H'\sqrt{D}+DH)=U\sqrt{D}\]
übergeht, so ergibt die Vergleichung beider Ausdrücke das unterscheidende Resultat
\[A_r(\omega_r-\omega_r')=\sqrt{D}. \tag{116.}\]
Verbindet man dasselbe mit (115.), so folgt
\[\omega_r=\frac{B_r+\sqrt{D}}{2A_r}, \quad \omega_r'=\frac{B_r-\sqrt{D}}{2A_r}, \tag{117.}\]
und hierdurch sind die sechs linearen Funktionen \(\lambda_r\), \(\mu_r\) vollständig bestimmt.

Wir kehren nun noch einmal zu den durch die Form \(H\) gegebenen Vektoren \(d_r\) zurück, um ihnen die Funktionen \(U\), \(V\), \(\lambda_r\), \(\mu_r\) zu unterwerfen. Da \(d_rH=0\) und \(d_rH'=2F_sF_t\) ist, so folgt aus den Definitionen (109.)
\[d_rU=d_rV=F_sF_t;\]
andererseits ergibt sich aus den Darstellungen (112.)
\[d_rU=L\lambda_s\lambda_td_r\lambda_r, \quad d_rV=M\mu_s\mu_td_r\mu_r;\]
vergleicht man diese Ausdrücke mit einander und berücksichtigt (113.), (114.), so folgt
\[A_rd_r\lambda_r=M\mu_s\mu_t, \quad A_rd_r\mu_r=L\lambda_s\lambda_t, \tag{118.}\]
und die vorhergehenden Ausdrücke vereinigen sich in
\[d_rU=d_rV=F_sF_t=A_rd_r\lambda_rd_r\mu_r. \tag{119.}\]
Bedenkt man nun, daß die homogenen linearen Funktionen \(\lambda_r\), \(\mu_r\), wenn \(x_r\), \(y_r\) durch \(d_rx_r\), \(d_ry_r\) ersetzt werden, in \(d_r\lambda_r\), \(d_r\mu_r\) übergehen, so läßt sich diese letzte Gleichung zufolge (113.) auch in der Form
\[F_r(d_rx_r, d_ry_r)=F_sF_t\]
darstellen, die wir früher in (74.) erhalten haben, und die, wie schon bemerkt, mit dem Hauptsatze (11.) in \Go{de-T05-s1}{§ 1} übereinstimmt. Die Gleichungen (118.) dagegen enthalten eine wichtige Ergänzung zu diesem Transformationssatze, \NFolio{T05}{30}weil sie lehren, in welcher Weise hierbei die beiden Linearfaktoren von \(F_r\) sich transformieren, und dies ist von Bedeutung für die \emph{Art}, in welcher nach \Name{Gauß} die Formen \(F_s\), \(F_t\) in die Transformation eintreten (vergl. den Schluß von \Go{de-T05-s2}{§ 2}).

In ähnlicher Weise folgt aus (105.), wenn man den Vektor \(\delta_r\) auf die Darstellungen (109.), (112.) wirken läßt,
\[\left\{\begin{aligned} \delta_rU&=-U\sqrt{D}, \quad \delta_rV=V\sqrt{D},\\ \delta_r\lambda_r&=-\lambda_r\sqrt{D}, \quad \delta_r\mu_r=\mu_r\sqrt{D}, \end{aligned}\right. \tag{120.}\]
und hieraus nach (113.) wieder die Gleichung (104.).

\Head{\SecMark{T05-s7}{§ 7}§ 7.}
Es ist schon in \Go{de-T05-s1}{§ 1} bemerkt, daß die Diskriminante \(D\) der drei Formen \(F_1\), \(F_2\), \(F_3\) eine homogene Funktion vierten Grades von den acht Konstanten \(\alpha\), \(\beta\) ist, welche nach \Go{de-T05-s4}{§ 4} zugleich die Koeffizienten der Form \(H\) sind. Ich will jetzt zum Schluß noch auf die beherrschende Stellung aufmerksam machen, welche diese Funktion \(D\) einnimmt, indem ich nachweise, daß aus ihren partiellen Derivierten auch die Koeffizienten der zu \(H\) adjungierten Form \(H'\) und die der drei Formen \(F_1\), \(F_2\), \(F_3\) sich bilden lassen.

Nach \Go{de-T05-s4}{§ 4} sind \(\alpha_0\), \(\beta_0\), \(\alpha_r\), \(\beta_r\) resp. die Koeffizienten der Produkte \(x_1x_2x_3\), \(y_1y_2y_3\), \(x_ry_sy_t\), \(y_rx_sx_t\) in \(H\), d. h. es ist
\[\alpha_0=\frac{\partial^3H}{\partial x_r\partial x_s\partial x_t}, \quad \beta_0=\frac{\partial^3H}{\partial y_r\partial y_s\partial y_t}, \quad \alpha_r=\frac{\partial^3H}{\partial x_r\partial y_s\partial y_t}, \quad \beta_r=\frac{\partial^3H}{\partial y_r\partial x_s\partial x_t},\]
und wir wollen mit \(\alpha_0'\), \(\beta_0'\), \(\alpha_r'\), \(\beta_r'\) die entsprechenden Koeffizienten in der adjungierten Form \(H'\) bezeichnen. Für die letztere ergibt sich aus ihrer Definition (72.) der Ausdruck
\[\begin{aligned} H'=d_rF_r&=\frac{\partial F_r}{\partial x_r}\frac{\partial H}{\partial y_r}-\frac{\partial F_r}{\partial y_r}\frac{\partial H}{\partial x_r}\\ &=(2A_rx_r+B_ry_r)\frac{\partial H}{\partial y_r}-(B_rx_r+2C_ry_r)\frac{\partial H}{\partial x_r}, \end{aligned}\]
mithin wird
\[\frac{\partial H'}{\partial x_r}=2A_r\frac{\partial H}{\partial y_r}-B_r\frac{\partial H}{\partial x_r}, \quad \frac{\partial H'}{\partial y_r}=B_r\frac{\partial H}{\partial y_r}-2C_r\frac{\partial H}{\partial x_r},\] \NFolio{T05}{31}und durch fortgesetzte Derivationen erhält man daher
\[\left\{\begin{aligned} \alpha_0'&=2A_r\beta_r-B_r\alpha_0, \quad \beta_0'=B_r\beta_0-2C_r\alpha_r,\\ \alpha_r'&=2A_r\beta_0-B_r\alpha_r, \quad \beta_r'=B_r\beta_r-2C_r\alpha_0. \end{aligned}\right. \tag{121.}\]

Aus den in (2.) angegebenen Ausdrücken für die Koeffizienten \(A_r\), \(B_r\), \(C_r\) der Form \(F_r\) folgt nun
\[\begin{aligned} &\frac{\partial C_r}{\partial\alpha_0}=\frac{\partial A_r}{\partial\beta_0}=\frac{\partial C_r}{\partial\alpha_r}=\frac{\partial A_r}{\partial\beta_r}=0,\\ &\frac{\partial B_r}{\partial\beta_0}=\frac{\partial A_r}{\partial\alpha_r}=-\alpha_0, \quad \frac{\partial B_r}{\partial\alpha_0}=\frac{\partial C_r}{\partial\beta_r}=-\beta_0,\\ &\frac{\partial A_r}{\partial\alpha_0}=\frac{\partial B_r}{\partial\beta_r}=-\alpha_r, \quad \frac{\partial C_r}{\partial\beta_0}=\frac{\partial B_r}{\partial\alpha_r}=-\beta_r, \end{aligned}\]
mithin erhält man mit Rücksicht auf \(D=B_r^2-4A_rC_r\) für die Koeffizienten von \(H'\) die Formeln
\[\begin{aligned} \alpha_0'&=-2A_r\frac{\partial C_r}{\partial\beta_0}+B_r\frac{\partial B_r}{\partial\beta_0}=\frac{1}{2}\frac{\partial D}{\partial\beta_0},\\ \beta_0'&=-B_r\frac{\partial B_r}{\partial\alpha_0}+2C_r\frac{\partial A_r}{\partial\alpha_0}=-\frac{1}{2}\frac{\partial D}{\partial\alpha_0},\\ \alpha_r'&=-2A_r\frac{\partial C_r}{\partial\beta_r}+B_r\frac{\partial B_r}{\partial\beta_r}=\frac{1}{2}\frac{\partial D}{\partial\beta_r},\\ \beta_r'&=-B_r\frac{\partial B_r}{\partial\alpha_r}+2C_r\frac{\partial A_r}{\partial\alpha_r}=-\frac{1}{2}\frac{\partial D}{\partial\alpha_r}. \end{aligned}\]

Bezeichnet man daher mit \((\alpha, \beta)\) jedes der vier Paare \((\alpha_0, \beta_0)\), \((\alpha_1, \beta_1)\), \((\alpha_2, \beta_2)\), \((\alpha_3, \beta_3)\) und mit \((\alpha', \beta')\) das entsprechende Paar für die Form \(H'\), so wird
\[\alpha'=\frac{1}{2}\frac{\partial D}{\partial\beta}, \quad \beta'=-\frac{1}{2}\frac{\partial D}{\partial\alpha}. \tag{122.}\]

Hieraus erhält man für die beiden Paare \((\alpha_s', \beta_s')\), \((\alpha_t', \beta_t')\), indem man den Ausdruck \(D=B_r^2-4A_rC_r\) beibehält und die Derivierten von \(A_r\), \(B_r\), \(C_r\) gemäß (2.) bildet, die Ausdrücke
\[\left\{\begin{aligned} \alpha_s'&=B_r\alpha_s-2C_r\beta_t, \quad \beta_s'=2A_r\alpha_t-B_r\beta_s,\\ \alpha_t'&=B_r\alpha_t-2C_r\beta_s, \quad \beta_t'=2A_r\alpha_s-B_r\beta_t. \end{aligned}\right. \tag{123.}\]

Bedient man sich der Bezeichnung für die allgemeine Komposition von rechteckigen, nach Zeilen und Spalten geordneten Größensystemen (Matrizen), \NFolio{T05}{32}so kann man die acht Gleichungen (121.), (123.) in
\[\begin{pmatrix} B_r, & -2C_r\\ 2A_r, & -B_r \end{pmatrix}\begin{pmatrix} \beta_r, & \alpha_s, & \alpha_t, & \beta_0\\ \alpha_0, & \beta_t, & \beta_s, & \alpha_r \end{pmatrix}=\begin{pmatrix} \beta_r', & \alpha_s', & \alpha_t', & \beta_0'\\ \alpha_0', & \beta_t', & \beta_s', & \alpha_r' \end{pmatrix} \tag{124.}\]
zusammenfassen; permutiert man die Indizes \(r\), \(s\), \(t\), so erhält man für jeden der acht Koeffizienten \(\alpha'\), \(\beta'\), drei äußerlich verschiedene Ausdrücke, die alle aus (122.) entspringen, wenn man \(D\) wie in (3.) durch die Koeffizienten der Formen \(F_1\) oder \(F_2\) oder \(F_3\) darstellt.

Hiermit ist gezeigt, daß die Koeffizienten der zu \(H\) adjungierten Form \(H'\) durch Derivierte erster Ordnung von \(D\) dargestellt werden; durch fortgesetzte Derivation erhält man für die Koeffizienten der quadratischen Formen \(F_1\), \(F_2\), \(F_3\) die folgenden Ausdrücke
\[\left\{\begin{aligned} 6A_r&=\frac{\partial^2D}{\partial\beta_0\partial\beta_r}-\frac{\partial^2D}{\partial\alpha_s\partial\alpha_t}, \quad 6C_r=\frac{\partial^2D}{\partial\alpha_0\partial\alpha_r}-\frac{\partial^2D}{\partial\beta_s\partial\beta_t},\\ 6B_r&=\frac{\partial^2D}{\partial\alpha_s\partial\beta_s}+\frac{\partial^2D}{\partial\alpha_t\partial\beta_t}-\frac{\partial^2D}{\partial\alpha_r\partial\beta_r}-\frac{\partial^2D}{\partial\alpha_0\partial\beta_0}, \end{aligned}\right. \tag{125.}\]
deren Analogie mit den Darstellungen (2.) von \(-C_r\), \(-A_r\), \(+B_r\) ersichtlich ist; die Ausführung der Rechnung mag aber dem Leser überlassen bleiben.

Das in (122.) erhaltene Resultat reizt dazu, in dem von den sieben Paaren \((\alpha, \beta)\), \((x_r, y_r)\) gebildeten, vierzehnfach ausgedehnten Raume einen Vektor \(\delta\) einzuführen, welcher durch
\[\delta\alpha=\alpha', \quad \delta\beta=\beta', \quad \delta x_r=\delta y_r=0, \tag{126.}\]
also durch
\[\delta\varphi=\frac{1}{2}\sum^{(\alpha, \beta)}\left(\frac{\partial\varphi}{\partial\alpha}\frac{\partial D}{\partial\beta}-\frac{\partial\varphi}{\partial\beta}\frac{\partial D}{\partial\alpha}\right) \tag{127.}\]
definiert wird, wo \(\varphi\) eine willkürliche Funktion bedeutet, und die Summe über alle vier Paare \((\alpha, \beta)\) auszudehnen ist. Da \(H\) eine homogene lineare Funktion der Größen \(\alpha\), \(\beta\) ist, so folgt aus (126.) unmittelbar
\[\delta H=H'. \tag{128.}\]

Ersetzt man \(\varphi\) in (127.) durch \(\frac{\partial\varphi}{\partial x_r}\), \(\frac{\partial\varphi}{\partial y_r}\), so folgt
\[\delta\frac{\partial\varphi}{\partial x_r}=\frac{\partial\delta\varphi}{\partial x_r}, \quad \delta\frac{\partial\varphi}{\partial y_r}=\frac{\partial\delta\varphi}{\partial y_r}, \tag{129.}\]
d. h. der Vektor \(\delta\) ist permutabel mit den Vektoren \(\frac{\partial}{\partial x_r}\), \(\frac{\partial}{\partial y_r}\); bedeutet daher \NFolio{T05}{33}\(\psi_r\) eine beliebige Funktion, welche frei von den beiden Variabeln \(x_r\), \(y_r\) des Paares \(z_r\) ist, so hat \(\delta\psi_r\) dieselbe Eigenschaft, und wenn \(\varepsilon_r\) irgend einen der vier in (54.), (61.), (79.), (103.) erklärten Vektoren \(d_r\), \(e_r\), \(d_r'\), \(\delta_r\) bedeutet, die alle nur auf das Paar \(z_r\) wirken, so folgt hieraus
\[(\delta, \varepsilon_r)\psi_r=\delta\varepsilon_r\psi_r-\varepsilon_r\delta\psi_r=0,\]
weil \(\varepsilon_r\psi_r=\varepsilon_r\delta\psi_r=0\) ist. Um also einen solchen Vektor \((\delta, \varepsilon_r)\) vollständig zu bestimmen, braucht man nur noch die beiden Funktionen \((\delta, \varepsilon_r)x_r\) und \((\delta, \varepsilon_r)y_r\) zu ermitteln.

Beginnt man mit dem Vektor \(\varepsilon_r=d_r\) und berücksichtigt (126.), (128.), (129.), so erhält man
\[\begin{gathered} (\delta, d_r)x_r=\delta d_rx_r=\delta\frac{\partial H}{\partial y_r}=\frac{\partial\delta H}{\partial y_r}=\frac{\partial H'}{\partial y_r}=d_r'x_r\\ (\delta, d_r)y_r=\delta d_ry_r=\delta\left(-\frac{\partial H}{\partial x_r}\right)=-\frac{\partial\delta H}{\partial x_r}=-\frac{\partial H'}{\partial x_r}=d_r'y_r, \end{gathered}\]
und da zugleich \((\delta, d_r)\psi_r=0=d_r'\psi_r\) ist, so folgt
\[(\delta, d_r)=d_r'. \tag{130.}\]

Verfährt man ähnlich mit dem Vektor \(\varepsilon_r=e_r\), so ergibt sich, daß \(\delta\) permutabel mit \(e_r\), also auch mit \((e_s-e_r)\) ist, d. h. es ist
\[(\delta, e_r)=0, \quad (\delta, e_s-e_r)=0. \tag{131.}\]

Wendet man nun den Satz (43.) auf die drei Vektoren \(\delta\), \(d_r\), \(d_s\) an und bedenkt, daß
\[(d_r, d_s)=F_t(e_s-e_r), \quad (d_s, \delta)=-d_s', \quad (\delta, d_r)=d_r'\]
ist, so folgt zunächst
\[(\delta, F_t(e_s-e_r))-(d_r, d_s')+(d_s, d_r')=0;\]
zufolge (101.) ist aber \((d_r, d_s')=(d_s, d_r')\), und da nach der in (45.) angegebenen Regel
\[(\delta, F_t(e_s-e_r))=F_t(\delta, e_s-e_r)+\delta F_t(e_s-e_r)\]
ist, wo das erste Glied rechts nach (131.) verschwindet, so ist \(\delta F_t(e_s-e_r)=0\), und hieraus folgt
\[\delta F_t=0; \quad \delta A_t=\delta B_t=\delta C_t=0, \tag{132.}\] \NFolio{T05}{34}also auch
\[\delta D=0, \tag{133.}\]
was übrigens auch unmittelbar aus (127.) folgt.

Läßt man jetzt den Vektor (130.) auf \(F_r\) wirken, so wird
\[\delta d_rF_r-d_r\delta_rF_r=d_r'F_r, \text{ und da } d_rF_r=H', \quad \delta F_r=0, \quad d_r'F_r=DH\text{\Sic{d104}}\]
ist, so folgt
\[\delta^2H=\delta H'=DH, \tag{134.}\]
mithin
\[\delta^2\alpha=\delta\alpha'=D\alpha, \quad \delta^2\beta=\delta\beta'=D\beta, \tag{135.}\]
was sich auch aus (121.) mit Rücksicht auf \(\delta A_r=\delta B_r=\delta C_r=0\) leicht ergeben würde.

Verfährt man endlich auf dieselbe Weise mit den Vektoren \(d_r'\), \(\delta_r\), so erhält man, wie der Leser sofort finden wird,
\[(\delta, d_r')=Dd_r, \quad (\delta, \delta_r)=0. \tag{136.}\]

\selectlanguage{german}\frenchspacing
\UnitStart{U58}{1}{1855–1858. Gruppen-Studien}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} III (Braunschweig: Vieweg, 1932), pp.~439–445}
\NFolio{U58}{439}\ChapTitle{Aus den Gruppen-Studien (1855--1858).}
\Head{\SecMark{U58-h2982}{Komposition}\Sp{Komposition}.}
Ist \(m\) eine positive Zahl, so fragt sich, wie viele verschiedene Arten Gruppen \(M\) von \(m\) Objekten gibt es?~---

Ist \(\theta\) irgendein in \(M\) enthaltenes Objekt, so ist die Ordnung \(n\) von \(\theta\) jedenfalls ein Divisor von \(m\).

Umgekehrt, ist \(n\) irgendein Divisor von \(m\), so fragt sich, wie viele Objekte \(\theta\) von der Ordnung \(n\) sind in \(M\) enthalten? --- \Sp{Satz}: Diese Anzahl ist jedenfalls ein Multiplum \(\psi(n)\varphi(n)\) von der zahlentheoretischen Funktion \(\varphi(n)\); (wo \(\psi(n)\) auch \(=0\) sein kann, und im allgemeinen nicht eine vollständig bestimmte Funktion von \(n\) (wie \(\varphi(n)\)) bedeutet, sondern wesentlich von der Natur der Gruppe \(M\) abhängt). \(\ldots\)

\Sp{Anwendbar auf Drehungen}. \Sp{Quaternions}:

\(\ldots\) III) \(m=8\); \(1+\psi(2)+2\psi(4)+4\psi(8)=8\); da \(\psi(8)\) wieder \(=0\) sein soll, so bleibt \(\psi(2)+2\psi(4)=7\); also a priori folgende Fälle:
\[\begin{aligned}&\text{1. }\psi(4)=0;\quad \psi(2)=7\\&\text{2. }\psi(4)=1;\quad \psi(2)=5\\&\text{3. }\psi(4)=2;\quad \psi(2)=3\\&\text{4. }\psi(4)=3;\quad \psi(2)=1\end{aligned}\]

\(\ldots\) 4) \(\psi(4)=3\); \(\psi(2)=1\); es seien wieder \(\theta\), \(\theta_1\) zwei primitive Objekte \(4\)ter Ordnung aus verschiedenen Systemen.
\[M=1+\theta+\theta^2+\theta^3+\theta_1+\theta\theta_1+\theta^2\theta_1+\theta^3\theta_1\]
und also \(\theta\), \(\theta^3\), \(\theta_1\), \(\theta\theta_1\), \(\theta^2\theta_1\), \(\theta^3\theta_1\) sämtlich von der vierten Ordnung, also
\[\theta_1^2=\theta\theta_1\theta\theta_1=\theta^2\theta_1\theta^2\theta_1=\theta^3\theta_1\theta^3\theta_1=\theta^2.\] \NFolio{U58}{440}Also
\[\begin{gathered}\theta_1=\theta\theta_1\theta=\theta^2\theta_1\theta^2=\theta^3\theta_1\theta^3\\\theta_1\theta=\theta^3\theta_1\text{ und }\theta_1^2=\theta^2.\end{gathered}\]
Dann lautet das \Sp{Schema}:
\[\begin{array}{ccccccccccccccc}1&+&\theta&+&\theta^2&+&\theta^3&+&\theta_1&+&\theta\theta_1&+&\theta^2\theta_1&+&\theta^3\theta_1\\\theta&+&\theta^2&+&\theta^3&+&1&+&\theta^3\theta_1&+&\theta_1&+&\theta\theta_1&+&\theta^2\theta_1\\\theta^2&+&\theta^3&+&1&+&\theta&+&\theta^2\theta_1&+&\theta^3\theta_1&+&\theta_1&+&\theta\theta_1\\\theta^3&+&1&+&\theta&+&\theta^2&+&\theta\theta_1&+&\theta^2\theta_1&+&\theta^3\theta_1&+&\theta_1\\\theta_1&+&\theta\theta_1&+&\theta^2\theta_1&+&\theta^3\theta_1&+&\theta^2&+&\theta^3&+&1&+&\theta\\\theta\theta_1&+&\theta^2\theta_1&+&\theta^3\theta_1&+&\theta_1&+&\theta&+&\theta^2&+&\theta^3&+&1\\\theta^2\theta_1&+&\theta^3\theta_1&+&\theta_1&+&\theta\theta_1&+&1&+&\theta&+&\theta^2&+&\theta^3\\\theta^3\theta_1&+&\theta_1&+&\theta\theta_1&+&\theta^2\theta_1&+&\theta^3&+&1&+&\theta&+&\theta^2.\end{array}\]

\Head{\SecMark{U58-h2989}{Äquivalenz von Gruppen}\Sp{Äquivalenz von Gruppen}.}
Es sei \(M\) eine Gruppe von \(m\) Objekten; jedem in \(M\) enthaltenen Objekt \(\theta\) entspreche ein Objekt \(\theta_1\) in der Weise, daß jedem Produkt \(\theta\varphi\psi\ldots\lambda\) aus Objekten \(\theta\), \(\varphi\), \(\psi\), \(\ldots\), \(\lambda\), welche in \(M\) enthalten sind, das Produkt \(\theta_1\varphi_1\psi_1\ldots\lambda_1\) aus den entsprechenden Objekten \(\theta_1\), \(\varphi_1\), \(\psi_1\), \(\ldots\), \(\lambda_1\) entspreche. Der Komplex der \(m_1\) \Sp{voneinander verschiedenen} Objekte \(\theta_1\) werde mit \(M_1\) bezeichnet.

\Sp{Satz} 1: Der Komplex \(M_1\) ist eine Gruppe. --- \Sp{Beweis}. Sind \(\theta_1\), \(\varphi_1\) in \(M_1\) enthalten, so gibt es in \(M\) (mindestens) ein \(\theta\), welchem \(\theta_1\), ferner (mindestens) ein \(\varphi\), welchem \(\varphi_1\) entspricht; dem \(\theta\varphi\) entspricht \(\theta_1\varphi_1\); folglich ist \(\theta_1\varphi_1\) in \(M_1\) enthalten.

\Sp{Satz} 2: Es sei \(\theta\) irgendein Objekt der Gruppe \(M\), welchem das Objekt \(\theta_1\) der Gruppe \(M_1\) entspricht; \Sp{alle} \(n\) Objekte der Gruppe \(M\), welchen ein und dasselbe \(\theta_1\) entspricht, können in die Form \(\theta\varphi\) oder \(\psi\theta\) gebracht werden, wo \(\varphi\) und \(\psi\) stets Objekte der Gruppe \(M\) sind. Dem \(\theta\varphi\) entspricht nun \(\theta_1\varphi_1=\theta_1\), also ist \(\varphi_1=1\); ebenso entspricht jedem \(\psi\theta\) ein Objekt \(\psi_1\theta_1=\theta_1\), also ist auch \(\psi_1=1\). Also entspricht sämtlichen \(n\) Objekten \(\varphi\), sowie sämtlichen \(n\) Objekten \(\psi\) das Objekt \(1\) der Gruppe \(M_1\). Umgekehrt ist \(\varphi\) ein Objekt von \(M\), dem das Objekt \(1\) entspricht, so entspricht \(\theta_1\) sowohl \(\theta\varphi\) als auch \(\varphi\theta\). Der Komplex aller der \(n\) in \(M\) enthaltenen Objekte \(\varphi\), denen das Objekt \(1\) entspricht, bildet eine Gruppe, und zwar einen \Sp{eigentlichen Divisor} von \(M\); dann ist \(m=m_1n\).

\NFolio{U58}{441}\Sp{Satz} 3: Man bezeichne mit \(N\) die Gruppe aller \(n\) in \(M\) enthaltenen Objekte, denen das Objekt \(1\) entspricht; so kann man
\[M=N+N\theta'+N\theta''+\cdots+N\theta^{(m_1-1)}\]
setzen. Allen in einem Komplex \(N\theta=\theta N\) enthaltenen \(n\) Objekten entspricht ein und dasselbe Objekt \(\theta_1\) der Gruppe \(M_1\). Die \(m_1\) Komplexe \(N\), \(N'\), \(N''\), \(\ldots\), \(N^{(m_1-1)}\) gestatten bekanntlich wieder eine Komposition \(N^{(p)}N^{(q)}=N^{(r)}\). Diese \(m_1\) Komplexe bilden daher eine Gruppe von \(m_1\) Objekten, und offenbar entspricht jedem Komplex \(N^{(p)}\) ein Objekt \(\theta_1^{(p)}\) der Gruppe \(M_1\) in der Weise, daß jedem Produkte \(N^{(p)}N^{(q)}\) das Objekt \(\theta_1^{(p)}\theta_1^{(q)}\) der Gruppe \(M_1\) entspricht. Und jedem Objekte \(\theta_1\) der Gruppe \(M_1\) entspricht ein Komplex \(N\theta=\theta N\), aber auch nur einer.

\Sp{Definitionen}: Von zwei Gruppen wie \(M\) und \(M_1\) wollen wir sagen: die Art von \(M_1\) ist unter der Art von \(M\) enthalten, die Art von \(M\) enthält die Art von \(M_1\). --- Ist daher \(N\) ein eigentlicher Divisor von \(M=N+N'+\cdots\), so ist die Art der Gruppe der Komplexe \(N\), \(N'\), etc. unter der Art von \(M\) enthalten. --- Enthalten die Arten zweier Gruppen \(M\) und \(M_1\) sich gegenseitig, so sollen diese beiden Gruppen äquivalent oder von derselben Art heißen. --- Zwei äquivalente Gruppen haben stets denselben Grad; jedem Divisor der einen entspricht ein äquivalenter Divisor der andern. Sind zwei Gruppen einer dritten äquivalent, so sind sie untereinander äquivalent. --- Sind \(M\) und \(M_1\) äquivalent, so entspricht jedem in \(M\) enthaltenen Objekt \(\theta\) ein in \(M_1\) enthaltenes Objekt \(\theta_1\) auf die angegebene Weise; wir sagen, daß \(M\) durch die Substitution \(S=\left(\begin{array}{llll}1,\penalty300 &\theta,\penalty300 &\theta',\penalty300 &\ldots\\1,\penalty300 &\theta_1,\penalty300 &\theta_1',\penalty300 &\ldots\end{array}\right)\) in \(M_1\) übergeht. Durch wieviel verschiedene Substitutionen geht \(M\) in \(M_1\) über? Es sei \(T_1\) das Symbol für alle Substitutionen, durch welche \(M_1\) in sich selbst übergeht, \(S\) eine bestimmte Substitution, durch welche \(M\) in \(M_1\) übergeht, so geht \(M\) durch sämtliche Substitutionen \(ST_1\) in \(M_1\) über; ebenso durch \(TS\). Umgekehrt jede Substitution, durch welche \(M\) in \(M_1\) übergeht, ist sowohl in der Form \(ST_1\) als in der Form \(TS\) enthalten; denn bringt man, was immer und (für ein bestimmtes \(S\)) nur auf eine einzige Weise möglich ist, eine solche Substitution auf die Formen \(ST_1'\) und \(T'S\), so folgt, daß \(M_1\) durch \(T_1'\) in \(M_1\), \(M\) durch \(T'\) in \(M\) übergeht. --- Es fragt sich also, durch wieviel Substitutionen \(T\) geht eine Gruppe \(M\) in sich selbst über? \NFolio{U58}{442}Die Substitutionen \(T\) beziehen sich auf die \(m\) Objekte der Gruppe \(M\) (Permutationen), lassen aber alle das Objekt \(1\) ungeändert. Der Komplex aller Substitutionen \(T\) \Sp{bildet eine Gruppe}. Der Komplex aller Objekte der Gruppe \(M\), welche durch sämtliche Substitutionen \(T\) ungeändert bleiben, bildet eine Gruppe. --- Eine \Sp{reguläre} Gruppe vom Grade \(m\) ist auf \(\varphi(m)\) Arten sich selbst äquivalent.~---

\Sp{Satz} ?: Ist \(M\) eine Gruppe von \(m\) Objekten, und \(p\) eine in \(m\) aufgehende Primzahl, so enthält \(M\) jedenfalls ein Objekt \(p\)ter Ordnung.~---

\Sp{Versuch zu einem Beweise}. Gesetzt der Satz wäre falsch, so muß es einen kleinsten Grad \(m\geqq 6\) geben, für welchen er falsch ist, so daß er für alle Gruppen von kleinerm Grade als \(m\) richtig ist. Dann sei \(M\) eine Gruppe vom Grade \(m\), welche kein Objekt \(p^{\text{ter}}\) Ordnung enthält, obgleich \(p\) eine in \(m\) aufgehende Primzahl ist. Man kann \(m=p^{\omega}.n\) setzen, wo \(n\) nicht durch \(p\) teilbar ist; \(n\) kann \Sp{nicht} \(=1\) sein, weil die Richtigkeit des Satzes für \(m=p^{\omega}\) einleuchtet.

Der Grad \(k<m\) einer jeden Gruppe \(K<M\), welche ein Divisor von \(M\) ist, muß ein Divisor von \(n\) sein; denn dieser Grad \(k\) ist jedenfalls ein Divisor von \(m=p^{\omega}.n\), wäre er aber teilbar durch \(p\), so wäre, da \(K\) auch kein Objekt \(p^{\text{ter}}\) Ordnung enthalten kann, der Satz auch für \(k<m\) falsch. Die Ordnung eines jeden in \(M\) enthaltenen Objekts ist ein Divisor von \(n\). Ist \(\delta\) irgendein Divisor von \(n\), \(\psi(\delta)\) die Anzahl der regulären Gruppen vom Grade \(\delta\), so ist
\[\sum\psi(\delta)\varphi(\delta)=p^{\omega}.n;\quad \sum\varphi(\delta)=n.\]
Ist nun \(K\) irgendein Divisor von \(M\) (von einem Grade \(1<k<m\), solche gibt es), und \(H\) der Komplex aller in \(M\) enthaltenen Objekte \(\varphi\), für welche \(\varphi^{-1}K\varphi=K\) ist; so ist \(H\) eine Gruppe, Divisor von \(M\), und eigentliches Multiplum von \(K\); der Grad \(h\) von \(H\) ist \Sp{entweder} \(=m\), wenn \(K\) \Sp{eigentlicher} Divisor von \(M\), \Sp{oder} ein Divisor von \(n\), wenn \(K\) \Sp{uneigentlicher} Divisor von \(M\) ist. Es sei \(m=\mu h\), \(h=\nu k\).

Ist nun 1) \(K<M\) eigentlicher Divisor von \(M\), also \(h=m\), \(\mu=1\), \(\nu\) teilbar durch \(p^{\omega}\); \(m=\nu k\); so zerfällt \(M\) in \(\nu\) Komplexe
\[M=K+K_1+\cdots+K_{\nu-1},\] \NFolio{U58}{443}welche kompositionsfähig sind (\(K_{\alpha}K_{\beta}=K_{\gamma}\)) und so eine Gruppe vom Grade \(\nu\) bilden. Da \(\nu<m\), so enthält diese Gruppe mindestens einen Komplex \(p^{\text{ter}}\) Ordnung \(K_1=K\varphi=\varphi K\), so daß \(K_1^p=K\); es muß also \(\varphi^p\) die niedrigste Potenz von \(\varphi\) in \(K\) enthalten sein; dann ist die Ordnung von \(\varphi\) ein Multiplum von \(p\); folglich enthielte \(M\) doch auch Objekte von der \(p^{\text{ten}}\) Ordnung.

Hieraus folgt, daß \(M\) außer \(1\) und sich selbst nur \Sp{uneigentliche} Divisoren enthalten kann.

Es ist also für jeden (von \(1\) und \(M\) verschiedenen) Divisor \(K\) von \(M\):
\[h\geqq k\text{ ein Divisor von }n;\ \mu\text{ teilbar durch }p^{\omega};\ \nu\geqq 1;\ \mu<m.\]
Die Anzahl \(\mu\) der voneinander verschiedenen mit \(K\) konjugierten Gruppen ist daher stets teilbar durch \(p^{\omega}\). Ist daher \(\delta'>1\) ein Divisor von \(n\), so ist auch \(\psi(\delta')\) teilbar durch \(p^{\omega}\). Also wäre
\[p^{\omega}.n=\sum\psi(\delta)\varphi(\delta)=1+\sum{}'\psi(\delta')\varphi(\delta')=1+p^{\omega}\times x,\]
was \Sp{unmöglich} ist.

\Sp{Also ist der Satz bewiesen}.

\Head{\SecMark{U58-h3002}{Sätze über Gruppen M, deren Grade m Potenzen pω einer Primzahl p sind}\Sp{Sätze über Gruppen} \(M\), \Sp{deren Grade} \(m\) \Sp{Potenzen} \(p^{\omega}\) \Sp{einer Primzahl} \(p\) \Sp{sind}.}
Bezeichnet \(\psi(p^{\alpha})=\psi_{\alpha}\) die Anzahl der regulären Gruppen vom Grade \(p^{\alpha}\), welche Divisoren von \(M\) sind, so ist
\[\psi_0.\varphi(1)+\psi_1\varphi(p)+\cdots+\psi_{\alpha}\varphi(p^{\alpha})+\cdots+\psi_{\omega}\varphi(p^{\omega})=p^{\omega}\]
oder, da \(\psi_0=1\) und \(\varphi(p^{\alpha})=(p-1)p^{\alpha-1}\) ist,
\[\begin{aligned}\psi_1+p\psi_2+\cdots+p^{\alpha-1}\psi_{\alpha}+\cdots+p^{\omega-1}\psi_{\omega}&=\frac{p^{\omega}-1}{p-1}\\&=1+p+\cdots+p^{\omega-1}.\end{aligned}\]
Ist ferner \(\psi_{\alpha}=0\), so ist auch \(\psi_{\alpha+1}=\psi_{\alpha+2}=\text{etc.}=0\); offenbar kann \(\psi_1\) nie \(=0\) sein, weil \(\psi_1\equiv 1\ (\text{mod } p)\); ist ferner \(\psi_{\omega}\) von Null verschieden, so ist \(\psi_1=\psi_2=\cdots=\psi_{\omega}=1\), also die Gruppe regulär, und umgekehrt.

Gesetzt nun \(\overset{\alpha}{P}\) ist ein regulärer Divisor von dem Grade \(p^{\alpha}\), und \(\overset{\alpha}{\mathfrak{P}}\) der Komplex aller in \(M\) enthaltenen Objekte \(\varphi\), für welche \(\varphi^{-1}\overset{\alpha}{P}\varphi\) \NFolio{U58}{444}\(=\overset{\alpha}{P}\) ist, so ist \(\overset{\alpha}{\mathfrak{P}}\) eine Gruppe, ein Divisor von \(M\), und ein Multiplum von \(\overset{\alpha}{P}\); der Grad von \(\overset{\alpha}{\mathfrak{P}}\) ist daher \(=p^{\alpha+\varepsilon}\), worin \(\varepsilon\) die Werte \(0\), \(1\), \(2\), \(\ldots(\omega-\alpha)\) haben kann; dann ist die Anzahl der voneinander verschiedenen mit \(\overset{\alpha}{P}\) konjugierten Gruppen \(=p^{\omega-\alpha-\varepsilon}\). Man kann daher setzen
\[\begin{aligned}\psi_{\alpha}=(\alpha,0)+p(\alpha,1)+\cdots&+p^{\omega-\alpha-\varepsilon}(\alpha,\omega-\alpha-\varepsilon)+\cdots\\&+p^{\omega-\alpha}(\alpha,\omega-\alpha),\end{aligned}\]
und hierin bedeutet \((\alpha,\lambda)\) die Anzahl der Systeme von konjugierten regulären Gruppen vom Grade \(p^{\alpha}\), deren jedes aus \(p^{\lambda}\) konjugierten Gruppen besteht. Man kann daher
\[(1,0)+p\{(1,1)+(2,0)\}+p^2\{(1,2)+(2,1)+(3,0)\}+\text{etc.}=\frac{p^{\omega}-1}{p-1}\]
setzen. Da also \((1,0)\equiv 1\ (\text{mod } p)\) ist, so kann \((1,0)\) nicht Null sein. Mithin existiert stets \Sp{mindestens eine} (reguläre) Gruppe \(p^{\text{ten}}\) Grades
\[P=1+\theta+\theta^2+\cdots+\theta^{p-1},\]
welche \Sp{eigentlicher} Divisor von \(M\) ist, so daß \(\varphi^{-1}P\varphi=P\), wenn \(\varphi\) in \(M\) enthalten ist; man kann daher für jedes solche \(\varphi\) setzen
\[\begin{gathered}\varphi^{-1}\theta\varphi=\theta^n,\quad \varphi^{-2}\theta\varphi^2=\varphi^{-1}\theta^n\varphi=(\varphi^{-1}\theta\varphi)^n=(\theta^n)^n=\theta^{n^2},\\\text{allgemein }\varphi^{-k}\theta\varphi^k=\theta^{n^k};\end{gathered}\]
da nun \(\varphi^{p^{\omega}}=1\) ist, so folgt für \(k=p^{\omega}\), daß \(\theta=\theta^{n^{p^{\omega}}}\), also \(n^{p^{\omega}}\equiv 1\ (\text{mod } p)\), also auch \(n\equiv 1\ (\text{mod } p)\), also \(\varphi^{-1}\theta\varphi=\theta\); \Sp{also ist} \(\theta\) \Sp{permutabel mit jedem in} \(M\) \Sp{enthaltenen Objekt} \(\varphi\).

\Head{\SecMark{U58-h3005}{Reziprozität}\Sp{Reziprozität}.}
Es seien \(A=\overset{a}{\sum}\alpha\) und \(B=\overset{b}{\sum}\beta\) Divisoren von \(S=\overset{s}{\sum}\sigma\)
\[s=am,\quad s=bn;\quad am=bn=s\]
und es sei
\[C=\overset{c}{\sum}\gamma\text{ der größte gem. Div. von }A\text{ und }B\]
\[a=c\nu,\quad b=c\mu;\quad t=m\nu=n\mu;\quad \frac{\mu}{m}=\frac{\nu}{n}.\] \NFolio{U58}{445}Sind \(\varphi\), \(\psi\) irgend zwei in \(S\) enthaltene Objekte, so haben die Komplexe \(A\varphi\), \(B\psi\) entweder gar keine gemeinschaftlichen Objekte, oder sie haben solche \(\alpha\varphi=\beta\psi=\theta\); dann ist auch
\[\gamma\alpha\varphi=\gamma\beta\psi=\gamma\theta\]
sowohl in \(A\varphi\) als auch in \(B\psi\) enthalten, und umgekehrt: ist \(\sigma\theta\) in \(A\varphi\) und in \(B\psi\) enthalten, so ist \(\sigma\alpha\) in \(A\), \(\sigma\beta\) in \(B\), folglich \(\sigma\) in \(A\) und \(B\) enthalten, also \(\sigma=\gamma\).

Also \(A\varphi\) und \(B\psi\) haben entweder gar kein gemeinschaftliches Objekt, oder sie haben \(c\) gemeinschaftliche Objekte \(C\theta\).

Es sei
\[A=C+C\alpha_1+\cdots+C\alpha_{\nu-1};\quad B=C+C\beta_1+\cdots+C\beta_{\mu-1},\]
so ist
\[\begin{array}{lccccl}C\alpha_{\nu'}&\text{der}&\text{gleichzeitig}&\text{in}&A\text{ und }B\alpha_{\nu'}&\text{enthaltene Komplex,}\\C\beta_{\mu'}&\text{„}&\text{„}&\text{„}&A\beta_{\mu'}\text{ und }B&\text{enthaltene Komplex,}\end{array}\]
mithin sind
\[A,\ A\beta_1,\ \ldots,\ A\beta_{\mu-1}\quad \mu\leqq m\]
voneinander verschiedene Komplexe, und ebenso
\[B,\ B\alpha_1,\ \ldots,\ B\alpha_{\nu-1}\quad \nu\leqq n\]
voneinander verschiedene Komplexe.
\begingroup\footnotesize\arraycolsep=1.4pt\[\begin{array}{c|c}\begin{array}{ccccccc}A&=&C&+&C\alpha_1&+\cdots+&C\alpha_{\nu-1}\\A\beta_1&=&C\beta_1&+&C\alpha_1\beta_1&+\cdots+&C\alpha_{\nu-1}\beta_1\\\hdotsfor{7}\\A\beta_{\mu-1}&=&C\beta_{\mu-1}&+&C\alpha_1\beta_{\mu-1}&+\cdots+&C\alpha_{\nu-1}\beta_{\mu-1}\end{array}&\begin{array}{ccccccc}B&=&C&+&C\beta_1&+\cdots+&C\beta_{\mu-1}\\B\alpha_1&=&C\alpha_1&+&C\beta_1\alpha_1&+\cdots+&C\beta_{\mu-1}\alpha_1\\\hdotsfor{7}\\B\alpha_{\nu-1}&=&C\alpha_{\nu-1}&+&C\beta_1\alpha_{\nu-1}&+\cdots+&C\beta_{\mu-1}\alpha_{\nu-1}.\end{array}\end{array}\]\endgroup 

Es gehöre \(x\) zu der Gruppe \(A\), \(y\) zu der Gruppe \(B\), \(z\) zur Gruppe \(C\). Den Komplexen \(A\), \(A\beta_1\), \(\ldots\), \(A\beta_{\mu-1}\) korrespondieren die Wurzeln \(x\), \(x_1\), \(\ldots\), \(x_{\mu-1}\) einer in bezug auf \(y\) rationalen und irreduktibeln Gleichung.

Es sei \(A\beta'\) ein von den vorigen verschiedener Komplex, welchem die Wurzel \(x'\) korrespondiert; es sei \(C'\) der größte gem. Div. von \(\beta'^{-1}A\beta'\) und \(B\)
\[B=C'+C'\beta_1'+\cdots+C'\beta_{\mu'-1}'.\]

\selectlanguage{german}\frenchspacing
\UnitStart{N38}{1}{XXXVIII. Einklassige Körper}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~373–375}
\NFolio{N31}{373}\ChapTitle{Charakteristische Eigenschaft einklassiger Körper \(\Omega\).}
\Sp{Die erforderliche und hinreichende Bedingung dafür, daß ein endlicher Körper} \(\Omega\) \Sp{einklassig ist, besteht darin, daß für je zwei ganze Zahlen} \(\alpha\), \(\beta\) \Sp{in} \(\Omega\), \Sp{deren letztere} \(\beta\) \Sp{von Null verschieden ist, immer zwei ganze Zahlen} \(\mu\), \(\nu\) \Sp{in} \(\Omega\) \Sp{gewählt werden können, deren erstere} \(\mu\) \Sp{relative Primzahl zu} \(\beta\) \Sp{ist, und für welche die Norm} \(N(\alpha\mu+\beta\nu)\) \Sp{absolut} \(<N(\beta)\) \Sp{ist.}

\Sp{Beweis}. I. \Sp{Ist} \(\Omega\) \Sp{einklassig}, und \(\mathfrak{o}\) die Hauptordnung, d. h. das System aller ganzen Zahlen in \(\Omega\), so ist
\[\mathfrak{o}\alpha+\mathfrak{o}\beta=\mathfrak{o}\delta \text{ (Hauptideal)}.\]

Ist \(\alpha\) teilbar durch \(\beta\), so kann man \(\delta=\beta\), \(\alpha=\beta\gamma\), \(\mu=-1\), \(\nu=\gamma\) setzen, wodurch den Forderungen genügt wird, weil \(\mu\) relative Primzahl zu \(\beta\), wo \(N(\alpha\mu+\beta\nu)=0\) abs. \(<N(\beta)\) ist. Wenn aber \(\alpha\) \Sp{nicht} teilbar durch \(\beta\) ist, so setze man
\[\alpha=\delta\alpha_1, \beta=\delta\beta_1, \text{ also } \mathfrak{o}\alpha_1+\mathfrak{o}\beta_1=\mathfrak{o};\]
mithin sind \(\alpha_1\), \(\beta_1\) relative Primzahlen, und es gibt ganze Zahlen \(\alpha_2\), die der Kongruenz
\[\alpha_1\alpha_2\equiv1\Mod{\beta_1}\]
genügen (\Go{de-V94-s174}{§ 174}, S. 533, \Go{de-V94-s178}{§ 178}, XIII, S. 559 und S. 556).

Ist nun \(\pi\) das Produkt aller derjenigen in \(\delta\) aufgehenden \Sp{Primzahlen} des Körpers \(\Omega\), die nicht in \(\beta_1\) aufgehen (evtl. \(\pi=1\), wenn es keine solche Primzahl gibt), so sind \(\beta_1\), \(\pi\) relative Primzahlen, und folglich (\Go{de-V94-s180}{§ 180}, II, S. 568) gibt es in \(\mathfrak{o}\) Zahlen \(\mu\), die den simultanen Kongruenzen
\[\mu\equiv\alpha_2\Mod{\beta_1}, \mu\equiv1\Mod{\pi}\]
genügen; hieraus folgt, daß \(\mu\) \Sp{relative Primzahl} zu \(\pi\) und (wie \(\alpha_2\)) zu \(\beta_1\), \Sp{also auch} zu \(\beta\) ist, weil jede in \(\beta=\delta\beta_1\) aufgehende Primzahl entweder in \(\beta_1\) oder in \(\delta\), also in \(\pi\) aufgeht. Aus der ersteren dieser Folgerungen\Sic{d174} folgt ferner
\[\alpha_1\mu\equiv\alpha_1\alpha_2\equiv1\Mod{\beta_1},\] \NFolio{N31}{374}also gibt es in \(\mathfrak{o}\) eine Zahl \(\nu\), die der Bedingung
\[\alpha_1\mu+\beta_1\nu=1, \quad \alpha\mu+\beta\nu=\delta\]
genügt, woraus der \Sp{Beweis von} I, nämlich
\[N(\alpha\mu+\beta\nu)=N(\delta)=\frac{N(\beta)}{N(\beta_1)} \text{ abs. } <N(\beta)\]
folgt, weil \(\beta_1\) \Sp{keine Einheit}, also \(N(\beta_1)>1\) ist (\(\alpha\) \Sp{nicht} teilbar durch \(\beta\)).

II. \Sp{Umkehrung}: Der endliche Körper \(\Omega\), dessen Hauptordnung \(\mathfrak{o}\), ist gewiß einklassig, wenn es für je zwei Zahlen \(\alpha\), \(\beta\) in \(\mathfrak{o}\), deren letztere von Null verschieden ist, immer zwei Zahlen \(\mu\), \(\nu\) in \(\mathfrak{o}\) gibt, deren erstere relative Primzahl zu \(\beta\) ist, und die der Bedingung
\[N(\alpha\mu+\beta\nu) \text{ abs. } <N(\beta)\]
genügen.

Bei dem Beweise wollen wir, wenn \(\alpha\), \(\beta\), \(\alpha'\), \(\beta'\) Zahlen in \(\mathfrak{o}\) sind, durch das Zeichen
\[(\alpha, \beta)\sim(\alpha', \beta')\]
andeuten, daß der Komplex aller gemeinsamen Teiler von \(\alpha\), \(\beta\) \Sp{identisch} mit dem aller gemeinsamen Teiler von \(\alpha'\), \(\beta'\) ist. Sind nun \(\alpha\), \(\beta\) gegeben, und \(\mu\), \(\nu\) so gewählt, daß sie den beiden Bedingungen genügen, und setzen wir
\[\gamma=\alpha\mu+\beta\nu,\]
so folgt daraus
\[(\alpha, \beta)\sim(\beta, \gamma);\]
denn offenbar ist jeder gemeinsame Teiler von \(\alpha\), \(\beta\) auch ein Teiler von \(\gamma\), also gemeinsamer Teiler von \(\beta\), \(\gamma\); und aus \(\alpha\mu=\gamma-\beta\nu\) folgt, daß jeder gemeinsame Teiler von \(\beta\), \(\gamma\) auch ein Teiler von \(\alpha\mu\) und, weil er als Teiler von \(\beta\) relative Primzahl zu \(\mu\) ist, auch Teiler von \(\alpha\), also gemeinsamer Teiler von \(\alpha\), \(\beta\) ist, wie behauptet war. Aus jedem Paare \(\alpha\), \(\beta\), wo \(\beta\) von Null verschieden, kann man daher eine Zahl \(\gamma\) in \(\mathfrak{o}\) bilden, die den Bedingungen
\[(\alpha, \beta)\sim(\beta, \gamma) \text{ und } N(\gamma) \text{ abs. } <N(\beta)\]
genügt.

Der Fall \(\gamma=0\) tritt offenbar nur dann ein, wenn jeder Teiler von \(\beta\), also auch \(\beta\) selbst in \(\alpha\) aufgeht (und umgekehrt, wenn \(\alpha\) durch \(\beta\) teilbar ist, so kann man \(\mu\), \(\nu\) wie in I so wählen, daß \(\gamma=0\) wird); in diesem Fall besitzen also \(\alpha\), \(\beta\) einen \Sp{größten} gemeinsamen Teiler \(\beta\). \NFolio{N31}{375}Ist aber \(\gamma\) von Null verschieden, so kann man wieder eine Zahl \(\delta\) in \(\mathfrak{o}\) bilden, die den Bedingungen
\[(\gamma, \delta)\sim(\beta, \gamma)\sim(\alpha, \beta) \text{ und } N(\delta)<N(\gamma)<N(\beta)\]
genügt, woraus offenbar auch \((\gamma, \delta)\sim(\alpha, \beta)\) folgt. Fährt man, wenn \(\delta\) nicht Null ist, so fort, so erhält man eine Reihe von Zahlen \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(\cdots\) in \(\mathfrak{o}\), deren Normen absolut immer kleiner werden; es muß daher in dieser Reihe nach einer endlichen Anzahl von Schritten auch die Zahl Null auftauchen, und wenn \(\tau\) in ihr die letzte von Null verschiedene Zahl ist, so ergibt sich:
\[(\alpha, \beta)\sim(\tau, 0),\]
woraus wie oben folgt, daß je zwei Zahlen \(\alpha\), \(\beta\) in \(\mathfrak{o}\), deren letzte nicht verschwindet, einen \Sp{größten} gemeinsamen Teiler \(\tau\) in \(\mathfrak{o}\) besitzen, was auch durch
\[\mathfrak{o}\alpha+\mathfrak{o}\beta=\mathfrak{o}\tau\]
ausgedrückt werden kann; mithin ist (\Go{de-V94-s178}{§ 178}, XII, S. 559) jedes Ideal des Körpers \(\Omega\) ein \Sp{Hauptideal}, d. h. \(\Omega\) ist \Sp{einklassig}, w. z. b. w.

\selectlanguage{german}\frenchspacing
\UnitStart{N39}{1}{XXXIX. Quaternionkörper}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~376–382}
\NFolio{N31}{376}\ChapTitle{Konstruktion von Quaternionkörpern.}
Der in dem Quaternionkörper \(\Omega\) enthaltene biquadratische Körper sei \(H\); man kann dann
\[\Omega=H(\omega), \quad \omega^2=\mu\]
setzen, wo \(\mu\) eine ganze Zahl in \(H\) bedeutet. Jede Zahl in \(\Omega\) ist von der Form \(x+y\omega\), wo \(x\), \(y\) in \(H\) enthalten; soll das Quadrat \((x+y\omega)^2=(x^2+\mu y^2)+2xy\omega\) in \(H\) enthalten sein, so muß \(xy=0\) sein, also \(x=0\), falls \(x+y\omega\) \Sp{nicht} in \(H\) enthalten (also nicht \(y=0\)) ist.

Bezeichnet man die Quaterniongruppe \(Q\) des Körpers \(\Omega\) mit \(1\), \(\alpha\), \(\beta\), \(\gamma\), \(\varepsilon\), \(\varepsilon\alpha\), \(\varepsilon\beta\), \(\varepsilon\gamma\), wo
\[\begin{gathered} \varepsilon^2=1, \\ \varepsilon=\alpha^2=\beta^2=\gamma^2=\alpha^{-2}=\beta^{-2}=\gamma^{-2}, \\ \beta\gamma=\alpha, \quad \gamma\alpha=\beta, \quad \alpha\beta=\gamma, \\ \gamma\beta=\alpha^{-1}=\varepsilon\alpha, \quad \alpha\gamma=\beta^{-1}=\varepsilon\beta, \quad \beta\alpha=\gamma^{-1}=\varepsilon\gamma, \end{gathered}\]
so liegt \((\omega\alpha)^2=\mu\alpha\) in \(H\), und da \(\omega\alpha\) in \(\Omega\), aber nicht in \(H\) enthalten ist, so kann man
\[\omega\alpha=u\omega\]
und entsprechend
\[\begin{gathered} \omega\beta=v\omega, \\ \omega\gamma=w\omega \end{gathered}\]
setzen, wo \(u\), \(v\), \(w\) Zahlen in \(H\) sind. Sodann ist
\[\omega\varepsilon=-\omega, \quad \mu\varepsilon=\mu,\]
also
\[\begin{aligned} \omega\alpha^2 &= \omega\varepsilon &&= -\omega &&= \omega u(u\alpha), \\ \omega\beta\alpha &= \omega\varepsilon\gamma &&= -\omega w &&= \omega u(v\alpha), \\ \omega\gamma\alpha &= \omega\beta &&= \omega v &&= \omega u(w\alpha), \end{aligned}\] \NFolio{N31}{377}und entsprechend ergibt sich
\[\begin{aligned} \omega w &= \omega v(u\beta), & -\omega v &= \omega w(u\gamma), \\ -\omega &= \omega v(v\beta), & \omega u &= \omega w(v\gamma), \\ -\omega u &= \omega v(w\beta), & -\omega &= \omega w(w\gamma), \end{aligned}\]
folglich
\[\left\{\begin{aligned} u\alpha &= -u^{-1}, & u\beta &= wv^{-1}, & u\gamma &= -vw^{-1}, \\ v\alpha &= -wu^{-1}, & v\beta &= -v^{-1}, & v\gamma &= uw^{-1}, \\ w\alpha &= vu^{-1}, & w\beta &= -uv^{-1}, & w\gamma &= -w^{-1}; \end{aligned}\right. \tag{1}\]
\[\mu\alpha=\mu u^2, \quad \mu\beta=\mu v^2, \quad \mu\gamma=\mu w^2.\]

Ist \(H\) insbesondere \Sp{einklassig}, so kann man \(\mu\) als eine durch kein Primzahlquadrat in \(H\) teilbare ganze Zahl in \(H\) annehmen. Dann sind auch \(\mu\alpha\), \(\mu\beta\), \(\mu\gamma\) durch kein Primzahlquadrat teilbar, und somit müssen \(u\), \(v\), \(w\) \Sp{Einheiten} sein. Ist daher \(\pi\) eine in \(\mu\) aufgehende Primzahl in \(H\), so müssen auch \(\pi\alpha\), \(\pi\beta\), \(\pi\gamma\) in \(\mu\) aufgehen; bedeutet \(p\) die durch \(\pi\) teilbare \Sp{natürliche} Primzahl, so muß daher, wenn \(p\) durch kein Primzahlquadrat in \(H\) teilbar ist, also \(p\) nicht in der Grundzahl von \(H\) aufgeht, die Zahl \(\mu\) durch das Produkt \(p\) aller verschiedenen in \(p\) aufgehenden Primzahlen \(\pi\) teilbar sein. Die Zahl \(\mu\) ist also das Produkt aus einer natürlichen Zahl \(m\), einer Einheit und möglicherweise noch einer oder mehreren voneinander verschiedenen in der Grundzahl aufgehenden Primzahlen in \(H\); dabei ist \(m\) ein Produkt von lauter voneinander und von den Primteilern der Grundzahl verschiedenen natürlichen Primzahlen.

Beispielsweise sei \(H\) der einklassige Körper \(R(\sqrt{2}, \sqrt{3}, \sqrt{6})\), wo \(R\) den Körper der rationalen Zahlen bedeutet; \(\mu\) sei wiederum eine durch kein Primzahlquadrat in \(H\) teilbare ganze Zahl in \(H\). Die Grundzahl \((48^2)\) von \(H\) setzt sich aus den Primfaktoren \(2\) und \(3\) zusammen. Dabei ist \(3\) das Quadrat der Primzahl \(\sqrt{3}\) in \(H\), und \(2\) ist bis auf eine Einheit als Faktor die vierte Potenz der Primzahl
\[1+\eta=1+\frac{1+\sqrt{3}}{\sqrt{2}}=\frac{1+\sqrt{2}+\sqrt{3}}{\sqrt{2}}\]
in \(H\). Die Fundamentaleinheiten in \(H\) sind ferner
\[\begin{gathered} a=1+\sqrt{2}, \quad \eta=\frac{1+\sqrt{3}}{\sqrt{2}}=\sqrt{b}=\sqrt{2+\sqrt{3}}, \\ \tau=\sqrt{2}+\sqrt{3}=\sqrt{c}=\sqrt{5+2\sqrt{6}}. \end{gathered}\] \NFolio{N31}{378}Also kann man setzen
\[\mu=\pm ma^{e_1}\eta^{e_2}\tau^{e_3}(1+\eta)^{e_4}(\sqrt{3})^{e_5},\]
wo \(m\) eine durch kein Primzahlquadrat teilbare natürliche Zahl und relative Primzahl zu \(6\) ist und jede der Zahlen \(e_1\), \(e_2\), \(e_3\), \(e_4\), \(e_5\) gleich \(0\) oder \(1\) ist.

Man kann jetzt setzen
\[\begin{aligned} (\sqrt{2}, \sqrt{3}, \sqrt{6}, \omega)\alpha &= (\sqrt{2}, -\sqrt{3}, -\sqrt{6}, u\omega), \\ (\sqrt{2}, \sqrt{3}, \sqrt{6}, \omega)\beta &= (-\sqrt{2}, \sqrt{3}, -\sqrt{6}, v\omega), \quad \omega\varepsilon=-\omega, \mu\varepsilon=\mu. \\ (\sqrt{2}, \sqrt{3}, \sqrt{6}, \omega)\gamma &= (-\sqrt{2}, -\sqrt{3}, \sqrt{6}, w\omega), \end{aligned}\]

Dann ist
\[\begin{gathered} \begin{aligned} a\alpha &= a, & a\beta &= -a^{-1}, & a\gamma &= -a^{-1}, \\ \eta\alpha &= -\eta^{-1}, & \eta\beta &= -\eta, & \eta\gamma &= \eta^{-1}, \\ \tau\alpha &= -\tau^{-1}, & \tau\beta &= \tau^{-1}, & \tau\gamma &= -\tau, \end{aligned} \\ (1+\eta)\alpha=-\eta^{-1}(1-\eta), (1+\eta)\beta=1-\eta, (1+\eta)\gamma=\eta^{-1}(1+\eta), \end{gathered}\]
also, da man leicht
\[\frac{1-\eta}{1+\eta}=-\tau^{-1}\]
bestätigt,
\[\begin{gathered} (1+\eta)\alpha=(1+\eta)\eta^{-1}\tau^{-1}, \quad (1+\eta)\beta=-(1+\eta)\tau^{-1}, \\ (1+\eta)\gamma=(1+\eta)\eta^{-1}, \end{gathered}\]
endlich
\[(\sqrt{3})\alpha=-\sqrt{3}, \quad (\sqrt{3})\beta=\sqrt{3}, \quad (\sqrt{3})\gamma=-\sqrt{3}.\]
Also ist
\[\begin{aligned} \mu\alpha &= \pm ma^{e_1}(-\eta^{-1})^{e_2}(-\tau^{-1})^{e_3}(1+\eta)^{e_4}\eta^{-e_4}\tau^{-e_4}(-\sqrt{3})^{e_5} \\ &= \pm ma^{e_1}(-1)^{e_2+e_3+e_5}\eta^{-e_2-e_4}\tau^{-e_3-e_4}(1+\eta)^{e_4}(\sqrt{3})^{e_5}, \\ \frac{\mu\alpha}{\mu} &= (-1)^{e_2+e_3+e_5}\eta^{-2e_2-e_4}\tau^{-2e_3-e_4}=u^2, \end{aligned}\]
also
\[\begin{gathered} e_4=0, \quad e_2+e_3+e_5\equiv0\Mod{2}, \quad u=(\pm)'\eta^{-e_2}\tau^{-e_3}, \\ \mu=\pm ma^{e_1}\eta^{e_2}\tau^{e_3}(\sqrt{3})^{e_5}. \end{gathered}\]
Hieraus ergibt sich weiter
\[\begin{aligned} \mu\beta &= \pm m(-a^{-1})^{e_1}(-\eta)^{e_2}\tau^{-e_3}(\sqrt{3})^{e_5}, \\ \frac{\mu\beta}{\mu} &= (-1)^{e_1+e_2}a^{-2e_1}\tau^{-2e_3}=v^2, \end{aligned}\]
also
\[\begin{gathered} e_1+e_2\equiv0\Mod{2}, \quad e_1=e_2, \quad v=(\pm)''a^{-e_1}\tau^{-e_3}, \\ \mu=\pm ma^{e_1}\eta^{e_1}\tau^{e_3}(\sqrt{3})^{e_5} \end{gathered}\] \NFolio{N31}{379}und mit Rücksicht auf das Obige auch
\[\begin{gathered} u=(\pm)'\eta^{-e_1}\tau^{-e_3}, \\ e_1+e_3+e_5\equiv0\Mod{2}. \end{gathered}\]

Unter Benutzung von (1) erhält man weiter
\[\begin{aligned} u\alpha &= (\pm)'(-\eta^{-1})^{-e_1}(-\tau^{-1})^{-e_3}=(\pm)'(-1)^{e_1+e_3}\eta^{e_1}\tau^{e_3} \\ &= -u^{-1}=-(\pm)'\eta^{e_1}\tau^{e_3}, \end{aligned}\]
also
\[(-1)^{e_1+e_3}=-1, \quad e_1+e_3\equiv1\Mod{2};\]
also ist
\[\begin{aligned} e_5 &= 1, \\ \mu &= \pm ma^{e_1}\eta^{e_1}\tau^{e_3}\sqrt{3} \end{aligned}\]
und entweder \(e_1=0\), \(e_3=1\) oder \(e_1=1\), \(e_3=0\). In ähnlicher Weise ergibt sich
\[\begin{aligned} v\beta &= (\pm)''(-a^{-1})^{-e_1}\tau^{e_3}=(\pm)''(-1)^{e_1}a^{e_1}\tau^{e_3} \\ &= -v^{-1}=-(\pm)''a^{e_1}\tau^{e_3}, \end{aligned}\]
also
\[(-1)^{e_1}=-1, \quad e_1=1, \quad e_3=0,\]
\[\mu=\pm ma\eta\sqrt{3}. \tag{2}\]

Mein erstes Beispiel (1886) war
\[\mu=(1+\sqrt{2})(\sqrt{2}+\sqrt{3})\sqrt{2}\sqrt{3}=a\tau\sqrt{2}\sqrt{3}.\]
Diese Zahl hat nicht die Gestalt (2); das erklärt sich daraus, daß \(\mu\) oben als durch kein Primzahlquadrat teilbar vorausgesetzt wurde. In der Tat unterscheidet sich \(\mu\) von der unter (2) fallenden Zahl \(a\eta\sqrt{3}\) nur durch den Faktor
\[\frac{\tau\sqrt{2}}{\eta}=\frac{2(\sqrt{2}+\sqrt{3})}{1+\sqrt{3}},\]
der das Quadrat der Zahl \(1-\frac{1-\sqrt{3}}{\sqrt{2}}\) in \(H\) ist.

Ist umgekehrt \(\mu\) von der Gestalt (2), wo \(m\) eine beliebige durch kein Primzahlquadrat teilbare und zu \(6\) teilerfremde natürliche Zahl ist, und ist \(\omega^2=\mu\), so erzeugt \(\omega\) über dem Körper \(H\) einen Quaternionkörper. Das erkennt man folgendermaßen:

\NFolio{N31}{380}Man bezeichne mit \(\alpha\), \(\beta\), \(\gamma\) drei Permutationen des Körpers \(\Omega=H(\omega)\), welche die auf den biquadratischen Körper \(R(\sqrt{2}, \sqrt{3})\) bezüglichen Eigenschaften
\[\left\{\begin{aligned} (\sqrt{2}, \sqrt{3}, \sqrt{6})\alpha &= (\sqrt{2}, -\sqrt{3}, -\sqrt{6}), \\ (\sqrt{2}, \sqrt{3}, \sqrt{6})\beta &= (-\sqrt{2}, \sqrt{3}, -\sqrt{6}), \\ (\sqrt{2}, \sqrt{3}, \sqrt{6})\gamma &= (-\sqrt{2}, -\sqrt{3}, \sqrt{6}) \end{aligned}\right. \tag{3}\]
besitzen [solcher Permutationen \(\alpha\), \(\beta\), \(\gamma\) gibt es je eine oder je zwei, je nachdem der noch unbekannte Grad von \(\Omega\) gleich \(4\) oder \(8\) ist, da zu jeder Permutation des biquadratischen Körpers \(R(\sqrt{2}, \sqrt{3})\) genau eine bzw. zwei Permutationen von \(\Omega\) als Multipla gehören]; die identische Permutation von \(\Omega\) sei \(1\). Nun ist
\[\begin{aligned} \omega^2\alpha &= \pm m(1+\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}}(-\sqrt{3})=\omega^2\left(\frac{1-\sqrt{3}}{\sqrt{2}}\right)^2, \\ \omega^2\beta &= \pm m(1-\sqrt{2})\frac{1+\sqrt{3}}{-\sqrt{2}}\sqrt{3}=\omega^2(1-\sqrt{2})^2, \\ \omega^2\gamma &= \pm m(1-\sqrt{2})\frac{1-\sqrt{3}}{-\sqrt{2}}(-\sqrt{3})=\omega^2(1-\sqrt{2})^2\left(\frac{1-\sqrt{3}}{\sqrt{2}}\right)^2, \end{aligned}\]
mithin
\[\left\{\begin{aligned} \omega\alpha &= \omega\frac{1-\sqrt{3}}{\sqrt{2}}.e_1, \\ \omega\beta &= \omega(1-\sqrt{2}).e_2, \\ \omega\gamma &= \omega(1-\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}}.e_3 \end{aligned}\right. \quad (e_1^2=e_2^2=e_3^2=1). \tag{4}\]
Hieraus folgt weiter
\[\left\{\begin{aligned} \omega\alpha^2 &= \omega\frac{1-\sqrt{3}}{\sqrt{2}}e_1\cdot\frac{1+\sqrt{3}}{\sqrt{2}}e_1=-\omega, \\ \omega\beta^2 &= \omega(1-\sqrt{2})e_2\cdot(1+\sqrt{2})e_2=-\omega, \\ \omega\gamma^2 &= \omega(1-\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}}e_3\cdot(1+\sqrt{2})\frac{1+\sqrt{3}}{-\sqrt{2}}e_3=-\omega, \end{aligned}\right. \tag{5}\]
also
\[(\sqrt{2}, \sqrt{3}, \omega)\alpha^2=(\sqrt{2}, \sqrt{3}, \omega)\beta^2=(\sqrt{2}, \sqrt{3}, \omega)\gamma^2=(\sqrt{2}, \sqrt{3}, -\omega). \tag{6}\] \NFolio{N31}{381}Man kann also setzen
\[\alpha^2=\beta^2=\gamma^2=\varepsilon. \tag{7}\]

Aus (5) oder (6) geht hervor, daß \(\omega\) \Sp{nicht} in \(R(\sqrt{2}, \sqrt{3})\) enthalten ist, weil sonst zufolge \((\sqrt{2}, \sqrt{3})\alpha^2=(\sqrt{2}, \sqrt{3})\) auch \(\omega\alpha^2\) gleich \(\omega\) sein müßte; mithin ist \(R(\sqrt{2}, \sqrt{3}, \omega)\) vom Grade \(8\), und da derselbe durch fünf verschiedene Permutationen \(1\), \(\alpha\), \(\beta\), \(\gamma\), \(\varepsilon\) in sich selbst übergeht, so muß dasselbe auch für seine übrigen drei Permutationen gelten; mithin ist er ein \Sp{Normalkörper}. Aus (5) und (4) folgt weiter
\[\begin{aligned} \omega\alpha^3 &= -\omega\alpha=-\omega\frac{1-\sqrt{3}}{\sqrt{2}}e_1, \\ \omega\beta^3 &= -\omega\beta=-\omega(1-\sqrt{2})e_2, \\ \omega\gamma^3 &= -\omega\gamma=-\omega(1-\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}}e_3; \end{aligned}\]
vergleicht man mit (4) und bedenkt, daß \(\alpha^3\), \(\beta^3\), \(\gamma^3\) auf den Körper \(R(\sqrt{2}, \sqrt{3})\) genau so wirken wie \(\alpha\), \(\beta\), \(\gamma\) in (3), so dürfen wir offenbar \(e_1=e_2=e_3=-1\) annehmen, wodurch
\[\begin{aligned} \omega\alpha &= -\omega\frac{1-\sqrt{3}}{\sqrt{2}}, & \omega\beta &= -\omega(1-\sqrt{2}), & \omega\gamma &= -\omega(1-\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}}, \\ \omega\alpha^3 &= \omega\frac{1-\sqrt{3}}{\sqrt{2}}, & \omega\beta^3 &= \omega(1-\sqrt{2}), & \omega\gamma^3 &= \omega(1-\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}} \end{aligned}\]
wird. Zufolge (7) ist ferner
\[\begin{gathered} \alpha^3=\varepsilon\alpha=\alpha\varepsilon=\alpha_1, \quad \beta^3=\varepsilon\beta=\beta\varepsilon=\beta_1, \quad \gamma^3=\varepsilon\gamma=\gamma\varepsilon=\gamma_1, \\ (\sqrt{2}, \sqrt{3}, \omega)\alpha_1=(\sqrt{2}, \sqrt{3}, \omega)\varepsilon\alpha=(\sqrt{2}, \sqrt{3}, -\omega)\alpha=(\sqrt{2}, -\sqrt{3}, -\omega\alpha), \\ (\sqrt{2}, \sqrt{3}, \omega)\beta_1=(\sqrt{2}, \sqrt{3}, \omega)\varepsilon\beta=(\sqrt{2}, \sqrt{3}, -\omega)\beta=(-\sqrt{2}, \sqrt{3}, -\omega\beta), \\ (\sqrt{2}, \sqrt{3}, \omega)\gamma_1=(\sqrt{2}, \sqrt{3}, \omega)\varepsilon\gamma=(\sqrt{2}, \sqrt{3}, -\omega)\gamma=(-\sqrt{2}, -\sqrt{3}, -\omega\gamma), \end{gathered}\]
und da
\[(\sqrt{2}, \sqrt{3}, \omega)\varepsilon^2=(\sqrt{2}, \sqrt{3}, -\omega)\varepsilon=(\sqrt{2}, \sqrt{3}, \omega),\]
so ist
\[\begin{gathered} \varepsilon^2=1=\alpha^4=\beta^4=\gamma^4=\alpha_1^4=\beta_1^4=\gamma_1^4; \\ \alpha_1^2=\beta_1^2=\gamma_1^2=\varepsilon; \\ \alpha_1^3=\alpha, \beta_1^3=\beta, \gamma_1^3=\gamma. \end{gathered}\] \NFolio{N31}{382}Ferner ist
\[\begin{gathered} \omega\beta\gamma=[-\omega(1-\sqrt{2})]\gamma=\omega(1-\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}}\cdot(1+\sqrt{2}) \\ =-\omega\frac{1-\sqrt{3}}{\sqrt{2}}=\omega\alpha, (\sqrt{2}, \sqrt{3})\beta\gamma=(-\sqrt{2}, \sqrt{3})\gamma=(\sqrt{2}, -\sqrt{3}) \\ =(\sqrt{2}, \sqrt{3})\alpha; \\ \omega\gamma\alpha=\left[-\omega(1-\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}}\right]\alpha=\omega\frac{1-\sqrt{3}}{\sqrt{2}}\cdot(1-\sqrt{2})\frac{1+\sqrt{3}}{\sqrt{2}} \\ =-\omega(1-\sqrt{2})=\omega\beta, (\sqrt{2}, \sqrt{3})\gamma\alpha=(-\sqrt{2}, -\sqrt{3})\alpha \\ =(-\sqrt{2}, \sqrt{3})=(\sqrt{2}, \sqrt{3})\beta; \\ \omega\alpha\beta=\left(-\omega\frac{1-\sqrt{3}}{\sqrt{2}}\right)\beta=\omega(1-\sqrt{2})\cdot\frac{1-\sqrt{3}}{-\sqrt{2}}=\omega\gamma, \\ (\sqrt{2}, \sqrt{3})\alpha\beta=(\sqrt{2}, -\sqrt{3})\beta=(-\sqrt{2}, -\sqrt{3})=(\sqrt{2}, \sqrt{3})\gamma. \end{gathered}\]
Daraus ergeben sich die drei ersten der sechs folgenden Gleichungen:
\[\begin{gathered} \beta\gamma=\alpha, \quad \gamma\alpha=\beta, \quad \alpha\beta=\gamma, \\ \gamma\beta=\alpha_1, \quad \alpha\gamma=\beta_1, \quad \beta\alpha=\gamma_1, \end{gathered}\]
aus denen die übrigen und das Schema der Komposition folgen.

\selectlanguage{german}\frenchspacing
\UnitStart{N40}{1}{XL. Theorie der Ideale, Kreiskörper}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~385–387}
\NFolio{N31}{385}\ChapTitle{Zur Theorie der Ideale (Göttingen 1894). Anwendung auf die Kreiskörper.}
\Sp{Lemma} 1. Ist \(m\) eine natürliche Zahl, und \(\alpha\) eine primitive Wurzel der Gleichung
\[\alpha^m=1,\]
so ist
\[\alpha-1=0,\]
wenn \(m=1\),
\[(\alpha-1)^{\varphi(m)}=\varepsilon p,\]
wenn \(m\) durch eine und nur eine Primzahl \(p\) teilbar ist, und \(\varepsilon\) eine Einheit bedeutet; \(\alpha-1=\varepsilon\), wenn \(m\) durch mindestens zwei verschiedene Primzahlen teilbar ist.

\Sp{Beweis}. Der erste Fall ist evident. Durchläuft \(\alpha'=\alpha^r\) im zweiten Falle alle \(\varphi(m)\) primitiven \(m\)-ten Einheitswurzeln, und nimmt man \(rr'\equiv1\Mod{m}\), so sind
\[\frac{\alpha'-1}{\alpha-1}=\frac{\alpha^r-1}{\alpha-1} \text{ und } \frac{\alpha-1}{\alpha'-1}=\frac{\alpha'^{r'}-1}{\alpha'-1}\]
ganz, also Einheiten, und da
\[\prod(x-\alpha')=\frac{x^m-1}{x^{\frac{m}{p}}-1}, \text{ also } \prod(1-\alpha')=p,\]
so folgt das zweite Resultat. Ist endlich \(m=pqn\) durch zwei verschiedene Primzahlen \(p\), \(q\) teilbar, so ist \(\alpha-1\) gemeinsamer Teiler von \(\alpha^{qn}-1\) und \(\alpha^{pn}-1\), also (nach dem zweiten Fall) gemeinsamer Teiler von \(p\) und \(q\), also eine Einheit, w. z. b. w.

\Sp{Lemma} 2. Es sei \(\mathfrak{p}\) ein Primideal eines endlichen Körpers \(\Omega\), und \(p\) die durch \(\mathfrak{p}\) teilbare natürliche Primzahl, \(N(\mathfrak{p})=p^f\), wo \(f\) der Grad von \(\mathfrak{p}\). Ist nun \(\alpha\) eine in \(\Omega\) enthaltene primitive \(m\)-te Einheitswurzel, und setzt man \(m=m'p'\), wo \(p'\) die höchste in \(m\) aufgehende Potenz von \(p\) ist, so \Sp{gehört} \(\alpha\) zum Exponent \(m'\Mod{\mathfrak{p}}\).

\NFolio{N31}{386}\Sp{Beweis}. Ist \(\omega\) relative Primzahl zu \(\mathfrak{p}\) in \(\Omega\), so ist
\[\omega^{N(\mathfrak{p})-1}\equiv1\Mod{\mathfrak{p}},\]
und der Exponent, zu welchem \(\omega\) gehört \(\Mod{\mathfrak{p}}\), ist die \Sp{kleinste} natürliche Zahl \(e\), welche der Bedingung \(\omega^e\equiv1\Mod{\mathfrak{p}}\) genügt; dann ist \(e\) ein Divisor von \(N(\mathfrak{p})-1\), also gewiß unteilbar durch \(p\). Wendet man dies auf den Fall \(\omega=\alpha\) an, so folgt aus \(\alpha^m=\alpha^{m'p'}=1\equiv1\Mod{\mathfrak{p}}\), daß \(e\) Divisor von \(m'p'\), also auch von \(m'\) ist. Setzt man nun \(m'=ee'\), so ist \(\alpha^e\) eine primitive \((e'p')\)-te Einheitswurzel, und da \(\alpha^e-1\equiv0\Mod{\mathfrak{p}}\), also keine Einheit ist, so sind (nach Lemma 1) nur zwei Fälle möglich: \Sp{Entweder} ist \(e'p'=1\), also \(e'=1\), \(e=m'=m\). \Sp{Oder} \(e'p'\) ist durch eine und nur eine Primzahl \(q\) teilbar; dann ist \(\alpha^e-1\) (nach Lemma 1) Divisor von \(q\), und da \(\alpha^e-1\), also auch \(q\) durch \(\mathfrak{p}\) teilbar ist, so muß \(q=p\) sein; also ist \(e'p'\) Potenz von \(p\), und da \(e'\) als Divisor von \(m'\) nicht durch \(p\) teilbar ist, so muß auch in diesem Falle \(e'=1\), \(e=m'\) sein. Also ist in beiden Fällen \(e=m'\), w. z. b. w.

\Sp{Zusatz}. Da \(e\) Divisor von \(N(\mathfrak{p})-1=p^f-1\) ist, so folgt \(p^f\equiv1\Mod{m'}\).

\Sp{Lemma} 3. Es sei wieder \(\alpha\) eine primitive \(m\)-te Einheitswurzel, und \(\Omega=R(\alpha)=K_m\) der durch \(\alpha\) erzeugte Körper. Als bekannt wird nur Folgendes vorausgesetzt. Die sämtlichen \(\varphi(m)\) primitiven \(m\)-ten Einheitswurzeln \(\alpha'=\alpha^r\), wo \(r\) alle nach \(m\) inkongruenten relativen Primzahlen zu \(m\) durchläuft, sind die sämtlichen Wurzeln einer Gleichung vom Grade \(\varphi(m)\) mit rationalen Koeffizienten (ihre Irreduzibilität soll erst bewiesen, nicht vorausgesetzt werden). Jedenfalls folgt hieraus, daß alle \(n\) mit \(\alpha\) konjugierten Zahlen unter diesen Zahlen \(\alpha'\) zu suchen sind; durch jede der \(n\) entsprechenden Permutationen \(\varphi'\) geht \(\alpha\) in eine dieser \(n\) Zahlen \(\alpha\varphi'=\alpha'=\alpha^{r'}\) über, und da \(\Omega'=\Omega\varphi'=R(\alpha')=R(\alpha^{r'})\) offenbar ein Divisor von \(\Omega\) und folglich (!) auch \(=\Omega\) ist, so ist \(\Omega\) ein \Sp{Normalkörper}. Sind \(\varphi'\), \(\varphi''\) zwei solche Permutationen von \(\Omega\), und zwar \(\alpha\varphi'=\alpha^{r'}\), \(\alpha\varphi''=\alpha^{r''}\), so folgt \((\alpha\varphi')\varphi''=(\alpha^{r'})\varphi''=(\alpha\varphi'')^{r'}=(\alpha^{r''})^{r'}=\alpha^{r'r''}\), ebenso \((\alpha\varphi'')\varphi'=\alpha^{r'r''}\), mithin \(\varphi'\varphi''=\varphi''\varphi'\), d. h. \(\Omega\) ist ein \Name{Abel}scher Körper, und die Gruppe \(\Phi\) aller \(n\) Permutationen \(\varphi\) ist eine \Name{Abel}sche Gruppe. Man kann eine Permutation \(\varphi\), durch welche \(\alpha\) in \(\alpha\varphi=\alpha^r\) übergeht, kurz als Permutation \(r\) bezeichnen, wo \(r\) ein beliebiger Repräsentant der ganzen \Sp{Zahlenklasse} \(r\Mod{m}\) ist, und die Zusammensetzung \NFolio{N31}{387}der Permutationen \(\varphi\) in der Gruppe \(\Phi\) entspricht der \Sp{Multiplikation} dieser Zahlenklassen; die identische Permutation entspricht der Zahlenklasse \(1\Mod{m}\). Diese Gruppe \(\Phi\) ist dann ein Teiler der aus allen \(\varphi(m)\) Klassen bestehenden Gruppe, also \Sp{ihr Grad} \(n\) \Sp{ein Divisor von} \(\varphi(m)\).

\Sp{Satz}: Es ist \(n=\varphi(m)\); d. h. die Gleichung, deren Wurzeln die \(\varphi(m)\) primitiven \(m\)-ten Einheitswurzeln sind, ist irreduzibel; \(\Phi\) ist die Gruppe aller \(\varphi(m)\) Zahlenklassen \(r\Mod{m}\), deren Elemente \(r\) relative Primzahlen zu \(m\) sind.

\Sp{Beweis}. Ist \(p\) eine natürliche Primzahl, die \Sp{nicht} in \(m\) aufgeht, und \(\mathfrak{p}\) irgendein in \(p\) aufgehendes Primideal des Körpers \(\Omega\), so gibt es in der Gruppe \(\Phi\) mindestens eine Permutation \(\psi_0\) von der Art, daß jede ganze Zahl \(\omega\) in \(\Omega\) der Kongruenz
\[\omega^p\equiv\omega\psi_0\Mod{\mathfrak{p}}\]
genügt. Wendet man dies auf \(\omega=\alpha\) an und setzt
\[\alpha\psi_0=\alpha^{p_0},\]
wo \(p_0\) relative Primzahl zu \(m\), durch welche \(\psi_0\) vollständig definiert ist, so folgt
\[\alpha^p\equiv\alpha^{p_0}\Mod{\mathfrak{p}}.\]
Wendet man hierauf das obige Lemma 2 an, so ist \(p'=1\), \(m'=m\) zu setzen, also gehört \(\alpha\Mod{\mathfrak{p}}\) zum Exponent \(m\), mithin ist \(p_0\equiv p\Mod{m}\), und folglich \(\alpha\psi_0=\alpha^{p_0}=\alpha^p\). Es ist daher \(\alpha^p\) konjugiert mit \(\alpha\). Ist nun \(r\) eine beliebige relative Primzahl zu \(m\), so kann man immer \(r\equiv p_1p_2p_3\cdots\Mod{m}\) setzen, wo \(p_1\), \(p_2\), \(p_3\cdots\) natürliche Primzahlen bedeuten; nun gibt es, wie eben gezeigt, immer Permutationen \(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\cdots\) in der Gruppe \(\Phi\), für welche \(\alpha\varphi_1=\alpha^{p_1}\), \(\alpha\varphi_2=\alpha^{p_2}\), \(\alpha\varphi_3=\alpha^{p_3}\cdots\), also auch \(\alpha\varphi_1\varphi_2\varphi_3\cdots=\alpha^{p_1p_2p_3\cdots}=\alpha^r\) wird; mithin ist jede Potenz \(\alpha^r\), d. h. jede primitive \(m\)-te Einheitswurzel \(\alpha'\) konjugiert mit \(\alpha\), w. z. b. w. (Ähnlichkeit mit meinem Beweise in Crelles Journal Bd. 54).

\selectlanguage{german}\frenchspacing
\UnitStart{N41}{1}{XLI. Gruppencharaktere von Zahlklassen}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~389–400}
\NFolio{N31}{389}\ChapTitle{Gruppencharaktere von Zahlklassen in endlichen Körpern.}
Ist \(\mathfrak{o}\) das System aller ganzen Zahlen \(\omega\) des endlichen Körpers \(\Omega\), und \(\mathfrak{m}\) ein Ideal in \(\mathfrak{o}\), so bestehen alle diejenigen Zahlen \(\mu\) in \(\mathfrak{o}\), welche relative Primzahlen zu \(\mathfrak{m}\) sind, aus \(\varphi(\mathfrak{m})\) Klassen \(\mathfrak{m}+\mu\), welche eine \Name{Abel}sche Gruppe bilden: multipliziert man jede Zahl einer solchen Klasse \(\mathfrak{m}+\mu_1\) mit jeder Zahl einer solchen Klasse \(\mathfrak{m}+\mu_2\), so gehören alle diese Produkte wieder einer einzigen solchen Klasse \(\mathfrak{m}+\mu_1\mu_2\) an (was man durch \(\mathfrak{m}+\mu_1\mu_2=(\mathfrak{m}+\mu_1)(\mathfrak{m}+\mu_2)\) bezeichnen könnte). Zunächst einige \Sp{Hülfssätze}\Fn{Besser \Sp{gleich von Anfang an}: Sind \(\mathfrak{m}\), \(\mathfrak{n}\) Ideale, \(\omega\) eine Zahl in \(\mathfrak{o}\), so soll mit \((\mathfrak{m}; \mathfrak{n}+\omega)\) das System aller derjenigen in der Klasse \(\mathfrak{n}+\omega\) enthaltenen Zahlen bezeichnet werden, welche relative Primzahlen zu \(\mathfrak{m}\) sind. --- Bedingung der Existenz: \(\mathfrak{m}+\mathfrak{n}+\mathfrak{o}\omega=\mathfrak{o}\), d. h. \(\omega\) relative Primzahl zu \(\mathfrak{m}+\mathfrak{n}\).}.

\Sp{Satz} 1. Ist \(\nu\) relative Primzahl zum Ideal \(\mathfrak{n}\), so gibt es Zahlen \(\mu\), welche relative Primzahlen zum Ideal \(\mathfrak{m}\) sind und zugleich die Kongruenz
\[\mu\equiv\nu\Mod{\mathfrak{n}} \tag{1}\]
erfüllen, d. h. in der Klasse \(\mathfrak{n}+\nu\) enthalten sind; das System aller dieser Zahlen \(\mu\) besteht aus \(\varphi(\mathfrak{p})\) Klassen \(\mathfrak{n}\mathfrak{p}+\mu\), wo \(\mathfrak{p}\) das Produkt aller derjenigen in \(\mathfrak{m}\) aufgehenden verschiedenen Primideale bedeutet, welche nicht in \(\mathfrak{n}\) aufgehen (falls gar kein solches Primideal vorhanden ist, ist \(\mathfrak{p}=\mathfrak{o}\) zu setzen).

\Sp{Beweis}. Alle Zahlen \(\pi\), die relative Primzahlen zu \(\mathfrak{p}\) sind, bestehen aus \(\varphi(\mathfrak{p})\) Klassen \(\mathfrak{p}+\pi\). Soll eine Zahl \(\mu\), die der Kongruenz (1) genügt, relative Primzahl zu \(\mathfrak{m}\) werden, so ist \Sp{erforderlich}, daß sie auch einer dieser Klassen \(\mathfrak{p}+\pi\) angehört, also einer der \(\varphi(\mathfrak{p})\) entsprechenden Kongruenzen
\[\mu\equiv\pi\Mod{\mathfrak{p}} \tag{2}\]
genügt; und dies ist auch \Sp{hinreichend}, weil \(\mu\) zufolge (1) durch kein Primideal teilbar ist, welches sowohl in \(\mathfrak{m}\) als in \(\mathfrak{n}\) aufgeht. Da \NFolio{N31}{390}ferner \(\mathfrak{n}\), \(\mathfrak{p}\) relative Primideale sind, so liefert die Kongruenz (1) in Verbindung mit je einer der \(\varphi(\mathfrak{p})\) Kongruenzen (2) je eine Zahlklasse \(\mathfrak{n}\mathfrak{p}+\mu\), und diese \(\varphi(\mathfrak{p})\) Klassen sind verschieden voneinander; w. z. b. w.

\Sp{Zusatz} 1. Bedeutet \(\mathfrak{m}'\) das kleinste gemeinsame Vielfache der Ideale \(\mathfrak{m}\), \(\mathfrak{n}\), so ist \(\mathfrak{m}'\) auch teilbar durch \(\mathfrak{n}\mathfrak{p}\), also auch das kleinste gemeinsame Vielfache von \(\mathfrak{m}\), \(\mathfrak{n}\mathfrak{p}\); jede Klasse \(\mathfrak{n}\mathfrak{p}+\mu\) besteht aus \((\mathfrak{n}\mathfrak{p}, \mathfrak{m}')\) Klassen \(\mathfrak{m}'+\mu\), und folglich ist
\[(\mathfrak{n}\mathfrak{p}, \mathfrak{m}')\varphi(\mathfrak{p})=\frac{N(\mathfrak{m}')\varphi(\mathfrak{p})}{N(\mathfrak{n}\mathfrak{p})}=\frac{N(\mathfrak{m}')}{N(\mathfrak{n})}\cdot\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})} \tag{3}\]
die Anzahl der sämtlichen verschiedenen Klassen \(\mathfrak{m}'+\mu\), aus welchen das System der Zahlen \(\mu\) besteht.

\Sp{Zusatz} 2. Ist \(\mathfrak{n}\) ein \Sp{Teiler} von \(\mathfrak{m}\), also \(\mathfrak{m}'=\mathfrak{m}\), und bedeutet \(\mathfrak{q}\) das Produkt aller verschiedenen in \(\mathfrak{n}\) aufgehenden, also \(\mathfrak{p}\mathfrak{q}\) das Produkt aller verschiedenen in \(\mathfrak{m}\) aufgehenden Primideale, so ist
\[\begin{aligned} \varphi(\mathfrak{m}) &= N(\mathfrak{m})\frac{\varphi(\mathfrak{p}\mathfrak{q})}{N(\mathfrak{p}\mathfrak{q})}=N(\mathfrak{m})\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})}\cdot\frac{\varphi(\mathfrak{q})}{N(\mathfrak{q})}, \\ \varphi(\mathfrak{n}) &= N(\mathfrak{n})\frac{\varphi(\mathfrak{q})}{N(\mathfrak{q})}, \end{aligned}\]
und folglich ist
\[\frac{N(\mathfrak{m})}{N(\mathfrak{n})}\cdot\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})}=\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{n})} \tag{4}\]
die Anzahl aller Klassen \(\mathfrak{m}+\mu\), aus denen das System der Zahlen \(\mu\) besteht. [Läßt man \(\nu\) in (1) die \(\varphi(\mathfrak{n})\) verschiedenen Zahlklassen \(\mathfrak{n}+\nu\) durchlaufen, welche aus relativen Primzahlen zu \(\mathfrak{n}\) bestehen, so erhält man die sämtlichen \(\varphi(\mathfrak{m})=\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{n})}\varphi(\mathfrak{n})\) Zahlklassen \(\mathfrak{m}+\mu\), welche aus relativen Primzahlen zu \(\mathfrak{m}\) bestehen.]

\Sp{Definition} 1. Ist das Ideal \(\mathfrak{n}\) ein Divisor des Ideals \(\mathfrak{m}\), so soll mit \(\binom{\mathfrak{m}}{\mathfrak{n}}\) das System aller derjenigen Zahlen \(\nu\) bezeichnet werden, welche der Kongruenz
\[\nu\equiv1\Mod{\mathfrak{n}} \tag{5}\]
genügen und zugleich relative Primzahlen zu \(\mathfrak{m}\) sind; dasselbe besteht aus \(\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{n})}\) Klassen \(\mathfrak{m}+\nu\), die mit
\[\mathfrak{m}+\nu_1, \mathfrak{m}+\nu_2\ldots\mathfrak{m}+\nu_n \tag{6}\] \NFolio{N31}{391}bezeichnet werden mögen, wenn zur Abkürzung
\[\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{n})}=n \tag{7}\]
gesetzt wird. --- Das System \(\binom{\mathfrak{m}}{\mathfrak{o}}\) besteht aus \Sp{allen} relativen Primzahlen \(\mu\) zu \(\mathfrak{m}\), nämlich aus \(\varphi(\mathfrak{m})\) Klassen \(\mathfrak{m}+\mu\); das System \(\binom{\mathfrak{m}}{\mathfrak{m}}\) besteht aus der einzigen Klasse \(\mathfrak{m}+1\).

\Sp{Satz} 2. Die \(n\) Klassen \(\mathfrak{m}+\nu\) des Systems \(\binom{\mathfrak{m}}{\mathfrak{n}}\) bilden eine \Name{Abel}sche Gruppe; sind \(\mu\), \(\mu'\) zwei nach \(\mathfrak{n}\) kongruente relative Primzahlen zu \(\mathfrak{m}\), d. h. also Zahlen in \(\binom{\mathfrak{m}}{\mathfrak{o}}\), so ist
\[\mu'\equiv\mu\nu\Mod{\mathfrak{m}} \tag{8}\]
und umgekehrt.

\Sp{Beweis}. Denn sind \(\nu\), \(\nu'\) Zahlen in \(\binom{\mathfrak{m}}{\mathfrak{n}}\), also \(\nu\equiv\nu'\equiv1\Mod{\mathfrak{n}}\), so ist auch \(\nu\nu'\equiv1\Mod{\mathfrak{n}}\), und da \(\nu\), \(\nu'\) relative Primzahlen zu \(\mathfrak{m}\), d. h. in \(\binom{\mathfrak{m}}{\mathfrak{o}}\) enthalten sind, so ist auch \(\nu\nu'\) in \(\binom{\mathfrak{m}}{\mathfrak{o}}\), also auch in \(\binom{\mathfrak{m}}{\mathfrak{n}}\) enthalten. Sind ferner \(\mu\), \(\mu'\) Zahlen in \(\binom{\mathfrak{m}}{\mathfrak{o}}\), so gibt es stets eine und nur eine Klasse \(\mathfrak{m}+\nu\) in \(\binom{\mathfrak{m}}{\mathfrak{o}}\), welche der Kongruenz (8) und folglich auch der Kongruenz \(\mu'\equiv\mu\nu\Mod{\mathfrak{n}}\) genügt; ist nun \(\mu'\equiv\mu\Mod{\mathfrak{n}}\), so folgt, weil \(\mu'\), \(\mu\) auch in \(\binom{\mathfrak{n}}{\mathfrak{o}}\) enthalten sind, \(1\equiv\nu\Mod{\mathfrak{n}}\), d. h. \(\nu\) ist in \(\binom{\mathfrak{m}}{\mathfrak{n}}\) enthalten. Umgekehrt: genügen drei Zahlen \(\nu\), \(\mu\), \(\mu'\) in \(\binom{\mathfrak{m}}{\mathfrak{o}}\) der Kongruenz (8), und ist \(\nu\) in \(\binom{\mathfrak{m}}{\mathfrak{n}}\) enthalten, genügt also der Kongruenz (5), so folgt \(\mu'\equiv\mu\Mod{\mathfrak{n}}\). W. z. b. w.

\Sp{Satz} 3. Sind \(\mathfrak{a}\), \(\mathfrak{b}\) Faktoren des Ideals \(\mathfrak{m}\), so ist die Gruppe
\[\left.\begin{aligned} & \binom{\mathfrak{m}}{\mathfrak{a}-\mathfrak{b}} \text{ der größte gem. Divisor } \\ & \binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}} \text{ das kleinste gem. Multiplum } \end{aligned}\right\} \text{ der Gruppen } \binom{\mathfrak{m}}{\mathfrak{a}}, \binom{\mathfrak{m}}{\mathfrak{b}}.\]

\NFolio{N31}{392}\Sp{Beweis}. Das Erstere leicht; denn wenn \(\mathfrak{m}+\mu\) eine beiden Gruppen \(\binom{\mathfrak{m}}{\mathfrak{a}}\), \(\binom{\mathfrak{m}}{\mathfrak{b}}\) gemeinsame Klasse ist, so ist \(\mu\equiv1\Mod{\mathfrak{a}}\) und \(\mu\equiv1\Mod{\mathfrak{b}}\), also auch \(\mu\equiv1\Mod{\mathfrak{a}-\mathfrak{b}}\), d. h. die Klasse \(\mathfrak{m}+\mu\) ist in \(\binom{\mathfrak{m}}{\mathfrak{a}-\mathfrak{b}}\) enthalten; und umgekehrt, wenn letzteres der Fall, so ist \(\mu\equiv1\Mod{\mathfrak{a}-\mathfrak{b}}\), also auch \(\mu\equiv1\Mod{\mathfrak{a}}\) und \(\mu\equiv1\Mod{\mathfrak{b}}\), d. h. die Klasse \(\mathfrak{m}+\mu\) ist beiden Gruppen \(\binom{\mathfrak{m}}{\mathfrak{a}}\), \(\binom{\mathfrak{m}}{\mathfrak{b}}\) gemeinsam, w. z. b. w. --- Das Letztere liegt etwas tiefer. Ist \(M\) das kl. gem. Multiplum von \(\binom{\mathfrak{m}}{\mathfrak{a}}\), \(\binom{\mathfrak{m}}{\mathfrak{b}}\), so sind alle Klassen \(\mathfrak{m}+\alpha\) von \(\binom{\mathfrak{m}}{\mathfrak{a}}\) und alle Klassen \(\mathfrak{m}+\beta\) von \(\binom{\mathfrak{m}}{\mathfrak{b}}\), also auch alle Klassen \(\mathfrak{m}+\alpha\beta\) in \(M\) enthalten, und das System dieser Klassen \(\mathfrak{m}+\alpha\beta\), welches eine Gruppe bildet \((\alpha_1\beta_1\cdot\alpha_2\beta_2\equiv(\alpha_1\alpha_2)(\beta_1\beta_2))\), ist identisch mit \(M\). Da nun \(\alpha\equiv1\Mod{\mathfrak{a}}\) und \(\beta\equiv1\Mod{\mathfrak{b}}\), so ist auch \(\alpha\equiv\beta\equiv\alpha\beta\equiv1\Mod{\mathfrak{a}+\mathfrak{b}}\), und folglich sind alle Klassen \(\mathfrak{m}+\alpha\beta\) von \(M\) in \(\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\) enthalten. Umgekehrt, wenn \(\mathfrak{m}+\mu\) eine Klasse in \(\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\), also \(\mu\equiv1\Mod{\mathfrak{a}+\mathfrak{b}}\) und relative Primzahl zu \(\mathfrak{m}\) ist, so kann man zunächst eine Zahl \(\alpha_0\) bestimmen, welche gleichzeitig den Kongruenzen \(\alpha_0\equiv1\Mod{\mathfrak{a}}\), \(\alpha_0\equiv\mu\Mod{\mathfrak{b}}\) genügt [D. \Go{de-V94-s171}{§ 171}, III, alle diese Zahlen \(\alpha_0\) bilden eine Klasse \((\mathfrak{a}-\mathfrak{b})+\alpha_0\)], und zwar wird \(\alpha_0\) relative Primzahl zu \(\mathfrak{a}\) und \(\mathfrak{b}\), also auch zu \(\mathfrak{a}-\mathfrak{b}\); nach Satz 1 gibt es daher auch Zahlen \(\alpha\), welche relative Primzahlen zu \(\mathfrak{m}\) sind und der Kongruenz \(\alpha\equiv\alpha_0\Mod{\mathfrak{a}-\mathfrak{b}}\), also auch den Kongruenzen \(\alpha\equiv1\Mod{\mathfrak{a}}\), \(\alpha\equiv\mu\Mod{\mathfrak{b}}\) genügen (nach Zusatz 2 gibt es \(\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{a}-\mathfrak{b})}\) verschiedene solche Klassen \(\mathfrak{m}+\alpha\)). Da \(\alpha\) relative Primzahl zu \(\mathfrak{m}\) \(\left(\alpha \text{ enthalten in } \binom{\mathfrak{m}}{\mathfrak{a}}\right)\), so kann man \(\beta\) so bestimmen, daß \(\alpha\beta\equiv\mu\Mod{\mathfrak{m}}\) wird; weil \(\mu\) relative Primzahl zu \(\mathfrak{m}\), so gilt dasselbe auch von \(\beta\); da ferner \(\alpha\equiv\mu\Mod{\mathfrak{b}}\), so ist \(\mu\beta\equiv\mu\Mod{\mathfrak{b}}\), und da \(\mu\) relative Primzahl zu \(\mathfrak{m}\), also auch zu \(\mathfrak{b}\), so folgt \(\beta\equiv1\Mod{\mathfrak{b}}\), d. h. \(\beta\) ist enthalten in \(\binom{\mathfrak{m}}{\mathfrak{b}}\). Also ist jede in \(\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\) enthaltene Klasse \NFolio{N31}{393}\(\mathfrak{m}+\mu\) von der Form \(\mathfrak{m}+\alpha\beta\), wo \(\mathfrak{m}+\alpha\) in \(\binom{\mathfrak{m}}{\mathfrak{a}}\), \(\mathfrak{m}+\beta\) in \(\binom{\mathfrak{m}}{\mathfrak{b}}\) enthalten, d. h. jede Klasse \(\mathfrak{m}+\mu\) von \(\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\) ist in \(M\) enthalten. Also \(M=\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\), w. z. b. w.

\Sp{Bemerkung}. Der zweite Teil des zweiten Satzes kann auch so bewiesen werden. Nach einem allgemeinen Satze über \Name{Abel}sche Gruppen \(A\), \(B\), deren gr. gem. Div. \(D\), kl. gem. Multiplum \(M\), ist \(ab=\partial m\), wo \(a\), \(b\), \(\partial\), \(m\) die Grade (Anzahlen der Elemente) von \(A\), \(B\), \(D\), \(M\) bedeuten (D. § 149, S. 396 -- 397). Setzt man \(A=\binom{\mathfrak{m}}{\mathfrak{a}}\), \(B=\binom{\mathfrak{m}}{\mathfrak{b}}\), so ist nach dem ersten Teile
\[D=\binom{\mathfrak{m}}{\mathfrak{a}-\mathfrak{b}}, \text{ also } a=\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{a})}, \quad b=\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{b})}, \partial=\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{a}-\mathfrak{b})},\]
also
\[m=\frac{\varphi(\mathfrak{m})\varphi(\mathfrak{a}-\mathfrak{b})}{\varphi(\mathfrak{a})\varphi(\mathfrak{b})}=\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{a}+\mathfrak{b})}\]
[weil \Sp{allgemein} \(\varphi(\mathfrak{a})\varphi(\mathfrak{b})=\varphi(\mathfrak{a}-\mathfrak{b})\varphi(\mathfrak{a}+\mathfrak{b})\) ist, leicht zu zeigen\Fn{\[\begin{array}{llllllll} \mathfrak{p} & \text{das} & \text{Produkt} & \text{aller} & \text{verschiedenen} & \text{Primideale,} & \text{die} & \text{in } \mathfrak{a}, \text{ nicht in } \mathfrak{b}, \\ \mathfrak{q} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{nicht in } \mathfrak{a}, \text{ aber in } \mathfrak{b}, \\ \mathfrak{r} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{in } \mathfrak{a} \text{ \Sp{und} in } \mathfrak{b} \end{array}\] aufgehen; so ist \[\begin{aligned} \varphi(\mathfrak{a}) &= N(\mathfrak{a})\frac{\varphi(\mathfrak{p}\mathfrak{r})}{N(\mathfrak{p}\mathfrak{r})}=N(\mathfrak{a})\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})}\cdot\frac{\varphi(\mathfrak{r})}{N(\mathfrak{r})}, \\ \varphi(\mathfrak{b}) &= N(\mathfrak{b})\frac{\varphi(\mathfrak{q}\mathfrak{r})}{N(\mathfrak{q}\mathfrak{r})}=N(\mathfrak{b})\frac{\varphi(\mathfrak{q})}{N(\mathfrak{q})}\cdot\frac{\varphi(\mathfrak{r})}{N(\mathfrak{r})}, \\ \varphi(\mathfrak{a}-\mathfrak{b}) &= N(\mathfrak{a}-\mathfrak{b})\frac{\varphi(\mathfrak{p}\mathfrak{q}\mathfrak{r})}{N(\mathfrak{p}\mathfrak{q}\mathfrak{r})}=N(\mathfrak{a}-\mathfrak{b})\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})}\cdot\frac{\varphi(\mathfrak{q})}{N(\mathfrak{q})}\cdot\frac{\varphi(\mathfrak{r})}{N(\mathfrak{r})}, \\ \varphi(\mathfrak{a}+\mathfrak{b}) &= N(\mathfrak{a}+\mathfrak{b})\frac{\varphi(\mathfrak{r})}{N(\mathfrak{r})}, \end{aligned}\] und da \(\mathfrak{a}\mathfrak{b}=(\mathfrak{a}-\mathfrak{b})(\mathfrak{a}+\mathfrak{b})\), also auch \(N(\mathfrak{a})N(\mathfrak{b})=N(\mathfrak{a}-\mathfrak{b})N(\mathfrak{a}+\mathfrak{b})\), so folgt auch \(\varphi(\mathfrak{a})\varphi(\mathfrak{b})=\varphi(\mathfrak{a}-\mathfrak{b})\varphi(\mathfrak{a}+\mathfrak{b})\), w. z. b. w.}]. Da nun im ersten Teile des Beweises des zweiten Satzes schon gezeigt ist, daß \(M\) in \(\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\) enthalten, so muß, weil \(M\) denselben Grad \(m=\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{a}+\mathfrak{b})}\) besitzt wie \(\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\), notwendig \(M=\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\) sein, w. z. b. w.

\Sp{Definition} 2. Ist die Klassengruppe \(H\) ein Divisor von \(\binom{\mathfrak{m}}{\mathfrak{o}}\), so betrachte man \Sp{alle} diejenigen Faktoren \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) von \(\mathfrak{m}\), deren zugehörige Klassengruppen \(\binom{\mathfrak{m}}{\mathfrak{a}}\), \(\binom{\mathfrak{m}}{\mathfrak{b}}\), \(\binom{\mathfrak{m}}{\mathfrak{c}}\ldots\) Divisoren von \(H\) sind \NFolio{N31}{394}(jedenfalls ist \(\binom{\mathfrak{m}}{\mathfrak{m}}=\mathfrak{m}+1\) in der Gruppe \(H\) enthalten). Nach dem eben bewiesenen Satze befindet sich unter diesen Idealen \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) auch deren größter gemeinsamer Divisor \(\mathfrak{n}=\mathfrak{a}+\mathfrak{b}+\mathfrak{c}\ldots\), und offenbar sind \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) die sämtlichen Ideale, welche Multipla von \(\mathfrak{n}\) und zugleich Divisoren von \(\mathfrak{m}\) sind. Dieses Ideal \(\mathfrak{n}\) soll der \Sp{Exponent} der Gruppe \(H\) heißen. Die charakteristische Eigenschaft desselben besteht hierin:

1. Ist \(\nu\) relative Primzahl zu \(\mathfrak{m}\) und \(\equiv1\Mod{\mathfrak{n}}\), so ist die Klasse \(\mathfrak{m}+\nu\) in \(H\) enthalten (d. h. \(\binom{\mathfrak{m}}{\mathfrak{n}}\) Divisor von \(H\)).

2. Ist \(\mathfrak{n}'\) Faktor von \(\mathfrak{m}\), aber \Sp{nicht} teilbar durch \(\mathfrak{n}\), so gibt es eine Zahl \(\nu'\), welche der Kongruenz \(\nu'\equiv1\Mod{\mathfrak{n}'}\) genügt und relative Primzahl zu \(\mathfrak{m}\) ist und der Art, daß die Klasse \(\mathfrak{m}+\nu'\) \Sp{nicht} in \(H\) enthalten ist (d. h. \(\binom{\mathfrak{m}}{\mathfrak{n}'}\) \Sp{nicht} Divisor von \(H\)).

Oder: \(\binom{\mathfrak{m}}{\mathfrak{n}'}\) ist Divisor von \(H\) oder nicht, je nachdem \(\mathfrak{n}'\) teilbar ist durch \(\mathfrak{n}\) oder nicht.

\Sp{Definition} 3. Eine Funktion \(\psi\), welche für jede in \(\mathfrak{o}\) enthaltene Zahl \(\omega\) einen bestimmten endlichen Wert \(\psi(\omega)\) besitzt, soll eine \Sp{Klassenfunktion für das Ideal} \(\mathfrak{m}\) oder auch \Sp{periodisch nach} \(\mathfrak{m}\) heißen, wenn je zwei nach \(\mathfrak{m}\) kongruente Zahlen \(\alpha\), \(\beta\) einen und denselben Wert \(\psi(\alpha)=\psi(\beta)\) erzeugen, d. h. wenn für jede in \(\mathfrak{o}\) enthaltene Zahl \(\omega\) und jede in \(\mathfrak{m}\) enthaltene Zahl \(\mu\) stets
\[\psi(\omega)=\psi(\omega+\mu) \quad [\text{\Sp{Bezeichnung}: }\psi(\mathfrak{m}+\omega)=\psi(\omega)]\]
ist; das Ideal \(\mathfrak{m}\) heißt eine \Sp{Periode} von \(\psi\).

Offenbar ist jedes Vielfache einer Periode von \(\psi\) ebenfalls eine Periode von \(\psi\).

\Sp{Bemerkung}. Man könnte bei dem Begriffe einer Periode \(\mathfrak{m}\) von \(\psi\) größerer Allgemeinheit wegen davon absehen, daß \(\mathfrak{m}\) ein Ideal in \(\mathfrak{o}\) sein soll, und lediglich annehmen, daß \(\mathfrak{m}\) \Sp{irgend ein Modul} sein soll, mit der einzigen Beschränkung, daß \((\mathfrak{o}, \mathfrak{m})>0\), also \(\psi\) nur eine \Sp{endliche} Anzahl verschiedener Werte haben soll. Dies würde aber keine wirkliche Erweiterung des obigen Begriffs geben; denn zufolge der letzten Bemerkung würde auch der Modul \(\mathfrak{o}-\mathfrak{m}\) als Multiplum von \(\mathfrak{m}\), und ebenso das kleinste durch den Modul \(\mathfrak{m}\) oder \(\mathfrak{o}-\mathfrak{m}\) \NFolio{N31}{395}teilbare \Sp{Ideal}, welches immer \(=\frac{\mathfrak{o}-\mathfrak{m}}{\mathfrak{o}}\) ist, ebenfalls eine Periode von \(\psi\) sein. Dagegen würde eine Erweiterung des Begriffs dadurch eintreten (?), daß die Funktion \(\psi\) nicht auf alle Zahlen von \(\mathfrak{o}\), sondern nur auf alle Zahlen irgend einer \Sp{Ordnung} wirkt.~---

\Sp{Satz} 4. Sind die Ideale \(\mathfrak{a}\), \(\mathfrak{b}\) Perioden der Funktion \(\psi\), so ist auch ihr größter gemeinsamer Teiler \(\mathfrak{a}+\mathfrak{b}\) eine Periode von \(\psi\).

\Sp{Beweis}. Denn wenn \(\omega\), \(\alpha\), \(\beta\) beliebige Zahlen in \(\mathfrak{o}\), \(\mathfrak{a}\), \(\mathfrak{b}\) bedeuten, so ist nach der Annahme \(\psi(\omega)=\psi(\omega+\alpha)\) und \(\psi(\omega)=\psi(\omega+\beta)\); ersetzt man in der letzten Gleichung \(\omega\) durch \(\omega+\alpha\), so folgt \(\psi(\omega)=\psi(\omega+\alpha)=\psi(\omega+\alpha+\beta)\), also \(\psi(\omega)=\psi(\omega+\delta)\), wo \(\delta=\alpha+\beta\) jede Zahl des Ideals \(\mathfrak{a}+\mathfrak{b}\) bedeutet, w. z. b. w.~---

Hieraus geht hervor, daß der gr. gem. Teiler \(\mathfrak{m}\) \Sp{aller} Perioden von \(\psi\) ebenfalls eine Periode von \(\psi\) ist, und daß folglich alle Perioden von \(\psi\) die sämtlichen Vielfachen von \(\mathfrak{m}\) sind, welches Ideal die \Sp{kleinste} Periode von \(\psi\) heißen soll, weil sie von allen Perioden die \Sp{kleinste Norm} besitzt. (\Sp{Besser Hauptperiode!})

\ShortRule
\Sp{Definition} 4. Eine (nach \(\mathfrak{m}\) periodische) Funktion \(\psi\) aller in \(\mathfrak{o}\) enthaltenen Zahlen soll ein \Sp{Charakter} heißen, wenn für je zwei solche Zahlen \(\omega\), \(\omega'\) das Gesetz
\[\psi(\omega\omega')=\psi(\omega)\psi(\omega')\]
gilt, und \(\psi\) nicht für alle \(\omega\) verschwindet.~---

\Sp{Satz} 5. Ist der Charakter \(\psi\) periodisch, und ist \(\mathfrak{m}\) seine kleinste Periode, so ist \(\psi(\omega)\) dann und nur dann von Null verschieden, und zwar
\[\psi(\omega)^{\varphi(\mathfrak{m})}=1,\]
wenn \(\omega\) relative Primzahl zu \(\mathfrak{m}\) ist.

\Sp{Beweis}. Da \(\omega\cdot1=\omega\), also \(\psi(\omega)\psi(1)=\psi(\omega)\) ist und \(\psi(\omega)\) nicht für alle \(\omega\) verschwindet, so ist
\[\psi(1)=1.\]
Ist \(\omega\) relative Primzahl zu \(\mathfrak{m}\), also \(\omega^{\varphi(\mathfrak{m})}\equiv1\Mod{\mathfrak{m}}\), so folgt
\[\psi\{\omega^{\varphi(\mathfrak{m})}\}=\psi(\omega)^{\varphi(\mathfrak{m})}=\psi(1)=1.\]

Ist aber \(\omega\) \Sp{nicht} relative Primzahl zu \(\mathfrak{m}\), so ist das kleinste gemeinsame Vielfache \(\mathfrak{o}\omega-\mathfrak{m}\) von \(\mathfrak{o}\omega\) und \(\mathfrak{m}\) von der Form \(\omega\mathfrak{m}'\), wo das Ideal \(\mathfrak{m}'\) ein \Sp{echter} Teiler von \(\mathfrak{m}\) \((\mathfrak{m}=\mathfrak{m}'(\mathfrak{o}\omega+\mathfrak{m}))\) und folglich \Sp{keine} Periode von \(\psi\) ist; es gibt daher zwei nach \(\mathfrak{m}'\) kongruente \NFolio{N31}{396}Zahlen \(\alpha\), \(\beta\), welche \Sp{verschiedene} Werte \(\psi(\alpha)\), \(\psi(\beta)\) erzeugen; da nun \(\omega(\alpha-\beta)\) teilbar durch \(\omega\mathfrak{m}'\), also auch durch \(\mathfrak{m}\) ist, so folgt
\[\omega\alpha\equiv\omega\beta\Mod{\mathfrak{m}}; \quad \psi(\omega\alpha)=\psi(\omega\beta), \quad \psi(\omega)\psi(\alpha)=\psi(\omega)\psi(\beta),\]
mithin
\[\psi(\omega)=0,\]
w. z. b. w.

\ShortRule
\Sp{Definition} 5. Die Anzahl der verschiedenen Charaktere \(\psi\) von \Sp{kleinster} Periode \(\mathfrak{m}\) soll mit \(\varphi'(\mathfrak{m})\) bezeichnet werden. [\Sp{Besser} \(\varphi_1(\mathfrak{m})\)!]

Zu ihrer Bestimmung dient folgende Betrachtung. Ist \(\psi\) ein solcher Charakter, so kann er zugleich aufgefaßt werden als einer der \(\varphi(\mathfrak{m})\) Charaktere der \Name{Abel}schen Gruppe, welche von den \(\varphi(\mathfrak{m})\) Klassen \(\mathfrak{m}+\varrho\) gebildet wird, die den sämtlichen nach \(\mathfrak{m}\) inkongruenten relativen Primzahlen \(\varrho\) zu \(\mathfrak{m}\) entsprechen; in dem Sinne \(\psi(\mathfrak{m}+\varrho)=\psi(\mu+\varrho)=\psi(\varrho)\), \(\psi(\mathfrak{m}+\varrho)\psi(\mathfrak{m}+\varrho')=\psi(\mathfrak{m}+\varrho\varrho')\). Umgekehrt, ist \(\psi\) ein Charakter dieser \Name{Abel}schen Gruppe von Klassen \(\mathfrak{m}+\varrho\), und setzt man \(\psi(\omega)=\psi(\mathfrak{m}+\omega)\) oder \(=0\), je nachdem \(\omega\) relative Primzahl zu \(\mathfrak{m}\) ist oder nicht, so ist \(\psi(\omega)\) offenbar eine Funktion von der Periode \(\mathfrak{m}\), weil immer \(\psi(\omega)=\psi(\omega+\mu)\), und zwar ein Charakter, weil offenbar \(\psi(\omega\omega')=\psi(\omega)\psi(\omega')\). Die \Sp{kleinste} Periode \(\mathfrak{n}\) dieses Charakters \(\psi\) ist notwendig ein Divisor von \(\mathfrak{m}\); da nun ein Charakter \(\psi(\omega)\) von der kleinsten Periode \(\mathfrak{n}\) stets und nur dann \Sic{d073}verschwindet (\Sp{nach Satz} 5), wenn \(\omega\) relative Primzahl zu \(\mathfrak{n}\) ist, und da andererseits \(\psi(\omega)\) \Sp{nach Definition} stets und nur dann \Sic{d074}verschwindet, wenn \(\omega\) relative Primzahl zu \(\mathfrak{m}\) ist, so deckt sich das System \(\binom{\mathfrak{n}}{\mathfrak{o}}\) aller relativen Primzahlen zu \(\mathfrak{n}\) mit dem System \(\binom{\mathfrak{m}}{\mathfrak{o}}\) aller relativen Primzahlen zu \(\mathfrak{m}\); setzt man daher \(\mathfrak{m}=\mathfrak{p}\mathfrak{m}'\), wo \(\mathfrak{p}\) das Produkt aller verschiedenen in \(\mathfrak{m}\) aufgehenden Primideale bedeutet (oder \(\mathfrak{o}\), falls \(\mathfrak{m}=\mathfrak{o}\) ist), so muß \(\mathfrak{n}=\mathfrak{p}\mathfrak{n}'\) sein, wo \(\mathfrak{n}'\) ein Divisor von \(\mathfrak{m}'\). Umgekehrt: ist \(\psi\) ein Charakter von kleinster Periode \(\mathfrak{n}=\mathfrak{p}\mathfrak{n}'\), wo \(\mathfrak{n}'\) irgend ein Divisor von \(\mathfrak{m}'\), so ist \(\psi(\omega)\) auch ein Charakter von der Periode \(\mathfrak{m}\), welcher stets und nur dann von Null verschieden ist, wenn \(\omega\) relative Primzahl zu \(\mathfrak{m}\) ist, und ihm entspricht ein vollständig bestimmter \Name{Abel}scher Klassencharakter \(\psi(\mathfrak{m}+\varrho)\). Mithin verteilen sich die sämtlichen \(\varphi(\mathfrak{m})\) Charaktere \(\psi(\mathfrak{m}+\varrho)\) in ebenso viele Systeme, als es Divisoren \(\mathfrak{n}'\) von \(\mathfrak{m}'\) gibt, und da dasjenige System, welches zu \(\mathfrak{n}'\) gehört, aus \(\varphi'(\mathfrak{p}\mathfrak{n}')\) \NFolio{N31}{397}Individuen besteht, so ergibt sich, daß die über alle \(\mathfrak{n}'\) ausgedehnte Summe
\[\sum\varphi'(\mathfrak{p}\mathfrak{n}')=\varphi(\mathfrak{m})=N(\mathfrak{m})\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})}=N(\mathfrak{m}')\varphi(\mathfrak{p}),\]
also
\[\sum\frac{\varphi'(\mathfrak{p}\mathfrak{n}')}{\varphi(\mathfrak{p})}=N(\mathfrak{m}')\]
ist. Da dieser Satz für \Sp{jedes} Ideal \(\mathfrak{m}'\) gilt, welches nur durch solche Primideale teilbar ist, die in \(\mathfrak{p}\) aufgehen, so folgt, wenn man \(\mathfrak{m}'\) durch jeden Divisor von \(\mathfrak{m}'\) ersetzt, nach bekannten Sätzen
\[\varphi'(\mathfrak{m})=\varphi(\mathfrak{p})\varphi(\mathfrak{m}')=\varphi(\mathfrak{p})\varphi\left(\frac{\mathfrak{m}}{\mathfrak{p}}\right). \quad \text{\Sp{Satz} 6.}\]

\Sp{Satz} 7. Sind \(\mathfrak{m}_1\), \(\mathfrak{m}_2\) relative Primideale, so ist
\[\varphi'(\mathfrak{m}_1\mathfrak{m}_2)=\varphi'(\mathfrak{m}_1)\varphi'(\mathfrak{m}_2).\]

\Sp{Beweis}. Denn bedeuten \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) die Produkte aller verschiedenen, bzw. in \(\mathfrak{m}_1\), \(\mathfrak{m}_2\) aufgehenden Primideale, so ist \(\mathfrak{p}_1\mathfrak{p}_2\) das Produkt aller verschiedenen in \(\mathfrak{m}_1\mathfrak{m}_2\) aufgehenden Primideale, also
\[\varphi'(\mathfrak{m}_1\mathfrak{m}_2)=\varphi(\mathfrak{p}_1\mathfrak{p}_2)\varphi\left(\frac{\mathfrak{m}_1\mathfrak{m}_2}{\mathfrak{p}_1\mathfrak{p}_2}\right)=\varphi(\mathfrak{p}_1)\varphi\left(\frac{\mathfrak{m}_1}{\mathfrak{p}_1}\right)\cdot\varphi(\mathfrak{p}_2)\varphi\left(\frac{\mathfrak{m}_2}{\mathfrak{p}_2}\right)=\varphi'(\mathfrak{m}_1)\varphi'(\mathfrak{m}_2),\]
w. z. b. w.

\Sp{Definition} 6. Es bedeute \(\Phi'(\mathfrak{m})\) die Anzahl \Sp{aller} verschiedenen Charaktere von der Periode \(\mathfrak{m}\), also
\[\Phi'(\mathfrak{m})=\sum\varphi'(\mathfrak{n}),\]
wo \(\mathfrak{n}\) alle Faktoren von \(\mathfrak{m}\) durchläuft (weil jeder Charakter von der Periode \(\mathfrak{m}\) einen der Faktoren \(\mathfrak{n}\) zur kleinsten Periode hat, und umgekehrt).

\Sp{Satz} 8. Sind \(\mathfrak{m}_1\), \(\mathfrak{m}_2\) relative Primideale, so ist
\[\Phi'(\mathfrak{m}_1\mathfrak{m}_2)=\Phi'(\mathfrak{m}_1)\Phi'(\mathfrak{m}_2).\]

\Sp{Beweis}. Denn jeder Divisor von \(\mathfrak{m}_1\mathfrak{m}_2\) läßt sich stets und nur auf eine Weise in die Form \(\mathfrak{n}_1\mathfrak{n}_2\) setzen, wo \(\mathfrak{n}_1\), \(\mathfrak{n}_2\) Faktoren von \(\mathfrak{m}_1\), \(\mathfrak{m}_2\), und umgekehrt, also
\[\begin{aligned} \Phi'(\mathfrak{m}_1\mathfrak{m}_2) &= \sum\varphi'(\mathfrak{n}_1\mathfrak{n}_2)=\sum\varphi'(\mathfrak{n}_1)\varphi'(\mathfrak{n}_2) \\ &= \sum\varphi'(\mathfrak{n}_1)\sum\varphi'(\mathfrak{n}_2)=\Phi'(\mathfrak{m}_1)\Phi'(\mathfrak{m}_2), \end{aligned}\]
w. z. b. w.

\Sp{Satz} 9. Ist \(\mathfrak{m}\) teilbar durch das Primideal \(\mathfrak{p}\) und kein anderes, also \(=\mathfrak{p}^n\), wo \(n\geqq1\), so ist
\[\Phi'(\mathfrak{m})=1+\varphi(\mathfrak{p}^n)=1+\varphi(\mathfrak{m}).\]

\NFolio{N31}{398}\Sp{Beweis}. Denn es ist (nach Satz 6)
\[\begin{aligned} \Phi'(\mathfrak{m}) &= \varphi'(\mathfrak{o})+\varphi'(\mathfrak{p})+\varphi'(\mathfrak{p}^2)+\cdots+\varphi'(\mathfrak{p}^n) \\ &= 1+\varphi(\mathfrak{p})+\varphi(\mathfrak{p})\varphi(\mathfrak{p})+\varphi(\mathfrak{p})\varphi(\mathfrak{p}^2)+\cdots+\varphi(\mathfrak{p})\varphi(\mathfrak{p}^{n-1}) \\ &= 1+\varphi(\mathfrak{p})\{\varphi(\mathfrak{o})+\varphi(\mathfrak{p})+\cdots+\varphi(\mathfrak{p}^{n-1})\}=1+\varphi(\mathfrak{p})N(\mathfrak{p}^{n-1}) \\ &= 1+\varphi(\mathfrak{p}^n). \end{aligned}\]

\Sp{Satz} 10. Ist \(\mathfrak{m}=\mathfrak{a}\mathfrak{b}\mathfrak{c}\ldots\), wo \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) (wirkliche) Potenzen von lauter verschiedenen Primidealen (nicht \(=\mathfrak{o}\)), so ist
\[\Phi'(\mathfrak{m})=(1+\varphi(\mathfrak{a}))(1+\varphi(\mathfrak{b}))(1+\varphi(\mathfrak{c}))\ldots\]

\Sp{Beweis} unmittelbar aus (8) und (9).

\ShortRule
Gehen wir näher ein auf die Verteilung der \(\varphi(\mathfrak{m})\) Charaktere \(\psi\) der aus den Klassen \(\mathfrak{m}+\varrho\) bestehenden \Name{Abel}schen Gruppe auf die Faktoren \(\mathfrak{n}=\mathfrak{p}\mathfrak{n}'\) von \(\mathfrak{m}=\mathfrak{p}\mathfrak{m}'\), wo \(\mathfrak{p}\), \(\mathfrak{m}'\), \(\mathfrak{n}'\) die obige Bedeutung haben. Es sei \(\psi\) ein solcher Charakter, und \((\psi)\) die \Sp{Gruppe} aller derjenigen Klassen \(\mathfrak{m}+\varrho\), welche der Bedingung
\[\psi(\mathfrak{m}+\varrho)=\psi(\varrho)=1\]
genügen (aus \(\psi(\varrho)=1\), \(\psi(\varrho')=1\) folgt auch \(\psi(\varrho\varrho')=1\)). Sind nun \(\mathfrak{m}+\alpha\), \(\mathfrak{m}+\beta\) irgend zwei Klassen der Gruppe \(\binom{\mathfrak{m}}{\mathfrak{o}}\), welche denselben Charakter \(\psi(\mathfrak{m}+\alpha)=\psi(\mathfrak{m}+\beta)\) besitzen, so kann man stets eine und nur eine Klasse \(\mathfrak{m}+\varrho\) so bestimmen, daß \(\alpha\varrho\equiv\beta\Mod{\mathfrak{m}}\), also \((\mathfrak{m}+\alpha)(\mathfrak{m}+\varrho)=\mathfrak{m}+\beta\), also \(\psi(\mathfrak{m}+\alpha)\psi(\mathfrak{m}+\varrho)=\psi(\mathfrak{m}+\beta)=\psi(\mathfrak{m}+\alpha)\), also \(\psi(\mathfrak{m}+\varrho)=1\) wird; mithin ist \(\beta\equiv\alpha\varrho\), wo \(\mathfrak{m}+\varrho\) der Gruppe \((\psi)\) angehört; und umgekehrt, durchläuft \(\mathfrak{m}+\varrho\) alle Klassen der Gruppe \((\psi)\), während \(\alpha\) eine feste Klasse, so ist \(\psi(\mathfrak{m}+\alpha\varrho)=\psi(\mathfrak{m}+\alpha)\). Die Gruppe \(\binom{\mathfrak{m}}{\mathfrak{o}}\) besteht aus einer Anzahl von Komplexen von der Form \((\psi)(\mathfrak{m}+\alpha)\); alle und nur die Klassen, welche einem und demselben solchen Komplex angehören, erzeugen einen und denselben Wert des Charakters \(\psi\); die Anzahl der verschiedenen Komplexe \((\psi)(\mathfrak{m}+\alpha)\), aus denen \(\binom{\mathfrak{m}}{\mathfrak{o}}\) besteht, ist auch die Anzahl der \Sp{verschiedenen} Werte des Charakters \(\psi\). (\Sp{Dies ist eine allgemeine Eigenschaft der Charaktere Abelscher Gruppen.}) \((\psi)\) heiße die \Sp{Gruppe des Charakters} \(\psi\).

Nun sei \(\mathfrak{a}\) der \Sp{Exponent der Gruppe} \((\psi)\) (Definition 2), so soll \(\mathfrak{a}\) auch der \Sp{Exponent des Charakters} \(\psi\) heißen. Wir betrachten \NFolio{N31}{399}das System \(\binom{\mathfrak{a}}{\mathfrak{o}}\) aller relativen Primzahlen \(\sigma\) zu \(\mathfrak{a}\), welches aus \(\varphi(\mathfrak{a})\) Klassen \(\mathfrak{a}+\sigma\) besteht. Das System aller der Zahlen, welche eine bestimmte solche Klasse \(\mathfrak{a}+\sigma\) mit dem System \(\binom{\mathfrak{m}}{\mathfrak{o}}\) gemein hat, besteht [nach (4) in Zusatz 2] aus \(\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{a})}\) Klassen \(\mathfrak{m}+\mu\). Ein solches System, welches der Klasse \(\mathfrak{a}+1\) entspricht, ist die Gruppe \(\binom{\mathfrak{m}}{\mathfrak{a}}\), welche ein Divisor der Gruppe \((\psi)\) ist. Und wenn \(\mathfrak{m}+\mu\) eine der \(\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{a})}\) Klassen von \(\binom{\mathfrak{m}}{\mathfrak{o}}\) ist, welche in \(\mathfrak{a}+\sigma\) enthalten sind, so ist der Komplex \(\binom{\mathfrak{m}}{\mathfrak{a}}(\mathfrak{m}+\mu)\) das System aller dieser Klassen, welche folglich auch in dem Komplex \((\psi)(\mathfrak{m}+\mu)\) enthalten sind; mithin hat der Charakter \(\psi\) für alle diese, der Klasse \(\mathfrak{a}+\sigma\) entsprechenden Klassen \(\mathfrak{m}+\mu\) einen und denselben Wert. Definiert man nun eine Klassenfunktion \(\psi'(\mathfrak{a}+\sigma)\) so, daß \(\psi'(\mathfrak{a}+\sigma)=\psi(\mathfrak{m}+\mu)\) wird, so ist \(\psi'\) für jede Klasse \(\mathfrak{a}+\sigma\) eindeutig bestimmt, und zwar \Sp{ist} \(\psi'\) \Sp{ein Charakter der Abelschen Gruppe} \(\binom{\mathfrak{a}}{\mathfrak{o}}\), welche aus diesen \(\varphi(\mathfrak{a})\) Klassen \(\mathfrak{a}+\sigma\) besteht. Denn wenn \(\mathfrak{a}+\sigma_1\), \(\mathfrak{a}+\sigma_2\) irgend zwei Klassen in \(\binom{\mathfrak{a}}{\mathfrak{o}}\) bedeuten, und wenn \(\mathfrak{m}+\mu_1\), \(\mathfrak{m}+\mu_2\) irgend zwei bzw. in ihnen enthaltene Klassen von \(\binom{\mathfrak{m}}{\mathfrak{o}}\) bedeuten, so ist das Produkt der letzteren \((\mathfrak{m}+\mu_1)(\mathfrak{m}+\mu_2)=\mathfrak{m}+\mu_1\mu_2\) in dem Produkte \((\mathfrak{a}+\sigma_1)(\mathfrak{a}+\sigma_2)=\mathfrak{a}+\sigma_1\sigma_2\) enthalten; da nun \(\psi'(\mathfrak{a}+\sigma_1)=\psi(\mathfrak{m}+\mu_1)\), und \(\psi'(\mathfrak{a}+\sigma_2)=\psi(\mathfrak{m}+\mu_2)\) ist, so folgt \(\psi'(\mathfrak{a}+\sigma_1)\psi'(\mathfrak{a}+\sigma_2)=\psi(\mathfrak{m}+\mu_1)\psi(\mathfrak{m}+\mu_2)=\psi(\mathfrak{m}+\mu_1\mu_2)=\psi'(\mathfrak{a}+\sigma_1\sigma_2)\), w. z. b. w. Und zwar ist \(\mathfrak{a}\) \Sp{selbst der Exponent dieses Charakters} \(\psi'\) \Sp{oder der Gruppe} \((\psi')\). Denn wenn \(\mathfrak{b}\) ein \Sp{echter} Faktor von \(\mathfrak{a}\) ist, so ist \(\binom{\mathfrak{m}}{\mathfrak{b}}\) \Sp{nicht} in der Gruppe \((\psi)\) enthalten (Definition 2), es gibt folglich eine in \(\mathfrak{b}+1\) enthaltene Klasse \(\mathfrak{m}+\lambda\), welche \Sp{nicht} in \((\psi)\) enthalten ist, woraus folgt, daß \(\psi'(\mathfrak{a}+\lambda)=\psi(\mathfrak{m}+\lambda)\) \Sp{nicht} \(=1\) ist; mithin ist die in \(\mathfrak{b}+1=\mathfrak{b}+\lambda\), also auch in \(\binom{\mathfrak{a}}{\mathfrak{b}}\) enthaltene Klasse \(\mathfrak{a}+\lambda\) \Sp{nicht} in der Gruppe \((\psi')\) enthalten, w. z. b. w. [während \(\binom{\mathfrak{a}}{\mathfrak{a}}=\mathfrak{a}+1\) in \((\psi')\) enthalten ist].

\NFolio{N31}{400}Also: jeder Charakter \(\psi\) der \Name{Abel}schen Gruppe \(\binom{\mathfrak{m}}{\mathfrak{o}}\), dessen Exponent der Faktor \(\mathfrak{a}\) von \(\mathfrak{m}\) ist, erzeugt in der angegebenen Weise \((\psi(\mathfrak{m}+\mu)=\psi'(\mathfrak{a}+\mu))\) einen bestimmten Charakter \(\psi'\) der \Name{Abel}schen Gruppe \(\binom{\mathfrak{a}}{\mathfrak{o}}\), dessen Exponent \(\mathfrak{a}\) ist.

Umgekehrt: Ist \(\mathfrak{a}\) Faktor des Ideals \(\mathfrak{m}\) und \(\psi'\) ein Charakter der \Name{Abel}schen Gruppe \(\binom{\mathfrak{a}}{\mathfrak{o}}\), dessen Exponent \(\mathfrak{a}\), so wird \(\psi'\) in der angegebenen Weise \((\psi(\mathfrak{m}+\mu)=\psi'(\mathfrak{a}+\mu))\) durch einen und nur einen Charakter \(\psi\) der \Name{Abel}schen Gruppe \(\binom{\mathfrak{m}}{\mathfrak{o}}\) erzeugt; und dann ist gewiß \(\mathfrak{a}\) auch der Exponent von \(\psi\) (\Sp{allgemeiner}: \(\psi\) und \(\psi'\) haben einen und denselben Exponenten).

\selectlanguage{german}\frenchspacing
\UnitStart{N42}{1}{XLII. Grundideale von Kreiskörpern}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~401–409}
\NFolio{N31}{401}\ChapTitle{Grundideale von Kreiskörpern.}
Es sei \(m\) eine natürliche Zahl, die im folgenden stets beibehalten wird. Ist \(a\) ein Divisor von \(m\), so soll mit
\[\varepsilon a\]
der Inbegriff aller ganzen rationalen Zahlen bezeichnet werden, welche relative Primzahlen zu \(m\) (also auch zu \(a\)) und \(\equiv1\Mod{a}\) sind. Dieser Inbegriff besteht aus
\[\frac{\varphi(m)}{\varphi(a)}\]
\Sp{Klassen} \(\Mod{m}\), und diese Klassen bilden eine \Sp{Gruppe}, welche selbst mit \(\varepsilon a\) bezeichnet werden soll.

Hiernach ist \(\varepsilon1\) der Inbegriff \Sp{aller} relativen Primzahlen zu \(m\), welcher aus \(\varphi(m)\) Klassen besteht. Ebenso ist \(\varepsilon m\) die \Sp{Hauptklasse}.
\[(\varepsilon m, \varepsilon a)=\frac{\varphi(m)}{\varphi(a)}; \quad (\varepsilon a, \varepsilon1)=\varphi(a).\]

Sind \(a\), \(b\) Divisoren von \(m\), \(c\) ihr kleinstes gemeinsames Vielfaches, \(d\) ihr größter gemeinsamer Teiler, also \(ab=cd\), so ist
\[\left.\begin{aligned} & \varepsilon d \text{ das kleinste gemeinsame Vielfache } \\ & \varepsilon c \text{ der größte gemeinsame Teiler } \end{aligned}\right\} \text{ der Gruppen } \varepsilon a, \varepsilon b,\]
\[\begin{aligned} \varepsilon d &= \varepsilon a\cdot\varepsilon b, \\ \varepsilon c &= \varepsilon a|\varepsilon b, \end{aligned}\]
wo \(|\) das Zeichen für den größten gemeinsamen Teiler von Gruppen ist. Ist \(H\) irgendeine in \(\varepsilon1\) als Teiler enthaltene Gruppe, so ist das kleinste gemeinsame Vielfache aller in \(H\) enthaltenen Gruppen von der Form \(\varepsilon a\) selbst eine solche Gruppe \(\varepsilon d\), wo \(d\) der größte gemeinsame Teiler aller \(a\). Diese Zahl \(d\) heißt der \Sp{Exponent der Gruppe} \(H\). Also: Ist \(a\) teilbar durch \(d\), so ist \(\varepsilon a\) in \(H\) enthalten; ist \(a\) nicht teilbar durch \(d\), so ist \(\varepsilon a\) nicht in \(H\) enthalten.

\ShortRule
Es sei \(\theta\) eine primitive Wurzel der Gleichung \(\theta^m=1\); \(K(m)=R(\theta)\) sei der durch \(\theta\) erzeugte \Sp{vollständige} Kreiskörper vom Grade \(\varphi(m)\); dieser \Sp{gehört} zur Gruppe \(\varepsilon m\equiv1\Mod{m}\).

\NFolio{N31}{402}Es sei \(\Omega\) ein Divisor von \(K(m)\), zur Gruppe \(H\) gehörig und vom Grade \(n=(H, \varepsilon1)\). Durchläuft \(h\) alle in \(H\) enthaltenen \(\frac{\varphi(m)}{n}\) Klassen, so ist
\[f(x)=\Pi(x-\theta^h)\]
die in \(\Omega\) irreduzibele Funktion von \(x\), welche für \(x=\theta\) verschwindet, und \Sp{das Grundideal von} \(K(m)\) \Sp{in bezug auf} \(\Omega\) ist (\(\sim\) bedeutet: assoziiert mit)
\[\begin{gathered} \sim f'(\theta)=\Pi(\theta-\theta^h)\sim\Pi(1-\theta^{h-1}), \quad \text{\Sp{mit Ausschluß von}} \\ h\equiv1\Mod{m}. \end{gathered}\]
Jeder Faktor \((1-\theta^{h-1})\) ist nur dann keine Einheit, sondern Faktor einer in \(m\) aufgehenden natürlichen Primzahl \(p\), wenn der kleinste Nenner des Bruches \(\frac{h-1}{m}\) eine Potenz von \(p\) ist; und zwar ist gleichzeitig (Modul-Bezeichnung)
\[\left[1, \frac{h-1}{m}\right]=\left[\frac{1}{p^s}\right] \text{ mit } 1-\theta^{h-1}\sim p^{\frac{1}{\varphi(p^s)}}; \quad s>0.\]

Nun sei \(m'\) der größte durch \(p\) nicht teilbare Divisor von
\[m=m'p^k; \quad k>0.\]
Damit eine Zahl \(h\) der vorstehenden Bedingung genüge, ist \Sp{erforderlich}
\[h\equiv1\Mod{\frac{m}{p^s}=m'p^{k-s}}, \quad h-1=u\cdot m'p^{k-s},\]
wo, wenn \(s>0\) ist, \(u\) nicht teilbar durch \(p\); d. h. \(h\) \Sp{muß} eine Zahl der Gruppe \(\varepsilon\frac{m}{p^s}\) sein, also ein Element des größten gemeinsamen Teilers
\[Q_s=H|\varepsilon\frac{m}{p^s}\]
der Gruppen \(H\) und \(\varepsilon\frac{m}{p^s}\); es sei
\[q_s=(\varepsilon m, Q_s)\]
der Grad von \(Q_s\). Es darf aber \(h\) \Sp{nicht} \(\equiv1\Mod{\frac{m}{p^{s-1}}=\frac{m}{p^s}\cdot p}\), also nicht in \(\varepsilon\frac{m}{p^{s-1}}\) enthalten, also keine der \(q_{s-1}\) Zahlen in \(Q_{s-1}\) sein. Mithin ist \(q_s-q_{s-1}\) die Anzahl der obigen \(h\), und folglich ist der betreffende Faktor von \(f'(\theta)\), welcher nur Faktoren von \(p\) enthält,
\[\sim p^{\frac{q_1-q_0}{\varphi(p)}+\frac{q_2-q_1}{\varphi(p^2)}+\frac{q_3-q_2}{\varphi(p^3)}+\cdots+\frac{q_k-q_{k-1}}{\varphi(p^k)}}.\] \NFolio{N31}{403}Offenbar ist
\[Q_0=\varepsilon m, \quad q_0=1.\]
Der Grad der Gruppe \(\varepsilon\frac{m}{p^s}\) ist
\[\begin{gathered} \frac{\varphi(m)}{\varphi\left(\frac{m}{p^s}\right)}=\frac{\varphi(m')\varphi(p^k)}{\varphi(m')\varphi(p^{k-s})}=\frac{\varphi(p^k)}{\varphi(p^{k-s})}=p^s \text{ oder } =\varphi(p^k)=p^k-p^{k-1}, \\ \text{je nachdem } s<k \text{ oder } s=k. \end{gathered}\]
Also ist \(q_s\) Divisor von \(p^s\), wenn \(s<k\), und \(q_k\) Divisor von \(\varphi(p^k)\). Außerdem ist \(Q_s\) Divisor von \(Q_{s+1}\), also auch \(q_s\) Divisor von \(q_{s+1}\). Ferner ist
\[\begin{gathered} \left(Q_s, \varepsilon\frac{m}{p^s}\right)=\left(H, \varepsilon\frac{m}{p^s}\right)=\left(H, H\varepsilon\frac{m}{p^s}\right), \\ q_s\left(H, H\varepsilon\frac{m}{p^s}\right)=(\varepsilon m, Q_s)\left(Q_s, \varepsilon\frac{m}{p^s}\right)=\left(\varepsilon m, \varepsilon\frac{m}{p^s}\right)=\frac{\varphi(p^k)}{\varphi(p^{k-s})}, \\ \frac{q_1}{p}=\frac{1}{\left(H, \varepsilon\frac{m}{p}\right)}, \frac{q_2}{p^2}=\frac{1}{\left(H, \varepsilon\frac{m}{p^2}\right)}, \cdots, \frac{q_{k-1}}{p^{k-1}}=\frac{1}{\left(H, \varepsilon\frac{m}{p^{k-1}}\right)}, \\ \frac{q_k}{\varphi(p^k)}=\frac{1}{\left(H, \varepsilon\frac{m}{p^k}\right)}, \frac{q_0}{1}=\frac{1}{(H, \varepsilon m)}=1. \end{gathered}\]

\ShortRule
Ist \(\Omega\) der Körper \(R=K(1)\) der \Sp{rationalen Zahlen}, so ist \(H=\varepsilon1\) die Gesamtgruppe, mithin \(Q_s=\varepsilon\frac{m}{p^s}\), und
\[\begin{gathered} q_s=\frac{\varphi(p^k)}{\varphi(p^{k-s})}, \\ q_k-q_{k-1}=\varphi(p^k)-p^{k-1}=(p-2)p^{k-1}=\frac{p-2}{p-1}\varphi(p^k), \\ q_{k-1}-q_{k-2}=p^{k-1}-p^{k-2}=\varphi(p^{k-1}), q_{k-2}-q_{k-3}=\varphi(p^{k-2}); \\ \cdots q_1-q_0=p-1=\varphi(p), \end{gathered}\]
und folglich wird
\[p^{k-1+\frac{p-2}{p-1}}=p^{k-\frac{1}{p-1}}\]
der betreffende Faktor des \Sp{absoluten} (d. h. nach \(R\) genommenen) \Sp{Grundideals von} \(K(m)\).

\ShortRule
\NFolio{N31}{404}Wenn \(\Omega\) und \(H\) wieder die allgemeine Bedeutung haben, so ist daher
\[\begin{gathered} p^{k-\frac{1}{p-1}-\frac{q_1-q_0}{\varphi(p)}-\frac{q_2-q_1}{\varphi(p^2)}-\cdots-\frac{q_k-q_{k-1}}{\varphi(p^k)}} \\ =p^{k-\frac{q_1}{p}-\frac{q_2}{p^2}-\cdots-\frac{q_{k-1}}{p^{k-1}}-\frac{q_k}{\varphi(p^k)}} \\ =p^{\sum\left(1-\frac{1}{\left(H, \varepsilon\frac{m}{p^s}\right)}\right)}=p^{\sum\left(1-\frac{1}{\left(\Omega, K\left(\frac{m}{p^s}\right)\right)}\right)} \end{gathered}\]
der betreffende Faktor des \Sp{Grundideals des Körpers} \(\Omega\) \Sp{nach} \(R\).

\ShortRule
Da alle \(\varepsilon\frac{m}{p^s}\) Teiler der Gruppe \(\varepsilon\frac{m}{p^k}=\varepsilon m'\) sind, so ist \(Q_s\) auch der gr. g. T. von \(H\), \(\varepsilon\frac{m}{p^s}\) und \(\varepsilon m'\), also auch \(Q_s\) der gr. g. T. von \(Q_k\) und \(\varepsilon\frac{m}{p^s}\).

\ShortRule
Ist \(\psi\) ein \Sp{Charakter} der \Name{Abel}schen Gruppe \(\varepsilon1\), so soll \(\psi_0\) die Gruppe aller derjenigen Elemente \(r\) von \(\varepsilon1\) bedeuten, für welche \(\psi(r)=1\) ist, und unter dem \Sp{Exponenten von} \(\psi\) soll der Exponent der Gruppe \(\psi_0\) verstanden sein.

Ist \(H\) irgendein Teiler von \(\varepsilon1\) und (wie oben) \(\Omega\) der zugehörige Körper vom Grade \(n=(H, \varepsilon1)\), so ist \(n\) die Anzahl aller derjenigen Charaktere \(\psi\), deren Gruppen \(\psi_0\) Vielfache von \(H\) sind.

Es soll das Produkt der Exponenten dieser \(n\) Charaktere \(\psi\) oder vielmehr die höchste in demselben \Sp{aufgehende Potenz von} \(p\) ermittelt werden.

Es sei \(\psi\) einer dieser \(n\) Charaktere und sein Exponent \(=m''p^{k-s}\), wo \(m''\) nicht teilbar durch \(p\), also Divisor von \(m'\), und \(0\leqq s<k\).

Dann ist \(\varepsilon m''p^{k-s}\) Teiler von \(\psi_0\), also auch \(\varepsilon m'p^{k-s}=\varepsilon\frac{m}{p^s}\) Teiler von \(\psi_0\); also ist auch \(H\varepsilon\frac{m}{p^s}\) Teiler von \(\psi_0\).

Umgekehrt aber, wenn \(H\varepsilon\frac{m}{p^s}\) Teiler von \(\psi_0\), so ist der Exponent von \(\psi_0\) ein Divisor von \(\frac{m}{p^s}\), und die höchste in ihm aufgehende Potenz von \(p\) ist \Sp{Divisor von} \(p^{k-s}\).

\NFolio{N31}{405}Nun ist \(\left(H\varepsilon\frac{m}{p^s}, \varepsilon1\right)\) die Anzahl aller \Sp{dieser} \(\psi\), also ebenso \(\left(H\varepsilon\frac{m}{p^{s+1}}, \varepsilon1\right)\) die Anzahl aller \(\psi\), deren Exponent höchstens durch \(p^{k-s-1}\) teilbar ist, also \(\left(H\varepsilon\frac{m}{p^s}, \varepsilon1\right)-\left(H\varepsilon\frac{m}{p^{s+1}}, \varepsilon1\right)\) die Anzahl derjenigen \(\psi\), deren Exponent die Potenz \(p^{k-s}\) \Sp{genau} enthält.

Nun ist
\[(H, \varepsilon1)=\left(H, H\varepsilon\frac{m}{p^s}\right)\left(H\varepsilon\frac{m}{p^s}, \varepsilon1\right)=n;\]
und
\[q_s\left(H, H\varepsilon\frac{m}{p^s}\right)=\frac{\varphi(p^k)}{\varphi(p^{k-s})},\]
folglich
\[\begin{gathered} \frac{\varphi(p^k)}{\varphi(p^{k-s})}\left(H\varepsilon\frac{m}{p^s}, \varepsilon1\right)=nq_s, \left(H\varepsilon\frac{m}{p^s}, \varepsilon1\right)=nq_s\frac{\varphi(p^{k-s})}{\varphi(p^k)} \\ =\frac{nq_s}{p^s} \text{ oder } =\frac{nq_k}{\varphi(p^k)}, \end{gathered}\]
je nachdem
\[s<k \text{ oder } s=k.\]
Also ist
\[\begin{array}{c|rccccccccl} 1 & \frac{nq_{k-1}}{p^{k-1}}-\frac{nq_k}{\varphi(p^k)} & \text{Anzahl} & \text{der} & \psi, & \text{in} & \text{deren} & \text{Exponent} & \text{der} & \text{Faktor} & p, \\ 2 & \frac{nq_{k-2}}{p^{k-2}}-\frac{nq_{k-1}}{p^{k-1}} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & p^2, \\ k-1 & \frac{nq_1}{p}-\frac{nq_2}{p^2} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & p^{k-1}, \\ k & n-\frac{nq_1}{p} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & p^k. \end{array}\]
Also
\[p^{kn-\frac{nq_1}{p}-\frac{nq_2}{p^2}-\cdots-\frac{nq_{k-1}}{p^{k-1}}-\frac{nq_k}{\varphi(p^k)}}=\left(p^{k-\frac{q_1}{p}-\frac{q_2}{p^2}-\cdots-\frac{q_{k-1}}{p^{k-1}}-\frac{q_k}{\varphi(p^k)}}\right)^n.\]
\Sp{Mithin ist dies Produkt aller Exponenten der} \(n\) \Sp{Charaktere} \(\psi\) \Sp{des Körpers} \(\Omega\) \Sp{zugleich die} \(n^{\text{te}}\) \Sp{Potenz des Grundideals von} \(\Omega\), d. h. \(=\pm\) \Sp{Grundzahl von} \(\Omega\), w. z. b. w. (\Sp{Norm des Grundideals.})

\Sp{Erläuterungen}. 1. Ist die Gruppe \(H\) von Elementen \(h\) irgendein Teiler der Gruppe \(\varepsilon1\), so ist
\[(H, \varepsilon1)\] \NFolio{N31}{406}die Anzahl aller derjenigen Charaktere \(\psi\) der Gruppe \(\varepsilon1\), welche Multipla des identischen (oder Haupt-) Charakters der Gruppe \(H\) sind, welche also für alle Elemente \(h\) der Gruppe \(H\) der Bedingung
\[\psi(h)=1\]
genügen; oder mit anderen Worten: \((H, \varepsilon1)\) ist die Anzahl aller derjenigen Charaktere \(\psi\), deren Gruppen \(\psi_0\) Vielfache von \(H\) sind, also der Bedingung
\[(\psi_0, H)=1\]
genügen.

2. Ist \(a\) (wie auf S. 401) irgendein Divisor von \(m\), und \(\varepsilon a\) wieder die Gruppe von \(\frac{\varphi(m)}{\varphi(a)}\) Klassen \(\Mod{m}\), deren Zahlen relative Primzahlen zu \(m\) und zugleich \(\equiv1\Mod{a}\) sind, so ist die Aussage
\[(H, \varepsilon a)=1 \quad (\text{also } \varepsilon a \text{ Teiler von } H)\]
gleichbedeutend damit, daß der \Sp{Exponent} \(d\) der Gruppe \(H\) ein \Sp{Divisor von} \(a\) ist.

3. Speziell bedeutet also die Aussage
\[(\psi_0, \varepsilon a)=1,\]
daß der Exponent des Charakters \(\psi\) (d. h. der Exponent der Gruppe \(\psi_0\)) Divisor von \(a\) ist.

4. Das System der beiden gleichzeitigen Aussagen
\[(\psi_0, H)=1, \quad (\psi_0, \varepsilon a)=1\]
ist gleichbedeutend mit der einen Aussage
\[(\psi_0, H\varepsilon a)=1;\]
diese letztere bedeutet also, daß \Sp{erstens} \(\psi\) ein Multiplum des Hauptcharakters der Gruppe \(H\) [also \(\psi(h)=1\) für alle \(h\)], und daß \Sp{zweitens} der Exponent von \(\psi\) ein Divisor von \(a\) ist; zufolge 1. (wenn dort \(H\) durch \(H\varepsilon a\) ersetzt wird) ist
\[(H\varepsilon a, \varepsilon1) \quad \text{die \Sp{Anzahl} }=f(a)\]
aller \Sp{dieser} Charaktere.

5. Bedeutet daher, wenn \(a\) irgendein Divisor von \(m\), und \(H\) eine feste Gruppe ist,
\[f'(a)\]
die Anzahl aller derjenigen Charaktere \(\psi\) der Gruppe \(\varepsilon1\), welche \NFolio{N31}{407}Multipla des Hauptcharakters von \(H\) sind, \Sp{und deren Exponent} \(=a\) ist, so ist die über alle Divisoren \(d\) von \(a\) erstreckte Summe
\[\sum f'(d)=(H\varepsilon a, \varepsilon1)=f(a)\]
und folglich umgekehrt
\[f'(a)=\sum\eta\left(\frac{a}{d}\right)(H\varepsilon d, \varepsilon1)=\sum\eta\left(\frac{a}{d}\right)f(d), d \text{ alle Divisoren von } a,\]
wo \(\eta\) die Funktion von \Name{Mertens-Cantor} bedeutet.

6. Das Produkt der Exponenten aller Charaktere \(\psi\), welche Multipla des Hauptcharakters der Gruppe \Sic{d075}sind, und deren Anzahl zufolge 1. \(=(H, \varepsilon1)\) ist, ist daher das über alle Divisoren \(a\) von \(m\) ausgedehnte Produkt
\[\Pi a^{f'(a)}.\]

7. Setzt man
\[n=(H, \varepsilon1),\]
so ist
\[n=(H, H\varepsilon a)(H\varepsilon a, \varepsilon1); \quad (H\varepsilon a, \varepsilon1)=\frac{n}{(H, H\varepsilon a)};\]
ferner ist
\[(H, H\varepsilon a)=(H, \varepsilon a)=(H|\varepsilon a, \varepsilon a),\]
wo \(A|B\) allgemein den größten gemeinsamen Teiler der Gruppen \(A\), \(B\) bedeutet; immer ist \((A,\penalty300  B)=(A,\penalty300  AB)=(A|B,\penalty300  B)\). Ferner ist
\[(\varepsilon m, \varepsilon a)=\frac{\varphi(m)}{\varphi(a)}=(\varepsilon m, H|\varepsilon a)(H|\varepsilon a, \varepsilon a);\]
bezeichnet man daher
\[(\varepsilon m, H|\varepsilon a)=t(a),\]
welches der Grad des größten gemeinsamen Teilers \(H|\varepsilon a\) der beiden Gruppen \(H\) und \(\varepsilon a\) ist, so wird
\[(H|\varepsilon a, \varepsilon a)=\frac{\varphi(m)}{\varphi(a)}\cdot\frac{1}{t(a)}; \quad (H\varepsilon a, \varepsilon1)=\frac{n}{\varphi(m)}\cdot\varphi(a)t(a)=f(a).\]
Außerdem ist
\[\varphi(m)=(\varepsilon m, \varepsilon1)=(\varepsilon m, H)(H, \varepsilon1)=(\varepsilon m, H)n; \frac{\varphi(m)}{n}=(\varepsilon m, H).\]

8. Es werden \Sp{nur} noch solche Charaktere \(\psi\) der Gruppe \(\varepsilon1\) betrachtet, welche Multipla des Hauptcharakters der Gruppe \(H\) sind, also der Bedingung \((\psi_0, H)=1\) genügen und deren Anzahl \(=n=(H, \varepsilon1)\) ist.

\NFolio{N31}{408}Ist nun \(p\) eine in \(m\) aufgehende natürliche Primzahl und
\[m=m'p^k, \quad k>0, \quad m' \text{ nicht teilbar durch } p,\]
so ist
\[\left(H\varepsilon\frac{m}{p^s}, \varepsilon1\right), \quad \text{wo } 0\leqq s\leqq k,\]
die Anzahl derjenigen Charaktere \(\psi\), deren Exponenten Divisoren von
\[\frac{m}{p^s}=m'p^{k-s}\]
sind. Also
\[\begin{array}{rl|l} & (H\varepsilon m', \varepsilon1) \text{ Anzahl der } \psi, \text{ deren Exponenten Divisoren von } m' & =f(m') \\ & (H\varepsilon m'p, \varepsilon1) \text{ Anzahl der } \psi, \text{ deren Exponenten Divisoren von } m'p & =f(m'p) \\ & (H\varepsilon m'p^2, \varepsilon1) \text{ Anzahl der } \psi, \text{ deren Exponenten Divisoren von } m'p^2 & =f(m'p^2) \\ \hdotsfor{3} \\ & (H\varepsilon m'p^{k-1}, \varepsilon1) \text{ Anzahl der } \psi, \text{ deren Exponenten Divisoren von } m'p^{k-1} & =f(m'p^{k-1}) \\ n= & (H\varepsilon m'p^k, \varepsilon1) \text{ Anzahl der } \psi, \text{ deren Exponenten Divisoren von } m'p^k=m & =f(m'p^k)=f(m) \\ = & (H\varepsilon m, \varepsilon1) & \\ = & (H, \varepsilon1). & \end{array}\]
Also ist
\[\begin{array}{l} (H\varepsilon m'p, \varepsilon1)-(H\varepsilon m', \varepsilon1) \text{ Anzahl der } \psi, \text{ deren Exponenten den} \\ \quad \text{Faktor } p, \text{ nicht den Faktor } p^2 \text{ enthalten,} \\ (H\varepsilon m'p^2, \varepsilon1)-(H\varepsilon m'p, \varepsilon1) \text{ Anzahl der } \psi, \text{ deren Exponenten den} \\ \quad \text{Faktor } p^2, \text{ nicht den Faktor } p^3 \text{ enthalten,} \\ \hdotsfor{1} \\ (H\varepsilon m'p^k, \varepsilon1)-(H\varepsilon m'p^{k-1}, \varepsilon1) \text{ Anzahl der } \psi, \text{ deren Exponenten} \\ \quad \text{den Faktor } p^k, \text{ nicht den Faktor } p^{k+1} \text{ enthalten.} \end{array}\]
Mithin ist der Exponent der höchsten im Produkte der Exponenten aller \(n\) Charaktere \(\psi\) aufgehenden Potenz von \(p\)
\[\begin{gathered} =\{(H\varepsilon m'p, \varepsilon1)-(H\varepsilon m', \varepsilon1)\}+2\{(H\varepsilon m'p^2, \varepsilon1)-(H\varepsilon m'p, \varepsilon1)\} \\ +\cdots+k\{(H\varepsilon m'p^k, \varepsilon1)-(H\varepsilon m'p^{k-1}, \varepsilon1)\} \\ =k(H, \varepsilon1)-\{(H\varepsilon m', \varepsilon1)+(H\varepsilon m'p, \varepsilon1)+\cdots+(H\varepsilon m'p^{k-1}, \varepsilon1)\} \\ =kn-\sum_{s=0}^{s=k-1}f(m'p^s). \end{gathered}\] \NFolio{N31}{409}Es ist aber
\[(H, \varepsilon1)=(H, H\varepsilon m'p^s)(H\varepsilon m'p^s, \varepsilon1)=(H, \varepsilon m'p^s)f(m'p^s),\]
also wird der Potenzexponent von \(p\)
\[=n\left\{k-\sum_{s=0}^{s=k-1}\frac{1}{(H, \varepsilon m'p^s)}\right\}.\]
Es ist aber
\[(H, \varepsilon m'p^s)=(H|\varepsilon m'p^s, \varepsilon m'p^s),\]
also
\[(\varepsilon m, H|\varepsilon m'p^s)(H, \varepsilon m'p^s)=(\varepsilon m, \varepsilon m'p^s)=\frac{\varphi(m)}{\varphi(m'p^s)}=\frac{\varphi(p^k)}{\varphi(p^s)},\]
also
\[\frac{1}{(H, \varepsilon m'p^s)}=\frac{(\varepsilon m, H|\varepsilon m'p^s)}{p^{k-s}}, \text{ wenn } s>0,\]
und
\[\frac{1}{(H, \varepsilon m')}=\frac{(\varepsilon m, H|\varepsilon m')}{\varphi(p^k)}.\]
Also wird der obige Potenzexponent von \(p\)
\[=n\left\{k-\frac{(\varepsilon m, H|\varepsilon m')}{\varphi(p^k)}-\sum_{s=1}^{s=k-1}\frac{(\varepsilon m, H|\varepsilon m'p^s)}{p^{k-s}}\right\}.\]

\selectlanguage{german}\frenchspacing
\UnitStart{N43}{1}{XLIII. Untersuchung der Gruppe X}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~410–411}
\NFolio{N31}{410}\ChapTitle{Untersuchung der Gruppe \(X\).}
\Center{(Einige Sätze aus der Untersuchung der Beziehungen zwischen den Idealen in verschiedenen Körpern. Schreiben an G. \Name{Frobenius} vom 8. Juni 1882.)}
Es sei \(\chi\) eine nicht identische Permutation der Gruppe \(X\) (also \(g>1\)), und \(\mathfrak{p}^r\) die höchste in allen Differenzen \(\omega\chi-\omega\) aufgehende Potenz von \(\mathfrak{p}\), also
\[\omega\chi\equiv\omega\Mod{\mathfrak{p}^r},\]
aber \Sp{nicht} identisch
\[\omega\chi\equiv\omega\Mod{\mathfrak{p}^{r+1}}, \quad r\geqq1.\]
Dann sei \(\mathfrak{o}_1\) das System aller derjenigen Zahlen \(\omega_1\) in \(\mathfrak{o}\), welche die Kongruenz
\[\omega_1\chi\equiv\omega_1\Mod{\mathfrak{p}^{r+1}}\]
erfüllen. Zunächst leuchtet ein, daß \(\mathfrak{o}_1\) ein \Sp{Modul} ist, weil aus \(\alpha\chi\equiv\alpha\), \(\beta\chi\equiv\beta\Mod{\mathfrak{p}^{r+1}}\) auch \((\alpha-\beta)\chi=\alpha\chi-\beta\chi\equiv\alpha-\beta\Mod{\mathfrak{p}^{r+1}}\) folgt, und zwar ist \(\mathfrak{o}_1\) ein \Sp{echtes} Vielfaches von \(\mathfrak{o}\), weil \(\mathfrak{o}\) nicht teilbar durch \(\mathfrak{o}_1\) ist. Da ferner \(\mathfrak{p}\chi=\mathfrak{p}\), also auch \(\mathfrak{p}^{r+1}\chi=\mathfrak{p}^{r+1}\) ist, so genügt jede in \(\mathfrak{p}^{r+1}\) enthaltene Zahl \(\pi_{r+1}\), weil \(\pi_{r+1}\chi=\pi_{r+1}'\) ebenfalls in \(\mathfrak{p}^{r+1}\) enthalten ist, der Kongruenz \(\pi_{r+1}\chi\equiv\pi_{r+1}\Mod{\mathfrak{p}^{r+1}}\), weil \(\pi_{r+1}'\equiv\pi_{r+1}\equiv0\Mod{\mathfrak{p}^{r+1}}\) ist; mithin ist \(\mathfrak{p}^{r+1}\) \Sp{teilbar durch} \(\mathfrak{o}_1\), und folglich enthält \(\mathfrak{o}_1\) auch \(n\) voneinander unabhängige Zahlen; \(\mathfrak{o}_1\) ist ein endlicher \(n\)-gliedriger Modul, dessen Basis zugleich eine Basis des Körpers \(\Omega\) ist. Da \(\mathfrak{o}<\mathfrak{o}_1<\mathfrak{p}^{r+1}\), so ist
\[(\mathfrak{o}, \mathfrak{p}^{r+1})=p^{(r+1)f}=(\mathfrak{o}, \mathfrak{o}_1)(\mathfrak{o}_1, \mathfrak{p}^{r+1}),\]
also
\[(\mathfrak{o}, \mathfrak{o}_1)=p^h, \quad 0<h\leqq(r+1)f.\]
Sodann leuchtet ein, daß \(\mathfrak{o}_1\) eine \Sp{Ordnung} ist; denn für jede ganze rationale, d. h. in \(\mathfrak{z}\) enthaltene Zahl \(z\) ist \(z\chi=z\), also ist \(\mathfrak{z}>\mathfrak{o}_1\), \NFolio{N31}{411}und da aus \(\alpha\chi\equiv\alpha\), \(\beta\chi\equiv\beta\Mod{\mathfrak{p}^{r+1}}\) auch \((\alpha\beta)\chi=\alpha\chi\cdot\beta\chi\equiv\alpha\beta\Mod{\mathfrak{p}^{r+1}}\) folgt, so ist auch \(\mathfrak{o}_1^2>\mathfrak{o}_1\), w. z. b. w. (D., S. 505). Da \(\mathfrak{p}^{r+1}>\mathfrak{o}_1\), so ist der \Sp{Führer}
\[\begin{gathered} \frac{\mathfrak{o}_1}{\mathfrak{o}}=\mathfrak{p}^k, \quad 0<k\leqq r+1, \quad (\mathfrak{o}, \mathfrak{o}_1)(\mathfrak{o}_1, \mathfrak{p}^k)=(\mathfrak{o}, \mathfrak{p}^k)=p^{kf}, \\ 0<h\leqq kf \end{gathered}\]
oder vielmehr \(0<h<kf\), weil \(\mathfrak{o}_1\) notwendig ein \Sp{echter} Teiler von \(\mathfrak{p}^k\) ist.

Nun sei \(\varrho\) eine bestimmte durch \(\mathfrak{p}\), aber nicht durch \(\mathfrak{p}^2\) teilbare Zahl, so ist \(\mathfrak{o}\varrho+\mathfrak{p}^2=\mathfrak{p}\), also \(\mathfrak{o}\varrho^r+\mathfrak{p}^{2r}=\mathfrak{o}\varrho^r+\mathfrak{p}^{r+1}=\mathfrak{p}^r\); da nun alle \(\omega\chi-\omega\) in \(\mathfrak{p}^r\) enthalten sind, so kann man setzen
\[\omega\chi\equiv\omega+\varrho^rd\omega\Mod{\mathfrak{p}^{2r}},\]
wo \(d\omega\) eine zu \(\omega\) gehörige Zahl ist, die mod. \(\mathfrak{p}^r\) bestimmt ist. Für alle in \(\mathfrak{o}_1\) enthaltenen Zahlen \(\omega_1\), und \Sp{nur} für diese, ist
\[d\omega_1\equiv0\Mod{\mathfrak{p}}.\]
Nun folgen aus \((\alpha\pm\beta)\chi=\alpha\chi\pm\beta\chi\) und \((\alpha\beta)\chi=(\alpha\chi)(\beta\chi)\), und aus
\[\alpha\chi\equiv\alpha+\varrho^rd\alpha, \quad \beta\chi\equiv\beta+\varrho^rd\beta\Mod{\mathfrak{p}^{2r}}\]
die Gesetze (Differentialrechnung)
\[d(\alpha\pm\beta)\equiv d\alpha\pm d\beta, \quad d(\alpha\beta)\equiv\beta d\alpha+\alpha d\beta\Mod{\mathfrak{p}^r}\]
und hieraus weiter
\[d(\omega^m)\equiv m\omega^{m-1}d\omega\Mod{\mathfrak{p}^r}.\]
Da hieraus \(d(\varrho^2)\equiv2\varrho d\varrho\Mod{\mathfrak{p}^r}\), also \(d(\varrho^2)\equiv0\Mod{\mathfrak{p}}\) folgt, so ist \(\varrho^2\) in \(\mathfrak{o}_1\) enthalten; da ferner \(\mathfrak{p}^2=\mathfrak{o}\varrho^2+\mathfrak{p}^{r+1}\), also jede in \(\mathfrak{p}^2\) enthaltene Zahl
\[\pi_2=\omega\varrho^2+\pi_{r+1}\]
gesetzt werden kann, wo \(\omega\) in \(\mathfrak{o}\), \(\pi_{r+1}\) in \(\mathfrak{p}^{r+1}\) enthalten ist, so folgt \(d\pi_2\equiv\omega d(\varrho^2)+\varrho^2d\omega+d\pi_{r+1}\Mod{\mathfrak{p}^r}\), also \(d\pi_2\equiv0\Mod{\mathfrak{p}}\), folglich \(\mathfrak{p}^2>\mathfrak{o}_1\), also \(k=1\) oder \(=2\).

\selectlanguage{german}\frenchspacing
\UnitStart{N44}{1}{XLIV. Ideale in Normalkörpern}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~412–413}
\NFolio{N31}{412}\ChapTitle{Ideale in Normalkörpern.}
Ist \(\chi\) irgend eine Permutation des Normalkörpers \(\Omega\), \(\omega\) irgend eine Zahl in \(\Omega\), so setze man
\[\begin{gathered} \omega\chi=\omega+d\omega, \quad \omega\chi^s=\omega+\frac{s}{1}d\omega+\frac{s(s-1)}{1\cdot2}d^2\omega+\cdots=(1+d)^s\omega, \\ d^s\omega=\omega(\chi-1)^s \text{ \Sp{symbolisch}}; \end{gathered}\]
aus \((\alpha\pm\beta)\chi=\alpha\chi\pm\beta\chi\) und \((\alpha\beta)\chi=(\alpha\chi)(\beta\chi)\) folgt
\[d(\alpha\pm\beta)=d\alpha\pm d\beta, \quad d(\alpha\beta)=\beta d\alpha+\alpha d\beta+d\alpha d\beta.\]
Alle Zahlen \(\omega\), welche der Bedingung \(d\omega=0\) genügen, bilden den zu der Gruppe \(1\), \(\chi\), \(\chi^2\), \(\chi^3\cdots\) gehörigen Körper, welcher \(=\Omega\) ist, falls \(\chi\) die identische Permutation von \(\Omega\) ist.

Von jetzt ab bedeute \(\omega\) \Sp{jede ganze} Zahl des Körpers \(\Omega\), also jede Zahl in \(\mathfrak{o}\), so ist \(d\omega\) ebenfalls in \(\mathfrak{o}\) enthalten, und zufolge \(d(\alpha-\beta)=d\alpha-d\beta\) bilden alle diese Zahlen \(d\omega\) einen durch \(\mathfrak{o}\) teilbaren Modul, der mit \(d\mathfrak{o}\) bezeichnet werden kann. Ist \(\chi\) die identische Permutation, so ist \(d\mathfrak{o}=0\). Ist \(h\) der kleinste positive Exponent, für welchen \(\chi^h=1\), so ist \(n=hk\) der Grad von \(\Omega\) (Bezeichnung wie im Schreiben an G. \Name{Frobenius} von 1882. 6. 8.), \(k\) der Grad des Körpers aller derjenigen Zahlen \(\omega\), deren \(d\omega=0\). Ist
\[\mathfrak{e}=[\varepsilon_1, \varepsilon_2, \cdots, \varepsilon_k]\]
das System aller ganzen Zahlen dieses Körpers, und
\[\mathfrak{o}=[\omega_1, \omega_2, \cdots, \omega_n],\]
so folgt, weil gleichzeitig
\[\omega=x_1\omega_1+x_2\omega_2+\cdots+x_n\omega_n\]
und
\[d\omega=x_1d\omega_1+x_2d\omega_2+\cdots+x_nd\omega_n\]
ist,
\[d\mathfrak{o}=[d\omega_1, d\omega_2, \cdots, d\omega_n].\] \NFolio{N31}{413}Da nun
\[\varepsilon_r=a_{1,r}\omega_1+a_{2,r}\omega_2+\cdots+a_{n,r}\omega_n,\]
also
\[0=a_{1,r}d\omega_1+a_{2,r}d\omega_2+\cdots+a_{n,r}d\omega_n\]
und die aus den ganzen rationalen Zahlen \(a_{s,r}\) gebildeten Determinanten \(k^{\text{ten}}\) Grades nicht alle verschwinden, so sind von den \(n\) Zahlen \(d\omega_1\), \(d\omega_2\), \(\cdots\), \(d\omega_n\) \Sp{höchstens} \(n-k=(h-1)k\) voneinander unabhängig. Umgekehrt: findet zwischen diesen Zahlen \(d\omega_\iota\) eine Relation \(\sum x_\iota d\omega_\iota=0\) statt, mit ganzen rationalen Koeffizienten \(x_\iota\), so ist \(d\sum x_\iota\omega_\iota=0\), also \(\sum x_\iota\omega_\iota\) in \(\mathfrak{e}\) enthalten, also
\[\sum x_\iota\omega_\iota=\sum y_\iota\varepsilon_\iota, \quad x_r=\sum y_\iota a_{r,\iota}.\]
Als Basis des Körpers \(\Omega\) kann man
\[\varepsilon_1, \varepsilon_2, \cdots, \varepsilon_k, \quad \omega_{k+1}, \cdots, \omega_n\]
wählen, wo \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_k\) eine Basis des zu der Gruppe \(\chi\) gehörigen Körpers \(\Omega'\) bilden,
\[\begin{aligned} \omega &= h_1\varepsilon_1+h_2\varepsilon_2+\cdots+h_k\varepsilon_k+h_{k+1}\omega_{k+1}+\cdots+h_n\omega_n, \\ d\omega &= h_{k+1}d\omega_{k+1}+\cdots+h_nd\omega_n, \\ & \quad d\omega_{k+1}, \cdots, d\omega_n \quad \text{\Sp{Basis der Schar} } d\Omega. \end{aligned}\]
Denn wäre
\[h_{k+1}d\omega_{k+1}+\cdots+h_nd\omega_n=0,\]
so ist
\[h_{k+1}\omega_{k+1}+\cdots+h_n\omega_n\]
in \(\Omega'\) enthalten, also
\[=h_1\varepsilon_1+\cdots+h_k\varepsilon_k,\]
woraus folgt, daß alle \(h=0\) sind.

\clearpage\endgroup
\begingroup\EnterLanguage{en}{de}{English}{Original}
\bookmark[dest=Dedekind-en-1,level=0]{English AI translation}
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{VW63}{1}{1863. Foreword to the First Edition}{1}
\Source{\emph{Vorlesungen über Zahlentheorie} von P.~G.~Lejeune Dirichlet, edited by R.~Dedekind (Braunschweig: Vieweg, 1863), pp.~V–VI}
\NFolio{VW63}{V}\ChapTitle{Editor's Foreword}
\noindent Immediately after Dirichlet's death, I was asked more than once to publish, in as faithful a form as possible, the university lectures he had given, which had done so very much to make newer and subtler parts of mathematics better known; I felt all the better able to meet this request because I had attended the most important of these lectures in Göttingen from 1855 to 1858 and had also often had the opportunity, in conversation with Dirichlet himself, to learn his reasons for the way he lectured. Now that Dirichlet's relatives have also authorized me to do so, I present to the mathematical public a written version of his lectures on number theory, which follows in essentials the course Dirichlet took in the winter of 1856 to 1857; he himself had conceived the idea of publishing these lectures at the time, and since he had never worked out his \NFolio{VW63}{VI}lectures in writing, a notebook of mine, which admittedly contained only the main steps of the proofs, helped him make a rough estimate of the length of the individual sections. In our frequent conversations about this plan, he said that in publishing the lectures he meant to add some sections that no textbook should be without, but that he had been obliged to pass over in that winter's lectures for lack of time. For the present edition, then, I have taken the notebook just mentioned as my basis in essentials, but I have made additions of no small extent, partly from older notebooks, partly from Dirichlet's papers, and finally also entirely at my own discretion. I think I must identify them here so as to take responsibility for them; they are in §§ 105 to 110, 121 to 144, and in the notes placed directly below the text.

I intend next to follow this first volume, whose completion other work has delayed until now, with a second, shorter one, in which the lectures on forces that act in inverse proportion to the square of the distance are to be reproduced.

Braunschweig, October 1863.

\Right{\textbf{R. Dedekind.}}
\UnitStart{G64}{1}{1864. Announcement of the First Edition}{1}
\Source{\emph{Göttingische gelehrte Anzeigen}, 27 January 1864, pp.~121–124}
\ChapTitle{\Ours{Announcement of the First Edition}}
\NFolio{G64}{121}\Center{Lectures on Number Theory by P. G. Lejeune-Dirichlet. Edited by R. Dedekind. Braunschweig, Friedr. Vieweg and Son. 1863.}
The undersigned editor, then a private lecturer at the University of Göttingen, attended a course of Dirichlet's lectures on number theory in the winter of 1856--1857; although it began with the elements, it was devoted chiefly to the theory of quadratic forms and treated it more fully than in earlier years. The brief notes he wrote down each day after the lecture, which contained almost nothing but the main steps of the proofs and were of course never intended for publication, were looked over by Dirichlet, who was then considering publishing these lectures and hoped in this way to get an idea of the length of the individual parts; as is well known, he himself never worked out his lectures in writing. \NFolio{G64}{122}Since the variety of methods that can serve to prove one and the same theorem is one of the chief attractions of number theory, and the elements could in any case be treated only briefly in those lectures, Dirichlet did not mean, in publishing a textbook on number theory, to confine himself to what the lectures contained, but said that he meant to make some additions that would round out the work. When Dirichlet's untimely death put an end to the hope of having such a work, the undersigned, after being asked more than once, undertook to reconstruct and publish Dirichlet's lectures in as faithful a form as possible, taking the notebook mentioned above as his basis but keeping in mind additions of the kind just described. The present work is the result of several years of his work.

As for the outward form, it seemed necessary to divide the work into sections and subsections to make it easier to see the whole; the first section deals with divisibility, the second with congruence between numbers, and the third with quadratic residues; the fourth sets out the elements of the theory of binary quadratic forms, and the fifth contains the solution, first given by Dirichlet, of the problem of finding the number of classes into which the binary quadratic forms of a given determinant fall. Alongside the main course itself, Dirichlet gave a supplementary course in which he proved some important lemmas belonging to other fields; this separation \NFolio{G64}{123}has been kept so as not to interrupt the train of thought of the fifth section, which is not so easy for the beginner to follow in any case. The contents of the supplementary course are given in the first three supplements. The supplements that follow (IV--IX) are additions with which the editor has tried to round out the material covered, in the sense described above. Of these, Supplements IV, VI, and VIII are essentially only reproductions of well-known papers of Dirichlet's; the others were written without such a model, but they too deal almost exclusively with familiar subjects. Similarly, the last subsections (105--110) of the fifth section were added solely for completeness; the preceding sections, too, contain a number of details that the editor has partly borrowed from older lecture notes and partly added at his own discretion; but it is not worth the trouble of listing them all.

The theory of the composition of forms has been left out altogether, because the only paper of Dirichlet's directly concerned with it (De formarum binariarum secundi gradus compositione\Qm{1}\Qt{1}{“On the Composition of Binary Forms of the Second Degree.”}. 1851) treats only the first fundamental theorem, and the editor was therefore afraid that a full account of the theory would take him too far from the original purpose of the edition as a whole.

The first sections have deliberately been worked out in more detail than the later ones, so that the beginner may gradually come to rely more and more on their own resources; in particular, the editor thought that in \NFolio{G64}{124}the parts he added he could allow himself to be considerably briefer.

\Right{R. Dedekind.}
\UnitStart{VW71}{1}{1871a. Foreword to the Second Edition}{1}
\Source{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, second edition (Braunschweig: Vieweg, 1871), title page and pp.~VII–X}
\NFolio{VW71}{0}\Center{Lectures on Number Theory by P. G. Lejeune Dirichlet.}
\Center{Edited and with Additions by R. Dedekind, Professor of Higher Mathematics at the Collegium Carolinum in Braunschweig.}
\Center{Second Edition, Revised and Enlarged. Braunschweig, Printed and Published by Friedrich Vieweg and Son. 1871.}
\NFolio{VW71}{VII}\ChapTitle{Foreword to the Second Edition}
\noindent This new edition differs from the first chiefly in that it has been enriched by the tenth supplement, which deals with the composition of forms. This subject was left out of the first edition altogether, because the only paper of Dirichlet's that bears directly on it treats only the first fundamental theorem, and I was therefore afraid that a full account of the theory would take me too far from the original purpose of the edition. Although I am by no means blind to this danger even now, I have nevertheless decided, for many reasons, to add the tenth supplement and thus to do my best to meet the requests that have been made to me on several occasions, chiefly because, despite the extraordinary interest and growing importance of this theory, no attempt has yet been made to clear away the great difficulties that confront the beginner in trying to find their way \NFolio{VW71}{VIII}into it, and because the other sections of the work are particularly well suited to making such an attempt easier. In carrying out this decision I did not confine myself to establishing the first elements, but thought it necessary to present most of the investigations in the fifth section of the \emph{Disquisitiones Arithmeticae\Qm{2}\Qt{2}{“Arithmetical Investigations.”}} as briefly and simply as possible. Finally, I have included in this supplement a general theory of \emph{ideals}, to shed new light on the main subject of the whole book from a higher standpoint; here, to be sure, I have had to confine myself to setting out the foundations, but I hope I have not wholly failed in the search for characteristic basic concepts, a pursuit that has met with such fine success in other parts of mathematics. The investigations that Kronecker made fourteen years ago in this domain created by Kummer have not yet been published, and from what this distinguished mathematician told me in his letters at the time I cannot judge how his principles are related to mine. The way the theory is built up in \Go{en-V71-s163}{§ 163} does not yet fully satisfy even me; but it was only after very long reflection that I succeeded in giving it this form, whereas about ten years ago I had arrived, from the theory of higher congruences combined with the principles of Galois, at an altogether different way of laying its foundations, which has some \NFolio{VW71}{IX}points in common with Selling's theory of ideal numbers but now seems to me less natural. I am saving for another occasion a fuller account of the algebraic principles that go with the concept of a \emph{field} (\Go{en-V71-s159}{§ 159}) and that could only be touched on in passing here.

Naturally, adding the tenth supplement has had some effect on the earlier sections; but there is no need to fear that by making such changes to the first edition I have moved further away, in its plan or its manner of presentation, from its real basis, Dirichlet's lectures. To forestall any reproach of that kind, I repeat here (from the Göttinger Gelehrten Anzeigen of January 27, 1864) that the first edition, too, rests not on a notebook written during the lectures themselves but only on notes that I wrote from memory and, for the most part, in extremely brief form; when I attended these lectures as a private lecturer in Göttingen, I was sufficiently familiar with the material, and my chief purpose was to let Dirichlet's extraordinarily compelling way of lecturing make its full impression on me. When the time came to publish the first edition, which did not appear until a number of years later, I had to work these notes out afresh and also supplement them with contributions of my own (e.g., § 2, if I am not mistaken), which I could not possibly mention one by one. But both then and now \NFolio{VW71}{X}my most earnest endeavor has been to reproduce Dirichlet's presentation with the greatest fidelity. With my own additions, on the other hand, I have allowed myself complete freedom; for example, §§ 105 to 110, 143, and 144 have been entirely reworked, and some new material has been added, partly in the text and partly in the form of notes.

Finally, I have tried wherever I could to refer to the sources, so as to lead the reader to study the original works and to give them a picture of the progress of science, whose truths, as profound as they are sublime, make up a treasure that is the imperishable fruit of a truly noble contest among the peoples of Europe.

Braunschweig, March 1, 1871.

\Right{\textbf{R. Dedekind.}}
\UnitStart{V71}{1}{1871b. Supplement X, §§ 159–170}{1}
\Source{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, second edition (Braunschweig: Vieweg, 1871), pp.~423–497}
\ChapTitle{\Ours{From the Tenth Supplement, §§ 159–170}}
\NFolio{V71}{423}\Head{\SecMark{V71-s159}{§ 159}§. 159.}
The theory of binary quadratic forms, of their equivalence and composition, is only a special case of the theory of homogeneous forms of degree \(n\) in \(n\) variables that can be decomposed into linear factors with algebraic \NFolio{V71}{424}coefficients. These forms were first considered by Lagrange\Fn{\emph{Sur la solution des problèmes indéterminés du second degré.\Qm{3}} § VI. Mém. de l'Ac. de Berlin. vol. XXIII, 1769. (Œuvres de L. vol. II, 1868, p. 375.) --- \emph{Additions aux Élémens d'Algèbre par L. Euler.\Qm{4}} § IX.}\Qt{3}{“On the Solution of Indeterminate Problems of the Second Degree.”}\Qt{4}{“Additions to L. Euler's Elements of Algebra.”}; later Dirichlet\Fn{Cf. note to § 141.} devoted a great deal of attention to the subject, but of his far-ranging investigations he published only the one that treats the transformations of such forms into themselves (cf. §§ 61, 62) or, what amounts to the same thing, the theory of units for the corresponding algebraic numbers; finally, Kummer\Fn{Cf. note to § 16.}, with his creation of the ideal numbers, took a new path that leads not only to a very convenient way of expressing things but also to a deeper insight into the true nature of algebraic numbers. In trying to introduce the reader to these new ideas, we take a somewhat higher standpoint and begin by introducing a concept that seems well suited to serve as the foundation for higher algebra and the parts of number theory connected with it.

I. By a \emph{field} we mean any system of infinitely many real or complex numbers that is so closed and complete in itself that the addition, subtraction, multiplication, and division of any two of these numbers always produce another number of the same system. The simplest field consists of all rational numbers, and the largest field consists of all numbers. We call a field \(A\) a \emph{divisor} of the field \(M\), and the latter a \emph{multiple} of the former, if all the numbers contained in \(A\) are also found in \(M\); it is easy to see that the field of the rational numbers is a divisor of every other field. The collection of all the numbers contained in both fields \(A\), \(B\) is again a field \(D\), which may be called the \emph{greatest} common divisor of the two fields \(A\), \(B\), since every common divisor of \(A\) and \(B\) is obviously a divisor of \(D\); likewise there is always a field \(M\) that is to be called the \emph{least} common multiple of \(A\) and \(B\), because it is a divisor of every other common multiple of the two fields. If, further, to each number \(a\) of the field \(A\) there corresponds a number \(b=\varphi(a)\) \NFolio{V71}{425}in such a way that \(\varphi(a+a')=\varphi(a)+\varphi(a')\) and \(\varphi(aa')=\varphi(a)\varphi(a')\), then the numbers \(b\) (if they do not all vanish) likewise form a field \(B=\varphi(A)\), which is \emph{conjugate to \(A\)} and comes from \(A\) by the \emph{substitution} \(\varphi\); conversely, \(A=\psi(B)\) is then also conjugate to \(B\). Two fields conjugate to a third are also conjugate to each other, and every field is conjugate to itself. Corresponding numbers in two conjugate fields \(A\) and \(B\), such as \(a\) and \(b=\varphi(a)\), are to be called \emph{conjugate numbers}.

The simplest fields are those that have only a \emph{finite} number of divisors. If we call \(m\) given numbers \(\alpha_1\), \(\alpha_2\ldots\alpha_m\) \emph{dependent on each other} or \emph{independent of each other} according as the equation \(x_1\alpha_1+x_2\alpha_2+\cdots+x_m\alpha_m=0\) can or cannot be solved in rational numbers \(x_1\), \(x_2\ldots x_m\) that do not all vanish, some very simple considerations, which we will not go into here, show that only a \emph{finite} number \(n\) of independent numbers \(\omega_1\), \(\omega_2\ldots\omega_n\) can be chosen from a field \(\Omega\) of the kind described\Fn{If we replace rational numbers throughout by numbers of a field \(R\), the considerations that follow also apply to a field \(\Omega\) with only a finite number of divisors that are at the same time multiples of \(R\).}, so that every number \(\omega\) of the field can always be represented in one and only one way in the form
\[\omega=h_1\omega_1+h_2\omega_2+\cdots+h_n\omega_n=\sum h_\iota\omega_\iota,\tag{1}\]
where \(h_1\), \(h_2\ldots h_n\) are \emph{rational numbers}. We will call the number \(n\) the \emph{degree}, the complex of the \(n\) independent numbers \(\omega_\iota\) a \emph{basis of the field} \(\Omega\), and the \(n\) numbers \(h_\iota\) the \emph{coordinates of the number} \(\omega\) with respect to this basis; obviously, any \(n\) numbers of the form (1) again form such a basis if the determinant formed from the corresponding \(n^2\) coordinates is nonzero; to such a \emph{transformation} of the basis by a linear substitution there corresponds a transformation of the coordinates by what is called the \emph{transposed} substitution.

The requirement that the numbers \(\omega\) of the field \(\Omega\) reproduce themselves by addition and subtraction is already met by their common form (1); for them to reproduce themselves by multiplication, it is further necessary and sufficient that every \NFolio{V71}{426}product \(\omega_\iota\omega_{\iota'}\) again have the form (1). These conditions, whose number \(=\frac{1}{2}n(n+1)\), can be brought together most simply by treating the coordinates \(h_\iota\) as \emph{variables} and setting
\[\omega^2=2\sum H_\iota\omega_\iota,\tag{2}\]
where \(H_1\), \(H_2\ldots H_n\) now stand for certain homogeneous quadratic polynomials in the coordinates \emph{with rational coefficients}. These \(n\) functions \(H_\iota\), whose analytic properties we will return to below, completely determine the constitution of the field \(\Omega\), and we can first show that the numbers of the form (1) also reproduce themselves by division. By total differentiation of (2) we get
\[\omega d\omega=\sum dH_\iota\omega_\iota;\tag{3}\]
if we assign arbitrary rational values to the coordinates \(h_\iota\) and their differentials \(dh_\iota\), the preceding equation reduces the product of any two numbers \(\omega\) and \(d\omega\) of the field \(\Omega\) to the form (1). In particular, (3) gives
\[\omega\omega_r=\sum\frac{\partial H_\iota}{\partial h_r}\omega_\iota;\tag{4}\]
if we now assign arbitrary rational values to the coordinates \(h_\iota\), not all vanishing, the corresponding value of the functional determinant
\[H=\sum\pm\frac{\partial H_1}{\partial h_1}\frac{\partial H_2}{\partial h_2}\cdots\frac{\partial H_n}{\partial h_n}\tag{5}\]
cannot vanish either; otherwise, as is well known, we could choose \(n\) rational numbers \(dh_\iota\), not all vanishing, such that for every index \(r\) we would have
\[dH_r=\sum\frac{\partial H_r}{\partial h_\iota}dh_\iota=0,\]
and consequently also \(\omega d\omega=0\), although neither of the two numbers \(\omega\) and \(d\omega\) vanishes. It follows further, by inverting the \(n\) equations (4), that the \(n\) quotients \(\omega_\iota:\omega\) are again numbers of the form (1); the same therefore holds for any quotient \(\alpha:\omega\), where \(\alpha\) denotes any number of the form (1). Thus all numbers of the form (1) really do form a field.

Eliminating the \(n\) numbers \(\omega_\iota\) from the \(n\) equations (4) gives the equation \NFolio{V71}{427}\[\begin{vmatrix}\frac{\partial H_1}{\partial h_1}-\omega, & \frac{\partial H_2}{\partial h_1} & \cdots & \frac{\partial H_n}{\partial h_1}\\ \frac{\partial H_1}{\partial h_2}, & \frac{\partial H_2}{\partial h_2}-\omega & \cdots & \frac{\partial H_n}{\partial h_2}\\ \hdotsfor{4}\\ \frac{\partial H_1}{\partial h_n}, & \frac{\partial H_2}{\partial h_n} & \cdots & \frac{\partial H_n}{\partial h_n}-\omega\end{vmatrix}=0;\tag{6}\]
therefore every number \(\omega\) of the field \(\Omega\) is a root of an equation of degree \(n\) with rational coefficients (independent of the choice of basis), and is thus an \emph{algebraic number}; it is easy to show that there are also numbers in the field \(\Omega\) that satisfy no equation with rational coefficients of degree lower than \(n\), so that for them the preceding equation is \emph{irreducible}\Fn{The proof of this assertion can be based, for example, on the following lemma:\NPar If a homogeneous linear function \(\omega=\sum h_\iota\omega_\iota\) of the \(n\) variables \(h_\iota\) satisfies an identity of the form
\[A\omega^m+A_1\omega^{m-1}+\cdots+A_m=0,\tag{1}\]
where \(A\), \(A_1\ldots A_m\) denote polynomials in the variables \(h_\iota\) with \emph{rational} coefficients, not all identically zero, and if the degree \(m\) is \emph{less} than the number \(n\) of variables, then the \(n\) quantities \(\omega_\iota\) are \emph{dependent on each other}.\NPar By total differentiation of the identity (1) we first get
\[Md\omega+\omega^m dA+\omega^{m-1}dA_1+\cdots+dA_m=0,\tag{2}\]
where we have set
\[M=mA\omega^{m-1}+(m-1)A_1\omega^{m-2}+\cdots+A_{m-1}\]
for short. We may obviously assume that there is no such identity (1) of degree lower even than \(m\), so that the product \(AM\) does not vanish identically; now assign the variables \(h_\iota\) rational values at which \(AM\) takes a nonzero value, as is always possible. Since \(m<n\), we can then assign the \(n\) differentials \(dh_\iota\) rational values that satisfy the \(m\) homogeneous linear equations
\[AdA_1=A_1dA, AdA_2=A_2dA\ldots AdA_m=A_mdA\]
and do not all vanish; if we now multiply (1) by \(dA\) and (2) by \(A\) and subtract, it follows that \(AMd\omega=0\), and hence that \(d\omega=\sum dh_\iota\omega_\iota=0\), which was to be proved.\NPar It follows first that, if the quantities \(\omega_\iota\) and \(\omega\) resume their former meaning, the determinant \(D\) formed from the coordinates of the \(n\) quantities 1, \(\omega\), \(\omega^2\ldots\omega^{n-1}\), which is a homogeneous function of the variables \(h_\iota\) of degree \(1/2n(n-1)\), cannot vanish identically, because otherwise \(\omega\) would satisfy an identity of the form (1) above of degree lower than \(n\), and the quantities \(\omega_\iota\) would therefore be dependent on each other. If we now assign the coordinates \(h_\iota\) rational values for which \(D\) takes a nonzero value, it follows at once that the corresponding number \(\omega\) of the field \(\Omega\) is a root of an irreducible equation of degree \(n\).\NPar To every solution of the equation \(D=0\) in rational numbers \(h_\iota\) there corresponds a number \(\omega\) belonging to a divisor of the field \(\Omega\) of degree lower than \(n\); the degree of such a divisor is always a divisor of \(n\).}. If \(\theta\) is such a number, then \NFolio{V71}{428}the powers 1, \(\theta\), \(\theta^2\ldots\theta^{n-1}\) obviously also form a basis of the field \(\Omega\), and \(\Omega\) is the system of all numbers that can be derived from \(\theta\) by any succession of the four fundamental operations of arithmetic. If we now substitute for \(\theta\) in turn all the roots of the same irreducible equation, we get the same number of corresponding fields, which are obviously conjugate to \(\Omega\) and hence to one another, and it would be easy to show that no other field is conjugate to \(\Omega\). To prevent misunderstanding, however, we note that as far as the full collection of numbers they contain is concerned, some or even all of these \(n\) fields may very well be identical, although they come from one of them by \(n\) \emph{different} substitutions\Fn{Pursuing this subject further leads directly to the principles Galois introduced into algebra (\emph{Sur les conditions de résolubilité des équations par radicaux\Qm{5}}; Journ. de Math. p. p. Liouville. vol. XI. 1846); it is useful here to look first for the simple laws of reciprocity that hold between any two fields such as \(\Omega\), their greatest common divisor, and their least common multiple.}\Qt{5}{“On the Conditions for the Solvability of Equations by Radicals.”}.

Now, by the definition of conjugate fields, equations (4) remain valid if the numbers of the field \(\Omega\) are replaced by the corresponding numbers of a conjugate field, so it follows easily that all the roots of equation (6) are the numbers conjugate to \(\omega\). If, then, \(N(\omega)\) denotes what is called the \emph{norm} of the number \(\omega\), that is, the product of all \(n\) conjugate roots, which may coincide in groups, then by (6)
\[N(\omega)=H;\tag{7}\]
that is, the homogeneous function \(H\) is the product of \(n\) conjugate factors of the first degree with algebraic coefficients. This \NFolio{V71}{429}definition gives the following theorem at once: \emph{the norm of a product is always equal to the product of the norms of the factors.} If we further set
\[N(\omega)=\omega\omega',\tag{8}\]
then \(\omega'\) is also a number of the field \(\Omega\), since \(N(\omega)\) belongs to \(\Omega\) as a rational number, as also follows from (6); moreover,
\[N(\omega')=N(\omega)^{n-1}.\tag{9}\]
If we call \(\omega'\) the \emph{number adjoint to \(\omega\)}\Fn{This expression is used here in quite a different sense from Galois's.}, then the number adjoint to \(\omega'\) \(=\omega N(\omega)^{n-2}\).

If \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) are arbitrary numbers of the field \(\Omega\), and \(\beta_\iota\), \(\gamma_\iota\ldots\lambda_\iota\) denote the other \((n-1)\) numbers conjugate to \(\alpha_\iota\), we write for short
\[(\sum\pm\alpha_1\beta_2\ldots\lambda_n)^2=\Delta(\alpha_1,\alpha_2\ldots\alpha_n)\tag{10}\]
and call this square of a determinant the \emph{discriminant} of the \(n\) numbers \(\alpha_1\), \(\alpha_2\ldots\alpha_n\); it is a symmetric function of the \(n\) numbers conjugate to \(\theta\) and hence a \emph{rational} number; moreover,
\[\Delta(\alpha_1,\alpha_2\ldots\alpha_n)=m^2\Delta(\omega_1,\omega_2\ldots\omega_n),\tag{11}\]
where \(m\) denotes the determinant formed from the coordinates of the numbers \(\alpha_1\), \(\alpha_2\ldots\alpha_n\). Since the discriminant \(\Delta(1,\theta,\theta^2\ldots\theta^{n-1})\) is, as is well known, the product of all the differences between the numbers conjugate to \(\theta\), and consequently is nonzero (since an irreducible equation can have only distinct roots), \(\Delta(\alpha_1\ldots\alpha_n)\) \(=0\) if and only if the numbers \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) are dependent on each other. Finally, in general,
\[\Delta(\omega\alpha_1,\omega\alpha_2\ldots\omega\alpha_n)=N(\omega)^2\Delta(\alpha_1,\alpha_2\ldots\alpha_n).\tag{12}\]

II. We have developed the concepts and theorems we will need in what follows; by way of illustration, however, we may give here the most important and immediate results from the great wealth of analytic developments that arise from considering the functions \(H_\iota\). Between these \(n\) functions there are fundamental relations, which we get by forming the product of \emph{three} arbitrary numbers of the field \(\Omega\) in all possible ways (cf. §§ 1, 2). If \(d'\) again denotes an arbitrary variation, then by (4) \NFolio{V71}{430}\[d'\omega\omega_r=\sum d'\left(\frac{\partial H_\iota}{\partial h_r}\right)\omega_\iota;\]
if we now multiply (3) by \(d'\omega\) and replace the products \(d'\omega\omega_\iota\) by sums according to the preceding equation, it follows that
\[\omega d\omega d'\omega=\sum dH_\iota d'\left(\frac{\partial H_{\iota'}}{\partial h_\iota}\right)\omega_{\iota'}.\]
Since the left-hand side is symmetric with respect to \(d\) and \(d'\), and since the \(n\) numbers \(\omega_{\iota'}\) are independent, it follows that the functions \(H_\iota\) satisfy the \(n\) differential equations
\[\sum dH_\iota d'\left(\frac{\partial H_r}{\partial h_\iota}\right)=\sum d'H_\iota d\left(\frac{\partial H_r}{\partial h_\iota}\right),\tag{13}\]
where \(r\) denotes any one of the indices \(1\), \(2\ldots n\). To bring out the meaning of these relations more clearly, we will base what follows on them without using the connection between the functions \(H_\iota\) and the field \(\Omega\).

First we will show that the functional determinant \(H\), which by its definition (5) is a homogeneous polynomial of degree \(n\) with rational coefficients, reproduces itself by multiplication. If the forms \(K\) and \(L\) come from \(H\) by replacing the coordinates \(h_\iota\) by \(dh_\iota\) and by \(dH_\iota\), respectively, then
\[L=HK;\tag{14}\]
for if we replace the coordinates \(h_\iota\) by \(dh_\iota\), each of the homogeneous linear functions goes over as follows:
\[\frac{\partial H_r}{\partial h_s}\text{{} into }d\left(\frac{\partial H_r}{\partial h_s}\right),\]
and consequently \(H\) goes over into
\[K=\sum\pm d\left(\frac{\partial H_1}{\partial h_1}\right)d\left(\frac{\partial H_2}{\partial h_2}\right)\cdots d\left(\frac{\partial H_n}{\partial h_n}\right).\]
If, on the other hand, the coordinates \(h_\iota\) are replaced by the bilinear functions \(dH_\iota\), then by (13) they go over as follows:
\[\frac{\partial H_r}{\partial h_s}\text{{} into }\sum\frac{\partial}{\partial h_s}\left(\frac{\partial H_r}{\partial h_\iota}\right)dH_\iota=\sum\frac{\partial H_\iota}{\partial h_s}d\left(\frac{\partial H_r}{\partial h_\iota}\right),\]
and consequently \(H\) goes over into \(L=HK\), which was to be proved. This is the theorem given above on the norm of a product.

\NFolio{V71}{431}If \(\varphi\) denotes an arbitrary function of the coordinates \(h_\iota\), and we define the variation \(\delta\) by requiring
\[\delta\varphi=\sum\frac{\partial\varphi}{\partial H_\iota}h_\iota,\quad\text{ thus }\quad\delta H_\iota=h_\iota,\tag{15}\]
then replacing \(d'\) by \(\delta\) in (13) gives
\[\sum dH_\iota\delta\left(\frac{\partial H_r}{\partial h_\iota}\right)=\sum h_\iota d\left(\frac{\partial H_r}{\partial h_\iota}\right)=dH_r,\]
because \(H_r\) is a homogeneous function of the second degree, and hence
\[\delta\left(\frac{\partial H_r}{\partial h_s}\right)=1\text{ or }=0\tag{16}\]
according as \(r\) and \(s\) are equal or unequal; it follows that the \(n\) variations \(\delta h_\iota\) are \emph{constant rational numbers}. If we further define the variation \(\delta'\) by
\[\delta'\varphi=H\sum\frac{\partial\varphi}{\partial H_\iota}\delta h_\iota,\quad\text{ thus }\quad\delta'H_\iota=H\delta h_\iota,\tag{17}\]
then replacing \(d'\) by \(\delta'\) in (13) gives
\[\begin{gathered}\sum dH_\iota\delta'\left(\frac{\partial H_r}{\partial h_\iota}\right)=H\sum\delta h_\iota d\left(\frac{\partial H_r}{\partial h_\iota}\right)=Hd\sum\frac{\partial H_r}{\partial h_\iota}\delta h_\iota\\ =Hd\delta H_r=Hdh_r,\end{gathered}\]
and hence
\[\delta'\left(\frac{\partial H_r}{\partial h_s}\right)=H\frac{\partial h_r}{\partial H_s}.\tag{18}\]
Now the expression on the right is the coefficient of the element
\[\frac{\partial H_s}{\partial h_r}\]
in the determinant \(H\), and so is a \emph{homogeneous polynomial of degree \((n-1)\)} in the coordinates \(h_\iota\) with rational coefficients. The same therefore holds for the quantities
\[h_r'=\delta'h_r=H\sum\frac{\partial h_r}{\partial H_\iota}\delta h_\iota,\tag{19}\]
and conversely it follows from (18) that the coefficients of the individual \(n^2\) elements in the determinant \(H\) can be represented as homogeneous linear functions of the \(n\) quantities \(h_\iota'\) just defined. If \(\varphi\) denotes any function of the coordinates \(h_\iota\), we will write \(\varphi'\) for the same function of the quantities \(h_\iota'\); equation (18) then reads \NFolio{V71}{432}\[\frac{\partial H_r'}{\partial h_s'}=H\frac{\partial h_r}{\partial H_s},\tag{20}\]
and from this it also follows that
\[H'=H^{n-1};\quad H\frac{\partial h_s'}{\partial H_r'}=\frac{\partial H_s}{\partial h_r}.\tag{21}\]

Since \(H\) is a functional determinant, we have the familiar identity\Fn{\emph{Jacobi: De determinantibus functionalibus\Qm{6}} § 9 (Crelle's Journal XXII); the form given above also covers the case in which the differentials \(dh_\iota\) are functions of the variables \(h_\iota\). If we replace \(d\) by \(\delta'\), it follows at once from (17) and (19) that
\[\sum\frac{\partial h_\iota'}{\partial h_\iota}=0.\]
}\Qt{6}{“On Functional Determinants.”}
\[d\log H=\sum\frac{\partial dH_\iota}{\partial H_\iota}-\sum\frac{\partial dh_\iota}{\partial h_\iota},\]
so, taking (13) into account, we get
\[\begin{gathered}\sum\frac{\partial\log H}{\partial h_\iota}dH_\iota=\sum\frac{\partial}{\partial H_{\iota'}}\left(\frac{\partial H_{\iota'}}{\partial h_\iota}\right)dH_\iota\\ =\sum d\left(\frac{\partial H_{\iota'}}{\partial h_\iota}\right)\frac{\partial H_\iota}{\partial H_{\iota'}}=d\sum\frac{\partial H_\iota}{\partial h_\iota}.\end{gathered}\]
If we therefore introduce the \emph{homogeneous linear function}
\[S=\sum\frac{\partial H_\iota}{\partial h_\iota},\tag{22}\]
then
\[\sum\frac{\partial\log H}{\partial h_\iota}dH_\iota=dS;\quad\frac{\partial\log H}{\partial h_r}=\frac{\partial S}{\partial H_r},\tag{23}\]
and so by (20)
\[\frac{\partial H}{\partial h_r}=H\sum\frac{\partial S}{\partial h_\iota}\frac{\partial h_\iota}{\partial H_r}=\sum\frac{\partial S}{\partial h_\iota}\frac{\partial H_\iota'}{\partial h_r'}.\]
If we therefore introduce the \emph{homogeneous polynomial of the second degree}
\[T=\sum\frac{\partial S}{\partial h_\iota}H_\iota,\tag{24}\]
then
\[\frac{\partial H}{\partial h_r}=\frac{\partial T'}{\partial h_r'};\quad dH=\sum\frac{\partial T'}{\partial h_\iota'}dh_\iota.\tag{25}\]
Thus the derivatives of the form \(H\) can also be represented as homogeneous linear functions of the quantities \(h_\iota'\) defined in (19), and conversely these quantities in terms of those derivatives. Since further by (20) \NFolio{V71}{433}\[\sum\frac{\partial H_\iota'}{\partial h_s'}\frac{\partial H_r}{\partial h_\iota}=H\text{ or }=0\]
according as \(r\) and \(s\) are equal or unequal, multiplying by \(h_s'\) or \(dh_s'\) and summing over \(s\) gives
\[2\sum H_\iota'\frac{\partial H_r}{\partial h_\iota}=Hh_r';\quad\sum dH_\iota'\frac{\partial H_r}{\partial h_\iota}=Hdh_r',\]
and hence on differentiation
\[h_r'dH-Hdh_r'=2\sum H_\iota'd\left(\frac{\partial H_r}{\partial h_\iota}\right).\tag{26}\]

With the help of (25) and (26) we can also form the higher-order differentials of \(H\); in this way we find
\[Hdd'H-dHd'H=2H\sum\frac{\partial H}{\partial h_\iota}dd'h_\iota-2\sum\frac{\partial^2T}{\partial h_\iota\partial h_{\iota'}}H_\iota'dd'H_{\iota'}.\tag{27}\]
In addition, equation (26), which with the help of (13) can also be put in the form
\[h_r'dH-Hdh_r'=\sum\frac{\partial H_\iota'}{\partial h_{\iota'}'}\frac{\partial H_r'}{\partial h_\iota'}dh_{\iota'},\]
gives the functional determinant
\[\sum\pm\frac{\partial h_1'}{\partial h_1}\frac{\partial h_2'}{\partial h_2}\cdots\frac{\partial h_n'}{\partial h_n}=(-1)^{n-1}(n-1)H^{n-2}\tag{28}\]
and hence, by (25), the Hessian determinant of the form \(H\), namely
\[\sum\pm\frac{\partial^2H}{\partial h_1^2}\cdots\frac{\partial^2H}{\partial h_n^2}=(-1)^{n-1}(n-1)H^{n-2}\sum\pm\frac{\partial^2T}{\partial h_1^2}\cdots\frac{\partial^2T}{\partial h_n^2}.\tag{29}\]

Equations (16), (22), (24), (25), (26), and (27) give at once the following results concerning the variation \(\delta\):
\[\begin{gathered}\delta S=n;\quad\delta T=S;\quad h_r'\delta H-H\delta h_r'=2H_r';\\ \delta H=S';\quad\delta'H=\delta H^2-H\delta^2H=2T'.\end{gathered}\tag{30}\]

III. All these theorems have been derived from the assumption that the system of \(n\) homogeneous polynomials \(H_\iota\) of the second degree satisfies conditions (13) and that its functional determinant \(H\) does not vanish identically. If we add the assumption that the coefficients of these functions \NFolio{V71}{434}are rational numbers and that the form \(H\) is \emph{irreducible}, that is, cannot be decomposed into factors of lower degree whose coefficients are also rational numbers, we can prove conversely that to this system of functions there belongs an algebraic number field \(\Omega\) of the kind considered above. For brevity, we introduce a characteristic \(\varepsilon\) that has the following meaning: if \(\varphi\) is any function of the coordinates \(h_\iota\), and we replace the latter by \(h_\iota-\omega\delta h_\iota\), where for the time being \(\omega\) denotes an \emph{arbitrary} function, then \(\varphi\) becomes a new function, which we will denote by \(\varepsilon(\varphi)\). From this definition it follows at once that
\[d\varepsilon(\varphi)=\varepsilon(d\varphi)-\varepsilon(\delta\varphi)d\omega,\tag{31}\]
provided that the differentials \(dh_\iota\) are \emph{constant}. Now if we define the function \(\omega\) as a root of the equation of degree \(n\)
\[\varepsilon(H)=0,\tag{32}\]
which by (16) agrees completely with equation (6), we can prove that \(\omega\) is a (homogeneous) \emph{polynomial} of the first degree, that is, that \(dd'\omega=0\) if we assume the differentials \(dh_\iota\), \(d'h_\iota\) to be constant. Indeed, by differentiating the identity (32) successively according to the rule stated in (31), we get
\[\varepsilon(\delta H)d\omega=\varepsilon(dH)\tag{33}\]
and
\[\varepsilon(\delta H)^3dd'\omega=\varepsilon(R),\tag{34}\]
where for short we use the following notation for the homogeneous function of degree \((3n-4)\):
\[\left\{\begin{gathered}\delta H^2dd'H+\delta^2HdHd'H\\ -\delta HdHd'\delta H-\delta Hd'Hd\delta H\end{gathered}\right\}=R.\]
That this function \(R\) is divisible by \(H\), in symbols, that \(R\equiv 0\)\Fn{This holds in general for the expression
\[d'Hd'''Hdd''H+dHd''Hd'd'''H-d'''HdHd'd''H-d'Hd''Hdd'''H.\]
}, can be seen as follows.

From (30) it follows that
\[h_r'\delta H=2H_r'+H\delta h_r'\equiv 2H_r',\]
and further that
\[h_r'\delta^2H=2\delta H_r'+H\delta^2h_r'\equiv 2\delta H_r';\]
eliminating \(h_r'\) then gives
\[\delta^2HH_r'-\delta H\delta H_r'\equiv 0.\]
\NFolio{V71}{435}Now by (27) \(dHd'H-Hdd'H\) is a homogeneous linear function of the \(n\) quantities \(H_\iota'\), so it also follows that
\[\delta^2H(dHd'H-Hdd'H)-\delta H\delta(dHd'H-Hdd'H)\equiv 0;\]
but the left-hand side differs from \(R\) only by terms divisible by \(H\). Thus \(R=PH\), where \(P\) denotes a polynomial, and consequently \(\varepsilon(R)=\varepsilon(P)\varepsilon(H)=0\). Now it can be proved from the assumptions about \(H\) that \(\varepsilon(\delta H)\) does not vanish identically, so it follows from (34) that \(dd'\omega=0\), that is, the root \(\omega\) of equation (32) is a polynomial of the first degree; that it is also homogeneous goes without saying, since \(H\), \(\delta H\ldots\delta^{n-1}H\) and hence also \(\omega\) vanish when the coordinates \(h_\iota\) vanish. If we now set
\[\frac{\partial\omega}{\partial h_\iota}=\omega_\iota,\quad\omega=\sum h_\iota\omega_\iota,\tag{1}\]
it follows from (33) that
\[\sum\delta h_\iota\omega_\iota=\delta\omega=1\tag{35}\]
and
\[\varepsilon\left(\frac{\partial H}{\partial h_\iota}\right)=\varepsilon(\delta H)\omega_\iota.\tag{36}\]
Further, since by (23) we have
\[\sum\frac{\partial H}{\partial h_\iota}dH_\iota=HdS\equiv 0,\]
and since
\[\varepsilon(dH_\iota)=dH_\iota-\omega d\delta H_\iota=dH_\iota-\omega dh_\iota,\]
it follows that
\[\begin{aligned}0&=\varepsilon(H)dS=\sum\varepsilon\left(\frac{\partial H}{\partial h_\iota}\right)\varepsilon(dH_\iota)\\ &=\varepsilon(\delta H)\sum\omega_\iota(dH_\iota-\omega dh_\iota),\end{aligned}\]
hence
\[\omega d\omega=\sum dH_\iota\omega_\iota,\tag{3}\]
and so also
\[\omega^2=2\sum H_\iota\omega_\iota.\tag{2}\]
This brings us back to our original assumptions; and we can also prove—we will not go into it here—that the assumptions about \(H\) imply the \emph{independence} of the \(n\) numbers \(\omega_\iota\).

\NFolio{V71}{436}Finally, we add to these developments the following remarks, which are easy to prove. The expanded form of equation (32) or (6) is
\[0=H-\delta H\frac{\omega}{1}+\delta^2H\frac{\omega^2}{1.2}-\delta^3H\frac{\omega^3}{1.2.3}+\cdots.\tag{37}\]
Further,
\[H=\prod\omega=N(\omega),\tag{7}\]
where the product sign \(\prod\) ranges over all \(n\) roots \(\omega\); likewise we find (on replacing \(d\) by \(\delta'\) in (3))
\[H=\omega\omega',\tag{8}\]
where
\[\omega'=\delta'\omega=\sum h_\iota'\omega_\iota\tag{38}\]
is adjoint to \(\omega\), and
\[S=\sum\omega,\quad 2T=\sum\omega^2,\tag{39}\]
where the summation signs also range over all \(n\) roots. The quadratic form \(T\) is characteristic of the number of real roots. If we further form the Hessian determinant of the product \(H=\prod\omega\), then comparing it with (29) gives the discriminant
\[\Delta(\omega_1,\omega_2\ldots\omega_n)=\sum\pm\frac{\partial^2T}{\partial h_1^2}\cdots\frac{\partial^2T}{\partial h_n^2},\tag{40}\]
which also follows at once from (39).

\Head{\SecMark{V71-s160}{§ 160}§. 160.}
The collection of \emph{all} algebraic numbers obviously also forms a field\Fn{That besides the algebraic numbers there are other numbers, called \emph{transcendental}, was first proved, as far as I know, by Liouville (\emph{Sur des classes très-étendues de quantités\Qm{7} dont la valeur n'est ni algébrique, ni même réductible à des irrationnelles algébriques;} Journ. de Math. vol. XVI. 1851). It is conjectured that Ludolph's number \(\pi\) is such a transcendental number; but not even the assertion, included in this conjecture as a special case, that squaring the circle is impossible has been proved to this day. (Cf. \emph{Euler: De relatione inter ternas pluresve quantitates instituenda.\Qm{8}} § 10. Opusc. anal. vol. II. 1785.)}\Qt{7}{“On Very Extensive Classes of Quantities Whose Value Is Neither Algebraic nor Even Reducible to Algebraic Irrationals.”}\Qt{8}{“On Establishing a Relation among Three or More Quantities.”}. Now, as we come closer to our main \NFolio{V71}{437}subject, we will call a number \(\alpha\) an \emph{algebraic integer} if it is a root of an equation whose coefficients are rational integers. Here we note once and for all that by the \emph{coefficients} of a function of degree \(m\)
\[F(x)=cx^m+c_1x^{m-1}+c_2x^{m-2}+\cdots+c_m\]
or of the equation \(F(x)=0\) we always mean the \(m\) quotients
\[-\frac{c_1}{c},\quad+\frac{c_2}{c}\cdots(-1)^m\frac{c_m}{c}.\]
It follows at once from this definition that a rational number is an algebraic integer if and only if it is an integer in the ordinary sense of the word (cf. § 5, 4); from now on we will call these numbers \emph{rational integers} and all algebraic integers simply \emph{integers}. With this said, we proceed to prove the following fundamental theorems.

1. \emph{The sum, difference, and product of two integers \(\alpha\), \(\beta\) are again integers.}

If \(a\), \(b\) are the respective degrees of the equations \(\varphi(\alpha)=0\), \(\psi(\beta)=0\), whose coefficients are rational integers, and if \(\omega_1\), \(\omega_2\ldots\omega_n\) denote all \(ab\) products of the form \(\alpha^{a'}\beta^{b'}\), where \(a'\) denotes any of the numbers \(0\), \(1\), \(2\ldots(a-1)\) and \(b'\) any of the numbers \(0\), \(1\), \(2\ldots(b-1)\), then, when \(\omega=\alpha+\beta\), or \(=\alpha-\beta\), or \(=\alpha\beta\), each of the \(n\) products \(\omega\omega_1\), \(\omega\omega_2\ldots\omega\omega_n\) can be brought, with the help of the equations \(\varphi(\alpha)=0\), \(\psi(\beta)=0\), to the form \(r_1\omega_1+r_2\omega_2+\cdots+r_n\omega_n\), where \(r_1\), \(r_2\ldots r_n\) are rational integers. Eliminating the \(n\) quantities \(\omega_1\), \(\omega_2\ldots\omega_n\) from these \(n\) equations gives an equation of degree \(n\) for \(\omega\) (like (6) in \Go{en-V71-s159}{§ 159}), whose coefficients are rational integers, which was to be proved (cf. § 139).

2. The integer \(\alpha\) is called \emph{divisible} by the integer \(\beta\), or a \emph{multiple} of \(\beta\), if the quotient \(\alpha:\beta\) is also an integer; conversely, \(\beta\) is called a \emph{divisor} or \emph{factor} of \(\alpha\) (cf. § 3). Likewise, we write \(\alpha\equiv\beta\Mod{\gamma}\) if \(\alpha-\beta\) is divisible by \(\gamma\), and call \(\alpha\), \(\beta\) \emph{congruent modulo} \(\gamma\) (cf. § 17). We see at once (by 1) that the theorems of § 3, and also those of § 17 (with the \emph{provisional} exception of 6 and 8; cf. \Go{en-V71-s164}{§ 164}, 3), remain valid.

\NFolio{V71}{438}3. \emph{Every root \(\omega\) of an equation whose coefficients are integers is likewise an integer.}

If \(\omega\) is a root of an equation \(F(\omega)=0\) of degree \(m\) whose coefficients \(\alpha\), \(\beta\ldots\) are integers, and \(a\), \(b\ldots\) are the respective degrees of the equations \(\varphi(\alpha)=0\), \(\psi(\beta)=0\ldots\) with rational integer coefficients, introduce all \(mab\ldots\) products \(\omega_1\), \(\omega_2\ldots\omega_n\) of the form \(\omega^{m'}\alpha^{a'}\beta^{b'}\ldots\), where the rational integer exponents satisfy the conditions \(0\leqq m'<m\), \(0\leqq a'<a\), \(0\leqq b'<b\ldots\). Then by the equations \(F(\omega)=0\), \(\varphi(\alpha)=0\), \(\psi(\beta)=0\ldots\) each of the \(n\) products \(\omega\omega_1\), \(\omega\omega_2\ldots\omega\omega_n\) can again be brought to the form \(r_1\omega_1+r_2\omega_2+\cdots+r_n\omega_n\), where \(r_1\), \(r_2\ldots r_n\) denote rational integers, and this at once proves the theorem.

Thus if, for example, \(\alpha\) is an integer and \(r\) is any \emph{positive} rational number (integral or fractional), then \(\alpha^r\) is also an integer (cf. § 5, 4).

4. As is well known, the concepts of divisibility and of multiples can be carried directly over from rational integers to polynomials, and there is an algorithm for finding the greatest common divisor \(\varphi(x)\) of two given functions \(F(x)\), \(f(x)\) that is entirely analogous to the one in number theory (§ 4). If the coefficients of \(F(x)\) and \(f(x)\) are all in a field \(K\), then the coefficients of \(\varphi(x)\) will also be numbers of the field \(K\), because they come from the coefficients of \(F(x)\) and \(f(x)\) by addition, multiplication, subtraction, and division. It follows easily that if \(\alpha\) is a root of such an equation \(F(\alpha)=0\), whose coefficients are numbers of the field \(K\), then there must also be such an equation \(\varphi(\alpha)=0\) of \emph{lowest degree}, which is to be called \emph{irreducible in \(K\)} and which obviously can have no roots other than those of the equation \(F(\alpha)=0\). This gives the theorem:

\emph{If \(\alpha\) is an integer and \(K\) is a given field, all the coefficients of the equation \(\varphi(\alpha)=0\) irreducible in \(K\) are integers.}

For since \(\alpha\) is an integer and hence a root of an equation \(F(\alpha)=0\) whose coefficients are rational integers and consequently \NFolio{V71}{439}also numbers of the field \(K\) (\Go{en-V71-s159}{§ 159}), the equation \(\varphi(\alpha)=0\) irreducible in \(K\) that \(\alpha\) satisfies can have only integers as roots; but since the coefficients of an equation come from its roots by addition and multiplication, the coefficients of the equation \(\varphi(\alpha)=0\) are also integers (by 1), which was to be proved.

The simplest case, in which \(K\) is the field of the rational numbers, is found in Gauss\Fn{\emph{D. A.} art. 42.}.

5. \emph{If \(\varrho\) is any algebraic number, there are always infinitely many (nonzero) rational integers \(h\) such that \(h\varrho\) is an integer, and these numbers \(h\) are precisely all the multiples, by rational integers, of the least among them.}

Since \(\varrho\) is an algebraic number, it is a root of an equation of the form
\[c\varrho^m+c_1\varrho^{m-1}+c_2\varrho^{m-2}+\cdots+c_m=0,\]
where \(c\), \(c_1\), \(c_2\ldots c_m\) denote rational integers; multiplying by \(c^{m-1}\) shows that \(c\varrho\) is an integer. If further \(a\varrho\), \(b\varrho\) are integers, where \(a\), \(b\) denote rational integers with greatest common divisor \(=h\), it follows easily (from 1 and § 4) that \(h\varrho\) is also an integer. This gives at once the theorem we were to prove.

6. If by a \emph{unit} we mean an integer \(\varepsilon\) that divides \emph{all} integers, it must first of all divide \(1\), so that \(1=\varepsilon\varepsilon'\), with \(\varepsilon'\) an integer. Now if
\[\varepsilon^m+c_1\varepsilon^{m-1}+\cdots+c_m=0\]
is the equation irreducible in the field of the rational numbers that \(\varepsilon\) satisfies, then (by 4) \(c_m=\pm 1\) must hold, since \(\varepsilon'\) satisfies the equation, again irreducible,
\[c_m\varepsilon'^m+c_{m-1}\varepsilon'^{m-1}+\cdots+c_1\varepsilon'+1=0;\]
conversely, if this is the case, then \(\varepsilon\) divides \(1\) and hence all integers, so it is a unit. The number of units is obviously unlimited.

If \(\alpha\) is divisible by \(\alpha'\), and \(\varepsilon\), \(\varepsilon'\) are any units, then obviously \(\varepsilon\alpha\) is also divisible by \(\varepsilon'\alpha'\); in matters of divisibility, therefore, all the numbers \(\varepsilon\alpha\) that correspond to all the \NFolio{V71}{440}units \(\varepsilon\) behave exactly like \(\alpha\). We will call two integers whose quotient is not a unit \emph{essentially distinct}.

7. If we now try to define a \emph{prime number} as a number that has no essentially distinct divisors other than itself and the units, and that is not itself a unit, we see at once that there is no such number at all. For if \(\alpha\) is an integer but not a unit, it always has infinitely many essentially distinct divisors, for example the numbers \(\sqrt{\alpha}\), \(\sqrt[3]{\alpha}\), \(\sqrt[4]{\alpha}\), and so on, which (by 3) are integers.

By contrast, the concept of \emph{relatively prime numbers} can be fully defined, and this question will point us more generally to the right path to take in our further investigations. Since \emph{for the time being} (cf. \Go{en-V71-s164}{§ 164}, 3) we cannot speak of a greatest common divisor of two integers, we cannot frame the definition of relatively prime numbers as it is given in the theory of rational numbers (§ 5); but several theorems followed from that definition, each of which, conversely, completely characterizes the behavior of two relatively prime numbers without presupposing knowledge of all their divisors. One such theorem, for example, is the following (§ 7): If \(a\), \(b\) are relatively prime, then every number divisible by \(a\) and \(b\) is also divisible by \(ab\). This theorem can in fact be reversed: If every number divisible by \(a\) and \(b\) is also divisible by \(ab\), then \(a\), \(b\) are relatively prime. For if the two numbers \(a=ha'\), \(b=hb'\) had a common divisor \(h>1\), then \(ha'b'\) would be divisible by \(a\) and \(b\), but not by \(ab\).

This consideration leads us to give the following definition, valid in the domain of all algebraic integers:

\emph{Two nonzero integers \(\alpha\), \(\beta\) are called relatively prime if every number divisible by \(\alpha\) and \(\beta\) is also divisible by \(\alpha\beta\).}

First of all, we note that two relatively prime numbers in the old sense of the word, that is, two rational integers \(a\), \(b\) with greatest common divisor \(=1\), remain relatively prime in the new sense as well. For if an algebraic integer \(\gamma\) is divisible by \(a\) and \(b\), then the quotient \(\varrho=\gamma:ab\) is an algebraic number such that \(a\varrho\) and \(b\varrho\) are integers; so (by 5) \(\varrho\) must also be an integer, and hence \(\gamma\) must be divisible by \NFolio{V71}{441}\(ab\), which was to be proved. Conversely, that two relatively prime numbers in the new sense of the word which are also rational are relatively prime in the old sense as well goes without saying in light of the discussion that preceded the new definition.

We further call the integers \(\alpha\), \(\beta\), \(\gamma\), \(\delta\ldots\) simply relatively prime if each of them is relatively prime to every other (cf. § 6). If an integer \(\omega\) is then divisible by each of them, it is also divisible by their product (cf. § 7), since, as we easily find, the following theorem (§ 5, 3) remains valid as well: If each of the numbers \(\alpha'\), \(\beta'\), \(\gamma'\ldots\) is relatively prime to each of the numbers \(\alpha''\), \(\beta''\), \(\gamma''\), \(\delta''\ldots\), then the products \(\alpha'\beta'\gamma'\ldots\) and \(\alpha''\beta''\gamma''\delta''\ldots\) are also relatively prime, and conversely.

But how are we to decide conclusively whether two given integers \(\alpha\), \(\beta\) are relatively prime? We might try the following approach. Since \(\alpha^{-1}\) and \(\beta^{-1}\) are algebraic numbers, there are always (by 5) two least positive rational integers \(a\), \(b\) such that \(a\alpha^{-1}\) and \(b\beta^{-1}\) are integers, that is, such that \(a\), \(b\) are divisible by \(\alpha\), \(\beta\), respectively; if \(a\), \(b\) turn out to be relatively prime, then \(\alpha\), \(\beta\) are certainly relatively prime as well. But we must be careful not to believe that the converse holds, that is, that the \emph{least rational multiples} \(a\), \(b\) of two relatively prime numbers \(\alpha\), \(\beta\) must themselves be relatively prime. For example, the two conjugate numbers \(\alpha=2+i\) and \(\beta=2-i\) really are relatively prime, and yet \(a=b=5\). The following theorem, however, substantially reduces our task:

\emph{If two integers \(\alpha\), \(\beta\) prove to be relatively prime in a field \(K\) to which they themselves belong, that is, if every number of the field \(K\) that is divisible by \(\alpha\) and \(\beta\) is also divisible by \(\alpha\beta\), then \(\alpha\), \(\beta\) really are relatively prime.}

For let \(\omega\) be any integer divisible by \(\alpha\) and by \(\beta\), and let
\[\omega^m+\gamma_1\omega^{m-1}+\gamma_2\omega^{m-2}+\cdots+\gamma_m=0\]
be the equation irreducible in \(K\) that \(\omega\) satisfies. Then (by 4) the numbers \(\gamma_1\), \(\gamma_2\ldots\gamma_m\) are integers of the field \(K\); further, since \NFolio{V71}{442}the integers \(\alpha'=\omega:\alpha\) and \(\beta'=\omega:\beta\) satisfy the respective equations irreducible in \(K\)
\[\begin{gathered}(\alpha\alpha')^m+\gamma_1(\alpha\alpha')^{m-1}+\cdots+\gamma_m=0\\ (\beta\beta')^m+\gamma_1(\beta\beta')^{m-1}+\cdots+\gamma_m=0,\end{gathered}\]
the quotients \(\gamma_n:\alpha^n\) and \(\gamma_n:\beta^n\) are also (by 4) integers of the field \(K\). Moreover, since by assumption every number of the field \(K\) divisible by \(\alpha\) and \(\beta\) is also divisible by \(\alpha\beta\), it follows easily that every number \(\gamma_n\) of the field \(K\) divisible by \(\alpha^n\) and \(\beta^n\) is also divisible by \(\alpha^n\beta^n\), so that it is of the form \(\alpha^n\beta^n\gamma_n'\), where \(\gamma_n'\) denotes an integer. If we now set \(\omega=\alpha\beta\omega'\), then \(\omega'\) satisfies the equation
\[\omega'^m+\gamma_1'\omega'^{m-1}+\cdots+\gamma_m'=0,\]
whose coefficients are integers; thus (by 3) \(\omega'\) is an integer, that is, \(\omega\) is also divisible by \(\alpha\beta\), which was to be proved.

It follows that to study how two integers \(\alpha\), \(\beta\) behave with respect to each other, we need only form the smallest field \(K\) to which they both belong; and this field, as we easily see, is always of the kind considered in the preceding section.

\Head{\SecMark{V71-s161}{§ 161}§. 161.}
To avoid interrupting the later course of the presentation, we insert here a very general consideration that will be of great use in the investigations that follow, as well as in many others unconnected with our subject.

1. A system \(\mathfrak{a}\) of real or complex numbers \(\alpha\) whose \emph{sums} and \emph{differences} belong to the same system \(\mathfrak{a}\) is to be called a \emph{module}; if the difference of two numbers \(\omega\), \(\omega'\) is contained in \(\mathfrak{a}\), we will call them \emph{congruent modulo \(\mathfrak{a}\)} and indicate this by the congruence
\[\omega\equiv\omega'\Mod{\mathfrak{a}}.\]
Such congruences can be added, subtracted, and hence multiplied by arbitrary rational integers, just like equations. Since any two numbers congruent to a third \NFolio{V71}{443}are also congruent to each other, we can divide all the numbers there are into \emph{classes} \(\Mod{\mathfrak{a}}\), putting any two congruent numbers in the same class and any two incongruent numbers in different classes.

2. If all the numbers of a module \(\mathfrak{a}\) are also numbers of a module \(\mathfrak{d}\), then \(\mathfrak{a}\) is to be called a \emph{multiple} of \(\mathfrak{d}\), and \(\mathfrak{d}\) a \emph{divisor} of \(\mathfrak{a}\); or we also say that \(\mathfrak{d}\) divides \(\mathfrak{a}\), that \(\mathfrak{a}\) is divisible by \(\mathfrak{d}\). From any congruence \(\omega\equiv\omega'\Mod{\mathfrak{a}}\) it also follows that \(\omega\equiv\omega'\Mod{\mathfrak{d}}\). Obviously \(\mathfrak{d}\) \emph{consists} of a finite or infinite number of classes \(\Mod{\mathfrak{a}}\).

If \(\mathfrak{a}\), \(\mathfrak{b}\) are any two modules, then all the numbers contained in both \(\mathfrak{a}\) and \(\mathfrak{b}\) form the \emph{least} common multiple \(\mathfrak{m}\) of \(\mathfrak{a}\) and \(\mathfrak{b}\), because every common multiple of \(\mathfrak{a}\) and \(\mathfrak{b}\) is also divisible by the module \(\mathfrak{m}\). If \(\alpha\) runs through all the numbers of the module \(\mathfrak{a}\) and \(\beta\) through all the numbers of the module \(\mathfrak{b}\), then the numbers \(\alpha+\beta\) form the \emph{greatest} common divisor \(\mathfrak{d}\) of \(\mathfrak{a}\) and \(\mathfrak{b}\), because every common divisor of \(\mathfrak{a}\) and \(\mathfrak{b}\) also divides the module \(\mathfrak{d}\).

3. If \(\omega_1\), \(\omega_2\ldots\omega_n\) are given numbers, then all numbers of the form
\[\omega=h_1\omega_1+h_2\omega_2+\cdots+h_n\omega_n,\tag{1}\]
where \(h_1\), \(h_2\ldots h_n\) run through all rational integers, form a \emph{finite} module \(\mathfrak{o}\), and we will call the complex of the \(n\) numbers \(\omega_1\), \(\omega_2\ldots\omega_n\), whether they are dependent on or independent of each other, a \emph{basis} of the module \(\mathfrak{o}\). Then the following theorem holds:

\emph{If all the numbers \(\omega\) of a finite module \(\mathfrak{o}\) can be turned into numbers of a module \(\mathfrak{m}\) by multiplying by nonzero rational numbers, then \(\mathfrak{o}\) contains only a finite number of incongruent numbers \(\Mod{\mathfrak{m}}\).}

For since there are \(n\) nonzero rational numbers \(r_1\), \(r_2\ldots r_n\) such that the products \(r_1\omega_1\), \(r_2\omega_2\ldots r_n\omega_n\) are contained in \(\mathfrak{m}\), there is also a nonzero rational integer \(s\) such that all the products \(s\omega\equiv 0\Mod{\mathfrak{m}}\). If, then, we let each of the \(n\) rational integers \(h_1\), \(h_2\ldots h_n\) run through a complete system of residues \(\Mod{s}\), we get \(s^n\) numbers \(\omega\) of the form (1), and each number of the module \(\mathfrak{o}\) is congruent to at least one of them \(\Mod{\mathfrak{m}}\); thus the number of incongruent numbers modulo \(\mathfrak{m}\) contained in \(\mathfrak{o}\) is \emph{at most} \(=s^n\), which was to be proved.

\NFolio{V71}{444}But it is important to find the \emph{exact} number of these incongruent numbers. For this purpose we consider the least common multiple \(\mathfrak{a}\) of the two modules \(\mathfrak{o}\) and \(\mathfrak{m}\); since any two numbers \(\omega\), \(\omega'\) of the module \(\mathfrak{o}\) congruent modulo \(\mathfrak{m}\) are also congruent modulo \(\mathfrak{a}\), and conversely, our task is to find the number of classes \(\Mod{\mathfrak{a}}\) of which \(\mathfrak{o}\) consists. We therefore first seek the general form of all the numbers contained in \(\mathfrak{a}\),
\[\alpha=k_1\omega_1+k_2\omega_2+\cdots+k_n\omega_n,\tag{2}\]
where \(k_1\), \(k_2\ldots k_n\) are in any case rational integers. Now if \(r\) is a fixed index from the sequence \(1\), \(2\ldots n\), then among all the numbers \(\alpha=\theta_r\) in which \(k_{r+1}=0\), \(k_{r+2}=0\ldots k_n=0\), there are some in which \(k_r\) is nonzero (for example, \(s\omega_r\)), and among these let
\[\alpha_r=a_1^{(r)}\omega_1+a_2^{(r)}\omega_2+\cdots+a_r^{(r)}\omega_r\tag{3}\]
be one in which \(k_r\) has its \emph{least} positive value \(a_r^{(r)}\). It is then clear that the value of \(k_r\) in every number \(\theta_r\) is divisible by \(a_r^{(r)}\) and thus has the form \(a_r^{(r)}x_r\), where \(x_r\) denotes a rational integer, and that consequently \(\theta_r-x_r\alpha_r=\theta_{r-1}\) is a number \(\alpha\) in which \(k_r\), \(k_{r+1}\ldots k_n\) vanish. It follows at once that, once we have found for each index \(r\) such a particular number \(\alpha_r\) of the module \(\mathfrak{a}\)\Fn{The system of these \(n\) particular numbers becomes completely determined if we add the condition that \(0\leqq a_r^{(r')}<a_r^{(r)}\) is to hold if \(r'>r\).}, every number \(\alpha\) can certainly be brought to the form
\[\alpha=x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n,\tag{4}\]
where \(x_1\), \(x_2\ldots x_n\) denote rational integers from which the numbers \(k_1\), \(k_2\ldots k_n\) occurring in the form (2) are derived by the equations
\[k_r=a_r^{(r)}x_r+a_r^{(r+1)}x_{r+1}+\cdots+a_r^{(n)}x_n;\tag{5}\]
conversely, all numbers \(\alpha\) of the form (4) are contained in \(\mathfrak{a}\).

If a number \(\omega\) of the form (1) is now given, so that \(h_1\), \(h_2\ldots h_n\) are given rational integers, then \emph{all} numbers \(\omega'\) of the module \(\mathfrak{o}\) congruent to it modulo \(\mathfrak{m}\), which thus form a class \(\Mod{\mathfrak{a}}\), have the form
\[\omega'=\omega+\alpha=h_1'\omega_1+h_2'\omega_2+\cdots+h_n'\omega_n,\tag{6}\]
\NFolio{V71}{445}where by (5)
\[h_r'=h_r+a_r^{(r)}x_r+a_r^{(r+1)}x_{r+1}+\cdots+a_r^{(n)}x_n,\]
and from this it follows that we can always choose the arbitrary rational integers \(x_n\), \(x_{n-1}\ldots x_2\), \(x_1\) successively in one and only one way so that the \(n\) numbers \(h_r'\) satisfy the conditions
\[0\leqq h_r'<a_r^{(r)}.\tag{7}\]
Thus in every class there is one and only one \emph{representative} \(\omega'\) of the form (6) satisfying these conditions (7); hence the \emph{number} of different classes \(\Mod{\mathfrak{a}}\) of which the module \(\mathfrak{o}\) consists is equal to the product \(a_1'a_2''\ldots a_n^{(n)}\), that is, to the \emph{determinant} of the system of coefficients in the \(n\) particular numbers \(\alpha_r\) of the form (3) that form a basis of \(\mathfrak{a}\)\Fn{Developing the general theory of modules further would take us too far afield here (cf. \Go{en-V71-s163}{§ 163}); we mention only the following theorem: If the basis numbers of a finite module are dependent on each other, there is always a basis of the same module made up of independent numbers. The most elegant way to find the new basis is to generalize Gauss's treatment of minors (\emph{D. A.} arts. 234, 236, 279).}.

\Head{\SecMark{V71-s162}{§ 162}§. 162.}
From now on we confine ourselves to the study of the integers contained in a field \(\Omega\) of finite degree (\Go{en-V71-s159}{§ 159}).

1. Since every algebraic number can (by \Go{en-V71-s160}{§ 160}, 5) be turned into an integer by multiplying it by a nonzero rational integer, we may assume that the numbers \(\omega_1\), \(\omega_2\ldots\omega_n\) forming a basis of the field \(\Omega\) are all \emph{integers}. Then (by \Go{en-V71-s160}{§ 160}, 1) every number
\[\omega=\sum h_\iota\omega_\iota\tag{1}\]
is certainly an integer if its coordinates \(h_\iota\) are rational integers; but the converse does not hold in general, that is, \(\omega\) may very well be an integer even if some or all of its coordinates are fractional numbers. \NFolio{V71}{446}This is one of the most important points in the theory and must therefore be cleared up before anything else.

We begin with the obvious remark that the discriminant (\Go{en-V71-s159}{§ 159}, (10)) of any system of \(n\) independent integers is certainly a nonzero rational number, and indeed an \emph{integer}, since it is formed entirely from integers by addition, subtraction, and multiplication. Now if there really is an \emph{integer} in \(\Omega\) of the form
\[\beta=\frac{\sum k_\iota\omega_\iota}{s},\tag{2}\]
where \(s\), \(k_1\), \(k_2\ldots k_n\) are rational integers with no common divisor, the first satisfying \(s>1\), then we claim that \(s^2\) divides the discriminant \(\Delta(\omega_1,\omega_2\ldots\omega_n)\), and that we can set up a new basis of integers \(\beta_1\), \(\beta_2\ldots\beta_n\) whose discriminant, taken in absolute value, is \(<\Delta(\omega_1,\omega_2\ldots\omega_n)\).

To prove this, let \(\mathfrak{m}\) denote the module consisting of all integers divisible by \(s\), and let \(\mathfrak{o}\) likewise denote the system of all numbers \(\omega\) of the form (1) whose coordinates \(h_\iota\) are \emph{integers}. Since every product \(s\omega\) is a number of the module \(\mathfrak{m}\), we can apply the general investigation of the preceding section to our case. All the numbers \(\alpha\) of the system \(\mathfrak{o}\) divisible by \(s\) are therefore of the form
\[\alpha=\sum x_\iota\alpha_\iota=s\sum x_\iota\beta_\iota,\]
where the \(n\) numbers \(\alpha_\iota=s\beta_\iota\) are particular numbers \(\alpha\), so that the \(\beta_\iota\) are \emph{integers} of the field \(\Omega\), and the \(x_\iota\) are arbitrary rational integers.

Now since all the numbers \(s\omega\) are themselves such numbers \(\alpha\), we can write
\[\omega_r=\sum b_\iota^{(r)}\beta_\iota,\quad\Delta(\omega_1,\omega_2\ldots\omega_n)=b^2\Delta(\beta_1,\beta_2\ldots\beta_n),\]
where the coefficients \(b_\iota^{(r)}\) are rational integers and \(b\) is the determinant formed from them. Inverting these equations shows that the \(n\) products \(b\beta_\iota\), and hence all the quotients \(b\alpha:s\), are \emph{numbers of the system} \(\mathfrak{o}\).

If we apply this result to the assumption above in (2) that the number \(\beta\) is an integer, so that its numerator \(\sum k_\iota\omega_\iota\) is a number \(\alpha\) although the numbers \(s\), \(k_1\), \(k_2\ldots k_n\) have no common divisor, it follows at once that \(b\) is \emph{divisible by \(s\)}, which also proves the claims made above.

\NFolio{V71}{447}Now since the discriminant of any system of \(n\) independent integers of the field \(\Omega\) is a nonzero rational integer, among all these discriminants there is one whose value, apart from its sign, is a \emph{minimum}. It follows directly from the preceding investigation that if a basis consists of integers \(\omega_1\), \(\omega_2\ldots\omega_n\) whose discriminant has this minimum value, then the corresponding coordinates \(h_\iota\) of every \emph{integer} \(\omega\) of the field must be rational \emph{integers}. We will call such a basis \(\omega_1\), \(\omega_2\ldots\omega_n\) a \emph{fundamental sequence} of the field \(\Omega\); all the other fundamental sequences of the same field can be found from it by choosing \(n\) integers \(\omega\) of the form (1) so that the determinant formed from the \(n^2\) corresponding coordinates comes out \(=\pm 1\).

But it is the minimum discriminant itself that plays the most important role, both in the inner\Fn{Cf. \emph{Kronecker: Ueber die algebraisch auflösbaren Gleichungen} (Monatsbericht der Berliner Ak. April 14, 1856).} constitution of the field \(\Omega\) and in its kinship with other fields\Fn{The first trace of these relations appeared in a beautiful investigation by Kronecker (\emph{Mémoire sur les facteurs irréductibles de l'expression} \(x^n-1\); Journ. de Math., p. p. Liouville; vol. XIX, 1854). To give a better idea of the character of these laws, whose development I am saving for another occasion, I will give only the simplest example: the least common multiple of two distinct quadratic fields \(A\), \(B\) is a biquadratic field \(K\), which has a third quadratic field \(C\) as a divisor; the fundamental number of \(K\) is the product of the fundamental numbers of \(A\), \(B\), \(C\), and is in fact a square number.}; we will therefore call this positive or negative rational integer the \emph{fundamental number} or the \emph{discriminant of the field} \(\Omega\) and denote it by \(\Delta(\Omega)\); it is obviously also the fundamental number of every field conjugate to \(\Omega\).

For example, the numbers of a quadratic field have the form \(t+u\sqrt{D}\), where \(t\), \(u\) run through all rational numbers and \(D\) is a rational integer that is not a square and is not divisible by any square other than \(1\). If \(D\equiv 1\Mod{4}\), then the numbers \(1\) and \(\frac{1}{2}(1+\sqrt{D})\) form a fundamental sequence of the field, with fundamental number \(=D\); if instead \(D\equiv 2\) or \(\equiv 3\Mod{4}\), then the numbers \(1\) and \(\sqrt{D}\) form a fundamental sequence of the field, with fundamental number \(=4D\).

\NFolio{V71}{448}Further, if \(\theta\) is a primitive root of the equation \(\theta^m=1\) (§ 139), where \(m>2\), then the numbers \(1\), \(\theta\), \(\theta^2\ldots\theta^{n-1}\) form the fundamental sequence of a field of degree \(n=\varphi(m)\) whose fundamental number is
\[\left(\frac{m\sqrt{-1}}{\sqrt[a-1]{a}\sqrt[b-1]{b}\sqrt[c-1]{c}\ldots}\right)^n,\]
where \(a\), \(b\), \(c\ldots\) are all the distinct primes dividing \(m\). If \(m=3\) (or \(=6\)), then this field is quadratic, with fundamental number \(=-3\); if \(m=4\), the quadratic field has fundamental number \(=-4\).

2. The preceding principles readily give the following fundamental theorem:

\emph{If \(\mu\) is a nonzero integer of the field \(\Omega\), then the number of incongruent integers of the field modulo \(\mu\) is equal to the absolute value of the norm of the modulus \(\mu\).}

Let \(\mathfrak{m}\) be the system of all integers divisible by \(\mu\) (which are closed under addition and subtraction), and let \(\mathfrak{o}\) be the system of \emph{all} integers of the field \(\Omega\), that is, of all numbers \(\omega\) of the form (1), where the numbers \(\omega_\iota\) form a \emph{fundamental sequence} of the field and the coordinates \(h_\iota\) are arbitrary rational integers; since every quotient \(\omega:\mu\) can (by \Go{en-V71-s160}{§ 160}, 5) be turned into an integer by multiplying it by a nonzero rational integer, the investigation of the preceding section applies to our case. Thus all the numbers \(\alpha\) of the system \(\mathfrak{o}\) divisible by \(\mu\) have the form
\[\alpha=\sum x_\iota\alpha_\iota=\mu\sum x_\iota\beta_\iota,\]
where the \(n\) numbers \(\alpha_\iota=\mu\beta_\iota\) are particular numbers \(\alpha\), so that the numbers \(\beta_\iota\) are in \(\mathfrak{o}\), and the quantities \(x_\iota\) can take all rational integer values; moreover, the number of \emph{classes} into which the system \(\mathfrak{o}\) splits modulo \(\mu\) is equal to the determinant \(a\) formed from the coordinates of the \(n\) numbers \(\alpha_1\), \(\alpha_2\ldots\alpha_n\). At the same time we have (by \Go{en-V71-s159}{§ 159}, (11), (12))
\[\Delta(\alpha_1\ldots\alpha_n)=a^2\Delta(\Omega)=N(\mu)^2\Delta(\beta_1\ldots\beta_n);\]
now since every number \(\alpha=\mu\omega\) of the system \(\mathfrak{o}\) that is divisible by \(\mu\) has the form \(\mu\sum x_\iota\beta_\iota\), every number \(\omega\) of the system \(\mathfrak{o}\) also has the form \(\sum x_\iota\beta_\iota\); thus the numbers \(\beta_\iota\) likewise form a \emph{fundamental sequence} \NFolio{V71}{449}of the field, and consequently \(\Delta(\beta_1\ldots\beta_n)=\Delta(\Omega)\), so \(a=\pm N(\mu)\), which was to be proved.

It is also obvious that by the method of the preceding section we can construct a system of \(a\) incongruent representatives of the different classes, that is, a \emph{complete system of residues for the modulus} \(\mu\)\Fn{If the \(n\) numbers \(\omega_\iota\) form \emph{any} basis of the field \(\Omega\), and \(\mathfrak{o}\) is the system of all numbers \(\omega\) of the form (1) whose coordinates are \emph{integers}, then the numbers of the system \(\mathfrak{o}\) are closed under addition and subtraction; if we assume further that they are also closed under multiplication, which implies that they are \emph{integers}, and if we call two such numbers \(\omega\), \(\omega'\) congruent with respect to a third such number \(\mu\) if and only if the quotient \((\omega-\omega'):\mu\) is again a number of the system \(\mathfrak{o}\), then the number of incongruent numbers in \(\mathfrak{o}\) modulo \(\mu\) is likewise \(=\pm N(\mu)\). Cf. \Go{en-V71-s165}{§ 165}, 4.}.

3. If we now want to test whether two given integers \(\theta\), \(\mu\) are relatively prime, it is obviously enough to let \(\omega\) run through a complete system of residues \(\Mod{\mu}\) and see how often \(\theta\omega\equiv 0\Mod{\mu}\) occurs; if it turns out that this happens only when \(\omega\equiv 0\Mod{\mu}\), then every integer \(\theta\omega\) divisible by \(\theta\) and \(\mu\) is also divisible by \(\theta\mu\), so \(\theta\), \(\mu\) are relatively prime; but if the congruence \(\theta\omega\equiv 0\Mod{\mu}\) also has a root \(\omega\) that is not \(\equiv 0\Mod{\mu}\), then the corresponding number \(\theta\omega\) is divisible by \(\theta\) and \(\mu\), but not by \(\theta\mu\), and so \(\theta\), \(\mu\) are not relatively prime.

If \(\theta\) is relatively prime to \(\mu\) (for example, \(\theta=1\)), then \(\theta\omega\) runs through a complete system of residues \(\Mod{\mu}\) as \(\omega\) does; consequently, every congruence \(\theta\omega\equiv\theta'\Mod{\mu}\) always has one and only one root \(\omega\) (cf. § 22). If, further, \(\psi(\mu)\) is the number of all classes whose numbers are relatively prime to the modulus \(\mu\), then \(\theta\omega\) runs through the representatives of all these classes as \(\omega\) does, and since the product of these numbers \(\omega\) is also relatively prime to \(\mu\), we have the theorem
\[\theta^{\psi(\mu)}\equiv 1\Mod{\mu},\]
which corresponds to Fermat’s theorem (§ 19).

4. If we pursue this analogy with rational number theory, we keep coming back to the question of how the numbers of the system \(\mathfrak{o}\) (that is, the integers of the field \(\Omega\)) are composed of factors belonging to the same system \(\mathfrak{o}\), \NFolio{V71}{450}and the first thing we see is that the unlimited decomposability of the integers that occurred in the field of infinite degree consisting of \emph{all} algebraic numbers (\Go{en-V71-s160}{§ 160}, 7) disappears again in a field \(\Omega\) of finite degree. In its place, however, a most peculiar phenomenon occurs in infinitely many such fields \(\Omega\), a phenomenon already mentioned in passing (§ 16)\Fn{The example there, to be sure, does not quite fit here, in that the integers of the quadratic field corresponding to the equation \(\varrho^2=-11\) are not exhausted by the form \(t+u\varrho\), but they are by the form \(t+u\theta\), where \(2\theta=1+\varrho\); the numbers \(3\), \(5\), \(2+\varrho\), \(2-\varrho\) are in fact decomposable: \(3=\theta(1-\theta)\), \(5=(1+\theta)(2-\theta)\), \(2-\varrho=-\theta(1+\theta)\), \(2+\varrho=-(1-\theta)(2-\theta)\); the four numbers \(\theta\), \(1-\theta\), \(1+\theta\), \(2-\theta\) are primes in this field. But the phenomenon in question really does occur in the quadratic field corresponding to the equation \(\varkappa^2=-5\), in the example \(3.7=(1+2\varkappa)(1-2\varkappa)\) (cf. § 71; the two numbers \(3\), \(7\) cannot be represented by the principal form of determinant \(-5\)).}. If we call a number in \(\mathfrak{o}\) \emph{decomposable} when it is the product of two numbers in \(\mathfrak{o}\) neither of which is a unit, and \emph{indecomposable} when this is not the case, then obviously every decomposable number \(\mu\) can be represented as a product of a \emph{finite} number of indecomposable numbers (cf. § 8), since the norm of \(\mu\) is equal to the product of the norms of the individual factors (\Go{en-V71-s159}{§ 159}); but it often turns out that this decomposition is not completely determined, and that there are several \emph{essentially different} decompositions of the same number into indecomposable factors (\Go{en-V71-s160}{§ 160}, 6). This runs so much against the notion of the character of a prime number that prevails in rational number theory (§ 8) that we are not willing to recognize a number as prime just because it is indecomposable; we therefore look for a stronger criterion for the true character of a prime number than this inadequate indecomposability, much as we did earlier with the notion of relatively prime numbers (\Go{en-V71-s160}{§ 160}, 7), not by decomposing the number \(\mu\) we are testing, but by considering its behavior as a \emph{modulus}:

\emph{An integer \(\mu\) that is not a unit will be called a prime if every product \(\eta\varrho\) divisible by \(\mu\) has at least one factor \(\eta\) or \(\varrho\) divisible by \(\mu\).}

It follows at once that the highest power of a prime \(\mu\) dividing a product is the product of the highest powers of \(\mu\) dividing the individual factors, \NFolio{V71}{451}and that every number not divisible by \(\mu\) is relatively prime to \(\mu\). It is also easy to see that the least rational integer \(p\) divisible by \(\mu\) must be a prime (in the field of the rational numbers), and that the norm of \(\mu\) must therefore be a power of \(p\), namely a rational divisor of \(N(p)=p^n\). So we are sure to find all the primes \(\mu\) of the field \(\Omega\) if we look for the divisors of all rational primes \(p\).

5. But if \(\mu\) is not a prime (and not a unit either), so that there are two numbers \(\eta\), \(\varrho\) not divisible by \(\mu\) whose product \(\eta\varrho\) is divisible by \(\mu\), we go on to decompose \(\mu\) into actual or \emph{ideal}, that is, fictitious, factors. For if there is in \(\mathfrak{o}\) a greatest common divisor \(\nu\) of the two numbers \(\eta\) and \(\mu=\nu\mu'\) such that the quotients \(\eta:\nu\) and \(\mu:\nu\) are relatively prime, then \(\mu\) is decomposed into the two factors \(\nu\) and \(\mu'\), neither of which is a unit, since neither \(\varrho\) nor \(\eta\) is divisible by \(\mu\). The factor \(\mu'\) is essentially determined by the fact that all roots \(\alpha'\) of the congruence \(\eta\alpha'\equiv 0\Mod{\mu}\) are divisible by \(\mu'\) (including, for example, \(\alpha'=\varrho\)), and that every number \(\alpha'\) divisible by \(\mu'\) likewise satisfies this congruence. Conversely, if there is a number \(\mu'\) in \(\mathfrak{o}\) that divides all the roots \(\alpha'\) of the congruence \(\eta\alpha'\equiv 0\Mod{\mu}\) and only these, then \(\mu\) is also divisible by \(\mu'\), and the quotient \(\nu=\mu:\mu'\) is the greatest common divisor of the two numbers \(\eta\) and \(\mu\).

But it may very well happen that no such number \(\mu'\) can be found in \(\mathfrak{o}\); when Kummer encountered this phenomenon (in numbers formed from roots of unity), he had the happy idea of inventing such a number \(\mu'\) all the same and introducing it as an \emph{ideal number}. The \emph{divisibility} of a number \(\alpha'\) by this ideal number \(\mu'\) consists solely in \(\alpha'\) being a root of the congruence \(\eta\alpha'\equiv 0\Mod{\mu}\), and since these ideal numbers occur from then on only as divisors or moduli, there is nothing at all to object to in introducing them this way. But the fear that carrying the terms customary for \emph{actual} numbers straight over to ideal numbers might easily, at first, arouse distrust of the soundness of the proofs leads us to clothe the investigation in a different dress, by always considering whole \emph{systems} of actual numbers.

\NFolio{V71}{452}\Head{\SecMark{V71-s163}{§ 163}§. 163.}
We base the theory of the numbers in \(\mathfrak{o}\), that is, of all the integers of the field \(\Omega\), on the following new concept.

1. A system \(\mathfrak{a}\) of infinitely many numbers in \(\mathfrak{o}\) will be called an \emph{ideal} if it satisfies the two conditions:

I. The sum and the difference of any two numbers in \(\mathfrak{a}\) are again numbers in \(\mathfrak{a}\).

II. Every product of a number in \(\mathfrak{a}\) and a number in \(\mathfrak{o}\) is again a number in \(\mathfrak{a}\).

If \(\alpha\) is in \(\mathfrak{a}\), we say that \(\alpha\) is \emph{divisible by} \(\mathfrak{a}\), that \(\mathfrak{a}\) \emph{divides \(\alpha\)}, because this makes it easier to express ourselves. Further, we call two numbers \(\omega\), \(\omega'\) in \(\mathfrak{o}\) whose difference is divisible by \(\mathfrak{a}\) \emph{congruent modulo} \(\mathfrak{a}\) (cf. \Go{en-V71-s161}{§ 161}) and express this by the congruence \(\omega\equiv\omega'\Mod{\mathfrak{a}}\); such congruences can (by I) be added and subtracted and (by II) be multiplied, like equations. Since any two numbers congruent to a third are also congruent to each other, we can divide all numbers into \emph{classes} \(\Mod{\mathfrak{a}}\) by putting any two congruent numbers into the same class and any two incongruent numbers into different classes; now if \(\mu\) is a nonzero number in \(\mathfrak{a}\), any two numbers congruent modulo \(\mu\) are also congruent modulo \(\mathfrak{a}\) (by II)—which also shows that \(\mathfrak{a}\) consists of one or more classes \(\Mod{\mu}\)—and so (by \Go{en-V71-s162}{§ 162}, 2) the number of classes \(\Mod{\mathfrak{a}}\) into which \(\mathfrak{o}\) splits is \emph{finite}\Fn{The same follows directly from \Go{en-V71-s161}{§ 161}; if \(\omega\) is any number in \(\mathfrak{o}\), we can in fact multiply the quotient \(\omega:\mu\) by a nonzero rational integer to turn it into an integer, and so (by II) turn \(\omega\) into a number of the ideal \(\mathfrak{a}\).}. If we choose one individual from each class as its representative, they form a \emph{complete system of residues} \(\Mod{\mathfrak{a}}\); the number of these classes or incongruent numbers will be called the \emph{norm} of \(\mathfrak{a}\) and denoted by \(N(\mathfrak{a})\).

If \(\eta\) is a nonzero number in \(\mathfrak{o}\), all the numbers in \(\mathfrak{o}\) divisible by \(\eta\) form an ideal, which we will denote by \(\mathfrak{i}(\eta)\); such ideals have a special standing and will be called \NFolio{V71}{453}\emph{principal ideals}; \(\mathfrak{i}(\eta)\) has norm \(=\pm N(\eta)\); if \(\eta\) is a unit, then \(\mathfrak{i}(\eta)=\mathfrak{o}\), and conversely.

2. If all the numbers of an ideal \(\mathfrak{a}\) are also in an ideal \(\mathfrak{d}\), then obviously \(\mathfrak{d}\) consists of one or more classes \(\Mod{\mathfrak{a}}\), and we will say that \(\mathfrak{a}\) is a \emph{multiple of} \(\mathfrak{d}\) or is \emph{divisible by} \(\mathfrak{d}\), and that \(\mathfrak{d}\) is a \emph{divisor of} \(\mathfrak{a}\) or \emph{divides \(\mathfrak{a}\).}

If \(\mathfrak{d}\) consists of \(r\) classes \(\Mod{\mathfrak{a}}\), then \(N(\mathfrak{a})=rN(\mathfrak{d})\). For if \(\delta\) runs through the representatives of these \(r\) classes and \(\gamma\) through a complete system of residues \(\Mod{\mathfrak{d}}\), then the \(rN(\mathfrak{d})\) numbers \(\gamma+\delta\) form a complete system of residues \(\Mod{\mathfrak{a}}\): first, every number in \(\mathfrak{o}\) is congruent to a number \(\gamma\Mod{\mathfrak{d}}\), hence \(\equiv\gamma+\delta\Mod{\mathfrak{a}}\); and second, from \(\gamma+\delta\equiv\gamma'+\delta'\Mod{\mathfrak{a}}\), where \(\gamma'\), \(\delta'\) have meanings like those of \(\gamma\), \(\delta\), it follows in turn that \(\gamma+\delta\equiv\gamma'+\delta'\Mod{\mathfrak{d}}\), \(\gamma\equiv\gamma'\Mod{\mathfrak{d}}\), \(\gamma=\gamma'\), and hence \(\delta\equiv\delta'\Mod{\mathfrak{a}}\), \(\delta=\delta'\), that is, the numbers \(\gamma+\delta\) are all incongruent \(\Mod{\mathfrak{a}}\).

Consequently an ideal has only a \emph{finite} number of divisors. If \(\mathfrak{m}\) is divisible by \(\mathfrak{a}\) and \(\mathfrak{a}\) by \(\mathfrak{d}\), then \(\mathfrak{m}\) is also divisible by \(\mathfrak{d}\). The principal ideal \(\mathfrak{o}\) itself divides every ideal and is also the \emph{only} ideal that contains the number \(1\) or any units at all, and has norm \(=1\).

The system of all numbers that are in both ideals \(\mathfrak{a}\) and \(\mathfrak{b}\) is the \emph{least common multiple} \(\mathfrak{m}\) of \(\mathfrak{a}\) and \(\mathfrak{b}\), since every common multiple of \(\mathfrak{a}\) and \(\mathfrak{b}\) is divisible by the ideal \(\mathfrak{m}\). If \(\alpha\) runs through all numbers in \(\mathfrak{a}\) and \(\beta\) through all numbers in \(\mathfrak{b}\), then the system of all numbers \(\alpha+\beta\) is the \emph{greatest common divisor} \(\mathfrak{d}\) of the ideals \(\mathfrak{a}\) and \(\mathfrak{b}\), because every common divisor of \(\mathfrak{a}\) and \(\mathfrak{b}\) divides the ideal \(\mathfrak{d}\)\Fn{The extension of these definitions of \(\mathfrak{m}\) and \(\mathfrak{d}\) to more than two ideals \(\mathfrak{a}\), \(\mathfrak{b}\ldots\) is obvious.}.

If \(r\) is the number of numbers in \(\mathfrak{b}\) that are incongruent \(\Mod{\mathfrak{a}}\), then \(\mathfrak{b}\) consists of \(r\) classes \(\Mod{\mathfrak{m}}\) and \(\mathfrak{d}\) consists of \(r\) classes \(\Mod{\mathfrak{a}}\); so \(N(\mathfrak{m})=rN(\mathfrak{b})\), \(N(\mathfrak{a})=rN(\mathfrak{d})\), and \(N(\mathfrak{m})N(\mathfrak{d})=N(\mathfrak{a})N(\mathfrak{b})\).

If \(\mathfrak{b}\) is a principal ideal \(=\mathfrak{i}(\eta)\), then the number \(r\) of numbers \(\beta=\eta\omega\) in \(\mathfrak{b}\) that are incongruent \(\Mod{\mathfrak{a}}\) is also the norm of the ideal \(\mathfrak{r}\) consisting of all the roots \(\varrho\) of the congruence \(\eta\varrho\equiv 0\Mod{\mathfrak{a}}\), because two numbers \(\omega\), \(\omega'\) are congruent \(\Mod{\mathfrak{r}}\) if and only if \(\eta\omega\equiv\eta\omega'(\text{mod }\mathfrak{a})\). Thus in this case \(N(\mathfrak{a})=N(\mathfrak{r})N(\mathfrak{d})\).

\NFolio{V71}{454}3. An ideal \(\mathfrak{p}\) different from \(\mathfrak{o}\) that has no divisor different from \(\mathfrak{o}\) and \(\mathfrak{p}\) will be called a \emph{prime ideal}. Then the following theorem holds:

\emph{If \(\eta\varrho\equiv 0\Mod{\mathfrak{p}}\), at least one of the two numbers \(\eta\), \(\varrho\) is divisible by \(\mathfrak{p}\).} For if \(\eta\) is not \(\equiv 0\Mod{\mathfrak{p}}\), then all the roots \(\varrho\) of the congruence \(\eta\varrho\equiv 0\Mod{\mathfrak{p}}\) obviously form an ideal that divides \(\mathfrak{p}\) and that, since it does not contain the number \(1\), is different from \(\mathfrak{o}\) and hence identical to \(\mathfrak{p}\), which was to be proved.

This theorem is characteristic of a prime ideal, since it can be reversed as follows: \emph{If every product divisible by an ideal \(\mathfrak{p}\) (different from \(\mathfrak{o}\)) contains at least one factor divisible by \(\mathfrak{p}\), then \(\mathfrak{p}\) is a prime ideal.} For if \(\mathfrak{q}\) is a divisor of the ideal \(\mathfrak{p}\) but is different from \(\mathfrak{p}\), then there is a number \(\omega\) in \(\mathfrak{q}\) that is not in \(\mathfrak{p}\); then (by the assumption) none of the powers \(\omega^2\), \(\omega^3\ldots\) is divisible by \(\mathfrak{p}\) either. But since there are only finitely many incongruent numbers \(\Mod{\mathfrak{p}}\), there must at some point be two \emph{different} exponents \(m\) and \(m+s>m\) for which \(\omega^{m+s}\equiv\omega^m\Mod{\mathfrak{p}}\), so that the product \(\omega^m(\omega^s-1)\) is divisible by \(\mathfrak{p}\); now since \(\omega^m\) is not divisible by \(\mathfrak{p}\), the other factor \(\omega^s-1\) must (by the assumption) be divisible by \(\mathfrak{p}\) and consequently by \(\mathfrak{q}\) as well. Now not only \(\omega\) but, since \(s>0\), also \(\omega^s\equiv 0\Mod{\mathfrak{q}}\), so the number \(1\) too is in \(\mathfrak{q}\), and thus \(\mathfrak{q}=\mathfrak{o}\), which was to be proved.

If we call an ideal different from \(\mathfrak{o}\) \emph{composite} when it is not a prime ideal, this theorem can also be stated as follows: \emph{If \(\mathfrak{a}\) is a composite ideal, there are two numbers \(\eta\), \(\varrho\) not divisible by \(\mathfrak{a}\) whose product \(\eta\varrho\) is divisible by \(\mathfrak{a}\).} We prove it a second time as follows. Let \(\mathfrak{e}\) be a divisor of \(\mathfrak{a}\) different from \(\mathfrak{a}\) and \(\mathfrak{o}\). Then there is a number \(\eta\) in \(\mathfrak{e}\) not divisible by \(\mathfrak{a}\), and the greatest common divisor \(\mathfrak{d}\) of \(\mathfrak{a}\) and \(\mathfrak{i}(\eta)\) is divisible by \(\mathfrak{e}\), so it is different from \(\mathfrak{o}\), and hence \(N(\mathfrak{d})>1\). The ideal \(\mathfrak{r}\) consisting of all the roots \(\varrho\) of the congruence \(\eta\varrho\equiv 0\Mod{\mathfrak{a}}\) is a divisor of \(\mathfrak{a}\), and since (by 2) \(N(\mathfrak{a})=N(\mathfrak{r})N(\mathfrak{d})>N(\mathfrak{r})\), the ideal \(\mathfrak{r}\) is different from \(\mathfrak{a}\) and therefore contains a number \(\varrho\) not divisible by \(\mathfrak{a}\), which was to be proved.

It is now obvious that the least (nonzero) rational number \(p\) contained in a prime ideal \(\mathfrak{p}\) must be a \emph{prime} (in the field of the rational numbers); further, since \NFolio{V71}{455}\(\mathfrak{p}\) divides \(\mathfrak{i}(p)\), the norm \(N(\mathfrak{p})\) is a divisor of \(N(p)=p^n\), and so is also a power \(p^f\) of the rational prime \(p\), and it is easy to see (cf. \Go{en-V71-s162}{§ 162}, 3) that every number \(\omega\) in \(\mathfrak{o}\) satisfies the congruence
\[\omega^{p^f}\equiv\omega\Mod{\mathfrak{p}}\]
\Fn{This is what brings in the \emph{theory of higher congruences} (cf. § 26), which serves to determine the prime ideals. It was first worked out for the fields of degree \(n=\varphi(m)\) that arise from the primitive roots \(\theta\) of the equation \(\theta^m=1\), by Kummer, the creator of the theory of ideal numbers; the part of his investigations that concerns this is collected most fully in the papers: \emph{Mémoire sur la théorie des nombres complexes composés de racines de l'unité et de nombres entiers} (Journ. de Math. p. p. Liouville, vol. XVI, 1851). — \emph{Theorie der idealen Primfactoren der complexen Zahlen, welche aus den Wurzeln der Gleichung \(\omega^n=1\) gebildet sind, wenn \(n\) eine zusammengesetzte Zahl ist} (Abh. der Berliner Ak. 1856). The main result follows with the greatest ease from our theory and in our terms reads as follows: If \(p\) is a rational prime and \(m'\) the greatest divisor of \(m=p'm'\) not divisible by \(p\), and if further \(p\) \emph{belongs} to the exponent \(f\Mod{m'}\), where \(\varphi(m')=ef\) (§ 28), then \(\mathfrak{i}(p)=(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e)^{\varphi(p')}\), where \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_e\) are distinct prime ideals with norms \(=p^f\); if \(p'>1\), then \(\mathfrak{i}(1-\theta^{m'})=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e\). — For complex numbers of a higher level, cf. \emph{Kummer: Ueber die allgemeinen Reciprocitätsgesetze unter den Resten und Nichtresten der Potenzen, deren Grad eine Primzahl ist} (Abh. der Berliner Ak. 1859). — For those fields \(\Omega\) whose conjugate fields are identical to \(\Omega\) and which I would like to call \emph{Galois fields}, cf. \emph{Selling: Ueber die idealen Primfactoren der complexen Zahlen, welche aus den Wurzeln einer beliebigen irreductibelen Gleichung rational gebildet sind} (Schlömilch's Zeitschr. für Math. u. Phys. vol. 10, 1865). — A special case of biquadratic fields is worked out in full by \emph{Bachmann: Die Theorie der complexen Zahlen, welche aus zwei Quadratwurzeln zusammengesetzt sind.} 1867. — For a certain class of cubic fields, cf. \emph{Eisenstein: Allgemeine Untersuchungen über die Formen dritten Grades mit drei Variabeln, welche der Kreistheilung ihre Entstehung verdanken} (Crelle's Journ. XXVIII).}. It is also not difficult to carry the general theorems of §§ 26, 27, 29, 30, 31 over to congruences with respect to the modulus \(\mathfrak{p}\).

\emph{If the least common multiple \(\mathfrak{m}\) of the ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) is divisible by the prime ideal \(\mathfrak{p}\), then \(\mathfrak{p}\) divides at least one of the ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\).} For if \emph{none} of these ideals is divisible by \(\mathfrak{p}\), so that there are numbers \(\alpha\), \(\beta\), \(\gamma\ldots\) in \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\), respectively, that are not divisible by \(\mathfrak{p}\), then the product \(\alpha\beta\gamma\ldots\), which is in \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) and therefore also in \NFolio{V71}{456}\(\mathfrak{m}\), is not divisible by the prime ideal \(\mathfrak{p}\), and consequently \(\mathfrak{p}\) does \emph{not} divide \(\mathfrak{m}\), which was to be proved.

\emph{If the number \(\eta\) is not divisible by the ideal \(\mathfrak{a}\), there is always a number \(\nu\) divisible by \(\eta\) such that all the roots \(\pi\) of the congruence \(\nu\pi\equiv 0\Mod{\mathfrak{a}}\) form a prime ideal.} All the roots \(\beta\) of the congruence \(\eta\beta\equiv 0\Mod{\mathfrak{a}}\) form an ideal \(\mathfrak{b}\) that divides \(\mathfrak{a}\) and is different from \(\mathfrak{o}\) because it does not contain the number \(1\); if \(\mathfrak{b}\) is a prime ideal, the theorem is proved. If \(\mathfrak{b}\) is not a prime ideal, so that there are two numbers \(\eta'\), \(\varrho'\) not divisible by \(\mathfrak{b}\) whose product satisfies \(\eta'\varrho'\equiv 0\Mod{\mathfrak{b}}\), then all the roots \(\gamma\) of the congruence \(\eta'\gamma\equiv 0\Mod{\mathfrak{b}}\), that is, of the congruence \(\eta\eta'\gamma\equiv 0\Mod{\mathfrak{a}}\), form an ideal \(\mathfrak{c}\) that divides \(\mathfrak{b}\), and (by 2) \(N(\mathfrak{c})<N(\mathfrak{b})\), since \(\varrho'\) is in \(\mathfrak{c}\) but not in \(\mathfrak{b}\); moreover, \(\mathfrak{c}\) is different from \(\mathfrak{o}\), since \(\eta'\) is not in \(\mathfrak{b}\) and consequently the number \(1\) is not in \(\mathfrak{c}\); if \(\mathfrak{c}\) is a prime ideal, the theorem is proved. But if \(\mathfrak{c}\) is not a prime ideal, we can go on in the same way; finally, in the sequence of ideals \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\ldots\), whose norms keep decreasing but always remain \(>1\), there must appear a prime ideal \(\mathfrak{p}\) consisting of all the roots \(\pi\) of the congruence \(\nu\pi\equiv 0\Mod{\mathfrak{a}}\), where \(\nu=\eta\eta'\eta''\ldots\) is divisible by \(\eta\).

4. If \(\mu\) is a nonzero number in \(\mathfrak{o}\) and is not a unit, then by the theorem just proved (in which we can take \(\eta=1\)) there is certainly a number \(\nu\) such that all the roots \(\pi\) of the congruence \(\nu\pi\equiv 0\Mod{\mu}\) form a prime ideal \(\mathfrak{p}\); for now we will call prime ideals consisting of all the roots of such a congruence \emph{simple} ideals. Now if \(r\) is any nonnegative rational integer exponent, then all the roots \(\varrho\) of the congruence \(\varrho\nu^r\equiv 0\Mod{\mu^r}\) form an ideal that will be called the \(r\)th \emph{power} of \(\mathfrak{p}\) and denoted by \(\mathfrak{p}^r\). This definition is independent of the pair of numbers \(\mu\), \(\nu\) used to define \(\mathfrak{p}\); for if \(\mu'\) is any nonzero number divisible by \(\mathfrak{p}\), so that \(\nu\mu'=\mu\nu'\), then multiplying by \(\mu'^r\) and dividing by \(\mu^r\) lets us infer from \(\varrho\nu^r\equiv 0\Mod{\mu^r}\) that \(\varrho\nu'^r\equiv 0\Mod{\mu'^r}\), and conversely. But of the greatest importance are the following theorems about simple ideals \(\mathfrak{p}\):

\emph{If \(s\geqq r\), then \(\mathfrak{p}^s\) is divisible by \(\mathfrak{p}^r\).} For if \(\sigma\) is in \(\mathfrak{p}^s\), so that \(\sigma\nu^s=\tau\mu^s\), then it follows that
\[\left(\frac{\sigma\nu^r}{\mu^r}\right)^s=\tau^r\sigma^{s-r}\]
\NFolio{V71}{457}is an integer; hence (by \Go{en-V71-s160}{§ 160}, 3) the quotient \(\sigma\nu^r:\mu^r\), which in any case belongs to the field \(\Omega\), is also an \emph{integer}, and so is in \(\mathfrak{o}\), since \(\mathfrak{o}\) includes \emph{all} the integers of the field \(\Omega\)\Fn{As soon as this condition is not met, the theorems above also lose their \emph{general} validity; this matters for extending the definition of ideals (cf. \Go{en-V71-s165}{§ 165}, 4).}; so every number \(\sigma\) of the ideal \(\mathfrak{p}^s\) is also in \(\mathfrak{p}^r\).

\emph{If \(\varrho\) is a nonzero number in \(\mathfrak{o}\), there is always a highest power of \(\mathfrak{p}\) that divides \(\varrho\).} For if the product \(\varrho\nu^r\) were divisible by \(\mu^r\) for infinitely many exponents \(r\), then, since there are only finitely many incongruent numbers \(\Mod{\varrho}\), we would necessarily have, for some two \emph{different} such exponents \(r\), \(s\),
\[\frac{\varrho\nu^r}{\mu^r}\equiv\frac{\varrho\nu^s}{\mu^s}\Mod{\varrho},\quad\left(\frac{\nu}{\mu}\right)^r=\left(\frac{\nu}{\mu}\right)^s+\omega,\]
where \(\omega\) is an integer; but it would follow from this (by \Go{en-V71-s160}{§ 160}, 3) that \(\nu\) is divisible by \(\mu\), which is not the case, since otherwise \(\mathfrak{p}=\mathfrak{o}\).

\emph{If \(\mathfrak{p}^r\) and \(\mathfrak{p}^s\) are the highest powers dividing \(\varrho\) and \(\sigma\), respectively, then \(\mathfrak{p}^{r+s}\) is the highest power of \(\mathfrak{p}\) that divides \(\varrho\sigma\).} For since \(\varrho\nu^r=\varrho'\mu^r\), \(\sigma\nu^s=\sigma'\mu^s\), and neither of the products \(\nu\varrho'\), \(\nu\sigma'\) is divisible by \(\mu\), it follows that \(\varrho\sigma\nu^{r+s}=\varrho'\sigma'\mu^{r+s}\), and \(\nu\varrho'\sigma'\) cannot be divisible by \(\mu\), since \(\mathfrak{p}\) is a prime ideal.

If \(e\geqq 1\) is the exponent of the highest power of \(\mathfrak{p}\) that divides \(\mu\) itself, so that \(\mu\nu^e=\varkappa\mu^e\), where \(\nu\varkappa\) is \emph{not} divisible by \(\mu\), it follows that \(\nu^e=\varkappa\mu^{e-1}\), that is, the highest power of \(\mathfrak{p}\) that divides \(\nu\) has exponent \(=e-1\). The ideal \(\mathfrak{p}^e\) consists of all the roots \(\theta\) of the congruence \(\varkappa\theta\equiv 0\Mod{\mu}\). The integer \(\lambda=\varkappa\mu:\nu=\sqrt[e]{\mu\varkappa^{e-1}}\) is divisible by \(\mathfrak{p}\) but not by \(\mathfrak{p}^2\); hence \(\lambda^r\) is divisible by \(\mathfrak{p}^r\) but not by \(\mathfrak{p}^{r+1}\), from which it follows in passing that the ideals \(\mathfrak{p}^r\) and \(\mathfrak{p}^{r+1}\) really are \emph{different}. Finally, the following theorem is obvious:

\emph{No power \(\mathfrak{p}^r\) of a simple ideal \(\mathfrak{p}\) is divisible by any prime ideal different from \(\mathfrak{p}\).} For if \(\pi\) is any number in \(\mathfrak{p}\), a prime ideal dividing \(\mathfrak{p}^r\) must divide \(\pi^r\), and hence (by 3) \(\pi\) itself, that is, it must divide \(\mathfrak{p}\) and so be identical to \(\mathfrak{p}\).

5. The importance of simple ideals and their analogy with the rational primes come out at once in the following main theorem:

\NFolio{V71}{458}\emph{If all the powers of simple ideals that divide a nonzero number \(\mu\) also divide a number \(\eta\), then \(\eta\) is divisible by \(\mu\).} If \(\eta\) is \emph{not} divisible by \(\mu\), then (by 3) there is a number \(\nu\) divisible by \(\eta\) such that all the roots \(\pi\) of the congruence \(\nu\pi\equiv 0\Mod{\mu}\) form a simple ideal \(\mathfrak{p}\) that divides \(\mu\); if \(\mathfrak{p}^e\) is the highest power dividing \(\mu\), then (by 4) \(\mathfrak{p}^{e-1}\) is the highest power dividing \(\nu\), and since \(\nu\) is divisible by \(\eta\), the number \(\eta\) \emph{cannot} be divisible by \(\mathfrak{p}^e\), which was to be proved. The same theorem can obviously also be stated this way: \emph{Every principal ideal \(\mathfrak{i}(\mu)\) is the least common multiple of all the powers of simple ideals that divide \(\mu\).} First, it follows that:

\emph{Every prime ideal \(\mathfrak{p}\) is a simple ideal.} Let \(\mu\) be any nonzero number in \(\mathfrak{p}\). Then \(\mathfrak{p}\) must (by 3) divide one of the powers of simple ideals whose least common multiple is \(\mathfrak{i}(\mu)\); hence \(\mathfrak{p}\) itself is (by 4) a simple ideal. — From now on, therefore, we speak only of prime ideals, no longer of simple ideals.

\emph{If all the powers of prime ideals that divide an ideal \(\mathfrak{m}\) also divide a number \(\eta\), then \(\eta\) is divisible by \(\mathfrak{m}\).} If \(\eta\) is \emph{not} divisible by \(\mathfrak{m}\), then (by 3) there is a number \(\nu\) divisible by \(\eta\) such that all the roots \(\pi\) of the congruence \(\nu\pi\equiv 0\Mod{\mathfrak{m}}\) form a prime ideal \(\mathfrak{p}\); if \(\mathfrak{p}^e\) is the highest power of \(\mathfrak{p}\) that divides \(\mathfrak{m}\), then there is a number \(\mu\) in \(\mathfrak{m}\) not divisible by \(\mathfrak{p}^{e+1}\), and the ideal \(\mathfrak{r}\) consisting of all the roots \(\varrho\) of the congruence \(\nu\varrho\equiv 0\Mod{\mu}\) is divisible by \(\mathfrak{p}\), since \(\nu\varrho\equiv 0\Mod{\mathfrak{m}}\). Now if \(\mathfrak{p}^e\), \(\mathfrak{p}'^{e'}\), \(\mathfrak{p}''^{e''}\ldots\) are all the highest powers of distinct prime ideals \(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\) that divide \(\mu\), then by the main theorem above \(\mathfrak{r}\) consists of all the common roots \(\varrho\) of the congruences \(\nu\varrho\equiv 0\Mod{\mathfrak{p}^e}\), \(\nu\varrho\equiv 0\Mod{\mathfrak{p}'^{e'}}\), \(\nu\varrho\equiv 0\Mod{\mathfrak{p}''^{e''}}\) and so on, that is, \(\mathfrak{r}\) is the least common multiple of the ideals \(\mathfrak{q}\), \(\mathfrak{q}'\), \(\mathfrak{q}''\ldots\), each of which consists of the roots of the corresponding congruence. Now since the ideals \(\mathfrak{q}'\), \(\mathfrak{q}''\ldots\), as divisors of \(\mathfrak{p}'^{e'}\), \(\mathfrak{p}''^{e''}\ldots\), are not divisible by \(\mathfrak{p}\), while \(\mathfrak{r}\) is divisible by \(\mathfrak{p}\), it follows (by 3) that \(\mathfrak{q}\) too must be divisible by \(\mathfrak{p}\); consequently \(\mathfrak{p}^e\) cannot divide \(\nu\) (since otherwise \(\mathfrak{q}=\mathfrak{o}\) and would not be divisible by \(\mathfrak{p}\)), and since \(\nu\) is divisible by \(\eta\), the power \(\mathfrak{p}^e\) \emph{cannot} divide \(\eta\) either, which was to be proved.

This \emph{fundamental theorem} can obviously also be stated as follows: \emph{Every ideal is the least common multiple of all the powers of prime ideals that divide it.} It corresponds exactly \NFolio{V71}{459}to the fundamental theorem of rational number theory on the composition of numbers from primes (§ 8); for by this theorem every ideal \(\mathfrak{m}\) is \emph{completely determined} as soon as the highest powers \(\mathfrak{p}^e\), \(\mathfrak{p}'^{e'}\), \(\mathfrak{p}''^{e''}\ldots\) of prime ideals dividing \(\mathfrak{m}\) are given; it also gives the following theorem at once: \emph{An ideal \(\mathfrak{m}\) is divisible by an ideal \(\mathfrak{d}\) if and only if all powers of prime ideals that divide \(\mathfrak{d}\) also divide \(\mathfrak{m}\).} This follows immediately from the concept of the least common multiple.

\emph{If \(\mathfrak{m}\) is the least common multiple of \(\mathfrak{p}^e\), \(\mathfrak{p}'^{e'}\), \(\mathfrak{p}''^{e''}\ldots\), where \(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\) are distinct prime ideals, then \(N(\mathfrak{m})=N(\mathfrak{p})^eN(\mathfrak{p}')^{e'}N(\mathfrak{p}'')^{e''}\ldots\).} There is always (by 4) a number \(\eta\) divisible by \(\mathfrak{p}^{e-1}\) but not by \(\mathfrak{a}=\mathfrak{p}^e\); the ideal \(\mathfrak{r}\) consisting of all the roots \(\varrho\) of the congruence \(\eta\varrho\equiv 0\Mod{\mathfrak{a}}\) is different from \(\mathfrak{o}\) (since it does not contain the number \(1\)) and is a divisor of \(\mathfrak{p}\) (by 4), hence identical to \(\mathfrak{p}\); since, further, the greatest common divisor \(\mathfrak{d}\) of the ideals \(\mathfrak{a}=\mathfrak{p}^e\) and \(\mathfrak{i}(\eta)\) comes out \(=\mathfrak{p}^{e-1}\) by the fundamental theorem just proved, it follows (from 2) that \(N(\mathfrak{a})=N(\mathfrak{r})N(\mathfrak{d})\), that is, \(N(\mathfrak{p}^e)=N(\mathfrak{p})N(\mathfrak{p}^{e-1})\), and from this in general \(N(\mathfrak{p}^e)=N(\mathfrak{p})^e\). — Now (by the definition in 2) the least common multiple \(\mathfrak{m}\) of the ideals \(\mathfrak{p}^e\), \(\mathfrak{p}'^{e'}\), \(\mathfrak{p}''^{e''}\ldots\) is also the least common multiple of the ideals \(\mathfrak{a}=\mathfrak{p}^e\) and \(\mathfrak{b}\), where \(\mathfrak{b}\) is the least common multiple of the ideals \(\mathfrak{p}'^{e'}\), \(\mathfrak{p}''^{e''}\ldots\); since, further, (by the fundamental theorem) \(\mathfrak{o}\) is the greatest common divisor of \(\mathfrak{a}\) and \(\mathfrak{b}\), it follows (from 2) that \(N(\mathfrak{m})=N(\mathfrak{a})N(\mathfrak{b})\), that is, \(N(\mathfrak{m})=N(\mathfrak{p})^eN(\mathfrak{b})\), and from this the theorem to be proved obviously follows.

6. If we multiply all the numbers of an ideal \(\mathfrak{a}\) by all the numbers of an ideal \(\mathfrak{b}\), these products and their sums form an ideal divisible by \(\mathfrak{a}\) and \(\mathfrak{b}\), which will be called the \emph{product of the factors \(\mathfrak{a}\) and \(\mathfrak{b}\)} and denoted by \(\mathfrak{a}\mathfrak{b}\). It is immediately obvious from this definition that \(\mathfrak{a}\mathfrak{o}=\mathfrak{a}\), \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\), and further that \((\mathfrak{a}\mathfrak{b})\mathfrak{c}=\mathfrak{a}(\mathfrak{b}\mathfrak{c})\) (cf. §§ 1, 2, 147). We also have the following theorem:

\emph{If \(\mathfrak{p}^a\) and \(\mathfrak{p}^b\) are the highest powers of the prime ideal \(\mathfrak{p}\) that divide \(\mathfrak{a}\) and \(\mathfrak{b}\), respectively, then \(\mathfrak{p}^{a+b}\) is the highest power of \(\mathfrak{p}\) that divides \(\mathfrak{a}\mathfrak{b}\); and \(N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\).}

For it follows directly from the definition (using 4) that \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{p}^{a+b}\); since, further, there is a number \(\alpha\) in \(\mathfrak{a}\) not divisible by \(\mathfrak{p}^{a+1}\) and a \NFolio{V71}{460}number \(\beta\) in \(\mathfrak{b}\) not divisible by \(\mathfrak{p}^{b+1}\), there is a number \(\alpha\beta\) in \(\mathfrak{a}\mathfrak{b}\) not divisible by \(\mathfrak{p}^{a+b+1}\), which proves the first part of the theorem. So if \(\mathfrak{a}\) is the least common multiple of the powers \(\mathfrak{p}^a\), \(\mathfrak{p}'^{a'}\), \(\mathfrak{p}''^{a''}\ldots\) of the distinct prime ideals \(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\), and \(\mathfrak{b}\) is the least common multiple of the powers \(\mathfrak{p}^b\), \(\mathfrak{p}'^{b'}\), \(\mathfrak{p}''^{b''}\ldots\), then \(\mathfrak{a}\mathfrak{b}\) is the least common multiple of the powers \(\mathfrak{p}^{a+b}\), \(\mathfrak{p}'^{a'+b'}\), \(\mathfrak{p}''^{a''+b''}\ldots\), from which (using 5) the second part of the theorem also follows.

Since this theorem also gives \(\mathfrak{p}^a\mathfrak{p}^b=\mathfrak{p}^{a+b}\), the terminology and notation chosen above (in 4) are justified. Further, if \(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\) are distinct prime ideals, then \(\mathfrak{p}^a\mathfrak{p}'^{a'}\mathfrak{p}''^{a''}\ldots\) is the least common multiple of the powers \(\mathfrak{p}^a\), \(\mathfrak{p}'^{a'}\), \(\mathfrak{p}''^{a''}\ldots\). It is also obvious that the concept of a power can be extended to every ideal \(\mathfrak{a}\) by the definition \(\mathfrak{a}^{r+1}=\mathfrak{a}\mathfrak{a}^r\). Finally, if \(\mathfrak{a}\) is \emph{divisible} by \(\mathfrak{d}\), there is always one and only one ideal \(\mathfrak{r}\) such that \(\mathfrak{a}=\mathfrak{r}\mathfrak{d}\); for if \(\mathfrak{p}^a\) and \(\mathfrak{p}^d\) are the highest powers of a prime ideal \(\mathfrak{p}\) that divide \(\mathfrak{a}\) and \(\mathfrak{d}\), respectively, then \(d\leqq a\), and \(\mathfrak{r}\) is the product of all the powers \(\mathfrak{p}^{a-d}\). In light of this, it is easy to see that the earlier theorems (in 2) can now be stated more simply.

7. We now call \(\mathfrak{a}\) and \(\mathfrak{b}\) \emph{relatively prime ideals} if their greatest common divisor is \(=\mathfrak{o}\); likewise, \(\eta\) will be called \emph{relatively prime to the ideal} \(\mathfrak{a}\) if \(\mathfrak{a}\) and \(\mathfrak{i}(\eta)\) are relatively prime ideals. It is then obvious that the theorems of rational number theory about relatively prime numbers can easily be carried over to the theory of ideals; but here we will be content to prove the following important theorem (cf. § 25):

\emph{If \(\mathfrak{a}\) and \(\mathfrak{b}\) are relatively prime ideals, and \(\mu\) and \(\nu\) are two given numbers, then there is always one and only one class of numbers \(\eta\Mod{\mathfrak{a}\mathfrak{b}}\) satisfying the conditions \(\eta\equiv\mu\Mod{\mathfrak{a}}\), \(\eta\equiv\nu\Mod{\mathfrak{b}}\).} For if \(\mu\), \(\nu\), \(\eta\) run through complete systems of residues for the three moduli \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{a}\mathfrak{b}\), respectively, then to every number \(\eta\) there corresponds one and only one combination \(\mu\), \(\nu\) such that \(\mu\equiv\eta\Mod{\mathfrak{a}}\), \(\nu\equiv\eta\Mod{\mathfrak{b}}\); further, if one and the same combination \(\mu\), \(\nu\) corresponded to two different numbers \(\eta\), \(\eta'\) of the system of residues for the modulus \(\mathfrak{a}\mathfrak{b}\), then \(\eta-\eta'\) would be divisible by both \(\mathfrak{a}\) and \(\mathfrak{b}\), and so also by \(\mathfrak{a}\mathfrak{b}\) (since \(\mathfrak{a}\) and \(\mathfrak{b}\) are relatively prime ideals); hence \(\eta\equiv\eta'\Mod{\mathfrak{a}\mathfrak{b}}\), contrary to the assumption. So when \(\eta\) runs through all its values, whose number is \(=N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\), we get just as many \emph{different} combinations \(\mu\), \(\nu\); and since exactly that many different \NFolio{V71}{461}combinations \(\mu\), \(\nu\) actually exist, conversely every combination \(\mu\), \(\nu\) must correspond to a number \(\eta\), which was to be proved.

If \(\psi(\mathfrak{a})\) is the number of numbers incongruent \(\Mod{\mathfrak{a}}\) and relatively prime to \(\mathfrak{a}\), then \(\psi(\mathfrak{a}\mathfrak{b})=\psi(\mathfrak{a})\psi(\mathfrak{b})\) when \(\mathfrak{a}\) and \(\mathfrak{b}\) are relatively prime ideals. Further, if \(\mathfrak{p}\) is a prime ideal and \(e\geqq 1\), then \(\psi(\mathfrak{p}^e)=N(\mathfrak{p}^e)-N(\mathfrak{p}^{e-1})=N(\mathfrak{p})^{e-1}(N(\mathfrak{p})-1)\); for if \(\delta\) runs through all the \(r\) numbers divisible by \(\mathfrak{p}\) and incongruent modulo \(\mathfrak{p}^e\), and \(\gamma\) through a complete system of residues \(\Mod{\mathfrak{p}}\), then the numbers \(\gamma+\delta\) form (by 2) a complete system of residues \(\Mod{\mathfrak{p}^e}\), and \(N(\mathfrak{p}^e)=rN(\mathfrak{p})\), so \(r=N(\mathfrak{p}^{e-1})\); but such a number \(\gamma+\delta\) is relatively prime to \(\mathfrak{p}^e\) if and only if \(\gamma\) is not \(\equiv 0\Mod{\mathfrak{p}}\), so the number of numbers \(\gamma+\delta\) relatively prime to \(\mathfrak{p}^e\) is equal to \(r(N(\mathfrak{p})-1)\), which was to be proved.

If \(\mathfrak{p}\) is a prime ideal, there is always (by 4) a number \(\lambda\) divisible by \(\mathfrak{p}\) but not by \(\mathfrak{p}^2\), and hence a number \(\lambda^e\) divisible by \(\mathfrak{p}^e\) but not by \(\mathfrak{p}^{e+1}\). Now if \(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\) are distinct prime ideals, and \(\lambda'\), \(\lambda''\ldots\) have the same meaning for \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\) as \(\lambda\) has for \(\mathfrak{p}\), then, given exponents \(e\), \(e'\), \(e''\ldots\), there is always a number \(\eta\) satisfying the simultaneous congruences
\[\begin{gathered}\eta\equiv\lambda^e\Mod{\mathfrak{p}^{e+1}},\quad\eta\equiv\lambda'^{e'}\Mod{\mathfrak{p}'^{e'+1}},\\ \eta\equiv\lambda''^{e''}\Mod{\mathfrak{p}''^{e''+1}}\ldots,\end{gathered}\]
since the moduli are relatively prime ideals. Then obviously \(\mathfrak{i}(\eta)=\mathfrak{m}\mathfrak{p}^e\mathfrak{p}'^{e'}\mathfrak{p}''^{e''}\ldots\), and the ideal \(\mathfrak{m}\) is not divisible by any of the prime ideals \(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\). From this we get the following theorem at once:

\emph{If \(\mathfrak{a}\) and \(\mathfrak{b}\) are any two ideals, there is always an ideal \(\mathfrak{m}\) relatively prime to \(\mathfrak{b}\) such that \(\mathfrak{a}\mathfrak{m}\) is a principal ideal.} For let \(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\) be all the distinct prime ideals dividing \(\mathfrak{a}\mathfrak{b}\), and let \(\mathfrak{a}=\mathfrak{p}^e\mathfrak{p}'^{e'}\mathfrak{p}''^{e''}\ldots\) (where the exponents \(e\), \(e'\), \(e''\ldots\) may also be \(=0\)). Then, as we have just shown, there is a principal ideal \(\mathfrak{i}(\eta)=\mathfrak{a}\mathfrak{m}\) divisible by \(\mathfrak{a}\) such that \(\mathfrak{b}\) and \(\mathfrak{m}\) are relatively prime ideals.

It also follows that every ideal \(\mathfrak{a}\) that is not a principal ideal can always be regarded as the greatest common divisor of \emph{two} principal ideals; for however we choose a principal ideal \(\mathfrak{i}(\eta')=\mathfrak{a}\mathfrak{b}\) divisible by \(\mathfrak{a}\), we can always choose a second one \(\mathfrak{i}(\eta)=\mathfrak{a}\mathfrak{m}\) so that \(\mathfrak{b}\) and \(\mathfrak{m}\) are relatively \NFolio{V71}{462}prime ideals; all the numbers of the ideal \(\mathfrak{a}\) then have the form \(\eta\omega+\eta'\omega'\), where \(\omega\), \(\omega'\) run through all the numbers in \(\mathfrak{o}\).

\Head{\SecMark{V71-s164}{§ 164}§. 164.}
We now turn to dividing the ideals of the field \(\Omega\) into \emph{classes}, taking the following as our starting point.

1. The system \(E\) of all principal ideals has the following fundamental properties\Fn{But these three properties are not characteristic of the system \(E\) of principal ideals; other systems have them too, and then the same laws of classification must hold for them. If, for example, there is no unit in \(\Omega\) whose norm is \(=-1\), and we include an ideal \(\mathfrak{i}(\eta)\) in the system \(E\) only when \(N(\eta)\) is \emph{positive}, then this system \(E\) also has the same three properties (cf. \emph{Kronecker: Ueber die Classenanzahl der aus Wurzeln der Einheit gebildeten complexen Zahlen;} Monatsber. d. Berliner Ak. July 23, 1863). We could likewise include in \(E\) all the ideals of a whole \emph{group} of classes, for example, all those belonging to the principal genus.}.

I. \emph{Every product of two ideals in \(E\) is again an ideal in \(E\).} For \(\mathfrak{i}(\eta)\mathfrak{i}(\eta')=\mathfrak{i}(\eta\eta')\).

II. \emph{If \(\mathfrak{e}\) and \(\mathfrak{e}\mathfrak{e}'\) are ideals in \(E\), then \(\mathfrak{e}'\) is also an ideal in \(E\).} For if \(\mathfrak{e}=\mathfrak{i}(\eta)\) and \(\mathfrak{e}\mathfrak{e}'=\mathfrak{i}(\eta'')\), then \(\eta''\) is divisible by \(\eta\), so \(\eta''=\eta\eta'\), from which \(\mathfrak{e}'=\mathfrak{i}(\eta')\) follows.

III. \emph{If \(\mathfrak{a}\) is an arbitrary ideal, there is always an ideal \(\mathfrak{m}\) such that \(\mathfrak{a}\mathfrak{m}\) is an ideal in \(E\).} For let \(\eta\) be any nonzero number in \(\mathfrak{a}\). Then the ideal \(\mathfrak{e}=\mathfrak{i}(\eta)\) is divisible by \(\mathfrak{a}\), so there is (by \Go{en-V71-s163}{§ 163}, 6 or 7) an ideal \(\mathfrak{m}\) satisfying the condition \(\mathfrak{a}\mathfrak{m}=\mathfrak{e}\).

We now call two ideals \(\mathfrak{a}\), \(\mathfrak{a}'\) \emph{equivalent} if there is an ideal \(\mathfrak{m}\) such that both products \(\mathfrak{a}\mathfrak{m}\) and \(\mathfrak{a}'\mathfrak{m}\) belong to the system \(E\)\Fn{This definition can obviously also be replaced by the following: two ideals \(\mathfrak{a}\), \(\mathfrak{a}'\) are called equivalent if there are two ideals \(\mathfrak{e}\), \(\mathfrak{e}'\) in \(E\) satisfying the condition \(\mathfrak{a}\mathfrak{e}'=\mathfrak{a}'\mathfrak{e}\).}. If, further, \(\mathfrak{a}'\) and \(\mathfrak{a}''\) are equivalent, so that there is an ideal \(\mathfrak{m}'\) such that \(\mathfrak{a}'\mathfrak{m}'\) and \(\mathfrak{a}''\mathfrak{m}'\) are ideals in \(E\), then on setting \(\mathfrak{a}'\mathfrak{m}\mathfrak{m}'=\mathfrak{m}''\) we find that the products \(\mathfrak{a}\mathfrak{m}''=(\mathfrak{a}\mathfrak{m})(\mathfrak{a}'\mathfrak{m}')\) and \(\mathfrak{a}''\mathfrak{m}''=(\mathfrak{a}'\mathfrak{m})(\mathfrak{a}''\mathfrak{m}')\) also belong to the system \(E\) (by I), that is, the \NFolio{V71}{463}ideals \(\mathfrak{a}\) and \(\mathfrak{a}''\) equivalent to the ideal \(\mathfrak{a}'\) are also equivalent to each other. This alone already shows that all ideals can be divided into classes: a \emph{class} is the collection of all ideals equivalent to a particular ideal.

The system \(E\) itself forms such a class. For if \(\mathfrak{e}\), \(\mathfrak{e}'\), \(\mathfrak{e}''\) belong to this system, then (by I) the same holds for the products \(\mathfrak{e}\mathfrak{e}''\) and \(\mathfrak{e}'\mathfrak{e}''\), that is, \(\mathfrak{e}\) and \(\mathfrak{e}'\) are equivalent and hence belong to one and the same class. Conversely, if \(\mathfrak{e}\) and \(\mathfrak{e}'\) are equivalent and \(\mathfrak{e}\) belongs to the system \(E\), the same holds for \(\mathfrak{e}'\); for if \(\mathfrak{e}\), \(\mathfrak{e}\mathfrak{e}''\), \(\mathfrak{e}'\mathfrak{e}''\) are ideals in \(E\), then (by II) \(\mathfrak{e}''\) belongs to the system \(E\) as well, and hence so does \(\mathfrak{e}'\). This class \(E\) will be called the \emph{principal class}.

Now if \(\mathfrak{a}\) runs through all the ideals of a class \(A\) and \(\mathfrak{b}\) through all the ideals of a class \(B\), then all the products \(\mathfrak{a}\mathfrak{b}\) belong to one and the same class, which will be called \emph{composed of \(A\) and \(B\)} and denoted by \(AB\); for if \(\mathfrak{a}\mathfrak{m}\), \(\mathfrak{a}'\mathfrak{m}\), \(\mathfrak{b}\mathfrak{n}\), \(\mathfrak{b}'\mathfrak{n}\) belong to the principal class \(E\), then (by I) the same holds for \((\mathfrak{a}\mathfrak{b})(\mathfrak{m}\mathfrak{n})=(\mathfrak{a}\mathfrak{m})(\mathfrak{b}\mathfrak{n})\) and \((\mathfrak{a}'\mathfrak{b}')(\mathfrak{m}\mathfrak{n})=(\mathfrak{a}'\mathfrak{m})(\mathfrak{b}'\mathfrak{n})\). Obviously \(AB=BA\), \((AB)C=A(BC)\) and so on (cf. § 147).

If \(\mathfrak{a}\) is an arbitrary ideal and \(\mathfrak{e}\) an ideal in \(E\), then \(\mathfrak{a}\) and \(\mathfrak{a}\mathfrak{e}\) are equivalent; for if \(\mathfrak{a}\mathfrak{m}\) belongs to the system \(E\), the same holds for \((\mathfrak{a}\mathfrak{e})\mathfrak{m}=(\mathfrak{a}\mathfrak{m})\mathfrak{e}\). It follows that \(AE=A\) (cf. § 148, 1).

Further, since every given ideal \(\mathfrak{a}\) can (by III) be turned into an ideal of the principal class \(E\) by multiplying it by an ideal \(\mathfrak{m}\), each given class \(A\) also has an \emph{opposite} class \(M\) (or \(A^{-1}\)) such that \(AM=E\), and there is only one, because \(AM'=E\) also gives \(AM'M=EM\), that is, \(M'=M\). In general it follows from this that \(AB=AC\) always gives \(B=C\) (cf. § 148, 2).

2. That the number of all ideal classes is \emph{finite} rests on a deeper property of the system \(E\) of all principal ideals; we will now discuss this property. If the integers \(\omega_1\), \(\omega_2\ldots\omega_n\) form a fundamental sequence (or any basis) of the field \(\Omega\), and if we set (as in \Go{en-V71-s159}{§ 159}) \(\omega=\sum h_\iota\omega_\iota\), \(H=N(\omega)\), then \(H\) is a homogeneous function of degree \(n\) in the coordinates \(h_\iota\) with rational \emph{integer} coefficients; if now \(s\) is the sum of the absolute values of these coefficients, then the following theorem holds:

\emph{If \(\mathfrak{a}\) is any ideal, there is always a principal ideal divisible by \(\mathfrak{a}\) whose norm is \(\leqq sN(\mathfrak{a})\).} Give each of the \(n\) coordinates \(h_\iota\) all \((k+1)\) values \(0\), \(1\), \(2\ldots k\), where \(k\leqq\sqrt[n]{N(\mathfrak{a})}<k+1\); \NFolio{V71}{464}since the number \((k+1)^n\) of integers \(\omega\) that result is greater than \(N(\mathfrak{a})\), two different ones must be congruent to each other \(\Mod{\mathfrak{a}}\); their difference \(\eta\) is then a nonzero number divisible by \(\mathfrak{a}\), and since the absolute values of its coordinates do not exceed \(k\), the absolute value of \(N(\eta)\) is \(\leqq sk^n\leqq sN(\mathfrak{a})\); the principal ideal \(\mathfrak{i}(\eta)\) therefore has the required property. The same theorem can obviously also be stated this way: \emph{Every ideal \(\mathfrak{a}\) can be turned into a principal ideal by multiplying it by an ideal \(\mathfrak{m}\) whose norm is \(\leqq s\).}

To this we add the following observation. As \(\varrho\) runs through a complete system of residues \(\Mod{\mathfrak{m}}\), the number \(1+\varrho\) also takes only incongruent values, from which it follows easily by addition that the number \(m=N(\mathfrak{m})\) is divisible by \(\mathfrak{m}\), so that \(\mathfrak{m}\) is a divisor of the principal ideal \(\mathfrak{i}(m)\). Now since every ideal has only a finite number of divisors (\Go{en-V71-s163}{§ 163}, 2), there are also only finitely many ideals \(\mathfrak{m}\) whose norms have a given value \(m\), and hence only finitely many ideals \(\mathfrak{m}\) whose norms do not exceed a given value \(s\). By the preceding theorem there are therefore \emph{finitely} many ideals \(\mathfrak{m}\) such that any ideal \(\mathfrak{a}\) can be turned into a principal ideal by multiplying it by one of these ideals \(\mathfrak{m}\); this important addition to property III of the system \(E\) can obviously also be put this way: \emph{The number of ideal classes, that is, the number of inequivalent ideals, is finite.}

3. It is now obvious that all the theorems on periods or on groups of classes of quadratic forms (§ 149) can be carried over directly to our ideal classes. We single out just this one consequence:

\emph{Every ideal can be turned into a principal ideal by raising it to a power.} Thus if \(\mathfrak{a}\) is an ideal, there is always a positive rational integer exponent \(m\) (a divisor of the number of classes) such that \(\mathfrak{a}^m\) is a principal ideal \(\mathfrak{i}(\eta)\); now if \(\alpha\) is any number in the ideal \(\mathfrak{a}\), then \(\alpha^m\) is divisible by \(\eta\), so \(\alpha\) is divisible by the integer \(\sqrt[m]{\eta}\) (\Go{en-V71-s160}{§ 160}, 3). If \(\mathfrak{p}^e\) is the highest power of a prime ideal \(\mathfrak{p}\) that divides \(\mathfrak{a}\), then \(me\) is the exponent of the highest power of \(\mathfrak{p}\) that divides \(\eta\); it follows easily from this that conversely every number \(\alpha\) in \(\mathfrak{o}\) divisible by \(\sqrt[m]{\eta}\) belongs to the ideal \(\mathfrak{a}\); for since \NFolio{V71}{465}\(\alpha^m\) is divisible by \(\eta\), if \(\mathfrak{p}^a\) is the highest power of \(\mathfrak{p}\) dividing \(\alpha\), we have \(ma\geqq me\), so \(a\geqq e\), and hence \(\mathfrak{p}^e\) also divides \(\alpha\) (\Go{en-V71-s163}{§ 163}, 5). \emph{The ideal \(\mathfrak{a}\) therefore consists of all the numbers in \(\mathfrak{o}\) divisible by \(\sqrt[m]{\eta}\).}

An immediate consequence of what precedes is the important theorem: \emph{Any two integers \(\mu\), \(\nu\) have a greatest common divisor \(\delta\) such that the quotients \(\mu:\delta\), \(\nu:\delta\) are relatively prime.} For if we form, in any field \(\Omega\) to which both numbers \(\mu\), \(\nu\) belong, the greatest common divisor \(\mathfrak{a}\) of the two principal ideals \(\mathfrak{i}(\mu)\), \(\mathfrak{i}(\nu)\), then, if \(\mathfrak{a}^m=\mathfrak{i}(\eta)\), the number \(\sqrt[m]{\eta}=\delta\) is such a greatest common divisor of \(\mu\), \(\nu\); of course there are infinitely many such numbers \(\delta\), but they are not essentially different (\Go{en-V71-s160}{§ 160}, 6).

We must leave aside here the further development of our theory of ideals, such as the study of the connection between the ideals of two different fields.

\Head{\SecMark{V71-s165}{§ 165}§. 165.}
The theory of ideals of a field \(\Omega\) is directly connected with the theory of the \emph{decomposable forms} corresponding to the same field; here we will confine ourselves to outlining this connection.

1. If \(F\) is a product of \(n\) homogeneous linear functions \(f_1\), \(f_2\ldots f_n\) of \(n\) variables \(h_1\), \(h_2\ldots h_n\), we put
\[\left(\sum\pm\frac{\partial f_1}{\partial h_1}\frac{\partial f_2}{\partial h_2}\cdots\frac{\partial f_n}{\partial h_n}\right)^2=\Delta(F)\]
and call this square of the determinant the \emph{determinant} of the homogeneous decomposable function \(F\)\Fn{For quadratic forms this determinant is four times the determinant defined in § 53.}. From
\[\frac{\partial^2\log F}{\partial h_r\partial h_s}=-\sum\frac{\partial\log f_\iota}{\partial h_r}\frac{\partial\log f_\iota}{\partial h_s}\]
we get the equation
\[F^2\sum\pm\frac{\partial^2\log F}{\partial h_1^2}\cdots\frac{\partial^2\log F}{\partial h_n^2}=(-1)^n\Delta(F),\]
\NFolio{V71}{466}which can be written in various other forms, for example the following:
\[\begin{vmatrix} F & \frac{\partial F}{\partial h_1} & \cdots & \frac{\partial F}{\partial h_n} \\ \frac{\partial F}{\partial h_1} & \frac{\partial^2 F}{\partial h_1^2} & \cdots & \frac{\partial^2 F}{\partial h_1\partial h_n} \\ \hdotsfor{4} \\ \frac{\partial F}{\partial h_n} & \frac{\partial^2 F}{\partial h_n\partial h_1} & \cdots & \frac{\partial^2 F}{\partial h_n^2} \end{vmatrix}=(-1)^nF^{n-1}\Delta(F).\]
If all the coefficients of \(F\) are rational integers, we will also call their greatest common divisor \(t\) the \emph{divisor of the form \(F\)} (cf. § 61); since it is easy to show in general that the divisor of a product of arbitrary forms with rational integer coefficients is the product of the divisors of the individual forms\Fn{Cf. \emph{Gauss: D. A.} art. 42.}, it follows from the preceding equation that \(\Delta(F)\) is a rational integer divisible by \(t^2\).

2. From the definition of an ideal \(\mathfrak{a}\) (\Go{en-V71-s163}{§ 163}, 1) it follows (by \Go{en-V71-s161}{§ 161}) that all the numbers \(\alpha\) it contains have the form
\[\alpha=\sum x_\iota\alpha_\iota,\tag{1}\]
where \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) denote particular numbers of the ideal \(\mathfrak{a}\), while \(x_1\), \(x_2\ldots x_n\) may run through all rational integers. Now if the numbers \(\omega_1\), \(\omega_2\ldots\omega_n\) form a fixed fundamental sequence of the field \(\Omega\) (\Go{en-V71-s162}{§ 162}, 1), we will always put the \(n\) numbers
\[\alpha_r=\sum a_\iota^{(r)}\omega_\iota\tag{2}\]
that form a basis of the ideal \(\mathfrak{a}\) in such an order that their coordinates \(a_\iota^{(r)}\) have a \emph{positive} determinant
\[a=\sum\pm a_1'a_2''\ldots a_n^{(n)}=N(\mathfrak{a});\tag{3}\]
moreover, the discriminant, which is independent of the choice of basis, is given by
\[\Delta(\alpha_1,\alpha_2\ldots\alpha_n)=a^2\Delta(\Omega).\tag{4}\]

For the numbers \(\alpha\) actually to form an ideal, it is necessary and sufficient that all the products \(\alpha_\iota\omega_{\iota'}\) again be numbers in \(\mathfrak{a}\); hence we have \NFolio{V71}{467}\[\alpha\omega_r=\sum X_r^{(\iota)}\alpha_\iota=\sum X_r^{(\iota)}a_{\iota'}^{(\iota)}\omega_{\iota'},\tag{5}\]
where the \(n^2\) quantities \(X_r^{(\iota)}\) are homogeneous linear functions of the variables \(x_1\), \(x_2\ldots x_n\) with rational integer coefficients, and from this it follows that
\[N(\alpha)=aX,\tag{6}\]
where the determinant
\[X=\sum\pm X_1'X_2''\ldots X_n^{(n)}\tag{7}\]
is a homogeneous form of degree \(n\) in \(x_1\), \(x_2\ldots x_n\); its coefficients are rational integers, and we easily see that this form \(X\) is irreducible, since it is algebraically divisible by the linear function \(\alpha\) and hence also by all the functions conjugate to \(\alpha\) (cf. \Go{en-V71-s159}{§ 159}). From (4) and (6) we get its determinant:
\[\Delta(X)=\Delta(\Omega).\tag{8}\]

Further, if \(k\) is a given rational integer (other than zero), we can always give the variables \(x_\iota\) rational integer values such that \(X\) is relatively prime to \(k\). For we can multiply \(\mathfrak{a}\) by an ideal \(\mathfrak{m}\) relatively prime to \(\mathfrak{i}(k)\) to turn it into a principal ideal \(\mathfrak{i}(\alpha)=\mathfrak{a}\mathfrak{m}\) (\Go{en-V71-s163}{§ 163}, 7); now if \(\mathfrak{p}\) is any prime ideal dividing \(\mathfrak{m}\), and \(p\) is the rational prime divisible by \(\mathfrak{p}\) (\Go{en-V71-s163}{§ 163}, 3), then \(k\) cannot be divisible by \(p\), and since \(N(\mathfrak{m})\) is a product of powers of such primes \(p\) (\Go{en-V71-s163}{§ 163}, 5), \(N(\mathfrak{m})\) is relatively prime to \(k\). Now \(\alpha\) is contained in \(\mathfrak{a}\) and thus has the form (1), with the quantities \(x_\iota\) taking particular rational integer values, and \(N(\alpha)=aX\); since on the other hand \(\mathfrak{i}(\alpha)=\mathfrak{a}\mathfrak{m}\), so that \(N(\alpha)=\pm aN(\mathfrak{m})\) (\Go{en-V71-s163}{§ 163}, 6), it follows that \(X=\pm N(\mathfrak{m})\) is relatively prime to \(k\), which was to be proved (cf. § 93). It follows at once that \(X\) is a \emph{primitive} form, that is, that its coefficients have no common divisor.

If the field \(\Omega\) has no unit with norm \(=-1\), we will admit a principal ideal \(\mathfrak{i}(\eta)\) to the principal class \(E\) only if \(N(\eta)\) is positive; likewise, two ideals \(\mathfrak{a}\), \(\mathfrak{a}'\) are to be called equivalent and placed in the same class only if multiplying both by the same ideal \(\mathfrak{m}\) turns them into ideals of the principal class \(E\) (cf. \Go{en-V71-s164}{§ 164}, note). Now if the ideal \(\mathfrak{a}\) belongs to the class \(A\), it is clear that every positive value of the form \(X\) corresponding to \NFolio{V71}{468}rational integer values \(x_\iota\) is the norm of an ideal \(\mathfrak{m}\) belonging to the opposite class \(A^{-1}\), and conversely that the norm of every such ideal \(\mathfrak{m}\) can be \emph{represented} by the form \(X\).

If instead of the basis numbers \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) of the ideal we choose other basis numbers \(\beta_1\), \(\beta_2\ldots\beta_n\) that also meet the condition that the determinant formed from their coordinates is \emph{positive}, then
\[\beta_r=\sum c_{r,\iota}\alpha_\iota,\quad\sum\pm c_{1,1}c_{2,2}\ldots c_{n,n}=+1,\tag{9}\]
and the substitution
\[x_r=\sum c_{\iota,r}y_\iota,\tag{10}\]
whose coefficients \(c_{\iota,r}\) are rational integers, takes the form \(X\) \emph{corresponding} to the basis \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) into an \emph{equivalent} form \(Y\) corresponding to the new basis. Conversely, if \(Y\) is a form equivalent to \(X\), that is, if \(X\) goes over into \(Y\) under an integral substitution (10) with determinant \(=+1\), there is obviously a basis of the ideal \(\mathfrak{a}\) to which this form \(Y\) corresponds. To all bases of the same ideal \(\mathfrak{a}\) there thus corresponds a definite \emph{class of forms}, that is, a system of forms \(X\), \(Y\ldots\) such that any two of them are equivalent, and we will say that this class of forms corresponds to the ideal \(\mathfrak{a}\). Further, if \(\eta\) is an integer of positive norm, the \(n\) products \(\eta\alpha_\iota\) form a basis of the ideal \(\mathfrak{a}\mathfrak{i}(\eta)\), and it follows at once that the same class of forms also corresponds to all ideals equivalent to \(\mathfrak{a}\), and thus to an entire ideal class. We will not go into the question of how many ideal classes one and the same class of forms corresponds to.

3. If the numbers \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) form the basis of an ideal \(\mathfrak{a}\), and likewise the numbers \(\beta_1\), \(\beta_2\ldots\beta_n\) form the basis of an ideal \(\mathfrak{b}\), then the basis numbers \(\gamma_1\), \(\gamma_2\ldots\gamma_n\) of the product \(\mathfrak{c}=\mathfrak{a}\mathfrak{b}\) are related to those of the ideals \(\mathfrak{a}\), \(\mathfrak{b}\) by equations of the form
\[\alpha_r\beta_s=\sum p_\iota^{r,s}\gamma_\iota,\quad\gamma_r=\sum q_r^{\iota,\iota'}\alpha_\iota\beta_{\iota'},\tag{11}\]
where all the \(2n^3\) quantities \(p\) and \(q\) are rational integers; by substitution we get
\[\sum p_r^{\iota,\iota'}q_s^{\iota,\iota'}=1\text{ or }=0\tag{12}\]
according as \(r=s\) or not. If we write \(P\) for all the determinants of order \(n\) formed from the numbers \(p\), and \(Q\) for the corresponding \NFolio{V71}{469}determinants formed from the numbers \(q\), then by a familiar theorem it follows that
\[\sum PQ=1;\tag{13}\]
thus the determinants \(P\) have no common divisor. If we now introduce three systems of \(n\) variables each, \(x\), \(y\), \(z\), and put
\[\alpha=\sum x_\iota\alpha_\iota,\quad\beta=\sum y_\iota\beta_\iota,\quad\gamma=\sum z_\iota\gamma_\iota,\tag{14}\]
then
\[N(\alpha)=aX,\quad N(\beta)=bY,\quad N(\gamma)=cZ,\tag{15}\]
where \(X\), \(Y\), \(Z\) denote the forms belonging to \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), and
\[a=N(\mathfrak{a}),\quad b=N(\mathfrak{b}),\quad c=N(\mathfrak{c})=ab.\tag{16}\]
The following connection holds between these forms. If we put
\[\alpha\beta=\gamma,\tag{17}\]
the variables \(z\) become bilinear functions of the variables \(x\) and \(y\), namely
\[z_r=\sum p_r^{\iota,\iota'}x_\iota y_{\iota'},\tag{18}\]
and since at the same time \(N(\alpha)N(\beta)=N(\gamma)\), that is,
\[XY=Z,\tag{19}\]
this bilinear substitution takes the form \(Z\) into the product of the two forms \(X\), \(Y\), and we will say that the form \(Z\) is \emph{composed} of the two forms \(X\), \(Y\). There is a simple connection between these forms and the bilinear substitution; for since
\[\alpha\beta_r=\sum\frac{\partial z_\iota}{\partial y_r}\gamma_\iota,\quad\beta\alpha_r=\sum\frac{\partial z_\iota}{\partial x_r}\gamma_\iota,\tag{20}\]
by letting \(r\) run through the values \(1\), \(2\ldots n\), substituting for \(\Omega\) each of the \(n\) fields conjugate to \(\Omega\), and taking determinants, we get
\[X=\sum\pm\frac{\partial z_1}{\partial y_1}\cdots\frac{\partial z_n}{\partial y_n},\quad Y=\sum\pm\frac{\partial z_1}{\partial x_1}\cdots\frac{\partial z_n}{\partial x_n};\tag{21}\]
the forms \(X\), \(Y\) are therefore completely determined by the substitution (18). If we further denote by
\[\alpha'=\sum x_\iota'\alpha_\iota\tag{22}\]
the function adjoint to \(\alpha\) (\Go{en-V71-s159}{§ 159}, (8) and (38)), then
\[N(\alpha)=aX=\alpha\alpha',\tag{23}\]
and the \(n\) quantities \(x'\) are homogeneous functions of degree \((n-1)\) in the variables \(x\) with rational coefficients. Multiplying by \(\beta\), we get \NFolio{V71}{470}\[aX\sum y_\iota\beta_\iota=\gamma\alpha';\tag{24}\]
hence the \(n\) quantities
\[v_\iota=Xy_\iota\tag{25}\]
are bilinear functions of the variables \(x'\), \(z\) with rational coefficients; since, further,
\[a\sum\frac{\partial v_\iota}{\partial x_r'}\beta_\iota=\gamma\alpha_r,\tag{26}\]
we get, as before,
\[Z=a^{n-2}\sum\pm\frac{\partial v_1}{\partial x_1'}\cdots\frac{\partial v_n}{\partial x_n'}.\tag{27}\]
From this it follows that the form \(Z\) is also completely determined by the bilinear substitution (18); for if we denote by \(u_\iota^{(r)}\) the coefficient of the entry
\[\frac{\partial z_\iota}{\partial y_r}\text{ in }\sum\pm\frac{\partial z_1}{\partial y_1}\cdots\frac{\partial z_n}{\partial y_n},\]
then we also have
\[v_r=\sum u_\iota^{(r)}z_\iota,\tag{28}\]
and the \(n^2\) quantities \(u_\iota^{(r)}\), which are homogeneous functions of degree \((n-1)\) in the variables \(x\) with rational integer coefficients, can therefore be expressed as homogeneous \emph{linear} functions of the \(n\) quantities \(x'\). In place of the latter we can also introduce \(n\) linear functions of the \(n^2\) quantities \(u_\iota^{(r)}\) with rational integer coefficients, chosen so that, conversely, the \(n^2\) quantities \(u_\iota^{(r)}\) can also be expressed as linear functions of them with rational integer coefficients. But we cannot go any further into these properties of the bilinear substitutions that arise here.

4. The primitive forms \(X\) corresponding to all the ideals of the field \(\Omega\) and all having the same determinant \(\Delta(\Omega)\) are only a special case of the forms \(H\) corresponding to any basis \(\omega_1\), \(\omega_2\ldots\omega_n\) of the field \(\Omega\) (\Go{en-V71-s159}{§ 159}). To study these forms it is useful to extend the concept of an ideal to mean a system \(\mathfrak{a}\) of integers \(\alpha\) of the field \(\Omega\) that is closed under addition, subtraction, and multiplication, with the further condition that the system contain \(n\) independent numbers, or, what amounts to the same thing, that every number of the field can be turned into a number \(\alpha\) of the system \(\mathfrak{a}\) by multiplying it by a nonzero rational \NFolio{V71}{471}number. Congruences with respect to such an ideal \(\mathfrak{a}\) as module can be added, subtracted, and multiplied by any numbers of the ideal. Of particular importance, however, is the system of \emph{all} numbers by which such congruences can be multiplied, that is, all numbers that, when multiplied by any number of the ideal \(\mathfrak{a}\), give a number of the same ideal \(\mathfrak{a}\); we see at once that this system is itself an ideal containing the number \(1\). This ideal may be called the \emph{order of} \(\mathfrak{a}\) or a \emph{unit ideal}, since the theory of units set out by Dirichlet\Fn{Cf. § 141, note.} applies to the numbers it contains, and in what follows we will confine ourselves to presenting these principles of Dirichlet's and go no further into the general theory of ideals.

\Head{\SecMark{V71-s166}{§ 166}§. 166.}
We assume in what follows that the basis numbers \(\omega_1\), \(\omega_2\ldots\omega_n\) of the field \(\Omega\) are at the same time the basis numbers of an \emph{order} \(\mathfrak{o}\), that is, that the number \(1\) and all products \(\omega_\iota\omega_{\iota'}\) have \emph{integral} coordinates, from which it already follows that the basis numbers themselves are integers. The numbers in \(\mathfrak{o}\), that is, all numbers \(\omega=\sum h_\iota\omega_\iota\) whose coordinates \(h\) are rational integers, have the following properties.

1. \emph{If \(\omega\) is a number in \(\mathfrak{o}\), then the number \(\omega'\) adjoint to it also belongs to \(\mathfrak{o}\).}

For \(\omega\) satisfies an equation of degree \(n\) with rational integer coefficients, the last coefficient being \(=N(\omega)=\omega\omega'\), so on dividing by \(\omega\) we get an equation of the form
\[\omega'=c+c_1\omega+c_2\omega^2+\cdots,\]
where \(c\), \(c_1\), \(c_2\ldots\) are rational integers; hence \(\omega'\) belongs to \(\mathfrak{o}\).

2. To the \(n\) fields conjugate to \(\Omega\) there correspond just as many homogeneous linear functions \(\omega\) of the coordinates \(h\), and when the coordinates are integers their product \(N(\omega)\) is also \NFolio{V71}{472}a rational integer and hence \(\geqq1\) in absolute value, except when all the coordinates vanish. Either the \(n\) fields conjugate to \(\Omega\) contain only real numbers, or there also occur pairs of fields such that if one contains the imaginary number \(x+yi\), the conjugate number \(x-yi\) is found in the other. We will denote the number of these imaginary pairs by \(n-\nu\) and thus the number of real fields by \(2\nu-n\); then \(\nu\) is the total number of real fields and imaginary pairs. The two functions \(\omega\) corresponding to an imaginary pair have the form \(u+vi\) and \(u-vi\), where \(u\) and \(v\) are two homogeneous linear functions of the coordinates. These \(2(n-\nu)\) functions \(u\), \(v\) and the \((2\nu-n)\) functions \(\omega\) corresponding to the real fields form a system of \(n\) real functions, which we will denote collectively by \(w\) and whose functional determinant is
\[=(2i)^{\nu-n}\sqrt{\Delta(\omega_1,\omega_2\ldots\omega_n)},\]
and thus is nonzero, since the numbers \(\omega_1\), \(\omega_2\ldots\omega_n\) are independent of each other. Conversely, the variables \(h\) are therefore completely determined linear functions of the quantities \(w\); now if the latter range continuously over all real values smaller in absolute value than a given constant, the absolute values of the quantities \(h\) also stay below a corresponding constant, so that only finitely many numbers of the order \(\mathfrak{o}\) are produced in this way, perhaps none at all.

If, as usual, we take the modulus \(M(z)\) of a complex quantity \(z=x+yi\) to mean the positive square root of \((x^2+y^2)\), we can also state this result as follows: \emph{There are only finitely many numbers \(\omega\) in \(\mathfrak{o}\) for which the moduli of all the numbers conjugate to \(\omega\), and thus also the absolute values of the quantities \(w\), are smaller than a prescribed constant.}

3. We now divide the \(n\) fields, and thus the \(n\) functions \(\omega\) as well, into two sets at will, but so that each set contains at least one function and the two functions \(u\pm vi\) of any imaginary pair fall in one and the same set (so the case \(n=1\) must be excluded, as must the case \(n=2\) with negative fundamental number). If, further, \(c\) denotes the largest value that the sum of the moduli \(\sum M(\omega_\iota)\) takes in any of the \(n\) functions \(\omega\), the following theorem holds:

\NFolio{V71}{473}\emph{Given a positive value \(a\), however small, and a positive value \(b\), however large, there is in \(\mathfrak{o}\) a number \(\omega\) such that \(M(\omega)\) is \(<a\) in the first set and \(>b\) in the second, and \(N(\omega)\) is \(<(3c)^n\) in absolute value.}

If \(k\) is a fixed positive rational integer and we give each coordinate \(h\) one of the \((k+1)\) values \(0\), \(1\), \(2\ldots k\), then \(M(\omega)\leqq ck\) throughout, and the \(n\) values \(w\) lie between the limits \(\pm ck\). We first consider the \(r\) functions \(\omega\) or \(w\) belonging to the \emph{first} set; since \(n>r>0\) and \(k>0\), we also have
\[(k+1)^{\frac{n}{r}}>k^{\frac{n}{r}}+1,\]
and so we can choose a positive rational integer \(m\) such that
\[(k+1)^n>m^r>k^n;\]
if we now put, for short,
\[d=\frac{2ck}{m}<2ck^{1-\frac{n}{r}},\]
then by inserting the \((m-1)\) numbers
\[-ck+d,\quad-ck+2d\ldots-ck+(m-1)d\]
we divide the region of all real values between the limits \(\pm ck\) into \(m\) intervals of equal length \(d\), assigning each of these \((m-1)\) numbers itself at will to either of its two neighboring intervals. Now since each of the \(r\) values \(w\) from the first set belongs to one and only one of these \(m\) intervals, \(m^r\) is the number of different possible distributions of the \(r\) values \(w\) among these \(m\) intervals. Further, when each of the \(n\) coordinates \(h\) runs through all \((k+1)\) values \(0\), \(1\), \(2\ldots k\), we get \((k+1)^n\) such systems of \(r\) associated values \(w\); so, since \((k+1)^n>m^r\), at least two \emph{different} such systems of values must agree completely in how their values are distributed among the \(m\) intervals, so that any two values \(w'\), \(w''\) taken by one and the same function \(w\) in these two systems also belong to one and the same interval. Now if the system of \(r\) values \(w'\) is produced by the coordinates \(h_\iota'\), and the system of \(r\) values \(w''\) by the coordinates \(h_\iota''\), then the coordinates \(h_\iota=h_\iota'-h_\iota''\) give a system of \NFolio{V71}{474}\(r\) values \(w=w'-w''\) whose absolute values do not exceed \(d\). For these integral coordinates \(h_\iota\), which are \(\leqq k\) in absolute value and do not all vanish, we therefore have in the \emph{first} set
\[M(\omega)\leqq d\sqrt{2}<3ck^{1-\frac{n}{r}}.\]

If, further, \(P\) is the product of the \(r\) values \(\omega\) in the first set, and \(N(\omega)=PQ\), then \(M(P)<(3c)^rk^{r-n}\) and \(M(Q)\leqq(ck)^{n-r}\), so that in absolute value
\[N(\omega)<(3c)^n.\]

Finally, since \(N(\omega)\) is a nonzero rational integer, we have \(M(PQ)=M(P)M(Q)\geqq1\), and therefore \(M(Q)>(3c)^{-r}k^{n-r}\); now if \(\omega\) is one of the \((n-r)\) functions in the second set and \(Q=\omega\theta\), then \(M(\theta)\leqq(ck)^{n-r-1}\), and hence in the \emph{second} set
\[M(\omega)>(3c)^{1-n}k.\]

Clearly, however small \(a\) and however large \(b\) may be, we can always choose \(k\) large enough that \(M(\omega)\) is \(<a\) in the first set and \(>b\) in the second, while \(N(\omega)\) is \(<(3c)^n\) in absolute value; which was to be proved.

4. From the theorem just proved it follows, if we keep the same division into two sets, that we can construct an unending chain of successive nonzero numbers \(\omega\) in \(\mathfrak{o}\) whose norms are \(<(3c)^n\) and which have the further property that \(M(\omega)\) is smaller in the first set, and larger in the second, than the moduli of all the \emph{preceding} numbers \(\omega\) and of the numbers conjugate to them; for if \(a\) denotes the smallest and \(b\) the largest of all the moduli of the numbers \(\omega\) already formed and of the numbers conjugate to them, then by the theorem there is always another number \(\omega\) such that \(M(\omega)\) is \(<a\) in the first set and \(>b\) in the second, while \(N(\omega)\) is again \(<(3c)^n\) in absolute value; this new number \(\omega\) is therefore distinct both from zero and from all the preceding numbers \(\omega\). We now divide the numbers \(\omega\) in this chain into groups, placing two of them in the same group if and only if they have the same norm \(m\) and, in addition, the coordinates of their difference are all divisible by \(m\); since the norms \(m\) occurring here are rational integers \NFolio{V71}{475}and are \(<(3c)^n\) in absolute value, and since the coordinates of a number \(\omega\), considered by their residues \(\Mod{m}\), allow at most \((\pm m)^n\) different possibilities, only a \emph{finite} number of different groups can occur in this chain of numbers \(\omega\), and so, if the unending chain is carried far enough, a number \(\beta\) must appear in it that falls in the same group as an earlier number \(\alpha\). Then \(N(\alpha)=N(\beta)=\beta\beta'=m\), and \(\alpha=\beta+m\gamma=\beta(1+\gamma\beta')=\beta\varepsilon\), where \(\beta'\) (by 1) and \(\gamma\), and hence also \(\varepsilon=1+\gamma\beta'\), are numbers in \(\mathfrak{o}\); at the same time, since \(N(\alpha)=N(\beta)=N(\beta\varepsilon)\) is nonzero, we get \(N(\varepsilon)=1\), and from \(M(\alpha)=M(\beta)M(\varepsilon)\) it follows that \(M(\varepsilon)\) is \(>1\) in the first set and \(<1\) in the second. If in what follows we always mean by a \emph{unit} a number in \(\mathfrak{o}\) with norm \(=+1\), we have therefore reached the following result:

\emph{There is a unit such that the moduli of the numbers conjugate to it are \(>1\) in the first set and \(<1\) in the second.}

5. If we multiply together the two corresponding imaginary functions \(\omega=u\pm vi\) in each pair, these \((n-\nu)\) products \((u^2+v^2)\) and the \((2\nu-n)\) real functions \(\omega\) form a system of \(\nu\) real functions \(f'\), \(f''\ldots f^{(\nu)}\) of the coordinates, some quadratic and some linear; if we call the \emph{real} parts of their logarithms simply the (conjugate) \emph{logarithms of \(\omega\)}, we can also state the result just found as follows:

\emph{If we divide the \(\nu\) functions \(f\) into two sets at will, but so that each set contains at least one function, there is always a unit \(\varepsilon\) whose logarithms \(e'\), \(e''\ldots e^{(\nu)}\) are positive or negative according as they correspond to the first or the second set.}

Since the sum of the logarithms of a number \(\omega\) is the real part of the logarithm of \(N(\omega)\), the sum of the logarithms \(e'\), \(e''\ldots e^{(\nu)}\) of a unit \(\varepsilon\) is always \(=0\); hence if we take any \(\nu\) units \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_\nu\), the determinant formed from the corresponding \(\nu^2\) logarithms is
\[\sum\pm e_1'e_2''\ldots e_\nu^{(\nu)}=0;\]
but if we always leave out one of these logarithms, for example the last one \(e^{(\nu)}\), which corresponds to the function \(f^{(\nu)}\), then the following fundamental theorem holds:

\NFolio{V71}{476}\emph{There is always a system \(S\) of \((\nu-1)\) independent units, that is, units \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{\nu-1}\) such that the determinant formed from their logarithms}
\[L=\sum\pm e_1'e_2''\ldots e_{\nu-1}^{(\nu-1)}\]
\emph{has a positive and hence nonzero value.}

For if \(\nu=2\), we may put \(f'\) in the first set and \(f''\) in the second, and then the theorem above gives a unit \(\varepsilon\) for which the logarithm \(e'\) is positive (this essentially completes the theory of units for the case \(n=2\) that was not excluded; cf. § 142). But if \(\nu>2\) and \(m<\nu\), and we have already found \(m-1\) units \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{m-1}\) for which the determinant
\[\sum\pm e_1'e_2''\ldots e_{m-1}^{(m-1)}\]
has a positive value \(E^{(m)}\), we can use the same theorem to prove that there is a unit \(\varepsilon_m\) for which the determinant
\[\sum\pm e_1'e_2''\ldots e_{m-1}^{(m-1)}e_m^{(m)}\]
is also positive; if we expand it in the logarithms \(e_m'\), \(e_m''\ldots e_m^{(m)}\) of the new unit \(\varepsilon_m\), it takes the form
\[E'e_m'+E''e_m''+\cdots+E^{(m-1)}e_m^{(m-1)}+E^{(m)}e_m^{(m)},\]
where \(E^{(m)}\) is positive by assumption, while the other determinants \(E'\), \(E''\ldots E^{(m-1)}\) formed from the logarithms of \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{m-1}\) may be positive, negative, or even \(=0\). Now if, among the functions \(f'\), \(f''\ldots f^{(m)}\), we put in the first set all those to which positive values of \(E'\), \(E''\ldots E^{(m)}\) correspond, in any case including the function \(f^{(m)}\), while the others and the functions \(f^{(m+1)}\ldots f^{(\nu)}\), in any case including \(f^{(\nu)}\), fall into the second set, then the theorem above gives a unit \(\varepsilon_m\) whose logarithms \(e_m'\), \(e_m''\ldots e_m^{(\nu)}\) are positive or negative according as they correspond to the first or the second set; hence the sum above contains at least one positive term \(E^{(m)}e_m^{(m)}\), and the other terms are not negative, so that the sum itself takes a positive value, which was to be proved. In this way we can obviously proceed from \(m=2\) to \(m=\nu-1\) and in the end get the result stated in the theorem.

\NFolio{V71}{477}6. If we keep the notation used so far and let \(m_1\), \(m_2\ldots m_{\nu-1}\) run through all rational integers from \(-\infty\) to \(+\infty\), the corresponding numbers
\[\eta=\varepsilon_1^{m_1}\varepsilon_2^{m_2}\ldots\varepsilon_{\nu-1}^{m_{\nu-1}}\]
form a group \((S)\) of infinitely many units, closed under multiplication and division.

The question now is whether there are any units besides these units \(\eta\). If \(\varepsilon\) is an arbitrary unit whose logarithms are \(e'\), \(e''\ldots e^{(\nu)}\), then, since the determinant \(L\) is nonzero, there is always one and only one system of real quantities \(x_1\), \(x_2\ldots x_{\nu-1}\) satisfying the \(\nu\) equations
\[\begin{array}{l} e_1'x_1+e_2'x_2+\cdots+e_{\nu-1}'x_{\nu-1}=e' \\ \hdotsfor{1} \\ e_1^{(\nu)}x_1+e_2^{(\nu)}x_2+\cdots+e_{\nu-1}^{(\nu)}x_{\nu-1}=e^{(\nu)},\end{array}\]
the last of which follows from the others; we call these values \(x_1\), \(x_2\ldots x_{\nu-1}\) simply the \emph{exponents} of the unit \(\varepsilon\) with respect to the system \(S\) of \((\nu-1)\) independent units \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{\nu-1}\); the exponents of a product are clearly found by adding the corresponding exponents of the factors, and the exponents of a unit \(\eta\) from the group \((S)\) are rational integers \(m_1\), \(m_2\ldots m_{\nu-1}\). If the exponents of a unit \(\varepsilon\) are all \(<1\) and nonnegative, then \(\varepsilon\) is to be called a unit \emph{reduced} with respect to \(S\). First, it is clear that there are only a \emph{finite} number of such reduced units; for if, in the linear expressions on the left above, we let the quantities \(x_1\), \(x_2\ldots x_{\nu-1}\) run through all real values between \(0\) and \(1\), the values of these linear expressions stay smaller in absolute value than a finite constant depending on the coefficients, that is, on the system \(S\); the same therefore holds for the logarithms \(e'\), \(e''\ldots e^{(\nu)}\) of a reduced unit \(\varepsilon\), and hence the moduli of all numbers conjugate to \(\varepsilon\) are also smaller than a constant depending on \(S\), from which the assertion above follows at once (by 2).

Every unit \(\varepsilon\) can be expressed in one and only one way as a product of a reduced unit \(\varrho\) and a unit \(\eta\) from the group \((S)\). For if we are to have \(\varepsilon=\varrho\eta\), that is, if \(\varepsilon\eta^{-1}=\varrho\) is to be a reduced unit, then, with \(x_1\), \(x_2\ldots x_{\nu-1}\) denoting the exponents of \(\varepsilon\), the exponents \(m_1\), \NFolio{V71}{478}\(m_2\ldots m_{\nu-1}\) of the unit \(\eta\) belonging to the group \((S)\) must be rational integers such that the exponents of \(\varrho\), that is, the numbers \(x_1-m_1\), \(x_2-m_2\ldots x_{\nu-1}-m_{\nu-1}\), are all \(<1\) and nonnegative; this can always be achieved, and only by choosing each of \(m_1\), \(m_2\ldots m_{\nu-1}\) to be the greatest rational integer not exceeding the corresponding real value among \(x_1\), \(x_2\ldots x_{\nu-1}\) (cf. §§ 43, 44); thus \(\eta\), and hence also \(\varrho\), is completely determined.

If \(r\) is the number of distinct reduced units \(\varrho\) (including the number \(1\)), and \(\varepsilon\) is any unit, then \(\varepsilon^r\) is a unit belonging to the group \((S)\); for as \(\varrho\) runs through all the reduced units, each of the \(r\) products \(\varepsilon\varrho\) has the form \(\sigma\eta\), where \(\sigma\) is a reduced unit and \(\eta\) a unit from the group \((S)\), and \(\sigma\) must also run through all \(r\) reduced units, because from \(\varepsilon\varrho=\sigma\eta\) and \(\varepsilon\varrho'=\sigma\eta'\) it would also follow that \(\varrho'\eta=\varrho\eta'\), which, as shown above, can hold only if \(\varrho=\varrho'\); if we now multiply the \(r\) equations of the form \(\varepsilon\varrho=\sigma\eta\) and divide by the product of the \(r\) reduced units \(\varrho\) or \(\sigma\), it follows that \(\varepsilon^r\) is a product of \(r\) units of the group \((S)\) and hence is itself a unit of this group.

The exponents of \(\varepsilon^r\) are therefore always rational integers \(m_1\), \(m_2\ldots m_{\nu-1}\), and consequently the exponents of every unit \(\varepsilon\) are always \emph{rational} numbers with the common denominator \(r\). Now if \(\delta_1\), \(\delta_2\ldots\delta_{\nu-1}\) are arbitrary units whose logarithms are denoted by \(d\), it follows that their corresponding determinant is
\[=\sum\pm d_1'd_2''\ldots d_{\nu-1}^{(\nu-1)}=\frac{mL}{r^{\nu-1}},\]
where \(m\) denotes the determinant formed from the \((\nu-1)^2\) exponents of the units \(\delta_1^r\), \(\delta_2^r\ldots\delta_{\nu-1}^r\), and thus a rational \emph{integer}, which is nonzero if \(\delta_1\), \(\delta_2\ldots\delta_{\nu-1}\) also form a system of independent units. This has the important consequence that among all systems of \((\nu-1)\) independent units there must be one for which the absolute value of the corresponding determinant takes a \emph{minimum value}; for among all the nonzero rational integers \(m\) that occur here there must be one that is smallest in absolute value. Such a system of \((\nu-1)\) independent units is to be called a \emph{fundamental system}.

\NFolio{V71}{479}7. Let us now assume that the system \(S\) of \((\nu-1)\) independent units above is such a fundamental system and that \(L\) is therefore the minimum value just mentioned; it follows first that the exponents \(x_1\), \(x_2\ldots x_{\nu-1}\) of every unit \(\varepsilon\) reduced with respect to \(S\) are all \(=0\); for if, for example, \(x_1\) were nonzero, and thus positive and \(<1\), the determinant corresponding to the \((\nu-1)\) units \(\varepsilon\), \(\varepsilon_2\ldots\varepsilon_{\nu-1}\),
\[\sum\pm e'e_2''\ldots e_{\nu-1}^{(\nu-1)}=Lx_1,\]
would be nonzero and smaller than \(L\) in absolute value, contrary to our assumption. Further, since the exponents of a product of two units are found by adding the corresponding exponents of the two factors, the exponents of every product \(\varrho\varrho'=\varrho''\) of two reduced units \(\varrho\), \(\varrho'\) are all \(=0\), that is, such a product is again a reduced unit. It follows at once that the \(r\) reduced units \(\varrho\) are precisely the roots of the equation \(\varrho^r=1\); for as \(\varrho'\) runs through all the reduced units, so does \(\varrho''=\varrho\varrho'\); multiplying these \(r\) equations and dividing by the product of all the reduced units \(\varrho'\) or \(\varrho''\), we get \(\varrho^r=1\). Finally, since it has already been shown (in 6) that every unit \(\varepsilon\) has the form \(\varrho\eta\), where \(\varrho\) is a reduced unit and \(\eta\) a unit from the group \((S)\), we have now proved the following great theorem of Dirichlet:

\emph{If \(\nu\) denotes the total number of real fields and imaginary pairs among the fields conjugate to \(\Omega\), then in every order \(\mathfrak{o}\) there are always \((\nu-1)\) fundamental units such that, if we multiply and divide them by one another as often as we please and attach to the general product so formed, one at a time as a factor, certain special units \(\varrho\) finite in number, we represent all the units of the order, each just once; if \(r\) is the number of these special units \(\varrho\), they are the roots of the equation \(\varrho^r=1\).}

\NFolio{V71}{480}\Head{\SecMark{V71-s167}{§ 167}§. 167.}
The theorem just proved is, alongside the theory of ideals (\Go{en-V71-s163}{§ 163}), the most important foundation for the deeper study of the integers of the field \(\Omega\), and it is indispensable for actually finding the number of ideal classes by Dirichlet's principles. To do this, we find in two different ways the limit that the sum over all ideals \(\mathfrak{a}\),
\[\sum\frac{s-1}{N(\mathfrak{a})^s},\]
approaches as \((s-1)\) tends to zero through positive values. In the first approach we must specify exactly the system of all ideal norms \(N(\mathfrak{a})\), that is, for each positive rational integer \(m\) we must find the number \(\tau(m)\) of distinct ideals \(\mathfrak{a}\) whose norm is \(=m\); answering this question is the task of the theory of ideals. The sum then takes the form
\[(s-1)\sum\frac{\tau(m)}{m^s},\]
where \(m\) must run through all positive rational integers\Fn{In doing this we find that \(\tau(mm')=\tau(m)\tau(m')\) if \(m\), \(m'\) are relatively prime; hence \(\tau(m)\) is completely known if, for each rational prime \(p\), the decomposition of \(\mathfrak{i}(p)\) into prime ideals is known; the primes \(p\) thus fall into a finite number of different kinds, so that for all primes \(p\) of the same kind the same rule gives \(\tau(p^e)\). We can therefore transform the sum above in certain ways that apply to \emph{all} fields; these transformations take their simplest form for Galois number fields.}.

In the other approach we divide the sum above into partial sums, each containing all the terms corresponding to all the ideals \(\mathfrak{a}\) of one and the same class, and in \NFolio{V71}{481}carrying the investigation further we have chiefly to consider the following points.

If, in case \(\Omega\) has no unit of norm \(-1\), we admit an ideal \(\mathfrak{i}(\omega)\) to the principal class \(E\) only if \(H=N(\omega)\) is \emph{positive}, then we need consider only the integers \(\omega\) of positive norm, and if \(\alpha\) denotes a particular such number, \(\mathfrak{i}(\omega)\) is identical with \(\mathfrak{i}(\alpha)\) if and only if \(\omega=\varepsilon\alpha\) and \(\varepsilon\) is a unit of positive norm. Apart from the case of an imaginary quadratic field, every ideal of the principal class will therefore occur infinitely often, and what we need is to impose conditions on \(\omega\) such that each ideal \(\mathfrak{i}(\omega)\) appears just once or at least not infinitely often (cf. § 87). Keeping the notation of the preceding section and assuming that the order \(\mathfrak{o}\) includes all the integers of the field, we can do this as follows.

If we divide each of the \(\nu\) functions \(f'\), \(f''\ldots f^{(\nu)}\) by \(\sqrt[n]{H}\) or by \(\sqrt[n]{H^2}\) according as it is linear or quadratic, and denote by \(l'\), \(l''\ldots l^{(\nu)}\) the real parts of the logarithms of these \(\nu\) quotients, then \(l'+l''+\cdots+l^{(\nu)}=0\), and there is always one and only one system of real quantities \(x_1\), \(x_2\ldots x_{\nu-1}\) satisfying the equations
\[\begin{array}{l} e_1'x_1+e_2'x_2+\cdots+e_{\nu-1}'x_{\nu-1}=l' \\ \hdotsfor{1} \\ e_1^{(\nu)}x_1+e_2^{(\nu)}x_2+\cdots+e_{\nu-1}^{(\nu)}x_{\nu-1}=l^{(\nu)};\end{array}\]
if we call them simply the \emph{exponents of} \(\omega\) (cf. \Go{en-V71-s166}{§ 166}, 6), it is clear that the exponents of a product are found by adding the corresponding exponents of the factors. If we further call \(\omega\) a \emph{reduced} number when its exponents are all \(<1\) and nonnegative, and first let \(\varepsilon\) run through only the units \(\eta\) belonging to the group \((S)\), while \(\alpha\) denotes a given integer, we find that among all the products \(\omega=\eta\alpha\) there is one and only one reduced integer, and hence that among all the products \(\omega=\varepsilon\alpha\) there are exactly \(r\) reduced integers \(\omega\), where \(r\) again denotes the number of units reduced with respect to \(S\). Thus the partial sum for the principal class \(E\) is equal to
\[\frac{s-1}{r}\sum\frac{1}{N(\omega)^s}=\frac{s-1}{r}\sum\frac{1}{H^s},\]
\NFolio{V71}{482}where \(\omega\) must run through all reduced integers, that is, all integers \(\omega=\sum h_\iota\omega_\iota\) of positive norm \(H\) whose exponents satisfy the conditions
\[0\leqq x_1<1,\quad0\leqq x_2<1\ldots0\leqq x_{\nu-1}<1.\]

To find the limit \(g\) of this partial sum as \((s-1)\) tends to zero through positive values, we use the principles set out by Dirichlet. If \(t\) denotes a positive quantity growing beyond all bounds, \(T\) the number of norms \(H\) occurring here that are no greater than \(t\), and the quotient \(T:t\) approaches a finite limit \(k\), then (§ 118)
\[g=\frac{k}{r}.\]
To find the limit \(k\) of the quotient \(T:t\), we must generalize the geometric theorem Dirichlet used (§ 120) to the following principle, which follows directly from the concept of a multiple definite integral: If the \(n\) \emph{continuous} real variables \(h_\iota\) range over a finite region \(G\) of \(n\) dimensions, and if for an arbitrarily small positive quantity \(\delta\) we let \(T'\) denote the number of systems of values of the variables \(h_\iota\) belonging to the region \(G\) for which the \(n\) quotients \(h_\iota:\delta\) are \emph{rational integers}, then as \(\delta\) tends to zero we have
\[\lim(T'\delta^n)=\int dh_1dh_2\ldots dh_n,\]
where the \(n\)-fold integral is taken over the region \(G\). Now if we define the region \(G\) by the conditions above on the exponents \(x_1\), \(x_2\ldots x_{\nu-1}\) of \(\omega=\sum h_\iota\omega_\iota\) and by the condition
\[0<H\leqq1,\]
and bear in mind that the exponents of \(\omega\) depend only on the \emph{ratios} of the variables \(h_\iota\), while \(H\) is a homogeneous function of degree \(n\), it is immediately clear that \(T'\) is identical with \(T\) as soon as we take
\[\delta=\frac{1}{\sqrt[n]{t}};\]
for if we substitute \(h_\iota\sqrt[n]{t}=h_\iota:\delta\) for the rational integers \(h_\iota\), the condition \(0<H\leqq t\), which is satisfied by exactly \(T\) reduced \NFolio{V71}{483}integers \(\omega\), becomes \(0<H\leqq1\), while the conditions on the exponents remain unchanged. Since at the same time \(T'\delta^n=T:t\), it follows that the limit of the partial sum for the principal class \(E\) is
\[g=\frac{1}{r}\int dh_1dh_2\ldots dh_n.\]

To find the value of this integral, we introduce as new independent variables \(H\), \(x_1\), \(x_2\ldots x_{\nu-1}\) and the angles \(\varphi_1\), \(\varphi_2\ldots\varphi_{n-\nu}\) lying between the limits \(0\) and \(2\pi\), which correspond to the \((n-\nu)\) imaginary pairs \(u\pm vi\) conjugate to \(\omega\) in such a way that
\[u+vi=\sqrt{f}.e^{\varphi i},\quad f=u^2+v^2.\]
Each system of the original variables \(h_\iota\) corresponds to one and only one system of the new variables; conversely, if \(H\) is taken positive, each system of the new variables corresponds to \(2^{2\nu-n-1}\) distinct systems of the old variables \(h_\iota\); for the values of \(H\), \(x_1\), \(x_2\ldots x_{\nu-1}\) determine only the absolute values of the \((2\nu-n)\) real functions conjugate to \(\omega\), and since their product must be positive, we can give all but one of them either a positive or a negative sign; only in the case \(n=2\nu\), when there is no real field conjugate to \(\Omega\), must this number \(2^{2\nu-n-1}\) be replaced by \(1\). Further, if we pass in succession from the original variables \(h_\iota\) to the functions conjugate to \(\omega\), or to the \(n\) functions \(w\), from these to \(f'\), \(f''\ldots f^{(\nu)}\), \(\varphi_1\), \(\varphi_2\ldots\varphi_{n-\nu}\), and from these to the new variables, we find easily that the corresponding functional determinant is equal to
\[\frac{L}{i^{\nu-n}\sqrt{\Delta(\Omega)}}=\frac{\sum\pm e_1'e_2''\ldots e_{\nu-1}^{(\nu-1)}}{i^{\nu-n}\sqrt{\Delta(\Omega)}};\]
hence the limit \(g\) for the principal class \(E\) is equal to
\[\frac{2^{\nu-1}\pi^{n-\nu}L}{ri^{\nu-n}\sqrt{\Delta(\Omega)}},\]
or twice as large if \(n=2\nu\) (if at the same time \(n=2\), we must take \(L=1\), and \(r\) denotes the number of all the units).

We first add the following remark to this result. If we include in the first partial sum not all the ideals of the principal class \NFolio{V71}{484}\(E\), but only those ideals \(\mathfrak{e}\) that are also divisible by a fixed ideal \(\mathfrak{m}\), then the basis numbers \(\omega_1\), \(\omega_2\ldots\omega_n\) of \(\mathfrak{o}\) are replaced by the basis numbers \(\mu_1\), \(\mu_2\ldots\mu_n\) of this ideal \(\mathfrak{m}\), while everything else stays unchanged; hence we must replace \(\Delta(\Omega)\) by
\[\Delta(\mu_1,\mu_2\ldots\mu_n)=N(\mathfrak{m})^2\Delta(\Omega),\]
and the limit of this sum over all the ideals \(\mathfrak{e}\) is \(=g:N(\mathfrak{m})\).

Now as \(\mathfrak{a}\) runs through all the ideals of an arbitrary class \(A\), there is an ideal \(\mathfrak{m}\) such that all the products \(\mathfrak{a}\mathfrak{m}\) are ideals of the principal class \(E\), and since, conversely, if \(\mathfrak{e}\) is an ideal \(\mathfrak{a}\mathfrak{m}\) of the principal class \(E\) divisible by \(\mathfrak{m}\), then \(\mathfrak{a}\) certainly belongs to the class \(A\), we have
\[\sum\frac{s-1}{N(\mathfrak{a})^s}=N(\mathfrak{m})^s\sum\frac{s-1}{N(\mathfrak{e})^s},\]
and consequently
\[\lim\sum\frac{s-1}{N(\mathfrak{a})^s}=g,\]
that is, every partial sum for a particular ideal class approaches the same limit \(g\). Hence if \(h(\Omega)\) denotes the \emph{number} of all these ideal classes, the limit of the total sum is \(gh(\Omega)\), and consequently
\[h(\Omega)=\frac{ri^{\nu-n}\sqrt{\Delta(\Omega)}}{2^{\nu-1}\pi^{n-\nu}L}\lim\sum\frac{(s-1)\tau(m)}{m^s},\]
or half as large if \(n=2\nu\). We have thus reduced finding the number of classes to finding the function \(\tau(m)\), which is the task of the theory of ideals\Fn{For the fields that arise from cyclotomy, this leads, as Kummer has shown, to the series that occur in Dirichlet's proof of the theorem on arithmetic progressions (Supplement VI); cf. the note to \Go{en-V71-s163}{§ 163}, 3.}.

\NFolio{V71}{485}\Head{\SecMark{V71-s168}{§ 168}§. 168.}
In closing, we will now apply the preceding general investigations to quadratic fields, to survey the main subject of this work once more from the standpoint we have reached.

If the rational integer \(D\) is not a square number and is not divisible by any square (other than \(1\)), then the numbers \(t+u\sqrt{D}\), as \(t\), \(u\) run through all rational numbers, form a quadratic field that is taken to itself by the two substitutions \(\varphi(t+u\sqrt{D})=t\pm u\sqrt{D}\). If we put \(\theta=\frac{1}{2}(1+\sqrt{D})\) or \(=\sqrt{D}\) according as \(D\equiv1\Mod{4}\) or not, the numbers \(1\), \(\theta\) form a fundamental sequence of the field, and its fundamental number \(\Delta\) is accordingly \(=D\) or \(=4D\). Let the quadratic equation that \(\theta\) satisfies be
\[f(\theta)=\theta^2-b\theta+c=0;\]
then \(x+y\theta\) is conjugate to \(x+y(b-\theta)\), and
\[\Delta=(2\theta-b)^2=b^2-4c.\]

Now if \(\mathfrak{p}\) is any prime ideal of the field and \(p\) is the positive rational prime divisible by \(\mathfrak{p}\), then \(N(\mathfrak{p})=p^2\) or \(=p\) according as \(\mathfrak{i}(p)=\mathfrak{p}\) or is a product of two prime ideals \(\mathfrak{p}\), \(\mathfrak{p}'\). In the latter case the numbers \(0\), \(1\), \(2\ldots(p-1)\), since they are incongruent, form a complete system of residues \(\Mod{\mathfrak{p}}\), that is, every integer of the field is congruent to a rational integer; hence there is also a rational integer \(t\) to which \(\theta\) is congruent, and so \(f(t)=t^2-bt+c\) is a rational integer divisible by \(\mathfrak{p}\) and therefore also by \(p\), that is,
\[t^2-bt+c\equiv0\Mod{p},\]
or in the language of the theory of higher congruences: the quadratic function \(f(x)=x^2-bx+c\) is congruent modulo \(p\) to a product of two functions of degree one, \((x-t)\) and \((x-b+t)\), with rational coefficients. Conversely, if the congruence \(f(x)\equiv0\Mod{p}\) has a rational root \(x\equiv t\), then
\[f(t)=(t-\theta)(t-b+\theta)\equiv0\Mod{p};\]
\NFolio{V71}{486}now if \(\mathfrak{i}(p)\) were a prime ideal, at least one of the factors \((t-\theta)\), \((t-b+\theta)\) would have to be divisible by \(p\), which is not the case, since the numbers \(1\), \(\theta\) form a \emph{fundamental sequence} of the field; hence \(\mathfrak{i}(p)=\mathfrak{p}\mathfrak{p}'\) is a product of two prime ideals \(\mathfrak{p}\) and \(\mathfrak{p}'\) whose norms are \(=p\); now if \(t-\theta\) is divisible by \(\mathfrak{p}\), so that \(\mathfrak{i}(t-\theta)=\mathfrak{p}\mathfrak{q}\), then \(\mathfrak{q}\) is not divisible by \(\mathfrak{p}'\), since otherwise \((t-\theta)\) would be divisible by \(p\), and since \(\mathfrak{i}(t-\theta)\mathfrak{i}(t-b+\theta)=\mathfrak{p}\mathfrak{q}\mathfrak{i}(t-b+\theta)\) is divisible by \(\mathfrak{i}(p)=\mathfrak{p}\mathfrak{p}'\), it follows that \((t-b+\theta)\) must be divisible by \(\mathfrak{p}'\); we can therefore put
\[\theta\equiv t\Mod{\mathfrak{p}},\quad\theta\equiv b-t\Mod{\mathfrak{p}'}\]
and call \(\mathfrak{p}\), \(\mathfrak{p}'\) \emph{conjugate} prime ideals, since from \(x+y\theta\equiv0\Mod{\mathfrak{p}}\) it always follows that \(x+y(b-\theta)\equiv0\Mod{\mathfrak{p}'}\).

The question now is whether these two prime ideals \(\mathfrak{p}\), \(\mathfrak{p}'\) can be identical. If so, we must have \(\theta\equiv t\equiv b-t\Mod{\mathfrak{p}}\), so that \(2t-b\) is divisible by \(\mathfrak{p}\) and hence also by \(p\), and since \(4f(t)=(2t-b)^2-\Delta\equiv0\Mod{p}\), we must have
\[\Delta\equiv0\Mod{p}.\]
Conversely, if \(p\) is a rational prime dividing the fundamental number \(\Delta=b^2-4c\), there is always a rational integer \(t\) satisfying the two congruences
\[f(t)\equiv0,\quad2t\equiv b\Mod{p};\]
for if \(p\) is odd, the second congruence determines \(t\), and from \(4f(t)=(2t-b)^2-\Delta\) we get \(f(t)\equiv0\); but if \(p=2\), so that \(b\) is even, the first congruence \(f(t)\equiv t^2+c\equiv0\Mod{2}\) determines \(t\), namely \(t\equiv c\Mod{2}\), and the second congruence is also satisfied. But from the existence of a rational root \(t\) of the congruence \(f(t)\equiv0\) it follows, as shown above, that \(\mathfrak{i}(p)=\mathfrak{p}\mathfrak{p}'\), where \(\mathfrak{p}\) and \(\mathfrak{p}'\) denote two prime ideals for which \(\theta\equiv t\Mod{\mathfrak{p}}\), \(\theta\equiv b-t\Mod{\mathfrak{p}'}\); since now, in addition, \(t\equiv b-t\Mod{p}\), it follows that \((\theta-t)\) is divisible both by \(\mathfrak{p}\) and by \(\mathfrak{p}'\); now if \(\mathfrak{p}\) and \(\mathfrak{p}'\) were distinct, and thus relatively prime ideals, then \((\theta-t)\) would also have to be divisible by \(\mathfrak{p}\mathfrak{p}'\), that is, by \(p\); since this is not the case, \(\mathfrak{p}\) and \(\mathfrak{p}'\) are identical, and therefore \(\mathfrak{i}(p)=\mathfrak{p}^2\). We have thus reached the following result:

\emph{If the rational prime \(p\) divides the fundamental number \(\Delta\), then \(\mathfrak{i}(p)=\mathfrak{p}^2\) is the square of a prime ideal \(\mathfrak{p}\); if \(p\) is a prime not dividing \(\Delta\), then \(\mathfrak{i}(p)=\mathfrak{p}\mathfrak{p}'\) is a product of two} \NFolio{V71}{487}\emph{distinct prime ideals \(\mathfrak{p}\), \(\mathfrak{p}'\), or \(\mathfrak{i}(p)\) is a prime ideal, according as the congruence \(f(t)\equiv0\Mod{p}\) has a rational root \(t\) or not.}

The number \(p=2\) gives the first case if \(\Delta\equiv0\Mod{4}\), hence if \(D\equiv2\), \(3\Mod{4}\); but if \(\Delta=D\equiv1\Mod{4}\), the second or third case occurs according as \(c\) is even or odd, that is, according as \(D\equiv1\) or \(\equiv5\Mod{8}\). This explains the peculiar behavior of the number \(2\) in the theory of quadratic residues (§ 36).

If \(p\) is an odd rational prime not dividing \(\Delta\), it follows from \(4f(t)=(2t-b)^2-\Delta\) that the second or third case occurs according as
\[\left(\frac{\Delta}{p}\right)=\left(\frac{D}{p}\right)=+1\text{ or }=-1.\]
To bring all the cases together as conveniently as possible, we introduce for each positive rational integer \(m\) a characteristic \((\Delta,m)\) such that
\[(\Delta,mm')=(\Delta,m)(\Delta,m')\]
and, if \(p\) denotes a rational prime,
\[(\Delta,p)=0,\quad=+1,\quad=-1,\]
according as \(\mathfrak{i}(p)\) is the square of a prime ideal, a product of two distinct prime ideals, or itself a prime ideal. Now if \(\tau(m)\) denotes the number of all distinct ideals \(\mathfrak{a}\) whose norms are \(=m\), then
\[\tau(p^r)=(\Delta,1)+(\Delta,p)+(\Delta,p^2)+\cdots+(\Delta,p^r),\]
and in general
\[\tau(m)=\sum(\Delta,n),\]
where \(n\) runs through all divisors of \(m\). It follows (cf. §§ 89, 91, 124) that
\[\sum\frac{\tau(m)}{m^s}=\sum\frac{1}{m^s}\sum\frac{(\Delta,m)}{m^s},\]
and hence, as \((s-1)\) tends to zero through positive values,
\[\lim\sum\frac{s-1}{N(\mathfrak{a})^s}=\lim\sum\frac{(\Delta,m)}{m^s},\]
where \(m\) need only run through those positive rational integers that are relatively prime to \(\Delta\), or again, \NFolio{V71}{488}\[\lim\sum\frac{s-1}{N(\mathfrak{a})^s}=\frac{1}{1-\frac{(\Delta,2)}{2}}\cdot\lim\sum\left(\frac{D}{n}\right)\frac{1}{n^s},\]
where \(n\) runs through all numbers relatively prime to \(2D\). Substituting this into the general expression of the preceding section for the number of ideal classes, we find that it agrees exactly with the number of classes of (positive) primitive forms of determinant \(D\), and specifically of the second kind when \(D\equiv1\Mod{4}\); the reason for this agreement, as we easily see, is that each class of forms corresponds to only one ideal class (cf. \Go{en-V71-s165}{§ 165}, 2).

\Head{\SecMark{V71-s169}{§ 169}§. 169.}
If \(\alpha\), \(\beta\) are two independent integers of a quadratic field \(\Omega\) and the variables \(x\), \(y\) run through all rational integers, then the numbers
\[\mu=x\alpha+y\beta\tag{1}\]
form a module \(\mathfrak{m}\) (\Go{en-V71-s161}{§ 161}) consisting entirely of integers; conversely, if a module \(\mathfrak{m}\) consists of integers \(\mu\) of the field \(\Omega\) and contains two independent numbers, then all the numbers \(\mu\) have the form (1), where \(\alpha\), \(\beta\) denote two particular numbers of the module; if the numbers \(\omega_1\), \(\omega_2\) form a fixed fundamental sequence of the field \(\Omega\), we can always choose the basis numbers
\[\alpha=p_1\omega_1+p_2\omega_2,\quad\beta=q_1\omega_1+q_2\omega_2\]
so that \((p_1q_2-q_1p_2)\) is positive, and then we may call \(\alpha\) the first and \(\beta\) the second basis number of the module \(\mathfrak{m}\). Now
\[N(\mu)=m(ax^2+bxy+cy^2),\tag{2}\]
where \(m\) denotes the divisor of the quadratic form \(N(\mu)\) and hence is a positive rational integer, while \(a\), \(b\), \(c\) are rational integers with no common divisor. If we put
\[b^2-4ac=d\tag{3}\]
and denote by \(\alpha_1\), \(\beta_1\) the numbers conjugate to \(\alpha\), \(\beta\), respectively, then
\[\alpha\alpha_1=ma,\quad\alpha\beta_1+\beta\alpha_1=mb,\quad\beta\beta_1=mc,\]
\NFolio{V71}{489}and hence the discriminant is
\[\Delta(\alpha,\beta)=dm^2.\tag{4}\]

If in place of \(\alpha\), \(\beta\) we choose any other basis of the same module \(\mathfrak{m}\), it is clear that the numbers \(m\) and \(d\) remain unchanged, and that the corresponding primitive forms \(ax^2+bxy+cy^2\) form a class of forms; the numbers \(m\) and \(d\) may properly be called the \emph{norm} and \emph{determinant of the module} \(\mathfrak{m}\). Replacing the variable \(x\) by \(\beta\) and \(y\) by \(-\alpha\), we get
\[a\beta^2-b\alpha\beta+c\alpha^2=0,\quad b\beta-2c\alpha=\beta\sqrt{d}.\tag{5}\]

If, further,
\[g=h\alpha+k\beta\]
is the least positive rational integer of the module \(\mathfrak{m}\), then \(h\), \(k\) are relatively prime, and if we put
\[ah^2+bhk+ck^2=e,\]
we get \(N(g)=g^2=me\); hence \(e\) is positive and divides \(g^2\). Since \(\alpha\), \(\beta\) are integers, we also easily find that \(dg^2\) must be divisible by \(e^2\); hence if \(f^2\) denotes the greatest square dividing both \(d\) and \(e\), then \(fg\) must be divisible by \(e\). If, further, \(\mathfrak{m}\) is to be an ideal in the wider sense of the word (\Go{en-V71-s165}{§ 165}, 4), so that \(\alpha^2\), \(\alpha\beta\), \(\beta^2\) must also belong to \(\mathfrak{m}\), then \(g\) must be divisible by \(e\); but in what follows we will set this assumption aside.

If we now look for the \emph{order} \(\mathfrak{n}\) of the module \(\mathfrak{m}\), that is, the system of all numbers \(\nu\) such that every product \(\mu\nu\) belongs to \(\mathfrak{m}\) (\Go{en-V71-s165}{§ 165}, 4), it is necessary and sufficient that
\[\alpha\nu=x\alpha+y\beta,\quad\beta\nu=x'\alpha+y'\beta,\]
where \(x\), \(y\), \(x'\), \(y'\) denote rational integers; eliminating \(\nu\) gives
\[y\beta^2-(y'-x)\alpha\beta-x'\alpha^2=0,\]
and from this, by comparison with (5), we get
\[y=az,\quad y'-x=bz,\quad-x'=cz,\]
where \(z\) must be a rational integer because \(a\), \(b\), \(c\) have no common divisor. Thus we have \NFolio{V71}{490}\[\nu=x+\frac{a\beta}{\alpha}z,\]
where \(x\) and \(z\) denote arbitrary rational integers. Since (5) gives
\[N(\nu)=x^2+bxz+acz^2,\]
the norm and determinant of \(\mathfrak{n}\) are \(=1\) and \(d\), respectively.

If we denote in general by \((\mathfrak{b},\mathfrak{a})\) the number of numbers in a module \(\mathfrak{b}\) that are mutually incongruent with respect to a module \(\mathfrak{a}\), it follows from
\[\begin{gathered} g=h\alpha+k\beta \\ g\frac{a\beta}{\alpha}=-ck\alpha+(ah+bk)\beta,\end{gathered}\]
by general theorems that are easy to prove\Fn{Cf. \Go{en-V71-s161}{§ 161}, note. — I will mention just one more thing here. If we call two modules \(\mathfrak{a}\), \(\mathfrak{b}\) related when \((\mathfrak{a},\mathfrak{b})\) and \((\mathfrak{b},\mathfrak{a})\) are finite, then two modules \(\mathfrak{b}\), \(\mathfrak{c}\) related to \(\mathfrak{a}\) are also related to each other, and
\[(\mathfrak{a},\mathfrak{b})(\mathfrak{b},\mathfrak{c})(\mathfrak{c},\mathfrak{a})=(\mathfrak{b},\mathfrak{a})(\mathfrak{c},\mathfrak{b})(\mathfrak{a},\mathfrak{c}),\]
as we easily see by considering the least common multiples and greatest common divisors.}, that
\[(\mathfrak{n},\mathfrak{m})=\frac{g^2}{u},\quad(\mathfrak{m},\mathfrak{n})=\frac{e}{u},\quad(\mathfrak{n},\mathfrak{m})=m(\mathfrak{m},\mathfrak{n}),\]
where \(u\) denotes the greatest common divisor of \(g\) and \(e\). If \(\mathfrak{m}\) is an ideal and hence a multiple of \(\mathfrak{n}\), then \((\mathfrak{m},\mathfrak{n})=1\), \((\mathfrak{n},\mathfrak{m})=m\).

\Head{\SecMark{V71-s170}{§ 170}§. 170.}
If \(\mathfrak{m}\), \(\mathfrak{m}'\) are two modules of the kind just considered, whose numbers \(\mu\), \(\mu'\) belong to the same quadratic field \(\Omega\), then all the products \(\mu\mu'\) and their sums again form a module of this kind, \(\mathfrak{m}''=\mathfrak{m}\mathfrak{m}'\). If we carry over the preceding notation from \(\mathfrak{m}\) to \(\mathfrak{m}'\) and \(\mathfrak{m}''\) by adding primes, then, \emph{first}, since all the products \(\mu\mu'\) are contained in \(\mathfrak{m}''\), there must be eight rational integers \(p\), \(q\ldots p'''\), \(q'''\) satisfying the equations
\[\begin{aligned} \alpha\alpha'&=p\alpha''+q\beta'' \\ \alpha\beta'&=p'\alpha''+q'\beta'' \\ \beta\alpha'&=p''\alpha''+q''\beta'' \\ \beta\beta'&=p'''\alpha''+q'''\beta''.\end{aligned}\tag{1}\]
\NFolio{V71}{491}For the minors formed from these numbers, let us write, for brevity\Fn{The notation follows that chosen by Gauss in arts. 235, 236 of the \emph{Disquisitiones Arithmeticae}; the necessary modifications are easy to see.},
\[\begin{gathered} pq'-qp'=P,\quad pq''-qp''=Q,\quad pq'''-qp'''=R, \\ p''q'''-q''p'''=U,\quad p'q'''-q'p'''=T,\quad p'q''-q'p''=S. \end{gathered}\tag{2}\]
Then
\[RS=QT-PU,\tag{3}\]
and eliminating \(\alpha''\), \(\beta''\) from each set of three of equations (1) gives
\[\begin{array}{rrrrl} * & U\alpha\beta' & -T\beta\alpha' & +S\beta\beta' & =0 \\ -U\alpha\alpha' & * & +R\beta\alpha' & -Q\beta\beta' & =0 \\ T\alpha\alpha' & -R\alpha\beta' & * & +P\beta\beta' & =0 \\ -S\alpha\alpha' & +Q\alpha\beta' & -P\beta\alpha' & * & =0. \end{array}\tag{4}\]

Eliminating \(T\) from the first and third of these equations and \(U\) from the first and second gives
\[\begin{gathered} P\beta^2-(R-S)\alpha\beta+U\alpha^2=0, \\ Q\beta'^2-(R+S)\alpha'\beta'+T\alpha'^2=0, \end{gathered}\]
and so (by (5) in \Go{en-V71-s169}{§ 169}) we must have
\[\begin{gathered} P=an',\quad R-S=bn',\quad U=cn', \\ Q=a'n,\quad R+S=b'n,\quad T=c'n,\end{gathered}\tag{5}\]
where \(n\), \(n'\) are nonzero rational integers (for \(n'\) must be an integer because \(a\), \(b\), \(c\) have no common divisor, and if \(n'=0\), and hence also \(P=0\), then by (1) \(\alpha'\), \(\beta'\) would not be independent of each other); the first of equations (4) thus takes the form
\[(b\beta-2c\alpha)\beta'n'=(b'\beta'-2c'\alpha')\beta n,\]
so that (by (5) in \Go{en-V71-s169}{§ 169})
\[n'\sqrt{d}=n\sqrt{d'},\tag{6}\]
and this fully satisfies the four equations (4). The product \(dd'\) is a square number, as was to be expected.

Since, \emph{second}, all the numbers \(\mu''\) of the module \(\mathfrak{m}''\) arise by adding products \(\mu\mu'\), there are eight rational integers \(u\), \(v\ldots u'''\), \(v'''\) satisfying the conditions \NFolio{V71}{492}\[\begin{aligned} \alpha''&=u\alpha\alpha'+u'\alpha\beta'+u''\beta\alpha'+u'''\beta\beta' \\ \beta''&=v\alpha\alpha'+v'\alpha\beta'+v''\beta\alpha'+v'''\beta\beta'.\end{aligned}\tag{7}\]
Substituting equations (1) into these and taking into account that the numbers \(\alpha''\), \(\beta''\) are independent of each other, we have
\[\begin{aligned} pu+p'u'+p''u''+p'''u'''&=1 \\ qu+q'u'+q''u''+q'''u'''&=0\end{aligned}\tag{8}\]
and
\[\begin{aligned} pv+p'v'+p''v''+p'''v'''&=0 \\ qv+q'v'+q''v''+q'''v'''&=1. \end{aligned}\tag{9}\]

Forming the determinant of these four sums gives an equation of the form
\[PP_1+QQ_1+RR_1+SS_1+TT_1+UU_1=1,\tag{10}\]
where the determinants \(P_1\ldots U_1\) are formed from the numbers \(u\), \(v\ldots u'''\), \(v'''\) in the same way as \(P\ldots U\) are formed from \(p\), \(q\ldots p'''\), \(q'''\); it follows that the six numbers (2) have no common divisor. We can also reach the same result as follows: eliminating each of the four numbers \(u\), \(u'\), \(u''\), \(u'''\) from the two equations (8) gives
\[\begin{array}{lrrrr} q= & * & -Pu' & -Qu'' & -Ru''' \\ q'= & Pu & * & -Su'' & -Tu''' \\ q''= & Qu & +Su' & * & -Uu''' \\ q'''= & Ru & +Tu' & +Uu'' & *;\end{array}\tag{11}\]
likewise, (9) gives the equations
\[\begin{array}{lrrrr} p= & * & Pv' & +Qv'' & +Rv''' \\ p'= & -Pv & * & +Sv'' & +Tv''' \\ p''= & -Qv & -Sv' & * & +Uv''' \\ p'''= & -Rv & -Tv' & -Uv'' & *.\end{array}\tag{12}\]

From (11) it follows that every common divisor of the six determinants (2) divides the four numbers \(q\), \(q'\), \(q''\), \(q'''\), and hence, by (9), also the number \(1\), which was to be proved. Taking (3) into account, we readily see from this that the six numbers (5) likewise have no common divisor. For if \(e\) divides \(P\), \(Q\), \(R-S\), \(R+S\), \(T\), \(U\), then the numbers \(2R\), \(2S\) are also divisible by \(e\), and the quotients \(2R:e\) and \(2S:e\) are either \NFolio{V71}{493}both even or both odd, since their sum is even; but if both were odd, their product \(4RS:e^2\) would also be odd, which contradicts equation (3), by which \(RS\) is divisible by \(e^2\); hence \(R\) and \(S\) are divisible by \(e\), and consequently \(e=\pm1\). It follows, then, that \(n\) and \(n'\) are \emph{relatively prime numbers}.

Eliminating the four numbers \(\alpha\), \(\beta\), \(\alpha'\), \(\beta'\) from equations (1) gives
\[(p'\alpha''+q'\beta'')(p''\alpha''+q''\beta'')=(p\alpha''+q\beta'')(p'''\alpha''+q'''\beta''),\]
or
\[L\beta''^2-M\alpha''\beta''+N\alpha''^2=0,\tag{13}\]
if for brevity we put
\[\begin{gathered} q'q''-qq'''=L,\quad p'p''-pp'''=N, \\ pq'''+qp'''-p'q''-q'p''=M.\end{gathered}\tag{14}\]
We first show that these three numbers are divisible by \(nn'\); for since, by (5),
\[Q\equiv0,\quad S\equiv-R,\quad T\equiv0\Mod{n},\]
equations (11) and (12) give, with respect to the same modulus,
\[\begin{array}{ll} q\equiv-Pu'-Ru''', & p\equiv Pv'+Rv''' \\ q'\equiv Pu+Ru'', & p'\equiv-Pv-Rv'' \\ q''\equiv-Ru'-Uu''', & p''\equiv Rv'+Uv''' \\ q'''\equiv Ru+Uu'', & p'''\equiv-Rv-Uv'',\end{array}\]
and from this we have
\[\begin{gathered} L\equiv(PU-R^2)(u'u''-uu'''),\quad N\equiv(PU-R^2)(v'v''-vv'''), \\ M\equiv(PU-R^2)(u'v''+v'u''-uv'''-vu'''). \end{gathered}\]
But by (3) we have \(PU\equiv R^2\Mod{n}\), so \(L\), \(M\), \(N\) are divisible by \(n\); since we can also show in the same way that they are divisible by \(n'\), they must, because \(n\), \(n'\) are relatively prime numbers, also be divisible by \(nn'\), which was to be proved.

If we finally introduce the independent variables \(x\), \(y\), \(x'\), \(y'\) and the bilinear functions
\[\begin{aligned} x''&=pxx'+p'xy'+p''yx'+p'''yy' \\ y''&=qxx'+q'xy'+q''yx'+q'''yy',\end{aligned}\tag{15}\]
then eliminating \(xx'\), \(xy'\), \(yx'\), \(yy'\) gives \NFolio{V71}{494}\[\begin{array}{lrrrr} py''-qx''= & * & Pxy' & +Qyx' & +Ryy' \\ p'y''-q'x''= & -Pxx' & * & +Syx' & +Tyy' \\ p''y''-q''x''= & -Qxx' & -Sxy' & * & +Uyy' \\ p'''y''-q'''x''= & -Rxx' & -Txy' & -Uyx' & *,\end{array}\]
and from this it follows that
\[\begin{aligned} &(p'y''-q'x'')(p''y''-q''x'')-(py''-qx'')(p'''y''-q'''x'') \\ &=(Px^2+(R-S)xy+Uy^2)(Qx'^2+(R+S)x'y'+Ty'^2), \end{aligned}\tag{16}\]
that is,
\[\begin{gathered} Lx''^2+Mx''y''+Ny''^2 \\ =nn'(ax^2+bxy+cy^2)(a'x'^2+b'x'y'+c'y'^2). \end{gathered}\tag{17}\]

Since this equation becomes an identity in the variables \(x\), \(y\), \(x'\), \(y'\) as soon as \(x''\), \(y''\) are replaced by expressions (15), if \(enn'\) is the greatest common divisor of \(L\), \(M\), \(N\), then \(e\) must divide all nine products \(aa'\), \(ab'\ldots cc'\); but these products have no common divisor, since that is true both of the numbers \(a\), \(b\), \(c\) and of the numbers \(a'\), \(b'\), \(c'\); hence \(e=1\), so \(nn'\) is \emph{the greatest common divisor of \(L\), \(M\), \(N\)}. Now the bilinear substitution (15) also gives
\[x''\alpha''+y''\beta''=(x\alpha+y\beta)(x'\alpha'+y'\beta'),\]
and consequently
\[N(x''\alpha''+y''\beta'')=N(x\alpha+y\beta)N(x'\alpha'+y'\beta'),\]
so that
\[\begin{gathered} m''(a''x''^2+b''x''y''+c''y''^2)= \\ mm'(ax^2+bxy+cy^2)(a'x'^2+b'x'y'+c'y'^2); \end{gathered}\]
comparison with (17) therefore gives
\[nn'm''(a''x''^2+b''x''y''+c''y''^2)=mm'(Lx''^2+Mx''y''+Ny''^2).\]
This equation becomes an identity in the variables \(x\), \(y\), \(x'\), \(y'\) as soon as \(x''\), \(y''\) are replaced by expressions (15), and must therefore also be an identity in \(x''\), \(y''\). Since, further, \(m\), \(m'\), \(m''\) are positive and the numbers \(a''\), \(b''\), \(c''\) have no common divisor, it follows that
\[m''=mm'\tag{18}\]
and
\[L=a''nn',\quad M=b''nn',\quad N=c''nn',\tag{19}\]
\NFolio{V71}{495}so that
\[\begin{gathered} a''x''^2+b''x''y''+c''y''^2 \\ =(ax^2+bxy+cy^2)(a'x'^2+b'x'y'+c'y'^2). \end{gathered}\tag{20}\]

Finally, since it is easy to see, from the definitions of the quantities (2) and (14) or from (16), that
\[\begin{gathered} M^2-4LN \\ =(R-S)^2-4PU=(R+S)^2-4QT,\end{gathered}\]
we conclude that
\[d''n^2n'^2=dn'^2=d'n^2,\]
that is, the determinant \(d''\) is the greatest common divisor of the two determinants
\[d=d''n^2,\quad d'=d''n'^2.\tag{21}\]
From this it follows easily that the order \(\mathfrak{n}''\) of the product module \(\mathfrak{m}''=\mathfrak{m}\mathfrak{m}'\) is also the product \(\mathfrak{n}\mathfrak{n}'\) of the orders \(\mathfrak{n}\), \(\mathfrak{n}'\) of \(\mathfrak{m}\), \(\mathfrak{m}'\). If, further, \(\mathfrak{m}'\) is the system \(\mathfrak{o}\) of all integers of the field \(\Omega\), then \(\mathfrak{m}''\) is an ideal in the narrower sense of the word, namely the greatest common divisor of the two ideals \(\mathfrak{i}(\alpha)\), \(\mathfrak{i}(\beta)\), or of all the ideals \(\mathfrak{i}(\mu)\); at the same time we have \(m'=1\), \(m''=m=N(\mathfrak{m}'')\), and \(d'=d''=\Delta(\Omega)\).

We now set ourselves one more task: to find the numbers \(\alpha''\), \(\beta''\) when the numbers \(\alpha\), \(\beta\), \(\alpha'\), \(\beta'\), and hence also \(a\), \(b\), \(c\), \(\sqrt{d}\), \(a'\), \(b'\), \(c'\), \(\sqrt{d'}\), are given. Apart from slight changes, the following solution is taken from the elegant method that Gauss used for a similar purpose and that can be generalized to a great extent (cf. \Go{en-V71-s161}{§ 161}, note). The data completely determine the two relatively prime numbers \(n\), \(n'\) by (6), and consequently the six integers \(P\ldots U\) by (5) (up to a common factor \(\pm1\)), in such a way that the six integers satisfy equations (3), (4) and have no common divisor\Fn{That \(R\) and \(S\) come out as \emph{integers} (by (5)) and have no common divisor with \(P\), \(Q\), \(T\), \(U\) follows directly from the certainty that the module \(\mathfrak{m}''\) and the basis numbers \(\alpha''\), \(\beta''\) \emph{exist}; but this can also be proved very easily from (5) and (6), on the assumption, of course, that \(dd'\) is a square number.}. Now, guided by equations (11), choose four rational integers \(\mathfrak{Q}\), \(\mathfrak{Q}'\), \(\mathfrak{Q}''\), \(\mathfrak{Q}'''\) arbitrarily, with the sole restriction that the following four numbers \NFolio{V71}{496}\[\begin{array}{rrrrl} * & P\mathfrak{Q}' & +Q\mathfrak{Q}'' & +R\mathfrak{Q}''' & =rq \\ -P\mathfrak{Q} & * & +S\mathfrak{Q}'' & +T\mathfrak{Q}''' & =rq' \\ -Q\mathfrak{Q} & -S\mathfrak{Q}' & * & +U\mathfrak{Q}''' & =rq'' \\ -R\mathfrak{Q} & -T\mathfrak{Q}' & -U\mathfrak{Q}'' & * & =rq'''\end{array}\tag{22}\]
do not all vanish and therefore have a greatest common divisor \(r\); having thus found four integers \(q\), \(q'\), \(q''\), \(q'''\) with no common divisor, choose (by § 24) four rational integers \(v\), \(v'\), \(v''\), \(v'''\) so that
\[qv+q'v'+q''v''+q'''v'''=1,\tag{23}\]
and determine the numbers \(p\), \(p'\), \(p''\), \(p'''\) by equations (12). Finally, choose six rational integers \(P'\), \(Q'\), \(R'\), \(S'\), \(T'\), \(U'\) (by § 24) so that
\[PP'+QQ'+RR'+SS'+TT'+UU'=1,\tag{24}\]
then put
\[\begin{array}{lrrrr} u= & * & P'q' & +Q'q'' & +R'q''' \\ u'= & -P'q & * & +S'q'' & +T'q''' \\ u''= & -Q'q & -S'q' & * & +U'q''' \\ u'''= & -R'q & -T'q' & -U'q'' & *,\end{array}\tag{25}\]
and determine the numbers \(\alpha''\), \(\beta''\) by equations (7). They then form a basis of the module \(\mathfrak{m}''\), that is, they satisfy equations (1).

To see this, first note that (22), with (3) taken into account, gives the relations
\[\begin{array}{rrrrl} * & Uq' & -Tq'' & +Sq''' & =0 \\ -Uq & * & +Rq'' & -Qq''' & =0 \\ Tq & -Rq' & * & +Pq''' & =0 \\ -Sq & +Qq' & -Pq'' & * & =0.\end{array}\]
With their help, (12) and (23) give
\[\begin{aligned} pq'-qp'&=(Pv'+Qv''+Rv''')q'-(-Pv+Sv''+Tv''')q \\ &=P(qv+q'v')+(Qq'-Sq)v''+(Rq'-Tq)v''' \\ &=P(qv+q'v'+q''v''+q'''v''')=P, \end{aligned}\]
and we get the other five equations (2) in a similar way. Thus the first of the two equations (8) follows if we multiply equations (25) by \(p\), \(p'\), \(p''\), \(p'''\) and add, taking \NFolio{V71}{497}(24) into account; the second equation (8) follows directly from (25) if we multiply by \(q\), \(q'\), \(q''\), \(q'''\) and add. Hence equations (11), derived from (8) and (2), also hold. Of equations (9), the second holds by (23), while the first follows from (12) if we multiply by \(v\), \(v'\), \(v''\), \(v'''\) and add. If, further, we put, for brevity,
\[\begin{gathered} uv'-vu'=P_1,\quad uv''-vu''=Q_1,\quad uv'''-vu'''=R_1, \\ u''v'''-v''u'''=U_1,\quad u'v'''-v'u'''=T_1,\quad u'v''-v'u''=S_1, \end{gathered}\]
equation (10) follows either from (8) and (9) in the way indicated there, or from (12) if we multiply by \(u\), \(u'\), \(u''\), \(u'''\) and add, taking (8) into account. If we then substitute for \(p\), \(q\) their expressions from (12) and (11), we have
\[\begin{aligned} pu+qv&=PP_1+QQ_1+RR_1 \\ pu'+qv'&=QS_1+RT_1 \\ pu''+qv''&=-PS_1+RU_1 \\ pu'''+qv'''&=-PT_1-QU_1. \end{aligned}\]
Multiplying these equations by \(\alpha\alpha'\), \(\alpha\beta'\), \(\beta\alpha'\), \(\beta\beta'\) and adding gives the first of equations (1) from definitions (7), taking (4) and (10) into account; since the others follow in much the same way, the numbers \(\alpha''\), \(\beta''\) defined by equations (7) do indeed form a basis of the product \(\mathfrak{m}''=\mathfrak{m}\mathfrak{m}'\), which was to be proved.

In closing, we note that for the first basis numbers \(\alpha\), \(\alpha'\), \(\alpha''\) we can always choose the least positive rational integers \(g\), \(g'\), \(g''\) contained in the modules \(\mathfrak{m}\), \(\mathfrak{m}'\), \(\mathfrak{m}''\); then \(q=0\), and finding \(\mathfrak{m}''\) from \(\mathfrak{m}\) and \(\mathfrak{m}'\) can be reduced to a system of congruences, much as in the special case treated in §§ 145, 146\Fn{Cf. \emph{Arndt: Auflösung einer Aufgabe in der Composition der quadratischen Formen}. Crelle's Journal LVI.}.

\UnitStart{G71}{1}{1871c. Announcement of the Second Edition}{1}
\Source{\emph{Göttingische gelehrte Anzeigen}, 20 September 1871, pp.~1481–1494}
\ChapTitle{\Ours{Announcement of the Second Edition}}
\NFolio{G71}{1481}\Center{Lectures on Number Theory by P. G. Lejeune Dirichlet. Edited, with Additions, by R. Dedekind. Second Revised and Enlarged Edition. Braunschweig, Friedr. Vieweg and Son. 1871.}
I announced the first edition of this work, which appeared in 1863, in these pages (January 27, 1864), and for its origins and contents I can refer in the main to what I wrote then. The new edition differs from the first in a great many additions that fill out the account, some in the notes and some in the text itself. Many sections have also been completely reworked. These changes, which do not, however, touch the essential core of Dirichlet's lectures, were prompted chiefly by the decision to present, in a new appendix, the tenth supplement, the theory of the composition of binary quadratic forms, which was not treated in the first edition for \NFolio{G71}{1482}reasons mentioned at the time. The sweeping generality with which Gauss presented this theory in the fifth section of the Disquisitiones Arithmeticae makes it considerably harder for a beginner to understand; this led Dirichlet to publish the paper De formarum binariarum secundi gradus compositione. 1851. He says in its introduction: De formarum compositione tunc non egi\Qm{9}\Qt{9}{“I did not deal with the composition of forms at that time, because it is well known that the illustrious Gauss treated this subject in the fifth section of the Disquisitiones Arithmeticae with the greatest generality, to be sure, but by calculations so lengthy that very few were able to grasp the nature of composition, all the more so because the great geometer, as he himself pointed out, presented the proofs of the more difficult theorems synthetically for the sake of brevity, leaving out the analysis by which they had been discovered. I think, then, that I may trust that a new and wholly elementary exposition of this subject will not be unwelcome to those who practice the art of analysis.”}, quod argumentum ab illustrissimo Gauss in “Disquisitionum Arithmeticarum” sectione quinta maxima quidem generalitate sed per calculos tam prolixos tractatum esse constat, ut perpauci compositionis naturam percipere valuerint eo magis quod summus geometra, ut ipse monuit, brevitati consulens theorematum difficiliorum demonstrationes synthetice adornavit, suppressa analysi per quam erant eruta. Quare confidere posse mihi videor, hujus argumenti expositionem novam et plane elementarem artis analyticae cultoribus non fore ingratam. Since this paper proves only the first main theorem of the theory in question and gives no indication of how the theory goes on from there, I have taken a somewhat different route, which agrees with Dirichlet's in considering only a special case of composition. Sections 145–149 contain the general theorems on the composition of forms and classes of forms. They are used in §§ 150, 151 to find the ratio of the numbers of classes for two determinants whose ratio is that of two square numbers; this is the same problem that, on Dirichlet's principles, \NFolio{G71}{1483}was already treated in §§ 97, 99, 100. In §§ 152–154 come the composition of genera and Gauss's second proof of the law of reciprocity in the theory of quadratic residues. Sections 155–158 contain a proof of Gauss's theorem that every class of the principal genus arises by duplication; the proof rests on a theorem of Lagrange and Legendre on solving indeterminate equations of the second degree in two unknowns in rational numbers.

In the sections that follow I have tried to introduce the reader to a higher domain in which algebra and number theory are bound together as closely as can be. In the course of the lectures on cyclotomy and higher algebra that I gave at Göttingen in the winter of 1856–1857 to Messrs. Sommer and Bachmann, and in the winter of 1857–1858 to Messrs. Selling and Auwers, the conviction forced itself upon me that the study of the algebraic kinship of numbers is best founded on a concept that connects directly with the simplest principles of arithmetic. I later exchanged the name “rational domain,” which I used then, for the word “field”; by this I mean a system of infinitely many numbers with the property that the sums, differences, products, and quotients of any two of these numbers again belong to the same system. I call a field \(A\) a divisor of a field \(M\), and the latter a multiple of the former, if all the numbers contained in \(A\) are also found in \(M\). Any two fields \NFolio{G71}{1484}\(A\), \(B\) always have a least common multiple, which can be denoted by \(AB\), and likewise a greatest common divisor. If to each number \(a\) of a field \(A\) there corresponds a number \(b=\varphi(a)\) in such a way that \(\varphi(a+a')=\varphi(a)+\varphi(a')\) and \(\varphi(aa')=\varphi(a)\varphi(a')\), then the numbers \(b\) form a field \(B=\varphi(A)\) conjugate to \(A\), which arises from \(A\) by the substitution \(\varphi\). In the algebraic direction these concepts lead to the principles of Galois, and on the number-theoretic side to Kummer's creation of the ideal numbers.

In \Go{en-V71-s159}{§ 159} I develop the most general properties of a field \(\Omega\) that has only finitely many divisors. In such a field there are always finitely many numbers \(\omega_1\), \(\omega_2\ldots\omega_n\) such that any number \(\omega\) of the field can always be put in the form
\[h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n\]
in one and only one way, where \(h_1\), \(h_2\ldots h_n\) are rational numbers that I call the coordinates of the number \(\omega\) with respect to the basis \(\omega_1\), \(\omega_2\ldots\omega_n\); the number \(n\) is called the degree of the field \(\Omega\). It is then easy to see that every number of the field is an algebraic number, namely a root of an equation of degree \(n\) with rational coefficients, and that the field \(\Omega\) passes by \(n\) different substitutions into \(n\) conjugate fields. The product of the \(n\) values into which these \(n\) substitutions \NFolio{G71}{1485}take a given number \(\omega\) of the field is called the norm of \(\omega\) and is a homogeneous function of the coordinates with rational coefficients, hence a rational number, denoted by \(N(\omega)\). Further, given a system of \(n\) numbers \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) of the field \(\Omega\), if we form the determinant of the \(n^2\) corresponding numbers of the \(n\) conjugate fields, its square is a rational number that I call the discriminant of the numbers \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) and denote by \(\Delta(\alpha_1,\alpha_2\ldots\alpha_n)\). It is neither possible nor necessary here to go into the analytical developments that arise from these concepts; in this section too I have given them only as far as seemed useful for a better understanding.

In the following \Go{en-V71-s160}{§ 160}, all algebraic numbers (which also form a field) are divided into integers and fractional numbers. An integer is understood to be any root of an equation whose leading coefficient is \(=1\) and whose other coefficients are rational numbers, and indeed integers. From this concept come the simplest theorems on divisibility, units, and relatively prime numbers, which will be used later.

The following \Go{en-V71-s161}{§ 161} contains a lemma from a theory that generalizes the concept of congruence of numbers first introduced by Gauss. By a module I mean a system \(\mathfrak{m}\) of numbers whose sums and differences belong to the same system, and the congruence \(\omega\equiv\omega'\Mod{\mathfrak{m}}\) \NFolio{G71}{1486}is to mean that the difference \(\omega-\omega'\) is a number of the system \(\mathfrak{m}\). This concept has a wider reach than its extraordinary simplicity would suggest; but I give here only what can make the account that follows easier to understand.

After these preparations, \Go{en-V71-s162}{§ 162} examines more closely the integers of a field \(\Omega\) of degree \(n\). They form a module \(\mathfrak{o}\), and the first thing shown is that we can always choose \(n\) such integers \(\omega_1\), \(\omega_2\ldots\omega_n\) as basis numbers of the field so that every integer
\[\omega=h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n\]
also has integers \(h_1\), \(h_2\ldots h_n\) as its coordinates. The discriminant \(\Delta(\omega_1,\omega_2\ldots\omega_n)\) of such a basis, which I call a fundamental sequence, has the least possible absolute value, and since this nonzero rational integer is of particular importance for the field \(\Omega\), it is called its discriminant or fundamental number and denoted by \(\Delta(\Omega)\). It divides the discriminant of every system of \(n\) integers, and the quotient is a square. Further, if \(\mu\) is a given nonzero number in \(\mathfrak{o}\), then the number of mutually incongruent numbers in \(\mathfrak{o}\) modulo \(\mu\) is equal to the absolute value of the norm \(N(\mu)\). Attention is then called to a remarkable phenomenon first observed in fields arising from cyclotomy. It is this: \NFolio{G71}{1487}an integer that cannot be decomposed further into a product of integers does not by any means always play the part of a true prime. This was the starting point for Kummer's creation of the ideal numbers.

In the following \Go{en-V71-s163}{§ 163} I now try to set up a new theory that covers all fields. Its basic idea is this. If \(\mu\) is a nonzero number in \(\mathfrak{o}\), then the system \(\mathfrak{m}\) of all numbers in \(\mathfrak{o}\) divisible by \(\mu\) has the following two properties:

I. The sum and the difference of any two numbers in \(\mathfrak{m}\) are again numbers in \(\mathfrak{m}\); that is, \(\mathfrak{m}\) is a module.

II. Every product of a number in \(\mathfrak{m}\) and a number in \(\mathfrak{o}\) is again a number in \(\mathfrak{m}\).

But we cannot assert conversely that every system \(\mathfrak{m}\) of integers of the field that has the two preceding properties, and that I call an ideal from now on, consists of all numbers divisible by some number \(\mu\) that can be specified. If this is the case, however, I call \(\mathfrak{m}\) a principal ideal and denote it by the symbol \(\mathfrak{i}(\mu)\). The properties of all ideals of the field \(\Omega\) are now examined, and the following main result emerges. If we multiply every number of an ideal \(\mathfrak{a}\) by every number of an ideal \(\mathfrak{b}\), these products and their sums form an ideal called the product of the factors \(\mathfrak{a}\) and \(\mathfrak{b}\) and denoted by \(\mathfrak{a}\mathfrak{b}\). By this definition, \(\mathfrak{a}\mathfrak{o}=\mathfrak{a}\), \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\), \((\mathfrak{a}\mathfrak{b})\mathfrak{c}=\mathfrak{a}(\mathfrak{b}\mathfrak{c})\), and from \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{c}\) it follows that \(\mathfrak{b}=\mathfrak{c}\). If we call an ideal \(\mathfrak{p}\) distinct from \(\mathfrak{o}\) a prime ideal when it \NFolio{G71}{1488}has no factor other than \(\mathfrak{o}\) and \(\mathfrak{p}\), then every other, composite ideal can always be written as a product of prime ideals in one and only one way. If, further, by the norm \(N(\mathfrak{a})\) of an ideal \(\mathfrak{a}\) we mean the number of mutually incongruent numbers in \(\mathfrak{o}\) with respect to the module \(\mathfrak{a}\), then \(N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\). This completes the analogy with the laws of divisibility in rational number theory.

This whole theory is very closely connected with the so-called theory of higher congruences, which we owe to the impetus given by Gauss and to the work of Galois, Schönemann, and others. It was Kummer's papers on the ideal numbers of cyclotomy and the study of Galois's algebraic investigations that first led me to take up the theory of higher congruences in detail, and at the time I also published a brief outline of it (Crelle's Journal, vol. 54). Later I tried to use it to set up a general theory of ideal numbers, but other work drew me away before I could finish it, until the preparations for editing the present work brought me back to the same subject. This renewed effort led to my present theory of ideals, which seems to me to deserve preference over my earlier treatment because it rests on much simpler concepts. I did not go further into the connection with the theory of higher congruences in my account, \NFolio{G71}{1489}for fear of making this appendix far too long. For readers who would like to look more closely at this connection, I add the following remarks, which may be useful to them.

If \(\omega\) denotes any number in \(\mathfrak{o}\) and we put
\[\Delta(1, \omega, \omega^2 \ldots \omega^{n-1})=D^2\Delta(\Omega),\]
then \(D\) is always a rational integer, namely a homogeneous function of the coordinates of degree \(\frac{1}{2}n(n-1)\) with rational integer coefficients. Now if \(p\) is a rational prime and there is a number \(\omega\) for which \(D\) is not divisible by \(p\), then decomposing the principal ideal \(\mathfrak{i}(p)\) into a product of prime ideals can easily be reduced to the theory of higher congruences. For if \(\omega\) satisfies the equation of degree \(n\) given by \(F(\omega)=0\), and if
\[F(x)\equiv P_1(x)^{e_1}P_2(x)^{e_2}\ldots P_m(x)^{e_m}\Mod{p},\]
where \(P_1\), \(P_2 \ldots P_m\) are distinct prime functions of the variable \(x\) of degrees \(f_1\), \(f_2 \ldots f_m\), respectively, then
\[\mathfrak{i}(p)=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots\mathfrak{p}_m^{e_m},\]
where \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\) denote distinct prime ideals whose norms are \(p^{f_1}\), \(p^{f_2} \ldots p^{f_m}\), respectively. From this we easily get the following theorem, \NFolio{G71}{1490}which is exceedingly fruitful for investigations in algebra and number theory:

The prime \(p\) divides the fundamental number \(\Delta(\Omega)\) of the field if and only if \(p\) is divisible by the square of a prime ideal.

At first I thought it very likely that for every given prime \(p\) there would also be an integer \(\omega\) for which the corresponding number \(D\) was not divisible by \(p\); it was only when all my attempts to prove the existence of such a number \(\omega\) had come to nothing that I set myself the task of showing that this conjecture was wrong. If it were right, then whenever \(p\) is divisible by \(r\) distinct prime ideals \(\mathfrak{p}\) whose norms have the same value \(p^f\), there would also have to be at least \(r\) distinct prime functions \(P\) of degree \(f\); conversely, if this last condition were always met, we could also prove the existence of a number \(\omega\) of the stated kind. In the simplest case, when \(f=1\), there are exactly \(p\) distinct prime functions of degree one. The question, then, is whether there is a field \(\Omega\) in which \(p\) is divisible by at least \((p+1)\) distinct prime ideals that all have the same norm \(p\); the degree of the field must then be at least \(=p+1\). The simplest case comes from taking \(p=2\), and we can ask: are there cubic fields in which the number \(2\) is divisible by three distinct prime ideals? In such a field \(D\) would always be an even number. For a fundamental sequence of a cubic field we can always choose the number \(1\) and two other integers \(\alpha\), \(\beta\) whose product is rational. We then have \NFolio{G71}{1491}\[\begin{aligned}\alpha\alpha&=a'\alpha+b\beta-bb'\\ \beta\beta&=a\alpha+b'\beta-aa'\\ \alpha\beta&=ab,\end{aligned}\]
where \(a\), \(b\), \(a'\), \(b'\) are rational integers that in any case have no common divisor, and we find
\[\begin{gathered}\Delta(\Omega)=\Delta(1,\alpha,\beta)\\ =a'^2b'^2+18aba'b'-4aa'^3-4bb'^3-27a^2b^2.\end{gathered}\]
If we further put
\[\omega=z+x\alpha+y\beta,\]
where \(z\), \(x\), \(y\) are arbitrary rational integers, we have
\[\begin{gathered}\omega^2=z^2-bb'x^2-aa'y^2+2abxy\\ +(a'x^2+ay^2+2xz)\alpha+(bx^2+b'y^2+2yz)\beta,\end{gathered}\]
and consequently
\[D=bx^3-a'x^2y+b'xy^2-ay^3,\]
independently of \(z\), as it had to be from the meaning of \(D\). Now although \(a\), \(b\), \(a'\), \(b'\) have no common divisor, \(D\) will nevertheless always be even if \(a\) and \(b\) are even and \(a'\) and \(b'\) are odd. Then the number \(2\) must also be divisible by three distinct prime ideals. This is fully borne out by the example
\[\begin{gathered}a=b=2,\quad a'=-b'=1,\\ \Delta(\Omega)=-503;\end{gathered}\]
\NFolio{G71}{1492}we have
\[\mathfrak{i}(2)=\mathfrak{a}\mathfrak{b}\mathfrak{c},\quad \mathfrak{i}(\alpha)=\mathfrak{a}^2\mathfrak{c},\quad \mathfrak{i}(\beta)=\mathfrak{b}^2\mathfrak{c},\]
where \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) denote three distinct prime ideals.

Here is another way to get an example. With respect to the modulus \(p=2\) there is only one prime function of degree two, namely \(x^2+x+1\); if, therefore, in a field \(\Omega\) the number 2 is divisible by at least two distinct prime ideals whose norms are \(=p^2=4\), then \(D\) must always be even. Clearly the degree of the field must be at least \(=4\), and the phenomenon in question does indeed occur in the quartic field arising from the equation
\[\alpha^4-\alpha^3+\alpha^2-2\alpha+4=0.\]
The numbers 1, \(\alpha\), \(\beta=2:\alpha\), and \(\gamma=\alpha^2-\alpha\) form a fundamental sequence of this field, and its fundamental number is \(=13^2.17\).

There are, then, fields \(\Omega\) in which all the numbers \(D\) are divisible by certain singular primes \(p\), whose number is of course finite. I should point out, however, that this in no way affects the general validity of the theorem cited above that defines the character of the rational primes dividing the fundamental number \(\Delta(\Omega)\) of a field; but it would take me much too far here to go into the proof of this important theorem or its deeper significance for the kinship of fields.~---

After this digression I go on to give a brief account of the contents of the following sections. \NFolio{G71}{1493}In \Go{en-V71-s164}{§ 164} all the ideals of the field \(\Omega\) are divided into finitely many classes. Two ideals are called equivalent when both become principal ideals on multiplication by one and the same ideal; an ideal class consists of all ideals equivalent to a given ideal; the principal class consists of the principal ideals. These ideal classes then admit a composition governed by the same laws as the composition of classes of quadratic forms.

In \Go{en-V71-s165}{§ 165} I show the connection between the composition of ideal classes and that of the decomposable homogeneous forms that arise from considering the same field \(\Omega\).

Section 166 gives Dirichlet's theory of units in a somewhat more general form that presents itself quite naturally here, and in \Go{en-V71-s167}{§ 167} this theory is used to find an expression for the number of ideal classes in the form of an infinite series, just as in finding the number of classes of quadratic forms. At this point, however, I break off my treatment of the general problem, since my further investigations in this direction have not yet met with enough success to be published. The remaining \Go{en-V71-s168}{§§ 168}–170 are meant only to illustrate the preceding general investigations by applying them to the example of quadratic fields.

Until now the theory of ideal numbers seems to have been a subject of serious research for only four or five mathematicians; \NFolio{G71}{1494}it is my earnest wish, through the new edition of Dirichlet's Vorlesungen über Zahlentheorie, to make this great field easier to enter and, if possible, to persuade more mathematicians to devote their energies to it, so that, beside the powerful advance that geometry and the theory of functions have made in recent times, number theory may not be left behind.

July 22, 1871.

\Right{R. Dedekind.}
\UnitStart{F76}{1}{1876. Algebraic Integers}{1}
\Source{\emph{Bulletin des sciences mathématiques et astronomiques} 11 (1876), pp.~278–288, and (2) 1 (1877), first part, pp.~17–41, 69–92, 144–164, 207–248}
\NFolio{F76}{278}\ChapTitle{On the Theory of Algebraic Integers;}
\Center{\textsc{By} Mr. R. DEDEKIND.}
\Head{\SecMark{F76-h255}{Introduction}Introduction.}
In response to the invitation I have had the honor of receiving, I propose in this memoir to develop the \emph{fundamental principles} of the general theory of algebraic integers, which holds without exception—the principles I published in the second edition of Dirichlet's \emph{Leçons sur la Théorie des nombres}. But because of the extraordinary extent of this field of mathematical research, I will confine myself here to a single aim, which I will try to define clearly in the following remarks.

The theory of divisibility of numbers, on which the theory of numbers rests, was already established in its essentials by Euclid; at least the main theorem that every composite integer can always be written, and in only one way, as a product of numbers that are all prime is an immediate consequence of the theorem proved by Euclid\Fn{\emph{Éléments}, VII, 32}, that a product of two numbers can be divisible by a prime number only if that prime divides at least one of the factors.

Two thousand years later, Gauss extended the concept of an integer for the first time; whereas until then only the numbers \(0\), \(\pm 1\), \(\pm 2\), \(\ldots\) had been given that name, and I will call them \emph{rational integers} throughout what follows, Gauss introduced\Fn{\emph{Theoria residuorum biquadraticorum}, II; 1832.} the \emph{complex integers} of the form \(a+b\sqrt{-1}\), where \(a\) and \(b\) denote any rational integers, and proved that the general laws of divisibility of these numbers are identical to those governing the domain of rational integers.

The most general extension of the concept of an integer is \NFolio{F76}{279}as follows. A number \(\theta\) is called an \emph{algebraic} number when it satisfies an equation
\[\theta^n+a_1\theta^{n-1}+a_2\theta^{n-2}+\ldots+a_{n-1}\theta+a_n=0\]
of finite degree \(n\) and with rational coefficients \(a_1\), \(a_2\), \(\ldots\), \(a_{n-1}\), \(a_n\); it is called an \emph{algebraic integer}, or more briefly an \emph{integer}, when it satisfies an equation of the above form in which the coefficients \(a_1\), \(a_2\), \(\ldots\), \(a_{n-1}\), \(a_n\) are all rational integers. It follows immediately from this definition that the sums, differences, and products of integers are all integers as well; accordingly, an integer \(\alpha\) will be called \emph{divisible} by an integer \(\beta\) if \(\alpha=\beta\gamma\), with \(\gamma\) also an integer. An integer \(\varepsilon\) will be called a \emph{unit} when every integer whatever is divisible by \(\varepsilon\). By analogy, a \emph{prime} number would have to mean an integer \(\alpha\) that is not a unit and whose only divisors are the units \(\varepsilon\) and the products of the form \(\varepsilon \alpha\); but it is easy to see that in the domain of all the integers we are considering here no such prime numbers exist, since every integer that is not a unit can always be written as a product of two factors, or rather of any number of factors, all of them integers but none a unit.

The existence of prime numbers and the analogy with the domains of rational or complex integers begin, however, to reappear when we separate out an infinitely small part of the domain of all integers as follows. If \(\theta\) is a given algebraic number, among the infinitely many equations with rational coefficients of which \(\theta\) is a root there is one and only one,
\[\theta^n+a_1\theta^{n-1}+\ldots+a_{n-1}\theta+a_n=0,\]
whose degree is lower than that of all the others, and which for that reason is called \emph{irreducible}. If \(x_0\), \(x_1\), \(x_2\), \(\ldots\), \(x_{n-1}\) denote arbitrarily chosen rational numbers, all the numbers of the form
\[\varphi(\theta)=x_0+x_1\theta+x_2\theta^2+\ldots+x_{n-1}\theta^{n-1},\]
whose complex we will denote by \(\Omega\), will also be algebraic numbers, and they will have the fundamental property \NFolio{F76}{280}that their sums, differences, products, and quotients all belong to the same complex \(\Omega\); I will call such a complex \(\Omega\) \emph{a field of finite degree \(n\)}. All the numbers \(\varphi(\theta)\) belonging to the field \(\Omega\) now fall, in accordance with the definition above, into two large classes: the integers, whose complex we will denote by \(\mathfrak{o}\), and the nonintegers, or fractional numbers. \emph{The problem we have set ourselves is to establish the general laws of divisibility that govern such a system \(\mathfrak{o}\).}

The system \(\mathfrak{o}\) is obviously identical with the system of all rational integers when \(n=1\), or with that of the complex integers when \(n=2\) and \(\theta=\sqrt{-1}\). Certain phenomena that occur in these two special domains \(\mathfrak{o}\) recur in every such domain \(\mathfrak{o}\); first of all, we should observe that the unlimited decomposition spoken of above, which prevails in the domain comprising all algebraic integers, never occurs in a domain \(\mathfrak{o}\) of the kind indicated, as we can easily see by considering norms. Indeed, if by the \emph{norm} of any number \(\mu=\varphi(\theta)\) belonging to the field \(\Omega\) we mean the product
\[N(\mu)=\mu\mu_1\mu_2\ldots\mu_{n-1}\]
whose factors are the conjugate numbers
\[\mu=\varphi(\theta),\quad \mu_1=\varphi(\theta_1),\quad \mu_2=\varphi(\theta_2),\quad \ldots,\quad \mu_{n-1}=\varphi(\theta_{n-1}),\]
where \(\theta\), \(\theta_1\), \(\theta_2\), \(\ldots\), \(\theta_{n-1}\) denote all the roots of the same irreducible equation of the \(n\)th degree, then \(N(\mu)\) will always be, as we know, a rational number, and will be \(=0\) only if \(\mu=0\); at the same time, we always have
\[N(\alpha\beta)=N(\alpha)N(\beta),\]
where \(\alpha\) and \(\beta\) are any two numbers of the field \(\Omega\). If now \(\mu\) is an integer and therefore a number included in \(\mathfrak{o}\), the other conjugate numbers \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_{n-1}\) will likewise be integers, and consequently \(N(\mu)\) will be a rational integer. This norm plays an extremely important role in the theory of the numbers of the domain \(\mathfrak{o}\); indeed, if any two numbers \(\alpha\), \(\beta\) of this domain are called \emph{congruent} or \emph{incongruent} with respect \NFolio{F76}{281}to a third, \(\mu\), taken as \emph{modulus}, according as their difference \(\pm(\alpha-\beta)\) is or is not divisible by \(\mu\), we can, exactly as in the theory of rational or complex integers, divide all the numbers of the system \(\mathfrak{o}\) into \emph{number classes}, so that each class comprises the collection of all the numbers congruent to a given number, which will be the representative of that class, and a closer examination shows us that the number of these classes (except in the single case \(\mu=0\)) is always finite and, moreover, equal to the absolute value of \(N(\mu)\). An immediate consequence of this result is that \(N(\mu)\) will always be \(=\pm 1\) when, and only when, \(\mu\) is a unit. If now a number of the system \(\mathfrak{o}\) is called \emph{decomposable} when it is the product of two numbers of this system neither of which is a unit, it follows obviously from what precedes that every decomposable number can always be represented as the product of a finite number of \emph{indecomposable} factors.

This result still corresponds completely to the law that holds in the theory of rational or complex integers, namely that every composite number can be represented by the product of a finite number of prime factors; but at the same time this is the point where the analogy with the older theory, which has held so far, threatens to break down for good. In his investigations of the domain of numbers that belong to the theory of cyclotomy and thus correspond to equations of the form \(\theta^m=1\), Kummer noticed a phenomenon that generally sets the numbers of this domain apart from those considered before, so completely and so fundamentally that there was scarcely any hope of preserving the simple laws that govern the older theory of numbers. Indeed, whereas in the domain of integers, rational and complex alike, every composite number can be written \emph{in only one way} as a product of prime numbers, in the domains of numbers that Kummer considered we find that a decomposable number can often be represented \emph{in several ways entirely different from one another} as a product of indecomposable numbers, or, what amounts at bottom to the same thing, that not all \emph{indecomposable} numbers have the character of a \emph{prime} number properly so called, which consists in this: a prime number cannot \NFolio{F76}{282}divide a product of two or more factors unless it divides at least one of those factors. But the more hopeless it must have seemed that further investigations of such domains of numbers would succeed\Fn{In the memoir \emph{De numeris complexis qui radicibus unitatis et numeris integris realibus constant} (\emph{Vratislaviæ}, 1844, § 8), Kummer says: “Maxime dolendum videtur, quod hæc numerorum realium virtus, ut in factores primos dissolvi possint qui pro eodem numero semper iidem sint, non eadem est numerorum complexorum, quæ si esset tota hæc doctrina, quæ magnis adhuc difficultatibus laborat, facile absolvi et ad finem perduci posset.”\Qm{10}}\Qt{10}{“It seems most regrettable that this virtue of the real numbers, that they can be resolved into prime factors that are always the same for the same number, does not belong equally to the complex numbers; if it did, this whole theory, which still labors under great difficulties, could easily be completed and brought to a conclusion.”}, the more grateful we must be for Kummer's persevering efforts, which were finally rewarded by a truly great and fruitful discovery. This mathematician succeeded\Fn{\emph{Zur Theorie der complexen Zahlen} (\emph{Journal de Crelle}, vol. 35).} in bringing all the apparent irregularities under rigorous laws, and by considering numbers that are indecomposable but lack the character of true prime numbers as products of \emph{ideal} prime factors, which appear and make their effects felt only in combination, not in isolation, he arrived at the surprising result that the laws of divisibility in the domains of numbers he studied now coincide completely with those that govern the domain of rational integers. In every question of divisibility, whether it plays an active or a passive role, a number that is not a unit behaves either as a prime number or as a number formed by multiplying completely determined prime factors, whether existing or ideal. Two ideal numbers, prime or composite, that turn into two existing numbers when combined with one and the same ideal number are called \emph{equivalent}, and all ideal numbers equivalent to the same given ideal number form a \emph{class of ideal numbers}; the collection of all existing numbers, which are considered a special case of ideal numbers, forms the \emph{principal class}; to each class there corresponds a system of infinitely many equivalent homogeneous \emph{forms} in \(n\) variables and of degree \(n\), which can be decomposed into \(n\) linear factors with algebraic coefficients; the number of these classes is finite, and Kummer succeeded in extending the principles by which Dirichlet found the number of classes of binary quadratic forms so that they could be used to find this number as well.

\NFolio{F76}{283}The great success of Kummer's investigations in the domain of cyclotomy gave reason to suppose that the same laws held in \emph{all} domains of numbers \(\mathfrak{o}\) of the most general kind discussed above. In my investigations, which were meant to settle the question once and for all, I began by relying on the theory of higher congruences, because I had already noticed that using this theory could considerably shorten Kummer's investigations; but although this brought me very close to the goal I was working toward, I did not succeed by this route in bringing certain apparent exceptions under the laws established for the other cases. I did not reach the general theory without exceptions, which I first published in the place mentioned above, until I had entirely abandoned the old, more formal approach and replaced it with another that starts from the simplest fundamental conception and keeps its eye directly on the goal. On this approach I no longer need any new creation such as Kummer's \emph{ideal number}; it is quite enough to consider the \emph{system of numbers that actually exist} which I call an \emph{ideal}. Since the power of this concept rests on its extreme simplicity, and what I want above all is to inspire confidence in it, I will try to set out the sequence of ideas that led me to this concept.

Kummer did not define ideal numbers themselves, but only divisibility by these numbers. If a number \(\alpha\) has a certain property \(A\), which always consists in \(\alpha\) satisfying one or more congruences, he says that \(\alpha\) is divisible by a definite ideal number, corresponding to the property \(A\). Although introducing new numbers in this way is quite legitimate, there is, for one thing, a danger that the way of speaking that was chosen, which talks of definite ideal numbers and their products, and the presumed analogy with the theory of rational numbers may lead us to hasty conclusions and so to insufficient proofs, and indeed this pitfall is not always entirely avoided. On the other hand, an exact definition common to \emph{all} the ideal numbers to be introduced into a given domain of numbers \(\mathfrak{o}\), and at the same time a general definition of their multiplication, seem \NFolio{F76}{284}all the more necessary because these ideal numbers do not exist at all in the domain of numbers under consideration, \(\mathfrak{o}\). To meet these requirements, it will be necessary and sufficient to establish once and for all what all the properties \(A\), \(B\), \(C\), \(\ldots\) have in common that always serve, and alone serve, to introduce definite ideal numbers, and then to show in general how from two of these properties \(A\), \(B\), to which two definite ideal numbers correspond, we can deduce the property \(C\) that is to correspond to the product of these two ideal numbers\Fn{The legitimacy, or rather the necessity, of such requirements, which should always be observed when we introduce or create new arithmetical elements, will become still clearer if we compare the introduction of \emph{irrational real} numbers, a subject I dealt with in a separate work (\emph{Stetigkeit und irrationale Zahlen}; Braunschweig, 1872). If we take the arithmetic of the \emph{rational} numbers, whose collection we will denote by \(R\), to be firmly established, the question is how to introduce the irrational numbers and define the operations of addition, subtraction, multiplication, and division to be carried out on them. My first requirement is that arithmetic be kept free of any admixture of foreign elements, and for that reason I reject the definition on which a number is the ratio of two magnitudes of the same kind; rather, the definition or creation of an irrational number must be based solely on phenomena that we can already see clearly \emph{in the domain} \(R\). Second, we must require that all irrational real numbers can be generated at once by a common definition, and not successively as roots of equations, as logarithms, and so on. Third, the definition must also allow us to define perfectly clearly the calculations (addition, etc.) we will have to carry out on the new numbers. All this can be done as follows, and I will only sketch the method here: \NPar 1° I call any partition of all the rational numbers into two categories a \emph{cut} of the domain \(R\) if every number in the first category is algebraically less than every number in the second. \NPar 2° Any given rational number \(a\) \emph{generates} a definite cut (or two cuts that are not essentially different), since any rational number will be placed in the first or the second category according as it is algebraically less than or greater than \(a\) (while \(a\) itself can be entered at will in either category). \NPar 3° There are infinitely many cuts that \emph{cannot} be generated by rational numbers in the way indicated: for every cut of this kind, we create a particular \emph{irrational} number, corresponding to that cut (or generating it), and introduce it into arithmetic. \NPar 4° Let \(\alpha\), \(\beta\) be any two real numbers (rational or irrational); from the cuts they generate it is easy to define whether \(\alpha>\beta\) or \(\alpha<\beta\); moreover, by means of these two cuts it is easy to define the four cuts that are to correspond to the sum, difference, product, and quotient of the two numbers \(\alpha\), \(\beta\). This defines the four fundamental operations of arithmetic for any two real numbers without any obscurity, and we can actually \emph{prove} propositions such as, for example, the equality \(\sqrt{2}.\sqrt{3}=\sqrt{6}\), which has not yet been done, as far as I know, in the strict sense of the word. \NPar 5° The irrational numbers defined in this way, together with the rational numbers, form a domain \(\mathfrak{R}\) that has no gaps and is \emph{continuous}; every cut of this domain \(\mathfrak{R}\) will be produced by a definite number of the same domain; it is impossible to fit any further numbers into this domain \(\mathfrak{R}\).}.

\NFolio{F76}{285}The following reflections make this problem essentially simpler. Since a characteristic property \(A\) of this kind serves to define not an ideal number itself, but only the divisibility of numbers contained in \(\mathfrak{o}\) by an ideal number, we are naturally led to consider the collection \(\mathfrak{a}\) of \emph{all} those numbers \(\alpha\) of the domain \(\mathfrak{o}\) that are divisible by a definite ideal number; for short, I will from now on call such a system \(\mathfrak{a}\) an \emph{ideal}, so that to every definite ideal number there corresponds a definite \emph{ideal} \(\mathfrak{a}\). Now conversely, since the property \(A\), that is, the divisibility of a number \(\alpha\) by the ideal number, consists solely in \(\alpha\) belonging to the corresponding ideal \(\mathfrak{a}\), we can, instead of considering the properties \(A\), \(B\), \(C\), \(\ldots\) that defined how the ideal numbers were introduced, consider the corresponding ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\), to establish what they have in common and what sets them apart. If we now bear in mind that the only purpose of introducing ideal numbers is to bring the laws of divisibility in the domain of numbers \(\mathfrak{o}\) into complete conformity with the theory of rational numbers, it is obviously necessary to consider the numbers that actually exist in \(\mathfrak{o}\), which after all are the first to appear as factors of composite numbers, only as a special case of ideal numbers; if, then, \(\mu\) is a given number of \(\mathfrak{o}\), the system \(\mathfrak{a}\) of all numbers \(\alpha=\mu\omega\) of the domain \(\mathfrak{o}\) divisible by \(\mu\) will likewise have the essential character of an ideal, and will be called a \emph{principal ideal}; this system is obviously unchanged when we replace \(\mu\) by \(\varepsilon\mu\), where \(\varepsilon\) denotes any unit contained in \(\mathfrak{o}\). Now the concept of an integer established above immediately gives the following two elementary theorems on divisibility:

1° If the two integers \(\alpha=\mu\omega\), \(\alpha'=\mu\omega'\) are divisible by the integer \(\mu\), their sum \(\alpha+\alpha'=\mu(\omega+\omega')\) and their difference \NFolio{F76}{286}\(\alpha-\alpha'=\mu(\omega-\omega')\) will also be divisible by \(\mu\), since the sum \(\omega+\omega'\) and the difference \(\omega-\omega'\) of two integers \(\omega\), \(\omega'\) are themselves integers too.

2° If \(\alpha=\mu\omega\) is divisible by \(\mu\), every number \(\alpha\omega'=\mu(\omega\omega')\) divisible by \(\alpha\) will also be divisible by \(\mu\), since every product \(\omega\omega'\) of two integers \(\omega\), \(\omega'\) is itself an integer too.

If we apply these theorems, which hold for all integers, to the numbers \(\omega\) of our domain of numbers \(\mathfrak{o}\), denoting one particular such number by \(\mu\) and the corresponding principal ideal by \(\mathfrak{a}\), we get the following two fundamental properties of such a system of numbers \(\mathfrak{a}\):

I. \emph{The sums and differences of any two numbers of the system \(\mathfrak{a}\) are always numbers in that same system \(\mathfrak{a}\).}

II. \emph{Every product of a number of the system \(\mathfrak{a}\) by a number of the system \(\mathfrak{o}\) is a number of the system \(\mathfrak{a}\).}

Now, since our aim in introducing ideal numbers and a corresponding way of speaking is to bring the laws of divisibility in the domain of numbers \(\mathfrak{o}\) into complete conformity, in general, with those that prevail in the domain of rational integers, it follows that the definitions of ideal numbers and of divisibility by those numbers must be framed in such a way that the two elementary theorems above, 1° and 2°, still hold even if \(\mu\) is not an existing number but an ideal number, and so the two properties I and II will belong not only to principal ideals but also to \emph{all} ideals. We have thus found a character \emph{common} to all ideals; to every existing or ideal number there corresponds a completely determined ideal \(\mathfrak{a}\), which always has both properties I and II.

But a fact of the highest importance, and one whose truth I was able to prove rigorously only after many unsuccessful efforts and after overcoming great difficulties, is that conversely every system \(\mathfrak{a}\) that has properties I and II is also an ideal, that is, \(\mathfrak{a}\) forms the collection of all the numbers \(\alpha\) of the domain \(\mathfrak{o}\) that are divisible by a definite existing number, or by an ideal number indispensable to completing the theory. The two properties I and II are therefore not only the necessary conditions but also the sufficient conditions \NFolio{F76}{287}for a system of numbers \(\mathfrak{a}\) to be an ideal; any other condition we might wish to impose on the systems of numbers \(\mathfrak{a}\), if it were not a simple consequence of properties I and II, would make it impossible to give a complete account of all the phenomena of divisibility in the domain \(\mathfrak{o}\).

Once I had established this, I was naturally led to base the whole theory of numbers in the domain \(\mathfrak{o}\) on this simple definition, entirely free from any obscurity and from any assumption of ideal numbers\Fn{It is of course permissible, though by no means necessary, to assign to every \emph{ideal} such as \(\mathfrak{a}\) an \emph{ideal number} that generates it, if it is not a principal ideal.}:

\emph{Any system \(\mathfrak{a}\) of integers of the field \(\Omega\) that has properties I and II is called} an ideal of this field.

The divisibility of a number \(\alpha\) by a number \(\mu\) consists in \(\alpha\) being a number \(\mu\omega\) of the principal ideal that corresponds to the number \(\mu\) and can conveniently be denoted by \(\mathfrak{o}(\mu)\) or \(\mathfrak{o}\mu\); and from property II or theorem 2° it follows that at the same time all the numbers of the principal ideal \(\mathfrak{o}\alpha\) are also numbers of the principal ideal \(\mathfrak{o}\mu\). Conversely, it is obvious that \(\alpha\) is indeed divisible by \(\mu\) if all the numbers of the ideal \(\mathfrak{o}\alpha\), and hence \(\alpha\) itself, are contained in the ideal \(\mathfrak{o}\mu\). This leads us to establish the following concept of \emph{divisibility}, not only for principal ideals but also for all ideals:

\emph{An ideal \(\mathfrak{a}\) is called} divisible \emph{by an ideal \(\mathfrak{b}\), or a multiple of \(\mathfrak{b}\), and \(\mathfrak{b}\) a divisor of \(\mathfrak{a}\), when all the numbers of the ideal \(\mathfrak{a}\) are also contained in \(\mathfrak{b}\). An ideal \(\mathfrak{p}\), different from \(\mathfrak{o}\), that has no divisor other than \(\mathfrak{o}\) and \(\mathfrak{p}\) is called a} prime ideal\FnAgain.

This divisibility of ideals, \emph{which obviously includes that of numbers}, must first of all be kept clearly apart from the following concept of \emph{multiplication} and of the \emph{products} of two ideals:

\emph{If \(\alpha\) runs through all the numbers of an ideal \(\mathfrak{a}\) and \(\beta\) through all the numbers of an ideal \(\mathfrak{b}\), all products of the form \(\alpha\beta\) and all sums of these products will form an ideal, which will be called the product of the ideals \(\mathfrak{a}\), \(\mathfrak{b}\) and will be denoted by \(\mathfrak{a}\mathfrak{b}\)}\Fn{At the same time the ideal number corresponding to the ideal \(\mathfrak{a}\mathfrak{b}\) would be called \emph{divisible} by the ideal number corresponding to the ideal \(\mathfrak{b}\); to a prime ideal there would correspond a \emph{prime} ideal number.}.

Now it is true that we see at once that the product \(\mathfrak{a}\mathfrak{b}\) is divisible \NFolio{F76}{288}by \(\mathfrak{a}\) as well as by \(\mathfrak{b}\); but we can establish the full connection between the two concepts of divisibility and multiplication of ideals only after overcoming difficulties characteristic of the subject and rooted deep in its nature; this connection is expressed essentially by the following two theorems:

\emph{If the ideal \(\mathfrak{c}\) is divisible by the ideal \(\mathfrak{a}\), there will always be an ideal \(\mathfrak{b}\), and only one, such that the product \(\mathfrak{a}\mathfrak{b}\) is identical with \(\mathfrak{c}\).}

\emph{Every ideal other than \(\mathfrak{o}\) either is a prime ideal or can be represented, and in only one way, as a product of ideals that are all prime.}

In this memoir I will confine myself to proving these results with complete rigor and by a synthetic method. This is the very \emph{foundation} of the full theory of ideals and decomposable forms, which offers mathematicians an inexhaustible field of research. Of all the further developments, for which I must refer to the account in Dirichlet's \emph{Vorlesungen über Zahlentheorie} and to some memoirs that will appear later, I have included in the present memoir only the division of ideals into \emph{classes} and the proof that the number of these \emph{ideal classes} (or of the corresponding classes of forms) is finite. The first section contains only the propositions indispensable for our present purpose, taken from an auxiliary theory that is also important for other investigations and of which I will publish a full account elsewhere. The second section, which is meant to clarify by means of completely specified numerical examples the general concepts that are to be introduced later, could be left out altogether; but I have kept it because it may make the following sections easier to understand, in which the reader will find the theory of the integers of any field of finite degree developed as far as indicated above. For this it is enough to borrow only the first elements of the general theory of fields, a theory whose further development would readily lead to the algebraic principles invented by Galois, which in turn serve as a basis for deeper investigations in the theory of ideals.

\NFolio{F77a}{17}\Head{\SecMark{F76-h283}{I. Auxiliary Theorems in the Theory of Modules}I.}
\Head{Auxiliary Theorems in the Theory of Modules.}
As is clear from the \emph{Introduction}, in what follows we will very often have to consider systems of numbers that reproduce themselves under \emph{addition} and \emph{subtraction}; developing the general properties of such systems is the object of a rather extensive theory, which can also be used for other investigations, though for our purpose its first elements are sufficient. So as not to interrupt our exposition later, and at the same time to bring out more clearly the scope of the various concepts on which the theory of algebraic integers that follows is based, it seems appropriate to establish beforehand a small number of very simple theorems, though it is only in their applications that they can offer any real interest.

\NFolio{F77a}{18}\Head{\SecMark{F76-s1}{§ 1. –- Modules and Their Divisibility}§ 1. --- \emph{Modules and Their Divisibility.}}
1° A system \(\mathfrak{a}\) of real or complex numbers will be called a \emph{module} when all the sums and differences of these numbers belong to that same system \(\mathfrak{a}\).

So if \(\alpha\) is a given number of the module \(\mathfrak{a}\), all the numbers
\[\begin{aligned} &\alpha+\alpha=2\alpha,\quad 2\alpha+\alpha=3\alpha,\quad \ldots,\\ &\alpha-\alpha=0,\quad 0-\alpha=-\alpha,\quad -\alpha-\alpha=-2\alpha,\quad \ldots, \end{aligned}\]
and hence all the numbers of the form \(x\alpha\), also belong to the module \(\mathfrak{a}\), where \(x\) can take all rational integer values, that is, all the values
\[0,\quad \pm 1,\quad \pm 2,\quad \pm 3,\quad \ldots.\]
Such a system of numbers \(x\alpha\) forms a module by itself, which we will denote by \([\alpha]\); if, consequently, a module contains a number \(\alpha\) different from zero, it will also contain infinitely many numbers distinct from one another. But it is obvious that the number zero, which is contained in every module, already forms a module by itself.

2° A module \(\mathfrak{a}\) will be called \emph{divisible} by the module \(\mathfrak{b}\) or a \emph{multiple} of \(\mathfrak{b}\), and \(\mathfrak{b}\) a \emph{divisor} of \(\mathfrak{a}\), when all the numbers of the module \(\mathfrak{a}\) are also contained in the module \(\mathfrak{b}\).

The zero module is thus a common multiple of all modules; if, in addition, \(\alpha\) is a given number of a module \(\mathfrak{a}\), the module \([\alpha]\) will be divisible by \(\mathfrak{a}\). It is also obvious that every module is divisible by itself, and that two modules \(\mathfrak{a}\), \(\mathfrak{b}\) each divisible by the other are identical, which we will always indicate by \(\mathfrak{a}=\mathfrak{b}\). If, moreover, each of the modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\), \(\ldots\) is divisible by the one immediately following it, it is clear that each will be divisible by all those that follow it.

3° Let \(\mathfrak{a}\), \(\mathfrak{b}\) be any two modules; the system \(\mathfrak{m}\) of all the numbers that belong to both these modules will itself be a module; it will be called the \emph{least common multiple} of \(\mathfrak{a}\), \(\mathfrak{b}\), because every common multiple of \(\mathfrak{a}\), \(\mathfrak{b}\) is divisible by \(\mathfrak{m}\).

Indeed, let \(\mu\), \(\mu'\) be any two numbers of the system \(\mathfrak{m}\), \NFolio{F77a}{19}and hence contained both in \(\mathfrak{a}\) and in \(\mathfrak{b}\); each of the two numbers \(\mu\pm\mu'\) will belong (by 1°) both to the module \(\mathfrak{a}\) and to the module \(\mathfrak{b}\), and hence also to the system \(\mathfrak{m}\), from which it follows that \(\mathfrak{m}\) is a module. Since all the numbers of this module \(\mathfrak{m}\) are contained in \(\mathfrak{a}\) and also in \(\mathfrak{b}\), \(\mathfrak{m}\) is a common multiple of \(\mathfrak{a}\), \(\mathfrak{b}\). If, moreover, the module \(\mathfrak{m}'\) is any common multiple of \(\mathfrak{a}\), \(\mathfrak{b}\), so that \(\mathfrak{m}'\) consists entirely of numbers contained in both \(\mathfrak{a}\) and \(\mathfrak{b}\), these numbers (by the definition of the system \(\mathfrak{m}\)) will also be contained in \(\mathfrak{m}\), that is, \(\mathfrak{m}'\) is divisible by \(\mathfrak{m}\).

4° If \(\alpha\) runs in turn through all the numbers of a module \(\mathfrak{a}\), and \(\beta\) likewise through all the numbers of a module \(\mathfrak{b}\), the system \(\mathfrak{d}\) of all the numbers of the form \(\alpha+\beta\) will form a module; this module will be called the \emph{greatest common divisor} of \(\mathfrak{a}\), \(\mathfrak{b}\), because every common divisor of \(\mathfrak{a}\), \(\mathfrak{b}\) is also a divisor of \(\mathfrak{d}\).

Indeed, any two numbers \(\delta\), \(\delta'\) of the system \(\mathfrak{d}\) can be written in the form \(\delta=\alpha+\beta\), \(\delta'=\alpha'+\beta'\), where \(\alpha\), \(\alpha'\) belong to the module \(\mathfrak{a}\) and \(\beta\), \(\beta'\) to the module \(\mathfrak{b}\), so we have
\[\delta\pm\delta'=(\alpha\pm\alpha')+(\beta\pm\beta');\]
and since the numbers \(\alpha\pm\alpha'\) are contained in \(\mathfrak{a}\) and the numbers \(\beta\pm\beta'\) in \(\mathfrak{b}\), the numbers \(\delta\pm\delta'\) will also belong to the system \(\mathfrak{d}\), that is, \(\mathfrak{d}\) is a module. Since zero is contained in every module, all the numbers \(\alpha=\alpha+0\) of the module \(\mathfrak{a}\) and all the numbers \(\beta=0+\beta\) of the module \(\mathfrak{b}\) belong to the module \(\mathfrak{d}\), which is consequently a common divisor of \(\mathfrak{a}\) and \(\mathfrak{b}\). If, moreover, the module \(\mathfrak{d}'\) is any common divisor of \(\mathfrak{a}\), \(\mathfrak{b}\), so that all the numbers \(\alpha\) and all the numbers \(\beta\) are contained in \(\mathfrak{d}'\), then (by 1°) all the numbers \(\alpha+\beta\), that is, all the numbers of the module \(\mathfrak{d}\), will also belong to the module \(\mathfrak{d}'\); so \(\mathfrak{d}\) is divisible by \(\mathfrak{d}'\).

Now that we have worked through these proofs rigorously, we need not show how the concepts of least common multiple and greatest common divisor are to be understood for any number of modules (even infinitely many). It may be useful, however, to justify the language we have chosen by the following remark: If \(a\), \(b\) are two given rational integers, \(m\) their least common \NFolio{F77a}{20}multiple, and \(d\) their greatest common divisor, it follows from the first elements of the theory of numbers that \([m]\) is the least common multiple and \([d]\) the greatest common divisor of the two modules \([a]\) and \([b]\). We will soon see, moreover, that the propositions of the theory of numbers that concern this case can conversely be deduced from the theory of modules.

\Head{\SecMark{F76-s2}{§ 2. –- Congruences and Number Classes}§ 2. --- \emph{Congruences and Number Classes.}}
1° Let \(\mathfrak{a}\) be a module; any two numbers \(\omega\), \(\omega'\) will be called \emph{congruent} or \emph{incongruent} with respect to \(\mathfrak{a}\) according as their difference \(\pm(\omega-\omega')\) is or is not contained in \(\mathfrak{a}\). The \emph{congruence} of the numbers \(\omega\), \(\omega'\) with respect to the module \(\mathfrak{a}\) will be indicated by the notation
\[\omega\equiv\omega'\Mod{\mathfrak{a}}.\]
The following simple propositions follow immediately, and we need not give their proofs:

If \(\omega\equiv\omega'\Mod{\mathfrak{a}}\), and \(\omega'\equiv\omega''\Mod{\mathfrak{a}}\), we will also have \(\omega\equiv\omega''\Mod{\mathfrak{a}}\).

If \(\omega\equiv\omega'\Mod{\mathfrak{a}}\), and \(x\) is any rational integer, we will have \(x\omega\equiv x\omega'\Mod{\mathfrak{a}}\).

If \(\omega\equiv\omega'\Mod{\mathfrak{a}}\), and \(\omega''\equiv\omega'''\Mod{\mathfrak{a}}\), we will also have \(\omega\pm\omega''\equiv\omega'\pm\omega'''\Mod{\mathfrak{a}}\).

If \(\omega\equiv\omega'\Mod{\mathfrak{a}}\), and the module \(\mathfrak{d}\) is a divisor of \(\mathfrak{a}\), we will also have \(\omega\equiv\omega'\Mod{\mathfrak{d}}\).

If \(\omega\equiv\omega'\Mod{\mathfrak{a}}\), and \(\omega\equiv\omega'\Mod{\mathfrak{b}}\), we will also have \(\omega\equiv\omega'\Mod{\mathfrak{m}}\), where \(\mathfrak{m}\) is the least common multiple of \(\mathfrak{a}\), \(\mathfrak{b}\).

2° The first of the preceding theorems leads us to introduce the concept of a \emph{number class} with respect to the module \(\mathfrak{a}\): by this we will mean the collection of all those numbers, and only those, that are congruent to a given number and so also to one another, with respect to \(\mathfrak{a}\). Such a class with respect to \(\mathfrak{a}\) is therefore completely determined when just one of the numbers it contains is given, and any number can be taken as a \emph{representative} of an entire class. The numbers of the module \(\mathfrak{a}\), for example, themselves form such a class, represented by the number zero.

If now \(\mathfrak{b}\) is a second module, we can always choose \NFolio{F77a}{21}a finite or infinite number of numbers in that module,
\[\beta_1,\quad \beta_2,\quad \beta_3,\quad \ldots,\tag{\(\beta_r\)}\]
in such a way that every number contained in \(\mathfrak{b}\) is congruent with respect to the module \(\mathfrak{a}\) to one and only one of these numbers. Such a system of numbers \(\beta_r\) of the module \(\mathfrak{b}\), which are all incongruent with respect to \(\mathfrak{a}\) but also represent all the classes that have numbers in common with \(\mathfrak{b}\), I will call \emph{a complete system of representatives of the module \(\mathfrak{b}\) with respect to the module \(\mathfrak{a}\)}, and the number of these numbers \(\beta_r\), or of the classes they represent, if finite, will be denoted by \((\mathfrak{b},\mathfrak{a})\); if, on the other hand, there are infinitely many representatives \(\beta_r\), it is convenient to assign the value zero to the symbol \((\mathfrak{b},\mathfrak{a})\). A closer look at such a system of representatives \((\beta_r)\) now leads to the following theorem:

3° Let \(\mathfrak{a}\), \(\mathfrak{b}\) be any two modules, \(\mathfrak{m}\) their least common multiple, and \(\mathfrak{d}\) their greatest common divisor; every complete system of representatives of the module \(\mathfrak{b}\) with respect to \(\mathfrak{a}\) will at the same time be a complete system of representatives of the module \(\mathfrak{b}\) with respect to \(\mathfrak{m}\), as well as of the module \(\mathfrak{d}\) with respect to \(\mathfrak{a}\), and so we will have
\[(\mathfrak{b},\mathfrak{a})=(\mathfrak{b},\mathfrak{m})=(\mathfrak{d},\mathfrak{a}).\]

It is obvious, first, that any two numbers \(\beta\), \(\beta'\) of the module \(\mathfrak{b}\) that are congruent with respect to \(\mathfrak{a}\) are congruent with respect to \(\mathfrak{m}\), since \(\beta-\beta'\) is contained both in \(\mathfrak{a}\) and in \(\mathfrak{b}\), and hence also in \(\mathfrak{m}\). Now, since every number \(\beta\) of the module \(\mathfrak{b}\) is congruent to one of the representatives \(\beta_r\) with respect to \(\mathfrak{a}\) and hence also with respect to \(\mathfrak{m}\), and since any two distinct representatives \(\beta_r\) are incongruent with respect to \(\mathfrak{a}\) and hence also with respect to \(\mathfrak{m}\), these numbers \(\beta_r\) belonging to the module \(\mathfrak{b}\) will form a complete system of representatives of the module \(\mathfrak{b}\) with respect to \(\mathfrak{m}\). We prove the second part in exactly the same way: the same numbers \(\beta_r\), since \(\mathfrak{b}\) is divisible by \(\mathfrak{d}\), are contained in \(\mathfrak{d}\) and, by hypothesis, are incongruent with respect to \(\mathfrak{a}\); and since every number \(\delta\) contained in \(\mathfrak{d}\) is of the form \(\alpha+\beta\), where \(\alpha\) is contained in \(\mathfrak{a}\) and \(\beta\) in \(\mathfrak{b}\), we have
\[\delta=\alpha+\beta\equiv\beta\Mod{\mathfrak{a}};\]
and since \(\beta\), and therefore also \(\delta\), is congruent to one of the numbers \(\beta_r\) with respect to \(\mathfrak{a}\), the numbers \(\beta_r\) will form a complete system of representatives of the module \(\mathfrak{d}\) with respect to \(\mathfrak{a}\).

\Right{Q. E. D.}
\NFolio{F77a}{22}If \(\mathfrak{b}\) is divisible by \(\mathfrak{a}\), we will have \((\mathfrak{b},\mathfrak{a})=1\), since all the numbers contained in \(\mathfrak{b}\) are \(\equiv 0\Mod{\mathfrak{a}}\); conversely, if \((\mathfrak{b},\mathfrak{a})=1\), \(\mathfrak{b}\) will be divisible by \(\mathfrak{a}\), since all the numbers contained in \(\mathfrak{b}\) are congruent to one another and hence \(\equiv 0\Mod{\mathfrak{a}}\); at the same time we obviously have \(\mathfrak{m}=\mathfrak{b}\), \(\mathfrak{d}=\mathfrak{a}\).

4° If \(\mathfrak{b}\) is a divisor of \(\mathfrak{a}\) and at the same time a multiple of \(\mathfrak{c}\), and if in addition \(\beta_r\) runs in turn through all the representatives of \(\mathfrak{b}\) with respect to \(\mathfrak{a}\), and \(\gamma_s\) likewise through all the representatives of \(\mathfrak{c}\) with respect to \(\mathfrak{b}\), then all the numbers \(\beta_r+\gamma_s\) will form a complete system of representatives of the module \(\mathfrak{c}\) with respect to \(\mathfrak{a}\), and so we will have
\[(\mathfrak{c},\mathfrak{a})=(\mathfrak{c},\mathfrak{b})(\mathfrak{b},\mathfrak{a}).\]

For, \emph{first}, all these numbers \(\beta_r+\gamma_s\) belong to the module \(\mathfrak{c}\), since \(\beta_r\) is contained in \(\mathfrak{b}\) and hence also in \(\mathfrak{c}\), and \(\gamma_s\) is also contained in \(\mathfrak{c}\). \emph{Second}, they are all incongruent with respect to \(\mathfrak{a}\); indeed, if \(\beta'\), \(\beta''\) denote particular values of \(\beta_r\), and \(\gamma'\), \(\gamma''\) particular values of \(\gamma_s\), then from the hypothesis \(\beta'+\gamma'\equiv\beta''+\gamma''\Mod{\mathfrak{a}}\) it would first follow, since \(\mathfrak{a}\) is divisible by \(\mathfrak{b}\) and \(\beta'\equiv\beta''\equiv 0\Mod{\mathfrak{b}}\), that \(\gamma'\equiv\gamma''\Mod{\mathfrak{b}}\); but since \(\gamma'\), \(\gamma''\) are particular terms of the sequence of numbers through which \(\gamma_s\) runs, and any two distinct numbers in this sequence are also incongruent with respect to \(\mathfrak{b}\), we must have \(\gamma'=\gamma''\), and consequently the preceding assumption becomes \(\beta'\equiv\beta''\Mod{\mathfrak{a}}\); now, since \(\beta'\), \(\beta''\) are likewise particular terms of the sequence of numbers through which \(\beta_r\) runs, and any two distinct numbers in this sequence are also incongruent with respect to \(\mathfrak{a}\), we must have \(\beta'=\beta''\), which proves the assertion above. \emph{Third}, we have to show that every number \(\gamma\) contained in \(\mathfrak{c}\) is congruent to one of the numbers \(\beta_r+\gamma_s\) with respect to \(\mathfrak{a}\); indeed, since every number \(\gamma\) is congruent to one of the numbers \(\gamma_s\) with respect to \(\mathfrak{b}\), we can write \(\gamma=\beta+\gamma_s\), where \(\beta\) denotes a number of the module \(\mathfrak{b}\); moreover, since each such number \(\beta\) is congruent to one of the numbers \(\beta_r\) with respect to \(\mathfrak{a}\), we can write \(\beta=\alpha+\beta_r\), where \(\alpha\) denotes a number of the module \(\mathfrak{a}\); we will therefore have
\[\gamma=\beta+\gamma_s=\alpha+\beta_r+\gamma_s\equiv\beta_r+\gamma_s\Mod{\mathfrak{a}}.\]

\Right{Q. E. D.}
5° Let \(\mathfrak{m}\) be the least common multiple, \(\mathfrak{d}\) the greatest common \NFolio{F77a}{23}divisor of the two modules \(\mathfrak{a}\), \(\mathfrak{b}\), and let \(\varrho\), \(\sigma\) be two given numbers; the system of the two congruences
\[\omega\equiv\varrho\Mod{\mathfrak{a}},\quad \omega\equiv\sigma\Mod{\mathfrak{b}}\]
will always have a common root if and only if
\[\varrho\equiv\sigma\Mod{\mathfrak{d}},\]
and all the numbers \(\omega\) will form a definite number class with respect to the module \(\mathfrak{m}\).

Indeed, if there is a number \(\omega\) satisfying both congruences, the numbers \(\omega-\varrho\), \(\omega-\sigma\) will be contained in \(\mathfrak{a}\), \(\mathfrak{b}\), respectively, and hence will both be contained in \(\mathfrak{d}\), so their difference \(\varrho-\sigma\) will also be contained in \(\mathfrak{d}\), that is, the stated condition \(\varrho\equiv\sigma\Mod{\mathfrak{d}}\) is necessary; conversely, if it holds, there will be (by the definition of \(\mathfrak{d}\) in \Go{en-F76-s1}{§ 1}, 4°) a number \(\alpha\) in \(\mathfrak{a}\) and a number \(\beta\) in \(\mathfrak{b}\) for which the sum satisfies \(\alpha+\beta=\varrho-\sigma\), and so the number \(\omega=\varrho-\alpha=\sigma+\beta\) will satisfy both congruences; the stated condition is therefore also sufficient. If, in addition, \(\omega'\) is any number satisfying the same conditions as \(\omega\), then \(\omega'-\omega\) will be contained both in \(\mathfrak{a}\) and in \(\mathfrak{b}\), and hence also in \(\mathfrak{m}\), that is, we will have \(\omega'\equiv\omega\Mod{\mathfrak{m}}\), and conversely, every number \(\omega'\) in the class represented by \(\omega\) with respect to \(\mathfrak{m}\) will satisfy both congruences.

\Right{Q. E. D.}
\Head{\SecMark{F76-s3}{§ 3. –- Finite Modules}§ 3. --- \emph{Finite Modules.}}
1° Let \(\beta_1\), \(\beta_2\), \(\beta_3\), \(\ldots\), \(\beta_n\) be given numbers; all the numbers of the form
\[\beta=y_1\beta_1+y_2\beta_2+y_3\beta_3+\ldots+y_n\beta_n,\]
where \(y_1\), \(y_2\), \(y_3\), \(\ldots\), \(y_n\) denote arbitrary rational integers, obviously constitute a module, which we will call a \emph{finite} module and denote by \([\beta_1,\penalty300 \beta_2,\penalty300 \beta_3,\penalty300 \ldots,\penalty300 \beta_n]\); the complex of constants \(\beta_1\), \(\beta_2\), \(\beta_3\), \(\ldots\), \(\beta_n\) will be called the \emph{basis} of the module.

This module \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_n]\) is obviously the greatest common \NFolio{F77a}{24}divisor of the \(n\) finite modules \([\beta_1]\), \([\beta_2]\), \(\ldots\), \([\beta_n]\); it would be easy to show that every multiple of a finite module is likewise a finite module; but here I will confine myself to proving the following fundamental theorem, which will have important applications later.

2° If all the numbers of a finite module \(\mathfrak{b}=[\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_n]\) can be turned into numbers of a module \(\mathfrak{a}\) by multiplying them by nonzero rational numbers, the least common multiple \(\mathfrak{m}\) of \(\mathfrak{a}\), \(\mathfrak{b}\) will be a finite module, and we can choose a system of \(\frac{1}{2}(n+1)n\) rational integers \(a\) such that the \(n\) numbers
\[\begin{array}{l} \mu_1=a_1'\beta_1,\\ \mu_2=a_1''\beta_1+a_2''\beta_2,\\ \mu_3=a_1'''\beta_1+a_2'''\beta_2+a_3'''\beta_3,\\ \hdotsfor{1},\\ \mu_n=a_1^{(n)}\beta_1+a_2^{(n)}\beta_2+a_3^{(n)}\beta_3+\ldots+a_n^{(n)}\beta_n\end{array}\]
form a basis of \(\mathfrak{m}\) and at the same time we have
\[(\mathfrak{b},\mathfrak{a})=(\mathfrak{b},\mathfrak{m})=a_1'a_2''a_3'''\ldots a_n^{(n)}.\]

By hypothesis, there are \(n\) nonzero fractions,
\[\frac{s_1}{t_1},\quad \frac{s_2}{t_2},\quad \frac{s_3}{t_3},\quad \ldots,\quad \frac{s_n}{t_n},\]
whose numerators and denominators are rational integers, such that the \(n\) products
\[\frac{s_1}{t_1}\beta_1,\quad \frac{s_2}{t_2}\beta_2,\quad \frac{s_3}{t_3}\beta_3,\quad \ldots,\quad \frac{s_n}{t_n}\beta_n\]
belong to the module \(\mathfrak{a}\); now, since any numbers of a module \(\mathfrak{a}\), when multiplied by rational integers \(t_1\), \(t_2\), \(t_3\), \(\ldots\), \(t_n\), always become numbers of the same module \(\mathfrak{a}\) (\Go{en-F76-s1}{§ 1}, 1°), the products \(s_1\beta_1\), \(s_2\beta_2\), \(s_3\beta_3\), \(\ldots\), \(s_n\beta_n\) belong to this module as well; and if we denote by \(s\) the absolute value of the product \(s_1s_2s_3\ldots s_n\), the numbers \(s\beta_1\), \(s\beta_2\), \(s\beta_3\), \(\ldots\), \(s\beta_n\), and hence also all the products \(s\beta\), will likewise belong to the module \(\mathfrak{a}\), where \(\beta\) denotes any number whatever of the module \(\mathfrak{b}\).

\NFolio{F77a}{25}Now let \(\nu\) be a given index in the sequence \(1\), \(2\), \(\ldots\), \(n\); among the numbers of the module \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_\nu]\), which is divisible by \(\mathfrak{b}\), let us denote by
\[\mu_\nu'=y_1\beta_1+y_2\beta_2+\ldots+y_\nu\beta_\nu\]
all those which, like \(s\beta_\nu\), for example, belong at the same time to the module \(\mathfrak{a}\) and hence also to the module \(\mathfrak{m}\); among these numbers \(\mu_\nu'\) there must be at least one number
\[\mu_\nu=a_1^{(\nu)}\beta_1+a_2^{(\nu)}\beta_2+\ldots+a_\nu^{(\nu)}\beta_\nu\]
in which \(y_\nu\) takes its \emph{least} \emph{positive} value \(a_\nu^{(\nu)}\). We can then show that in \emph{all} the numbers \(\mu_\nu'\) the coefficient \(y_\nu\) is divisible by \(a_\nu^{(\nu)}\); for we can always write
\[y_\nu=x_\nu a_\nu^{(\nu)}+y_\nu',\]
where \(x_\nu\) and \(y_\nu'\) denote rational integers, the latter satisfying the condition\Fn{This is what the theory of divisibility of rational integers rests on.}
\[0\leqq y_\nu'<a_\nu^{(\nu)},\]
so if we set
\[y_1'=y_1-x_\nu a_1^{(\nu)},\quad y_2'=y_2-x_\nu a_2^{(\nu)},\quad \ldots,\quad y_{\nu-1}'=y_{\nu-1}-x_\nu a_{\nu-1}^{(\nu)},\]
the number
\[\mu_\nu'-x_\nu\mu_\nu=y_1'\beta_1+y_2'\beta_2+\ldots+y_{\nu-1}'\beta_{\nu-1}+y_\nu'\beta_\nu\]
will belong both to the module \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_\nu]\) and to the module \(\mathfrak{m}\), because \(\mu_\nu'\) and \(\mu_\nu\) are contained in \(\mathfrak{m}\). But since (by the definition of \(\mu_\nu\)) in none of these numbers is the coefficient of \(\beta_\nu\) less than \(a_\nu^{(\nu)}\) and at the same time positive, we must have \(y_\nu'=0\), and hence \(y_\nu=x_\nu a_\nu^{(\nu)}\) is divisible by \(a_\nu^{(\nu)}\), which is what we had to show; at the same time,
\[\mu_\nu'-x_\nu\mu_\nu=\mu_{\nu-1}'\]
is a number contained in \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_{\nu-1}]\) and in \(\mathfrak{m}\), or is equal to zero if \(\nu=1\).

\NFolio{F77a}{26}It follows easily that the \(n\) numbers \(\mu_\nu\) that we get by setting \(\nu=n\), \(n-1\), \(\ldots\), \(2\), \(1\) in turn have the properties stated in the theorem to be proved; for every number \(\mu\) of the module \(\mathfrak{m}\), that is, every number \(\mu_n'\) contained both in \(\mathfrak{a}\) and in \(\mathfrak{b}=[\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_n]\), is of the form
\[\mu=\mu_{n-1}'+x_n\mu_n,\]
where \(x_n\) denotes a rational integer and \(\mu_{n-1}'\) a number belonging to both modules \(\mathfrak{a}\) and \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_{n-1}]\) and hence also to the module \(\mathfrak{m}\); every number \(\mu_{n-1}'\) of this kind is of the form
\[\mu_{n-1}'=\mu_{n-2}'+x_{n-1}\mu_{n-1},\]
where \(x_{n-1}\) denotes a rational integer and \(\mu_{n-2}'\) a number belonging to both modules \(\mathfrak{a}\) and \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_{n-2}]\), and so on; finally, every number \(\mu_1'\) belonging to both modules \(\mathfrak{a}\) and \([\beta_1]\) is of the form
\[\mu_1'=x_1\mu_1,\]
where \(x_1\) denotes a rational integer. This proves that every number \(\mu\) of the module \(\mathfrak{m}\) can be represented in the form
\[\mu=x_1\mu_1+x_2\mu_2+\ldots+x_n\mu_n,\]
where \(x_1\), \(x_2\), \(\ldots\), \(x_n\) are rational integers; and since, conversely, every arbitrarily chosen system of rational integers \(x_1\), \(x_2\), \(\ldots\), \(x_n\) certainly produces a number \(\mu\) belonging to the module \(\mathfrak{m}\), because \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_n\) themselves are contained in \(\mathfrak{m}\), these \(n\) numbers \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_n\) will form a basis of the module \(\mathfrak{m}\).

To prove the last part of the theorem, we will now consider all the numbers
\[\beta'=z_1'\beta_1+z_2'\beta_2+\ldots+z_n'\beta_n\]
of the module \(\mathfrak{b}\) in which the rational integers \(z_1'\), \(z_2'\), \(\ldots\), \(z_n'\) satisfy the \(n\) conditions
\[0\leqq z_\nu'<a_\nu^{(\nu)},\]
and we will prove that these numbers \(\beta'\), whose number is obviously equal to \(a_1'a_2''\ldots a_n^{(n)}\), form a complete system of representatives \NFolio{F77a}{27}of the module \(\mathfrak{b}\) with respect to \(\mathfrak{m}\) (or \(\mathfrak{a}\)). Indeed, \emph{first}, all these numbers \(\beta'\) belonging to the module \(\mathfrak{b}\) are incongruent with respect to \(\mathfrak{m}\); for suppose
\[z_1'\beta_1+\ldots+z_n'\beta_n\equiv z_1''\beta_1+\ldots+z_n''\beta_n\Mod{\mathfrak{a}},\]
where the numbers \(z_1''\), \(z_2''\), \(\ldots\), \(z_n''\) satisfy the same \(n\) conditions as the numbers \(z_1'\), \(z_2'\), \(\ldots\), \(z_n'\); if the \(n\) differences
\[z_n'-z_n'',\quad z_{n-1}'-z_{n-1}'',\quad \ldots,\quad z_2'-z_2'',\quad z_1'-z_1''\]
do not all vanish, let \(z_\nu'-z_\nu''\) be the first with a nonzero value, which by symmetry we will assume to be positive, and which is also \(<a_\nu^{(\nu)}\), since the two numbers \(z_\nu'\) and \(z_\nu''\) are \(<a_\nu^{(\nu)}\); then the difference
\[(z_1'-z_1'')\beta_1+\ldots+(z_\nu'-z_\nu'')\beta_\nu\]
would obviously be a number \(\mu_\nu'\) contained in \(\mathfrak{a}\) and in \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_\nu]\) in which the coefficient of \(\beta_\nu\) would be positive and \(<a_\nu^{(\nu)}\), contrary to the definition of the number \(\mu_\nu\); thus any two distinct systems of \(n\) numbers \(z_1'\), \(z_2'\), \(\ldots\), \(z_n'\) satisfying the conditions above also produce two numbers \(\beta'\) of the module \(\mathfrak{b}\) that are incongruent with respect to \(\mathfrak{a}\). \emph{Second}, it is easy to see that any arbitrary number
\[\beta=z_1\beta_1+z_2\beta_2+\ldots+z_n\beta_n\]
of the module \(\mathfrak{b}\) is congruent with respect to \(\mathfrak{a}\) (or \(\mathfrak{m}\)) to one of these numbers \(\beta'\); for if \(z_1\), \(z_2\), \(\ldots\), \(z_n\) are given, it is clear that we can choose in succession the \(n\) rational integers
\[x_n,\quad x_{n-1},\quad \ldots,\quad x_2,\quad x_1\]
so that the \(n\) numbers
\[\begin{array}{l} z_n'=z_n+a_n^{(n)}x_n,\\ z_{n-1}'=z_{n-1}+a_{n-1}^{(n)}x_n+a_{n-1}^{(n-1)}x_{n-1},\\ \hdotsfor{1},\\ z_2'=z_2+a_2^{(n)}x_n+a_2^{(n-1)}x_{n-1}+\ldots+a_2''x_2,\\ z_1'=z_1+a_1^{(n)}x_n+a_1^{(n-1)}x_{n-1}+\ldots+a_1''x_2+a_1'x_1\end{array}\]
satisfy the \(n\) conditions above, \(0\leqq z_\nu'<a_\nu^{(\nu)}\); if we now set \NFolio{F77a}{28}\[\beta'=z_1'\beta_1+z_2'\beta_2+\ldots+z_n'\beta_n,\]
we will have
\[\beta'=\beta+x_1\mu_1+x_2\mu_2+\ldots+x_n\mu_n,\]
and hence \(\beta\equiv\beta'\Mod{\mathfrak{m}}\).

\Right{Q. E. D.}
\Head{\SecMark{F76-s4}{§ 4. –- Irreducible Systems}§ 4. --- \emph{Irreducible Systems.}}
1° A system of \(n\) numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) will be called an \emph{irreducible system}, and these numbers will be called \emph{independent} of one another, when the sum
\[\alpha=x_1\alpha_1+x_2\alpha_2+\ldots+x_n\alpha_n\]
takes a nonzero value for every system of rational integers (or fractional numbers) \(x_1\), \(x_2\), \(\ldots\), \(x_n\) that are not all zero; then any two distinct systems of rational numbers \(x_1\), \(x_2\), \(\ldots\), \(x_n\) will obviously also produce two unequal sums \(\alpha\). In the opposite case, that is, when there is a system of rational numbers \(x_1\), \(x_2\), \(\ldots\), \(x_n\) that do not all vanish and for which the sum \(\alpha\) becomes zero, the system of numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) will be called \emph{reducible}, and the numbers themselves will be \emph{dependent} on one another. If we want to keep this terminology for the case \(n=1\) as well, a single number will obviously form a reducible system or an irreducible system according as it is equal to zero or not. From this definition the following theorems on \emph{determinants} of rational numbers follow easily, and their number could be increased enormously.

2° If the \(n\) numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) are independent of one another, the \(n\) numbers
\[\begin{array}{l} \alpha_1'=c_1'\alpha_1+c_2'\alpha_2+\ldots+c_n'\alpha_n,\\ \alpha_2'=c_1''\alpha_1+c_2''\alpha_2+\ldots+c_n''\alpha_n,\\ \hdotsfor{1},\\ \alpha_n'=c_1^{(n)}\alpha_1+c_2^{(n)}\alpha_2+\ldots+c_n^{(n)}\alpha_n, \end{array}\]
where the \(n^2\) coefficients \(c\) denote rational integers or fractional numbers, will form an irreducible or reducible system, \NFolio{F77a}{29}according as the determinant
\[C=\sum\pm c_1'c_2''\ldots c_n^{(n)}\]
is nonzero or zero.

For if \(x_1\), \(x_2\), \(\ldots\), \(x_n\) denote arbitrary rational numbers that do not all vanish, the sum
\[x_1\alpha_1'+x_2\alpha_2'+\ldots+x_n\alpha_n'=\alpha',\]
since \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) are independent of one another, can vanish only if we have simultaneously
\[\begin{array}{l} c_1'x_1+c_1''x_2+\ldots+c_1^{(n)}x_n=0,\\ c_2'x_1+c_2''x_2+\ldots+c_2^{(n)}x_n=0,\\ \hdotsfor{1},\\ c_n'x_1+c_n''x_2+\ldots+c_n^{(n)}x_n=0, \end{array}\]
which is impossible when \(C\) has a nonzero value, and so in this case the numbers \(\alpha_1'\), \(\alpha_2'\), \(\ldots\), \(\alpha_n'\) are independent of one another. But if \(C=0\), there will always be a system of rational numbers \(x_1\), \(x_2\), \(\ldots\), \(x_n\) that satisfy the preceding equations without all being zero; we see this immediately when all the \(n^2\) coefficients \(c\) vanish; if they do not, then among the minors of \(C\) that do not vanish there will be one, for example the determinant
\[\sum\pm c_1'c_2''\ldots c_r^{(r)},\]
of the \emph{highest} degree \(r<n\), so that all the minors of higher degree vanish; in this case, as is well known, the last \(n-r\) of the equations above will follow identically from the first \(r\), and we can put these in the form
\[\begin{array}{l} x_1=p_{r+1}'x_{r+1}+\ldots+p_n'x_n,\\ \hdotsfor{1},\\ x_r=p_{r+1}^{(r)}x_{r+1}+\ldots+p_n^{(r)}x_n, \end{array}\]
where the \(r(n-r)\) coefficients \(p\) are rational numbers; now if we assign arbitrary rational values to the \(n-r\geqq 1\) quantities \(x_{r+1}\), \(\ldots\), \(x_n\), provided only that they are not all zero, the quantities \(x_1\), \(\ldots\), \(x_r\) will likewise take \NFolio{F77a}{30}rational values, and so we will have a system of \(n\) rational numbers \(x_1\), \(x_2\), \(\ldots\), \(x_n\) that do not all vanish and for which the sum \(\alpha'\) is zero; thus in this case the \(n\) numbers \(\alpha_1'\), \(\alpha_2'\), \(\ldots\), \(\alpha_n'\) will be dependent on one another.

\Right{Q. E. D.}
3° If the \(n\) mutually independent numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) on the one hand, and the \(n\) numbers \(\alpha_1'\), \(\alpha_2'\), \(\ldots\), \(\alpha_n'\) on the other, each form a basis of one and the same module \(\mathfrak{a}\), then we will have
\[\alpha_\nu'=c_1^{(\nu)}\alpha_1+c_2^{(\nu)}\alpha_2+\ldots+c_n^{(\nu)}\alpha_n,\]
where the \(n^2\) coefficients \(c\) denote rational integers whose determinant \(=\pm 1\), and consequently the numbers \(\alpha_1'\), \(\alpha_2'\), \(\ldots\), \(\alpha_n'\) will also be independent of one another.

Indeed, since the numbers \(\alpha_\nu'\) are contained in the module \(\mathfrak{a}=[\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_n]\), there will in any case be \(n\) equations of the preceding form in which the coefficients \(c\) are rational integers. Since conversely the \(n\) numbers \(\alpha_\nu\) are contained in the module \(\mathfrak{a}=[\alpha_1',\penalty300 \alpha_2',\penalty300 \ldots,\penalty300 \alpha_n']\), there will also be \(n\) equations of the form
\[\alpha_\nu=e_1^{(\nu)}\alpha_1'+e_2^{(\nu)}\alpha_2'+\ldots+e_n^{(\nu)}\alpha_n',\]
with coefficients \(e\) that are likewise rational integers. When we substitute in them the expressions from the first \(n\) equations for the \(n\) numbers \(\alpha_\nu'\), and take into account that the \(n\) numbers \(\alpha_\nu\) form an irreducible system, it follows that the sum
\[e_1^{(\nu)}c_{\nu'}'+e_2^{(\nu)}c_{\nu'}''+\ldots+e_n^{(\nu)}c_{\nu'}^{(n)}=1\text{ or }=0\]
according as the indices \(\nu\), \(\nu'\) are equal or unequal. So for the product of the determinants we have
\[\sum\pm c_1'c_2''\ldots c_n^{(n)}.\sum\pm e_1'e_2''\ldots e_n^{(n)}=1,\]
and hence, since the two factors are rational integers,
\[\sum\pm c_1'c_2''\ldots c_n^{(n)}=\sum\pm e_1'e_2''\ldots e_n^{(n)}=\pm 1.\]

\Right{Q. E. D.}
Conversely, it is clear that \([\alpha_1',\penalty300 \alpha_2',\penalty300 \ldots,\penalty300 \alpha_n']=[\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_n]\), \NFolio{F77a}{31}when there are \(n\) equations of the form
\[\alpha_\nu'=c_1^{(\nu)}\alpha_1+\ldots+c_n^{(\nu)}\alpha_n,\]
where the coefficients \(c\) are rational integers whose determinant \(=\pm 1\).

4° If the \(n\) mutually independent numbers \(\beta_1\), \(\ldots\), \(\beta_n\) form the basis of a module \(\mathfrak{b}\), and the \(n\) numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) of the basis of a module \(\mathfrak{a}\) depend on them by means of \(n\) equations of the form
\[\alpha_\nu=b_1^{(\nu)}\beta_1+\ldots+b_n^{(\nu)}\beta_n,\]
where the coefficients \(b\) denote rational integers whose determinant \(B\) is nonzero, then for the number of classes we will have
\[(\mathfrak{b},\mathfrak{a})=\pm B.\]

Indeed, each of the numbers \(\beta_1\), \(\ldots\), \(\beta_n\), and hence every number \(\beta\) of the module \([\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_n]\), can be turned, by multiplying it by the nonzero rational number \(B\), into a number of the module \(\mathfrak{a}\), which is divisible by \(\mathfrak{b}\) and hence is also the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{b}\); thus \(\mathfrak{a}\) will have (by \Go{en-F76-s3}{§ 3}, 2°) \(n\) basis numbers of the form
\[\alpha_\nu'=a_1^{(\nu)}\beta_1+a_2^{(\nu)}\beta_2+\ldots+a_\nu^{(\nu)}\beta_\nu,\]
where the coefficients \(a\) are rational integers chosen so that we have
\[(\mathfrak{b},\mathfrak{a})=a_1'a_2''\ldots a_n^{(n)}=\sum\pm a_1'a_2''\ldots a_n^{(n)}.\]
Since, in addition, the \(n\) numbers \(\alpha_1\), \(\ldots\), \(\alpha_n\) also form a basis of the module \(\mathfrak{a}\), and each of these two systems of \(n\) numbers is irreducible (by 2°), since the system \(\beta_1\), \(\ldots\), \(\beta_n\) was assumed to be irreducible, we will then have (by 3°) \(n\) equations of the form
\[\alpha_\nu'=c_1^{(\nu)}\alpha_1+\ldots+c_n^{(\nu)}\alpha_n,\]
with rational integer coefficients \(c\) whose determinant satisfies
\[\sum\pm c_1'c_2''\ldots c_n^{(n)}=\pm 1.\]
If in these equations we replace the numbers \(\alpha_1\), \(\ldots\), \(\alpha_n\) by their expressions given above in terms of the \(n\) mutually independent numbers \NFolio{F77a}{32}\(\beta_1\), \(\ldots\), \(\beta_n\), we see, by comparing with the preceding expressions for the numbers \(\alpha_\nu'\) in terms of the same numbers \(\beta_1\), \(\ldots\), \(\beta_n\), that
\[a_{\nu'}^{(\nu)}=c_1^{(\nu)}b_{\nu'}'+c_2^{(\nu)}b_{\nu'}''+\ldots+c_n^{(\nu)}b_{\nu'}^{(n)},\]
and hence
\[\sum\pm a_1'\ldots a_n^{(n)}=\sum\pm c_1'\ldots c_n^{(n)}.\sum\pm b_1'\ldots b_n^{(n)};\]
we therefore do have \((\mathfrak{b},\mathfrak{a})=\pm B\).

\Right{Q. E. D.}
This important theorem can easily be extended (most simply by means of the following theorem) to the more general case in which the coefficients \(b\) are \emph{fractional} rational numbers; we then get the theorem
\[(\mathfrak{b},\mathfrak{a})=\pm B(\mathfrak{a},\mathfrak{b}),\]
and each of the two numbers of classes \((\mathfrak{a},\mathfrak{b})\) and \((\mathfrak{b},\mathfrak{a})\) can be found by a simple rule from the determinant \(B\) and all its minors.

5° If among the \(m\) numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_m\) that form a basis of the module \(\mathfrak{a}\) only \(n\) are independent of one another, there will be a basis of the same module \(\mathfrak{a}\) consisting of \(n\) mutually independent numbers \(\alpha_1'\), \(\alpha_2'\), \(\ldots\), \(\alpha_n'\).

The hypothesis of this theorem is obviously always met when all the \(m\) numbers \(\alpha_1\), \(\ldots\), \(\alpha_m\) are represented by means of \(n\) mutually independent numbers \(\omega_1\), \(\ldots\), \(\omega_n\) in the form
\[\alpha_\mu=r_1^{(\mu)}\omega_1+r_2^{(\mu)}\omega_2+\ldots+r_n^{(\mu)}\omega_n,\]
the system of coefficients
\[\left\{\begin{array}{llll} r_1', & r_2', & \ldots, & r_n',\\ r_1'', & r_2'', & \ldots, & r_n'',\\ \ldots & \ldots & \ldots, & \ldots,\\ r_1^{(m)}, & r_2^{(m)}, & \ldots, & r_n^{(m)}\end{array}\right.\tag{\(r\)}\]
consisting solely of rational numbers, and at least one of the minors \(R\) of degree \(n\) that can be formed from this system, of which there are
\[\frac{m(m-1)\ldots(m-n+1)}{1.2\ldots n},\]
\NFolio{F77a}{33}having a nonzero value, since otherwise any \(n\) of the \(m\) numbers \(\alpha_\mu\) would be dependent on one another. Conversely, it follows from the hypothesis of the theorem that the \(m\) numbers \(\alpha_\mu\) can always be represented by means of \(n\) mutually independent numbers \(\omega_\nu\); for if we choose as the latter, for example, the \(n\) numbers among the \(m\) numbers \(\alpha_\mu\) that really do form an irreducible system, then, since the \(n+1\) numbers \(\alpha_\mu\), \(\omega_1\), \(\ldots\), \(\omega_n\) are dependent on one another, for each index \(\mu\) there will be a corresponding equation of the form
\[x_0\alpha_\mu+x_1\omega_1+x_2\omega_2+\ldots+x_n\omega_n=0\]
whose coefficients \(x\) are rational and do not all vanish; since, moreover, the numbers \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) are independent of one another, \(x_0\) must be different from zero, and so \(\alpha_\mu\) can be represented in the way indicated in terms of the \(n\) numbers \(\omega_\nu\); finally, since the \(m\) numbers \(\alpha_\mu\) also include the \(n\) numbers \(\omega_\nu\), at least one of the determinants \(R\) will be nonzero.

Accordingly, I will start from the hypothesis that the \(m\) numbers \(\alpha_\mu\) are represented as indicated in terms of \(n\) mutually independent numbers \(\omega_\nu\), and I will prove that, however the numbers \(\omega_\nu\) are chosen, there will always be \(n\) numbers \(\alpha_\nu'\) of the form
\[\alpha_\nu'=c_1^{(\nu)}\omega_1+c_2^{(\nu)}\omega_2+\ldots+c_\nu^{(\nu)}\omega_\nu,\]
with rational coefficients \(c\), that form a basis of the same module \(\mathfrak{a}=[\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_m]\). To do this, I first note that we can obviously always choose a positive rational integer \(k\) so that all the \(mn\) products \(kr_\nu^{(\mu)}\) become integers; if we now set
\[\omega_1=k\beta_1,\quad \omega_2=k\beta_2,\quad \ldots,\quad \omega_n=k\beta_n\]
and express the numbers \(\alpha_\mu\) in terms of the numbers \(\beta_\nu\), it follows that the module \(\mathfrak{a}=[\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_m]\) is divisible by the module \(\mathfrak{b}=[\beta_1,\penalty300 \beta_2,\penalty300 \ldots,\penalty300 \beta_n]\), and hence is the least common multiple of \(\mathfrak{a}\), \(\mathfrak{b}\). Moreover, since multiplying the \(n\) numbers \(\beta_\nu\) by \(k\) turns them into the \(n\) numbers \(\omega_\nu\), and multiplying these by a nonzero determinant \(R\) turns them \NFolio{F77a}{34}into numbers of the form
\[x_1\alpha_1+x_2\alpha_2+\ldots+x_m\alpha_m,\]
where the coefficients \(x\) denote rational integers or fractional numbers, it is clear that any number \(\beta\) of the module \(\mathfrak{b}\) can itself be turned into a number of the module \(\mathfrak{a}\) by multiplying it by a nonzero rational number, and it follows (by \Go{en-F76-s3}{§ 3}, 2°) that the least common multiple \(\mathfrak{a}\) of the two modules \(\mathfrak{a}\), \(\mathfrak{b}\) has a basis consisting of \(n\) numbers of the form
\[\alpha_\nu'=a_1^{(\nu)}\beta_1+a_2^{(\nu)}\beta_2+\ldots+a_\nu^{(\nu)}\beta_\nu,\]
where the coefficients \(a\) denote rational integers and the product \(a_1'a_2''\ldots a_n^{(n)}\) is nonzero. If we express the \(n\) numbers \(\beta_\nu\) here once more in terms of the \(n\) numbers \(\omega_\nu\), we see that the assertion above is true, which at the same time proves the theorem.

6° To the preceding proof I will add the following remarks. Since the \(m\) numbers \(\alpha_\mu\) and the \(n\) numbers \(\alpha_\nu'\) each form a basis of the same module \(\mathfrak{a}\), there will be \(m\) equations of the form
\[\alpha_\mu=p_1^{(\mu)}\alpha_1'+p_2^{(\mu)}\alpha_2'+\ldots+p_n^{(\mu)}\alpha_n'\]
and \(n\) equations of the form
\[\alpha_\nu'=q_\nu'\alpha_1+q_\nu''\alpha_2+\ldots+q_\nu^{(m)}\alpha_m,\]
where the \(2mn\) coefficients \(p\) and \(q\) are all rational \emph{integers}; substituting the first expressions into the second, and taking into account that the \(n\) numbers \(\alpha_\nu'\) are independent of one another, we deduce that the sum
\[q_\nu'p_{\nu'}'+q_\nu''p_{\nu'}''+\ldots+q_\nu^{(m)}p_{\nu'}^{(m)}=1\text{ or }=0\]
according as the two indices \(\nu\), \(\nu'\) in the sequence \(1\), \(2\), \(\ldots\), \(n\) are equal or unequal. Thus, if we denote by \(P\) all the minors of the \(n\)th degree formed from the system of coefficients \((p)\), and by \(Q\) the corresponding determinants formed in the same way from the system of coefficients \((q)\), we know that the sum
\[\sum PQ,\]
\NFolio{F77a}{35}taken over all the different combinations of \(n\) upper indices, is equal to one, and consequently the determinants \(P\) have no common divisor; and conversely, this property of the determinants \(P\) is what is essential for the \(n\) numbers \(\alpha_\nu'\) and the \(m\) numbers
\[\alpha_\mu=p_1^{(\mu)}\alpha_1'+\ldots+p_n^{(\mu)}\alpha_n'\]
to form bases of the same module \(\mathfrak{a}\).

A system of coefficients such as \((p)\) is obviously only a special case of the preceding system of coefficients \((r)\). Now, since the \(n\) numbers \(\alpha_\nu'\) can also be represented in the form
\[\alpha_\nu'=e_1^{(\nu)}\omega_1+e_2^{(\nu)}\omega_2+\ldots+e_n^{(\nu)}\omega_n,\]
with \(n^2\) rational coefficients \(e\) whose determinant
\[E=\sum\pm e_1'e_2''\ldots e_n^{(n)}\]
is nonzero, we have
\[r_\nu^{(\mu)}=p_1^{(\mu)}e_\nu'+p_2^{(\mu)}e_\nu''+\ldots+p_n^{(\mu)}e_\nu^{(n)},\]
and so any two corresponding determinants \(R\), \(P\) formed from the systems of coefficients \((r)\), \((p)\) satisfy the relation
\[R=PE.\]

The problem of finding, from a given system \((r)\), all the corresponding systems \((p)\) can be solved most comprehensively and most elegantly by generalizing a method that Gauss\Fn{\emph{Disquisitiones arithmeticæ}, art. 234, 236, 279.} used in special cases and that makes use of the identities among the minors; but that would take us much too far here, and I will be content to have proved the \emph{existence} of one such system \((p)\), from which, as we see at once (by 3°), we can derive all the other systems \((p)\) by composition with all possible systems of \(n^2\) rational integers whose determinant \(=\pm 1\).

In practice, that is, whenever we are given \NFolio{F77a}{36}numerical values for the coefficients \(r\), which we may assume without loss of generality to be \emph{integers}, the quickest way to reach our goal is by a sequence of elementary transformations, based on the obvious proposition that a module \([\alpha_1,\penalty300 \alpha_2,\penalty300 \ldots,\penalty300 \alpha_m]\) is not altered when we replace, for example, the number \(\alpha_1\) by \(\alpha_1+x\alpha_2\), where \(x\) is any rational integer. Some of the minors \(R^0\), corresponding to all combinations of \(n\) numbers of the new basis
\[\alpha_1^0=\alpha_1+x\alpha_2,\quad \alpha_2^0=\alpha_2,\quad \alpha_3^0=\alpha_3,\quad \ldots,\quad \alpha_m^0=\alpha_m\]
and to the new system of coefficients \((r^0)\), will coincide with the corresponding determinants \(R\) for the old basis
\[\alpha_1=\alpha_1^0-x\alpha_2^0,\quad \alpha_2=\alpha_2^0,\quad \alpha_3=\alpha_3^0,\quad \ldots,\quad \alpha_m=\alpha_m^0;\]
the rest will be of the form \(R_1^0=R_1+xR_2\), and from this we easily deduce that the greatest common divisor \(E\) of the determinants \(R\) is also the greatest common divisor of the determinants \(R^0\); so the determinants \(R^0\) cannot all vanish at once either. We will now make the following use of these transformations of the basis of the module \(\mathfrak{a}\):

The \(m\) coefficients \(r_n^{(\mu)}\) of the number \(\omega_n\) cannot all vanish, for then all the determinants \(R\) would be zero. Now if at least \emph{two} of these coefficients, for example \(r_n'\) and \(r_n''\), are nonzero, and if in absolute value \(r_n'\geqq r_n''\), we can choose the rational integer \(x\) so that in absolute value \(r_n'+xr_n''<r_n''\)\Fn{Once again it is the same principle that serves as the foundation of the theory of rational integers.}; the elementary transformation above then gives us a new basis in which all the \(m\) coefficients \(r_n^{(\mu)}\), except the first, \(r_n'\), have remained unchanged, and this one coefficient is replaced by another of \emph{smaller} value. By repeating this procedure we will therefore necessarily reach a basis in which all the \(m\) coefficients of \(\omega_n\) except one vanish. Let us denote the basis number that contains this coefficient \(a_n^{(n)}\) different \NFolio{F77a}{37}from zero by
\[\alpha_n'=a_1^{(n)}\omega_1+a_2^{(n)}\omega_2+\ldots+a_n^{(n)}\omega_n,\]
and keep it unchanged through all the subsequent transformations of the basis. The minors corresponding to the present basis either vanish or are of the form \(Sa_n^{(n)}\), where \(S\) is a minor of the \((n-1)\)th degree that corresponds to an arbitrary combination of \(n-1\) of the \(m-1\) basis numbers other than \(\alpha_n'\) and is formed from the corresponding \((n-1)^2\) coefficients of \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_{n-1}\). Since the determinants \(S\) cannot all vanish, we now proceed with these \(m-1\) numbers of the present basis with respect to \(\omega_{n-1}\) just as we did a moment ago with the \(m\) numbers \(\alpha_\mu\) of the original basis with respect to \(\omega_n\), and if we continue these transformations, we will end up with a basis of \(\mathfrak{a}\) consisting of \(n\) numbers \(\alpha_1'\), \(\alpha_2'\), \(\ldots\), \(\alpha_{n-1}'\), \(\alpha_n'\) of the form
\[\alpha_\nu'=a_1^{(\nu)}\omega_1+a_2^{(\nu)}\omega_2+\ldots+a_\nu^{(\nu)}\omega_\nu,\]
and of \(m-n=s\) numbers \(\alpha_1''\), \(\alpha_2''\), \(\ldots\), \(\alpha_s''\) that will all vanish and can consequently be dropped; the \(n\) nonzero coefficients \(a_\nu^{(\nu)}\) can be chosen positive, since \(\alpha_\nu'\) can be replaced, without changing the module, by \(-\alpha_\nu'\), and their product \(a_1'a_2''\ldots a_n^{(n)}\) is obviously the greatest common divisor \(E\) of all the minors \(R\).

This gives us a second proof of the important theorem (5°), and it is obvious at the same time that by composing the successive transformations and inverting them we find both the system of coefficients \((p)\) and a system of coefficients \((q)\). Indeed, in this way we first get \(m\) equations of the form
\[\alpha_\mu=\sum^{\nu}p_\nu^{(\mu)}\alpha_\nu'+\sum^{\sigma}h_\sigma^{(\mu)}\alpha_\sigma'',\]
or, since the \(s\) numbers \(\alpha_\sigma''\) are zero,
\[\alpha_\mu=\sum^{\nu}p_\nu^{(\mu)}\alpha_\nu';\]
and since the determinant of each of the substitutions or transformations \NFolio{F77a}{38}is equal to \(1\), we have for the determinant of the \(m\)th degree
\[\begin{vmatrix} p_1' & \ldots & p_n', & h_1' & \ldots & h_s'\\ \ldots & \ldots & \ldots, & \ldots & \ldots & \ldots\\ p_1^{(m)} & \ldots & p_n^{(m)}, & h_1^{(m)} & \ldots & h_s^{(m)} \end{vmatrix}=\sum PH=1,\]
where the quantities \(H\) are the determinants of the \(s\)th degree complementary to the determinants \(P\) and formed from the system of coefficients \((h)\). By inversion we get the adjoint determinant
\[\begin{vmatrix} q_1' & \ldots & q_n', & k_1' & \ldots & k_s'\\ \ldots & \ldots & \ldots & \ldots & \ldots & \ldots\\ q_1^{(m)} & \ldots & q_n^{(m)}, & k_1^{(m)} & \ldots & k_s^{(m)} \end{vmatrix}=\sum QK=1,\]
where \(K\) denotes the determinant complementary to \(Q\); and if \(P\), \(Q\) are two corresponding determinants, then, as is well known, we have \(H=Q\), \(K=P\); at the same time we get \(n\) equations of the form
\[\alpha_\nu'=\sum^{\mu}q_\nu^{(\mu)}\alpha_\mu\]
and \(s\) equations of the form
\[\alpha_\sigma''=\sum^{\mu}k_\sigma^{(\mu)}\alpha_\mu=0.\]
These last equations express once again, in a different form, the original assumption that only \(n\) of the \(m\) numbers \(\alpha_\mu\) are independent of one another, and we could have based this whole investigation on such a system of \(s\) equations.

The calculation itself can generally be shortened by carrying out several elementary transformations at once. Let, for example, \(m=4\), \(n=2\), and hence \(s=2\), and let
\[\alpha_1=21\omega_1,\quad \alpha_2=7\omega_1+7\omega_2,\quad \alpha_3=9\omega_1-3\omega_2,\quad \alpha_4=8\omega_1+2\omega_2,\]
so that
\[\left\{\begin{array}{llll} r_1'=21, & r_1''=7, & r_1'''=9, & r_1^{\text{IV}}=8,\\ r_2'=0, & r_2''=7, & r_2'''=-3, & r_2^{\text{IV}}=2; \end{array}\right.\tag{\(r\)}\]
\NFolio{F77a}{39}we get the six minors
\[\left\{\begin{array}{lll} R_{1,2}=147, & R_{1,3}=-63, & R_{1,4}=42,\\ R_{3,4}=42, & R_{2,4}=-42, & R_{2,3}=-84, \end{array}\right.\tag{\(R\)}\]
where for short we have set
\[r_1^{(\mu)}r_2^{(\mu')}-r_1^{(\mu')}r_2^{(\mu)}=R_{\mu,\mu'};\]
these determinants satisfy the identity
\[R_{1,2}R_{3,4}-R_{1,3}R_{2,4}+R_{1,4}R_{2,3}=0.\]
Now since \(\omega_2\) has its smallest nonzero coefficient in \(\alpha_4\), we form the new basis
\[\begin{array}{ll} \beta_1=\alpha_1=21\omega_1, & \beta_2=\alpha_2-3\alpha_4=-17\omega_1+\omega_2,\\ \beta_3=\alpha_3+2\alpha_4=25\omega_1+\omega_2, & \beta_4=\alpha_4=8\omega_1+2\omega_2, \end{array}\]
from which it follows conversely that
\[\alpha_1=\beta_1,\quad \alpha_2=\beta_2+3\beta_4,\quad \alpha_3=\beta_3-2\beta_4,\quad \alpha_4=\beta_4.\]
Now since \(\omega_2\) has its smallest nonzero coefficient \(1\) in \(\beta_2\), for example, we form the third basis
\[\begin{array}{ll} \gamma_1=\beta_1=21\omega_1, & \gamma_2=\beta_2=-17\omega_1+\omega_2,\\ \gamma_3=-\beta_2+\beta_3=42\omega_1, & \gamma_4=-2\beta_2+\beta_4=42\omega_1, \end{array}\]
from which it follows conversely that
\[\beta_1=\gamma_1,\quad \beta_2=\gamma_2,\quad \beta_3=\gamma_2+\gamma_3,\quad \beta_4=2\gamma_2+\gamma_4.\]
Now \(\gamma_2\) is the only number in which \(\omega_2\) has a nonzero coefficient, and \(\gamma_1\) is the number among the other three in which \(\omega_1\) has the smallest coefficient, \(21\), so we form the fourth basis
\[\begin{array}{ll} \delta_1=\gamma_1=21\omega_1, & \delta_2=\gamma_2=-17\omega_1+\omega_2,\\ \delta_3=-2\gamma_1+\gamma_3=0, & \delta_4=-2\gamma_1+\gamma_4=0, \end{array}\]
from which we deduce, conversely,
\[\gamma_1=\delta_1,\quad \gamma_2=\delta_2,\quad \gamma_3=2\delta_1+\delta_3,\quad \gamma_4=2\delta_1+\delta_4.\]
Since \(\delta_3=\delta_4=0\), the transformation is complete, and the successive substitutions \NFolio{F77a}{40}give
\[\begin{array}{rcrrrrcrr} \alpha_1&=&\delta_1&&&&=&\delta_1,&\\ \alpha_2&=&6\delta_1&+7\delta_2&&+3\delta_4&=&6\delta_1&+7\delta_2,\\ \alpha_3&=&-2\delta_1&-3\delta_2&+\delta_3&-2\delta_4&=&-2\delta_1&-3\delta_2,\\ \alpha_4&=&2\delta_1&+2\delta_2&&+\delta_4&=&2\delta_1&+2\delta_2, \end{array}\]
and conversely
\[\begin{array}{rcrrrrcl} \delta_1&=&\alpha_1&&&&=&21\omega_1,\\ \delta_2&=&&\alpha_2&&-3\alpha_4&=&-17\omega_1+\omega_2,\\ \delta_3&=&-2\alpha_1&-\alpha_2&+\alpha_3&+5\alpha_4&=&0,\\ \delta_4&=&-2\alpha_1&-2\alpha_2&&+7\alpha_4&=&0. \end{array}\]
Since \(\delta_1\), \(\delta_2\), \(\delta_3\), \(\delta_4\) are the quantities denoted in the general theory by \(\alpha_1'\), \(\alpha_2'\), \(\alpha_1''\), \(\alpha_2''\), we will have
\[\left\{\begin{array}{llll} p_1'=1, & p_1''=6, & p_1'''=-2, & p_1^{\text{IV}}=2,\\ p_2'=0, & p_2''=7, & p_2'''=-3, & p_2^{\text{IV}}=2; \end{array}\right.\tag{\(p\)}\]
we get, then, for the determinants proportional to the \(R\),
\[\left\{\begin{array}{lll} P_{1,2}=7, & P_{1,3}=-3, & P_{1,4}=2,\\ P_{3,4}=2, & P_{2,4}=-2, & P_{2,3}=-4; \end{array}\right.\tag{\(P\)}\]
we likewise have
\[\left\{\begin{array}{llll} q_1'=1, & q_1''=0, & q_1'''=0, & q_1^{\text{IV}}=0,\\ q_2'=0, & q_2''=1, & q_2'''=0, & q_2^{\text{IV}}=-3 \end{array}\right.\tag{\(q\)}\]
and
\[\left\{\begin{array}{lll} Q_{1,2}=1, & Q_{1,3}=0, & Q_{1,4}=-3,\\ Q_{3,4}=0, & Q_{2,4}=0, & Q_{2,3}=0. \end{array}\right.\tag{\(Q\)}\]
Then from the systems of coefficients
\[\left\{\begin{array}{llll} h_1'=0, & h_1''=0, & h_1'''=1, & h_1^{\text{IV}}=0,\\ h_2'=0, & h_2''=3, & h_2'''=-2, & h_2^{\text{IV}}=1 \end{array}\right.\tag{\(h\)}\]
and
\[\left\{\begin{array}{llll} k_1'=-2, & k_1''=-1, & k_1'''=1, & k_1^{\text{IV}}=5,\\ k_2'=-2, & k_2''=-2, & k_2'''=0, & k_2^{\text{IV}}=7, \end{array}\right.\tag{\(k\)}\]
\NFolio{F77a}{41}we deduce the determinants \(H_{\mu,\mu'}=Q_{\mu,\mu'}\) and \(K_{\mu,\mu'}=P_{\mu,\mu'}\), which are complementary to \(P_{\mu,\mu'}\) and \(Q_{\mu,\mu'}\), respectively:
\[\left\{\begin{array}{lll} H_{1,2}=h_1'''h_2^{\text{IV}}-h_1^{\text{IV}}h_2''', & H_{1,3}=h_1^{\text{IV}}h_2''-h_1''h_2^{\text{IV}}, & H_{1,4}=h_1''h_2'''-h_1'''h_2'',\\ H_{3,4}=h_1'h_2''-h_1''h_2', & H_{2,4}=h_1'''h_2'-h_1'h_2''', & H_{2,3}=h_1'h_2^{\text{IV}}-h_1^{\text{IV}}h_2', \end{array}\right.\tag{\(H\)}\]
\[\left\{\begin{array}{lll} K_{1,2}=k_1'''k_2^{\text{IV}}-k_1^{\text{IV}}k_2''', & K_{1,3}=k_1^{\text{IV}}k_2''-k_1''k_2^{\text{IV}}, & K_{1,4}=k_1''k_2'''-k_1'''k_2'',\\ K_{3,4}=k_1'k_2''-k_1''k_2', & K_{2,4}=k_1'''k_2'-k_1'k_2''', & K_{2,3}=k_1'k_2^{\text{IV}}-k_1^{\text{IV}}k_2'; \end{array}\right.\tag{\(K\)}\]
and this completes the example.

To conclude, I will note that applying this to the case \(n=1\) leads to the fundamental theorem on the greatest common divisor of any number of rational integers, the theorem on which the whole theory of divisibility of these numbers rests.

\ShortRule
The investigations in this first section have been presented in the special form that suits our purpose; but it is clear that they are no less true when the Greek letters stand no longer for \emph{numbers} but for arbitrary elements that are the objects of the investigation at hand, any two of which, \(\alpha\), \(\beta\), will, through a commutative and uniquely invertible operation (composition) taking the place of addition, produce a definite element \(\gamma=\alpha+\beta\) of the same kind; the modules \(\mathfrak{a}\) become \emph{groups} of elements, in which the results of composition (the \emph{compounds}) always belong to the same group; the rational integer coefficients indicate how many times one element contributes to the generation of another.

\NFolio{F77b}{69}\Head{\SecMark{F76-h350}{II. The Germ of the Theory of Ideals}II.}
\Head{The Germ of the Theory of Ideals.}
In this section, as I have already indicated in the \emph{Introduction}, I propose to use a particular example to explain the nature of the phenomenon that led Kummer to create \emph{ideal numbers}, and I will use the same example to clarify the concept of an \emph{ideal}, which I introduced, and that of the multiplication of ideals.

\Head{\SecMark{F76-s5}{§ 5. –- Rational Integers}§ 5. --- \emph{Rational Integers.}}
The theory of numbers is concerned at first exclusively with the system of rational integers \(0\), \(\pm 1\), \(\pm 2\), \(\pm 3\), \(\ldots\), and it will be useful to recall briefly here the important laws that govern this domain. First of all, we must recall that these numbers are closed under addition, subtraction, and multiplication, that is, that the sums, differences, and products of any two numbers in this domain belong to the same domain. The theory of \emph{divisibility} is concerned chiefly with combining numbers by multiplication; the number \(a\) is said to be divisible by the number \(b\) when \(a=bc\), with \(c\) also a rational integer. The number \(0\) is divisible by any number; the two units \(\pm 1\) divide all numbers, and they are the only numbers with this property. If \(a\) is divisible by \(b\), \(\pm a\) is also divisible by \(\pm b\), so we can restrict ourselves to positive numbers. Every positive number other than unity is either a \emph{prime} number, that is, a number divisible only by itself and by unity, or a \emph{composite} number; in the latter case, we \NFolio{F77b}{70}can always write it as a product of prime numbers, and, what matters most, we can do so in only one way. That is, the system of all the prime numbers that occur as factors in this product is completely determined, as is the number of times any given prime number occurs as a factor. This property rests essentially on the theorem that a prime number divides a product of two factors only if it divides at least one of them.

The simplest way to prove these fundamental propositions of the theory of numbers is to use the procedure already taught by Euclid for finding the greatest common divisor of two numbers\Fn{\emph{See}, for example, Dirichlet's \emph{Vorlesungen über Zahlentheorie}.}. As we know, this procedure rests on repeated use of the theorem that, if \(m\) denotes a positive number, any number \(z\) can always be written in the form \(qm+r\), with \(q\) and \(r\) also integers, the latter \emph{less} than \(m\); for it follows that the procedure must stop after finitely many divisions.

Gauss introduced the concept of \emph{congruence} of numbers\Fn{\emph{Disquisitiones arithmeticæ}, art. 1.}; two numbers \(z\), \(z'\) are said to be \emph{congruent} with respect to the modulus \(m\), written
\[z\equiv z'\Mod{m},\]
when the difference \(z-z'\) is divisible by \(m\); otherwise \(z\) and \(z'\) are said to be \emph{incongruent} with respect to \(m\). If we place each pair of numbers in the same number class\Fn{The word \emph{class} seems to have been first used in this sense by Gauss, in speaking of \emph{complex} numbers. (\emph{Theoria residuorum biquadraticorum}, II, art. 42.)} or in two different classes, depending on whether they are congruent or incongruent with respect to \(m\), it follows easily from the theorem just recalled that the number of these classes is finite and is equal to the absolute value of the modulus \(m\). The same conclusion obviously follows from the work of the preceding section, for the definition of \NFolio{F77b}{71}congruence established in Section I includes Gauss's as a special case. The system \(\mathfrak{o}\) of all rational integers is identical with the finite module \([1]\), and likewise the system \(\mathfrak{m}\) of all numbers divisible by \(m\) is identical with \([m]\); congruence of two numbers with respect to the number \(m\) is the same as their congruence with respect to the system \(\mathfrak{m}\). Thus (by \Go{en-F76-s3}{§ 3}, 2°, or \Go{en-F76-s4}{§ 4}, 4°), the number of classes is \(=(\mathfrak{o},\mathfrak{m})=\pm m\).

\Head{\SecMark{F76-s6}{§ 6. –- Gauss's Complex Integers}§ 6. --- \emph{Gauss's Complex Integers.}}
The first and greatest step toward generalizing these concepts was taken by Gauss in his second memoir on biquadratic residues, when he carried them over to the domain of complex integers \(x+yi\), where \(x\) and \(y\) are arbitrary rational integers and \(i\) is \(=\sqrt{-1}\), that is, a root of the irreducible quadratic equation \(i^2+1=0\). The numbers in this domain are again closed under addition, subtraction, and multiplication, so we can define divisibility for these numbers just as we do for rational numbers. As Dirichlet showed very elegantly\Fn{\emph{Recherches sur les formes quadratiques à coefficients et à indéterminées complexes.} (\emph{Journal de Crelle}, vol. 24.)}, the following observation gives a very simple way to establish that the general propositions on the composition of numbers from prime numbers still hold in this new domain. If by the \emph{norm} \(N(w)\) of a number \(w=u+vi\), with \(u\) and \(v\) arbitrary rational numbers, we mean the product \(u^2+v^2\) of the two conjugate numbers \(u+vi\) and \(u-vi\), then the norm of a product is equal to the product of the norms of its factors. It is also clear that, given \(w\), we can always choose a complex \emph{integer} \(q\) such that \(N(w-q)\leqq\frac{1}{2}\); if we now let \(z\) and \(m\) be any two complex integers, with the second nonzero, and take \(w=\frac{z}{m}\), it follows that we can always set \(z=qm+r\), with \(q\) and \(r\) complex \NFolio{F77b}{72}integers, in such a way that \(N(r)<N(m)\). We can therefore, just as for rational numbers, find the greatest common divisor of any two complex integers in finitely many divisions, and the proofs of the general laws of divisibility for rational integers can be carried over almost word for word to the domain of complex integers. There are four units, \(\pm 1\), \(\pm i\), that is, four numbers that divide all numbers and whose norm is consequently \(=1\). Any other nonzero number is called composite if it can be written as a product of two factors neither of which is a unit; otherwise it is called a prime number, and such a number cannot divide a product unless it divides at least one of the factors. Every composite number can always be written, and in only one way, as a product of prime numbers, the four associated prime numbers \(\pm q\), \(\pm qi\) naturally counting only as representatives of one and the same prime number \(q\). The collection of all prime numbers \(q\) in the domain of complex integers consists of:

1° All rational prime numbers that (taken positive) are of the form \(4n+3\);

2° The number \(1+i\), which divides the rational prime number \(2=(1+i)(1-i)=-i(1+i)^2\);

3° The pairs of factors \(a+bi\) and \(a-bi\) occurring in each rational prime number \(p\) of the form \(4n+1\), with norm \(a^2+b^2=p\).

The existence of the prime numbers \(a\pm bi\) mentioned last follows immediately from Fermat's famous theorem expressed by the equation \(p=a^2+b^2\), and conversely implies that theorem. Here it follows with wonderful ease, without the help of that theorem, and this is only a first example of the extraordinary power of the principles we will reach by the most general extension of the idea of an integer.

Congruence of complex integers with respect to a given number \(m\) of the same kind can also be defined exactly as in the theory of rational numbers; the numbers \(z\), \(z'\) are said to be congruent with respect to \(m\), and we write \(z\equiv z'\) \NFolio{F77b}{73}\(\Mod{m}\) when the difference \(z-z'\) is divisible by \(m\). If we place each pair of numbers in the same class or in two different classes, depending on whether they are congruent or incongruent with respect to \(m\), the total number of distinct classes is finite, and \(=N(m)\). This follows very easily from the work of the first section, for the system \(\mathfrak{o}\) of all complex integers \(x+yi\) forms a finite module \([1,i]\), and likewise the system \(\mathfrak{m}\) of all numbers \(m(x+yi)\) divisible by \(m\) forms the module \([m,mi]\), whose basis is related to that of \(\mathfrak{o}\) by two equations of the form
\[m=a.1+b.i,\quad mi=-b.1+a.i;\]
consequently we have (\Go{en-F76-s4}{§ 4}, 4°)
\[(\mathfrak{o},\mathfrak{m})=\begin{vmatrix}a&b\\-b&a\end{vmatrix}=N(m).\]

\Head{\SecMark{F76-s7}{§ 7. –- The Domain o of the Numbers x+y-5}§ 7. --- \emph{The Domain \(\mathfrak{o}\) of the Numbers \(x+y\sqrt{-5}\).}}
There are still other domains of numbers that can be treated in exactly the same way. Let \(\theta\), for example, be a root of one of the five equations
\[\begin{gathered}\theta^2+\theta+1=0,\quad \theta^2+\theta+2=0,\\ \theta^2+2=0,\quad \theta^2-2=0,\quad \theta^2-3=0,\end{gathered}\]
and let \(x\) and \(y\) take all rational integer values; the numbers \(x+y\theta\) then form a corresponding domain of numbers. In each of these domains, as we can easily check, we can find the greatest common divisor of two numbers in finitely many divisions, and it follows immediately that the general laws of divisibility agree with those for rational numbers, although in the last two examples we find that there are infinitely many units.

This method, on the other hand, no longer applies to the domain \(\mathfrak{o}\) of integers
\[\omega=x+y\theta,\]
\NFolio{F77b}{74}where \(\theta\) is a root of the equation
\[\theta^2+5=0,\]
and \(x\) and \(y\) again take all rational integer values. Here we already encounter the phenomenon that suggested to Kummer the creation of ideal numbers, and that we will now describe in detail by means of a few examples.

The numbers \(\omega\) in the domain \(\mathfrak{o}\), the only numbers we will be concerned with in what follows, are again closed under addition, subtraction, and multiplication, so we will define divisibility and congruence of numbers exactly as before. If, in addition, by the norm \(N(\omega)\) of a number \(\omega=x+y\theta\) we mean the product \(x^2+5y^2\) of the two conjugate numbers \(x\pm y\theta\), the norm of a product is equal to the product of the norms of all the factors; and if \(\mu\) is a given nonzero number, we conclude, just as above, that \(N(\mu)\) tells us how many numbers are mutually incongruent with respect to \(\mu\). If \(\mu\) is a unit and so divides all numbers, we must have \(N(\mu)=1\), so \(\mu=\pm 1\).

We will call a number (other than zero and \(\pm 1\)) \emph{decomposable} if it is the product of two factors neither of which is a unit; otherwise it will be called \emph{indecomposable}. The theorem on the norm of a product does indeed imply that every decomposable number can be written as a product of finitely many indecomposable factors; but in infinitely many cases we find here an entirely new phenomenon: one and the same number can have several such representations that differ essentially from one another. The simplest examples are the following. It is easy to see that each of the following fifteen numbers
\[\begin{gathered}a=2,\quad b=3,\quad c=7;\\ \begin{array}{llll}b_1=-2+\theta,&b_2=-2-\theta;&c_1=2+3\theta,&c_2=2-3\theta;\\ d_1=1+\theta,&d_2=1-\theta;&e_1=3+\theta,&e_2=3-\theta;\\ f_1=-1+2\theta,&f_2=-1-2\theta;&g_1=4+\theta,&g_2=4-\theta\end{array}\end{gathered}\]
is indecomposable. Indeed, for a rational prime number \(p\) to be decomposable and hence of the form \(\omega\omega'\), we must have \NFolio{F77b}{75}\(N(p)=p^2=N(\omega)N(\omega')\), and since \(\omega\) and \(\omega'\) are not units, we must have \(p=N(\omega)=N(\omega')\), that is, \(p\) must be representable by the binary quadratic form \(x^2+5y^2\). Now the three prime numbers \(2\), \(3\), \(7\), as we can see from the theory of these forms\Fn{\emph{See} Dirichlet, \emph{Vorlesungen über Zahlentheorie}, § 71.} or from a few direct trials, cannot be represented in this way; they are therefore indecomposable. It is easy to prove the same thing in much the same way for the other twelve numbers, whose norms are products of two of these three prime numbers. But despite the indecomposability of these fifteen numbers, there are many relations among their products, all of which can be deduced from the following:
\[ab=d_1d_2,\quad b^2=b_1b_2,\quad ab_1=d_1^2,\tag{1}\]
\[ac=e_1e_2,\quad c^2=c_1c_2,\quad ac_1=e_1^2,\tag{2}\]
\[bc=f_1f_2=g_1g_2,\quad af_1=d_1e_1,\quad ag_1=d_1e_2.\tag{3}\]
In each of these nine relations, the same number is represented in two or three \emph{different} ways as a product of two indecomposable numbers; we thus see that an indecomposable number can perfectly well divide a product without dividing either factor. Such an indecomposable number therefore lacks the property that, in the theory of rational numbers, is entirely characteristic of a \emph{prime number}.

Imagine for a moment that the fifteen numbers above were \emph{rational} integers. Then by the general laws of divisibility we could easily deduce from relations (1) a decomposition of the form
\[\begin{array}{lll}a=\mu\alpha^2,&d_1=\mu\alpha\beta_1,&d_2=\mu\alpha\beta_2,\\ b=\mu\beta_1\beta_2,&b_1=\mu\beta_1^2,&b_2=\mu\beta_2^2,\end{array}\]
and likewise from relations (2) a decomposition of the form
\[\begin{array}{lll}a=\mu'\alpha'^2,&e_1=\mu'\alpha'\gamma_1,&e_2=\mu'\alpha'\gamma_2,\\ c=\mu'\gamma_1\gamma_2,&c_1=\mu'\gamma_1^2,&c_2=\mu'\gamma_2^2,\end{array}\]
where all the Greek letters denote rational integers. It would follow at once, by the equation \NFolio{F77b}{76}\(\mu\alpha^2=\mu'\alpha'^2\), that the four numbers \(f_1\), \(f_2\), \(g_1\), \(g_2\) that occur in relations (3) would also be \emph{integers}. These decompositions become simpler if we add the hypothesis that \(a\) is relatively prime to \(b\) and to \(c\); for then we get \(\mu=\mu'=1\), \(\alpha=\alpha'\), and the fifteen numbers are expressed as follows in terms of the five numbers \(\alpha\), \(\beta_1\), \(\beta_2\), \(\gamma_1\), \(\gamma_2\):
\[\left\{\begin{gathered}a=\alpha^2,\quad b=\beta_1\beta_2,\quad c=\gamma_1\gamma_2;\\ \begin{array}{llll}b_1=\beta_1^2,&b_2=\beta_2^2;&c_1=\gamma_1^2,&c_2=\gamma_2^2;\\ d_1=\alpha\beta_1,&d_2=\alpha\beta_2;&e_1=\alpha\gamma_1,&e_2=\alpha\gamma_2;\\ f_1=\beta_1\gamma_1,&f_2=\beta_2\gamma_2;&g_1=\beta_1\gamma_2,&g_2=\beta_2\gamma_1.\end{array}\end{gathered}\right.\tag{4}\]

Although our fifteen numbers are in fact indecomposable, they nevertheless behave, remarkably enough, in every question of divisibility in the domain \(\mathfrak{o}\) just as if they were composed in the way indicated above from five distinct \emph{prime numbers} \(\alpha\), \(\beta_1\), \(\beta_2\), \(\gamma_1\), \(\gamma_2\). I will explain in a moment, in detail, what is meant by this relation among the numbers.

\Head{\SecMark{F76-s8}{§ 8. –- The Role of the Number 2 in the Domain o}§ 8. --- \emph{The Role of the Number \(2\) in the Domain \(\mathfrak{o}\).}}
To this end, I first note that in the theory of rational integers we can recognize the essential constitution of a number completely, without \emph{carrying out its decomposition} into prime factors, merely by observing how it behaves as a \emph{divisor}. If we know, for example, that a positive number \(a\) divides a product of two squares only if at least one of those squares is divisible by \(a\), we can conclude with certainty that \(a\) is equal to \(1\), is a prime number, or is the square of a prime number. It is just as certain that a number \(a\) must contain at least one square factor other than unity if we can prove that there is a number not divisible by \(a\) whose square is divisible by \(a\). So if we can verify both of these properties for a number \(a\), we can be sure that \(a\) is the \emph{square of a prime number}.

We will now examine, in this sense, how the number \(2\) behaves in our domain \(\mathfrak{o}\) of the numbers \(\omega=x+y\theta\). \NFolio{F77b}{77}Since any two conjugate numbers are congruent with respect to the modulus \(2\), we have
\[\omega^2\equiv N(\omega)\Mod{2},\]
and hence also \(\omega^2\omega'^2\equiv N(\omega)N(\omega')\Mod{2}\); now, if the number \(2\) divides the product \(\omega^2\omega'^2\) and thus also the product of the two \emph{rational} numbers \(N(\omega)\), \(N(\omega')\), then at least one of these norms, and hence at least one of the two squares \(\omega^2\), \(\omega'^2\), must be divisible by \(2\). If, in addition, we choose any two odd numbers for \(x\) and \(y\), we get a number \(\omega=x+y\theta\) that is not divisible by \(2\) but whose square is divisible by \(2\). In view of our previous remarks on rational numbers, we will therefore say that the number \(2\) behaves in our domain \(\mathfrak{o}\) as if it were the square of a prime number \(\alpha\).

Although no such prime number \(\alpha\) exists at all in the domain \(\mathfrak{o}\), we will nonetheless introduce such a number \(\alpha\) under the name \emph{ideal number}, as Kummer did with great success in similar circumstances. At first we will be guided by the analogy with the theory of rational numbers in defining precisely what it means for the number \(\alpha\) to occur in any of the \emph{existing} numbers \(\omega\) of the domain \(\mathfrak{o}\). Now, once a rational number \(a\) has been recognized as the square of a rational prime number \(\alpha\), we can easily tell, \emph{without even having to bring in \(\alpha\)}, whether and how many times \(\alpha\) occurs as a factor in any rational integer \(z\); for it is clear that \(z\) is divisible by \(\alpha^n\) whenever, and only when, \(z^2\) is divisible by \(a^n\). We will therefore extend this criterion to the case at hand and say that a number \(\omega\) in the domain \(\mathfrak{o}\) is \emph{divisible} by the \(n\)th \emph{power \(\alpha^n\)} of the ideal prime number \(\alpha\) when \(\omega^2\) is divisible by \(2^n\). Its \emph{success} will show that this definition was very fortunately\Fn{\emph{Fortunately}, for, to take an example, an attempt to determine the role of the number \(2\) in the domain of the numbers \(x+y\sqrt{-3}\) along the same lines would have failed completely; later we will see clearly why this happens.} chosen, because it gives us a way of speaking that is in perfect harmony with the laws of the theory of rational numbers.

\NFolio{F77b}{78}It follows first, for \(n=1\), that a number \(\omega=x+y\theta\) is divisible by \(\alpha\) if and only if \(N(\omega)\) is even, and hence if and only if
\[x\equiv y\Mod{2}.\tag{\(\alpha\)}\]
The number \(\omega\) \emph{is not} divisible by \(\alpha\) when \(N(\omega)\) is odd, so that \(x\equiv 1+y\Mod{2}\); and from this the following theorem is obvious, in which we will recognize the character of the ideal number \(\alpha\) as a prime number: “Every product of two numbers not divisible by \(\alpha\) is also not divisible by \(\alpha\).”

For the higher powers of \(\alpha\), it follows first from the definition that a number \(\omega\) divisible by \(\alpha^n\) is also divisible by every lower power of \(\alpha\), since a number \(\omega^2\) divisible by \(2^n\) is also divisible by every lower power of \(2\). Now, if \(\omega\) is nonzero, we will look for the exponent \(m\) of the \emph{highest} power of \(\alpha\) that divides \(\omega\), that is, the exponent of the highest power of \(2\) that divides \(\omega^2\). Let \(s\) be the exponent of the highest power of \(2\) that divides \(\omega\) itself; then we have
\[\omega=2^s\omega_1=2^s(x_1+y_1\theta),\]
and at least one of the two rational integers \(x_1\), \(y_1\) is odd. If both are odd, \(\omega_1\) is divisible by \(\alpha\), and we have
\[\omega_1^2=x_1^2-5y_1^2+2x_1y_1\theta=2\omega_2,\]
where \(\omega_2=x_2+y_2\theta\) is not divisible by \(\alpha\), since \(x_2\) is even and \(y_2\) is odd. But if one of the two numbers \(x_1\), \(y_1\) is even and hence the other odd, \(\omega_1\) and consequently \(\omega_1^2\) are not divisible by \(\alpha\). Thus in the first case \(m=2s+1\); in the second, \(m=2s\); but in both cases \(\omega^2=2^m\omega'\), where \(\omega'\) denotes a number not divisible by \(\alpha\). At the same time we see that \(m\) is also the exponent of the highest power of \(2\) that divides the norm \(N(\omega)\), so we have this theorem: “The exponent of the highest power of \(\alpha\) that divides a product is equal to the sum of the exponents of the highest powers of \(\alpha\) that divide the factors.” It is likewise obvious that any number \(\omega\) divisible by \(\alpha^{2n}\) is also divisible by \(2^n\); for if the exponent denoted above by \(s\) were \(<n\), the numbers \(2s\), \NFolio{F77b}{79}\(2s+1\), and hence also \(m\), would be \(<2n\), contrary to the hypothesis. It follows immediately from the definition that, conversely, every number divisible by \(2^n\) is also divisible by \(\alpha^{2n}\).

Since the number \(1+\theta\) is divisible by \(\alpha\) but not by \(\alpha^2\), we can easily see from the preceding theorem that the congruence \(\omega^2\equiv 0\Mod{2^n}\), which served to define divisibility of the number \(\omega\) by \(\alpha^n\), can be replaced entirely by the congruence
\[\omega(1+\theta)^n\equiv 0\Mod{2^n},\tag{\(\alpha^n\)}\]
which has the advantage that the number \(\omega\) appears only to the \emph{first} power.

\Head{\SecMark{F76-s9}{§ 9. –- The Role of the Numbers 3 and 7 in the Domain o}§ 9. --- \emph{The Role of the Numbers \(3\) and \(7\) in the Domain \(\mathfrak{o}\).}}
When all the quantities in equations (4) of \Go{en-F76-s7}{§ 7} are \emph{rational} integers and \(a\) is at the same time relatively prime to \(b\) and to \(c\), it is obvious that an arbitrary rational integer \(z\) is or is not divisible by \(\beta_1\), \(\beta_2\), \(\gamma_1\), \(\gamma_2\), according as it does or does not satisfy the corresponding congruence
\[\begin{gathered}zd_2\equiv 0,\quad zd_1\equiv 0\Mod{b},\\ ze_2\equiv 0,\quad ze_1\equiv 0\Mod{c}.\end{gathered}\]
What is particular about these congruences is that the numbers \(\beta_1\), \(\beta_2\), \(\gamma_1\), \(\gamma_2\) themselves do not occur in them at all. That is precisely why, in the case we are actually treating, which concerns numbers in the domain \(\mathfrak{o}\), these congruences are suited to introducing four ideal numbers \(\beta_1\), \(\beta_2\), \(\gamma_1\), \(\gamma_2\). We will say that any number \(\omega=x+y\theta\) is \emph{divisible} by one of these four numbers if \(\omega\) is a root of the corresponding congruence
\[\begin{gathered}(1-\theta)\omega\equiv 0,\quad (1+\theta)\omega\equiv 0\Mod{3},\\ (3-\theta)\omega\equiv 0,\quad (3+\theta)\omega\equiv 0\Mod{7}.\end{gathered}\]
Carrying out the multiplication turns these congruences into \NFolio{F77b}{80}the following:
\[x\equiv y\Mod{3},\tag{\(\beta_1\)}\]
\[x\equiv -y\Mod{3},\tag{\(\beta_2\)}\]
\[x\equiv 3y\Mod{7},\tag{\(\gamma_1\)}\]
\[x\equiv -3y\Mod{7}.\tag{\(\gamma_2\)}\]
We add to this the following remarks.

Each of these conditions can be satisfied by one of the numbers \(\omega=1+\theta\), \(1-\theta\), \(3+\theta\), \(3-\theta\) without that number satisfying any of the other three, so we are justified in calling these four ideal numbers \emph{distinct from one another}. Moreover, every number \(\omega\) divisible by \(\beta_1\) and by \(\beta_2\) is also divisible by \(3\), since we must have \(x\equiv y\equiv -y\equiv 0\Mod{3}\), and conversely every number divisible by \(3\) is also divisible by each of the numbers \(\beta_1\), \(\beta_2\). Thus, by analogy with the theory of rational numbers, we should take the number \(3\) to be the least common multiple of the two ideal numbers \(\beta_1\), \(\beta_2\). But each of these two ideal numbers also has the character of a prime number, that is, it divides a product \(\omega\omega'\) only if it divides at least one of the factors \(\omega\), \(\omega'\); indeed, if we put
\[\omega=x+y\theta,\quad \omega'=x'+y'\theta,\quad \omega''=\omega\omega'=x''+y''\theta,\]
we have
\[x''=xx'-5yy',\quad y''=xy'+yx',\]
and hence
\[x''\pm y''\equiv(x\pm y)(x'\pm y')\Mod{3},\]
which immediately verifies our assertion in view of the congruences (\(\beta_1\)), (\(\beta_2\)) above. In view of this, the number \(3\) must, from a certain point of view, be taken to be the product of the two distinct ideal prime numbers \(\beta_1\), \(\beta_2\).

Moreover, each of these two ideal prime numbers \(\beta_1\), \(\beta_2\) is distinct (in the sense indicated above) from the ideal prime number \(\alpha\) introduced earlier; so, noting that \(2\) behaves like the square of \(\alpha\), and that \(1+\theta\) is divisible by \(\alpha\) and by \(\beta_1\), just as \(1-\theta\) is divisible by \(\alpha\) and by \(\beta_2\), we must conclude from the equation \(2.3=(1+\theta)(1-\theta)\) that \(1+\theta\) behaves \NFolio{F77b}{81}like the product of \(\alpha\) and \(\beta_1\), and \(1-\theta\) like the product of \(\alpha\) and \(\beta_2\). This \emph{presumption} is indeed fully borne out: any number \(\omega=x+y\theta\) divisible by \(1+\theta\) is indeed divisible by \(\alpha\) and by \(\beta_1\), since
\[x+y\theta=(1+\theta)(x'+y'\theta),\]
from which we have
\[x=x'-5y',\quad y=x'+y',\]
and hence
\[x\equiv y\Mod{2},\quad x\equiv y\Mod{3}.\]
Conversely, every number \(\omega=x+y\theta\) divisible by \(\alpha\) and by \(\beta_1\), that is, satisfying the two preceding congruences, is also divisible by \(1+\theta\), since \(y=x+6y'\), and hence
\[x+y\theta=(1+\theta)(x+5y'+y'\theta).\]

We can now also introduce the \emph{powers} of the ideal prime numbers \(\beta_1\), \(\beta_2\), as we did above for the powers of the ideal number \(\alpha\); by analogy with the theory of rational numbers, we will define divisibility of any number \(\omega\) by \(\beta_1^n\) or by \(\beta_2^n\) by the corresponding congruences
\[\omega(1-\theta)^n\equiv 0\Mod{3^n}\tag{\(\beta_1^n\)}\]
and
\[\omega(1+\theta)^n\equiv 0\Mod{3^n},\tag{\(\beta_2^n\)}\]
and we would then get a series of theorems that agree perfectly with those of the theory of rational numbers. The ideal prime numbers \(\gamma_1\), \(\gamma_2\) could be treated in the same way.

\Head{\SecMark{F76-s10}{§ 10. –- Laws of Divisibility in the Domain o}§ 10. --- \emph{Laws of Divisibility in the Domain \(\mathfrak{o}\).}}
If we study the whole domain \(\mathfrak{o}\) of the numbers \(\omega=x+y\theta\) along similar lines, we find the following results:

1° All positive rational prime numbers that are \(\equiv 11\), \(13\), \(17\), \(19\Mod{20}\) also behave as prime numbers in the present case.

2° The number \(\theta\), whose square \(=-5\), has the character of a prime number; the number \(2\) behaves like the square of an ideal prime number \(\alpha\).

\NFolio{F77b}{82}3° Every positive rational prime number that is \(\equiv 1\), \(9\Mod{20}\) can be decomposed into two distinct factors that actually exist, each of which has the character of a prime number.

4° Every positive rational prime number that is \(\equiv 3\), \(7\Mod{20}\) behaves like a product of two distinct ideal prime numbers.

5° Every existing number \(\omega\), other than zero and \(\pm 1\), is either one of the numbers designated above that have the character of prime numbers, or behaves in all questions of divisibility as if it were a product made up in a completely determined way of existing and ideal prime factors.

But to reach this result and be completely certain whether all the general laws of divisibility that govern the domain of rational numbers can in fact be extended to our domain \(\mathfrak{o}\) with the help of the ideal numbers we have introduced\Fn{Some may think it obvious \emph{a priori} that by introducing ideal numbers we must be able to \emph{force} this harmony with the theory of rational numbers to be restored, no matter what; but the example already given of the irregular role of the number \(2\) in the domain of the numbers \(x+y\sqrt{-3}\) is quite enough to dispel that illusion.}, we still have to study the matter very thoroughly, as we will soon see when we attempt a rigorous deduction, even if we take as known the theory of quadratic residues and that of binary quadratic forms (a theory that, conversely, follows with the greatest ease from the general theory of algebraic integers). We can indeed reach the proposed goal with full rigor by following the path indicated; but as we observed in the Introduction, the greatest care is needed not to be drawn into premature conclusions, and in particular the concept of the \emph{product} of arbitrary factors, existing or ideal, can be defined exactly only by going into some rather minute details. Because of these difficulties, it will always seem desirable to replace Kummer's ideal number, which is never defined in itself but only as a divisor of the existing numbers \(\omega\) in the domain \(\mathfrak{o}\), by a \emph{substantive} that actually exists, and this can be done in several ways.

\NFolio{F77b}{83}We could, for example (and, if I am not mistaken, this is the path Kronecker has chosen in his research), introduce, in place of ideal numbers, existing algebraic numbers not contained in the domain \(\mathfrak{o}\), and \emph{adjoin} them to this domain in the sense Galois gave the word. Indeed, if we set
\[\beta_1=\sqrt{-2+\theta},\quad \beta_2=\sqrt{-2-\theta}\]
and choose the square roots so that \(\beta_1\beta_2=3\), we have
\[\begin{gathered}\theta^2=-5,\quad \beta_1^2=-2+\theta,\quad \beta_2^2=-2-\theta,\\ \beta_1\beta_2=3,\quad \theta\beta_1=-2\beta_1-3\beta_2,\quad \theta\beta_2=3\beta_1+2\beta_2,\end{gathered}\]
from which it follows that the four-term numbers
\[x+y\theta+z_1\beta_1+z_2\beta_2,\]
with \(x\), \(y\), \(z_1\), \(z_2\) denoting arbitrary rational integers, are closed under addition, subtraction, and multiplication. The domain \(\mathfrak{o}'\) of these numbers includes the domain \(\mathfrak{o}\), and all the ideal numbers we had to introduce into the latter can be replaced by existing numbers in the new domain \(\mathfrak{o}'\). If we put, for example,
\[\alpha=\beta_1+\beta_2,\quad \gamma_1=2\beta_1+\beta_2,\quad \gamma_2=\beta_1+2\beta_2,\]
all the equations (4) of \Go{en-F76-s7}{§ 7} will be satisfied; likewise, the two ideal prime factors of the number \(23\) in the domain \(\mathfrak{o}\) will be replaced by the two existing numbers \(2\beta_1-\beta_2\) and \(-\beta_1+2\beta_2\) in the domain \(\mathfrak{o}'\), and the same holds for all the ideal numbers in the domain \(\mathfrak{o}\).

Yet although this path can also lead to the goal, it does not seem to me to have all the simplicity one could wish for, because we are forced to pass from the given domain \(\mathfrak{o}\) to a more complicated domain \(\mathfrak{o}'\); and it is easy to see, too, that there is a great deal of arbitrariness in the choice of this new domain \(\mathfrak{o}'\). In the Introduction I set out in such detail the train of thought that led me to found this theory on quite a different basis, namely on the concept of the \emph{ideal}, that it would be superfluous to return to it here. I will therefore confine myself to clarifying this concept by an example.

\NFolio{F77b}{84}\Head{\SecMark{F76-s11}{§ 11. –- Ideals in the Domain o}§ 11. --- \emph{Ideals in the Domain \(\mathfrak{o}\).}}
According to \Go{en-F76-s8}{§ 8}, the condition for a number \(\omega=x+y\theta\) to be divisible by the ideal prime number \(\alpha\) is the congruence \(x\equiv y\Mod{2}\). So to get the system \(\mathfrak{a}\) of all the numbers \(\omega\) divisible by \(\alpha\), we set \(x=y+2z\), with \(y\) and \(z\) denoting arbitrary rational integers; this system \(\mathfrak{a}\) therefore consists of all the numbers of the form \(2z+(1+\theta)y\), that is, \(\mathfrak{a}\) is a \emph{finite module} whose basis consists of the two independent numbers \(2\) and \(1+\theta\), and hence
\[\mathfrak{a}=[2,1+\theta].\]
Likewise, if we denote by \(\mathfrak{b}_1\), \(\mathfrak{b}_2\), \(\mathfrak{c}_1\), \(\mathfrak{c}_2\) the systems of all numbers \(\omega\) divisible by the respective ideal prime numbers \(\beta_1\), \(\beta_2\), \(\gamma_1\), \(\gamma_2\), the corresponding congruences from \Go{en-F76-s9}{§ 9} give us
\[\begin{gathered}\mathfrak{b}_1=[3,1+\theta],\quad \mathfrak{b}_2=[3,1-\theta],\\ \mathfrak{c}_1=[7,3+\theta],\quad \mathfrak{c}_2=[7,3-\theta].\end{gathered}\]
If we now denote any one of these five systems by \(\mathfrak{m}\), then \(\mathfrak{m}\) has the following properties:

I. The sums and differences of any two numbers in the system \(\mathfrak{m}\) are always numbers in that same system \(\mathfrak{m}\).

II. Any product of a number in the system \(\mathfrak{m}\) and a number in the system \(\mathfrak{o}\) is a number in the system \(\mathfrak{m}\).

The first property, which is characteristic of every module, is obvious. To check the second property for the system \(\mathfrak{m}\), whose basis consists of the two numbers \(\mu\), \(\mu'\), it is obviously enough to prove that the two products \(\theta\mu\), \(\theta\mu'\) belong to the same system; for the system \(\mathfrak{a}\) this follows from the two equalities
\[2\theta=-1.2+2(1+\theta),\quad (1+\theta)\theta=-3.2+(1+\theta),\]
and it is exactly the same for the other systems. But these two properties can also be established without these checks, since each of the five systems \(\mathfrak{m}\) is the collection of all numbers \(\omega\) in the domain \(\mathfrak{o}\) that satisfy a congruence \NFolio{F77b}{85}of the form
\[\nu\omega\equiv 0\Mod{\mu},\]
where \(\mu\) and \(\nu\) are two given numbers in the domain \(\mathfrak{o}\).

We will now call \emph{any} system \(\mathfrak{m}\) consisting of numbers of the domain \(\mathfrak{o}\) and having properties I and II an \emph{ideal}, and our first problem will be to find the general \emph{form} of all ideals. Leaving aside the special case in which \(\mathfrak{m}\) consists of the number zero alone, let us choose any number \(\mu\) (other than zero) in the ideal \(\mathfrak{m}\). Then if we denote its conjugate by \(\mu'\), the norm \(N(\mu)=\mu\mu'\), as well as the product \(\theta N(\mu)\), also belongs to the ideal \(\mathfrak{m}\) by II. Thus all numbers of the module \(\mathfrak{o}=[1,\theta]\), when multiplied by the nonzero rational number \(N(\mu)\), become numbers of the module \(\mathfrak{m}\), which is at the same time a \emph{multiple} of \(\mathfrak{o}\). Now it follows (\Go{en-F76-s3}{§ 3}, 2°) that \(\mathfrak{m}\) is a finite module of the form \([k,l+m\theta]\), with \(k\), \(l\), \(m\) rational integers, of which \(k\) and \(m\) may be chosen \emph{positive}. Since \(\mathfrak{m}\) already has property I as a module, it remains only to require property II, which amounts to requiring that the two products \(k\theta\) and \((l+m\theta)\theta\) belong to the same system \(\mathfrak{m}\). The necessary and sufficient conditions for this, as is easy to see, are that \(k\) and \(l\) be divisible by \(m\) and that the rational integers \(a\), \(b\) appearing in the expression
\[\mathfrak{m}=[ma,m(b+\theta)]\]
also satisfy the congruence
\[b^2\equiv -5\Mod{a};\]
if we replace \(b\) by any number that is \(\equiv b\Mod{a}\), the ideal \(\mathfrak{m}\) is unchanged. The five ideals \(\mathfrak{a}\), \(\mathfrak{b}_1\), \(\mathfrak{b}_2\), \(\mathfrak{c}_1\), \(\mathfrak{c}_2\) above are obviously included in this form, since \((b+\theta)\) can also be replaced by \(-(b+\theta)\).

The collection of all the conjugates of the numbers in the ideal \(\mathfrak{m}\) is obviously also an ideal
\[\mathfrak{m}_1=[ma,m(-b+\theta)];\]
two such ideals \(\mathfrak{m}\), \(\mathfrak{m}_1\) may be called \emph{conjugate} ideals.

\NFolio{F77b}{86}Let \(\mu\) be any number in the domain \(\mathfrak{o}\). The system \([\mu,\mu\theta]\) of all numbers divisible by \(\mu\) forms an ideal that we will call a \emph{principal ideal}\Fn{If we extend the definition of an ideal to the domain \(\mathfrak{o}\) of rational integers, or to that of Gauss's complex integers, or to one of the five domains \(\mathfrak{o}\) discussed in \Go{en-F76-s7}{§ 7}, we easily see that every ideal is a principal ideal; it is also obvious that, in the domain of rational integers, property II is already contained in property I.} and denote by \(\mathfrak{o}(\mu)\) or by \(\mathfrak{o}\mu\). It is easy to put this ideal into the form \([ma,m(b+\theta)]\) above: \(m\) is the greatest rational integer that divides \(\mu=m(u+v\theta)\), and we also have
\[a=\frac{N(\mu)}{m^2},\quad vb\equiv u\Mod{a}.\]
Thus, for example, we find
\[\mathfrak{o}(\pm 1)=\mathfrak{o}=[1,\theta]\]
and
\[\begin{gathered}\mathfrak{o}(2)=[2,2\theta],\quad \mathfrak{o}(3)=[3,3\theta],\quad \mathfrak{o}(7)=[7,7\theta],\\ \begin{array}{ll}\mathfrak{o}(1\pm\theta)=[6,\pm 1+\theta],&\mathfrak{o}(3\pm\theta)=[14,\pm 3+\theta],\\ \mathfrak{o}(-2\pm\theta)=[9,\mp 2+\theta],&\mathfrak{o}(2\pm 3\theta)=[49,\pm 17+\theta],\\ \mathfrak{o}(-1\pm 2\theta)=[21,\pm 10+\theta],&\mathfrak{o}(4\pm\theta)=[21,\pm 4+\theta].\end{array}\end{gathered}\]

Since all ideals are also modules, we will say (by \Go{en-F76-s2}{§ 2}, 1°) that two numbers \(\omega\), \(\omega'\) are \emph{congruent} with respect to the ideal \(\mathfrak{m}\), and write \(\omega\equiv\omega'\Mod{\mathfrak{m}}\), when the difference \(\omega-\omega'\) is a number contained in \(\mathfrak{m}\). The \emph{norm} \(N(\mathfrak{m})\) of the ideal \(\mathfrak{m}=[ma,m(b+\theta)]\) is the number
\[(\mathfrak{o},\mathfrak{m})=m^2a\]
of \emph{classes} into which the domain \(\mathfrak{o}\) is divided with respect to the module \(\mathfrak{m}\) (\Go{en-F76-s4}{§ 4}, 4°). If \(\mathfrak{m}\) is a principal ideal \(\mathfrak{o}\mu\), the preceding congruence is identical with \(\omega\equiv\omega'\Mod{\mu}\), and we have
\[N(\mathfrak{m})=N(\mu).\]
The norm of any number \(m\{ax+(b+\theta)y\}\) contained in the ideal \(\mathfrak{m}=[ma,m(b+\theta)]\) is equal to the product of \(N(\mathfrak{m})=m^2a\) \NFolio{F77b}{87}and the binary quadratic form \(ax^2+2bxy+cy^2\), whose determinant, by Gauss's definition, is \(b^2-ac=-5\)\Fn{The general theory of forms is a little simpler, however, if we also admit forms \(Ax^2+Bxy+Cy^2\) in which \(B\) is odd, and if we always mean by the determinant of the form the number \(B^2-4AC\).}.

\Head{\SecMark{F76-s12}{§ 12. –- Divisibility and Multiplication of Ideals in the Domain o}§ 12. --- \emph{Divisibility and Multiplication of Ideals in the Domain \(\mathfrak{o}\).}}
I will now show how the theory of the numbers \(\omega=x+y\theta\) in the domain \(\mathfrak{o}\) can be based on the concept of an ideal; to keep things brief, however, I will have to leave it to the reader to work out a few easy calculations.

Just as in the theory of modules (\Go{en-F76-s1}{§ 1}, 2°), we will say that an ideal \(\mathfrak{m}''\) is \emph{divisible} by an ideal \(\mathfrak{m}\) when all the numbers of the first are also contained in the second. By this definition a principal ideal \(\mathfrak{o}\mu''\) will always be divisible by a principal ideal \(\mathfrak{o}\mu\) if and only if the number \(\mu''\) is divisible by the number \(\mu\). Thus the theory of divisibility of numbers \emph{is contained} in that of ideals. The necessary and sufficient conditions for the ideal \(\mathfrak{m}''=[m''a'',m''(b''+\theta)]\) to be divisible by the ideal \(\mathfrak{m}=[ma,m(b+\theta)]\) are, as we see at once, the three congruences
\[m''a\equiv m''a''\equiv m''(b''-b)\equiv 0\Mod{ma}.\]

Here is the definition of \emph{multiplication} of ideals: If \(\mu\) runs through all the numbers of the ideal \(\mathfrak{m}\), and likewise \(\mu'\) through all the numbers of the ideal \(\mathfrak{m}'\), all the products \(\mu\mu'\) and their sums form an \emph{ideal} \(\mathfrak{m}''\), which we call the \emph{product}\Fn{The same definition also applies to the multiplication of any two \emph{modules}.} of the factors \(\mathfrak{m}\), \(\mathfrak{m}'\) and denote by \(\mathfrak{m}\mathfrak{m}'\). We obviously have \(\mathfrak{o}\mathfrak{m}=\mathfrak{m}\), \(\mathfrak{m}\mathfrak{m}'=\mathfrak{m}'\mathfrak{m}\), \((\mathfrak{m}\mathfrak{m}')\mathfrak{n}=\mathfrak{m}(\mathfrak{m}'\mathfrak{n})\), and it follows that the same theorems hold for products of any number of ideals as for products of numbers\Fn{\emph{See} Dirichlet, \emph{Vorlesungen über Zahlentheorie}, § 2.}; moreover, it is clear that the product of the two principal ideals \(\mathfrak{o}\mu\) and \(\mathfrak{o}\mu'\) is the principal ideal \(\mathfrak{o}(\mu\mu')\).

\NFolio{F77b}{88}Now let two ideals be given:
\[\mathfrak{m}=[ma,m(b+\theta)],\quad \mathfrak{m}'=[m'a',m'(b'+\theta)].\]
We can deduce their product
\[\mathfrak{m}''=\mathfrak{m}\mathfrak{m}'=[m''a'',m''(b''+\theta)]\]
using the methods indicated in the first section (\Go{en-F76-s4}{§ 4}, 5° and 6°); for in the first place it is clear from the definition that the product \(\mathfrak{m}\mathfrak{m}'\) is a finite module whose basis consists of the \emph{four} products
\[\begin{gathered}mm'aa',\quad mm'a(b'+\theta),\quad mm'a'(b+\theta),\\ mm'(b+\theta)(b'+\theta)=mm'[bb'-5+(b+b')\theta],\end{gathered}\]
only \emph{two} of which are independent of each other. Thus, for example, for the ideals considered above,
\[\mathfrak{b}_1=[3,1+\theta],\quad \mathfrak{c}_2=[7,3-\theta],\]
we find the product
\[\mathfrak{b}_1\mathfrak{c}_2=[21,9-3\theta,7+7\theta,8+2\theta].\]
This module comes from the one considered at the end of the first section (\Go{en-F76-s4}{§ 4}, 6°) if we set \(\omega_1=1\), \(\omega_2=\theta\) there, and we get
\[\mathfrak{b}_1\mathfrak{c}_2=[21,-17+\theta]=[21,4+\theta]=\mathfrak{o}(4+\theta).\]
In exactly the same way we would get the following results, entirely analogous to the hypothetical equations (4) of \Go{en-F76-s7}{§ 7}:
\[\begin{gathered}\mathfrak{o}(2)=\mathfrak{a}^2,\quad \mathfrak{o}(3)=\mathfrak{b}_1\mathfrak{b}_2,\quad \mathfrak{o}(7)=\mathfrak{c}_1\mathfrak{c}_2;\\ \begin{array}{ll}\mathfrak{o}(-2+\theta)=\mathfrak{b}_1^2,&\mathfrak{o}(-2-\theta)=\mathfrak{b}_2^2;\\ \mathfrak{o}(2+3\theta)=\mathfrak{c}_1^2,&\mathfrak{o}(2-3\theta)=\mathfrak{c}_2^2;\\ \mathfrak{o}(1+\theta)=\mathfrak{a}\mathfrak{b}_1,&\mathfrak{o}(1-\theta)=\mathfrak{a}\mathfrak{b}_2;\\ \mathfrak{o}(3+\theta)=\mathfrak{a}\mathfrak{c}_1,&\mathfrak{o}(3-\theta)=\mathfrak{a}\mathfrak{c}_2;\\ \mathfrak{o}(-1+2\theta)=\mathfrak{b}_1\mathfrak{c}_1,&\mathfrak{o}(-1-2\theta)=\mathfrak{b}_2\mathfrak{c}_2;\\ \mathfrak{o}(4+\theta)=\mathfrak{b}_1\mathfrak{c}_2,&\mathfrak{o}(4-\theta)=\mathfrak{b}_2\mathfrak{c}_1.\end{array}\end{gathered}\]

To multiply, \emph{in general}, two arbitrary ideals \(\mathfrak{m}\), \(\mathfrak{m}'\), we must replace the basis consisting of the four numbers \NFolio{F77b}{89}above by another consisting only of the two numbers \(m''a''\), \(m''(b''+\theta)\). We do this (by \Go{en-F76-s4}{§ 4}) by means of four equations of the form
\[\begin{aligned}mm'aa'&=pm''a''+qm''(b''+\theta),\\ mm'a(b'+\theta)&=p'm''a''+q'm''(b''+\theta),\\ mm'a'(b+\theta)&=p''m''a''+q''m''(b''+\theta),\\ mm'[bb'-5+(b+b')\theta]&=p'''m''a''+q'''m''(b''+\theta),\end{aligned}\]
where \(p\), \(p'\), \(\ldots\), \(q'''\) denote eight rational integers chosen so that the six determinants formed from them,
\[\begin{array}{lll}P=pq'-qp',&Q=pq''-qp'',&R=pq'''-qp''',\\ U=p''q'''-q''p''',&T=p'q'''-q'p''',&S=p'q''-q'p'',\end{array}\]
have no nontrivial common divisor. From the four preceding equations, each of which splits into two, we now see without difficulty that these six determinants are proportional, in order, to the six numbers
\[\begin{array}{lll}a,&a',&b'+b,\\ c,&c',&b'-b,\end{array}\]
where \(c\) and \(c'\) are determined by the equations
\[bb-ac=b'b'-a'c'=-5.\]
Now, since these six numbers likewise have no nontrivial common divisor\Fn{This would not always be so in the domain of the numbers \(x+y\sqrt{-3}\).}, they must agree exactly with the six determinants. It follows, since \(q=0\) and \(q'\), \(q''\), \(q'''\) cannot have any nontrivial common divisor, that we find the product \(\mathfrak{m}''=\mathfrak{m}\mathfrak{m}'\) of the two given factors \(\mathfrak{m}\), \(\mathfrak{m}'\) as follows. Let \(p\) be the (positive) greatest common divisor of the three given numbers
\[a=pq',\quad a'=pq'',\quad b+b'=pq'''.\]
Then we have
\[m''=pmm',\quad a''=\frac{aa'}{p^2}=q'q'',\]
\NFolio{F77b}{90}and \(b''\) is determined by the congruences
\[q'b''\equiv q'b',\quad q''b''\equiv q''b,\quad q'''b''\equiv\frac{bb'-5}{p}\Mod{a''};\]
at the same time we will then have \(b''b''\equiv -5\Mod{a''}\), that is,
\[b''b''-a''c''=-5,\]
where \(c''\) denotes a rational integer, and in Gauss's terminology\Fn{\emph{Disquisitiones arithmeticæ}, art. 235, 242.}, the binary quadratic form \((a'',b'',c'')\) is \emph{composed} of the two forms \((a,b,c)\) and \((a',b',c')\).

From the values of \(m''\) and \(a''\) we get \(m''^2a''=m^2a.m'^2a'\), and hence the theorem
\[N(\mathfrak{m}\mathfrak{m}')=N(\mathfrak{m})N(\mathfrak{m}').\]
We should also note the special case in which \(\mathfrak{m}'\) is the ideal \(\mathfrak{m}_1\) conjugate to \(\mathfrak{m}\); the preceding formulas immediately give the result
\[\mathfrak{m}\mathfrak{m}_1=\mathfrak{o}N(\mathfrak{m}).\]

The two concepts of \emph{divisibility} and \emph{multiplication} of ideals are now connected as follows. The product \(\mathfrak{m}\mathfrak{m}'\) is divisible by both \(\mathfrak{m}\) and \(\mathfrak{m}'\), since, by property II of ideals, all the products \(\mu\mu'\) with factors in \(\mathfrak{m}\) and \(\mathfrak{m}'\), respectively, belong to both ideals; we could draw the same conclusion from the form of the product ideal found above. Conversely, if the ideal \(\mathfrak{m}''=[m''a'',m''(b''+\theta)]\) is divisible by the ideal \(\mathfrak{m}=[ma,m(b+\theta)]\), there will be one and only one ideal \(\mathfrak{m}'\) such that \(\mathfrak{m}\mathfrak{m}'=\mathfrak{m}''\). Indeed, if we denote the ideal conjugate to \(\mathfrak{m}\) by \(\mathfrak{m}_1\) and form the product
\[\mathfrak{m}_1\mathfrak{m}''=[m'''a',m'''(b'+\theta)]\]
by the preceding rules, it follows from the three congruences established at the beginning of this section that \(m'''\) is divisible by \(N(\mathfrak{m})=m^2a\), and hence that \(m'''=m^2am'\), where \(m'\) denotes an integer. Combining this with the preceding theorem that \(\mathfrak{m}\mathfrak{m}_1=\mathfrak{o}(m^2a)\), we easily conclude \NFolio{F77b}{91}that the ideal \(\mathfrak{m}'=[m'a',m'(b'+\theta)]\), and it alone, satisfies the condition \(\mathfrak{m}\mathfrak{m}'=\mathfrak{m}''\). It follows at the same time that the equality \(\mathfrak{m}\mathfrak{m}'=\mathfrak{m}\mathfrak{m}'''\) always implies the equality \(\mathfrak{m}'=\mathfrak{m}'''\).

To bring this theory to its conclusion, we need only introduce one more concept: an ideal \(\mathfrak{p}\) different from \(\mathfrak{o}\) and having no divisors other than \(\mathfrak{o}\) and \(\mathfrak{p}\) will be called a \emph{prime ideal}. Given a number \(\eta\), the system \(\mathfrak{r}\) of \emph{all} roots \(\varrho\) of the congruence \(\eta\varrho\equiv 0\Mod{\mathfrak{p}}\) forms an ideal, because it has properties I and II. This ideal \(\mathfrak{r}\) is a divisor of \(\mathfrak{p}\), since all the numbers contained in \(\mathfrak{p}\) are also roots of this congruence; so if \(\mathfrak{p}\) is a prime ideal, \(\mathfrak{r}\) must be either \(=\mathfrak{o}\) or \(=\mathfrak{p}\). If the given number \(\eta\) is not contained in \(\mathfrak{p}\), the number \(1\), which is contained in \(\mathfrak{o}\), is not a root of the congruence; thus in this case \(\mathfrak{r}\) is not \(=\mathfrak{o}\) but \(=\mathfrak{p}\), that is, all the roots \(\varrho\) must be contained in \(\mathfrak{p}\). This obviously establishes the following theorem\Fn{This theorem makes it easy to determine all the prime ideals contained in \(\mathfrak{o}\), and these correspond exactly to the prime numbers, existing and ideal, listed in \Go{en-F76-s10}{§ 10}.}: “A product \(\eta\varrho\) of two numbers \(\eta\), \(\varrho\) is contained in a prime ideal \(\mathfrak{p}\) only if at least one of the two factors is contained in \(\mathfrak{p}\).” And from this follows immediately the further theorem: “If neither of the two ideals \(\mathfrak{m}\), \(\mathfrak{m}'\) is divisible by the prime ideal \(\mathfrak{p}\), their product \(\mathfrak{m}\mathfrak{m}'\) is not divisible by \(\mathfrak{p}\) either”; for since \(\mathfrak{m}\) and \(\mathfrak{m}'\) contain, respectively, numbers \(\mu\) and \(\mu'\) not contained in \(\mathfrak{p}\), there is also in \(\mathfrak{m}\mathfrak{m}'\) a number \(\mu\mu'\) that is not contained in \(\mathfrak{p}\) either.

If we combine the theorem we have just proved with the preceding theorems on how divisibility and multiplication of ideals are connected, and take into account that there is no ideal other than \(\mathfrak{o}\) whose norm is \(=1\), we arrive, by the same reasoning\Fn{\emph{See} Dirichlet, \emph{Vorlesungen über Zahlentheorie}, § 8.} as in the theory of rational numbers, at the following theorem: “Every ideal other than \(\mathfrak{o}\) is either a prime ideal or can be written, and in only one way, as a product of finitely many prime ideals.” It follows immediately from this theorem that an ideal \(\mathfrak{m}''\) \NFolio{F77b}{92}is always divisible by an ideal \(\mathfrak{m}\) if and only if all the powers of prime ideals that divide \(\mathfrak{m}\) also divide \(\mathfrak{m}''\). If \(\mathfrak{m}=\mathfrak{o}\mu\) and \(\mathfrak{m}''=\mathfrak{o}\mu''\) are principal ideals, the same criterion also decides whether the \emph{number} \(\mu''\) is divisible by the \emph{number} \(\mu\). And so the theory of divisibility of numbers in the domain \(\mathfrak{o}\) is reduced to fixed and simple laws.

This whole theory can be applied almost word for word to any domain \(\mathfrak{o}\) consisting of \emph{all} integers of any field \(\Omega\) of degree two, when the concept of an \emph{integer} is defined as in the Introduction\Fn{The domain mentioned above, consisting of the numbers \(x+y\sqrt{-3}\) with \(x\) and \(y\) ranging over all rational integer values, \emph{is not} a domain of this kind; it is only \emph{a part} of the domain \(\mathfrak{o}\) of all the numbers \(x+y\varrho\), where \(\varrho\) is a root of the equation \(\varrho^2+\varrho+1=0\).}. But this foundation for the theory, though it leaves nothing to be desired in rigor, is not at all the one I propose to establish. Indeed, we can see that the proofs of the most important propositions relied on representing the ideals by the \emph{expression} \([ma,m(b+\theta)]\) and actually carrying out the multiplication, that is, on a \emph{calculation} that coincides with the composition of binary quadratic forms taught by Gauss. If we tried to treat all fields \(\Omega\) of arbitrary degree in the same way, we would run into great, perhaps insurmountable difficulties. But even if this were not so, such a theory, based on calculation, would still not, it seems to me, reach the highest degree of perfection. As in the modern theory of functions, it is preferable to seek proofs that come not from calculation but directly from the characteristic fundamental concepts, and to build the theory so that it can instead predict the results of calculation (for example, the composition of decomposable forms of all degrees). That is the goal I will pursue in the following sections of this memoir.

\NFolio{F77c}{144}\Head{\SecMark{F76-h413}{III. General Properties of Algebraic Integers}III.}
\Head{General Properties of Algebraic Integers.}
In this section we will first consider the domain of all algebraic integers; we will then introduce the concept of a field \(\Omega\) of finite degree and determine the constitution of the domain \(\mathfrak{o}\) consisting of all integers of the field \(\Omega\).

\Head{\SecMark{F76-s13}{§ 13. –- The Domain of All Algebraic Integers}§ 13. --- \emph{The Domain of All Algebraic Integers.}}
A real or complex number \(\theta\) will be called an \emph{algebraic} number if it satisfies an equation
\[\theta^n+a_1\theta^{n-1}+a_2\theta^{n-2}+\ldots+a_{n-1}\theta+a_n=0\]
of finite degree \(n\) with rational coefficients \(a_1\), \(a_2\), \(\ldots\), \(a_{n-1}\), \(a_n\). If this equation has \emph{rational integers} as coefficients, that is, numbers of the sequence \(0\), \(\pm 1\), \(\pm 2\), \(\ldots\), then \(\theta\) will be called an \emph{algebraic integer}, or simply an \emph{integer}. It \NFolio{F77c}{145}is clear that rational integers are also algebraic integers, and conversely that if a rational number \(\theta\) is at the same time an algebraic integer, it too belongs, by a known theorem, to the domain of rational integers \(0\), \(\pm 1\), \(\pm 2\), \(\ldots\). From the definition of integers we also easily deduce the following propositions:

1° Integers are closed under addition, subtraction, and multiplication, that is, the sums, differences, and products of any two integers \(\alpha\), \(\beta\) are also integers.

\emph{Proof.} --- By hypothesis there are two equations of the form
\[\begin{gathered}\varphi(\alpha)=\alpha^a+p_1\alpha^{a-1}+\ldots+p_{a-1}\alpha+p_a=0,\\ \psi(\beta)=\beta^b+q_1\beta^{b-1}+\ldots+q_{b-1}\beta+q_b=0,\end{gathered}\]
in which all the coefficients \(p\), \(q\) are rational integers. Now set \(ab=n\) and denote by \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) all \(n\) products \(\alpha^{a'}\beta^{b'}\) formed from one of the \(a\) numbers
\[1,\quad \alpha,\quad \alpha^2,\quad \ldots,\quad \alpha^{a-1}\]
and one of the \(b\) numbers
\[1,\quad \beta,\quad \beta^2,\quad \ldots,\quad \beta^{b-1}.\]
Now let \(\omega\) stand for one of the three numbers \(\alpha+\beta\), \(\alpha-\beta\), \(\alpha\beta\). We easily see that each of the \(n\) products \(\omega\omega_1\), \(\omega\omega_2\), \(\ldots\), \(\omega\omega_n\) can be reduced, either immediately or by means of the equations \(\varphi(\alpha)=0\), \(\psi(\beta)=0\), to the form
\[k_1\omega_1+k_2\omega_2+\ldots+k_n\omega_n,\]
with \(k_1\), \(k_2\), \(\ldots\), \(k_n\) rational \emph{integers}. So we have \(n\) equations of the form
\[\begin{array}{l}\omega\omega_1=k_1'\omega_1+k_2'\omega_2+\ldots+k_n'\omega_n,\\ \omega\omega_2=k_1''\omega_1+k_2''\omega_2+\ldots+k_n''\omega_n,\\ \hdotsfor{1},\\ \omega\omega_n=k_1^{(n)}\omega_1+k_2^{(n)}\omega_2+\ldots+k_n^{(n)}\omega_n,\end{array}\]
\NFolio{F77c}{146}with all the coefficients \(k\) rational integers. But if we eliminate the \(n\) numbers \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\), which include the nonzero number \(1\), we get the equation
\[\begin{vmatrix}k_1'-\omega&k_2'&\ldots&k_n'\\ k_1''&k_2''-\omega&\ldots&k_n''\\ \hdotsfor{4}\\ k_1^{(n)}&k_2^{(n)}&\ldots&k_n^{(n)}-\omega\end{vmatrix}=0,\]
which is obviously of the form
\[\omega^n+e_1\omega^{n-1}+\ldots+e_{n-1}\omega+e_n=0,\]
where the \(n\) coefficients \(e\) are formed by addition, subtraction, and multiplication from the numbers \(k\), and hence are rational integers. Thus \(\omega\), and therefore each of the three numbers \(\alpha+\beta\), \(\alpha-\beta\), \(\alpha\beta\), is an integer.

\Right{Q. E. D.}
2° Any root \(\omega\) of an equation of the form
\[F(\omega)=\omega^m+\alpha\omega^{m-1}+\beta\omega^{m-2}+\ldots+\varepsilon=0,\]
in which the coefficient of the highest-degree term is unity and the other coefficients \(\alpha\), \(\beta\), \(\ldots\), \(\varepsilon\) are integers, is likewise an integer.

\emph{Proof.} --- By hypothesis the coefficients \(\alpha\), \(\beta\), \(\ldots\), \(\varepsilon\) are roots of equations
\[\begin{array}{l}\varphi(\alpha)=\alpha^a+p_1\alpha^{a-1}+\ldots+p_a=0,\\ \psi(\beta)=\beta^b+q_1\beta^{b-1}+\ldots+q_b=0,\\ \hdotsfor{1},\\ \chi(\varepsilon)=\varepsilon^e+s_1\varepsilon^{e-1}+\ldots+s_e=0,\end{array}\]
where all the coefficients \(p\), \(q\), \(\ldots\), \(s\) denote rational integers. Now if we set \(n=mab\ldots e\) and denote by \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) all \(n\) products of the form
\[\omega^{m'}\alpha^{a'}\beta^{b'}\ldots\varepsilon^{e'},\]
in which the rational integer exponents satisfy the conditions
\[0\leqq m'<m,\quad 0\leqq a'<a,\quad 0\leqq b'<b,\quad \ldots,\quad 0\leqq e'<e,\]
\NFolio{F77c}{147}it is easy to check that each of the products \(\omega\omega_1\), \(\omega\omega_2\), \(\ldots\), \(\omega\omega_n\) can be reduced, either immediately or by means of the equations \(F(\omega)=0\), \(\varphi(\alpha)=0\), \(\psi(\beta)=0\), \(\ldots\), \(\chi(\varepsilon)=0\), to the form
\[k_1\omega_1+k_2\omega_2+\ldots+k_n\omega_n,\]
where \(k_1\), \(k_2\), \(\ldots\), \(k_n\) stand for rational integers. Now it follows, as in the proof of the preceding theorem, that \(\omega\) is an integer.

\Right{Q. E. D.}
It follows from the last theorem, for example, that if \(\alpha\) denotes any integer and \(r\), \(s\) positive rational integers, then \(\sqrt[s]{\alpha^r}\) is also an integer.

\Head{\SecMark{F76-s14}{§ 14. –- The Divisibility of Integers}§ 14. --- \emph{The Divisibility of Integers.}}
We will say that an integer \(\alpha\) is \emph{divisible} by an integer \(\beta\) when \(\alpha=\beta\gamma\), with \(\gamma\) also an integer. We will also express the same thing by saying that \(\alpha\) is a multiple of \(\beta\), or that \(\beta\) divides \(\alpha\), or that \(\beta\) is a factor or a divisor of \(\alpha\). From this definition and Theorem 1° of \Go{en-F76-s13}{§ 13} we get, as we have already shown in the \emph{Introduction}, these two elementary propositions:

1° If \(\alpha\), \(\alpha'\) are divisible by \(\mu\), then \(\alpha+\alpha'\) and \(\alpha-\alpha'\) are also divisible by \(\mu\);

2° If \(\alpha'\) is divisible by \(\alpha\) and \(\alpha\) is divisible by \(\mu\), then \(\alpha'\) is also divisible by \(\mu\).

But we must give particular attention to \emph{units}, that is, to the integers that divide \emph{all} integers. A unit \(\varepsilon\) must therefore divide the number \(1\), and conversely it is obvious that every divisor \(\varepsilon\) of the number \(1\) is a unit, since every integer is divisible by the unit \(1\) and is therefore (by proposition 2° above) also divisible by \(\varepsilon\). At the same time we see that any product or quotient of two units is itself a unit.

If each of the two nonzero integers \(\alpha\) and \(\alpha'\) is divisible by the other, we have \(\alpha'=\alpha\varepsilon\), where \(\varepsilon\) is a unit; and conversely, if \(\varepsilon\) is a unit, each of the two integers \(\alpha\) and \(\alpha'=\alpha\varepsilon\) is divisible by the other. We will call two such \NFolio{F77c}{148}numbers \(\alpha\), \(\alpha'\) \emph{associated}, and it is clear that any two numbers associated with a third are associated with each other. In all questions that concern divisibility alone, all associated numbers behave like one and the same number; indeed, if \(\alpha\) is divisible by \(\beta\), any number associated with \(\alpha\) is also divisible by any number associated with \(\beta\).

A closer examination would show that two integers, \(\alpha\), \(\beta\), not both zero, have a \emph{greatest} common divisor that can be written in the form \(\alpha\alpha'+\beta\beta'\), with \(\alpha'\) and \(\beta'\) integers. But this important theorem is by no means easy to prove using the principles set out so far, whereas later (\Go{en-F76-s30}{§ 30}) it can be deduced very simply from the theory of ideals. I will therefore end these preliminary considerations on the domain of \emph{all} integers with the observation that this domain contains absolutely no number with the character of a \emph{prime number}; for if \(\alpha\) is any integer other than zero and not a unit, we can decompose it in infinitely many ways into factors that are integers and at the same time are not units. For example, we have \(\alpha=\sqrt{\alpha}.\sqrt{\alpha}\), or again \(\alpha=\beta_1\beta_2\), where \(\beta_1\) and \(\beta_2\) are the two roots \(\beta\) of the equation \(\beta^2-\beta+\alpha=0\). Now it follows from Theorem 2° of \Go{en-F76-s13}{§ 13} that \(\sqrt{\alpha}\), \(\beta_1\), \(\beta_2\) are integers just as \(\alpha\) is.

\Head{\SecMark{F76-s15}{§ 15. –- Fields of Finite Degree}§ 15. --- \emph{Fields of Finite Degree.}}
The property of being decomposable in infinitely many ways, which we have just pointed out and which appears in the domain comprising all integers, disappears again as soon as we consider only the integers contained in a \emph{field of finite degree}. We must first define the extent and nature of such a field.

Every algebraic number \(\theta\), whether it is an integer or not, obviously satisfies infinitely many different equations with rational coefficients, that is, there are infinitely many polynomials \NFolio{F77c}{149}\(F(t)\) in a variable \(t\) that vanish at \(t=\theta\) and have rational coefficients. But among all these polynomials \(F(t)\) there must be one \(f(t)\) whose degree \(n\) is \emph{as small as possible}, and it follows at once from the usual method of dividing such polynomials that each of the polynomials \(F(t)\) must be algebraically divisible by this polynomial \(f(t)\) and that \(f(t)\) cannot be divisible by any polynomial of lower degree with rational coefficients. For this reason the polynomial \(f(t)\), and also the equation \(f(\theta)=0\), will be called \emph{irreducible}, and it is clear at the same time that the \(n\) numbers \(1\), \(\theta^1\), \(\theta^2\), \(\ldots\), \(\theta^{n-1}\) form an \emph{irreducible system} (\Go{en-F76-s4}{§ 4}, 1°).

Now consider the collection \(\Omega\) of all numbers \(\omega\) of the form \(\varphi(\theta)\), where
\[\varphi(t)=x_0+x_1t+x_2t^2+\ldots+x_{n-1}t^{n-1}\]
denotes an arbitrary polynomial in \(t\) of degree \(<n\) with rational coefficients \(x_0\), \(x_1\), \(x_2\), \(\ldots\), \(x_{n-1}\), integral or fractional; and let us first note that, by the irreducibility of \(f(t)\), every such number \(\omega=\varphi(\theta)\) can be put in this form in only one way. It is then easy to show that these numbers \(\omega\) are always closed under the \emph{rational operations}, that is, addition, subtraction, multiplication, and division. For the first two operations this follows obviously from the common form \(\varphi(\theta)\) of all the numbers \(\omega\), and for multiplication it is enough to observe that any number of the form \(\psi(\theta)\), with \(\psi(t)\) a polynomial of \emph{any} degree with rational coefficients, is likewise a number \(\omega\); for if we divide \(\psi(t)\) by \(f(t)\), the remainder is a polynomial \(\varphi(t)\) of the kind described above, and at the same time we have \(\psi(\theta)=\varphi(\theta)\). Finally, to deal with division, we need only show that if \(\omega=\varphi(\theta)\) is nonzero, its reciprocal \(\omega^{-1}\) also belongs to the system \(\Omega\). Now, since \(\varphi(t)\) has no nontrivial common divisor with the irreducible polynomial \(f(t)\), the method for finding the greatest common divisor of the polynomials \(f(t)\), \(\varphi(t)\) gives, as we know, two polynomials \(f_1(t)\), \(\varphi_1(t)\) with rational coefficients that satisfy the identity \NFolio{F77c}{150}\[f(t)f_1(t)+\varphi(t)\varphi_1(t)=1,\]
which proves the preceding assertion on taking \(t=\theta\).

I will call any system \(A\) of numbers \(a\) (not all zero) a \emph{field} if the sums, differences, products, and quotients of any two of these numbers \(a\) belong to the system \(A\). The simplest example of a field is the system of all rational numbers, and it is easy to see that this field is contained in every other field \(A\); for if we choose any nonzero number \(a\) in the field \(A\), the quotient \(1\) of the two numbers \(a\) and \(a\) must also belong to the field \(A\) by the definition. The proposition follows immediately, since all rational numbers can be generated from the number \(1\) by repeated additions, subtractions, multiplications, and divisions.

By what we proved above about the numbers \(\omega=\varphi(\theta)\), our system \(\Omega\) is therefore also a field; the rational numbers are obtained from \(\varphi(\theta)\) by setting all the coefficients \(x_1\), \(x_2\), \(\ldots\), \(x_{n-1}\) after \(x_0\) equal to zero. We will call a field \(\Omega\) generated in the way described by an irreducible equation \(f(\theta)=0\) of degree \(n\) a field of \emph{finite} degree\Fn{If by a divisor of a field \(A\) we mean any field \(B\) all of whose numbers are also contained in \(A\), a field of finite degree may also be defined as a field that has only finitely many divisors. Surely no confusion can arise from using the word \emph{divisor} (and the word \emph{multiple}) here in a sense directly opposite to the one we gave it in speaking of modules and ideals.}, and we will call the number \(n\) its \emph{degree}. Such a field \(\Omega\) contains \(n\) numbers independent of one another, for example, the numbers \(1\), \(\theta\), \(\theta^2\), \(\ldots\), \(\theta^{n-1}\), whereas any \(n+1\) numbers of the field will obviously form a reducible system (\Go{en-F76-s4}{§ 4}, 1°). This property, together with the concept of a field, could also serve to define a field \(\Omega\) of the \(n\)th degree; I will not, however, go into the proof of this assertion.

If we now choose any \(n\) numbers
\[\omega_1=\varphi_1(\theta),\quad \omega_2=\varphi_2(\theta),\quad \ldots,\quad \omega_n=\varphi_n(\theta)\]
\NFolio{F77c}{151}in the field \(\Omega\), these numbers form an irreducible system (by \Go{en-F76-s4}{§ 4}, 2°) if and only if the determinant formed from the \(n^2\) rational coefficients \(x\) is nonzero. In that case we call the system of \(n\) numbers \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) a \emph{basis of the field} \(\Omega\). It is then obvious that every number \(\omega=\varphi(\theta)\) can always be written, and in only one way, in the form
\[\omega=h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n,\]
with \(h_1\), \(h_2\), \(\ldots\), \(h_n\) rational coefficients, integral or fractional, and conversely that all numbers \(\omega\) of this form are contained in \(\Omega\). The rational coefficients \(h_1\), \(h_2\), \(\ldots\), \(h_n\) are called the \emph{coordinates of the number} \(\omega\) with respect to this basis.

\Head{\SecMark{F76-s16}{§ 16. –- Conjugate Fields}§ 16. --- \emph{Conjugate Fields.}}
By a \emph{substitution} we ordinarily mean an act by which the objects of a study or the elements of an investigation are replaced by corresponding objects or elements, and we say that the old elements are changed into the new ones by the substitution. Now let \(\Omega\) be \emph{any} field. By a \emph{permutation of} \(\Omega\) we shall mean a substitution that changes each definite number in \(\Omega\),
\[\alpha,\quad \beta,\quad \alpha+\beta,\quad \alpha-\beta,\quad \alpha\beta,\quad \frac{\alpha}{\beta},\]
into a definite corresponding number
\[\alpha',\quad \beta',\quad (\alpha+\beta)',\quad (\alpha-\beta)',\quad (\alpha\beta)',\quad \left(\frac{\alpha}{\beta}\right)',\]
in such a way that the two conditions
\[(\alpha+\beta)'=\alpha'+\beta'\tag{1}\]
and
\[(\alpha\beta)'=\alpha'\beta'\tag{2}\]
are satisfied and the substituted numbers \(\alpha'\), \(\beta'\), \(\ldots\) are not all zero. We shall show that the collection \(\Omega'\) of these latter numbers forms a new \emph{field}, and that the permutation satisfies \NFolio{F77c}{152}the following two conditions as well:
\[(\alpha-\beta)'=\alpha'-\beta'\tag{3}\]
and
\[\left(\frac{\alpha}{\beta}\right)'=\frac{\alpha'}{\beta'}.\tag{4}\]
Indeed, if we denote any two numbers of the system \(\Omega'\) by \(\alpha'\), \(\beta'\), there will be two numbers \(\alpha\), \(\beta\) in the field \(\Omega\) that the permutation changes into \(\alpha'\), \(\beta'\) respectively. Now, since the numbers \(\alpha+\beta\), \(\alpha\beta\) are also in \(\Omega\), it follows from (1) and (2) that the numbers \(\alpha'+\beta'\), \(\alpha'\beta'\) are in \(\Omega'\) as well; thus the numbers of the system \(\Omega'\) are closed under addition and multiplication. Moreover, since the numbers \(\alpha=(\alpha-\beta)+\beta\) and \(\alpha-\beta\) are likewise in \(\Omega\), it follows from (1) that
\[\alpha'=(\alpha-\beta)'+\beta',\]
which gives condition (3); thus the numbers of the system \(\Omega'\) are also closed under subtraction. Finally, if \(\beta'\) is nonzero, then by (1) \(\beta\) is nonzero as well, and hence \(\frac{\alpha}{\beta}\) is a definite number belonging to the field \(\Omega\). Now, since \(\alpha=\left(\frac{\alpha}{\beta}\right)\beta\), it follows from (2) that we also have \(\alpha'=\left(\frac{\alpha}{\beta}\right)'\beta'\), which gives condition (4); thus the numbers of the system \(\Omega'\) are also closed under division, and hence \(\Omega'\) is a field.

\Right{Q. E. D.}
Let us now note, further, that if \(\beta'=0\), we must also have \(\beta=0\); otherwise \emph{every} number \(\alpha\) of the field \(\Omega\) could be written in the form \(\left(\frac{\alpha}{\beta}\right)\beta\), which would give \(\alpha'=\left(\frac{\alpha}{\beta}\right)'\beta'=0\), whereas we have assumed, on the contrary, that the numbers \(\alpha'\) of the system \(\Omega'\) are not all zero. Taking (3) into account, we see at once that a permutation changes two \emph{different} numbers \(\alpha\), \(\beta\) of the field \(\Omega\) into two \emph{different} numbers \(\alpha'\), \(\beta'\) of the field \(\Omega'\), and that each definite number \(\alpha'\) of the field \(\Omega'\) thus corresponds to only one completely determined number \(\alpha\) of the field \(\Omega\). The correspondence can therefore be reversed unambiguously, and the substitution that changes each definite number \(\alpha'\) of the field \(\Omega'\) into the corresponding number \NFolio{F77c}{153}\(\alpha\) of the field \(\Omega\) will be a \emph{permutation of the field} \(\Omega'\), since it satisfies the characteristic conditions (1) and (2). Each of these two permutations will be called the \emph{inverse} of the other; we shall also call \(\Omega\) and \(\Omega'\) \emph{conjugate fields}, and likewise call any two corresponding numbers \(\alpha\), \(\alpha'\) \emph{conjugate numbers}. Clearly there is a permutation for each field \(\Omega\) which we shall call the \emph{identical} permutation of \(\Omega\), and which consists in replacing each number of the field \(\Omega\) by itself; thus every field is conjugate to itself. Moreover, it is easy to see that two fields conjugate to a third are also conjugate to one another; for if each number \(\alpha\) of the field \(\Omega\) is changed by a permutation \(P\) into a number \(\alpha'\) of the field \(\Omega'\), and likewise each number \(\alpha'\) of the latter is changed by a permutation \(P'\) into a number \(\alpha''\) of the field \(\Omega''\), then clearly the substitution that changes each number \(\alpha\) of the field \(\Omega\) into the corresponding number \(\alpha''\) of the field \(\Omega''\) is likewise a \emph{permutation} of the field \(\Omega\), and we shall denote it by \(PP'\). If we denote by \(P^{-1}\) the inverse permutation of \(P\), then \(PP^{-1}\) will be the identical permutation of \(\Omega\), and \(\Omega''\) will be changed into \(\Omega\) by the permutation
\[(PP')^{-1}=P'^{-1}P^{-1}.\]

We have already noted that every field contains all the rational numbers, and it is easy to show that a permutation of the field always changes each of them into itself; for if we take \(\alpha=\beta\), it follows from (4) that \(1'=1\). Now, since every rational number can be generated from the number \(1\) by a series of rational operations, our proposition follows immediately from the properties (1), (2), (3), (4). Further, let \(\theta\) be any number of the field \(\Omega\), and let \(R(t)\) be any rational function of the variable \(t\) with rational coefficients. The number \(\omega=R(\theta)\), if the denominator of the function \(R(t)\) does not vanish at \(t=\theta\), will also be in \(\Omega\); and if a permutation of the field changes \(\theta\) into the number \(\theta'\), then the number \(\omega\), being formed by rational operations on the number \(\theta\) and the rational coefficients of \(R(t)\), will be changed by the same permutation into the number \(\omega'=R(\theta')\). It follows immediately that if \(\theta\) is an algebraic number and hence satisfies an equation of the form \(0=F(\theta)\) whose coefficients are \NFolio{F77c}{154}rational numbers, then we must also have \(0=F(\theta')\). Thus any number \(\theta'\) conjugate to an algebraic number \(\theta\) is likewise an algebraic number; and if \(\theta\) is an integer, \(\theta'\) will also be an integer.

After these general considerations, which concern \emph{all} fields, let us return to our example of a field \(\Omega\) of finite degree \(n\) and set ourselves the problem of finding \emph{all} the permutations of \(\Omega\). Since all the numbers \(\omega\) of such a field \(\Omega\) are, by \Go{en-F76-s15}{§ 15}, of the form \(\varphi(\theta)\), where \(\theta\) denotes a root of an irreducible equation \(0=f(\theta)\) of degree \(n\), it follows from what precedes that a permutation of \(\Omega\) is already completely determined by the choice of the root \(\theta'\) of the equation \(0=f(\theta')\) into which \(\theta\) is changed, since at the same time every number \(\omega=\varphi(\theta)\) must be changed into \(\omega'=\varphi(\theta')\). Conversely, if we choose for \(\theta'\) any root of the equation \(0=f(\theta')\), and replace each number \(\omega=\varphi(\theta)\) of the field \(\Omega\) by the corresponding number \(\omega'=\varphi(\theta')\), this substitution really is a permutation of \(\Omega\), that is, it satisfies conditions (1) and (2). To prove this, let \(\varphi_1(t)\), \(\varphi_2(t)\), \(\ldots\) denote any particular functions of the form \(\varphi(t)\). If we now have
\[\alpha=\varphi_1(\theta),\quad \beta=\varphi_2(\theta),\quad \alpha+\beta=\varphi_3(\theta),\quad \alpha\beta=\varphi_4(\theta),\]
and hence
\[\alpha'=\varphi_1(\theta'),\quad \beta'=\varphi_2(\theta'),\quad (\alpha+\beta)'=\varphi_3(\theta'),\quad (\alpha\beta)'=\varphi_4(\theta'),\]
it follows from the equations
\[\varphi_3(\theta)=\varphi_1(\theta)+\varphi_2(\theta),\quad \varphi_4(\theta)=\varphi_1(\theta)\varphi_2(\theta)\]
and from the irreducibility of the function \(f(t)\) that we have the identities
\[\varphi_3(t)=\varphi_1(t)+\varphi_2(t),\quad \varphi_4(t)=\varphi_1(t)\varphi_2(t)+\varphi_5(t)f(t),\]
which, on setting \(t=\theta'\), give equations (1) and (2), as we set out to prove. If, then, we put
\[f(t)=(t-\theta')(t-\theta'')\ldots(t-\theta^{(n)}),\]
the \(n\) roots \(\theta'\), \(\theta''\), \(\ldots\), \(\theta^{(n)}\) are distinct, since the \NFolio{F77c}{155}irreducible function \(f(t)\) can have no common divisor with its derivative \(f'(t)\), and to each of them there corresponds a permutation \(P'\), \(P''\), \(\ldots\), \(P^{(n)}\) of the field \(\Omega\), in such a way that the permutation \(P^{(r)}\) changes each number \(\omega=\varphi(\theta)\) of the field \(\Omega\) into the conjugate number \(\omega^{(r)}=\varphi(\theta^{(r)})\) of the conjugate field \(\Omega^{(r)}\). To avoid misunderstandings, we shall point out that these \(n\) conjugate fields \(\Omega^{(r)}\), although they come from \(\Omega\) by \(n\) \emph{different} permutations, may nevertheless coincide in the collection of numbers they contain, some of them or all of them; if they are all identical, \(\Omega\) will be called a \emph{Galois field} or a \emph{normal field}. Galois's algebraic principles consist in reducing the study of arbitrary fields of finite degree to that of normal fields; but lack of space does not allow me to go further into this subject now.

\Head{\SecMark{F76-s17}{§ 17. –- Norms and Discriminants}§ 17. --- \emph{Norms and Discriminants.}}
By the \emph{norm} \(N(\omega)\) of any number \(\omega\) of the field \(\Omega\) of degree \(n\) we shall mean the product
\[N(\omega)=\omega'\omega''\ldots\omega^{(n)}\tag{1}\]
of the \(n\) conjugate numbers \(\omega'\), \(\omega''\), \(\ldots\), \(\omega^{(n)}\) into which \(\omega\) is changed by the permutations \(P'\), \(P''\), \(\ldots\), \(P^{(n)}\). The norm can vanish only if \(\omega=0\). If \(\omega\) is a rational number, then all \(n\) numbers \(\omega^{(r)}\) are equal to \(\omega\), and hence the norm of a rational number is the \(n\)th power of that number. If \(\alpha\), \(\beta\) are any two numbers of the field \(\Omega\), we have \((\alpha\beta)^{(r)}=\alpha^{(r)}\beta^{(r)}\), and consequently
\[N(\alpha\beta)=N(\alpha)N(\beta).\tag{2}\]

By the \emph{discriminant} \(\Delta(\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_n)\) of any system of \(n\) numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) of the field \(\Omega\) we shall mean the square
\[\Delta(\alpha_1, \alpha_2, \ldots, \alpha_n)=(\sum\pm\alpha_1'\alpha_2''\ldots\alpha_n^{(n)})^2\tag{3}\]
of the determinant formed from the \(n^2\) numbers \(\alpha_{\iota}^{(r)}\). From this we get, by a well-known proposition in the theory of determinants, \NFolio{F77c}{156}the relation
\[\Delta(1, \theta, \theta^2, \ldots, \theta^{n-1})=(-1)^{\frac{1}{2}n(n-1)}N[f'(\theta)],\tag{4}\]
and since \(f'(\theta)\) cannot be zero because the function \(f(t)\) is irreducible, it follows that the discriminant (4) has a nonzero value.

Now if the \(n\) numbers \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) form a \emph{basis} of the field \(\Omega\) (\Go{en-F76-s15}{§ 15}), and if
\[\omega=h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n\]
is any number of this field, then, since its coordinates \(h_1\), \(h_2\), \(\ldots\), \(h_n\) are rational numbers, the permutation \(P^{(r)}\) will change \(\omega\) into the number
\[\omega^{(r)}=h_1\omega_1^{(r)}+h_2\omega_2^{(r)}+\ldots+h_n\omega_n^{(r)},\]
from which we get
\[\Delta(\alpha_1, \alpha_2, \ldots, \alpha_n)=a^2\Delta(\omega_1, \omega_2, \ldots, \omega_n),\tag{5}\]
where \(a\) denotes the determinant formed from the \(n^2\) coordinates of the \(n\) numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\). We conclude first that the discriminant of the basis \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) cannot vanish, since otherwise \emph{every} discriminant would have to vanish, whereas we have shown above that \(\Delta(1,\penalty300  \theta,\penalty300  \ldots,\penalty300  \theta^{n-1})\) is nonzero. It follows at the same time that \(\Delta(\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_n)\) vanishes whenever, and only when, the numbers \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) are dependent on one another (\Go{en-F76-s4}{§ 4}, 2°) and thus do not form a basis of \(\Omega\).

Since the numbers of the field are closed under multiplication, we may write, for any number \(\mu\) in \(\Omega\),
\[\left\{\begin{aligned} \mu\omega_1&=m_{1,1}\omega_1+m_{2,1}\omega_2+\ldots+m_{n,1}\omega_n,\\ \mu\omega_2&=m_{1,2}\omega_1+m_{2,2}\omega_2+\ldots+m_{n,2}\omega_n,\\ \hdotsfor{2},\\ \mu\omega_n&=m_{1,n}\omega_1+m_{2,n}\omega_2+\ldots+m_{n,n}\omega_n, \end{aligned}\right.\tag{6}\]
where the \(n^2\) coordinates \(m_{\iota,\iota'}\) are rational numbers. From this, \NFolio{F77c}{157}the \(n\) permutations \(P^{(r)}\) give \(n^2\) new numbers of the form
\[\mu^{(r)}\omega_i^{(r)}=m_{1,i}\omega_1^{(r)}+m_{2,i}\omega_2^{(r)}+\ldots+m_{n,i}\omega_n^{(r)};\]
and since their determinant is
\[N(\mu)\sum\pm\omega_1'\omega_2''\ldots\omega_n^{(n)}=\sum\pm m_{1,1}m_{2,2}\ldots m_{n,n}.\sum\pm\omega_1'\omega_2''\ldots\omega_n^{(n)},\]
we conclude that
\[N(\mu)=\sum\pm m_{1,1}m_{2,2}\ldots m_{n,n},\tag{7}\]
since the determinant
\[\sum\pm\omega_1'\omega_2''\ldots\omega_n^{(n)}=\sqrt{\Delta(\omega_1, \omega_2, \ldots, \omega_n)}\]
is not zero.

It follows that every norm is a \emph{rational} number, and by (4) and (5) the same conclusion applies to every discriminant. Both propositions could also have been deduced from the theory of the transformation of symmetric functions, which I have deliberately avoided using here.

If in equations (6) we replace the number \(\mu\) by \(\mu-z\), where \(z\) is any rational number, the coordinates \(m_{\iota,\iota'}\) will not change, except for the coordinates \(m_{i,i}\) on the diagonal, which must be replaced by \(m_{i,i}-z\). Theorem (7) thus becomes the equality
\[\begin{vmatrix} m_{1,1}-z & m_{2,1} & \ldots & m_{n,1}\\ m_{1,2} & m_{2,2}-z & \ldots & m_{n,2}\\ \ldots & \ldots & \ldots & \ldots\\ m_{1,n} & m_{2,n} & \ldots & m_{n,n}-z \end{vmatrix}=(\mu'-z)(\mu''-z)\ldots(\mu^{(n)}-z),\]
which, since it holds for \emph{every} rational value of \(z\), must be an \emph{identity} in \(z\). We see at the same time that the \(n\) numbers \(\mu'\), \(\mu''\), \(\ldots\), \(\mu^{(n)}\), conjugate to a number \(\mu\), form the collection of roots of an equation of the \(n\)th degree whose coefficients are rational numbers.

\NFolio{F77c}{158}\Head{\SecMark{F76-s18}{§ 18. –- The Domain o of All the Integers of a Field of Finite Degree}§ 18. --- \emph{The Domain \(\mathfrak{o}\) of All the Integers of a Field \(\Omega\) of Finite Degree.}}
After these preliminaries, we shall turn to the subject itself, namely, the study of all the \emph{integers} in the field \(\Omega\) of degree \(n\), whose collection we shall denote by \(\mathfrak{o}\). Since the sums, differences, and products of any two integers are again integers (by \Go{en-F76-s13}{§ 13}, 1°) and are also in \(\Omega\) (by \Go{en-F76-s15}{§ 15}), the numbers of the domain \(\mathfrak{o}\), which include all the \emph{rational} integers, will likewise be closed under addition, subtraction, and multiplication. But the first thing is to put all these numbers into a common and simple form. We are led to it by the following considerations:

Every algebraic number \(\omega\) is a root of an equation of the form
\[c\omega^m+c_1\omega^{m-1}+\ldots+c_{m-1}\omega+c_m=0,\]
whose coefficients \(c\), \(c_1\), \(\ldots\), \(c_{m-1}\), \(c_m\) are rational integers. It follows, on multiplying by \(c^{m-1}\), that any such number \(\omega\) can be multiplied by a nonzero rational integer \(c\) to give an integer \(c\omega\). Now if the \(n\) numbers \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) form a basis of the field \(\Omega\), we can choose nonzero rational numbers \(a_1\), \(a_2\), \(\ldots\), \(a_n\) so that the \(n\) numbers
\[\alpha_1=a_1\omega_1,\quad \alpha_2=a_2\omega_2,\quad \ldots,\quad \alpha_n=a_n\omega_n\]
become \emph{integers}, and these will clearly still form a basis of the field \(\Omega\), since (by \Go{en-F76-s4}{§ 4}, 2°) they are independent of one another. Consequently (by \Go{en-F76-s17}{§ 17}), their discriminant \(\Delta(\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_n)\) will be a nonzero rational number, indeed an \emph{integer}, since by its definition it is formed by addition, subtraction, and multiplication of numbers \(\alpha_i^{(r)}\) that are all integers. We also get all the numbers \(\omega\) of the field \(\Omega\) if, in the expression
\[\omega=x_1\alpha_1+x_2\alpha_2+\ldots+x_n\alpha_n,\]
\NFolio{F77c}{159}we let the coefficients \(x_1\), \(x_2\), \(\ldots\), \(x_n\) take all rational values; if we give them only rational \emph{integer} values, we are then sure to get only \emph{integers} \(\omega\) (\Go{en-F76-s13}{§ 13}, 1°). But it may very well be that not \emph{all} the integers of the field \(\Omega\) can be represented in this way. The following very important theorem concerns this case:

\emph{If there is an integer \(\beta\) of the form}
\[\beta=\frac{k_1\alpha_1+k_2\alpha_2+\ldots+k_n\alpha_n}{k},\]
\emph{where \(k\), \(k_1\), \(k_2\), \(\ldots\), \(k_n\) are rational integers with no common divisor, then there is a basis of the field \(\Omega\), formed of \(n\) integers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\), that satisfies the condition}
\[\Delta(\alpha_1, \alpha_2, \ldots, \alpha_n)=k^2\Delta(\beta_1, \beta_2, \ldots, \beta_n).\]

\emph{Proof.} --- Since \(\beta\), \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) are integers, they form the basis of a module \(\mathfrak{b}=[\beta,\penalty300  \alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_n]\) that contains only integers of the field \(\Omega\). But since only \(n\) of these \(n+1\) numbers are independent of one another, there are (\Go{en-F76-s4}{§ 4}, 5°) \(n\) independent numbers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) that form a basis of the same module \(\mathfrak{b}=[\beta_1,\penalty300  \beta_2,\penalty300  \ldots,\penalty300  \beta_n]\) and are therefore integers of the field. We thus have \(n+1\) equalities of the form
\[\begin{aligned} \beta&=c_1\beta_1+c_2\beta_2+\ldots+c_n\beta_n,\\ \alpha_1&=c_{1,1}\beta_1+c_{2,1}\beta_2+\ldots+c_{n,1}\beta_n,\\ \alpha_2&=c_{1,2}\beta_1+c_{2,2}\beta_2+\ldots+c_{n,2}\beta_n,\\ \hdotsfor{2},\\ \alpha_n&=c_{1,n}\beta_1+c_{2,n}\beta_2+\ldots+c_{n,n}\beta_n, \end{aligned}\]
whose \(n(n+1)\) coefficients are all rational integers and are at the same time such that the \(n+1\) minors of the \(n\)th degree that can be formed by deleting any one row have \emph{no} common divisor (\Go{en-F76-s4}{§ 4}, 6°). If we put
\[\sum\pm c_{1,1}c_{2,2}\ldots c_{n,n}=c,\]
\NFolio{F77c}{160}we have [\Go{en-F76-s17}{§ 17} (5)]
\[\Delta(\alpha_1, \alpha_2, \ldots, \alpha_n)=c^2\Delta(\beta_1, \beta_2, \ldots, \beta_n).\]
Now, if we substitute the preceding expressions for \(\beta\), \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_n\) into the equation \(k\beta=k_1\alpha_1+k_2\alpha_2+\ldots+k_n\alpha_n\) and note that \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) are independent of one another, we get
\[\begin{aligned} kc_1&=k_1c_{1,1}+k_2c_{1,2}+\ldots+k_nc_{1,n},\\ kc_2&=k_1c_{2,1}+k_2c_{2,2}+\ldots+k_nc_{2,n},\\ \hdotsfor{2},\\ kc_n&=k_1c_{n,1}+k_2c_{n,2}+\ldots+k_nc_{n,n}. \end{aligned}\]
If we now replace the entries
\[c_{1,r},\quad c_{2,r},\quad \ldots,\quad c_{n,r}\]
of the \(r\)th row of the determinant \(c\) by the entries
\[c_1,\quad c_2,\quad \ldots,\quad c_n,\]
in that order, we conclude from the preceding equations, by a familiar theorem, that the resulting minor has the value \(\frac{ck_r}{k}\). Thus the \(n+1\) quantities
\[\frac{ck}{k},\quad \frac{ck_1}{k},\quad \frac{ck_2}{k},\quad \ldots,\quad \frac{ck_n}{k}\]
are rational integers with no common divisor, and since the same holds for the \(n+1\) numbers \(k\), \(k_1\), \(k_2\), \(\ldots\), \(k_n\), we must have \(c=\pm k\).

\Right{Q. E. D.}
If \(k>1\), and so the integer \(\beta\) is not contained in the module \(\mathfrak{a}=[\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_n]\), there will therefore be a basis of the field consisting of \(n\) integers \(\beta_1\), \(\beta_2\), \(\ldots\), \(\beta_n\) whose discriminant \(\Delta(\beta_1,\penalty300  \beta_2,\penalty300  \ldots,\penalty300  \beta_n)\), taken in absolute value, will be \(<\Delta(\alpha_1,\penalty300  \alpha_2,\penalty300  \ldots,\penalty300  \alpha_n)\). Now, since, as we have shown above, the discriminant of any basis of the field \(\Omega\) consisting of integers is a nonzero rational integer, there must also be such a basis \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) whose discriminant
\[\Delta(\omega_1, \omega_2, \ldots, \omega_n)=D,\]
\NFolio{F77c}{161}taken in absolute value, has the \emph{minimum} value. And it follows immediately from what precedes that, with respect to such a basis, every integer
\[\omega=h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n\]
of the field \(\Omega\) must have \emph{integer} coordinates \(h_1\), \(h_2\), \(\ldots\), \(h_n\), and that an integer \(\omega\) is divisible by a rational integer \(k\) only if all its coordinates are divisible by \(k\). Since, conversely, every system of integer coordinates \(h_1\), \(h_2\), \(\ldots\), \(h_n\) always gives an integer \(\omega\), \emph{the collection \(\mathfrak{o}\) of all the integers of the field \(\Omega\) is identical with the finite module} \([\omega_1,\penalty300  \omega_2,\penalty300  \ldots,\penalty300  \omega_n]\) whose basis consists of the \(n\) independent integers \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\).

The discriminant \(D\) of such a basis is an invariant of fundamental importance for the field \(\Omega\); for this reason we shall call it the \emph{fundamental number} or the \emph{discriminant of the field} \(\Omega\), and denote it by \(\Delta(\Omega)\). In the special case \(n=1\), \(\Omega\) is the field of \emph{rational} numbers, and by its discriminant we shall mean the number \(+1\). To illustrate, we shall also consider the case \(n=2\), that is, the case of a \emph{quadratic field}.

Every root \(\theta\) of an irreducible quadratic equation has the form
\[\theta=a+b\sqrt{d},\]
where \(d\) is a completely determined rational integer that is not a square and is not, moreover, divisible by any square (except \(1\)); \(a\), \(b\) are rational numbers, and \(b\) is nonzero. The collection of all the numbers \(\varphi(\theta)\) of the corresponding quadratic field \(\Omega\) is clearly identical with the collection of all numbers of the form
\[\omega=t+u\sqrt{d},\]
where \(t\), \(u\) take all rational values. Under the nonidentical permutation of the field, \(\sqrt{d}\) is changed into \(-\sqrt{d}\), and hence \(\omega\) into the conjugate number
\[\omega'=t-u\sqrt{d},\]
\NFolio{F77c}{162}which is also in \(\Omega\); therefore \(\Omega\) is a normal field (\Go{en-F76-s16}{§ 16}). To find all the \emph{integers} \(\omega\), let us put
\[t=\frac{x}{z},\quad u=\frac{y}{z},\]
where \(x\), \(y\), \(z\) are rational integers with no common divisor, and we may take the last of them, \(z\), to be positive. Now if \(\omega\) is an integer, \(\omega'\) is one too (\Go{en-F76-s16}{§ 16}), and so
\[\omega+\omega'=\frac{2x}{z},\quad \omega\omega'=\frac{x^2-dy^2}{z^2}\]
must also be integers; and conversely, if this is so, \(\omega\) is clearly an integer (\Go{en-F76-s13}{§ 13}). Now let \(e\) be the greatest common divisor of \(z\) and \(x\). Then \(e^2\) must divide \(x^2-dy^2\), and hence also \(dy^2\) and finally \(y^2\), since \(d\) is not divisible by any square other than \(1\); thus \(e\) must also divide \(y\), and must consequently be \(=1\), since \(z\), \(x\), \(y\) have no common divisor. Since \(z\) is thus relatively prime to \(x\) and yet divides \(2x\), we must have either \(z=1\) or \(z=2\). In the first case, \(\omega=x+y\sqrt{d}\) is certainly an integer; in the second case, \(x\) is odd, hence \(x^2\equiv 1\Mod{4}\), and since we must have \(x^2\equiv dy^2\Mod{4}\), \(y\) must also be odd and hence we must have \(d\equiv 1\Mod{4}\). If, then, this condition is not met, that is, if \(d\equiv 2\) or \(d\equiv 3\Mod{4}\), \(z\) must be \(=1\), and hence we have \(\mathfrak{o}=[1, \sqrt{d}]\), and
\[D=\begin{vmatrix} 1 & \sqrt{d}\\ 1 & -\sqrt{d} \end{vmatrix}^2=4d.\]
But if \(d\equiv 1\Mod{4}\), \(z\) can also be \(=2\) \Fn{It follows from this, for example, in the case \(d=-3\), that the integers of the field are not \emph{all} of the form \(x+y\sqrt{-3}\), where \(x\), \(y\) take all rational integer values.} and we have
\[\mathfrak{o}=\left[1, \frac{1+\sqrt{d}}{2}\right],\text{ and }D=\begin{vmatrix} 1 & \frac{1+\sqrt{d}}{2}\\ 1 & \frac{1-\sqrt{d}}{2} \end{vmatrix}^2=d.\]
\NFolio{F77c}{163}These two cases can also be combined into one by noting that in both we have \(\mathfrak{o}=\left[1, \frac{D+\sqrt{D}}{2}\right]\). It is clear at the same time that a \emph{quadratic} field is already completely determined by its discriminant \(D\). This is no longer so in the very next case, namely the case \(n=3\), in which, besides the discriminant, there are other invariants needed to determine a \emph{cubic} field completely; a general explanation of this fact, however, can only be given with the help of the theory of \emph{ideals}.

Let us return to an arbitrary field \(\Omega\) of degree \(n\) and add a few remarks about the divisibility and congruence of numbers in the domain \(\mathfrak{o}\). Let \(\lambda\), \(\mu\) be two of these numbers, and suppose \(\lambda\) is divisible by \(\mu\). By the general definition of divisibility (\Go{en-F76-s14}{§ 14}), we have \(\lambda=\mu\omega\), where \(\omega\) is an integer, and since by the definition of a field the quotient \(\omega\) of the two numbers \(\lambda\), \(\mu\) belongs to the field \(\Omega\), \(\omega\) is also a number of the domain \(\mathfrak{o}\). Thus the system \(\mathfrak{m}\) of all numbers of the field \(\Omega\) divisible by \(\mu\) consists of all numbers of the form \(\mu\omega\), where \(\omega\) ranges over all the numbers of the domain \(\mathfrak{o}=[\omega_1,\penalty300  \omega_2,\penalty300  \ldots,\penalty300  \omega_n]\), that is, all numbers of the form
\[\omega=h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n\]
whose coordinates \(h_1\), \(h_2\), \(\ldots\), \(h_n\) are rational integers; consequently we have \(\mathfrak{m}=[\mu\omega_1,\penalty300  \mu\omega_2,\penalty300  \ldots,\penalty300  \mu\omega_n]\). We shall now say that two integers \(\alpha\), \(\beta\) of the domain \(\mathfrak{o}\) are \emph{congruent} with respect to the \emph{modulus} \(\mu\), and write
\[\alpha\equiv\beta\Mod{\mu},\]
when the difference \(\alpha-\beta\) is divisible by \(\mu\) and so lies in \(\mathfrak{m}\). This congruence is therefore quite equivalent to the following one:
\[\alpha\equiv\beta\Mod{\mathfrak{m}},\]
whose meaning was explained in \Go{en-F76-s2}{§ 2}. Otherwise \(\alpha\), \(\beta\) are said to be \emph{incongruent} with respect to \(\mu\). If by a \emph{class} with respect to the modulus \(\mu\) we mean the collection of all those numbers in \(\mathfrak{o}\) that are congruent to a definite number and hence also \NFolio{F77c}{164}congruent to one another with respect to \(\mu\), then, in the notation introduced in \Go{en-F76-s2}{§ 2}, the number of distinct classes will be \(=(\mathfrak{o}, \mathfrak{m})\); and since the integers \(\mu\omega_1\), \(\mu\omega_2\), \(\ldots\), \(\mu\omega_n\) forming the basis of \(\mathfrak{m}\) are related to the numbers \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) by \(n\) equations of the form (6) (\Go{en-F76-s17}{§ 17}), in which the coefficients \(m_{\iota,\iota'}\) are necessarily rational \emph{integers}, it follows from the next equation (7), together with Theorem 4° of \Go{en-F76-s4}{§ 4}, that this number of classes is
\[(\mathfrak{o}, \mathfrak{m})=\pm N(\mu).\]
The system \(\mathfrak{m}\) is identical with \(\mathfrak{o}\) whenever, and only when, \(\mu\) is a unit, and we have at the same time \(\pm N(\mu)=(\mathfrak{o}, \mathfrak{o})=1\).

Now, while in this conception of congruence, where a definite number \(\mu\) enters only as a divisor or modulus, there is a complete analogy with the theory of rational numbers, altogether new phenomena appear, as we have already pointed out in detail in the Introduction and in Section II, when we come to the question of the composition of the numbers of the domain \(\mathfrak{o}\) from factors belonging to this same domain \(\mathfrak{o}\). These phenomena will be brought under definite and simple laws by the \emph{Theory of Ideals}, whose elements we shall treat in the next section.

\NFolio{F77d}{207}\Head{\SecMark{F76-h463}{IV. Elements of the Theory of Ideals}IV.}
\Head{Elements of the Theory of Ideals.}
In this section we shall develop the theory of ideals as far as indicated in the Introduction; that is, we shall prove the fundamental laws that apply equally to all fields of finite degree without exception and govern and explain the phenomena of divisibility in the domain \(\mathfrak{o}\) of all the integers of such a field \(\Omega\). In what follows we shall deal only with these numbers, unless we expressly say otherwise. The theory rests on the concept of an \emph{ideal}, whose origin we mentioned in the Introduction and whose importance has been sufficiently brought out by the example in Section II (\Go{en-F76-s11}{§§ 11} and 12). In substance the exposition that follows agrees with the one I gave in the second edition of Dirichlet's \emph{Vorlesungen über Zahlentheorie} (\Go{en-V71-s163}{§ 163}); but it differs considerably in outward form. With these changes, \NFolio{F77d}{208}the theory, if not shorter, is nevertheless a little simpler, and in particular the main difficulty that had to be overcome now stands out more clearly.

\Head{\SecMark{F76-s19}{§ 19. –- Ideals and Their Divisibility}§ 19. --- \emph{Ideals and Their Divisibility.}}
As in the preceding section, let \(\Omega\) be a field of finite degree \(n\), and \(\mathfrak{o}\) the domain of all the integers \(\omega\) contained in \(\Omega\). By an \emph{ideal} of this domain \(\mathfrak{o}\) we mean any system \(\mathfrak{a}\) of numbers \(\alpha\) of the domain \(\mathfrak{o}\) that has the following two properties:

I. The sums and differences of any two numbers \(\alpha\) of the system \(\mathfrak{a}\) belong to the same system \(\mathfrak{a}\), that is, \(\mathfrak{a}\) is a module.

II. Every product \(\alpha\omega\) of a number \(\alpha\) of the system \(\mathfrak{a}\) and a number \(\omega\) of the system \(\mathfrak{o}\) is a number of the system \(\mathfrak{a}\).

Let us first point out a particularly important case of this conception of an \emph{ideal}. Let \(\mu\) be a definite number. The system \(\mathfrak{a}\) of all numbers \(\alpha=\mu\omega\) divisible by \(\mu\) forms an ideal. We shall call such an ideal a \emph{principal ideal}, and denote it by \(\mathfrak{o}(\mu)\), or more simply by \(\mathfrak{o}\mu\) or \(\mu\mathfrak{o}\); clearly this ideal is unchanged if we replace \(\mu\) by an associated number, that is, a number of the form \(\varepsilon\mu\), where \(\varepsilon\) denotes a unit. If \(\mu\) is itself a unit, we have \(\mathfrak{o}\mu=\mathfrak{o}\), since all the numbers in \(\mathfrak{o}\) are divisible by \(\mu\). It is also easy to see that no other ideal can contain a unit; for if the unit \(\varepsilon\) is in the ideal \(\mathfrak{a}\), then (by II) all the products \(\varepsilon\omega\), and hence also all the numbers \(\omega\) of the principal ideal \(\mathfrak{o}\), are in \(\mathfrak{a}\); and since by definition all the numbers of the ideal \(\mathfrak{a}\) are also in \(\mathfrak{o}\), we have \(\mathfrak{a}=\mathfrak{o}\). The ideal \(\mathfrak{o}\) plays the same role among ideals as the number \(1\) among rational integers. The concept of a principal ideal \(\mathfrak{o}\mu\) also includes the special case where \(\mu=0\) and the ideal therefore consists of the number zero alone; we shall, however, exclude this case in what follows.

In the case \(n=1\), where our theory becomes the old theory of numbers, every ideal is clearly a principal ideal, \NFolio{F77d}{209}that is, a module of the form \([m]\), where \(m\) is a rational integer (\Go{en-F76-s1}{§§ 1} and 5); the same is true of the special quadratic fields considered in Section II (\Go{en-F76-s6}{§ 6} and the beginning of \Go{en-F76-s7}{§ 7}). In all these cases, where every ideal of the field \(\Omega\) is a principal ideal, the same laws of divisibility of numbers hold as in the theory of rational integers, since every \emph{indecomposable} number also has the character of a \emph{prime number} (\emph{see} the Introduction and \Go{en-F76-s7}{§ 7}). This will be easy to see in what follows; but I make this remark now to recommend that the reader keep comparing our theory with the special cases just mentioned, and above all with the old theory of rational numbers, because this will no doubt make our general theory much easier to understand.

Since every ideal (by I) is a module, we shall carry over the concept of divisibility of modules (\Go{en-F76-s1}{§ 1}) directly to ideals. An ideal \(\mathfrak{m}\) is said to be \emph{divisible} by an ideal \(\mathfrak{a}\), or to be a \emph{multiple} of \(\mathfrak{a}\), when all the numbers in \(\mathfrak{m}\) are also in \(\mathfrak{a}\); at the same time we say that \(\mathfrak{a}\) is a \emph{divisor} of \(\mathfrak{m}\). Thus every ideal is divisible by the ideal \(\mathfrak{o}\). If \(\alpha\) is a number of the ideal \(\mathfrak{a}\), the principal ideal \(\mathfrak{o}\alpha\) is (by II) divisible by \(\mathfrak{a}\); for this reason we shall say that the \emph{number} \(\alpha\), and hence every number in \(\mathfrak{a}\), is \emph{divisible} by the ideal \(\mathfrak{a}\).

Likewise we shall say that an ideal \(\mathfrak{a}\) is \emph{divisible} by the \emph{number} \(\eta\) when \(\mathfrak{a}\) is divisible by the principal ideal \(\mathfrak{o}\eta\); then all the numbers \(\alpha\) of the ideal \(\mathfrak{a}\) are of the form \(\eta\varrho\), and it is easy to see that the system \(\mathfrak{r}\) of all the numbers \(\varrho=\frac{\alpha}{\eta}\) forms an ideal. Conversely, if \(\varrho\) takes in turn the value of every number of any ideal \(\mathfrak{r}\), while \(\eta\) denotes a definite nonzero number, all the products \(\eta\varrho\) again form an ideal divisible by \(\mathfrak{o}\eta\). For brevity we shall denote such an ideal, formed from the ideal \(\mathfrak{r}\) and the number \(\eta\), by \(\mathfrak{r}\eta\) or \(\eta\mathfrak{r}\). Clearly we have \((\mathfrak{r}\eta)\eta'=\mathfrak{r}(\eta\eta')=(\mathfrak{r}\eta')\eta\), and \(\eta\mathfrak{r}'\) is divisible by \(\eta\mathfrak{r}\) if and only if \(\mathfrak{r}'\) is divisible by \(\mathfrak{r}\); so the equation \(\eta\mathfrak{r}'=\eta\mathfrak{r}\) implies the equation \(\mathfrak{r}'=\mathfrak{r}\). The concept of a principal ideal \(\mathfrak{o}\mu\) follows from that of \(\mathfrak{r}\mu\) when we take \(\mathfrak{r}=\mathfrak{o}\).

Finally, note that the divisibility of the principal ideal \NFolio{F77d}{210}\(\mathfrak{o}\mu\) by the principal ideal \(\mathfrak{o}\eta\) is exactly the same as the divisibility of the \emph{number} \(\mu\) by the \emph{number} \(\eta\); the laws of divisibility of the \emph{numbers} of \(\mathfrak{o}\) are therefore entirely contained in the laws of divisibility of \emph{ideals}.

The least common multiple \(\mathfrak{m}\) and the greatest common divisor \(\mathfrak{d}\) of any two ideals \(\mathfrak{a}\), \(\mathfrak{b}\) are also ideals. For in any case \(\mathfrak{m}\) and \(\mathfrak{d}\) are modules (\Go{en-F76-s1}{§ 1}, 3° and 4°), and modules divisible by \(\mathfrak{o}\), since \(\mathfrak{a}\) and \(\mathfrak{b}\) are divisible by \(\mathfrak{o}\). If, in addition, \(\mu=\alpha=\beta\) is a number in \(\mathfrak{m}\) and so also in \(\mathfrak{a}\) and in \(\mathfrak{b}\), and if \(\delta=\alpha'+\beta'\) is a number of the module \(\mathfrak{d}\), then the product \(\mu\omega=\alpha\omega=\beta\omega\) is also in \(\mathfrak{m}\), and the product \(\delta\omega=\alpha'\omega+\beta'\omega\) is in \(\mathfrak{d}\), since (by II) the products \(\alpha\omega\), \(\alpha'\omega\) are in \(\mathfrak{a}\) and the products \(\beta\omega\), \(\beta'\omega\) are in \(\mathfrak{b}\). Thus \(\mathfrak{m}\) and \(\mathfrak{d}\) have all the properties of an ideal. It is clear at the same time that \(\mathfrak{m}\eta\) is the least common multiple, and \(\mathfrak{d}\eta\) the greatest common divisor, of the two ideals \(\mathfrak{a}\eta\), \(\mathfrak{b}\eta\).

If \(\mathfrak{b}\) is a principal ideal \(\mathfrak{o}\eta\), the least common multiple \(\mathfrak{m}\) of \(\mathfrak{a}\), \(\mathfrak{b}\) is in any case of the form \(\eta\mathfrak{r}\), where \(\mathfrak{r}\) is again an ideal and is also a divisor of \(\mathfrak{a}\), since \(\eta\mathfrak{a}\) is a common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\), and is therefore divisible by \(\eta\mathfrak{r}\). We shall meet this case very often in what follows, and for this reason we shall call the ideal \(\mathfrak{r}\), for brevity, the divisor of the ideal \(\mathfrak{a}\) \emph{corresponding} to the number \(\eta\). Now if \(\mathfrak{r}'\) is the divisor of \(\mathfrak{r}\) corresponding to the number \(\eta'\), \(\mathfrak{r}'\) is at the same time the divisor of \(\mathfrak{a}\) corresponding to the product \(\eta\eta'\); for \(\eta\eta'\mathfrak{r}'\) is the least common multiple of \(\eta\mathfrak{r}\) and \(\mathfrak{o}\eta\eta'\), and consequently also of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\eta'\), since \(\eta\mathfrak{r}\) is the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\), and \(\mathfrak{o}\eta\eta'\) is divisible by \(\mathfrak{o}\eta\).

\Head{\SecMark{F76-s20}{§ 20. –- Norms}§ 20. --- \emph{Norms.}}
Since every ideal \(\mathfrak{a}\) is also a module, we shall say that any two numbers \(\omega\), \(\omega'\) of the domain \(\mathfrak{o}\) are \emph{congruent} or \emph{incongruent with respect to} \(\mathfrak{a}\) according as their difference \(\omega-\omega'\) is or is not divisible by \(\mathfrak{a}\). We shall express the congruence of \(\omega\), \(\omega'\) with respect to \(\mathfrak{a}\) (\Go{en-F76-s2}{§ 2}) by the notation
\[\omega\equiv\omega'\Mod{\mathfrak{a}}.\]
Beyond the theorems already established for \NFolio{F77d}{211}congruences with respect to arbitrary modules, we should also note that two such congruences,
\[\omega\equiv\omega',\quad \omega''\equiv\omega'''\Mod{\mathfrak{a}},\]
with respect to the same ideal \(\mathfrak{a}\) can be multiplied together as well, and thus imply the congruence
\[\omega\omega''\equiv\omega'\omega'''\Mod{\mathfrak{a}};\]
for the products \((\omega-\omega')\omega''\) and \((\omega''-\omega''')\omega'\), and hence also their sum \(\omega\omega''-\omega'\omega'''\), are numbers of the ideal \(\mathfrak{a}\). If, in addition, \(\mathfrak{m}\) is a principal ideal \(\mathfrak{o}\mu\), then (by \Go{en-F76-s18}{§ 18}) the congruence \(\omega\equiv\omega'\Mod{\mathfrak{m}}\) is identical with the congruence \(\omega\equiv\omega'\Mod{\mu}\).

A particularly important question is the \emph{number} of distinct classes of numbers with respect to the ideal \(\mathfrak{a}\) that make up the domain \(\mathfrak{o}\). If \(\mu\) is a definite nonzero number of the ideal \(\mathfrak{a}\), the principal ideal \(\mathfrak{o}\mu\) is divisible by \(\mathfrak{a}\), and since \(\mathfrak{a}\) is divisible by \(\mathfrak{o}\) it follows (\Go{en-F76-s2}{§ 2}, 4°) that
\[(\mathfrak{o}, \mathfrak{o}\mu)=(\mathfrak{o}, \mathfrak{a})(\mathfrak{a}, \mathfrak{o}\mu).\]
Now we have (\Go{en-F76-s18}{§ 18}) \((\mathfrak{o}, \mathfrak{o}\mu)=\pm N(\mu)\), and hence the domain \(\mathfrak{o}\) contains only finitely many numbers incongruent with one another with respect to the ideal \(\mathfrak{a}\) (\Go{en-F76-s2}{§ 2}, 2°). We shall call this number \((\mathfrak{o}, \mathfrak{a})\) the \emph{norm of the ideal} \(\mathfrak{a}\), and denote it by \(N(\mathfrak{a})\); the norm of the principal ideal \(\mathfrak{o}\mu\) is equal to \(\pm N(\mu)\), and \(\mathfrak{o}\) is clearly the only ideal whose norm is equal to \(1\).

If \(\varrho\) ranges over a complete system of \(N(\mathfrak{a})\) incongruent numbers \(\Mod{\mathfrak{a}}\), the same will be true of \((1+\varrho)\). Adding the corresponding congruences \(1+\varrho\equiv\varrho'\), where \(\varrho'\) ranges over the same values as \(\varrho\), gives \(N(\mathfrak{a})\equiv 0\Mod{\mathfrak{a}}\), that is, \(N(\mathfrak{a})\) is always divisible by \(\mathfrak{a}\). As a special case, this result contains the self-evident theorem that \(N(\mu)\) is divisible by \(\mu\) (\emph{see} \Go{en-F76-s17}{§ 17}).

Further, let \(\mathfrak{r}\) be any ideal, and \(\eta\) a nonzero number. We always have
\[(\mathfrak{o}\eta, \mathfrak{r}\eta)=(\mathfrak{o}, \mathfrak{r})=N(\mathfrak{r}),\]
for two numbers \(\eta\omega'\) and \(\eta\omega''\) of the principal ideal \(\eta\mathfrak{o}\) are congruent or \NFolio{F77d}{212}incongruent \(\Mod{\eta\mathfrak{r}}\) according as the numbers \(\omega'\), \(\omega''\) of the domain \(\mathfrak{o}\) are congruent or incongruent \(\Mod{\mathfrak{r}}\).

Let \(\mathfrak{a}\), \(\mathfrak{b}\) be any two ideals, \(\mathfrak{m}\) their least common multiple, and \(\mathfrak{d}\) their greatest common divisor. We have (\Go{en-F76-s2}{§ 2}, 3° and 4°)
\[(\mathfrak{b}, \mathfrak{a})=(\mathfrak{b}, \mathfrak{m})=(\mathfrak{d}, \mathfrak{a}),\]
and since \(\mathfrak{d}\) is divisible by \(\mathfrak{o}\),
\[(\mathfrak{o}, \mathfrak{a})=(\mathfrak{o}, \mathfrak{d})(\mathfrak{d}, \mathfrak{a}),\quad (\mathfrak{o}, \mathfrak{m})=(\mathfrak{o}, \mathfrak{b})(\mathfrak{b}, \mathfrak{m}),\]
and hence
\[N(\mathfrak{a})=(\mathfrak{b}, \mathfrak{a})N(\mathfrak{d}),\quad N(\mathfrak{m})=(\mathfrak{b}, \mathfrak{a})N(\mathfrak{b})\]
and
\[N(\mathfrak{m})N(\mathfrak{d})=N(\mathfrak{a})N(\mathfrak{b}).\]
If we apply these theorems to the case where \(\mathfrak{b}\) is a principal ideal \(\mathfrak{o}\eta\), and hence \(\mathfrak{m}\) is of the form \(\mathfrak{r}\eta\), with \(\mathfrak{r}\) the divisor of \(\mathfrak{a}\) corresponding to the number \(\eta\) (\Go{en-F76-s19}{§ 19}), we get
\[(\mathfrak{b}, \mathfrak{a})=(\mathfrak{o}\eta, \mathfrak{r}\eta)=N(\mathfrak{r}),\]
and consequently
\[N(\mathfrak{a})=N(\mathfrak{r})N(\mathfrak{d}).\]
The ideal \(\mathfrak{r}\) can now also be defined as the system of all the roots \(\varrho\) of the congruence \(\eta\varrho\equiv 0\Mod{\mathfrak{a}}\), as is easy to see.

\Head{\SecMark{F76-s21}{§ 21. –- Prime Ideals}§ 21. --- \emph{Prime Ideals.}}
An ideal \(\mathfrak{p}\) is called a \emph{prime ideal} if it differs from \(\mathfrak{o}\) and admits no divisors other than \(\mathfrak{o}\) and \(\mathfrak{p}\). This definition gives the following theorems:

1° Every ideal \(\mathfrak{a}\) other than \(\mathfrak{o}\) is divisible by at least one prime ideal.

For among all the ideals other than \(\mathfrak{o}\) that divide the ideal \(\mathfrak{a}\), there is one \(\mathfrak{p}\) whose norm is the \emph{smallest}, and this is certainly a prime ideal. Indeed, if \(\mathfrak{d}\) were an ideal dividing \(\mathfrak{p}\) but distinct from \(\mathfrak{p}\) and \(\mathfrak{o}\), we would have \((\mathfrak{d}, \mathfrak{p})>1\), and \NFolio{F77d}{213}hence \(N(\mathfrak{p})=(\mathfrak{d}, \mathfrak{p})N(\mathfrak{d})>N(\mathfrak{d})\). Thus \(\mathfrak{d}\) would be a divisor of the ideal \(\mathfrak{a}\) distinct from \(\mathfrak{o}\) and with norm \(<N(\mathfrak{p})\), contrary to the hypothesis; so \(\mathfrak{p}\) is a prime ideal.

\Right{Q. E. D.}
2° If the number \(\eta\) is not divisible by the prime ideal \(\mathfrak{p}\), then \(\eta\mathfrak{p}\) is the least common multiple of the two ideals \(\mathfrak{p}\) and \(\mathfrak{o}\eta\).

For the least common multiple of \(\mathfrak{p}\) and \(\mathfrak{o}\eta\) is in any case of the form \(\eta\mathfrak{r}\), where the ideal \(\mathfrak{r}\) is a divisor of \(\mathfrak{p}\), and hence either \(=\mathfrak{o}\) or \(=\mathfrak{p}\) (\Go{en-F76-s19}{§ 19}); but \(\mathfrak{r}\) cannot be \(=\mathfrak{o}\), since \(\eta\mathfrak{o}\) is not divisible by \(\mathfrak{p}\). Consequently \(\mathfrak{r}=\mathfrak{p}\).

\Right{Q. E. D.}
3° If neither of the two numbers \(\eta\), \(\varrho\) is divisible by the prime ideal \(\mathfrak{p}\), then their product \(\eta\varrho\) is not divisible by \(\mathfrak{p}\) either.

For otherwise the ideal \(\eta(\mathfrak{o}\varrho)\) would be a common multiple of \(\mathfrak{p}\), \(\mathfrak{o}\eta\), and would therefore be divisible by the least common multiple \(\eta\mathfrak{p}\) of \(\mathfrak{p}\), \(\mathfrak{o}\eta\). But if \(\eta(\mathfrak{o}\varrho)\) were divisible by \(\eta\mathfrak{p}\), it would follow (\Go{en-F76-s19}{§ 19}) that \(\mathfrak{o}\varrho\) was divisible by \(\mathfrak{p}\), which would contradict the assumption; hence \(\eta\varrho\) is not divisible by \(\mathfrak{p}\).

\Right{Q. E. D.}
It follows immediately that all the \emph{rational} numbers divisible by a prime ideal \(\mathfrak{p}\), which include \(N(\mathfrak{p})\) (\Go{en-F76-s20}{§ 20}), form a module \([p]\), where \(p\) is a completely determined positive rational \emph{prime number}. For the \emph{least} positive rational number \(p\) divisible by \(\mathfrak{p}\) cannot possibly be a composite number \(ab\), since then one of the two smaller numbers \(a\), \(b\) would likewise be divisible by \(\mathfrak{p}\); and since \(p\) cannot be \(=1\) either, for then we would have \(\mathfrak{p}=\mathfrak{o}\) (\Go{en-F76-s19}{§ 19}), \(p\) must be a prime number. And every rational integer \(m\) divisible by \(\mathfrak{p}\) must be divisible by \(p\), as we see at once by writing \(m\) in the form \(pq+r\), since the remainder \(r=m-pq\) is also divisible by \(\mathfrak{p}\). Now \(\mathfrak{o}p\) is divisible by \(\mathfrak{p}\) and hence \(N(\mathfrak{o}p)=p^n\) is divisible by \(N(\mathfrak{p})\) (\Go{en-F76-s20}{§ 20}), so \(N(\mathfrak{p})=p^f\) is a power of \(p\), and the exponent \(f\) will be called the \emph{degree of the prime ideal} \(\mathfrak{p}\).

4° If the ideal \(\mathfrak{a}\) is divisible by the prime ideal \(\mathfrak{p}\), there is a number \(\eta\) such that \(\eta\mathfrak{p}\) is the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\).

This important theorem is obvious if \(\mathfrak{a}=\mathfrak{p}\), since any number \(\eta\) not divisible by \(\mathfrak{p}\), for example the number \(\eta=1\), satisfies the stated condition. But if \(\mathfrak{a}\) differs from \(\mathfrak{p}\), we shall first limit ourselves to proving that there is a number \(\eta\) such that the divisor \(\mathfrak{r}\) of the ideal \(\mathfrak{a}\) corresponding to \(\eta\) is at the same time \NFolio{F77d}{214}divisible by \(\mathfrak{p}\) but has a \emph{smaller} norm than \(\mathfrak{a}\). Since we have \(N(\mathfrak{a})=N(\mathfrak{r})N(\mathfrak{d})\), where \(\mathfrak{d}\) is the greatest common divisor of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\) (\Go{en-F76-s20}{§ 20}), the latter condition comes down to choosing \(\eta\) so that \(N(\mathfrak{d})\) is \(>1\) and hence \(\mathfrak{d}\) is different from \(\mathfrak{o}\). To achieve this and at the same time make \(\mathfrak{r}\) divisible by \(\mathfrak{p}\), we shall distinguish two cases:

\emph{First}, if all the ideals (except \(\mathfrak{o}\)) dividing \(\mathfrak{a}\) are divisible by \(\mathfrak{p}\), we choose for \(\eta\) a number divisible by \(\mathfrak{p}\) but not by \(\mathfrak{a}\). This is always possible, since \(\mathfrak{p}\) is not divisible by \(\mathfrak{a}\). Then clearly \(\mathfrak{d}\) is divisible by \(\mathfrak{p}\) and therefore differs from \(\mathfrak{o}\). Moreover, since \(\eta\) is not divisible by \(\mathfrak{a}\) but \(\eta\mathfrak{r}\) is divisible by \(\mathfrak{a}\), \(\mathfrak{r}\) likewise differs from \(\mathfrak{o}\) and hence is divisible by \(\mathfrak{p}\).

\emph{Second}, if there is an ideal \(\mathfrak{e}\) dividing \(\mathfrak{a}\) that is different from \(\mathfrak{o}\) and not divisible by \(\mathfrak{p}\), let us choose for \(\eta\) a number divisible by \(\mathfrak{e}\) but not by \(\mathfrak{p}\). Then \(\mathfrak{d}\) is divisible by \(\mathfrak{e}\) and therefore again differs from \(\mathfrak{o}\). Moreover, since \(\eta\mathfrak{r}\) is divisible by \(\mathfrak{a}\) and therefore also by \(\mathfrak{p}\), \(\mathfrak{r}\) is also divisible by \(\mathfrak{p}\), since \(\eta\) is not divisible by \(\mathfrak{p}\) (by 3°).

Having thus established in both cases that there is at least one number \(\eta\) with the required property, we can readily see that we certainly have \(\mathfrak{r}=\mathfrak{p}\) if we also choose \(\eta\) so that \(N(\mathfrak{r})\) is \emph{as small as possible}. For if the ideal \(\mathfrak{r}\), divisible by \(\mathfrak{p}\), is not \(=\mathfrak{p}\), we can proceed with \(\mathfrak{r}\) just as we have done with \(\mathfrak{a}\), and choose a number \(\eta'\) so that the divisor \(\mathfrak{r}'\) of \(\mathfrak{r}\) corresponding to that number has a still smaller norm than \(\mathfrak{r}\) and is likewise divisible by \(\mathfrak{p}\). But since (\Go{en-F76-s19}{§ 19}) \(\mathfrak{r}'\) is at the same time the divisor of \(\mathfrak{a}\) corresponding to the number \(\eta\eta'\), this contradicts the assumption we have just made about \(\eta\) and \(\mathfrak{r}\). Therefore \(\mathfrak{r}=\mathfrak{p}\), that is, \(\eta\mathfrak{p}\) is the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\).

\Right{Q. E. D.}
\Head{\SecMark{F76-s22}{§ 22. –- Multiplication of Ideals}§ 22. --- \emph{Multiplication of Ideals.}}
If \(\alpha\) ranges over all the numbers of an ideal \(\mathfrak{a}\), and likewise \(\beta\) over all the numbers of an ideal \(\mathfrak{b}\), all the products of the form \(\alpha\beta\) and all sums of these products form an ideal \(\mathfrak{c}\); for all these numbers are in \(\mathfrak{o}\). Moreover, they are closed under addition, \NFolio{F77d}{215}and under subtraction as well, since the numbers \((-\alpha)\) are also in \(\mathfrak{a}\). Finally, every product of a number \(\sum\alpha\beta\) of the system \(\mathfrak{c}\) and a number \(\omega\) of the domain \(\mathfrak{o}\) also belongs to the system \(\mathfrak{c}\), since every product \(\alpha\omega\) is still in \(\mathfrak{a}\). This ideal \(\mathfrak{c}\) will be called the \emph{product} of the two \emph{factors} \(\mathfrak{a}\), \(\mathfrak{b}\), and we shall denote it by \(\mathfrak{a}\mathfrak{b}\).

It follows immediately from this definition that we have \(\mathfrak{o}\mathfrak{a}=\mathfrak{a}\), \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\), and, if \(\mathfrak{c}\) is any third ideal, \((\mathfrak{a}\mathfrak{b})\mathfrak{c}=\mathfrak{a}(\mathfrak{b}\mathfrak{c})\). From this we conclude by the familiar argument \Fn{See \Go{en-F76-s2}{§ 2} of Dirichlet's \emph{Vorlesungen über Zahlentheorie}.} that, in forming the product of any number of ideals \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\ldots\), \(\mathfrak{a}_m\), the order of the successive multiplications, each of which combines \emph{two} ideals into a single product, has no effect on the final result. This can be denoted for brevity by \(\mathfrak{a}_1\mathfrak{a}_2\ldots\mathfrak{a}_m\), and clearly consists of all the numbers of the form \(\sum\alpha_1\alpha_2\ldots\alpha_m\), where \(\alpha_1\), \(\alpha_2\), \(\ldots\), \(\alpha_m\) denote any numbers from the factors \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\ldots\), \(\mathfrak{a}_m\). If all \(m\) factors are \(=\mathfrak{a}\), their product will be called the \(m\)th \emph{power} of \(\mathfrak{a}\), and we shall denote it by \(\mathfrak{a}^m\). If we put, in addition, \(\mathfrak{a}^0=\mathfrak{o}\), \(\mathfrak{a}^1=\mathfrak{a}\), we have in general \(\mathfrak{a}^r\mathfrak{a}^s=\mathfrak{a}^{r+s}\), \((\mathfrak{a}^r)^s=\mathfrak{a}^{rs}\). Moreover, we clearly have \(\mathfrak{a}(\mathfrak{o}\eta)=\mathfrak{a}\eta\) and \((\mathfrak{o}\eta)(\mathfrak{o}\eta')=\mathfrak{o}\eta\eta'\). Finally, we shall also establish the following theorems:

1° The product \(\mathfrak{a}\mathfrak{b}\) is divisible by the factors \(\mathfrak{a}\) and \(\mathfrak{b}\); for (by property II) every product \(\alpha\omega\), and so also every product \(\alpha\beta\), and consequently (by I) every sum of such products, lies in \(\mathfrak{a}\), that is, \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{a}\).

2° If \(\mathfrak{a}\) is divisible by \(\mathfrak{a}'\), and \(\mathfrak{b}\) by \(\mathfrak{b}'\), then \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{a}'\mathfrak{b}'\). For all the numbers \(\sum\alpha\beta\) in \(\mathfrak{a}\mathfrak{b}\) are in \(\mathfrak{a}'\mathfrak{b}'\), since \(\alpha\) is in \(\mathfrak{a}\) and hence in \(\mathfrak{a}'\), and \(\beta\) is in \(\mathfrak{b}\) and hence in \(\mathfrak{b}'\).

3° If neither of the ideals \(\mathfrak{a}\), \(\mathfrak{b}\) is divisible by the prime ideal \(\mathfrak{p}\), the product \(\mathfrak{a}\mathfrak{b}\) is not divisible by \(\mathfrak{p}\) either; for in \(\mathfrak{a}\), \(\mathfrak{b}\) there are numbers \(\alpha\), \(\beta\), respectively, that are not divisible by \(\mathfrak{p}\), and hence the number \(\alpha\beta\) in \(\mathfrak{a}\mathfrak{b}\) is not divisible by \(\mathfrak{p}\) either (\Go{en-F76-s21}{§ 21}, 3°).

\NFolio{F77d}{216}\Head{\SecMark{F76-s23}{§ 23. –- The Difficulty of the Theory}§ 23. --- \emph{The Difficulty of the Theory.}}
It would be easy to add considerably to the number of these theorems about the connection between the two concepts of \emph{divisibility} and \emph{multiplication} of ideals. We shall also state the following propositions without proof, solely to bring out the resemblance to the corresponding propositions in the theory of rational numbers:

If \(\mathfrak{a}\), \(\mathfrak{b}\) are \emph{relatively prime} ideals, that is, if their greatest common divisor is \(=\mathfrak{o}\), their least common multiple is \(=\mathfrak{a}\mathfrak{b}\), and at the same time we have
\[N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b}).\]

If \(\mathfrak{p}\) is a prime ideal and \(\mathfrak{a}\) any ideal, either \(\mathfrak{a}\) is divisible by \(\mathfrak{p}\), or \(\mathfrak{a}\) and \(\mathfrak{p}\) are relatively prime ideals.

If \(\mathfrak{a}\) is an ideal relatively prime to \(\mathfrak{b}\) and to \(\mathfrak{c}\), then \(\mathfrak{a}\) is also relatively prime to \(\mathfrak{b}\mathfrak{c}\).

If \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{c}\), and \(\mathfrak{a}\) is relatively prime to \(\mathfrak{c}\), then \(\mathfrak{b}\) is divisible by \(\mathfrak{c}\).

But all these propositions are not enough to make the analogy with the theory of rational numbers complete. We must not forget that the divisibility of an ideal \(\mathfrak{c}\) by an ideal \(\mathfrak{a}\), by our definition (\Go{en-F76-s19}{§ 19}), means only that all the numbers of the ideal \(\mathfrak{c}\) are also in \(\mathfrak{a}\). Now it was very easy to see (\Go{en-F76-s22}{§ 22}, 1°) that every product of \(\mathfrak{a}\) and any ideal \(\mathfrak{b}\) is divisible by \(\mathfrak{a}\), but it is by no means easy to prove the converse, namely that every ideal divisible by \(\mathfrak{a}\) is also a product of \(\mathfrak{a}\) and an ideal \(\mathfrak{b}\). This difficulty, the greatest and, strictly speaking, the only one that the theory presents, cannot possibly be overcome with just the means of proof we have used so far; we must look a little more closely here at the reason for this, because it is connected with a very important generalization of the theory. If we look carefully at the theory we have developed so far, we shall see that all the definitions retain a definite meaning and the proofs of all the theorems retain their full force, \NFolio{F77d}{217}even if we \emph{no longer suppose} that the domain denoted by \(\mathfrak{o}\) includes \emph{all} the integers of the field \(\Omega\). The properties of the system \(\mathfrak{o}\) on which we have relied really come down to these:

(\emph{a}) The system \(\mathfrak{o}\) is a finite module \([\omega_1,\penalty300  \omega_2,\penalty300  \ldots,\penalty300  \omega_n]\) whose basis is at the same time a basis of the field \(\Omega\).

(\emph{b}) The number \(1\), and hence also all rational integers, are in \(\mathfrak{o}\).

(\emph{c}) Every product of two numbers of the system \(\mathfrak{o}\) belongs to the same system \(\mathfrak{o}\).

When a domain \(\mathfrak{o}\) has these three properties, we shall call it an \emph{order}. Taken together, (\emph{a}) and (\emph{c}) show at once that an order consists only of \emph{integers} of the field \(\Omega\), but need not contain \emph{all} these integers (except in the case \(n=1\)). Now if a number \(\alpha\) of the order \(\mathfrak{o}\) is called \emph{divisible} by a second such number \(\mu\) only when \(\alpha=\mu\omega\), where \(\omega\) also denotes a number in \(\mathfrak{o}\), and if we change the concept of \emph{congruence} of numbers within the domain \(\mathfrak{o}\) in the same way, we see at once that the number \((\mathfrak{o}, \mathfrak{o}\mu)\) of numbers in the domain \(\mathfrak{o}\) incongruent with respect to \(\mu\) is still \(=\pm N(\mu)\) (\Go{en-F76-s18}{§ 18}). And it is just as easy to see that all the definitions and all the theorems of this section retain their meaning and their truth if by a \emph{number} we always mean a number of this order \(\mathfrak{o}\). Thus in every order \(\mathfrak{o}\) of the field \(\Omega\) there is a theory of ideals of its own, and this theory is the same for all orders (of which there are infinitely many), as far as it has been developed above. But while the theory of ideals in the order \(\mathfrak{o}\) that contains \emph{all} the integers of the field \(\Omega\) ultimately leads to general laws that admit no exceptions and agree completely with the laws of divisibility of rational numbers, the theory of ideals of each of the other orders is subject to certain exceptions, or rather it requires a certain restriction of the concept of an ideal. But this general theory of ideals in an arbitrary order, which it is equally essential to develop for the purposes of the theory of numbers and which, in the case \(n=2\), coincides with the \NFolio{F77d}{218}theory of the various \emph{orders} of binary quadratic \emph{forms} \Fn{\emph{Disquisitiones arithmeticæ}, art. 226.}, is one we shall leave entirely aside in what follows \Fn{I treat this theory in detail in the recently published memoir “\emph{Ueber die Anzahl der Ideal-Classen in den verschiedenen Ordnungen eines endlichen Körpers.}” (\emph{Festschrift zur Säcularfeier des Geburtstages von C.-F. Gauss.} Braunschweig, April 30, 1877).}. Here I shall content myself with giving an example to draw attention to the nature of the exceptions we have just mentioned. In the quadratic field arising from a root
\[\theta=\frac{-1+\sqrt{-3}}{2}\]
of the equation \(\theta^2+\theta+1=0\), the module \([1, \sqrt{-3}]\) forms an order \(\mathfrak{o}\) that does not contain all the integers of this field. The modules \([2, 1+\sqrt{-3}]=\mathfrak{p}\) and \([2, 2\sqrt{-3}]=\mathfrak{o}(2)\) would have to be considered ideals of this order \(\mathfrak{o}\), since they have properties I and II (\Go{en-F76-s19}{§ 19}); but although \(\mathfrak{o}(2)\) is divisible by \(\mathfrak{p}\), there is no ideal \(\mathfrak{q}\) in \(\mathfrak{o}\) such that \(\mathfrak{p}\mathfrak{q}=\mathfrak{o}(2)\).

\Head{\SecMark{F76-s24}{§ 24. –- Auxiliary Propositions}§ 24. --- \emph{Auxiliary Propositions.}}
To complete the theory of ideals in the order \(\mathfrak{o}\) that contains \emph{all} the integers of the field \(\Omega\), we now need the following lemmas, which hold without restriction only for such a domain \(\mathfrak{o}\).

1° Let \(\omega\), \(\mu\), \(\nu\) be three nonzero numbers of \(\mathfrak{o}\) such that \(\nu\) is not divisible by \(\mu\). The terms of the geometric progression
\[\omega,\quad \omega\frac{\nu}{\mu},\quad \omega\left(\frac{\nu}{\mu}\right)^2,\quad \omega\left(\frac{\nu}{\mu}\right)^3,\quad \ldots\]
up to and including a term
\[\omega\left(\frac{\nu}{\mu}\right)^e\]
at a finite distance will all lie in \(\mathfrak{o}\), and none of the terms after it will be an integer.

Indeed, if the number of terms that are integers \NFolio{F77d}{219}were greater than the absolute value \(k\) of \(N(\omega)\), then (\Go{en-F76-s18}{§ 18}) among \(k+1\) of these terms there would have to be at least two distinct terms corresponding to exponents \(s\) and \(r>s\) and congruent to each other with respect to the modulus \(\omega\). Now from such a congruence
\[\omega\left(\frac{\nu}{\mu}\right)^r\equiv\omega\left(\frac{\nu}{\mu}\right)^s\Mod{\omega}\]
it would follow that the number
\[\eta=\frac{\nu}{\mu},\]
belonging to the field \(\Omega\), satisfied an equation of the \(r\)th degree of the form
\[\eta^r=\eta^s+\omega',\]
with \(\omega'\) an integer, and hence (\Go{en-F76-s13}{§ 13}, 2°) was itself an integer, contrary to our hypothesis that \(\nu\) is not divisible by \(\mu\). Thus at most \(k\) terms of the preceding sequence can be integers and hence lie in \(\mathfrak{o}\). If, moreover, the term
\[\varrho=\omega\left(\frac{\nu}{\mu}\right)^r,\]
where \(r\) is \(\geqq 1\), is an integer, and \(s\) is any one of the \(r\) exponents \(0\), \(1\), \(2\), \(\ldots\), \(r-1\), then the term
\[\sigma=\omega\left(\frac{\nu}{\mu}\right)^s\]
is also an integer, since
\[\sigma^r=\omega^{r-s}\varrho^s\]
is an integer (\Go{en-F76-s13}{§ 13}, 2°). This completes the proof of the proposition.

2° Let \(\mu\), \(\nu\) be two nonzero numbers of \(\mathfrak{o}\), with \(\nu\) not divisible by \(\mu\). There are always two nonzero numbers \(\varkappa\), \(\lambda\) in \(\mathfrak{o}\) such that
\[\frac{\varkappa}{\lambda}=\frac{\nu}{\mu}\]
and \(\varkappa^2\) is not divisible by \(\lambda\).

\NFolio{F77d}{220}For if
\[\lambda=\mu\left(\frac{\nu}{\mu}\right)^{e-1},\quad \varkappa=\mu\left(\frac{\nu}{\mu}\right)^e\]
are the last two terms of the sequence
\[\mu,\quad \mu\left(\frac{\nu}{\mu}\right),\quad \mu\left(\frac{\nu}{\mu}\right)^2,\quad \mu\left(\frac{\nu}{\mu}\right)^3,\ldots\]
that are integers and hence lie in \(\mathfrak{o}\), we clearly have \(e\geqq 1\), and
\[\frac{\varkappa}{\lambda}=\frac{\nu}{\mu},\quad \frac{\varkappa^2}{\lambda}=\mu\left(\frac{\nu}{\mu}\right)^{e+1};\]
thus \(\varkappa^2\) is not divisible by \(\lambda\).

\Right{Q. E. D.}
\Head{\SecMark{F76-s25}{§ 25. –- Laws of Divisibility}§ 25. --- \emph{Laws of Divisibility.}}
With the help of these lemmas it is easy to give the theory of ideals in the domain \(\mathfrak{o}\) the supplement we wanted. It is contained in the following laws:

1° If \(\mathfrak{p}\) is a prime ideal, there is a number \(\lambda\) divisible by \(\mathfrak{p}\) and a number \(\varkappa\) not divisible by \(\mathfrak{p}\) such that \(\varkappa\mathfrak{p}\) is the least common multiple of \(\mathfrak{o}\lambda\) and \(\mathfrak{o}\varkappa\).

\emph{Proof.} --- Let \(\mu\) be any number other than zero in the prime ideal \(\mathfrak{p}\). Since \(\mathfrak{o}\mu\) is divisible by \(\mathfrak{p}\), there is a number \(\nu\) such that \(\nu\mathfrak{p}\) is the least common multiple of \(\mathfrak{o}\mu\) and \(\mathfrak{o}\nu\) (\Go{en-F76-s21}{§ 21}, 4°). This number \(\nu\) cannot be divisible by \(\mu\); otherwise the least common multiple of \(\mathfrak{o}\mu\) and \(\mathfrak{o}\nu\) would be \(=\mathfrak{o}\nu\), not \(=\mathfrak{p}\nu\). If we now choose (\Go{en-F76-s24}{§ 24}, 2°) the two numbers \(\varkappa\), \(\lambda\) so that \(\varkappa\mu=\lambda\nu\) and \(\varkappa^2\) is not divisible by \(\lambda\), then (\Go{en-F76-s19}{§ 19}) the ideal \(\varkappa\nu\mathfrak{p}\) will be the least common multiple of \(\varkappa(\mathfrak{o}\mu)=\mathfrak{o}\lambda\nu\) and \(\mathfrak{o}\varkappa\nu\). It follows (\Go{en-F76-s19}{§ 19}) that \(\varkappa\mathfrak{p}\) is the least common multiple of \(\mathfrak{o}\lambda\) and \(\mathfrak{o}\varkappa\); thus \(\mathfrak{p}\) is the divisor of the principal ideal \(\mathfrak{o}\lambda\) corresponding to the number \(\varkappa\). But \(\varkappa\) is not divisible by \(\mathfrak{p}\), since if it were, \(\varkappa^2\) would be divisible by \(\varkappa\mathfrak{p}\) and therefore also by \(\lambda\).

\NFolio{F77d}{221}2° Every prime ideal \(\mathfrak{p}\) can be made into a principal ideal by multiplying it by an ideal \(\mathfrak{d}\).

\emph{Proof.} --- Let \(\varkappa\) and \(\lambda\) have the same meaning as above, and let \(\mathfrak{d}\) be the greatest common divisor of \(\mathfrak{o}\lambda\) and \(\mathfrak{o}\varkappa\). We will prove that \(\mathfrak{p}\mathfrak{d}=\mathfrak{o}\lambda\). Indeed, every number of the ideal \(\mathfrak{d}\) has the form \(\delta=\varkappa\omega+\lambda\omega'\), where \(\omega\), \(\omega'\) are two numbers of \(\mathfrak{o}\). Thus if \(\varpi\) is any number of \(\mathfrak{p}\), we have \(\varpi\delta=\varkappa\varpi\omega+\lambda\varpi\omega'\equiv 0\Mod{\lambda}\), since \(\varkappa\mathfrak{p}\) and hence also \(\varkappa\varpi\) are divisible by \(\mathfrak{o}\lambda\); therefore \(\mathfrak{p}\mathfrak{d}\) is divisible by \(\mathfrak{o}\lambda\). Conversely, since \(\varkappa\) is not divisible by \(\mathfrak{p}\) and \(\mathfrak{o}\) is therefore the greatest common divisor of \(\mathfrak{o}\varkappa\) and \(\mathfrak{p}\), we can set the number \(1\), which is in \(\mathfrak{o}\), \(=\varkappa\omega+\varpi\), with \(\omega\) in \(\mathfrak{o}\) and \(\varpi\) in \(\mathfrak{p}\). We then have \(\lambda=\lambda.\varkappa\omega+\varpi.\lambda\equiv 0\Mod{\mathfrak{p}\mathfrak{d}}\), since the first factors \(\lambda\), \(\varpi\) belong to \(\mathfrak{p}\) and the second factors \(\varkappa\omega\), \(\lambda\) belong to \(\mathfrak{d}\). Thus each of the two ideals \(\mathfrak{p}\mathfrak{d}\) and \(\mathfrak{o}\lambda\) is divisible by the other, and consequently \(\mathfrak{p}\mathfrak{d}=\mathfrak{o}\lambda\).

\Right{Q. E. D.}
3° If the ideal \(\mathfrak{a}\) is divisible by the prime ideal \(\mathfrak{p}\), there is one and only one ideal \(\mathfrak{a}'\) such that \(\mathfrak{p}\mathfrak{a}'=\mathfrak{a}\), and we also have \(N(\mathfrak{a}')<N(\mathfrak{a})\).

\emph{Proof.} --- Let \(\mathfrak{p}\mathfrak{d}=\mathfrak{o}\lambda\), as before. Since \(\mathfrak{a}\) is divisible by \(\mathfrak{p}\), and hence \(\mathfrak{a}\mathfrak{d}\) by \(\mathfrak{p}\mathfrak{d}\) (\Go{en-F76-s22}{§ 22}, 2°), we have \(\mathfrak{a}\mathfrak{d}=\lambda\mathfrak{a}'\), where \(\mathfrak{a}'\) denotes an ideal (\Go{en-F76-s19}{§ 19}). Multiplying by \(\mathfrak{p}\) gives \(\lambda\mathfrak{a}=\lambda\mathfrak{p}\mathfrak{a}'\), and consequently \(\mathfrak{a}=\mathfrak{p}\mathfrak{a}'\). Now let \(\mathfrak{b}\) be an ideal that also satisfies the condition \(\mathfrak{p}\mathfrak{b}=\mathfrak{a}\). Multiplying the equality \(\mathfrak{p}\mathfrak{b}=\mathfrak{p}\mathfrak{a}'\) by \(\mathfrak{d}\), we must have \(\lambda\mathfrak{b}=\lambda\mathfrak{a}'\), so that \(\mathfrak{b}=\mathfrak{a}'\). There is also (\Go{en-F76-s21}{§ 21}, 4°) a number \(\eta\) such that \(\eta\mathfrak{p}\) is the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\). Now \(\eta\mathfrak{p}\) is divisible by \(\mathfrak{a}=\mathfrak{a}'\mathfrak{p}\), so on multiplying by \(\mathfrak{d}\) we find that \(\mathfrak{o}\eta\lambda\) is divisible by \(\lambda\mathfrak{a}'\), and hence that \(\eta\) is divisible by \(\mathfrak{a}'\). But \(\eta\) is certainly not divisible by \(\mathfrak{a}\), since otherwise it would be \(\mathfrak{o}\eta\), not \(\eta\mathfrak{p}\), that was the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\). Thus, since \(\eta\) is divisible by \(\mathfrak{a}'\) but not by \(\mathfrak{a}\), \(\mathfrak{a}'\) must be \emph{different} from \(\mathfrak{a}\), and therefore \(N(\mathfrak{a}')<N(\mathfrak{a})\), since \(\mathfrak{a}'\) is a divisor of \(\mathfrak{a}\).

\Right{Q. E. D.}
4° Every ideal \(\mathfrak{a}\) different from \(\mathfrak{o}\) is either itself a prime ideal or can be written as a product of prime ideals, and in only one way.

\NFolio{F77d}{222}\emph{Proof.} --- Since \(\mathfrak{a}\) is different from \(\mathfrak{o}\), there is (\Go{en-F76-s21}{§ 21}, 1°) a prime ideal \(\mathfrak{p}_1\) dividing \(\mathfrak{a}\), so that we can set (by 3°) \(\mathfrak{a}=\mathfrak{p}_1\mathfrak{a}_1\), where \(N(\mathfrak{a}_1)<N(\mathfrak{a})\). If \(\mathfrak{a}_1=\mathfrak{o}\), then \(\mathfrak{a}=\mathfrak{p}_1\) is a prime ideal. But if \(N(\mathfrak{a}_1)\) is \(>1\), and thus \(\mathfrak{a}_1\) is different from \(\mathfrak{o}\), we can likewise set \(\mathfrak{a}_1=\mathfrak{p}_2\mathfrak{a}_2\), where \(\mathfrak{p}_2\) is a prime ideal and \(N(\mathfrak{a}_2)<N(\mathfrak{a}_1)\). If \(N(\mathfrak{a}_2)\) is \(>1\), we can continue in the same way until, among the ideals \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\mathfrak{a}_3\), \(\ldots\), whose norms keep decreasing, we reach the ideal \(\mathfrak{o}=\mathfrak{a}_m\). This must happen after finitely many decompositions. We then have
\[\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_m,\]
written as a product of \(m\) prime ideals. If we now also have
\[\mathfrak{a}=\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_r,\]
with \(\mathfrak{q}_1\), \(\mathfrak{q}_2\), \(\ldots\), \(\mathfrak{q}_r\) likewise denoting prime ideals, then \(\mathfrak{q}_1\) is a divisor of the product \(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_m\), and therefore (\Go{en-F76-s22}{§ 22}, 3°) at least one of the factors, say \(\mathfrak{p}_1\), must be divisible by \(\mathfrak{q}_1\). Since \(\mathfrak{p}_1\) is divisible only by the two ideals \(\mathfrak{o}\) and \(\mathfrak{p}_1\), we must have \(\mathfrak{q}_1=\mathfrak{p}_1\), since \(\mathfrak{q}_1\) is different from \(\mathfrak{o}\). Thus we have
\[\mathfrak{p}_1(\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_m)=\mathfrak{p}_1(\mathfrak{q}_2\mathfrak{q}_3\ldots\mathfrak{q}_r),\]
from which (by 3°)
\[\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_m=\mathfrak{q}_2\mathfrak{q}_3\ldots\mathfrak{q}_r.\]
We can continue in the same way, just as in the theory of rational numbers\Fn{See Dirichlet’s \emph{Vorlesungen über Zahlentheorie}, § 8.}, and so we reach the result that every prime ideal occurring as a factor in one product occurs as a factor exactly as many times in the other.

\Right{Q. E. D.}
5° Every ideal \(\mathfrak{a}\) can be made into a principal ideal by multiplying it by an ideal \(\mathfrak{m}\).

\emph{Proof.} --- Indeed, let \(\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_m\). By 2° we can multiply the prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), \(\mathfrak{p}_m\) by \NFolio{F77d}{223}the corresponding ideals \(\mathfrak{d}_1\), \(\mathfrak{d}_2\), \(\ldots\), \(\mathfrak{d}_m\), and so make them into the principal ideals \(\mathfrak{p}_1\mathfrak{d}_1\), \(\mathfrak{p}_2\mathfrak{d}_2\), \(\ldots\), \(\mathfrak{p}_m\mathfrak{d}_m\). If we now set
\[\mathfrak{m}=\mathfrak{d}_1\mathfrak{d}_2\ldots\mathfrak{d}_m,\]
then \(\mathfrak{a}\mathfrak{m}=(\mathfrak{p}_1\mathfrak{d}_1)(\mathfrak{p}_2\mathfrak{d}_2)\ldots(\mathfrak{p}_m\mathfrak{d}_m)\) will be a product of principal ideals only, and therefore itself a principal ideal.

\Right{Q. E. D.}
6° If the ideal \(\mathfrak{c}\) is divisible by the ideal \(\mathfrak{a}\), there is one and only one ideal \(\mathfrak{b}\) satisfying the condition \(\mathfrak{a}\mathfrak{b}=\mathfrak{c}\). --- If the product \(\mathfrak{a}\mathfrak{b}\) is divisible by the product \(\mathfrak{a}\mathfrak{b}'\), then \(\mathfrak{b}\) is divisible by \(\mathfrak{b}'\); and from \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{b}'\) it follows that \(\mathfrak{b}=\mathfrak{b}'\).

\emph{Proof.} --- Choose the ideal \(\mathfrak{m}\) so that \(\mathfrak{a}\mathfrak{m}\) is a principal ideal \(\mathfrak{o}\mu\). If now \(\mathfrak{c}\) is divisible by \(\mathfrak{a}\), and hence \(\mathfrak{c}\mathfrak{m}\) is divisible by \(\mathfrak{a}\mathfrak{m}\) (\Go{en-F76-s22}{§ 22}, 2°), we can (\Go{en-F76-s19}{§ 19}) set \(\mathfrak{c}\mathfrak{m}=\mu\mathfrak{b}\), where \(\mathfrak{b}\) is an ideal. Multiplying by \(\mathfrak{a}\) gives \(\mu\mathfrak{c}=\mu\mathfrak{a}\mathfrak{b}\), so that \(\mathfrak{c}=\mathfrak{a}\mathfrak{b}\). --- Next let \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{b}'\) be arbitrary ideals and suppose that \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{a}\mathfrak{b}'\). Again, multiplying by \(\mathfrak{m}\) (\Go{en-F76-s22}{§ 22}, 2°) shows that \(\mu\mathfrak{b}\) is divisible by \(\mu\mathfrak{b}'\), and hence (\Go{en-F76-s19}{§ 19}) \(\mathfrak{b}\) is divisible by \(\mathfrak{b}'\). If, in addition, \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{b}'\), each of the two ideals \(\mathfrak{b}\), \(\mathfrak{b}'\) must be divisible by the other, that is, \(\mathfrak{b}=\mathfrak{b}'\).

\Right{Q. E. D.}
7° The norm of a product of ideals is equal to the product of the norms of the factors; \(N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\).

\emph{Proof.} --- First consider the case of a product \(\mathfrak{a}=\mathfrak{p}\mathfrak{a}'\) in which one factor \(\mathfrak{p}\) is a prime ideal. Since \(\mathfrak{a}\) is divisible by \(\mathfrak{p}\), there is (by 3°) a number \(\eta\) divisible by \(\mathfrak{a}'\) but not by \(\mathfrak{a}\), and \(\eta\mathfrak{p}\) is the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\). Thus we have (\Go{en-F76-s20}{§ 20}) \(N(\mathfrak{a})=N(\mathfrak{p})N(\mathfrak{d})\), where \(\mathfrak{d}\) is the greatest common divisor of the same ideals \(\mathfrak{a}\) and \(\mathfrak{o}\eta\). Since \(\mathfrak{a}\) and \(\mathfrak{o}\eta\) are divisible by \(\mathfrak{a}'\), \(\mathfrak{d}\) must also be divisible by \(\mathfrak{a}'\) (\Go{en-F76-s1}{§ 1}, 4°), and hence there is (by 6°) an ideal \(\mathfrak{n}\) satisfying the condition \(\mathfrak{n}\mathfrak{a}'=\mathfrak{d}\). Further, since \(\mathfrak{a}\) is divisible by \(\mathfrak{d}\) and consequently \(\mathfrak{p}\mathfrak{a}'\) by \(\mathfrak{n}\mathfrak{a}'\), the prime ideal \(\mathfrak{p}\) must (by 6°) be divisible by \(\mathfrak{n}\), and so we must have \(\mathfrak{n}=\mathfrak{p}\) or \(=\mathfrak{o}\). The first equality is impossible, for then we would have \(\mathfrak{d}=\mathfrak{p}\mathfrak{a}'=\mathfrak{a}\), and hence \(\eta\) would be divisible by \(\mathfrak{a}\), which it is not. We therefore have \(\mathfrak{n}=\mathfrak{o}\), so that \(\mathfrak{d}=\mathfrak{a}'\) and also \(N(\mathfrak{p}\mathfrak{a}')=N(\mathfrak{p})N(\mathfrak{a}')\). This proves the theorem in the \NFolio{F77d}{224}case under consideration. But the general theorem follows at once. For every ideal (other than \(\mathfrak{o}\)) has (by 4°) the form
\[\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_m,\]
where \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), \(\mathfrak{p}_m\) are prime ideals. It follows that
\[N(\mathfrak{a})=N(\mathfrak{p}_1)N(\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_m)=N(\mathfrak{p}_1)N(\mathfrak{p}_2)N(\mathfrak{p}_3\ldots\mathfrak{p}_m)=\ldots,\]
and hence also
\[N(\mathfrak{a})=N(\mathfrak{p}_1)N(\mathfrak{p}_2)\ldots N(\mathfrak{p}_m).\]
If we have in addition
\[\mathfrak{b}=\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_r,\]
with \(\mathfrak{q}_1\), \(\mathfrak{q}_2\), \(\ldots\), \(\mathfrak{q}_r\) again denoting prime ideals, we get
\[\mathfrak{a}\mathfrak{b}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_m\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_r,\]
and consequently
\[\begin{aligned} N(\mathfrak{b})&=N(\mathfrak{q}_1)N(\mathfrak{q}_2)\ldots N(\mathfrak{q}_r),\\ N(\mathfrak{a}\mathfrak{b})&=N(\mathfrak{p}_1)\ldots N(\mathfrak{p}_m)N(\mathfrak{q}_1)\ldots N(\mathfrak{q}_r). \end{aligned}\]
Thus we do indeed have
\[N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b}).\]

\Right{Q. E. D.}
8° An ideal \(\mathfrak{a}\) (or a number \(\alpha\)) is divisible by an ideal \(\mathfrak{d}\) (or a number \(\delta\)) if and only if every power of a prime ideal that divides \(\mathfrak{d}\) (or \(\delta\)) also divides \(\mathfrak{a}\) (or \(\alpha\)).

\emph{Proof.} --- If \(\mathfrak{p}\) is a prime ideal and \(\mathfrak{p}^m\) is a divisor of an ideal \(\mathfrak{d}\), we have (by 6°) \(\mathfrak{d}=\mathfrak{d}_1\mathfrak{p}^m\), where \(\mathfrak{d}_1\) denotes an ideal. If we decompose this last ideal into prime factors, then \(\mathfrak{d}\) too is written as a product of prime ideals, and among them the factor \(\mathfrak{p}\) occurs at least \(m\) times. Conversely, if the prime ideal \(\mathfrak{p}\) occurs at least \(m\) times as a factor in the decomposition of \(\mathfrak{d}\) into prime factors, then \(\mathfrak{d}\) is clearly divisible by \(\mathfrak{p}^m\). So if we suppose that every power of a prime ideal dividing \(\mathfrak{d}\) also divides an ideal \(\mathfrak{a}\), this amounts to saying that all the prime factors occurring in the decomposition of \(\mathfrak{d}\) \NFolio{F77d}{225}also occur at least as many times as factors in the decomposition of \(\mathfrak{a}\). Thus among the factors of \(\mathfrak{a}\) we have, to begin with, all the factors of \(\mathfrak{d}\), and if we denote the product of the remaining factors of \(\mathfrak{a}\) by \(\mathfrak{d}'\), we have \(\mathfrak{a}=\mathfrak{d}\mathfrak{d}'\), so that \(\mathfrak{a}\) is divisible by \(\mathfrak{d}\). The converse, that if \(\mathfrak{d}\) is a divisor of \(\mathfrak{a}\) then every power of a prime ideal dividing \(\mathfrak{d}\) also divides \(\mathfrak{a}\), is immediate.

\Right{Q. E. D.}
If we collect all the equal prime factors of an ideal \(\mathfrak{a}\) into powers, we find
\[\mathfrak{a}=\mathfrak{p}^a\mathfrak{q}^b\mathfrak{r}^c\ldots,\]
where \(\mathfrak{p}\), \(\mathfrak{q}\), \(\mathfrak{r}\), \(\ldots\) are all distinct prime ideals. By the theorems we have just proved, all divisors \(\mathfrak{d}\) of \(\mathfrak{a}\) are given by the formula
\[\mathfrak{d}=\mathfrak{p}^{a'}\mathfrak{q}^{b'}\mathfrak{r}^{c'}\ldots,\]
where the exponents \(a'\), \(b'\), \(c'\), \(\ldots\) satisfy the conditions
\[0\leqq a'\leqq a,\quad 0\leqq b'\leqq b,\quad 0\leqq c'\leqq c,\quad \ldots.\]
Since any two different combinations of the exponents \(a'\), \(b'\), \(c'\), \(\ldots\) give (by 4°) two different ideals \(\mathfrak{d}\), the total number of distinct divisors is \(=(a+1)(b+1)(c+1)\ldots\).

9° If \(\mathfrak{d}\) is the greatest common divisor of the two ideals \(\mathfrak{a}\), \(\mathfrak{b}\), we have
\[\mathfrak{a}=\mathfrak{d}\mathfrak{a}',\quad \mathfrak{b}=\mathfrak{d}\mathfrak{b}',\]
where \(\mathfrak{a}'\), \(\mathfrak{b}'\) denote two relatively prime ideals, and the least common multiple \(\mathfrak{m}\) of \(\mathfrak{a}\), \(\mathfrak{b}\) is \(=\mathfrak{d}\mathfrak{a}'\mathfrak{b}'=\mathfrak{a}\mathfrak{b}'=\mathfrak{b}\mathfrak{a}'\). Further, if \(\mathfrak{a}\mathfrak{e}\) is divisible by \(\mathfrak{b}\), then \(\mathfrak{e}\) is divisible by \(\mathfrak{b}'\).

We will leave it to the reader to find the proof of this proposition and the rules for deriving the ideals \(\mathfrak{m}\), \(\mathfrak{d}\) from the decompositions of \(\mathfrak{a}\), \(\mathfrak{b}\) into prime factors.

\Head{\SecMark{F76-s26}{§ 26. –- Congruences}§ 26. --- \emph{Congruences.}}
Now that we have established the laws of divisibility for ideals and consequently also for the \emph{numbers} contained in \(\mathfrak{o}\), we will add a few more remarks on congruences, important \NFolio{F77d}{226}for the theory of ideals. For the moment, however, we will be content merely to indicate the proofs.

1° Since \(\mathfrak{o}\) is the greatest common divisor of any two \emph{relatively prime} ideals \(\mathfrak{a}\), \(\mathfrak{b}\), and \(\mathfrak{a}\mathfrak{b}\) is their least common multiple, the system of the two congruences (\Go{en-F76-s2}{§ 2}, 5°)
\[\omega\equiv\varrho\Mod{\mathfrak{a}},\quad \omega\equiv\sigma\Mod{\mathfrak{b}},\]
where \(\varrho\), \(\sigma\) are two given numbers in \(\mathfrak{o}\), always has roots \(\omega\), and all these roots are of the form
\[\omega\equiv\tau\Mod{\mathfrak{a}\mathfrak{b}},\]
where \(\tau\) is the representative of a number class with respect to \(\mathfrak{a}\mathfrak{b}\), completely determined by the two numbers \(\varrho\) and \(\sigma\), or by their corresponding classes with respect to \(\mathfrak{a}\), \(\mathfrak{b}\). Conversely, every class \(\tau\Mod{\mathfrak{a}\mathfrak{b}}\) is determined in this way by one and only one combination \(\varrho\Mod{\mathfrak{a}}\), \(\sigma\Mod{\mathfrak{b}}\).

We will now say that the number \(\varrho\) is \emph{relatively prime to} the ideal \(\mathfrak{a}\) when \(\mathfrak{o}\varrho\) and \(\mathfrak{a}\) are relatively prime ideals, and we will denote by \(\psi(\mathfrak{a})\) the number of all mutually incongruent numbers modulo \(\mathfrak{a}\) that are relatively prime to \(\mathfrak{a}\). From this we easily derive, for two relatively prime ideals \(\mathfrak{a}\), \(\mathfrak{b}\), the theorem
\[\psi(\mathfrak{a}\mathfrak{b})=\psi(\mathfrak{a})\psi(\mathfrak{b});\]
for \(\tau\) is relatively prime to \(\mathfrak{a}\mathfrak{b}\) if and only if \(\varrho\) is relatively prime to \(\mathfrak{a}\) and \(\sigma\) is relatively prime to \(\mathfrak{b}\). So we need to determine the function \(\psi(\mathfrak{a})\) only in the case where \(\mathfrak{a}\) is a power \(\mathfrak{p}^m\) of the prime ideal \(\mathfrak{p}\). In the case \(m>0\), the number of all mutually incongruent numbers modulo \(\mathfrak{p}^m\) is equal to
\[N(\mathfrak{p}^m)=[N(\mathfrak{p})]^m=(\mathfrak{o},\mathfrak{p}^m)=(\mathfrak{o},\mathfrak{p})(\mathfrak{p},\mathfrak{p}^m)=(\mathfrak{p},\mathfrak{p}^m)N(\mathfrak{p}).\]
From this we must subtract the number of all those that are not relatively prime to \(\mathfrak{p}^m\) and hence are divisible by \(\mathfrak{p}\). Since this \NFolio{F77d}{227}number is equal to
\[(\mathfrak{p},\mathfrak{p}^m)=[N(\mathfrak{p})]^{m-1},\]
we get
\[\psi(\mathfrak{p}^m)=[N(\mathfrak{p})]^m-[N(\mathfrak{p})]^{m-1}=N(\mathfrak{p}^m)\left(1-\frac{1}{N(\mathfrak{p})}\right),\]
from which the preceding theorem gives at once
\[\psi(\mathfrak{a})=N(\mathfrak{a})\prod\left(1-\frac{1}{N(\mathfrak{p})}\right),\]
where the product sign \(\prod\) extends over all the distinct prime ideals \(\mathfrak{p}\) that divide the ideal \(\mathfrak{a}\). Since we have in addition
\[\psi(\mathfrak{o})=1,\]
we also conclude, just as in the theory of rational numbers\Fn{\emph{See} Dirichlet, \emph{Vorlesungen über Zahlentheorie}, § 14.}, the theorem
\[\sum\psi(\mathfrak{a}')=N(\mathfrak{a}),\]
where the summation sign extends over all ideals \(\mathfrak{a}'\) that are divisors of \(\mathfrak{a}\).

2° If \(\mathfrak{d}\) is the greatest common divisor of the ideals \(\mathfrak{a}\) and \(\mathfrak{o}\eta\), we have \(\mathfrak{a}=\mathfrak{d}\mathfrak{a}'\), and \(\eta\mathfrak{a}'\) is (\Go{en-F76-s25}{§ 25}, 9°) the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\), that is, \(\mathfrak{a}'\) is the divisor of \(\mathfrak{a}\) corresponding to the number \(\eta\) (\Go{en-F76-s19}{§ 19}). Conversely, if \(\eta\mathfrak{a}'\) is the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\), we have \(\mathfrak{a}=\mathfrak{d}\mathfrak{a}'\), where \(\mathfrak{d}\) is the greatest common divisor of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\). It is clear also that the complementary factors \(\mathfrak{d}\) and \(\mathfrak{a}'\) of the ideal \(\mathfrak{a}\) remain the same for all numbers \(\eta\) congruent to one another modulo \(\mathfrak{a}\). Clearly they will also remain the same if we replace \(\eta\) by a number \(\eta'\equiv\eta\omega\Mod{\mathfrak{a}}\), where \(\omega\) denotes a number relatively prime to \(\mathfrak{a}'\). Conversely, if the greatest common divisor \(\mathfrak{d}\) of \(\mathfrak{a}\), \(\mathfrak{o}\eta\) is also the greatest common divisor of \(\mathfrak{a}\), \(\mathfrak{o}\eta'\), it follows that
\[\eta'\equiv\eta\omega,\quad \eta\equiv\eta'\omega'\Mod{\mathfrak{a}},\]
from which we get
\[\eta\omega\omega'\equiv\eta\Mod{\mathfrak{a}},\quad \omega\omega'\equiv1\Mod{\mathfrak{a}'},\]
\NFolio{F77d}{228}and consequently \(\omega\) is relatively prime to \(\mathfrak{a}'\). Thus the number of all mutually incongruent numbers \(\eta\) modulo \(\mathfrak{a}\) to which the same divisor \(\mathfrak{a}'\) of \(\mathfrak{a}\) corresponds is \(=\psi(\mathfrak{a}')\). But we must be careful here: we have assumed that at least one such number \(\eta\) exists. So, given any divisor \(\mathfrak{a}'\) of the ideal \(\mathfrak{a}\), all we can say so far is that the number \(\chi(\mathfrak{a}')\) of all mutually incongruent numbers \(\eta\) modulo \(\mathfrak{a}\) to which the same divisor \(\mathfrak{a}'\) corresponds is equal to \(\psi(\mathfrak{a}')\) or to zero. To decide between these alternatives, let us consider \emph{all} the mutually incongruent numbers modulo \(\mathfrak{a}\), of which there are \(N(\mathfrak{a})\), and sort them according to their corresponding divisors \(\mathfrak{a}'\) into groups of \(\chi(\mathfrak{a}')\) numbers each. We must have
\[\sum\chi(\mathfrak{a}')=N(\mathfrak{a}),\]
with the sum extending over all divisors \(\mathfrak{a}'\) of \(\mathfrak{a}\). Now since we also have (1°)
\[\sum\psi(\mathfrak{a}')=N(\mathfrak{a}),\]
it follows at once that \(\chi(\mathfrak{a}')\) is never \(=0\), but always \(=\psi(\mathfrak{a}')\). This proves the following very important theorem:

“If \(\mathfrak{d}\) and \(\mathfrak{a}'\) are any two ideals, we can always multiply \(\mathfrak{d}\) by an ideal \(\mathfrak{b}'\) relatively prime to \(\mathfrak{a}'\) and so make it into a principal ideal \(\mathfrak{d}\mathfrak{b}'=\mathfrak{o}\eta\).”

For if we set \(\mathfrak{d}\mathfrak{a}'=\mathfrak{a}\), then, since \(\psi(\mathfrak{a}')\) is different from zero, there is always a number \(\eta\) to which the divisor \(\mathfrak{a}'\) of \(\mathfrak{a}\) corresponds, so that \(\mathfrak{d}\) is the greatest common divisor of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\). If we then set \(\mathfrak{o}\eta=\mathfrak{d}\mathfrak{b}'\), \(\mathfrak{b}'\) is an ideal relatively prime to \(\mathfrak{a}'\).

\Right{Q. E. D.}
3° Since every product \(\varrho\varrho'\) of numbers \(\varrho\), \(\varrho'\) relatively prime to an ideal \(\mathfrak{a}\) is likewise relatively prime to \(\mathfrak{a}\), and since, as \(\varrho\) stays fixed and \(\varrho'\) varies, \(\varrho\varrho'\) runs through a system of \(\psi(\mathfrak{a})\) mutually incongruent numbers \(\Mod{\mathfrak{a}}\), we deduce by the familiar method\Fn{\emph{See} Dirichlet, \emph{Vorlesungen über Zahlentheorie}, § 19.}, for every value of the number \(\varrho\), the congruence
\[\varrho^{\psi(\mathfrak{a})}\equiv1\Mod{\mathfrak{a}},\]
\NFolio{F77d}{229}which contains the fullest generalization of a celebrated theorem of Fermat. For a prime ideal \(\mathfrak{p}\) we easily conclude that \emph{every} number \(\omega\) of the domain \(\mathfrak{o}\) satisfies the congruence
\[\omega^{N(\mathfrak{p})}\equiv\omega\Mod{\mathfrak{p}},\]
that is, the congruence
\[\omega^{p^f}\equiv\omega\Mod{\mathfrak{p}},\]
where \(p\) is the positive rational prime divisible by \(\mathfrak{p}\) and \(f\) is the degree of the prime ideal \(\mathfrak{p}\) (\Go{en-F76-s21}{§ 21}, 3°). This theorem is as important for the theory of the domain \(\mathfrak{o}\) as Fermat’s theorem is for the theory of rational numbers. We will at least try to show this in the following remarks, since space does not allow us to pursue the general theory any further.

If the coefficients of the polynomial \(F(x)\) of degree \(m\) are in \(\mathfrak{o}\), and if the coefficient of the highest term is not divisible by the prime ideal \(\mathfrak{p}\), we deduce by the familiar argument\Fn{\emph{See} Dirichlet, \emph{Vorlesungen über Zahlentheorie}, § 26.} that the congruence \(F(\omega)\equiv0\Mod{\mathfrak{p}}\) cannot have more than \(m\) mutually incongruent roots. This proposition, together with the preceding theorem, leads to a complete theory of binomial congruences with modulus \(\mathfrak{p}\); among other things it gives the existence of \emph{primitive roots} of the prime ideal \(\mathfrak{p}\), by which we mean numbers \(\gamma\) whose powers
\[1,\gamma,\gamma^2,\ldots,\gamma^{N(\mathfrak{p})-2}\]
are all incongruent to one another. In general, the theory of higher congruences with rational coefficients applies in full to functions \(F(x)\) whose coefficients are numbers of the domain \(\mathfrak{o}\).

But we can already see a close connection between the theory of ideals and the theory of higher congruences restricted to the case of \emph{rational} coefficients, which we owe to \NFolio{F77d}{230}the work of Gauss, Galois, Schönemann, and Serret\Fn{\emph{See} my memoir: \emph{Abriss einer Theorie der höheren Congruenzen in Bezug auf einen reellen Primzahl-Modulus.} (\emph{Journal de Crelle}, vol. 54.)}. Since all ideals are made up of prime ideals, and each prime ideal \(\mathfrak{p}\) divides a definite rational prime \(p\), we will gain a complete view of all ideals of the domain \(\mathfrak{o}\) by decomposing all ideals of the form \(\mathfrak{o}p\) into their prime factors. The theory of congruences gives a method that suffices in a great many cases. Indeed, let \(\theta\) be an integer of the field \(\Omega\), and let
\[\Delta(1,\theta,\theta^2,\ldots,\theta^{n-1})=k^2\Delta(\Omega);\]
\emph{if \(p\) does not divide \(k\)}, we can find the decomposition of \(\mathfrak{o}p\) into prime ideals as follows. If \(f(t)\) is the polynomial of the \(n\)th degree in the variable \(t\) that vanishes for \(t=\theta\), we can set
\[f(t)\equiv P_1(t)^{a_1}P_2(t)^{a_2}\ldots P_e(t)^{a_e}\Mod{p},\]
where \(P_1(t)\), \(P_2(t)\), \(\ldots\), \(P_e(t)\) are distinct prime functions of degrees \(f_1\), \(f_2\), \(\ldots\), \(f_e\), respectively, and then we certainly have
\[\mathfrak{o}p=\mathfrak{p}_1^{a_1}\mathfrak{p}_2^{a_2}\ldots\mathfrak{p}_e^{a_e},\]
where \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), \(\mathfrak{p}_e\) are distinct prime ideals of degrees \(f_1\), \(f_2\), \(\ldots\), \(f_e\), respectively. From this we easily derive the following extremely important theorem:

“The rational prime \(p\) divides the fundamental number \(\Delta(\Omega)\) of the field \(\Omega\) if and only if \(p\) is divisible by the square of a prime ideal.”

This theorem is still true, though much harder to prove, when the numbers \(k\) corresponding to all possible numbers \(\theta\) are all divisible by \(p\). Such cases do in fact occur\Fn{See the \emph{Göttingische gelehrte Anzeigen} of September 20, 1871, p. 1490.}, and this is one of the reasons that led me to base the theory of ideals not on the theory of higher congruences, but on entirely new principles that are \NFolio{F77d}{231}at the same time much simpler and better suited to the true nature of the subject.

\Head{\SecMark{F76-s27}{§ 27. –- Examples from the Division of the Circle}§ 27. --- \emph{Examples from the Division of the Circle.}}
Through the general theory of ideals, whose foundations I have developed in what precedes, the phenomena of divisibility of numbers in any domain \(\mathfrak{o}\) consisting of all the integers of a field \(\Omega\) of finite degree have been brought back to the same fixed laws that prevail in the old theory of rational numbers. A mathematician who thinks of the infinite variety of these fields \(\Omega\), each with its own special theory of numbers, will surely take satisfaction in seeing the unity or identity of the general laws that these different theories obey without exception. But it is not only a matter of aesthetic or purely theoretical interest; it is also a matter of the greatest practical interest. For the certainty that these general laws really do exist makes it very much easier to prove and to discover the special phenomena that occur in a particular field \(\Omega\). To establish this truth in its full extent would, it is true, require us to develop the general theory of ideals much further than we could here, and in particular to combine it with Galois’s algebraic principles. But I will at least try to show, with the simple example that first led Kummer to introduce his ideal numbers, that the very first elements of the general theory, set out above, already lead to the goal with the greatest ease.

Let \(m\) be a positive rational \emph{prime number}, and let \(\Omega\) be the field of the \(n\)th degree that arises, in the way indicated above (\Go{en-F76-s15}{§ 15}), from a primitive root \(\theta\) of the equation \(\theta^m=1\), that is, from a root of the equation
\[f(\theta)=\theta^{m-1}+\theta^{m-2}+\ldots+\theta^2+\theta+1=0.\]
Since the coefficients are rational, we always have \(n\leqq m-1\). Since, further, \(\theta\), \(\theta^2\), \(\ldots\), \(\theta^{m-1}\) are all the roots of this equation, we have, with \(t\) denoting a variable,
\[f(t)=\frac{t^m-1}{t-1}=(t-\theta)(t-\theta^2)\ldots(t-\theta^{m-1}),\]
and hence, \NFolio{F77d}{232}\[m=(1-\theta)(1-\theta^2)\ldots(1-\theta^{m-1}).\]
The \(m-1\) factors on the right are integers and are associated with one another. For if \(r\) denotes one of the numbers \(1\), \(2\), \(\ldots\), \(m-1\), then
\[\frac{1-\theta^r}{1-\theta}=1+\theta+\theta^2+\ldots+\theta^{r-1}\]
is an integer, and if \(s\) is positive and chosen so that \(rs\equiv1\Mod{m}\), then
\[\frac{1-\theta}{1-\theta^r}=\frac{1-\theta^{rs}}{1-\theta^r}=1+\theta^r+\theta^{2r}+\ldots+\theta^{(s-1)r}\]
is also an integer. So if, for brevity, we set
\[1-\theta=\mu,\]
we get
\[m=\varepsilon\mu^{m-1},\]
where \(\varepsilon\) denotes a unit of the field \(\Omega\), and hence, on forming the norm,
\[m^n=[N(\mu)]^{m-1}.\]
Now since \(m\) is a prime number, \(N(\mu)\) must be a power of \(m\). If we set \(N(\mu)=m^e\), it follows that \(n=e(m-1)\), and since, as we noted above, \(n\) is always \(\leqq m-1\), we conclude that \(e=1\) and \(n=m-1=\varphi(m)\). The preceding equation \(f(\theta)=0\) is therefore \emph{irreducible}; the numbers \(\theta\), \(\theta^2\), \(\ldots\), \(\theta^{m-1}\) are conjugate, and to these numbers correspond \(m-1\) permutations that take the normal field \(\Omega\) into itself. At the same time we have
\[N(\mu)=m,\quad \mathfrak{o}m=\mathfrak{o}\mu^{m-1}.\]

The principal ideal \(\mathfrak{o}\mu\) is a \emph{prime ideal}. Indeed, if we had \(\mathfrak{o}\mu=\mathfrak{a}\mathfrak{b}\), where \(\mathfrak{a}\) and \(\mathfrak{b}\) are two ideals different from \(\mathfrak{o}\), it would follow that \(m=N(\mathfrak{a})N(\mathfrak{b})\). Since \(m\) is a prime number, we would have to have, for example, \(N(\mathfrak{a})=m\), \(N(\mathfrak{b})=1\), whence \(\mathfrak{b}=\mathfrak{o}\), contrary to the hypothesis. At the same time (\Go{en-F76-s21}{§ 21}, 3°), \(m\) is the smallest rational number divisible by \(\mu\); the numbers \(0\), \(1\), \(2\), \(\ldots\), \(m-1\) form a complete system of incongruent numbers with respect to \NFolio{F77d}{233}the modulus \(\mu\). It also follows that a number of the form
\[\omega=k_0+k_1\mu+k_2\mu^2+\ldots+k_{m-2}\mu^{m-2},\]
where \(k_0\), \(k_1\), \(k_2\), \(\ldots\), \(k_{m-2}\) denote integers, is divisible by \(m\), and consequently by \(\mu^{m-1}\), only if all the numbers \(k_0\), \(k_1\), \(\ldots\), \(k_{m-2}\) are divisible by \(m\). For since \(\omega\) must also be divisible by \(\mu\), \(k_0\) must be divisible by \(\mu\) and hence also by \(m\). Next \(\omega-k_0\) must be divisible by \(m\) and hence also by \(\mu^2\), from which we likewise conclude that \(k_1\) must be divisible by \(\mu\) and hence also by \(m\). Continuing in this way, we conclude that the remaining numbers \(k_2\), \(k_3\), \(\ldots\), \(k_{m-2}\) are divisible by \(m\).

With this result it is easy to prove that the \(m-1\) numbers \(1\), \(\theta\), \(\theta^2\), \(\ldots\), \(\theta^{m-2}\) form a basis of the domain \(\mathfrak{o}\) of all integers of the field \(\Omega\). Since we have
\[t^m-1=(t-1)f(t),\quad m\theta^{m-1}=(\theta-1)f'(\theta),\]
it follows, setting aside the uninteresting case \(m=2\), that
\[N[f'(\theta)]=m^{m-2},\]
because \(N(\theta)=1\) and \(N(\theta-1)=m\). From this it follows (\Go{en-F76-s17}{§ 17}) that
\[\Delta(1,\theta,\theta^2,\ldots,\theta^{m-2})=(-1)^{\frac{m-1}{2}}m^{m-2}.\]
Since, further, \(\mu=1-\theta\), \(\theta=1-\mu\), it is clear that the two modules \([1,\penalty300 \theta,\penalty300 \ldots,\penalty300 \theta^{m-2}]\) and \([1,\penalty300 \mu,\penalty300 \ldots,\penalty300 \mu^{m-2}]\) are identical. It follows [\Go{en-F76-s4}{§ 4}, 3°, and \Go{en-F76-s17}{§ 17}, (5)] that we also have
\[\Delta(1,\mu,\mu^2,\ldots,\mu^{m-2})=(-1)^{\frac{m-1}{2}}m^{m-2}.\]
Since the numbers \(1\), \(\mu\), \(\mu^2\), \(\ldots\), \(\mu^{m-2}\) are independent of one another, any number of the field \(\Omega\) can now be written in the form
\[\frac{k_0+k_1\mu+k_2\mu^2+\ldots+k_{m-2}\mu^{m-2}}{k}=\frac{\omega}{k},\]
where \(k\), \(k_0\), \(k_1\), \(k_2\), \(\ldots\), \(k_{m-2}\) denote rational integers \emph{with no common divisor}. For this number to be an integer, that is, for \(\omega\) to be divisible by \(k\), it is necessary (\Go{en-F76-s18}{§ 18}) that \(k^2\) divide the \NFolio{F77d}{234}discriminant of the basis \(1\), \(\mu\), \(\mu^2\), \(\ldots\), \(\mu^{m-2}\), and consequently \(k\) can have no prime factor other than the number \(m\). Since, further, we proved above that \(\omega\) can be divisible by \(m\) only if the numbers \(k_0\), \(k_1\), \(\ldots\), \(k_{m-2}\) are all divisible by \(m\), \(k\) cannot be divisible by \(m\) either. We must therefore have \(k=\pm1\); thus all integers of the field are of the form
\[\omega=k_0+k_1\mu+k_2\mu^2+\ldots+k_{m-2}\mu^{m-2},\]
and consequently we have
\[\mathfrak{o}=[1,\mu,\ldots,\mu^{m-2}]=[1,\theta,\ldots,\theta^{m-2}],\]
or again, since \(1+\theta+\theta^2+\ldots+\theta^{m-2}+\theta^{m-1}=0\),
\[\mathfrak{o}=[\theta,\theta^2,\ldots,\theta^{m-1}],\quad \Delta(\Omega)=(-1)^{\frac{m-1}{2}}m^{m-2}.\]

Now let \(\mathfrak{p}\) be any prime ideal different from \(\mathfrak{o}\mu\). The positive rational prime \(p\) divisible by \(\mathfrak{p}\) is different from \(m\), and we have
\[N(\mathfrak{p})=p^f,\]
where \(f\) denotes the degree of the prime ideal \(\mathfrak{p}\). Two powers \(\theta^r\), \(\theta^s\) are congruent with respect to such a prime ideal \(\mathfrak{p}\) only if they are equal, that is, only if \(r\equiv s\Mod{m}\). For otherwise we have \(\theta^r-\theta^s=\theta^r(1-\theta^{s-r})=\varepsilon\mu\), where \(\varepsilon\) denotes a unit, and hence \(\theta^r\) cannot be \(\equiv\theta^s\Mod{\mathfrak{p}}\). Now since (\Go{en-F76-s26}{§ 26}, 3°)
\[\theta^{N(\mathfrak{p})}\equiv\theta\Mod{\mathfrak{p}},\]
it follows that
\[p^f\equiv1\Mod{m}.\]
Let \(a\) be the divisor of \(\varphi(m)=m-1\) to which the number \(p\) \emph{belongs} with respect to the modulus \(m\), that is, let \(a\) be the smallest positive exponent for which
\[p^a\equiv1\Mod{m}.\]
As we know, \(f\) must be divisible by \(a\), so that \(f\geqq a\). Now all integers of the field \(\Omega\) are of the form
\[\omega=F(\theta)=x_1\theta+x_2\theta^2+\ldots+x_{m-1}\theta^{m-1},\]
\NFolio{F77d}{235}where \(x_1\), \(x_2\), \(\ldots\), \(x_{m-1}\) denote rational integers, and it follows from familiar theorems true for every prime number \(p\) that
\[\omega^p\equiv F(\theta^p),\quad \omega^{p^r}\equiv F(\theta^{p^r})\Mod{p},\]
and consequently
\[\omega^{p^a}\equiv\omega\Mod{p}.\]
We conclude first that the ideal \(\mathfrak{o}p\) is a product of prime ideals that are all \emph{distinct from one another}. For if we had \(\mathfrak{o}p=\mathfrak{p}^2\mathfrak{q}\), there would be a number \(\omega\) divisible by \(\mathfrak{p}\mathfrak{q}\) but not by \(p\). Then \(\omega^2\), and hence also \(\omega^{p^a}\), would be divisible by \(\mathfrak{p}^2\mathfrak{q}^2=p\mathfrak{q}\) and thus also by \(p\), contradicting the preceding congruence. Since, further, \(p\) is divisible by \(\mathfrak{p}\), \emph{every} integer \(\omega\) of the field \(\Omega\) satisfies the congruence
\[\omega^{p^a}\equiv\omega\Mod{\mathfrak{p}}.\]
The number of its mutually incongruent roots \(\omega\) is thus \(=N(\mathfrak{p})=p^f\), and since its degree is \(=p^a\), we must have \(p^f\) no greater than \(p^a\), and hence \(f\leqq a\). But we have already proved above that \(f\) is \(\geqq a\); consequently \(f=a\). We thus reach the following result, which is the main theorem of Kummer’s theory\Fn{Kummer’s investigations are in the \emph{Journal de Crelle}, vol. 35, in the \emph{Journal de Liouville}, vol. XVI, and in the \emph{Mémoires de l’Académie de Berlin} for the year 1856.}:

“If the prime number \(p\), different from \(m\), belongs with respect to the modulus \(m\) to the exponent \(f\), which is always a divisor of \(\varphi(m)=ef\), we have
\[\mathfrak{o}p=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e,\]
where \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), \(\mathfrak{p}_e\) are distinct prime ideals of degree \(f\).”

Everything else follows easily. We can treat the general case, where \(m\) is any composite number, in much the same way. The degree of the normal field \(\Omega\) is always equal to the number \(\varphi(m)\) of those among the numbers \(1\), \(2\), \(3\), \(\ldots\), \(m\) that are relatively prime to \(m\). The preceding law remains unchanged, and finding the prime ideals that divide \(m\) presents no difficulty either.

\NFolio{F77d}{236}Some very general investigations, which I will publish shortly, show that as soon as the ideals of a normal field \(\Omega\) are known, we can immediately specify the ideals of any \emph{divisor} of \(\Omega\) as well, that is, of any field \(H\) all of whose numbers are contained in \(\Omega\). In this way we will know, for example, the ideals of \emph{all} fields \(H\) that arise from the division of the circle. To give a more precise idea of the scope of these investigations, I will take the liberty of pointing out the following case.

Let \(m\) again be a prime number, so that \(\varphi(m)=m-1\), and let \(e\) be any divisor of \(m-1=ef\). In the theory of rational numbers, the congruence
\[h^f\equiv1\Mod{m}\]
has exactly \(f\) mutually incongruent roots \(h\), which are closed under multiplication and in this sense form a \emph{group}. If \(\theta\) is again a primitive root of the equation \(\theta^m=1\), and \(\Omega\) is the corresponding field of degree \(m-1\), all numbers \(F(\theta)\) in this field satisfying the conditions \(F(\theta)=F(\theta^h)\) form a field \(H\) of degree \(e\). The \(e\) conjugate \emph{periods}\Fn{\emph{Disquisitiones arithmeticæ}, art. 343.} \(\eta_1\), \(\eta_2\), \(\ldots\), \(\eta_e\), each made up of \(f\) terms and one of which is
\[\eta=\sum\theta^h,\]
form a basis of the domain \(\mathfrak{e}\) consisting of all the integers in \(H\). With the help of the general investigations I have just mentioned (or directly, by reasoning like that used above in the case \(e=m-1\)), we now find the prime ideals belonging to this divisor \(H\) of the normal field \(\Omega\) as follows. If we set
\[\varrho=\prod(1-\theta^h),\]
then \(\varrho\) is an integer of the field \(H\), \(m\) is associated with \(\varrho^e\), and \(\mathfrak{e}\varrho\) is a prime ideal. If, further, \(p\) is a rational prime different from \(m\), and \(p^f\) belongs to the exponent \(f'\) with respect to \(m\), then \(f'\) is necessarily a divisor of \(e=e'f'\), and the principal \NFolio{F77d}{237}ideal \(\mathfrak{e}p\) is the product of \(e'\) distinct prime ideals of degree \(f'\). In the case \(e=m-1\), \(f=1\), \(H\) is identical with \(\Omega\), and we recover the result proved above. Let us now look more closely at the case \(e=2\), \(f=\frac{m-1}{2}\).

In this case, the \(f\) numbers \(h\) are the quadratic residues modulo \(m\). If \(k\) ranges over the collection of quadratic nonresidues, the two conjugate periods
\[\eta=\sum\theta^h,\quad \eta'=\sum\theta^k\]
form a basis of the domain \(\mathfrak{e}\) consisting of all the integers in the quadratic field \(H\). Its discriminant is therefore
\[\Delta(H)=\begin{vmatrix}\eta&\eta'\\\eta'&\eta\end{vmatrix}^2=(\eta-\eta')^2,\]
since \(\eta+\eta'=-1\). The number \(m\) is associated with the square of the number \(\varrho=\prod(1-\theta^h)\), and \(\mathfrak{e}\varrho\) is a prime ideal. Further, \(\mathfrak{e}p\) is the product of two distinct prime ideals of the first degree, or else \(\mathfrak{e}p\) is a prime ideal of the second degree, according as
\[p^{\frac{m-1}{2}}\equiv+1\text{ or }\equiv-1\Mod{m},\]
that is, in Legendre’s notation, according as
\[\left(\frac{p}{m}\right)=+1\text{ or }=-1.\]

But we can study all quadratic fields directly, without resorting to the division of the circle, and we have already (\Go{en-F76-s18}{§ 18}) determined the discriminant \(D'\) of such a field \(H\). We can just as easily deduce from \(D'\) the prime ideals\Fn{\emph{See} Dirichlet, \emph{Vorlesungen über Zahlentheorie}, \Go{en-V71-s168}{§ 168}.} belonging to the field \(H\): if the rational prime \(p\) divides \(D'\), the principal ideal \(\mathfrak{e}p\) corresponding to it is the square of a prime ideal. But if \(p\) does not divide \(D'\) and \(p\) is odd, then \(\mathfrak{e}p\) is the product of two distinct prime ideals of the first degree, or else a \NFolio{F77d}{238}prime ideal of the second degree, according as
\[\left(\frac{D'}{p}\right)=+1\text{ or }=-1;\]
if, further, \(D'\) is odd and hence \(\equiv1\Mod{4}\), then \(\mathfrak{e}(2)\) is the product of two prime ideals of the first degree, or else a prime ideal of the second degree, according as
\[D'\equiv1\text{ or }\equiv5\Mod{8}.\]

Comparing these laws, true for all quadratic fields, with the result we deduced from the division of the circle for the particular field \(H\) above, we see first that \(D'\) must be divisible by \(m\), but by no other prime number, and hence (\Go{en-F76-s18}{§ 18}) we must have
\[\Delta(H)=D'=(-1)^{\frac{m-1}{2}}m.\]
In this way we deduce from entirely general principles, without any calculation, the familiar result
\[(\eta-\eta')^2=(-1)^{\frac{m-1}{2}}m,\]
which in the division of the circle is proved by actually forming the square of \(\eta-\eta'\)\Fn{\emph{Disquisitiones arithmeticæ}, art. 356.}. Pursuing this comparison, we are led also to the theorem
\[\left(\frac{p}{m}\right)=\left(\frac{\pm m}{p}\right),\]
where \(\pm m\) is \(\equiv1\Mod{4}\), and to the theorem
\[\left(\frac{2}{m}\right)=(-1)^{\frac{m^2-1}{8}}.\]
This proof of the law of reciprocity, which at the same time determines the quadratic character of the number \(-1\), agrees in substance with Gauss’s celebrated sixth proof\Fn{\emph{Theorematis fundamentalis in doctrina de residuis quadraticis demonstrationes et ampliationes novæ}; 1817.}, later reproduced in very different forms by Jacobi, \NFolio{F77d}{239}Eisenstein, and others. And I will point out expressly that it was by reflecting on the heart of this proof and of the analogous proofs of the law of cubic and biquadratic reciprocity that I was led to the general investigations I mentioned above and will publish shortly.

As a last example we will consider the case \(m=4\). Then \(\theta=i=\sqrt{-1}\), and the integers of the quadratic field \(\Omega\) are the complex integers first introduced by Gauss, of the form
\[\omega=x+yi,\]
where \(x\), \(y\) denote rational integers (\Go{en-F76-s6}{§ 6}); the discriminant of this field is
\[\begin{vmatrix}1&i\\1&-i\end{vmatrix}^2=-4.\]
The number \(2=i(1-i)^2\) is associated with the square of the prime number \(1-i\). If \(p\) is a positive odd rational prime, we have
\[i^p=(-1)^{\frac{p-1}{2}}i,\]
and hence
\[\omega^p=(x+yi)^p\equiv x+(-1)^{\frac{p-1}{2}}yi\Mod{p}.\]
If now \(p\equiv1\Mod{4}\), every integer \(\omega\) satisfies the congruence
\[\omega^p\equiv\omega\Mod{p},\]
from which it follows at once that \(\mathfrak{o}p\) is the product of two distinct prime ideals of the first degree. But if \(p\equiv3\Mod{4}\), we get
\[\omega^p\equiv\omega',\quad \omega^{p^2}\equiv\omega\Mod{p},\]
where \(\omega'\) denotes the number conjugate to \(\omega\), and we easily conclude that \(\mathfrak{o}p\) is a prime ideal of the second degree. Now every ideal \(\mathfrak{a}\) of this field must be a principal ideal. Indeed, if \(\alpha_0\) is one of the numbers of the ideal \(\mathfrak{a}\) whose norms have the \emph{least} positive value, every number \(\alpha\) of the ideal \(\mathfrak{a}\) is divisible by \(\alpha_0\). For we can \NFolio{F77d}{240}(\Go{en-F76-s6}{§ 6}) choose the integer \(\omega\) so that
\[N(\alpha-\omega\alpha_0)<N(\alpha_0),\]
and since the numbers \(\alpha\), \(\alpha_0\), and therefore also \(\alpha-\omega\alpha_0\) belong to the ideal \(\mathfrak{a}\), we must have \(N(\alpha-\omega\alpha_0)=0\), so that \(\alpha=\omega\alpha_0\), and consequently \(\mathfrak{a}=\mathfrak{o}\alpha_0\).

\Right{Q. E. D.}
Now since, when \(p\) is a rational prime and \(\equiv1\Mod{4}\), \(\mathfrak{o}p\) is the product of two prime ideals of the first degree, it follows that
\[p=N(\alpha_0)=N(a+bi)=a^2+b^2,\]
which is Fermat’s celebrated theorem.

\Head{\SecMark{F76-s28}{§ 28. –- Classes of Ideals}§ 28. --- \emph{Classes of Ideals.}}
Let us now return to an arbitrary field \(\Omega\) of degree \(n\) and establish how its ideals are divided into \emph{classes}. This division rests first on the theorem (\Go{en-F76-s25}{§ 25}, 5°) that every ideal \(\mathfrak{a}\) can be made into a principal ideal by multiplying it by an ideal \(\mathfrak{m}\), and on the following definition: Two ideals \(\mathfrak{a}\), \(\mathfrak{a}'\) are said to be \emph{equivalent} if multiplying them by one and the same ideal \(\mathfrak{m}\) makes them into principal ideals \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\), \(\mathfrak{a}'\mathfrak{m}=\mathfrak{o}\mu'\). Then clearly \(\mu'\mathfrak{a}=\mu\mathfrak{a}'\). Conversely, if there are two numbers \(\eta\), \(\eta'\) different from zero that satisfy the condition \(\eta'\mathfrak{a}=\eta\mathfrak{a}'\), the ideals \(\mathfrak{a}\), \(\mathfrak{a}'\) are certainly equivalent. For if multiplying \(\mathfrak{a}\) by \(\mathfrak{m}\) makes it into a principal ideal \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\), it follows that \(\mathfrak{o}\mu\eta'=\eta'\mathfrak{a}\mathfrak{m}=\eta\mathfrak{a}'\mathfrak{m}\). Thus \(\mu\eta'\) is divisible by \(\eta\), so that \(\mu\eta'=\mu'\eta\), \(\mathfrak{o}\mu'\eta=\eta\mathfrak{a}'\mathfrak{m}\), and hence \(\mathfrak{a}'\mathfrak{m}=\mathfrak{o}\mu'\).

\Right{Q. E. D.}
If two ideals \(\mathfrak{a}'\), \(\mathfrak{a}''\) are equivalent to a third \(\mathfrak{a}\), then \(\mathfrak{a}'\), \(\mathfrak{a}''\) are also equivalent to each other. For by hypothesis there are four numbers \(\mu\), \(\mu'\), \(\eta\), \(\eta''\) satisfying the conditions \(\mu'\mathfrak{a}=\mu\mathfrak{a}'\), \(\eta''\mathfrak{a}=\eta\mathfrak{a}''\), and consequently \((\eta''\mu)\mathfrak{a}'=(\mu'\eta)\mathfrak{a}''\). Q. E. D. This gives the division of all ideals into classes: if \(\mathfrak{a}\) is a fixed ideal, the system \(A\) of all ideals \(\mathfrak{a}\), \(\mathfrak{a}'\), \(\mathfrak{a}''\), \(\ldots\) equivalent to \(\mathfrak{a}\) is called a \emph{class of ideals}, and \(\mathfrak{a}\) is called the \emph{representative} of this class \(A\). Any two ideals in \(A\) are equivalent, and in place of \(\mathfrak{a}\) we can \NFolio{F77d}{241}always choose any other ideal \(\mathfrak{a}'\) in \(A\) as representative.

Clearly the system of all principal ideals itself forms a class. For each of them remains unchanged when we multiply it by the ideal \(\mathfrak{o}\), and so they are equivalent. And if an ideal \(\mathfrak{a}\) is equivalent to a principal ideal, and hence also to \(\mathfrak{o}\), then \(\mathfrak{a}\) must itself be a principal ideal. For there are two numbers \(\mu\), \(\mu'\) satisfying the condition \(\mu'\mathfrak{a}=\mathfrak{o}\mu\), and again it follows that \(\mu\) is divisible by \(\mu'\), so that \(\mu=\mu'\mu''\), and consequently \(\mathfrak{a}=\mathfrak{o}\mu''\). Thus the class represented by \(\mathfrak{o}\) contains all principal ideals and no other ideal. We will call this class the \emph{principal class} and denote it by \(O\).

If now \(\mathfrak{a}\) stands in turn for all the ideals of the class \(A\), and likewise \(\mathfrak{b}\) for all those of the class \(B\), all the products \(\mathfrak{a}\mathfrak{b}\) will belong to one and the same class \(K\). For if \(\mathfrak{a}'\), \(\mathfrak{a}''\) belong to \(A\), and \(\mathfrak{b}'\), \(\mathfrak{b}''\) to \(B\), there are four numbers \(\alpha'\), \(\alpha''\), \(\beta'\), \(\beta''\) satisfying the conditions \(\alpha''\mathfrak{a}'=\alpha'\mathfrak{a}''\), \(\beta''\mathfrak{b}'=\beta'\mathfrak{b}''\), from which it follows that \((\alpha''\beta'')(\mathfrak{a}'\mathfrak{b}')=(\alpha'\beta')(\mathfrak{a}''\mathfrak{b}'')\); that is, \(\mathfrak{a}'\mathfrak{b}'\) and \(\mathfrak{a}''\mathfrak{b}''\) are equivalent ideals. We will denote this class \(K\), to which all products \(\mathfrak{a}\mathfrak{b}\) belong, by \(AB\), and call it the \emph{product} of \(A\) and \(B\), or the class \emph{composed} of \(A\) and \(B\). Clearly \(AB=BA\), and from the equality \((\mathfrak{a}\mathfrak{b})\mathfrak{c}=\mathfrak{a}(\mathfrak{b}\mathfrak{c})\) we get the theorem \((AB)C=A(BC)\) for any three classes \(A\), \(B\), \(C\). We can therefore reason here just as we do when multiplying numbers or ideals, and prove that in composing any number of classes \(A_1\), \(A_2\), \(\ldots\), \(A_m\), the order of the successive multiplications, each of which combines two classes into their product, has no effect on the final result, which we can denote simply by \(A_1A_2\ldots A_m\). If the ideals \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\ldots\), \(\mathfrak{a}_m\) are representatives of the classes \(A_1\), \(A_2\), \(\ldots\), \(A_m\), the ideal \(\mathfrak{a}_1\mathfrak{a}_2\ldots\mathfrak{a}_m\) is a representative of the class \(A_1A_2\ldots A_m\). If the \(m\) factors are all \(=A\), their product is called the \(m\)th power of \(A\), and we denote it by \(A^m\); we set, in addition, \(A^1=A\) and \(A^0=O\). The following two cases are particularly important:

From the equality \(\mathfrak{o}\mathfrak{a}=\mathfrak{a}\) it follows that for any class \(A\) we have \(OA=A\).

\NFolio{F77d}{242}Since, further, every ideal \(\mathfrak{a}\) can be made into a principal ideal \(\mathfrak{a}\mathfrak{m}\) by multiplying it by an ideal \(\mathfrak{m}\), for each class \(A\) there is a corresponding class \(M\) satisfying the condition \(AM=O\), and there is only one. For if the class \(N\) also satisfies the condition \(AN=O\), it follows that
\[N=NO=N(AM)=M(AN)=MO=M.\]
This class \(M\) is called the \emph{opposite} class or the \emph{inverse} class of \(A\), and we denote it by \(A^{-1}\). Clearly, conversely, \(A\) is the inverse class of \(A^{-1}\). If we define, further, \(A^{-m}\) as the inverse class of \(A^m\), we have, for any rational integer exponents \(r\), \(s\), the theorems
\[A^rA^s=A^{r+s},\quad (A^r)^s=A^{rs},\quad (AB)^r=A^rB^r.\]

Finally, it is clear that from \(AB=AC\) we always get \(B=C\) by multiplying by \(A^{-1}\).

\Head{\SecMark{F76-s29}{§ 29. –- The Number of Classes of Ideals}§ 29. --- \emph{The Number of Classes of Ideals.}}
Choose any \(n\) integers \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\) that form a basis of the field \(\Omega\). Then every number
\[\omega=h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n\]
with rational integer coordinates \(h_1\), \(h_2\), \(\ldots\), \(h_n\) is likewise an integer of the same field. If we give the coordinates all integer values whose absolute values do not exceed a fixed positive value \(k\), it is clear that the absolute values of the corresponding numbers \(\omega\) if they are real, or their analytic moduli if they are imaginary, are all \(\leqq rk\), where \(r\) is the sum of the absolute values or moduli of \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\), and hence a constant entirely independent of \(k\). Since, further, the norm \(N(\omega)\) is a product of \(n\) conjugate numbers \(\omega\) of the above form, we also have
\[\pm N(\omega)\leqq sk^n,\]
where \(s\) likewise denotes a constant depending only on the basis. From this we deduce the following theorem:

\NFolio{F77d}{243}\emph{In every class of ideals \(M\) there is at least one ideal \(\mathfrak{m}\) whose norm does not exceed the constant \(s\).}

\emph{Proof.} --- Take any ideal \(\mathfrak{a}\) in the inverse class \(M^{-1}\), and choose for \(k\) the positive rational integer determined by the conditions
\[k^n\leqq N(\mathfrak{a})<(k+1)^n.\]
If we now give each of the \(n\) coordinates \(h_1\), \(h_2\), \(\ldots\), \(h_n\) all the \(k+1\) values \(0\), \(1\), \(2\), \(\ldots\), \(k\), we get only distinct numbers \(\omega\). Since their number is \(=(k+1)^n\), and therefore \(>N(\mathfrak{a})\), among these numbers \(\omega\) there are necessarily two distinct numbers,
\[\beta=b_1\omega_1+\ldots+b_n\omega_n,\quad \gamma=c_1\omega_1+\ldots+c_n\omega_n,\]
that are congruent to one another modulo \(\mathfrak{a}\); therefore their difference
\[\alpha=(b_1-c_1)\omega_1+\ldots+(b_n-c_n)\omega_n\]
is a number different from zero and divisible by \(\mathfrak{a}\). Now the coordinates \(b\), \(c\) of the numbers \(\beta\), \(\gamma\) lie in the sequence \(0\), \(1\), \(2\), \(\ldots\), \(k\), so the absolute values of the coordinates \(b-c\) of the number \(\alpha\) do not exceed \(k\), and hence
\[\pm N(\alpha)\leqq sk^n.\]
But since \(\alpha\) is divisible by \(\mathfrak{a}\), we have \(\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{m}\), where \(\mathfrak{m}\) denotes an ideal of the class \(M\), and consequently
\[\pm N(\alpha)=N(\mathfrak{a})N(\mathfrak{m})\leqq sk^n.\]
Since, in addition, \(k^n\leqq N(\mathfrak{a})\), it follows that \(N(\mathfrak{m})\leqq s\).

\Right{Q. E. D.}
If we now consider that the norm \(m\) of an ideal \(\mathfrak{m}\) is always divisible by \(\mathfrak{m}\) (\Go{en-F76-s20}{§ 20}), it is clear that there can be only finitely many ideals \(\mathfrak{m}\) of a given norm \(m\), since every ideal, and hence also \(\mathfrak{o}m\), is divisible by only finitely many ideals (\Go{en-F76-s25}{§ 25}, 8°). Since, further, there are only finitely many rational integers \(m\) not exceeding a given constant \(s\), there can also be only finitely many ideals \(\mathfrak{m}\) satisfying the condition \(N(\mathfrak{m})\leqq s\). From this the following fundamental theorem clearly follows:

\NFolio{F77d}{244}\emph{The number of classes of ideals of the field \(\Omega\) is finite.}

To determine the \emph{exact} number of ideal classes is unquestionably one of the most important problems in number theory, but also one of the most difficult. For quadratic fields, whose theory essentially coincides with that of binary quadratic \emph{forms}, the problem was first solved completely, as we know, by Dirichlet\Fn{\emph{Journal de Crelle}, vols. 19, 21.}. If we express everything in the language of the theory of \emph{ideals}, this solution rests on studying the function
\[\sum\frac{1}{N(\mathfrak{a})^s}=\prod\frac{1}{1-\frac{1}{N(\mathfrak{p})^s}}\]
for infinitely small positive values of the independent variable \(s-1\). The sum extends over all ideals \(\mathfrak{a}\), the product over all prime ideals \(\mathfrak{p}\), and the identity of the two expressions is an immediate consequence of the laws of divisibility (\Go{en-F76-s25}{§ 25}). With the help of these principles the number of classes of forms or ideals has since been determined by Eisenstein\Fn{\emph{Journal de Crelle}, vol. 28.} for a special case of fields of the third degree, and by Kummer\Fn{\emph{Journal de Crelle}, vol. 40; \emph{Journal de Liouville}, vol. XVI.} for fields of higher degree that arise from the division of the circle. The results of these investigations are of the keenest interest because of the astonishing connections they reveal with analysis, algebra, and the other parts of number theory. Thus, for example, the problem Kummer treated is most closely connected with Dirichlet’s celebrated proof of the theorem on arithmetic progressions, and that proof can be considerably simplified with the help of these investigations. There can be no doubt that in pursuing the general problem we should expect to make important advances in these branches of mathematics. But although one part of the investigation has been carried through in general for an arbitrary field \(\Omega\)\Fn{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, \Go{en-V71-s167}{§ 167}.}, we are still very far from a complete solution, and \NFolio{F77d}{245}for the moment we must confine ourselves to studying new special cases.

\Head{\SecMark{F76-s30}{§ 30. –- Conclusion}§ 30. --- \emph{Conclusion.}}
We will deduce a few more interesting consequences from the fundamental theorem we have just proved. (See \emph{Disquisitiones arithmeticæ}, arts. 305-307.)

Let \(h\) be the number of all classes of ideals of the field \(\Omega\), and let \(A\) be a fixed class. The \(h+1\) powers
\[O,\quad A,\quad A^2,\quad \ldots,\quad A^{h-1},\quad A^h\]
cannot all be different. Thus in the sequence \(0\), \(1\), \(2\), \(\ldots\), \(h\) there are certainly two different exponents \(r\) and \(r+m>r\) for which \(A^{r+m}=A^r\), and consequently
\[A^m=O.\]
If, further, \(m\) is \emph{the smallest} positive exponent that satisfies the preceding condition, it is easy to see that the \(m\) classes
\[O,\quad A,\quad A^2,\quad \ldots,\quad A^{m-1}\]
are all distinct, and we will say that the class \(A\) \emph{belongs} to the exponent \(m\). Clearly \(A^{m-1}=A^{-1}\), and more generally we have \(A^r=A^s\) if and only if \(r\) is \(\equiv s\Mod{m}\). If, further, we denote any class by \(B\), the \(m\) classes
\[B,\quad BA,\quad BA^2,\quad \ldots,\quad BA^{m-1}\tag{B}\]
are also distinct, and two complexes of \(m\) classes each, such as (B) above and the following:
\[C,\quad CA,\quad CA^2,\quad \ldots,\quad CA^{m-1},\tag{C}\]
are either identical or have no classes in common. For if one and the same class \(BA^r=CA^s\) occurs in both, we have \(C=BA^{r-s}\), from which it follows at once that the \(m\) classes of the system (C) coincide completely with those of the complex (B). Thus the system of all \(h\) classes consists of a definite number \(g\) of such distinct complexes, and since \NFolio{F77d}{246}each complex contains \(m\) distinct classes, we have \(h=mg\); that is, the exponent \(m\) to which a class \(A\) belongs is always a divisor of the number of classes \(h\). Thus for every class \(A\) we have the theorem
\[A^h=O.\]
Now if \(\mathfrak{a}\) is any ideal of any class \(A\), then \(\mathfrak{a}^h\) belongs to the class \(A^h\), and thus to the principal class; that is, the \(h\)th power of every ideal is a principal ideal.

This important theorem gives us a new way to look at the concept of an \emph{ideal}, and at the same time lets us give a precise definition of \emph{ideal numbers}. Let \(\mathfrak{a}\) be any ideal, and let \(\mathfrak{a}^h=\mathfrak{o}\alpha_1\). If we now denote any number of the ideal \(\mathfrak{a}\) by \(\alpha\), then \(\alpha^h\) is contained in \(\mathfrak{a}^h\) and hence is divisible by the number \(\alpha_1\). It follows (\Go{en-F76-s13}{§ 13}, 2°) that \(\alpha\) is divisible by the integer \(\mu=\sqrt[h]{\alpha_1}\), which, however, does not in general belong to the field \(\Omega\). Conversely, if \(\alpha\) is an integer belonging to the field \(\Omega\) and divisible by \(\mu\), then \(\alpha^h\) is divisible by \(\mu^h=\alpha_1\), and consequently \((\mathfrak{o}\alpha)^h\) is divisible by \(\mathfrak{o}\alpha_1=\mathfrak{a}^h\). From the general laws of divisibility (\Go{en-F76-s25}{§ 25}) we easily conclude that \(\mathfrak{o}\alpha\) is divisible by \(\mathfrak{a}\), that is, \(\alpha\) is a number of the ideal \(\mathfrak{a}\). Thus the ideal \(\mathfrak{a}\) \emph{consists} of all integers contained in \(\Omega\) and divisible by the integer \(\mu\). For this reason we say that the number \(\mu\), even when it is not contained in \(\Omega\), is \emph{an ideal number of the field \(\Omega\)}, and that it \emph{corresponds} to the ideal \(\mathfrak{a}\). Or, a little more generally, an algebraic integer \(\mu\) is called an ideal number of the field \(\Omega\) when there is a power of \(\mu\) with positive integer exponent \(r\) that is associated with an \emph{existing} number \(\eta\) of the field \(\Omega\), and at the same time there is an ideal \(\mathfrak{a}\) of the field \(\Omega\) that satisfies the condition \(\mathfrak{a}^r=\mathfrak{o}\eta\). This ideal \(\mathfrak{a}\) is the ideal corresponding to the ideal number \(\mu\), and it is a principal ideal if and only if \(\mu\) is associated with an existing number of the field \(\Omega\). (\emph{See} the Introduction and \Go{en-F76-s10}{§ 10}.)

We will close our discussion with the proof of the following theorem, already announced above (\Go{en-F76-s14}{§ 14}):

\emph{Any two algebraic integers \(\alpha\), \(\beta\) have} \NFolio{F77d}{247}\emph{a common divisor \(\delta\) that can be written in the form \(\delta=\alpha\alpha'+\beta\beta'\), where \(\alpha'\) and \(\beta'\) are also algebraic integers.}

\emph{Proof.} --- Assume that the two numbers \(\alpha\), \(\beta\) are different from zero, the theorem being obvious otherwise. Then, as is easy to see, there is always a field \(\Omega\) of finite degree containing both numbers \(\alpha\), \(\beta\). Again let \(\mathfrak{o}\) be the domain of all integers of this field, and let \(h\) be the number of classes of ideals. Now set
\[\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{d},\quad \mathfrak{o}\beta=\mathfrak{b}\mathfrak{d},\quad \mathfrak{d}^h=\mathfrak{o}\delta_1,\]
where \(\mathfrak{d}\) is the greatest common divisor of \(\mathfrak{o}\alpha\), \(\mathfrak{o}\beta\), and \(\delta_1\) is contained in \(\mathfrak{o}\). Since \(\alpha^h\), \(\beta^h\) are divisible by \(\mathfrak{d}^h\), we can set
\[\alpha^h=\alpha_1\delta_1,\quad \beta^h=\beta_1\delta_1,\quad \mathfrak{o}\alpha_1=\mathfrak{a}^h,\quad \mathfrak{o}\beta_1=\mathfrak{b}^h,\]
where \(\alpha_1\), \(\beta_1\) are likewise contained in \(\mathfrak{o}\). Since, further, \(\mathfrak{a}\) and \(\mathfrak{b}\) are relatively prime ideals, \(\mathfrak{o}\) is also the greatest common divisor of \(\mathfrak{o}\alpha_1\), \(\mathfrak{o}\beta_1\). Since the number \(1\) is contained in \(\mathfrak{o}\), there are two numbers \(\alpha_2\), \(\beta_2\) in \(\mathfrak{o}\) satisfying the condition
\[\alpha_1\alpha_2+\beta_1\beta_2=1,\text{ or }\alpha^h\alpha_2+\beta^h\beta_2=\delta_1.\]
If we now set
\[\delta_1=\delta^h,\]
the integer \(\delta\) is a common divisor of \(\alpha\) and \(\beta\), since \(\alpha^h\), \(\beta^h\) are divisible by \(\delta_1\). Consequently, since \(h\) is \(\geqq1\), we can set
\[\alpha_2\alpha^{h-1}=\alpha'\delta^{h-1},\quad \beta_2\beta^{h-1}=\beta'\delta^{h-1},\]
where \(\alpha'\), \(\beta'\) denote integers satisfying the condition \(\alpha\alpha'+\beta\beta'=\delta\).

\Right{Q. E. D.}
If at least one of the two numbers \(\alpha\), \(\beta\) is different from zero, the number \(\delta\), as well as every number associated with it, deserves the name of \emph{greatest} common divisor of \(\alpha\), \(\beta\). If \(\delta\) is a unit, \(\alpha\), \(\beta\) can be called \emph{relatively prime numbers}, and two such numbers have the characteristic property that every number \(\mu\) divisible by \(\alpha\) and by \(\beta\) is also divisible by the product \(\alpha\beta\); \NFolio{F77d}{248}for from the equalities \(\mu=\alpha\alpha''=\beta\beta''\) and \(1=\alpha\alpha'+\beta\beta'\) we get
\[\mu=\alpha\beta(\alpha'\beta''+\beta'\alpha''),\]
and the converse conclusion is also valid when \(\alpha\), \(\beta\) are both different from zero.

\ShortRule
\Head{\SecMark{F76-h609}{Table of Contents}Table of Contents.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{lr}\text{\textsc{Introduction}. Volume XI}&278\\\text{Section I. --- {}Auxiliary Theorems in the Theory of Modules. Volume I (2nd series).}&17\\\text{§ 1. Modules and Their Divisibility}&18\\\text{§ 2. Congruences and Number Classes}&20\\\text{§ 3. Finite Modules}&23\\\text{§ 4. Irreducible Systems}&28\\\text{Section II. --- The Germ of the Theory of Ideals}&69\\\text{§ 5. Rational Integers}&69\\\text{§ 6. Gauss’s Complex Integers}&71\\\text{§ 7. The Domain \(\mathfrak{o}\) of the Numbers \(x+y\sqrt{-5}\)}&73\\\text{§ 8. The Role of the Number \(2\) in the Domain \(\mathfrak{o}\)}&76\\\text{§ 9. The Role of the Numbers \(3\) and \(7\) in the Domain \(\mathfrak{o}\)}&79\\\text{§ 10. Laws of Divisibility in the Domain \(\mathfrak{o}\)}&81\\\text{§ 11. Ideals in the Domain \(\mathfrak{o}\)}&84\\\text{§ 12. Divisibility and Multiplication of Ideals in the Domain \(\mathfrak{o}\)}&87\\\text{Section III. --- General Properties of Algebraic Integers}&144\\\text{§ 13. The Domain of All Algebraic Integers}&144\\\text{§ 14. The Divisibility of Integers}&147\\\text{§ 15. Fields of Finite Degree}&148\\\text{§ 16. Conjugate Fields}&151\\\text{§ 17. Norms and Discriminants}&155\\\text{§ 18. The Domain \(\mathfrak{o}\) of All the Integers of a Field \(\Omega\) of Finite Degree}&158\\\text{Section IV. Elements of the Theory of Ideals}&207\\\text{§ 19. Ideals and Their Divisibility}&208\\\text{§ 20. Norms}&210\\\text{§ 21. Prime Ideals}&212\\\text{§ 22. Multiplication of Ideals}&214\\\text{§ 23. The Difficulty of the Theory}&216\\\text{§ 24. Auxiliary Propositions}&218\\\text{§ 25. Laws of Divisibility}&220\\\text{§ 26. Congruences}&225\\\text{§ 27. Examples from the Division of the Circle}&231\\\text{§ 28. Classes of Ideals}&240\\\text{§ 29. The Number of Classes of Ideals}&242\\\text{§ 30. Conclusion}&245\end{array}\]\par\endgroup

\UnitStart{O77}{1}{1877. Ideal Classes in the Orders}{1}
\Source{\emph{Festschrift zur Saecularfeier des Geburtstages von Carl Friedrich Gauss} (Braunschweig: Vieweg, 1877), pp.~1–55}
\NFolio{O77}{0}\Center{Commemorative Volume for the Centenary of the Birth of Carl Friedrich Gauss, Presented by the Ducal Collegium Carolinum in Braunschweig.}
\ChapTitle{On the Number of Ideal Classes in the Different Orders of a Field of Finite Degree. By Richard Dedekind.}
\Center{Braunschweig, Printing and Paper by Friedrich Vieweg and Son. 1877.}
\ShortRule
\Center{To the memory of Carl Friedrich Gauss, master of the mathematical sciences, the Collegium Carolinum, where he was a student from 1792 to 1795, dedicates this token of homage and admiration on April 30, 1877, the centenary of his birth.}
\noindent \NFolio{O77}{1}The sublime creations of Carl Friedrich Gauss have aroused the admiration of the mathematicians of this century above all because, in a way almost without precedent, they have enriched science with an extraordinary abundance of wholly new ideas and opened up to research for the first time fields that had been completely unknown. This is true in the highest degree of Gauss's discoveries in higher arithmetic, which by his own account captivated him throughout his life more than any other part of mathematics. In the theory of cyclotomy he not only laid the foundation for a new part of mathematics, concerned with the algebraic kinship of numbers; that theory also furnished the first and still the most fruitful example of the close connection between higher algebra and number theory, which until then had been two completely separate fields. Closely bound up with this widening of the bounds of science is the bold idea of freeing the concept of an integer from its former restriction by introducing complex integers, through which Gauss once again opened up to arithmetical research a field that is still immeasurable today. But it is not only this wonderful abundance of new ideas and great discoveries that has marked for all time his work in every field of science he entered. Fully equal to it is the depth of the methods by which he overcame the greatest difficulties and brought the most hidden truths, the \emph{mysteria numerorum\Qm{11}\Qt{11}{“the mysteries of numbers”}}, into the clearest light. For a mind that looked always to great things and to the future development \NFolio{O77}{2}of science, it was not enough to have found a proof and so put the truth beyond doubt. Instead, as he himself describes so vividly, he returned again and again to the difficulties he had already overcome, in the hope that renewed effort would give him new weapons that would reach far beyond the goal immediately before him. And so it has come about that the very methods Gauss devised prove completely adequate, either as they stand or with slight modifications, for treating similar but more general problems as well. To confirm by a new example this fact, so often singled out as a particularly characteristic sign of the depth of Gauss's thought, is the purpose of the present paper, which is dedicated to the memory of the great mathematician.

The theory of binary quadratic forms, whose beginnings were prompted by some theorems of Fermat, owes its foundations to the outstanding work of Euler and Lagrange; but it was Gauss who first made it into a scientific whole through the investigations set out in the fifth section of the Disquisitiones Arithmeticae, and its greatest enrichment came from the theory of the composition of forms, treated there for the first time. Among Gauss's applications of this new theory, one of the most remarkable is to determine the \emph{ratio} of the numbers of classes of forms belonging to two different \emph{orders} of the same determinant \(D\). If \(h(D)\) denotes the number of classes for that order of determinant \(D\) which contains only primitive forms (either only the properly primitive ones or only the improperly primitive ones), then the problem comes down to finding, for two given determinants \(D\) and \(D'\) whose ratio is that of two squares, the ratio \(h(D):h(D')\). The answer to this question drawn from the theory of the composition of forms is given in Art. 256, V and VI, and for \emph{negative} determinants it is so complete that the value of the ratio \(h(D):h(D')\) can be read directly from the values of \(D\) and \(D'\); the case of \emph{positive} determinants is not worked out quite so fully, and Gauss says the following about it: “\emph{Pro casu tertio autem, ubi \(D\) est numerus positivus non quadratus, regulam generalem pro comparanda multitudine formarum pr. primitivarum in \(V\), \(V'\), \(V''\) etc. cum multitudine classium diversarum inde resultantium hucusque non habemus. \NFolio{O77}{3}Id quidem asserere possumus, hanc vel illi aequalem vel ipsius partem aliquotam esse; quin etiam nexum singularem inter quotientem horum numerorum et valores minimos ipsorum \(t\), \(u\) aequationi \(tt-Duu=AA\) satisfacientes deteximus, quem hic explicare nimis prolixum foret; an vero possibile sit, illum quotientem in omnibus casibus ex sola inspectione numerorum \(D\), \(A\) cognoscere (ut in casibus praecc.), de hac re nihil certi pronunciare possumus.}”\Qm{12}\Qt{12}{“For the third case, however, where \(D\) is a positive nonsquare number, we do not yet have a general rule for comparing the number of properly primitive forms in \(V\), \(V'\), \(V''\), etc., with the number of distinct classes that result from them. This much we can assert: the latter is either equal to the former or an aliquot part of it. Indeed, we have even discovered a remarkable connection between the quotient of these numbers and the least values of \(t\), \(u\) satisfying the equation \(tt-Duu=AA\), which it would take too long to explain here. But as to whether that quotient can be found in all cases by inspection of the numbers \(D\), \(A\) alone (as in the preceding cases), we can say nothing for certain.”}

The broader and much more difficult problem of determining the number of classes \(h(D)\) \emph{itself}, that is, how this number depends on the determinant \(D\), had already become a subject of the greatest interest to Gauss while the fifth section of the Disquisitiones Arithmeticae was being printed, as Art. 306, X shows. And he did in fact succeed in finding its complete solution soon afterward, in time to announce it at the close of his great work in the following words: “\emph{Quaestionem hic propositam plene solvere nuper successit, quam disquisitionem plures partes tum Arithmeticae sublimioris tum Analyseos mirifice illustrantem in continuatione hujus operis trademus quam primum licebit.}”\Qm{13}\Qt{13}{“We have recently succeeded in solving the question proposed here in full; we shall present this investigation, which throws remarkable light on several parts both of higher arithmetic and of analysis, in the continuation of this work as soon as we are able.”} But the publication of this investigation that he held out here did not take place in his lifetime. The part of his papers that relates to it, which I edited in the second volume of his collected works, published in 1863, contains in particular two fragments dating from 1834 and 1837 and bearing the common title “\emph{De nexu inter multitudinem classium, in quas formae binariae secundi gradus distribuuntur, earumque determinantem.}”\Qm{14}\Qt{14}{“On the Connection Between the Number of Classes into Which Binary Quadratic Forms Are Divided and Their Determinant.”} Although each of these fragments breaks off after a few pages, they tell us enough to see the whole route by which Gauss reached the goal he had set himself.

In 1839, then, 38 years after the appearance of the Disquisitiones Arithmeticae, Peter Gustav Lejeune Dirichlet, who by Gauss's own testimony was the first of all mathematicians to understand this work fully and to carry its investigations further on his own, came forward with a complete and highly original solution to the problem of the number of classes\Fn{Recherches sur diverses applications de l'analyse infinitésimale à la théorie des nombres (Crelle's Journal, vol. 19, 21).}. Without going into a closer comparison of Dirichlet's method with Gauss's, which would take us too far here, I will only note that both find an expression for the number of classes in the form of an infinite series, \NFolio{O77}{4}which can be summed with the help of certain theorems of Gauss belonging to cyclotomy and thus written in closed form. But what matters is that even \emph{before} carrying out this summation, one can derive from the expression the value of the \emph{ratio} \(h(D):h(D')\) discussed above. In this way\Fn{Recherches sur diverses applications de l'analyse infinitésimale à la théorie des nombres (Crelle's Journal, vol. 21, § 8).} Dirichlet arrived at the same result as Gauss for negative determinants, and for positive determinants he was also the first to state in full the law by which the desired ratio depends on the least solutions of the indeterminate equations \(tt-Duu=1\), \(t't'-D'u'u'=1\). Yet the passage quoted above from the Disquisitiones Arithmeticae on this case surely makes it certain that Gauss too already knew this law in full. It is simple, to be sure, but by no means so simple that one could tell the value of the desired ratio \emph{ex sola inspectione numerorum\Qm{15}\Qt{15}{“from inspection of the numbers \(D\), \(D'\) alone”} \(D\), \(D'\)}; I have also shown\Fn{Vorlesungen über Zahlentheorie by P. G. Lejeune Dirichlet. Second edition. 1871. §§ 150, 151. --- I will cite this work from now on simply as D.} that the route Gauss took, that is, through the composition of forms, does indeed lead in a few steps to this law, first stated by Dirichlet.

Both methods of finding the ratio of the numbers of classes, Gauss's, which rests on the composition of forms, and Dirichlet's, have the distinction that they can be applied with the same success to similar problems of a very general character\Fn{Whether the same is true of the ingenious method that R. Lipschitz used to solve the same problem (Crelle's Journal, vol. 53) I do not venture to judge for now; but the success with which he carried this method over to a higher problem speaks in its favor (Crelle's Journal, vol. 54).}. For the binary quadratic forms, the only ones we have spoken of so far, are just a very special case of the so-called \emph{decomposable forms}, that is, homogeneous functions of arbitrarily high degree \(n\) in \(n\) variables, with rational coefficients, that can be decomposed into \(n\) linear factors with \emph{algebraic} coefficients. The credit for first considering these forms and recognizing a characteristic fundamental property of them goes to Lagrange\Fn{Sur la solution des problèmes indéterminés du second degré. § VI. Mém. de l'Ac. de Berlin. Vol. XXIII, 1769. --- Élémens d'Algèbre par L. Euler; Additions § IX.}, and pursuing his idea further might easily have \NFolio{O77}{5}led to the theory of the composition of forms at an earlier date. It was not until much later that Dirichlet took up this subject in detail. Unfortunately, of his profound investigations, apart from the special theory of quadratic forms with complex coefficients and variables, which also belongs here\Fn{Crelle's Journal, vol. 24.}, only one has been published. It treats the theory of the transformations of these forms into themselves, or, to put it another way, the theory of \emph{units} in the corresponding domain of \emph{algebraic numbers}. The proof that Dirichlet gave in the briefest outline\Fn{Monatsberichte der Berliner Akademie for October 1841, April 1842, and March 1846. --- Comptes rendus of the Paris Academy, 1840, vol. X, p. 286.} for the existence and the general form of all these units, a proof he arrived at only after great and sustained effort, must be counted among his most significant achievements, since it provides an indispensable foundation for the whole theory. And Dirichlet himself, whose judgment of his own creations always remained quite impartial, valued this result as highly as the principles that led him to prove the theorem on arithmetic progressions and to determine the number of classes of binary quadratic forms. Dirichlet also determined the number of classes for decomposable forms arising from the theory of cyclotomy, but nothing of this has been published\Fn{Cf. Kummer: Gedächtnissrede auf G. P. Lejeune Dirichlet, 1860, pp. 21–22.}. Next came a valuable investigation by Eisenstein\Fn{Crelle's Journal, vol. 28.} in 1844 on certain cubic forms arising from cyclotomy; but because of its very special character it seems to have had no significant influence on the development of the general theory. The greatest and most far-reaching step, however, was taken by Kummer\Fn{Crelle's Journal, vol. 35.} in 1847 with the introduction of \emph{ideal numbers}; for although his investigations too at first concern only cyclotomy and a few areas close to it, the ideas they rest on are of much more general significance. The extraordinary success Kummer achieved has spurred me since 1856 to devote my efforts chiefly to this subject, and I have at last succeeded in establishing a general theory, without exceptions, \NFolio{O77}{6}of algebraic integers, whose \emph{foundations} I published in the tenth supplement to the second edition of Dirichlet's Vorlesungen über Zahlentheorie\Fn{A somewhat fuller account of part of this theory is now appearing under the title \emph{Sur la théorie des nombres entiers algébriques} in the \emph{Bulletin des sciences mathématiques et astronomiques} of Darboux and Hoüel. --- I will cite this paper as B.}. With the help of these principles, which I must take as known here, the problem of finding the ratio of the numbers of classes for different orders, when carried over to decomposable forms of arbitrary degree or to the corresponding ideal classes, can now be solved completely by Gauss's method as well as by Dirichlet's. That is the aim of the present paper.

\Head{\SecMark{O77-s1}{§ 1. Theory of the Integers of a Field of Finite Degree}§. 1.}
\Head{Theory of the Integers of a Field of Finite Degree.}
Although this theory, which centers on the multiplication of ideals and the composition of ideal classes, must be taken as known here, it will nevertheless be useful to recall its most important underlying concepts as briefly as possible, if only to make clearer where the present paper takes up my earlier investigations.

If \(\theta\) is an algebraic number, specifically a root of an irreducible equation
\[f(\theta)=\theta^n+a_1\theta^{n-1}+\cdots+a_{n-1}\theta+a_n=0\]
of the \(n\)th degree whose coefficients \(a_1\), \(a_2\cdots a_{n-1}\), \(a_n\) are rational numbers, and if we consider all numbers of the form
\[\omega=\varphi(\theta)=x_0+x_1\theta+x_2\theta^2+\cdots+x_{n-1}\theta^{n-1},\]
where \(x_0\), \(x_1\), \(x_2\cdots x_{n-1}\) are arbitrary rational numbers, then the collection \(\Omega\) of all these numbers \(\omega\) has the characteristic property of a \emph{field} (D. \Go{en-V71-s159}{§ 159}), which is that the sums, differences, products, and quotients of any two such numbers \(\omega\) are also contained in \(\Omega\). A field \(\Omega\) whose \NFolio{O77}{7}numbers are formed in the manner indicated from a root \(\theta\) of an irreducible equation of the \(n\)th degree is specifically called a \emph{field of finite degree}, of \emph{degree \(n\)}. If we choose \(n\) numbers
\[\omega_1=\varphi_1(\theta), \omega_2=\varphi_2(\theta)\cdots\omega_n=\varphi_n(\theta)\]
from \(\Omega\) as we please, subject only to the restriction that the determinant formed from the \(n^2\) rational coefficients \(x\) has a nonzero value, then any number \(\omega\) of the field \(\Omega\) can always be written in one and only one way in the form
\[\omega=h_1\omega_1+h_2\omega_2+\cdots+h_n\omega_n,\]
where \(h_1\), \(h_2\cdots h_n\) are rational numbers. Such a system of \(n\) numbers \(\omega_1\), \(\omega_2\cdots\omega_n\) is called a \emph{basis of the field \(\Omega\)}, and the \(n\) rational numbers \(h_1\), \(h_2\cdots h_n\) are called the \emph{coordinates of the number \(\omega\)} with respect to this basis. Clearly the numbers \(1\), \(\theta\), \(\theta^2\cdots\theta^{n-1}\) themselves form such a basis.

If \(\theta'\) is also a root of the same irreducible equation \(f(\theta')=0\), then to each given number \(\omega=\varphi(\theta)\) of the field \(\Omega\) there corresponds a definite number \(\omega'=\varphi(\theta')\), and the collection of all these numbers \(\omega'\) forms a \emph{field \(\Omega'\) conjugate} to \(\Omega\). This correspondence has the characteristic property that if \(\alpha\), \(\beta\) denote any two numbers of the field \(\Omega\), we always have
\[(\alpha+\beta)'=\alpha'+\beta',\quad (\alpha-\beta)'=\alpha'-\beta',\quad (\alpha\beta)'=\alpha'\beta',\quad \left(\frac{\alpha}{\beta}\right)'=\frac{\alpha'}{\beta'}.\]
Let us call the substitution by which each number \(\omega=\varphi(\theta)\) of the field \(\Omega\) passes into the corresponding or \emph{conjugate number \(\omega'=\varphi(\theta')\)} of the field \(\Omega'\) a \emph{permutation of the field \(\Omega\)}. If \(\theta'\), \(\theta''\cdots\theta^{(n)}\) are all the roots of the irreducible equation above, then to each of them, \(\theta^{(r)}\), there corresponds a permutation \(P^{(r)}\) of the field \(\Omega\) by which every number \(\omega=\varphi(\theta)\) it contains passes into the conjugate number \(\omega^{(r)}=\varphi(\theta^{(r)})\) of the field \(\Omega^{(r)}\). The \(n\) numbers \(\omega'\), \(\omega''\cdots\omega^{(n)}\) conjugate to \(\omega\) are then always the roots of an equation of the \(n\)th degree with rational coefficients, which, however, need not be irreducible. The product \(\omega'\omega''\cdots\omega^{(n)}\) of these \(n\) numbers is a rational number called the \emph{norm of the number \(\omega\)} and denoted by \(N(\omega)\); it vanishes only if \(\omega=0\), and the norm of a product is the product of the norms of the \NFolio{O77}{8}factors. Further, if \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) are arbitrary numbers of the field, then the square of the determinant
\[\sum\pm\alpha_1'\alpha_2''\cdots\alpha_n^{(n)},\]
formed from the \(n^2\) conjugate numbers \(\alpha_{\iota'}^{(\iota)}\), is likewise a rational number called the \emph{discriminant of the system} \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) and denoted by \(\Delta(\alpha_1, \alpha_2\cdots\alpha_n)\). It is nonzero if and only if the numbers \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) form a basis of the field \(\Omega\); this follows easily from the well-known theorem
\[\Delta(1, \theta, \theta^2\cdots\theta^{n-1})=(-1)^{1/2 n(n-1)}N[f'(\theta)],\]
where \(f'(t)\) denotes the derivative of the function \(f(t)\).~---

All algebraic numbers, whose totality likewise forms a field, though not a field of finite degree, now divide into integers and fractional numbers. An algebraic number \(\eta\) is called an \emph{integer} if it is the root of an equation of the form
\[\eta^m+c_1\eta^{m-1}+c_2\eta^{m-2}+\cdots+c_{m-1}\eta+c_m=0,\]
where \(c_1\), \(c_2\cdots c_{m-1}\), \(c_m\) denote integers in the old sense of the word, which from now on are always to be called \emph{rational integers}. From this definition, which may well be the widest generalization of the originally so restricted concept of an integer, it follows immediately that the sums, differences, and products of any two integers are again integers. From this, in turn, comes the concept of the \emph{divisibility of integers:} an integer \(\alpha\) is called \emph{divisible} by an integer \(\beta\), or a \emph{multiple} of \(\beta\), if \(\alpha=\beta\gamma\) and \(\gamma\) is again an integer; at the same time \(\beta\) is called a \emph{divisor} of \(\alpha\), or we also say that \(\beta\) \emph{divides \(\alpha\)}. An integer \(\varepsilon\) that divides the number \(1\) and hence every integer is called a \emph{unit;} two integers each of which divides the other, and whose quotient is necessarily a unit, are called \emph{associated numbers}\Fn{Cf. Gauss: Theoria residuorum biquadraticorum II, Art. 31.} or \emph{associates}.~---

If we return with these general concepts to a field \(\Omega\) of finite degree, and denote by \(\mathfrak{o}\) the collection of \emph{all} the integers \NFolio{O77}{9}contained in \(\Omega\), which include all rational integers, it is easy to see that there is a basis of the field \(\Omega\) consisting of \(n\) integers \(\omega_1\), \(\omega_2\cdots\omega_n\) such that the coordinates \(h_1\), \(h_2\cdots h_n\) of every number
\[\omega=h_1\omega_1+h_2\omega_2+\cdots+h_n\omega_n\]
contained in \(\mathfrak{o}\) are \emph{integral} rational numbers. The discriminant
\[D=\Delta(\omega_1, \omega_2\cdots\omega_n)\]
of such a system \(\omega_1\), \(\omega_2\cdots\omega_n\), which is also to be called a \emph{basis of the domain} \(\mathfrak{o}\), is a nonzero rational integer that, because of its importance, I call the \emph{fundamental number} or the \emph{discriminant of the field} \(\Omega\) and denote by \(\Delta(\Omega)\). The norm of any nonzero number \(\mu\) of the domain \(\mathfrak{o}\) is a nonzero rational integer with the following important meaning: if we call two integers \(\alpha\), \(\beta\) \emph{congruent} or \emph{incongruent} with respect to the \emph{modulus} \(\mu\) according as their difference \(\alpha-\beta\) is or is not divisible by \(\mu\), then the number of mutually incongruent numbers in \(\mathfrak{o}\) modulo \(\mu\) is \(=\pm N(\mu)\); the congruence of the numbers \(\alpha\), \(\beta\) with respect to \(\mu\) is denoted by \(\alpha\equiv\beta\Mod{\mu}\). A unit in \(\mathfrak{o}\) is characterized by its norm being \(=\pm 1\).

But the most important question is how to decompose a number \(\mu\) in \(\mathfrak{o}\) into factors that, as will always be taken for granted below, also belong to the domain \(\mathfrak{o}\). The divisors of a unit are all themselves units; but if \(\mu\) is not a unit, two cases are possible. If \(\mu\) is the product of two factors, neither of which is a unit and hence neither of which is associated with \(\mu\), then \(\mu\) is to be called a \emph{decomposable number}; in the opposite case, that is, when every divisor of \(\mu\) is either an associate of \(\mu\) or a unit, \(\mu\) is called \emph{indecomposable}. Now by the theorem on the norm of a product, it is clear that every decomposable number can always be written as a product of finitely many indecomposable factors. But while in the theory of the rational numbers (that is, when \(n=1\)) this decomposition is completely determined and unique apart from the unit factors \(\pm 1\), in fields of higher degree we very often meet with the remarkable phenomenon that a number \(\mu\) can be written as a product of indecomposable factors in several ways, \NFolio{O77}{10}which are essentially different in the sense that, for example, an indecomposable factor \(\alpha\) of one representation \(\mu=\alpha\beta\gamma\cdots\) is not associated with any of the indecomposable factors \(\alpha_1\), \(\beta_1\cdots\) of the other representation \(\mu=\alpha_1\beta_1\cdots\). It follows that an indecomposable number by no means always has the character of a genuine \emph{prime}, which consists in this: a product is divisible by a prime only if that prime divides at least one of the factors. This unwelcome phenomenon, which at first sight seemed to rule out any further progress in this field, has nevertheless become the source of one of the most beautiful and fruitful discoveries in higher arithmetic: in fact, by studying domains \(\mathfrak{o}\) that arise from \emph{cyclotomy}, Kummer succeeded, by introducing \emph{ideal numbers}, in bringing the laws of divisibility into full agreement with those that hold in the old theory of the rational numbers.

It has been the aim of my efforts over many years to reach the same result for \emph{every field of finite degree} \(\Omega\), that is, to establish the general laws of divisibility that hold without exception in \emph{every domain} \(\mathfrak{o}\) of the kind described above. In laying the foundations of this theory (D. \Go{en-V71-s163}{§ 163}) I had to leave the route Kummer had taken and introduce, instead of \emph{ideal numbers}, a different concept, that of the \emph{ideal}, which is free from any coloring peculiar to a particular field \(\Omega\) and just for that reason has the generality needed to serve as the foundation of the theory. To understand the investigations that follow, it is indispensable to recall briefly the main theorems of this theory.

1°. A system \(\mathfrak{m}\) of infinitely many numbers of the domain \(\mathfrak{o}\) is called an \emph{ideal} if it has the following two properties:

I. The sums and differences of any two numbers of the system \(\mathfrak{m}\) are also contained in \(\mathfrak{m}\).

II. Every product of a number of the system \(\mathfrak{m}\) and a number of the system \(\mathfrak{o}\) is a number of the system \(\mathfrak{m}\).

If \(\mu\) denotes a fixed number and \(\omega\) an arbitrary number in \(\mathfrak{o}\), then the system \(\mathfrak{m}\) of all numbers \(\mu\omega\) divisible by \(\mu\) clearly has these two properties. Such an ideal \(\mathfrak{m}\) is called a \emph{principal ideal} and is denoted by \(\mathfrak{o}(\mu)\) or, more briefly, by \(\mathfrak{o}\mu\) or \(\mu\mathfrak{o}\)\Fn{I previously used the less suitable notation \(\mathfrak{i}(\mu)\) (D. \Go{en-V71-s163}{§ 163}).}; it remains unchanged when \(\mu\) is replaced by a \NFolio{O77}{11}number associated with \(\mu\). If \(\mu\) is a unit, then \(\mathfrak{o}\mu=\mathfrak{o}\), and conversely. Since the congruence of two numbers \(\alpha\), \(\beta\) with respect to the modulus \(\mu\) consists in the difference \(\alpha-\beta\) belonging to the ideal \(\mathfrak{o}\mu\), we are led to the following more general definition of congruence:

2°. Two numbers \(\alpha\), \(\beta\) are called \emph{congruent with respect to an ideal} \(\mathfrak{m}\), and this is indicated by the congruence \(\alpha\equiv\beta\Mod{\mathfrak{m}}\), if \(\alpha-\beta\) is a number of the ideal \(\mathfrak{m}\); in the opposite case \(\alpha\), \(\beta\) are called \emph{incongruent} modulo \(\mathfrak{m}\). The number, which is always finite, of mutually incongruent numbers in \(\mathfrak{o}\) with respect to \(\mathfrak{m}\) is called the \emph{norm of the ideal} \(\mathfrak{m}\) and is denoted by \(N(\mathfrak{m})\); the norm of a principal ideal \(\mathfrak{o}\mu\) is \(=\pm N(\mu)\); the principal ideal \(\mathfrak{o}\) is the only ideal whose norm is \(=1\).

For a number \(\mu=\alpha\beta\) to be divisible by a number \(\alpha\) means that all the numbers \(\mu\omega=\alpha(\beta\omega)\) of the ideal \(\mathfrak{o}\mu\) are also contained in the ideal \(\mathfrak{o}\alpha\); this leads to the following definition of the \emph{divisibility of ideals:}

3°. An ideal \(\mathfrak{m}\) is called \emph{divisible} by an ideal \(\mathfrak{a}\), or a \emph{multiple} of \(\mathfrak{a}\), if all the numbers of the ideal \(\mathfrak{m}\) also belong to the ideal \(\mathfrak{a}\); at the same time \(\mathfrak{a}\) is called a \emph{divisor} of \(\mathfrak{m}\), or we also say that \(\mathfrak{a}\) \emph{divides \(\mathfrak{m}\)}.

Since by this definition the divisibility of \emph{numbers} is only a special case of the divisibility of \emph{ideals}, all that is needed is to establish the laws for the latter, which are in fact \emph{simpler}. We do this with the following concepts and theorems:

4°. If the ideal \(\mathfrak{m}\) is divisible by the ideal \(\mathfrak{a}\), and the latter is divisible by the ideal \(\mathfrak{d}\), then \(\mathfrak{m}\) is also divisible by \(\mathfrak{d}\).

5°. If \(\mathfrak{a}\), \(\mathfrak{b}\) are any two ideals, then the system \(\mathfrak{m}\) of all numbers common to the ideals \(\mathfrak{a}\), \(\mathfrak{b}\) forms an ideal called the \emph{least common multiple} of \(\mathfrak{a}\), \(\mathfrak{b}\), because it divides every common multiple of \(\mathfrak{a}\), \(\mathfrak{b}\).

6°. As \(\alpha\) runs through all the numbers of an ideal \(\mathfrak{a}\), and \(\beta\) likewise runs through all the numbers of an ideal \(\mathfrak{b}\), the system \(\mathfrak{d}\) of all numbers that can be written in the form \(\alpha+\beta\) forms an ideal called the \emph{greatest common divisor} of \(\mathfrak{a}\), \(\mathfrak{b}\), because every common divisor of \(\mathfrak{a}\), \(\mathfrak{b}\) divides the ideal \(\mathfrak{d}\).

7°. Two ideals whose greatest common divisor is the ideal \(\mathfrak{o}\) are called \emph{relatively prime ideals}.

8°. An ideal \(\mathfrak{p}\) distinct from \(\mathfrak{o}\) is called a \emph{prime ideal} if it has no divisor other than \NFolio{O77}{12}\(\mathfrak{o}\) and \(\mathfrak{p}\); in the opposite case \(\mathfrak{p}\) is called a \emph{composite} ideal.

9°. As \(\alpha\) runs through all the numbers of an ideal \(\mathfrak{a}\), and \(\beta\) likewise runs through all the numbers of an ideal \(\mathfrak{b}\), all the products \(\alpha\beta\) and all sums of such products form an ideal divisible by \(\mathfrak{a}\) and by \(\mathfrak{b}\), which is called the \emph{product} of the \emph{factors} \(\mathfrak{a}\) and \(\mathfrak{b}\) and denoted by \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\); we also have \(N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\). The extension of this concept to arbitrarily many factors and the meaning of a \emph{power} are self-evident.

10°. Conversely: if the ideal \(\mathfrak{m}\) is divisible by the ideal \(\mathfrak{a}\), then there is one and only one ideal \(\mathfrak{b}\) such that \(\mathfrak{a}\mathfrak{b}=\mathfrak{m}\).

11°. A product of ideals is divisible by a prime ideal only if the prime ideal divides at least one of the factors.

12°. Every composite ideal can be written as a product consisting entirely of prime ideals, and in one way only.

13°. For an ideal \(\mathfrak{m}\) to be divisible by an ideal \(\mathfrak{a}\), it is necessary and sufficient that every prime ideal power dividing \(\mathfrak{a}\) also divide \(\mathfrak{m}\).

14°. If \(\mathfrak{a}\), \(\mathfrak{b}\) are any two ideals, then there is a principal ideal \(\mathfrak{a}\mathfrak{m}\) divisible by \(\mathfrak{a}\) such that \(\mathfrak{m}\) and \(\mathfrak{b}\) are relatively prime ideals.

In the case \(n=1\), in which all ideals are principal ideals, the preceding theorems, which I succeeded in proving rigorously only after overcoming considerable difficulties, become the fundamental theorems on the divisibility of rational integers. The same laws therefore hold for any field \(\Omega\) of arbitrary degree \(n\) provided that all its ideals are principal ideals, and for such a field it is clearly quite superfluous to introduce ideals. But, as already noted, that is by no means the case in general, and this leads us to divide all the ideals of a field \(\Omega\) into definite \emph{ideal classes} (D. \Go{en-V71-s164}{§ 164}). Two ideals \(\mathfrak{a}\), \(\mathfrak{b}\) are called \emph{equivalent} if there is an ideal \(\mathfrak{c}\) for which both products \(\mathfrak{a}\mathfrak{c}\), \(\mathfrak{b}\mathfrak{c}\) are principal ideals. Since it follows immediately from this definition that two ideals equivalent to a third are also equivalent to each other, the system \(A\) of all ideals equivalent to a given ideal \(\mathfrak{a}\) forms a \emph{class}, which stays unchanged if its \emph{representative} \(\mathfrak{a}\) is replaced by an arbitrary ideal belonging to the same class \(A\). The \emph{number \(h\)} of these classes is always \emph{finite;} if we choose \NFolio{O77}{13}a particular ideal from each class as its representative, as we please, then every ideal is equivalent to one and only one of these \(h\) ideals. The system of all principal ideals forms the \emph{principal class \(O\);} to each class \(A\) of ideals \(\mathfrak{a}\) there corresponds a definite \emph{opposite} or \emph{reciprocal, inverse} class \(A^{-1}\), consisting of all those ideals that become principal ideals when multiplied by the ideals \(\mathfrak{a}\). Now as \(\mathfrak{a}\) runs through all the ideals of a class \(A\), and \(\mathfrak{b}\) likewise runs through all the ideals of a class \(B\), all the products \(\mathfrak{a}\mathfrak{b}\) belong to one and the same class, called the \emph{class composed of \(A\) and \(B\)} or the \emph{product} of \(A\), \(B\), and denoted by \(AB\). This \emph{composition} or \emph{multiplication of ideal classes} obeys the laws \(AB=BA\), \((AB)C=A(BC)\), \(OA=A\), \(AA^{-1}=O\), \(A^rA^s=A^{r+s}\), \(A^h=O\), and from \(AB=AC\) it follows that \(B=C\).

The theorem \(A^h=O\) gives, in passing, the following important result when we go from the field \(\Omega\) of finite degree back to the domain of \emph{all} algebraic integers: any two integers \(\alpha\), \(\beta\) that do not both vanish have a \emph{greatest} common divisor \(\delta\) that can be written in the form \(\delta=\alpha\alpha_1+\beta\beta_1\), where \(\alpha_1\), \(\beta_1\) are also integers; of course, here too \(\delta\) can be replaced by any associate of \(\delta\).

But what is of greatest interest is to \emph{determine the number of classes \(h\)} (D. \Go{en-V71-s167}{§ 167}). Applying the principles that Dirichlet created in proving the theorem on arithmetic progressions and in finding the number of classes of binary quadratic forms leads us to consider infinite series and products of the form
\[\sum f(\mathfrak{a})=\prod\frac{1}{1-f(\mathfrak{p})},\]
where \(\mathfrak{a}\) runs through all ideals, \(\mathfrak{p}\) through all prime ideals, and \(f(\mathfrak{a})\) denotes a real or complex function that satisfies the condition \(f(\mathfrak{a}\mathfrak{b})=f(\mathfrak{a})f(\mathfrak{b})\) and is also such that the infinite series on the left has a finite sum independent of the ordering of its terms. These conditions are met if we take
\[f(\mathfrak{a})=\frac{1}{N(\mathfrak{a})^s},\quad s>1.\]
If we multiply by \((s-1)\) and divide the total sum into \(h\) partial sums, \NFolio{O77}{14}each corresponding to a particular class of ideals \(\mathfrak{a}\), then for infinitely small positive values of \((s-1)\) these sums approach a \emph{common}, finite, nonzero limit \(g\), which can be determined without difficulty from Dirichlet's fundamental investigations on units, and it follows that
\[gh=\lim\sum\frac{s-1}{N(\mathfrak{a})^s}=\lim(s-1)\prod\frac{1}{1-\frac{1}{N(\mathfrak{p})^s}}.\]

The problem of the number of classes will therefore be solved as soon as we succeed in determining the limit of the infinite series, or of the product identical to it, in a second way, namely directly from the nature of all the prime ideals \(\mathfrak{p}\) belonging to the field \(\Omega\). So far this has succeeded only for fields arising from cyclotomy (which include all quadratic fields), and a close look at these cases leads to the conviction --- strengthened in my own case by my investigations, soon to be published, into the number of ideal classes in cubic fields --- that a \emph{general} solution to the problem of the number of classes will be reached by this route only when we know in full the algebraic constitution of every field and its connection with its ideals --- a goal from which we are still extraordinarily far. Besides, the theory of transcendental functions seems to need much more precise development.

A few words remain to be said about the relation between the ideals of a field and the corresponding \emph{decomposable forms} (D. \Go{en-V71-s165}{§ 165}). If \(\mathfrak{a}\) is a fixed ideal, there are always \(n\) particular numbers \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) in \(\mathfrak{a}\) such that all the numbers \(\alpha\) of the ideal \(\mathfrak{a}\) are represented by the expression
\[\alpha=x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n\]
when the variables \(x_1\), \(x_2\cdots x_n\) run through all the rational integers. The system of numbers \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) is called a \emph{basis of} \(\mathfrak{a}\). Forming the product of all \(n\) expressions conjugate to \(\alpha\) gives
\[N(\alpha)=N(\mathfrak{a})X,\]
\NFolio{O77}{15}where \(X\) denotes a homogeneous function of the \(n\)th degree in the variables \(x_1\), \(x_2\cdots x_n\); the coefficients of this decomposable form \(X\) are always rational integers with no common divisor. Since the ideal \(\mathfrak{a}\) has infinitely many different bases, there corresponds to it a \emph{class} of infinitely many \emph{equivalent} forms \(X\), each of which can be transformed into any of the others by linear substitutions with rational integer coefficients. But the same forms also arise from every ideal equivalent to \(\mathfrak{a}\), and consequently to each ideal class there corresponds a definite class of forms. The multiplication of ideals and ideal classes leads to the composition of forms and classes of forms.

But these forms \(X\) make up only an infinitely small part of all the possible forms belonging to the field \(\Omega\). For if by the \emph{determinant} of a function \(F\) of \(n\) variables \(h_1\), \(h_2\cdots h_n\) formed from \(n\) homogeneous linear factors \(f_1\), \(f_2\cdots f_n\) we mean the square of the functional determinant
\[\sum\pm\frac{\partial f_1}{\partial h_1}\frac{\partial f_2}{\partial h_2}\cdots\frac{\partial f_n}{\partial h_n},\]
it follows easily that the determinant of all the forms \(X\) considered above agrees with the fundamental number \(D=\Delta(\Omega)\) of the field \(\Omega\); in the case \(n=2\), for example, we would arrive only at binary forms \(ax^2+bxy+cy^2\) whose determinant \(b^2-4ac=D\) is not divisible by any odd square and is either \(\equiv 1\Mod{4}\) or \(\equiv 8\), \(12\Mod{16}\)\Fn{The definition above of the determinant of a form does not quite agree with Gauss's for the case \(n=2\); but this can hardly be avoided if it is to hold generally for every degree \(n\), and even in the special case \(n=2\) many phenomena speak in its favor, though I cannot go further into the reasons here.}.

Now to set up a more general theory of the forms belonging to a field \(\Omega\), we must, as I remarked before (D. \Go{en-V71-s165}{§ 165}), extend the concept of an ideal so that the domain \(\mathfrak{o}\) we have considered so far, which includes \emph{all} the integers of the field, is replaced by more restricted domains \(\mathfrak{o}'\), which I have called \emph{orders} in keeping with Gauss's terminology in the theory of binary quadratic forms. This extension is the next subject of this paper.

\NFolio{O77}{16}\Head{\SecMark{O77-s2}{§ 2. Theorems from the Theory of Modules}§. 2.}
\Head{Theorems from the Theory of Modules.}
To get there, and in particular to avoid constantly repeating how new systems of numbers are formed from certain systems, we need to insert here a few very simple and at the same time very general theorems about such systems, which I have called \emph{modules} (D. \Go{en-V71-s161}{§ 161}). Since the concept of an ideal is included in that of a module as a special case, it makes sense in a systematic presentation to put the theory of modules before the theory of ideals. Here it will be enough to develop a few of the main concepts and state a few theorems, whose proofs I omit because anyone will easily find them (cf. D. \Go{en-V71-s161}{§ 161} and B. \Go{en-F76-s1}{§§ 1} to 4). Since some of these theorems can be stated in words only rather cumbersomely, I venture to shorten their expression by introducing a notation, and I hope that for this reason my use of the signs \(>\), \(<\), \(+\), \(-\) will be excused. I will only add that in what follows the restriction to the numbers of a field of finite degree falls away altogether, so that the word \emph{number} is always used in its most general sense.

1°. A system \(\mathfrak{m}\) of real or complex numbers is called a \emph{module} if all sums and differences of these numbers belong to the same system \(\mathfrak{m}\). The number \(0\) is found in every module, and it also forms a module by itself. A module \(\mathfrak{m}\) is called \emph{divisible} by a module \(\mathfrak{a}\), or a \emph{multiple} of \(\mathfrak{a}\), if all the numbers of the module \(\mathfrak{m}\) are also contained in \(\mathfrak{a}\); at the same time, \(\mathfrak{a}\) is called a \emph{divisor} of \(\mathfrak{m}\), and to denote the divisibility of \(\mathfrak{m}\) by \(\mathfrak{a}\) we write either \(\mathfrak{m}>\mathfrak{a}\) or \(\mathfrak{a}<\mathfrak{m}\). If each of the two modules \(\mathfrak{m}\), \(\mathfrak{a}\) is divisible by the other, they are identical, as indicated by \(\mathfrak{m}=\mathfrak{a}\). From \(\mathfrak{m}>\mathfrak{a}\) and \(\mathfrak{a}>\mathfrak{d}\) it follows that \(\mathfrak{m}>\mathfrak{d}\). If \(\mathfrak{a}\) and \(\mathfrak{b}\) are two arbitrary modules, then the system of all the numbers that belong to both modules is itself a module, and indeed a multiple of \(\mathfrak{a}\) and of \(\mathfrak{b}\), to be denoted by \(\mathfrak{a}-\mathfrak{b}=\mathfrak{b}-\mathfrak{a}\); it is called the \emph{least common multiple of} \(\mathfrak{a}\) and \(\mathfrak{b}\), because every common multiple of \(\mathfrak{a}\) and \(\mathfrak{b}\) is divisible by \(\mathfrak{a}-\mathfrak{b}\). If \NFolio{O77}{17}\(\alpha\) runs through all the numbers of a module \(\mathfrak{a}\) and \(\beta\) likewise through all the numbers of a module \(\mathfrak{b}\), then the system of all numbers of the form \(\alpha+\beta\) is a module, and indeed a divisor of \(\mathfrak{a}\) and of \(\mathfrak{b}\), to be denoted by \(\mathfrak{a}+\mathfrak{b}=\mathfrak{b}+\mathfrak{a}\); it is called the \emph{greatest common divisor of} \(\mathfrak{a}\) and \(\mathfrak{b}\), because every common divisor of \(\mathfrak{a}\) and \(\mathfrak{b}\) is also a divisor of \(\mathfrak{a}+\mathfrak{b}\). These concepts can easily be extended to arbitrarily many, even infinitely many, modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\cdots\), and it is easy to prove the following two characteristic theorems:
\[\begin{aligned}(\mathfrak{a}+\mathfrak{b})-(\mathfrak{a}+\mathfrak{c})&=\mathfrak{a}+(\mathfrak{b}-(\mathfrak{a}+\mathfrak{c}))\\ (\mathfrak{a}-\mathfrak{b})+(\mathfrak{a}-\mathfrak{c})&=\mathfrak{a}-(\mathfrak{b}+(\mathfrak{a}-\mathfrak{c})).\end{aligned}\]
They bring out the dualism that runs throughout the relation between the concepts of least common multiple and greatest common divisor.

2°. Two numbers \(\alpha\), \(\beta\) are called \emph{congruent} or \emph{incongruent with respect to a module} \(\mathfrak{m}\) according as their difference \(\alpha-\beta\) is or is not contained in \(\mathfrak{m}\); congruence is expressed by \(\alpha\equiv\beta\Mod{\mathfrak{m}}\). All numbers congruent to a particular number modulo \(\mathfrak{m}\) form a \emph{number class} \(\Mod{\mathfrak{m}}\). Several numbers are called incongruent \(\Mod{\mathfrak{m}}\) if each of them is incongruent \(\Mod{\mathfrak{m}}\) to every one of the others. If \(\mathfrak{a}\) and \(\mathfrak{b}\) are two arbitrary modules, it may be that \(\mathfrak{a}\) contains only finitely many pairwise incongruent numbers with respect to \(\mathfrak{b}\), in which case this number is to be denoted by the symbol \((\mathfrak{a}, \mathfrak{b})\); but if \(\mathfrak{a}\) contains infinitely many numbers pairwise incongruent with respect to \(\mathfrak{b}\), we set \((\mathfrak{a}, \mathfrak{b})=0\), since this keeps certain theorems about determinants valid in general. In both cases we have
\[(\mathfrak{a}, \mathfrak{b})=(\mathfrak{a}, \mathfrak{a}-\mathfrak{b})=(\mathfrak{a}+\mathfrak{b}, \mathfrak{b});\]
if \(\mathfrak{a}>\mathfrak{b}\), then \((\mathfrak{a}, \mathfrak{b})=1\), and conversely. If, further, \(\mathfrak{m}>\mathfrak{a}>\mathfrak{d}\), then
\[(\mathfrak{d}, \mathfrak{m})=(\mathfrak{d}, \mathfrak{a})(\mathfrak{a}, \mathfrak{m}).\]
By combining the two theorems we get many others that can be passed over here. If \(\varrho\) and \(\sigma\) are two given numbers, then the system of the two congruences
\[\omega\equiv\varrho\Mod{\mathfrak{a}},\quad \omega\equiv\sigma\Mod{\mathfrak{b}}\]
has common roots \(\omega\) if and only if
\[\varrho\equiv\sigma\Mod{\mathfrak{a}+\mathfrak{b}},\]
and all these numbers \(\omega\) form a particular number class \(\Mod{\mathfrak{a}-\mathfrak{b}}\).

\NFolio{O77}{18}3°. If \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) are constants while \(x_1\), \(x_2\cdots x_n\) run through all rational integers, then all the numbers \(\alpha\) expressible in the form
\[\alpha=x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n\]
make up a module \(\mathfrak{a}\), which is to be called a \emph{finite module} and denoted by \([\alpha_1, \alpha_2\cdots\alpha_n]\); the constants \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) form a \emph{basis of the module} \(\mathfrak{a}\). The module \([1]\) is the system of all rational integers. If every number of such a finite module \(\mathfrak{a}=[\alpha_1, \alpha_2\cdots\alpha_n]\) can be turned into a number of a module \(\mathfrak{b}\) by multiplying it by a rational number different from \(0\), then \((\mathfrak{a}, \mathfrak{b})\) is different from \(0\), and \(\mathfrak{a}-\mathfrak{b}\) is a finite module. We can choose the rational integers \(a\) so that the \(n\) numbers
\[\begin{array}{rl}\mu_1&=a_1'\alpha_1\\ \mu_2&=a_1''\alpha_1+a_2''\alpha_2\\ \mu_3&=a_1'''\alpha_1+a_2'''\alpha_2+a_3'''\alpha_3\\ \hdotsfor{2}\\ \mu_n&=a_1^{(n)}\alpha_1+a_2^{(n)}\alpha_2+a_3^{(n)}\alpha_3+\cdots+a_n^{(n)}\alpha_n\end{array}\]
form a basis of \(\mathfrak{a}-\mathfrak{b}\) and at the same time
\[(\mathfrak{a}, \mathfrak{b})=(\mathfrak{a}, \mathfrak{a}-\mathfrak{b})=a_1'a_2''a_3'''\cdots a_n^{(n)};\]
if we subject the \(n\) rational integers \(x_1'\), \(x_2'\cdots x_n'\) to the \(n\) conditions
\[0\leqq x_r'<a_r^{(r)},\]
then the corresponding numbers in \(\mathfrak{a}\),
\[\alpha'=x_1'\alpha_1+x_2'\alpha_2+\cdots+x_n'\alpha_n,\]
whose number is \(=(\mathfrak{a}, \mathfrak{b})\), are all incongruent \(\Mod{\mathfrak{b}}\) and hence also incongruent \(\Mod{\mathfrak{a}-\mathfrak{b}}\).

4°. A system of \(n\) numbers \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) is to be called an \emph{irreducible} system, and these numbers are to be called \emph{independent} of each other, if the sum
\[\alpha=x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n,\]
for every system of rational numbers \(x_1\), \(x_2\cdots x_n\) that do not all vanish, \NFolio{O77}{19}takes a value different from \(0\). If we now again have \(\mathfrak{a}=[\alpha_1, \alpha_2\ldots\alpha_n]\), and the basis numbers of a module \(\mathfrak{m}=[\mu_1, \mu_2\cdots\mu_n]\) are of the form
\[\begin{array}{rl}\mu_1&=a_1'\alpha_1+a_2'\alpha_2+\cdots+a_n'\alpha_n\\ \mu_2&=a_1''\alpha_1+a_2''\alpha_2+\cdots+a_n''\alpha_n\\ \hdotsfor{2}\\ \mu_n&=a_1^{(n)}\alpha_1+a_2^{(n)}\alpha_2+\cdots+a_n^{(n)}\alpha_n,\end{array}\]
where the coefficients \(a\) are rational integers, then
\[(\mathfrak{a}, \mathfrak{m})=\pm\sum\pm a_1'a_2''\cdots a_n^{(n)}.\]
The following theorem is also of particular importance: if a basis of a finite module \(\mathfrak{a}\) consists of \(m\) numbers \(\alpha_1'\), \(\alpha_2'\cdots\alpha_m'\), but only \(n\) of them are independent of each other, there is always a basis of the same module \(\mathfrak{a}\) consisting of \(n\) independent numbers \(\alpha_1\), \(\alpha_2\cdots\alpha_n\).

5°. If \(\alpha\) runs through all the numbers of a module \(\mathfrak{a}\) and \(\beta\) likewise through all the numbers of a module \(\mathfrak{b}\), then the products \(\alpha\beta\) and all sums of such products form a module, which is to be called the \emph{product} of the \emph{factors} \(\mathfrak{a}\) and \(\mathfrak{b}\) and denoted by \(\mathfrak{a}\mathfrak{b}\), but which need not be divisible by either \(\mathfrak{a}\) or \(\mathfrak{b}\). Obviously \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\) and \((\mathfrak{a}\mathfrak{b})\mathfrak{c}=\mathfrak{a}(\mathfrak{b}\mathfrak{c})=\mathfrak{a}\mathfrak{b}\mathfrak{c}\); the meaning of a \emph{power} \(\mathfrak{a}^r\) goes without saying. From \(\mathfrak{a}'>\mathfrak{a}\) and \(\mathfrak{b}'>\mathfrak{b}\) it follows that \(\mathfrak{a}'\mathfrak{b}'>\mathfrak{a}\mathfrak{b}\); we also have
\[\begin{gathered}(\mathfrak{a}+\mathfrak{b})\mathfrak{c}=\mathfrak{a}\mathfrak{c}+\mathfrak{b}\mathfrak{c};\\ (\mathfrak{a}-\mathfrak{b})\mathfrak{c}>\mathfrak{a}\mathfrak{c}-\mathfrak{b}\mathfrak{c};\\ (\mathfrak{a}+\mathfrak{b})(\mathfrak{a}-\mathfrak{b})>\mathfrak{a}\mathfrak{b}.\end{gathered}\]
If, further, \([1]>\mathfrak{o}\), then \(\mathfrak{a}>\mathfrak{o}\mathfrak{a}\), since \(\mathfrak{a}[1]=\mathfrak{a}\). If \(\mathfrak{b}\) is a one-term module \([\mu]\), then the product \(\mathfrak{a}\mathfrak{b}\) consists of the products \(\alpha\mu\), where \(\alpha\) runs through all the numbers of the module \(\mathfrak{a}\); for convenience, such a product \(\mathfrak{a}[\mu]\) is to be denoted by \(\mathfrak{a}\mu=\mu\mathfrak{a}\). Then \((\mathfrak{a}\mu)\nu=\mathfrak{a}(\mu\nu)\), and \(\mathfrak{a}\mu=\mathfrak{a}'\mu\) always implies \(\mathfrak{a}=\mathfrak{a}'\) if \(\mu\) is different from \(0\).

6°. If \(\mathfrak{a}\) is an arbitrary module, then the system \(\mathfrak{o}\) of all numbers \(\omega\) for which the product satisfies \(\mathfrak{a}\omega>\mathfrak{a}\) forms a module, which is to be called the \emph{order of the module} \(\mathfrak{a}\) and is obviously always a divisor of the module \([1]\); it follows immediately that \(\mathfrak{a}\mathfrak{o}=\mathfrak{a}\) and \(\mathfrak{o}^2=\mathfrak{o}\). Conversely, every module \NFolio{O77}{20}\(\mathfrak{o}\) that is a divisor of \([1]\) and of \(\mathfrak{o}^2\) is an order, namely that of the module \(\mathfrak{o}\) itself. The concept of an order is really only a special case of the concept of the \emph{quotient} \(\mathfrak{a}:\mathfrak{b}\) of two arbitrary modules \(\mathfrak{a}\), \(\mathfrak{b}\), by which we mean the greatest common divisor of all modules \(\mathfrak{c}\) for which the product \(\mathfrak{b}\mathfrak{c}\) is divisible by \(\mathfrak{a}\); the order \(\mathfrak{o}\) of a module \(\mathfrak{a}\) is, in fact, identical to the quotient \(\mathfrak{a}:\mathfrak{a}\), and the characteristic property of every order \(\mathfrak{o}\) is expressed by the equation \(\mathfrak{o}:\mathfrak{o}=\mathfrak{o}\). But we will make no use of the concept of the quotient in this paper.

\Head{\SecMark{O77-s3}{§ 3. Orders in a Field of Finite Degree}§. 3.}
\Head{Orders in a Field of Finite Degree.}
After these general preparations, we return for good to the numbers of a field \(\Omega\) of finite degree \(n\), and begin by restricting the concept of a module so that a module \(\mathfrak{a}\) will always mean a finite module \([\alpha_1, \alpha_2\cdots\alpha_n]\) whose basis numbers \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) also form a basis of the field \(\Omega\) (\Go{en-O77-s1}{§ 1}) and are therefore independent of each other (\Go{en-O77-s2}{§ 2}, 4°). Since every number of the field \(\Omega\) can thus be turned into a number of the module \(\mathfrak{a}\) by multiplying it by a rational number different from \(0\), it follows very easily from the preceding general theorems that the least common multiple, the greatest common divisor, and likewise the product (and the quotient too) of any two such modules \(\mathfrak{a}\), \(\mathfrak{b}\) are always again modules of this kind, and that \((\mathfrak{a}, \mathfrak{b})\) is always different from \(0\). If, moreover, as before and as we shall always do from now on, we take \(\mathfrak{o}\) to mean the domain of \emph{all} integers of the field \(\Omega\), then the definition of an ideal \(\mathfrak{m}\) (\Go{en-O77-s1}{§ 1}, 1°) comes down to this: \(\mathfrak{m}\) is a module divisible by \(\mathfrak{o}\) (I) and satisfies the condition \(\mathfrak{o}\mathfrak{m}=\mathfrak{m}\) (II). Theorems 5°, 6°, and 9° of that section then say no more than that the least common multiple, the greatest common divisor, and the product of any two ideals are again ideals; the norm of an ideal \(\mathfrak{m}\) is \(=(\mathfrak{o}, \mathfrak{m})\).

\NFolio{O77}{21}For the proposed extension of the concept of an ideal, what matters above all is the constitution of the \emph{order} \(\mathfrak{o}'\) of an arbitrary module \(\mathfrak{a}=[\alpha_1, \alpha_2\cdots\alpha_n]\) (\Go{en-O77-s2}{§ 2}, 6°). For a number \(\omega'\) to belong to the order \(\mathfrak{o}'\) of the module \(\mathfrak{a}\), it is obviously necessary and sufficient that the \(n\) products \(\omega'\alpha_1\), \(\omega'\alpha_2\cdots\omega'\alpha_n\) be contained in \(\mathfrak{a}\), that is, that
\[\begin{array}{rl}\omega'\alpha_1&=x_1'\alpha_1+x_2'\alpha_2+\cdots+x_n'\alpha_n\\ \omega'\alpha_2&=x_1''\alpha_1+x_2''\alpha_2+\cdots+x_n''\alpha_n\\ \hdotsfor{2}\\ \omega'\alpha_n&=x_1^{(n)}\alpha_1+x_2^{(n)}\alpha_2+\cdots+x_n^{(n)}\alpha_n,\end{array}\]
where the \(n^2\) coefficients \(x\) are all rational \emph{integers}. First, each of these equations on its own shows that \(\omega'\) is a number of the field \(\Omega\), and if we eliminate the \(n\) numbers \(\alpha_1\), \(\alpha_2\cdots\alpha_n\), we get
\[\begin{vmatrix}x_1'-\omega',&x_2'&\cdots&x_n'\\ x_1'',&x_2''-\omega'&\cdots&x_n''\\ \hdotsfor{4}\\ x_1^{(n)},&x_2^{(n)}&\cdots&x_n^{(n)}-\omega'\end{vmatrix}=0;\]
that is, \(\omega'\) is an algebraic integer and so is contained in the domain \(\mathfrak{o}\); hence \(\mathfrak{o}'\) is a \emph{multiple of} \(\mathfrak{o}\). If for a moment we take \(\omega'\) to be an \emph{arbitrary} number of the field \(\Omega\), then the \(n\) products \(\omega'\alpha_1\), \(\omega'\alpha_2\cdots\omega'\alpha_n\) also belong to the field \(\Omega\), and so, since \(\alpha_1\), \(\alpha_2\cdots\alpha_n\) form a basis of the field \(\Omega\), we again have \(n\) equations of the form above, but the \(n^2\) rational coefficients \(x\) need no longer be integers. There will then always be a rational number \(m\) different from \(0\) such that all \(n^2\) products \(mx\) are \emph{integers}, and so the product \(m\omega'\) will be a number of the order \(\mathfrak{o}'\). Every number of the field \(\Omega\), and hence every number of the domain \(\mathfrak{o}\), can therefore be turned into a number of the order \(\mathfrak{o}'\) by multiplying it by a rational number different from \(0\), and since the domain \(\mathfrak{o}=[\omega_1, \omega_2\cdots\omega_n]\) is a divisor of \(\mathfrak{o}'\), it follows (by \Go{en-O77-s2}{§ 2}, 3°) that \(\mathfrak{o}'\) is a finite module \([\omega_1', \omega_2'\cdots\omega_n']\) whose basis numbers are related to those of \(\mathfrak{o}\) by \(n\) equations of the form \NFolio{O77}{22}\[\begin{array}{rl}\omega_1'&=k_1'\omega_1+k_2'\omega_2+\cdots+k_n'\omega_n\\ \omega_2'&=k_1''\omega_1+k_2''\omega_2+\cdots+k_n''\omega_n\\ \hdotsfor{2}\\ \omega_n'&=k_1^{(n)}\omega_1+k_2^{(n)}\omega_2+\cdots+k_n^{(n)}\omega_n,\end{array}\]
whose coefficients are rational integers and have a positive determinant different from \(0\):
\[\sum\pm k_1'k_2''\ldots k_n^{(n)}=(\mathfrak{o}, \mathfrak{o}')=k.\]
The characteristic properties of such an order \(\mathfrak{o}'\) are therefore (\Go{en-O77-s2}{§ 2}, 6°) the following:

1°. \(\mathfrak{o}'\) is a module, in the restricted sense of the word given above, that is divisible by \(\mathfrak{o}\); all the numbers contained in \(\mathfrak{o}'\) are integers of the field \(\Omega\).

2°. \(\mathfrak{o}'\) is a divisor of \([1]\), that is, all rational integers are contained in \(\mathfrak{o}'\).

3°. \(\mathfrak{o}'\) is a divisor of \(\mathfrak{o}'^2\), that is, every product of two numbers contained in \(\mathfrak{o}'\) also belongs to the system \(\mathfrak{o}'\). It then follows from 2° that \(\mathfrak{o}'^2=\mathfrak{o}'\).

By inverting the equations above we now see that the \(n\) products \(k\omega_1\), \(k\omega_2\cdots k\omega_n\) belong to the order \(\mathfrak{o}'\), and consequently the principal ideal \(\mathfrak{o}k\) is divisible by \(\mathfrak{o}'\). Since, further, the greatest common divisor of any two ideals divisible by \(\mathfrak{o}'\) is itself again an ideal divisible by \(\mathfrak{o}'\), among these ideals divisible by \(\mathfrak{o}'\) there is a single, completely determined ideal \(\mathfrak{k}\) of smallest norm, and the ideals in question are (by \Go{en-O77-s1}{§ 1}, 10°) exactly all the products \(\mathfrak{a}\mathfrak{k}\) as \(\mathfrak{a}\) runs through all ideals. This ideal \(\mathfrak{k}\) is to be called the \emph{conductor of the order} \(\mathfrak{o}'\). Since the principal ideal \(\mathfrak{o}k\) is divisible by \(\mathfrak{o}'\) and therefore also by \(\mathfrak{k}\), its norm \(k^n\) is divisible by
\[N(\mathfrak{k})=(\mathfrak{o}, \mathfrak{k})=(\mathfrak{o}, \mathfrak{o}')(\mathfrak{o}', \mathfrak{k})=k(\mathfrak{o}', \mathfrak{k}).\]
If the conductor \(\mathfrak{k}\) of the order \(\mathfrak{o}'\) is given, along with a representative for each of the \((\mathfrak{o}', \mathfrak{k})\) number classes that make up \(\mathfrak{o}'\), then \(\mathfrak{o}'\) is completely defined. Not every ideal \(\mathfrak{k}\) can be the conductor of an order; a certain condition is required, and it is not very hard to find. But deriving it and going more closely into the constitution of orders in general would take us too far here. The domain \(\mathfrak{o}\) is obviously itself an order and is also its own conductor.

\NFolio{O77}{23}\Head{\SecMark{O77-s4}{§ 4. Ideals of the Order o'}§. 4.}
\Head{Ideals of the Order \(\mathfrak{o}'\).}
Now let \(\mathfrak{o}'\) be a particular order in the field \(\Omega\), and let \(\mathfrak{k}\) be its conductor. We will call a system \(\mathfrak{a}'\) of infinitely many numbers an \emph{ideal of the order} \(\mathfrak{o}'\) or, for short, an \emph{ideal in} \(\mathfrak{o}'\), if it satisfies the following three conditions:

I. The sums and differences of any two numbers contained in \(\mathfrak{a}'\) also belong to the system \(\mathfrak{a}'\); that is, \(\mathfrak{a}'\) is a module in the most general sense of the word.

II. Every product of a number of the system \(\mathfrak{a}'\) and a number of the order \(\mathfrak{o}'\) is a number of the system \(\mathfrak{a}'\); that is, \(\mathfrak{o}'\mathfrak{a}'\) is divisible by \(\mathfrak{a}'\) and hence is also \(=\mathfrak{a}'\), since \(\mathfrak{o}'\) is a divisor of \([1]\).

III. The greatest common divisor \(\mathfrak{a}'+\mathfrak{k}\) of \(\mathfrak{a}'\) and \(\mathfrak{k}\) is \(=\mathfrak{o}'\).

If the order \(\mathfrak{o}'\) is identical to \(\mathfrak{o}\), this definition of an ideal \(\mathfrak{a}'\) in \(\mathfrak{o}'\) becomes exactly the earlier definition (\Go{en-O77-s1}{§ 1}, 1°) of an ideal, since the third condition amounts only to saying that \(\mathfrak{a}'\) is divisible by \(\mathfrak{o}\). From now on, therefore, we shall have to call these ideals \emph{ideals in} \(\mathfrak{o}\) whenever there is a danger of misunderstanding. In what follows we always assume that \(\mathfrak{o}'\) is different from \(\mathfrak{o}\).

Now let \(\alpha'\) be an arbitrary number other than \(0\) in \(\mathfrak{a}'\), and let the \(n\) numbers \(\omega_1'\), \(\omega_2'\cdots\omega_n'\) form a basis of the order \(\mathfrak{o}'\). Then the \(n\) products \(\alpha'\omega_1'\), \(\alpha'\omega_2'\cdots\alpha'\omega_n'\), which are contained in \(\mathfrak{a}'\) by II, are independent of each other and therefore form a basis of the field \(\Omega\); hence every number of the field can be turned into a number of the ideal \(\mathfrak{a}'\) by multiplying it by a rational number different from \(0\). From this it again follows easily that \(\mathfrak{a}'\) is a finite module \([\alpha_1', \alpha_2'\cdots\alpha_n']\), and thus a module in the sense of \Go{en-O77-s3}{§ 3}. The basis numbers have the form
\[\begin{array}{rl}\alpha_1'&=a_1'\omega_1'+a_2'\omega_2'+\cdots+a_n'\omega_n'\\ \alpha_2'&=a_1''\omega_1'+a_2''\omega_2'+\cdots+a_n''\omega_n'\\ \hdotsfor{2}\\ \alpha_n'&=a_1^{(n)}\omega_1'+a_2^{(n)}\omega_2'+\cdots+a_n^{(n)}\omega_n',\end{array}\]
\NFolio{O77}{24}where the coefficients are rational integers, and their determinant
\[\sum\pm a_1'a_2''\cdots a_n^{(n)}=(\mathfrak{o}', \mathfrak{a}')\]
is to be called the \emph{norm} of the ideal \(\mathfrak{a}'\) and denoted by \(N'(\mathfrak{a}')\).

It also follows easily that \(\mathfrak{o}'\) is the order of the ideal \(\mathfrak{a}'\). In fact, this order, which we will denote by \(\mathfrak{o}_1\), consists by definition (\Go{en-O77-s2}{§ 2}, 6°) of \emph{all} numbers \(\omega_1\) for which \(\mathfrak{a}'\omega_1>\mathfrak{a}'\), and since (by II) \(\mathfrak{a}'\mathfrak{o}'=\mathfrak{a}'\), we certainly have \(\mathfrak{o}'>\mathfrak{o}_1\), and it remains only to prove that conversely \(\mathfrak{o}_1>\mathfrak{o}'\). Now since \(\mathfrak{a}'\) is a finite module of the field and consequently (by \Go{en-O77-s3}{§ 3}, 1° and 2°) \([1]>\mathfrak{o}_1>\mathfrak{o}\), it follows that \(\mathfrak{k}[1]>\mathfrak{k}\mathfrak{o}_1>\mathfrak{k}\mathfrak{o}\), and hence \(\mathfrak{k}\mathfrak{o}_1=\mathfrak{k}\), since \(\mathfrak{k}[1]=\mathfrak{k}\mathfrak{o}=\mathfrak{k}\). Since, in addition, (by \Go{en-O77-s2}{§ 2}, 6°) \(\mathfrak{a}'\mathfrak{o}_1=\mathfrak{a}'\), and (by III) \(\mathfrak{o}'=\mathfrak{k}+\mathfrak{a}'\), it follows that \(\mathfrak{o}'\mathfrak{o}_1=\mathfrak{k}\mathfrak{o}_1+\mathfrak{a}'\mathfrak{o}_1=\mathfrak{k}+\mathfrak{a}'\), and so \(\mathfrak{o}'\mathfrak{o}_1=\mathfrak{o}'\); but \([1]>\mathfrak{o}'\), so we also have \([1]\mathfrak{o}_1>\mathfrak{o}'\mathfrak{o}_1\), that is, \(\mathfrak{o}_1>\mathfrak{o}'\), which was to be proved.

If, further, \(\mathfrak{a}'\) and \(\mathfrak{b}'\) are two arbitrary ideals in \(\mathfrak{o}'\), it is easy to see that \(\mathfrak{a}'-\mathfrak{b}'\), \(\mathfrak{a}'+\mathfrak{b}'\), \(\mathfrak{a}'\mathfrak{b}'\) are also ideals in \(\mathfrak{o}'\), and that \(\mathfrak{a}'\mathfrak{b}'\) is divisible by both \(\mathfrak{a}'\) and \(\mathfrak{b}'\). For brevity I will consider only the product. Since \(\mathfrak{o}'\mathfrak{a}'=\mathfrak{a}'\), it follows that \(\mathfrak{o}'(\mathfrak{a}'\mathfrak{b}')=(\mathfrak{o}'\mathfrak{a}')\mathfrak{b}'=\mathfrak{a}'\mathfrak{b}'\), so \(\mathfrak{a}'\mathfrak{b}'\) has property II. Since, further, \(\mathfrak{b}'>\mathfrak{o}'\) and \(\mathfrak{o}'\mathfrak{a}'=\mathfrak{a}'\), it follows that \(\mathfrak{a}'\mathfrak{b}'>\mathfrak{a}'\); likewise, \(\mathfrak{a}'\mathfrak{b}'\) is divisible by \(\mathfrak{b}'\). Finally, since \(\mathfrak{o}'=\mathfrak{a}'+\mathfrak{k}\), it follows that \(\mathfrak{b}'=\mathfrak{o}'\mathfrak{b}'=\mathfrak{a}'\mathfrak{b}'+\mathfrak{k}\mathfrak{b}'\), and so \(\mathfrak{o}'=\mathfrak{b}'+\mathfrak{k}=\mathfrak{a}'\mathfrak{b}'+\mathfrak{k}\mathfrak{b}'+\mathfrak{k}\). Now since \(\mathfrak{k}=\mathfrak{k}\mathfrak{o}\) and \(\mathfrak{b}'>\mathfrak{o}\), it follows that \(\mathfrak{k}\mathfrak{b}'+\mathfrak{k}=\mathfrak{k}(\mathfrak{b}'+\mathfrak{o})=\mathfrak{k}\mathfrak{o}=\mathfrak{k}\), and so \(\mathfrak{o}'=\mathfrak{a}'\mathfrak{b}'+\mathfrak{k}\), which also establishes property III for \(\mathfrak{a}'\mathfrak{b}'\).

\Head{\SecMark{O77-s5}{§ 5. Correspondence between the Ideals in o' and o}§. 5.}
\Head{Correspondence between the Ideals in \(\mathfrak{o}'\) and \(\mathfrak{o}\).}
We could now develop a theory of ideals in \(\mathfrak{o}'\) that would run completely parallel to the earlier theory of ideals in \(\mathfrak{o}\), both in its theorems and in their proofs. But it is much more convenient to reduce the new theory to the old one. The following theorems do this.

1°. \emph{If \(\mathfrak{a}'\) is an ideal in \(\mathfrak{o}'\), then \(\mathfrak{o}\mathfrak{a}'\) is an ideal in \(\mathfrak{o}\), and indeed an ideal relatively prime to \(\mathfrak{k}\); at the same time \(\mathfrak{a}'\) is the least common multiple and \(\mathfrak{o}\) the greatest common \NFolio{O77}{25}divisor of \(\mathfrak{o}'\) and \(\mathfrak{o}\mathfrak{a}'\), and consequently \(N'(\mathfrak{a}')=N(\mathfrak{o}\mathfrak{a}')\). If, further, \(\mathfrak{b}'\) is also an ideal in \(\mathfrak{o}'\) and \(\mathfrak{o}\mathfrak{a}'=\mathfrak{o}\mathfrak{b}'\), then \(\mathfrak{a}'=\mathfrak{b}'\).}

\emph{Proof}. The module \(\mathfrak{o}\mathfrak{a}'\) satisfies the condition \(\mathfrak{o}(\mathfrak{o}\mathfrak{a}')=\mathfrak{o}\mathfrak{a}'\) because \(\mathfrak{o}^2=\mathfrak{o}\), and it is divisible by \(\mathfrak{o}\mathfrak{o}'=\mathfrak{o}\) because \(\mathfrak{a}'>\mathfrak{o}'\) and \([1]>\mathfrak{o}'>\mathfrak{o}\); thus \(\mathfrak{o}\mathfrak{a}'\) is an ideal in \(\mathfrak{o}\). From \(\mathfrak{o}'=\mathfrak{a}'+\mathfrak{k}\), by multiplying by \(\mathfrak{o}\), we also get \(\mathfrak{o}=\mathfrak{o}\mathfrak{a}'+\mathfrak{k}\), so \(\mathfrak{o}\mathfrak{a}'\) and \(\mathfrak{k}\) are relatively prime ideals. It follows further (either from the known theory of ideals in \(\mathfrak{o}\) or directly) that their least common multiple is \(\mathfrak{k}-\mathfrak{o}\mathfrak{a}'=\mathfrak{k}\mathfrak{o}\mathfrak{a}'=\mathfrak{k}\mathfrak{a}'\). If we now apply the general theorem (\Go{en-O77-s2}{§ 2}, 1°)
\[(\mathfrak{a}+\mathfrak{b})-(\mathfrak{a}+\mathfrak{c})=\mathfrak{a}+(\mathfrak{b}-(\mathfrak{a}+\mathfrak{c}))\]
to the case \(\mathfrak{a}=\mathfrak{a}'\), \(\mathfrak{b}=\mathfrak{k}\), \(\mathfrak{c}=\mathfrak{o}\mathfrak{a}'\), it follows, since \(\mathfrak{a}'+\mathfrak{o}\mathfrak{a}'=(\mathfrak{o}'+\mathfrak{o})\mathfrak{a}'=\mathfrak{o}\mathfrak{a}'\), that
\[\begin{aligned}\mathfrak{o}'-\mathfrak{o}\mathfrak{a}'&=\mathfrak{a}'+(\mathfrak{k}-\mathfrak{o}\mathfrak{a}')=\mathfrak{a}'+\mathfrak{k}\mathfrak{a}'\\ &=\mathfrak{a}'(\mathfrak{o}'+\mathfrak{k})=\mathfrak{a}'\mathfrak{o}'=\mathfrak{a}'.\end{aligned}\]
We also have
\[\mathfrak{o}'+\mathfrak{o}\mathfrak{a}'=\mathfrak{k}+\mathfrak{a}'+\mathfrak{o}\mathfrak{a}'=\mathfrak{k}+\mathfrak{o}\mathfrak{a}'=\mathfrak{o}.\]
From this it follows (by \Go{en-O77-s2}{§ 2}, 2°) that
\[(\mathfrak{o}', \mathfrak{o}\mathfrak{a}')=(\mathfrak{o}', \mathfrak{a}')=(\mathfrak{o}, \mathfrak{o}\mathfrak{a}'),\]
and so \(N'(\mathfrak{a}')=N(\mathfrak{o}\mathfrak{a}')\). Finally, from \(\mathfrak{o}\mathfrak{a}'=\mathfrak{o}\mathfrak{b}'\), since \(\mathfrak{a}'=\mathfrak{o}'-\mathfrak{o}\mathfrak{a}'\) and \(\mathfrak{b}'=\mathfrak{o}'-\mathfrak{o}\mathfrak{b}'\), it follows also that \(\mathfrak{a}'=\mathfrak{b}'\), which was to be proved.

2°. \emph{If \(\mathfrak{a}\) is an ideal in \(\mathfrak{o}\), and indeed an ideal relatively prime to \(\mathfrak{k}\), then the least common multiple \(\mathfrak{a}'\) of \(\mathfrak{o}'\) and \(\mathfrak{a}\) is an ideal in \(\mathfrak{o}'\), and at the same time \(\mathfrak{o}\mathfrak{a}'=\mathfrak{a}\).}

\emph{Proof}. First, \(\mathfrak{o}'\mathfrak{a}'>\mathfrak{o}\mathfrak{a}=\mathfrak{a}\), since \(\mathfrak{o}'>\mathfrak{o}\) and \(\mathfrak{a}'>\mathfrak{a}\); also, \(\mathfrak{o}'\mathfrak{a}'>\mathfrak{o}'\), since \(\mathfrak{a}'>\mathfrak{o}'\) and \(\mathfrak{o}'\mathfrak{o}'=\mathfrak{o}'\); hence \(\mathfrak{o}'\mathfrak{a}'\) is a common multiple of \(\mathfrak{o}'\) and \(\mathfrak{a}\) and is therefore also divisible by \(\mathfrak{a}'\), that is, \(\mathfrak{a}'\) satisfies condition II. Further, by a theorem that holds for three arbitrary modules \(\mathfrak{a}\), \(\mathfrak{k}\), \(\mathfrak{o}'\) (\Go{en-O77-s2}{§ 2}, 1°), we have
\[(\mathfrak{o}'-\mathfrak{a})+(\mathfrak{o}'-\mathfrak{k})=\mathfrak{o}'-(\mathfrak{a}+(\mathfrak{o}'-\mathfrak{k})),\]
and since in our case \(\mathfrak{o}'-\mathfrak{a}=\mathfrak{a}'\), \(\mathfrak{o}'-\mathfrak{k}=\mathfrak{k}\), \(\mathfrak{a}+\mathfrak{k}=\mathfrak{o}\), \(\mathfrak{o}'-\mathfrak{o}=\mathfrak{o}'\), it follows that \(\mathfrak{a}'+\mathfrak{k}=\mathfrak{o}'\), so \(\mathfrak{a}'\) also satisfies condition III and is consequently an ideal in \(\mathfrak{o}'\). It follows (by Theorem 1°) that \(\mathfrak{o}\mathfrak{a}'\) is an ideal in \(\mathfrak{o}\) and that \(\mathfrak{o}=\mathfrak{o}\mathfrak{a}'+\mathfrak{k}\) also holds, so \(\mathfrak{a}=\mathfrak{o}\mathfrak{a}'\mathfrak{a}+\mathfrak{k}\mathfrak{a}\) as well. Now since \(\mathfrak{a}\) and \(\mathfrak{k}\) are ideals in \(\mathfrak{o}\), \NFolio{O77}{26}we have \(\mathfrak{k}\mathfrak{a}>\mathfrak{k}>\mathfrak{o}'\) and \(\mathfrak{k}\mathfrak{a}>\mathfrak{a}\), so \(\mathfrak{k}\mathfrak{a}\), as a common multiple of \(\mathfrak{o}'\) and \(\mathfrak{a}\), must be divisible by \(\mathfrak{a}'\) and hence also by \(\mathfrak{o}\mathfrak{a}'\). Now \(\mathfrak{o}\mathfrak{a}'\mathfrak{a}\) is also divisible by \(\mathfrak{o}\mathfrak{a}'\), so \(\mathfrak{o}\mathfrak{a}'\) is a common divisor of \(\mathfrak{k}\mathfrak{a}\) and \(\mathfrak{o}\mathfrak{a}'\mathfrak{a}\). It follows that \(\mathfrak{a}\), as the greatest common divisor of \(\mathfrak{o}\mathfrak{a}'\mathfrak{a}\) and \(\mathfrak{k}\mathfrak{a}\), is certainly divisible by \(\mathfrak{o}\mathfrak{a}'\); but conversely we also have \(\mathfrak{o}\mathfrak{a}'>\mathfrak{a}\), since \(\mathfrak{a}'>\mathfrak{a}\) and \(\mathfrak{o}\mathfrak{a}=\mathfrak{a}\); hence \(\mathfrak{o}\mathfrak{a}'=\mathfrak{a}\), which was to be proved.

These two theorems establish a one-to-one correspondence between all ideals \(\mathfrak{a}'\) in \(\mathfrak{o}'\) and all those ideals \(\mathfrak{a}\) in \(\mathfrak{o}\) that are relatively prime to the conductor \(\mathfrak{k}\) of the order \(\mathfrak{o}'\); the correspondence between \(\mathfrak{a}\) and \(\mathfrak{a}'\) consists in the two equations \(\mathfrak{a}=\mathfrak{o}\mathfrak{a}'\) and \(\mathfrak{a}'=\mathfrak{o}'-\mathfrak{a}\) holding at the same time. Obviously the two ideals \(\mathfrak{o}\) and \(\mathfrak{o}'\) correspond in this way.

It was already proved above (\Go{en-O77-s4}{§ 4}) that every product \(\mathfrak{a}'\mathfrak{b}'\) of two ideals \(\mathfrak{a}'\), \(\mathfrak{b}'\) in \(\mathfrak{o}'\) is again an ideal \(\mathfrak{c}'\) in \(\mathfrak{o}'\) and is divisible by both \(\mathfrak{a}'\) and \(\mathfrak{b}'\). Now since \(\mathfrak{o}^2=\mathfrak{o}\), we also have \(\mathfrak{o}\mathfrak{a}'\cdot\mathfrak{o}\mathfrak{b}'=\mathfrak{o}\mathfrak{a}'\mathfrak{b}'=\mathfrak{o}\mathfrak{c}'\), so (by \Go{en-O77-s1}{§ 1}, 9°) \(N(\mathfrak{o}\mathfrak{a}'\mathfrak{b}')=N(\mathfrak{o}\mathfrak{a}')N(\mathfrak{o}\mathfrak{b}')\), and consequently also
\[N'(\mathfrak{a}'\mathfrak{b}')=N'(\mathfrak{a}')N'(\mathfrak{b}').\]
Conversely, if \(\mathfrak{a}'\) and \(\mathfrak{c}'\) are ideals in \(\mathfrak{o}'\) and \(\mathfrak{c}'\) is divisible by \(\mathfrak{a}'\), then \(\mathfrak{o}\mathfrak{c}'>\mathfrak{o}\mathfrak{a}'\), and consequently (\Go{en-O77-s1}{§ 1}, 10°) there is one and only one ideal \(\mathfrak{b}\) in \(\mathfrak{o}\) for which \(\mathfrak{o}\mathfrak{c}'=\mathfrak{o}\mathfrak{a}'\mathfrak{b}\). Now since \(\mathfrak{o}\mathfrak{c}'\), and hence also \(\mathfrak{b}\), is an ideal relatively prime to \(\mathfrak{k}\), there is (by 2°) one and only one ideal \(\mathfrak{b}'\) in \(\mathfrak{o}'\) for which \(\mathfrak{o}\mathfrak{b}'=\mathfrak{b}\); hence \(\mathfrak{o}\mathfrak{c}'=\mathfrak{o}\mathfrak{a}'\cdot\mathfrak{o}\mathfrak{b}'=\mathfrak{o}(\mathfrak{a}'\mathfrak{b}')\), from which it follows (by 1°) that \(\mathfrak{c}'=\mathfrak{a}'\mathfrak{b}'\). Now if we also had \(\mathfrak{c}'=\mathfrak{a}'\mathfrak{d}'\) and \(\mathfrak{d}'\) were likewise an ideal in \(\mathfrak{o}'\), then \(\mathfrak{o}\mathfrak{c}'=\mathfrak{o}\mathfrak{a}'\cdot\mathfrak{o}\mathfrak{d}'=\mathfrak{o}\mathfrak{a}'\cdot\mathfrak{o}\mathfrak{b}'\), and from this it would follow (by \Go{en-O77-s1}{§ 1}, 10°) that \(\mathfrak{o}\mathfrak{d}'=\mathfrak{o}\mathfrak{b}'\), and hence also that \(\mathfrak{d}'=\mathfrak{b}'\). This proves the following theorem:

3°. \emph{If the ideal \(\mathfrak{c}'\) in \(\mathfrak{o}'\) is divisible by the ideal \(\mathfrak{a}'\) in \(\mathfrak{o}'\), there is one and only one ideal \(\mathfrak{b}'\) in \(\mathfrak{o}'\) such that \(\mathfrak{a}'\mathfrak{b}'=\mathfrak{c}'\); moreover, we always have \(N'(\mathfrak{a}'\mathfrak{b}')=N'(\mathfrak{a}')N'(\mathfrak{b}')\).}

From all this it follows at once that the laws of divisibility and multiplication for ideals in \(\mathfrak{o}'\) agree completely with the laws of divisibility for those ideals in \(\mathfrak{o}\) that are relatively prime to \(\mathfrak{k}\), and can be read off directly from the latter by the correspondence just described.

\NFolio{O77}{27}\Head{\SecMark{O77-s6}{§ 6. Principal Ideals and Ideal Classes in o'}§. 6.}
\Head{Principal Ideals and Ideal Classes in \(\mathfrak{o}'\).}
Two modules \(\mathfrak{a}\), \(\mathfrak{b}\) of the field \(\Omega\), that is, finite modules whose bases are also bases of the field (\Go{en-O77-s3}{§ 3}), are to be called \emph{equivalent} if there is a number \(\mu\) such that \(\mathfrak{a}\mu=\mathfrak{b}\) and hence, since \(\mu\) cannot vanish, also \(\mathfrak{b}\mu^{-1}=\mathfrak{a}\). Obviously \(\mu\) must be a number of the field \(\Omega\), and we will add to the preceding concept of \emph{equivalence} the restriction that \(\mathfrak{a}\) and \(\mathfrak{b}\) are to be called equivalent only if there is a number \(\mu\) of the kind just described whose \emph{norm} is also \emph{positive}; if, however, the condition \(\mathfrak{a}\mu=\mathfrak{b}\) can be satisfied only by numbers \(\mu\) whose norms are \emph{negative}, then \(\mathfrak{a}\) and \(\mathfrak{b}\) can be called \emph{half-equivalent}. If two modules \(\mathfrak{b}\), \(\mathfrak{c}\) are equivalent to a third \(\mathfrak{a}\), then \(\mathfrak{b}\) and \(\mathfrak{c}\) are obviously equivalent to each other as well. We can therefore divide the modules of the field \(\Omega\) into \emph{module classes}, each of which consists of all the modules equivalent to a particular module, the \emph{representative} of the class. All the modules in a class have the same order \(\mathfrak{o}'\), which is to be called the \emph{order of the class}; for if \(\mathfrak{a}\mu=\mathfrak{b}\) and \(\omega'\) is any number for which \(\mathfrak{a}\omega'>\mathfrak{a}\), then by multiplying by \(\mu\) or \([\mu]\) we find that \(\mathfrak{b}\omega'>\mathfrak{b}\) also holds, and conversely from this we get \(\mathfrak{a}\omega'>\mathfrak{a}\) again. As \(\mathfrak{a}\) runs through all the modules of a class \(A\), and \(\mathfrak{b}\) likewise through all the modules of a class \(B\), obviously all the products \(\mathfrak{a}\mathfrak{b}\) belong to one and the same class, which is to be called the class \emph{composed} from \(A\) and \(B\), or the \emph{product of \(A\) and \(B\)}, and denoted by \(AB\).

Here, however, we will consider only \emph{ideals}, and by an \emph{ideal class} of the order \(\mathfrak{o}'\) we mean the collection \(A'\) of all ideals in \(\mathfrak{o}'\) equivalent to a particular ideal \(\mathfrak{a}'\) in \(\mathfrak{o}'\). Every ideal equivalent to \(\mathfrak{o}'\) itself is to be called a \emph{principal ideal in} \(\mathfrak{o}'\), and the collection of all these principal ideals is to be called the \emph{principal class in} \(\mathfrak{o}'\) and denoted by \(O'\). Such a principal ideal is therefore of the form \(\mathfrak{o}'\mu\), where \(\mu\) is contained in \(\mathfrak{o}'\), since \(\mathfrak{o}'\mu\) must be divisible by \(\mathfrak{o}'\); in addition, the corresponding ideal \(\mathfrak{o}\mathfrak{o}'\mu=\mathfrak{o}\mu\) must be an ideal relatively prime to \(\mathfrak{k}\), that is, \(\mu\) must be relatively prime to \(\mathfrak{k}\) (D. \Go{en-V71-s163}{§ 163}, 7). Conversely, if the number \(\mu\) contained in \(\mathfrak{o}'\) is relatively prime to \(\mathfrak{k}\), and if \(N(\mu)>0\), then \(\mathfrak{o}'\mu\) is obviously \NFolio{O77}{28}a principal ideal in \(\mathfrak{o}'\). We now have the following theorem, which has important applications:

1°. \emph{If \(\mathfrak{a}'\) is an ideal in \(\mathfrak{o}'\) and \(\mathfrak{n}'\) a module divisible by \(\mathfrak{o}'\) that satisfies the condition \(\mathfrak{o}'\mathfrak{n}'=\mathfrak{n}'\), there is always an ideal \(\mathfrak{b}'\) in \(\mathfrak{o}'\) such that \(\mathfrak{a}'\mathfrak{b}'\) is a principal ideal in \(\mathfrak{o}'\) and \(\mathfrak{b}'+\mathfrak{n}'=\mathfrak{o}'\).}

\emph{Proof}. The module \(\mathfrak{o}\mathfrak{n}'\) is an ideal in \(\mathfrak{o}\) because it is divisible by \(\mathfrak{o}\) and satisfies the condition \(\mathfrak{o}(\mathfrak{o}\mathfrak{n}')=\mathfrak{o}\mathfrak{n}'\). Let us now decompose \(\mathfrak{o}\mathfrak{n}'\) into all its prime ideal factors (\Go{en-O77-s1}{§ 1}, 12°) and denote by \(\mathfrak{k}_1\) the product of all these prime ideals that divide \(\mathfrak{k}\), and by \(\mathfrak{n}_1\) the product of all the others, so that \(\mathfrak{o}\mathfrak{n}'=\mathfrak{k}_1\mathfrak{n}_1\). Now there is always (\Go{en-O77-s1}{§ 1}, 14° or D. \Go{en-V71-s163}{§ 163}, 7) an ideal \(\mathfrak{m}_1\) in \(\mathfrak{o}\) such that \(\mathfrak{o}\mathfrak{a}'\mathfrak{m}_1=\mathfrak{a}'\mathfrak{m}_1=\mathfrak{o}\alpha\), that is, a principal ideal in \(\mathfrak{o}\), and such that also \(\mathfrak{m}_1+\mathfrak{n}_1=\mathfrak{o}\), so that \(\mathfrak{o}\alpha+\mathfrak{a}'\mathfrak{n}_1=\mathfrak{o}\mathfrak{a}'\). Since, further, \(\mathfrak{a}'\) is an ideal in \(\mathfrak{o}'\), so that \(\mathfrak{o}\mathfrak{a}'\) is an ideal relatively prime to \(\mathfrak{k}\), the ideals \(\mathfrak{o}\mathfrak{a}'\mathfrak{n}_1=\mathfrak{a}'\mathfrak{n}_1\) and \(\mathfrak{k}\mathfrak{k}_1\) are also relatively prime, and consequently (\Go{en-O77-s2}{§ 2}, 2° or D. \Go{en-V71-s163}{§ 163}, 7) there are numbers \(\mu\) that satisfy the two simultaneous congruences
\[\mu\equiv\alpha\Mod{\mathfrak{a}'\mathfrak{n}_1},\quad \mu\equiv 1\Mod{\mathfrak{k}\mathfrak{k}_1};\]
these numbers \(\mu\) form a particular number class with respect to the module \(\mathfrak{a}'\mathfrak{n}_1\mathfrak{k}\mathfrak{k}_1=\mathfrak{k}\mathfrak{a}'\mathfrak{n}'\), and, as we will prove below, we can choose the number \(\mu\) so that \(N(\mu)>0\) as well. It now follows from the second of the two congruences above that \(\mu\) is relatively prime to \(\mathfrak{k}\mathfrak{k}_1\) and consequently also to \(\mathfrak{k}\). Since, further, \(\mathfrak{k}\mathfrak{k}_1>\mathfrak{k}>\mathfrak{o}'\), and since the number \(1\) is contained in the order \(\mathfrak{o}'\), the second congruence shows that \(\mu\) is also contained in \(\mathfrak{o}'\), so that \(\mathfrak{o}'\mu\) is a principal ideal in \(\mathfrak{o}'\). From the first congruence, given that \(\mathfrak{o}\alpha+\mathfrak{a}'\mathfrak{n}_1=\mathfrak{o}\mathfrak{a}'\), it follows further that \(\mathfrak{o}\mu+\mathfrak{a}'\mathfrak{n}_1=\mathfrak{o}\mathfrak{a}'\) as well, and consequently \(\mathfrak{o}\mu=\mathfrak{o}\mathfrak{a}'\mathfrak{b}=\mathfrak{a}'\mathfrak{b}\), where \(\mathfrak{b}\) is an ideal in \(\mathfrak{o}\) that is relatively prime to \(\mathfrak{n}_1\). Since, further, \(\mathfrak{o}\mu\), and consequently also \(\mathfrak{b}\), is an ideal relatively prime to \(\mathfrak{k}\mathfrak{k}_1\), \(\mathfrak{b}\) is also an ideal relatively prime to \(\mathfrak{k}\mathfrak{k}_1\mathfrak{n}_1=\mathfrak{k}\mathfrak{n}'\), so \(\mathfrak{b}+\mathfrak{k}\mathfrak{n}'=\mathfrak{o}\). If, further, \(\mathfrak{b}'\) denotes the ideal in \(\mathfrak{o}'\) corresponding to the ideal \(\mathfrak{b}\) (\Go{en-O77-s5}{§ 5}), then \(\mathfrak{b}=\mathfrak{o}\mathfrak{b}'\), and from \(\mathfrak{o}\mu=\mathfrak{a}'\mathfrak{b}\), that is, from \(\mathfrak{o}(\mathfrak{o}'\mu)=\mathfrak{o}(\mathfrak{a}'\mathfrak{b}')\), it follows that \(\mathfrak{o}'\mu=\mathfrak{a}'\mathfrak{b}'\). Now \(\mathfrak{k}>\mathfrak{o}'\) and by assumption \(\mathfrak{o}'\mathfrak{n}'=\mathfrak{n}'\), so \(\mathfrak{k}\mathfrak{n}'>\mathfrak{n}'\), and since we also assume \(\mathfrak{n}'>\mathfrak{o}'\), it follows that \(\mathfrak{k}\mathfrak{n}'>\mathfrak{o}'\), so \(\mathfrak{o}'-\mathfrak{k}\mathfrak{n}'=\mathfrak{k}\mathfrak{n}'\). If we therefore apply the general theorem (\Go{en-O77-s2}{§ 2}, 1°)
\[(\mathfrak{a}-\mathfrak{b})+(\mathfrak{a}-\mathfrak{c})=\mathfrak{a}-(\mathfrak{b}+(\mathfrak{a}-\mathfrak{c}))\]
\NFolio{O77}{29}to the case \(\mathfrak{a}=\mathfrak{o}'\), \(\mathfrak{c}=\mathfrak{k}\mathfrak{n}'\), and also take into account that \(\mathfrak{o}'-\mathfrak{b}=\mathfrak{b}'\) and \(\mathfrak{b}+\mathfrak{k}\mathfrak{n}'=\mathfrak{o}\), it follows that \(\mathfrak{b}'+\mathfrak{k}\mathfrak{n}'=\mathfrak{o}'-\mathfrak{o}=\mathfrak{o}'\), and from this, given that \(\mathfrak{k}\mathfrak{n}'>\mathfrak{n}'>\mathfrak{o}'\), it follows finally that \(\mathfrak{b}'+\mathfrak{n}'=\mathfrak{o}'\) as well, which was to be proved.

We still have to give the proof we set aside for the moment above, that we can choose \(\mu\) so that \(N(\mu)\) is \emph{positive}. This is obviously done by proving the following more general theorem:

2°. \emph{If \(\mathfrak{m}\) is a module of the field \(\Omega\) and \(\mu_0\) a particular number of this field, then among the numbers \(\mu\) that are \(\equiv\mu_0\Mod{\mathfrak{m}}\) there are infinitely many with a positive norm.}

\emph{Proof.} This theorem goes without saying when all the roots of the equation \(f(\theta)=0\) from which the field \(\Omega\) is derived are imaginary, and the \(n\) factors of \(N(\mu)=\mu'\mu''\cdots\mu^{(n)}\) therefore consist of \({}^1/_2n\) pairs of two numbers \(a+bi\), \(a-bi\); and if the equation has one or more real roots, we obviously need only consider the factors of \(N(\mu)\) that correspond to these roots, since the product of the others is certainly positive. Now by assumption the basis numbers of the finite module \(\mathfrak{m}\) also form a basis of the field \(\Omega\), so the number \(1\) of the field can be turned, by multiplying it by a positive rational number \(m\), into a number \(m\) of the module \(\mathfrak{m}\), and if \(h\) is an arbitrary rational integer, then \(hm\equiv 0\Mod{\mathfrak{m}}\), and consequently \(\mu=\mu_0+hm\equiv\mu_0\Mod{\mathfrak{m}}\). Obviously we can choose the rational integer \(h\) positive and so large that the factors
\[\mu'=\mu_0'+hm, \mu''=\mu_0''+hm\cdots\mu^{(n)}=\mu_0^{(n)}+hm\]
corresponding to the real roots of the equation \(f(\theta)=0\) all turn out positive. This proves the theorem.

\Head{\SecMark{O77-s7}{§ 7. Composition of Ideal Classes}§. 7.}
\Head{Composition of Ideal Classes.}
If \(\mathfrak{o}'\) and \(\mathfrak{o}''\) are two arbitrary orders of the field \(\Omega\), and \(\mathfrak{k}'\) and \(\mathfrak{k}''\) are their conductors, then obviously their product \(\mathfrak{o}'''=\mathfrak{o}'\mathfrak{o}''\) is also an order (\Go{en-O77-s3}{§ 3}), and since \(\mathfrak{o}'''\) is a common divisor of \(\mathfrak{o}'\) and \(\mathfrak{o}''\), the conductor \(\mathfrak{k}'''\) of the order \(\mathfrak{o}'''\) must also be a common divisor of \(\mathfrak{k}'\) and \(\mathfrak{k}''\). Now if \(\mathfrak{a}'\) is an arbitrary \NFolio{O77}{30}ideal in \(\mathfrak{o}'\), and \(\mathfrak{b}''\) likewise an arbitrary ideal in \(\mathfrak{o}''\), then \(\mathfrak{a}'\mathfrak{b}''=\mathfrak{c}'''\) is an ideal in \(\mathfrak{o}'''\); for from \(\mathfrak{o}'\mathfrak{a}'=\mathfrak{a}'\) and \(\mathfrak{o}''\mathfrak{b}''=\mathfrak{b}''\) it follows that \(\mathfrak{o}'''\mathfrak{c}'''=\mathfrak{o}'\mathfrak{o}''\mathfrak{a}'\mathfrak{b}''=\mathfrak{a}'\mathfrak{b}''=\mathfrak{c}'''\). Further, by multiplying \(\mathfrak{a}'+\mathfrak{k}'=\mathfrak{o}'\) and \(\mathfrak{b}''+\mathfrak{k}''=\mathfrak{o}''\) we get
\[\mathfrak{a}'\mathfrak{b}''+\mathfrak{a}'\mathfrak{k}''+\mathfrak{k}'\mathfrak{b}''+\mathfrak{k}'\mathfrak{k}''=\mathfrak{o}''',\]
and from this, since each of the ideals \(\mathfrak{a}'\mathfrak{k}''\), \(\mathfrak{k}'\mathfrak{b}''\), \(\mathfrak{k}'\mathfrak{k}''\) is divisible by \(\mathfrak{k}'''\), and \(\mathfrak{k}'''\) by \(\mathfrak{o}'''\), we get \(\mathfrak{a}'\mathfrak{b}''+\mathfrak{k}'''=\mathfrak{o}'''\). So the module \(\mathfrak{a}'\mathfrak{b}''\) has the characteristic properties of an ideal in \(\mathfrak{o}'''\) (\Go{en-O77-s4}{§ 4}), and since it has been proved in general that the order of an ideal in \(\mathfrak{o}'\) is identical to \(\mathfrak{o}'\), it follows that the order of a product of ideals is equal to the product of the orders of the factors\Fn{If, as is the case for quadratic fields, every module class also contains ideals, then the theorem above holds for products of \emph{modules} as well; but already in cubic fields there are modules that are not equivalent to any ideal, and the theorem above can no longer be extended to all products of modules. I will return to this important question on another occasion.}.

If \(\mathfrak{a}'\) is a representative of the ideal class \(A'\) in \(\mathfrak{o}'\), and \(\mathfrak{b}''\) a representative of the ideal class \(B''\) in \(\mathfrak{o}''\), then any product of an ideal from \(A'\) and an ideal from \(B''\) is of the form \(\mathfrak{a}'\mu\cdot\mathfrak{b}''\nu=\mathfrak{a}'\mathfrak{b}''(\mu\nu)\), and so is an ideal equivalent to \(\mathfrak{a}'\mathfrak{b}''\). All these products therefore belong to one and the same ideal class in \(\mathfrak{o}'''\), which (as with modules) is to be called the class \emph{composed} from \(A'\) and \(B''\), or the \emph{product} of \(A'\) and \(B''\), and denoted by \(A'B''\). If \(A\), \(B\), \(C\) denote arbitrary ideal classes of arbitrary orders, then obviously \(AB=BA\), \((AB)C=A(BC)\).

From this most general composition of ideal classes of all orders we return to considering the ideal classes of a single order \(\mathfrak{o}'\); every product of such classes belongs to the same order \(\mathfrak{o}'\), since \(\mathfrak{o}'^2=\mathfrak{o}'\). Since the product \(\mathfrak{o}'\mu\cdot\mathfrak{a}'=\mu\mathfrak{a}'\) of a principal ideal \(\mathfrak{o}'\mu\) and an arbitrary ideal \(\mathfrak{a}'\) is equivalent to the latter, it follows that \(O'A'=A'\), where \(A'\) denotes an arbitrary ideal class in \(\mathfrak{o}'\) and \(O'\) the principal class in \(\mathfrak{o}'\). Moreover, when \(\mathfrak{a}'\) is an arbitrary representative of the ideal class \(A'\) in \(\mathfrak{o}'\), there is always an ideal \(\mathfrak{b}'\) in \(\mathfrak{o}'\) such that \(\mathfrak{a}'\mathfrak{b}'\) is a principal ideal in \(\mathfrak{o}'\), so there is an ideal class \(B'\) in \(\mathfrak{o}'\) such that \(A'B'=O'\); and there is just one such class \(B'\), for if \(C'\) is also an ideal class in \(\mathfrak{o}'\) and \(A'C'=O'\), then \(A'B'C'=O'B'=O'C'=B'=C'\). This class \(B'\) is to be called the \emph{opposite}, or the \emph{reciprocal}, or \emph{inverse} class of \(A'\) and denoted by \(A'^{-1}\); obviously \(A'\) is in turn the inverse class of \(A'^{-1}\). Now \NFolio{O77}{31}if \(A'\), \(B'\), \(C'\) are arbitrary ideal classes of the same order \(\mathfrak{o}'\), then multiplying \(A'B'=A'C'\) by \(A'^{-1}\) always gives \(B'=C'\)\Fn{This theorem, as one easily sees, ceases to hold in general if the classes \(A'\), \(B'\), \(C'\) do not belong to the same order.}. If, further, \(A'\) and \(B'\) are arbitrary ideal classes of the same order \(\mathfrak{o}'\), then there is always one and only one ideal class \(C'=A'^{-1}B'\) of the order \(\mathfrak{o}'\) that satisfies the condition \(A'C'=B'\).

\Head{\SecMark{O77-s8}{§ 8. Correspondence between the Ideal Classes in o and o'}§. 8.}
\Head{Correspondence between the Ideal Classes in \(\mathfrak{o}\) and \(\mathfrak{o}'\).}
If \(\mathfrak{o}\) is again the order consisting of all integers of the field \(\Omega\), \(O\) the class of principal ideals in \(\mathfrak{o}\), and \(\mathfrak{o}'\) an arbitrary order, then each particular ideal class \(A'\) of the order \(\mathfrak{o}'\) produces a particular ideal class \(OA'=A\) of the order \(\mathfrak{o}\mathfrak{o}'=\mathfrak{o}\); for example, the principal class \(O'\) of the order \(\mathfrak{o}'\) produces \(O\) itself. Conversely, if \(A\) is an ideal class of the order \(\mathfrak{o}\), then it always contains a representative \(\mathfrak{a}\) that is an ideal relatively prime to the conductor \(\mathfrak{k}\) of the order \(\mathfrak{o}'\) (for by \Go{en-O77-s1}{§ 1}, 14° or \Go{en-O77-s6}{§ 6} or D. \Go{en-V71-s163}{§ 163}, 7, any ideal of the inverse class \(A^{-1}\) can be turned into a principal ideal by multiplying it by such an ideal \(\mathfrak{a}\), which must therefore belong to \(A\)). Then \(\mathfrak{a}'=\mathfrak{o}'-\mathfrak{a}\) is the corresponding ideal in \(\mathfrak{o}'\), and \(\mathfrak{o}\mathfrak{a}'=\mathfrak{a}\) (\Go{en-O77-s5}{§ 5}, 2°), and if \(A'\) is the ideal class in \(\mathfrak{o}'\) to which \(\mathfrak{a}'\) belongs, then \(OA'=A\); thus every ideal class \(A\) of the order \(\mathfrak{o}\) is produced in this way by \emph{at least} one ideal class \(A'\) of the order \(\mathfrak{o}'\). We now look first for \emph{all} ideal classes \(B'\) of the order \(\mathfrak{o}'\) that produce the same class \(A\), so that \(OB'=OA'\); but from this it follows that \(OB'A'^{-1}=OO'\), so if we set
\[B'A'^{-1}=M', B'=M'A',\]
we have
\[OM'=O.\]
Conversely, if \(M'\) is an ideal class of the order \(\mathfrak{o}'\) that satisfies the preceding condition, and if \(B'=M'A'\), then we do indeed have \(OB'=OA'\).

The complex \(\mathfrak{M}'\) of all these ideal classes \(M'\), among which are \(O'\) and every inverse class \(M'^{-1}\), has the character of a \emph{group}, in that \NFolio{O77}{32}the product of any two such classes \(M'\) obviously belongs again to the same complex \(\mathfrak{M}'\). The following sections will show that the number of these classes \(M'\) is finite; let us denote it by \(m\) and first establish what it means for the problem that is the main subject of this paper. If \(A'\) is a particular ideal class in \(\mathfrak{o}'\) and \(M'\) runs through all \(m\) classes of the group \(\mathfrak{M}'\), then all the products \(M'A'\) form a complex of classes of the order \(\mathfrak{o}'\), which may be denoted by \(\mathfrak{M}'A'\); since \(M_1'A'=M_2'A'\) implies \(M_1'=M_2'\) (\Go{en-O77-s7}{§ 7}), such a complex \(\mathfrak{M}'A'\) consists of \(m\) distinct classes. If, further, two such complexes \(\mathfrak{M}'A'\), \(\mathfrak{M}'B'\) contain one and the same class \(M_1'A'=M_2'B'\), then \(B'=M_2'^{-1}M_1'A'=M_3'A'\), where \(M_3'=M_2'^{-1}M_1'\) is also contained in \(\mathfrak{M}'\), and from this it obviously follows that all \(m\) classes of the complex \(\mathfrak{M}'B'\) agree exactly with those of \(\mathfrak{M}'A'\). We can therefore divide all the ideal classes of the order \(\mathfrak{o}'\) into such complexes, all distinct, of the form \(\mathfrak{M}'A'\), \(\mathfrak{M}'B'\cdots\). Now it was shown above that each particular ideal class \(A\) of the order \(\mathfrak{o}\) is produced in the way described by all \(m\) classes of one particular complex \(\mathfrak{M}'A'\) of this kind, and by no other class of the order \(\mathfrak{o}'\), and that conversely all \(m\) classes of such a complex, when multiplied by \(O\), produce one and only one class \(A\) of the order \(\mathfrak{o}\). Hence the number of all these complexes is the same as the number \(h\) of distinct ideal classes of the order \(\mathfrak{o}\), which has already been proved finite (D. \Go{en-V71-s164}{§ 164}, 2°), and it follows at the same time that
\[h'=mh\]
is the number of all the distinct ideal classes of the order \(\mathfrak{o}'\).

\Head{\SecMark{O77-s9}{§ 9. Determining the Ratio m of the Numbers of Classes h' and h}§. 9.}
\Head{Determining the Ratio \(m\) of the Numbers of Classes \(h'\) and \(h\).}
Let \(M'\) be a particular class of the group \(\mathfrak{M}'\), and let \(\mathfrak{m}'\) be a particular representative of \(M'\). Since \(OM'=O\), the ideal \(\mathfrak{o}\mathfrak{m}'\) is a principal ideal in \(\mathfrak{o}\), hence of the form \(\mathfrak{o}\mu\), where \(\mu\) is an integer of positive norm and is relatively prime to \(\mathfrak{k}\), and \(\mathfrak{k}\) again denotes the conductor of the order \(\mathfrak{o}'\). Conversely, if \(\mu\) is such a number, then \(\mathfrak{o}\mu\) is a principal ideal in \(\mathfrak{o}\) and is relatively prime to \(\mathfrak{k}\), \NFolio{O77}{33}so there is (\Go{en-O77-s5}{§ 5}, 2°) one and only one ideal \(\mathfrak{m}'\) in \(\mathfrak{o}'\) satisfying the condition \(\mathfrak{o}\mathfrak{m}'=\mathfrak{o}\mu\); and if \(M'\) denotes the ideal class in \(\mathfrak{o}'\) represented by \(\mathfrak{m}'\), then \(OM'=O\). Thus to each given number \(\mu\) of the stated kind there corresponds in this way one and only one ideal class \(M'\) belonging to the group \(\mathfrak{M}'\). The following theorem concerns this correspondence:

\emph{If \(\mu\), \(\mu_1\) are integers of positive norm and are relatively prime to \(\mathfrak{k}\), then the necessary and sufficient condition for one and the same class \(M'\) of the group \(\mathfrak{M}'\) to correspond to both numbers is the congruence}
\[\mu_1\equiv\mu\varepsilon\omega'\Mod{\mathfrak{k}},\]
\emph{where \(\varepsilon\) denotes a unit in \(\mathfrak{o}\) and \(\omega'\) a number in \(\mathfrak{o}'\) relatively prime to \(\mathfrak{k}\), both having positive norm.}

\emph{Proof.} If \(\mathfrak{m}'=\mathfrak{o}'-\mathfrak{o}\mu\) is the ideal in \(\mathfrak{o}'\) that corresponds to the ideal \(\mathfrak{o}\mu\) and consequently satisfies the condition \(\mathfrak{o}\mathfrak{m}'=\mathfrak{o}\mu\), then, since \(\mathfrak{m}'+\mathfrak{k}=\mathfrak{o}'\), we can choose a number \(\mu'\) so that \(\mu'\equiv 0\Mod{\mathfrak{m}'}\) and \(\mu'\equiv 1\Mod{\mathfrak{k}}\) (\Go{en-O77-s2}{§ 2}, 2°); it is also clear that the condition \(N(\mu')>0\) can be satisfied at the same time (\Go{en-O77-s6}{§ 6}, 2°). Then \(\mathfrak{o}'\mu'\) is a principal ideal in \(\mathfrak{o}'\) divisible by \(\mathfrak{m}'\), since \(\mathfrak{o}'\mu'+\mathfrak{k}=\mathfrak{o}'\), and consequently there is an ideal \(\mathfrak{n}'\) in \(\mathfrak{o}'\) that satisfies the condition \(\mathfrak{m}'\mathfrak{n}'=\mathfrak{o}'\mu'\) and thus belongs to the inverse class \(M'^{-1}\). Multiplying by \(\mathfrak{o}\) gives \(\mathfrak{o}\mu'=\mathfrak{o}\mathfrak{n}'\mu\), so \(\mu'\) is divisible by \(\mu\); if we put \(\mu'=\mu\nu\), then \(\nu\) is an integer of positive norm and is relatively prime to \(\mathfrak{k}\), since \(\mu\nu=\mu'\equiv 1\Mod{\mathfrak{k}}\); at the same time we have \(\mathfrak{o}\mu\nu=\mathfrak{o}\mathfrak{n}'\mu\), and consequently \(\mathfrak{o}\mathfrak{n}'=\mathfrak{o}\nu\).

Now if the ideal \(\mathfrak{m}_1'=\mathfrak{o}'-\mathfrak{o}\mu_1\) corresponding to the ideal \(\mathfrak{o}\mu_1\) belongs to the same class \(M'\) as \(\mathfrak{m}'\), then \(\mathfrak{m}_1'\mathfrak{n}'\) is also a principal ideal in \(\mathfrak{o}'\), so that \(\mathfrak{m}_1'\mathfrak{n}'=\mathfrak{o}'\omega'\), where \(\omega'\) is a number in \(\mathfrak{o}'\) of positive norm and relatively prime to \(\mathfrak{k}\). Multiplying by \(\mathfrak{o}\) and taking into account that \(\mathfrak{o}\mathfrak{m}_1'=\mathfrak{o}\mu_1\) and \(\mathfrak{o}\mathfrak{n}'=\mathfrak{o}\nu\), we find that \(\mathfrak{o}\mu_1\nu=\mathfrak{o}\omega'\), and hence \(\mu_1\nu=\varepsilon\omega'\), where \(\varepsilon\) denotes a unit in \(\mathfrak{o}\) whose norm must be \(=+1\), since the norms of the numbers \(\mu_1\), \(\nu\), \(\omega'\) are positive. Multiplying by \(\mu\) gives the congruence to be proved, since \(\mu\nu=\mu'\equiv 1\Mod{\mathfrak{k}}\) and \(\mathfrak{o}\mathfrak{k}=\mathfrak{k}\).

Conversely, if this congruence holds, with \(\mu\), \(\mu_1\), \(\varepsilon\), \(\omega'\) having the meanings given in the theorem, then multiplication by \(\nu\varepsilon^{-1}\) gives the congruence
\[\nu\mu_1\varepsilon^{-1}\equiv\omega'\Mod{\mathfrak{k}},\]
which shows that the integer \(\alpha'=\nu\mu_1\varepsilon^{-1}\), which is relatively prime \NFolio{O77}{34}to \(\mathfrak{k}\) and has positive norm, belongs to the order \(\mathfrak{o}'\), and consequently \(\mathfrak{o}'\alpha'\) is a principal ideal in \(\mathfrak{o}'\). Now since \(\mathfrak{o}\nu=\mathfrak{o}\mathfrak{n}'\) and \(\mathfrak{o}\mu_1\varepsilon^{-1}=\mathfrak{o}\mu_1=\mathfrak{o}\mathfrak{m}_1'\), it follows that \(\mathfrak{o}(\mathfrak{o}'\alpha')=\mathfrak{o}(\mathfrak{n}'\mathfrak{m}_1')\), and hence also \(\mathfrak{o}'\alpha'=\mathfrak{n}'\mathfrak{m}_1'\) (\Go{en-O77-s5}{§ 5}, 1°). Thus the ideals \(\mathfrak{n}'\), \(\mathfrak{m}_1'\) belong to opposite classes; that is, the ideal \(\mathfrak{m}_1'\) corresponding to the ideal \(\mathfrak{o}\mu_1\) is equivalent to \(\mathfrak{m}'\), which was to be proved.

With the help of this theorem it is easy to determine the number \(m\) of classes \(M'\) in the group \(\mathfrak{M}'\). We denote by \(\psi(\mathfrak{k})\) the number of all the numbers \(\omega\) in \(\mathfrak{o}\) that are incongruent to each other with respect to the module \(\mathfrak{k}\) and also relatively prime to \(\mathfrak{k}\); this number is (D. \Go{en-V71-s163}{§ 163}, 7)
\[\psi(\mathfrak{k})=N(\mathfrak{k})\prod\left(1-\frac{1}{N(\mathfrak{q})}\right),\]
where the product sign \(\prod\) extends over all distinct prime ideals \(\mathfrak{q}\) dividing \(\mathfrak{k}\). The representatives \(\omega\) themselves can always be chosen (by \Go{en-O77-s6}{§ 6}, 2°) to have positive norms. If one of these numbers (for example, the number \(1\)) is in \(\mathfrak{o}'\), then all numbers congruent to it also belong to the order \(\mathfrak{o}'\), since \(\mathfrak{k}\) is divisible by \(\mathfrak{o}'\); the number of these pairwise incongruent numbers \(\omega'\) modulo \(\mathfrak{k}\), or of the corresponding number classes, can likewise be taken as known once \(\mathfrak{o}'\) is given, and will be denoted by \(\psi'(\mathfrak{k})\). Since \(\mathfrak{o}'^2=\mathfrak{o}'\), the product of any two representatives of these number classes is always again congruent to one of these representatives, and the complex of these \(\psi'(\mathfrak{k})\) representatives therefore has the character of a \emph{group}. If we multiply them by an arbitrary number \(\omega\) in \(\mathfrak{o}\) that is relatively prime to \(\mathfrak{k}\), we get \(\psi'(\mathfrak{k})\) pairwise incongruent numbers that are also relatively prime to \(\mathfrak{k}\), and for short we will denote their complex by \((\omega)\). Two such complexes \((\alpha)\), \((\beta)\) are (by the reasoning used in \Go{en-O77-s8}{§ 8}) either entirely distinct, that is, no number in \((\alpha)\) is congruent to any number in \((\beta)\), or completely identical, that is, all the \(\psi'(\mathfrak{k})\) number classes represented by one complex agree exactly with the number classes of the other. The system of all \(\psi(\mathfrak{k})\) representatives therefore also breaks up into a number of such complexes \((\omega)\), that is, \(\psi(\mathfrak{k})\) is divisible by \(\psi'(\mathfrak{k})\); but for now we consider only the complexes \((\varepsilon)\) that arise when \(\varepsilon\) runs through all the \emph{units} of the domain \(\mathfrak{o}\) whose norms are \(=+1\). Let \(s\) be the number of distinct complexes \NFolio{O77}{35}\[(\varepsilon_1), (\varepsilon_2)\cdots(\varepsilon_s)\]
of this kind. Then the \(s\psi'(\mathfrak{k})\) representatives they contain obviously form a \emph{group} again in the above sense; every number of the form \(\varepsilon\omega'\) is congruent to one and only one of these numbers, and conversely these numbers are themselves of this form. Now let \(\mu\) be a number in \(\mathfrak{o}\) relatively prime to \(\mathfrak{k}\) and of positive norm, and denote by \(((\mu))\) the complex of the \(s\psi'(\mathfrak{k})\) pairwise incongruent numbers in the \(s\) complexes \((\mu\varepsilon_1)\), \((\mu\varepsilon_2)\cdots(\mu\varepsilon_s)\). Then again any two such complexes \(((\mu))\) and \(((\mu_1))\) are either entirely distinct or completely identical, and consequently the system of all \(\psi(\mathfrak{k})\) representatives \(\omega\) consists of a number of such complexes \(((\mu))\). But this number must necessarily be \(=m\), that is, equal to the number of distinct ideal classes \(M'\) contained in the group \(\mathfrak{M}'\), since by the theorem above any two principal ideals \(\mathfrak{o}\mu\), \(\mathfrak{o}\mu_1\) correspond to the same class \(M'\) or to two distinct such classes according as the two complexes \(((\mu))\), \(((\mu_1))\) are identical or distinct. Thus
\[\psi(\mathfrak{k})=ms\psi'(\mathfrak{k}),\]
and so
\[\frac{h'}{h}=m=\frac{\psi(\mathfrak{k})}{s\psi'(\mathfrak{k})}.\]

\Head{\SecMark{O77-s10}{§ 10. Recasting the Result}§. 10.}
\Head{Recasting the Result.}
It remains important to express the number \(s\) in a definite way, and we can do this with the help of Dirichlet's theory of units, mentioned in the introduction, which I have presented for this purpose in a somewhat more general form (D. \Go{en-V71-s166}{§ 166}). We first ask: what condition must two units \(\varepsilon\), \(\varepsilon_0\) of positive norm satisfy for the complexes denoted above by \((\varepsilon)\), \((\varepsilon_0)\) to be identical? Obviously this requires \(\varepsilon\equiv\varepsilon_0\omega'\Mod{\mathfrak{k}}\), where \(\omega'\) denotes a number belonging to the order \(\mathfrak{o}'\); hence we must have \(\varepsilon\varepsilon_0^{-1}\equiv\omega'\Mod{\mathfrak{k}}\), and thus \(\varepsilon=\varepsilon'\varepsilon_0\), where \(\varepsilon'=\varepsilon\varepsilon_0^{-1}\) denotes a unit of positive norm belonging to the order \(\mathfrak{o}'\); and it is immediately clear that this condition \(\varepsilon=\varepsilon'\varepsilon_0\) is also sufficient, so that it implies the identity of the complexes \((\varepsilon)\), \((\varepsilon_0)\). If, then, we denote as above by \NFolio{O77}{36}\((\varepsilon_1)\), \((\varepsilon_2)\cdots(\varepsilon_s)\) all the \(s\) distinct complexes of the form \((\varepsilon)\), we see that we get all the units \(\varepsilon\) of the order \(\mathfrak{o}\), and each just once, by multiplying each of the \(s\) particular units \(\varepsilon_1\), \(\varepsilon_2\cdots\varepsilon_s\) by all the units \(\varepsilon'\) of the order \(\mathfrak{o}'\). It follows first of all that the \(s\)th power \(\varepsilon^s\) of any unit \(\varepsilon\) in \(\mathfrak{o}\) is always a unit \(\varepsilon'\) in \(\mathfrak{o}'\), since the \(s\) complexes \((\varepsilon\varepsilon_1)\), \((\varepsilon\varepsilon_2)\cdots(\varepsilon\varepsilon_s)\) must agree with the complexes \((\varepsilon_1)\), \((\varepsilon_2)\cdots(\varepsilon_s)\), even if in a different order, and since consequently the product
\[\varepsilon\varepsilon_1\cdot\varepsilon\varepsilon_2\cdots\varepsilon\varepsilon_s=\varepsilon^s\cdot\varepsilon_1\varepsilon_2\cdots\varepsilon_s\]
is of the form \(\varepsilon'\cdot\varepsilon_1\varepsilon_2\cdots\varepsilon_s\), where \(\varepsilon'\) denotes a unit of the order \(\mathfrak{o}'\).

We must now briefly recall the main result of the theory of units. Let \(\nu\) be the total count of the \((2\nu-n)\) real roots and the \((n-\nu)\) pairs of conjugate nonreal roots \(a\pm bi\) of the irreducible equation \(f(\theta)=0\) from which the field \(\Omega\) arises (\Go{en-O77-s1}{§ 1}); if we keep only one root from each pair of nonreal roots, there remain \(\nu\) roots, which we may denote by
\[\theta', \theta''\cdots\theta^{(\nu)}.\]
Now if \(\varepsilon=\varphi(\theta)\) is an arbitrary unit of the field \(\Omega\), let the symbol \(l'(\varepsilon)\) denote the real part of the logarithm of \(\varphi(\theta')\), or twice this real part, according as \(\theta'\) is real or nonreal, and let the symbols \(l''(\varepsilon)\), \(l'''(\varepsilon)\cdots l^{(\nu)}(\varepsilon)\) have the corresponding meanings for the other roots \(\theta''\), \(\theta'''\cdots\theta^{(\nu)}\). Then it follows from \(N(\varepsilon)=1\) that we always have
\[l'(\varepsilon)+l''(\varepsilon)+\cdots+l^{(\nu)}(\varepsilon)=0.\]
First it is proved (D. \Go{en-V71-s166}{§ 166}, 5) that in any order \(\mathfrak{o}'\) there are always \((\nu-1)\) mutually \emph{independent} units, that is, units \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\) for which the determinant
\[\sum\pm l'(\varrho_1')l''(\varrho_2')\cdots l^{(\nu-1)}(\varrho_{\nu-1}'),\]
which we will denote for short by
\[L(\varrho_1', \varrho_2'\cdots\varrho_{\nu-1}'),\]
has \NFolio{O77}{37}a value different from \(0\) (a positive value). If we now let \(u_1\), \(u_2\cdots u_{\nu-1}\) run through all rational integers, we get a \emph{group} \(R'\) of infinitely many units in \(\mathfrak{o}'\),
\[\varrho_1'^{u_1}\varrho_2'^{u_2}\cdots\varrho_{\nu-1}'^{u_{\nu-1}},\]
that reproduce themselves under multiplication and division; to any two distinct systems of exponents there correspond two distinct elements of the group \(R'\). The units \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\), which form a \emph{basis} of the group \(R'\), can obviously be replaced, without changing \(R'\) or \(L(\varrho_1', \varrho_2'\cdots\varrho_{\nu-1}')\), by any \((\nu-1)\) units chosen from \(R'\) so that the determinant formed from the corresponding \((\nu-1)^2\) exponents \(u\) is \(=1\). If we denote by \(R'\alpha\) the collection of all products of a given number \(\alpha\) with each of the units in \(R'\), then any two such complexes are either completely identical or have not a single number in common. The system of \emph{all} units \(\varepsilon'\) of the order \(\mathfrak{o}'\) consists (D. \Go{en-V71-s166}{§ 166}, 6) of a \emph{finite} number \(r'\) of such complexes, the number depending on \(R'\); from this it follows easily that \(\varepsilon'^{r'}\) always belongs to the group \(R'\). It follows at once that among all systems of \((\nu-1)\) independent units of the order \(\mathfrak{o}'\) there are systems \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\) for which the determinant \(L(\varrho_1', \varrho_2'\cdots\varrho_{\nu-1}')\) attains a \emph{minimum value}; the system of all units \(\varepsilon'\) of the order \(\mathfrak{o}'\) then consists of \(r'\) complexes of the form
\[R', R'\varrho', R'\varrho'^2\cdots R'\varrho'^{r'-1},\]
where \(\varrho'\) denotes a primitive root of the equation \(\varrho'^{r'}=1\) (D. \Go{en-V71-s166}{§ 166}, 7). Such a system of \((\nu-1)\) independent units \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\) is called a \emph{fundamental system} of the order \(\mathfrak{o}'\), and for the quotient completely determined by the order \(\mathfrak{o}'\) we write, for short,
\[\frac{L(\varrho_1', \varrho_2'\cdots\varrho_{\nu-1}')}{r'}=\mathrm{E}(\mathfrak{o}')\]
\Fn{In the singular case of an imaginary quadratic field (\(n=2\), \(\nu=1\)), \(R'\) consists of the single unit \(1\), \(r'\) denotes the finite number of all the units in \(\mathfrak{o}'\), and the determinant \(L(\varrho_1', \varrho_2'\ldots\varrho_{\nu-1}')\) is to be replaced by \(1\).}. We remark in passing that arguments that \NFolio{O77}{38}are very much like those that follow (cf. D. \Go{en-V71-s161}{§ 161}) would also readily show that the numerator and denominator of this quotient are multiplied by one and the same rational integer when the fundamental system \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\) is replaced by an \emph{arbitrary} system of \((\nu-1)\) independent units of the order \(\mathfrak{o}'\). We will now prove that the number \(s\) occurring in the ratio \(h':h=m\), the number of complexes \(\varepsilon'\varepsilon_1\), \(\varepsilon'\varepsilon_2\cdots\varepsilon'\varepsilon_s\) that make up the system of all units \(\varepsilon\) of the order \(\mathfrak{o}\), is
\[=\frac{\mathrm{E}(\mathfrak{o}')}{\mathrm{E}(\mathfrak{o})}.\]

For this purpose, we let \(\varrho_1\), \(\varrho_2\cdots\varrho_{\nu-1}\) denote a fundamental system of units of the order \(\mathfrak{o}\), \(R\) the corresponding group of units formed from them by multiplication and division, and \(r\) the number of complexes
\[R, R\varrho, R\varrho^2\cdots R\varrho^{r-1}\]
that make up the system of all units \(\varepsilon\) of the order \(\mathfrak{o}\), where \(\varrho\) now denotes a primitive root of the equation \(\varrho^r=1\). These units \(\varepsilon\) include all the units \(\varepsilon'\) of the order \(\mathfrak{o}'\), since \(\mathfrak{o}'\) is divisible by \(\mathfrak{o}\). Now let \(e\) be a particular index from the sequence \(0\), \(1\), \(2\cdots(\nu-1)\). Among all the units of the form
\[\sigma_e'=\varrho^u\varrho_1^{u_1}\varrho_2^{u_2}\cdots\varrho_e^{u_e}\]
that, like \(\varrho_e^s\) for example, also belong to the order \(\mathfrak{o}'\), there is at least one,
\[\varrho_e'=\varrho^{a^{(e)}}\varrho_1^{a_1^{(e)}}\varrho_2^{a_2^{(e)}}\cdots\varrho_e^{a_e^{(e)}},\]
in which the last exponent \(u_e\) attains its \emph{smallest positive value} \(a_e^{(e)}\), and it is clear that in every other unit \(\sigma_e'\) the last exponent \(u_e\) must be divisible by \(a_e^{(e)}\), and so must be of the form \(a_e^{(e)}x_e\), where \(x_e\) denotes a rational integer; thus
\[\sigma_e'\varrho_e'^{-x_e}\]
will be \NFolio{O77}{39}a unit in \(\mathfrak{o}'\) of the form \(\sigma_{e-1}'\), or will be \(=1\) if \(e=0\). In the latter case we have
\[\varrho'=\varrho^a,\]
and since \(\varrho^r=1\) is a unit of the order \(\mathfrak{o}'\), \(r\) must be divisible by \(a\), so that
\[r=ar',\]
and consequently \(\varrho'\) is a primitive root of the equation \(\varrho'^{r'}=1\). Once we have followed the above rule and chosen, for each index \(e=0\), \(1\), \(2\cdots(\nu-1)\), such a particular unit \(\varrho'\), \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\) of the order \(\mathfrak{o}'\), it follows that every unit \(\varepsilon'\) of the order \(\mathfrak{o}'\), that is, every unit \(\sigma_{\nu-1}'\), is of the form
\[\sigma_{\nu-2}'\varrho_{\nu-1}'^{x_{\nu-1}}=\sigma_{\nu-3}'\varrho_{\nu-2}'^{x_{\nu-2}}\varrho_{\nu-1}'^{x_{\nu-1}}=\text{etc.},\]
and so ultimately of the form
\[\varepsilon'=\varrho'^x\varrho_1'^{x_1}\varrho_2'^{x_2}\cdots\varrho_{\nu-1}'^{x_{\nu-1}},\]
where \(x\), \(x_1\), \(x_2\cdots x_{\nu-1}\) denote rational integers, the first of which, \(x\), is to be restricted to the \(r'\) values \(0\), \(1\), \(2\cdots(r'-1)\); conversely, it is clear that all numbers \(\varepsilon'\) of the preceding form really are units of the order \(\mathfrak{o}'\). Since the numbers \(a\), \(a_1'\), \(a_2''\cdots a_{\nu-1}^{(\nu-1)}\) are all positive, their product
\[A=aa_1'a_2''\cdots a_{\nu-1}^{(\nu-1)}\]
is positive as well; now the way the units \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\) are formed shows that
\[L(\varrho_1', \varrho_2'\cdots\varrho_{\nu-1}')=\frac{A}{a}L(\varrho_1, \varrho_2\cdots\varrho_{\nu-1})\]
has a positive value different from \(0\). They therefore form a system of \((\nu-1)\) independent units of the order \(\mathfrak{o}'\), and indeed a fundamental system, because for any system of \((\nu-1)\) units \(\varepsilon_1'\), \(\varepsilon_2'\cdots\varepsilon_{\nu-1}'\) of this order \(\mathfrak{o}'\) we obviously have \(L(\varepsilon_1', \varepsilon_2'\cdots\varepsilon_{\nu-1}')=pL(\varrho_1', \varrho_2'\cdots\varrho_{\nu-1}')\), where \(p\) denotes a rational integer. If we again denote by \(R'\) the group of all units that can be formed from \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\) by multiplication and division, \NFolio{O77}{40}then the system of all units \(\varepsilon'\) of the order \(\mathfrak{o}'\) consists of the \(r'\) distinct complexes
\[R', R'\varrho', R'\varrho'^2\cdots R'\varrho'^{r'-1}.\]

Since we also found above that \(r=ar'\), the preceding equation gives
\[\mathrm{E}(\mathfrak{o}')=A\mathrm{E}(\mathfrak{o}).\]

Now \(A\) is obviously the number of all the units
\[\varepsilon_0=\varrho^v\varrho_1^{v_1}\varrho_2^{v_2}\cdots\varrho_{\nu-1}^{v_{\nu-1}}\]
in \(\mathfrak{o}\) whose exponents satisfy the conditions
\[0\leqq v<a, \quad 0\leqq v_1<a_1'\cdots 0\leqq v_{\nu-1}<a_{\nu-1}^{(\nu-1)}.\]
Furthermore, since every unit of the order \(\mathfrak{o}'\) has the form
\[\varepsilon'=\varrho'^x\varrho_1'^{x_1}\varrho_2'^{x_2}\cdots\varrho_{\nu-1}'^{x_{\nu-1}}=\varrho^w\varrho_1^{w_1}\varrho_2^{w_2}\cdots\varrho_{\nu-1}^{w_{\nu-1}},\]
where
\[\begin{aligned} w_{\nu-1}&=a_{\nu-1}^{(\nu-1)}x_{\nu-1}\\ w_{\nu-2}&=a_{\nu-2}^{(\nu-1)}x_{\nu-1}+a_{\nu-2}^{(\nu-2)}x_{\nu-2}\\ \hdotsfor{2}\\ w_1&=a_1^{(\nu-1)}x_{\nu-1}+a_1^{(\nu-2)}x_{\nu-2}+\cdots+a_1'x_1\\ w&=a^{(\nu-1)}x_{\nu-1}+a^{(\nu-2)}x_{\nu-2}+\cdots+a'x_1+ax,\end{aligned}\]
then, given an arbitrary unit
\[\varepsilon=\varrho^u\varrho_1^{u_1}\varrho_2^{u_2}\cdots\varrho_{\nu-1}^{u_{\nu-1}}\]
of the order \(\mathfrak{o}\), we can always choose the unit \(\varepsilon'\), that is, the exponents \(x_{\nu-1}\), \(x_{\nu-2}\cdots x_1\), \(x\), in one and only one way so that the numbers
\[v=u-w, v_1=u_1-w_1\cdots v_{\nu-1}=u_{\nu-1}-w_{\nu-1}\]
satisfy the above conditions, and thus \(\varepsilon\varepsilon'^{-1}\) is one of the \(A\) units \(\varepsilon_0\). \NFolio{O77}{41}Every unit \(\varepsilon\) of the order \(\mathfrak{o}\) can therefore always be expressed in one and only one way in the form \(\varepsilon'\varepsilon_0\), where \(\varepsilon'\) denotes a unit in \(\mathfrak{o}'\) and \(\varepsilon_0\) one of the above \(A\) units in \(\mathfrak{o}\). If \(\varepsilon'\) runs through all the units of the order \(\mathfrak{o}'\) while \(\varepsilon_0\) stays fixed, we get a complex of infinitely many units \(\varepsilon=\varepsilon'\varepsilon_0\), and two such complexes corresponding to two distinct values of \(\varepsilon_0\) are entirely distinct from each other; thus the system of all units \(\varepsilon\) of the order \(\mathfrak{o}\) consists of \(A\) such complexes. But it was shown above that the number of these complexes is \(=s\); hence \(s=A\), that is,
\[s=\frac{\mathrm{E}(\mathfrak{o}')}{\mathrm{E}(\mathfrak{o})},\]
which was to be proved.

The earlier result for the ratio of the numbers of classes now takes the following form,
\[\frac{h'}{h}=m=\frac{\psi(\mathfrak{k})}{\psi'(\mathfrak{k})}\cdot\frac{\mathrm{E}(\mathfrak{o})}{\mathrm{E}(\mathfrak{o}')},\]
which gives the solution of our problem by Gauss's method.

\Head{\SecMark{O77-s11}{§ 11. Decomposable Forms Corresponding to Ideals of Arbitrary Order}§. 11.}
\Head{Decomposable Forms Corresponding to Ideals of Arbitrary Order.}
Before we go on to derive the same result by Dirichlet's method, it will be useful to say a few words about the connection between ideals of arbitrary order and the decomposable forms of the field \(\Omega\).

If the numbers \(\omega_1\), \(\omega_2\cdots\omega_n\) form a given basis of the order \(\mathfrak{o}\) consisting of all the integers of the field, we will always choose the \(n\) basis numbers
\[\omega_{\iota}'=k_1^{(\iota)}\omega_1+k_2^{(\iota)}\omega_2+\cdots+k_n^{(\iota)}\omega_n\]
of the order \(\mathfrak{o}'\) (\Go{en-O77-s3}{§ 3}) and the \(n\) basis numbers \NFolio{O77}{42}\[\alpha_{\iota}'=a_1^{(\iota)}\omega_1'+a_2^{(\iota)}\omega_2'+\cdots+a_n^{(\iota)}\omega_n'\]
of an ideal \(\mathfrak{a}'\) in \(\mathfrak{o}'\) (\Go{en-O77-s4}{§ 4}) so that the determinants are
\[\begin{gathered} \sum\pm k_1'k_2''\cdots k_n^{(n)}=(\mathfrak{o}, \mathfrak{o}')=k\\ \sum\pm a_1'a_2''\cdots a_n^{(n)}=(\mathfrak{o}', \mathfrak{a}')=N'(\mathfrak{a}'),\end{gathered}\]
and thus have \emph{positive} values.

All the numbers of the ideal \(\mathfrak{a}'\) are of the form
\[\alpha'=x_1\alpha_1'+x_2\alpha_2'+\cdots+x_n\alpha_n',\]
where the variables \(x_1\), \(x_2\cdots x_n\) run through all rational integers, and it follows, just as for ideals in \(\mathfrak{o}\) (D. \Go{en-V71-s165}{§ 165}), that
\[N(\alpha')=N'(\mathfrak{a}')X,\]
where \(X\) denotes a homogeneous function of degree \(n\) in the \(n\) variables \(x_1\), \(x_2\cdots x_n\) with rational integer coefficients which, as follows from \Go{en-O77-s6}{§ 6}, have no common divisor. The determinant of this form \(X\) (\Go{en-O77-s1}{§ 1}) is
\[=D(\mathfrak{o}, \mathfrak{o}')^2=Dk^2,\]
where \(D=\Delta(\Omega)\) again denotes the fundamental number of the field \(\Omega\). All forms \(X\) corresponding to all the different bases of all ideals equivalent to \(\mathfrak{a}'\) are equivalent, that is, they are transformed into one another by linear substitutions with rational integer coefficients and determinants \(=+1\); thus to each ideal class there corresponds a definite class of forms. To the multiplication of two ideals \(\mathfrak{a}'\), \(\mathfrak{b}''\) of the orders \(\mathfrak{o}'\), \(\mathfrak{o}''\), or to the composition of the ideal classes \(A'\), \(B''\) containing them, there corresponds the composition of the forms \(X\), \(Y\) belonging to the ideals \(\mathfrak{a}'\), \(\mathfrak{b}''\) into a form \(Z\) that corresponds to the ideal \(\mathfrak{a}'\mathfrak{b}''\) and whose determinant is
\[=D(\mathfrak{o}, \mathfrak{o}'\mathfrak{o}'')^2;\]
the composition of the classes of forms follows from this as well\Fn{Since, as noted above (\Go{en-O77-s7}{§ 7}, note), there are modules that are not equivalent to any ideal, I think I must emphasize that the above does not yet contain the theory of all the decomposable forms corresponding to all the modules of a field \(\Omega\).}.

\NFolio{O77}{43}To make it easier to return from these general investigations to the case of \emph{quadratic} fields and forms, I add the following remarks, whose correctness can easily be checked (cf. D. \Go{en-V71-s168}{§§ 168} to 170). Every root of an irreducible quadratic equation is of the form \(a+b\sqrt{c}\), where \(c\) denotes a rational integer that is not a square number and is not divisible by any square number other than \(1\); \(a\) and \(b\) are rational numbers, and \(b\) is different from \(0\). The fundamental number \(D\) of the quadratic field \(\Omega\) arising from the number \(a+b\sqrt{c}\) is \(=c\) or \(=4c\), according as \(c\equiv 1\), or \(c\equiv 2, 3\Mod{4}\); if we put
\[\theta=\frac{D+\sqrt{D}}{2},\]
then the numbers \(1\), \(\theta\) form a basis of the order \(\mathfrak{o}\), which consists of all the integers
\[\omega=\frac{t+u\sqrt{D}}{2}\]
of the field, where \(t\), \(u\) are to run through all pairs of rational integers satisfying the condition \(t\equiv Du\Mod{2}\). Every order \(\mathfrak{o}'\) is then of the form \([1, k\theta]\), where \(k=(\mathfrak{o}, \mathfrak{o}')\) denotes an arbitrary positive rational integer; the conductor \(\mathfrak{k}\) of such an order is the principal ideal \(\mathfrak{o}k=[k, k\theta]\), and \(N(\mathfrak{k})=k^2\). If, with \(p\) denoting a positive rational prime, we put
\[(D, p)=0, +1 \text{ or } -1\]
according as \(\mathfrak{o}p\) is the square of a prime ideal, the product of two distinct prime ideals, or itself a prime ideal (cf. D. \Go{en-V71-s168}{§ 168}), then
\[\psi(\mathfrak{o}k)=k^2\prod\left(1-\frac{1}{p}\right)\left(1-\frac{(D, p)}{p}\right),\]
where \(p\) runs through all the distinct primes that divide \(k\); further, since every number of the order \(\mathfrak{o}'\) is congruent to a \emph{rational} number modulo \(\mathfrak{o}k\), we have
\[\psi'(\mathfrak{o}k)=\varphi(k)=k\prod\left(1-\frac{1}{p}\right),\]
and consequently \NFolio{O77}{44}\[\frac{\psi(\mathfrak{o}k)}{\psi'(\mathfrak{o}k)}=k\prod\left(1-\frac{(D, p)}{p}\right).\]

Now if the field \(\Omega\) is imaginary, so that \(D\) is \emph{negative}, then (cf. \Go{en-O77-s10}{§ 10}, note)
\[\frac{\mathrm{E}(\mathfrak{o})}{\mathrm{E}(\mathfrak{o}')}=\frac{r'}{r},\]
where \(r\) denotes the number of all units in \(\mathfrak{o}\) and \(r'\) the number of all units in \(\mathfrak{o}'\). The latter number \(r'\) is always \(=2\) (when \(\mathfrak{o}'\) is different from \(\mathfrak{o}\)), and likewise \(r\) is always \(=2\), except in the two cases \(D=-3\), where \(r=6\), and \(D=-4\), where \(r=4\). Thus in general
\[\frac{h'}{h}=m=k\prod\left(1-\frac{(D, p)}{p}\right),\]
but this product must be divided by \(3\) in the case \(D=-3\), and by \(2\) in the case \(D=-4\). If the field \(\Omega\) is real, so that \(D\) is \emph{positive}, then \(r=r'=2\), and consequently
\[\frac{\mathrm{E}(\mathfrak{o})}{\mathrm{E}(\mathfrak{o}')}=\frac{\log\varepsilon}{\log\varepsilon'},\]
where, if we put \(k\sqrt{D}=\sqrt{D'}\),
\[\varepsilon=\frac{T+U\sqrt{D}}{2}, \varepsilon'=\frac{T'+U'\sqrt{D'}}{2}\]
denote the fundamental units of the orders \(\mathfrak{o}\), \(\mathfrak{o}'\), and we get
\[\frac{h'}{h}=\frac{\log\varepsilon}{\log\varepsilon'}\cdot k\prod\left(1-\frac{(D, p)}{p}\right).\]
As for the symbol \((D, p)\), its value is \(=0\) when \(p\) divides \(D\); if \(p=2\) and \(D\) is odd, so that \(D\equiv 1\Mod{4}\), then \((D, p)=+1\) or \(=-1\), according as \(D\equiv 1\Mod{8}\) or \(D\equiv 5\Mod{8}\); finally, if \(p\) is odd and \(D\) is not divisible by \(p\), then, using Legendre's notation, we have
\[(D, p)=\left(\frac{D}{p}\right).\]

\NFolio{O77}{45}Under the conventions above, to every ideal class in \(\mathfrak{o}'\) there corresponds a class of equivalent quadratic forms \(ax^2+bxy+cy^2\) whose constant coefficients \(a\), \(b\), \(c\) are rational integers \emph{with no common divisor}, and the common \emph{determinant}\Fn{Care should be taken to note that the determinant, defined here in the sense of \Go{en-O77-s1}{§ 1}, is four times the number that Gauss calls the determinant of the form, while the concept of (proper) equivalence of forms remains the same.} of these forms is \(D'=b^2-4ac=Dk^2\); when \(D\) is negative, only so-called \emph{positive} forms occur, that is, forms whose outer coefficients \(a\), \(c\) are positive. Conversely, a given class of equivalent quadratic forms whose determinant \(D'\) is not a square number always corresponds to one and only one ideal class of a quadratic field \(\Omega\), and if \(\mathfrak{o}'\) denotes the order of this ideal class, then \(D'=D(\mathfrak{o}, \mathfrak{o}')^2=Dk^2\), where \(D\) is the fundamental number of \(\Omega\). Thus the formulas above contain the various theorems that concern the number of quadratic forms in different orders and the distinction between properly and improperly primitive forms.

\Head{\SecMark{O77-s12}{§ 12. Dirichlet's Method}§. 12.}
\Head{Dirichlet's Method.}
We now turn to the second solution of the same general problem, which rests on the principles introduced by Dirichlet. When \(\mathfrak{a}'\) runs through all the ideals of the order \(\mathfrak{o}'\), the series
\[S'=\sum\frac{s-1}{N'(\mathfrak{a}')^s}\]
converges for all \emph{positive} values of \((s-1)\); for since \(N'(\mathfrak{a}')=N(\mathfrak{o}\mathfrak{a}')\) (\Go{en-O77-s5}{§ 5}, 1°), the terms of this series make up only part of the series
\[S=\sum\frac{s-1}{N(\mathfrak{a})^s},\]
whose terms are likewise all positive, in which \(\mathfrak{a}\) runs through all the ideals of the order \(\mathfrak{o}\), and whose convergence was already \NFolio{O77}{46}proved earlier (D. \Go{en-V71-s167}{§ 167}). The convergence of the series \(S'\) also follows, in any case, from the investigations below.

Our main task is to find the \emph{limit} that the sum \(S'\) approaches as \((s-1)\) tends to zero through positive values. For this purpose, though, we first consider only the part \(S''\) of the series \(S'\) that corresponds to all the principal ideals \(\mathfrak{a}'\) divisible by a given ideal \(\mathfrak{m}'\) of the order \(\mathfrak{o}'\). The general form of these ideals \(\mathfrak{a}'\) can be found as follows.

1) Every ideal \(\mathfrak{a}'\) is of the form \(\mu\mathfrak{o}'\), where \(\mu\) denotes a number in \(\mathfrak{o}'\) relatively prime to the conductor \(\mathfrak{k}\) of the order \(\mathfrak{o}'\).

2) The number \(\mu\) must be in the given ideal \(\mathfrak{m}'\).

3) The norm of the number \(\mu\) must be positive.

Conversely, if \(\mu\) satisfies these three conditions, then \(\mu\mathfrak{o}'\) is certainly one of the ideals \(\mathfrak{a}'\) over which the sum \(S''\) is taken.

If now the numbers \(\mu_1\), \(\mu_2\cdots\mu_n\) form a basis of the given ideal \(\mathfrak{m}'\), then for condition 2) to hold it is necessary and sufficient that
\[\mu=m_1\mu_1+m_2\mu_2+\cdots+m_n\mu_n,\]
where \(m_1\), \(m_2\cdots m_n\) denote rational integers, and since \(\mathfrak{m}'\) is divisible by \(\mathfrak{o}'\), every such number \(\mu\) is also in \(\mathfrak{o}'\). But by 1) it must also be relatively prime to \(\mathfrak{k}\). If we again denote, as in \Go{en-O77-s9}{§ 9}, by \(\psi'(\mathfrak{k})\) the number of numbers \(\omega'\) in \(\mathfrak{o}'\) that are pairwise incongruent modulo \(\mathfrak{k}\) and at the same time relatively prime to \(\mathfrak{k}\), then we must have simultaneously
\[\mu\equiv\omega'\Mod{\mathfrak{k}}, \mu\equiv 0\Mod{\mathfrak{m}'}.\]
Since \(\mathfrak{k}+\mathfrak{m}'=\mathfrak{o}'\), there are always, by \Go{en-O77-s2}{§ 2}, 2°, numbers \(\mu\) that satisfy such a pair of congruences, and they form a definite number class with respect to the module \(\mathfrak{k}-\mathfrak{m}'\), which is obviously \(=\mathfrak{k}\mathfrak{m}'\). For since \(\mathfrak{m}'>\mathfrak{o}\mathfrak{m}'\), the module \(\mathfrak{k}-\mathfrak{m}'\) is a common multiple of the two relatively prime ideals \(\mathfrak{k}\), \(\mathfrak{o}\mathfrak{m}'\), and thus also a multiple of their product \(\mathfrak{k}\mathfrak{o}\mathfrak{m}'=\mathfrak{k}\mathfrak{m}'\); and conversely \(\mathfrak{k}\mathfrak{m}'\) is a common multiple of \(\mathfrak{k}\) and \(\mathfrak{m}'\), since \(\mathfrak{m}'>\mathfrak{o}\), \(\mathfrak{k}>\mathfrak{o}'\) and \(\mathfrak{k}\mathfrak{o}=\mathfrak{k}\), \(\mathfrak{o}'\mathfrak{m}'=\mathfrak{m}'\). All the numbers \(\mu\) satisfying conditions 1) and 2) therefore form \(\psi'(\mathfrak{k})\) distinct number classes \(\Mod{\mathfrak{k}\mathfrak{m}'}\). Each such number class, however, \NFolio{O77}{47}consists, since \(k\mathfrak{m}'>\mathfrak{k}\mathfrak{m}'\), of \((\mathfrak{k}\mathfrak{m}', k\mathfrak{m}')\) distinct number classes \(\Mod{k\mathfrak{m}'}\), and consequently
\[c=\psi'(\mathfrak{k})(\mathfrak{k}\mathfrak{m}', k\mathfrak{m}')\]
is the number of number classes \(\Mod{k\mathfrak{m}'}\) that make up the system of all these numbers \(\mu\). It is easy to show that this number \(c\) is independent of \(\mathfrak{m}'\). Indeed, from
\[(\mathfrak{o}, \mathfrak{m}')=(\mathfrak{o}, \mathfrak{o}')(\mathfrak{o}', \mathfrak{m}')=(\mathfrak{o}, \mathfrak{o}\mathfrak{m}')(\mathfrak{o}\mathfrak{m}', \mathfrak{m}')\]
it follows that
\[kN'(\mathfrak{m}')=N(\mathfrak{o}\mathfrak{m}')(\mathfrak{o}\mathfrak{m}', \mathfrak{m}');\]
hence, since \(N'(\mathfrak{m}')=N(\mathfrak{o}\mathfrak{m}')\) (\Go{en-O77-s5}{§ 5}, 1°), we have \((\mathfrak{o}\mathfrak{m}', \mathfrak{m}')=k\), and so also
\[(k\mathfrak{o}\mathfrak{m}', k\mathfrak{m}')=k,\]
since for any two modules \(\mathfrak{a}\), \(\mathfrak{b}\) the theorem \((\eta\mathfrak{a}, \eta\mathfrak{b})=(\mathfrak{a}, \mathfrak{b})\) obviously holds as long as \(\eta\) is a number different from \(0\). Since, further,
\[(\mathfrak{o}, k\mathfrak{o}\mathfrak{m}')=(\mathfrak{o}, \mathfrak{k}\mathfrak{m}')(\mathfrak{k}\mathfrak{m}', k\mathfrak{o}\mathfrak{m}'),\]
so that
\[(\mathfrak{k}\mathfrak{m}', k\mathfrak{o}\mathfrak{m}')=\frac{N(k\mathfrak{o}\mathfrak{m}')}{N(\mathfrak{k}\mathfrak{m}')}=\frac{N(k\mathfrak{o})}{N(\mathfrak{k})}=\frac{k^n}{N(\mathfrak{k})},\]
it follows that
\[(\mathfrak{k}\mathfrak{m}', k\mathfrak{m}')=(\mathfrak{k}\mathfrak{m}', k\mathfrak{o}\mathfrak{m}')(k\mathfrak{o}\mathfrak{m}', k\mathfrak{m}')=\frac{k^{n+1}}{N(\mathfrak{k})},\]
and consequently
\[c=\frac{\psi'(\mathfrak{k})}{N(\mathfrak{k})}k^{n+1}\]
is the number of the number classes in question with respect to the module
\[k\mathfrak{m}'=[k\mu_1, k\mu_2\cdots k\mu_n].\]
If we choose from each of these classes a particular representative
\[a_1\mu_1+a_2\mu_2+\cdots+a_n\mu_n,\]
then all the numbers \(\mu\) of that class are generated by the form
\[\mu=(a_1+kz_1)\mu_1+(a_2+kz_2)\mu_2+\cdots+(a_n+kz_n)\mu_n\tag{I}\]
as \(z_1\), \(z_2\cdots z_n\) run through all rational integers; and all the numbers \(\mu\) satisfying conditions 1) and 2) are generated by \(c\) such linear forms, each just once.

\NFolio{O77}{48}But of these numbers \(\mu\) we must retain only those that also satisfy the third condition
\[N(\mu)>0.\tag{II}\]
Conversely, every such number \(\mu\) generates a principal ideal \(\mu\mathfrak{o}'\) in \(\mathfrak{o}'\) that is divisible by the given ideal \(\mathfrak{m}'\).

But it is clear that if \(\mu\) runs through \emph{all} these numbers, each given principal ideal \(\mathfrak{a}'\) divisible by \(\mathfrak{m}'\) is generated infinitely often. For if \(\mu_0\) is a particular one of these numbers \(\mu\), then the same principal ideal \(\mathfrak{o}'\mu_0\) is obviously generated by all and only the numbers \(\mu\) of the form \(\mu=\varepsilon'\mu_0\), where \(\varepsilon'\) denotes an arbitrary unit (of positive norm) in \(\mathfrak{o}'\). To avoid this, we must put new restrictions on the numbers \(\mu\). For this purpose we return to the arguments and notation of \Go{en-O77-s10}{§ 10} and extend the meanings of the \(\nu\) symbols \(l'\), \(l''\cdots l^{(\nu)}\) defined there. If \(\omega=\varphi(\theta)\) is an \emph{arbitrary} number different from \(0\) in the field \(\Omega\), and \(\omega'=\varphi(\theta')\), then by \(l'(\omega)\) we mean the real part of the logarithm of
\[\frac{\omega'}{\sqrt[n]{N(\omega)}},\]
or twice this real part, according as \(\theta'\) is a real or a nonreal root of the irreducible equation \(f(\theta')=0\); if we then give the symbols \(l''(\omega)\), \(l'''(\omega)\cdots l^{(\nu)}(\omega)\) the corresponding meanings for the roots \(\theta''\), \(\theta'''\cdots\theta^{(\nu)}\), then obviously
\[l'(\omega)+l''(\omega)+\cdots+l^{(\nu)}(\omega)=0.\]
Now if \(\varrho_1'\), \(\varrho_2'\cdots\varrho_{\nu-1}'\) form a given fundamental system \(\mathfrak{R}\) of units of the order \(\mathfrak{o}'\), then by the \emph{exponents} of the number \(\omega\) with respect to \(\mathfrak{R}\) we mean the uniquely determined real values \(x_1(\omega)\), \(x_2(\omega)\cdots x_{\nu-1}(\omega)\) that satisfy the \(\nu\) equations
\[\begin{aligned} l'(\varrho_1')x_1(\omega)+l'(\varrho_2')x_2(\omega)+\cdots+l'(\varrho_{\nu-1}')x_{\nu-1}(\omega)&=l'(\omega)\\ l''(\varrho_1')x_1(\omega)+l''(\varrho_2')x_2(\omega)+\cdots+l''(\varrho_{\nu-1}')x_{\nu-1}(\omega)&=l''(\omega)\\ \hdotsfor{2}\\ l^{(\nu)}(\varrho_1')x_1(\omega)+l^{(\nu)}(\varrho_2')x_2(\omega)+\cdots+l^{(\nu)}(\varrho_{\nu-1}')x_{\nu-1}(\omega)&=l^{(\nu)}(\omega),\end{aligned}\]
the last of which follows from the others. Since \(l'(\alpha\beta)=l'(\alpha)+l'(\beta)\), \NFolio{O77}{49}and the same holds for the other symbols \(l''\), \(l'''\cdots l^{(\nu)}\), we also have \(x_1(\alpha\beta)=x_1(\alpha)+x_1(\beta)\), and the same holds for the other exponents \(x_2\), \(x_3\cdots x_{\nu-1}\). The exponents of the unit
\[\varepsilon'=\varrho'^u\varrho_1'^{u_1}\varrho_2'^{u_2}\cdots\varrho_{\nu-1}'^{u_{\nu-1}},\]
where \(\varrho'\) again denotes a primitive root of the equation \(\varrho'^{r'}=1\), are obviously the rational integers \(u_1\), \(u_2\cdots u_{\nu-1}\).

Now let \(\mu_0\) be a particular one of the numbers \(\mu\) defined above, that is, a number that belongs to one of the \(c\) linear forms (I) and at the same time satisfies condition (II). Then all the products \(\mu=\varepsilon'\mu_0\) corresponding to all the units \(\varepsilon'\) of the order \(\mathfrak{o}'\) are numbers of the same kind, and all these numbers \(\mu\), and no others, give, as noted above, one and the same principal ideal \(\mathfrak{a}'=\mathfrak{o}'\mu_0=\mathfrak{o}'\mu\) of the order \(\mathfrak{o}'\) divisible by \(\mathfrak{m}'\). Now since
\[x_1(\mu)=x_1(\mu_0)+u_1\cdots x_{\nu-1}(\mu)=x_{\nu-1}(\mu_0)+u_{\nu-1},\]
we can obviously always choose the rational integers \(u_1\), \(u_2\cdots u_{\nu-1}\) in one and only one way so that
\[0\leqq x_1(\mu)<1\cdots 0\leqq x_{\nu-1}(\mu)<1,\tag{III}\]
and since the factor \(\varrho'^u\) appearing in \(\varepsilon'\) can still run through all its \(r'\) values
\[1, \varrho', \varrho'^2\cdots\varrho'^{r'-1},\]
these conditions (III) single out exactly \(r'\) numbers \(\mu\) from the system of all numbers \(\mu=\varepsilon'\mu_0\) associated with \(\mu_0\), while excluding all the others. Thus if we let \(\mu\) run through all the numbers that belong to the \(c\) linear forms (I) and at the same time satisfy conditions (II) and (III), each principal ideal \(\mathfrak{a}'=\mathfrak{o}'\mu\) of the order \(\mathfrak{o}'\) divisible by \(\mathfrak{m}'\) is generated exactly \(r'\) times, and consequently the part \(S''\) of the sum \(S'\) that we are considering is identical to
\[\frac{1}{r'}\sum\frac{s-1}{N'(\mathfrak{o}'\mu)^s}=\frac{1}{r'}\sum\frac{s-1}{N(\mu)^s}.\]

We now divide this sum again into \(c\) partial sums, collecting in each partial sum the contributions of the numbers \(\mu\) that belong to \NFolio{O77}{50}\emph{one and the same} linear form (I) and also satisfy conditions (II) and (III). Let \(t\) be an arbitrary positive quantity, and \(T\) the corresponding number of these numbers \(\mu\) for which we also have
\[N(\mu)\leqq t.\tag{IV}\]
We will prove that the quotient \(T:t\) approaches a finite limit as \(t\) increases without bound. To this end let
\[h_1, h_2\cdots h_n\]
be a system of real, \emph{continuously} varying quantities, and consider the \(n\) homogeneous linear functions \(\omega'\), \(\omega''\cdots\omega^{(n)}\) obtained from
\[\omega=h_1\mu_1+h_2\mu_2+\cdots+h_n\mu_n\]
by replacing the constants \(\mu_1\), \(\mu_2\cdots\mu_n\) belonging to the field \(\Omega\) by their conjugate numbers that correspond in turn to the roots \(\theta'\), \(\theta''\cdots\theta^{(n)}\) of the equation \(f(\theta)=0\). If for short we put
\[\omega'\omega''\cdots\omega^{(n)}=N(\omega)\]
even in all cases where the values of the variables \(h_1\), \(h_2\cdots h_n\) are not all rational, then \(N(\omega)\) is a homogeneous function of degree \(n\) in the variables \(h_1\), \(h_2\cdots h_n\). We first restrict the range of these quantities by the condition
\[0<N(\omega)\leqq 1\tag{V}\]
and then define a system of \(\nu\) functions
\[l'(\omega), l''(\omega)\cdots l^{(\nu)}(\omega)\]
and from it a system of \((\nu-1)\) functions
\[x_1(\omega), x_2(\omega)\cdots x_{\nu-1}(\omega),\]
following exactly the same rules as above for the case in which all the variables \(h_1\), \(h_2\cdots h_n\) have rational values and consequently \(\omega\) is a number of the field \(\Omega\). We then restrict the range of the quantities \(h_1\), \(h_2\cdots h_n\) further by the \((\nu-1)\) conditions \NFolio{O77}{51}\[0\leqq x_1(\omega)<1\cdots 0\leqq x_{\nu-1}(\omega)<1.\tag{VI}\]
These conditions, together with condition (V), assign the variables \(h_1\), \(h_2\cdots h_n\) to a definite region \(G\), and in fact (cf. D. \Go{en-V71-s167}{§ 167}) the \(n\)-fold integral taken over this region \(G\) is
\[g=\int dh_1dh_2\cdots dh_n=\frac{\sigma L(\varrho_1', \varrho_2'\cdots\varrho_{\nu-1}')}{\sqrt{\pm\Delta(\mu_1, \mu_2\cdots\mu_n)}}=\frac{\sigma r'\mathrm{E}(\mathfrak{o}')}{kN'(\mathfrak{m}')\sqrt{\pm D}},\]
where \(\sigma=2^{\nu-1}\pi^{n-\nu}\), except in the case \(n=2\nu\), when it is \(=(2\pi)^{\nu}\); \(\sqrt{\pm D}\) denotes the positive square root of the absolute value of the fundamental number \(D\) of the field \(\Omega\).

The number denoted above by \(T\), which counts the numbers \(\mu\) belonging to a given linear form (I) that also satisfy conditions (II), (III), (IV), has the following meaning for the region \(G\) just defined. If we put
\[h_1=\frac{a_1+kz_1}{\sqrt[n]{t}}, h_2=\frac{a_2+kz_2}{\sqrt[n]{t}}\cdots h_n=\frac{a_n+kz_n}{\sqrt[n]{t}},\]
then every system of \(n\) rational integers \(z_1\), \(z_2\cdots z_n\) corresponding to such a number \(\mu\) gives a system of \(n\) real values \(h_1\), \(h_2\cdots h_n\) belonging to the region \(G\). For since \(N(\omega)\) is a homogeneous function of degree \(n\), whereas each of the functions \(x_1(\omega)\), \(x_2(\omega)\cdots x_{\nu-1}(\omega)\) is a homogeneous function of degree \(0\) in the variables \(h_1\), \(h_2\cdots h_n\), conditions (II) and (IV) become condition (V), and conditions (III) become conditions (VI). If we further put
\[\frac{k}{\sqrt[n]{t}}=\delta; \frac{a_1}{\sqrt[n]{t}}=h_1^0, \frac{a_2}{\sqrt[n]{t}}=h_2^0\cdots\frac{a_n}{\sqrt[n]{t}}=h_n^0,\]
then the system of values \(h_1\), \(h_2\cdots h_n\) produced by \(z_1\), \(z_2\cdots z_n\) and belonging to the region \(G\) is such that the quantities
\[\frac{h_1-h_1^0}{\delta}=z_1, \frac{h_2-h_2^0}{\delta}=z_2\cdots\frac{h_n-h_n^0}{\delta}=z_n\]
are \emph{rational integers}; and conversely it is clear that every system of values \(h_1\), \(h_2\cdots h_n\) belonging to the region \(G\) that satisfies this last condition gives back a system of rational integers \(z_1\), \(z_2\cdots z_n\) and thus \NFolio{O77}{52}a number \(\mu\) of the linear form (I) that also satisfies conditions (II), (III), (IV). Thus \(T\) is the number of systems of values \(h_1\), \(h_2\cdots h_n\) belonging to the region \(G\) for which the quotients
\[\frac{h_1-h_1^0}{\delta}, \frac{h_2-h_2^0}{\delta}\cdots\frac{h_n-h_n^0}{\delta}\]
are rational integers. Now as \(t\) increases without bound, \(\delta\) becomes infinitely small, and from the definition of an \(n\)-fold definite integral it follows that
\[\lim(T\delta^n)=k^n\lim\left(\frac{T}{t}\right)=\int dh_1dh_2\cdots dh_n=g,\]
whether or not the quantities \(h_1^0\), \(h_2^0\cdots h_n^0\) are independent of \(\delta\). By a fundamental theorem of Dirichlet (D. § 118), it follows from this that the partial sum
\[\frac{1}{r'}\sum\frac{s-1}{N(\mu)^s}\]
taken over all the numbers \(\mu\) of the one linear form (I) converges for all positive values of \((s-1)\), and as \((s-1)\) becomes infinitely small it approaches the limit
\[\frac{1}{r'}\lim\left(\frac{T}{t}\right)=\frac{g}{k^nr'}=\frac{\sigma\mathrm{E}(\mathfrak{o}')}{k^{n+1}N'(\mathfrak{m}')\sqrt{\pm D}}.\]
Since this limit is entirely independent of the numbers \(a_1\), \(a_2\cdots a_n\) that characterize this one linear form, and since the number of partial sums that make up the sum \(S''\) considered up to now is
\[=c=\frac{\psi'(\mathfrak{k})}{N(\mathfrak{k})}k^{n+1},\]
we get the result
\[\lim S''=\lim\sum\frac{s-1}{N'(\mathfrak{a}')^s}=\frac{\psi'(\mathfrak{k})}{N(\mathfrak{k})}\cdot\frac{\sigma\mathrm{E}(\mathfrak{o}')}{N'(\mathfrak{m}')\sqrt{\pm D}},\]
where the sum on the left is taken over all principal ideals \(\mathfrak{a}'\) of the order \(\mathfrak{o}'\) divisible by \(\mathfrak{m}'\).

\NFolio{O77}{53}\Head{\SecMark{O77-s13}{§ 13. Result of This Method}§. 13.}
\Head{Result of This Method.}
With the help of the theorem just proved, it is easy to solve our problem. If we take \(\mathfrak{m}'=\mathfrak{o}'\), so that \(N'(\mathfrak{m}')=1\), we get
\[\lim\sum\frac{s-1}{N'(\mathfrak{a}')^s}=\frac{\psi'(\mathfrak{k})}{N(\mathfrak{k})}\cdot\frac{\sigma\mathrm{E}(\mathfrak{o}')}{\sqrt{\pm D}},\]
where the sum on the left is taken over all ideals \(\mathfrak{a}'\) belonging to the principal class \(O'\) of the order \(\mathfrak{o}'\).

Now let \(B'\) be an arbitrary ideal class of the order \(\mathfrak{o}'\), and let \(\mathfrak{m}'\) be a particular ideal of the inverse class \(B'^{-1}\). If \(\mathfrak{b}'\) runs through all the ideals of the class \(B'\) while \(\mathfrak{m}'\) remains fixed, the products \(\mathfrak{b}'\mathfrak{m}'\) are all principal ideals \(\mathfrak{a}'\) of the order \(\mathfrak{o}'\) divisible by \(\mathfrak{m}'\); and conversely, if \(\mathfrak{a}'\) is a principal ideal of the order \(\mathfrak{o}'\) divisible by \(\mathfrak{m}'\), then (by \Go{en-O77-s5}{§ 5}, 3°) there is one and only one ideal \(\mathfrak{b}'\) in \(\mathfrak{o}'\) such that \(\mathfrak{b}'\mathfrak{m}'=\mathfrak{a}'\), and \(\mathfrak{b}'\) must belong to the class \(B'\), since \(\mathfrak{m}'\) is an ideal of the inverse class. Since in addition \(N'(\mathfrak{b}'\mathfrak{m}')=N'(\mathfrak{b}')N'(\mathfrak{m}')\), the sum taken over all ideals \(\mathfrak{b}'\) of the class \(B'\) is
\[\sum\frac{s-1}{N'(\mathfrak{b}')^s}=N'(\mathfrak{m}')^s\sum\frac{s-1}{N'(\mathfrak{a}')^s},\]
where \(\mathfrak{a}'\) runs through all the principal ideals of the order \(\mathfrak{o}'\) divisible by \(\mathfrak{m}'\). From this, by the theorem at the end of the preceding section, we get, as \((s-1)\) tends to zero through positive values,
\[\lim\sum\frac{s-1}{N'(\mathfrak{b}')^s}=\frac{\psi'(\mathfrak{k})}{N(\mathfrak{k})}\cdot\frac{\sigma\mathrm{E}(\mathfrak{o}')}{\sqrt{\pm D}};\]
that is, the limit of the sum taken over all ideals of an arbitrary class in \(\mathfrak{o}'\) is \emph{the same} for every class, and is obviously different from \(0\).

\NFolio{O77}{54}In the special case in which \(\mathfrak{o}'\) is the domain \(\mathfrak{o}\) of all integers of the field \(\Omega\), this gives, since \(\mathfrak{k}=\mathfrak{o}\) and \(N(\mathfrak{k})=\psi'(\mathfrak{k})=1\), and since the number \(h\) of all ideal classes of the order \(\mathfrak{o}\) is finite (D. \Go{en-V71-s164}{§ 164}), the result
\[\lim S=\lim\sum\frac{s-1}{N(\mathfrak{a})^s}=h\frac{\sigma\mathrm{E}(\mathfrak{o})}{\sqrt{\pm D}},\]
where the sum is to be taken over all ideals \(\mathfrak{a}\) of the order \(\mathfrak{o}\).

Now as \(\mathfrak{a}'\) runs through all the ideals of the order \(\mathfrak{o}'\), the ideal \(\mathfrak{o}\mathfrak{a}'\) runs through all the ideals of the order \(\mathfrak{o}\) that are relatively prime to the conductor \(\mathfrak{k}\), and each just once. Since at the same time \(N'(\mathfrak{a}')=N(\mathfrak{o}\mathfrak{a}')\), the sum taken over all ideals \(\mathfrak{a}'\) of the order \(\mathfrak{o}'\) is
\[S'=\sum\frac{s-1}{N'(\mathfrak{a}')^s}=\sum\frac{s-1}{N(\mathfrak{o}\mathfrak{a}')^s}.\]
But if \(\mathfrak{p}\) runs through all the distinct prime ideals in \(\mathfrak{o}\) that divide \(\mathfrak{k}\), then by the general laws of divisibility the sum taken over all ideals \(\mathfrak{a}\) of the order \(\mathfrak{o}\) is
\[\sum\frac{1}{N(\mathfrak{a})^s}=\prod\frac{1}{1-\frac{1}{N(\mathfrak{p})^s}}\cdot\sum\frac{1}{N(\mathfrak{o}\mathfrak{a}')^s}=\prod\frac{1}{1-\frac{1}{N(\mathfrak{p})^s}}\cdot\sum\frac{1}{N'(\mathfrak{a}')^s},\]
and consequently, since
\[\prod\left(1-\frac{1}{N(\mathfrak{p})}\right)=\frac{\psi(\mathfrak{k})}{N(\mathfrak{k})},\]
we have
\[\lim\sum\frac{s-1}{N'(\mathfrak{a}')^s}=\frac{\psi(\mathfrak{k})}{N(\mathfrak{k})}\lim\sum\frac{s-1}{N(\mathfrak{a})^s},\]
that is,
\[\lim S'=\frac{\psi(\mathfrak{k})}{N(\mathfrak{k})}\lim S.\]
Since the right-hand side has a finite value, it follows first of all that the number \(h'\) of ideal classes in \(\mathfrak{o}'\) must be finite, since for every part of the \NFolio{O77}{55}left-hand side corresponding to an individual class we found above one and the same limit different from \(0\). Substituting this value and likewise the limit of the right-hand side gives
\[h'\frac{\psi'(\mathfrak{k})}{N(\mathfrak{k})}\cdot\frac{\sigma\mathrm{E}(\mathfrak{o}')}{\sqrt{\pm D}}=\frac{\psi(\mathfrak{k})}{N(\mathfrak{k})}\cdot h\frac{\sigma\mathrm{E}(\mathfrak{o})}{\sqrt{\pm D}},\]
and hence
\[\frac{h'}{h}=\frac{\psi(\mathfrak{k})}{\psi'(\mathfrak{k})}\cdot\frac{\mathrm{E}(\mathfrak{o})}{\mathrm{E}(\mathfrak{o}')},\]
which agrees with the result found in \Go{en-O77-s10}{§ 10} by Gauss's method.

\UnitStart{A78}{1}{1878. Ideals and Higher Congruences}{1}
\Source{\emph{Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen} 23 (1878), pp.~3–37}
\NFolio{A78}{3}\ChapTitle{On the Connection between the Theory of Ideals and the Theory of Higher Congruences.}
\Center{By \emph{R. Dedekind.}}
\Center{Read at the meeting of the Royal Society of Sciences on January 5, 1878.}
\noindent It was seven years ago, in the second edition of \emph{Vorlesungen über Zahlentheorie von Dirichlet} (\Go{en-V71-s159}{§§ 159}–170), that I first developed the new principles that led me to a rigorous theory of ideals without exceptions, and more recently I presented them in greater detail and in a somewhat different form in the \emph{Bulletin des sciences mathématiques et astronomiques} (vol. XI, p. 278; vol. I (2nd series), p. 17, 69, 144, 207). Prompted by Kummer's great discovery, I had already been working on the same subject for many years before that, starting from a quite different foundation, namely the theory of higher congruences. But although these investigations brought me very close to the goal I was seeking, I could not bring myself to publish them, because the theory that arose in this way suffers chiefly from two imperfections. The first is that the study of a domain of algebraic integers is based to begin with on the consideration of a particular number and its corresponding equation, taken as a congruence, and that because of this particular choice of a form of representation, the resulting definitions of ideal numbers (or rather of divisibility by ideal numbers) do not show from the outset the character of \emph{invariance} that these concepts really have. The second imperfection of this way of laying the foundations is that peculiar exceptional cases sometimes arise \NFolio{A78}{4}that call for separate treatment. My more recent theory, by contrast, is based exclusively on such concepts as those of a \emph{field}, an \emph{integer}, and an \emph{ideal}, whose definitions need no particular form of representation of the numbers at all; and just as this of itself does away with the first shortcoming, so the strength of these extremely simple concepts shows itself in the fact that in proving the general laws of divisibility we never have to distinguish between cases at all. On the connection between the two ways of laying the foundations I published some remarks and theorems without proof in the \emph{Göttingische gelehrte Anzeigen} of September 20, 1871 (pp. 1488–1492), and there in particular I uncovered the reason why the peculiar exceptional cases I mentioned arise. Since then, in 1874, a theory of ideal numbers by Zolotareff has appeared, written in Russian and announced and briefly discussed under the title \emph{Théorie des nombres entiers complexes\Qm{16}\Qt{16}{“Theory of Complex Integers, with an Application to the Integral Calculus.”}, avec une application au calcul intégral} in the \emph{Jahrbuch über die Fortschritte der Mathematik} (vol. 6, p. 117). This notice\Fn{It is the only source I can cite here; I did recently borrow the original work through the kindness of Professor Wangerin, after several unsuccessful attempts to get it through a bookseller, but as I do not know Russian, I could, to my great regret, follow only the little that can be understood just from looking at the formulas.} shows that Zolotareff's theory is likewise based on the theory of higher congruences, but that the treatment of the exceptional cases mentioned is precisely what is left out for the time being and reserved for a later account. I do not know whether the promised completion has been published since then; but since the connection between the two ways of laying the foundations of the general theory of ideals is of sufficient interest in itself, I venture to supply below the proofs for the remarks published in the \emph{Göttingische gelehrte Anzeigen}. In doing so I must assume that both my theory of ideals and the theory of higher \NFolio{A78}{5}congruences, of which I gave a concise account earlier in Borchardt's \emph{Journal} (vol. 54, p. 1), are known; for brevity I will cite this paper on congruences as \emph{C.}, the second edition of \emph{Zahlentheorie von Dirichlet} as \emph{D.}, and the paper mentioned above in the \emph{Bulletin des sciences mathématiques} as \emph{B.}

\Head{\SecMark{A78-s1}{§ 1}§. 1.}
Let \(\Omega\) be a field of finite degree \(n\), and let \(\mathfrak{o}\) be the domain of all the integers in \(\Omega\). Then there is always a basis of the domain \(\mathfrak{o}\) consisting of \(n\) mutually independent integers
\[\omega_1, \omega_2 \ldots \omega_n,\]
that is, the system \(\mathfrak{o}\) is identical to the collection
\[[\omega_1, \omega_2 \ldots \omega_n]\]
of all numbers \(\omega\) of the form
\[\omega = h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n,\]
where
\[h_1, h_2 \ldots h_n\]
denote arbitrary rational integers; the discriminant
\[\Delta(\omega_1, \omega_2 \ldots \omega_n) = \Delta(\Omega) = D,\]
which is independent of the choice of the basis numbers \(\omega_1\), \(\omega_2 \ldots \omega_n\), is called the fundamental number or the discriminant of the field \(\Omega\) (\emph{D.} \Go{en-V71-s159}{§§ 159}, 160, 162; \emph{B.} \Go{en-F76-s13}{§§ 13}–18).

If now \(\theta\) is a given integer of the field, we can write
\[\begin{array}{llll} 1 & = c_1^0\omega_1 & +c_2^0\omega_2 & +\ldots+c_n^0\omega_n \\ \theta & = c_1'\omega_1 & +c_2'\omega_2 & +\ldots+c_n'\omega_n \\ \theta^2 & = c_1''\omega_1 & +c_2''\omega_2 & +\ldots+c_n''\omega_n \\ \hdotsfor{4} \\ \theta^{n-1} & = c_1^{(n-1)}\omega_1 & +c_2^{(n-1)}\omega_2 & +\ldots+c_n^{(n-1)}\omega_n,\end{array}\]
\NFolio{A78}{6}where all the \(n^2\) coefficients or coordinates \(c\) denote rational integers, and we have
\[\Delta(1, \theta, \theta^2 \ldots \theta^{n-1}) = Dk^2,\]
where
\[k = \sum\pm c_1^0 c_2' \ldots c_n^{(n-1)}\]
is a rational integer. This number \(k\), whose absolute value is independent of the choice of the basis numbers \(\omega_1\), \(\omega_2 \ldots \omega_n\), will for brevity be called the \emph{index} of the integer \(\theta\) in what follows. If \(k\) is different from \(0\), as we shall always assume, then the \(n\) numbers
\[1, \theta, \theta^2 \ldots \theta^{n-1}\]
are mutually independent (\emph{D.} \Go{en-V71-s159}{§ 159}; \emph{B.} \Go{en-F76-s4}{§§ 4}, 15, 17) and \(\theta\) is the root of an irreducible equation of degree \(n\),
\[F(\theta) = \theta^n+a_1\theta^{n-1}+a_2\theta^{n-2}+\ldots+a_n = 0,\]
whose coefficients \(1\), \(a_1\), \(a_2 \ldots a_n\) are rational integers.

If \(\varphi(t)\) now denotes an arbitrary \emph{function} of the variable \(t\)—and let me say once and for all that in this paper by this name and by a symbol of the form \(\varphi(t)\), \(f(t) \ldots\) we shall mean only a polynomial in \(t\) whose coefficients are rational integers—then the collection \(\mathfrak{o}'\) of all numbers of the form
\[\omega' = \varphi(\theta)\]
constitutes what is called an \emph{order} (\emph{D.} \Go{en-V71-s165}{§§ 165}, 166; \emph{B.} \Go{en-F76-s23}{§ 23}); all these numbers are integers of the field \(\Omega\) and consequently are also in \(\mathfrak{o}\). Obviously we may consider only functions
\[\varphi(t) = x_0+x_1t+x_2t^2+\ldots+x_{n-1}t^{n-1}\]
whose degree is less than \(n\); for if the degree of a function \(\varphi_1(t)\) is equal to \(n\) or greater, dividing it by the function
\[F(t) = t^n+a_1t^{n-1}+a_2t^{n-2}+\ldots+a_{n-1}t+a_n\]
\NFolio{A78}{7}gives a remainder \(\varphi(t)\) of degree less than \(n\), and at the same time \(\varphi_1(\theta) = \varphi(\theta)\); so, using a notation already used above (\emph{B.} \Go{en-F76-s3}{§ 3}), we can write
\[\mathfrak{o}' = [1, \theta, \theta^2 \ldots \theta^{n-1}].\]
Furthermore, it follows from the irreducibility of the equation \(F(\theta) = 0\) that each number \(\omega'\) can be represented in this last form \(\varphi(\theta)\) in only one way; but in what follows we shall by no means always restrict ourselves to this form of representation of the numbers \(\omega'\), and will also allow functions of arbitrarily high degree.

Once a particular number \(\theta\) has been chosen and made the basis of the representation, all the \emph{primes} \(p\)—by which we shall always mean positive rational primes—fall into two different kinds: the \emph{first} kind consists of the infinitely many primes that do \emph{not} divide the index \(k\) of the number \(\theta\); if \(k = \pm 1\), all primes belong to this first kind and \(\mathfrak{o}'\) is identical to \(\mathfrak{o}\). But if \(k^2 > 1\), there is a finite number of primes of the \emph{second} kind, namely those that divide \(k\). We shall see in the next section that the decomposition of primes \(p\) of the first kind, or rather the decomposition of the corresponding principal ideals \(\mathfrak{o}p\)\Fn{This notation for principal ideals is more convenient than the notation \(\mathfrak{i}(p)\) that I used earlier (\emph{D.} \Go{en-V71-s163}{§ 163}).} into products of prime ideals alone, can be reduced entirely to the decomposition of the function \(F(t)\) into a product of prime functions alone modulo \(p\) (\emph{C.} 6), whereas this cannot be done in so simple a way for primes of the second kind. The following remarks must precede this investigation.

Let \(p\) be a particular prime of the \emph{first} kind, so that \(k\) is not divisible by \(p\). In this case a number
\[\omega' = x_0+x_1\theta+x_2\theta^2+\ldots+x_{n-1}\theta^{n-1}\]
in \(\mathfrak{o}'\) is divisible by \(p\) (and thus of the form \(p\omega\), where \(\omega\) denotes an integer, \NFolio{A78}{8}that is, a number in \(\mathfrak{o}\)) only if all the coefficients \(x_0\), \(x_1\), \(x_2 \ldots x_{n-1}\) are divisible by \(p\); for if we put
\[\begin{aligned} h_1 & = c_1^0x_0+c_1'x_1+c_1''x_2+\ldots+c_1^{(n-1)}x_{n-1} \\ h_2 & = c_2^0x_0+c_2'x_1+c_2''x_2+\ldots+c_2^{(n-1)}x_{n-1} \\ \hdotsfor{2} \\ h_n & = c_n^0x_0+c_n'x_1+c_n''x_2+\ldots+c_n^{(n-1)}x_{n-1}, \end{aligned}\]
then
\[\omega' = h_1\omega_1+h_2\omega_2+\ldots+h_n\omega_n,\]
and if \(\omega'\) is to be divisible by \(p\), then, by the meaning of \(\omega_1\), \(\omega_2 \ldots \omega_n\), each of the coordinates \(h_1\), \(h_2 \ldots h_n\) must be divisible by \(p\). It follows further that all the products \(kx_0\), \(kx_1\), \(kx_2 \ldots kx_{n-1}\), and consequently all the coefficients \(x_0\), \(x_1\), \(x_2 \ldots x_{n-1}\), must be divisible by \(p\), as claimed. Obviously the same theorem can also be stated this way: if a number \(\omega'\) of the order \(\mathfrak{o}'\) is divisible by a prime \(p\) of the first kind, then the quotient \(\frac{\omega'}{p}\) is also a number of the same order \(\mathfrak{o}'\). Conversely, if all the coefficients \(x_0\), \(x_1\), \(x_2 \ldots x_{n-1}\) are divisible by \(p\), then of course \(\omega'\) is also divisible by \(p\). Thus two numbers \(\varphi_1(\theta)\) and \(\varphi_2(\theta)\) of the order \(\mathfrak{o}'\) are congruent to each other modulo \(p\), that is, their difference \(\varphi_1(\theta)-\varphi_2(\theta)\) is divisible by \(p\), if and only if every coefficient of the function \(\varphi_1(t)\) is congruent modulo \(p\) to the corresponding coefficient of the function \(\varphi_2(t)\), that is, in the notation of the theory of higher congruences, if and only if
\[\varphi_1(t)\equiv\varphi_2(t)\Mod{p}\]
(\emph{C.} 1). But here we assumed that the degrees of the functions \(\varphi_1(t)\), \(\varphi_2(t)\) were less than \(n\); if this is not the case, division by \(F(t)\) gives an identity of the form
\[\varphi_1(t)-\varphi_2(t) = F(t)\psi(t)+\psi_1(t),\]
where \(\psi_1(t)\) is of degree less than \(n\), and from this we have \(\varphi_1(\theta)-\varphi_2(\theta) = \psi_1(\theta)\). If we are now to have \NFolio{A78}{9}\[\varphi_1(\theta)\equiv\varphi_2(\theta)\Mod{p},\]
then by what we have shown above we must have \(\psi_1(t) = p\psi_2(t)\), and thus
\[\varphi_1(t)-\varphi_2(t) = F(t)\psi(t)+p\psi_2(t);\]
but in the theory of higher congruences the fact that such an identity holds is denoted by
\[\varphi_1(t)-\varphi_2(t)\equiv F(t)\psi(t)\Mod{p},\]
or, more briefly still (\emph{C.} 7), by
\[\varphi_1(t)\equiv\varphi_2(t)\Modd{p, F(t)}.\]
Conversely, it is clear that from this last congruence between functions we get back the congruence between numbers
\[\varphi_1(\theta)\equiv\varphi_2(\theta)\Mod{p};\]
the two congruences therefore mean the same thing. Thus there are exactly as many pairwise incongruent numbers \(\varphi(\theta)\) modulo \(p\) in \(\mathfrak{o}'\) as there are pairwise incongruent functions \(\varphi(t)\) with respect to the double modulus \(p\), \(F(t)\); and since the number of the latter is \(= p^n\) (\emph{C.} 8), and since the number \((\mathfrak{o}, \mathfrak{o}p) = N(p)\) of all the pairwise incongruent numbers modulo \(p\) in \(\mathfrak{o}\) is just as large (\emph{B.} \Go{en-F76-s18}{§ 18}; \emph{D.} \Go{en-V71-s162}{§ 162}), we get the important result: \emph{every number \(\omega\) of the domain \(\mathfrak{o}\) is congruent to a number \(\omega' = \varphi(\theta)\) of the order \(\mathfrak{o}'\) modulo \(p\).}

The same conclusion also follows at once from the following simple observation. The \(n\) relations between the numbers \(1\), \(\theta\), \(\theta^2 \ldots \theta^{n-1}\) on the one hand and the numbers \(\omega_1\), \(\omega_2 \ldots \omega_n\) on the other show that the products \(k\omega_1\), \(k\omega_2 \ldots k\omega_n\), and consequently all products of the form \(k\omega\), where \(\omega\) denotes an arbitrary number in \(\mathfrak{o}\), are in the order \(\mathfrak{o}'\); we can therefore put \(k\omega = \varphi(\theta)\). Now since \(k\) is not divisible by the prime \(p\), we can choose the rational integer \(l\) so that \(kl\equiv 1\Mod{p}\), and from this it follows that \(\omega\equiv lk\omega\equiv l\varphi(\theta)\Mod{p}\); so \(\omega\) really is congruent to a number \(l\varphi(\theta)\) of the order \(\mathfrak{o}'\) modulo \(p\).

Matters are quite different, on the other hand, if \(p\) is a prime of the \emph{second} kind; since in this case the determinant \(k\) is divisible by \(p\), \NFolio{A78}{10}we can, by a theorem whose very easy proof I think I may omit here, choose \(n\) rational integers \(x_0\), \(x_1 \ldots x_{n-1}\), not all divisible by \(p\), so that the sums denoted above by \(h_1\), \(h_2 \ldots h_n\) are all divisible by \(p\); then the corresponding number
\[\omega' = x_0+x_1\theta+x_2\theta^2+\ldots+x_{n-1}\theta^{n-1}\]
of the order \(\mathfrak{o}'\) really is divisible by \(p\), even though its coefficients \(x_0\), \(x_1 \ldots x_{n-1}\) are not all divisible by \(p\). It follows at once that the number \((\mathfrak{o}', \mathfrak{o}p)\) of pairwise incongruent numbers modulo \(p\) in \(\mathfrak{o}'\) is less than \(p^n\), and consequently there are numbers \(\omega\) in \(\mathfrak{o}\) congruent modulo \(p\) to \emph{no} number \(\varphi(\theta)\) in \(\mathfrak{o}'\), that is, there are number classes \(\Mod{p}\) in \(\mathfrak{o}\) for which there is no representative in \(\mathfrak{o}'\). We do not need to find the exact number \((\mathfrak{o}', \mathfrak{o}p)\) for our main purpose.

\Head{\SecMark{A78-s2}{§ 2}§. 2.}
Throughout this section we assume that \(p\) is a prime of the \emph{first} kind, and we shall prove that in this case the theory of higher congruences gives a simple means of decomposing the principal ideal \(\mathfrak{o}p\) into its prime factors. To do this, we write the function \(F(t)\), which we shall also denote more briefly by \(F\), as a product modulo \(p\) of \emph{prime functions} \(P(t)\) (\emph{C.} 6); for ease of expression we shall choose each prime function \(P\), as we may, with leading coefficient \(= 1\), so that any two incongruent prime functions will always be relatively prime functions (\emph{C.} 5). Combining all mutually congruent factors into a single power, we get
\[F\equiv P_1^{e_1}P_2^{e_2} \ldots P_m^{e_m}\Mod{p},\]
where \(P_1\), \(P_2 \ldots P_m\) are all the incongruent prime functions dividing \(F\).

\NFolio{A78}{11}If \(P\) is any of these \(m\) prime functions and \(\varrho = P(\theta)\), then to this function there corresponds a definite ideal \(\mathfrak{p}\), which we define as the greatest common divisor of the two principal ideals \(\mathfrak{o}p\) and \(\mathfrak{o}\varrho\). To establish the properties of this ideal \(\mathfrak{p}\), we first consider all those numbers \(\psi(\theta)\) in the order \(\mathfrak{o}'\) that are divisible by \(\mathfrak{p}\) (that is, contained in \(\mathfrak{p}\)), and we shall prove that the congruence between numbers
\[\psi(\theta)\equiv 0\Mod{\mathfrak{p}}\tag{1}\]
is entirely equivalent to the congruence between functions
\[\psi(t)\equiv 0\Modd{p, P}. \tag{2}\]
Indeed, since the ideal \(\mathfrak{p}\) is by definition (\emph{D.} \Go{en-V71-s163}{§ 163}; \emph{B.} \Go{en-F76-s19}{§ 19}) the collection of all numbers of the form
\[\varrho\alpha+p\beta,\]
where \(\alpha\), \(\beta\) are arbitrary numbers of the domain \(\mathfrak{o}\), and since (by \Go{en-A78-s1}{§ 1}) every number \(\alpha\) is congruent modulo \(p\) to a number \(\varphi(\theta)\) of the order \(\mathfrak{o}'\), it follows from (1) that we have a congruence of the form
\[\psi(\theta)\equiv P(\theta)\varphi(\theta)\Mod{p};\]
from this in turn we get (by \Go{en-A78-s1}{§ 1}) the congruence between functions
\[\psi(t)\equiv P(t)\varphi(t)\Modd{p, F},\]
and hence also the congruence (2), because \(F\) is divisible by \(P\). Conversely, it follows immediately from (2) that \(\psi(\theta)\) must be of the form \(\varrho\alpha+p\beta\), and hence \(\equiv 0\Mod{\mathfrak{p}}\), which proves the assertion above.

With this result we can easily find the \emph{norm} of the ideal \(\mathfrak{p}\), that is, the number \((\mathfrak{o}, \mathfrak{p}) = N(\mathfrak{p})\) of incongruent numbers in \(\mathfrak{o}\) modulo \(\mathfrak{p}\). For if \(\alpha_1\), \(\alpha_2\) are any two numbers in \(\mathfrak{o}\), then (by \Go{en-A78-s1}{§ 1}) there are in \(\mathfrak{o}'\) two numbers \(\varphi_1(\theta)\), \(\varphi_2(\theta)\) congruent respectively to the numbers \(\alpha_1\), \(\alpha_2\) modulo \(p\), and since \(p\) is divisible by \(\mathfrak{p}\), we also have
\[\alpha_1\equiv\varphi_1(\theta), \alpha_2\equiv\varphi_2(\theta)\Mod{\mathfrak{p}};\]
\NFolio{A78}{12}the two numbers \(\alpha_1\), \(\alpha_2\) are therefore congruent with respect to \(\mathfrak{p}\) if and only if
\[\varphi_1(\theta)\equiv\varphi_2(\theta)\Mod{\mathfrak{p}};\]
but by the above this congruence is equivalent to the congruence
\[\varphi_1(t)\equiv\varphi_2(t)\Modd{p, P}.\]
Thus there are exactly as many incongruent numbers \(\alpha\) in \(\mathfrak{o}\) with respect to \(\mathfrak{p}\) as there are incongruent functions \(\varphi(t)\) with respect to the double modulus \(p\), \(P\), and since the latter number is \(= p^f\), where \(f\) is the degree of the function \(P\) (\emph{C.} 8), we get
\[N(\mathfrak{p}) = p^f.\]

It follows just as easily that \(\mathfrak{p}\) is a \emph{prime ideal}. For since \(f\geqq 1\), and therefore \(N(\mathfrak{p}) > 1\), \(\mathfrak{p}\) is in any case different from \(\mathfrak{o}\), and so we need only show that \(\mathfrak{p}\) is not a composite ideal, that is, not a product of the form \(\mathfrak{a}_1\mathfrak{a}_2\), where the ideals \(\mathfrak{a}_1\), \(\mathfrak{a}_2\) are both different from \(\mathfrak{o}\) (\emph{D.} \Go{en-V71-s163}{§ 163}; \emph{B.} \Go{en-F76-s25}{§ 25}, 4°). Such a composite ideal \(\mathfrak{m} = \mathfrak{a}_1\mathfrak{a}_2\) has the characteristic property that there are always two numbers \(\alpha_1\), \(\alpha_2\) not divisible by \(\mathfrak{m}\) whose product \(\alpha_1\alpha_2\) is divisible by \(\mathfrak{m}\); for since the ideals \(\mathfrak{a}_1\), \(\mathfrak{a}_2\) are both different from \(\mathfrak{o}\), neither of them can be divisible by their product \(\mathfrak{m} = \mathfrak{a}_1\mathfrak{a}_2\). Consequently there is a number \(\alpha_1\) divisible by \(\mathfrak{a}_1\) but not by \(\mathfrak{m}\), and likewise a number \(\alpha_2\) divisible by \(\mathfrak{a}_2\) but not by \(\mathfrak{m}\), and clearly \(\alpha_1\alpha_2\) is divisible by \(\mathfrak{m}\). So \(\mathfrak{p}\) will certainly be a prime ideal if we can prove that a product \(\alpha_1\alpha_2\) is divisible by \(\mathfrak{p}\) only if at least one of the factors \(\alpha_1\), \(\alpha_2\) is divisible by \(\mathfrak{p}\). To this end we set, as above,
\[\alpha_1\equiv\varphi_1(\theta), \alpha_2\equiv\varphi_2(\theta)\Mod{\mathfrak{p}};\]
then
\[\alpha_1\alpha_2\equiv\varphi_1(\theta)\varphi_2(\theta)\Mod{\mathfrak{p}}.\]
If we are to have \(\alpha_1\alpha_2\equiv 0\Mod{\mathfrak{p}}\), we must also have \NFolio{A78}{13}\[\varphi_1(\theta)\varphi_2(\theta)\equiv 0\Mod{\mathfrak{p}},\]
and hence
\[\varphi_1(t)\varphi_2(t)\equiv 0\Modd{p, P};\]
but since \(P\) is a \emph{prime function}, at least one of the two congruences
\[\varphi_1(t)\equiv 0, \varphi_2(t)\equiv 0\Modd{p, P}\]
must hold (\emph{C.} 6), and so must at least one of the congruences
\[\varphi_1(\theta)\equiv 0, \varphi_2(\theta)\equiv 0\Mod{\mathfrak{p}};\]
that is, at least one of the two numbers \(\alpha_1\), \(\alpha_2\) must be \(\equiv 0\Mod{\mathfrak{p}}\). Thus \(\mathfrak{p}\) is a prime ideal; more precisely, we say (\emph{B.} \Go{en-F76-s21}{§ 21}) that \(\mathfrak{p}\) is a prime ideal of \emph{degree} \(f\), because \(N(\mathfrak{p}) = p^f\).

We shall now prove that the exponent \(e\) of the highest power of \(P\) dividing \(F\) is also the exponent of the highest power of the prime ideal \(\mathfrak{p}\) dividing \(p\). Indeed, if \(F\) is divisible modulo \(p\) by \(P^e\) but not by \(P^{e+1}\), we can set
\[F\equiv SP^e\Mod{p},\]
where \(S\) is not divisible by \(P\), from which it follows by the above that the number
\[\sigma = S(\theta)\]
is not divisible by \(\mathfrak{p}\). Further, since \(\mathfrak{p}\) is the greatest common divisor of the two ideals \(\mathfrak{o}p\) and \(\mathfrak{o}\varrho\), we can set
\[\mathfrak{o}p = \mathfrak{p}\mathfrak{a}, \mathfrak{o}\varrho = \mathfrak{p}\mathfrak{b},\]
where \(\mathfrak{a}\), \(\mathfrak{b}\) are relatively prime ideals, and we have to prove that \(\mathfrak{p}^{e-1}\) is the highest power of \(\mathfrak{p}\) dividing \(\mathfrak{a}\). To this end we consider the number
\[\eta = \sigma\varrho^{e-1} = S(\theta)P(\theta)^{e-1};\]
it cannot be divisible by \(p\), because the degree of the function \(SP^{e-1}\) is less than \(n\) and its leading coefficient is \(= 1\); but \(\eta\) is divisible by \(\mathfrak{p}^{e-1}\), because \(\varrho\) is divisible by \(\mathfrak{p}\). Now by the congruence \(F\equiv SP^e\Mod{p}\) the product \(\eta\varrho = \sigma\varrho^e\) is divisible by \NFolio{A78}{14}\(p\), so the ideal \(\eta\mathfrak{p}\mathfrak{b}\) is also divisible by \(\mathfrak{p}\mathfrak{a}\), and hence \(\eta\mathfrak{b}\) is divisible by \(\mathfrak{a}\), and consequently \(\eta\) is divisible by \(\mathfrak{a}\), because \(\mathfrak{a}\) and \(\mathfrak{b}\) are relatively prime ideals. We can therefore set
\[\mathfrak{o}\eta = \mathfrak{a}\mathfrak{c},\]
where \(\mathfrak{c}\) denotes an ideal not divisible by \(\mathfrak{p}\)\Fn{Thus \(\mathfrak{a}\) is the greatest common divisor, and consequently \(\eta\mathfrak{p}\) is the least common multiple, of the two ideals \(\mathfrak{o}p\) and \(\mathfrak{o}\eta\); that is, \(\mathfrak{p}\) is the collection of all roots \(\pi\) of the congruence \(\eta\pi\equiv 0\Mod{p}\). This could also have been used as the definition of the ideal \(\mathfrak{p}\).}, since otherwise \(\eta\) would be divisible by \(\mathfrak{a}\mathfrak{p}\), and thus by \(p\), which it is not. Now since \(\eta\) is divisible by \(\mathfrak{p}^{e-1}\), \(\mathfrak{a}\) must also be divisible by \(\mathfrak{p}^{e-1}\). We need only show now that \(\mathfrak{a}\) is not divisible by \(\mathfrak{p}^e\). Since \(e\geqq 1\), if \(\mathfrak{a}\) were divisible by \(\mathfrak{p}^e\), it would in any case have to be divisible by \(\mathfrak{p}\) itself; but as soon as \(\mathfrak{a}\) is divisible by \(\mathfrak{p}\), \(\mathfrak{b}\) cannot be divisible by \(\mathfrak{p}\), and consequently \(\varrho\) is then not divisible by \(\mathfrak{p}^2\). Since, further, \(\sigma\) is not divisible by \(\mathfrak{p}\), in this case \(\mathfrak{p}^{e-1}\) is the highest power of \(\mathfrak{p}\) dividing the number \(\eta = \sigma\varrho^{e-1}\), and consequently the ideal \(\mathfrak{a}\) dividing \(\eta\) cannot be divisible by \(\mathfrak{p}^e\), which was to be proved.

Now that we have carried the investigation this far for a particular prime function \(P\) dividing \(F\) and for its corresponding prime ideal \(\mathfrak{p}\), we apply it to all the incongruent prime functions dividing the function
\[F\equiv P_1^{e_1}P_2^{e_2} \ldots P_m^{e_m}\Mod{p},\]
namely
\[P_1, P_2 \ldots P_m,\]
whose degrees we denote, in order, by
\[f_1, f_2 \ldots f_m;\]
the corresponding prime ideals
\[\mathfrak{p}_1, \mathfrak{p}_2 \ldots \mathfrak{p}_m\]
have those same degrees in the same order, that is, \NFolio{A78}{15}\[N(\mathfrak{p}_1) = p^{f_1}, N(\mathfrak{p}_2) = p^{f_2} \ldots N(\mathfrak{p}_m) = p^{f_m},\]
and
\[\mathfrak{p}_1^{e_1}, \mathfrak{p}_2^{e_2} \ldots \mathfrak{p}_m^{e_m}\]
are the highest powers of these ideals dividing \(p\). These \(m\) prime ideals are distinct from one another; for since \(P_2\), for example, is not divisible by \(P_1\) \(\Mod{p}\), the number \(P_2(\theta)\), which is divisible by \(\mathfrak{p}_2\), is not divisible by \(\mathfrak{p}_1\), and consequently \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) are distinct prime ideals. Finally, we note that \(p\) cannot be divisible by any other prime ideal; for since
\[P_1(\theta)^{e_1}P_2(\theta)^{e_2} \ldots P_m(\theta)^{e_m}\equiv 0\Mod{p},\]
a prime ideal dividing \(p\) must also divide one of the \(m\) numbers \(\varrho = P(\theta)\), and consequently must be identical with the prime ideal \(\mathfrak{p}\) that is the greatest common divisor of the two ideals \(\mathfrak{o}p\) and \(\mathfrak{o}\varrho\).

From all this it follows (\emph{D.} \Go{en-V71-s163}{§ 163}; \emph{B.} \Go{en-F76-s25}{§ 25}) that
\[\mathfrak{o}p = \mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2} \ldots \mathfrak{p}_m^{e_m},\]
and we can confirm this result by considering the norms, bearing in mind that
\[n = e_1f_1+e_2f_2+\ldots+e_mf_m.\]
This proves the following theorem, which I first stated without proof in the \emph{Göttingische gelehrte Anzeigen} for September 20, 1871:

I. \emph{If the index \(k\) of the number \(\theta\), which satisfies the irreducible equation of the \(n\)}th \emph{degree \(F(\theta) = 0\), is not divisible by the prime \(p\), and if}
\[F\equiv P_1^{e_1}P_2^{e_2} \ldots P_m^{e_m}\Mod{p},\]
\emph{where \(P_1\), \(P_2 \ldots P_m\) are incongruent prime functions of degrees \(f_1\), \(f_2 \ldots f_m\), respectively, then} \NFolio{A78}{16}\[\mathfrak{o}p = \mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2} \ldots \mathfrak{p}_m^{e_m},\]
\emph{where \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\) are distinct prime ideals of degrees \(f_1\), \(f_2 \ldots f_m\), respectively; to each prime function \(P\) there corresponds a definite prime ideal \(\mathfrak{p}\) in such a way that \(\mathfrak{p}\) is the greatest common divisor of the two ideals \(\mathfrak{o}p\) and \(\mathfrak{o}P(\theta)\).}

\Head{\SecMark{A78-s3}{§ 3}§. 3.}
This theorem shows that by starting from a particular integer \(\theta\) of the field \(\Omega\), which serves to represent infinitely many integers \(\varphi(\theta)\), we can find with complete certainty the decomposition of every prime \(p\) that does not divide the index \(k\) of this number \(\theta\); it is therefore very important to know whether a prime \(p\) divides the index \(k\) or not. Of course, as soon as a basis \(\omega_1\), \(\omega_2 \ldots \omega_n\) of the domain \(\mathfrak{o}\), or even just the fundamental number \(D\) of the field \(\Omega\), is known, this question is very easily settled, since \(k\) can be found directly from it; for from the coefficients of the equation \(F(\theta) = 0\) we can determine its discriminant
\[\Delta(1, \theta, \theta^2 \ldots \theta^{n-1}) = (-1)^{\frac{1}{2}n(n-1)}N(F'(\theta)) = Dk^2,\]
and from this, by dividing by \(D\), the square of the index \(k\). In most investigations, however, things stand quite differently: we are given only the equation \(F(\theta) = 0\), not the fundamental number \(D\) of the corresponding field \(\Omega\); what we have to decide is whether a particular prime \(p\) divides the still unknown index \(k\) of the number \(\theta\). We can indeed do this, as we shall now show, with the help of the theory of higher congruences; if we keep our earlier notation, the decision depends essentially on the nature of the function \(M\) that appears in the identity
\[F = P_1^{e_1}P_2^{e_2} \ldots P_m^{e_m}-pM.\]
This follows from the next two theorems.

\NFolio{A78}{17}II. \emph{If the index \(k\) of the number \(\theta\) is not divisible by \(p\), then \(M\) cannot be divisible modulo \(p\) by any prime function \(P\) whose square divides \(F\).}

In the proof we may use all the consequences drawn in the preceding section from the assumption that \(k\) is not divisible by \(p\). Keeping all the notation used there, we set \(F\equiv SP^e\Mod{p}\), and hence
\[F = SP^e-pM,\]
and assume that \(e\geqq 2\); then \(p\) is divisible by \(\mathfrak{p}^2\), so \(\mathfrak{a}\) is divisible by \(\mathfrak{p}\), and hence \(\mathfrak{b}\) is not divisible by \(\mathfrak{p}\). Thus \(\mathfrak{p}^e\) is the highest power of \(\mathfrak{p}\) dividing the number
\[S(\theta)P(\theta)^e = pM(\theta),\]
and since \(p\) is divisible by \(\mathfrak{p}^e\), \(M(\theta)\) cannot be divisible by \(\mathfrak{p}\), and consequently the function \(M\) cannot be \(\equiv 0\Modd{p, P}\) either, which was to be proved.

Even without using the results of the preceding section, we can easily prove the same theorem in the following indirect but completely equivalent form:

\emph{If \(F\) is divisible modulo \(p\) by the square of a prime function \(P\), so that}
\[F = SP^e-pM,\]
\emph{where \(e\geqq 2\), and if \(M\) is divisible by \(P\), then the index \(k\) of the number \(\theta\) must be divisible by the prime \(p\).}

If the letters \(\varrho\), \(\sigma\), \(\eta\) keep the same meanings as in the preceding section, so that we put
\[\varrho = P(\theta), \sigma = S(\theta), \eta = \sigma\varrho^{e-1},\]
then (by \Go{en-A78-s1}{§ 1}) our theorem will be proved if we show that under our present assumptions the number \(\eta = S(\theta)P(\theta)^{e-1}\) must be divisible by \(p\); for the function \(SP^{e-1}\) has degree less than \(n\) and is not \(\equiv 0\Mod{p}\) either. Further, the number \(\eta\) will certainly be divisible by \(p\) if we show that all the \NFolio{A78}{18}powers of prime ideals dividing \(p\) also divide \(\eta\) (\emph{D.} \Go{en-V71-s163}{§ 163}; \emph{B.} \Go{en-F76-s25}{§ 25}). To this end let
\[\mu = M(\theta)\]
and consider the equation
\[\sigma\varrho^e = \eta\varrho = p\mu.\]
Now if \(\mathfrak{p}\) is a prime ideal dividing \(p\) but not \(\varrho\), it follows immediately from \(\eta\varrho = p\mu\) that \(\eta\) is divisible by the highest power of \(\mathfrak{p}\) dividing \(p\). If, however, \(\mathfrak{p}\) is a prime ideal dividing both \(p\) and \(\varrho\), we have the following. Since \(S\) and \(P\) are relatively prime functions, there are two functions \(U\), \(V\) satisfying the congruence
\[SU+PV\equiv 1\Mod{p}\]
(\emph{C.} 4); from this we get the congruences between numbers
\[\begin{gathered} \sigma U(\theta)+\varrho V(\theta)\equiv 1\Mod{p} \\ \sigma U(\theta)\equiv 1\Mod{\mathfrak{p}}, \end{gathered}\]
and consequently \(\sigma\) is not divisible by \(\mathfrak{p}\). If, therefore, \(\mathfrak{p}^h\), \(\mathfrak{p}^r\), \(\mathfrak{p}^m\) are the highest powers of \(\mathfrak{p}\) dividing \(p\), \(\varrho\), \(\mu\), respectively, it follows from \(\sigma\varrho^e = p\mu\) and \(\eta = \sigma\varrho^{e-1}\) that
\[er = h+m\]
and that the exponent of the highest power of \(\mathfrak{p}\) dividing \(\eta\) is
\[(e-1)r = h+m-r;\]
so to show in this case too that \(\eta\) is divisible by \(\mathfrak{p}^h\), we need only show that
\[m\geqq r.\]
Here we distinguish two cases. If, first, \(r\geqq h\), we use the first assumption of our theorem, that \(e\geqq 2\); this does indeed give \(h+m = er\geqq 2r\), and hence \(m-r\geqq r-h\geqq 0\), as claimed. If, on the other hand, \(r\leqq h\), we use the second assumption of our theorem, that \(M\equiv 0\Modd{p, P}\), that is, \(M\equiv PT\Mod{p}\), so that \(\mu\equiv\varrho T(\theta)\Mod{p}\); now since both \(\varrho\) and \(p\) are divisible by \NFolio{A78}{19}\(\mathfrak{p}^r\), it follows from this congruence that \(\mu\) is also divisible by \(\mathfrak{p}^r\), that is, that \(m\geqq r\), which was to be proved.

Now that Theorem II has been proved in two different ways, we claim that its converse holds as well:

III. \emph{If \(M\) is not divisible \(\Mod{p}\) by any prime function \(P\) whose square also divides \(F\), then the index \(k\) of the number \(\theta\) is not divisible by \(p\).}

Clearly, the same theorem can also be stated in the following form:

\emph{If the index \(k\) of the number \(\theta\) is divisible by the prime \(p\), then there is a prime function \(P\) that divides \(M\) and whose square also divides \(F\) \(\Mod{p}\).}

We take this last form as the basis of the proof, because the assumption that \(k\) is divisible by \(p\) is easier to use: from it follows (by \Go{en-A78-s1}{§ 1}) the existence of a number
\[\varphi(\theta) = x_0+x_1\theta+x_2\theta^2+\ldots+x_{n-1}\theta^{n-1}\]
divisible by \(p\), whose coefficients \(x_0\), \(x_1\), \(x_2 \ldots x_{n-1}\) are not all divisible by \(p\). Now if \(A\) denotes the greatest common divisor of the two functions \(\varphi(t)\) and \(F\) modulo \(p\), the degree of \(A\) is less than \(n\), because \(\varphi\) has degree less than \(n\) and is not \(\equiv 0\Mod{p}\) either; so if we put
\[F = AB-pM,\]
then \(B\) is not a constant. Now there are two functions \(\varphi_1\), \(\varphi_2\) satisfying the congruence
\[\varphi(t)\varphi_1(t)+F(t)\varphi_2(t)\equiv A(t)\Mod{p}\]
(\emph{C.} 4); it follows that the number \(A(\theta)\) is also divisible by \(p\)\Fn{In much the same way one can easily show that the criterion for a number \(\varphi(\theta)\) to be divisible by \(p\) is the congruence \(\varphi(t)\equiv 0\Modd{p, K}\), where \(K\) denotes a completely determined divisor of the function \(F\) modulo \(p\).}, and consequently satisfies an equation of the form \NFolio{A78}{20}\[A(\theta)^s+ph_1A(\theta)^{s-1}+p^2h_2A(\theta)^{s-2}+\ldots+p^sh_s = 0,\]
where \(h_1\), \(h_2 \ldots h_s\) are rational integers (\emph{D.} \Go{en-V71-s160}{§ 160}; \emph{B.} \Go{en-F76-s13}{§ 13}). Since the equation \(F(\theta) = 0\) is irreducible, this gives an identity in the variable \(t\) of the form
\[A^s+ph_1A^{s-1}+p^2h_2A^{s-2}+\ldots+p^sh_s = FG,\]
and thus also the congruence
\[A^s\equiv 0\Modd{p, F};\]
hence the function \(A\) must be divisible modulo \(p\) by every prime function dividing \(F\) (\emph{C.} 5 and 6). Further, if we multiply the equation above that the number \(A(\theta)\) satisfies by \(B(\theta)^s\), and bear in mind that \(A(\theta)B(\theta) = pM(\theta)\), we get
\[M(\theta)^s+h_1M(\theta)^{s-1}B(\theta)+h_2M(\theta)^{s-2}B(\theta)^2+\ldots+h_sB(\theta)^s = 0,\]
and from this an identity of the form
\[M^s+h_1M^{s-1}B+h_2M^{s-2}B^2+\ldots+h_sB^s = FH;\]
now since \(F\equiv 0\Modd{p, B}\), it follows that
\[M^s\equiv 0\Modd{p, B},\]
and consequently the function \(M\) is divisible modulo \(p\) by every prime function dividing \(B\). But we showed above that \(B\) is not a constant, so there is at least one prime function \(P\) dividing \(B\), which must therefore also divide \(M\). Further, since \(P\) divides \(F\) because \(F\) is divisible by \(B\), and since we showed above that every prime function dividing \(F\) also divides \(A\), it follows that \(P\) divides \(A\) as well, and consequently \(F\) is divisible by \(P^2\), because \(F\equiv AB\Mod{p}\). We have thus indeed shown that there is a prime function \(P\) that divides \(M\) and whose square also divides \(F\), which was to be proved.

Theorems II and III thus do reduce the task of deciding \NFolio{A78}{21}whether the index \(k\) of the number \(\theta\) is divisible by the prime \(p\) entirely to the decomposition
\[F = P_1^{e_1}P_2^{e_2} \ldots P_m^{e_m}-pM,\]
which represents the function \(F\) as a product of prime functions modulo \(p\). If it turns out that \(F\) is not divisible by the square of any prime function, so that we have \(e_1\), \(e_2 \ldots e_m = 1\) for all the exponents\Fn{This happens if and only if the discriminant \(\Delta(1, \theta, \theta^2 \ldots \theta^{n-1})\) of the equation \(F(\theta) = 0\) is not divisible by \(p\).}, or if it turns out that none of the prime functions whose squares divide \(F\) divides \(M\), then \(k\) is not divisible by \(p\), and Theorem I of \Go{en-A78-s2}{§ 2} applies. If, however, there is a prime function dividing \(M\) whose square also divides \(F\), then \(k\) is divisible by \(p\), and it follows easily from the second proof of Theorem II that the decomposition of the ideal \(\mathfrak{o}p\) into prime factors is then \emph{different} from the one asserted in Theorem I.

To this result we add one more remark. If the functions \(R_1\), \(R_2 \ldots R_m\) are congruent to the functions \(P_1\), \(P_2 \ldots P_m\), respectively, then they too are prime functions, and we have
\[F = R_1^{e_1}R_2^{e_2} \ldots R_m^{e_m}-pN,\]
where the function \(N\) need not be \(\equiv M\Mod{p}\) at all. But since the divisibility of the index \(k\) of the number \(\theta\) by \(p\) is entirely independent of this choice of prime functions, we must conclude that the property of the function \(M\) that alone decides this question must hold for every function \(N\) as well. We could easily confirm this directly by calculation; if \(Q\) denotes the product of all the prime functions dividing \(F\) whose squares do \emph{not} divide \(F\), then by choosing the functions \(R_1\), \(R_2 \ldots R_m\) suitably we can always get a function \(N\) relatively prime to \(Q\); but as soon as \(M\) is divisible by a prime function \NFolio{A78}{22}\(P\) whose square divides \(F\), the calculation shows that every function \(N\) is also divisible by \(P\)\Fn{Zolotareff’s theory of ideals is accordingly confined to the case in which the index \(k\) is not divisible by \(p\). At least, this seems to follow from these words in the review mentioned above (\emph{Jahrbuch über die Fortschritte der Mathematik}, vol. 6): “To present the theory in its simplest form, the author assumes that \(F_1(x)\) is not divisible by any of the functions \(V\), \(V_1\), \(V_2 \ldots\). If this condition is not met, then for a given modulus \(p\) the equation \(F(x) = 0\) can be transformed so that the assumption is satisfied. The author reserves the explanation of this transformation for another occasion.” --- Since my investigations (cf. \Go{en-A78-s5}{§ 5} of this paper) show that there are fields in which the indices of \emph{all} integers \(\theta\) are divisible by the same prime \(p\), and consequently \emph{all} equations \(F(\theta) = 0\) have the troublesome property that stands in the way of applying Zolotareff’s theory directly, I suspect that there is a misunderstanding in the words just quoted from the review. The completion of his theory that the author has in mind will probably rest on considerations like those developed in Selling’s theory of ideal numbers (Schlömilch’s \emph{Zeitschrift}, vol. 10, p. 12 ff.).}.

\Head{\SecMark{A78-s4}{§ 4}§. 4.}
In the domains of numbers \(\mathfrak{o}\) first treated by Kummer, which arise from a primitive root \(\theta\) of the equation \(\theta^m = 1\), we have the fortunate circumstance that the powers \(1\), \(\theta\), \(\theta^2 \ldots \theta^{n-1}\), where \(n = \varphi(m)\), form a basis of the domain \(\mathfrak{o}\), and that consequently the index \(k\) of the number \(\theta\) on which the whole investigation rests is always \(= 1\). In studying an \emph{arbitrary} field \(\Omega\) of finite degree and the domain \(\mathfrak{o}\) consisting of all the integers in \(\Omega\), I recognized very soon, it is true, that the same simple case occurs only as an exception; but for a long time I still thought it very likely that for each given prime \(p\) one could find an integer \(\theta\) of the field \(\Omega\) whose index was not divisible by \(p\), and hence use it to reduce the problem of finding the ideal factors of \(p\) to the theory of higher \NFolio{A78}{23}congruences. But when all my attempts to show that such a number \(\theta\) exists came to nothing, I finally decided to show, if possible, that this conjecture was false; and I reached that goal, as I have already indicated in the \emph{Göttingische gelehrte Anzeigen} for September 20, 1871, by the considerations that form the subject of this section and the next.

Let \(p\) be a given prime, and let \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\) be all the distinct prime ideals dividing \(p\); we shall denote their degrees by \(f_1\), \(f_2 \ldots f_m\), so that, for example, \(N(\mathfrak{p}_1) = p^{f_1}\). If there is an integer \(\theta\) in \(\Omega\) whose index \(k\) is not divisible by \(p\), it follows from Theorem I in \Go{en-A78-s2}{§ 2} that there \emph{are} also \(m\) \emph{incongruent} prime functions \(P_1\), \(P_2 \ldots P_m\) with respect to the modulus \(p\), whose degrees are \(f_1\), \(f_2 \ldots f_m\), respectively. It is of the greatest importance for our investigation that this consequence can be reversed, so that we have the following theorem:

IV. \emph{If \(f_1\), \(f_2 \ldots f_m\) are the degrees of all the distinct prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\) dividing the prime \(p\), and if there are \(m\) incongruent prime functions \(P_1\), \(P_2 \ldots P_m\) modulo \(p\) of degrees \(f_1\), \(f_2 \ldots f_m\), respectively, then there is an integer \(\theta\) in \(\Omega\) whose index \(k\) is not divisible by \(p\).}

Before proving this theorem, however, we shall make a few observations that are in part independent of its assumptions.

Let \(\mathfrak{p}\) be any prime ideal of degree \(f\) dividing \(p\); then (\emph{D.} \Go{en-V71-s163}{§ 163}; \emph{B.} \Go{en-F76-s26}{§ 26}, 3°) \emph{all} integers \(\omega\) of the field \(\Omega\) satisfy the congruence
\[\omega^{p^f}-\omega\equiv 0\Mod{\mathfrak{p}}.\]
Now if \(t\) again denotes a variable, the function
\[t^{p^f}-t\]
is congruent modulo \(p\) to the product of all the incongruent prime functions whose degrees are divisors of the number \(f\) (\emph{C.} 19); from \NFolio{A78}{24}these choose \emph{at will} a prime function \(P\) with degree \(= f\). This is always possible, since there is always at least one such function (\emph{C.} 20). Now since
\[t^{p^f}-t\equiv P(t)H(t)\Mod{p},\]
and hence also
\[\omega^{p^f}-\omega\equiv P(\omega)H(\omega)\Mod{p},\]
and since \(p\) is divisible by \(\mathfrak{p}\), it follows that \emph{every} number \(\omega\) in \(\mathfrak{o}\) satisfies the congruence
\[P(\omega)H(\omega)\equiv 0\Mod{\mathfrak{p}};\]
thus the number of its incongruent roots modulo \(\mathfrak{p}\) is \(= (\mathfrak{o}, \mathfrak{p}) = N(\mathfrak{p}) = p^f\), exactly as large as its degree. By the same simple arguments used in the theory of rational numbers for a similar purpose (\emph{D.} § 26), it is easy to prove, and for brevity I omit the proof here, that in the domain of numbers \(\mathfrak{o}\) a congruence of the \(r\)th degree whose modulus is a prime ideal of this domain can never have more than \(r\) incongruent roots. It follows in our case that the congruence \(H(\omega)\equiv 0\Mod{\mathfrak{p}}\) has at most \((p^f-f)\) incongruent roots, and that consequently the representatives \(\omega\) of the \(f\) remaining number classes must satisfy the congruence \(P(\omega)\equiv 0\Mod{\mathfrak{p}}\). For our purpose, though, it is enough to know for certain that this congruence has at least one root. Let \(\alpha\) be a particular such root, so that
\[P(\alpha)\equiv 0\Mod{\mathfrak{p}};\]
we now consider all numbers of the form \(\varphi(\alpha)\) and shall prove that the congruence
\[\varphi(\alpha)\equiv 0\Mod{\mathfrak{p}}\]
is equivalent to the congruence between functions
\[\varphi(t)\equiv 0\Modd{p, P}.\]
Indeed, if the latter holds, so that \NFolio{A78}{25}\[\varphi(t)\equiv P(t)\psi(t)\Mod{p},\]
then it also follows that
\[\varphi(\alpha)\equiv P(\alpha)\psi(\alpha)\Mod{p},\]
and since both numbers \(p\) and \(P(\alpha)\) are divisible by \(\mathfrak{p}\), we also have \(\varphi(\alpha)\equiv 0\Mod{\mathfrak{p}}\); if, on the other hand, \(\varphi(t)\) is \emph{not} divisible by the prime function \(P(t)\), then \(\varphi(t)\) and \(P(t)\) are relatively prime functions, and consequently there are two functions \(\varphi_1(t)\), \(\varphi_2(t)\) satisfying the congruence
\[\varphi(t)\varphi_1(t)+P(t)\varphi_2(t)\equiv 1\Mod{p}\]
(\emph{C.} 5). Then we also have
\[\varphi(\alpha)\varphi_1(\alpha)+P(\alpha)\varphi_2(\alpha)\equiv 1\Mod{p},\]
and since \(p\) and \(P(\alpha)\) are divisible by \(\mathfrak{p}\), we have
\[\varphi(\alpha)\varphi_1(\alpha)\equiv 1\Mod{\mathfrak{p}},\]
and consequently in this case \(\varphi(\alpha)\) is \emph{not} \(\equiv 0\Mod{\mathfrak{p}}\). This completes the proof of our assertion above.

If \(p\) is divisible by \(\mathfrak{p}^2\), we shall further choose the root \(\alpha\) of the congruence \(P(\alpha)\equiv 0\Mod{\mathfrak{p}}\) so that the number \(P(\alpha)\) is \emph{not} divisible by \(\mathfrak{p}^2\). This is always possible; for if \(\alpha\) is a root of the congruence \(P(\alpha)\equiv 0\Mod{\mathfrak{p}^2}\), choose at will a number \(\lambda\) divisible by \(\mathfrak{p}\) but not by \(\mathfrak{p}^2\), and set \(\alpha' = \alpha+\lambda\); then
\[\begin{aligned} P(\alpha') & = P(\alpha)+\lambda P'(\alpha)+\lambda^2P''(\alpha)+\ldots \\ & \equiv \lambda P'(\alpha)\Mod{\mathfrak{p}^2}. \end{aligned}\]
Now since the derivative \(P'(t)\) has degree \((f-1)\) and is not \(\equiv 0\Mod{p}\), it cannot be \(\equiv 0\Modd{p, P}\) either, and consequently, by the above, the number \(P'(\alpha)\) is not divisible by \(\mathfrak{p}\); hence the product \(\lambda P'(\alpha)\), and consequently the number \(P(\alpha')\) as well, is indeed divisible by \(\mathfrak{p}\), but not by \(\mathfrak{p}^2\). Having thus proved that such a number \(\alpha'\) exists, we drop the prime again and assume, then, that \(P(\alpha)\) is divisible by \(\mathfrak{p}\) but not by \(\mathfrak{p}^2\).

\NFolio{A78}{26}Now if \(\mathfrak{p}^e\) is the highest power of the prime ideal \(\mathfrak{p}\) dividing \(p\), we shall prove that the congruence between numbers
\[\varphi(\alpha)\equiv 0\Mod{\mathfrak{p}^e}\]
is equivalent to the congruence between functions
\[\varphi(t)\equiv 0\Modd{p, P^e}.\]
Indeed, if the latter holds, then
\[\varphi(t)\equiv P(t)^e\psi(t)\Mod{p},\]
and hence also
\[\varphi(\alpha)\equiv P(\alpha)^e\psi(\alpha)\Mod{p},\]
and since both numbers \(p\) and \(P(\alpha)^e\) are divisible by \(\mathfrak{p}^e\), it follows that \(\varphi(\alpha)\equiv 0\Mod{\mathfrak{p}^e}\); if, on the other hand, the congruence between functions does \emph{not} hold, the greatest common divisor of the functions \(\varphi(t)\) and \(P(t)^e\) modulo \(p\) is of the form \(P(t)^s\), where \(s < e\). If we choose the functions \(\varphi_1(t)\), \(\varphi_2(t)\) so that
\[\varphi(t)\varphi_1(t)+P(t)^e\varphi_2(t)\equiv P(t)^s\Mod{p}\]
(\emph{C.} 4), and bear in mind that \(p\) and \(P(\alpha)^e\) are divisible by \(\mathfrak{p}^e\), we get
\[\varphi(\alpha)\varphi_1(\alpha)\equiv P(\alpha)^s\Mod{\mathfrak{p}^e};\]
now since \(s < e\), and \(P(\alpha)\) is not divisible by \(\mathfrak{p}^2\), \(P(\alpha)^s\) is not divisible by \(\mathfrak{p}^e\), and consequently \(\varphi(\alpha)\) is \emph{not} \(\equiv 0\Mod{\mathfrak{p}^e}\) either. Our assertion is therefore proved.

Now proceed as described above with each of the distinct prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\) dividing \(p\); that is, choose \emph{at will} \(m\) prime functions \(P_1\), \(P_2 \ldots P_m\) whose respective degrees \(f_1\), \(f_2 \ldots f_m\) are the same as those of the prime ideals, and find just as many numbers \(\alpha_1\), \(\alpha_2 \ldots \alpha_m\) such that \(P_1(\alpha_1)\), \(P_2(\alpha_2) \ldots P_m(\alpha_m)\) are divisible by \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\), respectively, with the proviso that such a number \(P_r(\alpha_r)\) must not be divisible by \(\mathfrak{p}_r^2\) if \(p\) is divisible by \(\mathfrak{p}_r^2\). Now since the prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) \NFolio{A78}{27}\(\ldots \mathfrak{p}_m\) are distinct from one another, and their squares are consequently relatively prime ideals, we can always choose a number \(\theta\) so that
\[\begin{aligned} \theta & \equiv\alpha_1\Mod{\mathfrak{p}_1^2} \\ \theta & \equiv\alpha_2\Mod{\mathfrak{p}_2^2} \\ \hdotsfor{2} \\ \theta & \equiv\alpha_m\Mod{\mathfrak{p}_m^2}\end{aligned}\]
(\emph{D.} \Go{en-V71-s163}{§ 163}; \emph{B.} \Go{en-F76-s26}{§ 26}); since this gives
\[\begin{aligned} P_1(\theta) & \equiv P_1(\alpha_1)\Mod{\mathfrak{p}_1^2} \\ P_2(\theta) & \equiv P_2(\alpha_2)\Mod{\mathfrak{p}_2^2} \\ \hdotsfor{2} \\ P_m(\theta) & \equiv P_m(\alpha_m)\Mod{\mathfrak{p}_m^2},\end{aligned}\]
it follows that the numbers \(P_1(\theta)\), \(P_2(\theta) \ldots P_m(\theta)\) are divisible by \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\), respectively, but that if \(p\) is divisible by \(\mathfrak{p}_r^2\), the number \(P_r(\theta)\) is \emph{not} divisible by \(\mathfrak{p}_r^2\). Thus the number \(\theta\) combines in itself, with respect to all \(m\) prime ideals, the properties that each number \(\alpha_r\) has with respect to its corresponding prime ideal \(\mathfrak{p}_r\). If, therefore,
\[\mathfrak{o}p = \mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2} \ldots \mathfrak{p}_m^{e_m},\]
so that, as we see by taking the norm,
\[n = e_1f_1+e_2f_2+\ldots+e_mf_m,\]
then a number of the form \(\varphi(\theta)\) is divisible by any one of the powers \(\mathfrak{p}_1^{e_1}\), \(\mathfrak{p}_2^{e_2} \ldots \mathfrak{p}_m^{e_m}\) if and only if the corresponding congruence between functions
\[\begin{aligned} \varphi(t) & \equiv 0\Modd{p, P_1^{e_1}} \\ \varphi(t) & \equiv 0\Modd{p, P_2^{e_2}} \\ \hdotsfor{2} \\ \varphi(t) & \equiv 0\Modd{p, P_m^{e_m}}\end{aligned}\]
holds. Further, since an integer of the field is \NFolio{A78}{28}divisible by \(p\) if and only if it is divisible by \emph{each} of the \(m\) powers \(\mathfrak{p}_1^{e_1}\), \(\mathfrak{p}_2^{e_2} \ldots \mathfrak{p}_m^{e_m}\), it is clear that the single congruence between numbers
\[\varphi(\theta)\equiv 0\Mod{p}\]
is equivalent to the \emph{system} of the \(m\) preceding congruences between functions.

Up to this point we have deliberately placed no condition on the \emph{choice} of prime functions \(P_1\), \(P_2 \ldots P_m\) except that their degrees are to agree with those of the respective prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\); for example, if \(f_1 = f_2\), choosing \(P_1 = P_2\) was not ruled out. We shall now add the particular assumption of our theorem, namely that there \emph{are} \(m\) mutually \emph{incongruent} prime functions of the prescribed degrees, and take \(P_1\), \(P_2 \ldots P_m\) to be such incongruent prime functions. Then the powers \(P_1^{e_1}\), \(P_2^{e_2} \ldots P_m^{e_m}\) are relatively prime functions, and if we write their product
\[P_1^{e_1}P_2^{e_2} \ldots P_m^{e_m} = R,\]
then (\emph{C.} 5) the system of the \(m\) congruences between functions above, and hence also the single congruence between numbers
\[\varphi(\theta)\equiv 0\Mod{p},\]
is equivalent to the single congruence between functions
\[\varphi(t)\equiv 0\Modd{p, R}.\]
Further, since the degree of the product \(R\) is
\[e_1f_1+e_2f_2+\ldots+e_mf_m\]
and hence \(= n\), a number
\[\varphi(\theta) = x_0+x_1\theta+x_2\theta^2+\ldots+x_{n-1}\theta^{n-1}\]
can be divisible by \(p\) only if
\[\varphi(t)\equiv 0\Mod{p},\]
that is, only if all \(n\) coefficients \(x_0\), \(x_1\), \(x_2 \ldots x_{n-1}\) are divisible by \(p\). Consequently the index \(k\) of the number \(\theta\) is (by \Go{en-A78-s1}{§ 1}) \emph{not} divisible by \(p\). \NFolio{A78}{29}This proves our theorem above, and we add only the following remark.

Since \(k\) is not divisible by \(p\), \(k\) is also different from \(0\), and consequently the number \(\theta\) we have found is the root of an irreducible equation \(F(\theta) = 0\) of the \(n\)th degree; now since \(F(\theta)\equiv 0\Mod{p}\), the function \(F\) must be divisible by \(R\) modulo \(p\); further, since both functions have the same degree \(n\) and the same leading coefficient \(1\), we must have \(F\equiv R\Mod{p}\), that is,
\[F\equiv P_1^{e_1}P_2^{e_2} \ldots P_m^{e_m}\Mod{p},\]
and with this we have returned to the starting point of our investigation in \Go{en-A78-s2}{§ 2}.

\Head{\SecMark{A78-s5}{§ 5}§. 5.}
Our last investigation has given us a criterion for deciding whether there really is an integer \(\theta\) in \(\Omega\) whose index is \emph{not} divisible by a given prime \(p\). If
\[\mathfrak{o}p = \mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2} \ldots \mathfrak{p}_m^{e_m},\]
where \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_m\) are distinct prime ideals of degrees \(f_1\), \(f_2 \ldots f_m\), respectively, then the singular case in which the indices of \emph{all} integers in \(\Omega\) are divisible by \(p\) will occur if and only if it is impossible to exhibit \(m\) prime functions incongruent modulo \(p\) of degrees \(f_1\), \(f_2 \ldots f_m\). The only question left, then, is whether this phenomenon, that there are not enough prime functions, can ever actually occur. To decide this, we shall make the simplest trial we can think of. The incongruent prime functions of the \emph{first} degree are the following:
\[t, t+1, t+2 \ldots t+(p-1);\]
their number is \(= p\). The singular case above will therefore certainly occur in a field \(\Omega\) in which the prime \(p\) is divisible by at least \((p+1)\) distinct prime ideals of the first degree; but since, as \NFolio{A78}{30}we see by considering the norms, the ideal \(\mathfrak{o}p\) is a product of at most \(n\) prime ideals, the degree \(n\) of such a field must be at least \(= p+1\). If, to get the simplest case, we take the smallest prime \(p = 2\), the question then is whether there are \emph{cubic} fields \(\Omega\) in which the number \(2\) is divisible by \emph{three} distinct prime ideals of the first degree; in such a field the indices of \emph{all} integers would be \emph{even}. This question was investigated in full generality in the \emph{Göttingische gelehrte Anzeigen} for September 20, 1871, and the investigation led to an \emph{affirmative} answer; here I shall be content to give a single example, one already given there.

Let \(\alpha\) be a root of the irreducible equation of the third degree
\[F(\alpha) = \alpha^3-\alpha^2-2\alpha-8 = 0;\]
to find its discriminant, we consider the number
\[F'(\alpha) = \delta = -2-2\alpha+3\alpha^2\]
and successively form, using \(F(\alpha) = 0\), the products
\[\begin{aligned} \delta\alpha & = 24+4\alpha+\alpha^2 \\ \delta\alpha^2 & = 8+26\alpha+5\alpha^2. \end{aligned}\]
Eliminating \(1\), \(\alpha\), \(\alpha^2\) linearly from these three equations gives
\[\begin{vmatrix} -2-\delta, & -2, & 3 \\ 24, & 4-\delta, & 1 \\ 8, & 26, & 5-\delta \end{vmatrix} = 0,\]
that is,
\[\delta^3-7\delta^2-2012 = 0,\]
and consequently the discriminant is
\[\Delta(1, \alpha, \alpha^2) = -N(\delta) = -2012 = -2^2.503.\]
Since 503 is a prime, only the two squares \(1\) and \(4\) divide this discriminant, and consequently the index \(k\) of the number \(\alpha\) is either \(= 1\) or \(= 2\); the function \NFolio{A78}{31}\[F(t) = t^3-t^2-2t-8\]
therefore need only be examined modulo \(p = 2\). Clearly,
\[F = P_1^2P_2-2M\equiv P_1^2P_2\Mod{2},\]
where
\[P_1 = t, P_2 = t-1, M = t+4;\]
now since \(P_1\) divides \(M\) and at the same time \(P_1^2\) divides \(F\) modulo \(2\), it follows (by the second proof of Theorem II in \Go{en-A78-s3}{§ 3}) that the number
\[P_1(\alpha)P_2(\alpha) = \alpha(\alpha-1)\]
must be divisible by \(2\), and consequently that \(k = 2\). This will be confirmed at once when we see that the number
\[\beta = \frac{1}{2}\alpha(\alpha-1)-1\]
is itself an integer; indeed, using \(F(\alpha) = 0\), we find the equations
\[\begin{aligned} \alpha^2 & = 2+\alpha+2\beta \\ \beta^2 & = -2+2\alpha-\beta \\ \alpha\beta & = 4,\end{aligned}\]
and from them
\[\beta^3+\beta^2+2\beta-8 = 0.\]
Further, since
\[\begin{aligned} 1 & = 1.1+0.\alpha+0.\beta \\ \alpha & = 0.1+1.\alpha+0.\beta \\ \alpha^2 & = 2.1+1.\alpha+2.\beta, \end{aligned}\]
we have
\[\Delta(1, \alpha, \alpha^2) = \begin{vmatrix} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 2, & 1, & 2 \end{vmatrix}^2\Delta(1, \alpha, \beta) = 2^2\Delta(1, \alpha, \beta),\]
and hence
\[\Delta(1, \alpha, \beta) = -503.\]
\NFolio{A78}{32}Since this number is not divisible by any square (other than \(1\)), it is the fundamental number \(D\) of our cubic field \(\Omega\), and the numbers \(1\), \(\alpha\), \(\beta\) form a basis of the domain \(\mathfrak{o}\) consisting of all integers \(\omega\) of this field \(\Omega\). That is, in the notation we have already used several times,
\[\mathfrak{o} = [1, \alpha, \beta];\]
every such integer, that is, every number \(\omega\) in \(\mathfrak{o}\), is of the form
\[\omega = z+x\alpha+y\beta,\]
where \(z\), \(x\), \(y\) are arbitrary rational integers.

We shall now use this result to find the ideal factors of the number \(2\). Since
\[\left.\begin{aligned} \alpha^2 & = 2+\alpha+2\beta\equiv\alpha \\ \beta^2 & = -2+2\alpha-\beta\equiv\beta \end{aligned}\right\}\Mod{2},\]
it follows in general that
\[(z+x\alpha+y\beta)^2\equiv z^2+x^2\alpha^2+y^2\beta^2\equiv z+x\alpha+y\beta\Mod{2},\]
that is, \emph{every} number \(\omega\) of the domain \(\mathfrak{o}\) satisfies the congruence
\[\omega^2-\omega\equiv 0\Mod{2}.\]
It follows first that the number \(2\) cannot be divisible by the square of any prime ideal; for if \(\mathfrak{o}(2) = \mathfrak{p}^2\mathfrak{q}\), where \(\mathfrak{p}\) is a prime ideal or at least an ideal different from \(\mathfrak{o}\), then, since \(\mathfrak{p}\mathfrak{q}\) is not divisible by \(\mathfrak{o}(2)\), there would be a number \(\omega\) divisible by \(\mathfrak{p}\mathfrak{q}\) but not by \(2\); but then \(\omega^2\) would be divisible by \(\mathfrak{p}^2\mathfrak{q}^2\), and hence by \(2\) as well, which contradicts the congruence \(\omega^2\equiv\omega\Mod{2}\) above. Thus \(\mathfrak{o}(2)\) is either a prime ideal or a product of distinct prime ideals. Let \(\mathfrak{p}\) be any prime ideal dividing \(2\); then \emph{every} number \(\omega\) in \(\mathfrak{o}\) satisfies the congruence
\[\omega^2-\omega\equiv 0\Mod{\mathfrak{p}},\]
and consequently the number of its incongruent roots is \(= (\mathfrak{o}, \mathfrak{p}) = N(\mathfrak{p})\). But since this number can never be greater than the degree of the congruence, \NFolio{A78}{33}we have \(N(\mathfrak{p})\leqq 2\), and consequently \(N(\mathfrak{p}) = 2\), because \(\mathfrak{p}\) is a prime ideal and thus different from \(\mathfrak{o}\), so that \(N(\mathfrak{p}) > 1\). Every prime ideal dividing \(2\) is therefore of the \emph{first} degree, and consequently, since \(N(2) = 2^3 = 8\), we must have
\[\mathfrak{o}(2) = \mathfrak{a}\mathfrak{b}\mathfrak{c},\]
where \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) are \emph{three} distinct prime ideals of the first degree. This proves that the singular phenomenon mentioned above does occur, and it must now be confirmed that the indices of \emph{all} numbers \(\omega\) are divisible by \(2\). Indeed, if we put
\[\begin{aligned} z' & = z^2+2x^2-2y^2+8xy \\ x' & = x^2+2y^2+2xz \\ y' & = 2x^2-y^2+2yz, \end{aligned}\]
then
\[\omega^2 = z'+x'\alpha+y'\beta,\]
and the index of the number \(\omega\) is equal to the determinant
\[\begin{vmatrix} 1, & 0, & 0 \\ z, & x, & y \\ z', & x', & y' \end{vmatrix} = xy'-yx' = 2x^3-x^2y-xy^2-2y^3,\]
which is clearly always an \emph{even} number.

To complete our example and to confirm by \emph{calculation} the predictions drawn from the general theory, we shall turn, finally, to the \emph{representation} of the ideals that occur here as \emph{finite}, \emph{three-term modules} (\emph{D.} \Go{en-V71-s161}{§ 161}; \emph{B.} \Go{en-F76-s3}{§ 3}), that is, to finding these ideals by giving their basis numbers. The representations are as follows:
\[\begin{aligned} \mathfrak{a} & = [2, \alpha, 1+\beta] \\ \mathfrak{b} & = [2, 1+\alpha, \beta] \\ \mathfrak{c} & = [2, \alpha, \beta]. \end{aligned}\]
The system \(\mathfrak{a}\) of all numbers of the form
\[\alpha' = 2z+\alpha x+(1+\beta)y,\]
\NFolio{A78}{34}where \(z\), \(x\), \(y\) are arbitrary rational integers, does indeed have the two fundamental properties of an ideal, namely:

I. The sums and differences of any two numbers \(\alpha'\) of the system \(\mathfrak{a}\) belong to the same system \(\mathfrak{a}\).

II. Every product of a number \(\alpha'\) of the system \(\mathfrak{a}\) and a number \(\omega\) of the domain \(\mathfrak{o}\) is again a number of the system \(\mathfrak{a}\).

The first property is evident, and to prove the second it is enough to show that all products formed by taking one of the basis numbers \(2\), \(\alpha\), \((1+\beta)\) of \(\mathfrak{a}\) and one of the basis numbers \(1\), \(\alpha\), \(\beta\) of \(\mathfrak{o}\) are contained in \(\mathfrak{a}\); this is immediately evident for the five products
\[2.1, \alpha.1, (1+\beta).1, 2.\alpha, 2.\beta = -2+2(1+\beta),\]
and for the other four it follows from the equations
\[\begin{gathered} \alpha.\alpha = \alpha+2(1+\beta), \alpha.\beta = 2.2, \\ (1+\beta)\alpha = 2.2+\alpha, (1+\beta)\beta = -2+2\alpha. \end{gathered}\]
We prove in the same way that the systems \(\mathfrak{b}\) and \(\mathfrak{c}\) are ideals.

The \emph{norm} \(N(\mathfrak{m})\) of an ideal \(\mathfrak{m}\) is the number \((\mathfrak{o}, \mathfrak{m})\) of incongruent numbers in \(\mathfrak{o}\) modulo \(\mathfrak{m}\) (\emph{D.} \Go{en-V71-s163}{§ 163}; \emph{B.} \Go{en-F76-s20}{§ 20}), and this number is equal to the determinant of the expressions that give the basis numbers of \(\mathfrak{m}\) as linear expressions in the basis numbers of \(\mathfrak{o}\) (\emph{D.} \Go{en-V71-s161}{§ 161}; \emph{B.} \Go{en-F76-s4}{§ 4}, 4°). Thus, for example,
\[N(\mathfrak{a}) = \begin{vmatrix} 2, & 0, & 0 \\ 0, & 1, & 0 \\ 1, & 0, & 1 \end{vmatrix} = 2,\]
and in the same way we find
\[N(\mathfrak{b}) = N(\mathfrak{c}) = 2.\]
But if the norm of an ideal is a prime, the ideal must be a prime ideal, because in general \(N(\mathfrak{a}_1\mathfrak{a}_2) = N(\mathfrak{a}_1)N(\mathfrak{a}_2)\); hence \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) are prime ideals. Further, they are distinct from one another, since the number \(\beta\) contained in \(\mathfrak{b}\) and in \(\mathfrak{c}\) is not contained in \(\mathfrak{a}\), and the number \(\alpha\) contained in \(\mathfrak{c}\) is not contained in \(\mathfrak{b}\). Consequently the number \(2\), which is contained in all three ideals, must also be contained in the product \NFolio{A78}{35}\(\mathfrak{a}\mathfrak{b}\mathfrak{c}\); hence \(\mathfrak{o}(2) = \mathfrak{m}\mathfrak{a}\mathfrak{b}\mathfrak{c}\), where \(\mathfrak{m}\) denotes an ideal. But if we take the norm, we get
\[N(2) = 8 = N(\mathfrak{m})N(\mathfrak{a})N(\mathfrak{b})N(\mathfrak{c}) = 8N(\mathfrak{m});\]
hence \(N(\mathfrak{m}) = 1\), so \(\mathfrak{m} = \mathfrak{o}\), and \(\mathfrak{o}(2) = \mathfrak{a}\mathfrak{b}\mathfrak{c}\). But we shall also confirm this result, deduced from general theorems, by doing the calculation itself, that is, by actually carrying out the \emph{multiplication} of the ideals (\emph{D.} \Go{en-V71-s165}{§ 165}; \emph{B.} \Go{en-F76-s12}{§ 12}).

By the \emph{product} \(\mathfrak{a}\mathfrak{b}\) of two ideals we mean the system of all products \(\alpha'\beta'\) and all sums of such products \(\alpha'\beta'\), where \(\alpha'\), \(\beta'\) are arbitrary numbers of the ideals \(\mathfrak{a}\), \(\mathfrak{b}\), respectively (\emph{D.} \Go{en-V71-s163}{§ 163}; \emph{B.} \Go{en-F76-s22}{§ 22}). Such a product thus appears at first as a finite module whose basis numbers are all the products formed by taking one basis number of \(\mathfrak{a}\) and one of \(\mathfrak{b}\). In our case, then, \(\mathfrak{a}\mathfrak{b}\) is the finite module whose basis numbers are the nine products
\[\begin{gathered} 2.2 = 4, \quad 2(1+\alpha) = 2+2\alpha, \quad 2.\beta = 2\beta, \\ \alpha.2 = 2\alpha, \quad \alpha(1+\alpha) = 2+2\alpha+2\beta, \quad \alpha\beta = 4, \\ (1+\beta).2 = 2+2\beta, \quad (1+\beta)(1+\alpha) = 5+\alpha+\beta, \quad (1+\beta)\beta = -2+2\alpha;\end{gathered}\]
but since only three of these nine numbers are \emph{independent} of one another (\emph{D.} \Go{en-V71-s159}{§ 159}; \emph{B.} \Go{en-F76-s4}{§ 4}), we have to use the method I have described in detail (\emph{B.} \Go{en-F76-s4}{§ 4}, 6°) to reduce this nine-term module to a three-term one. Carrying out this very simple and easy calculation gives one of the following six equations:
\[\begin{aligned} \mathfrak{a}^2 & = [4, \alpha, 3+\beta]; & \mathfrak{b}\mathfrak{c} & = [2, 2\alpha, \beta] \\ \mathfrak{b}^2 & = [4, 1+\alpha, \beta]; & \mathfrak{c}\mathfrak{a} & = [2, \alpha, 2\beta] \\ \mathfrak{c}^2 & = [4, 2+\alpha, 2+\beta]; & \mathfrak{a}\mathfrak{b} & = [2, 2\alpha, 1+\alpha+\beta]. \end{aligned}\]
The others follow in the same way; and if we multiply again by \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) using the same method, we get the following ten principal ideals: \NFolio{A78}{36}\[\begin{array}{rll} \mathfrak{a}\mathfrak{b}\mathfrak{c} & = [2, 2\alpha, 2\beta] & = \mathfrak{o}(2) \\ \mathfrak{a}^2\mathfrak{c} & = [4, \alpha, 2+2\beta] & = \mathfrak{o}\alpha \\ \mathfrak{b}^2\mathfrak{c} & = [4, 2+2\alpha, \beta] & = \mathfrak{o}\beta \\ \mathfrak{a}\mathfrak{c}^2 & = [4, 2+\alpha, 2\beta] & = \mathfrak{o}(\alpha-2) \\ \mathfrak{b}\mathfrak{c}^2 & = [4, 2\alpha, 2+\beta] & = \mathfrak{o}(2-\beta) \\ \mathfrak{a}^2\mathfrak{b} & = [4, 2\alpha, 3+\alpha+\beta] & = \mathfrak{o}(3+\alpha+\beta) \\ \mathfrak{a}\mathfrak{b}^2 & = [4, 2+2\alpha, 1+\alpha+\beta] & = \mathfrak{o}(1+\alpha+\beta) \\ \mathfrak{a}^3 & = [8, 4+\alpha, 3+\beta] & = \mathfrak{o}(3+2\alpha+\beta) \\ \mathfrak{b}^3 & = [8, 1+\alpha, 4+\beta] & = \mathfrak{o}(1+\alpha) \\ \mathfrak{c}^3 & = [8, 2+\alpha, 2+\beta] & = \mathfrak{o}(\alpha+\beta-4).\end{array}\]
The ten numbers \(\mu\) to which these principal ideals \(\mathfrak{o}\mu = [\mu, \alpha\mu, \beta\mu]\) correspond are connected by the following relations, which are easy to verify:
\[\begin{aligned} \alpha(\alpha-2)(1+\alpha) & = 2^3; & \alpha\beta & = (\alpha-2)(1+\alpha+\beta) = 2^2 \\ (\alpha-2)(3+\alpha+\beta) & = 2\alpha; & \alpha(2-\beta) & = 2(\alpha-2) \\ (\alpha-2)(3+2\alpha+\beta) & = \alpha^2; & \alpha(\alpha+\beta-4) & = (\alpha-2)^2. \end{aligned}\]

This example, alongside which many others could be placed, establishes beyond doubt that there are fields \(\Omega\) in which the indices of \emph{all} integers are divisible by one and the same prime \(p\). In some respects this is not a welcome result. There are indeed very important theorems of ideal theory that could be proved very easily by the theory of higher congruences if Theorem I in \Go{en-A78-s2}{§ 2} were not subject to the assumption that the index \(k\) of the number \(\theta\) must not be divisible by \(p\); but we have now seen that in some cases there is no way to meet this assumption, however we choose the number \(\theta\), and it follows that proofs based on that theorem often lack the necessary generality. As an example I give the following particularly important theorem, which I likewise first stated in the \emph{Göttingische gelehrte Anzeigen} for September 20, 1871:

\NFolio{A78}{37}\emph{The fundamental number \(D\) of a field \(\Omega\) is made up of all and only those rational primes \(p\) that are divisible in this field by the square of a prime ideal.}

If there is an integer in \(\Omega\) whose index is not divisible by the prime \(p\), then for that prime \(p\) the theorem clearly follows very easily from \Go{en-A78-s2}{§ 2}. But this obviously does not lead to a proof of the theorem’s \emph{general} validity, and it was only after many unsuccessful attempts that I succeeded in giving the general proof with full rigor. I must, however, leave for another occasion a detailed account of this subject, in which the theorem itself will also be substantially extended.

\UnitStart{VW79}{1}{1880a. Foreword to the Third Edition}{1}
\Source{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, third edition (Braunschweig: Vieweg, 1879), title page, dedication and pp.~VII–VIII; the foreword is dated 11 November 1880}
\NFolio{VW79}{0}\Center{Lectures on Number Theory by P. G. Lejeune Dirichlet.}
\Center{Edited, with additions, by R. Dedekind, professor at the Carolo-Wilhelmina Technical College in Braunschweig.}
\Center{Third edition, revised and enlarged. Braunschweig, printed and published by Friedrich Vieweg and Son. 1879.}
\ShortRule
\Center{Dedicated to Mr. Wilhelm Weber, Privy Councillor and professor in Göttingen, with heartfelt admiration and gratitude, by R. Dedekind.}
\NFolio{VW79}{VII}\ChapTitle{Foreword.}
\noindent On the origins of the present work—whose first half essentially reproduces a course of lectures Dirichlet gave in Göttingen in the winter of 1856–1857—I have said what needed to be said in the forewords to the first two editions and in the Göttingische gelehrte Anzeigen for January 27, 1864, and September 20, 1871. The main purpose of publishing these lectures, to introduce the beginner to the elements of number theory and in particular to the theory of binary quadratic forms by passing on Dirichlet’s masterly exposition as faithfully as possible, remains the same in this edition, and I have not been able to bring myself to make any substantial change to this part of the work. The additions I made in the earlier editions to round out the work, beginning with the fourth supplement, were partly worked out from papers by Dirichlet and partly grew out of my own investigations; I have enlarged them considerably once again. I should mention in particular the fuller account in the last supplement of the same theory of ideals that I first published in the second edition, but in so condensed a form \NFolio{VW79}{VIII}that several people expressed to me a wish for a more detailed treatment. I was all the more glad to respond to this request because an investigation carried out jointly by my friend H. Weber in Königsberg and me, which will appear shortly, has shown that the same principles can be transferred with success to the theory of algebraic functions. The new presentation, in which a good deal is taken word for word from the paper \emph{Sur la théorie des nombres entiers algébriques}, published three years ago, has, it is true, taken up much more space; but this will perhaps be forgiven if the reader finds, as I hope they will, that the unified character of the work as a whole has not suffered at all. I also take this opportunity to draw the reader’s attention to the papers by Selling (in the tenth volume of Schlömilch’s Zeitschrift für Mathematik und Physik, 1865) and by Zolotareff (in the sixth volume of the third series of Liouville and Résal’s journal, 1880), in which the theory of ideals is founded on the theory of higher congruences, and in closing I may express the hope that Kronecker’s investigations on the same subject, which date from an earlier time, will also be published shortly.

Braunschweig, November 11, 1880.

\Right{R. Dedekind.}
\UnitStart{V79}{1}{1879. Supplement XI, §§ 170–173}{1}
\Source{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, third edition (Braunschweig: Vieweg, 1879), pp.~515–530}
\ChapTitle{\Ours{From the Eleventh Supplement of the Third Edition, §§ 170–173}}
\NFolio{V79}{515}\Head{\SecMark{V79-s170}{§ 170}§. 170.}
Up to now our investigations of ideals have consisted essentially only in applying the theory of the divisibility of modules; we now turn to a new way of forming ideals, namely the \emph{multiplication of ideals}, which forms the real heart of ideal theory.

Let \(\mathfrak{a}\), \(\mathfrak{b}\) be any two ideals, let \(\alpha\) stand for any number in \(\mathfrak{a}\), and \(\beta\) likewise for any number in \(\mathfrak{b}\). By the \emph{product} \(\mathfrak{a}\mathfrak{b}\) of the factors \(\mathfrak{a}\), \(\mathfrak{b}\) we mean the collection of all numbers that can be written as a product \(\alpha\beta\) or as a sum of several such products \(\alpha\beta\). All these numbers are again in \(\mathfrak{o}\), and they do not all vanish; adding or subtracting them, or multiplying them by arbitrary numbers \(\omega\) of the domain \(\mathfrak{o}\), gives numbers of the same collection again, because every product \(\beta\omega\) is again in \(\mathfrak{b}\). Thus the product \(\mathfrak{a}\mathfrak{b}\) is again an \emph{ideal}.

It is clear at once that \(\mathfrak{a}\mathfrak{o}=\mathfrak{a}\), \(\mathfrak{a}(\mathfrak{o}\eta)=\mathfrak{a}\eta\), \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\), and \((\mathfrak{a}\mathfrak{b})\mathfrak{c}=\mathfrak{a}(\mathfrak{b}\mathfrak{c})\); we write this last product simply as \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\), and by the line of reasoning we have used several times already (§§ 2, 147), the product of \(m\) arbitrary ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\ldots\), to be written \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\mathfrak{d}\ldots\), has a completely definite meaning, entirely independent of the order of the successive multiplications\Fn{It is the collection of all numbers of the form \(\sum\alpha\beta\gamma\delta\ldots\), where \(\alpha\), \(\beta\), \(\gamma\), \(\delta\ldots\) are arbitrary numbers of the ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\ldots\), respectively; this could also be taken from the outset as the definition of a product of any number of ideals.}. If all these \(m\) factors are identical with the ideal \(\mathfrak{a}\), we denote their product by \(\mathfrak{a}^m\) and call it the \(m\)th \emph{power} of \(\mathfrak{a}\); \(m\) is called the \emph{exponent} of this power, and we extend this concept to the two cases \(m=0\) and \(m=1\) as well by setting \(\mathfrak{a}^0=\mathfrak{o}\) and \(\mathfrak{a}^1=\mathfrak{a}\); the theorems \(\mathfrak{a}^r\mathfrak{a}^s=\mathfrak{a}^{r+s}\) and \((\mathfrak{a}^r)^s=\mathfrak{a}^{rs}\) then hold in general.

Our main task now will be to work out fully the \emph{connection} between this concept of multiplication and that of divisibility of ideals; this investigation presents considerable difficulties, and for now we shall content ourselves with proving the following exceedingly simple theorems.

\NFolio{V79}{516}1. If \(\mathfrak{a}\) is divisible by \(\mathfrak{a}'\) and \(\mathfrak{b}\) is divisible by \(\mathfrak{b}'\), then \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{a}'\mathfrak{b}'\).

For every number \(\alpha\) of the ideal \(\mathfrak{a}\) is also in \(\mathfrak{a}'\), and every number \(\beta\) of the ideal \(\mathfrak{b}\) is also in \(\mathfrak{b}'\), so every product \(\alpha\beta\), and consequently every sum of such products \(\alpha\beta\), is in \(\mathfrak{a}'\mathfrak{b}'\).

2. The product \(\mathfrak{a}\mathfrak{b}\) is a common multiple of the two factors \(\mathfrak{a}\) and \(\mathfrak{b}\).

For \(\mathfrak{a}\) is divisible by \(\mathfrak{a}\), and \(\mathfrak{b}\) is divisible by \(\mathfrak{o}\), from which it follows (by 1) that \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{a}\mathfrak{o}\), that is, by \(\mathfrak{a}\).

3. If \(\mathfrak{m}\) is the least common multiple and \(\mathfrak{d}\) the greatest common divisor of \(\mathfrak{a}\) and \(\mathfrak{b}\), then \(\mathfrak{m}\mathfrak{d}\) is divisible by \(\mathfrak{a}\mathfrak{b}\)\Fn{We shall only be able to prove later (\Go{en-V79-s173}{§ 173}, 9) that \(\mathfrak{m}\mathfrak{d}=\mathfrak{a}\mathfrak{b}\).}.

For every number \(\delta\) of the ideal \(\mathfrak{d}\) is of the form \(\alpha+\beta\), where \(\alpha\) is in \(\mathfrak{a}\) and \(\beta\) is in \(\mathfrak{b}\), and every number \(\mu\) of the ideal \(\mathfrak{m}\) is in both \(\mathfrak{b}\) and \(\mathfrak{a}\), from which it follows that the two products \(\alpha\mu\) and \(\mu\beta\) belong to the ideal \(\mathfrak{a}\mathfrak{b}\); the same is therefore true of their sum \(\mu\delta\), and hence of every number of the ideal \(\mathfrak{m}\mathfrak{d}\).

\Head{\SecMark{V79-s171}{§ 171}§. 171.}
Two ideals \(\mathfrak{a}\), \(\mathfrak{b}\) are called \emph{relatively prime ideals}, and each is said to be relatively prime to the other, if their greatest common divisor is \(=\mathfrak{o}\); since the number \(1\) is in \(\mathfrak{o}\), there is then a number \(\alpha\) in \(\mathfrak{a}\) and a number \(\beta\) in \(\mathfrak{b}\) satisfying the condition
\[\alpha+\beta=1,\]
and conversely, the existence of such a pair of numbers \(\alpha\), \(\beta\) implies that \(\mathfrak{a}\), \(\mathfrak{b}\) are relatively prime ideals, because (by § 168, 1) \(\mathfrak{o}\) is the only ideal that divides \(1\). Clearly, the same criterion can also be expressed by saying that in \(\mathfrak{b}\) there is a number \(\beta\) satisfying the congruence
\[\beta\equiv1\Mod{\mathfrak{a}}.\]
We note further, once and for all, that when we call \NFolio{V79}{517}more than two ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) relatively prime ideals, this always means that each of these ideals is relatively prime to each of the others. This definition gives us first the following theorems.

1. If \(\mathfrak{a}\) is relatively prime to \(\mathfrak{b}\) and to \(\mathfrak{c}\), then \(\mathfrak{a}\) is also relatively prime to the product \(\mathfrak{b}\mathfrak{c}\).

For in \(\mathfrak{b}\), \(\mathfrak{c}\) there are numbers \(\beta\), \(\gamma\) satisfying the conditions \(\beta\equiv1\), \(\gamma\equiv1\Mod{\mathfrak{a}}\), so for their product in \(\mathfrak{b}\mathfrak{c}\) we have \(\beta\gamma\equiv1\Mod{\mathfrak{a}}\).

2. If each of the ideals \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\mathfrak{a}_3\ldots\) is relatively prime to each of the ideals \(\mathfrak{b}_1\), \(\mathfrak{b}_2\ldots\), then the products \(\mathfrak{a}_1\mathfrak{a}_2\mathfrak{a}_3\ldots\) and \(\mathfrak{b}_1\mathfrak{b}_2\ldots\) are relatively prime ideals.

The proof follows by repeated use of the preceding theorem (cf. § 5, 3).

3. If \(\mathfrak{a}\), \(\mathfrak{b}\) are relatively prime ideals, then \(\mathfrak{a}\mathfrak{b}\) is their least common multiple, and \(N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\).

For if \(\mathfrak{m}\) denotes the least common multiple of \(\mathfrak{a}\), \(\mathfrak{b}\), then \(\mathfrak{m}\mathfrak{o}\), that is, \(\mathfrak{m}\) itself, is divisible by \(\mathfrak{a}\mathfrak{b}\) (by \Go{en-V79-s170}{§ 170}, 3); but since \(\mathfrak{a}\mathfrak{b}\) is (by \Go{en-V79-s170}{§ 170}, 2) a common multiple of \(\mathfrak{a}\), \(\mathfrak{b}\), and hence is divisible by \(\mathfrak{m}\), we have \(\mathfrak{m}=\mathfrak{a}\mathfrak{b}\); and from this the theorem about the norms follows (by § 169, 3)\Fn{We shall only be able to prove later (\Go{en-V79-s173}{§ 173}, 7) that the latter theorem holds in general for any two ideals \(\mathfrak{a}\), \(\mathfrak{b}\).}.

4. If \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) are relatively prime ideals, then their product \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\ldots\) is also their least common multiple, and we also have \(N(\mathfrak{a}\mathfrak{b}\mathfrak{c}\ldots)=N(\mathfrak{a})N(\mathfrak{b})N(\mathfrak{c})\ldots\).

The proof follows by repeated use of the preceding theorems (cf. § 7).

5. If \(\mathfrak{a}\), \(\mathfrak{b}\) are relatively prime ideals and \(\mathfrak{b}\mathfrak{c}\) is divisible by \(\mathfrak{a}\), then \(\mathfrak{a}\) divides \(\mathfrak{c}\).

For there is a number \(\beta\equiv1\Mod{\mathfrak{a}}\) in \(\mathfrak{b}\); now if \(\gamma\) is an arbitrary number in \(\mathfrak{c}\), then \(\beta\gamma\) is in \(\mathfrak{b}\mathfrak{c}\) and hence also in \(\mathfrak{a}\), from which it follows that \(\gamma\equiv\beta\gamma\equiv0\Mod{\mathfrak{a}}\), which was to be proved.~---

The theorems of ideal theory we have developed so far show an obvious analogy with the theorems on the divisibility of rational integers. This has its natural explanation in the fact that when the field \(\Omega\) has degree \(n=1\), we have the domain \(\mathfrak{o}=[1]\), and every ideal \(\mathfrak{m}\) of this domain is a module \([m]\), where \(m\) is some positive rational integer \NFolio{V79}{518}(§ 165). It is natural now to introduce into the theory of ideals a concept corresponding to that of a rational prime. Clearly, the ideal \(\mathfrak{o}\) has only a single divisor, namely \(\mathfrak{o}\) itself; every ideal different from \(\mathfrak{o}\), however, has at least two distinct divisors, since it is divisible not only by \(\mathfrak{o}\) but also by itself. We shall now call an ideal \(\mathfrak{p}\) a \emph{prime ideal} if it is different from \(\mathfrak{o}\) and has no divisor other than \(\mathfrak{o}\) and \(\mathfrak{p}\); by contrast, we shall call \(\mathfrak{a}\) a \emph{composite} ideal if it has at least one divisor different from \(\mathfrak{a}\) and \(\mathfrak{o}\). From this the following theorems follow.

6. If \(\mathfrak{a}\) is different from \(\mathfrak{o}\), there is at least one prime ideal dividing \(\mathfrak{a}\).

For if, among the divisors of \(\mathfrak{a}\) different from \(\mathfrak{o}\), we choose an ideal \(\mathfrak{p}\) whose norm has the smallest possible value, then (by § 169, 5) \(\mathfrak{p}\) can have no divisor different from \(\mathfrak{o}\) and \(\mathfrak{p}\), and consequently \(\mathfrak{p}\) is a prime ideal dividing \(\mathfrak{a}\).

7. Two ideals are either relatively prime ideals or there is a prime ideal dividing both.

For their greatest common divisor is either \(=\mathfrak{o}\) or is (by 6) divisible by a prime ideal.

8. If \(\mathfrak{p}\) is a prime ideal and \(\mathfrak{a}\) an arbitrary ideal, one and only one of the following two cases occurs: either \(\mathfrak{p}\) divides \(\mathfrak{a}\), or \(\mathfrak{a}\) and \(\mathfrak{p}\) are relatively prime ideals.

For the greatest common divisor of \(\mathfrak{a}\), \(\mathfrak{p}\) is a divisor of \(\mathfrak{p}\), and is thus either \(=\mathfrak{p}\) or \(=\mathfrak{o}\).

9. If a product of ideals or numbers is divisible by the prime ideal \(\mathfrak{p}\), then \(\mathfrak{p}\) divides at least one of the factors.

For if \(\mathfrak{p}\) divides none of the ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\), then \(\mathfrak{p}\) is (by 8) relatively prime to each of them, and hence also to their product (by 2), which consequently (by 8) is not divisible by \(\mathfrak{p}\); and if we are dealing with a product of numbers \(\eta\), \(\eta'\ldots\), the same follows by considering the corresponding principal ideals \(\mathfrak{o}\eta\), \(\mathfrak{o}\eta'\ldots\).

10. If \(\mathfrak{p}\) is a prime ideal, there is one and only one positive prime \(p\) in the field of the rational numbers that is divisible by \(\mathfrak{p}\); we also have \(N(\mathfrak{p})=p^f\), and the exponent \(f\) is to be called the \emph{degree} of the prime ideal \(\mathfrak{p}\).

\NFolio{V79}{519}For the \emph{rational} integers divisible by \(\mathfrak{p}\), which include (by § 169, 1) \(N(\mathfrak{p})\), clearly form a module, and if \(p\) denotes the \emph{least} positive of these numbers, then this module is \(=[p]\) (by § 165, (8)); now \(p\) cannot be \(=1\), since otherwise \(\mathfrak{p}=\mathfrak{o}\) (by § 168, 1), nor can \(p\) be a product of two smaller rational numbers, since otherwise one of them would have to be divisible by \(\mathfrak{p}\) (by 9), contrary to the definition of \(p\); thus \(p\) is a prime in the field of the rational numbers, and no other such prime can be divisible by \(\mathfrak{p}\), because \([p]\) is the collection of \emph{all} rational numbers divisible by \(\mathfrak{p}\). Since \(\mathfrak{o}p\) is divisible by \(\mathfrak{p}\), and consequently \(N(\mathfrak{o}p)\), that is, \(p^n\), is divisible by \(N(\mathfrak{p})\) (§ 169, 5), it follows that \(N(\mathfrak{p})\) is itself a power of \(p\).

11. If \(\mathfrak{a}\) is a composite ideal, there are two numbers \(\eta\), \(\eta'\) not divisible by \(\mathfrak{a}\) whose product is divisible by \(\mathfrak{a}\).

For \(\mathfrak{a}\) has a divisor \(\mathfrak{e}\) different from \(\mathfrak{o}\) and \(\mathfrak{a}\), and since this divisor is not divisible by \(\mathfrak{a}\), there is in \(\mathfrak{e}\) a number \(\eta\) not divisible by \(\mathfrak{a}\); the greatest common divisor \(\mathfrak{d}\) of the two ideals \(\mathfrak{a}\) and \(\mathfrak{o}\eta\) is divisible by \(\mathfrak{e}\) and thus different from \(\mathfrak{o}\), and consequently \(N(\mathfrak{d})>1\) (by § 169, 2). Now let \(\mathfrak{a}'\eta\) be the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\); then \(\mathfrak{a}'\) is a divisor of \(\mathfrak{a}\), and we also have (by § 169, 4) \(N(\mathfrak{a})=N(\mathfrak{a}')N(\mathfrak{d})>N(\mathfrak{a}')\); thus \(\mathfrak{a}'\) is a proper divisor of \(\mathfrak{a}\), and consequently there is in \(\mathfrak{a}'\) a number \(\eta'\) not divisible by \(\mathfrak{a}\); then the product \(\eta\eta'\) is contained in \(\eta\mathfrak{a}'\) and hence also in \(\mathfrak{a}\), which was to be proved.

12. If \(\mathfrak{a}\) is divisible by the prime ideal \(\mathfrak{p}\), we can choose the number \(\nu\) so that \(\mathfrak{p}\nu\) is the least common multiple of the two ideals \(\mathfrak{a}\) and \(\mathfrak{o}\nu\).

The proof of this theorem, which is simple but exceedingly important for our theory\Fn{It can be expressed in very different forms without gaining or losing anything essential in content; for example, the following theorem follows from it without any new means of proof: If \(\mathfrak{a}\), \(\mathfrak{b}\) are not relatively prime ideals, there is an ideal \(\mathfrak{c}\) not divisible by \(\mathfrak{a}\) such that \(\mathfrak{b}\mathfrak{c}\) is divisible by \(\mathfrak{a}\) (cf. \Go{en-V79-s171}{§ 171}, 5). Conversely, the theorem above follows just as easily from this last one, which, despite its apparent obviousness, can hardly admit a simpler direct proof.}, involves some difficulties, but \NFolio{V79}{520}they can be overcome by the following chain of inferences. To begin with, the theorem plainly holds if \((\mathfrak{p},\mathfrak{a})=1\), so that \(\mathfrak{a}=\mathfrak{p}\), because in this case the number \(\nu=1\) has the required property. Now let \(m\) be an arbitrary rational integer \(>1\), and suppose the theorem has already been proved in all cases in which \((\mathfrak{p},\mathfrak{a})<m\); clearly, we need only show that it must then hold in the case \((\mathfrak{p},\mathfrak{a})=m\) as well. To this end, given a number \(\eta\) different from zero, we again let \(\mathfrak{d}\) denote the greatest common divisor and \(\mathfrak{a}'\eta\) the least common multiple of the ideals \(\mathfrak{a}\), \(\mathfrak{o}\eta\); then \(\mathfrak{a}'\) is a divisor of \(\mathfrak{a}\), and we also have \(N(\mathfrak{a})=N(\mathfrak{a}')N(\mathfrak{d})\). Now if \((\mathfrak{p},\mathfrak{a})=m>1\), so that \(\mathfrak{p}\) is a \emph{proper} divisor of \(\mathfrak{a}\), we shall first show that by choosing the number \(\eta\) suitably we can get a corresponding ideal \(\mathfrak{a}'\) that is, first, \emph{divisible} by \(\mathfrak{p}\) and, second, a \emph{proper} divisor of \(\mathfrak{a}\); the latter requirement clearly comes down to making \(\mathfrak{d}\) different from \(\mathfrak{o}\), so that \(N(\mathfrak{d})>1\), \(N(\mathfrak{a}')<N(\mathfrak{a})\). To prove that such a choice exists, we must distinguish two cases:

a) If \(\mathfrak{p}\) is the \emph{only} prime ideal dividing \(\mathfrak{a}\), choose for \(\eta\) a number divisible by \(\mathfrak{p}\) but not by \(\mathfrak{a}\); this is always possible because \(\mathfrak{p}\) is a proper divisor of \(\mathfrak{a}\) and thus is not divisible by \(\mathfrak{a}\). Now since \(\mathfrak{o}\eta\), and hence also \(\mathfrak{d}\), is divisible by \(\mathfrak{p}\), we have \(N(\mathfrak{d})>1\), so \(\mathfrak{a}'\) is a proper divisor of \(\mathfrak{a}\). Since, further, \(\mathfrak{o}\eta\) is not divisible by \(\mathfrak{a}\), \(\mathfrak{a}'\) cannot be \(=\mathfrak{o}\), and consequently there is (by 6) a prime ideal \(\mathfrak{q}\) dividing \(\mathfrak{a}'\); but since \(\mathfrak{a}'\) is a divisor of \(\mathfrak{a}\), \(\mathfrak{q}\) also divides \(\mathfrak{a}\) and consequently is \(=\mathfrak{p}\); hence \(\mathfrak{a}'\) is divisible by \(\mathfrak{p}\), which was to be shown.

b) If \(\mathfrak{a}\) is divisible by a prime ideal \(\mathfrak{q}\) different from \(\mathfrak{p}\), choose for \(\eta\) a number divisible by \(\mathfrak{q}\) but not by \(\mathfrak{p}\); this is always possible because \(\mathfrak{q}\) is not divisible by \(\mathfrak{p}\). Now since \(\mathfrak{o}\eta\), and hence also \(\mathfrak{d}\), is divisible by \(\mathfrak{q}\), we have \(N(\mathfrak{d})>1\), so \(\mathfrak{a}'\) is a proper divisor of \(\mathfrak{a}\). Further, since \(\mathfrak{a}'\eta\) is divisible by \(\mathfrak{a}\) and consequently also by \(\mathfrak{p}\), while \(\mathfrak{p}\) does not divide the factor \(\eta\), the ideal \(\mathfrak{a}'\) is (by 9) divisible by \(\mathfrak{p}\), which was to be shown.

This proves that such a number \(\eta\) exists in all cases. Now since the corresponding ideal \(\mathfrak{a}'\) is divisible by \(\mathfrak{p}\) and at the same time is a proper divisor of \(\mathfrak{a}\), we have \(m=(\mathfrak{p},\penalty300 \mathfrak{a})=(\mathfrak{p},\penalty300 \mathfrak{a}')(\mathfrak{a}',\penalty300 \mathfrak{a})\), and \((\mathfrak{a}',\mathfrak{a})>1\), so \((\mathfrak{p},\mathfrak{a}')<m\); consequently, \NFolio{V79}{521}by our assumption above, there is a number \(\eta'\) such that \(\mathfrak{p}\eta'\) is the least common multiple of the ideals \(\mathfrak{a}'\), \(\mathfrak{o}\eta'\), and since \(\mathfrak{a}'\eta\) is that of the ideals \(\mathfrak{a}\), \(\mathfrak{o}\eta\), it follows (by § 168, 4) that \(\mathfrak{p}\eta\eta'\) is the least common multiple of the ideals \(\mathfrak{a}\) and \(\mathfrak{o}\eta\eta'\); thus the number \(\nu=\eta\eta'\) has the property required by our theorem.

\Head{\SecMark{V79-s172}{§ 172}§. 172.}
We could now carry the investigation we have made so far a few steps further, even without bringing in any new aids, and prove, for example, the following theorem, in which a \emph{single-kind} ideal means one that is divisible by one and only one prime ideal:

Every ideal other than \(\mathfrak{o}\) is either a single-kind ideal or can be expressed, and in only one way, as a product of single-kind ideals that are also relatively prime to one another.

This theorem, however, which we will in any case have to replace later (\Go{en-V79-s173}{§ 173}, 4) with a still sharper one, is not needed for \emph{our} purposes, and we have mentioned it only to show how far we can go with the means of proof used so far. A careful examination of these means and of the results they have given us brings out the following.

Striking as the analogy is between the preceding theorems and those on the divisibility of rational integers, it can by no means yet be called \emph{complete}. We must not forget that, by our definition (§§ 165, 168), the divisibility of an ideal \(\mathfrak{c}\) by an ideal \(\mathfrak{a}\) consists solely in the fact that all the numbers of the ideal \(\mathfrak{c}\) are also contained in \(\mathfrak{a}\); now it followed quite easily (\Go{en-V79-s170}{§ 170}, 2) that every \emph{product} of \(\mathfrak{a}\) and an arbitrary ideal \(\mathfrak{b}\) is always \emph{divisible} by \(\mathfrak{a}\), but it is by no means easy to prove that, conversely, every ideal \(\mathfrak{c}\) divisible by \(\mathfrak{a}\) is also a product of \(\mathfrak{a}\) and an ideal \(\mathfrak{b}\). Indeed, with only the means of proof we have used so far, it is simply \emph{not} possible to overcome this difficulty, and we must go into the reason for this fact a little more closely here, because it is connected with a very important generalization of the theory. A close \NFolio{V79}{522}examination of the theory developed so far will readily convince us that all the definitions have a definite meaning and the proofs of all the theorems retain their full force, even if we do \emph{not} assume that the domain denoted by \(\mathfrak{o}\) includes \emph{all} the integers of the field \(\Omega\). The properties of the system \(\mathfrak{o}\) that we have actually used come down instead to the following:

a) The system \(\mathfrak{o}\) is a finite module \([\omega_1,\omega_2\ldots\omega_n]\) whose basis is also a basis of the field \(\Omega\) (§ 162).

b) Every product of two numbers of the system \(\mathfrak{o}\) belongs to that same system \(\mathfrak{o}\).

c) The number \(1\) is contained in \(\mathfrak{o}\).

Let us call a domain \(\mathfrak{o}\) with these three properties an \emph{order}. From a) and b) together it follows at once that an order \(\mathfrak{o}\) consists only of \emph{integers} of the field \(\Omega\), and by c) all \emph{rational} integers are also contained in \(\mathfrak{o}\); but it does not yet follow from this (except in the case \(n=1\)) that \(\mathfrak{o}\) contains \emph{all} the integers of the field \(\Omega\). If we now call a number \(\alpha\) of the order \(\mathfrak{o}\) \emph{divisible} by a second such number \(\mu\) only if \(\alpha=\mu\nu\), where \(\nu\) is also a number in \(\mathfrak{o}\) (cf. § 167), and modify the notion of \emph{congruence} of numbers within the domain \(\mathfrak{o}\) in the same way, it is immediately clear that the number \((\mathfrak{o},\mathfrak{o}\mu)\) of mutually incongruent numbers of the order \(\mathfrak{o}\) modulo \(\mu\) is still \(=\pm N(\mu)\) (§ 167, (9)), and just as easily we see that all the concepts and theorems developed after that retain their meaning and validity if by a \emph{number} we always mean a number of this order \(\mathfrak{o}\). There is therefore a separate theory of ideals in each order \(\mathfrak{o}\) of the field \(\Omega\), and this theory is common to all orders as far as it has been developed above. But while the theory of ideals in the order \(\mathfrak{o}\) consisting of \emph{all} the integers of the field \(\Omega\) will ultimately (\Go{en-V79-s173}{§ 173}) lead to general laws that admit no exceptions and agree completely with the laws of divisibility of the rational numbers, the theory of ideals of any other order is not equally simple, in that there is a number of prime ideals (always finite) from which the corresponding single-kind ideals cannot all be formed by taking powers. But this most general theory of ideals of \emph{every} order, whose development \NFolio{V79}{523}is likewise indispensable for the aims of number theory and which, in the case \(n=2\), coincides with the theory of the different \emph{orders} of binary quadratic \emph{forms} (§ 61), is to be left entirely out of our discussion below\Fn{This theory is treated to some extent in the editor’s paper: \emph{Ueber die Anzahl der Ideal-Classen in den verschiedenen Ordnungen eines endlichen Körpers} (Braunschweig, 1877).}, and we will content ourselves with using an example to point out the character of the exceptions mentioned above.

The domain \(\mathfrak{o}\) of all the integers of the quadratic field with fundamental number \(=-3\) is \(=[1,\theta]\), where \(\theta\) denotes a root of the equation \(\theta^2+\theta+1=0\) (§ 166). The system \(\mathfrak{o}'=[1,2\theta]=[1,\sqrt{-3}]\) is an order that does not contain all the integers of the field, since \((\mathfrak{o},\mathfrak{o}')=2\) (§ 165); the modules \(\mathfrak{p}'=[2,2\theta]=\mathfrak{o}(2)\) and \(\mathfrak{o}'(2)=[2,4\theta]\), both divisible by \(\mathfrak{o}'\), are ideals of this order \(\mathfrak{o}'\) (in that they have properties I and II); but although \(\mathfrak{o}'(2)\) is divisible by \(\mathfrak{p}'\), there is nevertheless no ideal \(\mathfrak{q}'\) in \(\mathfrak{o}'\) such that \(\mathfrak{p}'\mathfrak{q}'=\mathfrak{o}'(2)\).~---

To bring the theory of ideals in the order \(\mathfrak{o}\) that includes \emph{all} the integers of the field \(\Omega\) to a full conclusion, we now need the following lemmas:

1. If \(\mu\) is a nonzero integer and \(\varphi\) a fractional number, that is, a number that is not an integer, both in the field \(\Omega\)\Fn{If \(\mu\), \(\varphi\) are any algebraic numbers, it is always easy to show that there is a field \(\Omega\) of finite degree to which both numbers belong; the theorem above therefore holds in general, and so does the following theorem.}, then all the terms of the geometric progression
\[\mu,\mu\varphi,\mu\varphi^2\ldots\mu\varphi^e,\mu\varphi^{e+1}\ldots\]
up to and including a certain term \(\mu\varphi^e\), at a finite distance from the start, are integers, and all subsequent terms are fractional numbers.

To prove this, we first note that all the terms of the progression are contained in \(\Omega\) and that the first term is an integer. Now let \(m\) denote the absolute value of \(N(\mu)\). At most \(m\) terms can be integers and so be contained in \(\mathfrak{o}\); for if at least \((m+1)\) terms were integers, then \NFolio{V79}{524}at least two distinct terms among them would have to be congruent to each other modulo \(\mu\) (by § 167, (9)); if we denote them by \(\mu\varphi^s\) and \(\mu\varphi^r\), where \(r>s\), then we would have \(\mu\varphi^r\equiv\mu\varphi^s\Mod{\mu}\), and consequently the fractional number \(\varphi\) would satisfy an equation of the \(r\)th degree of the form
\[\varphi^r-\varphi^s-\omega=0,\]
where \(\omega\) is an integer, which is impossible (by § 160, 2). From some point on, then, all the terms of the progression are certainly fractional numbers; now if
\[\mu\varphi^e=\varkappa\]
is the last integer to appear in the progression, then \(e\) is a finite exponent \(\geqq0\); if \(e>0\), all the preceding terms are integers as well; for if \(r<e\), then
\[(\mu\varphi^r)^e=\mu^{e-r}\varkappa^r\]
is an integer, and it follows (by § 160, 2) that \(\mu\varphi^r\) is also an integer, which was to be proved.

2. If \(\mu\) and \(\nu\) are two nonzero numbers in \(\mathfrak{o}\) and \(\nu\) is not divisible by \(\mu\), then there are always two nonzero numbers \(\varkappa\), \(\lambda\) in \(\mathfrak{o}\) such that \(\varkappa\mu=\lambda\nu\) and \(\varkappa^2\) is not divisible by \(\lambda\).

This follows at once from the preceding theorem; for if we put \(\nu=\mu\varphi\), then \(\varphi\) is a fractional number of the field \(\Omega\), and the first two terms of the progression
\[\mu,\mu\varphi,\mu\varphi^2\ldots\]
are contained in \(\mathfrak{o}\); now if we denote (as in 1) the last two terms of the progression that are integers, and hence contained in \(\mathfrak{o}\), by
\[\lambda=\mu\varphi^{e-1},\quad \varkappa=\mu\varphi^e,\]
then obviously \(\varkappa\mu=\lambda\nu\), and since the very next term
\[\mu\varphi^{e+1}=\frac{\varkappa^2}{\lambda}\]
is a fractional number, \(\varkappa^2\) cannot be divisible by \(\lambda\), which was to be proved.

\NFolio{V79}{525}\Head{\SecMark{V79-s173}{§ 173}§. 173.}
With the help of these theorems it is easy to bring the theory of ideals in our domain \(\mathfrak{o}\) to the desired conclusion; this is done by the following series of theorems.

1. If \(\mathfrak{p}\) is a prime ideal, there is a number \(\lambda\) divisible by \(\mathfrak{p}\) and a number \(\varkappa\) not divisible by \(\mathfrak{p}\) such that \(\mathfrak{p}\varkappa\) is the least common multiple of the ideals \(\mathfrak{o}\lambda\) and \(\mathfrak{o}\varkappa\).

For let \(\mu\) be an arbitrary but nonzero number in \(\mathfrak{p}\). Since \(\mathfrak{o}\mu\) is divisible by \(\mathfrak{p}\), there is a number \(\nu\) such that \(\mathfrak{p}\nu\) is the least common multiple of the ideals \(\mathfrak{o}\mu\) and \(\mathfrak{o}\nu\) (\Go{en-V79-s171}{§ 171}, 12); this number \(\nu\) cannot be divisible by \(\mu\), since otherwise \(\mathfrak{o}\nu\), and not \(\mathfrak{p}\nu\), would be the least common multiple of \(\mathfrak{o}\mu\) and \(\mathfrak{o}\nu\). We can therefore choose (by \Go{en-V79-s172}{§ 172}, 2) the two numbers \(\varkappa\), \(\lambda\) so that \(\varkappa\mu=\lambda\nu\) and \(\varkappa^2\) is not divisible by \(\lambda\); then (by § 165) \(\mathfrak{p}\nu\varkappa\) is the least common multiple of \(\mathfrak{o}\mu\varkappa\) and \(\mathfrak{o}\nu\varkappa\), and since the first of these two ideals is \(=\mathfrak{o}\lambda\nu\), it follows on dividing by \(\nu\) (by § 165) that \(\mathfrak{p}\varkappa\) is the least common multiple of \(\mathfrak{o}\lambda\) and \(\mathfrak{o}\varkappa\); thus \(\mathfrak{p}\) is a divisor of \(\mathfrak{o}\lambda\) (by § 168, 4), that is, \(\lambda\) is divisible by \(\mathfrak{p}\); but \(\varkappa\) is not divisible by \(\mathfrak{p}\), because otherwise \(\varkappa^2\) would be divisible by \(\mathfrak{p}\varkappa\) and so also by \(\lambda\), which it is not.

2. Every prime ideal \(\mathfrak{p}\) can be turned into a principal ideal \(\mathfrak{o}\lambda=\mathfrak{p}\mathfrak{d}\) by multiplying it by a suitably chosen ideal \(\mathfrak{d}\).

For if \(\varkappa\), \(\lambda\) retain the same meaning as in the preceding theorem, and if we denote the greatest common divisor of \(\mathfrak{o}\lambda\) and \(\mathfrak{o}\varkappa\) by \(\mathfrak{d}\), then (by \Go{en-V79-s170}{§ 170}, 3) the product \(\mathfrak{p}\varkappa\mathfrak{d}\) is divisible by the product \(\mathfrak{o}\lambda\varkappa\), and hence \(\mathfrak{p}\mathfrak{d}\) is divisible by \(\mathfrak{o}\lambda\) (§ 165). But since \(\varkappa\) is not divisible by \(\mathfrak{p}\), the ideal \(\mathfrak{p}\) is (by \Go{en-V79-s171}{§ 171}, 8) relatively prime to the ideal \(\mathfrak{o}\varkappa\) and hence also to its divisor \(\mathfrak{d}\), so (by \Go{en-V79-s171}{§ 171}, 3) \(\mathfrak{p}\mathfrak{d}\) is the least common multiple of \(\mathfrak{p}\) and \(\mathfrak{d}\), and since \(\lambda\) is divisible by both these ideals, \(\mathfrak{o}\lambda\) must also be divisible by \(\mathfrak{p}\mathfrak{d}\). Consequently \(\mathfrak{p}\mathfrak{d}=\mathfrak{o}\lambda\), which was to be proved.

3. If the ideal \(\mathfrak{a}\) is divisible by the prime ideal \(\mathfrak{p}\), there is one and only one ideal \(\mathfrak{q}\) such that \(\mathfrak{p}\mathfrak{q}=\mathfrak{a}\); this ideal \(\mathfrak{q}\) is a proper divisor of \(\mathfrak{a}\), and consequently \(N(\mathfrak{q})<N(\mathfrak{a})\).

\NFolio{V79}{526}For if we choose (by 2) an ideal \(\mathfrak{d}\) so that \(\mathfrak{p}\mathfrak{d}=\mathfrak{o}\lambda\), then \(\mathfrak{a}\mathfrak{d}\) must (by \Go{en-V79-s170}{§ 170}, 1) be divisible by \(\mathfrak{p}\mathfrak{d}\) and thus by \(\lambda\), since \(\mathfrak{a}\) is divisible by \(\mathfrak{p}\), and consequently \(\mathfrak{a}\mathfrak{d}=\lambda\mathfrak{q}\), where \(\mathfrak{q}\) denotes a definite ideal (§ 168). Multiplying this equation by \(\mathfrak{p}\) gives \(\lambda\mathfrak{a}=\lambda\mathfrak{p}\mathfrak{q}\), so \(\mathfrak{a}=\mathfrak{p}\mathfrak{q}\). Now if the ideal \(\mathfrak{r}\) also satisfies the condition \(\mathfrak{p}\mathfrak{r}=\mathfrak{a}\), then \(\mathfrak{p}\mathfrak{r}=\mathfrak{p}\mathfrak{q}\); multiplying by \(\mathfrak{d}\) gives \(\lambda\mathfrak{r}=\lambda\mathfrak{q}\), so \(\mathfrak{r}=\mathfrak{q}\) (§ 165). We can further choose (by \Go{en-V79-s171}{§ 171}, 12) the number \(\nu\) so that \(\mathfrak{p}\nu\) is the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\nu\); now since \(\mathfrak{p}\nu\) is divisible by \(\mathfrak{a}\) and thus by \(\mathfrak{p}\mathfrak{q}\), it follows (by \Go{en-V79-s170}{§ 170}, 1) on multiplying by \(\mathfrak{d}\) that \(\lambda\nu\) is divisible by \(\lambda\mathfrak{q}\), and so the number \(\nu\) is divisible by \(\mathfrak{q}\); but \(\nu\) is certainly not divisible by \(\mathfrak{a}\), since otherwise \(\mathfrak{o}\nu\), and not \(\mathfrak{p}\nu\), would be the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\nu\). Since \(\nu\) is thus divisible by \(\mathfrak{q}\) but not by \(\mathfrak{a}\), the ideal \(\mathfrak{q}\), which obviously divides \(\mathfrak{a}\), is \emph{different} from \(\mathfrak{a}\), and so is a proper divisor of \(\mathfrak{a}\), which was to be proved.

4. Every ideal \(\mathfrak{a}\) other than \(\mathfrak{o}\) is either a prime ideal or can be expressed, and in only one way, as a product consisting entirely of prime ideals.

Since \(\mathfrak{a}\) is different from \(\mathfrak{o}\), there is (by \Go{en-V79-s171}{§ 171}, 6) a prime ideal \(\mathfrak{p}_1\) dividing \(\mathfrak{a}\), so (by 3) we can put \(\mathfrak{a}=\mathfrak{p}_1\mathfrak{a}_1\), where \(N(\mathfrak{a}_1)<N(\mathfrak{a})\). If \(N(\mathfrak{a}_1)=1\), so that \(\mathfrak{a}_1=\mathfrak{o}\), it follows that \(\mathfrak{a}=\mathfrak{p}_1\); but if \(N(\mathfrak{a}_1)>1\), so that \(\mathfrak{a}_1\) is different from \(\mathfrak{o}\), we can again put \(\mathfrak{a}_1=\mathfrak{p}_2\mathfrak{a}_2\), where \(\mathfrak{p}_2\) is a prime ideal and \(N(\mathfrak{a}_2)<N(\mathfrak{a}_1)\). If \(N(\mathfrak{a}_2)>1\), we can continue in the same way until the ideal \(\mathfrak{o}=\mathfrak{a}_r\) appears among the ideals \(\mathfrak{a}_1\), \(\mathfrak{a}_2\ldots\), which must happen after a finite number of decompositions, since the norms of these ideals keep getting smaller. In this way we get
\[\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_r,\]
where \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_r\) are all prime ideals. If we also have
\[\mathfrak{a}=\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_s,\]
where \(\mathfrak{q}_1\), \(\mathfrak{q}_2\ldots\mathfrak{q}_s\) likewise denote prime ideals, then \(\mathfrak{q}_1\) divides \(\mathfrak{a}\) and thus the product of the \(r\) ideals \(\mathfrak{p}\), and hence (by \Go{en-V79-s171}{§ 171}, 9) also one of the factors \(\mathfrak{p}\), say \(\mathfrak{p}_1\); but since \(\mathfrak{p}_1\), as a prime ideal, has no divisors other than \(\mathfrak{o}\) and \(\mathfrak{p}_1\), we must have \(\mathfrak{q}_1=\mathfrak{p}_1\). Thus we have \NFolio{V79}{527}\[\mathfrak{p}_1(\mathfrak{p}_2\ldots\mathfrak{p}_r)=\mathfrak{p}_1(\mathfrak{q}_2\ldots\mathfrak{q}_s),\]
and from this it follows (by 3) that
\[\mathfrak{p}_2\ldots\mathfrak{p}_r=\mathfrak{q}_2\ldots\mathfrak{q}_s.\]
Obviously we can continue in the same way (cf. § 8), and so we reach the conclusion that every prime ideal that appears as a factor once or more in one product must appear as a factor exactly as often in the other.

5. Every ideal \(\mathfrak{a}\) can be turned into a principal ideal \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\) by multiplying it by a suitably chosen ideal \(\mathfrak{m}\).

For if we put \(\mathfrak{a}\) (by 4) in the form \(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_r\), the prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_r\) can (by 2) be turned by multiplication into principal ideals \(\mathfrak{p}_1\mathfrak{d}_1=\mathfrak{o}\lambda_1\), \(\mathfrak{p}_2\mathfrak{d}_2=\mathfrak{o}\lambda_2\ldots\mathfrak{p}_r\mathfrak{d}_r=\mathfrak{o}\lambda_r\); if we now put \(\mathfrak{d}_1\mathfrak{d}_2\ldots\mathfrak{d}_r=\mathfrak{m}\), \(\lambda_1\lambda_2\ldots\lambda_r=\mu\), then \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\), which was to be proved.

6. If the ideal \(\mathfrak{c}\) is divisible by the ideal \(\mathfrak{a}\), there is one and only one ideal \(\mathfrak{b}\) that satisfies the condition \(\mathfrak{a}\mathfrak{b}=\mathfrak{c}\). --- If \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{a}\mathfrak{b}'\), then \(\mathfrak{b}\) is divisible by \(\mathfrak{b}'\), and from \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{b}'\) it follows that \(\mathfrak{b}=\mathfrak{b}'\).

For if \(\mathfrak{c}\) is divisible by \(\mathfrak{a}\) and \(\mathfrak{m}\) is an arbitrary ideal, then (by \Go{en-V79-s170}{§ 170}, 1) \(\mathfrak{c}\mathfrak{m}\) is divisible by \(\mathfrak{a}\mathfrak{m}\); so if we choose (by 5) the ideal \(\mathfrak{m}\) so that \(\mathfrak{a}\mathfrak{m}\) is a principal ideal \(\mathfrak{o}\mu\), then (by § 168) \(\mathfrak{c}\mathfrak{m}=\mathfrak{b}\mu\), where \(\mathfrak{b}\) denotes a definite ideal; multiplying by \(\mathfrak{a}\) now gives \(\mathfrak{c}\mu=\mathfrak{a}\mathfrak{b}\mu\), and hence \(\mathfrak{c}=\mathfrak{a}\mathfrak{b}\). --- Further, let \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{b}'\) be arbitrary ideals, and suppose that \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{a}\mathfrak{b}'\); multiplying by \(\mathfrak{m}\) shows that \(\mathfrak{b}\mu\) is divisible by \(\mathfrak{b}'\mu\), and hence that \(\mathfrak{b}\) is divisible by \(\mathfrak{b}'\). And if \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{b}'\), each of the ideals \(\mathfrak{b}\), \(\mathfrak{b}'\) must be divisible by the other, so \(\mathfrak{b}=\mathfrak{b}'\), which was to be proved.

7. If \(\mathfrak{a}\) and \(\mathfrak{b}\) are arbitrary ideals, then \(N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\), and consequently \((\mathfrak{a},\mathfrak{a}\mathfrak{b})=N(\mathfrak{b})\).

We first consider a product \(\mathfrak{a}=\mathfrak{p}\mathfrak{q}\) one of whose factors, \(\mathfrak{p}\), is a prime ideal. Then the other factor \(\mathfrak{q}\) is a \emph{proper} divisor of \(\mathfrak{a}\), since otherwise we would have \(\mathfrak{q}=\mathfrak{a}\) and hence (by 6) \(\mathfrak{p}=\mathfrak{o}\), and so there is in \(\mathfrak{q}\) a number \(\eta\) not divisible by \(\mathfrak{a}\); if we now denote (as in § 169, 4) by \(\mathfrak{a}'\eta\) the least common multiple and by \(\mathfrak{d}\) the greatest common divisor of the two ideals \(\mathfrak{a}\) and \(\mathfrak{o}\eta\), then \(N(\mathfrak{a})=N(\mathfrak{a}')N(\mathfrak{d})\), and from this it follows that
\[N(\mathfrak{p}\mathfrak{q})=N(\mathfrak{p})N(\mathfrak{q}),\]
\NFolio{V79}{528}since, as we are about to show, \(\mathfrak{a}'=\mathfrak{p}\) and \(\mathfrak{d}=\mathfrak{q}\). Indeed, since \(\eta\) is divisible by \(\mathfrak{q}\), and therefore \(\mathfrak{p}\eta\) (by \Go{en-V79-s170}{§ 170}, 1) is divisible by \(\mathfrak{p}\mathfrak{q}\), \(\mathfrak{p}\eta\) is a common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\), and so is divisible by \(\mathfrak{a}'\eta\); it follows that \(\mathfrak{a}'\) divides \(\mathfrak{p}\) and so must be \(=\mathfrak{o}\) or \(=\mathfrak{p}\); but the former is impossible, since \(\mathfrak{o}\eta\) is not divisible by \(\mathfrak{a}\); thus \(\mathfrak{a}'=\mathfrak{p}\). Further, since \(\mathfrak{q}\) is a common divisor of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\) and therefore divides \(\mathfrak{d}\), we can put (by 6) \(\mathfrak{d}=\mathfrak{e}\mathfrak{q}\), and since this ideal \(\mathfrak{d}\) divides \(\mathfrak{a}=\mathfrak{p}\mathfrak{q}\), the ideal \(\mathfrak{e}\) must (by 6) divide \(\mathfrak{p}\) and so be \(=\mathfrak{o}\) or \(=\mathfrak{p}\), from which it follows in the former case that \(\mathfrak{d}=\mathfrak{q}\) and in the latter that \(\mathfrak{d}=\mathfrak{p}\mathfrak{q}=\mathfrak{a}\); but the latter is impossible because \(\eta\) is not divisible by \(\mathfrak{a}\); thus \(\mathfrak{d}=\mathfrak{q}\), as we claimed. Now that we have proved our theorem for the case in which one of the factors is a prime ideal, it is easy to see that it holds in general, as follows. Since (by 4) every ideal other than \(\mathfrak{o}\) can be written
\[\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_r,\]
where \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_r\) denote prime ideals, it follows from what we have just proved that
\[N(\mathfrak{a})=N(\mathfrak{p}_1)N(\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_r)=N(\mathfrak{p}_1)N(\mathfrak{p}_2)N(\mathfrak{p}_3\ldots\mathfrak{p}_r),\]
and therefore
\[N(\mathfrak{a})=N(\mathfrak{p}_1)N(\mathfrak{p}_2)N(\mathfrak{p}_3)\ldots N(\mathfrak{p}_r).\]
Now if \(\mathfrak{b}\) is a second ideal and we put
\[\mathfrak{b}=\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_s,\]
it follows in the same way that
\[N(\mathfrak{b})=N(\mathfrak{q}_1)N(\mathfrak{q}_2)\ldots N(\mathfrak{q}_s);\]
but we also have
\[\mathfrak{a}\mathfrak{b}=\mathfrak{p}_1\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_r\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_s,\]
so
\[N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{p}_1)N(\mathfrak{p}_2)\ldots N(\mathfrak{p}_r)N(\mathfrak{q}_1)\ldots N(\mathfrak{q}_s),\]
and hence we do indeed have \(N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b})\), which was to be proved.

8. An ideal \(\mathfrak{a}\) (or a number \(\alpha\)) is divisible by an ideal \(\mathfrak{d}\) (or a number \(\delta\)) if and only if all the powers of prime ideals that divide \(\mathfrak{d}\) (or \(\delta\)) also divide \(\mathfrak{a}\) (or \(\alpha\)).

For if \(\mathfrak{p}\) is a prime ideal and \(\mathfrak{p}^m\) divides an ideal \(\mathfrak{d}\), then (by 6) \(\mathfrak{d}=\mathfrak{e}\mathfrak{p}^m\), and if we decompose the ideal \(\mathfrak{e}\) (by 4) into its prime factors, then \(\mathfrak{d}\), too, is expressed as a product consisting entirely of \NFolio{V79}{529}prime ideals, among which the factor \(\mathfrak{p}\) consequently occurs at least \(m\) times; conversely, if in the decomposition of \(\mathfrak{d}\) into prime factors the prime ideal \(\mathfrak{p}\) appears as a factor at least \(m\) times, then \(\mathfrak{d}\) is obviously divisible by \(\mathfrak{p}^m\). So to say that all the powers of prime ideals that divide \(\mathfrak{d}\) also divide an ideal \(\mathfrak{a}\) means nothing other than that all the prime factors appearing in the decomposition of \(\mathfrak{d}\) also appear as factors at least as often in the decomposition of \(\mathfrak{a}\); among the factors of \(\mathfrak{a}\) we therefore find, to begin with, all the factors of \(\mathfrak{d}\), and if we denote the product of the remaining factors of \(\mathfrak{a}\) by \(\mathfrak{r}\), then \(\mathfrak{a}=\mathfrak{r}\mathfrak{d}\), and consequently \(\mathfrak{a}\) is divisible by \(\mathfrak{d}\). Conversely, if \(\mathfrak{d}\) is a divisor of \(\mathfrak{a}\), it goes without saying that all the powers of prime ideals that divide \(\mathfrak{d}\) also divide \(\mathfrak{a}\).

Now that our theorem has been proved, we add the following remark. If we combine each group of equal prime factors of an ideal \(\mathfrak{a}\) into a power, we get
\[\mathfrak{a}=\mathfrak{p}^a\mathfrak{q}^b\mathfrak{r}^c\ldots,\]
where \(\mathfrak{p}\), \(\mathfrak{q}\), \(\mathfrak{r}\ldots\) denote prime ideals all \emph{different} from one another, and by the theorem we have just proved, all the divisors of \(\mathfrak{a}\) are given by the form
\[\mathfrak{d}=\mathfrak{p}^{a'}\mathfrak{q}^{b'}\mathfrak{r}^{c'}\ldots,\]
where the exponents \(a'\), \(b'\), \(c'\ldots\) satisfy the conditions
\[0\leqq a'\leqq a,\quad 0\leqq b'\leqq b,\quad 0\leqq c'\leqq c\ldots;\]
since any two different combinations of exponents \(a'\), \(b'\), \(c'\ldots\) correspond (by 4) to two different ideals \(\mathfrak{d}\), the number of distinct divisors altogether is
\[=(a+1)(b+1)(c+1)\ldots.\]

9. If \(\mathfrak{m}\) is the least common multiple and \(\mathfrak{d}\) the greatest common divisor of the two ideals \(\mathfrak{a}\) and \(\mathfrak{b}\), then
\[\begin{gathered}\mathfrak{a}=\mathfrak{d}\mathfrak{a}',\quad \mathfrak{b}=\mathfrak{d}\mathfrak{b}',\quad \mathfrak{m}\mathfrak{d}=\mathfrak{a}\mathfrak{b},\\\mathfrak{m}=\mathfrak{d}\mathfrak{a}'\mathfrak{b}'=\mathfrak{a}\mathfrak{b}'=\mathfrak{b}\mathfrak{a}',\end{gathered}\]
where \(\mathfrak{a}'\) and \(\mathfrak{b}'\) denote relatively prime ideals. If, further, \(\mathfrak{b}\mathfrak{c}\) is divisible by \(\mathfrak{a}\), then \(\mathfrak{c}\) is divisible by \(\mathfrak{a}'\).

For since \(\mathfrak{a}\) and \(\mathfrak{b}\) are divisible by \(\mathfrak{d}\), we can put (by 6) \(\mathfrak{a}=\mathfrak{d}\mathfrak{a}'\), \(\mathfrak{b}=\mathfrak{d}\mathfrak{b}'\); if now \(\mathfrak{d}'\) denotes the greatest common divisor of the ideals \(\mathfrak{a}'\) and \(\mathfrak{b}'\), then (by \Go{en-V79-s170}{§ 170}, 1) the product \(\mathfrak{d}\mathfrak{d}'\) is a common divisor of \(\mathfrak{a}\) and \(\mathfrak{b}\), and thus also a divisor of \(\mathfrak{d}\), from which it follows (by 6) that \(\mathfrak{d}'=\mathfrak{o}\); hence \(\mathfrak{a}'\) and \(\mathfrak{b}'\) are relatively \NFolio{V79}{530}prime ideals. If now \(\mathfrak{b}\mathfrak{c}\) is divisible by \(\mathfrak{a}\), so that \(\mathfrak{d}\mathfrak{b}'\mathfrak{c}\) is divisible by \(\mathfrak{d}\mathfrak{a}'\), then (by 6) \(\mathfrak{a}'\) must divide \(\mathfrak{b}'\mathfrak{c}\) and hence (by \Go{en-V79-s171}{§ 171}, 5) must also divide \(\mathfrak{c}\). The assertions about \(\mathfrak{m}\) follow at once from this; for since \(\mathfrak{m}\) is divisible by \(\mathfrak{b}\), and so (by 6) of the form \(\mathfrak{b}\mathfrak{c}\), but is also divisible by \(\mathfrak{a}\), it follows that \(\mathfrak{c}\) is divisible by \(\mathfrak{a}'\), and thus that \(\mathfrak{m}\) is divisible by \(\mathfrak{b}\mathfrak{a}'\) (by \Go{en-V79-s170}{§ 170}, 1); but conversely, since this last ideal \(\mathfrak{b}\mathfrak{a}'=\mathfrak{d}\mathfrak{a}'\mathfrak{b}'=\mathfrak{a}\mathfrak{b}'\) is a common multiple of \(\mathfrak{a}\) and \(\mathfrak{b}\), it must be divisible by \(\mathfrak{m}\) and therefore be \(=\mathfrak{m}\), which was to be proved.

\UnitStart{K79}{1}{about 1879. A Proof He Struck Out}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} III (Braunschweig: Vieweg, 1932), pp.~303–304}
\ChapTitle{\Ours{A Theorem and Its Proof, Meant for the Third Edition}}
\NFolio{K79}{303}13. Every ideal \(\mathfrak{a}\) other than \(\mathfrak{o}\) is either a single-kind ideal or can be expressed, and in only one way, as a product of single-kind ideals that are also relatively prime to one another.\Qm{17}\Qt{17}{The theorem stands without its proof on \Go{en-f-V79-521}{1879, p.~521}, at the beginning of \Go{en-V79-s172}{§ 172}. Its number, and the numbers 3 and 9 in the proof, belong to the theorems of \Go{en-V79-s171}{§ 171}. On the two pages of the manuscript Dedekind wrote: “Struck out for the third edition, but important.”}

Let \(\mathfrak{p}\) be a prime ideal dividing \(\mathfrak{a}\), and let \(\mathfrak{p}'\) be the least common multiple of all the single-kind ideals \(\mathfrak{e}\) that divide \(\mathfrak{a}\) and are divisible by \(\mathfrak{p}\), including \(\mathfrak{p}\) itself. Then \(\mathfrak{p}'\) is obviously itself one of the ideals \(\mathfrak{e}\); for \(\mathfrak{p}'\) divides \(\mathfrak{a}\) because \(\mathfrak{a}\) is a common multiple of these ideals \(\mathfrak{e}\), and \(\mathfrak{p}'\) is divisible only by the one prime ideal \(\mathfrak{p}\), because even the product of all the ideals \(\mathfrak{e}\), which is divisible by \(\mathfrak{p}'\), cannot (by 9) be divisible by any prime ideal other than \(\mathfrak{p}\). Further, let \(\mathfrak{d}\) be the least common multiple of all those \NFolio{K79}{304}ideals \(\mathfrak{q}\) dividing \(\mathfrak{a}\) that, like \(\mathfrak{o}\) for example, are \Sp{not} divisible by \(\mathfrak{p}\); it follows in the same way that \(\mathfrak{d}\) is itself one of these ideals \(\mathfrak{q}\). Obviously \(\mathfrak{p}'\) and \(\mathfrak{d}\) are relatively prime ideals. We will now content ourselves with proving that \(\mathfrak{a}=\mathfrak{p}'\mathfrak{d}\), since from this the reader will easily deduce everything else with the help of the earlier theorems. Choose any number \(\eta\) divisible by \(\mathfrak{d}\) but not by \(\mathfrak{p}\) (this is possible because \(\mathfrak{d}\) is not divisible by \(\mathfrak{p}\)). Then \(\mathfrak{d}\) will always be the greatest common divisor of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\); for every common divisor of these ideals is obviously one of the ideals \(\mathfrak{q}\), and hence a divisor of \(\mathfrak{d}\), and besides, \(\mathfrak{d}\) is itself such a common divisor. Now let \(\mathfrak{r}\eta\) be the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\); then \(\mathfrak{r}\) is a divisor of \(\mathfrak{a}\) and (by § 169, 4)
\[N(\mathfrak{a})=N(\mathfrak{r})\cdot N(\mathfrak{d}).\]
The number \(\eta^2\), like \(\eta\), is also divisible by \(\mathfrak{d}\) but not by \(\mathfrak{p}\), so the two ideals \(\mathfrak{a}\) and \(\mathfrak{o}\eta^2\) have the same greatest common divisor \(\mathfrak{d}\) as the ideals \(\mathfrak{a}\) and \(\mathfrak{o}\eta\); it follows (by § 168, 4) that \(\mathfrak{r}\eta^2\) is the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\eta^2\), and hence \(\mathfrak{r}\eta\) is the least common multiple of the ideals \(\mathfrak{r}\) and \(\mathfrak{o}\eta\); but if \(\mathfrak{d}'\) denotes the greatest common divisor of these two ideals, then (by § 169, 4) \(N(\mathfrak{r})=N(\mathfrak{r})N(\mathfrak{d}')\), so \(N(\mathfrak{d}')=1\), \(\mathfrak{d}'=\mathfrak{o}\). Thus \(\mathfrak{r}\) is an ideal relatively prime to the principal ideal \(\mathfrak{o}\eta\) and consequently also to its divisor \(\mathfrak{d}\); hence \(\mathfrak{r}\mathfrak{d}\) is (by 3) the least common multiple of \(\mathfrak{r}\) and \(\mathfrak{d}\), and \(N(\mathfrak{r}\mathfrak{d})=N(\mathfrak{r})\cdot N(\mathfrak{d})\), so \(N(\mathfrak{r}\mathfrak{d})=N(\mathfrak{a})\); but since \(\mathfrak{a}\) is a common multiple of \(\mathfrak{r}\) and \(\mathfrak{d}\), and hence is divisible by \(\mathfrak{r}\mathfrak{d}\), it follows from the equality of the norms (by § 169, 5) that
\[\mathfrak{a}=\mathfrak{r}\mathfrak{d}.\]
We still have to show that \(\mathfrak{r}=\mathfrak{p}'\); first it is clear that the ideal \(\mathfrak{p}'\), since it divides \(\mathfrak{r}\mathfrak{d}\) but is also relatively prime to \(\mathfrak{d}\), must divide \(\mathfrak{r}\); further, if \(\mathfrak{r}\) were divisible by a prime ideal other than \(\mathfrak{p}\), that prime ideal would have to divide \(\mathfrak{a}\) as well, so it would be one of the ideals \(\mathfrak{q}\) and consequently would divide \(\mathfrak{d}\), which is impossible because \(\mathfrak{r}\) and \(\mathfrak{d}\) are relatively prime ideals; from this it is obvious that \(\mathfrak{r}\) is one of the ideals \(\mathfrak{e}\) and hence divides \(\mathfrak{p}'\). Thus \(\mathfrak{r}=\mathfrak{p}'\), which is what we wanted to show.

\UnitStart{H80}{1}{1880b. Ideal Complex Numbers}{1}
\Source{\emph{Comptes rendus hebdomadaires des séances de l'Académie des sciences} 90 (1880), pp.~1205–1207}
\NFolio{H80}{1205}\ChapTitle{Mathematical Analysis. --- \emph{On the Theory of Ideal Complex Numbers}. Note by Mr. \textbf{R. Dedekind}. (Excerpt from a Letter Addressed to Mr. Hermite.)}
“I take the liberty of sending you the following remark on the theorems reported by Mr. Sylvester in the \emph{Comptes rendus} of February 16 and 23, which concern certain congruences arising from the theory of cyclotomy. Since the whole theory of congruences is contained entirely in that of \emph{ideals}, Mr. Sylvester’s theorems are only very special consequences of a single theorem, which defines all the ideals that occur in the theory of numbers formed rationally from roots of unity. This theorem, as I have already pointed out in \Go{en-F76-s27}{§ 27} of my memoir \emph{Sur la théorie des nombres entiers algébriques} (Paris, 1877, p. 109), follows easily from the results Mr. Kummer obtained, with the help of certain general principles whose full exposition would go beyond the bounds of this communication. For the moment it will be enough to state the theorem in question.

“Let \(\theta\) be a primitive root of the equation \(\theta^m=1\). The collection \(K_m\) of all numbers \(\eta=F(\theta)\) derived from \(\theta\) by the rational operations of arithmetic constitutes what I call a \emph{field} of numbers. The theory of ideals of this cyclotomic field \(K_m\), whose \emph{degree} is equal to \(\varphi(m)\), was established by Mr. Kummer (\emph{Mémoires de l’Académie de Berlin}, 1856). Now take a particular number \(\eta=F(\theta)\) and let us find the degree \(n\) of the irreducible equation \(\psi(\eta)=0\) of which \(\eta\) is a root. For this we must consider the system of all rational integers that are relatively prime to \(m\) and mutually incongruent modulo \(m\). Among these numbers, of which there are \(\varphi(m)\), there is a system \((h)\) comprising all the exponents \(h\) that satisfy the condition \(F(\theta^h)=F(\theta)\); these form a \emph{group}, that is, the product of any two of them belongs to the same system \((h)\). The number of these exponents \(h\) is \(\frac{\varphi(m)}{n}\).

\NFolio{H80}{1206}“The collection of all numbers \(\omega=f(\eta)\) formed rationally from \(\eta\) constitutes a cyclotomic field \(\Omega\) of degree \(n\), which is a \emph{divisor} of the field \(K_m\). Conversely, if \(\Omega\) is a field all of whose numbers are contained in the field \(K_m\), there are always numbers \(\eta\) that generate the field \(\Omega\) in the way indicated above. The field \(\Omega\) is completely determined by the group \((h)\), and to each group \((h)\) there corresponds a field \(\Omega\).

“Having recalled these familiar principles of the theory of cyclotomy, I will now state the general theorem on the ideals of such a cyclotomic field \(\Omega\). Using the notation of the memoir cited above, I denote by \(\mathfrak{o}\) the principal ideal consisting of all the \emph{integers} contained in the field \(\Omega\). Let \(p\) be any prime number (rational, positive). We can set \(m=m'p'\), where \(p'\) denotes the highest power of \(p\) that divides the number \(m\). Further, let \(\frac{\varphi(p')}{g}\) be the number of those numbers \(h\) in the group \((h)\) that are equal to \(1\Mod{m'}\), and let \(f\) be the smallest positive exponent for which \(p^f\) is congruent, modulo \(m'\), to one of the numbers \(h\) of the group \((h)\). Then the degree \(n\) of the field \(\Omega\) is divisible by the product \(fg\), and if we set \(n=efg\), we have the decomposition
\[\mathfrak{o}p=(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e)^g,\]
where the \(e\) prime ideals \(\mathfrak{p}\) are distinct. The \emph{degree} of these ideals is equal to \(f\), that is, their \emph{norm} is given by the equation
\[N(\mathfrak{p})=p^f.\]

“This general theorem reduces to Mr. Kummer’s in the case \(n=\varphi(m)\).

“In a memoir on the connection between the theory of congruences and the theory of ideals (Göttingen, 1878), I proved that the irreducible equations of degree \(n\) satisfied by the integers of any field \(\Omega\) of degree \(n\), when taken with respect to a prime modulus \(p\), split into irreducible factors whose degrees agree, in general, with the degrees of the prime ideals \(\mathfrak{p}\) that divide the number \(p\). Consequently, the condition for these congruences to have \emph{commensurable} roots is that there be such an ideal \(\mathfrak{p}\) of degree 1. Applying this fact to our example, where we \NFolio{H80}{1207}are dealing with the equations \(\psi(\eta)=0\) of the division of the circle, we see that the roots \(x\) of the cyclotomic congruence \(\psi(x)\equiv 0\Mod{p}\) will be commensurable only in the case \(f=1\), that is, when \(p\) is congruent, modulo \(m'\), to one of the numbers \(h\) of the group \((h)\). Finally, to go from the general theory down to Mr. Sylvester’s theorems, we need only observe that the field \(\Omega\) of degree \(\frac{1}{2}\varphi(m)\) arising from the number \(\eta=\theta+\theta^{-1}\) corresponds to the group \((h)\) of the two numbers \(h\equiv\pm 1\Mod{m}\).”

\UnitStart{S80}{1}{1880c. Reply to Sylvester}{1}
\Source{\emph{Comptes rendus hebdomadaires des séances de l'Académie des sciences} 91 (1880), pp.~154–156}
\NFolio{S80}{154}\ChapTitle{Mathematical Analysis. --- \emph{Reply to a Remark by Mr.} Sylvester \emph{Concerning Dirichlet’s Vorlesungen über Zahlentheorie;} by Mr. \textbf{R. Dedekind.}}
“In § 47 of Dirichlet’s \emph{Zahlentheorie} (\(3\)rd ed., p. 110), which deals with the familiar algorithm for determining the value of the symbol \(\left(\frac{b}{a}\right)\), we come across this sentence: ‘Es zeigt sich nun, dass die damals nothwendige Zerlegung in Primzahlfactoren (abgesehen von dem Factor \(2\)) ganz überflüssig\Qm{18}\Qt{18}{“superfluous”} geworden’\Qm{19}\Qt{19}{“We now see that the decomposition into prime factors that was necessary then (apart from the factor \(2\)) has become quite superfluous.”}. This passage prompted the \NFolio{S80}{155}following remark from Mr. Sylvester (\emph{Comptes rendus} of May 10, 1880, p. 1105): ‘What precedes makes it clear (it seems to me) that this exclusion of the number \(2\) (probably due to some misunderstanding on the part of Dirichlet’s listeners) is itself (\emph{überflüssig}) superfluous.’ I take the liberty of replying to Mr. Sylvester that his remark, of which I learned only today, July 11, 1880, rests on a misunderstanding on his part, in that he takes the two words \emph{superfluous} and \emph{avoidable} to be synonymous. When we call an operation superfluous, we do mean that it can also be avoided; but the converse is not true: an operation that can be avoided may at the same time be very useful, and then it is not superfluous at all. As Mr. Sylvester observed in an earlier note (\emph{Comptes rendus} of May 3, 1880, p. 1054), it is clear that we can always form an odd reduction chain whose first two terms are given odd numbers. I take the liberty of adding that this obvious fact can surely have escaped no one, and that Mr. Sylvester’s algorithm is nearly the same as the one Eisenstein published thirty-six years ago (\emph{Journal de Crelle}, vol. 27, p. 317). But by excluding even remainders and thus avoiding the decomposition involving the number \(2\), we are very often led to a much longer reduction chain. No doubt the illustrious English mathematician would have noticed this if he had chosen to work through not only the second and third, but also the first of the examples proposed in the passage cited from the \emph{Zahlentheorie} (p. 110). Indeed, to calculate the value of the symbol \(\left(\frac{365}{1847}\right)\) by the method of odd remainders, we have to form the reduction chain containing the following 21 numbers:
\[\begin{array}{rrrrrrr}1847,&365,&-343,&-321,&299,&277,&-255,\\ -233,&211,&189,&-167,&-145,&123,&101,\\ -79,&-57,&35,&13,&9,&-5,&-1,\end{array}\]
whereas by the method of least remainders we need form only the two chains
\[1847,\quad 365,\quad 22\text{ and }365,\quad 11,\quad 2.\]

“I am convinced that anyone doing the calculation will prefer the latter method, and I conclude that retaining even remainders and the decomposition involving the number \(2\), though it can be avoided, is not at all superfluous, \NFolio{S80}{156}contrary to what Mr. Sylvester maintains. I therefore leave it to the reader to judge on which side the misunderstanding lies. No doubt I could have avoided entering into this discussion, provoked by Mr. Sylvester, but I hope my reply will not be altogether superfluous.”

\UnitStart{W82}{1}{1882a. Algebraic Functions}{1}
\Source{With Heinrich Weber. \emph{Journal für die reine und angewandte Mathematik} 92 (1882), pp.~181–290}
\NFolio{W82}{181}\ChapTitle{Theory of Algebraic Functions of One Variable.}
\Center{(By Messrs. R. Dedekind in Braunschweig and H. Weber in Königsberg.)}
\Head{\SecMark{W82-h921}{Introduction}Introduction.}
The investigations we present below aim to lay the foundations of the theory of algebraic functions of one variable, one of the main results of Riemann’s creation, from a point of view that is simple and at the same time rigorous and completely general. In earlier investigations of this subject, certain restrictive assumptions are usually made about the singularities of the functions under consideration, and the so-called exceptional cases are either mentioned in passing as limiting cases or set aside altogether. Certain principles about continuity and expandability are likewise accepted, their evident truth resting on various kinds of geometric intuition. We can find a secure basis for the fundamental ideas, as well as for a general treatment of the theory without exceptions, by starting from a generalization of the theory of rational functions of one variable, and in particular of the theorem that every polynomial in one variable can be decomposed into linear factors. This generalization is simple and well known in the first case, in which the number Riemann denotes by \(p\) (the genus in Clebsch’s terminology) has the value zero. For the general case, which stands in much the same relation to the case just mentioned as the case of the most general algebraic numbers does to that of the rational numbers, the methods used with the greatest success in number theory, which build on Kummer’s creation of the ideal numbers and can be \NFolio{W82}{182}carried over to the theory of functions, pointed to the right path\Fn{Kummer first introduced the ideal numbers in the paper: \emph{Zur Theorie der complexen Zahlen} (Crelle’s Journal, vol. 35); a further development and a general account of the theory of algebraic numbers can be found in the second and third editions of Dirichlet’s Vorlesungen über Zahlentheorie, and in the paper by \emph{Dedekind: Sur la théorie des nombres entiers algébriques} (Paris 1877. Reprint from the Bulletin des Sciences math. et astron. of Darboux and Hoüel). But nowhere in our work do we assume a knowledge of these writings.\NPar We have now been told in conversation that Kronecker, in connection with Weierstrass’s work, had already carried out investigations years ago that rest on the same foundation as ours.}.

If, by analogy with number theory, we understand a \emph{field of algebraic functions} to be a system of such functions in which applying the four arithmetic operations to functions of the system always yields functions of the same system, then this concept agrees completely with that of Riemann’s class of algebraic functions. Any one of the functions of such a field can be taken as the independent variable and the others as dependent on it. For each of these “modes of representation” we get a system of functions of the field that are to be called \emph{integral functions}, and their quotients exhaust the whole field. Among these integral functions we can in turn pick out groups of functions with the characteristic features of polynomials that have a common divisor. Such a divisor does not, it is true, exist in the general case; but if we make the relevant theorems about rational functions refer not to the divisor itself but to the system of functions divisible by it, the theorems carry over completely to general algebraic functions. In this way we arrive at the concept of the \emph{ideal}, a name that comes from Kummer’s work in number theory, where the nonexistent divisors are introduced into the calculation as “ideal divisors.”

Although we are by no means dealing with “ideal” functions in the present work, but carry out all operations only on systems of functions that actually exist, it nevertheless seemed appropriate to retain the name “ideal,” which is already in use in number theory.

Once multiplication has been properly defined, we can calculate with these ideals by exactly the same rules as with rational functions. \NFolio{W82}{183}In particular, it follows that every ideal can be decomposed in only one way into factors that cannot themselves be decomposed any further and are therefore called \emph{prime ideals}. These prime ideals correspond to the linear factors in the theory of polynomials. On this basis we arrive at a completely precise and general definition of the “point of the Riemann surface,” that is, of a completely determinate system of numerical values that we can assign to the functions of the field without contradiction.

A formal definition of the differential quotient on this basis then leads to the genus and to a completely general, elegant representation of differentials of the first kind. This is followed by the proof of the Riemann–Roch theorem on the number of arbitrary constants in a function determined by the points at which it is infinite, and by the theory of differentials of the second and third kinds. Up to this point, the continuity and expandability of the functions under investigation do not come into play in any way. For example, there would be no gap anywhere if we chose to restrict the domain of numbers we use to the system of algebraic numbers. A clearly delimited and fairly extensive part of the theory of algebraic functions is thus treated solely by means that belong to its own sphere.

To be sure, all these results follow from Riemann’s theory with far less apparatus and as special cases of a generality that embraces far more; but this theory is known still to present certain difficulties when it comes to laying its foundations rigorously, and until these difficulties have been completely overcome, the path we have taken, or at least one like it, is probably the only way to reach the goal for the theory of algebraic functions with satisfactory rigor and generality. Thus the theory of ideals itself would be enormously simplified if we were willing to assume the concept of the Riemann surface, and in particular that of a point on it, along with the intuitions based on the continuity of algebraic functions. In our work, by contrast, we take a long way around to establish the theory of ideals algebraically, and from it we derive a completely precise and rigorous definition of the “point of the Riemann surface,” which can also serve as a basis for investigating continuity and the questions connected with it. These questions, \NFolio{W82}{184}which include those about Abelian integrals and the moduli of periodicity, remain outside our investigation for the time being. We hope to return to them on another occasion.

Königsberg, October 22, 1880.

\Head{\SecMark{W82-h929}{Part I}Part I.}
\Head{\SecMark{W82-s1}{§ 1. Fields of Algebraic Functions}§ 1.}
\Head{Fields of Algebraic Functions.}
A variable \(\theta\) is called an \emph{algebraic function} of an independent variable \(z\) if it satisfies an irreducible algebraic equation
\[F(\theta, z)=0.\tag{1.}\]
Here \(F\) denotes an expression of the form
\[F(\theta, z)=a_0\theta^n+a_1\theta^{n-1}+\cdots+a_{n-1}\theta+a_n,\]
in which the coefficients \(a_0\), \(a_1\), \(\ldots\) \(a_n\) are polynomials in \(z\) with no common divisor. The assumed irreducibility of equation (1.) implies that \(\theta\) does not satisfy an equation of lower degree in \(\theta\), and, as follows from the algorithm for the greatest common divisor, that if
\[G(\theta, z)=b_0\theta^m+b_1\theta^{m-1}+\cdots+b_{m-1}\theta+b_m=0\]
is a second equation that \(\theta\) satisfies, then \(G(\theta, z)\) must be algebraically divisible by \(F(\theta, z)\). It can now be shown that \(G(\theta, z)\) cannot be of lower degree in \(z\) than \(F(\theta, z)\) either, and is of the same degree only if a factor independent of \(z\) can be separated from \(G(\theta, z)\). Let us assume that the coefficients \(b_0\), \(b_1\), \(\ldots\) \(b_m\) have had any common factors removed, and denote by
\[H(\theta, z)=c_0\theta^{m-n}+c_1\theta^{m-n-1}+\cdots+c_{m-n}\]
the quotient of \(G\) by \(F\) after clearing denominators. Then
\[kG(\theta, z)=F(\theta, z).H(\theta, z),\]
where \(k\) is a polynomial in \(z\), and comparing coefficients gives
\[\begin{array}{rcl} kb_0&=&a_0c_0,\\ kb_1&=&a_0c_1+a_1c_0,\\ kb_2&=&a_0c_2+a_1c_1+a_2c_0,\\ \hdotsfor{3},\end{array}\]
\NFolio{W82}{185}where we can likewise assume that the coefficients \(c_0\), \(c_1\), \(\ldots\) \(c_{m-n}\) have no common divisor.

It follows first that \(k\) must be constant and can be set \(=1\); for if a linear factor of \(k\) divides \(a_0\), \(a_1\), \(\ldots\) \(a_{r-1}\), \(c_0\), \(c_1\), \(\ldots\) \(c_{s-1}\) but divides neither \(a_r\) nor \(c_s\), then from
\[kb_{r+s}=\cdots a_{r-1}c_{s+1}+a_rc_s+a_{r+1}c_{s-1}+\cdots\]
we get the contradiction that \(a_rc_s\) would have to be divisible by the same linear factor. But it follows further that the degree of \(G(\theta, z)\) in \(z\) is the sum of the degrees of \(F\) and \(H\) in \(z\); for if \(a_r\) and \(c_s\) are the first coefficients to reach the maximum degree among the \(a\)’s and the \(c\)’s, respectively, then again from
\[b_{r+s}=\cdots a_{r-1}c_{s+1}+a_rc_s+a_{r+1}c_{s-1}+\cdots\]
it follows that the degree of \(b_{r+s}\) is the sum of the degrees of \(a_r\) and \(c_s\).

If we divide equation (1.) by \(a_0\), it can also be put in the form
\[f(\theta, z)=\theta^n+b_1\theta^{n-1}+\cdots+b_{n-1}\theta+b_n=0, \tag{2.}\]
where the coefficients \(b_1\), \(b_2\), \(\ldots\) \(b_n\) can also be fractional rational functions of \(z\).

The system of all rational functions of \(\theta\) and \(z\), \(\Phi(\theta, z)\), has the property that its members reproduce themselves under the elementary operations of addition, subtraction, multiplication, and division, and so this system is called a \emph{field of algebraic functions \(\Omega\) of degree \(n\)}. First, if \(\varphi(\theta)\) is a \emph{polynomial} in \(\theta\) whose coefficients depend rationally on \(z\), we can use algebraic division to find two functions of the same kind, \(q(\theta)\) and \(r(\theta)\), the second of degree no greater than \(n-1\), such that
\[\varphi(\theta)=q(\theta)f(\theta)+r(\theta),\]
or, by (2.),
\[\varphi(\theta)=r(\theta).\]
If \(\varphi(\theta)\) is not divisible by \(f(\theta)\), then these two functions have no common divisor (because of the assumed irreducibility of \(f(\theta)\)), and so by the method of the greatest common divisor we can find two functions \(f_1(\theta)\), \(\varphi_1(\theta)\) such that
\[f(\theta)f_1(\theta)+\varphi(\theta)\varphi_1(\theta)=1,\]
\NFolio{W82}{186}hence, by (2.),
\[\varphi_1(\theta)=\frac{1}{\varphi(\theta)}.\]
These two remarks, together with the assumption that \(f(\theta)\) is irreducible, give the following

\Sp{Theorem}. \emph{Every function \(\zeta\) of the field \(\Omega\) can be put in one and only one way into the form:}
\[\zeta=x_0+x_1\theta+\cdots+x_{n-1}\theta^{n-1},\]
\emph{where the coefficients \(x_0\), \(x_1\), \(\ldots\) \(x_{n-1}\) are rational functions of \(z\). Conversely, every function of this form of course belongs to the field \(\Omega\).}

If we choose any \(n\) functions from the field \(\Omega\):
\[\begin{array}{rcl} \eta_1&=&x_0^{(1)}+x_1^{(1)}\theta+\cdots+x_{n-1}^{(1)}\theta^{n-1},\\ \eta_2&=&x_0^{(2)}+x_1^{(2)}\theta+\cdots+x_{n-1}^{(2)}\theta^{n-1},\\ \hdotsfor{3}\\ \eta_n&=&x_0^{(n)}+x_1^{(n)}\theta+\cdots+x_{n-1}^{(n)}\theta^{n-1}, \end{array}\]
but in such a way that the determinant
\[\sum\pm x_0^{(1)}x_1^{(2)}\ldots x_{n-1}^{(n)}\]
is not identically zero, then it follows that every function of the field \(\Omega\) can also be expressed in the form
\[\zeta=y_1\eta_1+y_2\eta_2+\cdots+y_n\eta_n,\]
whose coefficients \(y_1\), \(y_2\), \(\ldots\) \(y_n\) are rational functions of \(z\). Such a system of functions \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) is to be called a \emph{basis of the field \(\Omega\)}.

For a system of functions \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) of the field \(\Omega\) to form a basis of that field, it is necessary and sufficient that there be no equation (identity) between them of the form
\[y_1\eta_1+y_2\eta_2+\cdots+y_n\eta_n=0\]
in which the coefficients \(y_1\), \(y_2\), \(\ldots\) \(y_n\) do not all vanish. For example, the functions \(1\), \(\theta\), \(\theta^2\), \(\ldots\) \(\theta^{n-1}\) form a basis of \(\Omega\).

\Head{\SecMark{W82-s2}{§ 2. Norms, Traces, and Discriminants}§ 2.}
\Head{Norms, Traces, and Discriminants.}
If we choose an arbitrary basis \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) to represent the functions of \(\Omega\), then, if \(\zeta\) denotes any function in \(\Omega\), \NFolio{W82}{187}we can write:
\[\left\{\begin{array}{rcl} \zeta\eta_1&=&y_{1,1}\eta_1+y_{1,2}\eta_2+\cdots+y_{1,n}\eta_n,\\ \zeta\eta_2&=&y_{2,1}\eta_1+y_{2,2}\eta_2+\cdots+y_{2,n}\eta_n,\\ \hdotsfor{3}\\ \zeta\eta_n&=&y_{n,1}\eta_1+y_{n,2}\eta_2+\cdots+y_{n,n}\eta_n, \end{array}\right. \tag{1.}\]
where the coefficients \(y_{\iota,\iota'}\) are rational functions of \(z\). This gives the equation
\[\begin{vmatrix} y_{1,1}-\zeta, & y_{1,2}, & \ldots & y_{1,n}\\ y_{2,1}, & y_{2,2}-\zeta, & \ldots & y_{2,n}\\ \hdotsfor{4}\\ y_{n,1}, & y_{n,2}, & \ldots & y_{n,n}-\zeta \end{vmatrix}=0, \tag{2.}\]
which, when arranged in powers of \(\zeta\), has the form
\[\varphi(\zeta)=\zeta^n+b_1\zeta^{n-1}+\cdots+b_{n-1}\zeta+b_n=0\tag{3.}\]
and, as follows without difficulty from the multiplication theorem for determinants, is entirely independent of the choice of the underlying basis \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\). Of the coefficients \(b_1\), \(b_2\), \(\ldots\) \(b_n\) of the function \(\varphi\), all of which are rational functions of \(z\) and completely determined by the function \(\zeta\), two will be important in what follows, and we will give them special names. The function
\[(-1)^nb_n=\begin{vmatrix} y_{1,1}, & y_{1,2}, & \ldots & y_{1,n}\\ y_{2,1}, & y_{2,2}, & \ldots & y_{2,n}\\ \hdotsfor{4}\\ y_{n,1}, & y_{n,2}, & \ldots & y_{n,n} \end{vmatrix}\tag{4.}\]
is called the \emph{norm} of the function \(\zeta\) and is denoted by \(N(\zeta)\). The following theorems hold for this function.

1. The only function whose norm vanishes identically is the function “zero”; for if we assume in the system (1.) that \(N(\zeta)=0\), it follows that a system of rational functions \(y_1\), \(y_2\), \(\ldots\) \(y_n\) of \(z\), not all of which vanish, can be chosen so that
\[\zeta(y_1\eta_1+y_2\eta_2+\cdots+y_n\eta_n)=0;\]
hence, since \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) form a basis of \(\Omega\), \(\zeta=0\).

2. The norm of a rational function of \(z\) is the \(n\)th power of that function. For if \(\zeta\) is rational, equations (1.) reduce to the identities \(\zeta\eta_h=\zeta\eta_h\), from which \(N(\zeta)=\zeta^n\) follows.

\NFolio{W82}{188}3. If \(\zeta'\) is any second function of the field \(\Omega\) and the system of equations for this function corresponding to the system (1.) is
\[\zeta'\eta_h=\sum^{\iota}y_{h,\iota}'\eta_\iota,\]
then it follows that
\[\zeta\zeta'\eta_h=\sum^{\iota,\iota'}y_{h,\iota}'y_{\iota,\iota'}\eta_{\iota'},\]
and from this, by the multiplication theorem for determinants, that
\[N(\zeta\zeta')=N(\zeta)N(\zeta').\]

4. From 2 and 3 it follows that
\[N(\zeta)N\left(\frac{1}{\zeta}\right)=1,\]
and hence that
\[N\left(\frac{\zeta}{\zeta'}\right)=\frac{N(\zeta)}{N(\zeta')}.\]

5. Finally, from the definition of the function \(\varphi\) in (2.) and (3.) we get the important theorem: If \(t\) is an arbitrary constant (or even a rational function of \(z\)), then
\[\varphi(t)=N(t-\zeta).\]

We now call the function
\[-b_1=y_{1,1}+y_{2,2}+\cdots+y_{n,n}\tag{5.}\]
the \emph{trace} of \(\zeta\) and denote it by \(S(\zeta)\). For the trace the definition immediately gives the following theorems:
\[S(0)=0, \tag{6.}\]
\[S(1)=n. \tag{7.}\]

And if \(x\) denotes a rational function of \(z\) and \(\zeta\), \(\zeta'\) denote two functions in \(\Omega\), we have:
\[S(x\zeta)=xS(\zeta), \tag{8.}\]
\[S(\zeta+\zeta')=S(\zeta)+S(\zeta'). \tag{9.}\]

This argument has shown \emph{that every function \(\zeta\) in \(\Omega\) satisfies an equation of the \(n\)th degree, \(\varphi(\zeta)=0\), whose coefficients depend rationally on \(z\).} If this equation is irreducible, the functions \(1\), \(\zeta\), \(\zeta^2\), \(\ldots\) \(\zeta^{n-1}\) form a basis of \(\Omega\). Otherwise, let
\[\varphi_1(\zeta)=\zeta^e+b_1'\zeta^{e-1}+\cdots+b_{e-1}'\zeta+b_e'=0\tag{10.}\]
be the equation of lowest degree, with coefficients rational in \(z\), that the function \(\zeta\) satisfies, so that \(\varphi_1(\zeta)=0\) is irreducible and \(e<n\). \NFolio{W82}{189}Since \(\varphi(\zeta)\) vanishes all the same, \(\varphi(\zeta)\) must be algebraically divisible by \(\varphi_1(\zeta)\), and as in \Go{en-W82-s1}{§ 1} it follows that every rational function \(\eta\) of \(z\) and \(\zeta\) can be expressed in the form
\[\eta=x_0+x_1\zeta+\cdots+x_{e-1}\zeta^{e-1},\]
whose coefficients \(x_0\), \(x_1\), \(\ldots\) \(x_{e-1}\) depend rationally on \(z\)\Fn{The equation \(\varphi_1(\zeta)=0\) gives rise to a field of algebraic functions \(\Omega_1\) of degree \(e\), all of whose functions are also contained in the field \(\Omega\), and which can therefore be called a divisor of the field \(\Omega\).}. Now if
\[\theta^f+\eta_1\theta^{f-1}+\cdots+\eta_{f-1}\theta+\eta_f=0\]
is the equation of lowest degree that \(\theta\) satisfies and whose coefficients depend rationally on \(z\) \emph{and} \(\zeta\), then there is no linear equation with coefficients depending rationally on \(z\) between the \(e.f\) functions
\[\zeta^h\theta^k \quad (h=0, 1, \ldots e-1; k=0, 1, \ldots f-1),\tag{11.}\]
while \emph{every} function in \(\Omega\) can be expressed \emph{linearly} in terms of these functions with coefficients depending rationally on \(z\). It follows that they form a basis of \(\Omega\), and consequently that
\[e.f=n,\]
so that \(e\) is a divisor of \(n\).

If we use the basis (11.) to write down the norm of \(\zeta\), we easily see from equation (10.) that
\[N(\zeta)=((-1)^eb_e')^f=(-1)^nb_e'^f.\]
Further, since for any constant \(t\) the function \(\zeta-t\) satisfies an equation of the same degree as the one \(\zeta\) satisfies, we get the theorem:

10. \emph{The function \(\varphi(t)\) }(3.)\emph{ is either irreducible or an integral power of an irreducible function.}

Given any system \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) of \(n\) functions in \(\Omega\), whether or not it forms a basis, we introduce a rational function of \(z\) belonging to this system, which we call its \emph{discriminant}, \(\Delta(\eta_1, \eta_2, \ldots \eta_n)\), and define as follows:
\[\Delta(\eta_1, \eta_2, \ldots \eta_n)=\begin{vmatrix} S(\eta_1\eta_1), & S(\eta_1\eta_2), & \ldots & S(\eta_1\eta_n)\\ S(\eta_2\eta_1), & S(\eta_2\eta_2), & \ldots & S(\eta_2\eta_n)\\ \hdotsfor{4}\\ S(\eta_n\eta_1), & S(\eta_n\eta_2), & \ldots & S(\eta_n\eta_n) \end{vmatrix}. \tag{12.}\]
\emph{The discriminant is not identically zero if and only if the functions \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) form a basis of \(\Omega\).}

\NFolio{W82}{190}To prove the first part of this assertion, suppose that \(\Delta(\eta_1, \eta_2, \ldots \eta_n)=0\). On this assumption we can find a system of rational functions \(y_1\), \(y_2\), \(\ldots\) \(y_n\) of \(z\), not all identically zero, such that
\[\begin{gathered} y_1S(\eta_1\eta_k)+y_2S(\eta_2\eta_k)+\cdots+y_nS(\eta_n\eta_k)=S(\eta_k(y_1\eta_1+y_2\eta_2+\cdots+y_n\eta_n))=0.\\ (k=1, 2, \ldots n).\end{gathered}\]
So if we choose a system of rational functions \(x_1\), \(x_2\), \(\ldots\) \(x_n\) of \(z\) quite arbitrarily and put
\[\begin{aligned} y_1\eta_1+y_2\eta_2+\cdots+y_n\eta_n&=\eta,\\ x_1\eta_1+x_2\eta_2+\cdots+x_n\eta_n&=\xi, \end{aligned}\]
it follows that
\[S(\xi\eta)=0.\]
But if the functions \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) form a basis of \(\Omega\), then \(\xi\) can be any function in \(\Omega\) at all, and so, since \(\eta\) does not vanish, it can for example be \(\frac{1}{\eta}\). But then the last equation certainly does not hold, and so on this assumption it is \emph{not} possible for the discriminant of \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) to vanish identically.

Let us keep the assumption that \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) form a basis of \(\Omega\) and put:
\[\eta_k'=x_{1,k}\eta_1+x_{2,k}\eta_2+\cdots+x_{n,k}\eta_n, \quad (k=1, 2, \ldots n).\]
Then the functions \(\eta_1'\), \(\eta_2'\), \(\ldots\) \(\eta_n'\) form a basis of \(\Omega\) if the determinant of the rational functions \(x_{h,k}\) of \(z\),
\[X=\sum\pm x_{1,1}x_{2,2}\ldots x_{n,n},\]
is different from zero, and not otherwise. But now we have
\[S(\eta_h'\eta_k')=\sum_{1,n}^{\iota,\iota'}x_{\iota,h}x_{\iota',k}S(\eta_\iota\eta_{\iota'}),\]
and from this, by the multiplication theorem for determinants, we get the \emph{main theorem on discriminants}
\[\Delta(\eta_1', \eta_2', \ldots \eta_n')=X^2\Delta(\eta_1, \eta_2, \ldots \eta_n), \tag{13.}\]
which also shows that the second part of the assertion above is correct: the discriminant of a system of functions always vanishes identically when the system does not form a basis of \(\Omega\).

\NFolio{W82}{191}\Head{\SecMark{W82-s3}{§ 3. The System of Integral Functions of z in the Field }§ 3.}
\Head{The System of Integral Functions of \(z\) in the Field \(\Omega\).}
\emph{Definition.} A function \(\omega\) of the field \(\Omega\) shall be called an \emph{integral} function of \(z\) if the equation of lowest degree that it satisfies by \Go{en-W82-s2}{§ 2},
\[\varphi(\omega)=\omega^e+b_1\omega^{e-1}+\cdots+b_{e-1}\omega+b_e=0, \tag{1.}\]
has coefficients \(b_1\), \(b_2\), \(\ldots\) \(b_e\) that are \emph{polynomials} in \(z\); otherwise it shall be called a \emph{fractional} function. The collection of all integral functions of \(z\) in \(\Omega\) shall be denoted by \(\mathfrak{o}\). Since by \Go{en-W82-s2}{§ 2} \(N(t-\omega)\) is an integral power of \(\varphi(t)\), it follows that for an integral function \(\omega\) all the coefficients of \(N(t-\omega)\) are also polynomials in \(z\), and in particular:

1. The norm and the trace of an integral function are polynomials in \(z\).

It follows further from the definition of integral functions:

2. A rational function of \(z\) belongs to the system \(\mathfrak{o}\) if and only if it is a polynomial in \(z\).

3. Every function \(\eta\) in \(\Omega\) can be turned into a function of the system \(\mathfrak{o}\) by multiplying it by a nonzero polynomial in \(z\). For by \Go{en-W82-s2}{§ 2}, \(\eta\) satisfies an equation of lowest degree of the form
\[b_0\eta^e+b_1\eta^{e-1}+\cdots+b_{e-1}\eta+b_e=0,\]
whose coefficients are polynomials in \(z\), and the substitution \(b_0\eta=\omega\) turns it into an equation of the form (1.) for \(\omega\).

4. A function \(\omega\) of the field \(\Omega\) that satisfies any equation of the form
\[\psi(\omega)=\omega^m+c_1\omega^{m-1}+\cdots+c_{m-1}\omega+c_m=0\]
in which the coefficients \(c_1\), \(\ldots\) \(c_m\) are polynomials in \(z\) is an \emph{integral function}. For if
\[\varphi(\omega)=\omega^e+b_1\omega^{e-1}+\cdots+b_{e-1}\omega+b_e=0\]
is the equation of lowest degree that \(\omega\) satisfies, then \(\psi(\omega)\) must be divisible by \(\varphi(\omega)\) as a polynomial:
\[\psi(\omega)=\varphi(\omega)\chi(\omega),\]
\NFolio{W82}{192}which, as is easy to show, implies that the coefficients of \(\varphi(\omega)\) and \(\chi(\omega)\) are also polynomials in \(z\) (Gauss, Disq. Ar. art. 42). From this follows the principal theorem on integral functions:

5. \emph{The sum, difference, and product of two integral functions are again integral functions.}

For if \(\omega'\), \(\omega''\) are two integral functions in \(\Omega\) satisfying the respective equations
\[\begin{aligned} \omega'^{n'}+b_1'\omega'^{n'-1}+\cdots+b_{n'-1}'\omega'+b_{n'}'&=0,\\ \omega''^{n''}+b_1''\omega''^{n''-1}+\cdots+b_{n''-1}''\omega''+b_{n''}''&=0, \end{aligned}\]
and if by \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_m\) we mean the \(m=n'n''\) products
\[\omega'^{h'}\omega''^{h''} \quad (h'=0, 1, \ldots n'-1; h''=0, 1, \ldots n''-1)\]
and by \(\omega\) one of the three functions \(\omega'\pm\omega''\), \(\omega'\omega''\), then we can write
\[\begin{array}{rcl} \omega\omega_1&=&x_{1,1}\omega_1+\cdots+x_{1,m}\omega_m,\\ \hdotsfor{3}\\ \omega\omega_m&=&x_{m,1}\omega_1+\cdots+x_{m,m}\omega_m, \end{array}\]
where the \(x_{h,h'}\) are polynomials in \(z\). From this we get
\[\begin{vmatrix} x_{1,1}-\omega, & x_{1,2}, & \ldots & x_{1,m}\\ x_{2,1}, & x_{2,2}-\omega, & \ldots & x_{2,m}\\ \hdotsfor{4}\\ x_{m,1}, & x_{m,2}, & \ldots & x_{m,m}-\omega \end{vmatrix}=0,\]
and thus an equation for \(\omega\) whose coefficients are polynomials in \(z\).

It follows as a corollary that every polynomial in functions in \(\mathfrak{o}\) is itself a function of the system \(\mathfrak{o}\).

6. An integral function \(\omega\) is called \emph{divisible} by another integral function \(\omega'\) if there is a third integral function \(\omega''\) satisfying the condition
\[\omega=\omega'\omega''.\]
It follows at once from this definition:

If \(\omega\) is divisible by \(\omega'\), and \(\omega'\) by \(\omega''\), then \(\omega\) is also divisible by \(\omega''\).

If \(\omega'\) and \(\omega''\) are divisible by \(\omega\), then \(\omega'\pm\omega''\) is also divisible by \(\omega\), and in general: if \(\omega_1\), \(\omega_2\), \(\omega_3\), \(\ldots\) are divisible by \(\omega\) and \(\omega_1'\), \(\omega_2'\), \(\omega_3'\), \(\ldots\) are arbitrary functions in \(\mathfrak{o}\), then \(\omega_1'\omega_1+\omega_2'\omega_2+\omega_3'\omega_3+\cdots\) is also divisible by \(\omega\).

\NFolio{W82}{193}7. If the functions \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) form a basis of \(\Omega\), we can choose (by 3) \(n\) nonzero polynomials in \(z\), \(a_1\), \(a_2\), \(\ldots\) \(a_n\), such that
\[\omega_1=a_1\eta_1, \quad \omega_2=a_2\eta_2, \quad \ldots \quad \omega_n=a_n\eta_n\]
are integral functions, and these too form a basis of \(\Omega\), since
\[\Delta(\omega_1, \omega_2, \ldots \omega_n)=a_1^2a_2^2\ldots a_n^2\Delta(\eta_1, \eta_2, \ldots \eta_n)\]
is nonzero. Thus there are bases of \(\Omega\), \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_n\), that consist entirely of integral functions, and the discriminant of such a basis, since the \(S(\omega_r\omega_s)\) are polynomials in \(z\), is itself a nonzero polynomial in \(z\). Every function of the form
\[\omega=x_1\omega_1+x_2\omega_2+\cdots+x_n\omega_n \tag{2.}\]
in which \(x_1\), \(x_2\), \(\ldots\) \(x_n\) are polynomials in \(z\) then belongs to the system \(\mathfrak{o}\); but it is by no means necessary that, conversely, every function in \(\mathfrak{o}\) be expressible in this form.

Suppose, then, that there are functions in \(\mathfrak{o}\) other than those of the form (2.). It must be possible to choose a linear function \(z-c\) and certain polynomials \(x_1\), \(x_2\), \(\ldots\) \(x_n\), not all divisible by \(z-c\), such that
\[\frac{x_1\omega_1+x_2\omega_2+\cdots+x_n\omega_n}{z-c}\]
is an integral function. The functions \(x_1\), \(x_2\), \(\ldots\) \(x_n\) can now be reduced to their constant remainders \(c_1\), \(c_2\), \(\ldots\) \(c_n\) modulo \(z-c\), which do not all vanish, and from this we see that
\[\omega=\frac{c_1\omega_1+c_2\omega_2+\cdots+c_n\omega_n}{z-c}\]
is also an integral function. If \(c_1\) is nonzero, the \(n\) integral functions
\[\omega \text{ and } \omega_2, \omega_3, \ldots \omega_n\]
also form a basis of \(\Omega\), and at the same time, by \Go{en-W82-s2}{§ 2} (13.),
\[\Delta(\omega, \omega_2, \ldots \omega_n)=\frac{c_1^2}{(z-c)^2}\Delta(\omega_1, \omega_2, \ldots \omega_n),\]
so the degree is lower than that of \(\Delta(\omega_1, \omega_2, \ldots \omega_n)\). Now since both discriminants are polynomials in \(z\), by repeating this procedure we finally arrive at a basis of \(\Omega\) consisting of integral \NFolio{W82}{194}functions, \(\omega_1'\), \(\omega_2'\), \(\ldots\) \(\omega_n'\), whose discriminant cannot be lowered any further in degree and which therefore has the property \emph{that \Sp{every} function \(\omega\) in \(\mathfrak{o}\) is of the form}
\[\omega=x_1\omega_1'+x_2\omega_2'+\cdots+x_n\omega_n'\]
\emph{with polynomials in \(z\) as coefficients. Such a system shall be called a basis of \(\mathfrak{o}\).}

If \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_n\) is a basis of \(\mathfrak{o}\) and
\[\omega_\iota'=x_{\iota,1}\omega_1+x_{\iota,2}\omega_2+\cdots+x_{\iota,n}\omega_n, \quad (\iota=1, 2, \ldots n),\]
then the system \(\omega_1'\), \(\omega_2'\), \(\ldots\) \(\omega_n'\) is also a basis of \(\mathfrak{o}\) if and only if the determinant of the polynomials \(x_{\iota,\iota'}\),
\[X=\sum\pm x_{1,1}x_{2,2}\ldots x_{n,n},\]
is a nonzero \emph{constant}. For suppose this determinant has a linear factor \(z-c\). Then constants \(c_1\), \(c_2\), \(\ldots\) \(c_n\), not all vanishing, can be chosen so that the \(n\) polynomials in \(z\)
\[c_1x_{1,\iota}+c_2x_{2,\iota}+\cdots+c_nx_{n,\iota}\]
are divisible by \(z-c\) (that is, vanish for \(z=c\)); but then
\[\frac{c_1\omega_1'+c_2\omega_2'+\cdots+c_n\omega_n'}{z-c}\]
is an integral function, and hence \(\omega_1'\), \(\omega_2'\), \(\ldots\) \(\omega_n'\) is not a basis of \(\mathfrak{o}\).

Now on the other hand, since
\[\Delta(\omega_1', \omega_2', \ldots \omega_n')=X^2\Delta(\omega_1, \omega_2, \ldots \omega_n),\]
it follows that the discriminant of a basis of \(\mathfrak{o}\) is independent of the choice of this basis apart from a constant factor. We therefore get a completely determined polynomial in \(z\) if, in the discriminant of an arbitrary basis of \(\mathfrak{o}\), we make the coefficient of the highest power of \(z\) \(=1\) by division. \emph{This function shall be called the discriminant of the field \(\Omega\) or of the system \(\mathfrak{o}\) and denoted by \(\Delta(\Omega)\) or \(\Delta(\mathfrak{o})\).}

\Head{\SecMark{W82-s4}{§ 4. Modules of Functions}§ 4.}
\Head{Modules of Functions.}
We now consider systems of functions that we call \emph{modules of functions}, or simply \emph{modules}, and \NFolio{W82}{195}define as follows. \emph{A system of functions (in \(\Omega\)) is called a module if adding or subtracting its functions, or multiplying them by polynomials in \(z\), gives functions of the same system.}

If \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_m\) denote any \(m\) given functions and \(x_1\), \(x_2\), \(\ldots\) \(x_m\) arbitrary polynomials in \(z\), then the collection of all functions of the form
\[\alpha=x_1\alpha_1+x_2\alpha_2+\cdots+x_m\alpha_m\]
forms a module. Such a module shall be called a \emph{finite module} and denoted by
\[\mathfrak{a}=[\alpha_1, \alpha_2, \ldots \alpha_m].\]
The system of functions \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_m\) is called the basis of this module.

We shall call a system of functions \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_m\) \emph{rationally irreducible}, or the functions \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_m\) \emph{rationally independent}, if an equation of the form
\[x_1\alpha_1+x_2\alpha_2+\cdots+x_m\alpha_m=0\]
with rational \(x\) can hold only when \(x_1=0\), \(x_2=0\), \(\ldots\) \(x_m=0\). A system of functions that forms a basis of the field \(\Omega\) is therefore always rationally irreducible, and there is no system of more than \(n\) rationally independent functions in \(\Omega\).

We first prove the theorem:

1. \emph{Every finite module has a rationally irreducible basis.}

Its proof follows directly from the following lemma:

If the polynomials \(y_{1,1}\), \(y_{2,1}\), \(\ldots\) \(y_{m,1}\) have no common divisor, then other polynomials \(y_{1,2}\), \(y_{2,2}\), \(\ldots\) \(y_{m,m}\) can be chosen so that
\[\sum\pm y_{1,1}y_{2,2}\ldots y_{m,m}=1.\]
\Fn{The theorem is true and well known for \(m=2\). Suppose, then, that it has been proved for \(m-1\). If \(\partial\) denotes the greatest common divisor of \(y_{1,1}\), \(y_{2,1}\), \(\ldots\) \(y_{m-1,1}\), we can satisfy the equation
\[\begin{vmatrix} y_{1,1}, & y_{2,1}, & \ldots & y_{m-1,1}\\ y_{1,3}, & y_{2,3}, & \ldots & y_{m-1,3}\\ \hdotsfor{4}\\ y_{1,m}, & y_{2,m}, & \ldots & y_{m-1,m} \end{vmatrix}=\partial,\]
and so if we choose the polynomials \(x\), \(y\) such that
\[xy_{m,1}-y\partial=(-1)^{m-1},\]
it follows that
\[\begin{vmatrix} y_{1,1}, & y_{2,1}, & \ldots & y_{m-1,1}, & y_{m,1}\\ \frac{xy_{1,1}}{\partial}, & \frac{xy_{2,1}}{\partial}, & \ldots & \frac{xy_{m-1,1}}{\partial}, & y\\ y_{1,3}, & y_{2,3}, & \ldots & y_{m-1,3}, & 0\\ \hdotsfor{5}\\ y_{1,m}, & y_{2,m}, & \ldots & y_{m-1,m}, & 0 \end{vmatrix}=1.\]
} \NFolio{W82}{196}Now if the functions \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_m\) satisfy an equation
\[\sum_{1,m}^{\iota}y_{\iota,1}\alpha_\iota=0\]
in which the polynomials \(y_{1,1}\), \(\ldots\) \(y_{m,1}\) can be assumed to have no common divisor, put
\[\begin{array}{rcl} \sum_{1,m}^{\iota}y_{\iota,2}\alpha_\iota&=&\beta_2,\\ \hdotsfor{3}\\ \sum_{1,m}^{\iota}y_{\iota,m}\alpha_\iota&=&\beta_m; \end{array}\]
then the module \([\alpha_1, \alpha_2, \ldots \alpha_m]\) is completely identical to the module \([\beta_2, \beta_3, \ldots \beta_m]\), whose basis contains one fewer function. If the functions \(\beta_\iota\) are not yet rationally independent, we can reduce them further in the same way, and finally, provided the functions \(\alpha_\iota\) do not all vanish (a case we mean to exclude altogether from the concept of a module), we arrive at an irreducible basis. In what follows, by a basis without qualification we shall always mean an irreducible basis.

2. Although, as we have seen, very different irreducible bases can be found for one and the same module, the number of functions in such a basis is always the same, since otherwise the system with more functions could not be rationally irreducible. If, then, \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_m\); \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_m\) are two irreducible bases of the same module \(\mathfrak{a}\), then since both the \(\alpha_k\) and the \(\beta_k\) are contained in \(\mathfrak{a}\), we have
\[\alpha_k=\sum_{1,m}^{\iota}p_k^{(\iota)}\beta_\iota; \quad \beta_k=\sum_{1,m}^{\iota}q_\iota^{(k)}\alpha_\iota,\]
where the coefficients \(p\), \(q\) are polynomials in \(z\). But from this it follows that
\[\sum_{1,m}^{\iota}q_\iota^{(k)}p_\iota^{(h)}=0 \text{ or } 1,\]
\NFolio{W82}{197}according as \(h\) differs from \(k\) or not, and hence
\[\sum\pm p_1^{(1)}p_2^{(2)}\ldots p_m^{(m)}.\sum\pm q_1^{(1)}q_2^{(2)}\ldots q_m^{(m)}=1;\]
and since both determinants are polynomials in \(z\), they must both be \emph{constant}.

3. \emph{Definition.} A module \(\mathfrak{a}\) is called \emph{divisible} by a module \(\mathfrak{b}\), or \(\mathfrak{b}\) a \emph{divisor} of \(\mathfrak{a}\) and \(\mathfrak{a}\) a \emph{multiple} of \(\mathfrak{b}\) (\(\mathfrak{b}\) divides \(\mathfrak{a}\)), if every function in \(\mathfrak{a}\) is also contained in \(\mathfrak{b}\). A module \(\mathfrak{b}\) is called a \emph{proper divisor} of \(\mathfrak{a}\) if \(\mathfrak{a}\) is divisible by \(\mathfrak{b}\) but is not identical to \(\mathfrak{b}\)\Fn{The notion of divisibility of modules is framed in a way that runs counter to the intuition we are used to from numbers, in that the divisor contains a larger collection of functions than the multiple.}.

It follows at once from this definition:

If \(\mathfrak{a}\) is divisible by \(\mathfrak{b}\) and \(\mathfrak{b}\) by \(\mathfrak{c}\), then \(\mathfrak{a}\) is also divisible by \(\mathfrak{c}\).

4. \emph{Definition.} The collection \(\mathfrak{m}\) of all functions contained in both of two modules \(\mathfrak{a}\), \(\mathfrak{b}\), provided it does not consist of the single function “zero,” forms a module (by the general definition). It is called the \emph{least common multiple of \(\mathfrak{a}\) and \(\mathfrak{b}\)}, since every module that is a multiple of both \(\mathfrak{a}\) and \(\mathfrak{b}\) is also a multiple of \(\mathfrak{m}\). Accordingly, the least common multiple of any number of modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) is the collection of all functions contained in all of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\). We can form it by choosing any two of the modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) at a time and replacing them by their least common multiple.

5. \emph{Definition.} If \(\alpha\) is an arbitrary function in \(\mathfrak{a}\) and \(\beta\) an arbitrary function in \(\mathfrak{b}\), the collection of all functions of the form \(\alpha+\beta\) forms a module \(\mathfrak{d}\), which \emph{is called the greatest common divisor of the two modules \(\mathfrak{a}\) and \(\mathfrak{b}\).} If \(\mathfrak{a}\) and \(\mathfrak{b}\) are finite modules, it is itself a finite module. For if
\[\mathfrak{a}=[\alpha_1, \alpha_2, \ldots \alpha_r], \quad \mathfrak{b}=[\beta_1, \beta_2, \ldots \beta_s],\]
then
\[\mathfrak{d}=[\alpha_1, \alpha_2, \ldots \alpha_r, \beta_1, \beta_2, \ldots \beta_s].\]
By the definition of divisibility, \(\mathfrak{d}\) is a divisor of both \(\mathfrak{a}\) and \(\mathfrak{b}\). Conversely, if \(\mathfrak{d}'\) is a divisor of \(\mathfrak{a}\) and of \(\mathfrak{b}\), then the functions \NFolio{W82}{198}\(\alpha\) as well as the functions \(\beta\), and hence also the functions \(\alpha+\beta\), are contained in \(\mathfrak{d}'\); therefore \(\mathfrak{d}\) is divisible by \(\mathfrak{d}'\).

The definition of the greatest common divisor of any number of modules now follows on its own.

6. \emph{Definition.} If \(\mathfrak{a}\) is a module, \(\alpha\) ranges over all functions in \(\mathfrak{a}\), and \(\mu\) is an arbitrary function in \(\Omega\), then by the product \(\mu\mathfrak{a}\) or \(\mathfrak{a}\mu\) we mean the collection of all functions \(\mu\alpha\), which is again a module. If
\[\mathfrak{a}=[\alpha_1, \alpha_2, \ldots \alpha_r]\]
is a finite module, then
\[\mu\mathfrak{a}=[\mu\alpha_1, \mu\alpha_2, \ldots \mu\alpha_r],\]
so this too is a finite module, and \(\mu\mathfrak{a}=\mu\mathfrak{b}\) implies \(\mathfrak{a}=\mathfrak{b}\) if \(\mu\) is nonzero.

7. \emph{Definition.} If \(\mathfrak{a}\), \(\mathfrak{b}\) are two modules and \(\alpha\), \(\beta\) range over all functions in \(\mathfrak{a}\), \(\mathfrak{b}\) respectively, then by the \emph{product}
\[\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}=\mathfrak{c}\]
we mean the collection of all products of a function \(\alpha\) and a function \(\beta\) and all sums of such products, that is, of all functions that can be denoted by the symbol
\[\gamma=\sum\alpha\beta.\]

This system of functions always forms a module, and a finite one if \(\mathfrak{a}\) and \(\mathfrak{b}\) are finite. For if \(\mathfrak{a}\) and \(\mathfrak{b}\) are defined as in 5, the \(r.s\) functions \(\alpha_\iota\beta_\varkappa\) form a basis of \(\mathfrak{c}\), though it may be reducible. A product of any number of modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) is defined in the same way, and for it the fundamental theorem of multiplication holds: the factors can be interchanged. If the individual factors of such a product, \(m\) in number, are all equal and \(=\mathfrak{a}\), the product is denoted by \(\mathfrak{a}^m\), and
\[\mathfrak{a}^{m+m'}=\mathfrak{a}^m\mathfrak{a}^{m'}.\]

In general, a product \(\mathfrak{a}\mathfrak{b}\) is \emph{not} divisible by \(\mathfrak{a}\). The following theorem does hold, however, and its proof follows directly from the definition:

\emph{If \(\mathfrak{a}\) is divisible by \(\mathfrak{a}_1\) and \(\mathfrak{b}\) by \(\mathfrak{b}_1\), then \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{a}_1\mathfrak{b}_1\).}

8. \emph{Definition.} By the quotient \(\frac{\mathfrak{b}}{\mathfrak{a}}\) of two modules \(\mathfrak{a}\), \(\mathfrak{b}\) we mean the collection of all functions \(\gamma\) with the property \NFolio{W82}{199}that \(\gamma\mathfrak{a}\) is divisible by \(\mathfrak{b}\). This quotient, provided it does not consist of the single function “zero,” is a module \(\mathfrak{c}\), as is clear at once from the definition. The product \(\frac{\mathfrak{b}}{\mathfrak{a}}\cdot\mathfrak{a}\) is always divisible by \(\mathfrak{b}\), though not always equal to \(\mathfrak{b}\).

\Head{\SecMark{W82-s5}{§ 5. Congruences}§ 5.}
\Head{Congruences.}
Two functions \(\alpha\), \(\beta\) are called \emph{congruent} modulo \(\mathfrak{a}\),
\[\alpha\equiv\beta\Mod{\mathfrak{a}},\]
if the difference of the two functions, \(\alpha-\beta\), is contained in the module \(\mathfrak{a}\).

The following theorems follow directly from this definition:

1. If \(\alpha\equiv\beta\), \(\beta\equiv\gamma\Mod{\mathfrak{a}}\), then \(\alpha\equiv\gamma\Mod{\mathfrak{a}}\).

2. If \(\mathfrak{d}\) is any divisor of \(\mathfrak{a}\), then \(\alpha\equiv\beta\Mod{\mathfrak{a}}\) implies that \(\alpha\equiv\beta\Mod{\mathfrak{d}}\) as well.

3. If \(\alpha\equiv\beta\Mod{\mathfrak{a}}\) and \(\mu\) is an arbitrary function in \(\Omega\), then \(\mu\alpha\equiv\mu\beta\Mod{\mu\mathfrak{a}}\), and conversely the latter congruence implies the former if \(\mu\) is nonzero.

4. If \(\alpha\equiv\beta\), \(\alpha_1\equiv\beta_1\Mod{\mathfrak{a}}\), then also \(\alpha\pm\alpha_1\equiv\beta\pm\beta_1\Mod{\mathfrak{a}}\).

If \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_m\) are any given functions in \(\Omega\) and \(c_1\), \(c_2\), \(\ldots\) \(c_m\) are \emph{arbitrary constants}, the collection of all functions of the form
\[c_1\lambda_1+c_2\lambda_2+\cdots+c_m\lambda_m\]
is called a \emph{family} and denoted by \((\lambda_1, \lambda_2, \ldots \lambda_m)\). The system of functions \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_m\) is called \emph{the basis of the family.} The functions \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_m\) are called \emph{linearly independent}, or their system \emph{linearly irreducible}, if an equation (identity) of the form
\[c_1\lambda_1+c_2\lambda_2+\cdots+c_m\lambda_m=0\]
can hold only if the constant coefficients \(c_1\), \(c_2\), \(\ldots\) \(c_m\) all vanish.

It follows that \emph{every family has a linearly irreducible basis.} For if \(c_1\lambda_1+c_2\lambda_2+\cdots+c_m\lambda_m=0\) and \(c_1\) is nonzero, then the family \((\lambda_1, \lambda_2, \ldots \lambda_m)\) is identical to the family \((\lambda_2, \lambda_3, \ldots \lambda_m)\), whose basis contains one fewer function. If this basis is not yet linearly irreducible, we can go on in the same way. Here too, in \NFolio{W82}{200}what follows, a basis without qualification shall mean an irreducible basis. The number of functions in an irreducible basis of a family is always the same and is called the \emph{dimension} of the family. If \(m\) is its dimension, the family is also called \emph{\(m\)-fold.} Any \(m\) functions of such a family form an irreducible basis of it if and only if they are linearly independent.

The functions \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_m\) are called \emph{linearly independent with respect to the module} \(\mathfrak{a}\) if a congruence of the form
\[c_1\lambda_1+c_2\lambda_2+\cdots+c_m\lambda_m\equiv 0\Mod{\mathfrak{a}}\]
holds only when the constant coefficients \(c_1\), \(c_2\), \(\ldots\) \(c_m\) all vanish. In that case any two sums of the form \(\sum c_\iota\lambda_\iota\) with different values of the constant coefficients \(c_\iota\) are always incongruent modulo \(\mathfrak{a}\).

Now let \(\mathfrak{a}\) and \(\mathfrak{b}\) be two modules, and suppose \emph{first} that there can be only finitely many functions \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_m\) in \(\mathfrak{b}\) that are linearly independent modulo \(\mathfrak{a}\). Every function \(\beta\) in \(\mathfrak{b}\) then satisfies one and only one congruence of the form
\[\beta\equiv c_1\lambda_1+c_2\lambda_2+\cdots+c_m\lambda_m\Mod{\mathfrak{a}}\]
with constant coefficients \(c_1\), \(c_2\), \(\ldots\) \(c_m\). The family \((\lambda_1, \lambda_2, \ldots \lambda_m)\) can therefore be called a \emph{complete system of residues of the module \(\mathfrak{b}\) modulo the module \(\mathfrak{a}\)}, and \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_m\) a \emph{basis} of it, and in symbols we can write
\[\mathfrak{b}\equiv(\lambda_1, \lambda_2, \ldots \lambda_m)\Mod{\mathfrak{a}}.\]

If we choose any system of \(m\) functions \(\lambda_1'\), \(\lambda_2'\), \(\ldots\) \(\lambda_m'\) in \(\mathfrak{b}\), then \(m\) congruences
\[\lambda_h'\equiv\sum^{\iota}k_{h,\iota}\lambda_\iota\Mod{\mathfrak{a}}\]
hold with constant \(k_{h,\iota}\), and this system forms a basis of a complete system of residues of \(\mathfrak{b}\) modulo \(\mathfrak{a}\) if and only if the determinant
\[\sum\pm k_{1,1}k_{2,2}\ldots k_{m,m}\]
is nonzero.

\Head{\SecMark{W82-s6}{§ 6. Norm of a Module with Respect to Another}§ 6.}
\Head{Norm of a Module with Respect to Another.}
If \((\lambda_1, \lambda_2, \ldots \lambda_m)\) is an arbitrary complete system of residues of a module \(\mathfrak{b}\) with respect to another module \(\mathfrak{a}\), then, since \(z\mathfrak{b}\) is \NFolio{W82}{201}divisible by \(\mathfrak{b}\), there is a uniquely determined system of \(m^2\) constants \(c_{h,k}\) that satisfy the congruences
\[\left.\begin{array}{rcl} z\lambda_1&\equiv&c_{1,1}\lambda_1+c_{2,1}\lambda_2+\cdots+c_{m,1}\lambda_m\\ z\lambda_2&\equiv&c_{1,2}\lambda_1+c_{2,2}\lambda_2+\cdots+c_{m,2}\lambda_m\\ \hdotsfor{3}\\ z\lambda_m&\equiv&c_{1,m}\lambda_1+c_{2,m}\lambda_2+\cdots+c_{m,m}\lambda_m \end{array}\right\}\Mod{\mathfrak{a}}.\]
Solving this system shows that every function \(\lambda_\iota\), and hence every function \(\beta\) of the module \(\mathfrak{b}\), becomes a function of the module \(\mathfrak{a}\) when multiplied by the \(m\)th-degree polynomial in \(z\)
\[(\mathfrak{b}, \mathfrak{a})=(-1)^m\begin{vmatrix} c_{1,1}-z, & c_{2,1}, & \ldots & c_{m,1}\\ c_{1,2}, & c_{2,2}-z, & \ldots & c_{m,2}\\ \hdotsfor{4}\\ c_{1,m}, & c_{2,m}, & \ldots & c_{m,m}-z \end{vmatrix}.\]
This function \((\mathfrak{b}, \mathfrak{a})\), as follows easily from the multiplication theorem for determinants, is independent of the choice of the basis \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_m\) and thus depends only on the two modules \(\mathfrak{a}\), \(\mathfrak{b}\). It shall be called the \emph{norm of \(\mathfrak{a}\) with respect to \(\mathfrak{b}\)}.

If every function in \(\mathfrak{b}\) is also contained in \(\mathfrak{a}\), so that \(\mathfrak{b}\) is divisible by \(\mathfrak{a}\), then \(m=0\) and we put \((\mathfrak{b}, \mathfrak{a})=1\). If, on the other hand, contrary to what was assumed above, the number of functions in \(\mathfrak{b}\) that are linearly independent with respect to \(\mathfrak{a}\) is \emph{not} finite, we set \((\mathfrak{b}, \mathfrak{a})=0\).

1. If \(\mathfrak{m}\) is the least common multiple and \(\mathfrak{d}\) the greatest common divisor of \(\mathfrak{a}\) and \(\mathfrak{b}\), then any congruence between functions of the module \(\mathfrak{b}\) with respect to the module \(\mathfrak{a}\) is entirely equivalent to the congruence of the same functions modulo \(\mathfrak{m}\); on the other hand, every function in \(\mathfrak{b}\) is congruent to a function in \(\mathfrak{d}\), and conversely every function in \(\mathfrak{d}\) to a function in \(\mathfrak{b}\), modulo \(\mathfrak{a}\). From these remarks follows at once the important theorem:
\[(\mathfrak{b}, \mathfrak{a})=(\mathfrak{b}, \mathfrak{m})=(\mathfrak{d}, \mathfrak{a}),\]
which still holds if \((\mathfrak{b}, \mathfrak{a})=0\).

2. \emph{If the module \(\mathfrak{a}\) is divisible by the module \(\mathfrak{b}\), and the latter by a third module \(\mathfrak{c}\), then}
\[(\mathfrak{c}, \mathfrak{a})=(\mathfrak{c}, \mathfrak{b})(\mathfrak{b}, \mathfrak{a}).\]
The theorem is clearly true if either of the two norms \((\mathfrak{c}, \mathfrak{b})\), \((\mathfrak{b}, \mathfrak{a})\) \NFolio{W82}{202}vanishes. If this is not the case and
\[\begin{aligned} \mathfrak{c}&\equiv(\varrho_1, \varrho_2, \ldots \varrho_r)\Mod{\mathfrak{b}},\\ \mathfrak{b}&\equiv(\lambda_1, \lambda_2, \ldots \lambda_s)\Mod{\mathfrak{a}}, \end{aligned}\]
then the functions \(\varrho_1\), \(\varrho_2\), \(\ldots\) \(\varrho_r\), \(\lambda_1\), \(\lambda_2\), \(\ldots\) \(\lambda_s\) taken together are linearly independent modulo \(\mathfrak{a}\); for if
\[\sum^{\iota}c_\iota\varrho_\iota+\sum^{\iota}c_\iota'\lambda_\iota\equiv 0\Mod{\mathfrak{a}},\]
then, since \(\mathfrak{a}\) is divisible by \(\mathfrak{b}\) and the functions \(\lambda_\iota\) are contained in \(\mathfrak{b}\), it follows that
\[\begin{aligned} \sum^{\iota}c_\iota\varrho_\iota&\equiv 0\Mod{\mathfrak{b}}, \text{ hence } c_\iota=0,\\ \sum^{\iota}c_\iota'\lambda_\iota&\equiv 0\Mod{\mathfrak{a}}, \text{ hence } c_\iota'=0. \end{aligned}\]
Further, since every function \(\gamma\) in \(\mathfrak{c}\) satisfies a congruence of the form
\[\gamma\equiv\sum c_\iota\varrho_\iota+\sum c_\iota'\lambda_\iota\Mod{\mathfrak{a}},\]
the \((r+s)\)-fold family \((\varrho_1,\penalty300  \varrho_2,\penalty300  \ldots \varrho_r,\penalty300  \lambda_1,\penalty300  \lambda_2,\penalty300  \ldots \lambda_s)\) is a complete system of residues of \(\mathfrak{c}\) modulo \(\mathfrak{a}\), or
\[\mathfrak{c}\equiv(\varrho_1, \varrho_2, \ldots \varrho_r, \lambda_1, \lambda_2, \ldots \lambda_s)\Mod{\mathfrak{a}}.\]
So if
\[\begin{array}{rcl} z\varrho_1&=&e_{1,1}\varrho_1+\cdots+e_{r,1}\varrho_r+\beta_1\\ \hdotsfor{3}\\ z\varrho_r&=&e_{1,r}\varrho_1+\cdots+e_{r,r}\varrho_r+\beta_r, \end{array}\]
where the \(e_{\iota,\varkappa}\) are constants and the \(\beta_\iota\) functions in \(\mathfrak{b}\), so that
\[(\mathfrak{c}, \mathfrak{b})=(-1)^r\begin{vmatrix} e_{1,1}-z, & \ldots & e_{r,1}\\ \hdotsfor{3}\\ e_{1,r}, & \ldots & e_{r,r}-z \end{vmatrix},\]
and if further
\[\left.\begin{array}{rcl} \beta_1&\equiv&h_{1,1}\lambda_1+\cdots+h_{s,1}\lambda_s\\ \hdotsfor{3}\\ \beta_r&\equiv&h_{1,r}\lambda_1+\cdots+h_{s,r}\lambda_s\\ z\lambda_1&\equiv&c_{1,1}\lambda_1+\cdots+c_{s,1}\lambda_s\\ \hdotsfor{3}\\ z\lambda_s&\equiv&c_{1,s}\lambda_1+\cdots+c_{s,s}\lambda_s \end{array}\right\}\Mod{\mathfrak{a}}\]
with constant coefficients \(h_{\iota,\varkappa}\), \(c_{\iota,\varkappa}\), so that
\[(\mathfrak{b}, \mathfrak{a})=(-1)^s\begin{vmatrix} c_{1,1}-z, & \ldots & c_{s,1}\\ \hdotsfor{3}\\ c_{1,s}, & \ldots & c_{s,s}-z \end{vmatrix},\]
\NFolio{W82}{203}it follows that
\[\left.\begin{array}{rcll} z\varrho_1&\equiv&e_{1,1}\varrho_1+\cdots+e_{r,1}\varrho_r&+h_{1,1}\lambda_1+\cdots+h_{s,1}\lambda_s\\ \hdotsfor{4}\\ z\varrho_r&\equiv&e_{1,r}\varrho_1+\cdots+e_{r,r}\varrho_r&+h_{1,r}\lambda_1+\cdots+h_{s,r}\lambda_s\\ z\lambda_1&\equiv&&c_{1,1}\lambda_1+\cdots+c_{s,1}\lambda_s\\ \hdotsfor{4}\\ z\lambda_s&\equiv&&c_{1,s}\lambda_1+\cdots+c_{s,s}\lambda_s \end{array}\right\}\Mod{\mathfrak{a}},\]
and from this that
\[(\mathfrak{c}, \mathfrak{a})=(-1)^{r+s}\begin{vmatrix} e_{1,1}-z, & \ldots & e_{r,1}, & h_{1,1}, & \ldots & h_{s,1}\\ \hdotsfor{6}\\ e_{1,r}, & \ldots & e_{r,r}-z, & h_{1,r}, & \ldots & h_{s,r}\\ 0 & \ldots & 0 & c_{1,1}-z, & \ldots & c_{s,1}\\ \hdotsfor{6}\\ 0 & \ldots & 0 & c_{1,s}, & \ldots & c_{s,s}-z \end{vmatrix}=(\mathfrak{c}, \mathfrak{b})(\mathfrak{b}, \mathfrak{a}).\]

3. If the basis functions \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_s\) of a finite module \(\mathfrak{b}=[\beta_1, \beta_2, \ldots \beta_s]\) can be turned into functions of a module \(\mathfrak{a}\) by multiplying them by nonzero polynomials in \(z\), then the norm of \(\mathfrak{a}\) with respect to \(\mathfrak{b}\), \((\mathfrak{b}, \mathfrak{a})\), is nonzero. At the same time, the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{b}\) is a finite module \(\mathfrak{m}\) for which an irreducible basis can be taken in the form
\[\begin{array}{rcl} \mu_1&=&a_{1,1}\beta_1,\\ \mu_2&=&a_{1,2}\beta_1+a_{2,2}\beta_2,\\ \hdotsfor{3}\\ \mu_s&=&a_{1,s}\beta_1+a_{2,s}\beta_2+\cdots+a_{s,s}\beta_s, \end{array}\]
where the coefficients \(a_{\iota,\varkappa}\) are polynomials in \(z\), and in such a way that
\[(\mathfrak{b}, \mathfrak{a})=a_{1,1}a_{2,2}\ldots a_{s,s}.\]

To prove this important theorem, let \(\mathfrak{a}_1\) be the greatest common divisor of \(\mathfrak{a}\) and \([\beta_1]\), \(\mathfrak{a}_2\) that of \(\mathfrak{a}_1\) and \([\beta_2]\), and so on, so that \(\mathfrak{a}_r\) is the collection of all functions of the form
\[\alpha_r=\alpha+y_1\beta_1+\cdots+y_r\beta_r,\]
where \(\alpha\) is a function in \(\mathfrak{a}\) and \(y_1\), \(\ldots\) \(y_r\) are polynomials in \(z\). Then \(\mathfrak{a}_s\) is the greatest common divisor of \(\mathfrak{a}\) and \(\mathfrak{b}\). Now since each module \(\mathfrak{a}_r\) is divisible by the next, \(\mathfrak{a}_{r+1}\), it follows from \NFolio{W82}{204}1 and 2 that
\[(\mathfrak{b}, \mathfrak{a})=(\mathfrak{a}_s, \mathfrak{a})=(\mathfrak{a}_s, \mathfrak{a}_{s-1})(\mathfrak{a}_{s-1}, \mathfrak{a}_{s-2})\ldots(\mathfrak{a}_1, \mathfrak{a}),\]
and so all that remains is to determine \((\mathfrak{a}_r, \mathfrak{a}_{r-1})\). But
\[\alpha_r=\alpha_{r-1}+y_r\beta_r\equiv y_r\beta_r\Mod{\mathfrak{a}_{r-1}},\]
and by hypothesis there is a nonzero polynomial \(x_r\) in \(z\) for which
\[x_r\beta_r\equiv 0\Mod{\mathfrak{a}},\]
and hence also
\[x_r\beta_r\equiv 0\Mod{\mathfrak{a}_{r-1}}.\]
Now let \(a_{r,r}\) be a function of the lowest possible degree \(m_r\) among the functions \(x_r\) satisfying this last congruence, chosen at the same time so that the coefficient of the highest power of \(z=1\). Then all other functions \(x_r\) satisfying this congruence are divisible by \(a_{r,r}\), since for an arbitrary polynomial \(q\) we have
\[(x_r-qa_{r,r})\beta_r\equiv 0\Mod{\mathfrak{a}_{r-1}},\]
and if \(x_r\) is not divisible by \(a_{r,r}\), we can choose \(q\) so that \(x_r-qa_{r,r}\) is of lower degree than \(a_{r,r}\), contrary to the assumption.

So if we put
\[y_r=qa_{r,r}+b_{r,r}\]
and choose \(q\) so that the degree of \(b_{r,r}\) is less than \(m_r\), it follows that
\[\alpha_r\equiv b_{r,r}\beta_r\Mod{\mathfrak{a}_{r-1}},\]
and from this that
\[\mathfrak{a}_r\equiv(\beta_r, z\beta_r, \ldots z^{m_r-1}\beta_r)\Mod{\mathfrak{a}_{r-1}}.\]
If, then, we put for the moment
\[\begin{aligned} a_{r,r}&=c_0+c_1z+\cdots+c_{m_r-1}z^{m_r-1}+z^{m_r},\\ \lambda_k&=z^{k-1}\beta_r, \end{aligned}\]
it follows that
\[\begin{gathered} z\lambda_1=\lambda_2, \quad z\lambda_2=\lambda_3, \quad \ldots\\ z\lambda_{m_r}\equiv-c_0\lambda_1-c_1\lambda_2-\cdots-c_{m_r-1}\lambda_{m_r}\Mod{\mathfrak{a}_{r-1}},\end{gathered}\]
and hence that
\[(\mathfrak{a}_r, \mathfrak{a}_{r-1})=(-1)^{m_r}\begin{vmatrix} -z, & 1, & 0, & \ldots & 0\\ 0, & -z, & 1, & \ldots & 0\\ \hdotsfor{5}\\ 0, & 0, & 0, & \ldots & 1\\ -c_0, & -c_1, & -c_2, & \ldots & -c_{m_r-1}-z \end{vmatrix}=a_{r,r}.\]
\NFolio{W82}{205}From this it follows, just as in 2, that the system of functions
\[\begin{array}{llll} \beta_1, & z\beta_1, & \ldots & z^{m_1-1}\beta_1,\\ \beta_2, & z\beta_2, & \ldots & z^{m_2-1}\beta_2,\\ \hdotsfor{4}\\ \beta_s, & z\beta_s, & \ldots & z^{m_s-1}\beta_s \end{array}\]
forms a basis of a complete system of residues of \(\mathfrak{b}\) modulo \(\mathfrak{a}\), and that
\[(\mathfrak{b}, \mathfrak{a})=a_{1,1}a_{2,2}\ldots a_{s,s}\]
is of degree
\[m=m_1+m_2+\cdots+m_s.\]

Now since \(a_{r,r}\beta_r\equiv 0\Mod{\mathfrak{a}_{r-1}}\), we can choose a function \(\mu_r\) in \(\mathfrak{a}\) and polynomials \(a_{k,r}\) so that
\[\mu_r=a_{1,r}\beta_1+a_{2,r}\beta_2+\cdots+a_{r,r}\beta_r.\]
The functions
\[\begin{array}{rcl} \mu_1&=&a_{1,1}\beta_1,\\ \mu_2&=&a_{1,2}\beta_1+a_{2,2}\beta_2,\\ \hdotsfor{3}\\ \mu_s&=&a_{1,s}\beta_1+a_{2,s}\beta_2+\cdots+a_{s,s}\beta_s\end{array}\]
found in this way are rationally independent, since none of the functions \(a_{1,1}\), \(\ldots\) \(a_{s,s}\) vanishes, and they are all contained in both \(\mathfrak{a}\) and \(\mathfrak{b}\), and hence also in the least common multiple \(\mathfrak{m}\) of these two modules. It remains to show that they form a basis of \(\mathfrak{m}\).

Let \(\mathfrak{m}_r\) be the least common multiple of \(\mathfrak{a}\) and \([\beta_1, \beta_2, \ldots \beta_r]\), with \(\mathfrak{m}_s=\mathfrak{m}\), so that each of the modules \(\mathfrak{m}_1\), \(\mathfrak{m}_2\), \(\ldots\) \(\mathfrak{m}_s\) is divisible by all those that follow it, and hence also by \(\mathfrak{m}\); and let
\[\nu_r=z_1\beta_1+z_2\beta_2+\cdots+z_r\beta_r\]
be a function in \(\mathfrak{m}_r\), and hence also in \(\mathfrak{a}\).

It follows that
\[z_r\beta_r\equiv 0\Mod{\mathfrak{a}_{r-1}},\]
and hence
\[z_r=x_ra_{r,r},\]
where \(x_r\) is a polynomial. Therefore
\[\nu_r-x_r\mu_r\equiv 0\Mod{\mathfrak{m}_{r-1}}, \quad \nu_1-x_1\mu_1=0,\]
from which it follows that
\[\nu_r=x_1\mu_1+x_2\mu_2+\cdots+x_r\mu_r,\]
\NFolio{W82}{206}and hence
\[\begin{aligned} \mathfrak{m}_r&=[\mu_1, \mu_2, \ldots \mu_r],\\ \mathfrak{m}&=[\mu_1, \mu_2, \ldots \mu_s], \end{aligned}\]
which was to be proved.

It follows that an irreducible basis of the module \(\mathfrak{m}\) contains exactly as many functions as an irreducible basis of \(\mathfrak{b}\). If we choose another basis \(\mu_1'\), \(\mu_2'\), \(\ldots\) \(\mu_s'\) instead of the basis \(\mu_1\), \(\mu_2\), \(\ldots\) \(\mu_s\), then \(\mu_1'\), \(\mu_2'\), \(\ldots\) \(\mu_s'\) can be expressed in the form
\[\mu_k'=a_{1,k}'\beta_1+a_{2,k}'\beta_2+\cdots+a_{s,k}'\beta_s\]
with polynomial coefficients \(a_{\iota,k}'\), and by \Go{en-W82-s4}{§ 4}, 2,
\[(\mathfrak{b}, \mathfrak{a})=\text{const.}\sum\pm a_{1,1}'a_{2,2}'\ldots a_{s,s}'.\]

4. If in particular we assume that \(\mathfrak{a}\) too is a finite module with an irreducible basis of as many functions as \(\mathfrak{b}\), and that \(\mathfrak{a}\) is also divisible by \(\mathfrak{b}\), then, if
\[\mathfrak{a}=[\alpha_1, \alpha_2, \ldots \alpha_s],\]
polynomials \(b_{\iota,k}\) in \(z\) can be chosen so that
\[\alpha_k=b_{1,k}\beta_1+b_{2,k}\beta_2+\cdots+b_{s,k}\beta_s,\]
and the hypothesis in 3 that the functions \(\beta_\iota\) can be turned into functions of the module \(\mathfrak{a}\) by multiplying them by polynomials in \(z\) is satisfied, as we see by solving this system of equations. Here \(\mathfrak{a}\) itself is also the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{b}\), and from this it follows that
\[(\mathfrak{b}, \mathfrak{a})=\text{const.}\sum\pm b_{1,1}b_{2,2}\ldots b_{s,s}.\]

5. If \(\mathfrak{m}\) is the least common multiple of two modules \(\mathfrak{a}\), \(\mathfrak{b}\) and \(\nu\) an arbitrary function in \(\Omega\), then, as follows without difficulty from the definition, \(\nu\mathfrak{m}\) is the least common multiple of \(\nu\mathfrak{a}\) and \(\nu\mathfrak{b}\). If \((\mathfrak{b}, \mathfrak{a})=0\), then also \((\nu\mathfrak{b}, \nu\mathfrak{a})=0\). But if \((\mathfrak{b}, \mathfrak{a})\) and \(\nu\) are nonzero, then
\[(\nu\mathfrak{b}, \nu\mathfrak{a})=(\mathfrak{b}, \mathfrak{a})\]
follows if in 3 we replace the basis functions \(\mu_\iota\), \(\beta_\iota\) of \(\mathfrak{m}\) and \(\mathfrak{b}\) by \(\nu\mu_\iota\), \(\nu\beta_\iota\).

\Head{\SecMark{W82-s7}{§ 7. Ideals in o}§ 7.}
\Head{Ideals in \(\mathfrak{o}\).}
A system \(\mathfrak{a}\) of \emph{integral} functions of \(z\) in the field \(\Omega\) is called an \emph{ideal} if it satisfies the following two conditions:

\NFolio{W82}{207}I. The sum and the difference of any two functions in \(\mathfrak{a}\) are again functions in \(\mathfrak{a}\).

II. The product of any function in \(\mathfrak{a}\) with any function in \(\mathfrak{o}\) (\Go{en-W82-s3}{§ 3}) is again a function in \(\mathfrak{a}\).

Thus every ideal is also a module, and all the concepts and notation defined for modules can be applied to ideals.

The module \(\mathfrak{o}\) (the system of all integral functions of \(z\)) is itself an ideal, and \emph{every ideal is divisible by \(\mathfrak{o}\).} Likewise, if \(\mu\) denotes an arbitrary nonzero function in \(\mathfrak{o}\), the module \(\mathfrak{o}\mu\) (the system of all integral functions divisible by \(\mu\)) is an ideal. Such an ideal shall be called a \emph{principal ideal}. If \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_n\) is a basis of \(\mathfrak{o}\), then
\[\mathfrak{o}\mu=[\omega_1\mu, \omega_2\mu, \ldots \omega_n\mu],\]
and \(\mathfrak{o}\mu\) is the least common multiple of \(\mathfrak{o}\) and \(\mathfrak{o}\mu\). Thus by \Go{en-W82-s6}{§ 6}, 4, and by the definition (4.) in \Go{en-W82-s2}{§ 2},
\[(\mathfrak{o}, \mathfrak{o}\mu)=\text{const.}N(\mu),\tag{1.}\]
and is therefore nonzero.

If \(\mathfrak{a}\) is any ideal and \(\alpha\) an arbitrary function in \(\mathfrak{a}\), then (by II) the principal ideal \(\mathfrak{o}\alpha\) is divisible by \(\mathfrak{a}\), and hence by \Go{en-W82-s6}{§ 6}, 2,
\[(\mathfrak{o}, \mathfrak{o}\alpha)=(\mathfrak{o}, \mathfrak{a})(\mathfrak{a}, \mathfrak{o}\alpha), \tag{2.}\]
so \((\mathfrak{o}, \mathfrak{a})\) too is nonzero. Now since \(\mathfrak{a}\) is again the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\), by \Go{en-W82-s6}{§ 6}, 3, \(\mathfrak{a}\) has an irreducible basis consisting of \(n\) integral functions \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\), which consequently also form a basis of the field \(\Omega\).

The norm of \(\mathfrak{a}\) with respect to \(\mathfrak{o}\), that is, the polynomial \((\mathfrak{o}, \mathfrak{a})\) in \(z\), shall be called the \emph{norm of the ideal} \(\mathfrak{a}\) and denoted by \(N(\mathfrak{a})\). The degree of this polynomial is also called the \emph{degree of the ideal} \(\mathfrak{a}\).

If
\[\mathfrak{a}=[\alpha_1, \alpha_2, \ldots \alpha_n], \quad \mathfrak{o}=[\omega_1, \omega_2, \ldots \omega_n]\]
and
\[\begin{array}{rcl} \alpha_1&=&a_{1,1}\omega_1+a_{2,1}\omega_2+\cdots+a_{n,1}\omega_n,\\ \alpha_2&=&a_{1,2}\omega_1+a_{2,2}\omega_2+\cdots+a_{n,2}\omega_n,\\ \hdotsfor{3}\\ \alpha_n&=&a_{1,n}\omega_1+a_{2,n}\omega_2+\cdots+a_{n,n}\omega_n\end{array}\]
\NFolio{W82}{208}with polynomial coefficients \(a_{\iota,\varkappa}\), then it follows from \Go{en-W82-s6}{§ 6}, 4, that
\[N(\mathfrak{a})=\text{const.}\sum\pm a_{1,1}a_{2,2}\ldots a_{n,n}. \tag{3.}\]
Multiplication by \(N(\mathfrak{a})\) turns every function in \(\mathfrak{o}\) into a function of the ideal \(\mathfrak{a}\), and this holds for the function “\(1\)” as well; so \(N(\mathfrak{a})\) is always a function in \(\mathfrak{a}\).

The norm of the ideal \(\mathfrak{o}\) is \(1\), and conversely \(\mathfrak{o}\) is the only ideal with this property. Also, \(\mathfrak{o}\) is the only ideal that contains the function “\(1\)” (or a constant).

If \(\alpha\) is a function in \(\mathfrak{a}\), it follows from (1.), (2.), (3.) that
\[N(\alpha)=\text{const.}N(\mathfrak{a})(\mathfrak{a}, \mathfrak{o}\alpha), \tag{4.}\]
that is, the norm of every function contained in \(\mathfrak{a}\) is divisible by the norm of \(\mathfrak{a}\).

The following theorem holds for congruences with an ideal as modulus and marks an essential distinction between ideals and modules in general.

If \(\mu\), \(\mu_1\), \(\nu\), \(\nu_1\) are functions in \(\mathfrak{o}\) satisfying the congruences
\[\mu\equiv\mu_1, \quad \nu\equiv\nu_1\Mod{\mathfrak{a}},\]
then also
\[\mu\nu\equiv\mu_1\nu_1\Mod{\mathfrak{a}}.\]

\Head{\SecMark{W82-s8}{§ 8. Multiplication and Division of Ideals}§ 8.}
\Head{Multiplication and Division of Ideals.}
From the basic properties I and II of ideals and the definitions in \Go{en-W82-s4}{§ 4}, we have first:

1. The least common multiple, the greatest common divisor, and the product of two (and hence also of any number of) ideals are themselves ideals. Likewise, if \(\nu\) is a function in \(\mathfrak{o}\) and \(\mathfrak{a}\) an ideal, the product \(\mathfrak{a}\nu\) is an ideal.

2. A product of several ideals is divisible by each of its factors, and for every ideal \(\mathfrak{a}\) we have
\[\mathfrak{a}\mathfrak{o}=\mathfrak{a};\]
for by I and II every function in \(\mathfrak{a}\mathfrak{o}\) is also a function in \(\mathfrak{a}\), and conversely, since \(\mathfrak{o}\) contains the function “\(1\),” every function in \(\mathfrak{a}\) is also a function in \(\mathfrak{a}\mathfrak{o}\).

\NFolio{W82}{209}3. A principal ideal \(\mathfrak{o}\mu\) is divisible by a principal ideal \(\mathfrak{o}\nu\) if and only if the integral function \(\mu\) is divisible by the integral function \(\nu\).

We add the following definitions:

4. \emph{Definition.} A function \(\alpha\) in \(\mathfrak{o}\) shall be called \emph{divisible} by the ideal \(\mathfrak{a}\) if the principal ideal \(\mathfrak{o}\alpha\) is divisible by \(\mathfrak{a}\), or, what amounts to the same thing, if \(\alpha\) is a function in \(\mathfrak{a}\).

5. \emph{Definition.} Two ideals \(\mathfrak{a}\), \(\mathfrak{b}\) are called \emph{relatively prime} if their greatest common divisor is \(\mathfrak{o}\). The necessary and sufficient condition for this is that there be a function \(\alpha\) in \(\mathfrak{a}\) and a function \(\beta\) in \(\mathfrak{b}\) such that
\[\alpha+\beta=1,\]
or, in other words, that there be a function in \(\mathfrak{a}\) satisfying the congruence \(\alpha\equiv 1\Mod{\mathfrak{b}}\) or a function in \(\mathfrak{b}\) satisfying the congruence \(\beta\equiv 1\Mod{\mathfrak{a}}\).

6. \emph{Definition.} An ideal \(\mathfrak{p}\) different from \(\mathfrak{o}\) is called a \emph{prime ideal} if no ideal other than \(\mathfrak{p}\) and \(\mathfrak{o}\) divides \(\mathfrak{p}\).

These definitions now give the following theorems on the divisibility of ideals.

7. If \(\mathfrak{a}\), \(\mathfrak{b}\) are two ideals with least common multiple \(\mathfrak{m}\) and greatest common divisor \(\mathfrak{d}\), it follows from \Go{en-W82-s6}{§ 6}, 1 and 2, that
\[\begin{aligned} N(\mathfrak{m})&=N(\mathfrak{b})(\mathfrak{b}, \mathfrak{m})=N(\mathfrak{b})(\mathfrak{b}, \mathfrak{a}),\\ N(\mathfrak{a})&=N(\mathfrak{d})(\mathfrak{d}, \mathfrak{a})=N(\mathfrak{d})(\mathfrak{b}, \mathfrak{a}), \end{aligned}\]
so \((\mathfrak{b}, \mathfrak{a})\) is nonzero and
\[N(\mathfrak{a})N(\mathfrak{b})=N(\mathfrak{m})N(\mathfrak{d}).\]

8. If the ideal \(\mathfrak{a}\) is divisible by the ideal \(\mathfrak{b}\), then by \Go{en-W82-s6}{§ 6}, 2,
\[N(\mathfrak{a})=(\mathfrak{b}, \mathfrak{a})N(\mathfrak{b}),\]
so \(N(\mathfrak{a})\) is divisible by \(N(\mathfrak{b})\).

If in particular \((\mathfrak{b}, \mathfrak{a})=1\), then \(\mathfrak{b}\) is also divisible by \(\mathfrak{a}\), and we have the following:

9. If \(\mathfrak{a}\) is divisible by \(\mathfrak{b}\) and at the same time \(N(\mathfrak{a})=N(\mathfrak{b})\), then \(\mathfrak{a}=\mathfrak{b}\), that is, the two ideals are identical.

10. If \(\mathfrak{a}\) is divisible by \(\mathfrak{a}_1\) and \(\mathfrak{b}\) by \(\mathfrak{b}_1\), then \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{a}_1\mathfrak{b}_1\) (\Go{en-W82-s4}{§ 4}, 7).

\NFolio{W82}{210}11. If an ideal \(\mathfrak{a}\) is divisible by a principal ideal \(\mathfrak{o}\mu\), then all functions in \(\mathfrak{a}\) are of the form \(\beta\mu\), and the collection of functions \(\beta\) is again an ideal \(\mathfrak{b}\), so we can put
\[\mathfrak{a}=\mu\mathfrak{b}.\]

12. If \(\mu\) is an arbitrary nonzero function in \(\mathfrak{o}\) and the ideal \(\mathfrak{a}\mu\) is divisible by the ideal \(\mathfrak{b}\mu\), then \(\mathfrak{a}\) is divisible by \(\mathfrak{b}\), and \(\mathfrak{a}\mu=\mathfrak{b}\mu\) implies \(\mathfrak{a}=\mathfrak{b}\).

13. The least common multiple of two ideals \(\mathfrak{a}\), \(\mathfrak{o}\nu\), one of which is a principal ideal, has by 11 the form \(\mathfrak{r}\nu\), where \(\mathfrak{r}\) is an ideal. Since, on the other hand, \(\mathfrak{a}\nu\) is a common multiple of \(\mathfrak{a}\) and \(\mathfrak{o}\nu\), and so is divisible by \(\mathfrak{r}\nu\), it follows by 12 that \(\mathfrak{r}\) is a divisor of \(\mathfrak{a}\).

14. If \(\mathfrak{a}\) is an ideal and \(\nu\) a function in \(\mathfrak{o}\), then by \Go{en-W82-s6}{§ 6}, 2 and 5,
\[(\mathfrak{o}, \mathfrak{a}\nu)=(\mathfrak{o}, \mathfrak{o}\nu)(\mathfrak{o}\nu, \mathfrak{a}\nu)=(\mathfrak{o}, \mathfrak{o}\nu)(\mathfrak{o}, \mathfrak{a}),\]
and hence
\[N(\mathfrak{a}\nu)=\text{const.}N(\mathfrak{a})N(\nu).\]
So if \(\mathfrak{r}\nu\) is the least common multiple and \(\mathfrak{d}\) the greatest common divisor of the two ideals \(\mathfrak{a}\), \(\mathfrak{o}\nu\), then from 7 we get
\[N(\mathfrak{a})=N(\mathfrak{r})N(\mathfrak{d}).\]

15. Every ideal \(\mathfrak{a}\) different from \(\mathfrak{o}\) is divisible by a prime ideal \(\mathfrak{p}\).

For if \(\mathfrak{a}\) is not a prime ideal, it has at least one proper divisor different from \(\mathfrak{o}\); among these let \(\mathfrak{p}\) be one whose norm has the lowest possible degree. It can have no proper divisor \(\mathfrak{p}'\) different from \(\mathfrak{o}\), for \(\mathfrak{p}'\) would also be a divisor of \(\mathfrak{a}\) and at the same time (by 8) \(N(\mathfrak{p}')\) would have lower degree than \(N(\mathfrak{p})\). This contradicts the assumption about \(\mathfrak{p}\), so \(\mathfrak{p}\) is a prime ideal.

16. If \(\mathfrak{a}\) is relatively prime to \(\mathfrak{b}\), then \(\mathfrak{a}\mathfrak{b}\) is the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{b}\), and consequently every ideal divisible by \(\mathfrak{a}\) and by \(\mathfrak{b}\) is also divisible by the product \(\mathfrak{a}\mathfrak{b}\).

For by hypothesis there are two functions \(\alpha_1\), \(\beta_1\) in \(\mathfrak{a}\), \(\mathfrak{b}\) respectively such that
\[\alpha_1+\beta_1=1\]
(5). If, on the other hand, \(\alpha=\beta\) is a function of the least common multiple \(\mathfrak{m}\) of \(\mathfrak{a}\) and \(\mathfrak{b}\), then
\[\alpha=\beta=\alpha_1\beta+\alpha\beta_1,\]
\NFolio{W82}{211}so it is a function in \(\mathfrak{a}\mathfrak{b}\). Thus \(\mathfrak{m}\) is divisible by \(\mathfrak{a}\mathfrak{b}\), and since conversely (by 2) \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{m}\), \(\mathfrak{m}\) is identical to \(\mathfrak{a}\mathfrak{b}\), and from 7 it follows further that in this case
\[N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b}).\]

17. If \(\mathfrak{a}\) is an arbitrary ideal and \(\mathfrak{p}\) a prime ideal, then either \(\mathfrak{a}\) is divisible by \(\mathfrak{p}\) or \(\mathfrak{a}\) is relatively prime to \(\mathfrak{p}\); for since \(\mathfrak{p}\) has no divisor other than \(\mathfrak{o}\) and \(\mathfrak{p}\), the greatest common divisor of \(\mathfrak{a}\) and \(\mathfrak{p}\) cannot be anything other than \(\mathfrak{o}\) or \(\mathfrak{p}\).

18. If \(\mathfrak{a}\) is relatively prime to \(\mathfrak{b}\) and to \(\mathfrak{c}\), then \(\mathfrak{a}\) is also relatively prime to \(\mathfrak{b}\mathfrak{c}\).

By hypothesis (5) there are two functions in \(\mathfrak{b}\), \(\mathfrak{c}\) satisfying the congruences
\[\beta\equiv 1, \quad \gamma\equiv 1\Mod{\mathfrak{a}},\]
and therefore by \Go{en-W82-s7}{§ 7}
\[\beta\gamma\equiv 1\Mod{\mathfrak{a}}.\]
Since \(\beta\gamma\) is contained in \(\mathfrak{b}\mathfrak{c}\), this proves the claim.

It follows further that if the product \(\mathfrak{a}\mathfrak{b}\) is divisible by a prime ideal \(\mathfrak{p}\), at least one of the two factors \(\mathfrak{a}\), \(\mathfrak{b}\) must be divisible by \(\mathfrak{p}\), and, applying this to principal ideals, that if the product of two integral functions, \(\mu\nu\), is contained in \(\mathfrak{p}\), at least one of the two factors \(\mu\), \(\nu\) must be contained in \(\mathfrak{p}\).

19. If \(\mathfrak{a}\) is relatively prime to \(\mathfrak{c}\) and \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{c}\), then \(\mathfrak{b}\) is divisible by \(\mathfrak{c}\). By hypothesis there is a function \(\alpha\) in \(\mathfrak{a}\) that satisfies the congruence
\[\alpha\equiv 1\Mod{\mathfrak{c}}.\]
Now if \(\beta\) is an arbitrary function in \(\mathfrak{b}\), then
\[\beta\equiv\alpha\beta \text{ and by hypothesis } \equiv 0\Mod{\mathfrak{c}},\]
so \(\beta\) is contained in \(\mathfrak{c}\), and therefore \(\mathfrak{b}\) is divisible by \(\mathfrak{c}\).

\Head{\SecMark{W82-s9}{§ 9. Laws of Divisibility for Ideals}§ 9.}
\Head{Laws of Divisibility for Ideals.}
All these theorems, most of which followed directly from the definition of ideals, are not enough to prove the complete analogy between the laws of divisibility of ideals and those of polynomials. We base the proof on the following theorem:

\NFolio{W82}{212}1. \emph{If \(\mathfrak{a}\) is an ideal and \(k\) an arbitrary polynomial in \(z\), we can choose a function \(\alpha\) in \(\mathfrak{a}\) such that \((\mathfrak{a}, \mathfrak{o}\alpha)\) has no common divisor with \(k\)}\Fn{The possibility of proving this theorem already at this stage marks an essential difference between the theory of algebraic functions and that of algebraic numbers, and allows a not inconsiderable simplification in the former compared with the latter.}.

For if
\[\begin{aligned} \mathfrak{a}&=[\alpha_1, \alpha_2, \ldots \alpha_n],\\ \mathfrak{o}&=[\omega_1, \omega_2, \ldots \omega_n] \end{aligned}\]
and \(\alpha\) is an arbitrary function in \(\mathfrak{a}\), we can choose the polynomials \(x_{h,k}\) so that
\[\begin{array}{rcl} \alpha\omega_1&=&x_{1,1}\alpha_1+x_{2,1}\alpha_2+\cdots+x_{n,1}\alpha_n,\\ \alpha\omega_2&=&x_{1,2}\alpha_1+x_{2,2}\alpha_2+\cdots+x_{n,2}\alpha_n,\\ \hdotsfor{3}\\ \alpha\omega_n&=&x_{1,n}\alpha_1+x_{2,n}\alpha_2+\cdots+x_{n,n}\alpha_n, \end{array}\]
and we have (\Go{en-W82-s6}{§ 6}, 4)
\[(\mathfrak{a}, \mathfrak{o}\alpha)=\text{const.}\sum\pm x_{1,1}x_{2,2}\ldots x_{n,n}.\]
Now if \(\sum\pm x_{1,1}x_{2,2}\ldots x_{n,n}\) is divisible by a linear factor \(z-c\) of \(k\), then we can choose a function \(\omega\) in \(\mathfrak{o}\) not divisible by \(z-c\) and a function \(\alpha'\) in \(\mathfrak{a}\) such that
\[\alpha\omega=(z-c)\alpha'\]
\Fn{For if the determinant \(\sum\pm x_{1,1}x_{2,2}\ldots x_{n,n}\) is divisible by \(z-c\), that is, vanishes for \(z=c\), we can choose a system of constants \(c_1\), \(c_2\), \(\ldots\) \(c_n\), not all vanishing, so that the polynomials
\[c_1x_{k,1}+c_2x_{k,2}+\cdots+c_nx_{k,n} \quad (k=1, 2 \ldots n)\]
vanish for \(z=c\) and hence are divisible by \(z-c\), and then we put
\[\omega=c_1\omega_1+c_2\omega_2+\cdots+c_n\omega_n.\]
}. Now if we take \(t\) to be an indeterminate constant and put
\[t(z-c)-\omega=\omega',\]
then
\[N(\omega')=t^n(z-c)^n+a_1t^{n-1}(z-c)^{n-1}+\cdots+a_{n-1}t(z-c)+a_n,\]
where the coefficients \(a_1\), \(a_2\), \(\ldots\) \(a_n\), which are independent of \(t\), are polynomials in \(z\). Now it cannot be the case that \(a_1\) is divisible by \(z-c\), \(a_2\) by \((z-c)^2\), \(\ldots\), and \(a_n\) by \((z-c)^n\) all at once, since otherwise \(\frac{\omega}{z-c}\) would be an integral function, contrary to the assumption (\Go{en-W82-s2}{§ 2}, 5; \Go{en-W82-s3}{§ 3}, 4). Therefore not \NFolio{W82}{213}all the terms of \(N(\omega')\) can be divided by \((z-c)^n\), and so if \((z-c)^{n-r}\) is the highest power of \(z-c\) by which they are all divisible, then \(r>0\) and
\[\frac{N(\omega')}{(z-c)^{n-r}}=t^n(z-c)^r+b_1t^{n-1}+\cdots+b_{n-1}t+b_n=f(t),\]
where the polynomials \(b_1\), \(b_2\), \(\ldots\) \(b_n\) do not all vanish for \(z=c\). There are therefore only finitely many constant values of \(t\) for which \(f(t)\) is divisible by \(z-c\). If \(z-c'\) is a linear factor of \(k\) different from \(z-c\), then again \(f(t)\) is divisible by \(z-c'\) for only finitely many values of \(t\). It follows that \(t\) can be chosen so that \(N(\omega')\) is not divisible by \((z-c)^n\) and at the same time is not divisible by any other linear factor of \(k\)\Fn{These inferences no longer hold in the analogous question in number theory.}. If, once this is done, we put
\[t\alpha-\alpha'=\alpha'',\]
which is also a function in \(\mathfrak{a}\), then
\[\begin{aligned} \alpha\omega'&=(z-c)\alpha'',\\ N(\alpha'')&=\frac{N(\alpha)N(\omega')}{(z-c)^n},\end{aligned}\]
and hence, since by \Go{en-W82-s7}{§ 7}, (4.) we have
\[(\mathfrak{a}, \mathfrak{o}\alpha)=\text{const.}\frac{N(\alpha)}{N(\mathfrak{a})},\]
we get
\[(\mathfrak{a}, \mathfrak{o}\alpha'')=\text{const.}\frac{(\mathfrak{a}, \mathfrak{o}\alpha)N(\omega')}{(z-c)^n}.\]
The function \((\mathfrak{a}, \mathfrak{o}\alpha'')\) therefore contains the factor \(z-c\) at least once fewer than \((\mathfrak{a}, \mathfrak{o}\alpha)\) does, while at the same time it contains no other linear factor of \(k\) more often than \((\mathfrak{a}, \mathfrak{o}\alpha)\) does. Repeating this procedure shows that the stated theorem is true.

2. Every ideal \(\mathfrak{a}\) can be represented as the greatest common divisor of two principal ideals \(\mathfrak{o}\mu\), \(\mathfrak{o}\nu\), one of which can be chosen quite arbitrarily, provided only that it is divisible by \(\mathfrak{a}\).

\emph{Proof.} Choose any nonzero function \(\nu\) in \(\mathfrak{a}\), and a second function \(\mu\) such that the two functions \((\mathfrak{a}, \mathfrak{o}\nu)\) and \((\mathfrak{a}, \mathfrak{o}\mu)\) have no common divisor (by 1). Now if \(\alpha\) is an arbitrary function in \(\mathfrak{a}\), then by \Go{en-W82-s6}{§ 6}, \((\mathfrak{a}, \mathfrak{o}\mu)\alpha\) is contained in \(\mathfrak{o}\mu\) and \((\mathfrak{a}, \mathfrak{o}\nu)\alpha\) in \(\mathfrak{o}\nu\), so there are two functions \(\omega\), \(\omega'\) in \(\mathfrak{o}\) for which
\[(\mathfrak{a}, \mathfrak{o}\mu)\alpha=\mu\omega, \quad (\mathfrak{a}, \mathfrak{o}\nu)\alpha=\nu\omega'.\]
\NFolio{W82}{214}So if, as the assumption about \((\mathfrak{a}, \mathfrak{o}\mu)\), \((\mathfrak{a}, \mathfrak{o}\nu)\) allows, we choose two polynomials \(g\), \(h\) in \(z\) satisfying the condition
\[g(\mathfrak{a}, \mathfrak{o}\mu)+h(\mathfrak{a}, \mathfrak{o}\nu)=1,\]
it follows that
\[\alpha=g\mu\omega+h\nu\omega',\]
that is, \(\mathfrak{a}\) is divisible by the greatest common divisor of \(\mathfrak{o}\mu\) and \(\mathfrak{o}\nu\). And since the latter is conversely divisible by \(\mathfrak{a}\) (because \(\mathfrak{o}\mu\) and \(\mathfrak{o}\nu\) are divisible by \(\mathfrak{a}\)), it equals \(\mathfrak{a}\), which was to be proved.

3. Every ideal \(\mathfrak{a}\) can be turned, by multiplying it by an ideal \(\mathfrak{m}\), into a principal ideal \(\mathfrak{o}\mu=\mathfrak{a}\mathfrak{m}\).

\emph{Proof.} Choose (by 1) a function \(\mu\) in \(\mathfrak{a}\) so that \((\mathfrak{a}, \mathfrak{o}\mu)\) has no common divisor with \(N(\mathfrak{a})\), and then a second function \(\nu\) so that \((\mathfrak{a}, \mathfrak{o}\nu)\) has no common divisor with \((\mathfrak{a}, \mathfrak{o}\mu)\). Then (by 2) \(\mathfrak{a}\) is the greatest common divisor of \(\mathfrak{o}\mu\) and \(\mathfrak{o}\nu\). The least common multiple of \(\mathfrak{o}\mu\) and \(\mathfrak{o}\nu\) is (by \Go{en-W82-s8}{§ 8}, 13) of the form \(\mathfrak{m}\nu\), where \(\mathfrak{m}\) is a divisor of \(\mathfrak{o}\mu\). By \Go{en-W82-s8}{§ 8}, 14, we then have
\[N(\mathfrak{m})=\frac{N(\mathfrak{o}\mu)}{N(\mathfrak{a})}=(\mathfrak{a}, \mathfrak{o}\mu),\]
which, by hypothesis, has no common divisor with \(N(\mathfrak{a})\). If, then, we again choose two polynomials \(g\), \(h\) in \(z\) so that
\[gN(\mathfrak{m})+hN(\mathfrak{a})=1,\]
it follows from \Go{en-W82-s8}{§ 8}, 5, since \(N(\mathfrak{m})\) is contained in \(\mathfrak{m}\) and \(N(\mathfrak{a})\) in \(\mathfrak{a}\), that \(\mathfrak{m}\) and \(\mathfrak{a}\) are relatively prime ideals, and from this, by \Go{en-W82-s8}{§ 8}, 16, that
\[N(\mathfrak{m}\mathfrak{a})=N(\mathfrak{m})N(\mathfrak{a})=N(\mathfrak{o}\mu).\]
Now since \(\mathfrak{o}\mu\) is divisible by \(\mathfrak{m}\) and by \(\mathfrak{a}\), and hence also by \(\mathfrak{m}\mathfrak{a}\) (\Go{en-W82-s8}{§ 8}, 16), by \Go{en-W82-s8}{§ 8}, 9, we have
\[\mathfrak{m}\mathfrak{a}=\mathfrak{o}\mu,\]
which was to be proved.\Fn{The ideal \(\mathfrak{m}\) can at the same time be chosen to be relatively prime to an arbitrary ideal \(\mathfrak{b}\). To do this, take the function \(\mu\) in such a way that \((\mathfrak{a}, \mathfrak{o}\mu)=N(\mathfrak{m})\) has no common divisor with \(N(\mathfrak{a})N(\mathfrak{b})\) (\Go{en-W82-s8}{§ 8}, 8).}

4. If an ideal \(\mathfrak{c}\) is divisible by an ideal \(\mathfrak{a}\), there is one and \emph{only} one ideal \(\mathfrak{b}\) that satisfies the condition
\[\mathfrak{a}\mathfrak{b}=\mathfrak{c},\]
and it is called the \emph{quotient of \(\mathfrak{c}\) by \(\mathfrak{a}\)}.

\NFolio{W82}{215}If \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{a}\mathfrak{b}'\), then \(\mathfrak{b}\) is divisible by \(\mathfrak{b}'\), and \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{b}'\) implies \(\mathfrak{b}=\mathfrak{b}'\).

\emph{Proof.} Let \(\mathfrak{c}\) be divisible by \(\mathfrak{a}\), and let (by 3) \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\). Then \(\mathfrak{c}\mathfrak{m}\) too is divisible by \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\), and consequently \(\mathfrak{c}\mathfrak{m}=\mathfrak{b}\mu\) (\Go{en-W82-s8}{§ 8}, 10, 11); so on multiplying the last equation by \(\mathfrak{a}\) we have
\[\mathfrak{c}\mu=\mathfrak{a}\mathfrak{b}\mu,\]
and by \Go{en-W82-s8}{§ 8}, 12,
\[\mathfrak{c}=\mathfrak{a}\mathfrak{b},\]
which proves the first part of the theorem\Fn{This definition of the quotient of two ideals agrees completely with the one given in \Go{en-W82-s4}{§ 4}, 8.}.

If, further, \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{a}\mathfrak{b}'\), then (\Go{en-W82-s8}{§ 8}, 10) \(\mu\mathfrak{b}\) is divisible by \(\mu\mathfrak{b}'\), and so \(\mathfrak{b}\) by \(\mathfrak{b}'\). --- If \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{b}'\), it follows that \(\mu\mathfrak{b}=\mu\mathfrak{b}'\) and hence \(\mathfrak{b}=\mathfrak{b}'\) (\Go{en-W82-s8}{§ 8}, 12).

5. Every ideal different from \(\mathfrak{o}\) is either a prime ideal or can be represented, and in only one way, as a product of prime ideals alone.

\emph{Proof.} If the ideal \(\mathfrak{a}\) is different from \(\mathfrak{o}\), then (\Go{en-W82-s8}{§ 8}, 15) it is divisible by a prime ideal \(\mathfrak{p}_1\), and hence (by 4) \(=\mathfrak{p}_1\mathfrak{a}_1\), where \(\mathfrak{a}_1\) is a \emph{proper} divisor of \(\mathfrak{a}\) (for from \(\mathfrak{a}_1=\mathfrak{a}\) it would follow by 4 that \(\mathfrak{p}_1=\mathfrak{o}\)). The degree of \(N(\mathfrak{a}_1)\) is therefore lower than that of \(N(\mathfrak{a})\). If \(\mathfrak{a}_1\) is different from \(\mathfrak{o}\), we conclude in the same way that we must have \(\mathfrak{a}_1=\mathfrak{p}_2\mathfrak{a}_2\), where the degree of \(N(\mathfrak{a}_2)\) is again lower than that of \(N(\mathfrak{a}_1)\). Continuing in this way, after finitely many decompositions we finally arrive at an ideal \(\mathfrak{a}_{r-1}=\mathfrak{p}_r\mathfrak{a}_r\) such that \(N(\mathfrak{a}_r)=1\), and hence \(\mathfrak{a}_r=\mathfrak{o}\). Therefore
\[\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_r.\]
If such a decomposition were possible in a second way, say
\[\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_r=\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_s,\]
then (\Go{en-W82-s8}{§ 8}, 18) at least one of the prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_r\), say \(\mathfrak{p}_1\), would have to be divisible by \(\mathfrak{q}_1\), and hence \(=\mathfrak{q}_1\), so by 4
\[\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_r=\mathfrak{q}_2\mathfrak{q}_3\ldots\mathfrak{q}_s.\]
From this we conclude in the same way that \(\mathfrak{p}_2=\mathfrak{q}_2\), and so on.

Collecting equal prime ideals into powers in the decomposition just obtained, we can write
\[\mathfrak{a}=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots\mathfrak{p}_r^{e_r}.\]

\NFolio{W82}{216}Any divisor \(\mathfrak{a}_1\) of \(\mathfrak{a}\) can then be divisible by no prime ideal other than \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_r\), and by none of them more often than \(\mathfrak{a}\) is. Thus we get all the divisors of \(\mathfrak{a}\), whose number is finite and \(=(e_1+1)(e_2+1)\ldots(e_r+1)\), by letting the exponents \(h_\iota\) in
\[\mathfrak{p}_1^{h_1}\mathfrak{p}_2^{h_2}\ldots\mathfrak{p}_r^{h_r}\]
run through the numbers \(0\), \(1\), \(2\), \(\ldots\) \(e_\iota\) (where \(\mathfrak{p}^0\) means the ideal \(\mathfrak{o}\)). If \(\mathfrak{a}\), \(\mathfrak{b}\) are two ideals
\[\mathfrak{a}=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots\mathfrak{p}_r^{e_r}; \quad \mathfrak{b}=\mathfrak{p}_1^{f_1}\mathfrak{p}_2^{f_2}\ldots\mathfrak{p}_r^{f_r}\]
(where some of the exponents \(e\), \(f\) can also be zero), we get the greatest common divisor and the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{b}\) in the form
\[\mathfrak{p}_1^{g_1}\mathfrak{p}_2^{g_2}\ldots\mathfrak{p}_r^{g_r}\]
by taking for \(g_1\), \(g_2\), \(\ldots\) \(g_r\) the smaller for the former and the larger for the latter from each of the pairs \(e_1\), \(f_1\); \(e_2\), \(f_2\); \(\ldots\) \(e_r\), \(f_r\).

6. If \(\mathfrak{a}\), \(\mathfrak{b}\) are any two ideals, then in general
\[N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b}).\]

\emph{Proof.} Let \(\mathfrak{a}=\mathfrak{p}_1\mathfrak{a}_1\) as in 5. Since \(\mathfrak{a}_1\) is a proper divisor of \(\mathfrak{a}\), there is a function \(\eta\) in \(\mathfrak{a}_1\) that is not divisible by \(\mathfrak{a}\). The least common multiple and the greatest common divisor of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\) are \(\mathfrak{p}_1\eta\) and \(\mathfrak{a}_1\) respectively, as we see at once (by 5) from the decomposition of \(\mathfrak{a}\) and \(\mathfrak{o}\eta\) into their prime factors. But then by \Go{en-W82-s8}{§ 8}, 14,
\[N(\mathfrak{a})=N(\mathfrak{p}_1)N(\mathfrak{a}_1).\]
Repeating the same argument for \(\mathfrak{a}_1\) and so on, we find, if \(\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_r\), that
\[N(\mathfrak{a})=N(\mathfrak{p}_1)N(\mathfrak{p}_2)\ldots N(\mathfrak{p}_r),\]
and from this that
\[N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b}).\]

7. Every prime ideal is an ideal \emph{of degree one} (\Go{en-W82-s7}{§ 7}), and conversely, every ideal of degree one is a prime ideal\Fn{This theorem marks an essential difference between the theory of algebraic functions and the analogous theory of algebraic numbers.}.

\emph{Proof.} If \(\mathfrak{p}\) is a prime ideal, then \(N(\mathfrak{p})\) is divisible by \(\mathfrak{p}\), and hence at least one of the linear factors of \(N(\mathfrak{p})\), say \(z-c\), is divisible by \(\mathfrak{p}\) \NFolio{W82}{217}(\Go{en-W82-s8}{§ 8}, 18). If \(\omega\) is an arbitrary function in \(\mathfrak{o}\) satisfying the equation
\[\omega^n+a_1\omega^{n-1}+\cdots+a_{n-1}\omega+a_n=0,\]
then by reducing the polynomials \(a_1\), \(a_2\), \(\ldots\) \(a_n\) to their constant remainders \(a_1^{(0)}\), \(a_2^{(0)}\), \(\ldots\) \(a_n^{(0)}\) modulo \(z-c\) and decomposing the polynomial
\[\omega^n+a_1^{(0)}\omega^{n-1}+\cdots+a_{n-1}^{(0)}\omega+a_n^{(0)}\]
into its linear factors \((\omega-b_1)\), \((\omega-b_2)\), \(\ldots\) \((\omega-b_n)\), we get
\[(\omega-b_1)(\omega-b_2)\ldots(\omega-b_n)=(z-c)\omega'\equiv 0\Mod{\mathfrak{p}}.\]

At least one of the factors \(\omega-b_1\), \(\omega-b_2\), \(\ldots\) must therefore be divisible by \(\mathfrak{p}\), that is,
\[\omega\equiv b\Mod{\mathfrak{p}},\]
where \(b\) denotes a constant. Since every function in \(\mathfrak{o}\) is thus congruent to a constant \(\Mod{\mathfrak{p}}\), it follows by \Go{en-W82-s6}{§ 6} that \((\mathfrak{o}, \mathfrak{p})=N(\mathfrak{p})=z-c\) is a \emph{linear} function of \(z\), which proves the first part of the claim.

Conversely, if \(\mathfrak{q}\) is an ideal of degree one and
\[N(\mathfrak{q})=z-c,\]
then \(\mathfrak{q}\) is certainly divisible by a prime ideal \(\mathfrak{p}\), and since \(N(\mathfrak{q})\) is divisible by \(N(\mathfrak{p})\), we have \(N(\mathfrak{p})=N(\mathfrak{q})=z-c\), and hence (\Go{en-W82-s8}{§ 8}, 9)
\[\mathfrak{p}=\mathfrak{q}.\]

It follows that the degree of an ideal is equal to the number of prime factors into which it can be decomposed. Hence if
\[\mathfrak{o}(z-c)=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\mathfrak{p}_3^{e_3}\ldots,\]
then
\[e_1+e_2+e_3+\cdots=n.\]
It follows further that a \emph{polynomial} in \(z\) is divisible by a prime ideal \(\mathfrak{p}\) if and only if it is divisible by the norm of \(\mathfrak{p}\).

\Head{\SecMark{W82-s10}{§ 10. Complementary Bases of the Field }§ 10.}
\Head{Complementary Bases of the Field \(\Omega\).}
1. \emph{Definition.} If the functions \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) form a basis of \(\Omega\), and for short we put
\[\begin{gathered} S(\alpha_r\alpha_s)=a_{r,s}=a_{s,r},\\ \Delta(\alpha_1, \alpha_2, \ldots \alpha_n)=\sum\pm a_{1,1}a_{2,2}\ldots a_{n,n}=a \quad (\text{§ 2}), \end{gathered}\]
\NFolio{W82}{218}then, since \(a\) is nonzero, the linear equations
\[\alpha_r = \sum_{1,n}^{\iota} a_{r,\iota}\alpha_\iota' \tag{1.}\]
determine a unique system of functions \(\alpha_1'\), \(\alpha_2'\), \(\ldots\) \(\alpha_n'\), and since
\[\Delta(\alpha_1', \alpha_2', \ldots \alpha_n') = \frac{1}{a}\]
is nonzero, the functions \(\alpha_1'\), \(\alpha_2'\), \(\ldots\) \(\alpha_n'\) also form a basis of \(\Omega\). This shall be called the \emph{complementary basis} to \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\).

2. If, for indices \(r\), \(s\) in the sequence 1, 2, \(\ldots\) \(n\), we denote by \((r, s)\) the number 1 or 0 according as \(r\), \(s\) are equal or different, then
\[S(\alpha_r\alpha_s') = (r, s); \tag{2.}\]
for solving equations (1.) gives
\[\begin{gathered} \alpha_s' = \sum^{\iota} a_{\iota,s}'\alpha_\iota; \\ a_{r,s}' = a_{s,r}'; \quad \sum^{\iota} a_{r,\iota}a_{s,\iota}' = (r, s), \end{gathered}\]
and from this
\[\alpha_r\alpha_s' = \sum^{\iota} a_{\iota,s}'\alpha_\iota\alpha_r; \quad S(\alpha_r\alpha_s') = \sum^{\iota} a_{\iota,s}'a_{\iota,r} = (r, s).\]
Conversely, if a system of functions \(\beta_s\) satisfies the conditions \(S(\alpha_r\beta_s) = (r, s)\), then \(\beta_s = \alpha_s'\); for if we put \(\beta_s = \sum^{\iota} b_{\iota,s}\alpha_\iota'\), it follows by (2.) that
\[b_{r,s} = S(\beta_s\alpha_r) = (r, s).\]
It follows at once that the relation between the \(\alpha_\iota\) and the \(\alpha_\iota'\) is mutual, that is, that the basis \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) is complementary to \(\alpha_1'\), \(\alpha_2'\), \(\ldots\) \(\alpha_n'\).

3. If \(\eta\) is an arbitrary function in \(\Omega\), we can always write
\[\eta = \sum x_\iota\alpha_\iota = \sum x_\iota'\alpha_\iota',\]
and by (2.) it follows that
\[x_\iota = S(\eta\alpha_\iota'), \quad x_\iota' = S(\eta\alpha_\iota),\]
and hence
\[\eta = \sum^{\iota} \alpha_\iota S(\eta\alpha_\iota') = \sum^{\iota} \alpha_\iota' S(\eta\alpha_\iota). \tag{3.}\]

4. If \(\eta\) is an arbitrary nonzero function in \(\Omega\), then
\[\frac{\alpha_1'}{\eta}, \frac{\alpha_2'}{\eta}, \ldots \frac{\alpha_n'}{\eta}\]
is the basis complementary to \(\eta\alpha_1\), \(\eta\alpha_2\), \(\ldots\) \(\eta\alpha_n\). This follows from 2, since
\[S\left(\eta\alpha_r\cdot\frac{\alpha_s'}{\eta}\right) = S(\alpha_r\alpha_s') = (r, s).\]

\NFolio{W82}{219}5. If two bases of \(\Omega\), \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\) and \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_n\), are related by the \(n\) equations
\[\beta_s = \sum^{\iota} x_{\iota,s}\alpha_\iota\]
with rational coefficients \(x_{\iota,s}\), then their complementary bases are related by the \(n\) equations
\[\alpha_r' = \sum^{\iota} x_{r,\iota}\beta_\iota'\]
(transposed substitution). This follows directly from 3, since
\[x_{r,s} = S(\alpha_r'\beta_s).\]

6. We have
\[\sum^{\iota} \alpha_\iota\alpha_\iota' = 1,\]
and hence
\[\sum^{\iota,\iota'} a_{\iota,\iota'}\alpha_\iota'\alpha_{\iota'}' = \sum^{\iota,\iota'} a_{\iota,\iota'}'\alpha_\iota\alpha_{\iota'} = 1.\]
For if we first put
\[\sum \alpha_\iota\alpha_\iota' = \sigma,\]
it follows from 3 (applied to the functions \(\eta\alpha_r\)) that
\[\eta\alpha_r = \sum^{\iota} \alpha_\iota S(\eta\alpha_r\alpha_\iota'),\]
and therefore, by the definition of the trace in \Go{en-W82-s2}{§ 2}, (5.), that
\[S(\eta) = \sum^{\iota} S(\eta\alpha_\iota\alpha_\iota') = S(\sum \eta\alpha_\iota\alpha_\iota'),\]
so
\[S(\eta\sigma) = S(\eta).\]
From this, putting first \(\eta = \sigma\) and then \(\eta = 1\) in 3, we get
\[\sigma = \sum^{\iota} \alpha_\iota S(\sigma\alpha_\iota') = \sum^{\iota} \alpha_\iota S(\alpha_\iota') = 1.\]

We look a little more closely at how the complementary bases are formed in two special cases:

7. Let \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_n\) be a basis of \(\mathfrak{o}\) and \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) \(\varepsilon_n\) the complementary basis (of \(\Omega\)). Put
\[e_{r,s} = e_{s,r} = S(\omega_r\omega_s);\]
these are \emph{polynomials}. Let
\[D = \text{const. } \sum\pm e_{1,1}e_{2,2}\ldots e_{n,n}\]
be the discriminant of \(\Omega\); then by 2,
\[\varepsilon_r = \frac{1}{D}\sum^{\iota}\frac{\partial D}{\partial e_{\iota,r}} \omega_\iota,\]
\NFolio{W82}{220}from which we see that the functions \(D\varepsilon_r\) are among the \emph{integral functions}. From 6 it follows further that
\[D = \sum^{\iota,\iota'}\frac{\partial D}{\partial e_{\iota,\iota'}}\omega_\iota\omega_{\iota'},\]
from this that
\[\begin{aligned} \varepsilon_r\varepsilon_s &= \frac{1}{D^2}\sum^{\iota,\iota'}\frac{\partial D}{\partial e_{r,\iota}}\frac{\partial D}{\partial e_{s,\iota'}}\omega_\iota\omega_{\iota'} \\ &= \frac{1}{D}\frac{\partial D}{\partial e_{r,s}}+\frac{1}{D^2}\sum^{\iota,\iota'}\left(\frac{\partial D}{\partial e_{r,\iota}}\frac{\partial D}{\partial e_{s,\iota'}}-\frac{\partial D}{\partial e_{r,s}}\frac{\partial D}{\partial e_{\iota,\iota'}}\right)\omega_\iota\omega_{\iota'},\end{aligned}\]
and from that, by a well-known theorem on determinants, that
\[\varepsilon_r\varepsilon_s = \frac{1}{D}\frac{\partial D}{\partial e_{r,s}}+\frac{1}{D}\sum^{\iota,\iota'}\frac{\partial^2 D}{\partial e_{r,\iota}\partial e_{\iota',s}}\omega_\iota\omega_{\iota'},\]
which gives the important result that the functions \(D\varepsilon_r\varepsilon_s\) are also among the \emph{integral functions}.

8. Let \(\theta\) be a function in \(\Omega\) such that 1, \(\theta\), \(\theta^2\), \(\ldots\) \(\theta^{n-1}\) form a basis of \(\Omega\), so that
\[f(\theta) = \theta^n+a_1\theta^{n-1}+\cdots+a_{n-1}\theta+a_n = 0\tag{4.}\]
with rational coefficients \(a\) is irreducible. We are to find the complementary basis to 1, \(\theta\), \(\theta^2\), \(\ldots\) \(\theta^{n-1}\). If, with \(t\) an indeterminate constant, we put
\[\frac{f(t)}{t-\theta} = \eta_0+\eta_1 t+\eta_2 t^2+\cdots+\eta_{n-1}t^{n-1},\]
so that
\[\left\{\begin{aligned} \eta_0 &= a_{n-1}+a_{n-2}\theta+\cdots+a_1\theta^{n-2}+\theta^{n-1}, \\ \eta_1 &= a_{n-2}+a_{n-3}\theta+\cdots+\theta^{n-2}, \\ \hdotsfor{2} \\ \eta_{n-2} &= a_1+\theta, \\ \eta_{n-1} &= 1, \end{aligned}\right. \tag{5.}\]
then the functions \(\eta_0\), \(\eta_1\), \(\ldots\) \(\eta_{n-1}\) likewise form a basis of \(\Omega\), since the determinant of the equations (5.) \(= (-1)^{\frac{1}{2}n(n-1)}\), and so is nonzero. Every function \(\zeta\) in \(\Omega\) can therefore be expressed in the form
\[\zeta = y_0\eta_0+y_1\eta_1+\cdots+y_{n-1}\eta_{n-1}.\]
We now continue the sequence of rational functions \(y_0\), \(y_1\), \(\ldots\) \(y_{n-1}\) by determining the functions \(y_n\), \(y_{n+1}\), \(\ldots\) by the recurrence
\[a_n y_r+a_{n-1}y_{r+1}+\cdots+a_2 y_{r+n-2}+a_1 y_{r+n-1}+y_{r+n} = 0. \tag{6.}\]
\NFolio{W82}{221}Now by (5.) we have
\[\left\{\begin{aligned} \theta\eta_0 &= -a_n\eta_{n-1}, \\ \theta\eta_1 &= \eta_0-a_{n-1}\eta_{n-1}, \\ \theta\eta_2 &= \eta_1-a_{n-2}\eta_{n-1}, \\ \hdotsfor{2} \\ \theta\eta_{n-1} &= \eta_{n-2}-a_1\eta_{n-1}, \end{aligned}\right. \tag{7.}\]
so
\[\zeta\theta = y_1\eta_0+y_2\eta_1+\cdots+y_{n-1}\eta_{n-2}+y_n\eta_{n-1},\]
and likewise, in general, for every positive integer \(r\),
\[\zeta\theta^r = y_r\eta_0+y_{r+1}\eta_1+\cdots+y_{r+n-2}\eta_{n-2}+y_{r+n-1}\eta_{n-1},\]
or, if we express \(\eta_0\), \(\eta_1\), \(\ldots\) \(\eta_{n-1}\) in terms of 1, \(\theta\), \(\theta^2\), \(\ldots\) \(\theta^{n-1}\),
\[\zeta\theta^r = x_0^{(r)}+x_1^{(r)}\theta+x_2^{(r)}\theta^2+\cdots+x_{n-1}^{(r)}\theta^{n-1},\]
where
\[\begin{aligned} x_0^{(r)} &= y_r a_{n-1}+y_{r+1}a_{n-2}+\cdots+y_{r+n-2}a_1+y_{r+n-1}, \\ x_1^{(r)} &= y_r a_{n-2}+y_{r+1}a_{n-3}+\cdots+y_{r+n-2}, \\ \hdotsfor{2} \\ x_{n-2}^{(r)} &= y_r a_1+y_{r+1}, \\ x_{n-1}^{(r)} &= y_r. \end{aligned}\]
Hence (by the definition of \(S\), \Go{en-W82-s2}{§ 2} (5.))
\[\begin{aligned} S(\zeta) &= x_0^{(0)}+x_1^{(1)}+x_2^{(2)}+\cdots+x_{n-1}^{(n-1)} \\ &= y_0 a_{n-1}+2y_1 a_{n-2}+\cdots+(n-1)y_{n-2}a_1+ny_{n-1}, \end{aligned}\]
so, on applying this to \(\zeta = \eta_r\), we get
\[S(\eta_r) = (r+1)a_{n-1-r}; \quad S(\eta_{n-1-r}) = (n-r)a_r,\]
where we put \(a_0 = 1\).

9. If, then, for short we put
\[S(\theta^r) = s_r,\]
it follows from (5.), as long as \(r \leqq n\), that
\[(n-r)a_r = a_r s_0+a_{r-1}s_1+\cdots+a_1 s_{r-1}+s_r,\tag{8.}\]
and from (4.) in general that
\[0 = a_n s_r+a_{n-1}s_{r+1}+\cdots+a_1 s_{r+n-1}+s_{r+n}. \tag{9.}\]
Furthermore, from these formulas we get
\[\left\{\begin{aligned} f'(\theta) &= n\theta^{n-1}+(n-1)a_1\theta^{n-2}+\cdots+2a_{n-2}\theta+a_{n-1} \\ &= s_0\eta_0+s_1\eta_1+\cdots+s_{n-1}\eta_{n-1}, \\ \theta^r f'(\theta) &= s_r\eta_0+s_{r+1}\eta_1+\cdots+s_{r+n-2}\eta_{n-2}+s_{r+n-1}\eta_{n-1}. \end{aligned}\right. \tag{10.}\]
\NFolio{W82}{222}Now taking into account the value of the determinant of the system of equations (5.), we get from this, by the definitions of the norm and the discriminant in \Go{en-W82-s2}{§ 2} (4.) and (12.), the important formula
\[Nf'(\theta) = (-1)^{\frac{1}{2}n(n-1)}\begin{vmatrix} s_0, & s_1, & \ldots & s_{n-1} \\ s_1, & s_2, & \ldots & s_n \\ \hdotsfor{4} \\ s_{n-1}, & s_n, & \ldots & s_{2n-2} \end{vmatrix} = (-1)^{\frac{1}{2}n(n-1)}\Delta(1, \theta, \theta^2, \ldots \theta^{n-1}). \tag{11.}\]
But equations (10.) also give, by Definition 1, the complementary basis to 1, \(\theta\), \(\theta^2\), \(\ldots\) \(\theta^{n-1}\):
\[\frac{\eta_0}{f'(\theta)}, \frac{\eta_1}{f'(\theta)}, \ldots \frac{\eta_{n-1}}{f'(\theta)}.\]

9. If \(\mathfrak{a} = [\alpha_1, \alpha_2, \ldots \alpha_n]\) is a module whose basis is also a basis of \(\Omega\), then from the basis of \(\Omega\) complementary to \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\alpha_n\), namely \(\alpha_1'\), \(\alpha_2'\), \(\ldots\) \(\alpha_n'\), we get another module \(\mathfrak{a}' = [\alpha_1', \alpha_2', \ldots \alpha_n']\), which is called the \emph{complementary module} to \(\mathfrak{a}\). As follows at once from 5 together with \Go{en-W82-s4}{§ 4}, 2, it is independent of the choice of basis of \(\mathfrak{a}\).

10. We consider in particular the module complementary to \(\mathfrak{o} = [\omega_1, \omega_2, \ldots \omega_n]\), namely \(\mathfrak{e} = [\varepsilon_1, \varepsilon_2, \ldots \varepsilon_n]\). If we put
\[\omega_r\omega_s = \sum^{\iota} e_{r,s}^{(\iota)}\omega_\iota,\]
then by 3
\[e_{r,s}^{(\iota)} = e_{s,r}^{(\iota)} = S(\omega_r\omega_s\varepsilon_\iota)\]
is a polynomial in \(z\), and it follows that
\[\omega_r\varepsilon_s = \sum^{\iota} e_{r,\iota}^{(s)}\varepsilon_\iota.\]
From this we see that the module \(\mathfrak{o}\mathfrak{e}\) (\Go{en-W82-s4}{§ 4}, 7) is divisible by \(\mathfrak{e}\); on the other hand, because \(\mathfrak{o}\) contains the function 1, \(\mathfrak{e}\) is divisible by \(\mathfrak{o}\mathfrak{e}\), so
\[\mathfrak{o}\mathfrak{e} = \mathfrak{e},\]
that is, the module \(\mathfrak{e}\), though it does not consist only of integral functions, has the characteristic property II of ideals in \Go{en-W82-s7}{§ 7}. The same therefore holds for the module \(\mathfrak{e}^2\) as well. Since the two modules \(D\mathfrak{e}\), \(D\mathfrak{e}^2\) by 7 contain only integral functions, they are ideals, and from 7 it follows further that
\[N(D\mathfrak{e}) = D^{n-1}.\]

\NFolio{W82}{223}11. If \(\theta\) is a function in \(\mathfrak{o}\) such that 1, \(\theta\), \(\theta^2\), \(\ldots\) \(\theta^{n-1}\) form a basis of \(\Omega\), so that the coefficients in the irreducible equation
\[f(\theta) = \theta^n+a_1\theta^{n-1}+\cdots+a_{n-1}\theta+a_n = 0\]
are \emph{polynomials} in \(z\), then for \(r = 0\), 1, 2, \(\ldots\) \(n-1\) we can choose the polynomials \(k_\iota^{(r)}\) so that
\[\theta^r = \sum_{1,n}^{\iota} k_\iota^{(r)}\omega_\iota.\]
Applying 5 and 8 to this gives
\[f'(\theta)\varepsilon_s = k_s^{(0)}\eta_0+k_s^{(1)}\eta_1+\cdots+k_s^{(n-1)}\eta_{n-1},\]
and from this we see that the module
\[f'(\theta)\mathfrak{e} = \mathfrak{k}\]
contains only \emph{integral} functions. By 10 we conclude that it is an \emph{ideal}.

\Head{\SecMark{W82-s11}{§ 11. The Ramification Ideal}§ 11.}
\Head{The Ramification Ideal.}
1. \emph{Lemma.} If any two of the ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\ldots\) are relatively prime, there is always a function that is congruent modulo each of them to a function in \(\mathfrak{o}\) given for that ideal.

\emph{Proof.} Put
\[\mathfrak{m} = \mathfrak{a}\mathfrak{b}\mathfrak{c}\cdots = \mathfrak{a}\mathfrak{a}_1 = \mathfrak{b}\mathfrak{b}_1 = \mathfrak{c}\mathfrak{c}_1 = \cdots;\]
the greatest common divisor of \(\mathfrak{a}_1 = \mathfrak{b}\mathfrak{c}\ldots\), \(\mathfrak{b}_1 = \mathfrak{a}\mathfrak{c}\ldots\), \(\mathfrak{c}_1 = \mathfrak{a}\mathfrak{b}\ldots\) is then equal to \(\mathfrak{o}\), since no prime ideal can divide \(\mathfrak{a}_1\), \(\mathfrak{b}_1\), \(\mathfrak{c}_1\), \(\ldots\) all at once. Consequently (\Go{en-W82-s4}{§ 4}, 5) we can choose \(\alpha_1\) from \(\mathfrak{a}_1\), \(\beta_1\) from \(\mathfrak{b}_1\), \(\gamma_1\) from \(\mathfrak{c}_1\), \(\ldots\) so that
\[\alpha_1+\beta_1+\gamma_1+\cdots = 1,\]
and hence
\[\begin{gathered} \alpha_1\equiv 1, \quad \beta_1\equiv 0, \quad \gamma_1\equiv 0, \quad \ldots \quad \Mod{\mathfrak{a}}, \\ \alpha_1\equiv 0, \quad \beta_1\equiv 1, \quad \gamma_1\equiv 0, \quad \ldots \quad \Mod{\mathfrak{b}}, \\ \alpha_1\equiv 0, \quad \beta_1\equiv 0, \quad \gamma_1\equiv 1, \quad \ldots \quad \Mod{\mathfrak{c}}, \\ \hdotsfor{1}.\end{gathered}\]
Thus if \(\lambda\), \(\mu\), \(\nu\), \(\ldots\) are given functions in \(\mathfrak{o}\), a function given by
\[\omega\equiv \lambda\alpha_1+\mu\beta_1+\nu\gamma_1+\cdots\Mod{\mathfrak{m}}\]
satisfies the conditions
\[\omega\equiv\lambda\Mod{\mathfrak{a}}, \quad \omega\equiv\mu\Mod{\mathfrak{b}}, \quad \omega\equiv\nu\Mod{\mathfrak{c}}, \quad \ldots.\]

\NFolio{W82}{224}2. Let \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) be all the distinct prime ideals dividing an arbitrary linear function \(z-c\), and let
\[\mathfrak{o}(z-c) = \mathfrak{p}^e\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots, \quad e+e_1+e_2+\cdots = n \quad \text{(§ 9, 7.).}\]
Choose the functions \(\lambda\), \(\lambda_1\), \(\lambda_2\), \(\ldots\) divisible by \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), respectively, but not by \(\mathfrak{p}^2\), \(\mathfrak{p}_1^2\), \(\mathfrak{p}_2^2\), \(\ldots\), and let \(b\), \(b_1\), \(b_2\), \(\ldots\) denote arbitrary but distinct constants. By 1 we can then find a function \(\zeta\) satisfying the congruences
\[\zeta\equiv b+\lambda\Mod{\mathfrak{p}^2}, \quad \zeta\equiv b_1+\lambda_1\Mod{\mathfrak{p}_1^2}, \quad \zeta\equiv b_2+\lambda_2\Mod{\mathfrak{p}_2^2}, \quad \ldots,\]
and hence
\[\zeta\equiv b\Mod{\mathfrak{p}}, \quad \zeta\equiv b_1\Mod{\mathfrak{p}_1}, \quad \zeta\equiv b_2\Mod{\mathfrak{p}_2}, \quad \ldots,\]
so that, if \(a\) denotes any constant, \(\zeta-a\) is divisible by at most one of the prime ideals \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) and never by any of their squares. Thus if \(\varphi(t) = \prod(t-a)\) is a polynomial in the variable \(t\) with constant coefficients, then \(\varphi(\zeta) = \prod(\zeta-a)\) is divisible by \(\mathfrak{p}^m\) if and only if \(\varphi(t)\) is algebraically divisible by \((t-b)^m\); and if \(\mathfrak{p}^m\) is the highest power of \(\mathfrak{p}\) that divides \(\varphi(\zeta)\), then \(\mathfrak{p}^{m-1}\) is consequently the highest power of \(\mathfrak{p}\) that divides \(\varphi'(\zeta)\). If, then, \(\varphi(\zeta)\) is to be divisible by \(z-c\), \(\varphi(t)\) must be divisible by the function of the \(n\)th degree
\[\psi(t) = (t-b)^e(t-b_1)^{e_1}(t-b_2)^{e_2}\ldots.\]
Thus the congruence
\[x_0+x_1\zeta+x_2\zeta^2+\cdots+x_{n-1}\zeta^{n-1}\equiv 0\Mod{z-c}\]
can be satisfied only by polynomials \(x\) that are all divisible by \(z-c\). So if, with \(k_1^{(0)}\), \(k_1^{(1)}\), \(\ldots\) denoting polynomials in \(z\) and \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_n\) a basis of \(\mathfrak{o}\), we put
\[\begin{aligned} 1 &= k_1^{(0)}\omega_1+k_2^{(0)}\omega_2+\cdots+k_n^{(0)}\omega_n, \\ \zeta &= k_1^{(1)}\omega_1+k_2^{(1)}\omega_2+\cdots+k_n^{(1)}\omega_n, \\ \zeta^2 &= k_1^{(2)}\omega_1+k_2^{(2)}\omega_2+\cdots+k_n^{(2)}\omega_n, \\ \hdotsfor{2} \\ \zeta^{n-1} &= k_1^{(n-1)}\omega_1+k_2^{(n-1)}\omega_2+\cdots+k_n^{(n-1)}\omega_n, \end{aligned}\]
then the determinant
\[k = \sum\pm k_1^{(0)}k_2^{(1)}\ldots k_n^{(n-1)}\]
can neither vanish identically nor be divisible by \(z-c\) (cf. the note to \Go{en-W82-s9}{§ 9}, 1).

\NFolio{W82}{225}It follows, then, that
\[N(t-\zeta) = f(t, z)\]
is irreducible. Now since \(f(\zeta, z) = 0\), so that \(f(\zeta, c)\) is divisible by \(z-c\), \(f(t, c)\) must be divisible by \(\psi(t)\), and so, since the two functions have the same degree,
\[f(t, c) = \psi(t).\]
From this we also conclude, for a later application, that
\[S(\zeta)\equiv eb+e_1b_1+e_2b_2+\cdots\Mod{z-c},\]
and, by applying the same argument to the functions \(\zeta^2\), \(\zeta^3\), \(\ldots\), which we can certainly do if none of the constants \(b\) vanishes, that
\[\begin{aligned} S(\zeta^2) &\equiv eb^2+e_1b_1^2+e_2b_2^2+\cdots\Mod{z-c}, \\ S(\zeta^3) &\equiv eb^3+e_1b_1^3+e_2b_2^3+\cdots\Mod{z-c}. \\ \hdotsfor{2}.\end{aligned}\]

Thus \(\mathfrak{p}^e\) is the highest power of \(\mathfrak{p}\) that divides \(f(\zeta, c)\), and so \(\mathfrak{p}^{e-1}\) is the highest that divides \(f'(\zeta, c)\); and since
\[f'(\zeta, c)\equiv f'(\zeta, z)\Mod{\mathfrak{p}^e},\]
\(\mathfrak{p}^{e-1}\) is also the highest power of \(\mathfrak{p}\) that divides \(f'(\zeta, z)\). From this we get
\[\mathfrak{o}f'(\zeta, z) = \mathfrak{m}\mathfrak{p}^{e-1}\mathfrak{p}_1^{e_1-1}\ldots,\]
where \(\mathfrak{m}\), and hence also \(N(\mathfrak{m})\), is relatively prime to \(z-c\).

If \(D\) is now the discriminant of \(\Omega\), then from this and from \Go{en-W82-s10}{§ 10}, (11.) and \Go{en-W82-s2}{§ 2}, (13.) we have (apart from constant factors)
\[Nf'(\zeta, z) = \Delta(1, \zeta, \zeta^2, \ldots \zeta^{n-1}) = Dk^2 = (z-c)^{n-s}N(\mathfrak{m}),\]
where \(s\) denotes the number of distinct prime ideals \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) dividing \(z-c\); and since \(k\) and \(N(\mathfrak{m})\) are not divisible by \(z-c\), \((z-c)^{n-s}\) is the highest power of \(z-c\) that divides \(D\). Hence
\[D = \prod(z-c)^{n-s}, \tag{1.}\]
where the product sign \(\prod\) ranges over all linear expressions \(z-c\) that have fewer than \(n\) \emph{distinct} prime factors and hence are divisible by the second or a higher power of a prime ideal.

\emph{Thus there are only finitely many linear functions \(z-c\) that are divisible by the square of a prime ideal.}

We now put
\[\mathfrak{z} = \prod\mathfrak{p}^{e-1}, \tag{2.}\]
where the product sign \(\prod\) ranges over all those prime ideals \(\mathfrak{p}\) \NFolio{W82}{226}for which a power higher than the first, namely the \(e\)th, divides their norm, and call this ideal \(\mathfrak{z}\) the \emph{ramification ideal}. From (1.) and (2.) it follows at once that
\[N(\mathfrak{z}) = D. \tag{3.}\]
Since, further, \(n-s \geqq e-1\), so that \(e(n-s)-2(e-1) \geqq (e-1)(e-2) \geqq 0\), \(D\) is divisible by \(\mathfrak{p}^{2(e-1)}\) and hence also by \(\mathfrak{z}^2\), and we can put, with \(\mathfrak{d}\) also denoting an ideal,
\[\mathfrak{o}D = \mathfrak{d}\mathfrak{z}^2, \quad N(\mathfrak{d}) = D^{n-2}. \tag{4.}\]

3. If a function \(\varrho\) in \(\mathfrak{o}\) is divisible by every prime ideal that divides \(z-c\), then \(S(\varrho)\) is divisible by \(z-c\).

\emph{Proof.} Let \(\zeta\) be the same function as in 2, so that we can put
\[x\varrho = x_0+x_1\zeta+x_2\zeta^2+\cdots+x_{n-1}\zeta^{n-1},\]
where the coefficients \(x\), \(x_0\), \(x_1\), \(\ldots\) \(x_{n-1}\) are polynomials in \(z\) without a common divisor, the first of which is not divisible by \(z-c\) (cf. 2). From our assumption about the function \(\varrho\) it follows, if the constants \(b\) have the same meaning as in 2, that
\[\begin{aligned} x_0+x_1b+x_2b^2+\cdots+x_{n-1}b^{n-1} &\equiv 0\Mod{z-c}, \\ x_0+x_1b_1+x_2b_1^2+\cdots+x_{n-1}b_1^{n-1} &\equiv 0\Mod{z-c}, \\ x_0+x_1b_2+x_2b_2^2+\cdots+x_{n-1}b_2^{n-1} &\equiv 0\Mod{z-c}, \\ \hdotsfor{2},\end{aligned}\]
and from this, on multiplying the congruences by \(e\), \(e_1\), \(e_2\), \(\ldots\) and adding, that
\[x_0n+x_1S(\zeta)+x_2S(\zeta^2)+\cdots+x_{n-1}S(\zeta^{n-1}) = xS(\varrho)\equiv 0\Mod{z-c},\]
and hence, since \(x\) is not divisible by \(z-c\),
\[S(\varrho)\equiv 0\Mod{z-c},\]
which was to be proved.

4. Let
\[r = (z-c)(z-c_1)(z-c_2)\ldots\]
now be the product of all the distinct linear factors of \(D\), and
\[\mathfrak{r} = \mathfrak{p}\mathfrak{p}_1\mathfrak{p}_2\ldots\]
the product of all the distinct prime ideals dividing \(r\). If, as above, \(\mathfrak{z}\) is the ramification ideal, then
\[\mathfrak{r}\mathfrak{z} = \prod\mathfrak{p}^e = \mathfrak{o}r,\tag{5.}\]
and therefore
\[N(\mathfrak{r}) = \frac{r^n}{D}.\]
\NFolio{W82}{227}Every function \(\varrho\) in \(\mathfrak{r}\) has, by 3, the property that \(S(\varrho)\) is divisible by \(r\). Now if, as in \Go{en-W82-s10}{§ 10},
\[\mathfrak{e} = [\varepsilon_1, \varepsilon_2, \ldots \varepsilon_n]\]
is the complementary module to \(\mathfrak{o}\) and \(\varrho\) is an arbitrary function in \(\mathfrak{r}\), then we can put
\[\varrho = x_1\varepsilon_1+x_2\varepsilon_2+\cdots+x_n\varepsilon_n,\]
where by \Go{en-W82-s10}{§ 10}, 3,
\[x_\iota = S(\varrho\omega_\iota),\]
so that, since \(\varrho\omega_\iota\) is a function in \(\mathfrak{r}\), \(x_\iota\) is a polynomial in \(z\) divisible by \(r\). It follows that the ideal \(\mathfrak{r}\) is divisible by the module \(r\mathfrak{e}\). Thus the ideal \(D\mathfrak{r}\) is also divisible by the ideal \(rD\mathfrak{e}\). At the same time
\[N(D\mathfrak{r}) = r^nD^{n-1}, \quad N(rD\mathfrak{e}) = r^nD^{n-1} \quad \text{(§ 10, 10.);};\]
hence by \Go{en-W82-s8}{§ 8}, 9,
\[D\mathfrak{r} = rD\mathfrak{e},\]
or
\[\mathfrak{r} = r\mathfrak{e}. \tag{6.}\]
From this and the remark above about \(\varrho\) it follows that if \(\varepsilon\) denotes any function in \(\mathfrak{e}\), then \(S(\varepsilon)\) is a \emph{polynomial} in \(z\). Multiplying formula (6.) by \(\mathfrak{z}\), we have by (5.)
\[\mathfrak{r}\mathfrak{z} = r\mathfrak{e}\mathfrak{z} = \mathfrak{o}r,\]
and consequently
\[\mathfrak{e}\mathfrak{z} = \mathfrak{o}. \tag{7.}\]
If we multiply the last equation by \(D\), we have from (4.)
\[\mathfrak{e}D\mathfrak{z} = \mathfrak{z}^2\mathfrak{d},\]
consequently
\[D\mathfrak{e} = \mathfrak{z}\mathfrak{d},\tag{8.}\]
and on multiplying this equation by \(\mathfrak{e}\) we have by (7.)
\[D\mathfrak{e}^2 = \mathfrak{d}. \tag{9.}\]

5. If \(\theta\) is an integral function of \(z\) in \(\Omega\) and \(N(t-\theta) = f(t)\), then \(f'(\theta)\) is divisible by the ramification ideal \(\mathfrak{z}\).

\emph{Proof.} If \(f(t)\) is reducible, then \(f'(\theta) = 0\), so it is certainly divisible by \(\mathfrak{z}\). In the other case, by \Go{en-W82-s10}{§ 10}, 11,
\[\mathfrak{e}f'(\theta) = \mathfrak{k}\]
\NFolio{W82}{228}is an ideal, so that on multiplying by \(\mathfrak{z}\) we have by (7.)
\[\mathfrak{o}f'(\theta) = \mathfrak{k}\mathfrak{z}. \tag{10.}\]
At the same time, if, as in \Go{en-W82-s10}{§ 10}, 11, we put
\[\begin{aligned} \theta^r &= \sum^{\iota} k_\iota^{(r)}\omega_\iota, \\ k &= \sum\pm k_1^{(0)}k_2^{(1)}\ldots k_n^{(n-1)},\end{aligned}\]
it follows that
\[\begin{aligned} Nf'(\theta) &= N(\mathfrak{k})N(\mathfrak{z}) = DN(\mathfrak{k}) \\ &= \text{const. } k^2D \quad \text{(§ 10, (11.) and § 2, (13.)),}\end{aligned}\]
and hence
\[N(\mathfrak{k}) = \text{const. } k^2,\tag{11.}\]
a perfect square.

\Head{\SecMark{W82-s12}{§ 12. The Fractional Functions of z in the Field }§ 12.}
\Head{The Fractional Functions of \(z\) in the Field \(\Omega\).}
1. By \Go{en-W82-s3}{§ 3}, 3, any function \(\eta\) in \(\Omega\) can be represented in infinitely many ways as a quotient of two integral functions of \(z\) (the denominator can even be a polynomial in \(z\)). Let, then,
\[\eta = \frac{\nu}{\mu},\]
with \(\mu\), \(\nu\) integral functions of \(z\) (functions in \(\mathfrak{o}\)). Now if \(\mathfrak{m}\) is the greatest common divisor of the two principal ideals \(\mathfrak{o}\mu\), \(\mathfrak{o}\nu\), so that, with \(\mathfrak{a}\), \(\mathfrak{b}\) relatively prime ideals,
\[\mathfrak{o}\mu = \mathfrak{a}\mathfrak{m}, \quad \mathfrak{o}\nu = \mathfrak{b}\mathfrak{m}, \tag{1.}\]
then it follows (\Go{en-W82-s4}{§ 4}, 6) that
\[\mathfrak{a}\nu = \mathfrak{b}\mu \text{ or } \mathfrak{a}\eta = \mathfrak{b}. \tag{2.}\]

Thus if \(\alpha\) is any function in \(\mathfrak{a}\), then \(\alpha\eta\) is contained in \(\mathfrak{b}\) and so is in any case an integral function of \(z\). Conversely, if \(\alpha\) is an integral function of \(z\) with the property that \(\alpha\eta = \beta\) is an integral function, then
\[\alpha\nu = \beta\mu,\]
and so by (1.)
\[\alpha\mathfrak{b} = \beta\mathfrak{a};\]
now since \(\mathfrak{a}\), \(\mathfrak{b}\) are relatively prime, \(\alpha\) must be divisible by \(\mathfrak{a}\) and \(\beta\) by \(\mathfrak{b}\), and from this we conclude:

\NFolio{W82}{229}\(\mathfrak{a}\) is the collection of all those integral functions \(\alpha\) with the property that \(\alpha\eta\) is an integral function, and the collection of all these integral functions \(\alpha\eta\) is the ideal \(\mathfrak{b}\); or, to put it differently:

\emph{\(\mathfrak{b}\) is the least common multiple of \(\mathfrak{o}\eta\) and \(\mathfrak{o}\), and likewise \(\mathfrak{a}\) is the least common multiple of \(\frac{\mathfrak{o}}{\eta}\) and \(\mathfrak{o}\).} It follows that if \(\mathfrak{a}'\), \(\mathfrak{b}'\) are two ideals satisfying the condition
\[\mathfrak{a}'\eta = \mathfrak{b}',\]
then \(\mathfrak{a}'\) must be divisible by \(\mathfrak{a}\). Let, then,
\[\mathfrak{a}' = \mathfrak{n}\mathfrak{a};\]
it follows that
\[\mathfrak{b}' = \mathfrak{n}\mathfrak{a}\eta = \mathfrak{n}\mathfrak{b}.\]
Conversely, for any ideal \(\mathfrak{n}\) we also have
\[\mathfrak{n}\mathfrak{a}\eta = \mathfrak{n}\mathfrak{b}.\]

2. Let \(\mathfrak{a}\), \(\mathfrak{b}\) now be two ideals satisfying the condition
\[\mathfrak{a}\eta = \mathfrak{b},\]
whether relatively prime or not. The quotient \(\frac{\mathfrak{b}}{\mathfrak{a}}\) is, by \Go{en-W82-s4}{§ 4}, 8, the collection of all those functions \(\gamma\) with the property that \(\mathfrak{a}\gamma\) is divisible by \(\mathfrak{b}\). These certainly include all functions of the form \(\omega\eta\), where \(\omega\) denotes any function in \(\mathfrak{o}\). Conversely, however, every such function \(\gamma\) has this form; for since \(\mathfrak{a}\gamma\) is divisible by \(\mathfrak{b}\) and hence also by \(\mathfrak{o}\), it is an ideal (since it has properties I and II of \Go{en-W82-s7}{§ 7}), so that, with \(\mathfrak{c}\) also an ideal,
\[\mathfrak{a}\gamma = \mathfrak{c}\mathfrak{b},\]
and on multiplying by \(\eta\),
\[\mathfrak{b}\gamma = \mathfrak{c}\mathfrak{b}\eta.\]
Now if, as above, \(\eta = \frac{\nu}{\mu}\) and, with \(\varrho\), \(\sigma\) integral functions, \(\gamma = \frac{\varrho}{\sigma}\), then it follows that
\[\mathfrak{b}\varrho\mu = \mathfrak{c}\mathfrak{b}\nu\sigma,\]
and hence
\[\mathfrak{o}\varrho\mu = \mathfrak{c}\nu\sigma, \quad \mathfrak{o}\gamma = \mathfrak{c}\eta.\]
The two together give the theorem
\[\mathfrak{o}\eta = \frac{\mathfrak{b}}{\mathfrak{a}}. \tag{3.}\]
\NFolio{W82}{230}If in this representation \(\mathfrak{b}\), \(\mathfrak{a}\) are relatively prime, as by 1 we can always arrange in one and only one way, then \(\mathfrak{b}\) is to be called the \emph{upper ideal} and \(\mathfrak{a}\) the \emph{lower ideal} of the function \(\eta\).

3. If again, in general,
\[\mathfrak{a}\eta = \mathfrak{b}, \text{ so } \mathfrak{o}\eta = \frac{\mathfrak{b}}{\mathfrak{a}},\]
and \(\alpha\) is any function in \(\mathfrak{a}\) and \(\beta\) a corresponding function in \(\mathfrak{b}\), then
\[\eta = \frac{\beta}{\alpha} \text{ and } \mathfrak{a}\beta = \mathfrak{b}\alpha.\]
Taking norms, we get from this
\[N(\eta) = \text{const. } \frac{N(\mathfrak{b})}{N(\mathfrak{a})}.\]

4. If \(\eta\), \(\eta'\) are two functions in \(\Omega\) and if, as in 1,
\[\mathfrak{a}\eta = \mathfrak{b}; \quad \mathfrak{a}'\eta' = \mathfrak{b}',\]
whether or not the pairs \(\mathfrak{a}\), \(\mathfrak{b}\) and \(\mathfrak{a}'\), \(\mathfrak{b}'\) are relatively prime, then
\[\mathfrak{a}\mathfrak{a}'\eta\eta' = \mathfrak{b}\mathfrak{b}'.\]
Thus from
\[\mathfrak{o}\eta = \frac{\mathfrak{b}}{\mathfrak{a}}, \quad \mathfrak{o}\eta' = \frac{\mathfrak{b}'}{\mathfrak{a}'}\]
we get the equations
\[\mathfrak{o}\eta\eta' = \frac{\mathfrak{b}\mathfrak{b}'}{\mathfrak{a}\mathfrak{a}'}, \quad \mathfrak{o}\frac{1}{\eta} = \frac{\mathfrak{a}}{\mathfrak{b}}, \quad \mathfrak{o}\frac{\eta}{\eta'} = \frac{\mathfrak{b}\mathfrak{a}'}{\mathfrak{a}\mathfrak{b}'}.\]

5. If \(\mathfrak{a}\eta = \mathfrak{b}\), \(\mathfrak{a}\eta' = \mathfrak{b}'\), then
\[\mathfrak{a}(\eta\pm\eta') = \mathfrak{b}''\]
will also be an ideal, for if \(\alpha\eta\), \(\alpha\eta'\) are integral functions, \(\alpha(\eta\pm\eta')\) is always one as well. Thus if
\[\mathfrak{o}\eta = \frac{\mathfrak{b}}{\mathfrak{a}}, \quad \mathfrak{o}\eta' = \frac{\mathfrak{b}'}{\mathfrak{a}},\]
it follows that
\[\mathfrak{o}(\eta\pm\eta') = \frac{\mathfrak{b}''}{\mathfrak{a}};\]
if the two ideals \(\mathfrak{b}\), \(\mathfrak{b}'\) have a common divisor, then it is also a divisor of \(\mathfrak{b}''\).

6. Let \(\varrho\) now be a function in \(\Omega\) whose upper ideal is divisible by an arbitrarily given prime ideal \(\mathfrak{p}\), but not by \(\mathfrak{p}^2\) (such functions \NFolio{W82}{231}always exist; they can even be integral functions of \(z\)), so that
\[\mathfrak{o}\varrho = \frac{\mathfrak{m}\mathfrak{p}}{\mathfrak{n}},\]
where \(\mathfrak{m}\), \(\mathfrak{n}\) are ideals not divisible by \(\mathfrak{p}\). Let \(\eta\) further be any function in \(\Omega\) whose lower ideal is not divisible by \(\mathfrak{p}\), so that
\[\mathfrak{o}\eta = \frac{\mathfrak{b}}{\mathfrak{a}}\]
and \(\mathfrak{a}\) is not divisible by \(\mathfrak{p}\). Choose any function \(\alpha\) in \(\mathfrak{a}\) that is not divisible by \(\mathfrak{p}\) and a corresponding function \(\beta\) in \(\mathfrak{b}\) so that
\[\eta = \frac{\beta}{\alpha}.\]
Let
\[\alpha\equiv\alpha_0, \quad \beta\equiv\beta_0\Mod{\mathfrak{p}}, \quad c_0 = \frac{\beta_0}{\alpha_0},\]
where \(\alpha_0\), \(\beta_0\), \(c_0\) are constants, the first of which is nonzero. By 5,
\[\mathfrak{o}(\eta-c_0) = \mathfrak{o}\frac{\beta-c_0\alpha}{\alpha} = \frac{\mathfrak{b}_1}{\mathfrak{a}},\]
and from
\[\mathfrak{a}(\beta-c_0\alpha) = \mathfrak{b}_1\alpha, \quad \beta-c_0\alpha\equiv 0\Mod{\mathfrak{p}}\]
it follows, since \(\alpha\) is not divisible by \(\mathfrak{p}\), that \(\mathfrak{b}_1\) must be divisible by \(\mathfrak{p}\). So if we put
\[\eta-c_0 = \varrho\eta_1,\]
the lower ideal of \(\eta_1\) is not divisible by \(\mathfrak{p}\) either. In this way we can find a uniquely determined sequence of constants \(c_0\), \(c_1\), \(\ldots\) \(c_{r-1}\), \(\ldots\) such that
\[\begin{aligned} \eta &= c_0+\varrho\eta_1, \\ \eta_1 &= c_1+\varrho\eta_2, \\ \hdotsfor{2} \\ \eta_{r-1} &= c_{r-1}+\varrho\eta_r, \quad \ldots, \end{aligned}\]
where the \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_r\), \(\ldots\) denote functions whose lower ideals can have no prime factors other than those of the lower ideal of \(\eta\) and the upper ideal of \(\varrho\), with \(\mathfrak{p}\) excluded. Thus for every positive integer \(r\) we have
\[\eta = c_0+c_1\varrho+\cdots+c_{r-1}\varrho^{r-1}+\eta_r\varrho^r.\]
If the lower ideal of \(\zeta\) is divisible by \(\mathfrak{p}^s\), but not by \(\mathfrak{p}^{s+1}\), we can apply the same argument to the function \(\eta = \zeta\varrho^s\) and get
\[\zeta = c_0\varrho^{-s}+c_1\varrho^{-s+1}+\cdots+c_{r-1}\varrho^{-s+r-1}+\eta_r\varrho^{-s+r}.\]

\NFolio{W82}{232}\Head{\SecMark{W82-s13}{§ 13. The Rational Transformations of the Functions of the Field }§ 13.}
\Head{The Rational Transformations of the Functions of the Field \(\Omega\).}
If \(z_1\) is any nonconstant function of the field \(\Omega\) (a \emph{variable} in \(\Omega\)), then, as shown in \Go{en-W82-s2}{§ 2}, there is an irreducible algebraic equation between \(z_1\) and \(z\); let it be of degree \(e\) in \(z_1\) and of degree \(e_1\) in \(z\) when cleared of denominators. As shown in that same section, \(e\) is a divisor of \(n\), \(n = ef\). Let this equation be
\[G(\overset{e}{z}_1, \overset{e_1}{z}) = 0. \tag{1.}\]
With the help of this equation every rational function \(\zeta\) of \(z\) and \(z_1\) can be put (\Go{en-W82-s1}{§ 1}) into both forms
\[\left\{\begin{aligned} \zeta &= x_0+x_1z_1+\cdots+x_{e-1}z_1^{e-1}, \\ \zeta &= x_0^{(1)}+x_1^{(1)}z+\cdots+x_{e_1-1}^{(1)}z^{e_1-1},\end{aligned}\right. \tag{2.}\]
and in only one way, with \(x_0\), \(x_1\), \(\ldots\) \(x_{e-1}\) rational functions of \(z\) and \(x_0^{(1)}\), \(x_1^{(1)}\), \(\ldots\) \(x_{e_1-1}^{(1)}\) rational functions of \(z_1\).

If now \(\theta\) is a function such that 1, \(\theta\), \(\theta^2\), \(\ldots\) \(\theta^{n-1}\) form a basis\Fn{In place of the basis 1, \(\theta\), \(\ldots\) \(\theta^{n-1}\) one could also start this discussion from any other basis of \(\Omega\). But for our purpose it is enough to choose this particular one.} of \(\Omega\) (with respect to \(z\)), then by \Go{en-W82-s2}{§ 2} the \(n\) functions
\[\left\{\begin{array}{lllll} 1, & z_1, & z_1^2, & \ldots & z_1^{e-1}, \\ \theta, & \theta z_1, & \theta z_1^2, & \ldots & \theta z_1^{e-1}, \\ \hdotsfor{5} \\ \theta^{f-1}, & \theta^{f-1}z_1, & \theta^{f-1}z_1^2, & \ldots & \theta^{f-1}z_1^{e-1}\end{array}\right. \tag{3.}\]
likewise form such a basis, and from (2.) it follows that the \(e_1f = n_1\) functions
\[\left\{\begin{array}{lllll} 1, & z, & z^2, & \ldots & z^{e_1-1}, \\ \theta, & \theta z, & \theta z^2, & \ldots & \theta z^{e_1-1} \\ \hdotsfor{5} \\ \theta^{f-1}, & \theta^{f-1}z, & \theta^{f-1}z^2, & \ldots & \theta^{f-1}z^{e_1-1}, \end{array}\right. \tag{4.}\]
which for brevity we may denote by
\[\eta_1^{(1)}, \quad \eta_2^{(1)}, \quad \ldots \quad \eta_{n_1}^{(1)},\]
satisfy an equation of the form
\[x_1^{(1)}\eta_1^{(1)}+x_2^{(1)}\eta_2^{(1)}+\cdots+x_{n_1}^{(1)}\eta_{n_1}^{(1)} = 0\]
\NFolio{W82}{233}only when the rational functions \(x_1^{(1)}\), \(x_2^{(1)}\), \(\ldots\) \(x_{n_1}^{(1)}\) of \(z_1\) all vanish. From this it follows by (2.) that every function \(\eta\) in \(\Omega\) can be represented, and in only one way, in the form
\[\eta = x_1^{(1)}\eta_1^{(1)}+x_2^{(1)}\eta_2^{(1)}+\cdots+x_{n_1}^{(1)}\eta_{n_1}^{(1)},\]
where the \(x^{(1)}\) are rational functions of \(z_1\).

Every such function \(\eta\) satisfies an algebraic equation of degree \(n_1\) whose coefficients depend rationally on \(z_1\), for
\[\begin{aligned} \eta\eta_1^{(1)} &= x_{1,1}^{(1)}\eta_1^{(1)}+x_{1,2}^{(1)}\eta_2^{(1)}+\cdots+x_{1,n_1}^{(1)}\eta_{n_1}^{(1)}, \\ \eta\eta_2^{(1)} &= x_{2,1}^{(1)}\eta_1^{(1)}+x_{2,2}^{(1)}\eta_2^{(1)}+\cdots+x_{2,n_1}^{(1)}\eta_{n_1}^{(1)}, \\ \hdotsfor{2} \\ \eta\eta_{n_1}^{(1)} &= x_{n_1,1}^{(1)}\eta_1^{(1)}+x_{n_1,2}^{(1)}\eta_2^{(1)}+\cdots+x_{n_1,n_1}^{(1)}\eta_{n_1}^{(1)}, \end{aligned}\]
and hence
\[\begin{vmatrix} x_{1,1}^{(1)}-\eta, & x_{1,2}^{(1)}, & \ldots & x_{1,n_1}^{(1)} \\ x_{2,1}^{(1)}, & x_{2,2}^{(1)}-\eta, & \ldots & x_{2,n_1}^{(1)} \\ \hdotsfor{4} \\ x_{n_1,1}^{(1)}, & x_{n_1,2}^{(1)}, & \ldots & x_{n_1,n_1}^{(1)}-\eta \end{vmatrix} = 0.\]

We can now show that a function \(\eta = \theta_1\) can be chosen so that \(\theta_1\) does not also satisfy an equation of lower degree whose coefficients depend rationally on \(z_1\).

To prove this assertion we rely on the following theorem, which is easily proved by the inference from \(m-1\) to \(m\). If
\[F(x_1, x_2, \ldots x_m)\]
is a polynomial in \(x_1\), \(x_2\), \(\ldots\) \(x_m\) whose coefficients are functions in \(\Omega\) that do not all vanish, then we can substitute for \(x_1\), \(x_2\), \(\ldots\) \(x_m\) constants or quantities depending rationally on \(z_1\) such that \(F\) becomes a nonvanishing function in \(\Omega\). Thus if \(F(x_1, x_2, \ldots x_m)\) is zero for \emph{all} such \(x_1\), \(x_2\), \(\ldots\) \(x_m\), it also follows for arbitrary \(dx_1\), \(dx_2\), \(\ldots\) \(dx_m\) that are constant or depend rationally on \(z_1\) that
\[dF = F'(x_1)dx_1+F'(x_2)dx_2+\cdots+F'(x_m)dx_m = 0.\]
Now if
\[\theta_1 = x_1\eta_1^{(1)}+x_2\eta_2^{(1)}+\cdots+x_{n_1}\eta_{n_1}^{(1)}\]
and
\[\left\{\begin{aligned} 1 &= x_{1,0}\eta_1^{(1)}+x_{2,0}\eta_2^{(1)}+\cdots+x_{n_1,0}\eta_{n_1}^{(1)}, \\ \theta_1 &= x_{1,1}\eta_1^{(1)}+x_{2,1}\eta_2^{(1)}+\cdots+x_{n_1,1}\eta_{n_1}^{(1)}, \\ \hdotsfor{2} \\ \theta_1^m &= x_{1,m}\eta_1^{(1)}+x_{2,m}\eta_2^{(1)}+\cdots+x_{n_1,m}\eta_{n_1}^{(1)}, \end{aligned}\right. \tag{5.}\]
\NFolio{W82}{234}then the \(x_{k,h}\) are homogeneous polynomials of degree \(h\) in \(x_1\), \(x_2\), \(\ldots\) \(x_{n_1}\), and in addition depend rationally on \(z_1\).

Thus if
\[\varphi(\theta_1) = a_m\theta_1^m+a_{m-1}\theta_1^{m-1}+\cdots+a_1\theta_1+a_0 = 0\]
is the equation of lowest degree, with coefficients depending rationally on \(z_1\), that \(\theta_1\) satisfies, then the functions \(a_0\), \(a_1\), \(\ldots\) \(a_m\) satisfy the condition
\[a_0x_{\iota,0}+a_1x_{\iota,1}+\cdots+a_mx_{\iota,m} = 0, \quad (\iota = 1, 2, \ldots n_1),\]
and at the same time \(m \leqq n_1\). Now not all the determinants of order \(m\) that can be formed from the coefficients \(x_{h,k}\) can vanish, for otherwise \(\theta_1\) would satisfy an equation of lower than the \(m\)th degree. It follows from these last equations that we may take the \(a_0\), \(a_1\), \(\ldots\) \(a_m\) to be homogeneous polynomials in \(x_1\), \(x_2\), \(\ldots\) \(x_{n_1}\).

If now the equation \(\varphi(\theta_1) = 0\) is to hold for all \(x_1\), \(x_2\), \(\ldots\) \(x_{n_1}\) depending rationally on \(z_1\), then by the theorem above we must also have
\[d\varphi = \varphi'(\theta_1)d\theta_1+da_m\theta_1^m+\cdots+da_1\theta_1+da_0 = 0,\]
and if \(m < n_1\), the \(dx_1\), \(dx_2\), \(\ldots\) \(dx_{n_1}\) can be chosen, without all vanishing, so that
\[da_m : da_{m-1} : \ldots : da_1 : da_0 = a_m : a_{m-1} : \ldots : a_1 : a_0,\]
and consequently
\[\varphi'(\theta_1)d\theta_1 = 0.\]
But since \(\varphi'(\theta_1)\) is of degree \(m-1\), we must have \(d\theta_1 = 0\), and so \(dx_1 = 0\), \(dx_2 = 0\), \(\ldots\) \(dx_{n_1} = 0\). Thus we can only have \(m = n_1\).

So once \(\theta_1\) has been chosen so that the equation of lowest degree
\[F_1(\overset{n_1}{\theta}_1, z_1) = 0\]
really does attain degree \(n_1\), all functions in \(\Omega\) can be represented, and in only one way, in the form
\[\eta = x_0^{(1)}+x_1^{(1)}\theta_1+\cdots+x_{n_1-1}^{(1)}\theta_1^{n_1-1},\]
where the coefficients \(x_0^{(1)}\), \(x_1^{(1)}\), \(\ldots\) \(x_{n_1-1}^{(1)}\) depend rationally on \(z_1\); for under this assumption the equations (5.) let us represent \(\eta_1^{(1)}\), \(\eta_2^{(1)}\), \(\ldots\) \(\eta_{n_1}^{(1)}\) in the way indicated.

\emph{Thus \(z_1\), \(\theta_1\) can be expressed rationally in terms of \(z\), \(\theta\), and conversely \(z\), \(\theta\) can be expressed rationally in terms of \(z_1\), \(\theta_1\).}

The variable \(z\), which up to now we have called the independent variable, can therefore be any (nonconstant) function of the field \(\Omega\). \NFolio{W82}{235}But while the totality of all the functions of the field \(\Omega\) remains completely unchanged, the concepts of \emph{basis, norm, trace, discriminant, integral function, module, and ideal} depend essentially on the choice of the \emph{independent} variable \(z\).

Only in the special case where two variables \(z\), \(z_1\) are connected by an equation that is linear in each of them is a basis of \(\Omega\) with respect to \(z\) also a basis with respect to \(z_1\); likewise, in this case norms, traces, and discriminants are identical for \(z\) and \(z_1\).

If \(\alpha\), \(\beta\) are any two functions in \(\Omega\), there are equations between them whose left-hand side is a polynomial in \(\alpha\) and \(\beta\).

Among these there is one (by \Go{en-W82-s1}{§ 1}),
\[F(\alpha, \beta) = 0,\]
which is of the lowest possible degree both in \(\alpha\) and in \(\beta\), and this is to be called the \emph{irreducible equation between \(\alpha\) and \(\beta\)}. Apart from a constant factor, it is completely determined.

\Head{\SecMark{W82-h1146}{Part II}Part II.}
\Head{\SecMark{W82-s14}{§ 14. The Points of the Riemann Surface}§ 14.}
\Head{The Points of the Riemann Surface.}
Our considerations so far about the functions of the field \(\Omega\) have been purely formal. All the results were rational, that is, they were consequences derived by means of the four operations, according to the rules for calculating with letters, from the irreducible equation between two functions in \(\Omega\). Nowhere did the numerical values of these functions enter into consideration. Without using any other principles one could even carry the formal treatment considerably further by taking two functions of the field \(\Omega\) not as connected by an equation but as independent variables, in which case everything comes down to algebraic divisibility of rational functions of two variables. We have followed this route through as well, but it is very cumbersome in presentation and expression and, as far as rigor is concerned, \NFolio{W82}{236}offers nothing more than the course followed above. But now that the formal part of the investigation has been carried this far, the question presses itself upon us \emph{to what extent it is possible to assign such definite numerical values to the functions in \(\Omega\) that all the rational relations (identities) between these functions become true numerical equations.} In this investigation it proves convenient to treat the infinitely large, too, as \emph{one} definite number \(\infty\) (a constant), with which we calculate according to definite rules\Fn{In function theory it is often customary and useful to treat infinity as a definite value. In Riemann, for example, this is reflected in the fact that he treats his surfaces representing algebraic functions as closed.}. Calculations made by rational operations in the domain of numbers thus extended always lead to a definite numerical result, unless one of the symbols \(\infty\pm\infty\), \(0.\infty\), \(\frac{0}{0}\), \(\frac{\infty}{\infty}\) occurs in the course of the calculation, symbols to which no definite value belongs. The occurrence of such an indeterminacy in an equation is not to be taken as a contradiction, since in that case the equation no longer makes a definite assertion at all, and so there can be no question of its truth or falsity either. Among the functions of the field \(\Omega\) we find, besides infinitely many variables, all the constants as well, that is, the numbers. The requirement we posed above thus leads to the following concept.

1. \emph{Definition.} If \emph{all} the individuals \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) of the field \(\Omega\) are replaced by \emph{definite} numerical values \(\alpha_0\), \(\beta_0\), \(\gamma_0\), \(\ldots\) in such a way that
\[\begin{gathered} \text{(I.)}\quad \alpha_0 = \alpha, \text{ if } \alpha \text{ is constant, and in general} \\ \text{(II.)}\quad (\alpha+\beta)_0 = \alpha_0+\beta_0, \qquad \text{(IV.)}\quad (\alpha\beta)_0 = \alpha_0\beta_0, \\ \text{(III.)}\quad (\alpha-\beta)_0 = \alpha_0-\beta_0, \qquad \text{(V.)}\quad \left(\frac{\alpha}{\beta}\right)_0 = \frac{\alpha_0}{\beta_0},\end{gathered}\]
then we assign a \emph{point} \(\mathfrak{P}\) to such a concurrence of definite values (to visualize the point we may imagine it situated somewhere in space\Fn{A geometric visualization of the “point,” incidentally, is by no means necessary, and does not even do much to make it easier to understand. It is enough to take the word “point” as a short and convenient expression for the coexistence of values just described.}), and we say that \emph{at} \(\mathfrak{P}\), \(\alpha = \alpha_0\), or that \(\alpha\) has the value \(\alpha_0\) \emph{at} \(\mathfrak{P}\). Two points are said to be distinct \NFolio{W82}{237}if and only if there is a function \(\alpha\) in \(\Omega\) that has different values at the two points.

From this definition of a point we are now to deduce its existence, as well as the scope of the concept. But first it must be stressed that by this definition the “point” is an \emph{invariant} concept belonging to the field \(\Omega\), one that does not depend in any way on the choice of the independent variable by which the functions of the field are represented.

2. \emph{Theorem.} If a point \(\mathfrak{P}\) is given and \(z\) is a variable in \(\Omega\) that is finite at \(\mathfrak{P}\) (there is such a variable for every point; for if \(z_0 = \infty\), then \(\left(\frac{1}{z}\right)_0 = 0\), so it is finite), then every integral function \(\omega\) of \(z\) also has a finite value \(\omega_0\) at \(\mathfrak{P}\) --- for between \(\omega\) and \(z\) there is a relation of the form
\[1 = a\frac{1}{\omega}+b\frac{1}{\omega^2}+\cdots+k\frac{1}{\omega^m},\]
where \(a\), \(b\), \(\ldots\) \(k\), being \emph{polynomials} in \(z\), have finite values at \(\mathfrak{P}\) by (II.), (III.), (IV.). Hence \(\left(\frac{1}{\omega}\right)_0\) cannot equal 0, so \(\omega_0\) cannot equal \(\infty\).

3. \emph{Theorem.} If \(z\) is any variable that is finite at \(\mathfrak{P}\), then the collection \(\mathfrak{p}\) of all the integral functions \(\pi\) of \(z\) that vanish at \(\mathfrak{P}\) is a prime ideal in \(z\); we say that the point \(\mathfrak{P}\) \emph{generates} this prime ideal \(\mathfrak{p}\). If \(\omega\) is an integral function of \(z\) with value \(\omega_0\) at \(\mathfrak{P}\), then \(\omega\equiv\omega_0\Mod{\mathfrak{p}}\).

\emph{Proof.} If \(\pi_0' = 0\), \(\pi_0'' = 0\), then also \((\pi'+\pi'')_0 = \pi_0'+\pi_0'' = 0\), and if \(\omega\) is any integral function of \(z\), so that \(\omega_0\) is finite, then from \(\pi_0 = 0\) it follows also that \((\omega\pi)_0 = \omega_0\pi_0 = 0\); thus \(\mathfrak{p}\) is an \emph{ideal} in \(z\) (\Go{en-W82-s7}{§ 7}, I., II.). The ideal \(\mathfrak{p}\) is different from \(\mathfrak{o}\) since it does not contain the function “1.”

If \(\omega\) has the value \(\omega_0\) at \(\mathfrak{P}\), then \((\omega-\omega_0)_0 = 0\); hence \(\omega\equiv\omega_0\Mod{\mathfrak{p}}\), so every integral function of \(z\) is congruent to a constant modulo \(\mathfrak{p}\). Thus (\Go{en-W82-s9}{§ 9}, 7) \(\mathfrak{p}\) is a \emph{prime ideal.}

4. \emph{Theorem.} The same prime ideal \(\mathfrak{p}\) cannot be generated by two distinct points.

For in the first place the value of every integral function \(\omega\) at a point \(\mathfrak{P}\) that generates the ideal \(\mathfrak{p}\) is completely determined by the congruence \(\omega\equiv\omega_0\Mod{\mathfrak{p}}\). But if \(\eta\) is any function in \(\Omega\), then \NFolio{W82}{238}by \Go{en-W82-s12}{§ 12}, 1 we can choose two integral functions \(\alpha\), \(\beta\), not both divisible by \(\mathfrak{p}\), so that
\[\eta = \frac{\alpha}{\beta}.\]
Now since the finite values \(\alpha_0\), \(\beta_0\) do not both vanish, it follows from (V.) that
\[\eta_0 = \frac{\alpha_0}{\beta_0},\]
so this value too is completely determined by \(\mathfrak{p}\).

It also follows that two points at which a variable \(z\) has finite values are distinct if and only if there is an \emph{integral} function of \(z\) that has different values at the two points.

5. \emph{Theorem.} If \(z\) is any variable in \(\Omega\) and \(\mathfrak{p}\) is a prime ideal in \(z\), then there is \emph{one} (and by 4 \emph{only} one) point \(\mathfrak{P}\) that generates this prime ideal and is to be called the \emph{zero point} of the ideal \(\mathfrak{p}\).

\emph{Proof.} Let \(\eta\) be any function in \(\Omega\), and let \(\varrho\) be a function whose upper ideal is divisible by \(\mathfrak{p}\) but not by \(\mathfrak{p}^2\). Then by \Go{en-W82-s12}{§ 12}, 6 we can always determine, and in only one way, an integer \(m\), a nonzero finite constant \(c\), and a function \(\eta_1\) whose lower ideal is not divisible by \(\mathfrak{p}\), so that
\[\eta = c\varrho^m+\eta_1\varrho^{m+1}.\]
We put
\[\eta_0 = 0, \quad c, \quad \infty,\]
according as \(m\) is positive, zero, or negative. This assignment of values to the functions of the field \(\Omega\) corresponds to a point \(\mathfrak{P}\), since, as we see at once, conditions (I.) to (V.) are satisfied\Fn{If \(\eta' = c'\varrho^{m'}+\eta_1'\varrho^{m'+1}\), then for example
\[\frac{\eta}{\eta'} = \varrho^{m-m'}\left(\frac{c}{c'}+\varrho\eta_1''\right),\]
where
\[\eta_1'' = \frac{c'\eta_1-c\eta_1'}{c'(c'+\varrho\eta_1')}\]
is a function of the same kind as \(\eta_1\) (the proof is even simpler in the other cases).}.

\NFolio{W82}{239}By this convention every function whose upper ideal is divisible by \(\mathfrak{p}\), and in particular every function in \(\mathfrak{p}\), is assigned the value zero at \(\mathfrak{P}\); that is, the point \(\mathfrak{P}\) so determined generates the prime ideal \(\mathfrak{p}\).

Every function whose lower ideal is divisible by \(\mathfrak{p}\), and only such a function, has the value \(\infty\) at \(\mathfrak{P}\). It follows that an \emph{integral} function of \(z\) is infinite at no point at which \(z\) has a finite value; and since a fractional function of \(z\) certainly has a prime ideal as a factor of its lower ideal, and so must be infinite at one or more points at which \(z\) is finite, conversely every function that is infinite at no point at which \(z\) has a finite value is an integral function of \(z\).

6. From 3, 4, and 5 we now have the following result. To find all the points \(\mathfrak{P}\) there are, and each only once, take any variable \(z\) of the field \(\Omega\); form all the prime ideals \(\mathfrak{p}\) in \(z\) and construct the zero point of each. This gives all the points \(\mathfrak{P}\) at which \(z\) remains finite. If \(\mathfrak{P}'\) is a point different from these, then \(z' = \frac{1}{z}\) has the finite value zero there; conversely, every point \(\mathfrak{P}'\) at which \(z'\) has the value zero is different from the points \(\mathfrak{P}\). The prime ideal \(\mathfrak{p}'\) in \(z'\) generated by such a point \(\mathfrak{P}'\) (which consists of all integral functions of \(z'\) vanishing at \(\mathfrak{P}'\)) divides \(z'\), and conversely the zero point of every prime ideal \(\mathfrak{p}'\) in \(z'\) that divides \(z'\) is a point \(\mathfrak{P}'\) at which \(z' = 0\) and hence \(z = \infty\). These supplementary points, finite in number and corresponding to the distinct \(\mathfrak{p}'\), together with the points previously derived from the prime ideals \(\mathfrak{p}\) in \(z\), exhaust the totality of points \(\mathfrak{P}\), whose collection forms the Riemann \emph{surface \(T\)}.

\Head{\SecMark{W82-s15}{§ 15. The Order Numbers}§ 15.}
\Head{The Order Numbers.}
1. \emph{Definition.} If \(\mathfrak{P}\) is a given point, we consider all the functions \(\pi\) in \(\Omega\) that vanish at \(\mathfrak{P}\) and assign each of them a definite \emph{order number} according to the following principle.

Such a function \(\varrho\) has order number 1, or is called \emph{infinitesimal of the first order} or \(0^1\) at \(\mathfrak{P}\), if \emph{all} the quotients \(\frac{\pi}{\varrho}\) remain finite at \(\mathfrak{P}\). If \(\varrho'\) is a function of the same kind as \(\varrho\), then \(\frac{\varrho'}{\varrho}\) is at \(\mathfrak{P}\) \NFolio{W82}{240}neither 0 nor \(\infty\), and conversely, if \(\frac{\varrho'}{\varrho}\) is neither 0 nor \(\infty\) at \(\mathfrak{P}\), then \(\varrho'\) is likewise infinitesimal of the first order. If, further, for some function \(\pi\) there is a positive integer exponent \(r\) such that \(\frac{\pi}{\varrho^r}\) is neither 0 nor \(\infty\) at \(\mathfrak{P}\), then the same holds for \(\frac{\pi}{\varrho'^r}\), and \(\pi\) is assigned order number \(r\) or is called infinitesimal of order \(r\) at the point \(\mathfrak{P}\). We shall also say that \(\pi\) is \(0^r\) at \(\mathfrak{P}\) or that \(\pi\) is 0 at \(\mathfrak{P}^r\).

To decide whether such functions \(\varrho\) and such order numbers \(r\) exist, take any variable \(z\) finite at \(\mathfrak{P}\), denote by \(\mathfrak{p}\) the prime ideal in \(z\) generated by \(\mathfrak{P}\), and represent every function \(\pi\) (except for the constant 0, which has no order number) as a quotient of two relatively prime ideals in \(z\) by \Go{en-W82-s12}{§ 12}. The upper ideal of each of these functions is then divisible by \(\mathfrak{p}\), and among them there are also some whose upper ideal is not divisible by \(\mathfrak{p}^2\); these have order number 1. For the remaining functions \(\pi\) the order number is the exponent of the highest power of \(\mathfrak{p}\) that divides the upper ideal, as follows at once from the theorems of \Go{en-W82-s12}{§ 12}.

2. If a function \(\eta\) has the finite value \(\eta_0\) at \(\mathfrak{P}\), we say that \(\eta\) has this value \(r\) times at \(\mathfrak{P}\), or at \(r\) points coinciding with \(\mathfrak{P}\), or at \(\mathfrak{P}^r\), if the function \(\eta-\eta_0\) is infinitesimal of order \(r\) at \(\mathfrak{P}\). But if \(\eta_0 = \infty\), we say that \(\eta\) has the value \(\infty\) \(r\) times at \(\mathfrak{P}\), or at \(r\) points coinciding with \(\mathfrak{P}\), or that \(\eta\) is \(\infty^r\) at \(\mathfrak{P}\) or \(\infty\) at \(\mathfrak{P}^r\), if \(\frac{1}{\eta}\) vanishes at \(\mathfrak{P}^r\).

3. If a function \(\eta\) is \(\infty^r\) at \(\mathfrak{P}\), we also assign it the order number \(-r\); if, however, \(\eta\) is neither 0 nor \(\infty\) at \(\mathfrak{P}\), let it have order number 0. Thus at any point \(\mathfrak{P}\) every function of the field \(\Omega\) has a definite \emph{order number}, except for the two constants 0 and \(\infty\).

4. If \(\varrho\) is a function that has order number 1 at an arbitrary point \(\mathfrak{P}\), and \(\eta\) is a function with order number \(m\) (positive, negative, or zero), then by the last theorem of \Go{en-W82-s12}{§ 12} we can find, for any positive \(r\), a sequence of constants \(c_0\), \(c_1\), \(\ldots\) \(c_{r-1}\), the first of which does \emph{not} vanish, and a function \(\sigma\) finite at \(\mathfrak{P}\), such that
\[\eta = c_0\varrho^m+c_1\varrho^{m+1}+\cdots+c_{r-1}\varrho^{m+r-1}+\sigma\varrho^{m+r}.\]

\NFolio{W82}{241}5. It follows immediately that the order number of a product of two or more functions is equal to the sum of the order numbers of the individual factors.

The order number of a quotient of two functions is equal to the difference of the order numbers of the numerator and denominator.

If \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_s\) are a sequence of functions and \(m\) is the algebraically least of their order numbers, then
\[\begin{aligned} \eta_1 &= e_1\varrho^m+\sigma_1\varrho^{m+1}, \\ \eta_2 &= e_2\varrho^m+\sigma_2\varrho^{m+1}, \\ \hdotsfor{2} \\ \eta_s &= e_s\varrho^m+\sigma_s\varrho^{m+1}, \end{aligned}\]
where the constants \(e_1\), \(e_2\), \(\ldots\) \(e_s\) certainly do not all vanish. Thus if \(c_1\), \(c_2\), \(\ldots\) \(c_s\) are constants, the order number of
\[\eta = c_1\eta_1+c_2\eta_2+\cdots+c_s\eta_s,\]
if \(c_1e_1+c_2e_2+\cdots+c_se_s\) is nonzero, is likewise \(m\), and otherwise is greater than \(m\).

6. We call complexes of points that may contain the same point more than once \emph{polygons}, and denote them by \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\ldots\).

Further, let \(\mathfrak{A}\mathfrak{B}\) denote the polygon formed from the points of \(\mathfrak{A}\) and \(\mathfrak{B}\) in such a way that if a point \(\mathfrak{P}\) occurs \(r\) times in \(\mathfrak{A}\) and \(s\) times in \(\mathfrak{B}\), it occurs \((r+s)\) times in \(\mathfrak{A}\mathfrak{B}\). This gives the meaning of \(\mathfrak{P}^r\) and of \(\mathfrak{A} = \mathfrak{P}^r\mathfrak{P}_1^{r_1}\mathfrak{P}_2^{r_2}\ldots\), and gives laws of divisibility for polygons in complete agreement with those for integers and ideals. The points play the role of prime factors; but to have a unit as well we must admit the polygon \(\mathfrak{O}\) (the empty polygon), which contains no points at all.

The number of points of a polygon is called its \emph{order.} A polygon of order \(n\) is also called, for short, an \emph{\(n\)-gon}.

The \emph{greatest common divisor} of two polygons \(\mathfrak{A}\), \(\mathfrak{B}\) is the polygon that contains each point \(\mathfrak{P}\) with the \emph{smaller} of its multiplicities in \(\mathfrak{A}\) and \(\mathfrak{B}\). If this is \(\mathfrak{O}\), then \(\mathfrak{A}\), \(\mathfrak{B}\) are said to be \emph{relatively prime.}

The \emph{least common multiple} of \(\mathfrak{A}\) and \(\mathfrak{B}\) is the polygon that contains each point with the \emph{greater} \NFolio{W82}{242}of its multiplicities in \(\mathfrak{A}\) and \(\mathfrak{B}\). If \(\mathfrak{A}\), \(\mathfrak{B}\) are relatively prime, then \(\mathfrak{A}\mathfrak{B}\) is their least common multiple.

If \(\mathfrak{A} = \mathfrak{P}^r\mathfrak{P}_1^{r_1}\mathfrak{P}_2^{r_2}\ldots\) is any polygon, there are always functions \(z\) in \(\Omega\) that are infinite at none of the points of \(\mathfrak{A}\). For if \(z\) is infinite at some points of \(\mathfrak{A}\), we can choose a constant \(c\) so that \(z-c\) has the value 0 at none of the points of \(\mathfrak{A}\), and then \(\frac{1}{z-c}\) is finite at all the points of the polygon \(\mathfrak{A}\). If we take such a variable \(z\) as our starting point, then the collection of all the integral functions of \(z\) that vanish at the points of the polygon \(\mathfrak{A}\) (each counted with its multiplicity) is an ideal \(\mathfrak{a} = \mathfrak{p}^r\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\ldots\), and we can say that the polygon \(\mathfrak{A}\) \emph{generates} the ideal \(\mathfrak{a}\), or that \(\mathfrak{A}\) is the \emph{zero polygon} of the ideal \(\mathfrak{a}\). The concept of an ideal thus coincides completely with the concept of a system of integral functions that all vanish at the same fixed points. The ideal \(\mathfrak{o}\) is generated by the empty polygon \(\mathfrak{O}\).

The product of two or more ideals is generated by the product of the zero polygons of the factors; the greatest common divisor and least common multiple of two ideals are generated by the greatest common divisor and the least common multiple of the corresponding zero polygons.

7. \emph{Theorem.} If \(z\) is any variable in \(\Omega\) and \(n\) is the degree of the field \(\Omega\) with respect to \(z\), then \(z\) takes each particular value \(c\) at exactly \(n\) points. --- For if \(\mathfrak{o}\) denotes the system of all integral functions of \(z\) and \(c\) a finite constant, then
\[\mathfrak{o}(z-c) = \mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots, \quad e_1+e_2+\cdots = n \quad \text{(§ 9, 7.),},\]
where \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) denote distinct prime ideals in \(z\). If we denote by \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\ldots\) the zero points of \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), then by 2, \(z\) has the value \(c\) at \(e_1\) points \(\mathfrak{P}_1\) (or at \(\mathfrak{P}_1^{e_1}\)), at \(e_2\) points \(\mathfrak{P}_2\) (or at \(\mathfrak{P}_2^{e_2}\)), and so on, hence at the \(n\) points of the polygon \(\mathfrak{P}_1^{e_1}\mathfrak{P}_2^{e_2}\ldots\). Conversely, if \(\mathfrak{P}\) is a point at which \(z\) has the value \(c\) and \(\mathfrak{p}\) is the prime ideal in \(z\) generated by \(\mathfrak{P}\), then \(z\equiv c\Mod{\mathfrak{p}}\), and therefore \(\mathfrak{p}\) is one of the ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), so \(\mathfrak{P}\) is one of the points \(\mathfrak{P}_1\mathfrak{P}_2\ldots\). But the same result holds for \(c = \infty\) too; for since \(n\) is also the degree of \(\Omega\) with respect to \(\frac{1}{z}\), the latter variable takes the value 0, and so \(z\) takes the value \(\infty\), at exactly \(n\) points. From \Go{en-W82-s11}{§ 11} it follows that only for a finite number \NFolio{W82}{243}of values of the constant \(c\) can any of the exponents \(e_1\), \(e_2\), \(\ldots\) be greater than 1.

The number \(n\), that is, the number of points at which the function \(z\) takes any one constant value, is to be called the \emph{order} of the function \(z\). The constants, and \emph{only} the constants, have order zero. For all other functions in \(\Omega\) the order is a positive integer. The order of a variable \(z\) is at the same time the degree of the field \(\Omega\) with respect to \(z\).

\Head{\SecMark{W82-s16}{§ 16. Conjugate Points and Conjugate Values}§ 16.}
\Head{Conjugate Points and Conjugate Values.}
1. \emph{Definition.} If \(c\) is a definite numerical value, then, as shown in \Go{en-W82-s15}{§ 15}, there corresponds to it a polygon \(\mathfrak{A}\) of \(n\) (coincident or distinct) points \(\mathfrak{P}'\), \(\mathfrak{P}''\), \(\ldots\) \(\mathfrak{P}^{(n)}\) at which the variable \(z\) of \(n\)th order has just this value; these \(n\) points are to be called \emph{conjugate with respect to \(z\)}; any one of them (together with the variable \(z\)) determines the others. If we let \(c\) take all values in turn, the polygon \(\mathfrak{A} = \mathfrak{P}'\mathfrak{P}''\ldots\mathfrak{P}^{(n)}\) moves in such a way that all its points are always changing. We thus get every point there is, and the only points we get more than once are those (finite in number) at which \(z-z_0\) or \(\frac{1}{z}\) vanishes to an order higher than the first. The product of all these polygons is therefore
\[\prod\mathfrak{A} = T\mathfrak{Z}_z,\]
where \(T\) is the totality of all the points taken just once, the Riemann \emph{surface,} and \(\mathfrak{Z}_z\) is a definite finite polygon, called the \emph{ramification} or \emph{winding polygon of \(T\) with respect to \(z\)}. Each point \(\mathfrak{Q}\) contained in \(\mathfrak{Z}_z\) is called a \emph{ramification} or \emph{winding point of \(T\) with respect to \(z\)}, of order \(s\) if it occurs exactly \(s\) times in \(\mathfrak{Z}_z\). We have \(s = e-1\) if \(z-z_0\) or \(\frac{1}{z}\) is infinitesimal of the \(e\)th order at \(\mathfrak{Q}\). The order of the polygon \(\mathfrak{Z}_z\) is called the \emph{ramification} or \emph{winding number} \(\mathrm{w}_z\) of the surface \(T\) with respect to \(z\). Those points of the ramification polygon at which \(z\) has a finite value together generate the \emph{ramification ideal} in \(z\) (\Go{en-W82-s11}{§ 11}).

If we wish to pass from this definition of the “absolute” Riemann surface, which is an invariant concept belonging to the field \(\Omega\), to Riemann's familiar picture, we must imagine the surface \NFolio{W82}{244}spread out over a \(z\)-plane, which it then covers \(n\) times everywhere except at the ramification points.

2. \emph{Theorem.} If
\[z' = \frac{c+dz}{a+bz},\]
where \(a\), \(b\), \(c\), \(d\) denote constants whose determinant \(ad-bc\) is nonzero, then
\[\mathfrak{Z}_z = \mathfrak{Z}_{z'}; \quad \mathrm{w}_z = \mathrm{w}_{z'}.\]
For if, at a point \(\mathfrak{P}\), \(z-z_0\) or \(\frac{1}{z}\) is infinitesimal of the \(e\)th order, then at the same point
\[z'-z_0' = \frac{(ad-bc)(z-z_0)}{(a+bz)(a+bz_0)},\]
or, if \(z_0\) is infinite,
\[z'-z_0' = \frac{-(ad-bc)}{b(a+bz)},\]
or, if \(z_0' = \infty\), so that \(a+bz_0 = 0\),
\[\frac{1}{z'} = \frac{a+bz}{c+dz},\]
is also infinitesimal of the \(e\)th order.

In particular, if \(z' = \frac{1}{z}\), the ramification number \(\mathrm{w}_z = \mathrm{w}_{z'}\) is equal to the degree of the discriminant \(\Delta_z(\Omega)\) plus the number of roots of \(\Delta_{z'}(\Omega) = 0\) that are zero (\Go{en-W82-s11}{§ 11}).

3. \emph{Definition.} The values \(\eta'\), \(\eta''\), \(\ldots\) \(\eta^{(n)}\) that an arbitrary function \(\eta\) in \(\Omega\) takes at \(n\) points \(\mathfrak{P}'\), \(\mathfrak{P}''\), \(\ldots\) \(\mathfrak{P}^{(n)}\) conjugate with respect to \(z\) are called \emph{conjugate values of \(\eta\) with respect to \(z\).}

4. \emph{Theorem.} If \(N_z(\eta)\) is the norm of any function \(\eta\) with respect to \(z\), then the value that this rational function of \(z\) has at \(z = z_0\) is equal to the product \(\eta'\eta''\ldots\eta^{(n)}\) of the conjugate values of \(\eta\) corresponding to \(z = z_0\), leaving aside the case in which this product is indeterminate, that is, when one of these conjugate values is 0 and another is \(\infty\). In proving this theorem we may assume that \(z_0\) is finite; for if \(z_0 = \infty\), we take the variable \(z' = \frac{1}{z}\) in place of \(z\), which leaves the norm unchanged. We can also assume that the values \(\eta'\), \(\eta''\), \(\ldots\) \(\eta^{(n)}\) are all finite; for if one of them is infinite, then by assumption none of them is 0, and we consider the function \(\frac{1}{\eta}\) in place of \(\eta\).

\NFolio{W82}{245}Now under these assumptions let
\[\mathfrak{o}(z-z_0) = \mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\mathfrak{p}_3^{e_3}\ldots,\]
and let \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\mathfrak{P}_3\), \(\ldots\) be the zero points of the distinct prime ideals \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\), \(\ldots\). We construct a system of integral functions \(\lambda\), \(\mu\) of \(z\) by the following rule: let
\[\begin{array}{lllllll} \lambda_1 & \text{divisible} & \text{by} & \mathfrak{p}_1, & \text{not} & \text{by} & \mathfrak{p}_1^2; \\ \lambda_2 & \text{„} & \text{„} & \mathfrak{p}_2, & \text{„} & \text{„} & \mathfrak{p}_2^2; \\ \lambda_3 & \text{„} & \text{„} & \mathfrak{p}_3, & \text{„} & \text{„} & \mathfrak{p}_3^2; \\ \hdotsfor{7}\end{array}\]
\[\begin{array}{lllllll} \mu_1 & \text{divisible} & \text{by} & \mathfrak{p}_2^{e_2}, \mathfrak{p}_3^{e_3}, \ldots, & \text{not} & \text{by} & \mathfrak{p}_1, \mathfrak{p}_2^{e_2+1}, \mathfrak{p}_3^{e_3+1}, \ldots; \\ \mu_2 & \text{„} & \text{„} & \mathfrak{p}_1^{e_1}, \mathfrak{p}_3^{e_3}, \ldots, & \text{„} & \text{„} & \mathfrak{p}_2, \mathfrak{p}_1^{e_1+1}, \mathfrak{p}_3^{e_3+1}, \ldots; \\ \mu_3 & \text{„} & \text{„} & \mathfrak{p}_1^{e_1}, \mathfrak{p}_2^{e_2}, \ldots, & \text{„} & \text{„} & \mathfrak{p}_3, \mathfrak{p}_1^{e_1+1}, \mathfrak{p}_2^{e_2+1}, \ldots\text{\FnM}. \\ \hdotsfor{7}\end{array}\]\FnT{That such functions can be chosen follows from the note to § 9, 3, or also from § 11, 2, by which we may put, for example, \[\lambda = \varrho-b, \quad \mu\lambda^e = \psi(\varrho).\] }
The \(n\) functions
\[\begin{array}{lllll} \mu_1, & \mu_1\lambda_1, & \mu_1\lambda_1^2, & \ldots & \mu_1\lambda_1^{e_1-1}, \\ \mu_2, & \mu_2\lambda_2, & \mu_2\lambda_2^2, & \ldots & \mu_2\lambda_2^{e_2-1}, \\ \mu_3, & \mu_3\lambda_3, & \mu_3\lambda_3^2, & \ldots & \mu_3\lambda_3^{e_3-1}, \\ \hdotsfor{5},\end{array}\]
which we denote by \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\), then form a basis of \(\Omega\); this assertion is included in the more general one we are now to prove.

If
\[(z-z_0)\zeta = x_1\eta_1+x_2\eta_2+\cdots+x_n\eta_n\]
with polynomial coefficients \(x_1\), \(x_2\), \(\ldots\) \(x_n\), and \(\zeta\) has finite values \(\zeta'\), \(\zeta''\), \(\zeta'''\), \(\ldots\) at the points \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\mathfrak{P}_3\), \(\ldots\), then all the coefficients \(x_1\), \(x_2\), \(\ldots\) \(x_n\) must be divisible by \(z-z_0\). Indeed, at the point \(\mathfrak{P}_1\), for example, the left-hand side is infinitesimal of order at least \(e_1\). Therefore, by \Go{en-W82-s15}{§ 15}, 5,
\[x_1\eta_1+x_2\eta_2+\cdots+x_{e_1}\eta_{e_1} = \mu_1(x_1+x_2\lambda_1+\cdots+x_{e_1}\lambda_1^{e_1-1})\]
must also be infinitesimal of this order. But this is possible only if \(x_1\), \(x_2\), \(\ldots\) \(x_{e_1}\) vanish at \(\mathfrak{P}_1\) and are thus divisible by \(z-z_0\), which was to be proved.

\NFolio{W82}{246}Accordingly we can put
\[\begin{aligned} \eta\mu_1\lambda_1^r &= \mu_1(x_1^{(0)}+x_1^{(1)}\lambda_1+\cdots+x_1^{(e_1-1)}\lambda_1^{e_1-1}) \\ &+\mu_2(x_2^{(0)}+x_2^{(1)}\lambda_2+\cdots+x_2^{(e_2-1)}\lambda_2^{e_2-1}) \\ &+\mu_3(x_3^{(0)}+x_3^{(1)}\lambda_3+\cdots+x_3^{(e_3-1)}\lambda_3^{e_3-1})+\cdots, \end{aligned}\]
where the \(x_1^{(0)}\), \(x_1^{(1)}\), \(\ldots\) \(x_2^{(0)}\), \(\ldots\) are rational functions of \(z\) that all remain finite at \(z = z_0\). At the points \(\mathfrak{P}_2\), \(\mathfrak{P}_3\), \(\ldots\) the left-hand side is infinitesimal of order at least \(e_2\), \(e_3\), \(\ldots\). The same holds at \(\mathfrak{P}_2\) for \(\mu_1\), \(\mu_3\), \(\ldots\) but not for \(\mu_2\), at \(\mathfrak{P}_3\) for \(\mu_1\), \(\mu_2\), \(\ldots\) but not for \(\mu_3\), \(\ldots\); consequently at \(z = z_0\) we have
\[\begin{gathered} x_2^{(0)} = 0, \quad x_2^{(1)} = 0, \quad \ldots \quad x_2^{(e_2-1)} = 0, \\ x_3^{(0)} = 0, \quad x_3^{(1)} = 0, \quad \ldots \quad x_3^{(e_3-1)} = 0, \\ \hdotsfor{1}.\end{gathered}\]
At \(\mathfrak{P}_1\) the left-hand side is infinitesimal of order at least \(r\); so if \(r < e_1\), at \(z = z_0\) we have
\[x_1^{(0)} = 0, \quad x_1^{(1)} = 0, \quad \ldots \quad x_1^{(r-1)} = 0, \quad x_1^{(r)} = \eta'.\]
The same argument can be applied to the functions \(\eta\mu_2\lambda_2^r\), \(\eta\mu_3\lambda_3^r\), \(\ldots\). Thus if we put
\[\begin{aligned} \eta\eta_1 &= x_{1,1}\eta_1+x_{1,2}\eta_2+\cdots+x_{1,n}\eta_n, \\ \eta\eta_2 &= x_{2,1}\eta_1+x_{2,2}\eta_2+\cdots+x_{2,n}\eta_n, \\ \hdotsfor{2} \\ \eta\eta_n &= x_{n,1}\eta_1+x_{n,2}\eta_2+\cdots+x_{n,n}\eta_n, \end{aligned}\]
then in the determinant
\[N(\eta) = \sum\pm x_{1,1}x_{2,2}\ldots x_{n,n}\]
all the entries to the left of the diagonal vanish at \(z = z_0\), while of the diagonal entries \(e_1\) become equal to \(\eta'\), \(e_2\) to \(\eta''\), \(e_3\) to \(\eta'''\), \(\ldots\). Thus at \(z = z_0\) we have
\[N(\eta) = \eta'^{e_1}\eta''^{e_2}\eta'''^{e_3}\ldots,\]
which was to be proved.

5. Since by the definition of the trace (\Go{en-W82-s2}{§ 2})
\[S(\eta) = x_{1,1}+x_{2,2}+\cdots+x_{n,n},\]
the same considerations lead to the theorem:

At \(z = z_0\) we have
\[S(\eta) = e_1\eta'+e_2\eta''+e_3\eta'''+\cdots,\]
\NFolio{W82}{247}though this holds only under the assumption that the values \(\eta'\), \(\eta''\), \(\eta'''\), \(\ldots\) are finite.

For any \(t\) that is constant (or depends rationally on \(z\)), Theorem 4 gives at \(z = z_0\)
\[N(t-\eta) = (t-\eta')^{e_1}(t-\eta'')^{e_2}(t-\eta''')^{e_3}\ldots,\]
and by comparing coefficients of equal powers of \(t\) we get from this an expression for each of these coefficients in terms of the conjugate values (symmetric functions).

6. If \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) are a basis of \(\Omega\), then by applying 5 we find at once the value of the discriminant of this system at \(z = z_0\),
\[\Delta_z(\eta_1, \eta_2, \ldots \eta_n) = (\sum\pm\eta_1'\eta_2''\ldots\eta_n^{(n)})^2,\]
where \(\eta_\iota'\), \(\eta_\iota''\), \(\ldots\) \(\eta_\iota^{(n)}\) denote all the conjugate values of \(\eta_\iota\) belonging to \(z = z_0\), coincident or distinct but assumed finite.

\Head{\SecMark{W82-s17}{§ 17. Representation of the Functions of the Field by Quotients of Polygons}§ 17.}
\Head{Representation of the Functions of the Field \(\Omega\) by Quotients of Polygons.}
A function \(\eta\) of the field \(\Omega\) has a nonzero order number at only finitely many points; the sum of all its order numbers is equal to 0, so the sum of the positive order numbers equals the sum of the negative order numbers, and indeed equals the order of the function \(\eta\) (\Go{en-W82-s15}{§ 15}). If the order numbers of a function \(\eta\) are known for every point \(\mathfrak{P}\), then the function \(\eta\) is determined up to a constant factor; for if \(\eta'\) has the same order number as \(\eta\) everywhere, then \(\frac{\eta}{\eta'}\) has order number zero everywhere (by \Go{en-W82-s15}{§ 15}, 5) and so is a constant (by \Go{en-W82-s15}{§ 15}, 7).

Let us then form a polygon \(\mathfrak{A}\) by including each point at which \(\eta\) has a positive order number as many times as this order number indicates, and a second polygon \(\mathfrak{B}\) by including in the corresponding way the points at which \(\eta\) has a negative order number. The polygons \(\mathfrak{A}\), \(\mathfrak{B}\) then have the same order, namely the order of the function \(\eta\). Thus these polygons \(\mathfrak{A}\), \(\mathfrak{B}\) determine the function \(\eta\) up to a constant factor. In symbolic notation we put \NFolio{W82}{248}\[\eta = \frac{\mathfrak{A}}{\mathfrak{B}},\]
and call \(\mathfrak{A}\) the \emph{upper polygon} and \(\mathfrak{B}\) the \emph{lower polygon} of the function \(\eta\)\Fn{All the functions of the onefold family \((\eta)\) thus have the same notation \(\frac{\mathfrak{A}}{\mathfrak{B}}\), and it would therefore be more correct to put \((\eta) = \frac{\mathfrak{A}}{\mathfrak{B}}\); but this notation makes things needlessly long.}.

By this convention the two polygons \(\mathfrak{A}\), \(\mathfrak{B}\) are relatively prime; but it is convenient to extend the notation to allow common factors in \(\mathfrak{A}\), \(\mathfrak{B}\) as well, which we do by stipulating that
\[\frac{\mathfrak{M}\mathfrak{A}}{\mathfrak{M}\mathfrak{B}} = \frac{\mathfrak{A}}{\mathfrak{B}}\]
should hold when \(\mathfrak{M}\) denotes an arbitrary polygon. If with this generalized notation we put
\[\eta = \frac{\mathfrak{A}}{\mathfrak{B}},\]
then a point \(\mathfrak{P}\) at which \(\eta\) has order number \(m\) may be included \(m_1\) times in \(\mathfrak{A}\) and \(m_2\) times in \(\mathfrak{B}\), provided that \(m_1-m_2 = m\). The order of \(\mathfrak{A}\) is still equal to that of \(\mathfrak{B}\), but no longer to the order of the function \(\eta\).

From this definition (by \Go{en-W82-s15}{§ 15}, 5) the theorem follows at once: if
\[\eta = \frac{\mathfrak{A}}{\mathfrak{B}}, \quad \eta' = \frac{\mathfrak{A}'}{\mathfrak{B}'},\]
then
\[\eta\eta' = \frac{\mathfrak{A}\mathfrak{A}'}{\mathfrak{B}\mathfrak{B}'}, \quad \frac{\eta}{\eta'} = \frac{\mathfrak{A}\mathfrak{B}'}{\mathfrak{B}\mathfrak{A}'}.\]
By \Go{en-W82-s14}{§ 14}, 5, \emph{a function \(\eta'\) is an integral function of \(\eta\) if and only if every point that divides the lower polygon of \(\eta'\) is also contained in that of \(\eta\).}

\Head{\SecMark{W82-s18}{§ 18. Equivalent Polygons and Polygon Classes}§ 18.}
\Head{Equivalent Polygons and Polygon Classes.}
1. \emph{Definition.} Two polygons \(\mathfrak{A}\), \(\mathfrak{A}'\) with the same number of points are called \emph{equivalent} if there is a function \(\eta\) in \(\Omega\) that (by \Go{en-W82-s17}{§ 17}) \NFolio{W82}{249}has the notation
\[\eta = \frac{\mathfrak{A}}{\mathfrak{A}'}.\]

2. \emph{Theorem.} If \(\mathfrak{A}\) is equivalent to \(\mathfrak{A}'\) and to \(\mathfrak{A}''\), then \(\mathfrak{A}'\) is also equivalent to \(\mathfrak{A}''\); for from
\[\eta' = \frac{\mathfrak{A}'}{\mathfrak{A}}; \quad \eta'' = \frac{\mathfrak{A}''}{\mathfrak{A}}\]
it follows that
\[\frac{\eta'}{\eta''} = \frac{\mathfrak{A}'}{\mathfrak{A}''}.\]

3. \emph{Definition and Theorem.} All the polygons \(\mathfrak{A}'\), \(\mathfrak{A}''\), \(\ldots\) equivalent to a given polygon \(\mathfrak{A}\) form a \emph{polygon class \(A\).} By 2, then, every polygon belongs to one class and \emph{only} one; for if \(\mathfrak{A}\), \(\mathfrak{B}\) are two equivalent polygons that give rise to the classes \(A\), \(B\), then by 2 every polygon of class \(B\) is also contained in \(A\), and conversely, so the two classes are identical.

All polygons of a class have the same order, which is to be called the \emph{order of the class}.

4. But there may be polygons that are equivalent to no other and each of which therefore forms a class by itself. We may call such polygons \emph{isolated}.

5. If \(\mathfrak{M}\) is any polygon and \(\mathfrak{A}\) is equivalent to \(\mathfrak{A}'\), then \(\mathfrak{M}\mathfrak{A}\) is also equivalent to \(\mathfrak{M}\mathfrak{A}'\); conversely, the equivalence of \(\mathfrak{M}\mathfrak{A}\) and \(\mathfrak{M}\mathfrak{A}'\) also implies the equivalence of \(\mathfrak{A}\) and \(\mathfrak{A}'\).

6. If \(\mathfrak{A}\) is equivalent to \(\mathfrak{A}'\) and \(\mathfrak{B}\) to \(\mathfrak{B}'\), then \(\mathfrak{A}\mathfrak{B}\) is also equivalent to \(\mathfrak{A}'\mathfrak{B}'\). The class \(C\) to which the product \(\mathfrak{A}\mathfrak{B}\) belongs therefore includes all products of a polygon of class \(A\) and a polygon of class \(B\), the classes of \(\mathfrak{A}\) and \(\mathfrak{B}\) (but in some circumstances infinitely many other polygons besides), and is to be designated as the \emph{product} of the two classes \(A\), \(B\):
\[C = AB = BA.\]
The definition of the product of several classes and the validity of the fundamental theorem of multiplication follow from this of themselves.

7. If \(A\), \(B\), \(D\) are three classes satisfying the condition
\[DA = DB,\]
then \(A = B\); for if \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{D}\) are three polygons of classes \(A\), \(B\), \(D\), the assumption implies that \(\mathfrak{D}\mathfrak{B}\) is equivalent to \(\mathfrak{D}\mathfrak{A}\), and hence that \(\mathfrak{B}\) is equivalent to \(\mathfrak{A}\).

\NFolio{W82}{250}8. If a polygon \(\mathfrak{A}\) of class \(A\) divides a polygon \(\mathfrak{C}\) of class \(C\), the same holds for every polygon \(\mathfrak{A}'\) of class \(A\); for from \(\mathfrak{C} = \mathfrak{A}\mathfrak{B}\) it follows by 5 that \(\mathfrak{C}' = \mathfrak{A}'\mathfrak{B}\) is contained in \(C\), and we can therefore say, although not every polygon of class \(C\) need conversely be divisible by a polygon of class \(A\), that \emph{the class \(C\) is divisible by the class \(A\).} If \(\mathfrak{B}'\) is any polygon of the class \(B\) of \(\mathfrak{B}\), then \(\mathfrak{C}'' = \mathfrak{A}'\mathfrak{B}'\) is also contained in \(C\), and consequently
\[C = AB.\]
Thus if \(C\) is divisible by \(A\), there is one and (by 7) \emph{only} one class \(B\) satisfying the condition
\[C = AB.\]

\Head{\SecMark{W82-s19}{§ 19. Families of Polygons}§ 19.}
\Head{Families of Polygons.}
1. If \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) are given polygons, all equivalent, and \(\mathfrak{A}\) is any polygon of the same class \(A\), then there are \(s\) functions in \(\Omega\):
\[\eta_1 = \frac{\mathfrak{A}_1}{\mathfrak{A}}, \quad \eta_2 = \frac{\mathfrak{A}_2}{\mathfrak{A}}, \quad \ldots \quad \eta_s = \frac{\mathfrak{A}_s}{\mathfrak{A}}.\]
If, as in \Go{en-W82-s15}{§ 15}, 5, we put, for any point \(\mathfrak{P}\),
\[\begin{aligned} \eta_1 &= e_1\varrho^m+\sigma_1\varrho^{m+1}, \\ \eta_2 &= e_2\varrho^m+\sigma_2\varrho^{m+1}, \\ \hdotsfor{2} \\ \eta_s &= e_s\varrho^m+\sigma_s\varrho^{m+1}, \end{aligned}\]
where \(\varrho\) is \(0^1\) at \(\mathfrak{P}\), \(e_1\), \(e_2\), \(\ldots\) \(e_s\) are constants that do not all vanish, and \(\sigma_1\), \(\sigma_2\), \(\ldots\) \(\sigma_s\) are functions finite at \(\mathfrak{P}\), it follows that every function \(\eta\) of the family \((\eta_1, \eta_2, \ldots \eta_s)\), that is, every function of the form
\[\eta = c_1\eta_1+c_2\eta_2+\cdots+c_s\eta_s,\]
has at \(\mathfrak{P}\) an order number no less than \(m\), and hence by \Go{en-W82-s17}{§ 17} that the function \(\eta\) can be put in the form
\[\eta = \frac{\mathfrak{A}'}{\mathfrak{A}},\]
where \(\mathfrak{A}'\) is also contained in class \(A\).

If we choose any other polygon \(\mathfrak{B}\) of class \(A\) in place of \(\mathfrak{A}\) and put \NFolio{W82}{251}\[\begin{gathered} \zeta = \frac{\mathfrak{A}}{\mathfrak{B}}, \\ \eta_1\zeta = \eta_1' = \frac{\mathfrak{A}_1}{\mathfrak{B}}, \quad \eta_2\zeta = \eta_2' = \frac{\mathfrak{A}_2}{\mathfrak{B}}, \quad \ldots \quad \eta_s\zeta = \eta_s' = \frac{\mathfrak{A}_s}{\mathfrak{B}}, \end{gathered}\]
then we also have
\[\eta\zeta = \eta' = c_1\eta_1'+c_2\eta_2'+\cdots+c_s\eta_s',\]
and consequently
\[\eta' = \frac{\mathfrak{A}'}{\mathfrak{B}}.\]
Thus every polygon produced by the denominator \(\mathfrak{A}\) and a system of constants \(c_1\), \(c_2\), \(\ldots\) \(c_s\) is also produced by any other denominator \(\mathfrak{B}\) belonging to the same class, and the collection of all the polygons \(\mathfrak{A}'\) that correspond to the different values of the constants \(c_1\), \(c_2\), \(\ldots\) \(c_s\) depends only on the polygons \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\). This collection is therefore to be called a \emph{family of polygons} with basis \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) and denoted by
\[(\mathfrak{A}_1, \mathfrak{A}_2, \ldots \mathfrak{A}_s).\]

2. If the polygons \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) have a greatest common divisor \(\mathfrak{M}\), then by 1 it is also a divisor of every polygon \(\mathfrak{A}'\) of the family \((\mathfrak{A}_1, \mathfrak{A}_2, \ldots \mathfrak{A}_s)\) and may be called the \emph{divisor of the family}; but we can choose a polygon \(\mathfrak{A}' = \mathfrak{M}\mathfrak{B}\) in this family so that \(\mathfrak{B}\) is relatively prime to any given polygon. For if, in the notation of 1, a point \(\mathfrak{P}\) is contained exactly \(\mu\) times in \(\mathfrak{M}\) and \(\nu\) times in \(\mathfrak{A}\), then, if we put
\[\eta = e\varrho^m+\sigma\varrho^{m+1},\]
\(m\) is never less than \(\mu-\nu\), and \(m = \mu-\nu\) if we choose the constants \(c_1\), \(c_2\), \(\ldots\) \(c_s\) so that
\[e = c_1e_1+c_2e_2+\cdots+c_se_s\]
is nonzero. Thus the point \(\mathfrak{P}\) occurs at least \(\mu\) times in \(\mathfrak{A}'\), and under the latter assumption no more than \(\mu\) times either. Now since we can always choose the constants \(c_1\), \(c_2\), \(\ldots\) \(c_s\) to give nonzero values to any number of expressions of the form
\[\sum c_\iota e_\iota, \quad \sum c_\iota e_\iota', \quad \ldots,\]
in none of which do all the constants \(e_\iota\), \(e_\iota'\), \(\ldots\) vanish, the assertion follows.

\NFolio{W82}{252}3. If the functions \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_s\) in 1 are linearly dependent or independent, the same holds for the functions \(\eta_1'\), \(\eta_2'\), \(\ldots\) \(\eta_s'\). Accordingly, we shall also call the polygons \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) \emph{linearly dependent} or \emph{independent} and their system \emph{linearly reducible} or \emph{irreducible.}

Since by \Go{en-W82-s5}{§ 5}, 4 every family of functions has an irreducible basis, it follows that every family of polygons also has an \emph{irreducible basis}. If \(s\) is the number of polygons in such a basis, the family is called \emph{\(s\)-fold}, or \(s\) is called the \emph{dimension of the family.} Any \(s\) polygons of such a family form an irreducible basis of it or not, according as they are linearly independent or dependent. (Cf. \Go{en-W82-s5}{§ 5}, 4.)

4. If the polygons \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) are linearly dependent or independent, then, with \(\mathfrak{M}\) denoting any polygon, \(\mathfrak{M}\mathfrak{A}_1\), \(\mathfrak{M}\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{M}\mathfrak{A}_s\) are also linearly dependent or independent, and conversely.

\Head{\SecMark{W82-s20}{§ 20. Lowering the Dimension of a Family by Divisibility Conditions}§ 20.}
\Head{Lowering the Dimension of a Family by Divisibility Conditions.}
1. Let
\[S = (\mathfrak{A}_1, \mathfrak{A}_2, \ldots \mathfrak{A}_s)\]
be an \(s\)-fold family with divisor \(\mathfrak{M}\). We ask how much freedom there is among those polygons \(\mathfrak{A}'\) of the family \(S\) that contain an arbitrarily given point at least once more than the divisor \(\mathfrak{M}\) of the family does.

If the point \(\mathfrak{P}\) occurs \(\mu\) times in \(\mathfrak{M}\) and \(\nu\) times in any polygon \(\mathfrak{A}\) equivalent to \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\), then, if we put, as in \Go{en-W82-s19}{§ 19},
\[\begin{aligned} \frac{\mathfrak{A}_1}{\mathfrak{A}} &= \eta_1 = e_1\varrho^m+\sigma_1\varrho^{m+1}, \\ \frac{\mathfrak{A}_2}{\mathfrak{A}} &= \eta_2 = e_2\varrho^m+\sigma_2\varrho^{m+1}, \\ \hdotsfor{2} \\ \frac{\mathfrak{A}_s}{\mathfrak{A}} &= \eta_s = e_s\varrho^m+\sigma_s\varrho^{m+1},\end{aligned}\]
we have \(m = \mu-\nu\), and at least one of the constants \(e_1\), \(e_2\), \(\ldots\) \(e_s\), say \(e_s\), is nonzero. The polygons \(\mathfrak{A}'\) we seek are then characterized by the equation
\[\frac{\mathfrak{A}'}{\mathfrak{A}} = \eta' = c_1\eta_1+c_2\eta_2+\cdots+c_s\eta_s,\]
where the constants \(c_1\), \(c_2\), \(\ldots\) \(c_s\) are subject to the condition
\[c_1e_1+c_2e_2+\cdots+c_se_s = 0.\]
\NFolio{W82}{253}We can thus put
\[\frac{\mathfrak{A}'}{\mathfrak{A}} = e_s\eta' = c_1(e_s\eta_1-e_1\eta_s)+\cdots+c_{s-1}(e_s\eta_{s-1}-e_{s-1}\eta_s).\]
But from this, if we put
\[\begin{aligned} \eta_1' &= e_s\eta_1-e_1\eta_s, \\ \eta_2' &= e_s\eta_2-e_2\eta_s, \\ \hdotsfor{2} \\ \eta_{s-1}' &= e_s\eta_{s-1}-e_{s-1}\eta_s,\end{aligned}\]
it follows that the functions \(\eta'\) form an \((s-1)\)-fold family \((\eta_1', \eta_2', \ldots \eta_{s-1}')\); for the functions \(\eta_1'\), \(\eta_2'\), \(\ldots\) \(\eta_{s-1}'\) are linearly independent if, as assumed, the functions \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_s\) are. Thus the polygons \(\mathfrak{A}'\) also form an \((s-1)\)-fold family
\[S' = (\mathfrak{A}_1', \mathfrak{A}_2', \ldots \mathfrak{A}_{s-1}')\]
if we put
\[\frac{\mathfrak{A}_\iota'}{\mathfrak{A}} = e_s\eta_\iota-e_\iota\eta_s.\]
The divisor of this family is divisible by \(\mathfrak{M}\mathfrak{P}\), though it need not be identical to it.

2. It follows at once that the polygons of a family \(S\) that are divisible by any \(r\)-gon \(\mathfrak{R}\) form a family that is \emph{at least} \((s-r)\)-fold. For if we assume that this has already been proved for an \(r\)-gon \(\mathfrak{R}\), the assertion for an \((r+1)\)-gon \(\mathfrak{P}\mathfrak{R}\) follows at once from 1: adding the point \(\mathfrak{P}\) leaves the dimension unchanged if \(\mathfrak{P}\) is contained in the divisor of the family already reduced by \(\mathfrak{R}\), and otherwise lowers it by 1.

It follows as a special case that in an \(s\)-fold family there is always \emph{at least one} polygon divisible by a given \((s-1)\)-gon.

3. If \(r \leqq s\), the \(r\)-gon \(\mathfrak{R}\) can be chosen so that the polygons of the family \(S\) divisible by \(\mathfrak{R}\) form a family that is exactly \((s-r)\)-fold. To this end choose a point \(\mathfrak{P}\) not contained in the divisor of \(S\); by 1 the polygons in \(S\) divisible by \(\mathfrak{P}\) form an \((s-1)\)-fold family \(S'\); choose a second point \(\mathfrak{P}'\) not contained in the divisor of \(S'\); the polygons in \(S'\) divisible by \(\mathfrak{P}'\), that is, the polygons in \(S\) divisible by \(\mathfrak{P}\mathfrak{P}'\), form an \((s-2)\)-fold \NFolio{W82}{254}family, and so on. At the same time it is clear from this construction that \(\mathfrak{R}\) can be taken relatively prime to any given polygon. If \(r = s\), it follows that no polygon in \(S\) is divisible by \(\mathfrak{R}\).

\Head{\SecMark{W82-s21}{§ 21. The Dimensions of Polygon Classes}§ 21.}
\Head{The Dimensions of Polygon Classes.}
1. \emph{The polygons of a class form a family of finite dimension, which is to be called the dimension of the class.}

\emph{Proof.} If we choose any \(s\) polygons \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) from a class \(A\) of order \(m\), all the polygons of the family \((\mathfrak{A}_1, \mathfrak{A}_2, \ldots \mathfrak{A}_s)\) also belong to class \(A\). Thus the number of linearly independent polygons contained in \(A\) can certainly not exceed \(m+1\), for otherwise (by \Go{en-W82-s20}{§ 20}, 2) we could find in the class a polygon divisible by any given \((m+1)\)-gon, which is absurd. If, then, \(s\) is the maximum number of linearly independent polygons \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) of class \(A\), every polygon of this class must be contained in the family \((\mathfrak{A}_1, \mathfrak{A}_2, \ldots \mathfrak{A}_s)\), and \(s\) is the \emph{dimension of the class.} The system of polygons \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\ldots\) \(\mathfrak{A}_s\) is to be called a \emph{basis of the class}.

The isolated polygons form classes of dimension 1.

2. If in a class \(C\) there are \(s\) and no more linearly independent polygons divisible by a given polygon \(\mathfrak{A}\) of class \(A\),
\[\mathfrak{C}_1 = \mathfrak{A}\mathfrak{B}_1, \quad \mathfrak{C}_2 = \mathfrak{A}\mathfrak{B}_2, \quad \ldots \quad \mathfrak{C}_s = \mathfrak{A}\mathfrak{B}_s,\]
then \(C\) is divisible by \(A\), and in \(C\) there are just as many linearly independent polygons
\[\mathfrak{C}_1' = \mathfrak{A}'\mathfrak{B}_1, \quad \mathfrak{C}_2' = \mathfrak{A}'\mathfrak{B}_2, \quad \ldots \quad \mathfrak{C}_s' = \mathfrak{A}'\mathfrak{B}_s\]
divisible by any polygon \(\mathfrak{A}'\) equivalent to \(\mathfrak{A}\). (\Go{en-W82-s18}{§ 18}, 8; \Go{en-W82-s19}{§ 19}, 4.) This number \(s\) thus depends only on the two classes \(A\), \(C\) and can accordingly be denoted by \((A, C)\). The value of the symbol \((A, C)\) is to be set equal to 0 if \(C\) is not divisible by \(A\). The dimension of a class \(A\) is thus denoted by \((O, A)\), where \(O\) denotes the class consisting of the empty polygon \(\mathfrak{O}\). If (by \Go{en-W82-s18}{§ 18}, 8)
\[C = AB,\]
then
\[(A, C) = (A, AB) = (O, B); \tag{1.}\]
\NFolio{W82}{255}for the polygons \(\mathfrak{B}_1\), \(\mathfrak{B}_2\), \(\ldots\) \(\mathfrak{B}_s\), all contained in \(B\), are linearly independent, so \((O, B)\) is certainly no less than \(s\). Conversely, if \(\mathfrak{B}\) is any polygon of class \(B\), then \(\mathfrak{A}\mathfrak{B}\) is contained in \(C\), and so also in the family \((\mathfrak{A}\mathfrak{B}_1, \mathfrak{A}\mathfrak{B}_2, \ldots \mathfrak{A}\mathfrak{B}_s)\); hence \(\mathfrak{B}\) is contained in the family \((\mathfrak{B}_1, \mathfrak{B}_2, \ldots \mathfrak{B}_s)\), that is, \((O, B)=s\).

If \(a\) is the order of class \(A\), then by \Go{en-W82-s20}{§ 20}, 2, \((A, C)\geqq(O, C)-a\), and from this (1.) gives the general theorem
\[(O, B)\geqq(O, AB)-a.\tag{2.}\]

3. If all the polygons of a basis of a class \(A\) have greatest common divisor \(\mathfrak{M}\), it is also a divisor of all the polygons in class \(A\). If \(\mathfrak{M}\) equals the empty polygon \(\mathfrak{O}\), the class is called \emph{proper}; otherwise it is called \emph{improper with divisor} \(\mathfrak{M}\).

If we remove the divisor \(\mathfrak{M}\) from all the polygons of an improper class \(A\), we get a proper class \(A'\) of lower order but of the same dimension. This relation of \(A\) to \(A'\) is to be expressed by the notation
\[A=\mathfrak{M}A'.\]

4. The divisor \(\mathfrak{M}\) of an improper class \(A\) is always an isolated polygon. For if
\[A=\mathfrak{M}A',\]
then by \Go{en-W82-s19}{§ 19}, 2 we can choose a polygon \(\mathfrak{A}'\) in the proper class \(A'\) that is relatively prime to \(\mathfrak{M}\). So if \(\mathfrak{M}'\) is equivalent to \(\mathfrak{M}\), then \(\mathfrak{M}'\mathfrak{A}'\) is equivalent to \(\mathfrak{M}\mathfrak{A}'\), hence is contained in \(A\) and is consequently divisible by \(\mathfrak{M}\). It follows that \(\mathfrak{M}'\) too is divisible by \(\mathfrak{M}\), and since \(\mathfrak{M}\) and \(\mathfrak{M}'\) are of the same order,
\[\mathfrak{M}=\mathfrak{M}'.\]
Thus the single polygon \(\mathfrak{M}\) forms a class \(M\), and the notation \(\mathfrak{M}A'\) is equivalent to \(MA'\) (\Go{en-W82-s18}{§ 18}, 6).

\Head{\SecMark{W82-s22}{§ 22. The Normal Bases of o}§ 22.}
\Head{The Normal Bases of \(\mathfrak{o}\).}
1. In what follows we consider the system \(\mathfrak{o}\) of integral functions \(\omega\) of an arbitrary variable \(z\) in \(\Omega\), and at the same time the system \(\mathfrak{o}'\) of integral functions \(\omega'\) of \(z'=\frac{1}{z}\). From the definition of integral functions \NFolio{W82}{256}it is immediately clear that the two systems \(\mathfrak{o}\), \(\mathfrak{o}'\) have \emph{only} the constants in common, but that \emph{every} function \(\omega\) can be turned into a function \(\omega'\) by multiplication by a certain positive power of \(z'\). If \(\omega z'^r\) belongs to \(\mathfrak{o}'\), then so do \(\omega z'^{r+1}\), \(\omega z'^{r+2}\), \(\ldots\) Thus in the sequence of functions
\[\omega,\quad \frac{\omega}{z}=z'\omega,\quad \frac{\omega}{z^2}=z'^2\omega,\quad \ldots,\]
beginning with a certain term \(\omega z'^r\), all the functions belong to \(\mathfrak{o}'\), while none of the preceding ones do. The least number \(r\) for which \(z'^r\omega\) belongs to \(\mathfrak{o}'\) will be called the \emph{exponent} of the function \(\omega\) with respect to \(z\). The constants, and only the constants, have exponent zero. If \(\omega\) is nonzero and \(r\) is its exponent, then \(r+1\) is the exponent of \((z-c)\omega\); for if \(\omega=z^r\omega'\), then
\[\begin{aligned}\frac{(z-c)\omega}{z^{r+1}}&=(1-cz')\omega'\quad\text{in }\mathfrak{o}',\\ \frac{(z-c)\omega}{z^r}&=z\omega'-c\omega'\quad\text{not in }\mathfrak{o}',\end{aligned}\]
since \(c\omega'\) belongs to \(\mathfrak{o}'\) but \(z\omega'=\frac{\omega}{z^{r-1}}\) does not. It follows in general:

\emph{If \(x\) is a polynomial in \(z\) of degree \(s\), and \(r\) is the exponent of \(\omega\), then \((r+s)\) is the exponent of \(x\omega\).}

2. We now choose a system of functions \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_n\) in \(\mathfrak{o}\) by the following rule:

Let \(\lambda_1\) be a nonzero constant, for example 1; among the functions in \(\mathfrak{o}\) that are not congruent to a constant modulo \(\mathfrak{o}z\), let \(\lambda_2\) be one of least possible exponent \(r_2\), and so on; in general, among the functions in \(\mathfrak{o}\) that are not congruent to a function of the family \((\lambda_1, \lambda_2, \ldots \lambda_{s-1})\Mod{\mathfrak{o}z}\), let \(\lambda_s\) be one of least possible exponent \(r_s\). Since \((\mathfrak{o}, \mathfrak{o}z)=N(z)=z^n\) is of the \(n\)th degree, there are \(n\), and no more, linearly independent functions in \(\mathfrak{o}\) modulo \(\mathfrak{o}z\) (\Go{en-W82-s6}{§ 6}), and so the sequence of functions \(\lambda_1\), \(\lambda_2\), \(\lambda_3\), \(\ldots\) can have neither more nor fewer than \(n\) terms. We then have (\Go{en-W82-s5}{§ 5})
\[\mathfrak{o}\equiv(\lambda_1, \lambda_2, \ldots \lambda_n)\Mod{\mathfrak{o}z}.\]
The exponents \(r_1\), \(r_2\), \(\ldots\), \(r_n\) of the functions \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_n\) satisfy the requirement
\[r_1=0,\quad 1\leqq r_2\leqq r_3\cdots\leqq r_n.\]
\NFolio{W82}{257}Every function in \(\mathfrak{o}\) whose exponent is \(<r_s\) is congruent modulo \(\mathfrak{o}z\) to a function in the \((s-1)\)-dimensional family
\[(\lambda_1, \lambda_2, \ldots \lambda_{s-1}).\]
\emph{These functions \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_n\) form a basis of \(\mathfrak{o}\)}, as the following argument shows.

Were this not the case, we could choose (\Go{en-W82-s3}{§ 3}, 7.) a linear function \(z-c\) and a system of constants \(a_1\), \(a_2\), \(\ldots\), \(a_n\), not all zero, so that
\[a_1\lambda_1+a_2\lambda_2+\cdots+a_n\lambda_n=(z-c)\omega.\]
If \(a_s\) is the last nonzero one among the constants \(a\), then we also have
\[a_1\lambda_1+a_2\lambda_2+\cdots+a_s\lambda_s=(z-c)\omega,\]
and the exponent of \(\omega\) is certainly less than \(r_s\) (because \(\frac{(z-c)\omega}{z^{r_s}}\) belongs to \(\mathfrak{o}'\)). Hence \(\omega\), and therefore, since \(a_s\) is different from 0, \(\lambda_s\) as well, is congruent to a function of the family \((\lambda_1, \lambda_2, \ldots \lambda_{s-1})\Mod{\mathfrak{o}z}\), contrary to our assumption.

The functions \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_n\) therefore form a basis of \(\mathfrak{o}\), and we will call this a \emph{normal basis}. The characteristic properties of the normal basis are:

I. The functions \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_n\) are linearly independent modulo \(\mathfrak{o}z\).

II. Every function in \(\mathfrak{o}\) whose exponent is less than the exponent \(r_s\) of \(\lambda_s\) is of the form
\[c_1\lambda_1+c_2\lambda_2+\cdots+c_{s-1}\lambda_{s-1}+z\omega_s,\]
where \(c_1\), \(c_2\), \(\ldots\), \(c_{s-1}\) are constants and \(\omega_s\) is a function in \(\mathfrak{o}\).

3. The functions
\[\lambda_1'=\frac{\lambda_1}{z^{r_1}},\quad \lambda_2'=\frac{\lambda_2}{z^{r_2}},\quad \ldots\quad \lambda_n'=\frac{\lambda_n}{z^{r_n}}\]
in \(\mathfrak{o}'\) form a \emph{normal basis} of \(\mathfrak{o}'\).

Indeed, if \(\omega\) is a function in \(\mathfrak{o}\) of exponent \(r\) that is \emph{not divisible by \(z\)}, then the exponent of \(\omega'=\frac{\omega}{z^r}\) with respect to \(z'\) is also \(r\); for \(\frac{\omega'}{z'^r}=\omega\) belongs to \(\mathfrak{o}\), but \(\frac{\omega'}{z'^{r-1}}=\frac{\omega}{z}\) does not. Since none of the functions \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_n\) is divisible by \(z\), it follows that \NFolio{W82}{258}the exponents of \(\lambda_1'\), \(\lambda_2'\), \(\ldots\), \(\lambda_n'\) with respect to \(z'\) are \(r_1\), \(r_2\), \(\ldots\), \(r_n\), respectively. With this in hand, we prove that the system of functions \(\lambda_1'\), \(\lambda_2'\), \(\ldots\), \(\lambda_n'\) has properties I and II when \(\mathfrak{o}\), \(z\) are replaced there by \(\mathfrak{o}'\), \(z'\).

If condition I were not met, we could choose constants \(a_1\), \(a_2\), \(\ldots\), \(a_s\), the last of them nonzero, so that
\[a_1\lambda_1'+a_2\lambda_2'+\cdots+a_s\lambda_s'=z'\omega',\]
and hence also (multiplying by \(z^{r_s}\))
\[a_1z^{r_s-r_1}\lambda_1+a_2z^{r_s-r_2}\lambda_2+\cdots+a_s\lambda_s=\omega,\]
where
\[\omega=z^{r_s-1}\omega',\]
a function in \(\mathfrak{o}\) whose exponent would thus be less than \(r_s\). But since \(a_s\) is nonzero, this is impossible by our assumption on the \(\lambda\), and so condition I is met; hence
\[\mathfrak{o}'\equiv(\lambda_1', \lambda_2', \ldots \lambda_n')\Mod{\mathfrak{o}'z'}.\]

If condition II were not met, and \(\lambda'\) were a function in \(\mathfrak{o}'\) of exponent \(r<r_s\) that could not be written in the form
\[a_1\lambda_1'+a_2\lambda_2'+\cdots+a_{s-1}\lambda_{s-1}'+z'\omega',\]
then we could choose \(e\geqq s\) so that
\[\lambda'=a_1\lambda_1'+a_2\lambda_2'+\cdots+a_e\lambda_e'+z'\omega',\]
with constant coefficients, the last of which, \(a_e\), is nonzero. We then also have \(r_e\geqq r_s>r\).

Thus \(\lambda=z^{r_e-1}\lambda'\) is a function in \(\mathfrak{o}\), and multiplying by \(z^{r_e}\) gives
\[z\lambda=a_1z^{r_e-r_1}\lambda_1+a_2z^{r_e-r_2}\lambda_2+\cdots+a_e\lambda_e+z^{r_e-1}\omega'.\]
Hence \(\omega=z^{r_e-1}\omega'\) is a function in \(\mathfrak{o}\) whose exponent is (by 1.) \(\leqq r_e-1\) and which satisfies the congruence
\[\omega\equiv a_1'\lambda_1+a_2'\lambda_2+\cdots+a_e'\lambda_e\Mod{\mathfrak{o}z},\]
where \(a_e'=-a_e\) is nonzero. But then, by property II of the functions \(\lambda\), the exponent of \(\omega\) would have to be \(\geqq r_e\), which makes the contradiction clear.

This proves that the system of functions \(\lambda_1'\), \(\lambda_2'\), \(\ldots\), \(\lambda_n'\) forms a normal basis of \(\mathfrak{o}'\).

\NFolio{W82}{259}4. We now form the discriminant of \(\Omega\) with respect to the variables \(z\) and \(z'\) using the two normal bases \(\lambda\), \(\lambda'\); we have
\[\begin{aligned}\Delta_z(\Omega)&=\text{const.}\Delta(\lambda_1, \lambda_2, \ldots \lambda_n),\\ \Delta_{z'}(\Omega)&=\text{const.}\Delta(\lambda_1', \lambda_2', \ldots \lambda_n').\end{aligned}\]
But if we substitute the expressions \(z'^{r_\iota}\lambda_\iota\) for \(\lambda_\iota'\), then by the theorem in \Go{en-W82-s2}{§ 2}, (13.) we have
\[\Delta_{z'}(\Omega)=\text{const.}z'^{2(r_1+r_2+\cdots+r_n)}\Delta_z(\Omega).\]
If \(\Delta_z(\Omega)\) is of degree \(\delta\), then \(\Delta_{z'}(\Omega)\) has the root \(z'=0\) with multiplicity \((2(r_1+r_2+\cdots+r_n)-\delta)\), and by \Go{en-W82-s16}{§ 16}, 2. this gives the \emph{ramification number}
\[\mathrm{w}_z=2(r_1+r_2+\cdots+r_n),\]
which is therefore always an \emph{even number}.

\Head{\SecMark{W82-s23}{§ 23. Differential Quotients}§ 23.}
\Head{Differential Quotients.}
1. Since every nonzero function in the field \(\Omega\) has value zero at only finitely many points, a function in \(\Omega\) that can be shown to have infinitely many zeros must be identically zero; or, in other words, two functions in \(\Omega\) with the same value at infinitely many points must be identical.

2. If \(\alpha\), \(\beta\) are any two variables of the field \(\Omega\), then there is a function in \(\Omega\), to be denoted by \(\left(\frac{d\alpha}{d\beta}\right)\), that at infinitely many points \(\mathfrak{P}\) satisfies the condition
\[\left(\frac{d\alpha}{d\beta}\right)_0=\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0;\]
it is called the \emph{differential quotient} of \(\alpha\) with respect to \(\beta\). For if \(F(\alpha, \beta)=0\) is the irreducible equation relating \(\alpha\), \(\beta\), then, on first excluding the points (of which there are only finitely many) at which \(\alpha_0\) or \(\beta_0=\infty\) or \(F'(\alpha_0)=0\) or \(F'(\beta_0)=0\), we have
\[\begin{gathered}0=F(\alpha, \beta)=F(\alpha_0, \beta_0)+(\alpha-\alpha_0)F'(\alpha_0)+(\beta-\beta_0)F'(\beta_0)\\ +\frac{1}{2}\{(\alpha-\alpha_0)^2F''(\alpha_0, \alpha_0)+2(\alpha-\alpha_0)(\beta-\beta_0)F''(\alpha_0, \beta_0)+(\beta-\beta_0)^2F''(\beta_0, \beta_0)\}+\cdots.\end{gathered}\]
Of the two quotients \(\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0\), \(\left(\frac{\beta-\beta_0}{\alpha-\alpha_0}\right)_0\), at least one is certainly finite; if it is the first, we draw the following equation from the last one: \NFolio{W82}{260}\[\begin{gathered}0=\frac{\alpha-\alpha_0}{\beta-\beta_0}F'(\alpha_0)+F'(\beta_0)\\ +(\beta-\beta_0)\frac{1}{2}\left\{\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)^2F''(\alpha_0, \alpha_0)+2\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)F''(\alpha_0, \beta_0)+F''(\beta_0, \beta_0)\right\}+\cdots,\end{gathered}\]
which gives at the point \(\mathfrak{P}\):
\[\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0=-\frac{F'(\beta_0)}{F'(\alpha_0)}=-\left(\frac{F'(\beta)}{F'(\alpha)}\right)_0.\]
If \(\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0\) were infinite, we would argue in the same way with \(\frac{\beta-\beta_0}{\alpha-\alpha_0}\).

Thus
\[\left(\frac{d\alpha}{d\beta}\right)=-\frac{F'(\beta)}{F'(\alpha)}\tag{1.}\]
has the required property. This is still true when one of the two functions \(\alpha\), \(\beta\) is constant; for if, for example, \(\alpha\) is constant, then \(F(\alpha, \beta)=\alpha-\alpha_0\) is independent of \(\beta\), so that \(F'(\alpha)=1\), \(F'(\beta)=0\).

3. From what precedes it follows that, if \(\beta\) is not constant, \(\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0\) has a finite value except at a \emph{finite} number of points. So if \(\gamma\) is a third variable in \(\Omega\), then at infinitely many points
\[\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0=\left(\frac{\alpha-\alpha_0}{\gamma-\gamma_0}\right)_0\left(\frac{\gamma-\gamma_0}{\beta-\beta_0}\right)_0,\]
and hence also
\[\left(\frac{d\alpha}{d\beta}\right)_0=\left(\frac{d\alpha}{d\gamma}\right)_0\left(\frac{d\gamma}{d\beta}\right)_0.\]
But this, together with 1., gives the identity
\[\left(\frac{d\alpha}{d\beta}\right)=\left(\frac{d\alpha}{d\gamma}\right)\left(\frac{d\gamma}{d\beta}\right)\FnM\tag{2.}\]\FnT{The differential quotient can also be defined by the equation \[\left(\frac{d\alpha}{d\beta}\right)=-\frac{F'(\beta)}{F'(\alpha)},\] and the theorem \[\left(\frac{d\alpha}{d\beta}\right)=\left(\frac{d\alpha}{d\gamma}\right)\left(\frac{d\gamma}{d\beta}\right)\] can then be proved by algebraic division.}

4. By this last theorem we can assign to each of the functions \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) of the field \(\Omega\) a function \(d\alpha\), \(d\beta\), \(d\gamma\), \(\ldots\) (a differential) in \NFolio{W82}{261}such a way that, in general,
\[\frac{d\alpha}{d\beta}=\left(\frac{d\alpha}{d\beta}\right).\]
The differentials of the constants, and \emph{only} those, are to be set equal to zero; the others are completely determined as soon as one of them is chosen arbitrarily. If the variables \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) satisfy a rational equation
\[F(\alpha, \beta, \gamma, \ldots)=0,\]
then it follows that
\[F'(\alpha)d\alpha+F'(\beta)d\beta+F'(\gamma)d\gamma+\cdots=0;\tag{3.}\]
for just as in 2., we can infer that this equation is satisfied at infinitely many points.

The familiar rules for differentiating sums, differences, products, and quotients follow immediately from the last theorem:
\[d(\alpha\pm\beta)=d\alpha\pm d\beta,\tag{4.}\]
\[d(\alpha\beta)=\alpha d\beta+\beta d\alpha,\tag{5.}\]
\[d\left(\frac{\alpha}{\beta}\right)=\frac{\beta d\alpha-\alpha d\beta}{\beta^2}.\tag{6.}\]

5. If \(\omega\) is an \emph{integral} function of \(z\), then in general \(\frac{d\omega}{dz}\) will not be an integral function of \(z\). But from the expression (\Go{en-W82-s3}{§ 3}, 7.)
\[\omega=x_1\omega_1+x_2\omega_2+\cdots+x_n\omega_n\]
and the fact that the differential quotients of the polynomials \(x_1\), \(x_2\), \(\ldots\), \(x_n\) are again polynomials, we can see that the lower ideals of all the functions \(\frac{d\omega}{dz}\) must divide a certain ideal, namely the least common multiple of the lower ideals of \(\frac{d\omega_1}{dz}\), \(\frac{d\omega_2}{dz}\), \(\ldots\), \(\frac{d\omega_n}{dz}\). We will see which ideal this is. To that end, let \(z-c\) be any linear function of \(z\), and let
\[\mathfrak{o}(z-c)=\mathfrak{p}^e\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\ldots,\]
where the prime ideals \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) are distinct. Now let \(\zeta\) be the same function as in \Go{en-W82-s11}{§ 11}, 2., that is, an integral function of \(z\) that takes distinct values at the points \(\mathfrak{P}\), \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\ldots\) generated by the prime ideals \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), and takes each of these values there with multiplicity one; \NFolio{W82}{262}then \(\omega\) can be written in the form
\[\omega=y_0+y_1\zeta+\cdots+y_{n-1}\zeta^{n-1},\]
where the rational functions \(y_0\), \(y_1\), \(\ldots\), \(y_{n-1}\) of \(z\) may be fractional, but certainly do not contain the factor \(z-c\) in the denominator. It follows that the lower ideal of \(\frac{d\omega}{dz}\) cannot be divisible by any higher powers of the ideals \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) than the lower ideal of \(\frac{d\zeta}{dz}\). But if
\[f(\zeta, z)=0\]
is the irreducible equation relating \(\zeta\) and \(z\), then by \Go{en-W82-s11}{§ 11}, 2.
\[\mathfrak{o}f'(\zeta)=\mathfrak{m}\mathfrak{p}^{e-1}\mathfrak{p}_1^{e_1-1}\mathfrak{p}_2^{e_2-1}\ldots,\]
and \(\mathfrak{m}\) is relatively prime to \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) Now since
\[\frac{d\zeta}{dz}=-\frac{f'(z)}{f'(\zeta)},\]
the lower ideal of \(\frac{d\zeta}{dz}\), and hence that of \(\frac{d\omega}{dz}\), cannot contain any of the factors \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) more than \((e-1)\), \((e_1-1)\), \((e_2-1)\), \(\ldots\) times, respectively. Now since \(z-c\) can be any linear function, it follows that the only possible lower ideals of \(\frac{d\omega}{dz}\) are divisors of the ramification ideal \(\mathfrak{z}=\prod\mathfrak{p}^{e-1}\) (\Go{en-W82-s11}{§ 11}). Hence, if \(\mathfrak{a}\) denotes an ideal,
\[\mathfrak{z}\frac{d\omega}{dz}=\mathfrak{a},\]
so that by \Go{en-W82-s11}{§ 11}, (7.)
\[\mathfrak{o}\frac{d\omega}{dz}=\mathfrak{e}\mathfrak{a},\]
which shows that the functions \(\frac{d\omega}{dz}\) all belong to the module \(\mathfrak{e}\) complementary to \(\mathfrak{o}\).

6. If the irreducible equation \(F(\omega, z)=0\) relating \(\omega\) and \(z\) is of the \(n\)th degree in \(\omega\), so that 1, \(\omega\), \(\omega^2\), \(\ldots\), \(\omega^{n-1}\) form a basis of \(\Omega\), then by \Go{en-W82-s11}{§ 11}, (10.)
\[\mathfrak{o}F'(\omega)=\mathfrak{z}\mathfrak{k},\]
and so, since
\[\frac{d\omega}{dz}=-\frac{F'(z)}{F'(\omega)},\]
\NFolio{W82}{263}\(\mathfrak{o}F'(z)\) must be divisible by the ideal \(\mathfrak{k}\),
\[\mathfrak{o}F'(z)=\mathfrak{k}\mathfrak{a}.\]
We can therefore call \(\mathfrak{k}\) the \emph{ideal of double points} with respect to \(\omega\), \(z\).

7. If \(\mathfrak{P}\) is a point at which \(z-c\) is infinitesimal of the first order (so not a ramification point in \(z\)), then by 5. the functions \(\frac{d\omega}{dz}\) are all finite at \(\mathfrak{P}\). If, then, \(\eta\) is any function in \(\Omega\) that is finite at \(\mathfrak{P}\), we can write it as a quotient \(\frac{\alpha}{\beta}\) of two integral functions, with \(\beta\) not vanishing at \(\mathfrak{P}\), and so by (6.) \(\frac{d\eta}{dz}\) is finite at \(\mathfrak{P}\) as well.

8. Let \(\alpha\), \(\beta\) now be any two variables in \(\Omega\); we will study the behavior of \(\frac{d\alpha}{d\beta}\) at an arbitrary point \(\mathfrak{P}\).

Choose a variable \(z\) in \(\Omega\) that is infinitesimal of the first order at \(\mathfrak{P}\). If \(\alpha\) has a finite value \(\alpha_0\) at \(\mathfrak{P}\), then by \Go{en-W82-s15}{§ 15}, 1., 2. we can choose a positive integer \(r\) and a function \(\alpha'\) finite and nonzero at \(\mathfrak{P}\) so that
\[\alpha=\alpha_0+z^r\alpha'.\]
This still holds if \(\alpha\) is infinite at \(\mathfrak{P}\); only then \(r\) is a negative integer, and \(\alpha_0\) is to be replaced by an arbitrary finite constant, for example 0. We can likewise set
\[\beta=\beta_0+z^s\beta';\]
\(r\) and \(s\) are then the order numbers of \(\alpha-\alpha_0\), \(\beta-\beta_0\) at the point \(\mathfrak{P}\), and can be positive or negative, but not 0. From (2.) it then follows that
\[\frac{d\alpha}{d\beta}=z^{r-s}\frac{r\alpha'+z\frac{d\alpha'}{dz}}{s\beta'+z\frac{d\beta'}{dz}},\]
or
\[\frac{\beta-\beta_0}{\alpha-\alpha_0}\frac{d\alpha}{d\beta}=\frac{r+z\frac{d\alpha'}{\alpha'dz}}{s+z\frac{d\beta'}{\beta'dz}}.\]
Now if the subscript 0 again denotes the value of a function at the point \(\mathfrak{P}\), then, since
\[\left(\frac{d\alpha'}{\alpha'dz}\right)_0,\quad \left(\frac{d\beta'}{\beta'dz}\right)_0\]
\NFolio{W82}{264}are finite by 7., we have
\[\left(\frac{\beta-\beta_0}{\alpha-\alpha_0}\frac{d\alpha}{d\beta}\right)_0=\frac{r}{s},\tag{7.}\]
which is thus finite and nonzero. It follows that \emph{the order number of the differential quotient \(\frac{d\alpha}{d\beta}\) is equal to the difference between the order numbers of \(\alpha-\alpha_0\) and \(\beta-\beta_0\)}. If \(r\gtrless s\), then \(\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0\) and hence \(\left(\frac{d\alpha}{d\beta}\right)_0\) are zero or infinite. If, on the other hand, \(r=s\), then both values are finite and different from 0, and so in all cases we have
\[\left(\frac{\alpha-\alpha_0}{\beta-\beta_0}\right)_0=\left(\frac{d\alpha}{d\beta}\right)_0.\tag{8.}\]
Here \(\alpha_0\), \(\beta_0\) are the values of \(\alpha\), \(\beta\) at \(\mathfrak{P}\) when these values are finite, and otherwise arbitrary constants, for example 0.

9. If \(a\), \(b\) are the order numbers of \(\alpha-\alpha_0\), \(\beta-\beta_0\) at \(\mathfrak{P}\), then, if \(a\), \(b\) are positive, the point \(\mathfrak{P}\) occurs \((a-1)\) times and \((b-1)\) times in the ramification polygons \(\mathfrak{Z}_\alpha\), \(\mathfrak{Z}_\beta\) in \(\alpha\), \(\beta\), respectively. But if \(a\) is negative, then \(\mathfrak{Z}_\alpha\) contains the point \(\mathfrak{P}\) \((-a-1)\) times, and the same applies if \(b\) is negative (\Go{en-W82-s16}{§ 16}, 1.). So if we denote the lower polygons of \(\alpha\), \(\beta\) by \(\mathfrak{A}\), \(\mathfrak{B}\), then, since the order number of \(\frac{d\alpha}{d\beta}\) is (as we have just proved) always \(a-b\), we get the following expression for this function as a polygon quotient:
\[\frac{d\alpha}{d\beta}=\frac{\mathfrak{Z}_\alpha\mathfrak{B}^2}{\mathfrak{Z}_\beta\mathfrak{A}^2}.\tag{9.}\]

\Head{\SecMark{W82-s24}{§ 24. The Genus of the Field }§ 24.}
\Head{The Genus of the Field \(\Omega\).}
1. If we denote the ramification numbers by \(\mathrm{w}_\alpha\), \(\mathrm{w}_\beta\) and the orders of the variables \(\alpha\), \(\beta\) by \(n_\alpha\), \(n_\beta\), then, since the numerator and denominator of \(\frac{d\alpha}{d\beta}\) must contain the same number of points, formula (9.) of the preceding section gives the important relation
\[\mathrm{w}_\alpha-2n_\alpha=\mathrm{w}_\beta-2n_\beta;\]
so if we set
\[p=\frac{1}{2}\mathrm{w}-n+1,\tag{1.}\]
which by \Go{en-W82-s22}{§ 22}, 4. is an integer, this number is independent of the choice of variable and is characteristic of the field \(\Omega\); \NFolio{W82}{265}it is called the \emph{genus} of the field \(\Omega\). To see that this number is never negative, substitute the value \(r_1+r_2+\cdots+r_n\) from \Go{en-W82-s22}{§ 22} for \(\frac{1}{2}\mathrm{w}\). This gives
\[p=(r_2-1)+(r_3-1)+\cdots+(r_n-1),\tag{2.}\]
which, since \(r_2\), \(r_3\), \(\ldots\), \(r_n\geqq 1\), cannot be negative.

2. Let \(\alpha\), \(\beta\) be two functions in \(\Omega\) of orders \(m\), \(n\) such that \emph{all} functions in \(\Omega\) can be expressed rationally in terms of \(\alpha\), \(\beta\). Then
\[\begin{aligned}F(\alpha, \beta)&=a_0\alpha^n+a_1\alpha^{n-1}+\cdots+a_{n-1}\alpha+a_n\\ &=b_0\beta^m+b_1\beta^{m-1}+\cdots+b_{m-1}\beta+b_m=0\end{aligned}\]
is the irreducible equation relating \(\alpha\), \(\beta\), where \(a_0\), \(a_1\), \(\ldots\), \(a_n\) are polynomials in \(\beta\), and likewise \(b_0\), \(b_1\), \(\ldots\), \(b_m\) are polynomials in \(\alpha\).

Let further
\[\alpha=\frac{\mathfrak{A}_1}{\mathfrak{A}},\quad \beta=\frac{\mathfrak{B}_1}{\mathfrak{B}},\]
with \(\mathfrak{A}_1\) relatively prime to \(\mathfrak{A}\) and \(\mathfrak{B}_1\) to \(\mathfrak{B}\), so that \(\mathfrak{A}\), \(\mathfrak{A}_1\) are of order \(m\), and \(\mathfrak{B}\), \(\mathfrak{B}_1\) of order \(n\). Now
\[\begin{aligned}F'(\alpha)&=na_0\alpha^{n-1}+(n-1)a_1\alpha^{n-2}+\cdots+a_{n-1},\\ \alpha F'(\alpha)&=-a_1\alpha^{n-1}-2a_2\alpha^{n-2}-\cdots-na_n,\end{aligned}\]
which shows that we must have
\[F'(\alpha)=\frac{\mathfrak{K}}{\mathfrak{A}^{n-2}\mathfrak{B}^m},\]
and likewise
\[F'(\beta)=\frac{\mathfrak{L}}{\mathfrak{A}^n\mathfrak{B}^{m-2}}.\]
We now have to show that the polygon \(\mathfrak{K}\) is divisible by \(\mathfrak{Z}_\beta\), and \(\mathfrak{L}\) by \(\mathfrak{Z}_\alpha\).

For \(\mathfrak{K}\) this is easy to see on the assumption that at every point of \(\mathfrak{Z}_\beta\) the function \(\beta\) has a finite value and \(a_0\) a nonzero one; for
\[\alpha'=a_0\alpha\]
is an integral function of \(\beta\), and if we put
\[f(\alpha')=a_0^{n-1}F(\alpha, \beta),\]
then
\[f'(\alpha')=a_0^{n-2}F'(\alpha).\]
\NFolio{W82}{266}Now by \Go{en-W82-s11}{§ 11}, 5. \(\mathfrak{o}_\beta f'(\alpha')\) is divisible by the ramification ideal in \(\beta\) generated by \(\mathfrak{Z}_\beta\), so the claim follows. The same holds for \(F'(\beta)\).

If we now make arbitrary linear substitutions for \(\alpha\), \(\beta\):
\[\begin{gathered}\alpha=\frac{c+d\alpha'}{a+b\alpha'};\quad \beta=\frac{c'+d'\beta'}{a'+b'\beta'},\\ (a+b\alpha')(d-b\alpha)=ad-bc,\\ (a'+b'\beta')(d'-b'\beta)=a'd'-b'c',\end{gathered}\]
then by \Go{en-W82-s16}{§ 16}, 2.
\[\mathfrak{Z}_\alpha=\mathfrak{Z}_{\alpha'};\quad \mathfrak{Z}_\beta=\mathfrak{Z}_{\beta'},\]
and the irreducible equation relating \(\alpha'\), \(\beta'\) is
\[F_1(\alpha', \beta')=(a+b\alpha')^n(a'+b'\beta')^mF(\alpha, \beta)=0.\]
But in all cases the constants \(a\), \(b\), \(c\), \(d\); \(a'\), \(b'\), \(c'\), \(d'\) can be chosen so that the assumptions stated above hold for both \(\alpha'\) and \(\beta'\).

For if we write the coefficients \(a_0'\), \(b_0'\) of \(\alpha'^n\), \(\beta'^m\) in \(F_1(\alpha', \beta')\) in the form
\[\begin{aligned}a_0'&=(a'+b'\beta')^m(a_0d^n+a_1d^{n-1}b+\cdots+a_nb^n)=\left(\frac{a'd'-b'c'}{d'-b'\beta}\right)^m(a_0d^n+a_1d^{n-1}b+\cdots+a_nb^n),\\ b_0'&=(a+b\alpha')^n(b_0d'^m+b_1d'^{m-1}b'+\cdots+b_mb'^m)=\left(\frac{ad-bc}{d-b\alpha}\right)^n(b_0d'^m+b_1d'^{m-1}b'+\cdots+b_mb'^m),\end{aligned}\]
it is easy to see that only for finitely many values of the ratios \(d:b\), \(d':b'\) can either of the functions \(a_0'\), \(d'-b'\beta\) vanish at a point of \(\mathfrak{Z}_\beta\), or either of \(b_0'\), \(d-b\alpha\) at a point of \(\mathfrak{Z}_\alpha\).

Now if we put
\[\alpha'=\frac{\mathfrak{A}_1'}{\mathfrak{A}'},\quad \beta'=\frac{\mathfrak{B}_1'}{\mathfrak{B}'},\]
it follows (\Go{en-W82-s19}{§ 19}, 1.) that
\[d-b\alpha=\frac{\mathfrak{A}_2}{\mathfrak{A}},\quad a+b\alpha'=\frac{\mathfrak{A}_2'}{\mathfrak{A}'},\]
and thus
\[\mathfrak{A}_2\mathfrak{A}_2'=\mathfrak{A}\mathfrak{A}'.\]
But if, as assumed, \(b\) is nonzero, then \(\mathfrak{A}_2\) is relatively prime to \(\mathfrak{A}\), since at a point of \(\mathfrak{A}\) the order number of \(d-b\alpha\) is the same as that of \(\alpha\) (\Go{en-W82-s15}{§ 15}, 5.), and consequently
\[\mathfrak{A}_2=\mathfrak{A}',\quad \mathfrak{A}_2'=\mathfrak{A},\]
\NFolio{W82}{267}so that
\[a+b\alpha'=\frac{\mathfrak{A}}{\mathfrak{A}'},\]
and likewise
\[a'+b'\beta'=\frac{\mathfrak{B}}{\mathfrak{B}'}.\]
Now since \(F(\alpha, \beta)=0\), we have
\[F_1'(\alpha')=(ad-bc)(a+b\alpha')^{n-2}(a'+b'\beta')^mF'(\alpha),\]
and so if, as assumed,
\[F_1'(\alpha')=\frac{\mathfrak{R}\mathfrak{Z}_\beta}{\mathfrak{A}'^{n-2}\mathfrak{B}'^m},\]
it follows that
\[F'(\alpha)=\frac{\mathfrak{R}\mathfrak{Z}_\beta}{\mathfrak{A}^{n-2}\mathfrak{B}^m},\]
and in the same way
\[F'(\beta)=\frac{\mathfrak{R}\mathfrak{Z}_\alpha}{\mathfrak{A}^n\mathfrak{B}^{m-2}}.\]
That the polygon \(\mathfrak{R}\) appearing in the numerators of these two expressions must be the same in both follows from
\[\frac{d\alpha}{d\beta}=-\frac{F'(\beta)}{F'(\alpha)}=\frac{\mathfrak{B}^2\mathfrak{Z}_\alpha}{\mathfrak{A}^2\mathfrak{Z}_\beta}.\]
Now the order of the polygon \(\mathfrak{A}^{n-2}\mathfrak{B}^m\) is
\[m(n-2)+mn=2m(n-1),\]
so the order of \(\mathfrak{R}\),
\[2r=2m(n-1)-\mathrm{w}_\beta,\]
is always an even number, and it follows that
\[p=\frac{1}{2}\mathrm{w}_\beta-n+1=(n-1)(m-1)-r.\tag{3.}\]
The polygon \(\mathfrak{R}\) is called the \emph{polygon of double points} in \((\alpha, \beta)\).

\Head{\SecMark{W82-s25}{§ 25. Differentials in }§ 25.}
\Head{Differentials in \(\Omega\).}
If \(z\), \(z_1\) are any two variables in \(\Omega\) of orders \(n\), \(n_1\) and ramification numbers \(\mathrm{w}\), \(\mathrm{w}_1\), and if \(\mathfrak{Z}\), \(\mathfrak{Z}_1\) are the ramification polygons and \(\mathfrak{U}\), \(\mathfrak{U}_1\) the lower polygons of \(z\), \(z_1\), then (\Go{en-W82-s23}{§ 23})
\[\frac{dz}{dz_1}=\frac{\mathfrak{Z}\mathfrak{U}_1^2}{\mathfrak{Z}_1\mathfrak{U}^2}.\tag{1.}\]
\NFolio{W82}{268}Every function \(\omega\) in \(\Omega\) can be put in the form
\[\omega=\frac{\mathfrak{U}^2\mathfrak{A}}{\mathfrak{Z}\mathfrak{B}},\tag{2.}\]
where \(\mathfrak{A}\), \(\mathfrak{B}\) denote polygons whose orders \(a\), \(b\) satisfy the condition
\[2n+a=\mathrm{w}+b,\]
or (\Go{en-W82-s24}{§ 24})
\[a=b+2p-2.\tag{3.}\]
If we now define a function \(\omega_1\) by the equation
\[\omega dz=\omega_1dz_1,\]
then by (1.) the expression for \(\omega_1\) is
\[\omega_1=\frac{\mathfrak{U}_1^2\mathfrak{A}}{\mathfrak{Z}_1\mathfrak{B}}.\]
In what follows we call expressions such as
\[\omega dz=\omega_1dz_1\]
\emph{differentials in \(\Omega\)}, and denote them symbolically by a sign such as \(d\varpi\). A differential of this sort is thus defined \emph{invariantly}, that is, independently of the choice of the variable \(z\), and is completely determined by the two polygons \(\mathfrak{A}\), \(\mathfrak{B}\).

We can, without any risk of misunderstanding, use the symbolic notation
\[d\varpi=\frac{\mathfrak{A}}{\mathfrak{B}},\]
and so, for example, also
\[dz=\frac{\mathfrak{Z}}{\mathfrak{U}^2}.\]
This representation of a differential by a polygon quotient differs from the similar representation of functions in \(\Omega\) (\Go{en-W82-s17}{§ 17}) in that in the latter the numerator and denominator are of the same order, whereas for differentials the order of the numerator exceeds that of the denominator by \(2p-2\). As in the notation of \Go{en-W82-s17}{§ 17}, any common divisors that \(\mathfrak{A}\) and \(\mathfrak{B}\) may contain can be canceled here as well. If \(\mathfrak{A}\) and \(\mathfrak{B}\) are relatively prime, then \(\mathfrak{A}\) is called the upper polygon and \(\mathfrak{B}\) the lower polygon of the differential \(d\varpi\).

The differentials of the functions of the field \(\Omega\) defined in \Go{en-W82-s23}{§ 23}, 4. fall under the general concept of a differential in \(\Omega\) just introduced, as special cases. We call these \emph{proper differentials}, \NFolio{W82}{269}while the others, which cannot be represented as differentials of functions in \(\Omega\), are called \emph{improper or Abelian differentials}.

Functions of the form (2.), which by the convention we have just made can be denoted by \(\frac{d\varpi}{dz}\), we call \emph{differential quotients with respect to \(z\)}, and we likewise distinguish between \emph{proper} and \emph{improper} differential quotients according as \(d\varpi\) is a proper or improper differential\Fn{The quotient \(\frac{d\varpi}{d\varpi'}\) of any two differentials, proper or improper, always stands for a definite function in \(\Omega\). In what follows, however, we restrict our attention to quotients in which at least the denominator is a proper differential.}.

Our task now is to determine the scope of the concept of a differential, that is, to find all polygons \(\mathfrak{A}\), \(\mathfrak{B}\) that can be the upper and lower polygons of a differential. We begin with the following general remarks:

The necessary and sufficient condition for \(\frac{\mathfrak{A}}{\mathfrak{B}}\) to be a differential is that, for an arbitrary variable \(z\),
\[\frac{\mathfrak{U}^2\mathfrak{A}}{\mathfrak{Z}\mathfrak{B}}\]
be a function in \(\Omega\), that is, that \(\mathfrak{U}^2\mathfrak{A}\) be equivalent to \(\mathfrak{Z}\mathfrak{B}\). But this relation still holds when \(\mathfrak{A}\), \(\mathfrak{B}\) themselves are replaced by equivalent polygons \(\mathfrak{A}'\), \(\mathfrak{B}'\). If we keep \(\mathfrak{B}\) fixed and \(\frac{\mathfrak{A}}{\mathfrak{B}}\) is a differential, then
\[\frac{\mathfrak{A}'}{\mathfrak{B}},\quad \frac{\mathfrak{A}''}{\mathfrak{B}},\quad \ldots\]
represent differentials if and only if the polygons \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{A}''\), \(\ldots\) all belong to the same class \(A\). If the polygons \(\mathfrak{A}_1\), \(\mathfrak{A}_2\), \(\mathfrak{A}_3\), \(\ldots\) form a basis of \(A\), so that
\[A=(\mathfrak{A}_1, \mathfrak{A}_2, \mathfrak{A}_3, \ldots),\]
then the corresponding differential quotients with respect to an arbitrary variable \(z\), \(\frac{d\varpi_1}{dz}\), \(\frac{d\varpi_2}{dz}\), \(\frac{d\varpi_3}{dz}\), \(\ldots\), form the basis of a family of functions of finite dimension, and correspondingly we will call \(d\varpi_1\), \(d\varpi_2\), \(d\varpi_3\), \(\ldots\) the basis of a \emph{family of differentials}
\[(d\varpi_1, d\varpi_2, d\varpi_3, \ldots)\]
\NFolio{W82}{270}of the same dimension. This means that every differential \(d\varpi\) whose lower polygon is \(\mathfrak{B}\) or a divisor of \(\mathfrak{B}\) can be written in the form
\[d\varpi=c_1d\varpi_1+c_2d\varpi_2+c_3d\varpi_3+\cdots,\]
with constant coefficients \(c_1\), \(c_2\), \(c_3\), \(\ldots\)

\Head{\SecMark{W82-s26}{§ 26. Differentials of the First Kind}§ 26.}
\Head{Differentials of the First Kind.}
We first consider the simplest differentials in \(\Omega\), namely those whose lower polygon is the empty polygon \(\mathfrak{O}\). Such differentials (whose existence, to be sure, still has to be proved) are called \emph{differentials of the first kind}. For such a differential \(dw\), the upper polygon \(\mathfrak{W}\), which has order \(2p-2\), is designated the \emph{fundamental polygon} of \(dw\) and is called a \emph{complete polygon of the first kind}, while any divisor of such a polygon is called simply a \emph{polygon of the first kind}. If \(\mathfrak{W}=\mathfrak{A}\mathfrak{B}\), then \(\mathfrak{A}\), \(\mathfrak{B}\) are called \emph{supplementary polygons} of each other. A polygon that is not a divisor of a complete polygon of the first kind, and thus in particular any polygon with more than \(2p-2\) points, is called a \emph{polygon of the second kind}.

1. By the remarks above, all complete polygons of the first kind form a polygon class \(W\), whose dimension we have to determine; if this dimension turns out to be \(>0\), this will also prove the existence of polygons of the first kind. This dimension, however, is the same as that of the family of differentials of the first kind or, for an arbitrary variable \(z\), that of the family of \emph{differential quotients of the first kind}, if we give the name differential quotients of the first kind with respect to \(z\) to the functions
\[u=\frac{dw}{dz}.\]
By \Go{en-W82-s25}{§ 25}, (2.) such a function \(u\) has the expression
\[u=\frac{\mathfrak{U}^2\mathfrak{W}}{\mathfrak{Z}},\]
and we can easily see from the order numbers at the different points that a differential quotient of the first kind is completely defined by the following two properties:

I. At every point \(\mathfrak{P}\) at which \(z\) has a finite value \(z_0\), we have
\[(u(z-z_0))_0=0.\]

\NFolio{W82}{271}II. At a point \(\mathfrak{P}\) at which \(z\) is infinite, we have
\[(zu)_0=0.\]

If, as in \Go{en-W82-s11}{§ 11}, 4.,
\[r=(z-c)(z-c_1)(z-c_2)\ldots\]
denotes the product of all the distinct linear factors of the discriminant \(\Delta_z(\Omega)\), and \(\mathfrak{r}\) the product of all the distinct prime ideals that divide \(r\), then condition I is exactly equivalent to requiring that \(ru\) be a function in \(\mathfrak{r}\), or that \(u\) be a function in the module \(\mathfrak{e}\) complementary to \(\mathfrak{o}\) (\Go{en-W82-s11}{§ 11}, 4. (6.)). So to find all the functions \(u\), we have to look among the functions in \(\mathfrak{e}\) for those that satisfy condition II.

2. To this end we start with a \emph{normal basis} \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_n\) of \(\mathfrak{o}\) (\Go{en-W82-s22}{§ 22}) and denote its complementary basis by \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_n\), so that every function satisfying condition I, hence also every differential quotient of the first kind, is of the form
\[u=y_1\mu_1+y_2\mu_2+\cdots+y_n\mu_n,\tag{1.}\]
where \(y_1\), \(y_2\), \(\ldots\), \(y_n\) are \emph{polynomials} in \(z\). But the basic properties of the complementary basis give (\Go{en-W82-s10}{§ 10}, 3.)
\[y_s=S(u\lambda_s);\quad \frac{y_s}{z^{r_s-1}}=S\left(uz\cdot\frac{\lambda_s}{z^{r_s}}\right).\]
Now since \(\frac{\lambda_s}{z^{r_s}}\) belongs to \(\mathfrak{o}'\) and is therefore finite for \(z=\infty\), and since by II \(uz\) vanishes at every such point, it follows (\Go{en-W82-s16}{§ 16}, 5.) that \(\frac{y_s}{z^{r_s-1}}\) must vanish for \(z=\infty\), that is, that the polynomial \(y_s\) cannot have degree greater than \(r_s-2\).

Thus if \(r_s<2\), then \(y_s\) must vanish, so in all cases (\Go{en-W82-s22}{§ 22}, 2.) we have
\[y_1=0;\quad S(u)=0\]
\emph{(Abel's theorem for differentials of the first kind)}, and if \(r_s\geqq 2\),
\[y_s=c_0+c_1z+c_2z^2+\cdots+c_{r_s-2}z^{r_s-2}.\tag{2.}\]
It remains to show that these conditions are also sufficient, that is, that every function of the form (1.) in which the \(y_s\) have the expression (2.) satisfies requirement II, or, what amounts to the same thing, that if \(r_s\geqq 2\), then \(z^{r_s-1}\mu_s\) vanishes at all points at which \(z\) becomes infinite. \NFolio{W82}{272}This follows at once by considering the system \(\mathfrak{o}'\) of integral functions of \(z'=\frac{1}{z}\), for which, by \Go{en-W82-s22}{§ 22}, 3., the functions
\[\lambda_1'=\frac{\lambda_1}{z^{r_1}},\quad \lambda_2'=\frac{\lambda_2}{z^{r_2}},\quad \ldots\quad \lambda_n'=\frac{\lambda_n}{z^{r_n}}\]
form a normal basis. Its complementary basis is, by \Go{en-W82-s10}{§ 10}, 5.,
\[\mu_1'=z^{r_1}\mu_1,\quad \mu_2'=z^{r_2}\mu_2,\quad \ldots\quad \mu_n'=z^{r_n}\mu_n,\]
and since (by property I applied to \(z'\), \(\mu'\))
\[z'\mu_s'=0\text{ for }z'=0,\]
it follows that
\[z^{r_s-1}\mu_s=0\text{ for }z=\infty,\]
which was to be proved.

But since the functions \(z^h\mu_s\) are linearly independent (because the functions \(\mu_s\) are independent over the rational functions), by \Go{en-W82-s24}{§ 24}, (2.) we arrive at the \emph{main theorem:}

\emph{The family of differentials of the first kind has dimension}
\[(r_2-1)+(r_3-1)+\cdots+(r_n-1)=p,\]
\emph{and so \(p\) is also the dimension of the class \(W\) of complete polygons of the first kind.}

As a basis of the family of differential quotients of the first kind with respect to \(z\), we can choose the \(p\) functions \(z^h\mu_s\) \((h\leqq r_s-2)\), and the fundamental polygons \(\mathfrak{W}_1\), \(\mathfrak{W}_2\), \(\ldots\), \(\mathfrak{W}_p\) of the corresponding differentials \(dw\) form a basis of the class \(W\).

3. For a later application we will also consider here a special type of differential quotients \(u'\) of the first kind, namely those for which condition II is replaced by the following condition, which implies it.

III. At every point \(\mathfrak{P}\) at which \(z\) is infinite, let
\[(z^ku')_0=0,\]
where \(k\) is a given positive integer.

The functions \(u'\) can be written as
\[u'=\frac{\mathfrak{U}^{k+1}\mathfrak{W}'}{\mathfrak{Z}}\]
and also form a family; likewise the polygons \(\mathfrak{W}'\) form a class \(W'\) whose order is
\[\mathrm{w}-n(k+1)=2p-2-n(k-1).\]
The polygons \(\mathfrak{W}'\), however, are \emph{not} independent of the choice of the variable \(z\). \NFolio{W82}{273}The dimension of the class \(W'\) can be found in the same way as that of the class \(W\). For since condition I is satisfied, the functions \(u'\) are likewise of the form (1.); but now
\[\frac{y_s}{z^{r_s-k}}=S\left(u'z^k\frac{\lambda_s}{z^{r_s}}\right)\]
must vanish for \(z=\infty\), and so the degree of the polynomial \(y_s\) cannot exceed \(r_s-k-1\). Thus \(y_s\) vanishes identically as soon as \(r_s<k+1\); otherwise
\[y_s=c_0+c_1z+\cdots+c_{r_s-k-1}z^{r_s-k-1}.\tag{3.}\]
Conversely, if \(y_s\) has this form, then the function
\[u'=\sum^{s}y_s\mu_s\]
satisfies condition III, for, as proved in 2.,
\[z^k(z^{r_s-k-1}\mu_s)=z^{r_s-1}\mu_s\]
has value 0 for \(z=\infty\).

It follows that the dimension of the family of functions \(u'\) and hence also of the class \(W'\) is
\[=\sum^{\iota}(r_\iota-k),\]
where only those terms with positive value are to be kept in the sum. If all \(r_\iota-k\leqq 0\), then the functions we are looking for do not exist at all.

\Head{\SecMark{W82-s27}{§ 27. Polygon Classes of the First and Second Kinds}§ 27.}
\Head{Polygon Classes of the First and Second Kinds.}
If \(\mathfrak{A}\) is a polygon of the first kind, then all polygons equivalent to \(\mathfrak{A}\) are likewise of the first kind. For if \(\mathfrak{A}\) and \(\mathfrak{B}\) are supplementary polygons and
\[\mathfrak{A}\mathfrak{B}=\mathfrak{W},\]
then, if \(A\), \(B\) are the classes of \(\mathfrak{A}\) and \(\mathfrak{B}\),
\[AB=W;\]
and if \(\mathfrak{A}'\) is equivalent to \(\mathfrak{A}\), then \(\mathfrak{A}'\mathfrak{B}=\mathfrak{W}'\) is also equivalent to \(\mathfrak{W}\) (\Go{en-W82-s18}{§ 18}, 5.).

We therefore call classes that contain polygons of the first kind \emph{polygon classes of the first kind}, and the others \emph{polygon classes of the second} \NFolio{W82}{274}\emph{kind}. The class \(W\) of complete polygons of the first kind is called the \emph{principal class}, and two classes \(A\), \(B\) that satisfy the condition
\[AB=W\]
are called \emph{supplementary classes}.

If
\[\eta=\frac{\mathfrak{A}'}{\mathfrak{A}}\]
is a function in \(\Omega\), and \(\mathfrak{A}'\) is relatively prime to \(\mathfrak{A}\), so that the class \(A\) of \(\mathfrak{A}\) is proper, we call \(\eta\) a function of the \emph{first} or \emph{second kind}, according as the class \(A\) is of the first or second kind.

If \(A\) is an arbitrary class of the first kind and \(q\) is the number of independent polygons \(\mathfrak{W}\) divisible by an arbitrary polygon \(\mathfrak{A}\) of the class \(A\), then by \Go{en-W82-s21}{§ 21}, 2.
\[q=(A, W)=(O, B),\]
that is, it is equal to the dimension of the supplementary class \(B\) of \(A\). Likewise \((B, W)\) is equal to the dimension of the class \(A\). If \(A\) is a class of the second kind, then \((A, W)=0\). Since \(p\) is the dimension of \(W\), by \Go{en-W82-s20}{§ 20}, 2., 3. every class whose order is \(\leqq p-1\) is of the first kind, and in particular there are classes \(A\) of order \(p-k\) such that \((A, W)=(O, B)=k\). It follows from the same theorems that there are classes of order \(p\) that are of the second kind.

\Head{\SecMark{W82-s28}{§ 28. The Riemann–Roch Theorem for Proper Classes}§ 28.}
\Head{The Riemann–Roch Theorem for Proper Classes.}
The Riemann–Roch theorem, which in its usual wording tells us how many arbitrary constants a function contains when it becomes infinite at a certain number of given points, gives, in our formulation, a relation between the dimension and the order of a class, or between a class and its supplementary class. We first restrict ourselves to \emph{proper} classes and make the following remarks before deriving this fundamental relation.

1. In a proper class \(A\) we can always choose two relatively prime polygons \(\mathfrak{A}\), \(\mathfrak{A}'\) by \Go{en-W82-s19}{§ 19}, 2. (one of them can be chosen arbitrarily within the class). So if we put
\[z=\frac{\mathfrak{A}'}{\mathfrak{A}}\]
\NFolio{W82}{275}and, with \(\mathfrak{A}''\) denoting an arbitrary third polygon of the class \(A\),
\[\omega=\frac{\mathfrak{A}''}{\mathfrak{A}},\quad \frac{\omega}{z}=\frac{\mathfrak{A}''}{\mathfrak{A}'},\]
then by \Go{en-W82-s17}{§ 17} \(\omega\) is an \emph{integral} function of \(z\), and \(\frac{\omega}{z}\) an integral function of \(\frac{1}{z}\). Thus (\Go{en-W82-s22}{§ 22}) the exponent of \(\omega\) is \(\leqq 1\).

Conversely, if \(\omega\) is an integral function of \(z\) whose exponent is \(\leqq 1\), then it has the form
\[\omega=\frac{\mathfrak{A}''}{\mathfrak{A}},\]
where \(\mathfrak{A}''\) is a polygon of the class \(A\). For if
\[\omega=\frac{\mathfrak{A}_1''}{\mathfrak{A}_1},\quad \frac{\omega}{z}=\frac{\mathfrak{A}_1''\mathfrak{A}}{\mathfrak{A}_1\mathfrak{A}'},\]
with \(\mathfrak{A}_1''\) assumed relatively prime to \(\mathfrak{A}_1\), then, to begin with, since \(\omega\) is to be an integral function of \(z\), \(\mathfrak{A}_1\) cannot contain a point that is not also in \(\mathfrak{A}\). But neither can \(\mathfrak{A}_1\) contain a point more often than \(\mathfrak{A}\) does, since otherwise \(\frac{\omega}{z}\) would be infinite at such a point (which cannot occur in \(\mathfrak{A}'\)), and so would not be an integral function of \(\frac{1}{z}\). Hence \(\mathfrak{A}\) is divisible by \(\mathfrak{A}_1\), and \(\omega\) can be put in the form \(\frac{\mathfrak{A}''}{\mathfrak{A}}\).

2. So to find all the polygons of the class \(A\), we need only look for those integral functions of \(z\) whose exponent is \(\leqq 1\).

If \(n\) is the order of the class \(A\), and thus also the order of the variable \(z\), and \(\lambda_1\), \(\lambda_2\), \(\ldots\), \(\lambda_n\) form a normal basis of \(\mathfrak{o}\) with exponents \(r_1\), \(r_2\), \(\ldots\), \(r_n\), of which \(r_s\) is the last that is \(\leqq 1\), then by \Go{en-W82-s22}{§ 22}, 2. every function \(\omega\) whose exponent is \(\leqq 1\) can be written in the form
\[\omega=c_1\lambda_1+c_2\lambda_2+\cdots+c_s\lambda_s+z\omega_1.\]
But since the exponent of \(z\omega_1\) cannot exceed 1, \(\omega_1\) must be a constant, and hence
\[\omega=c_1\lambda_1+c_2\lambda_2+\cdots+c_s\lambda_s+c_{s+1}z.\]
Conversely, every function of this form satisfies the requirement. Thus \(s+1\) is the dimension of the class \(A\), which, in agreement with \Go{en-W82-s21}{§ 21}, 1., is therefore always \(\leqq n+1\). But the upper bound \(n+1\) can be reached only in the case \(p=0\), and it is indeed reached then, since in this case \(r_2\), \(r_3\), \(\ldots\), \(r_n=1\). It follows \NFolio{W82}{276}that a \emph{single point \(\mathfrak{P}\)} can belong to a proper class \emph{only} if \(p=0\).

3. If one of the exponents \(r_{s+1}\), \(r_{s+2}\), \(\ldots\), \(r_n\) is greater than 2, then certainly \(r_n>2\) as well, and by \Go{en-W82-s26}{§ 26}, 2., with \(\mathfrak{Z}\) denoting the ramification polygon in \(z\),
\[\mu_n=\frac{\mathfrak{A}^2\mathfrak{W}}{\mathfrak{Z}},\quad \mu_nz=\frac{\mathfrak{A}^2\mathfrak{W}_1}{\mathfrak{Z}}=\frac{\mathfrak{A}\mathfrak{A}'\mathfrak{W}}{\mathfrak{Z}}\]
are differential quotients of the first kind with respect to \(z\), so that
\[\mathfrak{A}\mathfrak{W}_1=\mathfrak{A}'\mathfrak{W},\]
or, since \(\mathfrak{A}\), \(\mathfrak{A}'\) are relatively prime,
\[\mathfrak{W}=\mathfrak{A}\mathfrak{B},\quad \mathfrak{W}_1=\mathfrak{A}'\mathfrak{B},\]
that is, the class \(A\) is of the \emph{first} kind (\(z\) is a variable of the first kind). So if we assume first that \(A\) is a class of the \emph{second} kind, it follows that
\[r_{s+1}=2,\quad r_{s+2}=2,\quad \ldots\quad r_n=2\]
and
\[p=(r_2-1)+\cdots+(r_s-1)+(r_{s+1}-1)+\cdots+(r_n-1)=n-s.\]
Hence the dimension \(s+1\) of the class \(A\) is
\[(O, A)=n-p+1.\]

4. If we assume next that \(A\) is of the \emph{first} kind and, as in \Go{en-W82-s27}{§ 27},
\[q=(A, W),\]
then there are \(q\) linearly independent complete polygons of the first kind divisible by \(\mathfrak{A}\), and the corresponding differential quotients of the first kind with respect to \(z\), of which there are likewise \(q\) linearly independent ones and no more, have the expression
\[v=\frac{\mathfrak{A}^3\mathfrak{B}}{\mathfrak{Z}},\]
where \(\mathfrak{B}\) denotes a polygon of \(2p-2-n\) points; the class \(B\) of \(\mathfrak{B}\) is the supplementary class of \(A\), and so its dimension is \(q\) (\Go{en-W82-s27}{§ 27}).

Now these functions \(v\) have the property that at the vertices of \(\mathfrak{A}\), that is, for \(z=\infty\), not only \(zv\) but also
\[z^2v=\frac{\mathfrak{A}\mathfrak{A}'^2\mathfrak{B}}{\mathfrak{Z}}\]
vanishes, and this property and the requirement that they be differential quotients \NFolio{W82}{277}of the first kind completely determine them. For if
\[v=\frac{\mathfrak{A}^2\mathfrak{W}}{\mathfrak{Z}},\quad vz^2=\frac{\mathfrak{A}'^2\mathfrak{W}}{\mathfrak{Z}},\]
then for \(z^2v\) to vanish at all points of \(\mathfrak{A}\), \(\mathfrak{W}\) must be divisible by \(\mathfrak{A}\), since \(\mathfrak{A}'\) is assumed relatively prime to \(\mathfrak{A}\). So by \Go{en-W82-s26}{§ 26}, 3. we have
\[q=(r_{s+1}-2)+(r_{s+2}-2)+\cdots+(r_n-2),\]
and on the other hand
\[p=(r_{s+1}-1)+(r_{s+2}-1)+\cdots+(r_n-1),\]
so that
\[p-q=n-s,\quad s=n-p+q.\]
This contains the Riemann–Roch \emph{theorem}, which, in view of \Go{en-W82-s27}{§ 27}, we can state for this case as follows: \emph{If \(A\), \(B\) are supplementary classes of the first kind, at least one of which is proper, and \(a\), \(b\) are their orders, so that}
\[a+b=2p-2,\]
\emph{then}
\[(O, A)-\frac{1}{2}a=(O, B)-\frac{1}{2}b.\]

5. If we do not exclude the case \((A, W)=0\), we can state the Riemann–Roch theorem for both cases together as follows:

\emph{If \(A\) is a proper class of order \(n\), then its dimension is}
\[(O, A)=n-p+1+(A, W).\]
Since the dimension of a proper class (unless it consists of the empty polygon alone) must be at least \(=2\), it also follows, if \((A, W)=0\), that
\[n\geqq p+1,\]
and from this we get the theorem due to Riemann:

\emph{Every function whose order is \(\leqq p\) is a function of the first kind.}

6. With the help of these theorems we can easily prove \emph{that the principal class \(W\) of complete polygons of the first kind is always proper.}

For if \(\mathfrak{M}\) is the divisor of \(W\), then by \Go{en-W82-s19}{§ 19}, 2. we can find in \(W\) a polygon \(\mathfrak{A}\mathfrak{M}\) such that \(\mathfrak{A}\) is relatively prime to \(\mathfrak{M}\). The class \(A\) of \(\mathfrak{A}\) is proper (\Go{en-W82-s21}{§ 21}, 3.), and at the same time \(\mathfrak{A}\mathfrak{M}\) is the only polygon of the class \(W\) divisible by \(\mathfrak{A}\) (because every polygon in \(W\) has the divisor \(\mathfrak{M}\)). Thus
\[(A, W)=1.\]
\NFolio{W82}{278}Now \(p\) is the dimension of \(W\), and so also that of \(A\); hence by the Riemann–Roch theorem the order of \(A\) is \(2p-2\), that is, the same as that of \(W\). Therefore \(\mathfrak{M}=\mathfrak{O}\).

\Head{\SecMark{W82-s29}{§ 29. The Riemann–Roch Theorem for Improper Classes of the First Kind}§ 29.}
\Head{The Riemann–Roch Theorem for Improper Classes of the First Kind.}
If \(A\) is a class of the first kind with divisor \(\mathfrak{M}\) and
\[A=\mathfrak{M}A',\]
then \(A'\) is a proper class of the first kind. Let \(B\) be the supplementary class of \(A\), \(B'\) that of \(A'\), \(a\), \(b\) the orders of the classes \(A\), \(B\), and \(m\) the order of \(\mathfrak{M}\). We get the whole class \(B\) by removing the factor \(\mathfrak{M}\) from all the polygons of the class \(B'\) divisible by \(\mathfrak{M}\); for if
\[\mathfrak{A}\mathfrak{B}=\mathfrak{A}'\mathfrak{M}\mathfrak{B}=\mathfrak{W},\]
then \(\mathfrak{M}\mathfrak{B}\) belongs to the class \(B'\), and conversely, if
\[\mathfrak{A}'\mathfrak{B}'=\mathfrak{A}'\mathfrak{M}\mathfrak{B}=\mathfrak{W},\]
then \(\mathfrak{B}\) belongs to the class \(B\).

But from this we get, by \Go{en-W82-s21}{§ 21}, 2.,
\[(O, B)\geqq(O, B')-m.\]
Now \(A'\) is a proper class of the same dimension as \(A\) and of order \(a-m\), so (\Go{en-W82-s28}{§ 28}, 5.)
\[(O, A)=(O, A')=a-m-p+1+(A', W),\]
or
\[(O, A)=(O, B')-m+a-p+1;\]
hence
\[(O, A)\leqq(O, B)+a-p+1=(O, B)+\frac{1}{2}(a-b),\]
so that
\[(O, A)-\frac{1}{2}a\leqq(O, B)-\frac{1}{2}b.\]
But the classes \(A\), \(B\) can be interchanged, so in the same way we have
\[(O, B)-\frac{1}{2}b\leqq(O, A)-\frac{1}{2}a,\]
that is,
\[(O, A)-\frac{1}{2}a=(O, B)-\frac{1}{2}b,\]
\NFolio{W82}{279}\emph{which proves the Riemann–Roch theorem, in the same form as in} \Go{en-W82-s28}{§ 28}, 4., \emph{for polygon classes of the first kind in general}\Fn{In Christoffel's terminology (Ueber die canonische Form der Riemannschen Integrale erster Gattung, Annali di Matematica pura ed applicata, Serie II, Tomo IX),
\[(A, W)+a-p=(O, B)+a-p=(O, A)-1\]
is the “excess” and
\[(A, W)-1=(O, B)-1\]
the “defect” of the system of points \(\mathfrak{A}\).}.

\Head{\SecMark{W82-s30}{§ 30. Improper Classes of the Second Kind}§ 30.}
\Head{Improper Classes of the Second Kind.}
We now look for the condition under which a polygon class \(A\) of the second kind and of order \(n\) can be improper at all. The general validity of the Riemann–Roch theorem will then follow of itself.

1. Every class \(A\) can always be turned into a proper class \(AN\) by multiplication by another class \(N\) of order \(\nu\). For if \(\mathfrak{A}\) is any polygon in \(A\), choose a variable \(z\) that stays finite at every point of \(\mathfrak{A}\) (\Go{en-W82-s15}{§ 15}, 6.). Then if \(\eta\) is an arbitrary function in the ideal in \(z\) generated by \(\mathfrak{A}\), the upper polygon of \(\eta\) is divisible by \(\mathfrak{A}\), hence of the form \(\mathfrak{A}\mathfrak{N}\), and the class of \(\mathfrak{A}\mathfrak{N}\) is proper.

2. The dimension of the proper class \(AN\) of the second kind is, by \Go{en-W82-s28}{§ 28}, 3.,
\[(O, AN)=n+\nu-p+1,\]
and from this it follows by \Go{en-W82-s21}{§ 21}, 2. that
\[(O, A)\geqq n-p+1.\]
Now if the divisor \(\mathfrak{M}\) of the class \(A\) is of order \(m\) and
\[A=\mathfrak{M}A',\]
then \(A'\) is a proper class of the same dimension as \(A\), and hence (\Go{en-W82-s28}{§ 28}, 5.)
\[(O, A)=(O, A')=n-m-p+1+(A', W),\]
so that
\[(A', W)\geqq m,\]
that is, \(A'\) must certainly be of the first kind if \(A\) is an improper class. So if \(B'\) is the supplementary class of \(A'\), then also
\[(O, B')\geqq m.\]
\NFolio{W82}{280}But if \((O, B')>m\), then by \Go{en-W82-s20}{§ 20}, 2. we could find in \(B'\) a polygon \(\mathfrak{M}\mathfrak{B}\) divisible by \(\mathfrak{M}\), and we would have
\[\mathfrak{A}'\mathfrak{M}\mathfrak{B}=\mathfrak{A}\mathfrak{B}=\mathfrak{W},\]
so that \(A\) would be of the first kind, contrary to the assumption. Thus
\[(A', W)=m,\]
and consequently
\[(O, A)=n-p+1,\]
which again gives the Riemann–Roch theorem for this case, in exactly the form of \Go{en-W82-s28}{§ 28}, 3.

3. If the class \(A\) contains only a single isolated polygon, then \((O, A)=n-p+1=1\), and so \(n=p\), that is, an isolated polygon of the second kind always has order \(p\). Conversely, by 2. every polygon of the second kind of order \(p\) is isolated.

4. Keeping the notation of 2., we have \((O, B')=m\), and therefore, by the theorem we have often used (\Go{en-W82-s20}{§ 20}, 2.), we can find in \(B'\) a polygon divisible by an arbitrary \((m-1)\)-gon. So if we separate off an arbitrary point \(\mathfrak{P}\) of \(\mathfrak{M}\) and set
\[\mathfrak{M}=\mathfrak{P}\mathfrak{M}',\]
then \(B'\) contains a polygon \(\mathfrak{M}'\mathfrak{B}\), so that
\[\mathfrak{A}'\mathfrak{M}'\mathfrak{B}=\mathfrak{W}.\]
The polygon \(\mathfrak{A}'\mathfrak{M}'=\mathfrak{A}''\) and its class \(A''\) are therefore of the \emph{first kind}, and \(A\), with \(P\) denoting the class of \(\mathfrak{P}\), has the form
\[A=PA''.\]
At the same time we must have \((A'', W)=(O, B'')=1\), that is, the supplementary class \(B''\) of \(A''\) contains only a single isolated polygon \(\mathfrak{B}''\), for otherwise there would be a polygon in \(B''\) divisible by \(\mathfrak{P}\), and \(A\) would then also be of the first kind, contrary to the assumption.

5. Conversely, if \(A''\) is a class of the first kind for which \((A'', W)=1\), so that the supplementary class \(B''\) of \(A''\) consists of an isolated polygon \(\mathfrak{B}''\), and if \(\mathfrak{P}\) is a point that does not divide \(\mathfrak{B}''\), with class \(P\), then \(A=PA''\) is an improper class of the second kind of order \(n\), and \(\mathfrak{P}\) divides its divisor.

That \(A\) is of the second kind follows first from the assumption that \(\mathfrak{P}\) does not divide \(\mathfrak{B}''\). Thus by 2. the dimension of \(A\) is
\[(O, A)=n-p+1,\]
\NFolio{W82}{281}where \(n\) denotes the order of \(A\); on the other hand, by \Go{en-W82-s28}{§§ 28} and 29 the dimension of the class \(A''\) is
\[(O, A'')=n-p+(A'', W)=n-p+1;\]
so \(A\) and \(A''\) are of the same dimension. But all the polygons of the class \(A''\) become polygons of the class \(A\) on multiplication by \(\mathfrak{P}\), and because the dimensions are equal this exhausts the latter class. So all the polygons of the class \(A\) contain the factor \(\mathfrak{P}\), which therefore divides the divisor of \(A\).

6. In the special case where the genus \(p\) of the field \(\Omega\) has value 0, there are no polygons or classes of the first kind at all. So there are no improper classes in this case either. The dimension of every class is 1 greater than its order. In particular, each point \(\mathfrak{P}\) also belongs to a proper class of dimension 2, and so in this case there are functions \(z\) in \(\Omega\) that are of the first order. Every other function of the field can be expressed \emph{rationally} in terms of such a function, for the irreducible equation relating \(z\) and another variable of the field is of the first degree in the latter (\Go{en-W82-s15}{§ 15}, 7.).

\Head{\SecMark{W82-s31}{§ 31. Differentials of the Second and Third Kinds}§ 31.}
\Head{Differentials of the Second and Third Kinds.}
1. If, in the notation introduced in \Go{en-W82-s25}{§ 25},
\[d\varpi=\frac{\mathfrak{A}}{\mathfrak{B}}\]
is any differential in \(\Omega\), so that, if \(a\), \(b\) are the orders of \(\mathfrak{A}\), \(\mathfrak{B}\),
\[a=b+2p-2,\]
and if \(\mathfrak{A}\), \(\mathfrak{B}\) are assumed relatively prime, then, with \(\mathfrak{U}\), \(\mathfrak{Z}\) denoting the lower polygon and the ramification polygon for an arbitrary variable \(z\), \(\mathfrak{U}^2\mathfrak{A}\) must be equivalent to \(\mathfrak{Z}\mathfrak{B}\) (\Go{en-W82-s25}{§ 25}). So if we denote by \(U\), \(Z\), \(A\), \(B\) the classes of the polygons \(\mathfrak{U}\), \(\mathfrak{Z}\), \(\mathfrak{A}\), \(\mathfrak{B}\), we must have
\[U^2A=ZB.\]
But on the other hand, if \(W\) is the principal class of the first kind,
\[U^2W=Z,\]
\NFolio{W82}{282}which gives the relation
\[A=BW.\]
Conversely, if \(\mathfrak{A}\) is an arbitrary polygon of the class \(BW\), then \(\mathfrak{U}^2\mathfrak{A}\) and \(\mathfrak{Z}\mathfrak{B}\) are equivalent, so there is a differential denoted by \(\frac{\mathfrak{A}}{\mathfrak{B}}\). It follows that \(\mathfrak{B}\) can be the lower polygon of a differential \(d\varpi\) if and only if there is a polygon in \(BW\) relatively prime to \(\mathfrak{B}\), that is, if the divisor of the class \(BW\) is relatively prime to \(\mathfrak{B}\). The dimension of the class \(BW\) then also gives the dimension of the family of differentials \(d\varpi\) belonging to the lower polygon \(\mathfrak{B}\) (\Go{en-W82-s25}{§ 25}). Since \((W, W)=1\), the theorems of \Go{en-W82-s30}{§ 30}, 4., 5. give the following result.

\emph{a}) If \(\mathfrak{B}\) consists of a single point (if \(b=1\)), then the class \(BW\) is improper with divisor \(\mathfrak{B}\); \emph{so the order \(b\) of the lower polygon of a differential \(d\varpi\) cannot equal one.}

\emph{b}) If \(b\geqq 2\), then \(BW\) is always a proper class of the second kind, and so its dimension is
\[b+p-1.\]
\emph{Thus any polygon of more than one point can be the lower polygon of a differential, and among the differentials belonging to a lower polygon of order \(b\) there are \(b+p-1\) linearly independent ones.}

2. Now assuming that \(b\geqq 2\), we look for a basis of the class \(A\) such that each element \(\mathfrak{A}_r\) of the basis gives a differential \(d\varpi_r\) that is as simple as possible, namely one whose lower polygon is a power of a single point or the product of just two distinct points.

Suppose that such a basis has already been found for the class \(BW\):
\[\mathfrak{A}_1,\quad \mathfrak{A}_2,\quad \mathfrak{A}_3,\quad \ldots\quad \mathfrak{A}_{b+p-1}.\tag{1.}\]
Then, if \(P\) denotes the class of an arbitrary point \(\mathfrak{P}\), we form from it a basis of the same kind for the class \(BPW\) of dimension \(b+p\), namely
\[\mathfrak{P}\mathfrak{A}_1,\quad \mathfrak{P}\mathfrak{A}_2,\quad \ldots\quad \mathfrak{P}\mathfrak{A}_{b+p-1},\quad \mathfrak{A}'.\tag{2.}\]
The first \(b+p-1\) of these polygons do indeed belong to the class \(BPW\) and are independent of each other because the polygons (1.) are; at the same time \NFolio{W82}{283}the differentials formed from them,
\[d\varpi_r=\frac{\mathfrak{P}\mathfrak{A}_r}{\mathfrak{P}\mathfrak{B}}=\frac{\mathfrak{A}_r}{\mathfrak{B}},\]
are identical with those formed from (1.). So all that remains is to form \(\mathfrak{A}'\), and here we have two cases to distinguish.

\emph{a}) If \(\mathfrak{P}\) divides \(\mathfrak{B}\) and \(\mathfrak{B}=\mathfrak{M}\mathfrak{P}^m\) with \(\mathfrak{M}\) not divisible by \(\mathfrak{P}\), then \(P^{m+1}W\) is a proper class (because \(m+1\geqq 2\), \Go{en-W82-s30}{§ 30}, 4.), and so there is a polygon \(\mathfrak{N}\) in it not divisible by \(\mathfrak{P}\); if we now set \(\mathfrak{A}'=\mathfrak{M}\mathfrak{N}\), then \(\mathfrak{A}'\) belongs to the class \(BPW\) and is not divisible by \(\mathfrak{P}\), and hence does not belong to the family \((\mathfrak{P}\mathfrak{A}_1, \mathfrak{P}\mathfrak{A}_2, \ldots \mathfrak{P}\mathfrak{A}_{b+p-1})\), whose divisor is \(\mathfrak{P}\). Thus the polygons (2.) are independent of each other, and since there are \(b+p\) of them, they form a basis of the class \(BPW\). The differential formed from \(\mathfrak{A}'\),
\[d\varpi'=\frac{\mathfrak{A}'}{\mathfrak{P}\mathfrak{B}}=\frac{\mathfrak{N}}{\mathfrak{P}^{m+1}},\]
has the required form, since its lower polygon is a power of a single point.

\emph{b}) If \(\mathfrak{P}\) does not divide \(\mathfrak{B}\), choose once and for all a point \(\mathfrak{P}_1\) dividing \(\mathfrak{B}\) and put \(\mathfrak{B}=\mathfrak{M}\mathfrak{P}_1\) (it does not matter whether or not \(\mathfrak{M}\) is divisible by \(\mathfrak{P}_1\)). Then choose in the proper class \(PP_1W\) a polygon \(\mathfrak{N}\) divisible by neither \(\mathfrak{P}\) nor \(\mathfrak{P}_1\); again \(\mathfrak{A}'=\mathfrak{M}\mathfrak{N}\) belongs to the class \(PBW\), and since \(\mathfrak{A}'\) is not divisible by \(\mathfrak{P}\), it follows as above that the polygons (2.) form a basis of \(BPW\). At the same time we have
\[d\varpi'=\frac{\mathfrak{A}'}{\mathfrak{P}\mathfrak{B}}=\frac{\mathfrak{N}}{\mathfrak{P}\mathfrak{P}_1},\]
which is of the required form.

It remains to describe how this procedure begins. If \(b=0\), so that \(\mathfrak{B}=\mathfrak{O}\), then
\[BW=W=(\mathfrak{W}_1, \mathfrak{W}_2, \ldots \mathfrak{W}_p)\]
(the principal class of the first kind).

If \(b=2\), choose from the proper class \(BW\) a polygon \(\mathfrak{N}\) that is relatively prime to \(\mathfrak{B}\); then
\[BW=(\mathfrak{B}\mathfrak{W}_1, \mathfrak{B}\mathfrak{W}_2, \ldots \mathfrak{B}\mathfrak{W}_p, \mathfrak{N}).\]
If we start from this basis to find, in the way just described, a basis (1.) corresponding to the arbitrarily given polygon
\[\mathfrak{B}=\mathfrak{P}_1^{m_1}\mathfrak{P}_2^{m_2}\mathfrak{P}_3^{m_3}\ldots,\]
\NFolio{W82}{284}and determine the two polygons \(\mathfrak{A}_r'\), \(\mathfrak{B}_r'\) from the condition
\[d\varpi_r=\frac{\mathfrak{A}_r}{\mathfrak{B}}=\frac{\mathfrak{A}_r'}{\mathfrak{B}_r'},\]
so that they have no common divisor, then the polygons \(\mathfrak{B}_r'\) that occur as the lower polygons of the differentials \(d\varpi_r\) are the following:

\emph{a}) The denominator \(\mathfrak{O}\) occurs \(p\) times, and the corresponding differentials \(d\varpi_r\) are the \emph{differentials of the first kind}.

\emph{b}) The lower polygons \(\mathfrak{P}_1^2\), \(\mathfrak{P}_1^3\), \(\ldots\), \(\mathfrak{P}_1^{m_1}\) (if \(m_1\geqq 2\)), \(\mathfrak{P}_2^2\), \(\mathfrak{P}_2^3\), \(\ldots\), \(\mathfrak{P}_2^{m_2}\); \(\mathfrak{P}_3^2\), \(\mathfrak{P}_3^3\), \(\ldots\), \(\mathfrak{P}_3^{m_3}\), \(\ldots\) each occur once.

The differentials \(d\varpi_r\) belonging to the lower polygons \(\mathfrak{P}^r\) are denoted by \(dt_{(\mathfrak{P}^{r-1})}\) when a more precise distinction is needed, and are called \emph{differentials of the second kind}.

\emph{c}) Finally the products \(\mathfrak{P}_1\mathfrak{P}_2\), \(\mathfrak{P}_1\mathfrak{P}_3\), \(\ldots\) (with \(\mathfrak{P}_1\) held fixed) each occur once. The corresponding differentials \(d\varpi_r\) are denoted by \(d\pi_{(\mathfrak{P}_1, \mathfrak{P}_r)}\) and are called \emph{differentials of the third kind}.

Every differential \(d\varpi\) whose lower polygon is \(\mathfrak{B}\) can be written in the form
\[d\varpi=\sum^{r}c_rd\varpi_r\tag{3.}\]
with constant coefficients \(c_r\); this is called the \emph{normal form} of the differential \(d\varpi\). Once each of the differentials \(d\varpi_r\) has been chosen in a definite way, the normal form can be written \emph{in only one way}, as follows immediately from the linear independence of the differentials \(d\varpi_r\).

\Head{\SecMark{W82-s32}{§ 32. Residues}§ 32.}
\Head{Residues.}
1. If \(d\varpi\) is an arbitrary differential in \(\Omega\) and \(\mathfrak{P}\) a point that occurs \(m\) times in its lower polygon \(\mathfrak{B}\) \((m\geqq 0)\), choose a variable \(z\) so that it becomes \(\infty^1\) at \(\mathfrak{P}\). Then (by \Go{en-W82-s15}{§ 15}, 4.) we can write, in only one way,
\[\frac{d\varpi}{dz}=a_{m-2}z^{m-2}+a_{m-3}z^{m-3}+\cdots+a_1z+a_0+a_{-1}z^{-1}+\eta z^{-2},\tag{1.}\]
where the \(a\) are constants and \(\eta\) is a function in \(\Omega\) that is finite at \(\mathfrak{P}\). The coefficient \(-a_{-1}\) of \(-z^{-1}\) in this expression is called the \emph{residue of the differential \(d\varpi\) with respect to the point \(\mathfrak{P}\)}. This definition gives the following theorems:

\NFolio{W82}{285}2. The residue with respect to a point \(\mathfrak{P}\) can be nonzero only if \(m>0\), that is, if the point \(\mathfrak{P}\) actually occurs in the lower polygon of \(d\varpi\), and so it is always equal to 0 for differentials of the first kind.

3. The residue of a sum of differentials is equal to the sum of the residues of the individual differentials.

4. The residue of a \emph{proper} differential is always equal to 0. For let \(\sigma\) be a function in \(\Omega\), and, with the \(b\) denoting constants and \(\sigma'\) a function finite at \(\mathfrak{P}\), let
\[\sigma=b_mz^m+b_{m-1}z^{m-1}+\cdots+b_1z+\sigma'.\]
On differentiating this expression with respect to \(z\), we find, since \(\frac{d\sigma'}{dz}\) is infinitesimal of at least the second order at \(\mathfrak{P}\) (\Go{en-W82-s23}{§ 23}, 8.), that no term involving \(z^{-1}\) occurs at all in the expression for \(\frac{d\sigma}{dz}\). This proves the claim.

5. The residue of a differential \(d\varpi\) is independent of the choice of the variable \(z\). For let \(z_1\) be a second variable with the same property as \(z\), so that, with \(a\) constant and \(\zeta\) finite at \(\mathfrak{P}\),
\[z=az_1+\zeta.\tag{2.}\]
If, for brevity, we put
\[\alpha=\frac{a_{m-2}z^{m-1}}{m-1}+\frac{a_{m-3}z^{m-2}}{m-2}+\cdots+a_0z,\]
then
\[\frac{d\varpi}{dz_1}=\frac{d\varpi}{dz}\frac{dz}{dz_1}=\frac{d\alpha}{dz_1}+a_{-1}z^{-1}\frac{dz}{dz_1}-\eta\frac{dz^{-1}}{dz_1}.\]
Now, with \(\zeta'\), \(\zeta''\) denoting functions finite at \(\mathfrak{P}\), we have, as follows easily from \Go{en-W82-s23}{§ 23} and \Go{en-W82-s15}{§ 15}, 4.,
\[z^{-1}\frac{dz}{dz_1}=z_1^{-1}+z_1^{-2}\zeta',\quad \frac{dz^{-1}}{dz_1}=z_1^{-2}\zeta'',\]
and so by 3. and 4. the claim is proved\Fn{In defining the residue, we can also start with a variable \(r\) that is infinitely \emph{small} of the first order at \(\mathfrak{P}\). If
\[\frac{d\varpi}{dr}=a_mr^{-m}+\cdots+a_1r^{-1}+\eta\]
and \(\eta\) is finite at \(\mathfrak{P}\), then \(a_1\) is the residue of \(d\varpi\) with respect to \(\mathfrak{P}\).}.

6. \emph{The sum of the residues of any differential \(d\varpi\) with respect to all points \(\mathfrak{P}\) is always equal to zero.}

\NFolio{W82}{286}In proving this important theorem, we can restrict our attention to the residues belonging to the distinct points that divide the lower polygon \(\mathfrak{B}\) of \(d\varpi\); but we add to them as many distinct arbitrary points with vanishing residues as it takes to get a polygon \(\mathfrak{P}_1\mathfrak{P}_2\ldots\mathfrak{P}_n\) consisting entirely of simple points and belonging to a proper class. We then choose a variable \(z\) of order \(n\) whose lower polygon is just this polygon, so that it becomes \(\infty^1\) at each of the points \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\ldots\), \(\mathfrak{P}_n\) and only at these. These points then include all the distinct points that divide \(\mathfrak{B}\). It follows on this assumption that for \(\iota=1, 2, \ldots n\) we have
\[\frac{d\varpi}{dz}=a_{m-2}^{(\iota)}z^{m-2}+a_{m-3}^{(\iota)}z^{m-3}+\cdots+a_0^{(\iota)}+a_{-1}^{(\iota)}z^{-1}+\eta^{(\iota)}z^{-2},\tag{3.}\]
where \(\eta^{(\iota)}\) denotes a function finite at \(\mathfrak{P}_\iota\). If we also allow the constants \(a^{(\iota)}\) to have value 0, then the exponent \(m\) can be taken independent of \(\iota\) (\(m\) is then, if not all \(a_{m-2}^{(\iota)}\) vanish, the exponent of the highest power of a single point occurring in \(\mathfrak{B}\)). The theorem to be proved then says that \(\sum^{\iota}a_{-1}^{(\iota)}=0\). To prove it, we form the trace of the function \(\frac{d\varpi}{dz}\) for the variable \(z\) (\Go{en-W82-s2}{§ 2}), using an extension of the procedure in \Go{en-W82-s16}{§ 16}, 4. We choose a system of functions \(\varrho_1\), \(\varrho_2\), \(\ldots\), \(\varrho_n\) in \(\Omega\) as follows. Let
\[\begin{array}{lccccccl}\varrho_1=0^m\text{ in }\mathfrak{P}_2, \mathfrak{P}_3, \ldots \mathfrak{P}_n,&\text{finite}&\text{and}&\text{different}&\text{from}&\text{zero}&\text{in}&\mathfrak{P}_1,\\ \varrho_2=0^m\text{ in }\mathfrak{P}_1, \mathfrak{P}_3, \ldots \mathfrak{P}_n,&\text{„}&\text{„}&\text{„}&\text{„}&\text{„}&\text{„}&\mathfrak{P}_2,\\ \hdotsfor{8}\\ \varrho_n=0^m\text{ in }\mathfrak{P}_1, \mathfrak{P}_2, \ldots \mathfrak{P}_{n-1},&\text{„}&\text{„}&\text{„}&\text{„}&\text{„}&\text{„}&\mathfrak{P}_n.\end{array}\]
Now if \(x_1\), \(x_2\), \(\ldots\), \(x_n\) are rational functions of \(z\), and
\[\eta=x_1\varrho_1+x_2\varrho_2+\cdots+x_n\varrho_n\]
is a function in \(\Omega\) that is finite for \(z=\infty\), that is, at \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\ldots\), \(\mathfrak{P}_n\), then \(x_1\), \(x_2\), \(\ldots\), \(x_n\) must also be finite for \(z=\infty\). For if \(x_1\), \(x_2\), \(\ldots\), \(x_n\) are \emph{not} all finite for \(z=\infty\), there is a positive exponent \(r\) such that the products \(x_1z^{-r}\), \(x_2z^{-r}\), \(\ldots\), \(x_nz^{-r}\) are all finite for \(z=\infty\), and at least one of them, say \(x_1z^{-r}\), is nonzero there; but then in the equation
\[\eta z^{-r}=x_1z^{-r}\varrho_1+\cdots+x_nz^{-r}\varrho_n\]
we have a contradiction, since at the point \(\mathfrak{P}_1\) the left-hand side and every term on the right-hand side except the first vanish.

\NFolio{W82}{287}It follows at the same time, on putting \(\eta=0\), that the functions \(\varrho_1\), \(\varrho_2\), \(\ldots\), \(\varrho_n\) form a basis of \(\Omega\). So if we denote rational functions of \(z\) by \(x_{\iota,\iota'}\) and set
\[\frac{d\varpi}{dz}\varrho_\iota=x_{\iota,1}\varrho_1+x_{\iota,2}\varrho_2+\cdots+x_{\iota,n}\varrho_n,\quad (\iota=1, 2, \ldots n),\tag{4.}\]
then (\Go{en-W82-s2}{§ 2})
\[S\left(\frac{d\varpi}{dz}\right)=x_{1,1}+x_{2,2}+\cdots+x_{n,n}.\tag{5.}\]
Now, as (3.) shows, \(z^{-m+2}\frac{d\varpi}{dz}\varrho_\iota\) is finite for \(z=\infty\); hence by the property just proved for the functions \(\varrho\), the functions
\[z^{-m+2}x_{\iota,\iota'}\]
are also finite for \(z=\infty\). Now for example at the point \(\mathfrak{P}_2\) the functions \(\varrho_1\), \(\varrho_3\), \(\ldots\), \(\varrho_n\) are infinitesimal of the \(m\)th order, while \(\varrho_2\) is finite and nonzero there. Thus at \(\mathfrak{P}_2\) the functions
\[z\frac{d\varpi}{dz}\varrho_1,\quad zx_{1,1}\varrho_1,\quad zx_{1,3}\varrho_3,\quad \ldots\quad zx_{1,n}\varrho_n\]
all vanish, and so \(zx_{1,2}\) must also vanish for \(z=\infty\). The same follows for \(zx_{1,3}\), \(\ldots\), \(zx_{1,n}\), and in general for \(zx_{\iota,\iota'}\) whenever \(\iota\), \(\iota'\) are distinct. Hence \(z^2x_{\iota,\iota'}\) is finite for \(z=\infty\).

Now if we take \(x_\iota\) to denote a new rational function and set
\[x_{\iota,\iota}=a_{m-2}^{(\iota)}z^{m-2}+a_{m-3}^{(\iota)}z^{m-3}+\cdots+a_{-1}^{(\iota)}z^{-1}+x_\iota z^{-2},\tag{6.}\]
then from (3.) it follows that
\[x_{\iota,\iota}-\frac{d\varpi}{dz}=z^{-2}(x_\iota-\eta^{(\iota)}),\]
and from (4.) that
\[(\eta^{(\iota)}-x_\iota)\varrho_\iota=z^2x_{\iota,1}\varrho_1+\cdots+z^2x_{\iota,\iota-1}\varrho_{\iota-1}+z^2x_{\iota,\iota+1}\varrho_{\iota+1}+\cdots+z^2x_{\iota,n}\varrho_n.\]
Now at \(\mathfrak{P}_\iota\), \(\eta^{(\iota)}\) is finite and \(\varrho_\iota\) nonzero, and all the terms on the right-hand side are zero; so \(x_\iota\) too is finite at the point \(\mathfrak{P}_\iota\), and, since it is rational, is thus finite for \(z=\infty\). From (5.) and (6.) we then have
\[S\left(\frac{d\varpi}{dz}\right)=\sum^{\iota}a_{m-2}^{(\iota)}z^{m-2}+\sum^{\iota}a_{m-3}^{(\iota)}z^{m-3}+\cdots+\sum^{\iota}a_{-1}^{(\iota)}z^{-1}+\sum^{\iota}x_\iota z^{-2}.\tag{7.}\]
On the other hand, if \(\mathfrak{U}\) is again the lower polygon and \(\mathfrak{Z}\) the ramification polygon of \(z\), then
\[\frac{d\varpi}{dz}=\frac{\mathfrak{U}^2\mathfrak{A}}{\mathfrak{Z}\mathfrak{B}},\]
\NFolio{W82}{288}and \(\mathfrak{B}\) contains no point that is not also in \(\mathfrak{U}\). It follows, as in \Go{en-W82-s26}{§ 26}, that \(\frac{d\varpi}{dz}\), regarded as a function of \(z\), belongs to the module \(\mathfrak{e}\) complementary to \(\mathfrak{o}\), so that
\[S\left(\frac{d\varpi}{dz}\right)\]
is a \emph{polynomial} in \(z\) (\Go{en-W82-s11}{§ 11}, 4.). With this in mind, we see from (7.) that \(\sum^{\iota}x_\iota=0\), and also get the theorem to be proved:
\[\sum^{(\iota)}a_{-1}^{(\iota)}=0.\]

We can also state this theorem as follows: The residue of a differential of the second kind \(dt_{(\mathfrak{P}^r)}\) with respect to the point \(\mathfrak{P}\) is zero.

The residues of a differential of the third kind \(d\pi_{(\mathfrak{P}_1, \mathfrak{P}_2)}\) with respect to \(\mathfrak{P}_1\), \(\mathfrak{P}_2\) are equal and opposite, and certainly nonzero, for otherwise \(d\pi\) would be a differential of the first kind.

From these remarks and 4. it also follows that a proper differential \(d\sigma\), written in normal form, cannot contain a differential of the third kind. It also deserves mention that the residues of the \emph{logarithmic} differential \(\frac{d\sigma}{\sigma}\) are integers, namely the order numbers of the function \(\sigma\) (by \Go{en-W82-s23}{§ 23}).

\Head{\SecMark{W82-s33}{§ 33. Relations between Differentials of the First and Second Kind}§ 33.}
\Head{Relations between Differentials of the First and Second Kind.}
1. Let \(\sigma\) be a function in \(\Omega\) with lower polygon
\[\mathfrak{B}'=\mathfrak{P}_1^{m_1-1}\mathfrak{P}_2^{m_2-1}\ldots\quad (m_1, m_2, \ldots\geqq 2)\]
and ramification polygon (\Go{en-W82-s16}{§ 16})
\[\mathfrak{S}=\mathfrak{S}'\mathfrak{P}_1^{m_1-2}\mathfrak{P}_2^{m_2-2}\ldots,\]
where \(\mathfrak{S}'\) is not divisible by any of the points \(\mathfrak{P}_1\), \(\mathfrak{P}_2\), \(\ldots\), which are assumed distinct. Accordingly, in the symbolic notation of \Go{en-W82-s25}{§ 25}, the proper differential is
\[d\sigma=\frac{\mathfrak{S}}{\mathfrak{B}'^2}=\frac{\mathfrak{S}'}{\mathfrak{P}_1^{m_1}\mathfrak{P}_2^{m_2}\ldots},\]
from which it follows at once \emph{that a proper differential can never be of the first kind.}

\NFolio{W82}{289}2. The proper differential \(d\sigma\), whose representation in normal form can contain only differentials of the first and second kind, belongs to the family of differentials whose lower polygon is
\[\mathfrak{B}=\mathfrak{P}_1^{m_1}\mathfrak{P}_2^{m_2}\cdots=\mathfrak{B}'\mathfrak{P}_1\mathfrak{P}_2\ldots.\]
Conversely, then, in such a family we will always find at least one proper differential \(d\sigma\), provided that \(m_1\), \(m_2\), \(\ldots\geqq 2\) and that \(\mathfrak{B}'\) belongs to a \emph{proper polygon class}. For by 1 all this requires is that there be a function \(\sigma\) in \(\Omega\) with lower polygon \(\mathfrak{B}'\).

3. From this we now get the following important theorem. \emph{All differentials of the second kind can be expressed linearly with constant coefficients in terms of \(p\) suitably chosen particular differentials of the second kind, differentials of the first kind, and proper differentials.}

To see this, choose any polygon \(\mathfrak{A}\) of the second kind and of order \(p\). If \(\mathfrak{P}\) is any point and \(r\) is a positive exponent, then the polygon \(\mathfrak{A}\mathfrak{P}^r\) is likewise of the second kind, and consequently the divisor \(\mathfrak{M}\) of the corresponding class cannot be divisible by \(\mathfrak{P}\), since otherwise \(\mathfrak{A}\mathfrak{P}^{r-1}\), and hence \(\mathfrak{A}\) as well, would be a polygon of the first kind (\Go{en-W82-s30}{§ 30}, 4). Thus if we set
\[\mathfrak{A}\mathfrak{P}^r=\mathfrak{M}\mathfrak{B}',\]
then \(\mathfrak{P}\) does not divide \(\mathfrak{M}\), and consequently the factor \(\mathfrak{P}\) occurs in \(\mathfrak{B}'\) exactly \(r\) more times than in \(\mathfrak{A}\). At the same time \(\mathfrak{B}'\) belongs to a proper class. Now if
\[\mathfrak{B}'=\mathfrak{P}^{m+r}\mathfrak{P}'^{m'}\mathfrak{P}''^{m''}\ldots,\]
then the powers of points \(\mathfrak{P}^m\), \(\mathfrak{P}'^{m'}\), \(\mathfrak{P}''^{m''}\), \(\ldots\) all divide \(\mathfrak{A}\). Thus if we set
\[\mathfrak{B}=\mathfrak{P}^{m+r+1}\mathfrak{P}'^{m'+1}\mathfrak{P}''^{m''+1}\cdots=\mathfrak{B}'\mathfrak{P}\mathfrak{P}'\mathfrak{P}''\ldots,\]
then by 2 there is certainly a proper differential \(d\sigma\) in the family of differentials belonging to the lower polygon \(\mathfrak{B}\). Its representation in normal form certainly contains the differential
\[dt_{(\mathfrak{P}^{m+r})}\tag{1.}\]
and in addition all or some of the differentials
\[\left\{\begin{array}{llll}dt_{(\mathfrak{P})},&dt_{(\mathfrak{P}^2)},&\ldots&dt_{(\mathfrak{P}^m)}\cdots dt_{(\mathfrak{P}^{m+r-1})},\\ dt_{(\mathfrak{P}')},&dt_{(\mathfrak{P}'^2)},&\ldots&dt_{(\mathfrak{P}'^{m'})},\\ dt_{(\mathfrak{P}'')},&dt_{(\mathfrak{P}''^2)},&\ldots&dt_{(\mathfrak{P}''^{m''})}\\ \hdotsfor{4},\end{array}\right.\tag{2.}\]
\NFolio{W82}{290}together with differentials of the first kind. Thus the differential (1.) can be expressed linearly with constant coefficients in terms of (2.), differentials of the first kind, and \(d\sigma\).

Thus if the \(p\)-gon of the second kind is
\[\mathfrak{A}=\mathfrak{P}_1^{m_1}\mathfrak{P}_2^{m_2}\ldots,\]
then by repeating the procedure just described we see that all differentials of the second kind can be expressed, in the way our theorem states, in terms of the \(p\) differentials
\[\left\{\begin{array}{l}dt_{(\mathfrak{P}_1)}\cdots dt_{(\mathfrak{P}_1^{m_1})},\\ dt_{(\mathfrak{P}_2)}\cdots dt_{(\mathfrak{P}_2^{m_2})},\\ \hdotsfor{1}.\end{array}\right.\tag{3.}\]

Braunschweig and Königsberg in Prussia, October 1880.

\UnitStart{D82}{1}{1882b. Discriminants}{1}
\Source{\emph{Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen} 29 (1882), pp.~1–56}
\NFolio{D82}{1}\ChapTitle{On the Discriminants of Fields of Finite Degree.}
\Center{By \emph{R. Dedekind.}}
\Center{Presented at the meeting of the Royal Society of Sciences on August 5, 1882.}
Among the characteristic numbers or invariants on which the properties of a number field \(\Omega\) of finite degree depend, next to the \Sp{degree} it is above all the \Sp{fundamental number} or \Sp{discriminant} \(\Delta(\Omega)\) that must be named\Fn{For the technical terms I use, I must refer the reader to my other writings, in particular to Supplement XI in the third edition of the \Sp{Vorlesungen über Zahlentheorie von Dirichlet}, which I will cite below as Z.}, and it is of great importance to number theory and algebra to trace the formation of this rational integer back to general laws. In the \Sp{Göttingische gelehrte Anzeigen} of September 20, 1871 (p. 1490), I first reported, without proof, a theorem on this question that determines the prime numbers dividing the fundamental number; simple and close at hand as this theorem is, it was only in July 1871, after many unsuccessful attempts, that I succeeded in proving it rigorously and in full generality. For the difficulties that stand in the way here arise from the same peculiar circumstances that I mentioned even then and that were later set out in detail in the paper\Fn{Vol. 23 of these Abhandlungen, 1878. I will cite this paper as G.} \Sp{Über den Zusammenhang zwischen der Theorie der Ideale und der Theorie der höheren Congruenzen}. In the present paper, which is to be taken as a continuation of the one just mentioned, two different proofs of the \NFolio{D82}{2}theorem mentioned above are given first: in \Go{en-D82-s3}{§ 3} an incomplete one, and in \Go{en-D82-s4}{§§ 4}–6 a complete one that agrees in substance with the one found in July 1871. The rest of the paper, which is the larger part, is devoted, however, to a closer investigation of the fundamental number and leads to a general law governing the constitution of this number; the result we reach is that the fundamental number, taken in absolute value, is always the norm of an ideal, which I call the \Sp{fundamental ideal} of the field \(\Omega\), and whose composition from prime ideals is completely determined apart from certain singular cases; and from this a third proof of the theorem mentioned above follows at once.

This theorem allows a further substantial extension, as I already said at the end of the earlier paper, and I add that the same holds for all the other results found in the present paper. We reach this important generalization by replacing the field of the rational numbers, wherever it appears as such in our investigation, with an arbitrary field contained in \(\Omega\) as a divisor; the changes that this makes to our results consist essentially only in introducing, alongside the ordinary norms, discriminants, and traces, partial or relative norms and so on with respect to this field, and in replacing certain rational numbers with ideals of this field. But since this extension requires various preliminaries and a considerable amount of space, its exposition must be left to a separate paper.

\Head{\SecMark{D82-s1}{§ 1}§ 1.}
If \(\Omega\) is a field of finite degree \(n\) (Z. §§ 162–164), it is carried by \(n\) permutations \(\varphi^{(1)}\), \(\varphi^{(2)} \ldots \varphi^{(n)}\) into \(n\) conjugate fields \(\Omega^{(1)}\), \(\Omega^{(2)} \ldots \Omega^{(n)}\), and if \(\theta\) denotes any number in \(\Omega\), we will use \(\theta^{(1)}\), \(\theta^{(2)} \ldots \theta^{(n)}\) to denote the conjugate numbers \NFolio{D82}{3}produced from \(\theta\) by these permutations. If we introduce a variable \(t\), to each number \(\theta\) there corresponds a polynomial
\[\begin{aligned} F(t) &= (t-\theta^{(1)})(t-\theta^{(2)}) \ldots (t-\theta^{(n)}) \\ &= t^n + a_1 t^{n-1} + a_2 t^{n-2} + \ldots + a_{n-1} t + a_n, \end{aligned} \tag{1}\]
whose coefficients \(1\), \(a_1\), \(a_2 \ldots a_n\) are rational numbers. This function can also be found as follows. If the \(n\) numbers \(\omega_1\), \(\omega_2 \ldots \omega_n\) form any basis of the field \(\Omega\), we can write
\[\begin{array}{l} \theta\omega_1 = e_{1,1}\omega_1 + e_{2,1}\omega_2 + \ldots + e_{n,1}\omega_n \\ \theta\omega_2 = e_{1,2}\omega_1 + e_{2,2}\omega_2 + \ldots + e_{n,2}\omega_n \\ \hdotsfor{1} \\ \theta\omega_n = e_{1,n}\omega_1 + e_{2,n}\omega_2 + \ldots + e_{n,n}\omega_n,\end{array} \tag{2}\]
where the coefficients \(e_{r,s}\) are rational numbers, and we have
\[(-1)^n F(t) = \begin{vmatrix} e_{1,1}-t, & e_{2,1} & \ldots & e_{n,1} \\ e_{1,2}, & e_{2,2}-t & \ldots & e_{n,2} \\ \hdotsfor{4} \\ e_{1,n}, & e_{2,n} & \ldots & e_{n,n}-t \end{vmatrix}. \tag{3}\]
The norm of the number \(\theta\), denoted by \(N(\theta)\), is the product of all the numbers conjugate to \(\theta\), so
\[N(\theta) = \theta^{(1)}\theta^{(2)} \ldots \theta^{(n)} = (-1)^n a_n = \begin{vmatrix} e_{1,1} & \ldots & e_{n,1} \\ \hdotsfor{3} \\ e_{1,n} & \ldots & e_{n,n} \end{vmatrix}. \tag{4}\]
The function \(F(t)\) corresponding to the number \(\theta\) can therefore also be defined by requiring that for every \Sp{rational} value of \(t\) we have
\[F(t) = N(t-\theta).\tag{5}\]

\NFolio{D82}{4}Since the function \(F(t)\), and thus also its derivative \(F'(t)\), is completely determined by the number \(\theta\), so is the number \(F'(\theta)\), which we will denote by \(\theta^*\) for short, since it will occur often; if \(\varphi^{(1)}\) denotes the identical permutation of the field \(\Omega\) (that is, the one that carries every number \(\theta\) into itself), we then have
\[\begin{aligned} \theta^* = F'(\theta) &= (\theta-\theta^{(2)})(\theta-\theta^{(3)}) \ldots (\theta-\theta^{(n)}) \\ &= n\theta^{n-1} + (n-1)a_1\theta^{n-2} + \ldots + a_{n-1}; \end{aligned} \tag{6}\]
as is well known, the function \(F(t)\) is irreducible if and only if this number \(\theta^*\) does not vanish.

The discriminant \(\Delta(\alpha_1, \alpha_2 \ldots \alpha_n)\) of any system of \(n\) numbers \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) belonging to the field \(\Omega\) is the square of the determinant formed from the conjugate numbers \(\alpha_r^{(s)}\), so
\[\Delta(\alpha_1, \alpha_2 \ldots \alpha_n) = \begin{vmatrix} \alpha_1^{(1)}, & \alpha_2^{(1)} & \ldots & \alpha_n^{(1)} \\ \alpha_1^{(2)}, & \alpha_2^{(2)} & \ldots & \alpha_n^{(2)} \\ \hdotsfor{4} \\ \alpha_1^{(n)}, & \alpha_2^{(n)} & \ldots & \alpha_n^{(n)} \end{vmatrix}^2; \tag{7}\]
it is nonzero if and only if \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) form a basis of the field \(\Omega\). If
\[\begin{array}{l} \alpha_1 = a_{1,1}\omega_1 + a_{2,1}\omega_2 + \ldots + a_{n,1}\omega_n \\ \alpha_2 = a_{1,2}\omega_1 + a_{2,2}\omega_2 + \ldots + a_{n,2}\omega_n \\ \hdotsfor{1} \\ \alpha_n = a_{1,n}\omega_1 + a_{2,n}\omega_2 + \ldots + a_{n,n}\omega_n,\end{array} \tag{8}\]
where the coefficients \(a_{r,s}\) are rational numbers, then
\[\Delta(\alpha_1, \alpha_2 \ldots \alpha_n) = \left(\sum\pm a_{1,1}a_{2,2} \ldots a_{n,n}\right)^2 \Delta(\omega_1, \omega_2 \ldots \omega_n). \tag{9}\]
The numbers \(\theta^*\) defined above are closely related to the concept of the discriminant, for, as is well known, \NFolio{D82}{5}\[\Delta(1, \theta, \theta^2 \ldots \theta^{n-1}) = (-1)^{\frac{n(n-1)}{2}} N(\theta^*). \tag{10}\]

By the \Sp{trace} of the number \(\theta\) we mean the \Sp{sum} of all the numbers conjugate to it; we denote this obviously rational number by \(S(\theta)\); then
\[\begin{aligned} S(\theta) &= \theta^{(1)} + \theta^{(2)} + \ldots + \theta^{(n)} = -a_1 \\ &= e_{1,1} + e_{2,2} + \ldots + e_{n,n}, \end{aligned} \tag{11}\]
where \(a_1\) and the quantities \(e_{r,s}\) have the same meaning as in (1) and (2). Here is what to keep in mind when using this symbol. Since every rational number is carried into itself by all the permutations, we have
\[S(0) = 0, \quad S(1) = n; \tag{12}\]
since, further, \((\alpha\pm\beta)^{(r)} = \alpha^{(r)}\pm\beta^{(r)}\) and \((\alpha\beta)^{(r)} = \alpha^{(r)}\beta^{(r)}\), it follows that
\[S(\alpha\pm\beta) = S(\alpha)\pm S(\beta), \tag{13}\]
and, if \(c\) is rational, that
\[S(c\alpha) = cS(\alpha). \tag{14}\]
Further, from
\[S(\alpha\beta) = \alpha^{(1)}\beta^{(1)} + \alpha^{(2)}\beta^{(2)} + \ldots + \alpha^{(n)}\beta^{(n)}\]
we get, by the theorem on the multiplication of determinants,
\[\sum\pm\alpha_1^{(1)}\alpha_2^{(2)} \ldots \alpha_n^{(n)} . \sum\pm\beta_1^{(1)}\beta_2^{(2)} \ldots \beta_n^{(n)} = \begin{vmatrix} S(\alpha_1\beta_1) & \ldots & S(\alpha_1\beta_n) \\ \hdotsfor{3} \\ S(\alpha_n\beta_1) & \ldots & S(\alpha_n\beta_n) \end{vmatrix}, \tag{15}\]
and hence
\[\Delta(\alpha_1, \alpha_2 \ldots \alpha_n) = \begin{vmatrix} S(\alpha_1\alpha_1), & S(\alpha_1\alpha_2) & \ldots & S(\alpha_1\alpha_n) \\ S(\alpha_2\alpha_1), & S(\alpha_2\alpha_2) & \ldots & S(\alpha_2\alpha_n) \\ \hdotsfor{4} \\ S(\alpha_n\alpha_1), & S(\alpha_n\alpha_2) & \ldots & S(\alpha_n\alpha_n) \end{vmatrix}. \tag{16}\]

\NFolio{D82}{6}If a number \(\alpha\) has the property that the trace \(S(\alpha\omega)\) vanishes for \Sp{every} number \(\omega\) contained in \(\Omega\), then certainly \(\alpha = 0\), since otherwise \(\omega = \alpha^{-1}\) would give a contradiction with (12); and from this, by (13), it follows more generally that if the equation
\[S(\alpha\omega) = S(\beta\omega)\tag{17}\]
holds for \Sp{every} number \(\omega\), then necessarily
\[\alpha = \beta.\tag{18}\]

\Head{\SecMark{D82-s2}{§ 2}§ 2.}
The collection \(\mathfrak{o}\) of all the \Sp{integers} contained in \(\Omega\) (Z. § 166) is a finite module
\[\mathfrak{o} = [\omega_1, \omega_2 \ldots \omega_n], \tag{1}\]
that is, there are \(n\) integers \(\omega_1\), \(\omega_2 \ldots \omega_n\) such that every integer \(\omega\) can be expressed in the form
\[\omega = h_1\omega_1 + h_2\omega_2 + \ldots + h_n\omega_n,\tag{2}\]
where the coefficients \(h_1\), \(h_2 \ldots h_n\) are rational \Sp{integers}. This system \(\omega_1\), \(\omega_2 \ldots \omega_n\) is called a basis of \(\mathfrak{o}\), and its discriminant
\[D = \Delta(\omega_1, \omega_2 \ldots \omega_n), \tag{3}\]
which is a nonzero rational integer, is called the fundamental number or discriminant of the field \(\Omega\).

If \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) are integers, the rational coefficients \(a_{r,s}\) that occur in equations (8) and (9) of the preceding section are integers; consequently the discriminant \(\Delta(\alpha_1, \alpha_2 \ldots \alpha_n)\) is divisible by \(D\) (and is \(= D\) only if these numbers also form a basis of \(\mathfrak{o}\)). If \(\theta\) is an integer, we can apply this to the system \(1\), \(\theta\), \(\theta^2 \ldots \theta^{n-1}\) and get
\[\Delta(1, \theta, \theta^2 \ldots \theta^{n-1}) = Dk^2 = \pm N(\theta^*),\tag{4}\]
\NFolio{D82}{7}where \(k\) is a rational integer that, as before (G. \Go{en-A78-s1}{§ 1}), we will call the \Sp{index} of the number \(\theta\).

If \(\omega\) is any integer, the same is true of the numbers conjugate to it, and so the trace \(S(\omega)\) is a rational \Sp{integer}; and if \(\omega\) is divisible by the \Sp{rational} integer \(c\), then \(S(\omega)\) is also divisible by \(c\), since \(\omega = c\alpha\), so \(S(\omega) = cS(\alpha)\), and \(S(\alpha)\) is integral.

From now on we always use \(p\) to denote a (positive) \Sp{rational prime number}; it then follows from a well-known property of the binomial coefficients for the exponent \(p\) that for any two algebraic integers \(\mu\), \(\nu\) we always have
\[(\mu + \nu)^p = \mu^p + \nu^p + p\varrho,\tag{5}\]
where \(\varrho\) is also an integer. If \(\omega\) denotes any number in \(\mathfrak{o}\), it follows first that
\[S(\omega)^p = (\omega^{(1)} + \omega^{(2)} + \ldots + \omega^{(n)})^p \equiv S(\omega^p) \Mod{p};\]
but since \(S(\omega)\) is a \Sp{rational} integer, Fermat's theorem gives
\[S(\omega)^p \equiv S(\omega) \Mod{p},\]
and hence
\[S(\omega) \equiv S(\omega^p) \Mod{p}, \tag{6}\]
or, more generally, by repeatedly replacing \(\omega\) with \(\omega^p\),
\[S(\omega) \equiv S(\omega^{p^m}) \Mod{p}. \tag{7}\]
If \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) are any numbers in \(\mathfrak{o}\), this gives, by equation (16) of the preceding section, the theorem
\[\Delta(\alpha_1^p, \alpha_2^p \ldots \alpha_n^p) \equiv \Delta(\alpha_1, \alpha_2 \ldots \alpha_n) \Mod{p}. \tag{8}\]

In the same way, (7) gives at once the following theorem (whose converse is not true): if \(\omega\) is divisible by all the prime ideals dividing \(p\), then
\[S(\omega) \equiv 0 \Mod{p}; \tag{9}\]
\NFolio{D82}{8}for if the exponent \(m\) is chosen large enough, the number \(\omega^{p^m}\) becomes divisible by \(p\).

\Head{\SecMark{D82-s3}{§ 3}§ 3.}
We now turn to the proof of the theorem mentioned in the introduction:

\Sp{The rational prime number} \(p\) \Sp{divides the fundamental number} \(D\) \Sp{of the field} \(\Omega\) \Sp{if and only if} \(p\) \Sp{is divisible in this field by the square of a prime ideal.}

At the end of the earlier paper (G. \Go{en-A78-s5}{§ 5}), it was noted that if there is a number \(\theta\) in \(\mathfrak{o}\) whose index \(k\) is \Sp{not divisible by} \(p\), this proof can easily be deduced from the results found there. We will do this first.

Indeed, if there is such a number \(\theta\), it was shown there (G. \Go{en-A78-s2}{§ 2}) that the decomposition of the ideal \(\mathfrak{o}p\) into prime factors comes down to the decomposition of the corresponding function \(F(t)\) into prime functions modulo \(p\). For if
\[F(t) \equiv P(t)^e P_1(t)^{e_1} \ldots \Mod{p},\]
where \(P(t)\), \(P_1(t) \ldots\) denote essentially distinct prime functions, then just as many distinct prime ideals \(\mathfrak{p}\), \(\mathfrak{p}_1 \ldots\) correspond to them, and at the same time the decomposition
\[\mathfrak{o}p = \mathfrak{p}^e \mathfrak{p}_1^{e_1} \ldots\]
holds; further, if \(\psi(t)\) is any polynomial in \(t\) with rational integer coefficients, then the integer \(\psi(\theta)\) is divisible by the prime ideal \(\mathfrak{p}\) if and only if \(\psi(t)\) is divisible modulo \(p\) by the corresponding prime function \(P(t)\). If we combine this with the general theorem\Fn{In my paper on the \Sp{Theorie der höheren Congruenzen} (Borchardt's Journal, vol. 54, p. 7), which I will again cite below as C., only the first part is proved, namely that \(F'(t)\) is certainly divisible by \(P(t)\) if \(P(t)^2\) divides \(F(t)\); but if we bear in mind that the derivative \(P'(t)\) is never \(\equiv 0\Mod{p}\) (since otherwise the prime function \(P(t)\) would be congruent to the \(p\)th power of a function), and that consequently \(P'(t)\) cannot be divisible by \(P(t)\) either (since the degree of \(P'(t)\) is less than that of \(P(t)\)), then the other part of the theorem above follows as well.} that a function \(F(t)\) and its derivative \(F'(t)\) are divisible by one and the same prime function \(P(t)\) modulo \(p\) if \NFolio{D82}{9}and only if \(F(t)\) is divisible by the square of \(P(t)\), we get the following.

If \(p\) is divisible by the square of a prime ideal, then one of the exponents \(e\), \(e_1 \ldots\) must be greater than one, say \(e > 1\); then \(F'(t)\) is divisible by \(P(t)\), and consequently the number \(\theta^*\) by \(\mathfrak{p}\); hence the norm of \(\mathfrak{p}\), which is always divisible by \(p\), being a power of \(p\), divides the norm of \(\theta^*\) (Z. § 169, 5); from this it follows by equation (4) in \Go{en-D82-s2}{§ 2} that \(Dk^2\) is divisible by \(p\), and since \(p\) does not divide \(k\), the fundamental number \(D\) must be divisible by \(p\).

If, however, \(p\) is not divisible by the square of any prime ideal, then the exponents \(e\), \(e_1 \ldots\) are all \(= 1\); then \(F'(t)\) is not divisible by any of the prime functions \(P(t)\), \(P_1(t) \ldots\), and consequently the number \(\theta^*\) is not divisible by any of the prime ideals \(\mathfrak{p}\), \(\mathfrak{p}_1 \ldots\) either; thus \(\theta^*\) is relatively prime to \(p\), and it follows (Z. § 174, 8) that its norm \(\pm Dk^2\), and hence its divisor \(D\) as well, is not divisible by \(p\).

This completes the proof of the theorem above, but only under the assumption that there is a number \(\theta\) whose index \(k\) is not divisible by \(p\); since it was shown in the earlier paper (G. \Go{en-A78-s5}{§ 5}) that there are fields \(\Omega\) in which this assumption does not hold for all prime numbers \(p\), another proof is needed to put the truth of the theorem beyond doubt in all cases.

\Head{\SecMark{D82-s4}{§ 4}§. 4.}
The theorem to be proved divides into two parts, one of which can be stated as follows:

\Sp{If} \(p\) \Sp{is divisible by the square of a prime ideal, then} \(p\) \Sp{divides the fundamental number} \(D\).

\NFolio{D82}{10}This is very easy to prove. For if \(\mathfrak{o}p = \mathfrak{a}\mathfrak{p}^2\), where \(\mathfrak{p}\) denotes a prime ideal (or even any ideal other than \(\mathfrak{o}\)), then \(\mathfrak{a}\mathfrak{p}\) is not divisible by \(\mathfrak{o}p\), and consequently there is a number \(\omega\) in \(\mathfrak{a}\mathfrak{p}\) that is not divisible by \(p\); furthermore, \((\mathfrak{a}\mathfrak{p})^2 = \mathfrak{a}p\), so this square is divisible by \(\mathfrak{o}p\), and hence \(p\) divides \(\omega^2\) and thus \(\omega^p\) as well. Now if we again set
\[\mathfrak{o} = [\omega_1, \omega_2 \ldots \omega_n],\]
so that
\[D = \Delta(\omega_1, \omega_2 \ldots \omega_n),\]
then
\[\omega = \sum h_\iota\omega_\iota,\]
where the rational integer coordinates \(h_1\), \(h_2 \ldots h_n\) are not all divisible by \(p\), since otherwise \(\omega\) would be divisible by \(p\) too, which is not the case. Raising to the \(p\)th power, we find by theorem (5) in \Go{en-D82-s2}{§ 2}, using Fermat's theorem, that
\[\omega^p \equiv \sum (h_\iota\omega_\iota)^p \equiv \sum h_\iota\omega_\iota^p \Mod{p},\]
and since \(\omega^p\) is divisible by \(p\), we also have
\[\sum h_\iota\omega_\iota^p \equiv 0 \Mod{p}.\]
But since the numbers \(h_\iota\), as noted above, are not all divisible by \(p\), it follows from a theorem proved earlier (Z. § 166, (1)) that the discriminant
\[\Delta(\omega_1^p, \omega_2^p \ldots \omega_n^p)\]
is divisible by \(p\) (even by \(p^2\))\Fn{This obviously holds even if the powers \(\omega_1^p\), \(\omega_2^p \ldots \omega_n^p\) do not form a basis of the field \(\Omega\), since in this case their discriminant vanishes and is therefore divisible by \(p\).}, and from this it follows by theorem (8) in \Go{en-D82-s2}{§ 2} that \(p\) divides \(D\) as well, which was to be proved.

\Head{\SecMark{D82-s5}{§ 5}§. 5.}
The second part of the theorem, the converse of the first, is by far the harder to prove, and we must first develop some \NFolio{D82}{11}lemmas, which will also be useful in related investigations.

1. Theorem: If the determinant of order \(n\) formed entirely from rational integers \(c_{r,s}\),
\[C = \begin{vmatrix} c_{1,1}, & c_{2,1} & \ldots & c_{n,1} \\ c_{1,2}, & c_{2,2} & \ldots & c_{n,2} \\ \hdotsfor{4} \\ c_{1,n}, & c_{2,n} & \ldots & c_{n,n} \end{vmatrix},\]
is divisible by the prime number \(p\), then \(n\) rational integers \(x_1\), \(x_2 \ldots x_n\), not all divisible by \(p\), can be chosen so that the \(n\) congruences
\[\begin{array}{l} c_{1,1}x_1 + c_{1,2}x_2 + \ldots + c_{1,n}x_n \equiv 0 \\ c_{2,1}x_1 + c_{2,2}x_2 + \ldots + c_{2,n}x_n \equiv 0 \\ \hdotsfor{1} \\ c_{n,1}x_1 + c_{n,2}x_2 + \ldots + c_{n,n}x_n \equiv 0 \end{array} \Mod{p}\]
are satisfied\Fn{The same theorem was already used in the earlier paper (G. \Go{en-A78-s1}{§ 1}); for completeness, we now give the proof.}.

This is clear at once if all the coefficients \(c_{r,s}\) are divisible by \(p\). Otherwise there will be a minor \(C'\) of \Sp{highest} order \(m < n\) that is \Sp{not} divisible by \(p\), and we may assume that
\[C' = \begin{vmatrix} c_{1,1}, & c_{1,2} & \ldots & c_{1,m} \\ c_{2,1}, & c_{2,2} & \ldots & c_{2,m} \\ \hdotsfor{4} \\ c_{m,1}, & c_{m,2} & \ldots & c_{m,m} \end{vmatrix};\]
then, for example, we can satisfy all the preceding congruences by setting
\[x_{m+2} = 0, \quad x_{m+3} = 0 \ldots x_n = 0,\]
and taking as \(x_1\), \(x_2 \ldots x_m\), \(x_{m+1}\) the respective coefficients of the indeterminate quantities \(u_1\), \(u_2 \ldots u_m\), \(u_{m+1}\) in the determinant \NFolio{D82}{12}\[\begin{vmatrix} c_{1,1}, & c_{1,2} & \ldots & c_{1,m}, & c_{1,m+1} \\ c_{2,1}, & c_{2,2} & \ldots & c_{2,m}, & c_{2,m+1} \\ \hdotsfor{5} \\ c_{m,1}, & c_{m,2} & \ldots & c_{m,m}, & c_{m,m+1} \\ u_1, & u_2 & \ldots & u_m, & u_{m+1} \end{vmatrix};\]
for by our assumption this determinant
\[u_1x_1 + u_2x_2 + \ldots + u_mx_m + u_{m+1}x_{m+1}\]
is always a number divisible by \(p\) as soon as we set
\[u_1 = c_{r,1}, \quad u_2 = c_{r,2} \ldots u_m = c_{r,m}, \quad u_{m+1} = c_{r,m+1}.\]
And since \(x_{m+1} = C'\), so that this coefficient is not divisible by \(p\), the theorem is proved\Fn{If we successively replace the elements \(c_{r,m+1}\) used above by \(c_{r,m+2}\), \(c_{r,m+3} \ldots c_{r,n}\), we get in all \(n-m\) particular solutions of the given congruences, from which their most general solution is easily deduced.}.

2. If \(\alpha_1\), \(\alpha_2 \ldots \alpha_r\) are fixed numbers in \(\mathfrak{o}\), while \(x_1\), \(x_2 \ldots x_r\) denote arbitrary rational integers, then the numbers
\[\alpha = x_1\alpha_1 + x_2\alpha_2 + \ldots + x_r\alpha_r\]
form a finite module \(\mathfrak{a} = [\alpha_1, \alpha_2 \ldots \alpha_r]\) divisible by \(\mathfrak{o}\), and the number \((\mathfrak{a}, \mathfrak{o}p)\) of mutually incongruent numbers in \(\mathfrak{a}\) modulo \(p\) is obviously \Sp{at most} \(= p^r\); it is \Sp{exactly} \(= p^r\) if and only if the numbers \(\alpha_1\), \(\alpha_2 \ldots \alpha_r\) have the property that the congruence \(\alpha \equiv 0\Mod{p}\) can be satisfied only by \(x_1 \equiv 0\), \(x_2 \equiv 0 \ldots x_r \equiv 0\Mod{p}\); in that case we will say that the numbers \(\alpha_1\), \(\alpha_2 \ldots \alpha_r\) form an \Sp{irreducible system} \Sp{modulo} \(p\), and it is clear that \(r \leqq n\), since \((\mathfrak{o}, \mathfrak{o}p) = p^n\). If, however, the numbers \(\alpha_1\), \(\alpha_2 \ldots \alpha_r\) form a \Sp{reducible} system modulo \(p\), so that there are rational integers \(a_1\), \(a_2 \ldots a_r\) that satisfy the congruence
\[a_1\alpha_1 + a_2\alpha_2 + \ldots + a_r\alpha_r \equiv 0 \Mod{p}\]
and of which at least one, say \(a_r\), is \Sp{not} \NFolio{D82}{13}divisible by \(p\), then, since \(p\) is a \Sp{prime number}, we can choose a rational integer \(a'\) so that \(a'a_r \equiv 1\Mod{p}\); if we multiply the preceding congruence by \(a'\), it follows that
\[\alpha_r \equiv b_1\alpha_1 + b_2\alpha_2 + \ldots + b_{r-1}\alpha_{r-1} \Mod{p},\]
where \(b_1\), \(b_2 \ldots b_{r-1}\) denote rational integers, and from this we see that every number \(\alpha\) of the module \(\mathfrak{a}\) is congruent modulo \(p\) to a number \(\alpha'\) of the module \(\mathfrak{a}' = [\alpha_1, \alpha_2 \ldots \alpha_{r-1}]\); since, further, \(\mathfrak{a}'\) is divisible by \(\mathfrak{a}\), that is, since every number \(\alpha'\) is also contained in \(\mathfrak{a}\), it follows that \((\mathfrak{a}, \mathfrak{o}p) = (\mathfrak{a}', \mathfrak{o}p)\), and this number is at most \(= p^{r-1}\). If the system \(\alpha_1\), \(\alpha_2 \ldots \alpha_{r-1}\) is also reducible modulo \(p\), we can continue in the same way until we reach a system that is irreducible modulo \(p\); if it consists of \(m\) numbers, then
\[(\mathfrak{a}, \mathfrak{o}p) = p^m;\]
the number \(m\) is characterized by the fact that there are \(m\) numbers \(\alpha_1'\), \(\alpha_2' \ldots \alpha_m'\) in \(\mathfrak{a}\) that form an irreducible system modulo \(p\), whereas every system formed from \((m+1)\) numbers of the module \(\mathfrak{a}\) is reducible modulo \(p\); if \(\alpha\) is any number in \(\mathfrak{a}\), there are always \(m\) rational integers \(y_1\), \(y_2 \ldots y_m\) that satisfy the congruence
\[\alpha \equiv y_1\alpha_1' + y_2\alpha_2' + \ldots + y_m\alpha_m' \Mod{p}\]
and are uniquely determined modulo \(p\). (If \(\mathfrak{a}\) is divisible by \(\mathfrak{o}p\), we must set \(m = 0\).)

3. If the numbers \(\omega_1\), \(\omega_2 \ldots \omega_n\) form a basis of \(\mathfrak{o}\), and we consider a system of \(n\) integers
\[\begin{array}{l} \alpha_1 = c_{1,1}\omega_1 + c_{2,1}\omega_2 + \ldots + c_{n,1}\omega_n \\ \alpha_2 = c_{1,2}\omega_1 + c_{2,2}\omega_2 + \ldots + c_{n,2}\omega_n \\ \hdotsfor{1} \\ \alpha_n = c_{1,n}\omega_1 + c_{2,n}\omega_2 + \ldots + c_{n,n}\omega_n,\end{array}\]
it follows from Theorem 1 above that this system is irreducible modulo \(p\) if and only if the determinant \(C\) formed from the coordinates \(c_{r,s}\) is \Sp{not} divisible by \(p\). Under this assumption, then, for a given integer \(\omega\), there are always \NFolio{D82}{14}\(n\) rational integers \(x_1\), \(x_2 \ldots x_n\), uniquely determined modulo \(p\), that satisfy the congruence
\[\omega \equiv x_1\alpha_1 + x_2\alpha_2 + \ldots + x_n\alpha_n \Mod{p}.\]
We can therefore also write
\[\begin{array}{l} \omega\alpha_1 \equiv x_{1,1}\alpha_1 + x_{2,1}\alpha_2 + \ldots + x_{n,1}\alpha_n \\ \omega\alpha_2 \equiv x_{1,2}\alpha_1 + x_{2,2}\alpha_2 + \ldots + x_{n,2}\alpha_n \\ \hdotsfor{1} \\ \omega\alpha_n \equiv x_{1,n}\alpha_1 + x_{2,n}\alpha_2 + \ldots + x_{n,n}\alpha_n \end{array} \Mod{p},\]
where the rational integers \(x_{r,s}\) are determined modulo \(p\), and we will prove the \Sp{theorem}\Fn{Obviously, similar theorems hold for \(N(\omega)\) and all the other coefficients of the function of degree \(n\) corresponding to \(\omega\) (\Go{en-D82-s1}{§ 1}).} that
\[S(\omega) \equiv x_{1,1} + x_{2,2} + \ldots + x_{n,n} \Mod{p}.\]

Indeed, since each of the numbers \(\omega_1\), \(\omega_2 \ldots \omega_n\), and consequently every integer, becomes a number of the module \([\alpha_1, \alpha_2 \ldots \alpha_n]\) when multiplied by \(C\), we can write
\[\begin{array}{l} C\omega\alpha_1 = y_{1,1}\alpha_1 + y_{2,1}\alpha_2 + \ldots + y_{n,1}\alpha_n \\ C\omega\alpha_2 = y_{1,2}\alpha_1 + y_{2,2}\alpha_2 + \ldots + y_{n,2}\alpha_n \\ \hdotsfor{1} \\ C\omega\alpha_n = y_{1,n}\alpha_1 + y_{2,n}\alpha_2 + \ldots + y_{n,n}\alpha_n,\end{array}\]
where the coefficients \(y_{r,s}\) are rational integers, obviously related to the coefficients \(x_{r,s}\) above by the congruences
\[y_{r,s} \equiv Cx_{r,s} \Mod{p};\]
since on the other hand we have (by \Go{en-D82-s1}{§ 1}, (11) and (14))
\[S(C\omega) = CS(\omega) = y_{1,1} + y_{2,2} + \ldots + y_{n,n},\]
and \(C\) is not divisible by \(p\), the congruence to be proved follows.

4. We now decompose the ideal \(\mathfrak{o}p\) in any way into a \NFolio{D82}{15}product of two ideals \(\mathfrak{p}\), \(\mathfrak{q}\), and denote their degrees\Fn{By the \Sp{degree} of any ideal \(\mathfrak{a}\) we mean the \Sp{number} of rational prime numbers (equal or unequal) whose product is \(= N(\mathfrak{a})\) (cf. Z. \Go{en-V79-s171}{§ 171}, 10).} by \(r\), \(s\), respectively; then
\[\mathfrak{o}p = \mathfrak{p}\mathfrak{q}; \quad N(\mathfrak{o}p) = p^n = N(\mathfrak{p})N(\mathfrak{q}) = p^r p^s,\]
so \(r + s = n\). Since further (Z. \Go{en-V79-s173}{§ 173}, 7)
\[(\mathfrak{q}, \mathfrak{o}p) = N(\mathfrak{p}) = p^r,\]
it follows (by 2) that there is in the finite module \(\mathfrak{q}\) a system of \(r\) numbers
\[\varrho_0, \quad \varrho_1 \ldots \varrho_{r-1}\]
that is irreducible modulo \(p\), and every number divisible by \(\mathfrak{q}\) (that is, contained in \(\mathfrak{q}\)) is
\[\equiv h_0\varrho_0 + h_1\varrho_1 + \ldots + h_{r-1}\varrho_{r-1} \Mod{p},\]
where \(h_0\), \(h_1 \ldots h_{r-1}\) denote rational integers. Likewise, in \(\mathfrak{p}\) there is a system of \(s\) numbers
\[\sigma_0, \quad \sigma_1 \ldots \sigma_{s-1}\]
that is irreducible modulo \(p\), and every number divisible by \(\mathfrak{p}\) is
\[\equiv k_0\sigma_0 + k_1\sigma_1 + \ldots + k_{s-1}\sigma_{s-1} \Mod{p},\]
where \(k_0\), \(k_1 \ldots k_{s-1}\) likewise denote rational integers.

We now assume in addition that \(\mathfrak{p}\), \(\mathfrak{q}\) are \Sp{relatively prime ideals}, so that \(\mathfrak{o}\) is their greatest common divisor; it is then easy to show that the \(n\) numbers
\[\varrho_0, \quad \varrho_1 \ldots \varrho_{r-1}, \quad \sigma_0, \quad \sigma_1 \ldots \sigma_{s-1}\]
also form an irreducible system modulo \(p\). For \Sp{every} number \(\omega\) contained in \(\mathfrak{o}\) is a sum of two numbers, one contained in \(\mathfrak{q}\) and the other in \(\mathfrak{p}\) (Z. § 165 or \Go{en-V79-s171}{§ 171}), so that
\[\omega \equiv h_0\varrho_0 + \ldots + h_{r-1}\varrho_{r-1} + k_0\sigma_0 + \ldots + k_{s-1}\sigma_{s-1} \Mod{p},\]
and from this our assertion follows (by 2), since \NFolio{D82}{16}\((\mathfrak{o}, \mathfrak{o}p) = p^n = p^{r+s}\). The same thing also follows at once from the fact that the right-hand side \(\omega'\) of the preceding congruence is divisible by \(p\) only when all \(n\) coefficients satisfy \(h\), \(k \equiv 0\Mod{p}\); for if \(\omega'\) is divisible by \(p\), then also \(\omega' \equiv 0\Mod{\mathfrak{p}}\), and hence
\[h_0\varrho_0 + \ldots + h_{r-1}\varrho_{r-1} \equiv 0 \Mod{\mathfrak{p}},\]
because the numbers \(\sigma_0\), \(\sigma_1 \ldots \sigma_{s-1}\) are contained in \(\mathfrak{p}\); now since the left-hand side of this congruence is also contained in \(\mathfrak{q}\), it is divisible by \(\mathfrak{p}\mathfrak{q}\), and thus by \(p\), because \(\mathfrak{p}\), \(\mathfrak{q}\) are relatively prime ideals, and consequently the \(r\) coefficients \(h\) must be divisible by \(p\), since \(\varrho_0\), \(\varrho_1 \ldots \varrho_{r-1}\) form an irreducible system modulo \(p\); and in the same way it follows that the \(s\) coefficients \(k\) must also be divisible by \(p\), which was to be shown.

Now that this point is settled, we will apply the theorem proved in 3 about the trace \(S(\omega)\) to our system \(\varrho_0\), \(\varrho_1 \ldots \varrho_{r-1}\), \(\sigma_0\), \(\sigma_1 \ldots \sigma_{s-1}\) and to the case in which \(\omega\) is any number \(\mu\) \Sp{divisible} \Sp{by} \(\mathfrak{q}\). Since \(\mathfrak{q}\) is an ideal, the \(r\) products \(\mu\varrho_0\), \(\mu\varrho_1 \ldots \mu\varrho_{r-1}\) are also divisible by \(\mathfrak{q}\), and consequently
\[\begin{array}{l} \mu\varrho_0 \equiv h_{0,0}\varrho_0 + h_{1,0}\varrho_1 + \ldots + h_{r-1,0}\varrho_{r-1} \\ \mu\varrho_1 \equiv h_{0,1}\varrho_0 + h_{1,1}\varrho_1 + \ldots + h_{r-1,1}\varrho_{r-1} \\ \hdotsfor{1} \\ \mu\varrho_{r-1} \equiv h_{0,r-1}\varrho_0 + h_{1,r-1}\varrho_1 + \ldots + h_{r-1,r-1}\varrho_{r-1} \end{array} \Mod{p}.\]
Since, further, the remaining \(s\) products \(\mu\sigma_0\), \(\mu\sigma_1 \ldots \mu\sigma_{s-1}\) are divisible by \(\mathfrak{q}\mathfrak{p}\), and thus by \(p\), in their representation in terms of the numbers \(\varrho\), \(\sigma\) all coefficients satisfy \(h\), \(k \equiv 0\Mod{p}\), and by the theorem proved in 3 it follows that
\[S(\mu) \equiv h_{0,0} + h_{1,1} + \ldots + h_{r-1,r-1} \Mod{p}.\]

5. Keeping our assumptions and notation so far, we now assume in addition that \(\mathfrak{p}\) is a \Sp{prime ideal}; our earlier assumption that \(\mathfrak{p}\) and \(\mathfrak{q}\) are relatively prime ideals thus comes down to the assumption that \(p\) is \Sp{not} divisible by \(\mathfrak{p}^2\). Then we have the \Sp{theorem} that the determinant \NFolio{D82}{17}\[R = \begin{vmatrix} S(\varrho_0\varrho_0), & S(\varrho_0\varrho_1) & \ldots & S(\varrho_0\varrho_{r-1}) \\ S(\varrho_1\varrho_0), & S(\varrho_1\varrho_1) & \ldots & S(\varrho_1\varrho_{r-1}) \\ \hdotsfor{4} \\ S(\varrho_{r-1}\varrho_0), & S(\varrho_{r-1}\varrho_1) & \ldots & S(\varrho_{r-1}\varrho_{r-1}) \end{vmatrix}\]
is \Sp{not} divisible by \(p\). We note first that if this theorem is proved for a particular system \(\varrho_0\), \(\varrho_1 \ldots \varrho_{r-1}\), it must also hold for every other system \(\varrho_0'\), \(\varrho_1' \ldots \varrho_{r-1}'\) belonging to the ideal \(\mathfrak{q}\) and irreducible modulo \(p\); for we can write
\[\begin{array}{l} \varrho_0' \equiv a_{0,0}\varrho_0 + \ldots + a_{r-1,0}\varrho_{r-1} \\ \hdotsfor{1} \\ \varrho_{r-1}' \equiv a_{0,r-1}\varrho_0 + \ldots + a_{r-1,r-1}\varrho_{r-1} \end{array} \Mod{p},\]
where the determinant \(A\) formed from the coefficients \(a_{\iota,\iota'}\) is not divisible by \(p\), since otherwise (by 1) the system on the left would be reducible modulo \(p\); further, if the summation indices \(\iota\), \(\iota'\) run through the values \(0\), \(1 \ldots r-1\), then
\[\varrho_h'\varrho_k' \equiv \sum a_{\iota,h}a_{\iota',k}\varrho_\iota\varrho_{\iota'} \Mod{p},\]
and thus also
\[S(\varrho_h'\varrho_k') \equiv \sum a_{\iota,h}a_{\iota',k}S(\varrho_\iota\varrho_{\iota'}) \Mod{p},\]
so it follows from familiar theorems on determinants that for the determinant formed from the traces \(S(\varrho_h'\varrho_k')\) we have \(R' \equiv RA^2\Mod{p}\), from which our assertion above follows.

We now construct a particular system \(\varrho_0\), \(\varrho_1 \ldots \varrho_{r-1}\) irreducible modulo \(p\) as follows. Since \(\mathfrak{p}\) is a prime ideal of degree \(r\) dividing \(p\), we choose, as in the earlier paper (G. \Go{en-A78-s4}{§ 4}), a polynomial
\[P(t) = t^r + a_1t^{r-1} + \ldots + a_{r-1}t + a_r\tag{1}\]
of degree \(r\) with rational integer coefficients \(1\), \(a_1 \ldots a_{r-1}\), \(a_r\) that is a \Sp{prime function} modulo \(p\); then the congruence
\[P(\alpha) \equiv 0 \Mod{\mathfrak{p}}\tag{2}\]
always has \(r\) incongruent roots, and we denote a particular one \NFolio{D82}{18}of them by \(\alpha\) (the others are then \(\alpha^p\), \(\alpha^{p^2} \ldots \alpha^{p^{r-1}}\)); further, if \(x_0\), \(x_1 \ldots x_{r-1}\) are rational integers, then, as was proved there, the congruence
\[x_0 + x_1\alpha + x_2\alpha^2 + \ldots + x_{r-1}\alpha^{r-1} \equiv 0 \Mod{\mathfrak{p}}\tag{3}\]
can hold only if these numbers are all divisible by \(p\). Further, since \(\mathfrak{p}\), \(\mathfrak{q}\) are relatively prime ideals, we can always choose a number \(\varrho\) such that
\[\varrho \equiv 1 \Mod{\mathfrak{p}}, \quad \varrho \equiv 0 \Mod{\mathfrak{q}}, \tag{4}\]
and hence
\[\varrho^2 \equiv \varrho \Mod{p}.\tag{5}\]
If we now set
\[\varrho_0 = \varrho, \quad \varrho_1 = \varrho\alpha, \quad \varrho_2 = \varrho\alpha^2 \ldots \varrho_{r-1} = \varrho\alpha^{r-1}, \tag{6}\]
then these \(r\) numbers are contained in the ideal \(\mathfrak{q}\), because \(\varrho\) is contained in \(\mathfrak{q}\), and since the congruence
\[x_0\varrho_0 + x_1\varrho_1 + \ldots + x_{r-1}\varrho_{r-1} \equiv 0 \Mod{p}\]
implies congruence (3) above, the numbers \(\varrho_0\), \(\varrho_1 \ldots \varrho_{r-1}\) form a system in \(\mathfrak{q}\) that is irreducible modulo \(p\).

To form the traces \(S(\varrho_\iota\varrho_{\iota'})\) and the corresponding determinant \(R\) for this system, we divide all the powers \(1\), \(t\), \(t^2 \ldots\), with arbitrarily high exponents, by \(P(t)\), giving equations of the form
\[t^m = c_0^{(m)} + c_1^{(m)}t + \ldots + c_{r-1}^{(m)}t^{r-1} + P(t)Q_m(t),\tag{7}\]
in which the coefficients \(c_\iota^{(m)}\) are rational integers; since \(Q_m(t)\) is also a polynomial with rational integer coefficients, it follows that
\[\alpha^m \equiv c_0^{(m)} + c_1^{(m)}\alpha + \ldots + c_{r-1}^{(m)}\alpha^{r-1} \Mod{\mathfrak{p}},\tag{8}\]
and from this, by multiplying by \(\varrho\), that
\[\varrho\alpha^m \equiv c_0^{(m)}\varrho_0 + c_1^{(m)}\varrho_1 + \ldots + c_{r-1}^{(m)}\varrho_{r-1} \Mod{p}. \tag{9}\]
If we replace \(m\) here by \(m+1\), \(m+2 \ldots m+r-1\), and bear in mind \NFolio{D82}{19}that \(\varrho\alpha^m\) is a number \(\mu\) contained in \(\mathfrak{q}\) and that \(\mu\varrho_\iota = \varrho^2\alpha^{m+\iota} \equiv \varrho\alpha^{m+\iota}\Mod{p}\), it follows from the theorem proved in 4 that
\[S(\varrho\alpha^m) \equiv s_m \Mod{p}, \tag{10}\]
where, for short, we have set
\[s_m = c_0^{(m)} + c_1^{(m+1)} + \ldots + c_{r-1}^{(m+r-1)}.\tag{11}\]
Since, further, \(\varrho_\iota\varrho_{\iota'} = \varrho^2\alpha^{\iota+\iota'} \equiv \varrho\alpha^{\iota+\iota'}\Mod{p}\), and consequently also
\[S(\varrho_\iota\varrho_{\iota'}) \equiv S(\varrho\alpha^{\iota+\iota'}) \equiv s_{\iota+\iota'} \Mod{p},\tag{12}\]
the corresponding determinant satisfies
\[R \equiv \begin{vmatrix} s_0, & s_1 & \ldots & s_{r-1} \\ s_1, & s_2 & \ldots & s_r \\ \hdotsfor{4} \\ s_{r-1}, & s_r & \ldots & s_{2r-2} \end{vmatrix} \Mod{p}. \tag{13}\]

Now to prove that this determinant \(E\), formed from the numbers \(s_m\), is \Sp{not} divisible by \(p\), we will proceed as follows. If we denote by \(\xi\) a root of the \Sp{irreducible equation} of degree \(r\)
\[P(\xi) = 0, \tag{2'}\]
then \(\xi\) is an integer, and the collection \(\mathrm{X}\) of all numbers that can be expressed rationally in terms of \(\xi\) is a field of degree \(r\), in which we will denote the norms, traces, and discriminants by \(N'\), \(S'\) and \(\Delta'\), respectively. Equations (7) first give us
\[\xi^m = c_0^{(m)} + c_1^{(m)}\xi + \ldots + c_{r-1}^{(m)}\xi^{r-1}, \tag{7'}\]
and since the numbers \(1\), \(\xi\), \(\xi^2 \ldots \xi^{r-1}\) form a basis of \(\mathrm{X}\), we have (by \Go{en-D82-s1}{§ 1}, (11))
\[S'(\xi^m) = c_0^{(m)} + c_1^{(m+1)} + \ldots + c_{r-1}^{(m+r-1)} = s_m, \tag{10'}\]
so that (by \Go{en-D82-s1}{§ 1}, (16)) the determinant is given by
\[E = \Delta'(1, \xi, \xi^2 \ldots \xi^{r-1}),\]
or (by \Go{en-D82-s1}{§ 1}, (10)) by
\[E = (-1)^{\frac{r(r-1)}{2}} N'(P'(\xi)). \tag{14}\]
\NFolio{D82}{20}Now since \(P'(t)\) and \(P(t)\) are relatively prime functions modulo \(p\) (\Go{en-D82-s3}{§ 3}, note), there are, as is well known (C. § 4), two functions \(\varphi(t)\), \(\psi(t)\) satisfying the congruence
\[\varphi(t)P'(t) + \psi(t)P(t) \equiv 1 \Mod{p},\]
from which it follows that
\[\varphi(\xi)P'(\xi) \equiv 1 \Mod{p};\]
hence \(P'(\xi)\) is relatively prime to \(p\); the same therefore holds (Z. § 174, 2 and 8) for its norm, and so (by (14)) also for \(E\) and (by (13)) for \(R\), which was to be proved.

That the determinant \(E\) formed from the numbers \(s_m\) is not divisible by \(p\) can also be proved, without introducing the field \(\mathrm{X}\), as follows. First, from definitions (1), (7), (11) we can derive the well-known formulas
\[s_{m+r} + a_1s_{m+r-1} + \ldots + a_rs_m = 0\tag{15}\]
and, if \(k < r\),
\[s_k + a_1s_{k-1} + \ldots + a_ks_0 = (r-k)a_k. \tag{16}\]
If, using (7), we express the individual terms of the sum
\[P(t)t^m = t^{m+r} + a_1t^{m+r-1} + \ldots + a_rt^m,\]
which is divisible by \(P(t)\), in terms of the lowest powers of \(t\), we get
\[c_h^{(m+r)} + a_1c_h^{(m+r-1)} + \ldots + a_rc_h^{(m)} = 0, \tag{17}\]
where \(h\) is any one of the numbers \(0\), \(1\), \(2 \ldots (r-1)\); if we replace \(m\) here by \((m+h)\) and sum the resulting equations over all values of \(h\), we get equation (15) by (11). If, further, \(m < r\), it follows from (7) that
\[c_h^{(m)} = 1 \text{ or } = 0,\tag{18}\]
according as \(m\) and \(h\) are equal or unequal\Fn{From this and (17) it follows that the general integral of the difference equation of order \(r\)
\[y_{m+r} + a_1y_{m+r-1} + \cdots + a_ry_m = 0\]
is given by
\[y_m = c_0^{(m)}y_0 + c_1^{(m)}y_1 + \cdots + c_{r-1}^{(m)}y_{r-1}.\]
}; now if \(k\) is a \NFolio{D82}{21}particular one of the numbers \(0\), \(1\), \(2 \ldots (r-1)\), it follows from (18) and (17) that the sum satisfies
\[c_h^{(k+h)} + a_1c_h^{(k+h-1)} + \ldots + a_kc_h^{(h)} = a_k \text{ or } = 0,\]
according as
\[h \leqq r-1-k \text{ or } h \geqq r-k;\]
summing all these equations for the different values of \(h\) gives (16). We next set
\[P(t) - P(\alpha) = (t-\alpha)(\beta_0 + \beta_1t + \beta_2t^2 + \ldots + \beta_{r-1}t^{r-1}),\]
so that
\[\begin{array}{l} \beta_0 = \alpha^{r-1} + a_1\alpha^{r-2} + \ldots + a_{r-2}\alpha + a_{r-1} \\ \beta_1 = \alpha^{r-2} + a_1\alpha^{r-3} + \ldots + a_{r-2} \\ \hdotsfor{1} \\ \beta_{r-2} = \alpha + a_1 \\ \beta_{r-1} = 1\end{array} \tag{19}\]
and
\[\begin{array}{l} \alpha\beta_0 = P(\alpha) - a_r \equiv -a_r\beta_{r-1} \Mod{\mathfrak{p}}. \\ \alpha\beta_1 = \beta_0 - a_{r-1}\beta_{r-1} \\ \hdotsfor{1} \\ \alpha\beta_{r-2} = \beta_{r-3} - a_2\beta_{r-1} \\ \alpha\beta_{r-1} = \beta_{r-2} - a_1\beta_{r-1}.\end{array} \tag{20}\]
If, further, we set
\[\eta_m = s_m\beta_0 + s_{m+1}\beta_1 + \ldots + s_{m+r-1}\beta_{r-1}, \tag{21}\]
then it follows from (15) and (20) that
\[\alpha\eta_m \equiv \eta_{m+1} \Mod{\mathfrak{p}},\]
and thus
\[\eta_m \equiv \eta_0\alpha^m \Mod{\mathfrak{p}},\]
\NFolio{D82}{22}so that
\[\eta_0\alpha^m \equiv s_m\beta_0 + s_{m+1}\beta_1 + \ldots + s_{m+r-1}\beta_{r-1} \Mod{\mathfrak{p}}.\]
Now if the determinant \(E\) formed from the numbers \(s_m\) were divisible by \(p\), then by the theorem proved in 1 we could choose \(r\) rational integers \(x_0\), \(x_1 \ldots x_{r-1}\), not all divisible by \(p\), so that
\[\begin{array}{l} s_0x_0 + s_1x_1 + \ldots + s_{r-1}x_{r-1} \equiv 0 \\ s_1x_0 + s_2x_1 + \ldots + s_rx_{r-1} \equiv 0 \\ \hdotsfor{1} \\ s_{r-1}x_0 + s_rx_1 + \ldots + s_{2r-2}x_{r-1} \equiv 0 \end{array} \Mod{p};\]
then we would have
\[\eta_0(x_0 + x_1\alpha + x_2\alpha^2 + \ldots + x_{r-1}\alpha^{r-1}) \equiv 0 \Mod{\mathfrak{p}},\]
and since the second factor is \Sp{not} divisible by \(\mathfrak{p}\), it would follow that
\[\eta_0 = s_0\beta_0 + s_1\beta_1 + \ldots + s_{r-1}\beta_{r-1} \equiv 0 \Mod{\mathfrak{p}};\]
but it follows from (19) and (16) that
\[\eta_0 = P'(\alpha),\]
and hence that this number is not divisible by \(\mathfrak{p}\); thus \(E\), and consequently \(R\), is \Sp{not} divisible by \(p\), which was to be proved.

\Head{\SecMark{D82-s6}{§ 6}§. 6.}
The results we have just found are more than enough to prove the \Sp{second} part of our theorem (\Go{en-D82-s3}{§ 3}) as well; it can be stated as follows:

\Sp{If} \(p\) \Sp{divides the fundamental number} \(D\) \Sp{of the field} \(\Omega\), \Sp{then} \(p\) \Sp{is divisible in this field by the square of a prime ideal.}

Indeed, if we again let \(\omega_1\), \(\omega_2 \ldots \omega_n\) denote a basis of \(\mathfrak{o}\), the fundamental number is
\[D = \begin{vmatrix} S(\omega_1\omega_1), & S(\omega_1\omega_2) & \ldots & S(\omega_1\omega_n) \\ S(\omega_2\omega_1), & S(\omega_2\omega_2) & \ldots & S(\omega_2\omega_n) \\ \hdotsfor{4} \\ S(\omega_n\omega_1), & S(\omega_n\omega_2) & \ldots & S(\omega_n\omega_n) \end{vmatrix},\]
\NFolio{D82}{23}and if it is divisible by the prime number \(p\), then (by \Go{en-D82-s5}{§ 5}, 1) there are \(n\) rational integers \(x_1\), \(x_2 \ldots x_n\) that satisfy the congruences
\[\begin{array}{l} x_1S(\omega_1\omega_1) + x_2S(\omega_2\omega_1) + \ldots + x_nS(\omega_n\omega_1) \equiv 0 \\ x_1S(\omega_1\omega_2) + x_2S(\omega_2\omega_2) + \ldots + x_nS(\omega_n\omega_2) \equiv 0 \\ \hdotsfor{1} \\ x_1S(\omega_1\omega_n) + x_2S(\omega_2\omega_n) + \ldots + x_nS(\omega_n\omega_n) \equiv 0 \end{array} \Mod{p}\]
and are not all divisible by \(p\); if we now set
\[\mu = x_1\omega_1 + x_2\omega_2 + \ldots + x_n\omega_n,\]
then \(\mu\) is not divisible by \(p\), and the preceding congruences are identical with the following:
\[S(\mu\omega_1) \equiv 0, \quad S(\mu\omega_2) \equiv 0 \ldots S(\mu\omega_n) \equiv 0 \Mod{p};\]
if \(h_1\), \(h_2 \ldots h_n\) denote arbitrary rational integers and we set
\[\omega = h_1\omega_1 + h_2\omega_2 + \ldots + h_n\omega_n,\]
then \(\omega\) is an \Sp{arbitrary} number in \(\mathfrak{o}\), and the preceding congruences can be summed up in the single congruence
\[S(\mu\omega) \equiv 0 \Mod{p};\]
if \(\omega'\) likewise denotes an \Sp{arbitrary} number in \(\mathfrak{o}\), it follows also that
\[S(\mu\omega + p\omega') \equiv 0 \Mod{p}.\]
The collection \(\mathfrak{n}\) of all numbers \(\nu\) of the form \(\mu\omega + p\omega'\) is the greatest common divisor of the two principal ideals \(\mathfrak{o}\mu\), \(\mathfrak{o}p\), and hence a divisor of \(\mathfrak{o}p\), a \Sp{proper} divisor (that is, distinct from \(\mathfrak{o}p\)), since \(\mu\) is not divisible by \(p\), and \Sp{all} numbers \(\nu\) contained in this ideal \(\mathfrak{n}\) satisfy the condition
\[S(\nu) \equiv 0 \Mod{p}.\]
Conversely, it would be easy to show that the divisibility of \(D\) by \(p\) follows from this.

Now let us assume that our theorem is \Sp{false}, that is, that \(\mathfrak{o}p\) is a \NFolio{D82}{24}prime ideal or a product of prime ideals that are all \Sp{distinct}; then there must be at least one among them, say \(\mathfrak{p}\), that does \Sp{not} divide the ideal \(\mathfrak{n}\), since otherwise \(\mathfrak{n}\) would be divisible by \(\mathfrak{o}p\). If we then set \(\mathfrak{o}p = \mathfrak{p}\mathfrak{q}\), then \(\mathfrak{q}\) must be divisible by \(\mathfrak{n}\), that is, every number \(\lambda\) contained in \(\mathfrak{q}\) must also be contained in \(\mathfrak{n}\), and consequently all the traces \(S(\lambda)\) are divisible by \(p\). But this contradicts the last theorem of the preceding section; for since, by our assumption, \(\mathfrak{o}p\) is not divisible by \(\mathfrak{p}^2\), and hence \(\mathfrak{q}\) is not divisible by \(\mathfrak{p}\), we can (by \Go{en-D82-s5}{§ 5}, 5) choose \(r\) numbers \(\varrho_0\), \(\varrho_1 \ldots \varrho_{r-1}\) from \(\mathfrak{q}\) so that the determinant \(R\) formed from the traces \(S(\varrho_\iota\varrho_{\iota'})\) is \Sp{not} divisible by \(p\); but since the products \(\varrho_\iota\varrho_{\iota'}\) are themselves numbers \(\lambda\) contained in \(\mathfrak{q}\), whose traces are therefore divisible by \(p\), \(R\) too would have to be \Sp{divisible} by \(p\). From this contradiction it follows that our assumption that \(\mathfrak{o}p\) is not divisible by the square of any prime ideal cannot hold, and our theorem is \Sp{proved}.~---

This theorem is of great interest in its own right and allows many important applications; and yet it gives only a very incomplete picture of the actual constitution of the fundamental number \(D\), which we will investigate much more closely below; as we do so, a new proof of this theorem, quite different from the one above, will emerge of itself.

\Head{\SecMark{D82-s7}{§ 7}§. 7.}
We begin our new investigation with some considerations that belong to the general theory of \Sp{modules} (Z. § 165). If \(\mathfrak{a}\), \(\mathfrak{b}\) are any two modules, whose numbers we will denote by \(\alpha\), \(\beta\), respectively, then their \Sp{greatest common divisor} \(\mathfrak{d}\) consists of all numbers that can be expressed in the form \(\alpha + \beta\), and their \Sp{least common multiple} \(\mathfrak{m}\) is the collection of all numbers \(\alpha = \beta\) contained in both \(\mathfrak{a}\) and \(\mathfrak{b}\); for short, we will from now on denote these two modules \(\mathfrak{d}\) and \(\mathfrak{m}\), derived from \(\mathfrak{a}\) and \(\mathfrak{b}\), by \(\mathfrak{a} + \mathfrak{b} = \mathfrak{b} + \mathfrak{a}\) and \(\mathfrak{a} - \mathfrak{b} = \mathfrak{b} - \mathfrak{a}\), respectively\Fn{For lack of a better notation, I used this same one earlier in the commemorative publication \Sp{Über die Anzahl der Ideal-Classen in den verschiedenen Ordnungen eines endlichen Körpers} (Braunschweig, 1877).}. \NFolio{D82}{25}If \(\eta\) is a fixed number, then \(\mathfrak{a}\eta\) or \(\eta\mathfrak{a}\) denotes the module consisting of all products \(\eta\alpha\), and in general by the \Sp{product} \(\mathfrak{a}\mathfrak{b}\) we mean the module whose numbers are the products \(\alpha\beta\) or sums of such products. The \Sp{quotient}
\[\frac{\mathfrak{b}}{\mathfrak{a}} \text{ or } \mathfrak{b}:\mathfrak{a}\]
is to denote the collection \(\mathfrak{e}\) of all numbers \(\eta\) for which \(\mathfrak{a}\eta\) is divisible by \(\mathfrak{b}\); if \(\eta'\), \(\eta''\) are such numbers, then all products \(\alpha\eta'\), \(\alpha\eta''\) are contained in \(\mathfrak{b}\), and since \(\mathfrak{b}\) is a module, all products \(\alpha(\eta'\pm\eta'')\) are contained in \(\mathfrak{b}\) as well, that is, the two modules \(\mathfrak{a}(\eta'\pm\eta'')\) are also divisible by \(\mathfrak{b}\); hence the two numbers \((\eta'\pm\eta'')\) belong to the system \(\mathfrak{e}\), which is therefore also a module. Obviously the product \(\mathfrak{a}\mathfrak{e}\) is \Sp{divisible} by \(\mathfrak{b}\); and if \(\mathfrak{a}\mathfrak{c}\) is divisible by \(\mathfrak{b}\), then the module \(\mathfrak{c}\) is divisible by the quotient \(\mathfrak{e}\).

By the \Sp{order} \(\mathfrak{a}^0\) of the module \(\mathfrak{a}\) we mean the quotient
\[\mathfrak{a}^0 = \frac{\mathfrak{a}}{\mathfrak{a}};\]
it is immediately clear, first, that the numbers of such an order are closed under multiplication as well, and second, that they also include all rational integers, so that the module \([1]\) is divisible by \(\mathfrak{a}^0\); from this last property it follows that \(\mathfrak{a}\) is divisible by \(\mathfrak{a}\mathfrak{a}^0\), and since conversely, by the definition of the quotient, \(\mathfrak{a}\mathfrak{a}^0\) is also divisible by \(\mathfrak{a}\), we have the theorem
\[\mathfrak{a}\mathfrak{a}^0 = \mathfrak{a}. \tag{1}\]

The two properties of \(\mathfrak{a}^0\) just stated are \Sp{characteristic} of every order: if \(\mathfrak{n}\) is a module whose numbers are closed under multiplication as well, and if the module \([1]\) is divisible by \NFolio{D82}{26}\(\mathfrak{n}\), then \(\mathfrak{n}\) is certainly an \Sp{order}, namely its own order; that is,
\[\mathfrak{n}^0 = \frac{\mathfrak{n}}{\mathfrak{n}} = \mathfrak{n}; \tag{2}\]
for the first property says that \(\mathfrak{n}^2\) is divisible by \(\mathfrak{n}\), and hence that \(\mathfrak{n}\) is divisible by the quotient \(\mathfrak{n}^0\), and since by the second property \(\mathfrak{n}^0\) is divisible by \(\mathfrak{n}\mathfrak{n}^0\), and hence, by (1), by \(\mathfrak{n}\), we have \(\mathfrak{n} = \mathfrak{n}^0\). At the same time, if we put \(\mathfrak{a} = \mathfrak{n}\) in (1), it follows that
\[\mathfrak{n}^2 = \mathfrak{n}. \tag{3}\]

We apply these general considerations to the following particular case. Let \(\Omega\) again be a field of finite degree \(n\), and let \(\mathfrak{a}\), \(\mathfrak{b}\) be two \Sp{finite modules whose bases are also bases of} \(\Omega\); it is then easy to see that the modules
\[\mathfrak{a} + \mathfrak{b}, \quad \mathfrak{a} - \mathfrak{b}, \quad \mathfrak{a}\mathfrak{b}, \quad \frac{\mathfrak{b}}{\mathfrak{a}}, \quad \mathfrak{a}^0\tag{4}\]
have the same property. For if
\[\mathfrak{a} = [\alpha_1, \alpha_2 \ldots \alpha_n], \quad \mathfrak{b} = [\beta_1, \beta_2 \ldots \beta_n], \tag{5}\]
then
\[\mathfrak{a} + \mathfrak{b} = [\alpha_1, \alpha_2 \ldots \alpha_n, \beta_1, \beta_2 \ldots \beta_n],\]
and by a familiar theorem (Z. § 165, p. 490) this basis of \(2n\) numbers \(\alpha_\iota\), \(\beta_\iota\) can be reduced to an irreducible one consisting of \(n\) numbers. Since, further, every number of the field \(\Omega\), and so every number in \(\mathfrak{b}\) as well, can be turned into a number of the module \(\mathfrak{a}\) by multiplying it by a nonzero rational factor, it follows by another theorem (Z. § 165, p. 486) that \(\mathfrak{a} - \mathfrak{b}\) also has an irreducible basis consisting of \(n\) numbers. We could prove the same thing directly for the product and the quotient in a similar way, but we prefer to reduce these cases to the two preceding ones by the following \Sp{theorem}:

The product \(\mathfrak{a}\mathfrak{b}\) is the greatest common divisor of the modules
\[\mathfrak{b}\alpha_1, \quad \mathfrak{b}\alpha_2 \ldots \mathfrak{b}\alpha_n, \tag{6}\]
\NFolio{D82}{27}and the quotient \(\mathfrak{b}:\mathfrak{a}\) is the least common multiple of the modules
\[\mathfrak{b}\alpha_1^{-1}, \quad \mathfrak{b}\alpha_2^{-1} \ldots \mathfrak{b}\alpha_n^{-1}. \tag{7}\]

This is easy to see: each of the modules (6) is divisible by \(\mathfrak{a}\mathfrak{b}\), and therefore so is their greatest common divisor \(\mathfrak{c}\); furthermore, every product \(\alpha\beta\) is of the form \(\beta\sum x_\iota\alpha_\iota\), and thus is a sum of \(n\) numbers \((\beta x_\iota)\alpha_\iota\), each belonging to one of the \(n\) modules (6), so \(\alpha\beta\) is contained in \(\mathfrak{c}\), and \(\mathfrak{a}\mathfrak{b}\) is therefore divisible by \(\mathfrak{c}\); hence \(\mathfrak{a}\mathfrak{b} = \mathfrak{c}\). Finally, a number \(\eta\) belongs to the quotient \(\mathfrak{b}:\mathfrak{a}\) if and only if the \(n\) products \(\eta\alpha_\iota\) are contained in \(\mathfrak{b}\), and thus if and only if \(\eta\) is contained in every one of the modules (7); so this quotient is the least common multiple of the modules (7), which was to be proved.

Now that our assertion above about the modules (4) derived from \(\mathfrak{a}\), \(\mathfrak{b}\) has been justified, we will adopt the convention, for brevity, that a \Sp{module} without qualification, and likewise an \Sp{order}, is always to mean only a finite module whose basis is also a basis of the field \(\Omega\); only modules \(\mathfrak{a}\), \(\mathfrak{b} \ldots\) of this kind will occur in the rest of our investigation. In this sense we have, first, the following \Sp{theorem}:

If \(\mathfrak{b}\) is divisible by \(\mathfrak{a}\), then the quotient \(\mathfrak{b}:\mathfrak{a}\) consists entirely of integers, that is, it is divisible by \(\mathfrak{o}\).

For if \(\eta\) denotes any number of this quotient, then the products \(\eta\alpha_1\), \(\eta\alpha_2 \ldots \eta\alpha_n\) are contained in \(\mathfrak{b}\), and hence also in \(\mathfrak{a}\), and are thus of the form \(\sum x_\iota\alpha_\iota\), where \(x_1\), \(x_2 \ldots x_n\) are rational integers; and from this the theorem follows, as is well known, by eliminating \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\).

It follows at once that every order \(\mathfrak{a}^0\) or \(\mathfrak{n}\) is also divisible by the order \(\mathfrak{o}\); since further the number \(1\) is contained in \(\mathfrak{n}\), it is clear that
\[\mathfrak{n}\mathfrak{o} = \mathfrak{o}.\tag{8}\]
From the divisibility of \(\mathfrak{n}\) by \(\mathfrak{o}\), it follows by applying the same theorem again that the quotient \NFolio{D82}{28}\[\mathfrak{k} = \frac{\mathfrak{n}}{\mathfrak{o}}, \tag{9}\]
which we will call the \Sp{conductor of the order} \(\mathfrak{n}\) (as in \Go{en-O77-s3}{§ 3} of the commemorative publication cited above), is also divisible by \(\mathfrak{o}\). Since the number \(1\) is contained in \(\mathfrak{o}\), so that \(\mathfrak{k}\) is divisible by \(\mathfrak{k}\mathfrak{o}\), it follows from (9) that \(\mathfrak{k}\) is \Sp{divisible} \Sp{by} \(\mathfrak{n}\); since further \(\mathfrak{o}^2 = \mathfrak{o}\), so that the product \((\mathfrak{k}\mathfrak{o})\mathfrak{o} = \mathfrak{k}\mathfrak{o}\) is divisible by \(\mathfrak{n}\), by (9) the first factor \(\mathfrak{k}\mathfrak{o}\) must also be divisible by the quotient \(\mathfrak{k}\); hence
\[\mathfrak{k}\mathfrak{o} = \mathfrak{k}, \tag{10}\]
that is, the conductor \(\mathfrak{k}\) is always an \Sp{ideal}\Fn{The necessary and sufficient condition for an ideal \(\mathfrak{k}\) to be the conductor of an order \(\mathfrak{n}\) is that, if \(\mathfrak{p}\) is any prime ideal of the \Sp{first} degree dividing \(\mathfrak{k}\), and \(\mathfrak{k} = \mathfrak{p}\mathfrak{q}\), then every \Sp{rational} number divisible by the ideal \(\mathfrak{q}\) is also divisible by \(\mathfrak{k}\); under this assumption, the system of all numbers congruent modulo \(\mathfrak{k}\) to \Sp{rational} numbers certainly forms \Sp{one} order \(\mathfrak{n}\) whose conductor is \(\mathfrak{k}\).}, and it is clear that \Sp{every} ideal \(\mathfrak{a}\) divisible by the order \(\mathfrak{n}\) is also divisible by \(\mathfrak{k}\), since \(\mathfrak{o}\mathfrak{a} = \mathfrak{a}\), so that the product is divisible by \(\mathfrak{n}\). Obviously \(\mathfrak{o}\) itself is the conductor of the order \(\mathfrak{o}\).

\Head{\SecMark{D82-s8}{§ 8}§. 8.}
The following considerations give us another important aid in the close investigation of the fundamental number \(D\).

1. If the integral or fractional numbers \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\), whose complex we will denote below by \(((\alpha_\iota))\) for short, form a basis of the field \(\Omega\), then, as is well known, their discriminant \(A\) is nonzero (Z. § 164, p. 477); now, since (by \Go{en-D82-s1}{§ 1}, (16)) this discriminant is
\[A = \begin{vmatrix} S(\alpha_1\alpha_1) & \ldots & S(\alpha_1\alpha_n) \\ \hdotsfor{3} \\ S(\alpha_n\alpha_1) & \ldots & S(\alpha_n\alpha_n) \end{vmatrix},\tag{1}\]
\NFolio{D82}{29}there is one and only one system \(((\alpha_\iota'))\) of \(n\) numbers \(\alpha_1'\), \(\alpha_2' \ldots \alpha_n'\) satisfying the \(n\) equations
\[\alpha_r = \sum S(\alpha_r\alpha_\iota)\alpha_\iota';\tag{2}\]
these \(n\) numbers obviously belong to the same field \(\Omega\) and also form a basis of \(\Omega\), which we will call the \Sp{complement of the basis} \(((\alpha_\iota))\). In using this expression, we must take care to note that to each particular number \(\alpha_r\) of the first basis \(((\alpha_\iota))\) there \Sp{corresponds} a particular number \(\alpha_r'\) of the complementary basis \(((\alpha_\iota'))\).

2. If \(\omega\) is any number of the field \(\Omega\), then the \(n\) traces \(S(\omega\alpha_\iota)\) are also the coordinates of \(\omega\) with respect to the basis \(((\alpha_\iota'))\), that is,
\[\omega = \sum S(\omega\alpha_\iota)\alpha_\iota'. \tag{3}\]

For since \(((\alpha_\iota))\) is a basis of \(\Omega\), we can write \(\omega\) in the form \(\sum x_\iota\alpha_\iota\), where the coefficients \(x_\iota\) are rational numbers, and the more general equation (3) obviously follows at once from (2).

3. If we denote by the symbol \((r, s)\) the value \(1\) or \(0\), according as the indices \(r\), \(s\), which belong to the sequence \(1\), \(2 \ldots n\), are equal or unequal, then we always have
\[S(\alpha_r\alpha_s') = (r, s). \tag{4}\]
This follows at once from (3) if we set \(\omega = \alpha_s'\).

4. Conversely, if two systems \(((\alpha_\iota))\) and \(((\beta_\iota))\) satisfy the \(n^2\) relations
\[S(\alpha_r\beta_s) = (r, s),\tag{5}\]
they form two bases of the field, each the complement of the other.

For by (5) the determinant formed from the traces \(S(\alpha_r\beta_s)\) is \(= 1\) and hence nonzero, from which it follows (by \Go{en-D82-s1}{§ 1}, (15)) that the systems \(((\alpha_\iota))\) and \(((\beta_\iota))\) are bases of the field, since their discriminants do not vanish. Thus \(((\alpha_\iota))\) has a complementary basis \(((\alpha_\iota'))\), and since (3) and (5) give \NFolio{D82}{30}\[\beta_s = \sum S(\beta_s\alpha_\iota)\alpha_\iota' = \sum (s, \iota)\alpha_\iota' = \alpha_s',\]
\(((\alpha_\iota'))\) is identical with \(((\beta_\iota))\). Further, since the relations (5) are entirely symmetric in the two systems, \(((\alpha_\iota))\) is likewise the complement of \(((\beta_\iota))\). We therefore also have the theorem:

5. If \(((\alpha_\iota'))\) is the complement of the basis \(((\alpha_\iota))\), then \(((\alpha_\iota))\) is the complement of \(((\alpha_\iota'))\). Thus two bases always go together to make a \Sp{pair of complementary bases}, and consequently for every number \(\omega\) the equation
\[\omega = \sum S(\omega\alpha_\iota')\alpha_\iota \tag{6}\]
also holds.

6. If two systems \(((\alpha_\iota))\), \(((\beta_\iota))\) have the property that the equation
\[\omega = \sum S(\omega\alpha_\iota)\beta_\iota\tag{7}\]
holds for \Sp{every} number \(\omega\), then they form a pair of complementary bases.

For since every number \(\omega\) of the field can be expressed in the form (7) above, it follows first that the system \(((\beta_\iota))\) is a basis of \(\Omega\); and if we set \(\omega = \beta_s\), the relations (5) follow as well.

7. With \(((\alpha_\iota'))\) still denoting the complement of the basis \(((\alpha_\iota))\), we have
\[\sum \alpha_\iota\alpha_\iota' = 1. \tag{8}\]
For if we replace \(\omega\) in (3) by \(\omega\alpha_s'\), we get
\[\omega\alpha_s' = \sum S(\omega\alpha_\iota\alpha_s')\alpha_\iota';\]
from this it follows (by \Go{en-D82-s1}{§ 1}, (11)) that
\[S(\omega) = \sum S(\omega\alpha_\iota\alpha_\iota') = S(\omega\sum\alpha_\iota\alpha_\iota'),\]
and from this our theorem follows (by \Go{en-D82-s1}{§ 1}, (17) and (18)).

8. The coefficient of the element \(\alpha_m^{(r)}\) in the determinant
\[\sum\pm \alpha_1^{(1)}\alpha_2^{(2)} \ldots \alpha_n^{(n)} = \sqrt{A}\tag{9}\]
is
\[= \alpha_m'^{(r)}\sqrt{A}, \tag{10}\]
\NFolio{D82}{31}and consequently we also have
\[\sum \alpha_\iota^{(r)}\alpha_\iota'^{(s)} = (r, s). \tag{11}\]
The preceding theorem is contained as a special case in this theorem, which follows at once from (4) and familiar theorems on determinants.

9. If \(\eta\) is nonzero, the bases \(((\eta\alpha_\iota))\) and \(((\eta^{-1}\alpha_\iota'))\) are complementary.

This follows at once from Theorems 3 and 4 above, or from equation (3) as well, if we replace \(\omega\) by \(\omega\eta\), divide by \(\eta\), and use Theorem 6.

10. If two bases \(((\alpha_\iota))\), \(((\beta_\iota))\) are related by the \(n\) equations
\[\alpha_r = \sum c_{r,\iota}\beta_\iota\tag{12}\]
with rational coefficients \(c_{r,s}\), then their complements \(((\alpha_\iota'))\), \(((\beta_\iota'))\) satisfy the \(n\) equations
\[\beta_s' = \sum c_{\iota,s}\alpha_\iota'. \tag{13}\]
For by (12) and (6), \(c_{r,s} = S(\alpha_r\beta_s')\), and from this (13) follows by (3).

11. As is well known, the powers \(1\), \(\theta\), \(\theta^2 \ldots \theta^{n-1}\) form a basis of the field if the corresponding equation of degree \(n\)
\[F(\theta) = 0\tag{14}\]
is irreducible, that is, if the number
\[\theta^* = F'(\theta)\tag{15}\]
is nonzero (\Go{en-D82-s1}{§ 1}); under this assumption we set ourselves the task of finding the complementary basis.

Every number \(\omega\) of the field can be expressed in the form \(\omega = \psi(\theta)\), where \(\psi(t)\) denotes a polynomial of degree \(< n\) with rational coefficients; then, as is well known,
\[\psi(t) = \frac{\psi(\theta^{(1)})}{F'(\theta^{(1)})} \cdot \frac{F(t)}{t - \theta^{(1)}} + \ldots + \frac{\psi(\theta^{(n)})}{F'(\theta^{(n)})} \cdot \frac{F(t)}{t - \theta^{(n)}};\]
if we now write the polynomial of degree \((n-1)\) as \NFolio{D82}{32}\[\frac{F(t)}{t - \theta} = \eta_0 + \eta_1 t + \eta_2 t^2 + \ldots + \eta_{n-1}t^{n-1} = \sum \eta_s t^s,\tag{16}\]
this equation takes the following form:
\[\psi(t) = \sum S\left(\frac{\omega\eta_s}{\theta^*}\right)t^s,\]
and consequently
\[\omega = \sum S\left(\frac{\omega\eta_s}{\theta^*}\right)\theta^s.\]
From this, by Theorem 6, it follows that the systems
\[\left(\left(\frac{\eta_s}{\theta^*}\right)\right) \text{ and } ((\theta^s))\tag{17}\]
are complementary. If we set (as in \Go{en-D82-s1}{§ 1}, (1))
\[F(t) = t^n + a_1 t^{n-1} + \ldots + a_{n-1}t + a_n, \tag{18}\]
the numbers \(\eta_s\) defined by (16) have the following expressions (cf. \Go{en-D82-s5}{§ 5}, (19)):
\[\begin{aligned} \eta_0 &= \theta^{n-1} + a_1\theta^{n-2} + \ldots + a_{n-2}\theta + a_{n-1} \\ \eta_1 &= \theta^{n-2} + a_1\theta^{n-3} + \ldots + a_{n-2} \\ \hdotsfor{2} \\ \eta_{n-2} &= \theta + a_1 \\ \eta_{n-1} &= 1. \end{aligned} \tag{19}\]

\Head{\SecMark{D82-s9}{§ 9}§. 9.}
We now put together the results found in the two preceding sections, noting once more that by a \Sp{module} we always mean a finite module whose basis is also a basis of the field \(\Omega\).

1. As is well known, the two systems \(((\alpha_\iota))\) and \(((\beta_\iota))\) form bases of one and the same module \(\mathfrak{a}\) if and only if they are related by \(n\) equations of the form
\[\alpha_r = \sum c_{r,\iota}\beta_\iota,\]
\NFolio{D82}{33}where the coefficients \(c_{r,s}\) are rational integers and their determinant satisfies
\[\sum\pm c_{1,1}c_{2,2} \ldots c_{n,n} = \pm 1\]
(Z. § 165, p. 489). Since (by \Go{en-D82-s8}{§ 8}, (13)) the corresponding complementary bases \(((\alpha_\iota'))\) and \(((\beta_\iota'))\) are related by the equations
\[\beta_s' = \sum c_{\iota,s}\alpha_\iota',\]
they too form bases of one and the same module, which is therefore completely determined by the module \(\mathfrak{a}\) alone and is entirely independent of the choice of basis \(((\alpha_\iota))\) or \(((\beta_\iota))\); this module is to be called the \Sp{complement} of \(\mathfrak{a}\) and will always be denoted by \(\mathfrak{a}'\). Further, since conversely (by \Go{en-D82-s8}{§ 8}, 5) \(((\alpha_\iota))\) is the complementary basis of \(((\alpha_\iota'))\), it follows that the module \(\mathfrak{a}\) is the complement of the module \(\mathfrak{a}'\), which we express by the equation
\[(\mathfrak{a}')' = \mathfrak{a}.\tag{1}\]

2. If \(\mathfrak{a}\) is divisible by \(\mathfrak{b}\), then \(\mathfrak{b}'\) is divisible by \(\mathfrak{a}'\), and at the same time \((\mathfrak{b}, \mathfrak{a}) = (\mathfrak{a}', \mathfrak{b}')\).

For the bases \(((\alpha_\iota))\) and \(((\beta_\iota))\) of the two modules \(\mathfrak{a}\) and \(\mathfrak{b}\) are related by \(2n\) equations of the form
\[\alpha_r = \sum c_{r,\iota}\beta_\iota, \quad \beta_s' = \sum c_{\iota,s}\alpha_\iota',\]
where the coefficients \(c_{r,s}\) are rational integers, and the absolute value of the determinant formed from them is, by a familiar theorem (Z. § 165, p. 493), both \(= (\mathfrak{b}, \mathfrak{a})\) and \(= (\mathfrak{a}', \mathfrak{b}')\).

3. If \(\mathfrak{a}\), \(\mathfrak{b}\) are any two modules, then
\[(\mathfrak{a} + \mathfrak{b})' = \mathfrak{a}' - \mathfrak{b}'; \quad (\mathfrak{a} - \mathfrak{b})' = \mathfrak{a}' + \mathfrak{b}'. \tag{2}\]

For since \(\mathfrak{a}\) and \(\mathfrak{b}\) are divisible by \(\mathfrak{a} + \mathfrak{b}\), in turn (by 2) \((\mathfrak{a} + \mathfrak{b})'\) is divisible by \(\mathfrak{a}'\) and \(\mathfrak{b}'\), and so also by \(\mathfrak{a}' - \mathfrak{b}'\). Conversely, since \(\mathfrak{a}' - \mathfrak{b}'\) is divisible by \(\mathfrak{a}'\) and \(\mathfrak{b}'\), the modules \(\mathfrak{a}\) and \(\mathfrak{b}\), and hence \(\mathfrak{a} + \mathfrak{b}\) as well, are divisible (by 2) by \((\mathfrak{a}' - \mathfrak{b}')'\), from which it follows in turn (by 2 and (1)) that \(\mathfrak{a}' - \mathfrak{b}'\) is divisible by \((\mathfrak{a} + \mathfrak{b})'\). But from this \NFolio{D82}{34}mutual divisibility of the two modules \((\mathfrak{a} + \mathfrak{b})'\) and \(\mathfrak{a}' - \mathfrak{b}'\) it follows that they are identical; the second theorem in (2) is identical with the first, as is easy to see if we replace \(\mathfrak{a}\), \(\mathfrak{b}\) by \(\mathfrak{a}'\), \(\mathfrak{b}'\), respectively, and use theorem (1).

4. If \(\mathfrak{a}\), \(\mathfrak{b}\) are any two modules, then
\[(\mathfrak{b}, \mathfrak{a}) = (\mathfrak{a}', \mathfrak{b}').\tag{3}\]
For by general theorems (Z. § 165, p. 484)
\[(\mathfrak{b}, \mathfrak{a}) = (\mathfrak{a} + \mathfrak{b}, \mathfrak{a}); \quad (\mathfrak{a}', \mathfrak{b}') = (\mathfrak{a}', \mathfrak{a}' - \mathfrak{b}'),\]
and since \(\mathfrak{a}\) is divisible by \(\mathfrak{a} + \mathfrak{b}\), it follows from Theorems 2 and 3 that
\[(\mathfrak{a} + \mathfrak{b}, \mathfrak{a}) = (\mathfrak{a}', (\mathfrak{a} + \mathfrak{b})') = (\mathfrak{a}', \mathfrak{a}' - \mathfrak{b}'),\]
which was to be proved.

5. If \(\eta\) is a nonzero number of the field \(\Omega\), then
\[(\mathfrak{a}\eta)' = \mathfrak{a}'\eta^{-1}. \tag{4}\]
This follows at once from Theorem 9 in \Go{en-D82-s8}{§ 8}.

6. By using the complementary modules, we can reduce each of the two operations of multiplication and division of modules to the other:
\[(\mathfrak{a}\mathfrak{b})' = \frac{\mathfrak{b}'}{\mathfrak{a}} = \frac{\mathfrak{a}'}{\mathfrak{b}}; \quad \mathfrak{a}\mathfrak{b} = \left(\frac{\mathfrak{b}'}{\mathfrak{a}}\right)' = \left(\frac{\mathfrak{a}'}{\mathfrak{b}}\right)'. \tag{5}\]

For if \(((\alpha_\iota))\) denotes a basis of \(\mathfrak{a}\), then the product \(\mathfrak{a}\mathfrak{b}\) is (by \Go{en-D82-s7}{§ 7}, (6)) the greatest common divisor of the modules
\[\mathfrak{b}\alpha_1, \mathfrak{b}\alpha_2 \ldots \mathfrak{b}\alpha_n,\]
and it follows (from 3) that the complement \((\mathfrak{a}\mathfrak{b})'\) is the least common multiple of the complements
\[(\mathfrak{b}\alpha_1)', \quad (\mathfrak{b}\alpha_2)' \ldots (\mathfrak{b}\alpha_n)';\]
since these (by 5) are identical with
\[\mathfrak{b}'\alpha_1^{-1}, \quad \mathfrak{b}'\alpha_2^{-1} \ldots \mathfrak{b}'\alpha_n^{-1},\]
it follows (by \Go{en-D82-s7}{§ 7}, (7)) that \((\mathfrak{a}\mathfrak{b})'\) is also the quotient \NFolio{D82}{35}\(\mathfrak{b}' : \mathfrak{a}\). This completes the proof of our theorem; but the reader may welcome it if we add the following proof based on calculation.

If \(((\beta_\iota))\) is a basis of \(\mathfrak{b}\), then the \(n^2\) products \(\alpha_r\beta_s\) form a basis of the product \(\mathfrak{a}\mathfrak{b}\) that can be reduced, by general theorems (Z. § 165), to an irreducible basis \(((\gamma_\iota))\); there are then \(n^2\) equations of the form
\[\alpha_r\beta_s = \sum p_\iota^{r,s}\gamma_\iota\tag{6}\]
and conversely \(n\) equations of the form
\[\gamma_m = \sum q_m^{\iota,\iota'}\alpha_\iota\beta_{\iota'}, \tag{7}\]
where all the coefficients \(p_m^{r,s}\) and \(q_m^{r,s}\) are rational integers; if in (7) we substitute for the products \(\alpha_\iota\beta_{\iota'}\) their expressions given by (6), it follows from the irreducibility of the basis \(((\gamma_\iota))\) that the sum satisfies
\[\sum p_h^{\iota,\iota'}q_m^{\iota,\iota'} = (h, m), \tag{8}\]
that is, that it is \(= 1\) or \(= 0\) according as \(h\), \(m\) are equal or unequal. Now the bases \(((\alpha_r\beta_\iota))\) and \(((\gamma_\iota))\) of the modules \(\mathfrak{b}\alpha_r\) and \(\mathfrak{a}\mathfrak{b}\) are connected by the \(n\) linear relations (6) in which \(r\) has one and the same value, so (by Theorems 9 and 10 in \Go{en-D82-s8}{§ 8}) passing to the complements \(\mathfrak{b}'\alpha_r^{-1}\) and \((\mathfrak{a}\mathfrak{b})'\) gives the equations\Fn{This follows still more simply from the observation that \(p_m^{r,s} = S(\alpha_r\beta_s\gamma_m')\).}
\[\alpha_r\gamma_m' = \sum p_m^{r,\iota}\beta_\iota'; \tag{9}\]
hence the product \(\mathfrak{a}(\mathfrak{a}\mathfrak{b})'\) is divisible by \(\mathfrak{b}'\), and so \((\mathfrak{a}\mathfrak{b})'\) is divisible by the quotient \(\mathfrak{b}' : \mathfrak{a}\). Conversely, if \(\eta\) denotes any number of this quotient, so that \(\mathfrak{a}\eta\) is divisible by \(\mathfrak{b}'\), there are \(n\) equations of the form
\[\eta\alpha_r = \sum c^{r,\iota}\beta_\iota', \tag{10}\]
where the coefficients \(c^{r,s}\) are rational integers as well; if we further set \NFolio{D82}{36}\[e_m = S(\eta\gamma_m), \text{ so } \eta = \sum e_\iota\gamma_\iota', \tag{11}\]
then by (9) we have the equation
\[\eta\alpha_r = \sum e_\iota\alpha_r\gamma_\iota' = \sum e_\iota p_\iota^{r,\iota'}\beta_{\iota'}';\]
comparing this with (10) gives
\[c^{r,s} = \sum e_\iota p_\iota^{r,s};\]
if we now multiply by \(q_m^{r,s}\) and sum over all values of \(r\), \(s\), we get, by (8),
\[e_m = \sum c^{\iota,\iota'}q_m^{\iota,\iota'};\]
thus the numbers \(e_m\) are \Sp{integers} as well, so by (11) \(\eta\) is contained in \((\mathfrak{a}\mathfrak{b})'\). Thus the quotient \(\mathfrak{b}' : \mathfrak{a}\) is divisible by \((\mathfrak{a}\mathfrak{b})'\), and from this mutual divisibility of the two modules it follows that they are identical, which was to be proved.

7. Any two complementary modules \(\mathfrak{a}\), \(\mathfrak{a}'\) have the same order.

For if in the preceding theorem we set \(\mathfrak{b} = \mathfrak{a}'\), so that \(\mathfrak{b}' = \mathfrak{a}\), it follows that
\[(\mathfrak{a}\mathfrak{a}')' = \mathfrak{a}^0 = (\mathfrak{a}')^0. \tag{12}\]

8. If \(\theta\) is an \Sp{integer} and in fact a root of an \Sp{irreducible} equation \(F(\theta) = 0\) of degree \(n\), so that \(\theta^* = F'(\theta)\) is nonzero, then the module
\[\mathfrak{n} = [1, \theta, \theta^2 \ldots \theta^{n-1}]\tag{13}\]
is obviously an order, and we will call such orders \Sp{regular} orders. Passing to the complement gives
\[\theta^*\mathfrak{n}' = [\eta_0, \eta_1 \ldots \eta_{n-1}],\]
where the numbers \(\eta_0\), \(\eta_1 \ldots \eta_{n-1}\) are defined by equations (19) in \Go{en-D82-s8}{§ 8}; now since in our case, where \(\theta\) is an integer, the coefficients \(1\), \(a_1\), \(a_2 \ldots a_n\) of the function \(F(t)\) are rational \Sp{integers}, the numbers \(\eta_0\), \(\eta_1 \ldots \eta_{n-1}\) obviously also form a basis of \(\mathfrak{n}\), and consequently
\[\theta^*\mathfrak{n}' = \mathfrak{n}. \tag{14}\]
\NFolio{D82}{37}Multiplying by \(\mathfrak{o}\), we find by theorem (8) in \Go{en-D82-s7}{§ 7} that
\[\theta^*\mathfrak{o}\mathfrak{n}' = \mathfrak{o},\]
and from this (by Theorem 5 above) we have
\[(\mathfrak{o}\mathfrak{n}')' = \theta^*\mathfrak{o}'.\]
If we again denote by \(\mathfrak{k}\) the \Sp{conductor} of the order \(\mathfrak{n}\) (\Go{en-D82-s7}{§ 7}, (9)), then (by Theorem 6 above)
\[\mathfrak{k} = \frac{\mathfrak{n}}{\mathfrak{o}} = (\mathfrak{o}\mathfrak{n}')',\]
and hence
\[\mathfrak{k} = \theta^*\mathfrak{o}'. \tag{15}\]
Further, if \(k\) again denotes the \Sp{index} of the number \(\theta\) (\Go{en-D82-s2}{§ 2}), then by (14), (15), and earlier theorems
\[k = (\mathfrak{o}, \mathfrak{n}) = (\mathfrak{n}', \mathfrak{o}') = (\theta^*\mathfrak{n}', \theta^*\mathfrak{o}') = (\mathfrak{n}, \mathfrak{k}),\]
and since \(\mathfrak{k}\) is divisible by \(\mathfrak{n}\), and \(\mathfrak{n}\) in turn by \(\mathfrak{o}\), it follows that
\[(\mathfrak{o}, \mathfrak{k}) = (\mathfrak{o}, \mathfrak{n})(\mathfrak{n}, \mathfrak{k}),\]
and hence
\[N(\mathfrak{k}) = k^2. \tag{16}\]
Finally, since every number in \(\mathfrak{o}\) is turned into a number of the order \(\mathfrak{n}\) by multiplying by \(k\) (Z. § 165, p. 485), the principal ideal \(\mathfrak{o}k\) is divisible by \(\mathfrak{n}\), and hence also by the conductor \(\mathfrak{k}\) (\Go{en-D82-s7}{§ 7}); thus there is one and only one \Sp{ideal} \(\mathfrak{k}_1\) satisfying the condition
\[\mathfrak{o}k = \mathfrak{k}\mathfrak{k}_1,\tag{17}\]
from which it follows that
\[N(\mathfrak{k}_1) = k^{n-2}. \tag{18}\]

\Head{\SecMark{D82-s10}{§ 10}§. 10.}
If we denote a basis of \(\mathfrak{o}\) by \(((\omega_\iota))\) and the corresponding basis of the complement \(\mathfrak{o}'\) by \(((\omega_\iota'))\), then the \(n\) equations
\[\omega_r = \sum S(\omega_r\omega_\iota)\omega_\iota' \tag{1}\]
hold, \NFolio{D82}{38}and since the traces of the integers \(\omega_r\omega_s\) are themselves integers, \(\mathfrak{o}\) is \Sp{divisible by} \(\mathfrak{o}'\); since, further, the fundamental number is
\[D = \begin{vmatrix} S(\omega_1\omega_1) & \ldots & S(\omega_1\omega_n) \\ \hdotsfor{3} \\ S(\omega_n\omega_1) & \ldots & S(\omega_n\omega_n) \end{vmatrix},\tag{2}\]
it follows (Z. § 165, p. 493) that its absolute value is
\[(D) = (\mathfrak{o}', \mathfrak{o}),\tag{3}\]
and at the same time it is clear that the module \(D\mathfrak{o}'\) is \Sp{divisible by} \(\mathfrak{o}\). The complement \(\mathfrak{o}'\) has (by \Go{en-D82-s9}{§ 9}, 7) the same order \(\mathfrak{o}\) as \(\mathfrak{o}\) itself; hence \(\mathfrak{o}\mathfrak{o}' = \mathfrak{o}'\), and so also \(\mathfrak{o}(D\mathfrak{o}') = D\mathfrak{o}'\), and consequently the module \(D\mathfrak{o}'\) is an \Sp{ideal}. Since, further, as remarked above, \(\mathfrak{o}\) is divisible by \(\mathfrak{o}'\), the principal ideal \(D\mathfrak{o}\) is also divisible by the ideal \(D\mathfrak{o}'\), and consequently there is one and only one \Sp{ideal} \(\mathfrak{d}\) satisfying the condition
\[D\mathfrak{o} = \mathfrak{d}(D\mathfrak{o}'), \quad \mathfrak{o} = \mathfrak{d}\mathfrak{o}';\tag{4}\]
we shall call this ideal \(\mathfrak{d}\) the \Sp{fundamental ideal of the field} \(\Omega\). From (3) and a well-known theorem of ideal theory (Z. \Go{en-V79-s173}{§ 173}, 7) it now follows that
\[(D) = (D\mathfrak{o}', D\mathfrak{o}) = (D\mathfrak{o}', \mathfrak{d}D\mathfrak{o}') = (\mathfrak{o}, \mathfrak{d}),\]
so we have the fundamental theorem
\[N(\mathfrak{d}) = (D):\tag{5}\]
\Sp{the fundamental number of a field, taken in absolute value, is always the norm of its fundamental ideal}.

If we now consider the determinant formed from the conjugate numbers \(\omega_r^{(s)}\),
\[\sum\pm \omega_1^{(1)}\omega_2^{(2)} \ldots \omega_n^{(n)} = \sqrt{D}, \tag{6}\]
then \(\omega_r'\sqrt{D}\) is (by \Go{en-D82-s8}{§ 8}, 8) the coefficient of the element \(\omega_r\), and hence an \Sp{integer}, since all these coefficients are formed by addition, subtraction, and multiplication from the elements \(\omega_r^{(s)}\), which in our case are algebraic integers. From this it follows further that all the products \(D\omega_r'\omega_s'\) of two such numbers \(\omega_r'\sqrt{D}\) and \NFolio{D82}{39}\(\omega_s'\sqrt{D}\) are themselves integers and so are contained in \(\mathfrak{o}\); but these products form a (reducible) basis of the module
\[D\mathfrak{o}'\mathfrak{o}' = \mathfrak{d}_1, \tag{7}\]
which is therefore \Sp{divisible by} \(\mathfrak{o}\). Since, further, as already remarked, \(\mathfrak{o}\mathfrak{o}' = \mathfrak{o}'\), it follows that \(\mathfrak{o}\mathfrak{d}_1 = \mathfrak{d}_1\), so \(\mathfrak{d}_1\) is an \Sp{ideal}. Now if we multiply equation (4) by \(\mathfrak{o}'\), it follows that
\[D\mathfrak{o}' = \mathfrak{d}\mathfrak{d}_1, \tag{8}\]
and so also
\[D\mathfrak{o} = \mathfrak{d}^2\mathfrak{d}_1. \tag{9}\]
\Sp{The fundamental number} \(D\) \Sp{is therefore always divisible by the square of the fundamental ideal} \(\mathfrak{d}\), \Sp{and at the same time}
\[N(\mathfrak{d}_1) = (D)^{n-2}. \tag{10}\]

Now that theorem (5) has reduced the problem of finding the fundamental number of a field to that of finding its fundamental ideal, it is clear how important it is to investigate precisely the constitution of the latter, that is, how it is composed of prime ideals. For this investigation, which we shall carry out in the following sections, we need to consider \Sp{regular orders}, and the results found at the end of the preceding section also give us the most natural reason to do so. In fact, if we keep the same notation and multiply equation (15) there by \(\mathfrak{d}\), equation (4) above gives the important \Sp{theorem}:
\[\mathfrak{o}\theta^* = \mathfrak{d}\mathfrak{k}. \tag{11}\]
Taking the norm gives us once again the result we already know (from \Go{en-D82-s2}{§ 2}, (4)),
\[N(\theta^*) = \pm Dk^2, \tag{12}\]
where \(k\) again denotes the index of the number \(\theta\); since, further, \(\mathfrak{o}k = \mathfrak{k}\mathfrak{k}_1\), it follows by (9) that
\[\mathfrak{o}N(\theta^*) = \mathfrak{d}^2\mathfrak{d}_1\mathfrak{k}^2\mathfrak{k}_1^2,\]
\NFolio{D82}{40}and so by (11) that
\[\mathfrak{o}N(\theta^*) = \theta^*\theta^* . \mathfrak{d}_1\mathfrak{k}_1^2. \tag{13}\]
Hence \(N(\theta^*)\) is always divisible by the \Sp{square} of \(\theta^*\), a theorem that can also be deduced easily and directly from the definition of \(\theta^*\).

But these last remarks are of very minor importance compared with the extremely important theorem contained in equation (11). The fundamental ideal \(\mathfrak{d}\) is thus a fixed common divisor of all the numbers \(\theta^*\) corresponding to all the integers \(\theta\), while the other factor \(\mathfrak{k}\) depends on \(\theta\): it is the conductor of the regular order \(\mathfrak{n}\) generated by \(\theta\); consequently, when two numbers \(\theta\) generate the same order \(\mathfrak{n}\), the two corresponding numbers \(\theta^*\) are associated, that is, their quotient is a unit. If \(\mathfrak{o}\) is itself a regular order, as happens, for example, in every quadratic field and also in every field that arises from an equation of the form \(\theta^m = 1\), this theorem alone is enough to determine the constitution of the fundamental ideal \(\mathfrak{d}\) and of the fundamental number \(D\), since then \(\mathfrak{o}\theta^* = \mathfrak{d}\). But these cases are after all only exceptions among the infinite variety of fields, so to reach our goal we need to investigate regular orders carefully. In the earlier paper (G. \Go{en-A78-s5}{§ 5}) we showed that there are fields in which the \Sp{indices} \(k\) of all numbers \(\theta\) are divisible by one and the same prime number \(p\); we shall now show, by contrast, that the \Sp{conductors} \(\mathfrak{k}\) of the corresponding regular orders \(\mathfrak{n}\) are \Sp{never} all divisible by one and the same prime ideal \(\mathfrak{p}\). From this it follows by (11) that the fundamental ideal \(\mathfrak{d}\) is the \Sp{greatest} common divisor of all principal ideals of the form \(\mathfrak{o}\theta^*\).

\Head{\SecMark{D82-s11}{§ 11}§. 11.}
To prove this we use the theory of higher congruences, and to leave no gaps, we begin, at the risk of repeating what is already known, with a few remarks on how congruences between numbers are related to congruences between functions. \NFolio{D82}{41}Here we are concerned only with polynomials in one variable \(t\) whose coefficients are rational integers.

Let \(\mathfrak{p}\) be a \Sp{fixed} prime ideal in the field \(\Omega\), and let \(p\) be the positive rational prime divisible by \(\mathfrak{p}\). Now if \(\theta\) is any integer of the field and \(F(t)\) again denotes the corresponding polynomial of the \(n\)th degree (\Go{en-D82-s1}{§ 1}), we can decompose this polynomial modulo \(p\) into prime functions \(P(t)\), whose leading coefficients we always take to be \(= 1\) (C. § 6); from this decomposition
\[F(t) \equiv \prod P(t) \Mod{p}\tag{1}\]
it follows, since \(F(\theta) = 0\), that we have the congruence between numbers
\[\prod P(\theta) \equiv 0 \Mod{p}. \tag{2}\]
Hence one of the factors, which we shall denote by \(P(\theta)\), must be divisible by the prime ideal \(\mathfrak{p}\) dividing \(p\), so that
\[P(\theta) \equiv 0 \Mod{\mathfrak{p}}. \tag{3}\]
Since an arbitrary polynomial \(\psi(t)\) is either divisible by \(P(t)\) or relatively prime to \(P(t)\) \(\Mod{p}\), and since in the latter case a congruence of the form
\[\psi(t)\psi_1(t) + P(t)\psi_2(t) \equiv 1 \Mod{p}\tag{4}\]
holds (C. § 4), it is clear that the congruence between numbers
\[\psi(\theta) \equiv 0 \Mod{\mathfrak{p}}\tag{5}\]
is entirely equivalent to the congruence between functions
\[\psi(t) \equiv 0 \Modd{p, P(t)}\tag{5'}\]
(C. § 7). It follows, on the one hand, that the prime function \(P(t)\), whose \Sp{degree} we shall denote by \(f\), is completely \Sp{determined} \(\Mod{p}\) by the number \(\theta\) for which congruence (3) is to hold. It would also be easy to see—though this is of no further interest here—that the same prime function \(P(t)\) corresponds to all and only those numbers that are congruent to one of the \(f\) incongruent numbers
\[\theta, \quad \theta^p, \quad \theta^{p^2} \ldots \theta^{p^{f-1}}\]
\NFolio{D82}{42}modulo \(\mathfrak{p}\), and that \(f\) is a \Sp{divisor} of the degree of the prime ideal \(\mathfrak{p}\). On the other hand, it follows from the equivalence of (5) and (5') that two integers of the form \(\psi_1(\theta)\), \(\psi_2(\theta)\) are congruent modulo \(\mathfrak{p}\) if and only if the polynomials \(\psi_1(t)\), \(\psi_2(t)\) are congruent with respect to the double modulus \(p\), \(P(t)\); and since \(p^f\) is the exact number of incongruent polynomials \(\psi(t)\) with respect to this double modulus (C. § 8), \(p^f\) is also the total number of incongruent numbers of the form \(\psi(\theta)\) modulo \(\mathfrak{p}\).

If, then, the number \(\theta\) is a root of an \Sp{irreducible} equation of the \(n\)th degree \(F(\theta) = 0\), so that the corresponding number \(\theta^* = F'(\theta)\) is nonzero, then, once again writing the regular order generated by \(\theta\) as
\[[1, \quad \theta, \quad \theta^2 \ldots \theta^{n-1}] = \mathfrak{n},\tag{6}\]
we have
\[(\mathfrak{n}, \mathfrak{p}) = p^f. \tag{7}\]
Under this assumption, if for brevity we put
\[P(\theta) = \varrho\tag{8}\]
and denote the \Sp{conductor} of the order \(\mathfrak{n}\) by \(\mathfrak{k}\), the following important theorem holds:

\Sp{The necessary and sufficient conditions for} \(\mathfrak{k}\) \Sp{not to be divisible by} \(\mathfrak{p}\) \Sp{are, first, that} \(f\) \Sp{be also the degree of} \(\mathfrak{p}\), \Sp{so that}
\[N(\mathfrak{p}) = p^f, \tag{9}\]
\Sp{and, second, that} \(\mathfrak{p}\) \Sp{be the greatest common divisor of} \(\mathfrak{o}p\) \Sp{and} \(\mathfrak{o}\varrho\).

Indeed, \Sp{if} \(\mathfrak{k}\) \Sp{is not divisible by} \(\mathfrak{p}\), then \(\mathfrak{o}\) is the greatest common divisor of these two ideals and consequently also of \(\mathfrak{n}\) and \(\mathfrak{p}\), since \(\mathfrak{k}\) is divisible by \(\mathfrak{n}\) and \(\mathfrak{n}\) by \(\mathfrak{o}\); from this, by a theorem we have already used many times (Z. § 165, p. 484), it follows that
\[(\mathfrak{n}, \mathfrak{p}) = (\mathfrak{o}, \mathfrak{p}) = N(\mathfrak{p}),\]
\NFolio{D82}{43}which by (7) gives equation (9), as required. Further, it is clear that the greatest common divisor \(\mathfrak{e}\) of the ideals \(\mathfrak{o}p\), \(\mathfrak{o}\varrho\) is in any case divisible by \(\mathfrak{p}\), since by (3) and (8) \(\varrho\) is also divisible by \(\mathfrak{p}\); that \(\mathfrak{e} = \mathfrak{p}\) really does hold can be seen as follows. Since \(\mathfrak{k}\mathfrak{p}\) is not divisible by \(\mathfrak{p}^2\), there is in \(\mathfrak{k}\mathfrak{p}\) a number not divisible by \(\mathfrak{p}^2\), which is certainly of the form \(\psi(\theta)\), since \(\mathfrak{k}\mathfrak{p}\) is divisible by \(\mathfrak{k}\) and thus also by \(\mathfrak{n}\); now since \(\psi(\theta)\) is divisible by \(\mathfrak{k}\mathfrak{p}\), and hence by \(\mathfrak{p}\) as well, we have, by (5'),
\[\psi(t) \equiv P(t)\psi_1(t) \Mod{p},\]
and hence
\[\psi(\theta) \equiv \varrho\psi_1(\theta) \Mod{p},\]
which shows that the numbers \(p\), \(\varrho\) cannot both be divisible by \(\mathfrak{p}^2\), since \(\psi(\theta)\) is not divisible by \(\mathfrak{p}^2\); so \(\mathfrak{e}\) cannot be divisible by \(\mathfrak{p}^2\) either. Further, if \(\mathfrak{q}\) is any prime ideal different from \(\mathfrak{p}\) that divides \(p\), then, since the ideal \(\mathfrak{k}\mathfrak{q}\) is not divisible by \(\mathfrak{p}\), it contains a number not divisible by \(\mathfrak{p}\), again of the form \(\psi(\theta)\) because \(\mathfrak{k}\mathfrak{q}\) is divisible by \(\mathfrak{k}\), hence also by \(\mathfrak{n}\). Since \(\psi(\theta)\) is not divisible by \(\mathfrak{p}\), so that \(\psi(t)\) is not divisible by \(P(t)\) \(\Mod{p}\), congruence (4) holds; and since \(p\) and the number \(\psi(\theta)\) in \(\mathfrak{k}\mathfrak{q}\) are divisible by \(\mathfrak{q}\), it gives the congruence
\[\varrho\psi_2(\theta) \equiv 1 \Mod{\mathfrak{q}}.\]
Hence \(\varrho\) cannot be divisible by \(\mathfrak{q}\), and so \(\mathfrak{e}\) cannot be divisible by \(\mathfrak{p}\mathfrak{q}\). Since this ideal divides \(p\), it clearly follows from all this that \(\mathfrak{e} = \mathfrak{p}\), which proves the first part of our theorem.

We now turn to the far more difficult second part: \Sp{if, first, the degree} \(f\) \Sp{of the prime function} \(P(t)\) \Sp{is also the degree of the prime ideal} \(\mathfrak{p}\), \Sp{and if, second,} \(\mathfrak{p}\) \Sp{is the greatest common divisor of} \(\mathfrak{o}p\) \Sp{and} \(\mathfrak{o}\varrho\), then we have to show that \(\mathfrak{k}\) is not divisible by \(\mathfrak{p}\). Let \(\mathfrak{p}^e\) be \Sp{the highest power of} \(\mathfrak{p}\) \Sp{dividing} \(p\), and put
\[\mathfrak{o}p = \mathfrak{a}\mathfrak{p}^e, \tag{10}\]
\NFolio{D82}{44}where \(\mathfrak{a}\) denotes an ideal not divisible by \(\mathfrak{p}\). We want first to prove by our \Sp{second} assumption that the congruence between numbers
\[\psi(\theta) \equiv 0 \Mod{\mathfrak{p}^e}\tag{11}\]
is entirely equivalent to the congruence between functions
\[\psi(t) \equiv 0 \Modd{p, P(t)^e}.\tag{11'}\]
In fact, it is immediately clear that (11) follows from (11'); but if (11') does \Sp{not} hold, then the greatest common divisor of \(\psi(t)\) and \(P(t)^e\) modulo \(p\) is of the form \(P(t)^r\), where \(r < e\), and, as we know (C. § 4), a congruence of the form
\[\psi(t)\psi_1(t) + P(t)^e\psi_2(t) \equiv P(t)^r \Mod{p}\]
holds, from which it follows that
\[\psi(\theta)\psi_1(\theta) \equiv \varrho^r \Mod{\mathfrak{p}^e}.\]
In the case \(e = 1\) (which has really already been settled above in (5) and (5')), we must have \(r = 0\), and consequently (11) \Sp{cannot} hold either. But if \(e > 1\), so that \(p\) is divisible by \(\mathfrak{p}^2\), then by our second assumption \(\varrho\) is not divisible by \(\mathfrak{p}^2\), so \(\mathfrak{p}^r\) is the highest power of \(\mathfrak{p}\) dividing \(\varrho^r\), and \(\varrho^r\) is therefore not divisible by \(\mathfrak{p}^e\). Consequently, congruence (11) \Sp{cannot} hold in this case either, which was to be shown. From this equivalence between (11) and (11') it follows immediately that the number of incongruent numbers of the form \(\psi(\theta)\) modulo \(\mathfrak{p}^e\) is also the number of incongruent polynomials \(\psi(t)\) with respect to the double modulus \(p\), \(P(t)^e\), so (C. § 8)
\[(\mathfrak{n}, \mathfrak{p}^e) = p^{ef}.\]
Combining this with our \Sp{first} assumption (9) gives
\[(\mathfrak{n}, \mathfrak{p}^e) = N(\mathfrak{p}^e) = (\mathfrak{o}, \mathfrak{p}^e), \tag{12}\]
from which we conclude that \(\mathfrak{o}\) is the greatest common divisor of \(\mathfrak{n}\) and \(\mathfrak{p}^e\), and that \Sp{all} number classes modulo \(\mathfrak{p}^e\) can also be represented by numbers of the order \(\mathfrak{n}\); if, therefore, \(\omega\) is an \NFolio{D82}{45}arbitrary number in \(\mathfrak{o}\), there is always a number \(\nu\) in \(\mathfrak{n}\) satisfying the condition
\[\omega \equiv \nu \Mod{\mathfrak{p}^e}.\tag{13}\]
We now replace congruence (1) by the following congruence
\[F(t) \equiv A(t)P(t)^m \Mod{p}, \tag{14}\]
where \(A(t)\) is not divisible by \(P(t)\) modulo \(p\), so that \(m \geqq 1\); then by (5) and (5') the number
\[\alpha = A(\theta)\tag{15}\]
in \(\mathfrak{n}\) is \Sp{not} divisible by \(\mathfrak{p}\). Since, further, \(F(\theta) = 0\), so that
\[\alpha\varrho^m \equiv 0 \Mod{\mathfrak{a}\mathfrak{p}^e}, \tag{16}\]
it follows that
\[\alpha \equiv 0 \Mod{\mathfrak{a}}, \tag{17}\]
since by our \Sp{second} assumption \(\varrho\) is relatively prime to \(\mathfrak{a}\). Multiplying congruence (13) by \(\alpha\) thus gives
\[\omega\alpha \equiv \nu\alpha \Mod{p},\]
and hence
\[\omega\alpha = \nu\alpha + p\omega_1,\]
where \(\omega_1\) is an integer; but since \(\nu\) and \(\alpha\), and with them \(\nu\alpha\), are contained in the order \(\mathfrak{n}\), it follows that
\[\omega\alpha \equiv p\omega_1 \Mod{\mathfrak{n}}. \tag{18}\]
In this way, starting with an \Sp{arbitrarily} chosen integer \(\omega\), we can form a chain of integers \(\omega\), \(\omega_1\), \(\omega_2 \ldots\) by setting \(\alpha\omega_r \equiv p\omega_{r+1} \Mod{\mathfrak{n}}\) at each step. Now since any congruence with respect to the module \(\mathfrak{n}\) may be multiplied by any number in \(\mathfrak{n}\), and therefore by \(p\) and \(\alpha\), because \(\mathfrak{n}\) is an \Sp{order}, it follows in general that
\[\omega\alpha^r \equiv \omega_r p^r \Mod{\mathfrak{n}}.\tag{19}\]
Now since \(\theta\) is a root of an \Sp{irreducible} equation of the \(n\)th \NFolio{D82}{46}degree, its \Sp{index} \(k\) cannot vanish, and consequently we can write
\[k = (\mathfrak{o}, \mathfrak{n}) = hp^s,\tag{20}\]
where \(h\) denotes a rational integer not divisible by \(p\); if, therefore, we put
\[\varkappa = h\alpha^s, \tag{21}\]
then \(\varkappa\) is \Sp{not} divisible by \(\mathfrak{p}\), and since the principal ideal \(\mathfrak{o}k\) is divisible by \(\mathfrak{n}\), it follows from (19) and (20) that
\[\omega\varkappa \equiv k\omega_s \equiv 0 \Mod{\mathfrak{n}}. \tag{22}\]
Thus \Sp{every} integer \(\omega\) is turned into a number of the order \(\mathfrak{n}\) when multiplied by \(\varkappa\); that is, the ideal \(\mathfrak{o}\varkappa\), which is not divisible by \(\mathfrak{p}\), is divisible by \(\mathfrak{n}\). Now the conductor \(\mathfrak{k}\) of an order \(\mathfrak{n}\) divides every ideal divisible by \(\mathfrak{n}\) (\Go{en-D82-s7}{§ 7}), so \(\mathfrak{k}\) is \Sp{not divisible by} \(\mathfrak{p}\), which was to be proved.

\Head{\SecMark{D82-s12}{§ 12}§. 12.}
Now that we have established exactly the conditions under which the conductor of a regular order is not divisible by a given prime ideal, we want to prove that these conditions can always be met, that is, that the following theorem holds:

\Sp{If} \(\mathfrak{p}\) \Sp{is a given prime ideal, there is always a regular order} \(\mathfrak{n}\) \Sp{whose conductor} \(\mathfrak{k}\) \Sp{is not divisible by} \(\mathfrak{p}\).

Indeed, if \(p\) is the rational prime divisible by \(\mathfrak{p}\) and \(f\) is the degree of \(\mathfrak{p}\), so that
\[N(\mathfrak{p}) = p^f,\]
we choose (as in \Go{en-D82-s5}{§ 5}, 5, or in G. \Go{en-A78-s4}{§ 4}) any polynomial \(P(t)\) of \Sp{the same} degree \(f\) that is a prime function modulo \(p\), and first require the number \(\theta\) we are looking for, which is to generate the regular order \(\mathfrak{n}\), to satisfy the condition
\[P(\theta) \equiv 0 \Mod{\mathfrak{p}},\]
\NFolio{D82}{47}a congruence that, as we know, always has \(f\) roots. If \(p\) is divisible by \(\mathfrak{p}^2\), we require further of \(\theta\) that \(P(\theta)\) \Sp{not} be divisible by \(\mathfrak{p}^2\), which can also be arranged, since the derivative \(P'(t)\) is relatively prime to \(P(t)\) modulo \(p\) (G. \Go{en-A78-s4}{§ 4}). Further, if \(\mathfrak{q}\) is any prime ideal different from \(\mathfrak{p}\) that divides \(p\), then there certainly are numbers \(\mu\) for which \(P(\mu)\) is \Sp{not} divisible by \(\mathfrak{q}\); for if, say, the rational number \(P(0)\) is divisible by \(\mathfrak{q}\) and consequently also by \(p\), which happens only if \(P(t) \equiv t \Mod{p}\), then \(P(1)\) is not divisible by \(\mathfrak{q}\), so that at least one of the two numbers \(0\), \(1\) is such a number \(\mu\). If we now choose the number \(\theta\) to be congruent, with respect to each prime ideal \(\mathfrak{q}\), to a corresponding number \(\mu\) of this kind, then, since these conditions are known to be compatible with one another as well as with the earlier condition concerning \(\mathfrak{p}\) or \(\mathfrak{p}^2\), \(\mathfrak{p}\) will obviously be the greatest common divisor of \(p\) and \(P(\theta)\), and this remains true if we replace \(\theta\) by any other number of the same number class \(\Mod{p}\). The two characteristic conditions laid down in the theorem of the preceding section are then always met, so we need only show that in a number class of this kind, satisfying the conditions so far, we can always choose the number \(\theta\) so that the derived number \(\theta^*\) does not vanish, that is, so that \(\theta\) is a root of an \Sp{irreducible} equation of the \(n\)th degree and consequently generates an actual order \(\mathfrak{n}\), which is then bound to have the required property. This is easily done as follows. Since every field \(\Omega\) of the \(n\)th degree certainly contains numbers that satisfy an irreducible equation of the \(n\)th degree\Fn{This is either already part of the \Sp{definition} of \(\Omega\) (Z. pp. 464, 469), or is easily proved if this definition is replaced by another (second edition of the Zahlentheorie, pp. 425, 427).}, there are integers among them too, and let \(\omega\) be one of them; stipulating again (as in \Go{en-D82-s1}{§ 1}) that the permutation \(\varphi^{(1)}\) leaves all numbers unchanged, we have \NFolio{D82}{48}\[\omega^* = (\omega - \omega^{(2)})(\omega - \omega^{(3)}) \ldots (\omega - \omega^{(n)})\]
and likewise
\[\theta^* = (\theta - \theta^{(2)})(\theta - \theta^{(3)}) \ldots (\theta - \theta^{(n)}).\]
Now if \(\xi\) is a fixed number that satisfies all the conditions of congruence imposed above on the number \(\theta\), and if we put
\[\theta = \xi + px\omega,\]
where \(x\) denotes an arbitrary rational integer, then this number \(\theta\) satisfies the same conditions too. Since, further, \(\omega^*\) is nonzero, the same holds for the \((n-1)\) differences \(\omega - \omega^{(r)}\), where \(r\) runs through the values \(2\), \(3 \ldots n\), and consequently we can always choose the number \(x\) so that none of the differences
\[\theta - \theta^{(r)} = (\xi - \xi^{(r)}) + px(\omega - \omega^{(r)})\]
vanishes, so that their product \(\theta^*\) is nonzero as well, which was to be proved.

To forestall any misunderstandings, we will add the following remark to the proof of the theorem. When \Sp{one} prime ideal \(\mathfrak{p}\) is given, we can always construct, as we have just proved, a regular order whose conductor is not divisible by \(\mathfrak{p}\). But if \Sp{two} distinct prime ideals \(\mathfrak{p}\), \(\mathfrak{q}\) are given, it can already happen that \Sp{every} conductor of a regular order is divisible by at least one of the ideals \(\mathfrak{p}\), \(\mathfrak{q}\). A simple example is the cubic field \(\Omega\), considered in the earlier paper (G. \Go{en-A78-s5}{§ 5}), whose fundamental number is \(D = -503\)\Fn{That only a single cubic field, or rather three conjugate fields, belong to this fundamental number has to do with deeper laws that are to be the subject of another paper.}; there we showed that the index \(k\) of every integer \(\theta\) is an \Sp{even} number and that \(\mathfrak{o}(2) = \mathfrak{a}\mathfrak{b}\mathfrak{c}\), where \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) denote distinct prime ideals of the first degree; and this, together with the present general theory, is enough to justify our assertion. For if \(\theta\) is a fixed number and \(2^s\) is the highest power of \(2\) dividing \NFolio{D82}{49}its index \(k\), then \(s > 0\), and if we denote by \(\mathfrak{a}^a\), \(\mathfrak{b}^b\), \(\mathfrak{c}^c\) the highest powers of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) dividing the corresponding conductor \(\mathfrak{k}\), the exponents \(a\), \(b\), \(c\) are all \(\leqq s\), since \(k\) is always divisible by \(\mathfrak{k}\); since, further, \(N(\mathfrak{a}) = N(\mathfrak{b}) = N(\mathfrak{c}) = 2\), and \(N(\mathfrak{k}) = k^2\) (\Go{en-D82-s9}{§ 9}, (16)), \(2^{a+b+c}\) is the highest power of \(2\) dividing \(k^2\), and hence \(a + b + c = 2s\). So of the three exponents \(a\), \(b\), \(c\), since they are all \(\leqq s\), at most one can be \(= 0\); that is, \(\mathfrak{k}\) is divisible by at least two of the three ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) (and hence by at least one of the two ideals \(\mathfrak{a}\), \(\mathfrak{b}\)). Actual calculation confirms these theoretical predictions completely, and it is easy to find, for example, that \(\mathfrak{a}\mathfrak{c}\), \(\mathfrak{b}\mathfrak{c}\), \(\mathfrak{a}\mathfrak{b}\) are the conductors of the regular orders generated by the numbers denoted there by \(\alpha\), \(\beta\), \(\alpha + \beta\).

\Head{\SecMark{D82-s13}{§ 13}§. 13.}
In view of theorem (11) in \Go{en-D82-s10}{§ 10}, the theorem proved in the preceding section can be stated as follows:

\Sp{The fundamental ideal} \(\mathfrak{d}\) \Sp{is the greatest common divisor of all the numbers} \(\theta^* = F'(\theta)\) \Sp{corresponding to all the integers} \(\theta\) \Sp{of the field}.

We now use the results we have found to investigate the constitution of the fundamental ideal \(\mathfrak{d}\), that is, to find whether and how often a given prime ideal \(\mathfrak{p}\) occurs as a factor of \(\mathfrak{d}\). For this purpose we choose the integer \(\theta\) so that the conductor \(\mathfrak{k}\) of the regular order \(\mathfrak{n}\) it generates is not divisible by \(\mathfrak{p}\), and keep all the notation used in the last few sections. We now want to show that the two exponents \(e\) and \(m\) defined by equation (10) and congruence (14) in \Go{en-D82-s11}{§ 11} are \Sp{equal}. Indeed, since the number \(\alpha\) is not divisible by \(\mathfrak{p}\), it follows from congruence (16) there that
\[\varrho^m \equiv 0 \Mod{\mathfrak{p}^e},\]
and from this, \Sp{to begin with}, that \(m \geqq e\); this is immediately clear when \NFolio{D82}{50}\(e = 1\). But if \(e > 1\), so that \(p\) is divisible by \(\mathfrak{p}^2\), then, as we proved there, \(\varrho\) cannot be divisible by \(\mathfrak{p}^2\), so \(\mathfrak{p}^m\) is the highest power of \(\mathfrak{p}\) dividing \(\varrho^m\), from which our assertion follows. Conversely, since by congruence (17) there the number \(\alpha\) is divisible by the ideal \(\mathfrak{a}\), and since \(\varrho\) is divisible by \(\mathfrak{p}\), we can write, by equation (10) there,
\[\alpha\varrho^e = p\omega,\]
where \(\omega\) denotes an integer; multiplying by the number \(\varkappa = h\alpha^s\) defined by equation (21) there gives
\[h\alpha^{s+1}\varrho^e = p\varkappa\omega.\]
Now we showed there in (22) that \(\varkappa\omega\) is contained in \(\mathfrak{n}\) and so is a number of the form \(\psi(\theta)\); if we also replace \(\alpha\) and \(\varrho\) by their expressions \(A(\theta)\) and \(P(\theta)\), the preceding equation becomes
\[hA(\theta)^{s+1}P(\theta)^e = p\psi(\theta).\]
By the irreducibility of the equation \(F(\theta) = 0\), this gives an identity of the form
\[hA(t)^{s+1}P(t)^e = p\psi(t) + F(t)\psi_1(t),\]
and since \(m\) was defined by the congruence
\[F(t) \equiv A(t)P(t)^m \Mod{p},\]
we have
\[hA(t)^{s+1}P(t)^e \equiv A(t)\psi_1(t)P(t)^m \Mod{p},\]
or again
\[hA(t)^s P(t)^e \equiv \psi_1(t)P(t)^m \Mod{p}.\]
Now since the rational number \(h\) is not divisible by \(p\), and the polynomial \(A(t)\) is not divisible by the prime function \(P(t)\) \(\Mod{p}\), \(P(t)^e\) is the \Sp{highest} power of \(P(t)\) dividing the left-hand side. And since the right-hand side is divisible by \(P(t)^m\), by the \NFolio{D82}{51}fundamental theorem (C. § 6) of the theory of higher congruences we must have \(e \geqq m\). But we have already proved above that \(m \geqq e\), and so we have the result
\[m = e, \tag{1}\]
where \(e\) (by \Go{en-D82-s11}{§ 11}, (10)) denotes the exponent of the \Sp{highest} power of \(\mathfrak{p}\) dividing \(p\). Thus we have at the same time
\[F(t) \equiv A(t)P(t)^e \Mod{p}, \tag{2}\]
that is,
\[F(t) = A(t)P(t)^e - pM(t),\]
and we remark in passing that if \(e > 1\), the polynomial \(M(t)\) that occurs here \Sp{cannot} be divisible by \(P(t)\) modulo \(p\); for in this case \(P(\theta)\) is not divisible by \(\mathfrak{p}^2\) (by \Go{en-D82-s11}{§ 11}), and consequently \(\mathfrak{p}^e\) is the highest power of \(\mathfrak{p}\) dividing the left-hand side of the equation
\[A(\theta)P(\theta)^e = pM(\theta).\]
Since \(\mathfrak{p}^e\) also divides \(p\), \(M(\theta)\) cannot be divisible by \(\mathfrak{p}\), and our assertion follows. It is of interest for the investigation of the polynomial \(M(t)\) carried out in the earlier paper (G. \Go{en-A78-s3}{§ 3}).

Differentiating congruence (2) now gives, if for brevity we put
\[B(t) = P(t)A'(t) + eA(t)P'(t),\tag{3}\]
the congruence
\[F'(t) \equiv B(t)P(t)^{e-1} \Mod{p}, \tag{4}\]
from which we have first
\[\theta^* \equiv B(\theta)P(\theta)^{e-1} \Mod{p}, \tag{5}\]
and thus in any case \NFolio{D82}{52}\[\theta^* \equiv 0 \Mod{\mathfrak{p}^{e-1}}.\tag{6}\]
But to decide whether \(\mathfrak{p}^{e-1}\) is the \Sp{highest} power of \(\mathfrak{p}\) dividing \(\theta^*\), we must distinguish two essentially different cases. \Sp{First}, if the exponent \(e\) is \Sp{not divisible by} \(p\), it follows from (3) that the polynomial \(B(t)\) is not divisible by \(P(t)\) modulo \(p\), since the same is true of \(A(t)\) and \(P'(t)\); hence (4) shows that \(F'(t)\) is not divisible by \(P(t)^e\) modulo \(p\), and by an earlier theorem (\Go{en-D82-s11}{§ 11}, (11) and (11')) it follows that the number \(F'(\theta)\) is not divisible by \(\mathfrak{p}^e\). Thus in this case \(\mathfrak{p}^{e-1}\) is the \Sp{highest} power of \(\mathfrak{p}\) dividing the number \(\theta^*\). \Sp{Second}, if the exponent \(e\) is \Sp{divisible by} \(p\), then obviously the polynomial \(B(t)\) is divisible by \(P(t)\), and hence \(F'(t)\) by \(P(t)^e\) \(\Mod{p}\), so it follows that in this case the number \(\theta^*\) is divisible \Sp{at least} by \(\mathfrak{p}^e\), and perhaps even by higher powers of \(\mathfrak{p}\).

Now since the conductor \(\mathfrak{k}\) is not divisible by \(\mathfrak{p}\), and since (by \Go{en-D82-s10}{§ 10}, (11))
\[\mathfrak{o}\theta^* = \mathfrak{d}\mathfrak{k},\]
the ideals \(\mathfrak{o}\theta^*\) and \(\mathfrak{d}\) are divisible by the same highest power of \(\mathfrak{p}\), and so we have the following fundamental theorem:

\Sp{If} \(\mathfrak{p}\) \Sp{is any prime ideal}, \(p\) \Sp{the rational prime divisible by} \(\mathfrak{p}\), \Sp{and} \(\mathfrak{p}^e\) \Sp{the highest power of} \(\mathfrak{p}\) \Sp{dividing} \(p\), \Sp{then the fundamental ideal} \(\mathfrak{d}\) \Sp{is always divisible by} \(\mathfrak{p}^{e-1}\); \Sp{if, further, the exponent} \(e\) \Sp{is not divisible by} \(p\), \Sp{then} \(\mathfrak{d}\) \Sp{is not divisible by} \(\mathfrak{p}^e\); \Sp{but if} \(e\) \Sp{is divisible by} \(p\), \Sp{then} \(\mathfrak{d}\) \Sp{is divisible by} \(\mathfrak{p}^e\) \Sp{and perhaps by still higher powers of} \(\mathfrak{p}\).

\Head{\SecMark{D82-s14}{§ 14}§. 14.}
It is easy to see that the theorem about the divisibility of the fundamental number \(D\) by a prime number \(p\), for which we gave an incomplete proof in \Go{en-D82-s3}{§ 3} \NFolio{D82}{53}but a complete proof in the following \Go{en-D82-s4}{§§ 4}–6, must now follow directly by combining the result just found for the fundamental ideal \(\mathfrak{d}\) with the theorem \(N(\mathfrak{d}) = (D)\). Indeed, if the rational prime \(p\) is divisible by the square of a prime ideal \(\mathfrak{p}\), then \(\mathfrak{p}\) certainly divides the fundamental ideal \(\mathfrak{d}\), so that its norm \((D)\) is divisible by \(N(\mathfrak{p})\) and hence by \(p\) as well. Conversely, if \(D\), and so also \(N(\mathfrak{d})\), is divisible by \(p\), then by a well-known theorem (Z. § 174, 8) the ideal \(\mathfrak{d}\) itself must be divisible by a prime ideal \(\mathfrak{p}\) dividing \(p\), and consequently \(\mathfrak{p}^2\) must divide \(p\), which was to be proved.

But it is clear that this theorem about the fundamental ideal \(\mathfrak{d}\) gives us a much deeper foundation, since, apart from certain singular cases, it determines \Sp{exactly} the constitution of this ideal and consequently that of the fundamental number \(D\) as well. An exceptional case of this kind arises only if the exponent \(e\) of the highest power of \(\mathfrak{p}\) dividing \(p\) is itself divisible by \(p\); and since \(e\) can never be greater than the degree \(n\) of the field, because the norm of \(\mathfrak{p}^e\) divides \(p^n\), the uncertainty in our theorem can affect at most those primes \(p\) that are \(\leqq n\). This uncertainty, moreover, lies in the nature of the matter itself and is not to be put down to some shortcoming in our investigation; at any rate it will not be easy to bring these exceptional cases under definite, simple laws after all. Indeed, if the exponent \(e\) is divisible by \(p\), and if we denote by \(r\) the exponent of the highest power of \(\mathfrak{p}\) dividing \(\mathfrak{d}\), it may happen that \(r = e\), but it may also happen that \(r > e\); in fact, given any multiple of \(e\), we can even exhibit cases in which \(r\) exceeds that multiple. To show how varied the phenomena here are, we will give just two examples.

If \(\Omega\) is a \Sp{quadratic} field, so that \(n = 2\), and \(p\) is a prime dividing the fundamental number \(D\), then \(p\) is divisible by the square \NFolio{D82}{54}of a prime ideal \(\mathfrak{p}\), and from this it necessarily follows that
\[\mathfrak{o}p = \mathfrak{p}^2, \quad e = 2, \quad N(\mathfrak{p}) = p, \quad f = 1,\]
because in general the number of prime ideals with product \(= \mathfrak{o}p\) can never be greater than the degree \(n\) of the field \(\Omega\). Now if \(p\) is \Sp{odd}, so that the exponent \(e\) is not divisible by \(p\), then the fundamental ideal \(\mathfrak{d}\) is divisible by \(\mathfrak{p}\) but not by \(\mathfrak{p}^2\), and consequently its norm \((D)\) is divisible by \(p\) but not by \(p^2\). But if \(p = 2\), so that the exponent \(e\) is divisible by \(p\), then \(\mathfrak{d}\) is divisible by at least \(\mathfrak{p}^2\), and consequently \(D\) by at least \(4\), and \Sp{two} cases are possible: the highest power of \(\mathfrak{p}\) dividing \(\mathfrak{d}\) is \(= \mathfrak{p}^2\) or \(= \mathfrak{p}^3\), according as \(\frac{1}{4}D \equiv 3\) or \(\equiv 2 \Mod{4}\). In all cases we have
\[\mathfrak{o}D = \mathfrak{d}^2, \quad \mathfrak{o}\sqrt{D} = \mathfrak{d}.\]

As our second example, let us consider the cyclotomic field \(\Omega\) that arises from a primitive root \(\theta\) of the equation \(\theta^m = 1\), and whose degree is \(n = \varphi(m)\). There is no great difficulty in finding that in this case too the domain \(\mathfrak{o}\) itself is a regular order, namely
\[\mathfrak{o} = [1, \theta, \theta^2 \ldots \theta^{n-1}],\]
and consequently that the fundamental ideal is \(\mathfrak{d} = \mathfrak{o}\theta^*\); the fundamental number \(D\) (if \(m > 2\)) follows from the equation
\[D\prod p^{\frac{n}{p-1}} = (-1)^{\frac{1}{2}n}m^n,\]
where the product sign \(\prod\) ranges over all primes \(p\) dividing \(m\). If, further, we put
\[m = m'p^s, \quad \varphi(p^s) = e,\]
where \(m'\) is not divisible by \(p\), and if \(f\) denotes the smallest positive exponent for which
\[p^f \equiv 1 \Mod{m'}\]
holds, \NFolio{D82}{55}then
\[\varphi(m') = af, \quad n = aef,\]
and we find that
\[\mathfrak{o}p = (\mathfrak{p}_1\mathfrak{p}_2 \ldots \mathfrak{p}_a)^e,\]
where \(\mathfrak{p}_1\), \(\mathfrak{p}_2 \ldots \mathfrak{p}_a\) are distinct prime ideals of degree \(f\). This decomposition holds for every prime number \(p\), even when it does not divide \(m\) and is consequently not divisible by the square of any prime ideal (\(s = 0\), \(e = 1\)); but we are interested only in the opposite case \(s > 0\), when
\[\mathfrak{o}(1 - \theta^{m'}) = \mathfrak{p}_1\mathfrak{p}_2 \ldots \mathfrak{p}_a.\]
If we denote any one of these prime ideals by \(\mathfrak{p}\), then the highest power of \(\mathfrak{p}\) dividing \(p\) has exponent
\[e = (p - 1)p^{s-1};\]
if, further, \(r\) denotes the exponent of the highest power of \(\mathfrak{p}\) dividing the fundamental ideal \(\mathfrak{d}\), then
\[\mathfrak{d} = \mathfrak{a}(1 - \theta^{m'})^r,\]
where \(\mathfrak{a}\) is an ideal relatively prime to \(p\), and
\[r = se - \frac{e}{p - 1} = (s(p - 1) - 1)p^{s-1}.\]
The exponent \(e\) is not divisible by \(p\), and is indeed \(= p - 1\), only when \(s = 1\), so that \(m\) is not divisible by \(p^2\), and at the same time the exponent is \(r = e - 1 = p - 2\); but if \(m\) is divisible by \(p^2\), so that \(s \geqq 2\), then \(e\) is divisible by \(p\), and at the same time \(r > e\), except in the case \(p = 2\), \(s = 2\), in which \(r = e = 2\).

Since we can choose \(m\) so that \(s\) is arbitrarily large, this justifies our assertion above that there are examples in which the exponent \(r\) exceeds any given multiple \((s-1)e\) of the exponent \(e\). But if we also take account of the highest power of \(p\) dividing \(e\) itself (which in our \NFolio{D82}{56}example is \(= p^{s-1}\)), it does seem that we can give an upper bound for \(r\), and perhaps it is true for arbitrary fields that we always have \(r < se\) if \(s - 1\) is the exponent of the highest power of \(p\) dividing \(e\). Still, I do not venture to make a conjecture about this, after a few cursory attempts to find a proof have failed.

\UnitStart{K91}{1}{1891. Letter to Minkowski}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} III (Braunschweig: Vieweg, 1932), pp.~461–463}
\NFolio{K91}{461}\ChapTitle{July 22, 1891. To Dr. H. Minkowski, Privatdozent at the University of Bonn.}
\(\ldots\) Only in the last few weeks have I found the time to study in detail the exceedingly important theorem you state on the first page of your letter to Mr. Hermite. The proof of this theorem that I found in the process probably agrees entirely with yours. It rests essentially on the fact that the function
\[\varphi(x,y\ldots)=\left\{\text{abs. }\xi^p+\text{abs. }\eta^p+\cdots\right\}^{\frac{1}{p}}\]
has the property
\[\varphi(x'-x'',y'-y''\ldots)\leqq\varphi(x',y'\ldots)+\varphi(x'',y''\ldots),\]
and that every prescribed finite upper bound on \(\varphi(x,y\ldots)\) also confines all the variables \(x\), \(y\ldots\) within finite bounds; if \(M\) denotes the minimum value that \(\varphi(x,y\ldots)\) can attain for rational integers \(x\), \(y\ldots\) not all zero, it follows easily that for the integral over the region \(\varphi(x,y\ldots)<\frac{1}{2}M\) we must have \(\int\int\ldots\partial x\partial y\ldots\leqq 1\), and evaluating the integral gives your theorem. \(\ldots\)

\ShortRule
\InnerTitle{Proofs for My Letter (July 22, 1891) to H. Minkowski.}
If we call every sequence \(\mathfrak{p}\) of \(n\) definite real values \(x\), \(y\), \(z\ldots\) a \Sp{point}, and those values the \Sp{coordinates} of \(\mathfrak{p}\), and if we denote by \(\mathfrak{p}'\pm\mathfrak{p}''\) the two points whose coordinates are formed from those of \(\mathfrak{p}'\) and \(\mathfrak{p}''\) by addition and subtraction, \NFolio{K91}{462}then we wish to consider a real-valued function \(\varphi(\mathfrak{p})\) of a point that always satisfies the condition
\[\varphi(\mathfrak{p}'-\mathfrak{p}'')\leqq\varphi(\mathfrak{p}')+\varphi(\mathfrak{p}'')\tag{1}\]
and has, in addition, the property (2) that every prescribed finite upper bound on \(\varphi(\mathfrak{p})\) also confines all the coordinates of \(\mathfrak{p}\) within finite bounds.

If in (1) we take \(\mathfrak{p}''\) to be the origin \(0\), whose coordinates all vanish, it follows that \(\varphi(0)\geqq 0\), and if we take \(\mathfrak{p}'\), \(\mathfrak{p}''\) to be one and the same arbitrary point \(\mathfrak{p}\), it follows that
\[\varphi(\mathfrak{p})\geqq\frac{1}{2}\varphi(0)\geqq 0.\]

From (2) we have the following. If by a \Sp{lattice point} we mean any point \(\mathfrak{g}\) whose coordinates are rational integers, and if we choose any nonzero lattice point \(\mathfrak{g}'\), then by (2) the coordinates of all points \(\mathfrak{p}\) satisfying the condition \(\varphi(\mathfrak{p})\leqq\varphi(\mathfrak{g}')\) are confined within finite bounds, and consequently among these points \(\mathfrak{p}\) there are only finitely many lattice points \(\mathfrak{g}''\) that, like \(\mathfrak{g}'\), are nonzero. If we denote the least of the corresponding values \(\varphi(\mathfrak{g}'')\) by \(M\), then \(M\) is obviously the \Sp{least of all the values} \(\varphi(\mathfrak{g})\) corresponding to all nonzero lattice points \(\mathfrak{g}\) (whether \(\varphi(0)\) is also \(\geqq M\) or not, we leave open).

If we now let \(\mathfrak{A}\) denote the region of all points \(\mathfrak{a}\) satisfying the condition
\[\varphi(\mathfrak{a})<\frac{1}{2}M,\]
then the \Sp{theorem} I stated in the letter is that the \(n\)-fold integral over the region \(\mathfrak{A}\) satisfies
\[A=\iint\ldots\partial x\partial y\ldots\leqq 1\]
(of course the theorem is of value only when the region \(\mathfrak{A}\) \Sp{exists} and yields a nonzero integral \(A\)).

\Sp{The proof} rests solely on the following property of the region \(\mathfrak{A}\): if, for a fixed point \(\mathfrak{p}\), the symbol \(\mathfrak{p}+\mathfrak{A}\) denotes the collection of all points \(\mathfrak{p}+\mathfrak{a}\) corresponding to all the points \(\mathfrak{a}\) of the region \(\mathfrak{A}\), then for any two \Sp{distinct} lattice points \(\mathfrak{g}'\), \(\mathfrak{g}''\), the two regions \(\mathfrak{g}'+\mathfrak{A}\) and \(\mathfrak{g}''+\mathfrak{A}\) have no point in common. This follows directly from (1); for if \NFolio{K91}{463}\(\mathfrak{g}'+\mathfrak{a}'=\mathfrak{g}''+\mathfrak{a}''\), where \(\mathfrak{a}'\), \(\mathfrak{a}''\) denote points in \(\mathfrak{A}\), then \(\mathfrak{g}=\mathfrak{g}''-\mathfrak{g}'=\mathfrak{a}'-\mathfrak{a}''\) would be a nonzero lattice point, and since both \(\varphi(\mathfrak{a}')\) and \(\varphi(\mathfrak{a}'')<\frac{1}{2}M\), (1) would give
\[\varphi(\mathfrak{g})=\varphi(\mathfrak{a}'-\mathfrak{a}'')\leqq\varphi(\mathfrak{a}')+\varphi(\mathfrak{a}'')<M,\]
contrary to the definition of \(M\).

From this property of the region \(\mathfrak{A}\), and from the fact that by (2) the coordinates of all points \(\mathfrak{a}\) are less in absolute value than a finite positive constant \(a\), our theorem follows in a simple way. Let \(k\) be any natural number. For each of the \((2k+1)^n\) lattice points \(\mathfrak{g}\) whose coordinates are in absolute value \(\leqq k\), we construct the region \(\mathfrak{g}+\mathfrak{A}\), whose \Sp{volume} is the integral \(A\), independent of \(\mathfrak{g}\). If we also construct the region \(\mathfrak{P}\) of all points whose coordinates are in absolute value \(\leqq k+a\), so that its volume is \(=(2k+2a)^n\), then the totality of the regions \(\mathfrak{g}+\mathfrak{A}\), no two of which have a point in common, forms a proper subset of \(\mathfrak{P}\), and consequently
\[(2k+1)^nA<(2k+2a)^n,\quad A<\left(\frac{2k+2a}{2k+1}\right)^n;\]
since \(A\) and \(a\) are fixed quantities, while \(k\) can be chosen arbitrarily large, it follows that \(A\leqq 1\), which was to be proved. \(\ldots\)

\UnitStart{G92}{1}{1892a. An Arithmetical Theorem of Gauss}{1}
\Source{\emph{Mitteilungen der Deutschen mathematischen Gesellschaft in Prag} (1892), pp.~1–11; here after the \emph{Gesammelte mathematische Werke} II (1931), pp.~28–38}
\NFolio{G92}{28}\ChapTitle{On an Arithmetical Theorem of Gauss.}
\Head{\SecMark{G92-s1}{§ 1}§ 1.}
The following considerations concern the theorem in Art. 42 of the Disquisitiones Arithmeticae:

I. \Sp{If the coefficients of the two polynomials}
\[\begin{aligned} P &= x^m+p_1x^{m-1}+p_2x^{m-2}+\cdots+p_m, \\ Q &= x^n+q_1x^{n-1}+q_2x^{n-2}+\cdots+q_n\end{aligned}\]
\Sp{in the variable} \(x\) \Sp{are rational numbers, but not all integers, then the coefficients of their product}
\[PQ=x^{m+n}+r_1x^{m+n-1}+\cdots+r_{m+n}\]
\Sp{cannot all be integers either.}

As far as I know, it is used only once, namely in Art. 341, and for that application the formulation above is quite sufficient. But on looking more closely, it is easy to see that the \Sp{proof} in Art. 42 goes much further than this formulation of the theorem suggests. To make this quite clear, let \(p'\), \(q'\), \(r'\) denote the denominators of the coefficients \(p\), \(q\), \(r\) occurring in the polynomials \(P\), \(Q\), \(PQ\), respectively, when the coefficients are written in lowest terms, and let \(h\) be any prime number. Now if at least one of the denominators \(p'\) is divisible by the power \(h^\mu\), but none by \(h^{\mu+1}\), and if likewise at least one of the denominators \(q'\) is divisible by \(h^\nu\), but none by \(h^{\nu+1}\), Gauss shows that at least one of the denominators \(r'\) is divisible by the power \(h^{\mu+\nu}\), and this proves the theorem above, since (by assumption) there is at least one prime \(h\) for which \(\mu+\nu>0\). But to give up nothing of what Gauss proved, let \(a_0\) denote the least common \NFolio{G92}{29}multiple of the denominators \(p'\), \(b_0\) that of the denominators \(q'\), and \(c_0\) that of the denominators \(r'\). By the familiar rule for forming the least common multiple of given numbers, \(h^\mu\), \(h^\nu\), and (since obviously none of the denominators \(r'\) can be divisible by \(h^{\mu+\nu+1}\)) \(h^{\mu+\nu}\) are then the highest powers of \(h\) dividing \(a_0\), \(b_0\), and \(c_0\), respectively; and since the same applies to each prime, it obviously follows that
\[a_0b_0=c_0,\]
whereas the theorem above asserts only that \(c_0\) certainly cannot be \(=1\) if we have \(a_0\), \(b_0>1\) for at least one of the two numbers.

Now if we multiply a polynomial \(P\) with leading coefficient \(=1\) by the least common denominator \(a_0\) of the remaining coefficients (or of all of them), we always get what is called an \Sp{original} (primitive) polynomial, that is, a polynomial
\[A=a_0x^m+a_1x^{m-1}+a_2x^{m-2}+\cdots+a_m\]
whose coefficients are integers with no common divisor; and conversely, if we divide a primitive polynomial \(A\) by its leading coefficient \(a_0\), we get a polynomial \(P\) with leading coefficient \(=1\) and with least common denominator \(a_0\) for its remaining coefficients. From this remark it follows at once that the theorem \(a_0b_0=c_0\) proved by Gauss can also be stated in the following form:

II. \Sp{The product of two primitive polynomials is again a primitive polynomial.}

If, further, by the \Sp{divisor} of a polynomial with arbitrary \Sp{integral} rational coefficients we mean the greatest common divisor of those coefficients, then every such polynomial is obviously the product of its divisor and a primitive polynomial, and the preceding theorem takes the following form, in which I mentioned it in passing\Fn{It is very likely that others stated this natural theorem, so easy to prove, before me, but I have not been able to find any such passage.} in Dirichlet’s Vorlesungen über Zahlentheorie (p. 466 of the second edition, p. 545 of the third):

III. \Sp{The divisor of a product of two polynomials is the product of the divisors of the two factors.}

\NFolio{G92}{30}Obviously the same theorem holds for polynomials with \Sp{fractional} rational coefficients, if by the \Sp{divisor} of such a polynomial \(F\) we mean the uniquely determined (positive) number \(t\) for which the quotient \(F:t\) is a primitive polynomial. Then, for example, the divisors of the polynomials denoted above by \(P\), \(Q\), \(PQ\) are the reciprocals of \(a_0\), \(b_0\), \(c_0\), and the theorem again consists in the equation \(c_0=a_0b_0\). It is also easy to see that the theorem holds for products of arbitrarily many factors and for polynomials in arbitrarily many independent variables. But rather than go into such generalizations, I prefer to give the theorem another equivalent form, which is simpler, and therefore easier to carry over to higher domains of numbers, in that the concept of a divisor does not occur in it at all:

IV. \Sp{If all the coefficients} \(a\) \Sp{of the polynomial} \(A\) \Sp{and all the coefficients} \(b\) \Sp{of the polynomial} \(B\) \Sp{are rational numbers, and all the coefficients} \(c\) \Sp{of the product} \(AB\) \Sp{are integers, then all the products} \(ab\) \Sp{are integers too.}

To prove this, let \(\alpha\), \(\beta\) denote the divisors of the polynomials \(A=\alpha A'\), \(B=\beta B'\), and \(a'\), \(b'\) all the coefficients of the primitive polynomials \(A'\), \(B'\); each product \(ab\) is then of the form \((\alpha a')(\beta b')\). And since \(\alpha\beta\) is (by II or III) the divisor of the polynomial \(AB\), which (by assumption) has only integer coefficients \(c\), \(\alpha\beta\) is an integer, and consequently so is every product \(ab\), which was to be proved.

Conversely, it is just as easy to deduce Theorem II or III from Theorem IV, without going back once more to the heart of Gauss’s proof, that is, to forming the coefficients of a product from those of its factors. For if a product of two primitive polynomials \(A\), \(B\), whose coefficients we may denote by \(a\), \(b\), were not a primitive polynomial, so that all the (obviously integral) coefficients of \(AB\) were divisible by a prime \(h\), then, since the product \(\frac{A}{h}\cdot B\) would have only integer coefficients, all the products \(\frac{a}{h}\cdot b\) would (by IV) have to be integers. This is obviously not the case, since in each of \(A\) and \(B\) there is at least one coefficient \(a\), \(b\) not divisible by \(h\).

Theorem IV is therefore entirely equivalent to Theorem II or III; but each of these theorems is sharper than Theorem I.

\NFolio{G92}{31}\Head{\SecMark{G92-s2}{§ 2}§ 2.}
I now go on to generalize the theorem by allowing the coefficients, which so far were assumed to be \Sp{rational}, to be arbitrary \Sp{algebraic} numbers. By an algebraic number I mean any root of an equation with rational coefficients, and I call it an algebraic integer or, more briefly, an \Sp{integer}, if among the infinitely many equations of which it is a root there is one with leading coefficient \(=1\) and with rational integers for the remaining coefficients (Dirichlet’s Zahlentheorie, 2nd and 3rd eds., \Go{en-V71-s160}{§ 160}). From this the theorems proved loc. cit. follow at once:

1. The sums, differences, and products of any two integers are integers.

2. Every root of an equation with leading coefficient \(=1\) and with integers for the remaining coefficients is an integer.

From these two theorems we easily deduce one more:

3. A number \(a\) is certainly an integer if there is a finite system of numbers \(\mu_1\), \(\mu_2\ldots\mu_n\), not all zero, each of which \((\mu_r)\) gives, on multiplication by \(a\), a product of the form
\[a\mu_r=z_1^{(r)}\mu_1+z_2^{(r)}\mu_2+\cdots+z_n^{(r)}\mu_n,\]
where all the coefficients denoted by \(z\) are integers.

For, as we know, eliminating the \(n\) quantities \(\mu_r\) from these \(n\) homogeneous linear equations gives the equation
\[\begin{vmatrix} z_1'-a, & z_2' & \ldots & z_n' \\ z_1'', & z_2''-a & \ldots & z_n'' \\ \hdotsfor{4} \\ z_1^{(n)}, & z_2^{(n)} & \ldots & z_n^{(n)}-a \end{vmatrix}=0;\]
expanding the determinant in powers of \(a\) gives an equation of the form
\[a^n+y_1a^{n-1}+y_2a^{n-2}+\cdots+y_n=0,\]
whose coefficients \(y_1\), \(y_2\ldots y_n\) are formed from the integers \(z\) by addition, subtraction, and multiplication, and are consequently (by 1) integers too. From this it follows (by 2) that \(a\) is also an integer, which was to be proved.

\NFolio{G92}{32}With the help of the general theory of numbers established in the work cited above, which rests on the concepts of a \Sp{number field of finite degree} and the \Sp{ideals} belonging to it, it is now easy to carry over Theorem III above to polynomials with arbitrary algebraic coefficients. Suppose that the coefficients of the two polynomials
\[\begin{aligned} A &= a_0x^m+a_1x^{m-1}+\cdots+a_m, \\ B &= b_0x^n+b_1x^{n-1}+\cdots+b_n,\end{aligned}\]
and consequently those of their product
\[AB=c_0x^{m+n}+c_1x^{m+n-1}+\cdots+c_{m+n},\]
are integers of a field \(\Omega\) of finite degree, and let \(\mathfrak{p}\) denote any prime ideal in \(\Omega\). Then it follows, much as in Gauss’s proof, that the highest power of \(\mathfrak{p}\) dividing all the coefficients \(c\) is \(\mathfrak{p}^{\mu+\nu}\), where \(\mathfrak{p}^\mu\) is the highest power dividing all the numbers \(a\), and \(\mathfrak{p}^\nu\) the highest power dividing all the numbers \(b\); for if \(r\), \(s\) are the least indices for which \(a_r\) is not divisible by \(\mathfrak{p}^{\mu+1}\) and \(b_s\) is not divisible by \(\mathfrak{p}^{\nu+1}\), the coefficient \(c_{r+s}\) certainly cannot be divisible by \(\mathfrak{p}^{\mu+\nu+1}\), since it is a sum of products \(ab\) all of which, apart from the single term \(a_rb_s\), are divisible by \(\mathfrak{p}^{\mu+\nu+1}\). By the principles of ideal theory, this does indeed prove that the \Sp{divisor} of the product \(AB\), that is, the greatest common ideal divisor of all the coefficients \(c\), is the product of the divisors of \(A\) and \(B\).

But what a wide-ranging theory it takes to prove this theorem, indeed just to state it with understanding! It is quite otherwise with the following generalization of Theorem IV, which requires only the simple concept of an integer given above and nothing at all about fields or ideals:

V. \Sp{If the product of two polynomials} \(A\), \(B\) \Sp{has only integer coefficients, then every product formed from a coefficient of} \(A\) \Sp{and a coefficient of} \(B\) \Sp{is an integer.}

To anyone familiar with ideal theory, this theorem is again equivalent to the generalization of Theorem III just discussed, but its much simpler form suggests that there may also be a simpler proof. Finding such a \NFolio{G92}{33}proof is the real subject of this paper, and I think this will seem sufficiently justified in view of the numerous applications Theorem V allows.

\Head{\SecMark{G92-s3}{§ 3}§ 3.}
The shortest way to the desired goal is to use the following special case:

VI. \Sp{If the polynomial} \(f(x)\) \Sp{has only integer coefficients, and if} \(\omega\) \Sp{denotes any root of the equation} \(f(\omega)=0\), \Sp{then the polynomial}
\[f_1(x)=\frac{f(x)}{x-\omega}\]
\Sp{also has only integer coefficients.}

To prove this, put
\[\begin{aligned} f(x) &= c_0x^k+c_1x^{k-1}+\cdots+c_k, \\ f_1(x) &= a_0x^{k-1}+a_1x^{k-2}+\cdots+a_{k-1}, \end{aligned}\]
from which it follows that
\[a_r=c_0\omega^r+c_1\omega^{r-1}+\cdots+c_r.\]
If we now multiply a fixed coefficient \(a_r\) of this kind by each of the \(k\) powers \(1\), \(\omega\), \(\omega^2\ldots\omega^{k-1}\), we have
\[a_r\omega^s=c_0\omega^{r+s}+c_1\omega^{r+s-1}+\cdots+c_r\omega^s.\]
If the exponent \(s\) is one of the \(k-r\) numbers \(0\), \(1\), \(2\ldots k-r-1\), so that \(r+s<k\), we keep the product in this form; but if the exponent \(s\) is one of the \(r\) numbers \(k-r\), \(k-r+1\ldots k-1\), we multiply the equation
\[f(\omega)=c_0\omega^k+c_1\omega^{k-1}+\cdots+c_k=0\]
by \(\omega^{r+s-k}\), which gives the other form
\[a_r\omega^s=-c_{r+1}\omega^{s-1}-c_{r+2}\omega^{s-2}-\cdots-c_k\omega^{s+r-k}.\]
Since, then, all these products \(a_r\omega^s\) can be written in the form
\[z_1\omega^{k-1}+z_2\omega^{k-2}+\cdots+z_k,\]
where the coefficients \(z\) are integers, every coefficient \(a_r\) is also an integer (by 3 in \Go{en-G92-s2}{§ 2}), which was to be proved.

Applying this theorem repeatedly makes the following obvious. If the polynomial
\[f(x)=c_0(x-\omega_1)(x-\omega_2)\ldots(x-\omega_k)\]
\NFolio{G92}{34}has only integer coefficients, it keeps this property after division by any number of the first-degree factors \((x-\omega)\); the last coefficient of a polynomial found in this way is always, apart from its sign, of the form \(c_0\omega'=c_0\omega_r\omega_s\omega_t\ldots\), where \(r\), \(s\), \(t\ldots\) are any distinct indices from the sequence \(1\), \(2\ldots k\), so that \(\omega'\) can be any term in the expanded product
\[(1+\omega_1)(1+\omega_2)\ldots(1+\omega_k).\]
\Sp{Thus all products of the form} \(c_0\omega'\) \Sp{are integers.}

And from this the theorem we set out to prove, Theorem V, follows easily. For if we imagine the polynomial \(f(x)\) decomposed in any way into two factors \(A\), \(B\), and put
\[\begin{aligned} A &= a_0(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_m), \\ B &= b_0(x-\beta_1)(x-\beta_2)\ldots(x-\beta_n), \end{aligned}\]
then \(a_0b_0=c_0\), \(m+n=k\), and the complex of the \(m+n\) numbers \(\alpha\), \(\beta\) is identical to the complex of the \(k\) numbers \(\omega\). Thus, if we let \(\alpha'\) be any term of the expanded product
\[(1+\alpha_1)(1+\alpha_2)\ldots(1+\alpha_m),\]
and likewise let \(\beta'\) be any term of the expanded product
\[(1+\beta_1)(1+\beta_2)\ldots(1+\beta_n),\]
then the products \(\alpha'\beta'\) are identical to the numbers \(\omega'\), and consequently for each product we have \(a_0\alpha'.b_0\beta'=c_0\omega'\), so that it is an integer. Now since each coefficient \(a\) of the polynomial \(A\) is, apart from its sign, a sum of products \(a_0\alpha'\), and likewise each coefficient \(b\) of the polynomial \(B\) is a sum of products \(b_0\beta'\), every product \(ab\) is also a sum of products \(a_0\alpha'.b_0\beta'\), hence a sum of integers and therefore (by 1 in \Go{en-G92-s2}{§ 2}) an integer too, which was to be proved.

It is easy to see that Theorem V, now proved, also holds for products of arbitrarily many factors. If \(a\), \(b\), \(c\) are the coefficients of the three polynomials \(A\), \(B\), \(C\), then, if the product \(ABC=(AB)C\) has only integer coefficients, by V every polynomial \((AB)c\) and therefore also every product \(A(Bc)\) has integer coefficients; from this it follows again by V that the products \(a(bc)\) are integers, and we can obviously go on in this way. It is also clear, \NFolio{G92}{35}incidentally, that we could have given the proof above directly for products of arbitrarily many factors.

Likewise, carrying the theorem over to the case where the coefficients are not numbers but algebraic functions of variable quantities would present no new difficulty, and at this level of generality the theorem can very well serve to simplify and complete the considerations Kronecker developed in § 14 of his “Grundzüge einer arithmetischen Theorie der algebraischen Größen” (1882). To be sure, the proof of Theorem V given above would probably not accord entirely with the view of arithmetical and algebraic problems that prevails in Kronecker’s paper, so rich in ideas, since the proof assumes that the polynomial \(f(x)\) can be decomposed into first-degree factors. For this reason I will conclude by giving a quite different proof of Theorem V, which makes no use at all of this decomposability.

\Head{\SecMark{G92-s4}{§ 4}§ 4.}
The course of the new proof can be set out most simply if we borrow a few concepts from the theory of \Sp{modules}. I call a system \(\mathfrak{a}\) of numbers \(\alpha\) a \Sp{module}\Fn{Dirichlet’s Zahlentheorie, 2nd ed., \Go{en-V71-s161}{§ 161}.} if the sums and differences of any two such numbers \(\alpha\) again belong to the same system \(\mathfrak{a}\). If all these numbers \(\alpha\) are also contained in the module \(\mathfrak{d}\), then \(\mathfrak{a}\) is said to be \Sp{divisible} by \(\mathfrak{d}\); if two modules \(\mathfrak{a}\), \(\mathfrak{d}\) are divisible by each other, they are identical, which is denoted by \(\mathfrak{a}=\mathfrak{d}\). If \(\alpha\) ranges over all numbers of the module \(\mathfrak{a}\), and likewise \(\beta\) over all numbers of the module \(\mathfrak{b}\), then all the products \(\alpha\beta\) and all sums of such products again form a module, which is called the \Sp{product} of \(\mathfrak{a}\) and \(\mathfrak{b}\) and denoted by \(\mathfrak{a}\mathfrak{b}\). If \(\mathfrak{a}\) is divisible by \(\mathfrak{d}\), then \(\mathfrak{a}\mathfrak{b}\) is obviously divisible by \(\mathfrak{d}\mathfrak{b}\). Likewise, we can form products of arbitrarily many modules and powers of modules, and the same laws of multiplication hold here as for products of numbers.

Here we need concern ourselves only with what are called \Sp{finite} modules. If \(a_0\), \(a_1\), \(a_2\ldots a_m\) are any fixed numbers, \NFolio{G92}{36}while \(x_0\), \(x_1\), \(x_2\ldots x_m\) denote arbitrary rational integers, then all numbers \(\alpha\) that can be written in the form
\[\alpha=a_0x_0+a_1x_1+a_2x_2+\cdots+a_mx_m\tag{1}\]
form such a finite module \(\mathfrak{a}\), denoted by the symbol
\[\mathfrak{a}=[a_0, a_1, a_2\ldots a_m];\tag{2}\]
the system of numbers \(a_0\), \(a_1\ldots a_m\) is called a \Sp{basis} of \(\mathfrak{a}\), and these numbers themselves are called the \Sp{terms} or \Sp{elements} of this basis. Obviously the basis of a finite module \(\mathfrak{a}\) can be put into infinitely many outwardly different forms without the slightest change in the full collection of numbers in \(\mathfrak{a}\); for example, leaving all the other terms as they are, we may replace the first term \(a_0\) by any number of the form (1) in which \(x_0=\pm1\). Now if
\[\mathfrak{b}=[b_0, b_1\ldots b_n]\tag{3}\]
is also a finite module, the same obviously holds for the product \(\mathfrak{a}\mathfrak{b}\), and indeed
\[\mathfrak{a}\mathfrak{b}=[p_0, p_1\ldots], \tag{4}\]
where the numbers \(p_0\), \(p_1\ldots\) are all the products of the form \(a_rb_s\).

It is just as clear that every power of the finite module (2) is again a finite module; the basis of such a power
\[\mathfrak{a}^{n+1}=[\alpha_0, \alpha_1, \alpha_2\ldots]\]
consists of all products \(\alpha\) of \(n+1\) equal or distinct factors from the sequence \(a_0\), \(a_1\ldots a_m\); as we know, the number of these products \(\alpha\) is
\[\frac{\Pi(m+n+1)}{\Pi(m)\Pi(n+1)}.\]
For our purpose, however, we need to transform this basis into another, whose terms are certain determinants formed from the quantities \(a_0\), \(a_1\ldots a_m\). For brevity, let \(r\) denote any combination of \(n+1\) distinct indices, arranged in increasing order,
\[r_0<r_1<r_2\cdots<r_n\tag{\(r\)}\]
belonging to the sequence of \(m+n+1\) numbers
\[0, 1, 2\ldots(m+n).\]
\NFolio{G92}{37}Then we also have
\[r_0\leqq r_1-1\leqq r_2-2\cdots\leqq r_n-n,\]
and these \(n+1\) numbers \(r_\nu-\nu\) all belong to the sequence of \(m+1\) numbers
\[0, 1, 2\ldots m.\]
A definite product
\[\alpha_r=a_{r_0}a_{r_1-1}a_{r_2-2}\ldots a_{r_n-n}\]
therefore corresponds to each combination \(r\), and conversely it is clear that each product \(\alpha\), and so each term of the basis of \(\mathfrak{a}^{n+1}\), arises from one and only one combination \(r\). If, further, \(s\) is a combination different from \(r\),
\[s_0<s_1<s_2\cdots<s_n \tag{\(s\)}\]
then the differences \(r_0-s_0\), \(r_1-s_1\ldots r_n-s_n\) cannot all vanish, and of the two corresponding terms \(\alpha_r\), \(\alpha_s\) we shall regard the first as the higher and the second as the lower if the first nonzero difference is positive. The terms \(\alpha\) then obviously fall into a definite sequence by rank, in such a way that if, of three terms \(\alpha_r\), \(\alpha_s\), \(\alpha_t\), the first is higher than the second and the second is higher than the third, then the first is certainly higher than the last as well; of all the terms \(\alpha\), \(a_m^{n+1}\) is the highest and \(a_0^{n+1}\) the lowest.

Stipulating further that \(a_i=0\) whenever the index \(i\) is not in the sequence of \(m+1\) numbers \(0\), \(1\), \(2\ldots m\), we assign to each combination \(r\), and so to each product \(\alpha_r\), a definite determinant
\[\alpha_r'=\begin{vmatrix} a_{r_0} & a_{r_0-1} & \ldots & a_{r_0-n} \\ a_{r_1} & a_{r_1-1} & \ldots & a_{r_1-n} \\ \hdotsfor{4} \\ a_{r_n} & a_{r_n-1} & \ldots & a_{r_n-n} \end{vmatrix}.\]
It is a sum made up entirely of products \(\alpha\), including the principal term \(\alpha_r\), and it can be proved—which for brevity we must leave to the reader—that all the other terms are \Sp{lower} than \(\alpha_r\). It follows, by an earlier remark, that we can transform the basis of the module \(\mathfrak{a}^{n+1}\) consisting of the products \(\alpha_0\), \(\alpha_1\ldots\) step by step, always replacing \(\alpha_r\) by \(\alpha_r'\), into a new basis consisting of all the determinants \(\alpha_r'\), so that
\[\mathfrak{a}^{n+1}=[\alpha_0', \alpha_1'\ldots].\]
\NFolio{G92}{38}With this transformation we can easily prove the following theorem:

VII. \Sp{If from the coefficients of the three polynomials}
\[\begin{aligned} A &= a_0x^m+a_1x^{m-1}+\cdots+a_m, \\ B &= b_0x^n+b_1x^{n-1}+\cdots+b_n, \\ AB &= c_0x^{m+n}+c_1x^{m+n-1}+\cdots+c_{m+n}\end{aligned}\]
\Sp{we form the three finite modules}
\[\begin{aligned} \mathfrak{a} &= [a_0, a_1\ldots a_m], \\ \mathfrak{b} &= [b_0, b_1\ldots b_n], \\ \mathfrak{c} &= [c_0, c_1\ldots c_{m+n}], \end{aligned}\]
\Sp{then}
\[\mathfrak{a}^{n+1}\mathfrak{b}=\mathfrak{a}^n\mathfrak{c}, \quad \mathfrak{a}\mathfrak{b}^{m+1}=\mathfrak{b}^m\mathfrak{c}.\]

\Sp{Proof}. From the way the coefficients
\[c_i=a_ib_0+a_{i-1}b_1+\cdots+a_{i-n}b_n\]
are formed, it follows first that the module \(\mathfrak{c}\) is \Sp{divisible} by \(\mathfrak{a}\mathfrak{b}\), and consequently \(\mathfrak{a}^n\mathfrak{c}\) by \(\mathfrak{a}^{n+1}\mathfrak{b}\). If, further, we substitute for \(i\) the indices \(r_0\), \(r_1\ldots r_n\) in a fixed combination \(r\), it follows that all the products \(\alpha_r'b_\nu\) can be written in the form
\[\alpha_{r,0}'c_{r_0}+\alpha_{r,1}'c_{r_1}\cdots+\alpha_{r,n}'c_{r_n},\]
where \(\alpha_{r,0}'\), \(\alpha_{r,1}'\ldots\alpha_{r,n}'\) denote certain \(n\)th-order minors of \(\alpha_r'\) and are consequently contained in the module \(\mathfrak{a}^n\). Hence each product \(\alpha_r'b_\nu\) is contained in \(\mathfrak{a}^n\mathfrak{c}\), and since the determinants \(\alpha_r'\) form a basis of \(\mathfrak{a}^{n+1}\) and the numbers \(b_\nu\) a basis of \(\mathfrak{b}\), the product \(\mathfrak{a}^{n+1}\mathfrak{b}\) is \Sp{divisible} by \(\mathfrak{a}^n\mathfrak{c}\), and consequently \(\mathfrak{a}^{n+1}\mathfrak{b}=\mathfrak{a}^n\mathfrak{c}\), which was to be proved.

Our Theorem V now follows directly from this quite general theorem, in which nothing at all is assumed about the nature of the coefficients \(a\), \(b\), \(c\). For if the numbers \(\mu_1\), \(\mu_2\ldots\mu_k\) form a basis of the module \(\mathfrak{a}^n\), then all the products
\[ab\mu_1, ab\mu_2\ldots ab\mu_k\]
are contained in \((\mathfrak{a}\mathfrak{b})\mathfrak{a}^n\), that is, in \(\mathfrak{a}^n\mathfrak{c}\), and so are of the form
\[z_1\mu_1+z_2\mu_2+\cdots+z_k\mu_k,\]
where \(z_1\), \(z_2\ldots z_k\) denote numbers of the module \(\mathfrak{c}\). Thus if we now assume (as in V) that all the coefficients \(c\) are \Sp{integers}, the same holds (by 1 in \Go{en-G92-s2}{§ 2}) for these numbers \(z_1\), \(z_2\ldots z_k\) and consequently (by 3 in \Go{en-G92-s2}{§ 2}) for every product \(ab\) as well, which was to be proved.

\UnitStart{J92}{1}{1892b. Equations with Rational Coefficients}{1}
\Source{\emph{Jahresbericht der Deutschen Mathematiker-Vereinigung} 1 (1892), pp.~33–35}
\NFolio{J92}{33}\ChapTitle{On Equations with Rational Coefficients\Fn{Presented by Mr. G. Cantor, as the author was unable to attend.}.}
\Center{By R. Dedekind (Braunschweig).}
Almost all mathematicians today would probably agree that theorems that hold for equations of every finite degree cannot simply be claimed for equations of infinitely high degree. But since such a question is sometimes not easy to settle, I will take the liberty of treating one particular, not unimportant case in what follows. In the theory of equations of \Sp{finite} degree whose coefficients are all \Sp{rational}, we prove the familiar theorem:

1. If the irreducible equation \(\varphi(x)=0\) has a root in common with the equation \(\psi(x)=0\), then every root of the former equation is also a root of the latter.

But this theorem ceases to hold in general when the equation \(\psi(x)=0\) is of \Sp{infinitely high} degree, even for equations whose left-hand side \(\psi(x)\) is a power series with rational coefficients convergent for \Sp{all} values of \(x\). This follows immediately from the theorem:

2. If \(\alpha\) is any real number, then there \Sp{is} such an equation \(\psi(x)=0\) of infinitely high or even finite degree, with \(\alpha\) as its \Sp{only real} root.

Once this is proved, an obvious contradiction with Theorem 1 follows whenever we choose for \(\alpha\) a root of an irreducible equation \(\varphi(x)=0\) (for example, \(x^2-2=0\)) that has at least two real roots \(\alpha\), \(\beta\). All that remains, then, is to prove Theorem 2, and here we may restrict ourselves to the case of a \Sp{positive} number \(\alpha\), since the opposite case reduces to this one by changing \(x\) into \(-x\); in the case \(\alpha=0\) we can of course take \(\psi(x)=x\).

Every positive number \(\alpha\) gives rise—in much the same way, and just as unambiguously, as in an expansion into an ordinary continued fraction—to a sequence of \Sp{integers} \(a_1\), \(a_2\), \(a_3, \ldots\) and a sequence of corresponding \Sp{remainders}, that is, numbers \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3, \ldots\) all satisfying the condition
\[0\leqq\varepsilon<1,\]
by the following rule: first put \NFolio{J92}{34}\[\frac{1}{\alpha}=a_1+\varepsilon_1,\]
which determines \(a_1\) as the greatest integer contained in \(\frac{1}{\alpha}\) and thus also determines \(\varepsilon_1\) as the remainder. For each larger index \(n\), put
\[\frac{2\varepsilon_1}{\alpha^2}=a_2+\varepsilon_2, \quad \frac{3\varepsilon_2}{\alpha^2}=a_3+\varepsilon_3, \quad \ldots, \quad \frac{n\varepsilon_{n-1}}{\alpha^2}=a_n+\varepsilon_n, \quad \ldots,\]
which completely determines \Sp{all} the subsequent numbers \(a\) as greatest integers, and \Sp{all} the remainders \(\varepsilon\). At the same time it is clear that, of the numbers \(a\), \Sp{none is negative}. The completely defined function
\[\psi(x)=-1+a_1\frac{x}{1}+a_2\frac{x^3}{1.2}+a_3\frac{x^5}{1.2.3}+\cdots+a_n\frac{x^{2n-1}}{\Pi(n)}+\cdots\]
then has all the properties stated in Theorem 2. Indeed:

1) The coefficients of \(\psi(x)\) are all \Sp{rational} numbers.

2) Since \(\varepsilon_{n-1}<1\), and hence \(a_n<\frac{n}{\alpha^2}\), the general term of the series \(\psi(x)\) is less in absolute value than
\[\frac{x}{\alpha^2}\cdot\frac{(x^2)^{n-1}}{\Pi(n-1)},\]
from which it follows, as is well known, that the series \(\psi(x)\) (like the exponential series) converges for \Sp{every} value of \(x\).

3) The definitions of the numbers \(a\) and \(\varepsilon\) give the following expression for the sum of \((n+1)\) terms:
\[-1+a_1\frac{\alpha}{1}+a_2\frac{\alpha^3}{1.2}+a_3\frac{\alpha^5}{1.2.3}+\cdots+a_n\frac{\alpha^{2n-1}}{\Pi(n)}=-\varepsilon_n\frac{\alpha^{2n-1}}{\Pi(n)}.\]
Since the right-hand side tends to zero as \(n\) increases without bound, it follows that \(\psi(\alpha)=0\), that is, \(\alpha\) is a \Sp{root} of the equation \(\psi(x)=0\).

4) Since none of the numbers \(a\) is negative but at least one is positive (as follows from \(\psi(\alpha)=0\)), and since, apart from the constant term \(-1\), the variable \(x\) occurs in the series \(\psi(x)\) only in powers with odd exponents, as \(x\) runs through the whole real domain from \(-\infty\) to \(+\infty\), so does \(\psi(x)\), increasing all the while, and so it takes the value zero only for the \Sp{single} value \(x=\alpha\); that is, the equation \(\psi(x)=0\) has \Sp{no real} root \Sp{other than} \(\alpha\), which was to be proved.

This establishes the \Sp{unreliability} of Theorem 1 for equations \(\psi(x)=0\) of infinitely high degree. The demonstration is probably not altogether without value, since several mathematicians have thought of applying this unreliable theorem to \NFolio{J92}{35}the example \(\psi(x)=\sin x\) to get a proof of the transcendence of the number \(\pi\) that would obviously take only a few lines.

The proof of Theorem 2 can, as we readily see, be varied in all sorts of ways; it is also clear that the theorem holds for any finite number of prescribed real roots \(\alpha\).

\UnitStart{VW94}{1}{1893. Foreword to the Fourth Edition}{1}
\Source{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, fourth edition (Braunschweig: Vieweg, 1894), title page and pp.~V–VIII; the foreword is dated 30 September 1893}
\NFolio{VW94}{0}\Center{Lectures on Number Theory by P. G. Lejeune Dirichlet.}
\Center{Edited, with additions, by R. Dedekind, Professor at the Carolo-Wilhelmina Technical College in Braunschweig.}
\Center{Fourth edition, revised and enlarged. Braunschweig, printed and published by Friedrich Vieweg and Son. 1894.}
\NFolio{VW94}{V}\ChapTitle{Foreword.}
\noindent In the prefaces to the first three editions (1863, 1871, 1879–1880) and in the Göttingische gelehrte Anzeigen of January 27, 1864, and September 20, 1871, I gave the necessary particulars about the beginnings and gradual growth of this work, and I refer the reader to those accounts. Now, in bringing out the fourth edition, I have again left the first part, which essentially reproduces a course of lectures Dirichlet gave in Göttingen in the winter of 1856 to 1857 and runs through § 120, almost unchanged. I have been content to add a few new notes to my earlier ones, to draw attention here and there to a different method of proof or to more recent publications. The same is true of my additions, some of which I worked out from papers by Dirichlet, while others grew out of my own investigations. Only the last supplement, which treats the general theory of algebraic integers, has been completely rewritten; \NFolio{VW94}{VI}both the algebraic foundations and those that belong to number theory proper are set out in greater detail and from the point of view that I have long been convinced is the simplest, because it calls for little more than a clear view of the realm of numbers and a knowledge of the basic rational operations. The same point of view also underlies some papers on ideal theory that I hope to publish soon, and so perhaps I may be forgiven for going into some things in more detail than the immediate aims of this work seem to call for.

In the great commemorative essay, \emph{Grundzüge einer arithmetischen Theorie der algebraischen Grössen}, with which Kronecker raised a fine monument in advance to his teacher and friend Kummer, who died so soon after him, the far-reaching ideas on which another theory of ideals is built are set down. By publishing it (in 1882, in Crelle's Journal, vol. 92), Kronecker fulfilled a wish I had expressed several times before, most recently in June 1880 at the unveiling of our statue of Gauss in Braunschweig, when it was also agreed that this paper should appear in Crelle's Journal before the \emph{Theorie der algebraischen Functionen einer Veränderlichen} that H. Weber and I had worked out. Its contents were completely new to me as well, since, on the strength of an old letter from 1857, I had thought I should look for \NFolio{VW94}{VII}Kronecker's theory along quite different lines, which I indicated in \Go{en-F76-s10}{§ 10} of my memoir \emph{Sur la théorie des nombres entiers algébriques} (1877). Even now I do not think it possible to give a sure judgment on the merits and drawbacks of this theory, whose great importance is beyond doubt, since the paper sketches only the main ideas, and only in broad outline; I would therefore like to express the wish that one of Kronecker's many students undertake to work out a complete, systematic account of this theory. I recently tried to make a small contribution to it in the Mittheilungen der Deutschen mathematischen Gesellschaft in Prag (1892). If we consider the transformations that other parts of mathematics, for example the theory of elliptic functions, have undergone over the years since their very beginnings, we will think it very likely that even simpler foundations than those known so far will be found for ideal theory as well. As one such foundation we can take, for example, the theorem I derived from ideal theory on the greatest common divisor of any two algebraic integers (pp. 465, 541, 577 of the second, third, and fourth editions of this work), and many years ago I tried to take this path; it is true that I did not succeed in making things essentially simpler in this way, because in the end I could give a direct proof of this theorem only with the same aids \NFolio{VW94}{VIII}that in essence also underlie my theory of ideals; all the same I would like to recommend this path to the attention of younger mathematicians, who enter this field of research without preconceptions, and who for that reason may well find such a proof more easily than I did.

\Sp{Bad Harzburg}, September 30, 1893.

\Right{\textbf{R. Dedekind.}}
\UnitStart{V94}{1}{1894a. Supplement XI}{1}
\Source{Dirichlet, \emph{Vorlesungen über Zahlentheorie}, fourth edition (Braunschweig: Vieweg, 1894), pp.~434–657}
\NFolio{V94}{434}\ChapTitle{XI. On the Theory of Algebraic Integers.}
\Head{\SecMark{V94-s159}{§ 159}§. 159.}
The concept of an \emph{integer} has been extended in this century in a way that has opened up essentially new paths for number theory. Gauss\Fn{\emph{Theoria residuorum biquadraticorum.} II. 1832. — Cf. the papers of \emph{Dirichlet: Recherches sur les formes quadratiques à coefficients et à indéterminées complexes} (Crelle's Journal, vol. 24) and \emph{Untersuchungen über die Theorie der complexen Zahlen} (Abh. d. Berliner Akad. 1841).} took the first and most important step in this area, and we will begin by setting out at least the main features of the theory of the \emph{complex integers} he introduced, since this will surely make it easier to understand the later investigations into the most general algebraic integers.

Up to now we have understood by \emph{integers} only the numbers
\[0, \pm 1, \pm 2, \pm 3, \pm 4 \ldots,\]
that is, all the numbers that arise from the number \(1\) by repeated addition and subtraction. These numbers reproduce themselves under addition, subtraction, and multiplication; in other words, the sums, differences, and products of any two integers are again integers. The fourth basic operation, division, on the other hand, leads to the more inclusive concept of \emph{rational numbers}, the name we give to the quotients\Fn{In keeping with the concept of a quotient, it is taken for granted here and in what follows that the divisor or denominator is a number different from zero.} of any two integers; \NFolio{V94}{435}these rational numbers obviously reproduce themselves under all four basic operations. From now on we will call any system of real or complex numbers with this fundamental property of reproduction a \emph{number field}, or simply a \emph{field}; the collection \(R\) of all rational numbers is therefore a field, and indeed the simplest example of one. Now this field \(R\) of the rational numbers consists of integers and fractional numbers, the latter being numbers that are not integers; from now on we will call the former \emph{rational integers}, to distinguish them from the integers we are about to introduce.

Now, writing \(\sqrt{-1}=i\) for short, we turn to the field \(J\), which consists of all complex numbers \(\omega\) of the form
\[x+yi,\]
where \(x\) and \(y\) stand for arbitrary \emph{rational} numbers, which we will call the \emph{coordinates} of the number \(\omega\). These numbers \(\omega\) do indeed form a field; for if
\[\alpha=x_1+y_1i\text{ and }\beta=x_2+y_2i\]
are any two such numbers, then their sum, difference, product, and quotient, that is, the numbers
\[\begin{aligned}\alpha\pm\beta&=(x_1\pm x_2)+(y_1\pm y_2)i\\ \alpha\beta&=(x_1x_2-y_1y_2)+(x_1y_2+y_1x_2)i\\ \frac{\alpha}{\beta}&=\frac{x_1x_2+y_1y_2}{x_2^2+y_2^2}+\frac{y_1x_2-x_1y_2}{x_2^2+y_2^2}i,\end{aligned}\]
also belong to the same system \(J\). This field \(J\), which obviously also contains all rational numbers, is to be called a \emph{field of degree two} or a \emph{quadratic field}, because all its numbers \(\omega\) arise by repeated application of the four basic operations to the single number \(i\), which is a root of the quadratic equation with rational coefficients
\[i^2+1=0.\]
This equation has the number \(-i\) as its second root. Now if \(\omega=x+yi\) has arisen from \(i\) in the way indicated, and so is a number of the field \(J\), the same operations applied to the number \(-i\) will give the number \emph{conjugate} to \(\omega\), the number \(x-yi\), which likewise belongs to the field \(J\) and which we will always denote by \(\omega'\). Then, conversely, the number conjugate to \(\omega'\) is \NFolio{V94}{436}\((\omega')'=\omega\), and we readily see that the following laws hold for any two numbers \(\alpha\), \(\beta\) of the field \(J\):
\[\begin{aligned}(\alpha\pm\beta)'&=\alpha'\pm\beta'\\ (\alpha\beta)'&=\alpha'\beta'\\ \left(\frac{\alpha}{\beta}\right)'&=\frac{\alpha'}{\beta'}.\end{aligned}\]

By the \emph{norm} of a number \(\omega\) we mean the product \(\omega\omega'\) of the two conjugate numbers \(\omega\) and \(\omega'\), and we denote this norm by the symbol \(N(\omega)\); thus
\[N(x+yi)=(x+yi)(x-yi)=x^2+y^2,\]
and it follows that the norm is always a positive rational number and vanishes only when \(\omega=0\), that is, when \(x=0\) and \(y=0\). Since, moreover, \((\alpha\beta)'=\alpha'\beta'\), and hence
\[(\alpha\beta)(\alpha\beta)'=(\alpha\alpha')(\beta\beta'),\]
we have the theorem:
\[N(\alpha\beta)=N(\alpha)N(\beta),\]
that is, the norm of a product is equal to the product of the norms of its factors; a quite similar theorem obviously holds for quotients as well.

We now divide all the numbers of the field \(J\) into two large classes. A number \(\omega=x+yi\) of this field is to be called a \emph{complex integer}, or simply an \emph{integer}, if both its coordinates \(x\), \(y\) are \emph{integral} rational numbers; but if at least one of the two coordinates is a fractional number, then \(\omega\) too is to be called a \emph{fractional} number. The rational integers \(x\) obviously form part of the system of all complex integers, and conversely, if a complex integer \(x+yi\) is also rational, then it is necessarily a rational integer \(x\). By a \emph{natural} number we always mean, following the old convention, a \emph{positive}, and hence nonzero, \emph{rational integer}.

From the above formulas for the sum, difference, and product of two numbers in \(J\), it is clear, first of all, that our integers reproduce themselves under addition, subtraction, and multiplication. The analogy with the theory of rational numbers leads us, then, to introduce the concept of \emph{divisibility}: the integer \(\alpha\) is called \emph{divisible} by the integer \(\beta\) if \(\alpha=\beta\gamma\) and \(\gamma\) is also an integer; we then call \(\alpha\) a multiple of \(\beta\), and \(\beta\) a divisor or factor of \(\alpha\), or we say that \(\beta\) divides \(\alpha\). \NFolio{V94}{437}From this definition, which leaves the concept of divisibility for rational integers unchanged, we get (as in § 3) the following two \emph{elementary theorems}:

I. \emph{If \(\alpha\) and \(\beta\) are divisible by \(\mu\), then the numbers \(\alpha+\beta\) and \(\alpha-\beta\) are also divisible by \(\mu\).} For from \(\alpha=\mu\alpha_1\) and \(\beta=\mu\beta_1\) it follows that \(\alpha\pm\beta=\mu(\alpha_1\pm\beta_1)\), and since \(\alpha_1\), \(\beta_1\) are integers, the numbers \(\alpha_1\pm\beta_1\) are integers too.

II. \emph{If \(\varkappa\) is divisible by \(\lambda\), and \(\lambda\) is divisible by \(\mu\), then \(\varkappa\) is also divisible by \(\mu\).} For from \(\varkappa=\alpha\lambda\) and \(\lambda=\beta\mu\) it follows that \(\varkappa=(\alpha\beta)\mu\), and since \(\alpha\) and \(\beta\) are integers, \(\alpha\beta\) is also an integer.

If \(\omega=x+yi\) is an integer, then obviously its conjugate \(\omega'=x-yi\) is also an integer, so \(N(\omega)\) is divisible by \(\omega\). This norm is always a natural number if \(\omega\) is nonzero, and from the theorem on the norm of a product we get the following one, whose converse, however, does not hold:

\emph{If \(\alpha\) is divisible by \(\beta\), then \(N(\alpha)\) is also divisible by \(N(\beta)\).}

By a \emph{unit} we mean any integer \(\varepsilon\) that is a divisor of the number \(1\) and consequently also divides every integer. By the preceding theorem, \(N(\varepsilon)\) must divide \(N(1)\), that is, the number \(1\), so we must have
\[N(\varepsilon)=1,\text{ that is, }\varepsilon\varepsilon'=1;\]
conversely, it is clear that every integer \(\varepsilon\) with norm \(=1\) is certainly a unit. Now if we put \(\varepsilon=x+yi\), then \(x^2+y^2=1\), and since \(x\), \(y\) are rational integers, either \(x^2=1\) and \(y=0\), or \(x=0\) and \(y^2=1\). We get, then, the following four units
\[\varepsilon=1, -1, i, -i,\]
which we can also collect in the form
\[\varepsilon=i^n,\]
where \(n\) stands for an arbitrary rational integer. In the theory of rational numbers there are only two units, namely the numbers \(\pm1\).

If two nonzero integers \(\alpha\), \(\beta\) are divisible by each other, the quotients
\[\frac{\beta}{\alpha}\text{ and }\frac{\alpha}{\beta}\]
\NFolio{V94}{438}are integers, and since their product is \(=1\), they are necessarily units. Hence \(\beta=\alpha\varepsilon\), where \(\varepsilon\) is a unit; conversely, if this is so, then \(\alpha=\beta\varepsilon'\), so each of the two numbers \(\alpha\), \(\beta\) is divisible by the other. Two such numbers are called \emph{associated} numbers, and it is clear that any four associated numbers
\[\alpha, \alpha i, -\alpha, -\alpha i\]
behave in exactly the same way in all questions of divisibility: if an integer \(\alpha\) is divisible by an integer \(\mu\), then every number associated with \(\alpha\) is divisible by every number associated with \(\mu\). In what follows, then, we do not take four such associated numbers to be \emph{essentially} different.

Now, to lay a sufficient foundation for the theory of divisibility in our domain of complex integers, we first observe that every number \(\omega=x+yi\) belonging to the field \(J\), whether integral or fractional, can always be written as the sum of two numbers \(\nu\) and \(\omega_1\), the first of which, \(\nu\), is an integer, while \(N(\omega_1)<1\). Indeed, if we subtract the nearest integers \(r\), \(s\) from the rational coordinates \(x\), \(y\), we have \(x=r+x_1\), \(y=s+y_1\), where \(x_1\), \(y_1\) stand for rational numbers whose absolute values are \(\leqq\frac{1}{2}\). If we now put \(\nu=r+si\), \(\omega_1=x_1+y_1i\), then \(\omega=\nu+\omega_1\), where \(\nu\) is an integer and
\[N(\omega_1)=x_1^2+y_1^2\leqq\frac{1}{2}<1.\]
This immediately gives the following important theorem:

\emph{If \(\alpha\) is an arbitrary integer and \(\beta\) a nonzero integer, then we can always choose two integers \(\gamma\) and \(\nu\) so that}
\[\alpha=\nu\beta+\gamma,\text{ \emph{and} }N(\gamma)<N(\beta)\]
\emph{both hold.}

For the quotient of the two numbers \(\alpha\), \(\beta\) is a number \(\omega\) belonging to the field \(J\), so we can write
\[\frac{\alpha}{\beta}=\nu+\omega_1,\text{ hence }\alpha=\nu\beta+\beta\omega_1,\]
where \(\nu\) is an integer and \(N(\omega_1)<1\); it follows that the number \(\gamma=\beta\omega_1=\alpha-\nu\beta\) is also an integer and that for its norm we have \NFolio{V94}{439}\[N(\gamma)=N(\beta)N(\omega_1)<N(\beta),\]
which was to be proved.

With the help of this theorem we can now tackle the problem of finding all common divisors of two given integers \(\alpha\), \(\beta\) (cf. § 4). For if \(\nu\) and \(\gamma\) retain the meanings just assigned to them, it follows from elementary theorems I and II above that every common divisor of \(\alpha\), \(\beta\) is also a common divisor of \(\beta\), \(\gamma\), and conversely. So if \(\gamma\) is not \(=0\), we again determine two integers \(\delta\) and \(\pi\) so that
\[\beta=\pi\gamma+\delta,\text{ and }N(\delta)<N(\gamma)\]
hold, and if \(\delta\) is not \(=0\) either, we go on in the same way until the number zero occurs among the successive division remainders \(\gamma\), \(\delta\ldots\). This must happen after a finite number of operations, because the norms of these remainders are natural numbers that keep decreasing. If \(\mu\) is the last of these remainders with a nonzero value, we have a chain of equations of the form
\[\begin{aligned}\alpha&=\nu\beta+\gamma\\ \beta&=\pi\gamma+\delta\\ \hdotsfor{2}\\ \varkappa&=\sigma\lambda+\mu\\ \lambda&=\tau\mu,\end{aligned}\]
which shows that \(\mu\) is a common divisor of \(\alpha\), \(\beta\), and that conversely every common divisor of \(\alpha\), \(\beta\) is necessarily a divisor of \(\mu\). This number \(\mu\), and likewise every number associated with it, is called the \emph{greatest} common divisor of \(\alpha\) and \(\beta\), because it has the greatest norm of all the common divisors. If \(\alpha\) and \(\beta\) are \emph{rational}, then \(\mu\) is also rational and is identical with the number that was called the greatest common divisor of \(\alpha\) and \(\beta\) in the theory of rational numbers.

Working backward through the equations above, for which we can again use Euler's algorithm (§ 23), we find that there are always two integers \(\xi\), \(\eta\) satisfying the condition
\[\alpha\xi+\beta\eta=\mu\]
\NFolio{V94}{440}(if \(\gamma=0\), \(\mu=\beta\), we can put \(\xi=0\), \(\eta=1\)), and the same theorem obviously holds if \(\mu\) stands not for the greatest common divisor of \(\alpha\), \(\beta\) itself, but for any number divisible by it.

Now that we have proved that any two integers \(\alpha\), \(\beta\) (not both zero) have a greatest common divisor, and at the same time given a method for finding it, it is clear that the theory of divisibility of complex integers must take much the same form as it does for rational numbers. We first single out the following points. Two integers \(\alpha\), \(\beta\) are called \emph{relatively prime numbers}, or numbers without a common divisor, if they have no common divisor apart from the four units. In that case there are always two integers \(\xi\), \(\eta\) satisfying the condition
\[\alpha\xi+\beta\eta=1,\]
and conversely it follows from this equation that \(\alpha\), \(\beta\) are relatively prime numbers. Now if \(\omega\) is an arbitrary integer, it follows from
\[\alpha(\omega\xi)+(\beta\omega)\eta=\omega\]
that every common divisor of \(\alpha\) and \(\beta\omega\) is necessarily a divisor of \(\omega\) (cf. § 5); so if \(\omega\) too is relatively prime to \(\alpha\), the product \(\beta\omega\) is also relatively prime to \(\alpha\), and this theorem, applied repeatedly, gives the following:

\emph{If each of the numbers \(\alpha_1\), \(\alpha_2\), \(\alpha_3\ldots\) is relatively prime to each of the numbers \(\beta_1\), \(\beta_2\ldots\), then the two products \(\alpha_1\alpha_2\alpha_3\ldots\) and \(\beta_1\beta_2\ldots\) are also relatively prime.}

The same equation obviously also gives the following theorems:

\emph{If \(\alpha\), \(\beta\) are relatively prime and \(\beta\omega\) is divisible by \(\alpha\), then \(\omega\) is also divisible by \(\alpha\).}

\emph{If \(\omega\) is a common multiple of the two relatively prime numbers \(\alpha\), \(\beta\), then \(\omega\) is also divisible by their product \(\alpha\beta\).}

By a \emph{complex prime number} we mean an integer \(\pi\) that is not a unit and whose divisors are either associated with \(\pi\) or are units (cf. § 8). Now if \(\alpha\) is an arbitrary integer, one and only one of the following two cases must occur: either \(\alpha\) is divisible by the \NFolio{V94}{441}prime \(\pi\), or \(\alpha\) is relatively prime to \(\pi\); for the greatest common divisor of the two numbers \(\alpha\), \(\pi\) is either associated with \(\pi\) or a unit. In view of what precedes, the following theorem is obvious:

\emph{If a product of several integers \(\alpha\), \(\beta\), \(\gamma\ldots\) is divisible by a prime \(\pi\), then \(\pi\) divides at least one of the factors \(\alpha\), \(\beta\), \(\gamma\ldots\).}

Now every nonzero integer \(\alpha\) is either a unit or a prime, or it has at least one divisor \(\beta\) that is neither a unit nor associated with \(\alpha\). In the last case \(\alpha\) is called a \emph{composite number}, and if we put \(\alpha=\beta\lambda\), then \(\lambda\) is not a unit either. Since \(N(\alpha)=N(\beta)N(\lambda)\), it follows that \(N(\alpha)>N(\beta)>1\), because the four units are the only numbers whose norm is \(=1\). From this it follows readily (cf. § 8) that there is at least one prime dividing \(\alpha\). For if \(\beta\) is not yet a prime and is therefore composite, it has in turn a divisor \(\gamma\) satisfying the condition \(N(\beta)>N(\gamma)>1\), and if \(\gamma\) is not yet a prime, we can go on in the same way until a prime \(\pi\) appears in the sequence of numbers \(\alpha\), \(\beta\), \(\gamma\ldots\). This must happen after a finite number of decompositions, since the steadily decreasing sequence of natural numbers \(N(\alpha)\), \(N(\beta)\), \(N(\gamma)\ldots\) must come to an end. Obviously, then, \(\alpha\) is divisible by \(\pi\) and hence of the form \(\pi\alpha_1\), where \(\alpha_1\) is either a prime or a composite number. In the latter case we can again put \(\alpha_1=\pi_1\alpha_2\), and thus \(\alpha=\pi\pi_1\alpha_2\), where \(\pi_1\) stands for a prime. If \(\alpha_2\) is still not prime but composite, we can go on in the same way until a prime \(\alpha_n=\pi_n\) appears in the sequence of numbers \(\alpha_1\), \(\alpha_2\ldots\). As we see once again from the norms, this must happen after a finite number of decompositions. Then the composite number
\[\alpha=\pi\pi_1\pi_2\ldots\pi_n\]
has been written as a product of \(n+1\) factors, all of them primes. Now suppose the same number \(\alpha\) is also a product of \(m+1\) primes \(\varrho\), \(\varrho_1\), \(\varrho_2\ldots\varrho_m\), so that
\[\pi\pi_1\pi_2\ldots\pi_n=\varrho\varrho_1\varrho_2\ldots\varrho_m.\]
\NFolio{V94}{442}Then by the theorem proved above, the prime \(\pi\) that divides this product \(\alpha\) must divide one of the factors \(\varrho\), \(\varrho_1\), \(\varrho_2\ldots\varrho_m\), say \(\varrho\). But since \(\varrho\) is also a prime, and so has no divisors other than units and those associated with \(\varrho\), we must have \(\pi=\varepsilon\varrho\), where \(\varepsilon\) stands for a unit. Dividing by \(\varrho\) now gives the equation
\[\varepsilon\pi_1\pi_2\ldots\pi_n=\varrho_1\varrho_2\ldots\varrho_m.\]
Since the product on the right is divisible by the prime \(\pi_1\), the same reasoning shows that the number \(\pi_1\) must be associated with one of the factors of this product, say with \(\varrho_1\), and must therefore be of the form \(\varepsilon_1\varrho_1\), where \(\varepsilon_1\) stands for a unit. We get the equation
\[\varepsilon\varepsilon_1\pi_2\ldots\pi_n=\varrho_2\ldots\varrho_m\]
by dividing by \(\varrho_1\), and we can obviously treat it in the same way; it follows, first, that \(m\) is not less than \(n\), and that we can put \(\pi_2=\varepsilon_2\varrho_2\), \(\pi_3=\varepsilon_3\varrho_3\ldots\pi_n=\varepsilon_n\varrho_n\), where \(\varepsilon_2\), \(\varepsilon_3\ldots\varepsilon_n\) stand for units. Now if \(m>n\), we would have
\[\varepsilon\varepsilon_1\varepsilon_2\ldots\varepsilon_n=\varrho_{n+1}\varrho_{n+2}\ldots\varrho_m,\]
so a product of nothing but units would be divisible by at least one prime \(\varrho_{n+1}\), which is impossible. Hence \(m=n\), and the two decompositions of the number \(\alpha\) into prime factors are \emph{essentially} identical. That is, if exactly \(r\) factors occur in one decomposition that are associated with one and the same prime \(\pi\), then exactly \(r\) factors associated with \(\pi\) occur in the other decomposition as well. In this sense we are to understand the \emph{fundamental theorem} just proved (cf. § 8):

\emph{Every composite number can always be written, in essentially only one way, as a product of a finite number of primes.}

It is now also not hard to get a clear view of all the complex primes \(\pi\) in our field \(J\). There are obviously infinitely many natural numbers divisible by a given prime \(\pi\) (one such number is, for example, \(N(\pi)=\pi\pi'\)). The \emph{least} of all these numbers, \(p\), must be a \emph{natural prime}, that is, a positive prime of the field \(R\), hence a prime in the old \NFolio{V94}{443}sense of the word. For \(p\) is \(>1\), since otherwise \(\pi\) would be a unit, and \(p\) cannot be a product of two smaller natural numbers either, since then \(\pi\), being prime, would have to divide one of them, contrary to the definition of \(p\). Every complex prime \(\pi\) is therefore a divisor of one (and obviously only one) natural prime \(p\), so all complex primes \(\pi\) will be found when we look for the divisors of all natural primes \(p\). Now let \(p\) be a natural prime and \(\pi\) a complex prime dividing \(p\). Then \(N(\pi)\) is a divisor of \(p^2=N(p)\), and hence \(N(\pi)\) is either \(=p\) or \(=p^2\). Depending on whether the first or the second case occurs, we will call \(\pi\) a prime of the \emph{first} or \emph{second degree}. In the first case \(p=\pi\pi'=N(\pi)\) is the product of two conjugate primes of the first degree, since obviously \(\pi'\) is always prime whenever \(\pi\) is; in the second case \(p=\pi\varepsilon\), \(N(\varepsilon)=1\), so \(p\) is associated with \(\pi\) and is therefore itself a complex prime of the second degree.

The question of how the nature of the natural prime \(p\) determines which of the two cases occurs could be settled at once from the theory of binary quadratic forms of determinant \(-1\) (§ 68). But our main aim is precisely to show that the theory of forms can be dispensed with altogether, or rather that it can be reduced to the simpler and at the same time deeper-reaching theory of algebraic integers. So here too we seek to solve our problem independently. It is now clear that the second case must occur whenever \(p\equiv3\Mod{4}\); for the norm of every complex integer is the sum of two squares of rational integers and so, on division by four, leaves the remainder \(0\), \(1\), or \(2\), according as both squares are even, exactly one is odd, or both are odd. So the first case can occur only when \(p=2\) or \(p\equiv1\Mod{4}\). This gives us the first result:

\emph{Every natural prime \(p\) of the form \(4h+3\) is a complex prime of the second degree.}

The case \(p=2\) is settled at once by noting that
\[2=N(1-i)=(1-i)(1+i)=i(1-i)^2,\]
which gives the result:

\NFolio{V94}{444}\emph{The number \(2\) is associated with the square of \(1-i\), a prime of the first degree.}

Only the natural primes \(p\) of the form \(4h+1\) now remain. We can settle the question at once by borrowing from the theory of rational numbers the theorem (§ 40) that the number \(-1\) is a quadratic residue modulo each such number \(p\), so that there is a rational integer \(x\) for which \(x^2+1\), that is, the product \((x+i)(x-i)\), is divisible by \(p\). Since neither of the two factors \(x+i\), \(x-i\) is divisible by \(p\), it follows (by the theorem above) that \(p\) cannot be a complex prime, so \(p\) is certainly the product of two conjugate primes of the first degree \(\pi\) and \(\pi'\). Putting \(\pi=a+bi\), we get Fermat's theorem (§ 68)
\[p=a^2+b^2.\]
The two primes \(\pi\), \(\pi'\) cannot be associated, because \(a-bi=i^n(a+bi)\) would imply either \(b=0\), or \(a=0\), or \(a^2=b^2\), all of which are impossible. Thus we get the last result:

\emph{Every natural prime \(p\) of the form \(4h+1\) is the product of two conjugate, nonassociated complex primes of the first degree.}

But if we do not wish to assume the theorem above from the theory of quadratic residues, we can carry the theory of our complex numbers further and reach the same result, as follows. Two complex integers \(\alpha\), \(\beta\) are called \emph{congruent} with respect to a third, \(\mu\), the \emph{modulus}, if their difference \(\alpha-\beta\) is divisible by \(\mu\), and this is indicated by the \emph{congruence}
\[\alpha\equiv\beta\Mod{\mu}.\]
It is then immediately clear that the elementary theorems about congruences (§ 17) can be carried over directly from rational numbers to complex numbers, and just as before (§ 26) it follows that a congruence of the \(n\)th degree whose modulus is a complex \emph{prime} can never have more than \(n\) incongruent roots. Now let \(p\) be a natural prime of the form \(4h+1\). The congruence of the \((p-1)\)th degree
\[\omega^{p-1}\equiv1\Mod{p}\]
\NFolio{V94}{445}is satisfied by at least \(p\) incongruent numbers \(\omega\), namely \(\omega=i\) and (by § 19) \(\omega=1, 2, 3\ldots(p-1)\); so the modulus \(p\) is not a complex prime, and the same result as before follows.

Now that we have laid the foundations of the theory of complex integers in what precedes, we will confine ourselves to a few questions. In choosing them we are guided by the wish to develop certain concepts that will occur in the general theory of algebraic integers to follow, using the simple example before us, the field \(J\).

Let \(\mu\) be a nonzero complex integer. We divide all complex integers into \emph{number classes}, putting two numbers in the same class always and only when they are congruent with respect to \(\mu\) (cf. § 18). Such a division is possible because two numbers congruent to a third are necessarily congruent to each other. Our problem is to determine the \emph{number} of these different classes. To this end we begin by considering just one of these classes, namely the \emph{collection} \(\mathfrak{m}\) of all numbers divisible by \(\mu\), that is, \(\equiv0\Mod{\mu}\). This collection \(\mathfrak{m}\) is identical with the system of all numbers of the form \(\mu(x+yi)\), where \(x\) and \(y\) stand for arbitrary rational integers. We will come across such \emph{homogeneous linear forms}, in which the variables are \emph{rational integers}, very often as we go on\Fn{Cf. \Go{en-V94-s168}{§§ 168}, 172.}; if, for example, \(\alpha\), \(\beta\) stand for arbitrary real or complex constants, and \(x\) and \(y\) for arbitrary rational integers, we will denote the \emph{collection} of all values taken by the linear form \(\alpha x+\beta y\) by the symbol \([\alpha, \beta]\) for short, so that from now on this symbol is used in quite a different sense from the one it had earlier in Euler's continued fraction algorithm. The two constants \(\alpha\), \(\beta\), which we call the \emph{basis numbers} of the system \([\alpha, \beta]\), can now be varied in infinitely many ways, that is, replaced by other basis numbers \(\alpha_1\), \(\beta_1\), in such a way that the system \([\alpha_1, \beta_1]\) remains completely identical with the system \([\alpha, \beta]\). This will always be the case, for example, when the two pairs of basis numbers satisfy two relations of the form \NFolio{V94}{446}\[\alpha=p\alpha_1+q\beta_1,\quad \beta=r\alpha_1+s\beta_1,\]
where \(p\), \(q\), \(r\), \(s\) stand for four rational integers with determinant given by
\[ps-qr=\pm1;\]
for we then have conversely
\[\pm\alpha_1=s\alpha-q\beta,\quad \pm\beta_1=-r\alpha+p\beta,\]
so that every number belonging to one of the two systems \([\alpha, \beta]\), \([\alpha_1, \beta_1]\) is also contained in the other, which we express for short by \([\alpha, \beta]=[\alpha_1, \beta_1]\).

We will apply such a change of basis to our case, where we are dealing with the system
\[\mathfrak{m}=[\mu, \mu i]\]
of all numbers \(\mu(x+yi)\) divisible by \(\mu\). We denote by \(m\) the greatest natural number that divides \(\mu\) and accordingly put
\[\mu=m(p-qi),\quad \mu i=m(q+pi),\]
where \(p\), \(q\) stand for rational integers with no common divisor. We then choose (by § 24) two rational integers \(r\), \(s\) satisfying the condition
\[ps-qr=1,\]
and put
\[a=p^2+q^2,\quad b=pr+qs.\]
Then
\[\begin{aligned}ma&=p.\mu+q.\mu i\\ m(b+i)&=r.\mu+s.\mu i,\end{aligned}\]
and by the remark above it follows that these two numbers \(ma\) and \(m(b+i)\) also form a basis of the system \(\mathfrak{m}\), that is,
\[\mathfrak{m}=[ma, m(b+i)].\]

With this change of basis we can easily determine the number of all incongruent numbers with respect to the modulus \(\mu\). For if
\[\omega=h+ki\]
is any given complex integer, the class consisting of all numbers
\[\omega_1=h_1+k_1i\]
\NFolio{V94}{447}congruent to it is found by putting
\[\omega_1=\omega+max+m(b+i)y,\]
and hence
\[h_1=h+max+mby,\quad k_1=k+my,\]
where \(x\), \(y\) run through all rational integers. The form of these two equations shows that we can choose first \(y\), then \(x\), in exactly one way so that
\[0\leqq k_1<m\text{ and }0\leqq h_1<ma\]
hold. Thus in each class there is one and only one representative \(\omega_1=h_1+k_1i\) satisfying the two conditions above. Hence the number of all the different classes is equal to the number of all the different pairs \(h_1\), \(k_1\) satisfying these conditions, and thus to the product \(m^2a=N(\mu)\) of the number \(m\) of values of \(k_1\) and the number \(ma\) of values of \(h_1\). We thus get the following result:

\emph{The number of all incongruent numbers with respect to the modulus \(\mu\) is \(=N(\mu)\).}

It is now no trouble either to determine the number \(\psi(\mu)\) of those incongruent numbers that are relatively prime to the modulus \(\mu\). This function \(\psi(\mu)\) plainly has the same importance for our present theory of numbers as the function \(\varphi(m)\) for the theory of rational numbers (§§ 11–14, 138). By reasoning quite similar to what we used then, we find
\[\psi(\mu)=1\]
if \(\mu\) is a unit, but otherwise
\[\psi(\mu)=N(\mu)\prod\left(1-\frac{1}{N(\pi)}\right),\]
where the product sign ranges over all essentially different primes \(\pi\) dividing \(\mu\). In addition,
\[\psi(\mu_1\mu_2)=\psi(\mu_1)\psi(\mu_2)\]
if \(\mu_1\), \(\mu_2\) are relatively prime numbers, and
\[\sum\psi(\delta)=N(\mu),\]
where the summation sign ranges over all essentially different divisors \(\delta\) of the number \(\mu\). Moreover, if \(\omega\) is relatively prime to \(\mu\), we always have
\[\omega^{\psi(\mu)}\equiv1\Mod{\mu},\]
\NFolio{V94}{448}which corresponds to Fermat's theorem (§§ 19, 127). For brevity, however, we must leave it to the reader to carry out the proofs of these theorems, and we can do so all the more readily since we will treat the same questions later (\Go{en-V94-s180}{§ 180}) in their most general form.

We do, however, want to say a few words about the connection between the theory of complex integers and that of \emph{quadratic forms} of determinant \(-1\). Above we put the system \(\mathfrak{m}=[\mu, \mu i]\) of all numbers divisible by \(\mu\) into the form \([ma, m(b+i)]\), where the numbers \(m\), \(a\), \(b\) were to be derived from the given number \(\mu\) by certain rules. Two of these three numbers, \(m\) and \(a\), were completely determined, while \(b\) depended on the choice of the two auxiliary numbers \(r\), \(s\). Every other pair \(r_1\), \(s_1\) satisfying the condition
\[ps_1-qr_1=1\]
is (by § 24) of the form
\[r_1=r+hp,\quad s_1=s+hq,\]
where \(h\) stands for an arbitrary rational integer, and gives, in place of \(b\), the number
\[b_1=pr_1+qs_1=b+ha\equiv b\Mod{a}.\]
The rational numbers \(b_1\) therefore run through all the members of a completely determined number class with respect to the modulus \(a\), and it is obviously immaterial which representative \(b\) of this class we choose. The class can also be defined directly, without bringing in the auxiliary numbers \(r\), \(s\). Indeed, since \(a=p^2+q^2\), it follows from the definition of \(b\) that
\[pb\equiv q,\quad qb\equiv-p\Mod{a},\]
and since the two given numbers \(p\), \(q\) have no common divisor, each is necessarily relatively prime to \(a\), so either one of these two congruences completely determines \(b\) with respect to the modulus \(a\). Squaring one of these congruences and bearing in mind that \(p^2\equiv-q^2\Mod{a}\), we get
\[b^2\equiv-1\Mod{a}.\]
Consequently
\[b^2=-1+ac,\]
where \(c\), like \(a\), is a natural number, and \((a, b, c)\) is a positive quadratic form of determinant \(-1\). Now all \NFolio{V94}{449}numbers \(\lambda\) divisible by \(\mu\), and hence contained in the system \(\mathfrak{m}\), are of the form
\[\lambda=m(ax+(b+i)y),\]
where \(x\), \(y\) stand for arbitrary rational integers, and by multiplying by the conjugate number \(\lambda'\) we get, since \(m^2a=N(\mu)\), the result
\[N(\lambda)=N(\mu)(ax^2+2bxy+cy^2).\]
In this way every given complex integer \(\mu\) leads to a definite family of parallel\Fn{Cf. § 56, note.} quadratic forms \((a, b, c)\) whose determinant is \(=-1\).

Conversely, if \((a, b, c)\) is such a (positive) form, so that
\[ac=(b+i)(b-i),\]
we denote by \(\gamma\) the greatest common divisor of the two complex integers \(a\) and \(b+i\), and put
\[a=\alpha\gamma,\quad b+i=\beta\gamma.\]
Now \(\alpha\), \(\beta\) are relatively prime and both divide the number \(\alpha c=\beta(b-i)\), so that number must be divisible by the product \(\alpha\beta\), and consequently
\[c=\beta\delta,\quad b-i=\alpha\delta,\]
where \(\delta\) also stands for a complex integer. If, as we may always do, we replace all the numbers occurring here by their conjugates, we get
\[a=\alpha'\gamma',\quad b+i=\alpha'\delta',\]
and since \(\gamma\) is the greatest common divisor of these two numbers, the number \(\alpha'\) that divides them both must also divide \(\gamma\). If accordingly we put
\[\gamma=\varepsilon\alpha',\]
it follows that
\[a=\varepsilon\alpha\alpha'=\varepsilon N(\alpha);\]
hence \(\varepsilon\) is a natural number, and since it divides \(\gamma\), and so also \(b+i\), it must be \(=1\). We therefore have \(\gamma=\alpha'\), and so
\[a=\alpha\alpha'=N(\alpha),\quad b+i=\beta\alpha'.\]
\NFolio{V94}{450}But since \(b+i=\alpha'\delta'\), it follows that \(\delta'=\beta\), \(\delta=\beta'\), and hence
\[c=\beta\beta'=N(\beta),\quad b-i=\alpha\beta'.\]
Now let
\[\alpha=p+qi,\quad \beta=r+si.\]
It follows that
\[\begin{aligned}a&=p^2+q^2,&\quad c&=r^2+s^2\\ b&=pr+qs,&\quad 1&=ps-qr,\end{aligned}\]
so that the substitution \(\left(\begin{smallmatrix}p,&r\\q,&s\end{smallmatrix}\right)\) takes the form \((1, 0, 1)\) into the form \((a, b, c)\) (§ 54). Thus our theory of complex integers gives directly the proof that all (positive) forms of determinant \(-1\) are equivalent (§ 68). —

Several other domains of integers could be treated in exactly the same way as we have treated the complex integers \(x+yi\) here. If, for example, \(\theta\) stands for a root of one of the following eight quadratic equations
\[\begin{gathered}\theta^2+\theta+1=0, \theta^2+\theta+2=0, \theta^2+2=0, \theta^2+\theta+3=0,\\ \theta^2+\theta-1=0, \theta^2-2=0, \theta^2-3=0, \theta^2+\theta-3=0,\end{gathered}\]
and we let \(x\), \(y\) run through all integral and fractional rational numbers, the corresponding numbers of the form \(x+y\theta\) form a quadratic field. By the most general definition of an \emph{algebraic integer}, which we will give in \Go{en-V94-s173}{§ 173}, all and only those numbers \(x+y\theta\) whose coordinates \(x\), \(y\) are \emph{integral} rational numbers are to count as integers. In each of the eight domains \([1, \theta]\) of algebraic integers formed in this way, the same fundamental laws hold for divisibility and for the composition of numbers from numbers that deserve to be called primes. This follows at once when we observe that in all these cases the greatest common divisor of two such integers can be found by the familiar division process. It is just as easy to see how these domains of numbers are connected with quadratic forms, some of the first kind and some of the second kind (§ 61), whose determinants are the eight numbers
\[\begin{gathered}-3, -7, -2, -11,\\ +5, +2, +3, +13.\end{gathered}\]
In the last four cases there are, it is true, infinitely many units (corresponding to all the solutions of Pell's \NFolio{V94}{451}equation), but this does not make the theory of these domains essentially more difficult. In each case the forms in question constitute a single class; only for determinant \(+3\) are there two classes, but multiplying by \(-1\) takes them into each other (cf. \Go{en-V94-s181}{§§ 181}, 182).

There are also domains of numbers in which the division process just mentioned (at least in its simplest form, given above) does \emph{not} work any longer, but in which the same laws for the composition of numbers from primes \emph{nevertheless} hold. An example is the domain of integers of the form \(x+y\theta\), where \(\theta\) is a root of the equation
\[\theta^2+\theta+5=0;\]
the corresponding quadratic forms of the second kind, with determinant \(-19\), again form just one class.

Things are quite different, however, for example in the domain \([1, \theta]\) of integers of the form \(x+y\theta\), where \(\theta\) stands for a root of the equation
\[\theta^2+5=0\]
and \(x\), \(y\) again run through all rational integers. Here the division process just mentioned no longer works, and at the same time we see for the first time the peculiar phenomenon that numbers that cannot be decomposed further into factors of smaller norm still do not have the character of true primes. Rather, one and the same number can often be written in several essentially different ways as a product of such indecomposable numbers. For the number \(21\), for example, we have the equality
\[3.7=(1+2\theta)(1-2\theta),\]
and each of the four numbers \(3\), \(7\), \(1\pm2\theta\) is an indecomposable number\Fn{Cf. §§ 16, 176.}. The corresponding quadratic forms of determinant \(-5\) fall into \emph{two} different classes, of which the forms \((1, 0, 5)\) and \((2, 1, 3)\) can be taken as representatives (§ 71), and the phenomenon just described is inseparably connected with this.

The same phenomenon occurs in infinitely many other domains of algebraic integers in fields of the second or higher degree. In all these cases it seemed an entirely \NFolio{V94}{452}hopeless undertaking to try to reduce the composition and divisibility of numbers to simple laws. But, as has happened more than once before in similar circumstances in the development of the mathematical sciences, here too this seemingly insurmountable difficulty has become the source of a truly great and far-reaching discovery. For in investigating the domains of numbers to which the problem of cyclotomy leads, Kummer\Fn{\emph{Zur Theorie der complexen Zahlen} (Crelle's Journal, vol. 35).} found that the old Euclidean laws of divisibility regain their full force even in these domains as soon as the domains are made complete by introducing new numbers, which he called \emph{ideal numbers}. To achieve the same result for \emph{every} domain of integers arising from an arbitrary algebraic equation is the problem we intend to take up in this last supplement of the present work. We mean to solve it by developing the \emph{foundations of a general theory of numbers} that embraces all special cases without exception.

\Head{\SecMark{V94-s160}{§ 160}§. 160.}
To reach this goal, we must first of all take up the most important foundations of present-day algebra, which we will do in the next sections (through \Go{en-V94-s167}{§ 167}). Our account of the subject starts from the following concept, already mentioned above:

A system \(A\) of real or complex numbers \(a\) is to be called a \emph{field}\Fn{Cf. \Go{en-V71-s159}{§ 159} of the second edition of this work (1871). Here, as in the natural sciences, in geometry, and in the life of human society, this name is meant to designate a system that has a certain completeness, perfection, and self-contained character, so that it appears as an organic whole, a natural unity. At first, in my Göttingen lectures (1857 to 1858), I used the name \emph{rational domain} for the same concept, but that is less convenient. The concept coincides in essence with what Kronecker called a \emph{domain of rationality} (\emph{Grundzüge einer arithmetischen Theorie der algebraischen Grössen.} 1882). Cf. also the paper by H. Weber and me, \emph{Theorie der algebraischen Functionen einer Veränderlichen.} (Crelle's Journal, vol. 92, 1882).} if the sums, differences, products, and \NFolio{V94}{453}quotients of any two of these numbers \(a\) belong to the same system \(A\).

We also express this same property by saying that the numbers of a field reproduce themselves under the rational operations (addition, subtraction, multiplication, division). We take it for granted here that the number zero can never be the denominator of a quotient; we therefore always assume as well that a field contains at least one nonzero number, since otherwise we could not speak of a quotient within this system at all.

The system \(R\) of all \emph{rational} numbers obviously forms a field, and this is the simplest or, we may also say, the \emph{smallest} field, because it is wholly contained in every other field \(A\). Indeed, if we choose any nonzero number \(a\) from \(A\), the quotient of this number \(a\) by itself, that is, the number \(1\), is also in \(A\) by definition. And since repeated addition and subtraction give all rational integers from this number, and division gives all rational numbers from these, \(R\) is wholly contained in \(A\).

Each particular irrational root \(\theta\) of a quadratic equation with rational coefficients generates, as already noted in \Go{en-V94-s159}{§ 159}, a particular \emph{quadratic} field, which we will denote by \(R(\theta)\); it consists of all numbers of the form \(x+y\theta\), where \(x\) and \(y\) run through all rational numbers. We can readily see that there are infinitely many different quadratic fields \(R(\theta)\), although one and the same field is always generated by infinitely many different numbers \(\theta\).

The system \(Z\) of \emph{all} real and complex numbers is also a field, and it is the \emph{largest} conceivable, since every other field is contained in it. Between the two extremes \(R\) and \(Z\) lies, moreover, the field consisting of all \emph{real} numbers, both rational and irrational.

As the examples just given show, we very often need to express the fact that all the numbers of a field \(D\) also belong to a field \(M\). In this case, for brevity, we will call \(D\) a \emph{divisor} of \(M\), and conversely \(M\) a \emph{multiple} of \(D\). Thus every field is a divisor and a multiple of itself, and if each of the two fields \NFolio{V94}{454}\(A\), \(B\) is a divisor of the other, they are identical, which is denoted by \(A=B\). If \(D\) is a divisor of \(M\) but different from \(M\), we may call \(D\) a \emph{proper} divisor of \(M\) and \(M\) a \emph{proper} multiple of \(D\). If \(A\) is a divisor of \(B\) and \(B\) a divisor of \(C\), then \(A\) is also a divisor of \(C\). The field \(R\) is a common divisor, the field \(Z\) a common multiple, of all fields.

We can now form new fields from given fields by definite rules. In what follows we consider two such constructions: that of the \emph{greatest} common divisor and that of the \emph{least} common multiple or the \emph{product.}

If \(A\), \(B\) are any two fields, then the collection \(D\) of all numbers \(u\), \(v\ldots\) that belong to both fields is again a field, because the sums, differences, products, and quotients of \(u\), \(v\) are contained in \(A\) as well as in \(B\), and hence also in \(D\). This field \(D\) is a common divisor of \(A\), \(B\), and we will call it the \emph{greatest} common divisor of \(A\), \(B\), since every other common divisor is obviously a divisor of \(D\). If \(A\) is a divisor of \(B\), then \(D=A\), and conversely.

This reasoning carries over directly to a system of more than two, or even infinitely many, fields \(A\), \(B\ldots\); the totality of the numbers that belong to all these fields in common is a field and is called their greatest common divisor.

The second way of forming fields rests on the following consideration, which is just as simple. Given a particular system \(G\) of numbers \(g\), whether finite or infinite in number, there are always fields \(M'\) (for example, the field \(Z\) mentioned above) containing all these numbers \(g\). By what we have just seen, the greatest common divisor \(M\) of all these fields \(M'\) is itself such a field \(M'\), and indeed the smallest of them all. It is important to get a clear picture, by a simple construction, of this field \(M\), which is completely determined by the system \(G\); for this purpose we may assume that \(G\) does not consist of the single number zero. First, \(M\) must contain every number \(h\) that is either itself a number \(g\) or a product of several\Fn{Here, as later, this will always mean a \emph{finite} number of things.} factors \(g\); \NFolio{V94}{455}these numbers \(h\) reproduce themselves under multiplication. Then \(M\) must contain every number \(k\) that is either itself a number \(h\) or a sum of several numbers \(h\); these numbers \(k\), which include the numbers \(g\) as well, reproduce themselves under addition and multiplication. Further, \(M\) must contain every difference \(l\) of any two numbers \(k\); these numbers \(l\) reproduce themselves under addition, subtraction, and multiplication, and they also include all the numbers \(k=(k+k)-k\). Finally, \(M\) must also contain every quotient \(m\) of any two numbers \(l\); these numbers \(m\) reproduce themselves under all four rational operations and obviously form the field \(M\), since they include every number \(l=ll:l\), and consequently every number \(k\), \(h\), \(g\) as well. In this way we have found that every number \(m\) of this field \(M\) can be formed from the numbers \(g'\), \(g''\ldots\) of the given system \(G\) by a \emph{finite} number of rational operations. Such numbers \(m\) are said to be \emph{rationally expressible in terms of the system \(G\)}; the field \(M\) is the collection of all these numbers \(m\) and can conveniently be denoted by \(R(G)\) or \(R(g', g''\ldots)\). Following a way of speaking that goes back to Galois, we will also say that the field \(M\) arises from the field \(R\) of the rational numbers by \emph{adjunction} of the system \(G\) of numbers \(g'\), \(g''\ldots\); more generally, if \(A\) is any field, we denote by \(A(g', g''\ldots)\) the field generated from \(A\) by adjunction of the numbers \(g'\), \(g''\ldots\), that is, the smallest field containing, besides the numbers of the field \(A\), the numbers \(g'\), \(g''\ldots\) as well.

Now suppose we have any system of fields \(A\), \(B\ldots\), and include in the system \(G\) all and only those numbers \(g\) that are contained in at least one of these fields. The corresponding field \(M\), which consists of all numbers \(m\) rationally expressible in terms of these numbers \(g\), is then a common multiple of \(A\), \(B\ldots\), and indeed the \emph{least}, since by the above every other common multiple \(M'\) is a multiple of \(M\). For brevity, however, we will also call the field \(M\) the \emph{product} of the \emph{factors} \(A\), \(B\ldots\), and denote it by \(AB\ldots\). The order of the factors makes no difference, since obviously \(AB=BA\), \((AB)C=A(BC)\), and so on. If we apply the construction of the field \(M\) described above to the case of two fields \(A\), \(B\), the system \(G\) consists of \NFolio{V94}{456}all numbers \(a\) of the field \(A\) and all numbers \(b\) of the field \(B\). The numbers \(h\) are the products \(ab\), the numbers \(k\) and \(l\) are sums of such products, and consequently the product \(AB\) consists of all quotients of the form
\[m=\frac{a_1'b_1'+a_2'b_2'+\cdots+a_r'b_r'}{a_1b_1+a_2b_2+\cdots+a_sb_s}.\]
That \(A\) is a divisor of \(B\) can conveniently be expressed by \(AB=B\), and we always have \(AA=A\).

\Head{\SecMark{V94-s161}{§ 161}§. 161.}
It happens very often in mathematics and in other sciences that, given a system \(A\) of things or elements \(a\), each particular element \(a\) is replaced according to a certain law by a definite corresponding element \(a'\) (which may or may not be contained in \(A\)); such a law is usually called a \emph{substitution}, and we say that under this substitution the element \(a\) goes over into the element \(a'\), and likewise the system \(A\) into the system \(A'\) of the elements \(a'\)\Fn{It was already stated in the third edition of this work (1879, note on p. 470) that the whole science of numbers, too, rests on this ability of the mind to compare a thing \(a\) with a thing \(a'\), or to refer \(a\) to \(a'\), or to assign to \(a\) a corresponding \(a'\), without which no thinking at all is possible. The working out of this idea has since been published in my work \emph{Was sind und was sollen die Zahlen?} (Braunschweig 1888); the notation used there for mappings and their composition differs a little in outward form from the notation used here.}. The language becomes a little more convenient and more suggestive if, as we shall, we think of this substitution as a \emph{mapping} of the system \(A\), and accordingly call \(a'\) the \emph{image} of \(a\), and likewise \(A'\) the image of \(A\). For clarity it is often necessary to give such a law of mapping a special sign, for example \(\varphi\), to distinguish it from others; when we do so, we shall also denote the image \(a'\) into which \(a\) goes over under \(\varphi\) by \(a\varphi\). If, further, \(T\) is a \emph{part} of \(A\), that is, a system of elements \(t\) all contained in \(A\), then \(T\varphi\) is to denote the system consisting of the images \NFolio{V94}{457}\(t\varphi\) of all these elements \(t\); thus \(A\varphi\) is identical with the \(A'\) above.

We now apply this concept to an arbitrary \emph{number field} \(A\), but consider only those substitutions \(\varphi\) under which every number \(a\) contained in \(A\) goes over again into a number \(a'=a\varphi\). Taken in such generality, however, these substitutions would not yet be of any interest at all; rather, we ask whether it is possible to map the numbers \(a\) of the field \(A\) to numbers \(a'\) in such a way \emph{that all rational relations among the numbers \(a\) carry over in full to the images \(a'\)}; or in other words, we require that if a number \(t\) has been derived by rational operations from arbitrary numbers \(u\), \(v\), \(w\ldots\) of the field \(A\), so that it, too, belongs to the field \(A\), then the same rational operations on the images \(u'\), \(v'\), \(w'\ldots\) should always yield the image \(t'\) of the number \(t\). A substitution or mapping \(\varphi\) distinguished from others by this property is what we shall call a \emph{permutation of the field \(A\)}. Since every rational operation consists of a finite number of simple additions, subtractions, multiplications, and divisions, it is clear that the mapping \(\varphi\) is such a permutation if and only if the following four \emph{fundamental laws} hold for any two numbers \(u\), \(v\) contained in \(A\):
\[(u+v)'=u'+v'\tag{1}\]
\[(u-v)'=u'-v'\tag{2}\]
\[(uv)'=u'v'\tag{3}\]
\[\left(\frac{u}{v}\right)'=\frac{u'}{v'}.\tag{4}\]

Of these conditions characteristic of a permutation, that is, necessary and sufficient for it, the last evidently requires \emph{that the images \(a'\) do not all vanish}; conversely, if a \emph{mapping} \(\varphi\) under which every number \(a\) of the field \(A\) goes over into a number \(a'\) has this property and also obeys laws (1) and (3), then, as we shall now prove, laws (2) and (4) follow, so that \(\varphi\) is a \emph{permutation} of the field \(A\). Indeed, equation (2) follows directly from equation (1) if, as we may plainly do, we replace the arbitrary number \(u\) of the field \NFolio{V94}{458}\(A\) by the number \((u-v)\), which is also contained in \(A\); in the same way, in (3), if \(v\) is nonzero, we may replace \(u\) by the quotient \(u:v\), which first gives
\[u'=\left(\frac{u}{v}\right)'v'.\]
Now if we had \(v'=0\), the images \(u'\) of \emph{all} numbers \(u\) contained in \(A\) would vanish, but this contradicts our express assumption; hence the image \(v'\) of every nonzero number \(v\) is also nonzero, and law (4) therefore holds, which was to be proved.

It follows, further, that the system \(A'\) into which the field \(A\) goes over under a permutation \(\varphi\) is again a \emph{field}. Indeed, \(A'\) consists of all and only those numbers \(u'\), \(v'\ldots\) that are images of numbers \(u\), \(v\ldots\) of the field \(A\); moreover, by (1) any nonzero number \(v'\) of the system \(A'\) is certainly the image of a nonzero number \(v\) of the field \(A\). It follows that the sums, differences, products, and quotients of any two numbers \(u'\), \(v'\) contained in \(A'\) also belong to the system \(A'\), since by laws (1), (2), (3), (4) they too are images of numbers of the field \(A\); hence \(A'\) is a field, which was to be proved.

We note next that any two \emph{different} numbers \(u\), \(v\) of the field \(A\) also have \emph{different} images \(u'\), \(v'\)\Fn{In the language adopted in the work cited above (§ 3), every permutation of a field is therefore a \emph{similar} or \emph{distinct} mapping of it; \(A\) and \(A'\) are \emph{similar} systems.}, for otherwise, by (2), the image of the nonzero number \((u-v)\) would vanish, which, as we have already proved, is impossible. Thus every particular number \(a'\) contained in the field \(A'\) is the image of a single, completely determined number \(a\) of the field \(A\). We can therefore pair the permutation \(\varphi\), under which \(A\) goes over into \(A'\), with a mapping of the field \(A'\) to be denoted by \(\varphi^{-1}\), under which each particular number \(a'\) contained in \(A'\) goes over into this particular number \(a\) of the field \(A\); but this mapping \(\varphi^{-1}\) is certainly a \emph{permutation of} \NFolio{V94}{459}\emph{the field \(A'\)}. For if \(u'\), \(v'\) denote two arbitrary numbers of the field \(A'\), and \(u\), \(v\) their corresponding numbers in the field \(A\), then by (1) and (3) the numbers \(u'+v'\) and \(u'v'\) of the field \(A'\) go over under \(\varphi^{-1}\) into the numbers \(u+v\) and \(uv\), which was to be shown. Moreover, it is clear that under \(\varphi^{-1}\) the field \(A'\) goes over into the whole field \(A\), not into some proper divisor of \(A\); for \emph{every} number \(a\) contained in \(A\) really is the image of a number \(a'\) contained in \(A'\), produced by the permutation \(\varphi^{-1}\). We shall call each of these two permutations \(\varphi\) and \(\varphi^{-1}\) the \emph{reverse} or \emph{inverse} of the other, the two fields \(A\) and \(A'\) \emph{conjugate fields}, and any two corresponding numbers \(a\) and \(a'\) \emph{conjugate numbers}.

The mapping of a field \(A\) under which each of its numbers goes over \emph{into itself} plainly satisfies conditions (1), (2), (3), (4), and is consequently a permutation; we shall call it the \emph{identical} permutation of \(A\). It follows that every field is conjugate to itself.

Besides the identical permutation, the field \(J\) or \(R(i)\) considered in \Go{en-V94-s159}{§ 159} has a second permutation, under which every number \(x+yi\) it contains goes over into the conjugate number \(x-yi\). If \(x\), \(y\) are not restricted to rational numbers but denote arbitrary real numbers, the same permutation also applies to the field \(Z\) consisting of all numbers.

We saw in the preceding section that every field \(A\) also contains all rational numbers; now let \(\varphi\) again be an arbitrary permutation of \(A\), and apply law (4) to the case \(u=v\). We find that \(1'=1\), and from this, by laws (1), (2), (3), (4), it follows that every \emph{rational} number of the field \(A\), since it is formed from the number \(1\) by a finite number of simple rational operations, goes over \emph{into itself} under the permutation \(\varphi\). The field \(R\) of the rational numbers therefore has no permutation other than the identical one.

If \(\varphi\) is a permutation of the field \(A\), we shall say, conversely, that \(A\) \emph{belongs to} \(\varphi\) or is the field \emph{belonging to} \(\varphi\), or, for short, we shall simply call \(A\) \emph{the field of the permutation \(\varphi\)}, while \(A\varphi\) is called \emph{the field generated by \(\varphi\)}.

\NFolio{V94}{460}We shall write \(\varphi=\psi\) to indicate that \(\varphi\) and \(\psi\) are only different signs for one and the same field permutation; this means, then, that \(\varphi\) and \(\psi\) are permutations of the same field \(A\), and that for every number \(a\) contained in \(A\) we always have \(a\varphi=a\psi\). If either of these conditions fails, we call \(\varphi\) and \(\psi\) \emph{different.}

Now let \(\Phi\) denote a system of permutations of arbitrary fields. We shall call a number contained in all these fields (and hence also in their greatest common divisor) \emph{single-valued}, \emph{two-valued}, and so on, \emph{with respect to \(\Phi\)} or \emph{for \(\Phi\)}, according as the number of \emph{different} values into which it goes over under all these permutations is \(=1\), \(2\), and so on. Thus, by what we have shown above, every \emph{rational} number is single-valued with respect to every system \(\Phi\); the following theorem is equally important:

\emph{If \(\Phi\) is a system of \(n\) different permutations \(\varphi_1\), \(\varphi_2\ldots\varphi_n\) of the same field \(A\), then there are in this field infinitely many numbers that are \(n\)-valued with respect to \(\Phi\).}

To prove this, if \(t\) denotes any number in \(A\), we shall put \(t\varphi_r=t_r\) for short. If \(n=2\), the theorem is self-evident from what we have shown above. If \(n>2\), we may assume that a number \(a\) has already been found in \(A\) that goes over under the \(n-1\) permutations \(\varphi_2\), \(\varphi_3\ldots\varphi_n\) into as many different numbers \(a_2\), \(a_3\ldots a_n\). Now if \(a_1\) is also different from all these numbers, the number \(a\) has the property stated in the theorem. Otherwise, if for example \(a_1=a_2\), choose another number \(b\) from \(A\) that goes over under \(\varphi_1\), \(\varphi_2\) into two different numbers \(b_1\), \(b_2\), and consider all numbers of the form \(y=ax+b\) generated by arbitrary \emph{rational} numbers \(x\), and hence belonging to the same field \(A\); since, by what we have shown above, \(x\) goes over into itself under every permutation, laws (1) and (3) give in general \(y_r=a_rx+b_r\), and so also
\[y_r-y_s=(a_r-a_s)x+(b_r-b_s),\]
where \(r\), \(s\) denote any combination of two different numbers from the sequence \(1\), \(2\ldots n\). For the combination \(r=1\), \(s=2\), it follows that the numbers \(y_1\), \(y_2\) are always different from each other, however the rational number \(x\) is chosen, since \(a_1=a_2\) but \(b_1\) is different from \(b_2\). For every other combination \(r\), \(s\), \(a_r\) is different from \(a_s\), and \NFolio{V94}{461}consequently there is either no rational number \(x\) or only one for which \(y_r=y_s\); if we go through all the combinations and exclude these numbers \(x\), if any, of which there are certainly \(<\frac{1}{2}n(n-1)\), then every other rational number \(x\) certainly generates a number \(y\) that goes over under the \(n\) permutations into \(n\) different numbers \(y_1\), \(y_2\ldots y_n\), which was to be proved.

From this we draw another important consequence. By a very well-known theorem of the theory of determinants, to which we shall return later (in \Go{en-V94-s167}{§ 167}), the product of all the differences \(y_r-y_s\) for which \(r<s\) is equal to the determinant
\[\begin{vmatrix}y_1^{n-1}&y_1^{n-2}&\ldots&y_1&1\\ y_2^{n-1}&y_2^{n-2}&\ldots&y_2&1\\ \hdotsfor{5}\\ y_n^{n-1}&y_n^{n-2}&\ldots&y_n&1\end{vmatrix},\]
whose elements are the powers \((y_r)^{n-s}\), where \(r\), \(s\) now run independently through all the values \(1\), \(2\ldots n\). In our case, then, this determinant is nonzero. Now \(y_r=y\varphi_r\), and by law (3) the power is therefore given by \((y_r)^{n-s}=(y^{n-s})\varphi_r\); so, if we put \(y^{n-s}=a^{(s)}\), we arrive at the theorem:

\emph{If the \(n\) permutations \(\varphi_1\), \(\varphi_2\ldots\varphi_n\) of the same field \(A\) are different from each other, there is in \(A\) a system of \(n\) numbers \(a'\), \(a''\ldots a^{(n)}\) such that the determinant formed from the elements \(a^{(s)}\varphi_r\) does not vanish.}

\Head{\SecMark{V94-s162}{§ 162}§. 162.}
After these considerations, which concern permutations of one and the same field, we turn to the \emph{composition}\Fn{This is only a special case of the composition of mappings of arbitrary systems; cf. the end of § 2 of my work cited above, where, however, the notation is different.} of two permutations \(\varphi\), \(\psi\), which is possible, however, only if \(\psi\) is a permutation of the field \(A\varphi\) generated by \(\varphi\); in keeping with the \NFolio{V94}{462}notation we are about to introduce, we may conveniently call \(\psi\) a \emph{right neighbor of \(\varphi\)}, and \(\varphi\) a \emph{left neighbor of \(\psi\)}. Each particular number \(a\) of the field \(A\) goes over under the permutation \(\varphi\) into a particular number \(a\varphi\) of the field \(A\varphi\), and this goes over under \(\psi\) into a particular number \((a\varphi)\psi\); we may therefore define a \emph{mapping} \(\pi\) of the field \(A\) by putting \(a\pi=(a\varphi)\psi\) in general. If we apply laws (1) and (3) of the preceding section first to \(\varphi\), then to \(\psi\), we find, as the reader will easily see, that the same laws also hold for this mapping \(\pi\), and since the images \(a\pi\) evidently do not all vanish (because, for example, \(1\pi=1\)), \(\pi\) is a \emph{permutation} of the field \(A\). We call it the \emph{resultant of the components} \(\varphi\), \(\psi\) and denote it by the symbol \(\varphi\psi\), the position clearly distinguishing the effect of the \emph{left} or \emph{first} component \(\varphi\) from that of the \emph{right} or \emph{second} component \(\psi\). By what we have just said, the definition of this resultant \(\varphi\psi\) is that the image produced from each number \(a\) contained in \(A\) is given by
\[a(\varphi\psi)=(a\varphi)\psi;\]
we can therefore safely drop the parentheses and denote this image simply by \(a\varphi\psi\). It is just as easy to see that if \(T\) is any part of \(A\), the two systems \(T(\varphi\psi)\) and \((T\varphi)\psi\) are completely identical and can therefore be denoted simply by \(T\varphi\psi\). This immediately gives the following theorem:

\emph{If two fields \(A\), \(A''\) are conjugate to a third field \(A'\), then they are also conjugate to each other.}

For by assumption there is a permutation \(\varphi\) of \(A\) and a permutation \(\psi\) of \(A'\) for which \(A\varphi=A'\) and \(A'\psi=A''\); hence \(A(\varphi\psi)=(A\varphi)\psi=A'\psi=A''\), which was to be proved.

Now that we have described the composition of neighboring permutations in detail, we also single out the following important theorems about it, whose proofs the reader will easily find.

If \(\varphi\) is a permutation of the field \(A\), then \(\varphi\varphi^{-1}\) is the identical permutation of \(A\). If \(\psi\) is a right neighbor of \(\varphi\), then \(\psi^{-1}\) is a left neighbor of \(\varphi^{-1}\), and \((\varphi\psi)^{-1}=\psi^{-1}\varphi^{-1}\). If, further, \(\psi_1\) is also a right neighbor of \(\varphi\), and \(\varphi_1\) a \NFolio{V94}{463}left neighbor of \(\psi\), then from \(\varphi\psi=\varphi\psi_1\) it follows that \(\psi=\psi_1\), and from \(\varphi\psi=\varphi_1\psi\) that \(\varphi=\varphi_1\). If in addition the permutation \(\chi\) is a right neighbor of \(\psi\), then \((\varphi\psi)\chi=\varphi(\psi\chi)\), so we can denote this resultant simply by \(\varphi\psi\chi\); if we now reason as in § 2, this gives a completely determined meaning to the resultant \(\varphi_1\varphi_2\ldots\varphi_{n-1}\varphi_n\) of \(n\) components \(\varphi_1\), \(\varphi_2\ldots\varphi_{n-1}\), \(\varphi_n\), each a right neighbor of the one before it. Since the components must not be interchanged and each can only ever be combined with the one immediately following it to form a resultant, the number of different ways of forming this resultant is \(=(n-1)(n-2)\ldots2.1\).

\Head{\SecMark{V94-s163}{§ 163}§. 163.}
Besides the composition of neighboring permutations just described, we must now consider the equally important relations between the permutations of a field and those of its divisors. If the field \(A\) is a divisor of the field \(M\), and \(\pi\) a permutation of the latter, it always contains a \emph{completely determined} mapping \(\varphi\) of \(A\), namely the one for which the image of each number \(a\) contained in \(A\), and hence also in \(M\), is given by \(a\varphi=a\pi\). It is immediately clear from the fundamental laws in \Go{en-V94-s161}{§ 161} that this mapping \(\varphi\) is a \emph{permutation} of \(A\); we shall call it \emph{the divisor with respect to \(A\)} of \(\pi\), and conversely call \(\pi\) \emph{a multiple of} \(\varphi\). Evidently \(\varphi^{-1}\) is also a divisor of \(\pi^{-1}\). If \(A=M\), then of course \(\varphi=\pi\) as well; in every other case, however, that is, if \(A\) is a \emph{proper} divisor of \(M\), we must distinguish \(\varphi\) strictly from \(\pi\)\Fn{There was no need to stress this distinction in the work cited above (§ 2).}. If \(\pi\) in turn is a divisor of a permutation \(\varrho\), it is clear that \(\varphi\) is also a divisor of \(\varrho\). If \(\pi\) is the identical permutation of \(M\), then \(\varphi\) is the identical permutation of \(A\). The only permutation of the field \(R\) of the rational numbers, namely the identical one, is (by \Go{en-V94-s161}{§ 161}) a common divisor of all field permutations. In general the following fundamental theorem holds:

\NFolio{V94}{464}\emph{If \(\Pi\) denotes any system of permutations \(\pi\) of arbitrary fields \(M\), then the totality \(A\) of all numbers \(a\) that are single-valued with respect to \(\Pi\) forms a field that is a common divisor of the fields \(M\); the permutations \(\pi\) all have one and the same divisor \(\varphi\) with respect to \(A\), and every common divisor \(\psi\) of the permutations \(\pi\) is a divisor of this permutation \(\varphi\).}

For what makes a number \(a\) \emph{single-valued} with respect to \(\Pi\) is (by \Go{en-V94-s161}{§ 161}) that the images \(a\pi\) corresponding to all the permutations \(\pi\) have one and the same value; hence it follows from the fundamental laws (in \Go{en-V94-s161}{§ 161}) that the sums, differences, products, and quotients of any two such single-valued numbers \(u\), \(v\) are also single-valued with respect to \(\Pi\); thus \(A\) is a field. If, further, we define the mapping \(\varphi\) of \(A\) by putting \(a\varphi=a\pi\), then \(\varphi\) is plainly the divisor of each individual permutation \(\pi\) with respect to \(A\). Finally, if a permutation \(\psi\) of a field \(B\) is a common divisor of the permutations \(\pi\), and \(b\) is any number in \(B\), then \(b\psi\) must agree with every one of the images \(b\pi\), that is, \(b\) is a number single-valued with respect to \(\Pi\); consequently \(B\) is a divisor of \(A\), and at the same time \(\psi\) is a divisor of \(\varphi\), which was to be proved.

Since this field \(A\), which is a common divisor but by no means always the greatest common divisor of the fields \(M\), is completely determined by the system \(\Pi\), we shall say that \(A\) \emph{belongs} to \(\Pi\) or is the field \emph{belonging to \(\Pi\)}, or for short we shall call \(A\) \emph{the field of the system \(\Pi\)}; and we see at once that if \(\Pi\) consists of only one permutation, this language agrees completely with that introduced in \Go{en-V94-s161}{§ 161}. We can safely call the permutation \(\varphi\) the \emph{greatest} common divisor of the permutations \(\pi\); for short, however, we shall also call \(\varphi\) the \emph{remainder} of the system \(\Pi\) or of the permutations \(\pi\).~---

It is quite different when we ask whether a \emph{common multiple} of given permutations exists; for it is clear, for example, that two \emph{different} permutations of one and the same field certainly have no common multiple. This gives us a very important distinction: the permutations \(\varphi\), \(\psi\ldots\) are to be called \emph{compatible} (harmonious) or \emph{incompatible}, according as they have a common multiple or not. If we restrict ourselves to \emph{two compatible} permutations \(\varphi\), \(\psi\) of the fields \(A\), \(B\), and denote by \(\varrho\) a \NFolio{V94}{465}common multiple of \(\varphi\), \(\psi\), then the field belonging to \(\varrho\) is a common multiple of \(A\), \(B\), and consequently also of \(AB\). If, further, \(a\) denotes any number contained in \(A\), \(b\) any number contained in \(B\), and \(\pi\) the divisor of \(\varrho\) with respect to \(AB\), then \(a\varphi=a\varrho=a\pi\), \(b\psi=b\varrho=b\pi\), and consequently \(\pi\) is also a common multiple of \(\varphi\), \(\psi\). Now every particular number \(m\) of the field \(AB\) is (by \Go{en-V94-s160}{§ 160}) rationally representable in terms of finitely many numbers \(a\), \(b\), and the image \(m\pi\) is derived (by the fundamental laws of every permutation) in the same way from the images \(a\pi\), \(b\pi\), that is, from the numbers \(a\varphi\), \(b\psi\). It follows that the permutation \(\pi\) of the product \(AB\) is \emph{completely determined} by the permutations \(\varphi\), \(\psi\) of the factors \(A\), \(B\), and thus is entirely independent of the choice of the permutation \(\varrho\) above. This permutation \(\pi\), which is consequently a divisor of every common multiple \(\varrho\) of the permutations \(\varphi\), \(\psi\), can therefore be called their \emph{least} common multiple or, more briefly, their \emph{union}\Fn{I would prefer the word \emph{product} if some writers had not already used it in the composition of substitutions in the sense for which I chose above (\Go{en-V94-s162}{§ 162}) the name \emph{resultant}, which is also in common use.}.

Conversely, if \(\pi\) is a permutation of a product \(AB\), and \(\varphi\), \(\psi\) denote the divisors of \(\pi\) with respect to \(A\), \(B\), then these permutations \(\varphi\), \(\psi\) are evidently compatible, and \(\pi\) is their union. At the same time it is clear that \((AB)\pi=(A\pi)(B\pi)=(A\varphi)(B\psi)\), and that \(\pi^{-1}\) is the union of \(\varphi^{-1}\), \(\psi^{-1}\). If, in addition, \(\varphi_1\), \(\psi_1\) are two compatible permutations of the fields \(A\varphi\), \(B\psi\), and \(\pi_1\) is their union, it is easy to see that the resultants \(\varphi\varphi_1\), \(\psi\psi_1\) are also compatible, and that the resultant \(\pi\pi_1\) is their union.

Finally, the following concept rests on these considerations, which apply in exactly the same way to systems of more than two, even infinitely many, \emph{compatible} permutations. A system of arbitrary (compatible or incompatible) permutations
\[\varphi_1, \varphi_2, \varphi_3\ldots\]
and a system of corresponding permutations
\[\varphi_1', \varphi_2', \varphi_3'\ldots\]
are to be called \emph{conjugate} systems if any two corresponding terms \(\varphi_r\), \(\varphi_r'\) are permutations of one and the same field \(A_r\), and if at the same time the resulting permutations \NFolio{V94}{466}\[\varphi_1^{-1}\varphi_1', \varphi_2^{-1}\varphi_2', \varphi_3^{-1}\varphi_3'\ldots\]
are compatible. From what precedes it then follows at once that two systems of permutations conjugate to a third are also conjugate to each other. To be sure, the use of these concepts and of those developed earlier would become clearly apparent only in a fuller, more detailed account of algebra.

\Head{\SecMark{V94-s164}{§ 164}§. 164.}
For the precise study of the relationships among the various fields --- and this is the real subject of present-day algebra --- the following concept\Fn{Cf. \emph{Dirichlet: Verallgemeinerung eines Satzes aus der Lehre von den Kettenbrüchen nebst einigen Anwendungen auf die Theorie der Zahlen.} (Berliner Monatsberichte, April 1842, or Dirichlet's Werke, vol. 1, p. 633.)} provides the most general and at the same time the simplest foundation:

A system \(T\) of \(m\) numbers \(\omega_1\), \(\omega_2\ldots\omega_m\) is called \emph{reducible with respect to a field \(A\)} if there are \(m\) numbers \(a_1\), \(a_2\ldots a_m\) in \(A\) that satisfy the condition
\[a_1\omega_1+a_2\omega_2+\cdots+a_m\omega_m=0\]
and do not all vanish; otherwise the system \(T\) is called \emph{irreducible with respect to \(A\)}. According as the former or the latter case holds, we shall also say that the \(m\) numbers \(\omega_1\), \(\omega_2\ldots\omega_m\) are \emph{dependent} on or \emph{independent} of each other (with respect to \(A\)).

If \(A\) is a divisor of the field \(B\), it is clear that every system reducible with respect to \(A\) is also reducible with respect to \(B\), and that every system irreducible with respect to \(B\) is also irreducible with respect to \(A\). In the remarks that immediately follow, however, all systems \(T\) are always referred to one and the same field \(A\), so we may leave this relation unstated.

Every irreducible system consists entirely of numbers different from each other and from zero, and a system consisting of a single number is irreducible if and only if that number is nonzero.

\NFolio{V94}{467}A reducible or irreducible system retains this character when its numbers are multiplied by an arbitrary common nonzero factor.

If one or more numbers are added to a reducible system, the system remains reducible; every part of an irreducible system is irreducible.

The following application of the concept above is of particular interest. We say that a number \(\theta\) is \emph{algebraic with respect to the field \(A\)} if it is the root of a finite algebraic equation of the form
\[\theta^n+a_1\theta^{n-1}+\cdots+a_{n-1}\theta+a_n=0\]
whose coefficients \(a_r\) belong to the field \(A\). We can now express the same property by saying that the \(n+1\) powers \(\theta^n\), \(\theta^{n-1}\ldots\theta\), \(1\) form a system reducible with respect to \(A\). Among all positive exponents \(n\) for which this reducibility holds, there must now be a \emph{least} \(n\), so that the system of the \(n\) powers \(\theta^{n-1}\ldots\theta\), \(1\) is irreducible but becomes reducible when \(\theta^n\) is added; we shall call this natural number \(n\) the \emph{degree} of the number \(\theta\) with respect to \(A\), and say, for short, that \(\theta\) is an (algebraic) number of the \(n\)th degree with respect to \(A\). If \(n=1\), then \(\theta\) is evidently contained in \(A\), and conversely every number of the field \(A\) is algebraic of the first degree with respect to \(A\).

Let us now return to the general case and assume that the system above of the \(m\) numbers \(\omega_1\), \(\omega_2\ldots\omega_m\) (which do not all vanish) is reducible. Then evidently a part of this system, which might consist, say, of the \(n\) numbers \(\omega_1\), \(\omega_2\ldots\omega_n\), will be irreducible, while each of the remaining \(m-n\) numbers \(\omega_{n+1}\), \(\omega_{n+2}\ldots\omega_m\) forms a reducible system with them. We shall now use \(\omega\) to denote, in general, \emph{every} number that is \emph{dependent} on the numbers \(\omega_1\), \(\omega_2\ldots\omega_n\), that is, that forms a reducible system with these numbers. It is clear that every such number \(\omega\) can always be represented in one and \emph{only one} way in the form
\[\omega=h_1\omega_1+h_2\omega_2+\cdots+h_n\omega_n,\tag{1}\]
where the coefficients \(h_1\), \(h_2\ldots h_n\) denote numbers of the field \(A\), and that conversely every number representable in this form is dependent on the \(n\) numbers \(\omega_1\), \(\omega_2\ldots\omega_n\). The totality \(\Omega\) of all these numbers \(\omega\) we call a \emph{family} \NFolio{V94}{468}(with respect to \(A\)); the system of the \(n\) specified numbers \(\omega_1\), \(\omega_2\ldots\omega_n\) is called an (irreducible) \emph{basis} of the family \(\Omega\), and these \(n\) numbers \(\omega_r\) themselves are called the \emph{terms} or \emph{elements} of this basis. To each number \(\omega\) contained in \(\Omega\) there then correspond \(n\) completely determined numbers \(h_1\), \(h_2\ldots h_n\) of the field \(A\), which occur in the representation (1) of \(\omega\) and are to be called the \emph{coordinates of} \(\omega\) with respect to this basis. The characteristic properties of such a family \(\Omega\) are the following:

I. \emph{The numbers in \(\Omega\) reproduce themselves under addition and subtraction, that is, the sums and differences of any two such numbers are also numbers in \(\Omega\).}

II. \emph{Every product of a number in \(\Omega\) and a number in \(A\) is a number in \(\Omega\).}

III. \emph{There are \(n\) numbers in \(\Omega\) independent of each other, but any \(n+1\) such numbers are dependent on each other.}

Only the second part of this last property still needs proof, and in proving it we may assume that it has already been proved for every similar family whose basis has fewer than \(n\) terms. Now take any \(n+1\) numbers \(\alpha\), \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) from \(\Omega\). If one of them is zero, for example \(\alpha=0\), they are certainly dependent on each other; otherwise we may assume that, say, the first coordinate of the number \(\alpha\) does not vanish. Then we can plainly choose \(n\) numbers \(c_1\), \(c_2\ldots c_n\) in \(A\) so that the first coordinate of each of the \(n\) numbers
\[\alpha_1+c_1\alpha, \alpha_2+c_2\alpha\ldots\alpha_n+c_n\alpha\]
vanishes\Fn{In the case \(n=1\), this alone proves the assertion.}; these \(n\) numbers then belong to a family whose basis consists of only \(n-1\) numbers \(\omega_2\), \(\omega_3\ldots\omega_n\), and so are dependent on each other. Thus there are \(n\) numbers \(a_1\), \(a_2\ldots a_n\) in \(A\) that do not all vanish and that satisfy the condition
\[a_1(\alpha_1+c_1\alpha)+a_2(\alpha_2+c_2\alpha)+\cdots+a_n(\alpha_n+c_n\alpha)=0,\]
and since the sum \(a=a_1c_1+a_2c_2+\cdots+a_nc_n\) is also contained in \(A\), it follows that the \(n+1\) numbers \(\alpha\), \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) really are dependent on each other, which was to be proved.

\NFolio{V94}{469}Conversely, if a system of numbers \(\Omega\) has the three properties I, II, III above, it follows from the last that, after we have chosen \(n\) numbers \(\omega_1\), \(\omega_2\ldots\omega_n\) from \(\Omega\) that are independent of each other, every number \(\omega\) contained in \(\Omega\) is certainly of the form (1); it then follows from II and I that every number \(\omega\) of the form (1) also belongs to the system \(\Omega\). So these three properties are indeed characteristic of the family \(\Omega\) consisting of all numbers \(\omega\) of the form (1).

It is clear at the same time that any irreducible system consisting of \(n\) such numbers \(\omega\) can likewise be taken and used as a basis of \(\Omega\); every passage from one basis to another plainly brings with it a transformation of the coordinates of all numbers \(\omega\), much as in analytic geometry. The following important theorem concerns the choice of such a new basis; we shall often have to use it, though not until later.

IV. \emph{An arbitrary system of \(n\) numbers of the family \(\Omega\) is reducible or irreducible according as the determinant formed from their coordinates vanishes or does not vanish.}

To prove this, consider an arbitrary system of \(n\) numbers \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) contained in \(\Omega\) and hence of the form
\[\alpha_r=a_{r,1}\omega_1+a_{r,2}\omega_2+\cdots+a_{r,n}\omega_n,\]
and denote by \(a\) the determinant formed from the coordinates \(a_{r,s}\). Now if these \(n\) numbers \(\alpha_r\) form a reducible system, there are \(n\) numbers \(x_1\), \(x_2\ldots x_n\) in \(A\) that do not all vanish and that satisfy the condition
\[x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n=0;\]
if we replace the \(n\) numbers \(\alpha_r\) here by the expressions above, then, since the \(n\) numbers \(\omega_s\) are independent of each other, the \(n\) sums contained in \(A\) must satisfy
\[a_{1,s}x_1+a_{2,s}x_2+\cdots+a_{n,s}x_n=0.\]
From this, as is well known, it follows that each of the products \(ax_1\), \(ax_2\ldots ax_n\), and hence \(a\) itself, vanishes. But if the \(n\) numbers \(\alpha_r\) form an irreducible system, and hence also a new basis of \(\Omega\), then the \(n\) numbers \(\omega_s\) can be represented in the form
\[\omega_s=b_{1,s}\alpha_1+b_{2,s}\alpha_2+\cdots+b_{n,s}\alpha_n,\]
\NFolio{V94}{470}where again all the coefficients \(b_{r,s}\), whose determinant we denote by \(b\), are contained in \(A\). If we substitute these representations of the numbers \(\omega_s\) into the expression above for \(\alpha_r\), we find, for each of the \(n^2\) sums contained in \(A\), that
\[a_{r,1}b_{s,1}+a_{r,2}b_{s,2}+\cdots+a_{r,n}b_{s,n}=1\text{ or }=0,\]
according as \(r\), \(s\) are equal or different; by the well-known theorem on the multiplication of determinants, it follows that \(ab=1\), so that \(a\) is nonzero, which was to be proved.~---

We now turn to the important question: when is such a family \(\Omega\), characterized by properties I, II, III, a \emph{field}? For this to be the case, all products \(\omega_r\omega_s\) of any two elements of the basis must also be contained in \(\Omega\), so we must have
\[\omega_r\omega_s=a_1^{r,s}\omega_1+a_2^{r,s}\omega_2+\cdots+a_n^{r,s}\omega_n,\]
where all the coefficients \(a_m^{r,s}\) denote numbers of the field \(A\)\Fn{By the general laws \(\omega_r\omega_s=\omega_s\omega_r\) and \((\omega_r\omega_s)\omega_t=\omega_r(\omega_s\omega_t)\) these coefficients must satisfy certain conditions, but we need not pursue them any further here. Cf. \Go{en-V71-s159}{§ 159} of the \emph{second} edition (1871) of this work and my paper \emph{Zur Theorie der aus \(n\) Haupteinheiten gebildeten complexen Grössen} (Nachrichten von der Göttinger Ges. d. W. 1885, p. 141).}. If these conditions are satisfied, it is clear that the numbers \(\omega\) of the family \(\Omega\) reproduce themselves not only (by I) under addition and subtraction but also under multiplication; if, further, \(\alpha\) is an arbitrary but nonzero number in \(\Omega\), then the \(n\) products \(\alpha\omega_r\) certainly form an irreducible system, and since they too are contained in \(\Omega\), they can serve as a new basis of \(\Omega\). Hence every number \(\omega\) can also be represented in the form
\[\omega=\alpha(k_1\omega_1+k_2\omega_2+\cdots+k_n\omega_n),\]
where the \(n\) new coordinates \(k_r\) again belong to the field \(A\), and consequently every quotient of two numbers \(\omega\), \(\alpha\) of the family \(\Omega\) is again a number in \(\Omega\). We have therefore arrived at the following theorem:

V. \emph{The necessary and sufficient conditions for the family \(\Omega\) to be a field are that all products of two elements of a basis of \(\Omega\) are again contained in \(\Omega\).}

\NFolio{V94}{471}We now also call every basis of the family \(\Omega\) a basis of the field \(\Omega\) with respect to \(A\). Since this field \(\Omega\) certainly contains the number \(1\), we have from II the theorem:

VI. \emph{If the family \(\Omega\) is a field, then \(A\) is a divisor of \(\Omega\).}

Further, if \(\omega\) denotes an arbitrary number of this field \(\Omega\), then all the powers \(\omega^2\), \(\omega^3 \ldots\) are also contained in \(\Omega\), and so by III the \(n+1\) numbers \(\omega^n\), \(\omega^{n-1} \ldots \omega\), \(1\) certainly form a reducible system. We can put this as follows:

VII. \emph{If the family \(\Omega\) is a field, then every number contained in it is algebraic with respect to \(A\), and of degree at most \(n\).}

We now consider two fields \(A\), \(B\) and assume that there are \(n\) numbers \(\omega_1\), \(\omega_2 \ldots \omega_n\) in \(B\) that form an irreducible system with respect to \(A\), but that every system of \(n+1\) numbers of the field \(B\) is reducible; since every part of an irreducible system is also irreducible, there can be only one such number \(n\). In this case we say that the field \(B\) is \emph{finite} and of \emph{degree \(n\)} with respect to \(A\), and indicate this by the equation\Fn{I first used the symbol \((B, A)\) in this sense on p. 21 of the Literaturzeitung in vol. 18 of Schlömilch's Zeitschrift für Mathematik und Physik (1873).}
\[(B, A) = n.\]
To begin with, it is clear that the case \(n = 1\) occurs if and only if \(B\) is a divisor of \(A\); the two equations
\[(B, A) = 1, \quad AB = A\]
therefore mean the same thing. For an arbitrary degree \(n\), we find that \(B\) is contained in the family \(\Omega\) consisting of all numbers \(\omega\) of the form (1), and since all the products \(\omega_r \omega_s\) are contained in \(B\), and hence also in \(\Omega\), it follows (by V, VI) that \(\Omega\) is a field, and in fact a multiple of \(AB\). Further, since every number \(\omega\) is formed rationally from numbers \(h_r\) of the field \(A\) and numbers \(\omega_r\) of the field \(B\), and is therefore contained in \(AB\), we find that \(\Omega\) is also a divisor of \(AB\), and hence \(\Omega = AB\). We can therefore state the following theorem:

VIII. \emph{If \(B\) is a field of the \(n\)th degree with respect to the field \(A\), then we also have} \NFolio{V94}{472}\[(AB, A) = (B, A) = n,\tag{2}\]
\emph{and every system of \(n\) numbers in \(B\) or in \(AB\) that is irreducible with respect to \(A\) forms a basis of the family \(AB\) with respect to \(A\).}

At the same time it follows (from VII) that all numbers in \(AB\), and thus all numbers in \(B\), are \emph{algebraic} with respect to \(A\), and in fact \emph{of degree at most \(n\)}. We could, to be sure, prove even now that there are also numbers of the \(n\)th degree in \(B\); but since this will follow quite on its own later (in \Go{en-V94-s165}{§ 165}, VI), we shall leave it for now and prove only the following converse:

IX. \emph{If \(\theta\) is an algebraic number of the \(n\)th degree with respect to \(A\), and \(B\) is the field \(R(\theta)\) consisting of all numbers rationally representable in terms of \(\theta\), so that \(AB = A(\theta)\), then \((B, A) = n\), and the \(n\) powers \(\theta^{n-1}\), \(\theta^{n-2} \ldots \theta\), \(1\) form a basis of \(A(\theta)\) with respect to \(A\).}

To prove this, we consider the family \(\Omega\) of all numbers \(\omega\) of the form
\[\omega = h_1 \theta^{n-1} + h_2 \theta^{n-2} + \cdots + h_{n-1} \theta + h_n,\]
whose coordinates \(h_r\) are arbitrary numbers in \(A\). Since (by assumption) the power \(\theta^n\) is contained in \(\Omega\), the same holds (by II, I) for \(h_1 \theta^n\) and for every product \(\omega\theta\), and so also for all higher powers \(\theta^{n+1}\), \(\theta^{n+2} \ldots\); hence all products of any two terms of the basis are also contained in \(\Omega\), and consequently \(\Omega\) is a field (by V). Since this field \(\Omega\) is a multiple of \(A\) and contains the number \(\theta\), it is also a multiple of \(A(\theta)\) and hence \(= A(\theta)\), since conversely every number \(\omega\) is certainly contained in \(A(\theta)\). The field \(A(\theta)\) or \(AB\) is therefore of degree \(n\) with respect to \(A\), and consequently the same holds for \(B\), which was to be proved.

We add the following remarks. Let \(t\) denote a \emph{variable}, and let \(F(t)\), \(f(t)\), \(f_1(t)\), \(f_2(t) \ldots\) denote only polynomials in \(t\) whose coefficients are contained in the field \(A\). Their sums, differences, and products are then also such polynomials, and dividing \(f_1(t)\) by \(f(t)\) gives an identity of the form \(f_1(t) = f(t) f_2(t) + F(t)\), where the remainder \(F(t)\) is of lower degree than \(f(t)\), or is identically \(= 0\) if \(f_1(t)\) is divisible by \(f(t)\). Now if \(\theta\) has the same meaning as in the preceding theorem, there is one and only one polynomial of the \(n\)th degree \NFolio{V94}{473}\[f(t) = t^n + a_1 t^{n-1} + \cdots + a_{n-1} t + a_n \tag{3}\]
that vanishes when \(t - \theta\) does and is therefore completely determined by the number \(\theta\) (and \(A\)). If \(F(t)\) denotes any polynomial whose degree is \(< n\), then \(F(\theta) = 0\) only if \(F(t) = 0\) identically. Thus, if \(f_1(\theta) = 0\), then \(f_1(t)\) must be \emph{divisible by \(f(t)\)}. The polynomial \(f(t)\) itself cannot be divisible by any polynomial \(F(t)\), for from \(f(t) = F(t) F_1(t)\) and \(f(\theta) = 0\) it would follow that either \(F(\theta) = 0\) or \(F_1(\theta) = 0\), which is impossible. Such a polynomial \(f(t)\), whose coefficients are contained in \(A\) and which is not divisible by any such polynomial of lower degree, is called \emph{irreducible} or a \emph{prime function} with respect to \(A\), and likewise the \emph{equation \(f(\theta) = 0\) is called irreducible}. The field \(A(\theta)\) consists of all numbers \(\omega\) of the form \(F(\theta)\), and each such number \(\omega\) can be represented in the form \(F(\theta)\) in only one way.

We now turn to the consideration of \emph{three} fields \(A\), \(B\), \(C\) and state the following theorem\Fn{Cf. the preceding citation.}:

X. \emph{If \(B\) is finite with respect to \(A\) and \(C\) is finite with respect to \(AB\), then \(BC\) is also finite with respect to \(A\), and}
\[(BC, A) = (C, AB)(B, A). \tag{4}\]

For let \((B, A) = n\) and \((C, AB) = p\). If the \(n\) numbers \(\omega_r\) in \(B\) form an irreducible system with respect to \(A\), and the \(p\) numbers \(\tau_s\) in \(C\) an irreducible system with respect to \(AB\), then, as is easy to see, the \(np\) products \(\omega_r \tau_s\) form an irreducible basis of the field \(ABC\) with respect to \(A\), which was to be proved.

The most frequent case is the one in which \(B\) is a multiple of \(A\) and at the same time a divisor of \(C\), so that \(AB = B\), \(BC = C\), and consequently
\[(C, A) = (C, B)(B, A).\tag{5}\]
It also follows from Theorem X that every product of two or more fields finite with respect to \(A\) is again such a field. Now if \(\theta\), \(\eta\) are any two \emph{algebraic} numbers with respect to \(A\), then (by IX) the fields \(R(\theta)\), \(R(\eta)\) are finite with respect to \(A\), and consequently so is their product \(R(\theta, \eta)\); hence the \NFolio{V94}{474}sum, the difference, the product, and the quotient of \(\theta\), \(\eta\), which are contained in this last field, are also \emph{algebraic} with respect to \(A\), and consequently the collection of all numbers algebraic with respect to \(A\) is a \emph{field}.

It is advantageous to give a meaning to the symbol \((B, A)\) even when \(B\) is \emph{not} finite with respect to \(A\), by putting \((B, A) = 0\)\Fn{If you prefer, you may put \((B, A) = \infty\), which has essentially the same effect.}. For as the reader will easily find, this makes the theorems expressed in the two equations (2), (4) hold \emph{without any assumption} for arbitrary fields \(A\), \(B\), \(C\). If we now interchange these fields, we get certain reciprocities and other relations, such as
\[(B, C)(C, A)(A, B) = (C, B)(A, C)(B, A), \tag{6}\]
whose deeper meaning, however, can be understood only from the investigations that follow.

\Head{\SecMark{V94-s165}{§ 165}§. 165.}
We now bring together the concepts explained in the preceding sections and assume that the field \(A\) is a divisor of the field \(M\) and that \(\pi\) is a permutation of the latter. For short, if \(\omega\) denotes any number in \(M\), we denote the conjugate number \(\omega\pi\) by \(\omega'\). Now suppose that the \(m\) numbers \(\omega_1\), \(\omega_2 \ldots \omega_m\) contained in \(M\) form a system \(T\) that is \emph{reducible} with respect to \(A\), so that there are \(m\) numbers \(a_1\), \(a_2 \ldots a_m\) in \(A\) that satisfy the condition
\[a_1 \omega_1 + a_2 \omega_2 + \cdots + a_m \omega_m = 0\]
and do not all vanish. Since \(0' = 0\), it follows that
\[a_1' \omega_1' + a_2' \omega_2' + \cdots + a_m' \omega_m' = 0,\]
and since to a nonzero number \(a\) in \(A\) there always corresponds a nonzero number \(a'\) in \(A\pi\), the system \(T\pi\) contained in \(M\pi\) and consisting of the \(m\) numbers \(\omega_1'\), \(\omega_2' \ldots \omega_m'\) is \emph{reducible} with respect to \(A\pi\). Further, since every number \(\omega'\) of the field \(M\pi\) goes over under the inverse permutation \(\pi^{-1}\) into a number \(\omega\) of the field \(M\), conversely the system \(T\) is certainly \NFolio{V94}{475}reducible with respect to \(A\) if the system \(T\pi\) is reducible with respect to \(A\pi\). We can therefore state the following theorem:

I. \emph{If the field \(M\) is a multiple of the field \(A\), and \(\pi\) is a permutation of \(M\), then, according as the system \(T\) contained in \(M\) is reducible or irreducible with respect to \(A\), the system \(T\pi\) is reducible or irreducible with respect to \(A\pi\) as well.}

If we apply this to the case in which \(M\) is the product of the two fields \(A\), \(B\), we immediately have the theorem:

II. \emph{If \(\pi\) is a permutation of the product \(AB\) of the two fields \(A\), \(B\), then}
\[(B, A) = (B\pi, A\pi).\]

We now proceed to prove the following fundamental theorem:

III. \emph{If the field \(B\) is finite with respect to the field \(A\) and \(\varphi\) is a permutation of \(A\), then the degree \((B, A)\) is the number of all the different permutations \(\pi\) of the product \(AB\) that are multiples of \(\varphi\). At the same time \(A\) is the field and \(\varphi\) the remainder of the system \(\Pi\) of these permutations \(\pi\).}

This is immediately clear in the case \((B, A) = 1\), because then \(B\) is a divisor of \(A\), so that \(AB = A\), and hence we must have \(\pi = \varphi\). To prove it in general, we use complete induction; we assume that it has already been proved in all cases where the degree \((B, A) < n\), and show that it holds also when \((B, A) = n\).

We must distinguish \emph{two cases} here. The \emph{first} occurs when there is a third field \(K\) that is a \emph{proper} divisor of \(AB\) and at the same time a \emph{proper} multiple of \(A\). If we put \((AB, K) = p\), \((K, A) = q\), then (by Theorems VIII and X in \Go{en-V94-s164}{§ 164}) \(n = (B,\penalty300  A) = (AB,\penalty300  A) = (AB,\penalty300  K)(K,\penalty300  A) = pq\), and since \(K\) is different from \(AB\) and \(A\), the degrees \(p\), \(q\) are each \(> 1\) and hence also \(< n\). By our assumption, then, there are \(q\) and only \(q\) different permutations
\[\chi_1, \chi_2 \cdots \chi_q\]
of the field \(AK = K\) that are multiples of \(\varphi\), and if \(\chi_r\) is any one of these permutations, then there are \(p\) and only \(p\) different permutations
\[\pi_{r,1}, \pi_{r,2} \ldots \pi_{r,p}\]
\NFolio{V94}{476}of the field \(ABK = AB\) that are multiples of \(\chi_r\), and each of these permutations \(\pi_{r,s}\) is (by \Go{en-V94-s163}{§ 163}) also a multiple of \(\varphi\). Further, since to every permutation \(\pi\) of the field \(AB\) that is a multiple of \(\varphi\) there always corresponds one and only one permutation \(\chi\) of \(K\) that is a divisor of \(\pi\) and hence also a multiple of \(\varphi\), the \(n\) permutations \(\pi_{r,s}\) found above, corresponding to the \(q\) values of \(r\) and the \(p\) values of \(s\), are all different from each other, and apart from these \(n\) permutations \(\pi_{r,s}\) there can be no other permutation \(\pi\) of \(AB\) that is a multiple of \(\varphi\). Thus, in this case, our theorem on the \emph{number} of permutations \(\pi\) is proved.

In the other, \emph{second} case, in which there is no field \(K\) of the kind just described, we choose from \(B\) (or, just as well, from \(AB\)) a number \(\theta\) not contained in \(A\). This is always possible, since \(n > 1\), so that \(B\) is not a divisor of \(A\). Then for the field generated from \(A\) by adjunction of \(\theta\) we must have \(A(\theta) = AB\), since it is a divisor of \(AB\) and at the same time a multiple of \(A\), yet different from \(A\). The number \(\theta\), which is algebraic with respect to \(A\), is certainly (by IX in \Go{en-V94-s164}{§ 164}) of degree \(n = (B, A)\); the field \(A(\theta)\) consists of all numbers \(\alpha\) of the form
\[\alpha = F(\theta) = x_1 \theta^{n-1} + x_2 \theta^{n-2} + \cdots + x_{n-1} \theta + x_n, \tag{1}\]
where the \(n\) coefficients or coordinates \(x\) denote arbitrary numbers in \(A\), and each number \(\alpha\) can be so represented in only one way, since the \(n\) powers \(\theta^{n-1} \ldots \theta\), \(1\) form an irreducible system with respect to \(A\). The number \(\theta\) is the root of a definite equation irreducible with respect to \(A\),
\[f(\theta) = \theta^n + a_1 \theta^{n-1} + a_2 \theta^{n-2} + \cdots + a_{n-1} \theta + a_n = 0, \tag{2}\]
whose coefficients \(a_r\) are at the same time the coordinates of the number \(-\theta^n\)\Fn{It is good to note that everything that follows applies to \emph{every} such field \(A(\theta)\) that arises from a number \(\theta\) of degree \(n\).}.

We now look for all permutations \(\pi\) of this field \(A(\theta)\), if there are any, that are multiples of the given permutation \(\varphi\) of the field \(A\). For simplicity, if \(x\) denotes any number in \(A\), we put
\[x\varphi = x' \tag{3}\]
for the number produced from it by \(\varphi\), which is therefore given; \NFolio{V94}{477}then, since \(\pi\) is to be a multiple of \(\varphi\), we must also have
\[x\pi = x',\tag{4}\]
and since all numbers \(\alpha\) of the field \(AB\) are formed rationally from numbers \(x\) and the single number \(\theta\), the permutation \(\pi\) will be completely determined as soon as \(\theta\pi\) is also known. If for short we put
\[\theta\pi = \eta \tag{5}\]
for this number, it follows from (1) and (2) that every number \(\alpha\) represented in the form (1) goes over under \(\pi\) into the corresponding number
\[\alpha\pi = \mathfrak{F}(\eta) = x_1' \eta^{n-1} + x_2' \eta^{n-2} + \cdots + x_{n-1}' \eta + x_n',\tag{6}\]
and that \(\eta\) must be a root of the definite equation
\[\mathfrak{f}(\eta) = \eta^n + a_1' \eta^{n-1} + a_2' \eta^{n-2} + \cdots + a_{n-1}' \eta + a_n' = 0.\tag{7}\]
Conversely, if \(\eta\) denotes a definite root of this equation (7), then, because every number \(\alpha\) of the field \(A(\theta)\) can always be represented in one and only one way in the form (1), law (6), which includes (4) and (5) as special cases, completely determines a \emph{mapping} \(\pi\) of this field, and we shall now prove that it really is a \emph{permutation}. For this (by \Go{en-V94-s161}{§ 161}) we need only show that for any two numbers \(\alpha\), \(\beta\) of the field \(AB\) the two laws
\[(\alpha + \beta)\pi = \alpha\pi + \beta\pi\tag{8}\]
\[(\alpha\beta)\pi = (\alpha\pi)(\beta\pi)\tag{9}\]
hold. If we denote the coordinates of \(\beta\) by \(y_r\), then \(x_r + y_r\) are those of \(\alpha + \beta\); now since \(\varphi\) is a permutation of \(A\), so that \((x_r + y_r)' = x_r' + y_r'\), law (8) follows immediately from (6). Since this of course also holds for sums of more than two terms, and since every number \(\beta\) is a sum of products whose factors are either contained in \(A\) or are \(= \theta\), it is easy to see that law (9) need now be proved only in the two cases where \(\beta\) either is an arbitrary number \(y\) of the field \(A\) or is \(= \theta\). Now since under the permutation \(\varphi\) the coordinates \(yx_r\) of the product \(\alpha y\) go over into \((yx_r)' = y' x_r'\), the first case \((\alpha y)\pi = (\alpha\pi) y'\) follows from (6), and the second case \((\alpha\theta)\pi = (\alpha\pi)\eta\) follows just as easily if we recall that by (2), (6), (7) we also have \((\theta^n)\pi = \eta^n\). This proves that to every root \(\eta\) of \NFolio{V94}{478}equation (7) there really corresponds a \emph{permutation} \(\pi\) of the field \(AB\) defined by (6), which is a multiple of \(\varphi\)\Fn{Suppose that (as in \Go{en-V94-s164}{§ 164}) \(f(t)\), \(F(t)\), \(f_1(t) \ldots\) denote polynomials in the \emph{variable} \(t\) whose coefficients \(c\) are contained in \(A\), and that the corresponding functions \(\mathfrak{f}(t)\), \(\mathfrak{F}(t)\), \(\mathfrak{f}_1(t) \ldots\) are formed from them by replacing each coefficient \(c\) by \(c' = c\varphi\). Then, since \(\varphi\) is a \emph{permutation} of \(A\), the identities \(F(t) + F_1(t) = F_2(t)\), \(F(t) F_1(t) = f(t) f_1(t) + F_3(t)\) always imply the identities \(\mathfrak{F}(t) + \mathfrak{F}_1(t) = \mathfrak{F}_2(t)\), \(\mathfrak{F}(t) \mathfrak{F}_1(t) = \mathfrak{f}(t) \mathfrak{f}_1(t) + \mathfrak{F}_3(t)\). This evidently gives a proof of laws (8) and (9), of which the proof given above in the text is only a restatement.}.

At the same time it follows from Theorem I that the \(n\) powers \(\eta^{n-1} \ldots \eta\), \(1\) form an \emph{irreducible} system with respect to the field \(A\pi = A\varphi\). Now by the fundamental theorem of algebra, first proved by Gauss, there are in general \(n\) different roots \(\eta\) of equation (7), and, as is well known, their number is less than \(n\) only if at least one of these numbers \(\eta\) also satisfies the condition
\[\mathfrak{f}'(\eta) = n\eta^{n-1} + (n-1) a_1' \eta^{n-2} + (n-2) a_2' \eta^{n-3} + \cdots + a_{n-1}' = 0;\]
but since this would contradict the irreducibility just proved, equation (7) really does have \(n\) different roots \(\eta\), and consequently there are exactly \(n\) \emph{different} permutations \(\pi\) of the field \(AB\) that are multiples of \(\varphi\), which was to be proved.

Now that we have proved Theorem III in general as far as it concerns the \emph{number} of permutations \(\pi\), we can easily settle its last part as well. For if \(K\) denotes the \emph{field} and \(\chi\) the \emph{remainder} of the system \(\Pi\), then \(K\) consists (by \Go{en-V94-s163}{§ 163}) of all numbers that are single-valued with respect to \(\Pi\). It is therefore a multiple of \(A\) and a divisor of \(AB\), and its permutation \(\chi\) is a multiple of \(\varphi\); if we again put \((AB, K) = p\), \((K, A) = q\), then \(n = pq\), and by the part of the theorem already proved, \(p\) is the exact number of different permutations of \(AB\) that are multiples of \(\chi\). These certainly include, however, the \(n\) permutations \(\pi\), so that \(p \geqq n\), and hence \(p = n\), \(q = 1\), \(K = A\), \(\chi = \varphi\), which was to be proved.~---

Now that fundamental theorem III has been proved in full, we note first that the divisors \(\psi\) with respect to \(B\) of the \(n\) permutations \(\pi\) are also different from each other, since (by \Go{en-V94-s163}{§ 163}) every permutation \(\pi\) of the product \(AB\) is, conversely, completely determined \NFolio{V94}{479}by its divisors \(\varphi\), \(\psi\) with respect to \(A\), \(B\). The field of the system \(\Psi\) of these \(n\) permutations \(\psi\), each \emph{compatible} with \(\varphi\), is, as is immediately clear, the greatest common divisor \(D\) of \(A\), \(B\), and the remainder of \(\Psi\) is the divisor of \(\varphi\) with respect to \(D\).

If, further, \(\varphi'\) is also a permutation of \(A\), so that \(\varphi^{-1}\varphi'\) is a permutation of \(A\varphi\), and \(\Pi'\) is the system of the \(n\) permutations \(\pi'\) of \(AB\) that are multiples of \(\varphi'\), then, taking \(\pi\) to denote a particular permutation in \(\Pi\), the \(n\) permutations \(\pi^{-1}\pi'\) of the field \((AB)\pi\) are different and at the same time multiples of \(\varphi^{-1}\varphi'\) (by \Go{en-V94-s163}{§ 163}). Now by II the field \((AB)\pi\) is of degree \(n\) with respect to \(A\varphi\). So by III, apart from these \(n\) permutations \(\pi^{-1}\pi'\), under which \((AB)\pi\) goes over into the \(n\) fields \((AB)\pi'\) and whose complex can conveniently be denoted by \(\pi^{-1}\Pi'\), there can be no other permutation of \((AB)\pi\) that is also a multiple of \(\varphi^{-1}\varphi'\); thus \(A\varphi\) is the field and \(\varphi^{-1}\varphi'\) the remainder of the system \(\pi^{-1}\Pi'\).~---

From now on we shall consider only the special case in which \(\varphi\) is the \emph{identical} permutation of \(A\); the systems \(\Pi\), \(\Psi\) then evidently also contain the \emph{identical} permutations of \(AB\), \(B\). The field \(A\) is the collection of all numbers in \(AB\) that go over \emph{into themselves} under every permutation \(\pi\), and likewise \(D\) is the collection of all numbers in \(B\) that go over into themselves under every permutation \(\psi\). Now if \(T\) denotes any sequence of \(n\) numbers \(\omega_1\), \(\omega_2 \ldots \omega_n\) contained in \(AB\), and \(\pi_1\), \(\pi_2 \ldots \pi_n\) are the permutations in \(\Pi\) arranged in a definite order, we shall write the determinant formed from the \(n^2\) elements \(\omega_r \pi_s\) in the form
\[\begin{vmatrix} \omega_1 \pi_1, & \omega_2 \pi_1 & \ldots & \omega_n \pi_1 \\ \omega_1 \pi_2, & \omega_2 \pi_2 & \ldots & \omega_n \pi_2 \\ \hdotsfor{4} \\ \omega_1 \pi_n, & \omega_2 \pi_n & \ldots & \omega_n \pi_n \end{vmatrix} = (T)\tag{10}\]
and call it simply the \emph{determinant of the system \(T\)}. The following theorem then holds:

IV. \emph{The necessary and sufficient condition for the system \(T\) to be irreducible with respect to \(A\), and hence to form a basis of \(AB\), is that the determinant \((T)\)} \NFolio{V94}{480}\emph{does not vanish; and the quotient of any two such determinants \((T)\) is contained in \(A\).}

For if \(T\) is \emph{irreducible}, every number \(\alpha\) of the family \(AB\) can be represented in the form
\[\alpha = x_1 \omega_1 + x_2 \omega_2 + \cdots + x_n \omega_n,\tag{11}\]
where the numbers \(x_r\) denote the coordinates of \(\alpha\) contained in \(A\), and hence we also have
\[\alpha\pi_s = x_1(\omega_1 \pi_s) + x_2(\omega_2 \pi_s) + \cdots + x_n(\omega_n \pi_s). \tag{12}\]

Now if \(U\) is a system of \(n\) such numbers \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\), and \(a_{r,s}\) is the \(s\)th coordinate of \(\alpha_r\), then
\[\alpha_r = a_{r,1} \omega_1 + a_{r,2} \omega_2 + \cdots + a_{r,n} \omega_n,\tag{13}\]
\[\alpha_r \pi_s = a_{r,1}(\omega_1 \pi_s) + a_{r,2}(\omega_2 \pi_s) + \cdots + a_{r,n}(\omega_n \pi_s),\]
and hence, by the well-known theorem of the theory of determinants,
\[(U) = a(T), \tag{14}\]
where \(a\) denotes the determinant formed from the coordinates \(a_{r,s}\),
\[a = \begin{vmatrix} a_{1,1}, & a_{1,2} & \ldots & a_{1,n} \\ a_{2,1}, & a_{2,2} & \ldots & a_{2,n} \\ \hdotsfor{4} \\ a_{n,1}, & a_{n,2} & \ldots & a_{n,n} \end{vmatrix},\tag{15}\]
and is thus contained in \(A\). Now by an earlier theorem (at the end of \Go{en-V94-s161}{§ 161}) there certainly exists in \(AB\) a system \(U\) whose determinant \((U)\) does not vanish. It follows from (14) that \((T)\) is nonzero\Fn{Compare this with Theorem IV in \Go{en-V94-s164}{§ 164}.}. But if, secondly, \(T\) is \emph{reducible}, then there are \(n\) numbers \(x_r\) in \(A\) that do not all vanish, but for which the sum \(\alpha\) in (11), and hence also all \(n\) sums \(\alpha\pi_s\) in (12), vanish; from this it follows, as is well known, that \((T) = 0\) as well, which was to be proved.

By the \emph{norm} of the field \(B\) taken with respect to \(A\) we mean the product \(P\) of the \(n\) conjugate fields \(B\pi\) or \(B\psi\) into which \(B\) goes over under the \(n\) permutations \(\psi\) of the system \(\Psi\); since these include the identical permutation of \(B\), the norm \(P\) is always a \NFolio{V94}{481}multiple of \(B\). Evidently \(AP\) is at the same time the norm of \(AB\), since \(A\pi = A\), so that \((AB)\pi = A(B\psi)\), and the proof of the preceding theorem readily gives the following:

V. \emph{If \(P\) is the norm of the field \(B\) with respect to \(A\), and \(Q\) is the greatest common divisor of \(P\) and \(A\), then \((B, A) = (B, Q)\).}

For if we choose from \(B\) a system \(T\) of \(n\) numbers \(\omega_1\), \(\omega_2 \ldots \omega_n\) that is irreducible with respect to \(A\), then every number \(\alpha\) of the field \(B\) can be represented in the form (11). Now since the determinant \((T)\) does not vanish and all the numbers \(\alpha\pi\), \(\omega_r \pi\) occurring in (12) are contained in \(P\), the same is true of the coordinates \(x_r\), which must therefore belong to the field \(Q\); thus the system \(T\), which is irreducible with respect to \(A\) and hence also with respect to \(Q\), becomes reducible with respect to \(Q\) when any number \(\alpha\) contained in \(B\) is added, and so \((B, Q) = n\), which was to be proved.

Further, if \(\theta\) denotes any number in \(AB\) and \(T\) the system of the \(n\) powers \(\theta^{n-1}\), \(\theta^{n-2} \ldots \theta\), \(1\), then the determinant \((T)\), as we noted earlier (at the end of \Go{en-V94-s161}{§ 161}), is the product of all the differences \(\theta\pi_r - \theta\pi_s\) for which \(r < s\). Consequently the system \(T\) is \emph{irreducible} with respect to \(A\) if and only if \(\theta\) is an \emph{\(n\)-valued} number with respect to \(\Pi\); now since every number contained in \(AB\) is (by \Go{en-V94-s164}{§ 164}, VIII) algebraic with respect to \(A\) and is of degree at most \(n\), it follows that \emph{every \(n\)-valued number \(\theta\), and no other, is of degree \(n\)}. Further, since the system \(\Psi\) consists of \(n\) different permutations \(\psi\) of the field \(B\), there are in \(B\) (by \Go{en-V94-s161}{§ 161}) infinitely many numbers \(\theta\) that are \(n\)-valued with respect to \(\Psi\), and hence also with respect to \(\Pi\), so that we can state the following theorem:

VI. \emph{If \(B\) is a field of the \(n\)th degree with respect to \(A\), then there are also in \(B\) infinitely many numbers \(\theta\) of degree \(n\) with respect to \(A\), and at the same time \(A(\theta) = AB\).}

Conversely, if a field \(B\) consists entirely of numbers that are algebraic with respect to \(A\) and whose degrees do not exceed a finite bound, it follows from the preceding theorems without difficulty that \(B\) is \emph{finite} with respect to \(A\). Another, equally characteristic criterion for this finiteness is that the \emph{number} of all the different fields \(K\) that are multiples of \(A\) and at the same time divisors of \(AB\) is \emph{finite}. Here, however, we shall go into only one part of this theorem. We assume again that \NFolio{V94}{482}\(B\) is of degree \(n\) with respect to \(A\), and use \(\Pi\) to denote the system of the \(n\) permutations \(\pi\) of \(AB\) that are multiples of the \emph{identical} permutation \(\varphi\) of \(A\). If we put \((AB, K) = p\), \((K, A) = q\), then \(n = pq\), and (by VI) \(K\) is of the form \(A(\alpha)\), where \(\alpha\) denotes a number of degree \(q\) contained in \(K\), and hence also in \(AB\); and conversely every number \(\alpha\) in \(AB\) generates such a field \(K = A(\alpha)\). Now there are (by III) \(q\) different permutations \(\chi\) of \(K\) that are multiples of \(\varphi\) and under which \(\alpha\) goes over into \(q\) different values \(\alpha\chi\). Each particular permutation \(\chi\) of this kind is in turn the remainder of a system \(\Pi'\) of \(p\) permutations \(\pi'\) that produce one and the same value \(\alpha\pi' = \alpha\chi\), and the system \(\Pi\) consists of these \(q\) complexes \(\Pi'\). Since conversely \(K\) is completely determined by each individual complex \(\Pi'\) as the field belonging to it (by \Go{en-V94-s163}{§ 163}), it is clear that the number of such fields \(K\) is finite, because a finite system \(\Pi\) has only a finite number of parts \(\Pi'\). --- For brevity we must refrain here from proving the converse, which is not difficult, to be sure, but does require some lemmas.

For algebra, then, the most important task is to determine all these fields \(K\) completely and to investigate their relations to each other. Lagrange\Fn{\emph{Réflexions sur la résolution algébrique des équations\Qm{20}} (Mém. de l'Acad. de Berlin. 1770, 1771. --- OEuvres de L. Tome III).}\Qt{20}{“Reflections on the Algebraic Solution of Equations.”} began to solve this problem, and Galois\Fn{\emph{Sur les conditions de résolubilité des équations par radicaux\Qm{21}} (Liouville's Journal, t. XI, 1846).}\Qt{21}{“On the Conditions for the Solvability of Equations by Radicals.”} finally brought its solution to a systematic conclusion through the \emph{theory of groups}. Although we cannot go further into the theory itself, we shall nevertheless indicate from our point of view what this reduction to the theory of groups consists in.

\Head{\SecMark{V94-s166}{§ 166}§. 166.}
A system \(\Pi\) of \(n\) distinct permutations \(\pi\) of fields is called a \emph{group} if each can be composed with each, and the resultant is always contained in \(\Pi\).

\NFolio{V94}{483}It follows first from this definition that the permutations \(\pi\) contained in a group \(\Pi\) all refer to one and the same field, and that each permutation \(\pi\) takes this field \(M\) onto itself. Further, if \(\pi'\) denotes one particular permutation among the \(n\), while \(\pi\) ranges over them all, then the \(n\) resultants \(\pi\pi'\) are all distinct (by \Go{en-V94-s162}{§ 162}), so their complex is identical with \(\Pi\); hence, if \(\pi'\), \(\pi''\) are two given permutations, there is always one and only one permutation \(\pi\) satisfying the condition \(\pi\pi' = \pi''\). If we take \(\pi' = \pi''\), we see that \(\Pi\) also contains the \emph{identical} permutation of \(M\). The following fundamental theorem rests on these properties of a group:

I. \emph{If a group \(\Pi\) consists of \(n\) distinct permutations \(\pi\) of the field \(M\), and if \(A\) is the field of \(\Pi\), then \((M, A) = n\), and the remainder of \(\Pi\) is the identical permutation of \(A\).}

To prove this, we choose (by \Go{en-V94-s161}{§ 161}) a system of \(n\) numbers \(\alpha_r\) from \(M\) such that the determinant formed from the \(n^2\) numbers \(\alpha_r \pi\) does not vanish; then, if \(\omega\) denotes any given number in \(M\), there is one and only one system of \(n\) numbers \(x_r\) satisfying the \(n\) linear equations
\[\omega\pi = x_1(\alpha_1 \pi) + x_2(\alpha_2 \pi) + \cdots + x_n(\alpha_n \pi);\tag{1}\]
since all the numbers \(\omega\pi\), \(\alpha\pi\) that occur here are in \(M\), the same holds for these \(n\) numbers \(x_r\). Consequently, if \(\pi'\) denotes a particular permutation in \(\Pi\), the preceding system (1) gives the following system
\[\omega\pi\pi' = (x_1 \pi')(\alpha_1 \pi\pi') + (x_2 \pi')(\alpha_2 \pi\pi') + \cdots + (x_n \pi')(\alpha_n \pi\pi'),\]
which, since \(\pi\pi'\) ranges over the whole system \(\Pi\) as \(\pi\) does, can also be written in the form
\[\omega\pi = (x_1 \pi')(\alpha_1 \pi) + (x_2 \pi')(\alpha_2 \pi) + \cdots + (x_n \pi')(\alpha_n \pi);\]
comparison with (1) now gives \(x_r \pi' = x_r\), so the \(n\) numbers \(x_r\) belong to the field \(A\), which (by \Go{en-V94-s163}{§ 163}) consists of all numbers single-valued with respect to \(\Pi\). Since the identical permutation of \(M\) is among the permutations \(\pi\), it follows from (1) that every number \(\omega\) of the field \(M\) can be expressed in the form
\[\omega = x_1 \alpha_1 + x_2 \alpha_2 + \cdots + x_n \alpha_n,\]
where the coefficients \(x_r\) belong to the field \(A\); hence \(M\) is finite with respect to \(A\), with \((M, A) \leqq n\); \NFolio{V94}{484}but since there are \(n\) \emph{distinct} permutations \(\pi\) of \(M\) that are multiples of the identical permutation of \(A\), it follows (by \Go{en-V94-s165}{§ 165}, III) that \((M, A) = n\) and that the system of the \(n\) numbers \(\alpha_r\) is \emph{irreducible} over \(A\), which was to be proved.

Now if a part of the group \(\Pi\) itself forms a \emph{group} \(\Pi'\) consisting of \(p\) permutations \(\pi'\), then the field \(A'\) belonging to \(\Pi'\) is a divisor of \(M\) and a multiple of \(A\), since every number single-valued with respect to \(\Pi\) is also single-valued with respect to \(\Pi'\); at the same time \(n = pq\), where \(p = (M, A')\), \(q = (A', A)\). Further, if \(\pi\) denotes a particular permutation in \(\Pi\) while \(\pi'\) ranges over all the permutations of the group \(\Pi'\), let \(\Pi'\pi\) denote the complex of the \(p\) resultants \(\pi'\pi\), and let \(\varphi'\) denote the remainder of \(\Pi'\pi\); then the group \(\Pi\) consists of \(q\) distinct complexes \(\Pi'\pi\), and their remainders \(\varphi'\) are precisely the \(q\) permutations of the field \(A'\) that are multiples of the identical permutation of \(A\). Conversely, if a field \(A'\) is a divisor of \(M\) and a multiple of \(A\), then, as is easy to see, the permutations of \(M\) that are multiples of the identical permutation of \(A'\) form a group \(\Pi'\) contained in \(\Pi\), and \(A'\) is the field belonging to \(\Pi'\). If further \(\Pi''\) is also a group contained in \(\Pi\) and \(A''\) is the field belonging to it, then the permutations common to the two groups \(\Pi'\), \(\Pi''\) again form a group; and the field belonging to it is the product \(A'A''\).

From this we see that to determine all these fields \(A'\), \(A'' \ldots\) completely and investigate their relations to one another, all that is needed is to determine all the groups \(\Pi'\), \(\Pi'' \ldots\) contained in the group \(\Pi\); and this is a problem in the general\Fn{As early as my Göttingen lectures (1857--1858), I presented this theory in a form that applies to groups \(\Pi\) of \emph{arbitrary elements} \(\pi\).} theory of groups.

Now the general case (\Go{en-V94-s165}{§ 165}), where \((B, A) = n > 0\) and we are to determine all the fields \(K\) that are multiples of \(A\) and at the same time divisors of \(AB\), can easily be reduced to the case just discussed. If \(\varphi\) again denotes the \emph{identical} permutation of \(A\), and \(\Pi\) the system of the \(n\) permutations \(\pi\) of \(AB\) that are multiples of \(\varphi\), we have already noted that the norm of \(B\), that is, the product \(P\) of the \(n\) fields \(B\pi\), is a multiple of \(B\). Now if \(P = B\), \NFolio{V94}{485}so that \(B\) is its own norm, we will call \(B\) a \emph{normal field} with respect to \(A\); this happens always and only\Fn{Admittedly, all that follows at first is that each field \(B\pi\) must be a divisor of \(B\); but since (by \Go{en-V94-s164}{§ 164}) each number \(\omega\) in \(B\) is \emph{algebraic} with respect to \(A\), and since the numbers in the infinite chain \(\omega\), \(\omega' = \omega\pi\), \(\omega'' = \omega'\pi\), \(\omega''' = \omega''\pi \ldots\) are in \(B\) and are roots of one and the same equation irreducible with respect to \(A\), there must be repetitions in the chain of the form \(\omega^{(r)} = \omega^{(r+s)}\), where \(s > 0\). Since \(\alpha\pi = \beta\pi\) always implies \(\alpha = \beta\), it follows that \(\omega = \omega^{(s)}\), and consequently every number \(\omega\) in \(B\) is also in \(B\pi\), so \(B\pi = B\). --- To put this argument in its proper light, let us add the following. If \(\tau\), \(\tau'\) are any two \emph{transcendental} numbers, that is, numbers not algebraic with respect to \(A\), then the field \(A(\tau)\) is taken onto \(A(\tau')\) by infinitely many permutations that are multiples of the identical permutation of \(A\), and among them there is a single permutation \(\pi\) for which \(\tau\pi = \tau'\); if we take, for example, \(\tau' = \tau^2\), it is easy to see that the field \(A(\tau^2)\) conjugate to \(A(\tau)\) is a \emph{proper} divisor of \(A(\tau)\).} when all the fields \(B\pi\) are identical with \(B\), and then \(AB\) is obviously normal with respect to \(A\) as well. If the latter is the case --- and we should note that it can be the case even when \(B\) is not normal with respect to \(A\) --- it is easy to see that \(\Pi\) is a \emph{group} and that everything said above about the field \(M\) holds for this field \(AB\). But if \(AB\) (and hence also \(B\)) is not normal with respect to \(A\), the norm \(P\) of \(B\), and consequently \(AP\) as well, is nevertheless always normal with respect to \(A\). For if \(\chi\) is a particular permutation of \(AP\) and a multiple of \(\varphi\), then (by \Go{en-V94-s165}{§ 165}) the divisors of \(\chi\) with respect to the \(n\) fields \(AB\pi\) are of the form \(\pi^{-1}\pi'\), where \(\pi'\) ranges, along with \(\pi\), over \emph{all} the permutations contained in \(\Pi\)\Fn{For if we choose any \(n\)-valued number \(\theta\) from \(AB\), then the \(n\) distinct numbers \(\theta\pi\) contained in \(AP\) must also be taken by the permutation \(\chi\) (by \Go{en-V94-s161}{§ 161}) into \(n\) distinct images \(\theta\pi'\), and consequently the \(n\) permutations \(\pi'\) are distinct as well; the permutation \(\chi\) thus effects a certain rearrangement (permutation) of the \(n\) values \(\theta\pi\) among themselves.}, and consequently \((AP)\chi = AP\), that is, \(AP\) (and likewise \(P\)) is normal with respect to \(A\), the system \(X\) of all permutations \(\chi\) is a group, \(\varphi\) is its remainder, and the principles above hold for the field \(M = AP\).

This also gives us, in passing, the important theorem that if \(\omega\) denotes any number in \(AB\), then every number derived from the \(n\) numbers \(\omega\pi\) in a rational and \emph{symmetric} way certainly belongs to \(A\), since it is obviously \emph{single-valued} with respect to \(X\).

\NFolio{V94}{486}\Head{\SecMark{V94-s167}{§ 167}§. 167.}
We again denote by \(\varphi\) the \emph{identical} permutation of a field \(A\), by \(B\) a field of finite degree \(n\) with respect to \(A\), and by \(\Pi\) the system of the \(n\) distinct permutations \(\pi\) of \(AB\) that are multiples of \(\varphi\), and we introduce the following concepts. If \(\alpha\) is any number in \(AB\), then by its \emph{trace} \(S(\alpha)\) we mean the sum, and by its \emph{norm} \(N(\alpha)\) the product, of the \(n\) numbers \(\alpha\pi\) conjugate to \(\alpha\); since (by \Go{en-V94-s161}{§ 161}) the image \(\alpha\pi\) of a nonzero number \(\alpha\) never vanishes, \(N(\alpha) = 0\) only if \(\alpha = 0\). If \(x\) is a single-valued number and hence belongs to \(A\), we have
\[S(x) = nx, \quad S(x\alpha) = xS(\alpha)\tag{1}\]
\[N(x) = x^n, \quad N(x\alpha) = x^n N(\alpha); \tag{2}\]
and if \(\beta\) is also a number in \(AB\), it follows from the laws \((\alpha \pm \beta)\pi = \alpha\pi \pm \beta\pi\) and \((\alpha\beta)\pi = (\alpha\pi)(\beta\pi)\) that
\[S(\alpha \pm \beta) = S(\alpha) \pm S(\beta)\tag{3}\]
\[N(\alpha\beta) = N(\alpha) N(\beta), \tag{4}\]
so that the trace of a sum of numbers equals the sum of their traces, and the norm of a product equals the product of the norms of its factors.

If \(T\) denotes any system of \(n\) numbers \(\omega_1\), \(\omega_2 \ldots \omega_n\) in \(AB\), we have already (in \Go{en-V94-s165}{§ 165}, (10)) denoted by \((T)\) the determinant formed from the \(n^2\) numbers \(\omega_r \pi_s\). We will now call the \emph{square} of \((T)\), which is entirely independent of the order of the numbers \(\omega_r\) and of the permutations \(\pi_s\), the \emph{discriminant} of the system \(T\) and denote it for short by \(\Delta T\) or \(\Delta(\omega_1, \omega_2 \ldots \omega_n)\); it is nonzero (by \Go{en-V94-s165}{§ 165}, IV) if and only if the system \(T\) is \emph{irreducible} and hence forms a \emph{basis} of \(AB\). And if a system \(U\) of \(n\) numbers \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) is related to \(T\) by \(n\) equations of the form
\[\alpha_r = a_{r,1} \omega_1 + a_{r,2} \omega_2 + \cdots + a_{r,n} \omega_n,\tag{5}\]
where all the coefficients \(a_{r,s}\) belong to \(A\), then
\[(U) = a(T), \quad \Delta U = a^2 \Delta T, \tag{6}\]
\NFolio{V94}{487}where \(a\) denotes the \emph{determinant} formed from these coefficients \(a_{r,s}\) (\Go{en-V94-s165}{§ 165}, (13) to (15)).

There are, further, the following relations between the determinants \((T)\) and the traces and norms. If we write \(\alpha T\) for short for the system of the \(n\) products \(\alpha\omega_1\), \(\alpha\omega_2 \ldots \alpha\omega_n\), it follows from \((\alpha\omega_r)\pi_s = (\alpha\pi_s)(\omega_r \pi_s)\) that for the corresponding determinant we have
\[(\alpha T) = N(\alpha)(T).\tag{7}\]
If, further, \(U\) is a system of \(n\) numbers \(\alpha_r\) and \(V\) a system of \(n\) numbers \(\beta_s\), it follows, as is well known, from
\[S(\alpha_r \beta_s) = (\alpha_r \pi_1)(\beta_s \pi_1) + \cdots + (\alpha_r \pi_n)(\beta_s \pi_n)\]
that for the product we have
\[(U)(V) = \begin{vmatrix} S(\alpha_1 \beta_1) & \ldots & S(\alpha_1 \beta_n) \\ \hdotsfor{3} \\ S(\alpha_n \beta_1) & \ldots & S(\alpha_n \beta_n) \end{vmatrix},\tag{8}\]
and hence for the discriminant
\[\Delta T = \begin{vmatrix} S(\omega_1 \omega_1) & \ldots & S(\omega_1 \omega_n) \\ \hdotsfor{3} \\ S(\omega_n \omega_1) & \ldots & S(\omega_n \omega_n) \end{vmatrix}.\tag{9}\]

It follows immediately from the closing remark of the preceding section that all traces and norms are \emph{numbers of the field \(A\)}; and since (by \Go{en-V94-s165}{§ 165}, VI) all numbers of the field \(AB\) can be expressed rationally in terms of those of the field \(A\) and a single \(n\)-valued number \(\theta\), the same follows (without using (8) and (9)) for every product of two determinants \((T)\), and thus for every discriminant \(\Delta T\), since these quantities too are formed \emph{symmetrically} from the \(n\) conjugate numbers \(\theta\pi\). But it is important to confirm these predictions of the general theory by calculation. To this end we choose from \(AB\) an \emph{irreducible} system \(T\) of \(n\) numbers \(\omega_r\); then (6) and (7) already show that the norm \(N(\alpha)\), as the quotient of the two determinants \((\alpha T)\) and \((T)\), certainly belongs to \(A\). Let us go into this a little more closely. Since \(T\) forms a basis of \(AB\), we can write
\[\alpha = x_1 \omega_1 + x_2 \omega_2 + \cdots + x_n \omega_n\tag{10}\]
and likewise
\[\alpha\omega_r = x_{r,1} \omega_1 + x_{r,2} \omega_2 + \cdots + x_{r,n} \omega_n,\tag{11}\]
\NFolio{V94}{488}where the coordinates \(x_r\) and \(x_{r,s}\) all belong to \(A\); by (6) and (7), the determinant formed from the latter\Fn{These are obviously homogeneous linear functions of the \(n\) coordinates \(x_r\), and the coefficients of these functions are the coordinates of the products \(\omega_r \omega_s\). Cf. \Go{en-V94-s182}{§ 182}.} is given by
\[\sum\pm x_{1,1} x_{2,2} \ldots x_{n,n} = N(\alpha). \tag{12}\]
Now to each number \(\alpha\) there corresponds, if \(t\) denotes a \emph{variable}, a polynomial of the \(n\)th degree
\[f(t) = \prod(t - \alpha\pi) = t^n + a_1 t^{n-1} + \cdots + a_{n-1} t + a_n, \tag{13}\]
where the product sign \(\prod\) refers to all \(n\) permutations \(\pi\). This polynomial is obviously completely determined by the fact that \emph{for every value \(t\) in \(A\)} we have
\[f(t) = N(t - \alpha);\tag{14}\]
but if we replace the number \(\alpha\) in (11) by \(\alpha - t\), the coordinates \(x_{r,s}\) remain unchanged except for those \(x_{r,r}\) that lie on the diagonal and must be replaced by \(x_{r,r} - t\). Thus (12) gives the equation
\[\begin{vmatrix} x_{1,1} - t & \cdots & x_{1,n} \\ \hdotsfor{3} \\ x_{n,1} & \ldots & x_{n,n} - t \end{vmatrix} = (-1)^n f(t), \tag{15}\]
which holds identically for \emph{every} value of \(t\), since the left side too is a polynomial of the \(n\)th degree in \(t\); hence \emph{the coefficients \(a_r\) of the function \(f(t)\) belong to \(A\).} This applies in particular to the trace
\[S(\alpha) = x_{1,1} + x_{2,2} + \cdots + x_{n,n} = -a_1\tag{16}\]
and, by (8) and (9), also to all products \((U)(V)\) and all discriminants \(\Delta T\), which was to be proved.

If \(\alpha\) is an \(n\)-valued number and hence (by \Go{en-V94-s165}{§ 165}) a number of the \(n\)th degree with respect to \(A\), then the corresponding \emph{function \(f(t)\) is irreducible} over \(A\), that is, it cannot be decomposed into factors of lower degree whose coefficients also belong to \(A\) (\Go{en-V94-s164}{§ 164}). In general, if \(\alpha\) is a \(q\)-valued number, then (by \Go{en-V94-s165}{§ 165}) \(n = pq\), and \(f(t)\) is the \(p\)th power of an irreducible function of degree \(q\). Since the function \(f(t)\), and thus its derivative \(f'(t)\) too, is completely determined by the number \(\alpha\), \NFolio{V94}{489}to each number \(\alpha\) there belongs a definite number \(\alpha^*\), which is defined by
\[\alpha^* = f'(\alpha) = n\alpha^{n-1} + \cdots + a_{n-1}\tag{17}\]
and is also in \(AB\). If \(\pi\) denotes a particular permutation in \(\Pi\), then it follows from (13) that
\[\alpha^* \pi = f'(\alpha\pi) = \prod\nolimits'(\alpha\pi - \alpha\pi'),\tag{18}\]
where the product sign \(\prod\nolimits'\) refers to all the \(n - 1\) permutations \(\pi'\) distinct from \(\pi\), and from this we get
\[N(\alpha^*) = (-1)^{1/2 n(n-1)} \prod\nolimits''(\alpha\pi_r - \alpha\pi_s)^2, \tag{19}\]
where the multiplication \(\prod\nolimits''\) extends over all pairs \(r\), \(s\) with \(r < s\). Obviously the number \(\alpha^*\) is nonzero if and only if \(\alpha\) is an \(n\)-valued number, that is, a number of the \(n\)th degree, so that the system \(T_\alpha\) consisting of the \(n\) powers \(\alpha^{n-1}\), \(\alpha^{n-2} \ldots \alpha\), \(1\) forms a \emph{basis} of \(AB\). On this assumption it follows from
\[f(\alpha) = \alpha^n + a_1 \alpha^{n-1} + \cdots + a_n = 0 \tag{20}\]
that \(a_r\) is the \(r\)th coordinate of the number \(-\alpha^n\). If further \(x\), \(y\) denote arbitrary variables, we can write
\[\frac{f(x) - f(y)}{x - y} = f_1(x) y^{n-1} + f_2(x) y^{n-2} + \cdots + f_n(x),\tag{21}\]
where
\[f_r(x) = x^{r-1} + a_1 x^{r-2} + \cdots + a_{r-2} x + a_{r-1},\]
and this in turn gives a definite system \(U_\alpha\) of \(n\) numbers \(\alpha_1\), \(\alpha_2 \cdots \alpha_n\), which are defined by
\[\alpha_r = f_r(\alpha) = \alpha^{r-1} + a_1 \alpha^{r-2} + \cdots + a_{r-2} \alpha + a_{r-1}\tag{22}\]
and satisfy the conditions
\[\alpha_1 = 1; \quad \alpha_{r+1} = \alpha\alpha_r + a_r; \quad 0 = \alpha\alpha_n + a_n.\tag{23}\]
Since the determinant formed from their coordinates is \(= (-1)^{1/2 n(n-1)}\), (6) gives
\[(U_\alpha) = (-1)^{1/2 n(n-1)}(T_\alpha). \tag{24}\]
If further we choose any two permutations \(\pi\), \(\pi'\) and put \(x = \alpha\pi\), \(y = \alpha\pi'\), then (21) gives for the sum
\[\begin{gathered} (\alpha_1 \pi)(\alpha^{n-1} \pi') + (\alpha_2 \pi)(\alpha^{n-2} \pi') + \cdots + (\alpha_n \pi)(1\pi') \\ = \alpha^* \pi \text{ or } = 0\end{gathered} \tag{25}\]
\NFolio{V94}{490}according as \(\pi\), \(\pi'\) are the same or different. If we now let \(\pi\) and \(\pi'\) range independently over all \(n\) permutations and form the determinant of the corresponding \(n^2\) sums, then, as is well known, it is the product of the determinants \((U_\alpha)\), \((T_\alpha)\), and so we get
\[(U_\alpha)(T_\alpha) = N(\alpha^*), \tag{26}\]
and hence, using (24), also
\[N(\alpha^*) = (-1)^{1/2 n(n-1)} \Delta T_\alpha. \tag{27}\]
Since by a very familiar theorem that we have already used several times (for example in \Go{en-V94-s161}{§ 161}) the determinant \((T_\alpha)\) equals the product of all differences \(\alpha\pi_r - \alpha\pi_s\) with \(r < s\), (27) agrees completely with (19).

The foregoing is closely connected with the following general argument\Fn{Cf. my paper \emph{Ueber die Discriminanten endlicher Körper} (1882, vol. 29 of the Abhandlungen der Ges. d. Wissensch. zu Göttingen).}. If \(T\) again denotes any \emph{irreducible} system of \(n\) numbers \(\omega_r\), then, since the discriminant \(\Delta T\) given in (9) is nonzero, there is always one and only one system \(T'\) of \(n\) corresponding numbers \(\omega_r'\) that satisfies the \(n\) linear equations
\[\omega_r = S(\omega_r \omega_1) \omega_1' + S(\omega_r \omega_2) \omega_2' + \cdots + S(\omega_r \omega_n) \omega_n'\tag{28}\]
and is obviously also contained in \(AB\), since the same holds for all the other numbers \(\omega_r\), \(S(\omega_r \omega_s)\) that occur here. Substituting these expressions (28) in equation (10) and using (1) and (3), we turn it into the equation
\[\alpha = S(\alpha\omega_1) \omega_1' + S(\alpha\omega_2) \omega_2' + \cdots + S(\alpha\omega_n) \omega_n',\tag{29}\]
which conversely contains equations (28) as special cases. It is clear at the same time that the system \(T'\) also forms a basis of \(AB\) and that the corresponding \emph{coordinates} of any number \(\alpha\) are the \(n\) traces \(S(\alpha\omega_r)\). We will call \(T'\) the \emph{complementary basis to \(T\)} or the \emph{complement of \(T\)}, bearing in mind that to each element \(\omega_r\) of the basis \(T\) there corresponds a definite element \(\omega_r'\) of the basis \(T'\). If we now put \(\alpha = \omega_s'\), it follows from (29) that
\[S(\omega_r \omega_s') = 1 \text{ or } = 0\tag{30}\]
\NFolio{V94}{491}according as \(r\), \(s\) are equal or different, and so (8) gives
\[(T)(T') = 1, \quad \Delta T . \Delta T' = 1. \tag{31}\]
Conversely, if two systems \(T\) and \(T'\) of numbers of the field \(AB\), the one consisting of \(n\) numbers \(\omega_r\) and the other of as many numbers \(\omega_r'\), satisfy the \(n^2\) equations (30), then it follows first from (31) that both systems are bases of \(AB\); every number \(\alpha\) in \(AB\) is therefore of the form
\[\alpha = y_1 \omega_1' + y_2 \omega_2' + \cdots + y_n \omega_n',\]
where the coefficients \(y_r\) belong to \(A\). Multiplying by \(\omega_r\) and using (1), (3), and (30), we find that \(y_r = S(\alpha\omega_r)\); hence (29) holds, and so does (28), and consequently \(T'\) is the complement of \(T\). But since equations (30) are entirely symmetric with respect to the two systems \(T\) and \(T'\), \emph{\(T\) is also the complement of \(T'\)}. From the same equations (30) and the meaning of a trace it follows further, by familiar theorems, that \(\omega_r' \pi_s . (T)\) is the coefficient of the element \(\omega_r \pi_s\) in the determinant \((T)\); at the same time we get for the sum
\[(\omega_1 \pi)(\omega_1' \pi') + \cdots + (\omega_n \pi)(\omega_n' \pi') = 1 \text{ or } = 0\tag{32}\]
according as the permutations \(\pi\), \(\pi'\) are the same or different, and conversely (30) follows from (32). If we take \(\pi\) and \(\pi'\) to be the identical permutation of \(AB\), we get the relation
\[\omega_1 \omega_1' + \omega_2 \omega_2' + \cdots + \omega_n \omega_n' = 1, \tag{33}\]
which can also be derived in another way from (29) and (16).

Comparing equations (25) and (32), we see that the system denoted there by \(U_\alpha\) is \(= \alpha^* T_\alpha'\), where \(T_\alpha'\) denotes the complement of the system \(T_\alpha\) used there. From this and (30) it follows at once that
\[S\left(\frac{\alpha_r \alpha^{n-s}}{\alpha^*}\right) = 1 \text{ or } = 0\tag{34}\]
according as \(r\), \(s\) are equal or different; but this last result also follows directly from the familiar theorem on decomposing proper rational functions with denominator \(f(t)\) into partial fractions.

\NFolio{V94}{492}By interchanging \(T\) and \(T'\) in (29), we see that every number \(\alpha\) can also be expressed in the form
\[\alpha = S(\alpha\omega_1') \omega_1 + S(\alpha\omega_2') \omega_2 + \cdots + S(\alpha\omega_n') \omega_n,\tag{35}\]
so that \(S(\alpha\omega_s')\) is the \(s\)th coordinate of \(\alpha\) with respect to the basis \(T\). If we now take \(\alpha_1\), \(\alpha_2 \cdots \alpha_n\) to denote no longer the numbers defined in (22), but the elements of an \emph{arbitrary} basis \(U\) as expressed in (5), then the number \(a_{r,s} = S(\alpha_r \omega_s')\) is the \(s\)th coordinate of \(\alpha_r\) with respect to the basis \(T\) and hence also the \(r\)th coordinate of \(\omega_s'\) with respect to the basis \(U'\); so with the \(n\) equations (5) we also have the \(n\) equations
\[\omega_s' = a_{1,s} \alpha_1' + a_{2,s} \alpha_2' + \cdots + a_{n,s} \alpha_n'.\tag{36}\]
---

To close our account of the algebraic foundations in \Go{en-V94-s160}{§§ 160} to 167, we note that in the rest of this work the field to which the concepts of reducible and irreducible systems, algebraic numbers, fields of finite degree, and so on refer will be exclusively \emph{the field \(R\) of the rational numbers}. A system of \(m\) numbers \(\omega_1\), \(\omega_2 \ldots \omega_m\) is therefore called \emph{reducible} if there are \(m\) rational numbers \(a_1\), \(a_2 \ldots a_m\) that satisfy the condition \(a_1 \omega_1 + a_2 \omega_2 + \cdots + a_m \omega_m = 0\) and are not all zero; otherwise the system is simply called \emph{irreducible}. A number \(\theta\) is called \emph{algebraic}\Fn{Theorem X in \Go{en-V94-s164}{§ 164} and its immediate consequences show that the collection \(\mathfrak{A}\) of all these algebraic numbers is a field (not of finite degree), and that every number algebraic with respect to \(\mathfrak{A}\) necessarily belongs to \(\mathfrak{A}\) itself. But that \(\mathfrak{A}\) does not exhaust the whole realm of numbers, and that there are therefore still other numbers, so-called \emph{transcendental} numbers, was first proved, to my knowledge, by Liouville (\emph{Sur des classes très-étendues\Qm{22} de quantités dont la valeur n'est ni algébrique, ni même réductible à des irrationnelles algébriques.} Journal de Math. vol. XVI, 1851). Another proof can be found in the paper by \emph{G. Cantor: Ueber eine Eigenschaft des Inbegriffes aller reellen algebraischen Zahlen} (Crelle's Journal, vol. 77, 1874). Then Ch. Hermite (in the paper \emph{Sur la fonction exponentielle\Qm{23}}, 1874) was the first to give a rigorous proof that the base \(e\) of the natural system of logarithms is a transcendental number, and the investigations that followed, by Lindemann (\emph{Ueber die Zahl \(\pi\)}; Math. Annalen, vol. 20) and Weierstrass (Sitzungsberichte der Berliner Ak. 1885), finally proved the more general theorem that if \(\alpha\) ranges over any distinct numbers in \(\mathfrak{A}\), the corresponding powers \(e^\alpha\) always form a system irreducible with respect to \(\mathfrak{A}\). From this follows, as a special case, the transcendence of Ludolph's number \(\pi\), and so also the impossibility of squaring the circle, which had not been proved before. Cf. also \emph{Hurwitz: Ueber arithmetische Eigenschaften gewisser transcendenter Functionen} (Math. Annalen, vols. 22 and 32), and the latest, very simple proofs by Hilbert and Hurwitz of the transcendence of the numbers \(e\) and \(\pi\) (Nachr. v. d. Göttinger Ges. d. W., 1893).}\Qt{22}{“On Very Extensive Classes of Quantities Whose Value Is Neither Algebraic nor Even Reducible to Algebraic Irrationals.”}\Qt{23}{“On the Exponential Function.”} and of degree \(n\) if the \(n\) powers \(1\), \(\theta\), \(\theta^2 \ldots \theta^{n-1}\) form an \NFolio{V94}{493}irreducible system that becomes reducible when \(\theta^n\) is added to it. Each such number \(\theta\) gives rise to a \emph{field \(R(\theta)\) of finite degree}, and conversely every field of finite degree \(n\) is of this form; since there is only one permutation of \(R\), it has \(n\) and only \(n\) distinct permutations, one of which is the identical permutation.

\Head{\SecMark{V94-s168}{§ 168}§. 168.}
We now turn to another general investigation, which forms an important foundation for our number theory and can also be applied with advantage to other parts of mathematics. It rests on the following simple concept:

A system \(\mathfrak{a}\) of arbitrary real or complex numbers is to be called a \emph{module} if its numbers reproduce themselves under subtraction, that is, if the differences of any two such numbers belong to the same system \(\mathfrak{a}\).

By this definition every number field (\Go{en-V94-s160}{§ 160}) is certainly also a module; but we should say at the outset that in the general theory that follows not the slightest weight is to be attached to this fact, since the particular modules to which we will later (\Go{en-V94-s172}{§ 172}) confine our attention are never also fields.

Every module \(\mathfrak{a}\) contains the number \emph{zero}; for if \(\alpha\) denotes any number in \(\mathfrak{a}\), the difference \(\alpha - \alpha\) must also be in \(\mathfrak{a}\). At the same time it is clear that the number zero alone already forms a module, the module \(0\).

It follows further that with \(\alpha\), the opposite number \(-\alpha = 0 - \alpha\) is always in \(\mathfrak{a}\) too. If further \(\alpha_1\), \(\alpha_2\), and hence also \(-\alpha_2\) are numbers in \(\mathfrak{a}\), the same holds for the difference \(\alpha_1 - (-\alpha_2)\), that is, for the \emph{sum} \(\alpha_1 + \alpha_2\), and likewise \NFolio{V94}{494}for every sum formed from several numbers of the module \(\mathfrak{a}\). The numbers of a module therefore reproduce themselves not only under subtraction but also under addition\Fn{In \Go{en-V71-s161}{§ 161} of the \emph{second} edition of this work (1871), where the concept of a module was first introduced into number theory, and likewise in § 165 of the \emph{third} edition (1879), this property was included in the definition itself.}, and consequently every module other than \(0\) always consists of infinitely many distinct numbers; for if \(\alpha\) belongs to \(\mathfrak{a}\), then all numbers of the form \(x\alpha\) must belong to \(\mathfrak{a}\) too, where \(x\) ranges over all rational integers.

To this we add the remark that every finite or infinite system \(T\) of numbers \(\alpha\), if it is not already a module itself, is obviously completed to a module \(\mathfrak{a}\) by adjoining the numbers \(-\alpha\) and all sums of several numbers \(\pm\alpha\); this module \(\mathfrak{a}\), completely determined by the system \(T\), can conveniently be denoted by the symbol \([T]\), and we will call \emph{\(T\) a basis} of the module \(\mathfrak{a}\). It is clear at the same time that every module \(\mathfrak{d}\) containing all the numbers \(\alpha\) of the system \(T\) must also contain all the numbers of the module \([T]\).

If \(T\) is a \emph{finite} system consisting of the \(n\) numbers \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\), we denote the corresponding module \(\mathfrak{a}\) by the symbol
\[[\alpha_1, \alpha_2 \ldots \alpha_n];\]
it obviously consists of all numbers of the form
\[x_1 \alpha_1 + x_2 \alpha_2 + \cdots + x_n \alpha_n,\]
where \(x_1\), \(x_2 \ldots x_n\) denote arbitrary rational integers. We will call every such module \(\mathfrak{a}\) a \emph{finite module}; the \(n\) numbers \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) are called the \emph{elements} or \emph{terms} of its basis, and \(\mathfrak{a}\) itself is accordingly called an \emph{\(n\)-term} module. Obviously, we are always free to change this basis by adding as new terms any numbers that belong to the module \(\mathfrak{a}\); the same module \(\mathfrak{a}\) is therefore also an \((n+1)\)-term module\Fn{Only later (\Go{en-V94-s172}{§ 172}) may it seem useful to change this way of speaking.}. The one-term module \([1]\), \emph{which we will always denote by \(\mathfrak{z}\)}, is nothing \NFolio{V94}{495}other than the system of all rational integers; likewise \([2]\), or equally \([2, 6, 10]\), is the system of all even numbers, and the two-term module \([1, i]\) is the system of all the complex integers of Gauss (\Go{en-V94-s159}{§ 159}).

\Head{\SecMark{V94-s169}{§ 169}§. 169.}
Very often, as in the preceding discussion, for example, we will meet the case in which all the numbers of a module \(\mathfrak{m}\) also belong to a module \(\mathfrak{d}\); then \(\mathfrak{m}\) is said to be \emph{divisible by} \(\mathfrak{d}\), or we say that \(\mathfrak{m}\) is a multiple (\emph{Vielfaches} or \emph{Multiplum}) of \(\mathfrak{d}\), that \(\mathfrak{d}\) is a divisor (\emph{Theiler} or \emph{Divisor}) of \(\mathfrak{m}\), or that \(\mathfrak{d}\) \emph{divides \(\mathfrak{m}\)}, and we write this symbolically\Fn{I already used these signs and the ones that follow later, \(\mathfrak{a} + \mathfrak{b}\), \(\mathfrak{a} - \mathfrak{b}\), and so on, in the Festschrift \emph{Ueber die Anzahl der Ideal-Classen in den verschiedenen Ordnungen eines endlichen Körpers} (Braunschweig 1877).} in two ways:
\[\mathfrak{m} > \mathfrak{d} \text{ or } \mathfrak{d} < \mathfrak{m}.\]
This way of speaking and writing may seem objectionable at first sight, since the multiple \(\mathfrak{m}\) is actually a \emph{part} of the divisor \(\mathfrak{d}\); but in what follows it will be sufficiently justified by the analogy with divisibility of numbers\Fn{Even the fact that the opposite terminology is used for \emph{fields}, which after all are modules too, cannot carry any weight here, since with a little care no confusion is possible.}. For example, \([4]\) is a multiple of \([2]\), since all rational integers divisible by \(4\) are even. We note in general that the module \(0\) is a common multiple, and the system of all numbers a common divisor, of all modules. The module \([T]\) considered in the preceding section is divisible by every module that contains all the numbers of the basis \(T\). If each of the modules \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\mathfrak{a}_3 \ldots\) is divisible by the next, then each is also a multiple of all those that follow. Every module is divisible by itself, and if each of the two modules \(\mathfrak{m}\), \(\mathfrak{d}\) is divisible by the other, so that \(\mathfrak{m} > \mathfrak{d}\) and \(\mathfrak{d} > \mathfrak{m}\), then \(\mathfrak{m} = \mathfrak{d}\), that is, \(\mathfrak{m}\) and \(\mathfrak{d}\) are only different signs for one and the same module. If, on the other hand, \(\mathfrak{m}\) is divisible by \(\mathfrak{d}\) but \NFolio{V94}{496}different from \(\mathfrak{d}\), then \(\mathfrak{d}\) is to be called a \emph{proper} divisor of \(\mathfrak{m}\), and \(\mathfrak{m}\) a \emph{proper} multiple of \(\mathfrak{d}\); there is then at least one number in \(\mathfrak{d}\) that is not in \(\mathfrak{m}\) and hence, as is easy to see, there are infinitely many.

Now if \(\mathfrak{a}\), \(\mathfrak{b}\) are any two modules, and \(\alpha\) denotes any number in \(\mathfrak{a}\), and likewise \(\beta\) any number in \(\mathfrak{b}\), we denote by
\[\mathfrak{a} + \mathfrak{b}\]
the system of all numbers that can be expressed in the form \(\alpha + \beta\); this too is a module, since the difference of any two such numbers \(\alpha_1 + \beta_1\), \(\alpha_2 + \beta_2\), namely \((\alpha_1 - \alpha_2) + (\beta_1 - \beta_2)\), again belongs to \(\mathfrak{a} + \mathfrak{b}\). This module, which we call simply the \emph{sum} of the two modules \(\mathfrak{a}\), \(\mathfrak{b}\), is obviously a common divisor of \(\mathfrak{a}\), \(\mathfrak{b}\), since it contains all the numbers \(\alpha + 0\) of the module \(\mathfrak{a}\) and all the numbers \(0 + \beta\) of the module \(\mathfrak{b}\). If further the module \(\mathfrak{d}\) is any common divisor of \(\mathfrak{a}\), \(\mathfrak{b}\), so that \(\mathfrak{d} < \mathfrak{a}\) and \(\mathfrak{d} < \mathfrak{b}\), then all the numbers \(\alpha\), \(\beta\), and hence also all the sums \(\alpha + \beta\), are in \(\mathfrak{d}\), so that \(\mathfrak{d} < \mathfrak{a} + \mathfrak{b}\). For this reason, to keep the analogy, we also call the sum \(\mathfrak{a} + \mathfrak{b}\) the \emph{greatest} common divisor of \(\mathfrak{a}\), \(\mathfrak{b}\), although it has the smallest collection of numbers among all the modules \(\mathfrak{d}\).

From this definition there follow immediately the theorems, valid for arbitrary modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c} \ldots\):
\[\mathfrak{a} + \mathfrak{a} = \mathfrak{a}\tag{1}\]
\[\mathfrak{a} + \mathfrak{b} = \mathfrak{b} + \mathfrak{a}\tag{2}\]
\[(\mathfrak{a} + \mathfrak{b}) + \mathfrak{c} = \mathfrak{a} + (\mathfrak{b} + \mathfrak{c}). \tag{3}\]
If we apply to (2) and (3) the reasoning given in § 2, we see what is meant by the sum
\[\sum \mathfrak{a} = \mathfrak{a}_1 + \mathfrak{a}_2 + \cdots + \mathfrak{a}_n\tag{4}\]
formed in any order from arbitrary modules \(\mathfrak{a}\) whose number is \emph{finite}. This sum is the greatest common divisor of all \(n\) modules \(\mathfrak{a}\), that is, it divides each module \(\mathfrak{a}\) and is at the same time divisible by every common divisor of all the \(\mathfrak{a}\). Obviously, for example,
\[[\alpha_1, \alpha_2 \ldots \alpha_n] = [\alpha_1] + [\alpha_2] + \cdots + [\alpha_n], \tag{5}\]
and the sum of several finite modules is again a finite module. It is also clear that the \emph{divisibility} of a module \(\mathfrak{m}\) by a module \(\mathfrak{d}\) is fully expressed by
\[\mathfrak{m} + \mathfrak{d} = \mathfrak{d},\tag{6}\]
\NFolio{V94}{497}and that from \(\mathfrak{a} > \mathfrak{a}'\) and \(\mathfrak{b} > \mathfrak{b}'\) it also follows that \(\mathfrak{a} + \mathfrak{b} > \mathfrak{a}' + \mathfrak{b}'\).

But the concept of the sum \(\sum \mathfrak{a}\) or greatest common divisor of arbitrary modules \(\mathfrak{a}\) can also be defined from the outset so that it retains a completely definite sense, namely the meaning stated above, whether the number of modules \(\mathfrak{a}\) is finite or \emph{infinitely large}; the latter case too will come up occasionally in our investigations. The shortest way to do this is to form the module \([T]\) from a given system \(T\), as in the preceding section. Indeed, if we include in \(T\) all and only those numbers \(\alpha\) that are in at least one of the modules \(\mathfrak{a}\)\Fn{In the terminology of § 1 of the work cited several times in \Go{en-V94-s161}{§ 161}, \(T\) is the system \emph{compounded} out of the systems \(\mathfrak{a}\).}, then the corresponding module \([T]\) consists of these numbers \(\alpha\) and all sums of several numbers \(\alpha\), and it is clear that this module \([T]\), which we now also denote by \(\sum \mathfrak{a}\), is also the greatest common divisor of all the modules \(\mathfrak{a}\) in the sense given above.

A special case, which we will actually encounter later (\Go{en-V94-s172}{§§ 172}, 173), occurs when the modules \(\mathfrak{a}\) form a singly infinite sequence \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\mathfrak{a}_3 \ldots\) in which each module \(\mathfrak{a}_n\) is divisible by the next, \(\mathfrak{a}_{n+1}\), and hence by all those that follow. Then their greatest common divisor is obviously \([T] = T\); for if \(\varrho\), \(\sigma\) denote any two numbers in \(T\), then \(\varrho\) belongs to some module \(\mathfrak{a}_r\) and likewise \(\sigma\) to some module \(\mathfrak{a}_s\). Now if \(r \leqq s\), both numbers \(\varrho\), \(\sigma\) are in \(\mathfrak{a}_s\), and since \(\mathfrak{a}_s\) is a module, the difference \(\varrho - \sigma\) is in \(\mathfrak{a}_s\) and consequently also in \(T\); thus \(T\) is a module and hence \(= [T]\), as claimed. Obviously the greatest common divisor \([T]\) or \(\sum \mathfrak{a}\) can conveniently be denoted by \(\mathfrak{a}_\infty\) in this case.

If, for example, \(\mathfrak{a}_n = [2^{-n}]\), then \(\mathfrak{a}_n\) consists of all rational integers and those fractional rational numbers that, when reduced to lowest terms, have as denominator a power of \(2\) whose exponent is \(\leqq n\); obviously \(\mathfrak{a}_{n+1}\) is a proper divisor of \(\mathfrak{a}_n\). The greatest common divisor \(\mathfrak{a}_\infty\) of all these modules \(\mathfrak{a}_n\) is the system of all rational numbers whose denominator is a power of \(2\). All the modules \(\mathfrak{a}_n\) are finite, one-term modules, but \(\mathfrak{a}_\infty\) is not a finite module.~---

\NFolio{V94}{498}The definition of divisibility of modules, which gave us the concept of the greatest common divisor of arbitrary modules \(\mathfrak{a}\), likewise gives us the concept of their \emph{least common multiple}; by this we mean the system \(\mathfrak{m}\) of all numbers \(\mu\) that (like the number \(0\), for example) are common to all the modules \(\mathfrak{a}\), so that each is contained in each of these modules \(\mathfrak{a}\)\Fn{In the terminology of § 1 of the work just cited again, \(\mathfrak{m}\) is the \emph{community} of the systems \(\mathfrak{a}\).}. Since, if \(\mu_1\), \(\mu_2\) are two such numbers in \(\mathfrak{m}\), their difference \(\mu_1 - \mu_2\) is also in each of the modules \(\mathfrak{a}\) and hence in \(\mathfrak{m}\), it follows that \(\mathfrak{m}\) is a module, and indeed a common multiple of these modules \(\mathfrak{a}\). Further, since every common multiple \(\mathfrak{m}'\) of the modules \(\mathfrak{a}\) consists only of numbers that are in each of these modules \(\mathfrak{a}\) and hence in \(\mathfrak{m}\), we have \(\mathfrak{m}' > \mathfrak{m}\); for this reason, to keep the analogy, we have called \(\mathfrak{m}\) the \emph{least} common multiple of the modules \(\mathfrak{a}\), although it has the largest collection of numbers among all the modules \(\mathfrak{m}'\).

If we denote the least common multiple of two modules \(\mathfrak{a}\), \(\mathfrak{b}\) by the symbol
\[\mathfrak{a} - \mathfrak{b},\]
we get the following theorems, whose proofs we may again omit:
\[\mathfrak{a} - \mathfrak{a} = \mathfrak{a}\tag{1'}\]
\[\mathfrak{a} - \mathfrak{b} = \mathfrak{b} - \mathfrak{a}\tag{2'}\]
\[(\mathfrak{a} - \mathfrak{b}) - \mathfrak{c} = \mathfrak{a} - (\mathfrak{b} - \mathfrak{c}). \tag{3'}\]
At the same time it is clear that the \emph{divisibility} of a module \(\mathfrak{m}\) by a module \(\mathfrak{d}\) is fully expressed by
\[\mathfrak{m} - \mathfrak{d} = \mathfrak{m},\tag{6'}\]
and that from \(\mathfrak{a} > \mathfrak{a}'\) and \(\mathfrak{b} > \mathfrak{b}'\) it also follows that \(\mathfrak{a} - \mathfrak{b} > \mathfrak{a}' - \mathfrak{b}'\).~---

There is a peculiar dualism between the concepts of the greatest common divisor and the least common multiple of arbitrary modules, and its \emph{ultimate} reason may be hard to see. Here we give only the following particularly characteristic theorem:

\emph{If \(\mathfrak{m}\) is divisible by \(\mathfrak{d}\) and \(\mathfrak{a}\) is any module, then}\Fn{Conversely, if three modules \(\mathfrak{m}\), \(\mathfrak{d}\), \(\mathfrak{a}\) satisfy equation (7), it is immediately clear that \(\mathfrak{m}\) is divisible by \(\mathfrak{d}\).}
\[\mathfrak{m} + (\mathfrak{a} - \mathfrak{d}) = (\mathfrak{m} + \mathfrak{a}) - \mathfrak{d}. \tag{7}\]

\NFolio{V94}{499}To prove this, we denote the module on the left by \(\mathfrak{p}\) and the one on the right by \(\mathfrak{q}\), and we have to show that each is divisible by the other. The divisibility of \(\mathfrak{p}\) \emph{by} \(\mathfrak{q}\) follows easily from the earlier theorems, since each of the two modules \(\mathfrak{m}\) and \(\mathfrak{a} - \mathfrak{d}\) is divisible by each of the two modules \(\mathfrak{m} + \mathfrak{a}\) and \(\mathfrak{d}\), so that the greatest common divisor \(\mathfrak{p}\) of the first two is also divisible by the least common multiple \(\mathfrak{q}\) of the last two. But to show the divisibility of \(\mathfrak{q}\) \emph{by} \(\mathfrak{p}\), the earlier theorems are not enough at all; we have to go back once more to the concept of a module and consider the numbers in \(\mathfrak{q}\). Since every such number is in both \(\mathfrak{m} + \mathfrak{a}\) and \(\mathfrak{d}\), it is of the form \(\mu + \alpha = \delta\), where \(\mu\), \(\alpha\), \(\delta\) belong to \(\mathfrak{m}\), \(\mathfrak{a}\), \(\mathfrak{d}\), respectively. Now since \(\mathfrak{m} > \mathfrak{d}\), so that \(\mu\) also belongs to \(\mathfrak{d}\), the same holds for the number \(\alpha = \delta - \mu\), which consequently also belongs to \(\mathfrak{a} - \mathfrak{d}\); and it follows that the number \(\mu + \alpha\) really is in \(\mathfrak{p}\), which was to be proved.

Now let \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) denote arbitrary modules, and in the theorem just proved put first \(\mathfrak{m} = \mathfrak{b}\), \(\mathfrak{d} = \mathfrak{b} + \mathfrak{c}\), and then \(\mathfrak{m} = \mathfrak{b} - \mathfrak{c}\), \(\mathfrak{d} = \mathfrak{b}\); the condition \(\mathfrak{m} > \mathfrak{d}\) is satisfied, and we get the two theorems
\[(\mathfrak{a} + \mathfrak{b}) - (\mathfrak{b} + \mathfrak{c}) = \mathfrak{b} + (\mathfrak{a} - (\mathfrak{b} + \mathfrak{c}))\tag{8}\]
\[(\mathfrak{a} - \mathfrak{b}) + (\mathfrak{b} - \mathfrak{c}) = \mathfrak{b} - (\mathfrak{a} + (\mathfrak{b} - \mathfrak{c})), \tag{8'}\]
in which the dualism just mentioned comes out quite strikingly\Fn{If we derive new modules from three arbitrary modules by forming greatest common divisors and least common multiples over and over again, we arrive at a finite \emph{module group}, which in general consists of 28 distinct modules. The remarkable laws of any group that along with any two modules \(\mathfrak{a}\), \(\mathfrak{b}\) also contains the modules \(\mathfrak{a} \pm \mathfrak{b}\) will be discussed elsewhere; here we need only mention the following theorem, which often applies: if \(\mathfrak{a}\), \(\mathfrak{b}\) are any two modules, then there is a one-to-one correspondence between the group of all modules \(\mathfrak{a}'\) that are divisors of \(\mathfrak{a}\) and at the same time multiples of \(\mathfrak{a} + \mathfrak{b}\), and the group of all modules \(\mathfrak{b}_1\) that are multiples of \(\mathfrak{b}\) and at the same time divisors of \(\mathfrak{a} - \mathfrak{b}\). This correspondence is expressed by either of the two relations \(\mathfrak{b}_1 = \mathfrak{b} - \mathfrak{a}'\), \(\mathfrak{a}' = \mathfrak{a} + \mathfrak{b}_1\), each of which follows from the other.}. Conversely, theorem (7) follows from either of these two theorems, from the first if we put \(\mathfrak{b} = \mathfrak{m}\), \(\mathfrak{c} = \mathfrak{d}\), and from the second if we put \(\mathfrak{b} = \mathfrak{d}\), \(\mathfrak{c} = \mathfrak{m}\), assuming again that \(\mathfrak{m} > \mathfrak{d}\). Theorem (7) is its own dual.

\NFolio{V94}{500}\Head{\SecMark{V94-s170}{§ 170}§. 170.}
Whereas the ways of forming modules we have just considered rested on the concept of \emph{divisibility}, we turn now to the \emph{multiplication} of modules, which is quite independent of it. If \(\mathfrak{a}\), \(\mathfrak{b}\) are any two modules, and \(\alpha\) denotes any number in \(\mathfrak{a}\), and likewise \(\beta\) any number in \(\mathfrak{b}\), then by the \emph{product \(\mathfrak{a}\mathfrak{b}\) of the factors} \(\mathfrak{a}\), \(\mathfrak{b}\) we mean the collection of all numbers \(\mu\) that can be expressed as a product \(\alpha\beta\) or as a sum of several such products \(\alpha\beta\). Since every number \(-\alpha\) is also in \(\mathfrak{a}\), it is clear that the difference of any two numbers \(\mu\) is again such a number \(\mu\), so that the product \(\mathfrak{a}\mathfrak{b}\) is again a \emph{module}; but, as hardly needs saying, the product \(\mathfrak{a}\mathfrak{b}\) must not be confused with a \emph{multiple} of \(\mathfrak{a}\), \(\mathfrak{b}\).

From this definition it follows at once that
\[\mathfrak{a}\mathfrak{b} = \mathfrak{b}\mathfrak{a}\tag{1}\]
\[(\mathfrak{a}\mathfrak{b})\mathfrak{c} = \mathfrak{a}(\mathfrak{b}\mathfrak{c}).\tag{2}\]
We write this latter product for short as \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\), and the argument we have already used so often (§ 2) shows that the product, to be denoted by \(\mathfrak{a}_1 \mathfrak{a}_2 \ldots \mathfrak{a}_m\), of \(m\) arbitrary modules \(\mathfrak{a}_1\), \(\mathfrak{a}_2 \ldots \mathfrak{a}_m\) has a completely definite meaning, entirely independent of how the successive multiplications are arranged. We could also define this product directly as the module \([T]\) (\Go{en-V94-s168}{§ 168}) whose basis \(T\) consists of all products \(\alpha_1 \alpha_2 \ldots \alpha_m\), where \(\alpha_1\), \(\alpha_2 \ldots \alpha_m\) denote arbitrary numbers of the modules \(\mathfrak{a}_1\), \(\mathfrak{a}_2 \ldots \mathfrak{a}_m\), respectively. If these \(m\) modules are all identical, \(= \mathfrak{a}\), we denote their product by \(\mathfrak{a}^m\) and call it the \(m\)th \emph{power} of \(\mathfrak{a}\); \(m\) is called its \emph{exponent}, and we extend this definition to the case \(m = 1\) by putting \(\mathfrak{a}^1 = \mathfrak{a}\). Then the following theorems hold in general:
\[\mathfrak{a}^r \mathfrak{a}^s = \mathfrak{a}^{r+s}, \quad (\mathfrak{a}^r)^s = \mathfrak{a}^{rs}, \quad (\mathfrak{a}\mathfrak{b})^r = \mathfrak{a}^r \mathfrak{b}^r. \tag{3}\]

We note first that a product of two or more modules is \(= 0\) if and only if the zero module is among its factors. Next it is clear that if \(\mathfrak{z}\) again denotes the system \([1]\) of all rational integers, then we always have
\[\mathfrak{a}\mathfrak{z} = \mathfrak{a};\tag{4}\]
\NFolio{V94}{501}indeed, \(\mathfrak{z}\) is also the only module \(\mathfrak{b}\) that as a factor leaves \emph{every} module \(\mathfrak{a}\) unchanged, since we must have \(\mathfrak{b}\mathfrak{z} = \mathfrak{b} = \mathfrak{z}\).

Very often one factor \(\mathfrak{b}\) of a product \(\mathfrak{a}\mathfrak{b}\) will be a one-term module \([\eta]\); then we abbreviate the product by putting
\[\mathfrak{a}[\eta] = \mathfrak{a}\eta = \eta\mathfrak{a}. \tag{5}\]
It obviously consists of all products \(\alpha\eta\), where \(\alpha\) ranges over all the numbers in \(\mathfrak{a}\), and in particular we always have
\[[\eta] = \mathfrak{z}\eta. \tag{6}\]
It follows further that \((\mathfrak{a}\eta)\eta_1 = (\mathfrak{a}\eta_1)\eta = \mathfrak{a}(\eta\eta_1)\), so we may denote this product for short by \(\mathfrak{a}\eta\eta_1\).

Next it is clear that a product of two or more \emph{finite} modules (\Go{en-V94-s168}{§ 168}) is again a \emph{finite} module; if, for example, the \(m\) numbers \(\alpha_r\) form a basis of \(\mathfrak{a}\) and the \(n\) numbers \(\beta_s\) form a basis of \(\mathfrak{b}\), then the \(mn\) products \(\alpha_r \beta_s\) form a basis of the product \(\mathfrak{a}\mathfrak{b}\). In particular,
\[\eta[\alpha_1, \alpha_2 \ldots \alpha_m] = [\eta\alpha_1, \eta\alpha_2 \ldots \eta\alpha_m]. \tag{7}\]

After these remarks, which concern only the multiplication of modules, we give first a few theorems that connect it with the concept of \emph{divisibility}:

I. \emph{If \(\mathfrak{a} > \mathfrak{a}'\), then \(\mathfrak{a}\mathfrak{b} > \mathfrak{a}'\mathfrak{b}\) as well, and if in addition \(\mathfrak{b} > \mathfrak{b}'\), then \(\mathfrak{a}\mathfrak{b} > \mathfrak{a}'\mathfrak{b}'\).}

For since each number \(\alpha\) of the module \(\mathfrak{a}\) is also in \(\mathfrak{a}'\), and each number \(\beta\) of the module \(\mathfrak{b}\) also in \(\mathfrak{b}'\), every product \(\alpha\beta\), and hence every sum of such products \(\alpha\beta\), is also in \(\mathfrak{a}'\mathfrak{b}'\), which was to be proved.

By (4), or directly from the concepts themselves, we get the following special theorem:

II. \emph{If the number \(1\) is in the module \(\mathfrak{o}\), so that \(\mathfrak{z} > \mathfrak{o}\), then in general \(\mathfrak{a} > \mathfrak{a}\mathfrak{o}\).}

We should also note that, conversely, the divisibility of \(\mathfrak{a}\mathfrak{b}\) by \(\mathfrak{a}'\mathfrak{b}\) does \emph{not} imply in general the divisibility of \(\mathfrak{a}\) by \(\mathfrak{a}'\)\Fn{If we take, for example, \(\mathfrak{a} = [1]\), \(\mathfrak{a}' = [i]\), \(\mathfrak{b} = [1, i]\), where \(i^2 = -1\), then \(\mathfrak{a}\mathfrak{b} = \mathfrak{a}'\mathfrak{b} = \mathfrak{b}\), but neither of the two modules \(\mathfrak{a}\), \(\mathfrak{a}'\) is divisible by the other.}; but it obviously does so \NFolio{V94}{502}when \(\mathfrak{b}\) is a nonzero one-term module \([\eta]\), that is, we have the theorem:

III. \emph{If \(\eta\) is a nonzero number and \(\mathfrak{a}\eta > \mathfrak{a}'\eta\), then \(\mathfrak{a} > \mathfrak{a}'\); and from \(\mathfrak{a}\eta = \mathfrak{a}'\eta\) it follows that \(\mathfrak{a} = \mathfrak{a}'\).}

But the following theorem is of the greatest importance:

IV. \emph{If \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) are any three modules, then we always have}
\[(\mathfrak{a} + \mathfrak{b})\mathfrak{c} = \mathfrak{a}\mathfrak{c} + \mathfrak{b}\mathfrak{c}. \tag{8}\]

If we denote the module on the left by \(\mathfrak{p}\) and the one on the right by \(\mathfrak{q}\), we have to show that \(\mathfrak{p} > \mathfrak{q}\) and \(\mathfrak{q} > \mathfrak{p}\). The latter follows at once from Theorem I: since \(\mathfrak{a} + \mathfrak{b}\) is a common divisor of \(\mathfrak{a}\), \(\mathfrak{b}\), the product \(\mathfrak{p}\) must also be a common divisor of the products \(\mathfrak{a}\mathfrak{c}\), \(\mathfrak{b}\mathfrak{c}\), and hence a divisor of their greatest common divisor \(\mathfrak{q}\). But to prove the former we must consider all the numbers \(\alpha\), \(\beta\), \(\gamma\) contained in the modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\). Now each number of the product \(\mathfrak{p}\) is a product \((\alpha + \beta)\gamma\) or a sum of several such products, and since \((\alpha + \beta)\gamma = \alpha\gamma + \beta\gamma\) is the sum of a number \(\alpha\gamma\) in \(\mathfrak{a}\mathfrak{c}\) and a number \(\beta\gamma\) in \(\mathfrak{b}\mathfrak{c}\), every product \((\alpha + \beta)\gamma\) and hence every number of the module \(\mathfrak{p}\) belongs to the sum \(\mathfrak{q}\) of the modules \(\mathfrak{a}\mathfrak{c}\), \(\mathfrak{b}\mathfrak{c}\), that is, \(\mathfrak{p} > \mathfrak{q}\), which was to be proved.

We note that there is no equally definite theorem for the least common multiple; all that follows from Theorem I is that
\[(\mathfrak{a} - \mathfrak{b})\mathfrak{c} > \mathfrak{a}\mathfrak{c} - \mathfrak{b}\mathfrak{c},\tag{9}\]
and in general nothing more can be proved\Fn{If, for example, \(\mathfrak{a} = [1]\), \(\mathfrak{b} = [i]\), \(\mathfrak{c} = [1, i]\), where \(i^2 = -1\), then \(\mathfrak{a} - \mathfrak{b} = (\mathfrak{a} - \mathfrak{b})\mathfrak{c} = 0\), whereas \(\mathfrak{a}\mathfrak{c} = \mathfrak{b}\mathfrak{c} = \mathfrak{a}\mathfrak{c} - \mathfrak{b}\mathfrak{c} = \mathfrak{c}\).}. But if, for example, \(\mathfrak{c}\) is a one-term module \([\eta]\), we easily find
\[(\mathfrak{a} - \mathfrak{b})\eta = \mathfrak{a}\eta - \mathfrak{b}\eta. \tag{10}\]

Theorem IV, as is easy to see, can be extended to products with any finite number of factors, each of which is a sum of arbitrarily many (even infinitely many) modules. As a special case, for example, we again find that any product of two finite modules \(\sum [\alpha_r]\) and \(\sum [\beta_s]\) is again a finite module \(\sum [\alpha_r \beta_s]\). It is clear at the same time that very many identities of ordinary \NFolio{V94}{503}algebra that involve only the addition and multiplication of \emph{numbers} can be transferred directly to our \emph{modules}. For example,
\[\begin{gathered} (\mathfrak{a} + \mathfrak{b}_1)(\mathfrak{a} + \mathfrak{b}_2) \ldots (\mathfrak{a} + \mathfrak{b}_n) \\ = \mathfrak{a}^n + \mathfrak{c}_1 \mathfrak{a}^{n-1} + \mathfrak{c}_2 \mathfrak{a}^{n-2} + \cdots + \mathfrak{c}_{n-1} \mathfrak{a} + \mathfrak{c}_n, \end{gathered} \tag{11}\]
where \(\mathfrak{c}_1\), \(\mathfrak{c}_2 \ldots \mathfrak{c}_{n-1}\), \(\mathfrak{c}_n\) denote the simplest modules (sums of products) formed symmetrically from \(\mathfrak{b}_1\), \(\mathfrak{b}_2 \ldots \mathfrak{b}_n\). But many of these theorems do undergo an essential change, since \(\mathfrak{a} + \mathfrak{a} = \mathfrak{a}\) and \emph{not} \(= 2\mathfrak{a}\). If, for example, the \(n\) modules \(\mathfrak{b}_1\), \(\mathfrak{b}_2 \ldots \mathfrak{b}_n\) in the preceding equation are all \(= \mathfrak{b}\), then \(\mathfrak{c}_r = \mathfrak{b}^r\), and we get
\[(\mathfrak{a} + \mathfrak{b})^n = \mathfrak{a}^n + \mathfrak{a}^{n-1}\mathfrak{b} + \mathfrak{a}^{n-2}\mathfrak{b}^2 + \cdots + \mathfrak{b}^n. \tag{12}\]
Among these identities peculiar to the theory of modules we must single out at least one more here, since it will be of very great use to us later (\Go{en-V94-s173}{§ 173}), namely
\[(\mathfrak{a} + \mathfrak{b} + \mathfrak{c})(\mathfrak{b}\mathfrak{c} + \mathfrak{c}\mathfrak{a} + \mathfrak{a}\mathfrak{b}) = (\mathfrak{b} + \mathfrak{c})(\mathfrak{c} + \mathfrak{a})(\mathfrak{a} + \mathfrak{b}). \tag{13}\]
Its truth is immediately clear when we expand all the parentheses, after which both products take the same form
\[\mathfrak{a}\mathfrak{b}\mathfrak{c} + \mathfrak{a}\mathfrak{b}^2 + \mathfrak{a}\mathfrak{c}^2 + \mathfrak{b}\mathfrak{c}^2 + \mathfrak{b}\mathfrak{a}^2 + \mathfrak{c}\mathfrak{a}^2 + \mathfrak{c}\mathfrak{b}^2.\]
What is characteristic about this theorem\Fn{It is only a special case of the following general theorem, which is not altogether easy to prove; we keep the notation used above in (11). If \(n > r > 0\), then the product of all sums of \((r+1)\) modules with distinct indices from the sequence \(\mathfrak{b}_1\), \(\mathfrak{b}_2 \ldots \mathfrak{b}_n\) is identical with the product
\[\mathfrak{c}_1^{e_1} \mathfrak{c}_2^{e_2} \ldots \mathfrak{c}_{n-r}^{e_{n-r}},\]
where the exponents are the binomial coefficients
\[e_s = \frac{\Pi(n-1-s)}{\Pi(r-1)\Pi(n-r-s)}.\]
For \(r = 1\) this product is \(= \mathfrak{c}_1 \mathfrak{c}_2 \ldots \mathfrak{c}_{n-2} \mathfrak{c}_{n-1}\), and from this our theorem (13) above follows for \(n = 3\).} is that one and the same module is expressed as a product of factors in two essentially different ways, and that a sum of \emph{three} arbitrary modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) is turned, by multiplication by a module whose numbers are formed in a \emph{rational} way from those of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), into a product whose factors are the sums of \emph{two} of these modules at a time.~---

\NFolio{V94}{504}Finally we turn to the last way of forming modules, \emph{division}. By the \emph{quotient}
\[\frac{\mathfrak{b}}{\mathfrak{a}} \text{ or } \mathfrak{b} : \mathfrak{a}\]
of two modules, the \emph{denominator} \(\mathfrak{a}\) and the \emph{numerator} \(\mathfrak{b}\), we mean the collection \(\mathfrak{n}\) of all numbers \(\nu\) (for example, \(0\)) for which \(\mathfrak{a}\nu > \mathfrak{b}\). If \(\nu_1\), \(\nu_2\) are two such numbers, while \(\alpha\) denotes any number in \(\mathfrak{a}\), then all products \(\alpha\nu_1\), \(\alpha\nu_2\), and hence also all products \(\alpha(\nu_1 - \nu_2)\), belong to the module \(\mathfrak{b}\), so that \(\mathfrak{a}(\nu_1 - \nu_2) > \mathfrak{b}\); consequently the difference \(\nu_1 - \nu_2\) also belongs to the quotient \(\mathfrak{n}\), which is therefore a \emph{module}\Fn{If the denominator is \(\mathfrak{a} = 0\), the quotient is the collection of all numbers.}. Obviously each of the two statements
\[\mathfrak{a}\mathfrak{m} > \mathfrak{b} \text{ and } \mathfrak{m} > \frac{\mathfrak{b}}{\mathfrak{a}}\tag{14}\]
follows from the other, so the quotient \(\mathfrak{n}\) could also be defined as the greatest common divisor (the sum) of all the modules \(\mathfrak{m}\) that satisfy the condition \(\mathfrak{a}\mathfrak{m} > \mathfrak{b}\). The proofs of the following theorems are easy to find and rest on this; the theorems show a certain continuation of the dualism mentioned in \Go{en-V94-s169}{§ 169}:
\[\text{From } \mathfrak{a} > \mathfrak{a}', \mathfrak{b} > \mathfrak{b}' \text{ it follows that } \frac{\mathfrak{b}}{\mathfrak{a}'} > \frac{\mathfrak{b}'}{\mathfrak{a}}. \tag{15}\]
\[\text{In general we have } \mathfrak{a}\left(\frac{\mathfrak{b}}{\mathfrak{a}}\right) > \mathfrak{b} > \frac{\mathfrak{a}\mathfrak{b}}{\mathfrak{a}}, \tag{16}\]
but the first module is equal to the second if \(\mathfrak{a}\) is a factor of \(\mathfrak{b}\), that is, if \(\mathfrak{b} = \mathfrak{a}\mathfrak{c}\), and the second module is equal to the third if \(\mathfrak{b} = \mathfrak{c} : \mathfrak{a}\). Further, we find
\[\frac{\mathfrak{a}}{\mathfrak{z}} = \mathfrak{a}; \quad \frac{\mathfrak{c}}{\mathfrak{a}\mathfrak{b}} = \left(\frac{\mathfrak{c}}{\mathfrak{a}}\right) : \mathfrak{b}; \quad \mathfrak{b}\left(\frac{\mathfrak{a}}{\mathfrak{c}}\right) > \frac{\mathfrak{a}\mathfrak{b}}{\mathfrak{c}}\tag{17}\]
\[\frac{\mathfrak{a} - \mathfrak{b}}{\mathfrak{c}} = \frac{\mathfrak{a}}{\mathfrak{c}} - \frac{\mathfrak{b}}{\mathfrak{c}}; \quad \frac{\mathfrak{c}}{\mathfrak{a} + \mathfrak{b}} = \frac{\mathfrak{c}}{\mathfrak{a}} - \frac{\mathfrak{c}}{\mathfrak{b}}\tag{18}\]
\[\frac{\mathfrak{c}}{\mathfrak{a} - \mathfrak{b}} < \frac{\mathfrak{c}}{\mathfrak{a}} + \frac{\mathfrak{c}}{\mathfrak{b}}; \quad \frac{\mathfrak{a} + \mathfrak{b}}{\mathfrak{c}} < \frac{\mathfrak{a}}{\mathfrak{c}} + \frac{\mathfrak{b}}{\mathfrak{c}}. \tag{19}\]

In the investigations to which we must confine ourselves \emph{here}, the case that will occur most often is the special one in which \NFolio{V94}{505}the numerator and denominator of a quotient are identical. If \(\mathfrak{a}\) is any module, we put
\[\mathfrak{a}^0 = \frac{\mathfrak{a}}{\mathfrak{a}}\tag{20}\]
and call \(\mathfrak{a}^0\) the \emph{order of} \(\mathfrak{a}\); by (14), each of the two statements
\[\mathfrak{a}\mathfrak{m} > \mathfrak{a} \text{ and } \mathfrak{m} > \mathfrak{a}^0\tag{21}\]
then follows from the other. From this we get first, by (4),
\[\mathfrak{z} > \mathfrak{a}^0, \text{ hence in general } \mathfrak{b} > \mathfrak{b}\mathfrak{a}^0, \tag{22}\]
that is, every order contains all rational integers. Since, accordingly, \(\mathfrak{a} > \mathfrak{a}\mathfrak{a}^0\), and by (21) also \(\mathfrak{a}\mathfrak{a}^0 > \mathfrak{a}\), we get
\[\mathfrak{a}\mathfrak{a}^0 = \mathfrak{a}, \tag{23}\]
and from this just as easily
\[\frac{\mathfrak{a}}{\mathfrak{a}^0} = \mathfrak{a}. \tag{24}\]
From (23) it follows that \(\mathfrak{a}\mathfrak{a}^0\mathfrak{a}^0 = \mathfrak{a}\), hence, by (21), also that \(\mathfrak{a}^0\mathfrak{a}^0 > \mathfrak{a}^0\); and since (22) likewise gives \(\mathfrak{a}^0 > \mathfrak{a}^0\mathfrak{a}^0\), we have
\[\mathfrak{a}^0\mathfrak{a}^0 = \mathfrak{a}^0. \tag{25}\]
Thus the numbers of every order reproduce themselves not only under addition and subtraction but also under \emph{multiplication.}

Conversely, if a module \(\mathfrak{o}\) contains the number \(1\) and its numbers reproduce themselves under multiplication, so that
\[\mathfrak{z} > \mathfrak{o}, \quad \mathfrak{o}^2 > \mathfrak{o},\tag{26}\]
then it follows easily that \(\mathfrak{o}\) is an \emph{order}, namely
\[\mathfrak{o} = \mathfrak{o}^0;\tag{27}\]
for by the second assumption in (26) we have \(\mathfrak{o} > \mathfrak{o}^0\), and from the first, by multiplying by \(\mathfrak{o}^0\) and using (23), we also get \(\mathfrak{o}^0 > \mathfrak{o}\), which gives (27).

Now since by (22) and (25) every order \(\mathfrak{a}^0\) has the two properties (26), it follows that
\[(\mathfrak{a}^0)^0 = \mathfrak{a}^0, \tag{28}\]
and likewise we find that the least common multiple \(\mathfrak{a}^0 - \mathfrak{b}^0\) of two orders \(\mathfrak{a}^0\), \(\mathfrak{b}^0\), and their product \(\mathfrak{a}^0\mathfrak{b}^0\), which \NFolio{V94}{506}is also \(= (\mathfrak{a}^0 + \mathfrak{b}^0)^2\) and \(< \mathfrak{a}^0 + \mathfrak{b}^0\), are again orders. Obviously,
\[\mathfrak{a}\mathfrak{b} = \mathfrak{a}^0(\mathfrak{a}\mathfrak{b}) = \mathfrak{b}^0(\mathfrak{a}\mathfrak{b}) = \mathfrak{a}^0\mathfrak{b}^0(\mathfrak{a}\mathfrak{b}), \tag{29}\]
and from (14), (16), (22), (23) we likewise get
\[\frac{\mathfrak{b}}{\mathfrak{a}} = \mathfrak{a}^0\left(\frac{\mathfrak{b}}{\mathfrak{a}}\right) = \mathfrak{b}^0\left(\frac{\mathfrak{b}}{\mathfrak{a}}\right) = \mathfrak{a}^0\mathfrak{b}^0\left(\frac{\mathfrak{b}}{\mathfrak{a}}\right), \tag{30}\]
and hence
\[\mathfrak{a}^0 + \mathfrak{b}^0 > \mathfrak{a}^0\mathfrak{b}^0 > (\mathfrak{a}\mathfrak{b})^0, \quad \mathfrak{a}^0\mathfrak{b}^0 > \left(\frac{\mathfrak{b}}{\mathfrak{a}}\right)^0. \tag{31}\]

It is natural now to extend the concept of a power of a module \(\mathfrak{a}\) to the case of \emph{negative} exponents by putting
\[\mathfrak{a}^{-n} = \frac{\mathfrak{a}^0}{\mathfrak{a}^n}\tag{32}\]
when \(n > 0\). But \emph{in general} it is impossible to transfer the laws of multiplication and division of powers of numbers to powers of modules; rather, modules fall into two essentially different kinds according to how they behave with respect to their order. From (16) and (30) it follows in any case that
\[\mathfrak{a}\mathfrak{a}^{-1} > \mathfrak{a}^0, \quad \mathfrak{a}^0\mathfrak{a}^{-1} = \mathfrak{a}^{-1}, \quad \mathfrak{a}^0 > (\mathfrak{a}^{-1})^0, \quad \mathfrak{a} > (\mathfrak{a}^{-1})^{-1}; \tag{33}\]
but we will call \(\mathfrak{a}\) a \emph{proper} module
\[\text{if } \mathfrak{a}\mathfrak{a}^{-1} = \mathfrak{a}^0, \tag{34}\]
or, what is equivalent by (4), (23), and (33),
\[\text{if } \mathfrak{z} > \mathfrak{a}\mathfrak{a}^{-1}.\tag{34'}\]
This definition gives the following theorems.

V. \emph{A module \(\mathfrak{a}\) is certainly a proper module if (and only if) it is a factor of its order \(\mathfrak{a}^0\), that is, if there is a module \(\mathfrak{n}\) satisfying the condition \(\mathfrak{a}\mathfrak{n} = \mathfrak{a}^0\); and it follows that \(\mathfrak{a}^{-1} = \mathfrak{n}\mathfrak{a}^0\).}

For by (23) we have \(\mathfrak{a}(\mathfrak{n}\mathfrak{a}^0) = \mathfrak{a}^0\), so \(\mathfrak{n}\mathfrak{a}^0 > \mathfrak{a}^{-1}\), and from (33) it follows that \(\mathfrak{a}^{-1} = \mathfrak{a}^0\mathfrak{a}^{-1} = \mathfrak{n}\mathfrak{a}\mathfrak{a}^{-1} > \mathfrak{n}\mathfrak{a}^0\); therefore \(\mathfrak{a}^{-1} = \mathfrak{n}\mathfrak{a}^0\), and consequently \(\mathfrak{a}\mathfrak{a}^{-1} = \mathfrak{n}\mathfrak{a}\mathfrak{a}^0 = \mathfrak{n}\mathfrak{a} = \mathfrak{a}^0\), which was to be proved.

VI. \emph{If \(\mathfrak{a}\) is a proper module, then so is \(\mathfrak{a}^{-1}\), and we have}
\[(\mathfrak{a}^{-1})^0 = \mathfrak{a}^0, \quad (\mathfrak{a}^{-1})^{-1} = \mathfrak{a}. \tag{35}\]

For by (31) the order of a product is a divisor of the order of each factor, so it follows from (34) together \NFolio{V94}{507}with (28) that \(\mathfrak{a}^0 < (\mathfrak{a}^{-1})^0\), and from this, using (33), that \(\mathfrak{a}^0 = (\mathfrak{a}^{-1})^0\). Now since by (34) the module \(\mathfrak{a}^{-1}\) is a factor of its order \(\mathfrak{a}^0\), it follows by V that it is a proper module, and at the same time we get the second equation (35), which was to be proved.

VII. \emph{If \(\mathfrak{a}\) is a proper module and \(\mathfrak{b}\) is any module, then}
\[\frac{\mathfrak{a}\mathfrak{b}}{\mathfrak{a}} = \mathfrak{b}\mathfrak{a}^0, \quad \frac{\mathfrak{b}\mathfrak{a}^0}{\mathfrak{a}} = \mathfrak{b}\mathfrak{a}^{-1}. \tag{36}\]

These two theorems follow from one another if we replace \(\mathfrak{b}\) by \(\mathfrak{b}\mathfrak{a}^{-1}\) or by \(\mathfrak{b}\mathfrak{a}\) and use (34), (33), and (23). If we denote the left and right sides of the first equation by \(\mathfrak{p}\) and \(\mathfrak{q}\), respectively, then by (17) we always have \(\mathfrak{q} > \mathfrak{p}\). But if \(\mathfrak{a}\) is a proper module (34), then by (22) we have \(\mathfrak{p} > \mathfrak{p}\mathfrak{a}\mathfrak{a}^{-1}\), and since by (16) \(\mathfrak{p}\mathfrak{a} > \mathfrak{b}\mathfrak{a}\) and hence \(\mathfrak{p}\mathfrak{a}\mathfrak{a}^{-1} > \mathfrak{b}\mathfrak{a}\mathfrak{a}^{-1}\), it follows that \(\mathfrak{p} > \mathfrak{q}\), and thus that \(\mathfrak{p} = \mathfrak{q}\), which was to be proved.

VIII. \emph{If \(\mathfrak{a}\), \(\mathfrak{b}\) are proper modules, then so is their product \(\mathfrak{a}\mathfrak{b}\), and we have}
\[(\mathfrak{a}\mathfrak{b})^0 = \mathfrak{a}^0\mathfrak{b}^0, \quad (\mathfrak{a}\mathfrak{b})^{-1} = \mathfrak{a}^{-1}\mathfrak{b}^{-1}. \tag{37}\]

The first equation follows from the second theorem in (17) if we put \(\mathfrak{c} = \mathfrak{a}\mathfrak{b}\) and apply the first theorem in (36) twice. Further, since \(\mathfrak{a}\mathfrak{a}^{-1} = \mathfrak{a}^0\), \(\mathfrak{b}\mathfrak{b}^{-1} = \mathfrak{b}^0\), and hence \((\mathfrak{a}\mathfrak{b})(\mathfrak{a}^{-1}\mathfrak{b}^{-1}) = \mathfrak{a}^0\mathfrak{b}^0 = (\mathfrak{a}\mathfrak{b})^0\), the product \(\mathfrak{a}\mathfrak{b}\) is a factor of its order \((\mathfrak{a}\mathfrak{b})^0\), so by V it is a proper module; and at the same time, using (33), we see that \((\mathfrak{a}\mathfrak{b})^{-1} = (\mathfrak{a}\mathfrak{b})^0(\mathfrak{a}^{-1}\mathfrak{b}^{-1}) = \mathfrak{a}^0\mathfrak{b}^0\mathfrak{a}^{-1}\mathfrak{b}^{-1} = \mathfrak{a}^{-1}\mathfrak{b}^{-1}\), which was to be proved.

With these theorems it is easy to see that the multiplication and division of \emph{all} powers of a proper module, and likewise of all proper modules with the \emph{same} order, follow exactly the same rules as for products and quotients of numbers.

\Head{\SecMark{V94-s171}{§ 171}§. 171.}
We now turn to the consideration that led us to choose the name \emph{modules} for the domains of numbers studied here, although the name is already used in so many other senses. If \(\mathfrak{m}\) is an arbitrary module, \NFolio{V94}{508}we call two numbers \(\alpha\), \(\beta\) \emph{congruent modulo} \(\mathfrak{m}\) if their difference \(\alpha-\beta\) is contained in \(\mathfrak{m}\), and we express this by the \emph{congruence}
\[\alpha\equiv\beta\Mod{\mathfrak{m}}, \tag{1}\]
in which the two numbers \(\alpha\), \(\beta\), each of which is also called a \emph{residue} of the other, can obviously always be interchanged. On the other hand, we call the numbers \(\alpha\), \(\beta\), \(\gamma \ldots\) \emph{incongruent modulo} \(\mathfrak{m}\) if none of them is congruent to any of the others\Fn{The concept of congruence first introduced by Gauss is obviously a special case of the one above. For if \(a\), \(b\), \(m\) are rational integers, the congruence \(a\equiv b\Mod{m}\) is equivalent to the congruence of the numbers \(a\), \(b\) modulo the module \([m]=m[1]\); and if \(\alpha\), \(\beta\), \(\mu\) are integers of the field \(J\) (\Go{en-V94-s159}{§ 159}), the congruence \(\alpha\equiv\beta\Mod{\mu}\) is equivalent to the congruence of the numbers \(\alpha\), \(\beta\) modulo the module \([\mu, \mu i]=\mu[1, i]\).}. From the concept of a module and from the earlier theorems it follows that we may add and subtract as many such congruences as we like, provided they refer to one and the same module \(\mathfrak{m}\), just as we do with equations; we may also multiply both sides of such a congruence by the same rational integer or, more generally, by any number contained in the \emph{order} \(\mathfrak{m}^0\) of the module \(\mathfrak{m}\). If two numbers are congruent with respect to a module \(\mathfrak{m}\), they are also congruent with respect to every divisor of \(\mathfrak{m}\); and if a congruence holds with respect to several modules, it also holds with respect to their least common multiple.

It is also clear that every number is congruent to itself, and that two numbers \(\alpha\), \(\beta\) congruent to a third number \(\gamma\) are congruent to each other; for if \(\alpha-\gamma\), \(\beta-\gamma\) are numbers of the module \(\mathfrak{m}\), their difference \(\alpha-\beta\) is also contained in \(\mathfrak{m}\). This is what makes it possible to divide \emph{all} numbers into \emph{number classes} with respect to a module \(\mathfrak{m}\), putting any two numbers in the same class or in different classes according as they are congruent or incongruent. If \(\alpha\) is a fixed number and \(\mu\) runs through all the numbers of the module \(\mathfrak{m}\), the numbers \(\alpha+\mu\) form such a class, which we will denote by \(\alpha+\mathfrak{m}\) or \(\mathfrak{m}+\alpha\), and we can take \(\alpha\) or any other of these numbers as a \emph{representative} or a \emph{residue of the class}. The equation \(\mathfrak{m}+\alpha=\mathfrak{m}+\beta\) is then equivalent to congruence (1); if \NFolio{V94}{509}it does \emph{not} hold, the classes \(\alpha+\mathfrak{m}\), \(\beta+\mathfrak{m}\) are distinct and have not a single number in common. Obviously the module \(\mathfrak{m}\) itself forms the class represented by the number \(0\).

The following considerations rest on this concept. If \(\mathfrak{a}\) is a \emph{divisor} of \(\mathfrak{m}\) and \(\alpha'\) is a fixed number in \(\mathfrak{a}\), then all the numbers of the class \(\alpha'+\mathfrak{m}\) are also contained in \(\mathfrak{a}\), and consequently the module \(\mathfrak{a}\) \emph{consists} of a finite or infinite number of distinct classes \(\alpha'+\mathfrak{m}\), no two of which have a number in common. If, further, \(\varrho\) is an arbitrary number, the class \(\varrho+\mathfrak{a}\) with respect to the module \(\mathfrak{a}\) consists in turn of all the corresponding number classes \((\varrho+\alpha')+\mathfrak{m}\), which are likewise distinct.

More generally, let \(\mathfrak{a}\), \(\mathfrak{b}\) be any two modules, let their least common multiple \(\mathfrak{a}-\mathfrak{b}\) be denoted for short by \(\mathfrak{m}\), and let \(\alpha'\) be a fixed number in \(\mathfrak{a}\). Then all the numbers \(\alpha\) in \(\mathfrak{a}\) that are \(\equiv\alpha'\Mod{\mathfrak{b}}\) form the class \(\alpha'+\mathfrak{m}\) with respect to \(\mathfrak{m}\) represented by \(\alpha'\); for since \(\alpha-\alpha'\) is contained in both \(\mathfrak{a}\) and \(\mathfrak{b}\), we have \(\alpha=\alpha'+\mu\), where \(\mu\) is a number of the module \(\mathfrak{m}\). Conversely, if \(\mu\) is contained in \(\mathfrak{m}\), and hence also in \(\mathfrak{a}\) and in \(\mathfrak{b}\), then the sum \(\alpha=\alpha'+\mu\) is contained in \(\mathfrak{a}\) and is also \(\equiv\alpha'\Mod{\mathfrak{b}}\). If, then, we choose a particular residue \(\alpha'\) from each of the distinct classes \(\alpha'+\mathfrak{m}\) that make up \(\mathfrak{a}\), the system of all these numbers \(\alpha'\) in \(\mathfrak{a}\) obviously has the characteristic property that any number \(\alpha\) in \(\mathfrak{a}\) is congruent to one, and only one, number \(\alpha'\) with respect to the module \(\mathfrak{b}\). We therefore call such a system of numbers \(\alpha'\) a \emph{system of representatives} or a \emph{system of residues of} \(\mathfrak{a}\) \emph{modulo} \(\mathfrak{b}\). If the \emph{number} of these numbers \(\alpha'\) in \(\mathfrak{a}\) that are incongruent modulo \(\mathfrak{b}\) is \emph{finite}, we will denote it by the symbol
\[(\mathfrak{a}, \mathfrak{b})\]
\Fn{I first used this symbol in \Go{en-V71-s169}{§ 169} of the second edition. If the modules \(\mathfrak{a}\), \(\mathfrak{b}\) should also be fields, which will never occur in our investigations, the meaning now assigned to the symbol \((\mathfrak{a}, \mathfrak{b})\) would have to be carefully distinguished from the one in \Go{en-V94-s164}{§ 164}.}, and this is also the number of classes \(\alpha'+\mathfrak{m}\) that make up \(\mathfrak{a}\). If it is \emph{infinite}, however, it is convenient to take the symbol \((\mathfrak{a}, \mathfrak{b})\) to mean the number \emph{zero}, because \NFolio{V94}{510}most theorems then remain valid in general\Fn{Cf., for example, the theorems in the following \Go{en-V94-s172}{§ 172}.}. If \((\mathfrak{a}, \mathfrak{b})=1\), so that all the numbers \(\alpha\) of the module \(\mathfrak{a}\) are congruent to one another and hence all satisfy \(\alpha\equiv 0\Mod{\mathfrak{b}}\), then \(\mathfrak{a}\) is \emph{divisible} by \(\mathfrak{b}\); and conversely this divisibility implies \((\mathfrak{a}, \mathfrak{b})=1\).

It is immediately clear from the above that the same numbers \(\alpha'\) also form a system of residues of \(\mathfrak{a}\) modulo \(\mathfrak{m}\), and consequently in every case
\[(\mathfrak{a}, \mathfrak{b})=(\mathfrak{a}, \mathfrak{a}-\mathfrak{b}). \tag{2}\]

But the same numbers \(\alpha'\) also form a system of residues of \(\mathfrak{a}+\mathfrak{b}\) modulo \(\mathfrak{b}\), that is, \(\mathfrak{a}+\mathfrak{b}\) consists of all the classes \(\alpha'+\mathfrak{b}\), and consequently
\[(\mathfrak{a}, \mathfrak{b})=(\mathfrak{a}+\mathfrak{b}, \mathfrak{b}); \tag{3}\]
for the numbers \(\alpha'\) are also contained in \(\mathfrak{a}+\mathfrak{b}\) and are incongruent modulo \(\mathfrak{b}\), and every number \(\alpha+\beta\) contained in \(\mathfrak{a}+\mathfrak{b}\) is \(\equiv\alpha\Mod{\mathfrak{b}}\), and so is also congruent to one of the numbers \(\alpha'\), which was to be proved.

In the same way it follows that if \(\eta\) is a \emph{nonzero number}, the products \(\eta\alpha'\) form a system of residues of \(\mathfrak{a}\eta\) modulo \(\mathfrak{b}\eta\), and consequently
\[(\mathfrak{a}\eta, \mathfrak{b}\eta)=(\mathfrak{a}, \mathfrak{b}). \tag{4}\]

If, further, \(\mathfrak{a}\) is a \emph{divisor} of \(\mathfrak{b}\) and \(\mathfrak{b}\) a \emph{divisor} of \(\mathfrak{c}\), so that \((\mathfrak{b}, \mathfrak{a})=(\mathfrak{c}, \mathfrak{b})=1\), then, as \(\alpha'\) runs through a system of residues of \(\mathfrak{a}\) modulo \(\mathfrak{b}\) and \(\beta'\) through a system of residues of \(\mathfrak{b}\) modulo \(\mathfrak{c}\), all the sums \(\alpha'+\beta'\) form a system of residues of \(\mathfrak{a}\) modulo \(\mathfrak{c}\), and consequently
\[(\mathfrak{a}, \mathfrak{c})=(\mathfrak{a}, \mathfrak{b})(\mathfrak{b}, \mathfrak{c}), \text{ if } \mathfrak{a}<\mathfrak{b}<\mathfrak{c}. \tag{5}\]
For \(\mathfrak{a}\) consists of all the classes \(\alpha'+\mathfrak{b}\), and each of these classes in turn consists of the classes \((\alpha'+\beta')+\mathfrak{c}\) corresponding to all the \(\beta'\), so that \(\mathfrak{a}\) consists of all the classes \((\alpha'+\beta')+\mathfrak{c}\) as \(\alpha'\) and \(\beta'\) run through all their values.

To these theorems, which can be combined to derive many others\Fn{From any three modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) there arises, as mentioned in the note on p. 499, a group of 28 modules \(\mathfrak{m}\), \(\mathfrak{n} \ldots\); all the numbers of classes \((\mathfrak{m}, \mathfrak{n})\) can be determined from seven of them. If we denote these by \(a\), \(b\), \(c\), \(a_1\), \(b_1\), \(c_1\) and \(d\), then, for example, we have
\[\begin{aligned} &(\mathfrak{b}, \mathfrak{c})=bc_1d, (\mathfrak{c}, \mathfrak{a})=ca_1d, (\mathfrak{a}, \mathfrak{b})=ab_1d, \\ &(\mathfrak{c}, \mathfrak{b})=cb_1d, (\mathfrak{a}, \mathfrak{c})=ac_1d, (\mathfrak{b}, \mathfrak{a})=ba_1d. \end{aligned}\]
From this follows the theorem already stated in the second edition of this work (p. 490),
\[(\mathfrak{b}, \mathfrak{c})(\mathfrak{c}, \mathfrak{a})(\mathfrak{a}, \mathfrak{b})=(\mathfrak{c}, \mathfrak{b})(\mathfrak{a}, \mathfrak{c})(\mathfrak{b}, \mathfrak{a}),\]
which, however, can also easily be proved by a shorter route.}, we add the following.

\NFolio{V94}{511}I. \emph{If \(\mathfrak{a}\), \(\mathfrak{b}\) are any two modules, every number \(\alpha\) contained in \(\mathfrak{a}\) satisfies the congruence}
\[(\mathfrak{a}, \mathfrak{b})\alpha\equiv 0\Mod{\mathfrak{a}-\mathfrak{b}}, \tag{6}\]
\emph{so that \((\mathfrak{a}, \mathfrak{b})\mathfrak{a}>\mathfrak{a}-\mathfrak{b}\).}

This is immediately clear if \((\mathfrak{a}, \mathfrak{b})=0\). But if \((\mathfrak{a}, \mathfrak{b})=n>0\), and \(\alpha'\) runs through a system of residues of \(\mathfrak{a}\) modulo \(\mathfrak{a}-\mathfrak{b}\) while \(\alpha\) is a fixed number in \(\mathfrak{a}\), then the \(n\) numbers \(\alpha+\alpha'\), since they are contained in \(\mathfrak{a}\) and are incongruent modulo \(\mathfrak{a}-\mathfrak{b}\), likewise form such a system of residues. Each of these numbers \(\alpha+\alpha'\) is therefore congruent to one of the numbers \(\alpha'\), and conversely each of the latter to one of the former; hence the sum \(\sigma\) of the numbers \(\alpha'\) is also congruent to the sum \(n\alpha+\sigma\), and (6) follows, which was to be proved.

II. \emph{If \(\mathfrak{c}>\mathfrak{a}\) and \((\mathfrak{a}, \mathfrak{c})>0\), there are only finitely many modules \(\mathfrak{b}\) that are \(>\mathfrak{a}\) and at the same time \(<\mathfrak{c}\)}\Fn{It is easy to prove that the converse of this theorem is also true, for example by considering all modules of the form \(\mathfrak{c}\), \(\mathfrak{c}+[\alpha]\), \(\mathfrak{c}+[2\alpha]\), \(\mathfrak{c}+[3\alpha] \ldots\), where \(\alpha\) is any number in \(\mathfrak{a}\). We can also start from the concept of an \emph{immediate} or \emph{nearest} divisor of \(\mathfrak{c}\); this is what we will call a proper divisor \(\mathfrak{b}\) of \(\mathfrak{c}\) if there is no module besides \(\mathfrak{b}\) and \(\mathfrak{c}\) that is \(>\mathfrak{b}\) and at the same time \(<\mathfrak{c}\). The necessary and sufficient condition for this is that \((\mathfrak{b}, \mathfrak{c})\) be a \emph{prime number}. Compare this with the discussion in the following \Go{en-V94-s172}{§ 172}.}.

For every such module \(\mathfrak{b}\) must consist of certain number classes \(\beta'+\mathfrak{c}\) contained in \(\mathfrak{a}\), always including \(\mathfrak{c}\) itself; and since the number \(m\) of all the classes \(\alpha'+\mathfrak{c}\) contained in \(\mathfrak{a}\) is finite, namely \(=(\mathfrak{a}, \mathfrak{c})\), the number of modules \(\mathfrak{b}\) can be at most \(2^{m-1}\), which was to be proved.

We close this discussion by generalizing two theorems proved in § 25 and § 11.

III. \emph{If \(\varrho\), \(\sigma\) are given numbers and \(\mathfrak{a}\), \(\mathfrak{b}\) are any two modules, the two simultaneous congruences}
\[\omega\equiv\varrho\Mod{\mathfrak{a}}, \quad \omega\equiv\sigma\Mod{\mathfrak{b}}\tag{7}\]
\NFolio{V94}{512}\emph{have common roots \(\omega\) if and only if}
\[\varrho\equiv\sigma\Mod{\mathfrak{a}+\mathfrak{b}},\tag{8}\]
\emph{and all these roots, that is, all the numbers \(\omega\) common to the two classes \(\mathfrak{a}+\varrho\), \(\mathfrak{b}+\sigma\), form a definite class with respect to the module \(\mathfrak{a}-\mathfrak{b}\).}

Indeed, if a number \(\omega\) satisfies congruences (7), then the numbers \(\omega-\varrho\), \(\omega-\sigma\), and hence also their difference, are contained in \(\mathfrak{a}+\mathfrak{b}\), that is, condition (8) is satisfied. Conversely, if this is the case, then by the definition of \(\mathfrak{a}+\mathfrak{b}\) there is a number \(\alpha\) in \(\mathfrak{a}\) and a number \(\beta\) in \(\mathfrak{b}\) with sum \(\alpha+\beta=\varrho-\sigma\), and then the number \(\omega=\varrho-\alpha=\sigma+\beta\) satisfies congruences (7). If, further, \(\omega'\) satisfies the same congruences (7), then \(\omega'-\omega\) is contained in \(\mathfrak{a}\) and \(\mathfrak{b}\), and hence in \(\mathfrak{a}-\mathfrak{b}\), so that \(\omega'\equiv\omega\Mod{\mathfrak{a}-\mathfrak{b}}\); and conversely it is clear that every number \(\omega'\) of the class \(\omega+(\mathfrak{a}-\mathfrak{b})\) also satisfies congruences (7), which was to be proved\Fn{It is harder to decide whether or not three or more given number classes \(\mathfrak{a}+\varrho\), \(\mathfrak{b}+\sigma\), \(\mathfrak{c}+\tau \ldots\) have numbers in common. If they do, we can call these classes \emph{compatible}, and it is clear that their intersection, that is, the collection of all the numbers common to them, is a class with respect to the module \(\mathfrak{a}-\mathfrak{b}-\mathfrak{c} \ldots\).}.

IV. \emph{If \((\mathfrak{a}, \mathfrak{m})>0\) and \(\mathfrak{a}-\mathfrak{m}\) is divisible by each of the \(r\) modules \(\mathfrak{n}\), then the number of all those numbers \(\alpha\) in \(\mathfrak{a}\), incongruent to one another modulo \(\mathfrak{m}\), that are contained in none of the modules \(\mathfrak{n}\) is equal to the difference of sums}
\[\sum(\mathfrak{n}', \mathfrak{m})-\sum(\mathfrak{n}'', \mathfrak{m}), \tag{9}\]
\emph{where for \(\mathfrak{n}'\) we take the module \(\mathfrak{a}\) and every least common multiple formed from \(\mathfrak{a}\) and an even number of the modules \(\mathfrak{n}\), and for \(\mathfrak{n}''\) every one formed from \(\mathfrak{a}\) and an odd number of them.}

For if \(\omega\) is any number in \(\mathfrak{a}\), then by the above the class \((\mathfrak{a}-\mathfrak{m})+\omega\) is the collection of all the numbers in \(\mathfrak{a}\) that are \(\equiv\omega\Mod{\mathfrak{m}}\), and \(\mathfrak{a}\) consists of \((\mathfrak{a}, \mathfrak{m})\) such classes. Now if \(\mathfrak{a}-\mathfrak{m}>\mathfrak{n}\) and \(\omega\) is contained in \(\mathfrak{n}\), and hence also in \(\mathfrak{a}-\mathfrak{n}\), the same holds for all the numbers of the class \((\mathfrak{a}-\mathfrak{m})+\omega\); and since \(\mathfrak{a}-\mathfrak{n}\) consists of \((\mathfrak{a}-\mathfrak{n}, \mathfrak{m})\) such classes, \((\mathfrak{a}, \mathfrak{m})-(\mathfrak{a}-\mathfrak{n}, \mathfrak{m})\) is the number of numbers in \(\mathfrak{a}\) incongruent modulo \(\mathfrak{m}\) that are not contained in \(\mathfrak{n}\). Thus our theorem holds for the case \(r=1\), since then there is only \NFolio{V94}{513}one module \(\mathfrak{n}'=\mathfrak{a}\) and only one module \(\mathfrak{n}''=\mathfrak{a}-\mathfrak{n}\). If we assume that it has been proved in general for a given number \(r\) of modules \(\mathfrak{n}\) and that the module \(\mathfrak{p}\) also divides \(\mathfrak{a}-\mathfrak{m}\), we can also replace \(\mathfrak{a}\) by \(\mathfrak{a}-\mathfrak{p}\), since \((\mathfrak{a}-\mathfrak{p}, \mathfrak{m})>0\) and since \((\mathfrak{a}-\mathfrak{p})-\mathfrak{m}=\mathfrak{a}-\mathfrak{m}\), so that this module is divisible by every module \(\mathfrak{n}\). Thus by (9) the difference
\[\sum(\mathfrak{n}'-\mathfrak{p}, \mathfrak{m})-\sum(\mathfrak{n}''-\mathfrak{p}, \mathfrak{m})\]
is the number of those numbers, denoted in the theorem by \(\alpha\), that are contained in \(\mathfrak{p}\); subtracting it from the total number of numbers \(\alpha\) given in (9), we get the difference
\[\{\sum(\mathfrak{n}', \mathfrak{m})+\sum(\mathfrak{n}''-\mathfrak{p}, \mathfrak{m})\}-\{\sum(\mathfrak{n}'', \mathfrak{m})+\sum(\mathfrak{n}'-\mathfrak{p}, \mathfrak{m})\}\]
as the number of all the numbers \(\alpha\) not contained in \(\mathfrak{p}\), that is, of all the numbers in \(\mathfrak{a}\) incongruent modulo \(\mathfrak{m}\) that are contained in none of the \((r+1)\) modules \(\mathfrak{n}\), \(\mathfrak{p}\). Comparing this expression with (9), we see that our theorem holds for the next number \((r+1)\) as well, and hence in general, which was to be proved.

Instead of using complete induction (as in § 11), we can also prove our theorem directly as follows. We begin by noting that the number of modules \(\mathfrak{n}'\) is always equal to the number of modules \(\mathfrak{n}''\), namely \(=2^{r-1}\); for if we single out a particular module \(\mathfrak{n}\) and denote by \(\mathfrak{o}'\), \(\mathfrak{o}''\) those \(\mathfrak{n}'\), \(\mathfrak{n}''\), respectively, in whose formation \(\mathfrak{n}\) plays no part, then the system of modules \(\mathfrak{n}'\) consists of the modules \(\mathfrak{o}'\), \(\mathfrak{o}''-\mathfrak{n}\), and likewise the system of modules \(\mathfrak{n}''\) consists of the modules \(\mathfrak{o}'-\mathfrak{n}\), \(\mathfrak{o}''\), which proves our assertion\Fn{If \(\mathfrak{n}\) divides \(\mathfrak{a}\), so that \(\mathfrak{o}'-\mathfrak{n}=\mathfrak{o}'\), \(\mathfrak{o}''-\mathfrak{n}=\mathfrak{o}''\), then the system of modules \(\mathfrak{n}'\) coincides with that of the modules \(\mathfrak{n}''\), and consequently the difference in (9) vanishes. This agrees with the fact that in this case there is, of course, no number \(\alpha\) at all. But conversely we must not infer from the latter fact that at least one of the modules \(\mathfrak{n}\) divides \(\mathfrak{a}\) (cf. \Go{en-V94-s178}{§ 178}, IX).}. If we now let \(\omega\) run through a system of residues of \(\mathfrak{a}\) modulo \(\mathfrak{m}\) and denote by \(\omega'\), \(\omega''\) the respective numbers of modules \(\mathfrak{n}'\), \(\mathfrak{n}''\) to which \(\omega\) belongs, then obviously \(\sum\omega'=\sum(\mathfrak{n}', \mathfrak{m})\), \(\sum\omega''=\sum(\mathfrak{n}'', \mathfrak{m})\), so the difference given in (9) is \(=\sum(\omega'-\omega'')\). Now since the number of numbers \(\alpha\) is obviously \(=\sum(\alpha'-\alpha'')\), because \(\alpha'=1\), \(\alpha''=0\), our theorem will be proved if we show that for every other number \(\omega\) we have \(\omega'-\omega''=0\) for the difference, and hence \(\omega'=\omega''\) \NFolio{V94}{514}(cf. § 138). If we denote by \(\mathfrak{p}\) those \(s\) modules \(\mathfrak{n}\) to which \(\omega\) belongs, and by \(\mathfrak{p}'\), \(\mathfrak{p}''\) those modules \(\mathfrak{n}'\), \(\mathfrak{n}''\), respectively, that are formed from \(\mathfrak{a}\) and only these modules \(\mathfrak{p}\), then \(\omega\) belongs to all these modules \(\mathfrak{p}'\), \(\mathfrak{p}''\) and to no other module \(\mathfrak{n}'\), \(\mathfrak{n}''\), and from this, by the remark above, it follows that \(\omega'=\omega''=2^{s-1}\), which was to be proved.

\Head{\SecMark{V94-s172}{§ 172}§. 172.}
From these general theorems on the relations between \emph{arbitrary} modules we now turn to the particular phenomena that occur when some or all of these modules are \emph{finite} (\Go{en-V94-s168}{§ 168}). Since every finite module is either \emph{one-term} or (by (5) in \Go{en-V94-s169}{§ 169}) a sum of several one-term modules, we start from the following theorem:

I. \emph{Every multiple \(\mathfrak{m}\) of a one-term module \(\mathfrak{n}\) is also a one-term module, and in fact}
\[\mathfrak{m}=(\mathfrak{n}, \mathfrak{m})\mathfrak{n}. \tag{1}\]

To prove this, we set \(\mathfrak{z}=[1]\), \(\mathfrak{n}=\mathfrak{z}\omega\) and note that every number in \(\mathfrak{m}\), and thus also in \(\mathfrak{n}\), is a product \(x\omega\), where \(x\) is a number in \(\mathfrak{z}\), and that the collection \(\mathfrak{x}\) of all these numbers \(x\) that multiplication by \(\omega\) turns into numbers of the module \(\mathfrak{m}\) is obviously a module divisible by \(\mathfrak{z}\); at the same time \(\mathfrak{m}=\mathfrak{x}\omega\). Let us first exclude the case \(\mathfrak{x}=0\) and denote by \(a\) the \emph{least positive} number in \(\mathfrak{x}\). It then follows easily that \(\mathfrak{x}=a\mathfrak{z}\), and hence \(\mathfrak{m}=a\mathfrak{n}\); for if \(z\) is any number in \(\mathfrak{z}\), then \(az\) is contained in \(\mathfrak{x}\), so \(a\mathfrak{z}>\mathfrak{x}\). Conversely, every number \(x\) contained in \(\mathfrak{x}\) can be written (by § 4 or § 17) in the form \(x=az+y\)\Fn{This is the foundation of all number theory.}, where \(y\) is one of the \(a\) numbers \(0\), \(1\), \(2 \ldots (a-1)\), and since \(y=x-az\) is contained in \(\mathfrak{x}\), we must have \(y=0\), \(x=az\), \(\mathfrak{x}>a\mathfrak{z}\), and thus indeed \(\mathfrak{x}=a\mathfrak{z}\)\Fn{Obviously this itself is only a special case of our theorem.}. Since, further, any two numbers \(z_1\omega\), \(z_2\omega\) of the module \(\mathfrak{n}\) are congruent modulo \(\mathfrak{m}\) if and only if their difference \((z_1-z_2)\omega\) is contained in \(\mathfrak{m}\), and hence the difference \(z_1-z_2\) in \(\mathfrak{x}=a\mathfrak{z}\), the \(a\) numbers
\[0, \omega, 2\omega \ldots (a-1)\omega\tag{2}\]
\NFolio{V94}{515}form a \emph{system of residues} of \(\mathfrak{n}\) modulo \(\mathfrak{m}\); hence
\[a=(\mathfrak{n}, \mathfrak{m}), \tag{3}\]
and since, as we saw above, \(\mathfrak{m}=\mathfrak{x}\omega=a\mathfrak{n}\), our theorem (1) follows. Obviously it also holds in the case excluded up to now, where \(\mathfrak{x}=0\); for then \(\mathfrak{m}=\mathfrak{x}\omega=0\), and since any two distinct rational integers \(z_1\), \(z_2\) give two numbers \(z_1\omega\), \(z_2\omega\) of the module \(\mathfrak{n}\) that are incongruent modulo \(\mathfrak{m}\), we also have (by \Go{en-V94-s171}{§ 171}) \((\mathfrak{n}, \mathfrak{m})=0\), which was to be proved.

To show how useful this theorem can be even in the first elements of number theory, we begin by deriving the following theorem from it:

II. \emph{Every finite module \(\mathfrak{c}\) consisting entirely of rational numbers can be represented as a one-term module.}

For if a basis of \(\mathfrak{c}\) consists of \(m\) integral or fractional rational numbers \(c_1\), \(c_2 \ldots c_m\) that do not all vanish\Fn{In the opposite case, obviously \(\mathfrak{c}=0=[0]\).}, then, as is well known, we can always choose a natural number \(b\) so that the \(m\) products \(bc_1\), \(bc_2 \ldots bc_m\) become \emph{integers}. Since these form a basis of the nonzero module \(b\mathfrak{c}\), the latter is divisible by the one-term module \(\mathfrak{z}\), so \(b\mathfrak{c}=a\mathfrak{z}=[a]\), where \(a\) is a natural number; if we now set \(a=bc\), then \(c\) is a positive rational number and we get \(\mathfrak{c}=[c]\), which was to be proved.

By the meaning of our symbols, the equation just proved,
\[[c_1, c_2 \ldots c_m]=[c],\tag{4}\]
says first that there are \(m\) rational \emph{integers} \(q_1\), \(q_2 \ldots q_m\) satisfying the condition
\[c_1q_1+c_2q_2+\cdots+c_mq_m=c,\tag{5}\]
and second that
\[c_1=cp_1, c_2=cp_2 \ldots c_m=cp_m, \tag{6}\]
and hence
\[p_1q_1+p_2q_2+\cdots+p_mq_m=1,\tag{7}\]
where \(p_1\), \(p_2 \ldots p_m\) are also rational \emph{integers}. Since the module \([c]\) is the greatest common divisor of the \(m\) modules \([c_r]\), we also call the \emph{number \(c\)} the \emph{greatest common} \NFolio{V94}{516}\emph{divisor of the \(m\) numbers \(c_r\)}, and obviously the ordinary meaning of this term (§§ 6 and 24) is included here as a special case. Indeed, it is convenient to extend this way of speaking even to the case excluded above, in which the \(m\) numbers \(c_r\) all vanish, and to take their greatest common divisor to be the number \(c=0\), so that equation (4) still holds.~---

Since for any modules \(\mathfrak{a}\), \(\mathfrak{n}\) we always have \((\mathfrak{n},\penalty300  \mathfrak{a})=(\mathfrak{n},\penalty300  \mathfrak{a}-\mathfrak{n})=(\mathfrak{a}+\mathfrak{n},\penalty300  \mathfrak{a})\) (\Go{en-V94-s171}{§ 171}), we can also state the theorem contained in (1) as follows:

III. \emph{If \(\mathfrak{n}\) is a one-term module and \(\mathfrak{a}\) is an arbitrary module, then}
\[\mathfrak{a}-\mathfrak{n}=(\mathfrak{n}, \mathfrak{a})\mathfrak{n}=(\mathfrak{a}+\mathfrak{n}, \mathfrak{a})\mathfrak{n}. \tag{8}\]

This serves to prove the following theorem:

IV. \emph{If the last of the three modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{n}\) is a one-term module \(=[\omega]\), we can choose a one-term module \(\mathfrak{n}'=[\alpha']\) so that}
\[\mathfrak{a}-(\mathfrak{b}+\mathfrak{n})=(\mathfrak{a}-\mathfrak{b})+\mathfrak{n}'\tag{9}\]
\emph{holds.}

This can indeed always be done as follows. If, for short, we set
\[(\mathfrak{n}, \mathfrak{a}+\mathfrak{b})=(\mathfrak{a}+\mathfrak{b}+\mathfrak{n}, \mathfrak{a}+\mathfrak{b})=a, \tag{10}\]
then by (8)
\[(\mathfrak{a}+\mathfrak{b})-\mathfrak{n}=a\mathfrak{n}=[a\omega]. \tag{11}\]
Now since \(a\omega\) is contained in \(\mathfrak{a}+\mathfrak{b}\), we can choose a number \(\alpha'\) in \(\mathfrak{a}\) and a number \(\beta'\) in \(\mathfrak{b}\) so that
\[a\omega=\alpha'-\beta', \text{ hence } \alpha'=\beta'+a\omega,\tag{12}\]
and we will prove that the one-term module \(\mathfrak{n}'=[\alpha']\) satisfies equation (9). For this, we denote its left and right sides by \(\mathfrak{p}\), \(\mathfrak{q}\), respectively, and we have to show that \(\mathfrak{p}\) is divisible by \(\mathfrak{q}\) and \(\mathfrak{q}\) by \(\mathfrak{p}\). The first follows from the fact that every number contained in \(\mathfrak{p}\) is of the form \(\alpha=\beta+\nu\), where \(\alpha\), \(\beta\), \(\nu\) are numbers of the modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{n}\), respectively. For it follows first of all that the number \(\alpha-\beta=\nu\) is contained in \((\mathfrak{a}+\mathfrak{b})-\mathfrak{n}\), so by (11) and (12) it is also \(=x(\alpha'-\beta')\), where \(x\) is a rational integer, and consequently the number \(\mu=\alpha-x\alpha'=\beta-x\beta'\) is contained in \(\mathfrak{a}-\mathfrak{b}\). Thus every number \(\alpha=\mu+x\alpha'\) contained in \(\mathfrak{p}\) is also contained in \(\mathfrak{q}\), so that \(\mathfrak{p}\) really is \emph{divisible by} \(\mathfrak{q}\). Conversely, it is \NFolio{V94}{517}clear that \(\mathfrak{a}-\mathfrak{b}\) is divisible by each of the two modules \(\mathfrak{a}\) and \(\mathfrak{b}+\mathfrak{n}\), and hence also by \(\mathfrak{p}\), and since by (12) the same holds for the module \(\mathfrak{n}'=[\alpha']\), the greatest common divisor of \(\mathfrak{a}-\mathfrak{b}\) and \(\mathfrak{n}'\), that is, \(\mathfrak{q}\), must also be \emph{divisible by} \(\mathfrak{p}\). Thus \(\mathfrak{p}=\mathfrak{q}\), which was to be proved. This gives the following theorem:

V. \emph{Every multiple of an \(n\)-term module is an \(n\)-term module.}

For one-term modules this follows from (1) or (8). Further, if \(n>1\), every \(n\)-term module can be written as \(\mathfrak{o}=\mathfrak{b}+\mathfrak{n}\), where \(\mathfrak{n}\) is one-term and \(\mathfrak{b}\) is \((n-1)\)-term; and since we may assume that the theorem has already been proved for every multiple \(\mathfrak{a}-\mathfrak{b}\) of \(\mathfrak{b}\), it follows from (9) that it holds also for every multiple \(\mathfrak{a}-\mathfrak{o}\) of \(\mathfrak{o}\), and hence in general, which was to be proved.

But when an arbitrary \(n\)-term module
\[\mathfrak{o}=[\omega_1, \omega_2 \ldots \omega_n]\tag{13}\]
is given, it is important to construct the basis of the multiple \(\mathfrak{a}-\mathfrak{o}\) explicitly by the rules in (10) and (12). For this purpose, if \(r\) is any number in the sequence \(1\), \(2 \ldots n\), we set
\[\mathfrak{o}_r=[\omega_1, \omega_2 \ldots \omega_r] \tag{14}\]
and apply theorem (9) to the case \(\mathfrak{b}=\mathfrak{o}_{r-1}\), \(\omega=\omega_r\), which gives \(\mathfrak{n}=[\omega_r]\), \(\mathfrak{b}+\mathfrak{n}=\mathfrak{o}_r\); if we also denote the basis \(\alpha'\) of the module \(\mathfrak{n}'\) by \(\alpha_r\), we get
\[\mathfrak{a}-\mathfrak{o}_r=(\mathfrak{a}-\mathfrak{o}_{r-1})+[\alpha_r],\]
and since we are to set \(\mathfrak{o}_n=\mathfrak{o}\), \(\mathfrak{o}_0=0\), it follows that
\[\mathfrak{a}-\mathfrak{o}=\sum[\alpha_r]=[\alpha_1, \alpha_2 \ldots \alpha_n]. \tag{15}\]
To determine the numbers \(\alpha_r\), we set, by (10),
\[(\mathfrak{a}+\mathfrak{o}_r, \mathfrak{a}+\mathfrak{o}_{r-1})=a_r^{(r)}; \tag{16}\]
then since \(\beta'\) is contained in \(\mathfrak{b}\), that is, in \(\mathfrak{o}_{r-1}\), (12) gives the representation
\[\alpha_r=a_1^{(r)}\omega_1+a_2^{(r)}\omega_2+\cdots+a_{r-1}^{(r)}\omega_{r-1}+a_r^{(r)}\omega_r, \tag{17}\]
where all the coefficients \(a_s^{(r)}\) are rational integers and \(a_s^{(r)}=0\) when \(s>r\). If we multiply the \(n\) equations (16) together and recall that \(\mathfrak{a}+\mathfrak{o}_r\) is a divisor of \NFolio{V94}{518}\(\mathfrak{a}+\mathfrak{o}_{r-1}\), we get, by the theorems (5), (3), (2) in \Go{en-V94-s171}{§ 171}, the important relation
\[(\mathfrak{a}+\mathfrak{o}, \mathfrak{a})=(\mathfrak{o}, \mathfrak{a})=(\mathfrak{o}, \mathfrak{a}-\mathfrak{o})=a_1'a_2'' \ldots a_n^{(n)}, \tag{18}\]
where the product on the right is also the \emph{determinant} of the \(n^2\) coefficients \(a_s^{(r)}\). This number \((\mathfrak{o}, \mathfrak{a})\) is nonzero if none of the \(n\) numbers \(a_r^{(r)}\) in (16) vanishes, and it then gives the number of numbers \(\omega'\) in \(\mathfrak{o}\) that are incongruent modulo \(\mathfrak{a}\). If we recall the meaning of the system of residues (2) above and let \(x_1\), \(x_2 \ldots x_n\) run through all integers satisfying the conditions
\[0\leqq x_r<a_r^{(r)},\tag{19}\]
it follows easily from the theorems of the preceding section just cited that the corresponding numbers
\[\omega'=x_1\omega_1+x_2\omega_2+\cdots+x_n\omega_n\tag{20}\]
form a \emph{system of residues of} \(\mathfrak{o}\) \emph{modulo} \(\mathfrak{a}\)\Fn{Cf. the example in \Go{en-V94-s159}{§ 159}, pp. 445 to 447.}.~---

The reduction of a many-term basis to a one-term basis in (4) is only a special case of a very important general theorem in which the concept of a finite module is joined to that of an \emph{irreducible system} (\Go{en-V94-s164}{§ 164}); but we note (as we did at the end of \Go{en-V94-s167}{§ 167}) that here and in what follows the latter concept is always to be understood with respect to the field of the \emph{rational} numbers. Our theorem is as follows:

VI. \emph{Every nonzero finite module has an irreducible basis.}

To prove this, suppose we are given an \(m\)-term module
\[\mathfrak{a}=[\mu_1, \mu_2 \ldots \mu_m]\tag{21}\]
with a \emph{reducible} basis consisting of \(m\) numbers \(\mu_s\) that do not all vanish. Now if \(n\) is the \emph{greatest} number of independent numbers that can be chosen from these \(m\) numbers \(\mu_s\) and hence (by \Go{en-V94-s164}{§ 164}) from the module \(\mathfrak{a}\), then all the given numbers can be represented in the form
\[\mu_s=c_1^{(s)}\omega_1+c_2^{(s)}\omega_2+\cdots+c_n^{(s)}\omega_n,\tag{22}\]
where the \(n\) numbers \(\omega_r\) form an irreducible system \NFolio{V94}{519}and the \(mn\) coefficients \(c_r^{(s)}\) are rational integers. For since we may assume, for example, that the first \(n\) numbers \(\mu_1\), \(\mu_2 \ldots \mu_n\) form an irreducible system, each of the \(m\) numbers \(\mu_s\), because it forms a reducible system with those numbers, is of the form
\[\mu_s=e_1^{(s)}\mu_1+e_2^{(s)}\mu_2+\cdots+e_n^{(s)}\mu_n,\]
where the \(mn\) coefficients \(e_r^{(s)}\) are rational numbers, fractional in general. Now we can always choose a natural number \(c\) so that all the products \(ce_r^{(s)}\) become integers \(c_r^{(s)}\), and if we set
\[\mu_1=c\omega_1, \mu_2=c\omega_2 \ldots \mu_n=c\omega_n,\]
the preceding equations do indeed take the form (22), and the \(n\) numbers \(\omega_r\) also form an irreducible system. Once this has been shown, it is clear that the module \(\mathfrak{a}\) is divisible by the \(n\)-term module (13) and hence is itself an \(n\)-term module of the form (15), whose basis consists of \(n\) numbers \(\alpha_r\) of the form (17) and is certainly \emph{irreducible}, since otherwise any \(n\) numbers in \(\mathfrak{a}\) would form a reducible system, which was to be proved.

We follow the proof of the preceding theorem with a description of a simple procedure\Fn{Anyone who has to work out particular examples in the theory of modules and ideals needs to know this procedure. Cf. \Go{en-V94-s176}{§ 176}.} for transforming the basis of the module \(\mathfrak{a}\) made up of \(m\) \emph{given} numbers \(\mu_s\) of the form (22) into an irreducible basis made up of \(n\) numbers \(\alpha_r\) of the form (17). The \(m\) coefficients \(c_n'\), \(c_n'' \ldots c_n^{(m)}\) by which the last number \(\omega_n\) is multiplied in the \(m\) equations (22) certainly cannot all vanish, since otherwise (by \Go{en-V94-s164}{§ 164}, III) any \(n\) of the \(m\) numbers \(\mu_s\) would already form a reducible system. Now if \emph{at least two} of these \(m\) coefficients \(c_n^{(s)}\) are nonzero, for example \(c_n'\) and \(c_n''\), and if (in absolute value) \(c_n'\geqq c_n''\), we can choose the rational integer \(x\) (by § 4) so that \(c_n'+xc_n''<c_n''\), and hence also \(<c_n'\). Now obviously the module \(\mathfrak{a}\) in (21) remains unchanged if we replace the first term \(\mu_1\) of its basis by \(\mu_1+x\mu_2\) while keeping all the others \(\mu_2\), \(\mu_3 \ldots \mu_m\), that is,
\[\mathfrak{a}=[\mu_1, \mu_2 \ldots \mu_m]=[\mu_1+x\mu_2, \mu_2 \ldots \mu_m]. \tag{23}\]
The system of the \(mn\) coefficients \(c_r^{(s)}\) in (22) is thus changed \NFolio{V94}{520}only in that the \(n\) coefficients \(c_r'\) are replaced by the coefficients \(c_r'+xc_r''\), of which the last, \(c_n'+xc_n''\), is \emph{smaller} in absolute value than the previous \(c_n'\). By repeating such elementary transformations (23), we will eventually reach a new basis of \(m\) terms, of which \(m-1\) lie in the module to be denoted by \(\mathfrak{o}_{n-1}\) as in (14), while a single term \(\alpha_n\) is of the form (17); and we can take the coefficient \(a_n^{(n)}\), which is obviously the greatest common divisor of the \(m\) coefficients \(c_n^{(s)}\), to be \emph{positive}, since we can also replace \(\alpha_n\) by \(-\alpha_n\). In the same way, leaving \(\alpha_n\) unchanged, we can now transform the remaining \(m-1\) terms of the new basis, which lie in \(\mathfrak{o}_{n-1}\), until all the coefficients of \(\omega_{n-1}\) vanish except for a single one, \(a_{n-1}^{(n-1)}\), which occurs in a term \(\alpha_{n-1}\). Continuing this procedure, we finally reach a basis of \(m\) terms, among which there are \(n\) numbers \(\alpha_r\) of the form (17), while the remaining \(m-n\) terms are \(=0\) and can therefore be dropped altogether.

Once the basis (22) has in fact been transformed in this way, by a chain of elementary transformations (23) of which several can also be carried out at once, into a basis (17) in which the \(n\) coefficients \(a_r^{(r)}\) are nonzero (by \Go{en-V94-s164}{§ 164}, III) and may be taken to be positive, while for all coefficients with \(s>r\) we have \(a_s^{(r)}=0\), it is obvious that by further elementary transformations (23) we can make all the other coefficients, those for which \(s<r\), satisfy the condition \(0\leqq a_s^{(r)}<a_s^{(s)}\). And it is easy to see that this completely determines the system of coefficients \(a_s^{(r)}\), so that the module \(\mathfrak{a}\) has only \emph{one} such basis. It is also clear that the whole procedure applies to the case where \(m=n\), so that the module \(\mathfrak{a}\) is already represented in (21) by an irreducible basis. An example to which we shall return later (in \Go{en-V94-s176}{§ 176}) will serve as an illustration:
\[\begin{aligned} &[21\omega_1, 12\omega_1+3\omega_2, 14\omega_1+7\omega_2, 3\omega_1+6\omega_2] \\ &=[21\omega_1, 12\omega_1+3\omega_2, -10\omega_1+\omega_2, -21\omega_1] \\ &=[21\omega_1, 42\omega_1, -10\omega_1+\omega_2, -21\omega_1] \\ &=[21\omega_1, 0, -10\omega_1+\omega_2, 0] \\ &=[21\omega_1, -10\omega_1+\omega_2]=[21\omega_1, 11\omega_1+\omega_2].\end{aligned}\]
\NFolio{V94}{521}Similarly we find:
\[\begin{aligned} &[21\omega_1, 7\omega_1+7\omega_2, 9\omega_1+3\omega_2, -2\omega_1+4\omega_2]=[21\omega_1, 10\omega_1+\omega_2] \\ &[3\omega_1, \omega_1+\omega_2, 2\omega_1+\omega_2, -\omega_1+\omega_2]=[\omega_1, \omega_2] \\ &[7\omega_1, 3\omega_1+\omega_2, 4\omega_1+\omega_2, \omega_1+\omega_2]=[\omega_1, \omega_2] \\ &[\omega_1+2\omega_2, -10\omega_1+\omega_2]=[21\omega_1, 11\omega_1+\omega_2] \\ &[\omega_1-2\omega_2, 10\omega_1+\omega_2]=[21\omega_1, 10\omega_1+\omega_2]. \end{aligned}\]

Now if a module \(\mathfrak{a}\) represented by (21) and (22) as a multiple of the module \(\mathfrak{o}\) in (13) has been put into the form (15) by the procedure just described, then (18) also gives the value of the \emph{number of classes} \((\mathfrak{o}, \mathfrak{a})\); but it is very important that we can determine it \emph{directly} from the coefficients \(c_r^{(s)}\) in (22) as well, namely from the \emph{determinants} of the \(n\)th degree formed from them. If \(\sigma\) is any combination of \(n\) of the \(m\) numbers \(s=1, 2 \ldots m\), we will denote by \(C(\sigma)\) the corresponding determinant, which is formed from the \(n^2\) associated coefficients \(c_r^{(s)}\) and is of course a rational integer; as is well known, the number of these combinations \(\sigma\) and determinants \(C(\sigma)\) is
\[=\frac{m(m-1) \ldots (m-n+1)}{1 . 2 \ldots n}.\]
How, then, do these determinants change when the basis is transformed as in (23)? If we denote by \(\sigma_1\) all those combinations \(\sigma\) in which the number \(1\) but not \(2\) occurs, and by \(\sigma_2\) all the other combinations, it is clear that replacing \(\mu_1\) by \(\mu_1+x\mu_2\) leaves all the determinants \(C(\sigma_2)\) unchanged, while \(C(\sigma_1)\) becomes a sum of the form \(C(\sigma_1)+xC(\sigma_2)\). It obviously follows that the \emph{greatest common divisor \(C\) of all the determinants \(C(\sigma)\)} is the same before and after the transformation (23), and therefore remains unchanged to the end of the whole procedure. Now since the final basis consists of the \(n\) numbers \(\alpha_r\) in (17) and of \(m-n\) zeros, there is only one nonzero determinant (18) left, and consequently
\[(\mathfrak{o}, \mathfrak{a})=C. \tag{24}\]

In proving this theorem we have used only the simplest theorems about determinants; we can also reach the same result by the following route, which calls for a little more knowledge. By the meaning of our symbols, the two ways of representing the same module \(\mathfrak{a}\) \NFolio{V94}{522}by (21) and (15) are just a short way of saying that there are \(m\) equations
\[\mu_s=p_1^{(s)}\alpha_1+p_2^{(s)}\alpha_2+\cdots+p_n^{(s)}\alpha_n\tag{25}\]
and \(n\) equations
\[\alpha_r=q_r'\mu_1+q_r''\mu_2+\cdots+q_r^{(m)}\mu_m,\tag{26}\]
where all the coefficients \(p_r^{(s)}\) and \(q_r^{(s)}\) are rational integers\Fn{By composing all the transformations (23) and their inverses, the procedure described above always gives such a system of coefficients \(p\), \(q\); the most general solution to the problem of finding all such systems consists in generalizing a method that Gauss used in some particular cases (D. A. arts. 234, 236, 279). The case \(n=1\) has already been treated above in equations (4) to (7).}. Now since the \(n\) numbers \(\alpha_r\) form an irreducible system, substituting (25) into (26) gives
\[p_t'q_r'+p_t''q_r''+\cdots+p_t^{(m)}q_r^{(m)}=1 \text{ or } =0,\tag{27}\]
according as the numbers \(t\), \(r\) in the sequence \(1\), \(2 \ldots n\) are equal or distinct. From this, by a well-known theorem in the theory of determinants, follows the equation
\[\sum P(\sigma)Q(\sigma)=1, \tag{28}\]
where \(\sigma\) runs through every combination of \(n\) of the \(m\) numbers \(s=1, 2 \ldots m\), and \(P(\sigma)\), \(Q(\sigma)\) are the corresponding determinants of the \(n\)th degree formed from the coefficients \(p_r^{(s)}\), \(q_r^{(s)}\); hence the determinants \(P(\sigma)\) --- and likewise the determinants \(Q(\sigma)\) --- are \emph{numbers with no common divisor}. If, further, we substitute (17) into (25) and compare with (22), we get
\[c_r^{(s)}=p_1^{(s)}a_r'+p_2^{(s)}a_r''+\cdots+p_n^{(s)}a_r^{(n)}, \tag{29}\]
and from this, using (18),
\[C(\sigma)=(\mathfrak{o}, \mathfrak{a})P(\sigma), \tag{30}\]
which proves our theorem (24) once again.

We turn now to the important case \(m=n\) and state the special theorem contained in (24)\Fn{If some of the entries \(c_r^{(s)}\) of the determinant \(C\) are \emph{fractional} rational numbers, so that \(\mathfrak{a}\) is \emph{not} divisible by \(\mathfrak{o}\), then the more general theorem \((\mathfrak{o}, \mathfrak{a})=\pm(\mathfrak{a}, \mathfrak{o})C\) holds, and the reciprocal of \((\mathfrak{a}, \mathfrak{o})\) is completely determined as the greatest common divisor of the determinant \(C\) and all its minors, among which the number 1 is to be included as a determinant of the \(0\)th degree. This follows easily from the theorems above by considering the module \(\mathfrak{a}+\mathfrak{o}\). Finally, if \(C=0\), the \(n\) numbers \(\mu_s\) form a reducible system, and equation (31) still holds.} as follows:

\NFolio{V94}{523}VII. \emph{If the irreducible bases of two \(n\)-term modules}
\[\mathfrak{o}=[\omega_1, \omega_2 \ldots \omega_n], \mathfrak{a}=[\mu_1, \mu_2 \ldots \mu_n]\]
\emph{are related by \(n\) equations of the form}
\[\mu_s=c_1^{(s)}\omega_1+c_2^{(s)}\omega_2+\cdots+c_n^{(s)}\omega_n,\]
\emph{where the coefficients \(c_r^{(s)}\) are rational integers, then their determinant is}
\[C=\pm(\mathfrak{o}, \mathfrak{a}). \tag{31}\]

We close this section on the theory of modules with the following consideration. It is clear that every nonzero module \(\mathfrak{n}\) --- finite or not --- has infinitely many distinct multiples \(\mathfrak{m}\), and that we can even form infinite chains of such multiples \(\mathfrak{m}\), \(\mathfrak{m}_1\), \(\mathfrak{m}_2 \ldots\), each of which is a \emph{proper divisor} of the next; for if \(\omega\) is any nonzero number in \(\mathfrak{n}\), the modules \([\omega]\), \([2\omega]\), \([4\omega]\), \([8\omega] \ldots\) obviously form such a chain. It may therefore be surprising at first sight that a \emph{finite} module \(\mathfrak{n}\) cannot have an infinite chain of multiples \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\mathfrak{a}_3 \ldots\) in which each module is a \emph{proper multiple} of the next. Indeed, the following theorem holds, and we will soon make an important application of it (in \Go{en-V94-s173}{§ 173}):

VIII. \emph{If all the modules in the infinite chain \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\mathfrak{a}_3 \ldots\) are divisible by the finite module \(\mathfrak{n}\), and each is divisible by the next, then from some point on all the succeeding modules \(\mathfrak{a}_n\), \(\mathfrak{a}_{n+1}\), \(\mathfrak{a}_{n+2} \ldots\) are identical.}

For the greatest common divisor of all these modules \(\mathfrak{a}\), which (by \Go{en-V94-s169}{§ 169}) can conveniently be denoted by \(\mathfrak{a}_\infty\), is divisible by their common divisor \(\mathfrak{n}\), and so is itself a finite module \([\alpha_1, \alpha_2 \ldots \alpha_m]\). And since every number contained in \(\mathfrak{a}_\infty\) is also contained in some module \(\mathfrak{a}_r\) and consequently in all the succeeding modules \(\mathfrak{a}_{r+1}\), \(\mathfrak{a}_{r+2} \ldots\), there must also be a module \(\mathfrak{a}_n\) that contains all the \(m\) numbers \(\alpha_1\), \(\alpha_2 \ldots \alpha_m\) that make up \NFolio{V94}{524}the basis of \(\mathfrak{a}_\infty\). Then \(\mathfrak{a}_\infty\) is divisible by \(\mathfrak{a}_n\), and since conversely \(\mathfrak{a}_n\) is divisible by \(\mathfrak{a}_\infty\), it follows that \(\mathfrak{a}_n\), and likewise every succeeding module \(\mathfrak{a}_{n+1}\), \(\mathfrak{a}_{n+2} \ldots\), must be identical with \(\mathfrak{a}_\infty\), which was to be proved.

\Head{\SecMark{V94-s173}{§ 173}§. 173.}
As we have already noted (at the end of \Go{en-V94-s167}{§ 167}), we call a number \(\omega\) an \emph{algebraic number} without qualification if the sequence of powers \(1\), \(\omega\), \(\omega^2 \ldots \omega^{n-1}\), \(\omega^n\), carried far enough, forms a \emph{reducible} system, that is, if \(\omega\) satisfies an equation of the form
\[\omega^n+a_1\omega^{n-1}+\cdots+a_{n-1}\omega+a_n=0\tag{1}\]
whose coefficients \(a_r\) are \emph{rational} numbers. As we now turn to the real subject of our investigation, we divide the infinite field of all algebraic numbers into two essentially different parts: we call such a number \(\omega\) an \emph{algebraic integer} or, more briefly, an \emph{integer}\Fn{Cf. \Go{en-V71-s160}{§ 160} of the \emph{second} edition of this work (1871); I do not know whether these same terms were used in this sense before.} if it satisfies an equation of the form (1) whose leading coefficient is \(=1\) and whose other coefficients \(a_r\) are rational \emph{integers}; any other algebraic number is to be called a \emph{fractional number}.

First of all we must make sure that the new, extended concept of an integer can never come into conflict with the old, narrower sense of the same word. Continuing to denote by \(\mathfrak{z}\) the collection \([1]\) of all rational integers, we see first that every such number \(a\) is also an algebraic integer \(\omega\), namely the root of the equation \(\omega-a=0\); but conversely we must also prove that every algebraic integer \(\omega\) that also belongs to the field \(R\) of the rational numbers is contained in \(\mathfrak{z}\). This is easily done as follows. Since \(\omega\) is an algebraic integer, it satisfies an equation of the form (1) with rational integer coefficients \(a_r\); since it is also rational, and thus a quotient whose numerator \(b\) and denominator \(c\) are in \(\mathfrak{z}\) and are relatively prime numbers, \NFolio{V94}{525}multiplying equation (1) by \(c^n\) shows that the power \(b^n\), which is also relatively prime to \(c\), is divisible by \(c\). Hence we must have \(c=\pm 1\), and so \(\omega=\pm b\), which was to be proved.

In exactly the same way we could show that every algebraic integer \(\omega\) belonging to the field \(J\) treated in \Go{en-V94-s159}{§ 159} is necessarily a complex integer, that is, is contained in the module \([1, i]\); and conversely it is clear that every such complex integer \(\omega=x+yi\) is a root of the equation
\[\omega^2-2x\omega+(x^2+y^2)=0\]
and is therefore an algebraic integer.

To prevent any misunderstanding, we note further that even if there are fractional numbers among the rational coefficients \(a_r\) in (1), \(\omega\) may still be an integer and thus satisfy another equation whose coefficients are all integral. For example, the number \(\omega=\sqrt{2}=1, 414 \ldots\) satisfies the equation
\[\omega^3+1/2\omega^2-2\omega-1=0,\]
in which one coefficient is fractional; but it also satisfies the equation \(\omega^2-2=0\) and so is an integer. At the end of this section, however, we will prove that if equation (1) has an integer root \(\omega\) and is also \emph{irreducible}, then all its coefficients \(a_r\) must be \emph{integral}; and this theorem in turn obviously implies what we have just noted about the integers of the fields \(R\) and \(J\).

But if \(\omega\) is a fractional number, so that the coefficients \(a_r\) of equation (1) are not all integral, we can choose a natural number \(c\) so that the products \(ca_r\), and hence also the products \(b_r=a_rc^r\), become integers. If we now multiply (1) by \(c^n\) and set \(c\omega=\beta\), we get
\[\beta^n+b_1\beta^{n-1}+\cdots+b_{n-1}\beta+b_n=0,\]
and so \(\beta\) is an integer. We can therefore state the following theorem:

I. \emph{Every fractional number can be turned into an integer by multiplying it by a natural number.}

If we bring in the concepts and notation of the preceding \NFolio{V94}{526}theory of \emph{modules}, we can now put our definition of an integer above into several forms that will be of great use in the proofs to follow. If, for short, we write the \(m\)-term module formed from an \emph{arbitrary} number \(\omega\) as
\[[\omega^{m-1}, \omega^{m-2} \ldots \omega, 1]=(\omega)_m, \tag{2}\]
then \((\omega)_m\) is \emph{always divisible by} \((\omega)_{m+1}=[\omega^m]+(\omega)_m\); but if \(\omega\) is an \emph{integer}, and thus a root of an equation of the form (1) with rational integer coefficients \(a_r\), then \(\omega^n\) is contained in \((\omega)_n\), so that \((\omega)_{n+1}\) is \emph{divisible by} \((\omega)_n\), and consequently
\[(\omega)_n=(\omega)_{n+1}. \tag{3}\]
Conversely, from such an identity (3) it obviously follows that \(\omega\) satisfies an equation (1) with rational integer coefficients \(a_r\), and so is an \emph{integer}. It is clear at the same time that then all the succeeding modules \((\omega)_{n+2}\), \((\omega)_{n+3} \ldots\) are identical with \((\omega)_n\) as well.

In what follows, a finite nonzero module \(\mathfrak{a}\) is to be called a \emph{hull of the number} \(\omega\) if \(\mathfrak{a}\omega>\mathfrak{a}\), so that \(\omega\) is contained in the \emph{order} \(\mathfrak{a}^0\) (\Go{en-V94-s170}{§ 170}); the character of an integer is then expressed in the simplest way by the following theorem\Fn{Cf. the note to pp. 481--482 in the \emph{third} edition of this work (1879).}:

II. \emph{A number is an integer if and only if it has a hull.}

The proof of the second part follows easily from what precedes. For if \(\omega\) is an integer, we have an identity of the form (3), and since \((\omega)_{n+1}=\omega(\omega)_n+\mathfrak{z}\) is always a divisor of the product \(\omega(\omega)_n\), it follows that \((\omega)_n\) is a hull of \(\omega\). To prove the first part as well, suppose that the nonzero module
\[\mathfrak{a}=[\alpha_1, \alpha_2 \ldots \alpha_n]\]
is a hull of the number \(\omega\), that is, there are \(n\) equations of the form
\[\omega\alpha_r=a_{r,1}\alpha_1+a_{r,2}\alpha_2+\cdots+a_{r,n}\alpha_n,\]
where all the coefficients \(a_{r,s}\) are rational integers. Now since the \(n\) numbers \(\alpha_r\) do not all vanish, eliminating them gives, as is well known, the determinant equation \NFolio{V94}{527}\[\begin{vmatrix} a_{1,1}-\omega & \ldots & a_{1,n} \\ \hdotsfor{3} \\ a_{n,1} & \ldots & a_{n,n}-\omega \end{vmatrix}=0,\]
whose expansion obviously leads to an equation of the form (1) with rational integer coefficients \(a_r\), and so \(\omega\) is an integer, which was to be proved.

However short the theory of determinants makes this proof, we must still grant that this theory is entirely foreign to the real content of the theorem; so it will not, we hope, seem superfluous if we cast this part of the theorem and its proof in the following form:

III. \emph{The order \(\mathfrak{a}^0\) of every finite nonzero module \(\mathfrak{a}\) is itself such a module and consists entirely of integers \(\omega\).}

If we choose any nonzero number \(\alpha\) in \(\mathfrak{a}\) and recall that by theorem (23) in \Go{en-V94-s170}{§ 170} we always have \(\mathfrak{a}\mathfrak{a}^0=\mathfrak{a}\), it follows that \(\alpha\mathfrak{a}^0>\mathfrak{a}\), so that \(\mathfrak{a}^0\) is divisible by the finite module \(\mathfrak{a}\alpha^{-1}\) and hence (by \Go{en-V94-s172}{§ 172}) is likewise a \emph{finite} module. Since (by \Go{en-V94-s170}{§ 170}) every order is a divisor of the module \(\mathfrak{z}\) and the numbers it contains are also closed under multiplication, if \(\omega\) is a number in \(\mathfrak{a}^0\), all the modules \((\omega)_m\) defined in (2) are divisible by \(\mathfrak{a}^0\); and since at the same time every such module \((\omega)_m\) is divisible by the next, \((\omega)_{m+1}\), it follows from the concluding theorem of the preceding section that an identity of the form (3) must eventually occur, and so \(\omega\) is an integer, which was to be proved.

It follows, too, that along with the module \(\mathfrak{a}\) its order \(\mathfrak{a}^0\) is also a hull of the number \(\omega\), since \(\mathfrak{a}^0\) is a finite nonzero module whose numbers are closed under multiplication, so that \(\omega\mathfrak{a}^0>\mathfrak{a}^0\) as well. More important, though, is the other observation that if \(\mathfrak{n}\) is an arbitrary finite nonzero module, the product \(\mathfrak{a}\mathfrak{n}\) is also a hull of \(\omega\), since \(\mathfrak{a}\omega>\mathfrak{a}\) also implies \(\mathfrak{a}\mathfrak{n}\omega>\mathfrak{a}\mathfrak{n}\). Thus if \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) are any finite number of integers having the hulls \(\mathfrak{a}_1\), \(\mathfrak{a}_2 \ldots \mathfrak{a}_n\), respectively, the product \(\mathfrak{a}=\mathfrak{a}_1\mathfrak{a}_2 \ldots \mathfrak{a}_n\) is a \emph{common} hull of these numbers. This gives the following theorems at once:

\NFolio{V94}{528}IV. \emph{The integers are closed under addition, subtraction, and multiplication.}

For any two integers \(\alpha_1\), \(\alpha_2\) have a common hull \(\mathfrak{a}\) and are therefore contained in its order \(\mathfrak{a}^0\). Now since this order \(\mathfrak{a}^0\) consists entirely of integers (by III) and its numbers are closed (by \Go{en-V94-s170}{§ 170}) under addition, subtraction, and multiplication, the numbers \(\alpha_1+\alpha_2\), \(\alpha_1-\alpha_2\), \(\alpha_1\alpha_2\) are also contained in \(\mathfrak{a}^0\) and are consequently integers, which was to be proved.

V. \emph{If a number \(\omega\) satisfies an equation of the form}
\[\omega^n+\alpha_1\omega^{n-1}+\cdots+\alpha_{n-1}\omega+\alpha_n=0 \tag{4}\]
\emph{whose leading coefficient is \(=1\) and whose other coefficients \(\alpha_r\) are integers, then \(\omega\) is also an integer.}

For if \(\mathfrak{a}\) is a common hull of the coefficients \(\alpha_r\), it is easy to see that the product \(\mathfrak{a}(\omega)_n\) is a hull of \(\omega\). Indeed, if \(\alpha\) is any number in \(\mathfrak{a}\), the \(n\) products \(\alpha\alpha_r\) are contained in \(\mathfrak{a}\), and by (4) it follows that \(\alpha\omega^n\) is contained in \(\mathfrak{a}(\omega)_n\), so that \(\mathfrak{a}\omega^n>\mathfrak{a}(\omega)_n\). Since, further, \(\omega(\omega)_n>(\omega)_{n+1}=[\omega^n]+(\omega)_n\), it follows that \(\omega\mathfrak{a}(\omega)_n>\mathfrak{a}(\omega)_{n+1}=\mathfrak{a}\omega^n+\mathfrak{a}(\omega)_n\), and hence \(\omega\mathfrak{a}(\omega)_n>\mathfrak{a}(\omega)_n\), which was to be proved.

As a special case that is often useful, we mention that every root \(\sqrt[n]{\alpha}\) of an integer \(\alpha\) is an integer. Next we prove the following important theorem:

VI. \emph{Every finite nonzero module \(\mathfrak{m}\) consisting of integral or fractional algebraic numbers can be turned, by multiplication by a module \(\mathfrak{n}\) whose numbers are formed by rational operations from those of \(\mathfrak{m}\), into a module \(\mathfrak{m}\mathfrak{n}\) that consists entirely of integers and is a divisor of the module \(\mathfrak{z}\).}

If \(\mathfrak{m}\) is \emph{one-term} \(=[\alpha]\), the module \(\mathfrak{n}=[\alpha^{-1}]\) meets the requirements of the theorem, since then \(\mathfrak{m}\mathfrak{n}=\mathfrak{z}\). If we have a \emph{two-term} module
\[\mathfrak{m}=[\alpha, \beta],\tag{5}\]
where \(\alpha\), \(\beta\) are algebraic numbers and are nonzero, then, since their quotient is also algebraic, there is a homogeneous equation of the form
\[c_0\alpha^n+c_1\alpha^{n-1}\beta+\cdots+c_{n-1}\alpha\beta^{n-1}+c_n\beta^n=0 \tag{6}\]
\NFolio{V94}{529}whose coefficients \(c_s\) are rational integers with no common divisor, which in our notation is expressed briefly by
\[[c_0, c_1 \ldots c_{n-1}, c_n]=\mathfrak{z}.\tag{7}\]
It is convenient to extend the sequence of these coefficients in both directions by taking \(c_s=0\) whenever \(s\) is greater than \(n\) or negative. We then form a corresponding sequence of numbers \(\nu_s\) by setting
\[\beta\nu_{s+1}-\alpha\nu_s=c_s\tag{8}\]
and, for the initial term,
\[\nu_0=0.\tag{9}\]
This completely determines all these numbers \(\nu_s\), and they are formed by rational operations from \(\alpha\) and \(\beta\)\Fn{The expressions for the numbers \(\nu_s\) are easy to write down and are completely unnecessary here.}. First it follows that \(\nu_s=0\) as well if \(s\) is greater than \(n\) or negative; the latter follows immediately from (8) and (9) if we let \(s\) run through the numbers \(-1\), \(-2\), \(-3 \ldots\). If we also set
\[\gamma_s=\alpha^{n-s+1}\beta^s\nu_s, \text{ so that } \gamma_0=0,\]
then by (8)
\[c_s\alpha^{n-s}\beta^s=\gamma_{s+1}-\gamma_s,\]
and from this, using (6), we get \(\gamma_{n+1}=\gamma_0=0\), and hence also \(\nu_{n+1}=0\). Next, setting \(s=n+1\), \(n+2 \ldots\), we see from (8) that all the succeeding numbers \(\nu_{n+2}\), \(\nu_{n+3} \ldots\) also vanish. It is now easy to show that the \(n\)-term module
\[\mathfrak{n}=[\nu_1, \nu_2 \ldots \nu_n]\tag{10}\]
has the properties stated in the theorem. Indeed, it follows first from (7) and (8) that the module \(\mathfrak{z}\) is \emph{divisible by} \(\mathfrak{m}\mathfrak{n}\), and so \(\mathfrak{n}\) is also nonzero. If, further, we multiply (8) by \(\nu_{r+1}\), we get
\[\beta\nu_{r+1}\nu_{s+1}\equiv\alpha\nu_{r+1}\nu_s\Mod{\mathfrak{n}},\tag{11}\]
and from this, interchanging \(r\) and \(s\),
\[\alpha\nu_{r+1}\nu_s\equiv\alpha\nu_r\nu_{s+1}\Mod{\mathfrak{n}}.\]
Thus all the products \(\alpha\nu_p\nu_q\) for which the sum \(p+q\) has one and the same value are congruent to one another modulo \(\mathfrak{n}\), and since some of these products are \NFolio{V94}{530}\(=0\) (such as \(\alpha\nu_0\nu_{p+q}\)), they are \emph{all} contained in \(\mathfrak{n}\), and by (11) the same holds for \emph{all} products \(\beta\nu_p\nu_q\). Hence the module \(\mathfrak{m}\mathfrak{n}^2\) is divisible by \(\mathfrak{n}\), so \(\mathfrak{m}\mathfrak{n}\) is divisible by the order \(\mathfrak{n}^0\) of the finite nonzero module \(\mathfrak{n}\), and consequently \(\mathfrak{m}\mathfrak{n}\) consists entirely of \emph{integers}. This proves our theorem for the case of a \emph{two-term} module \(\mathfrak{m}\) as well.

Now, when \(m>2\), we assume that the theorem has been proved for every finite algebraic module \(\mathfrak{m}\) whose basis consists of fewer than \(m\) terms, and we need only show that it then also holds for every \(m\)-term module \(\mathfrak{m}\). For this purpose we use the identity proved earlier (\Go{en-V94-s170}{§ 170}, (13)),
\[(\mathfrak{a}+\mathfrak{b}+\mathfrak{c})(\mathfrak{b}\mathfrak{c}+\mathfrak{c}\mathfrak{a}+\mathfrak{a}\mathfrak{b})=(\mathfrak{b}+\mathfrak{c})(\mathfrak{c}+\mathfrak{a})(\mathfrak{a}+\mathfrak{b}),\]
as follows. We distribute the \(m\) (nonzero) numbers that make up the basis of \(\mathfrak{m}\) as we please among three groups, provided each group contains at least one of these numbers, and denote by \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) the three modules whose bases consist of one of these groups each, so that
\[\mathfrak{m}=\mathfrak{a}+\mathfrak{b}+\mathfrak{c}.\]
Now since the nonzero modules \(\mathfrak{b}+\mathfrak{c}\), \(\mathfrak{c}+\mathfrak{a}\), \(\mathfrak{a}+\mathfrak{b}\) contain only algebraic numbers, namely numbers of the module \(\mathfrak{m}\), and their bases consist of at most \(m-1\) terms, by our assumption we can choose three modules \(\mathfrak{a}'\), \(\mathfrak{b}'\), \(\mathfrak{c}'\), whose numbers are formed by rational operations from those of \(\mathfrak{m}\), so that each of the three modules \((\mathfrak{b}+\mathfrak{c})\mathfrak{a}'\), \((\mathfrak{c}+\mathfrak{a})\mathfrak{b}'\), \((\mathfrak{a}+\mathfrak{b})\mathfrak{c}'\), and \emph{consequently} their product as well,
\[\mathfrak{m}(\mathfrak{b}\mathfrak{c}+\mathfrak{c}\mathfrak{a}+\mathfrak{a}\mathfrak{b})\mathfrak{a}'\mathfrak{b}'\mathfrak{c}',\]
contains only integers and at the same time is a divisor of \(\mathfrak{z}\). Thus the module
\[\mathfrak{n}=(\mathfrak{b}\mathfrak{c}+\mathfrak{c}\mathfrak{a}+\mathfrak{a}\mathfrak{b})\mathfrak{a}'\mathfrak{b}'\mathfrak{c}',\]
whose numbers are likewise formed by rational operations from those of \(\mathfrak{m}\), meets the requirements of our theorem, which was to be proved.

As is easy to see, the same theorem can also be stated as follows:

VII. \emph{From any \(m\) algebraic numbers \(\mu_r\) that do not all vanish, we can derive by rational operations \(m\) numbers \(\nu_s\) that satisfy the equation} \NFolio{V94}{531}\[\mu_1\nu_1+\mu_2\nu_2+\cdots+\mu_m\nu_m=1\tag{12}\]
\emph{and also the condition that all \(m^2\) products \(\mu_r\nu_s\) are integers.}

We note at the same time that if the given algebraic numbers \(\mu_r\) admit any solution at all to the equation
\[\mu_1\xi_1+\mu_2\xi_2+\cdots+\mu_m\xi_m=1\tag{13}\]
in \emph{integers} \(\xi_r\), then there is certainly such a solution in the field \(R(\mu_1, \mu_2 \ldots \mu_m)\) as well; for if we multiply (13) by each of the numbers just denoted by \(\nu_r\), it follows that these numbers \(\nu_r\) are also \emph{integers}.

We close with the following theorem:

VIII. \emph{Every number conjugate to an integer \(\theta\) is an integer; further, if \(A\) is any field and \(t\) a variable, then the function belonging to \(\theta\) and irreducible with respect to \(A\)}
\[f(t)=t^n+a_1t^{n-1}+\cdots+a_{n-1}t+a_n,\]
\emph{which vanishes when \(t-\theta\) does, has coefficients \(a_r\) that are all integers.}

For since \(\theta\) is an integer, there is a polynomial \(f_1(t)\) that vanishes when \(t-\theta\) does and whose coefficients \(c_s\) are all \emph{rational integers}, with leading coefficient \(=1\). Now if \(\pi\) is a permutation of any field \(M\) that contains \(\theta\), then since \(c_s\pi=c_s\), it follows from \(f_1(\theta)=0\) that also \(f_1(\theta)\pi=f_1(\theta\pi)=0\), so that every number \(\theta\pi\) conjugate to \(\theta\) is an integer. Further, since (by the remarks following theorem IX in \Go{en-V94-s164}{§ 164}) \(f_1(t)\) is divisible by \(f(t)\), every root \(\eta\) of the equation \(f(\eta)=0\) also satisfies the equation \(f_1(\eta)=0\) and is consequently an integer; thus (by IV) the numbers \(\pm a_r\) in \(A\), which as is well known are formed from these \(n\) roots \(\eta\) by addition and multiplication, must also be algebraic integers, which was to be proved.

\Head{\SecMark{V94-s174}{§ 174}§. 174.}
An integer \(\alpha\) is called \emph{divisible} by an integer \(\beta\) if \(\alpha=\beta\gamma\) and \(\gamma\) is also an integer, and in the same way we carry over to our domain of \emph{all} \NFolio{V94}{532}integers the other expressions commonly used in the theory of rational numbers to speak of the divisibility of one number by another. To begin with, we get the same two \emph{elementary theorems:}

I. \emph{If \(\alpha\) and \(\beta\) are divisible by \(\mu\), then the numbers \(\alpha+\beta\) and \(\alpha-\beta\) are also divisible by \(\mu\).}

II. \emph{If \(\varkappa\) is divisible by \(\lambda\), and \(\lambda\) is divisible by \(\mu\), then \(\varkappa\) is also divisible by \(\mu\).}

Their proofs obviously rest on the fact, proved in the preceding section, that the integers are closed under addition, subtraction, and multiplication (cf. §§ 3, 159).

By a \emph{unit} we mean any integer that divides the number \(1\) and hence also divides every integer. Obviously a product of arbitrarily many units is again a unit, and since the reciprocal of a unit, and also every root of a unit, is likewise a unit, the units are closed under multiplication, division, and taking roots. There are infinitely many units; for every root of an equation whose leading and constant coefficients are units and whose other coefficients are arbitrary integers is again a unit.

If two nonzero integers \(\alpha\), \(\beta\) are each divisible by the other, then both their quotients are integers, and in fact units, since their product is \(=1\). Consequently \(\beta=\alpha\varepsilon\), where \(\varepsilon\) is a unit; conversely, if this is the case, then \(1=\varepsilon\varepsilon'\), where \(\varepsilon'\) is likewise a unit, and hence \(\alpha=\beta\varepsilon'\). Two such numbers \(\alpha\), \(\beta\) are to be called \emph{associated} numbers; it follows at once from this definition that two numbers associated with a third are also associated with each other, and this makes it possible to divide all integers into systems of associated numbers, so that any two integers are assigned to the same system or to different systems according as they are associated or not. As long as we are concerned only with the divisibility of numbers, all numbers associated with one another behave like a single number; for if \(\alpha\) is divisible by \(\mu\), then every number associated with \(\alpha\) is also divisible by every number associated with \(\mu\).

The definition of relatively prime numbers can be framed in various ways; the one that will take us furthest for the moment, though it is somewhat formal and for that reason \NFolio{V94}{533}can hardly be called the best, reads as follows: Two integers \(\alpha\), \(\beta\) are called \emph{relatively prime numbers} if there are two integers \(\xi\), \(\eta\) satisfying the condition
\[\alpha\xi+\beta\eta=1\]
\Fn{By the remark made at (13) in \Go{en-V94-s173}{§ 173}, these integers \(\xi\), \(\eta\) can be taken from the field \(R(\alpha, \beta)\).}. In fact, we can easily derive the following theorems from this:

\emph{If \(\alpha\) is relatively prime to \(\beta\) and to \(\gamma\), then \(\alpha\) is also relatively prime to the product \(\beta\gamma\).}

For by assumption there are integers \(\xi\), \(\eta\), \(\xi'\), \(\eta'\) satisfying the conditions
\[\alpha\xi+\beta\eta=1, \quad \alpha\xi'+\gamma\eta'=1,\]
and multiplying these equations shows that there are two integers
\[\xi''=\alpha\xi\xi'+\beta\eta\xi'+\gamma\xi\eta', \quad \eta''=\eta\eta'\]
satisfying the condition
\[\alpha\xi''+(\beta\gamma)\eta''=1,\]
which was to be proved. By applying this theorem repeatedly, we get its generalization:

\emph{If each of the numbers \(\alpha_1\), \(\alpha_2\), \(\alpha_3 \ldots\) is relatively prime to each of the numbers \(\beta_1\), \(\beta_2 \ldots\), then the products \(\alpha_1\alpha_2\alpha_3 \ldots\) and \(\beta_1\beta_2 \ldots\) are relatively prime numbers.}

If, further, we multiply the equation above, which says that \(\alpha\), \(\beta\) are relatively prime numbers, by an arbitrary integer \(\omega\), we get \(\omega=\alpha\omega\xi+\beta\omega\eta\), and from this the following theorems are immediate:

\emph{If \(\alpha\), \(\beta\) are relatively prime numbers and \(\beta\omega\) is divisible by \(\alpha\), then \(\omega\) is also divisible by \(\alpha\).}

\emph{If \(\omega\) is a common multiple of two relatively prime numbers \(\alpha\), \(\beta\), then \(\omega\) is also divisible by the product \(\alpha\beta\).}

It is also clear that if \(\alpha\), \(\beta\) are relatively prime numbers, then every divisor of \(\alpha\) is relatively prime to every divisor of \(\beta\). We could combine the preceding theorems to derive very many others in this way, but we will pass them over, since after all they would not be of any real use to us. There is one point, however, that we must still call \NFolio{V94}{534}attention to here. Obviously the definition above also gives the following theorem:

\emph{Every common divisor of two relatively prime numbers is necessarily a unit.}

But whether the converse of this theorem holds as well, whether two integers that have no common divisors other than units are always relatively prime numbers in the sense of the definition above, we are not yet in a position to decide with the aids now at our disposal. We will succeed only later (\Go{en-V94-s181}{§ 181}), when we will prove the following general theorem:

\emph{Any two integers \(\alpha\), \(\beta\) always have a common divisor \(\delta\) that can be expressed in the form \(\alpha\xi+\beta\eta\), where \(\xi\), \(\eta\) are integers, and this number \(\delta\) will therefore be divisible by every common divisor of \(\alpha\) and \(\beta\).}

From this we see at once that the answer to the question we just raised is yes, and that we can replace the definition above, without changing its content, with the following simpler one: two integers are called relatively prime numbers if they have no common divisor other than units.

To finish this preliminary survey of the domain of all integers, let us turn to the concept of a \emph{prime number}. By analogy with the theory of rational numbers, we would take a prime number to be an integer \(\alpha\) that is not a unit and all of whose divisors are either units or associated with \(\alpha\). But it follows from Theorem V of the preceding section that these conditions entail a contradiction, so that no such number can exist at all; for if the integer \(\alpha\) is not a unit, then the integer \(\sqrt{\alpha}\) is not a unit either, and it is not associated with \(\alpha\), yet it is a divisor of \(\alpha\). More generally, we see easily from that theorem that every integer that is not a unit can always be decomposed, and indeed in infinitely many essentially different ways, into any prescribed number of integral factors, none of which is a unit. In the domain we have considered so far, consisting of \emph{all} integers, there is therefore unrestricted decomposability.

\NFolio{V94}{535}The system of all integers is part of the field of all algebraic numbers. To pass from this field, in which the integers have unrestricted decomposability, to domains within which decomposability is limited, we must consider those fields that (at the end of \Go{en-V94-s167}{§ 167}) we simply called \emph{fields of finite degree}. From now on we will deal exclusively with these.

\Head{\SecMark{V94-s175}{§ 175}§. 175.}
Let \(\Omega\) be a field of finite degree \(n\); it has, as we noted earlier (at the end of \Go{en-V94-s167}{§ 167}), \(n\) and only \(n\) distinct permutations \(\pi_1\), \(\pi_2 \ldots \pi_n\), including the identical permutation, and for any number \(\omega\) in \(\Omega\) we will denote the conjugate numbers \(\omega\pi_1\), \(\omega\pi_2 \ldots \omega\pi_n\) simply by \(\omega'\), \(\omega'' \ldots \omega^{(n)}\). By the definitions given in \Go{en-V94-s167}{§ 167}, we then have
\[S(\omega)=\omega'+\omega''+\cdots+\omega^{(n)},\tag{1}\]
\[N(\omega)=\omega'\omega'' \ldots \omega^{(n)},\tag{2}\]
\[\Delta(\alpha_1, \alpha_2 \ldots \alpha_n)=(\sum\pm\alpha_1'\alpha_2'' \ldots \alpha_n^{(n)})^2,\tag{3}\]
\[\Delta(\omega\alpha_1, \omega\alpha_2 \ldots \omega\alpha_n)=N(\omega)^2\Delta(\alpha_1, \alpha_2 \ldots \alpha_n),\tag{4}\]
where \(\alpha_1\), \(\alpha_2 \ldots \alpha_n\) are any \(n\) numbers of the field, and all these traces, norms, and discriminants are \emph{rational} numbers. The norm of \(\omega\) vanishes only if \(\omega=0\), and the discriminant (3) is nonzero if and only if the \(n\) numbers \(\alpha_r\) form an irreducible system and hence a basis of \(\Omega\), in terms of which every number \(\omega\) contained in \(\Omega\) can be expressed in the form
\[\omega=x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n,\tag{5}\]
with \emph{rational} coordinates \(x_r\). If, further, the \(n\) numbers \(\beta_1\), \(\beta_2 \ldots \beta_n\) also form a basis of \(\Omega\), then there are \(n\) equations of the form
\[\alpha_r=c_{r,1}\beta_1+c_{r,2}\beta_2+\cdots+c_{r,n}\beta_n,\tag{6}\]
with \emph{rational} coefficients \(c_{r,s}\), and if we denote their determinant by \(C\), then
\[\Delta(\alpha_1, \alpha_2 \ldots \alpha_n)=C^2\Delta(\beta_1, \beta_2 \ldots \beta_n). \tag{7}\]

\NFolio{V94}{536}This leads us to the following considerations. If we put
\[\mathfrak{a}=[\alpha_1, \alpha_2 \ldots \alpha_n], \mathfrak{b}=[\beta_1, \beta_2 \ldots \beta_n], \tag{8}\]
then \(\mathfrak{a}\), \(\mathfrak{b}\) are finite modules in \(\Omega\) whose bases are also bases of \(\Omega\), and conversely it is clear (by \Go{en-V94-s172}{§ 172}, VI) that every finite module in \(\Omega\) that contains \(n\) numbers independent of one another is certainly of the form (8). It follows easily that
\[\mathfrak{a}+\mathfrak{b}, \mathfrak{a}\mathfrak{b}, \mathfrak{a}-\mathfrak{b}, \mathfrak{b}:\mathfrak{a}, \mathfrak{a}^0, \mathfrak{b}^0\]
are also modules of this kind. For the first two this is immediately clear; further, if we choose a natural number \(m\) such that all the products \(mc_{r,s}\) are integers, then the \(n\) independent products \(m\alpha_r\) are contained in \(\mathfrak{a}-\mathfrak{b}\), so the module \(\mathfrak{a}-\mathfrak{b}\) has the same property, since as a multiple of \(\mathfrak{a}\) it is also finite; the same holds for the quotient \(\mathfrak{b}:\mathfrak{a}\), because it is the least common multiple of the \(n\) modules \(\mathfrak{b}\alpha_r^{-1}\), and hence also for the orders \(\mathfrak{a}^0\), \(\mathfrak{b}^0\).

Since (by \Go{en-V94-s172}{§ 172}, VII) the modules \(\mathfrak{a}\), \(\mathfrak{b}\) are identical if and only if all the coefficients \(c_{r,s}\) in (6) are integers and, in addition, their determinant satisfies \(C=\pm 1\), it follows from (7) that all bases of one and the same module \(\mathfrak{a}\) have one and the same discriminant; we will therefore call this number, which is entirely independent of the choice of basis, the \emph{discriminant of the module} \(\mathfrak{a}\) and denote it by \(\Delta(\mathfrak{a})\)\Fn{In the same way it follows from equations (5) and (36) in \Go{en-V94-s167}{§ 167} that the bases complementary to all the bases of the module \(\mathfrak{a}\) are likewise bases of one and the same module, which may therefore be called the \emph{complement of} \(\mathfrak{a}\) and denoted by \(\mathfrak{a}'\); conversely, \(\mathfrak{a}\) is then the complement of \(\mathfrak{a}'\), and \(\Delta(\mathfrak{a})\Delta(\mathfrak{a}')=1\). If we also combine the theorems there on complementary systems with Theorem VII in \Go{en-V94-s172}{§ 172}, we get the important theorems
\[(\mathfrak{a}, \mathfrak{b})=(\mathfrak{b}', \mathfrak{a}'), (\mathfrak{a}+\mathfrak{b})'=\mathfrak{a}'-\mathfrak{b}', (\mathfrak{a}\omega)'=\mathfrak{a}'\omega^{-1}, (\mathfrak{a}\mathfrak{b})'=\mathfrak{a}':\mathfrak{b},\]
which I pursue further in my paper \emph{Ueber die Discriminanten endlicher Körper} (cited in \Go{en-V94-s167}{§ 167}).}. Now let us make just one further assumption, that \(\mathfrak{a}\) is \emph{divisible} by \(\mathfrak{b}\); then the coefficients \(c_{r,s}\) in (6) are integers, and since (by \Go{en-V94-s172}{§ 172}, VII) their determinant satisfies \(C=\pm(\mathfrak{b}, \mathfrak{a})\), equation (7) takes the form \(\Delta(\mathfrak{a})=(\mathfrak{b}, \mathfrak{a})^2\Delta(\mathfrak{b})\). Finally, if \(\mathfrak{a}\), \(\mathfrak{b}\) are two \emph{arbitrary} modules of the form (8), then, since \((\mathfrak{a}, \mathfrak{a}-\mathfrak{b})=(\mathfrak{a}, \mathfrak{b})\), we get from this the most general theorem: \NFolio{V94}{537}\[\Delta(\mathfrak{a}-\mathfrak{b})=(\mathfrak{a}, \mathfrak{b})^2\Delta(\mathfrak{a})=(\mathfrak{b}, \mathfrak{a})^2\Delta(\mathfrak{b}). \tag{9}\]
At the same time, using (7) and (4), we get the theorems\Fn{Cf. the notes on pp. 522, 511.}:
\[\frac{(\mathfrak{b}, \mathfrak{a})}{(\mathfrak{a}, \mathfrak{b})}=\sqrt{\frac{\Delta(\mathfrak{a})}{\Delta(\mathfrak{b})}}=\pm C,\tag{10}\]
\[(\mathfrak{b}, \mathfrak{c})(\mathfrak{c}, \mathfrak{a})(\mathfrak{a}, \mathfrak{b})=(\mathfrak{c}, \mathfrak{b})(\mathfrak{a}, \mathfrak{c})(\mathfrak{b}, \mathfrak{a}),\tag{11}\]
\[\frac{(\mathfrak{a}, \mathfrak{a}\omega)}{(\mathfrak{a}\omega, \mathfrak{a})}=\sqrt{\frac{\Delta(\mathfrak{a}\omega)}{\Delta(\mathfrak{a})}}=\pm N(\omega); \tag{12}\]
and if \((\mathfrak{a}\omega, \mathfrak{a})=1\), so that \(\mathfrak{a}\omega>\mathfrak{a}\) and hence \(\omega\) is a number of the order \(\mathfrak{a}^0\), then \((\mathfrak{a}, \mathfrak{a}\omega)=\pm N(\omega)\).~---

All numbers in the field \(\Omega\) are \emph{algebraic} and are therefore either \emph{integral} or \emph{fractional} numbers. We denote by \(\mathfrak{o}\) \emph{the collection of all integers of the field} \(\Omega\), and our task is to develop \emph{the laws of divisibility of numbers} within this domain \(\mathfrak{o}\). Since the sums, differences, and products of any two such numbers are again integers (by \Go{en-V94-s173}{§ 173}, IV) and are contained in \(\Omega\), hence also in \(\mathfrak{o}\), it follows that \(\mathfrak{o}\) is a \emph{module} and that \(\mathfrak{o}^2>\mathfrak{o}\); and since all rational numbers are contained in \(\Omega\), so that \(\mathfrak{z}>\mathfrak{o}\) as well, this module \(\mathfrak{o}\) is (by \Go{en-V94-s170}{§ 170}) an \emph{order}, hence
\[\mathfrak{o}^2=\mathfrak{o}. \tag{13}\]

The first thing we need is a clear view of the extent of this domain of numbers \(\mathfrak{o}\). To begin with, it is easy to see that we can always find, and in infinitely many ways, an \emph{integral basis}, that is, a basis of \(\Omega\) consisting entirely of \emph{integers}. For once we have chosen an arbitrary irreducible system of \(n\) numbers \(\omega_1\), \(\omega_2 \ldots \omega_n\) from \(\Omega\), there are (by \Go{en-V94-s173}{§ 173}, I) \(n\) natural numbers \(c_1\), \(c_2 \ldots c_n\) such that the \(n\) products \(\alpha_r=c_r\omega_r\) are integers, and these obviously form an irreducible system as well. If we take this system as a basis of \(\Omega\), it is clear that all the numbers \(\omega\) in (5) whose coordinates \(x_r\) are integers, that is, all numbers of the module \(\mathfrak{a}\) in (8), are certainly integers, so that \(\mathfrak{a}\) is \emph{divisible} \emph{by} \(\mathfrak{o}\); we will call every such module \(\mathfrak{a}\) an \emph{integral} module.

\NFolio{V94}{538}Since, further, all numbers conjugate to an integer are likewise integers (by \Go{en-V94-s173}{§ 173}, VIII), the rational and nonzero discriminant \(\Delta(\mathfrak{a})\) is necessarily an \emph{integer}, because by (3) it is formed entirely from integers \(\alpha_r^{(s)}\) by addition, subtraction, and multiplication. Now if \(\omega\) is any number in \(\mathfrak{o}\), then by (5) it can always be expressed in the form
\[\omega=\frac{m_1\alpha_1+m_2\alpha_2+\cdots+m_n\alpha_n}{m},\tag{14}\]
where \(m\), \(m_1\), \(m_2 \ldots m_n\) are rational integers \emph{with no common divisor}, the first of which, \(m\), may be taken to be positive; then (by \Go{en-V94-s172}{§ 172}, III) obviously \(\mathfrak{a}-[\omega]=[m\omega]\), and if we put \(\mathfrak{b}=\mathfrak{a}+[\omega]\), then \(m=(\mathfrak{b}, \mathfrak{a})\), and \((\mathfrak{a}, \mathfrak{b})=1\), so by (9) we have
\[\Delta(\mathfrak{a})=m^2\Delta(\mathfrak{b}); \tag{15}\]
and since the module \(\mathfrak{b}\) is certainly again of the form (8), and is in fact an integral module, we can state the following theorem:

I. \emph{If \(\mathfrak{a}\) is a finite integral module whose basis is also a basis of the field \(\Omega\), and if \(m\) is the least natural factor by which an integer \(\omega\) is turned into a number \(m\omega\) of the module \(\mathfrak{a}\), then the discriminant \(\Delta(\mathfrak{a})\) is divisible by \(m^2\), and the quotient is the discriminant \(\Delta(\mathfrak{b})\) of the integral module \(\mathfrak{b}=\mathfrak{a}+[\omega]\).}

Now since the discriminants of all these modules \(\mathfrak{a}\), \(\mathfrak{b} \ldots\) are nonzero rational integers, there must also be a module \(\mathfrak{a}\) of this kind whose discriminant \(\Delta(\mathfrak{a})\) is, in absolute value, a \emph{minimum}; and it is clear from the preceding theorem that every integer \(\omega\) must belong to this integral module \(\mathfrak{a}\), so that we must have \(\mathfrak{a}=\mathfrak{o}\). We have thus arrived at the following fundamental theorem:

II. \emph{The collection \(\mathfrak{o}\) of all integers of a field \(\Omega\) of finite degree is a finite module whose basis is also a basis of \(\Omega\).}

Next to the \emph{degree \(n\)}, this minimal discriminant is of the greatest importance for the nature of the field \(\Omega\); we will therefore call it the \emph{fundamental number} or the \emph{discriminant of} \(\Omega\) and always denote it by \(D\), thus setting
\[D=\Delta(\mathfrak{o});\tag{16}\]
\NFolio{V94}{539}for every integral module \(\mathfrak{a}\) of the kind just described, the following theorem then holds by (9):
\[\Delta(\mathfrak{a})=D(\mathfrak{o}, \mathfrak{a})^2. \tag{17}\]

In the simplest case \(n=1\), where \(\Omega\) is the field \(R\) of the rational numbers, so that \(\mathfrak{o}=\mathfrak{z}=[1]\), we must set \(D=1\).

To illustrate this, let us take the example that comes first to hand, the case of a \emph{quadratic} field \(\Omega\). Any root \(\theta\) of an irreducible quadratic equation can be put in the form \(a+b\sqrt{d}\), where \(d\) is a positive or negative rational integer that is divisible by no square (other than \(1\)) and is not \(=+1\) either, while \(a\), \(b\) are rational numbers, the latter nonzero. All numbers contained in \(\Omega\), that is, expressible rationally in terms of \(\theta\), are then of the form \(\alpha=t+u\sqrt{d}\), where \(t\), \(u\) are arbitrary rational numbers. Under the nonidentical permutation of the field, \(\sqrt{d}\) goes to \(-\sqrt{d}\), and so \(\alpha\) goes to the conjugate number \(\alpha'=t-u\sqrt{d}\), which also belongs to \(\Omega\); hence \(\Omega\) is a normal field (\Go{en-V94-s166}{§ 166}). The integers \(1\) and \(\sqrt{d}\) are independent of each other, and since their discriminant
\[\Delta(1, \sqrt{d})=\begin{vmatrix} 1, & \sqrt{d} \\ 1, & -\sqrt{d} \end{vmatrix}^2=4d\]
is not divisible by any square number \(m^2\) other than \(1\) and \(4\), we conclude from the theorems above that the fundamental number \(D\) of the field is either \(=4d\) or \(=d\); the latter occurs if and only if there is an integer \(\omega=1/2(x+y\sqrt{d})\) in \(\Omega\), where \(x\), \(y\) are rational integers that are not both even. To test this possibility, we may take these numbers \(x\), \(y\) to have already been reduced to their least residues \(0\) or \(1\) modulo \(2\); obviously \(y\) cannot be \(=0\), for then we would also have to have \(x=0\). Of the two remaining numbers \(\omega=1/2\sqrt{d}\) and \(\omega=1/2(1+\sqrt{d})\), the former is fractional because its square is not an integer; the latter satisfies the irreducible equation
\[\omega^2-\omega+1/4(1-d)=0\]
and so is an integer if and only if \(d\equiv 1\Mod{4}\). Thus we have:
\[\mathfrak{o}=[1, \sqrt{d}], D=4d, \text{ if } d\equiv 2 \text{ or } 3\Mod{4}\tag{18}\]
\[\mathfrak{o}=\left[1, \frac{1+\sqrt{d}}{2}\right], D=d, \text{ if } d\equiv 1\Mod{4}\tag{19}\]
\NFolio{V94}{540}and in both cases
\[\mathfrak{o}=\left[1, \frac{D+\sqrt{D}}{2}\right]. \tag{20}\]

There are 61 quadratic fields whose fundamental numbers \(D\) are less than 100 in absolute value; among these numbers \(D\) there are 30 positive numbers:
\[\begin{gathered} 5, 8, 12, 13, 17, 21, 24, 28, 29, 33, 37, 40, 41, 44, 53, \\ 56, 57, 60, 61, 65, 69, 73, 76, 77, 85, 88, 89, 92, 93, 97,\end{gathered}\]
and the absolute values of the 31 negative numbers \(D\) are:
\[\begin{gathered} 3, 4, 7, 8, 11, 15, 19, 20, 23, 24, 31, 35, 39, 40, 43, 47, \\ 51, 52, 55, 56, 59, 67, 68, 71, 79, 83, 84, 87, 88, 91, 95. \end{gathered}\]
The fundamental number of the field \(J\) (\Go{en-V94-s159}{§ 159}) is \(=-4\)\Fn{To give some idea at this point of the significance of the fundamental number \(D\), we will simply point out that (by § 52, I--IV) the natural prime numbers \(p\) for which \(d\) is a quadratic residue always lie in arithmetic progressions with least common difference \(D\); these numbers \(p\) lose their true prime character in the quadratic field \(\Omega\), and the law stated in \emph{this} form applies to the number \(p=2\) as well (cf. \Go{en-V94-s186}{§ 186}). This law of distribution into arithmetic progressions, derived from the law of reciprocity, is intimately connected with the fact that \(\Omega\) is a divisor of the cyclotomic field \(R(\theta)\) that arises from the equation \(\theta^D=1\), whereas from any equation \(\theta^m=1\) whose degree \(m\) is \(<D\) in absolute value we always get a field \(R(\theta)\) that does \emph{not} contain the number \(\sqrt{d}\).}.

\Head{\SecMark{V94-s176}{§ 176}§. 176.}
The domain \(\mathfrak{o}\) of all integers \(\omega\) contained in a field \(\Omega\) of degree \(n\), the only numbers we will deal with in what follows, has some general properties that correspond exactly to those of the particular domains \([1]\) and \([1, i]\) we considered earlier. We will first follow this analogy and then bring out the essentially new phenomenon that will force us to introduce new concepts.

We repeat first that the numbers \(\omega\), which include all rational integers, are closed under addition, subtraction, and multiplication; if, further, of two such numbers \(\lambda\), \(\mu\) the former is \emph{divisible} by the latter \NFolio{V94}{541}(\Go{en-V94-s174}{§ 174}), then \(\lambda=\mu\nu\), and the number \(\nu\) belongs to the same domain \(\mathfrak{o}\). It is also clear that the two \emph{elementary theorems} of divisibility we proved earlier (\Go{en-V94-s174}{§ 174}, I and II) for the domain of all algebraic integers hold in \(\mathfrak{o}\).

The trace \(S(\mu)\) and the norm \(N(\mu)\) of a number \(\mu\) of the domain \(\mathfrak{o}\) are rational \emph{integers}, since they are formed by addition and multiplication from the \(n\) numbers conjugate to \(\mu\), which (by \Go{en-V94-s173}{§ 173}, VIII) are likewise integers. At the same time, the theorem (proved in \Go{en-V94-s167}{§ 167}, (4))
\[N(\mu\nu)=N(\mu)N(\nu)\tag{1}\]
gives us the following theorem, which we will often use but whose converse does not hold:

I. \emph{If \(\lambda\) is divisible by \(\mu\), then \(N(\lambda)\) is also divisible by \(N(\mu)\).}

The norm has a very important significance, which is connected with the following concept. Two numbers \(\alpha\), \(\beta\) are called \emph{congruent} with respect to the number \(\mu\), the \emph{modulus}, if their difference \(\alpha-\beta\) is divisible by \(\mu\), and we express this by the \emph{congruence}
\[\alpha\equiv\beta\Mod{\mu}; \tag{2}\]
on the other hand, we call the numbers \(\alpha\), \(\beta\), \(\gamma \ldots\) \emph{incongruent} modulo \(\mu\) if none of them is congruent to any of the others. Since our numbers \(\omega\) are closed under addition, subtraction, and multiplication, as we noted above, we may add, subtract, and multiply arbitrarily many such congruences with one and the same modulus \(\mu\), just as we do equations (cf. § 17). Now since \emph{the collection of all numbers divisible by \(\mu\)}, namely \(\omega\mu\), is obviously identical to the \emph{module} \(\mathfrak{o}\mu\) (\Go{en-V94-s170}{§ 170}), congruence (2) agrees exactly with
\[\alpha\equiv\beta\Mod{\mathfrak{o}\mu}, \tag{3}\]
and consequently the total number of incongruent numbers modulo \(\mu\) is also the number \((\mathfrak{o}, \mathfrak{o}\mu)\) of all the number classes with respect to the module \(\mathfrak{o}\mu\) that make up \(\mathfrak{o}\); since, further, \(\mathfrak{o}\mu>\mathfrak{o}\), so that \((\mathfrak{o}\mu, \mathfrak{o})=1\), we have the following theorem by (12) in \Go{en-V94-s175}{§ 175}:

II. \emph{The total number of incongruent numbers modulo \(\mu\) is}
\[(\mathfrak{o}, \mathfrak{o}\mu)=\pm N(\mu). \tag{4}\]

Here it is assumed that \(\mu\), and hence also \(N(\mu)\), is nonzero; but if \(\mu\) is zero, the \NFolio{V94}{542}number of incongruent numbers is obviously infinite, and equation (4) remains correct if \((\mathfrak{o}, \mathfrak{o}\mu)\) is again set \(=0\) (\Go{en-V94-s171}{§ 171}); we will, however, exclude this uninteresting case in what follows. Considering modules of the form \(\mathfrak{o}\mu\) will continue to be of great service to us, and their importance for our task is already apparent in the following theorem:

III. \emph{Divisibility of the number \(\lambda\) by the number \(\mu\) is equivalent to divisibility of the module \(\mathfrak{o}\lambda\) by the module \(\mathfrak{o}\mu\), that is, to \(\mathfrak{o}\lambda>\mathfrak{o}\mu\).}

This is immediately clear; for if \(\lambda\) is divisible by \(\mu\), then by the second elementary theorem of divisibility every number \(\varkappa\) divisible by \(\lambda\), that is, contained in \(\mathfrak{o}\lambda\), is also divisible by \(\mu\) and thus contained in \(\mathfrak{o}\mu\), so that \(\mathfrak{o}\lambda>\mathfrak{o}\mu\); and conversely, if \(\mathfrak{o}\lambda>\mathfrak{o}\mu\), then every number contained in \(\mathfrak{o}\lambda\), for example \(\lambda\) itself, is also contained in \(\mathfrak{o}\mu\), that is, divisible by \(\mu\), which was to be proved.

To apply this at once, we recall the theorem \((\mathfrak{a}, \mathfrak{b})\mathfrak{a}>\mathfrak{b}\) (\Go{en-V94-s171}{§ 171}, I), which holds for two arbitrary modules \(\mathfrak{a}\), \(\mathfrak{b}\); if we set \(\mathfrak{a}=\mathfrak{o}\), \(\mathfrak{b}=\mathfrak{o}\mu\), then (4) gives us the theorem:

IV. \emph{The norm of the number \(\mu\) is divisible by \(\mu\).}

But this also follows directly from the fact that \(N(\mu)\) is the product of the \(n\) numbers conjugate to \(\mu\), all of which are therefore integers, and one of which is \(=\mu\); hence
\[N(\mu)=\mu\nu,\tag{5}\]
where \(\nu\) is the product of the remaining \(n-1\) factors, and thus an integer, which we will call the \emph{supplement}\Fn{In earlier editions I called \(\nu\) the number \emph{adjoined} to \(\mu\), but that seems unsuitable, since Galois gave this word quite a different meaning (\Go{en-V94-s160}{§ 160}).} of the number \(\mu\). Since \(N(\mu)\) is a rational number, so that \(NN(\mu)=N(\mu)^n\), (1) gives
\[N(\nu)=N(\mu)^{n-1}.\tag{6}\]

We note also that to each number \(\mu\) there corresponds (by \Go{en-V94-s167}{§ 167}) a definite function of a variable \(t\), defined by
\[\begin{aligned}f(t)&=(t-\mu')(t-\mu'')\ldots(t-\mu^{(n)})\\&=t^n+a_1t^{n-1}+\cdots+a_{n-1}t+a_n,\end{aligned}\tag{7}\]
\NFolio{V94}{543}and that in our case its coefficients \(a_r\) are rational \emph{integers}; in particular,
\[S(\mu)=-a_1;\quad N(\mu)=(-1)^na_n,\tag{8}\]
and since \(f(\mu)=0\), we get Theorem IV again from this, along with the expression for the supplement \(\nu\) given by the equation
\[(-1)^{n-1}\nu=\mu^{n-1}+a_1\mu^{n-2}+\cdots+a_{n-1}.\tag{9}\]

If \(\varepsilon\) is any \emph{unit} (contained in \(\mathfrak{o}\)), that is, a number that divides every integer (\Go{en-V94-s174}{§ 174}), then \(\mathfrak{o}\) is divisible by \(\mathfrak{o}\varepsilon\), and hence
\[\mathfrak{o}\varepsilon=\mathfrak{o},\tag{10}\]
because \(\mathfrak{o}\varepsilon\) is also divisible by \(\mathfrak{o}\); conversely, if a number \(\varepsilon\) satisfies this condition (10), then it is obviously contained in \(\mathfrak{o}\) and is in fact a unit, since the number 1 in \(\mathfrak{o}\), and hence every integer, is divisible by \(\varepsilon\)\Fn{More generally, if \(\mathfrak{a}\) is any nonzero finite module and \(\mathfrak{a}\varepsilon=\mathfrak{a}\), then \(\varepsilon\) is a unit contained in the order \(\mathfrak{a}^0\), and conversely every such unit \(\varepsilon\) satisfies the condition \(\mathfrak{a}\varepsilon=\mathfrak{a}\).}. By (4), this condition (10), which characterizes every unit \(\varepsilon\) in \(\mathfrak{o}\), is entirely equivalent to the following:
\[N(\varepsilon)=\pm1.\tag{11}\]
But the same thing can also be seen as follows: if \(\varepsilon\) is a unit and so divides the number 1, then (by I) the rational integer \(N(\varepsilon)\) also divides \(N(1)\), that is, 1, and is therefore \(=\pm1\); conversely, if an integer \(\varepsilon\) satisfies condition (11), it also divides the number 1 (by IV), and so is a unit.

Consider now a number \(\mu\) that is nonzero and not a unit. Then \(N(\mu)\) is \(\geqq2\) in absolute value, and conversely; every such number \(\mu\) is certainly divisible by all units \(\varepsilon\), and also by all numbers \(\varepsilon\mu\) associated with \(\mu\). There are now two possibilities: if the number \(\mu\) has no divisor in \(\mathfrak{o}\) other than the numbers \(\varepsilon\) and \(\varepsilon\mu\) just mentioned, then \(\mu\) is called \emph{indecomposable} (in \(\mathfrak{o}\), which is always to be understood); on the other hand, it is to be called \emph{decomposable} if it has a divisor \(\alpha\) distinct from the numbers \(\varepsilon\) and \(\varepsilon\mu\). In the latter case \(\mu=\alpha\beta\), and clearly \(\beta\) too can be neither a unit nor associated with \(\mu\), since otherwise \(\alpha\) would be associated either with \NFolio{V94}{544}\(\mu\) or with 1; since, further, \(N(\mu)=N(\alpha)N(\beta)\), it follows that, in absolute value, \(N(\mu)>N(\alpha)>1\). If we now decompose \(\alpha\) and \(\beta\) further, where possible, into factors that are not units, and go on in this way, the property of the norms just stated shows that this decomposition must come to an end after a finite number of steps; thus, while the field consisting of \emph{all} algebraic numbers admits unrestricted decomposability of the integers (\Go{en-V94-s174}{§ 174}), for every field \(\Omega\) of \emph{finite} degree the following theorem holds:

V. \emph{Every decomposable number can be expressed as a product of a finite number of indecomposable factors.}

This operation of decomposing a number \(\mu\) is entirely analogous to the one we described earlier for the fields \(R\) and \(J\) (§§ 8 and 159); but in those two particular cases the final result was more definite than the one we have reached here, for we could then prove that the system of indecomposable factors of \(\mu\) was essentially determined and unique, provided that two associated numbers were not counted as essentially different. For both fields, this proof rested on the property of their indecomposable numbers that we will call \emph{prime character}, but which in an \emph{arbitrary} field \(\Omega\) of finite degree is by no means necessarily bound up with indecomposability. To mark this distinction briefly, we contrast the above division of the numbers \(\omega\) into decomposable and indecomposable numbers with the following:

A nonzero number \(\mu\) that is not a unit is to be called a \emph{prime number} (in \(\mathfrak{o}\)) if the product of any two numbers \(\omega\) not divisible by \(\mu\) is not divisible by \(\mu\) either\Fn{Thus if \(\alpha\beta\) is divisible by the prime number \(\mu\), then at least one of the two factors \(\alpha\), \(\beta\) is divisible by \(\mu\). --- It follows easily from this definition that the least natural number \(p\) divisible by \(\mu\) is a prime number in \(R\), and that \(\pm N(\mu)=p^f\); the exponent \(f\), which is always \(>0\) and \(\leqq n\), may be called the \emph{degree} of the prime number \(\mu\). The converse of this theorem is not valid in general, but the following theorem, which is likewise easy to prove, does hold: if \(N(\mu)\) is a prime number in \(R\), then \(\mu\) is a prime number (of the first degree) in \(\Omega\).}; if, however, there are two numbers \(\omega\) not divisible by \(\mu\) \NFolio{V94}{545}whose product is divisible by \(\mu\), then \(\mu\) is to be called a \emph{composite number}.

It is immediately clear that every decomposable number is certainly also a composite number, and so every prime number is certainly indecomposable. In the two particular cases of the fields \(R\) and \(J\), the two classifications coincide completely, that is, every indecomposable number is also a prime number, and every composite number is also decomposable, and we can see at once that this is precisely why the decomposition of a number into indecomposable factors was unique and completely determined (§§ 8 and 159); decompositions will therefore have the same definiteness in all fields \(\Omega\) in which the concepts of indecomposable number and prime number coincide completely. But as soon as there is an indecomposable number \(\mu\) that is not a prime number and is therefore composite, there are two numbers \(\alpha\), \(\beta\) not divisible by \(\mu\) whose product \(\gamma\) is divisible by \(\mu\) and thus of the form \(\mu\nu\); however we may have decomposed the numbers \(\alpha\), \(\beta\), \(\nu\) into indecomposable factors, if they are decomposable, the equations
\[\gamma=\alpha\beta\text{ and }\gamma=\mu\nu\]
give \emph{two} decompositions of the same number \(\gamma\) into indecomposable factors, and these two decompositions are \emph{essentially different}, because not a single factor of the numbers \(\alpha\) and \(\beta\), which are not divisible by \(\mu\), can be associated with \(\mu\).

Kummer came across such a phenomenon in his investigations of the domains of numbers \(\mathfrak{o}\) that arise from the problem of dividing the circle; but by introducing his \emph{ideal numbers} he succeeded in overcoming the great difficulties connected with it. This creation of new numbers rests on an idea that, for our case above, can be put roughly as follows. If the numbers \(\alpha\), \(\beta\), \(\mu\), \(\nu\), which are related by the equation
\[\alpha\beta=\mu\nu,\tag{12}\]
were \emph{rational} integers and moreover had no common divisor, then the laws of divisibility that hold in \(R\) would give a \emph{decomposition} of these numbers into rational factors, namely \NFolio{V94}{546}\[\alpha=\alpha_1\alpha_2,\quad \beta=\beta_1\beta_2,\quad \mu=\alpha_1\beta_2,\quad \nu=\beta_1\alpha_2,\tag{13}\]
and \(\alpha_1\) would be relatively prime to \(\beta_1\), and \(\alpha_2\) likewise relatively prime to \(\beta_2\); even if we had not actually carried out this decomposition, and thus did not yet know the four rational integers \(\alpha_1\), \(\alpha_2\), \(\beta_1\), \(\beta_2\), they would still be \emph{essentially} determined, and, what matters most, with the help of the \emph{given} numbers \(\alpha\), \(\beta\), \(\mu\), \(\nu\) alone we would be fully able to decide whether an arbitrary rational integer \(\omega\) is \emph{divisible} by one of the unknown numbers, for example by \(\alpha_1\), or not; for obviously the congruence
\[\omega\equiv0\Mod{\alpha_1}\tag{14}\]
is entirely equivalent to each of the two congruences
\[\beta\omega\equiv0\Mod{\mu},\quad \nu\omega\equiv0\Mod{\alpha}.\tag{15}\]

In fact, we are dealing not with rational numbers but with numbers \(\alpha\), \(\beta\), \(\mu\), \(\nu\) belonging to the domain \(\mathfrak{o}\), and since the number \(\mu\) is indecomposable and neither of the numbers \(\alpha\), \(\beta\) is divisible by \(\mu\), no decomposition of the form (13) actually exists within \(\mathfrak{o}\); but even though a number like \(\alpha_1\) is not present in \(\mathfrak{o}\), we may still, with Kummer, bring such a number \(\alpha_1\) into the investigation as an \emph{ideal} factor of the \emph{actual} number \(\mu\). This ideal number \(\alpha_1\) never appears on its own, to be sure, but together with other numbers \(\alpha_2\), \(\beta_2\), likewise ideal, it can produce actual numbers \(\alpha\), \(\mu\) of the domain \(\mathfrak{o}\), and above all the \emph{divisibility} of an arbitrary actual number \(\omega\) by the ideal number \(\alpha_1\) can be defined with complete clarity, namely by either of the two congruences (15) above.

We will call such a fictitious number \(\alpha_1\) an \emph{ideal prime number} if any two numbers not divisible by \(\alpha_1\) give a product that is likewise not divisible by \(\alpha_1\); we can also introduce \emph{powers} of such prime numbers and define divisibility of an arbitrary actual number \(\omega\) by \(\alpha_1^r\) by taking the congruence
\[\omega\equiv0\Mod{\alpha_1^r}\]
to be equivalent to each of the two congruences
\[\beta^r\omega\equiv0\Mod{\mu^r},\quad \nu^r\omega\equiv0\Mod{\alpha^r}.\]
\NFolio{V94}{547}The following simple example, already mentioned in §§ 16, 159, may serve to illustrate this\Fn{The same example is treated in more detail in my paper \emph{Sur la théorie des nombres entiers algébriques}, \Go{en-F76-s7}{§§ 7}--12 (Paris 1877; reprinted from Darboux and Hoüel's Bulletin des Sciences math. et astron., \(1\)st series, vol. XI, and \(2\)nd series, vol. I).}.

The quadratic field \(\Omega\) that arises from a root \(\theta\) of the equation
\[\theta^2+5=0\tag{16}\]
has fundamental number \(D=-20\), and the finite module
\[\mathfrak{o}=[1, \theta]\tag{17}\]
is (by \Go{en-V94-s175}{§ 175}) the collection of all integers
\[\omega=x+y\theta\tag{18}\]
contained in \(\Omega\), where \(x\), \(y\) are arbitrary rational integers. Since it follows that
\[N(\omega)=\omega\omega'=(x+y\theta)(x-y\theta)=x^2+5y^2,\tag{19}\]
the two numbers \(\pm1\) are the only units. Now the four numbers
\[\alpha=3,\quad \beta=7,\quad \mu=1+2\theta,\quad \nu=1-2\theta\tag{20}\]
are related by equation (12), and they are all \emph{indecomposable}; for if, for example, \(\alpha=3=\alpha_1\alpha_2\), and neither of the two integers \(\alpha_1\), \(\alpha_2\) were a unit, it would follow from \(N(\alpha)=9=N(\alpha_1)N(\alpha_2)\) that we must have \(N(\alpha_1)=N(\alpha_2)=3\), which is impossible by (19); and the indecomposability of the other three numbers \(\beta\), \(\mu\), \(\nu\) could be proved in the same way\Fn{Cf. §§ 71, 159.}. We will therefore introduce four \emph{ideal} numbers \(\alpha_1\), \(\alpha_2\), \(\beta_1\), \(\beta_2\) and define them so that an arbitrary number \(\omega\) is said to be \emph{divisible} by \(\alpha_1\), \(\alpha_2\), \(\beta_1\), \(\beta_2\) if the corresponding congruence
\[\nu\omega\equiv0\Mod{3},\tag{\(\alpha_1\)}\]
\[\mu\omega\equiv0\Mod{3},\tag{\(\alpha_2\)}\]
\[\mu\omega\equiv0\Mod{7},\tag{\(\beta_1\)}\]
\[\nu\omega\equiv0\Mod{7}\tag{\(\beta_2\)}\]
holds. By (18) and (20), however, we have
\[\begin{aligned}\nu\omega&=(x+10y)+(y-2x)\theta\\\mu\omega&=(x-10y)+(y+2x)\theta,\end{aligned}\tag{21}\]
\NFolio{V94}{548}and the preceding congruences become
\[x+y\equiv0\Mod{3},\tag{\(\alpha_1\)}\]
\[x-y\equiv0\Mod{3},\tag{\(\alpha_2\)}\]
\[x-3y\equiv0\Mod{7},\tag{\(\beta_1\)}\]
\[x+3y\equiv0\Mod{7}.\tag{\(\beta_2\)}\]
If, further, we set \(\omega_1=x_1+y_1\theta\), then \(\omega\omega_1=x_2+y_2\theta\), where \(x_2=xx_1-5yy_1\), \(y_2=xy_1+yx_1\), and hence, for example,
\[x_2+y_2\equiv(x+y)(x_1+y_1)\Mod{3};\]
it follows from this and \((\alpha_1)\) that the product \(\omega\omega_1\) is divisible by the ideal number \(\alpha_1\) if and only if at least one of the two factors \(\omega\), \(\omega_1\) is divisible by \(\alpha_1\), and so we will call \(\alpha_1\) an ideal \emph{prime number}; exactly the same holds, as is easy to see, for the other three ideal numbers \(\alpha_2\), \(\beta_1\), \(\beta_2\) as well. Since, further, the number \(\mu\) is divisible by \(\alpha_1\) and not divisible by \(\alpha_2\), and likewise the number \(\nu\) is divisible by \(\alpha_2\) and not divisible by \(\alpha_1\), the two ideal prime numbers \(\alpha_1\), \(\alpha_2\) are to be counted as \emph{distinct}, and in the same sense the numbers \(\beta_1\), \(\beta_2\) are distinct from each other and from \(\alpha_1\), \(\alpha_2\). Now it follows from \((\alpha_1)\) and \((\alpha_2)\) that a number \(\omega\) is divisible by the number \(\alpha=3\) if and only if it is divisible by both \(\alpha_1\) and \(\alpha_2\); and since \(\alpha_1\), \(\alpha_2\) are to be taken as two distinct ideal prime numbers, by analogy with the theory of rational numbers we will treat the number \(\alpha=3\) as \emph{essentially} identical with the \emph{product} of these numbers \(\alpha_1\), \(\alpha_2\), and thus in this sense put \(\alpha=\alpha_1\alpha_2\); the other three equations in (13) could be justified in the same way, and these decompositions of the numbers \(\alpha\), \(\beta\), \(\mu\), \(\nu\) into ideal \emph{factors} \(\alpha_1\), \(\alpha_2\), \(\beta_1\), \(\beta_2\) would find a fine \emph{confirmation} in (12).

With the introduction of these and infinitely many other ideal prime numbers, as well as their powers, the theory of this domain of numbers \(\mathfrak{o}\) takes on an admirable simplicity; in fact, we arrive in this way at the surprising result that the general laws of divisibility that govern the theory of rational (and likewise of complex) numbers, and that threatened to lose their validity in our domain \(\mathfrak{o}\), are now completely restored. Every number \(\omega\) of the domain \(\mathfrak{o}\) can be treated as a product of completely determined powers of actual or ideal prime numbers, \NFolio{V94}{549}and it divides a second number if and only if the latter is divisible by each such power.

We must content ourselves here with this attempt to explain the basic idea of Kummer's creation; for even in the simple example chosen here, it would soon become clear that carrying out this investigation with complete clarity and rigor presents some difficulties, not serious ones, to be sure, but somewhat cumbersome to remove. Such difficulties are much greater when we pass to fields of higher degree, or go so far as to investigate, as is our real task, the general laws of divisibility that hold for \emph{every} field \(\Omega\) of finite degree. Because of these difficulties, which it would take us too far afield to discuss more closely\Fn{Cf. the introduction to the paper \emph{Sur la théorie des nombres entiers algébriques.}}, we will dispense altogether with introducing \emph{ideal numbers} in what follows and base our theory on another concept, the concept of the \emph{ideal}, by which we will always mean a system of infinitely many \emph{actual} numbers with certain characteristic properties.

It will be good to illustrate this concept with our example above. By \((\alpha_1)\), the necessary and sufficient condition for an integer \(\omega=x+y\theta\) to be divisible by the ideal prime number \(\alpha_1\) is that \(x\equiv2y\Mod{3}\), and so \(x=3z+2y\), where \(z\) is an arbitrary rational integer; every such number \(\omega\) is therefore of the form \(3z+(2+\theta)y\). So if we denote by \(\mathfrak{a}_1\) the collection of \emph{all} numbers \(\omega\) divisible by \(\alpha_1\), then
\[\mathfrak{a}_1=[3, 2+\theta],\tag{22}\]
and we find in the same way that the collections of all numbers divisible by \(\alpha_2\), \(\beta_1\), \(\beta_2\), in that order, are the modules
\[\mathfrak{a}_2=[3, 1+\theta],\quad \mathfrak{b}_1=[7, 3+\theta],\quad \mathfrak{b}_2=[7, 4+\theta].\tag{22}\]
If we now also form the collections
\[\begin{aligned}&\mathfrak{o}\alpha=[3, 3\theta],\quad \mathfrak{o}\beta=[7, 7\theta],\\&\mathfrak{o}\mu=[1+2\theta, -10+\theta],\quad \mathfrak{o}\nu=[1-2\theta, 10+\theta]\end{aligned}\tag{23}\]
of numbers divisible by \(\alpha\), \(\beta\), \(\mu\), \(\nu\), with the numbers in the last two collections given by (21), it is easy to see that these eight modules are related by the equations \NFolio{V94}{550}\[\mathfrak{o}\alpha=\mathfrak{a}_1\mathfrak{a}_2,\quad \mathfrak{o}\beta=\mathfrak{b}_1\mathfrak{b}_2,\quad \mathfrak{o}\mu=\mathfrak{a}_1\mathfrak{b}_2,\quad \mathfrak{o}\nu=\mathfrak{b}_1\mathfrak{a}_2.\tag{24}\]
At first, to be sure, the products on the right, each formed from two two-term modules, appear as the four-term modules
\[\begin{aligned}\mathfrak{a}_1\mathfrak{a}_2&=[9, 3+3\theta, 6+3\theta, -3+3\theta]\\\mathfrak{b}_1\mathfrak{b}_2&=[49, 21+7\theta, 28+7\theta, 7+7\theta]\\\mathfrak{a}_1\mathfrak{b}_2&=[21, 12+3\theta, 14+7\theta, 3+6\theta]\\\mathfrak{b}_1\mathfrak{a}_2&=[21, 7+7\theta, 9+3\theta, -2+4\theta],\end{aligned}\]
but these, and also the modules \(\mathfrak{o}\mu\), \(\mathfrak{o}\nu\), can be reduced by the method given in \Go{en-V94-s172}{§ 172} to two-term modules of the form \([a, b+c\theta]\), where \(a\), \(b\), \(c\) are rational integers. This reduction has already been carried out in the examples there, where we need only set \(\omega_1=1\), \(\omega_2=\theta\), and it gives equations (24). Obviously these decompositions (24), which deal only with numbers actually contained in \(\mathfrak{o}\), provide a complete substitute for the decompositions (13), which cannot possibly be carried out within this domain \(\mathfrak{o}\).

\Head{\SecMark{V94-s177}{§ 177}§. 177.}
The example we have just treated suggests that the peculiar gaps that appear when we investigate the divisibility of the numbers \(\omega\) within a domain \(\mathfrak{o}\), and that show a certain incompleteness in it, can be filled if, instead of the \emph{individual} numbers \(\omega\) in \(\mathfrak{o}\), we introduce whole \emph{systems} of such numbers. If \(\mu\) is a fixed nonzero number in \(\mathfrak{o}\), the most natural thing to consider is the system \(\mathfrak{m}=\mathfrak{o}\mu\) of \emph{all numbers \(\omega\mu\) divisible by \(\mu\)}, which we discussed in the preceding section. We will state once more the elementary theorems of divisibility mentioned there, this time as properties of every such system \(\mathfrak{m}\), in the following form:

I. \emph{The system \(\mathfrak{m}\) consists entirely of integers of the field \(\Omega\), and these numbers are closed under addition and subtraction, that is, \(\mathfrak{m}\) is a module divisible by \(\mathfrak{o}\) and hence an integral module.}

II. \emph{If \(\lambda\) is a number contained in \(\mathfrak{m}\), then every number \(\omega\lambda\) of the field \(\Omega\) divisible by \(\lambda\) is likewise contained in \(\mathfrak{m}\), that is, the product \(\mathfrak{o}\mathfrak{m}\) is divisible by \(\mathfrak{m}\).}

\NFolio{V94}{551}But these same two properties belong not only to systems \(\mathfrak{m}\) of the form \(\mathfrak{o}\mu\); they also belong, for example, to the system \(\mathfrak{m}\) of all roots \(\omega\) in \(\mathfrak{o}\) of a congruence of the form \(\nu\omega\equiv0\Mod{\alpha}\), where \(\nu\) and \(\alpha\) are fixed numbers in \(\mathfrak{o}\); and in the example just treated we have seen that there are such systems \(\mathfrak{m}\) that cannot possibly be of the form \(\mathfrak{o}\mu\), yet serve an essential purpose by providing a certain substitute in investigations of divisibility for the missing (ideal) number \(\mu\). This phenomenon leads us to set aside altogether the existence of a number \(\mu\) that could generate such a system \(\mathfrak{m}\) and to retain only properties I and II, which in themselves have a perfectly clear and definite meaning, independent of the existence of a generating number \(\mu\). We will call every system \(\mathfrak{m}\) with these two properties an \emph{ideal} of the field \(\Omega\) or of the domain \(\mathfrak{o}\) (because of the connection with Kummer's ideal numbers discussed in the preceding section); if, however, \(\mathfrak{m}=\mathfrak{o}\mu\), so that there is a number \(\mu\) that generates the ideal \(\mathfrak{m}\) as described, then \(\mathfrak{m}\) is to be called a \emph{principal ideal}, because such ideals occupy among the others a position similar to, or rather the same as, the one occupied, for example, by the forms of the principal class among the other forms in the theory of binary quadratic forms.

By this definition the number zero on its own would form an ideal, and some of the theorems to be developed in what follows would remain valid even in this particular case; but since it would make our statements cumbersome to specify any exceptions every time, we would rather exclude this case altogether. The complete definition therefore reads:

III. \emph{A module \(\mathfrak{m}\) is called an ideal (in \(\mathfrak{o}\)) if it is nonzero and satisfies the two conditions \(\mathfrak{m}>\mathfrak{o}\), \(\mathfrak{o}\mathfrak{m}>\mathfrak{m}\).}

Our task now is to derive from this definition all the properties of the ideals contained in \(\mathfrak{o}\) and all their relations to one another. This \emph{theory of ideals} certainly contains in full (by \Go{en-V94-s176}{§ 176}, III) the \emph{laws of divisibility of numbers} within \(\mathfrak{o}\); but it will also \NFolio{V94}{552}become clear, conversely, that these laws of divisibility can be derived only by bringing in \emph{all} ideals. Since every ideal is a module, we use here all the concepts and theorems of the general theory of modules (\Go{en-V94-s168}{§§ 168}--172); but the theory of ideals \(\mathfrak{m}\) will take on a far more definite form as a result of the second property, which says that \(\mathfrak{o}\mathfrak{m}>\mathfrak{m}\).

We note first that every ideal \(\mathfrak{m}\) is a \emph{finite} module (\Go{en-V94-s172}{§ 172}, V) by the first property \(\mathfrak{m}>\mathfrak{o}\), and since, by the second property \(\mathfrak{o}\mathfrak{m}>\mathfrak{m}\), it obviously contains \(n\) numbers independent of one another, every ideal \(\mathfrak{m}\) is a module of the form (8) in \Go{en-V94-s175}{§ 175}. It is then clear that, since \(\mathfrak{z}>\mathfrak{o}\) and thus \(\mathfrak{m}>\mathfrak{o}\mathfrak{m}\), this second property can be stated in the sharper form
\[\mathfrak{o}\mathfrak{m}=\mathfrak{m},\tag{1}\]
which, since \(\mathfrak{o}\) is obviously itself an \emph{ideal}, gives us a first theorem about the multiplication of ideals, to which we will now turn in more detail. This alone shows that the ideal \(\mathfrak{o}\), which divides all ideals, has the same place here as the number 1 has in the theory of rational numbers. We can add that \(\mathfrak{o}\) is a \emph{principal ideal}; for if we take \(\varepsilon=1\) or any other unit, then \(\mathfrak{o}\varepsilon=\mathfrak{o}\) (\Go{en-V94-s176}{§ 176}, (10)). Further, it is clear that a principal ideal \(\mathfrak{o}\mu\) is divisible by an ideal \(\mathfrak{m}\) if and only if the number \(\mu\) is contained in \(\mathfrak{m}\), because \(\mathfrak{o}\mathfrak{m}>\mathfrak{m}\) and \(\mu\) is contained in \(\mathfrak{o}\mu\). For this reason we will also say of every \emph{number} \(\mu\) contained in \(\mathfrak{m}\) (even the number zero) that it is \emph{divisible by} \(\mathfrak{m}\), or that \(\mathfrak{m}\) \emph{divides \(\mu\)}, or that \(\mathfrak{m}\) is a \emph{divisor of} \(\mu\). Obviously \(\mathfrak{o}\) is the \emph{only} ideal that divides a unit \(\varepsilon\), since \(\mathfrak{o}\varepsilon=\mathfrak{o}\). Similarly, an ideal \(\mathfrak{m}\) is to be called \emph{divisible by the number} \(\alpha\) if \(\mathfrak{m}>\mathfrak{o}\alpha\), so that every number \(\mu\) contained in \(\mathfrak{m}\) is divisible by \(\alpha\); if we set \(\mu=\alpha\beta\), we see easily that the quotients \(\beta\) corresponding to all the numbers \(\mu\) form an \emph{ideal} \(\mathfrak{b}=\mathfrak{m}\alpha^{-1}\), so that \(\mathfrak{m}=\alpha\mathfrak{b}\) (cf. Theorem VII below). After these preliminary remarks we turn to the following main theorems on the multiplication of ideals.

IV. \emph{The product of two ideals \(\mathfrak{a}\), \(\mathfrak{b}\) is an ideal, and in fact a common multiple of \(\mathfrak{a}\), \(\mathfrak{b}\), so that}
\[\mathfrak{a}\mathfrak{b}>\mathfrak{a}-\mathfrak{b}.\tag{2}\]

\NFolio{V94}{553}For since \(\mathfrak{a}\) and \(\mathfrak{b}\) are nonzero, so is \(\mathfrak{a}\mathfrak{b}\); further, \(\mathfrak{o}\mathfrak{a}=\mathfrak{a}\) gives \(\mathfrak{o}(\mathfrak{a}\mathfrak{b})=(\mathfrak{o}\mathfrak{a})\mathfrak{b}=\mathfrak{a}\mathfrak{b}\); finally, since \(\mathfrak{a}\) and \(\mathfrak{b}\) are divisible by \(\mathfrak{o}\), it follows (by \Go{en-V94-s170}{§ 170}, I) that \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{o}\mathfrak{b}\) and \(\mathfrak{a}\mathfrak{o}\), that is, by \(\mathfrak{b}\) and \(\mathfrak{a}\), and hence also by \(\mathfrak{o}\), which was to be proved.

V. \emph{Every ideal \(\mathfrak{m}\) is a proper module whose order is \(=\mathfrak{o}\), so that}
\[\mathfrak{m}\mathfrak{m}^{-1}=\mathfrak{o}.\tag{3}\]

For \(\mathfrak{m}\) is a nonzero finite module consisting entirely of algebraic numbers; hence (by \Go{en-V94-s173}{§ 173}, VI), multiplying \(\mathfrak{m}\) by a module \(\mathfrak{n}\) whose numbers are contained in the field \(\Omega\) turns it into a module \(\mathfrak{m}\mathfrak{n}\) that is \(<\mathfrak{z}\) and consists entirely of \emph{integers} of the field \(\Omega\), so that it is \(>\mathfrak{o}\); now since \(\mathfrak{o}\mathfrak{z}=\mathfrak{o}\mathfrak{o}=\mathfrak{o}\) and \(\mathfrak{o}(\mathfrak{m}\mathfrak{n})=(\mathfrak{o}\mathfrak{m})\mathfrak{n}=\mathfrak{m}\mathfrak{n}\), multiplying \(\mathfrak{z}>\mathfrak{m}\mathfrak{n}>\mathfrak{o}\) by \(\mathfrak{o}\) gives \(\mathfrak{m}\mathfrak{n}=\mathfrak{o}\), from which everything else follows easily. For if we multiply by the order \(\mathfrak{m}^0\) and recall that \(\mathfrak{m}\mathfrak{m}^0=\mathfrak{m}\) always holds (\Go{en-V94-s170}{§ 170}, (23)), we first get \(\mathfrak{o}\mathfrak{m}^0=\mathfrak{o}\), and so \(\mathfrak{m}^0>\mathfrak{o}\); and since, on the other hand, \(\mathfrak{o}>\mathfrak{m}^0\) also follows from \(\mathfrak{o}\mathfrak{m}>\mathfrak{m}\), we have \(\mathfrak{m}^0=\mathfrak{o}\)\Fn{This would also be easy to prove without using Theorem VI in \Go{en-V94-s173}{§ 173}.}. Thus every ideal \(\mathfrak{m}\) is a factor of its order \(\mathfrak{o}=\mathfrak{m}\mathfrak{n}\), and from this it follows (by \Go{en-V94-s170}{§ 170}, V) that \(\mathfrak{m}\) is a \emph{proper} module, that \(\mathfrak{m}^{-1}=\mathfrak{o}\mathfrak{n}\), and that \(\mathfrak{m}\mathfrak{m}^{-1}=\mathfrak{o}\), which was to be proved.

VI. \emph{If \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{b}'\) are ideals and \(\mathfrak{a}\mathfrak{b}>\mathfrak{a}\mathfrak{b}'\), then \(\mathfrak{b}>\mathfrak{b}'\); from \(\mathfrak{a}\mathfrak{b}=\mathfrak{a}\mathfrak{b}'\) it follows that \(\mathfrak{b}=\mathfrak{b}'\), and if \(\mathfrak{a}>\mathfrak{a}\mathfrak{b}\), then \(\mathfrak{b}=\mathfrak{o}\).}

This follows immediately by multiplying by \(\mathfrak{a}^{-1}\) and using (3) and (1).

VII. \emph{If the ideal \(\mathfrak{m}\) is divisible by the ideal \(\mathfrak{a}\), then there is one (and only one) ideal \(\mathfrak{b}\) satisfying the condition \(\mathfrak{a}\mathfrak{b}=\mathfrak{m}\), namely \(\mathfrak{b}=\mathfrak{m}:\mathfrak{a}=\mathfrak{m}\mathfrak{a}^{-1}\).}

For the module \(\mathfrak{b}=\mathfrak{m}\mathfrak{a}^{-1}\), which (by \Go{en-V94-s170}{§ 170}, VII) is also \(=\mathfrak{m}:\mathfrak{a}\), satisfies the requirement \(\mathfrak{a}\mathfrak{b}=\mathfrak{m}\) by (3) and (1) and is therefore nonzero as well; multiplying \(\mathfrak{m}>\mathfrak{a}\) by \(\mathfrak{a}^{-1}\) gives \(\mathfrak{b}>\mathfrak{o}\), and since \(\mathfrak{o}\mathfrak{b}=(\mathfrak{o}\mathfrak{m})\mathfrak{a}^{-1}=\mathfrak{m}\mathfrak{a}^{-1}=\mathfrak{b}\), it follows that \(\mathfrak{b}\) is an ideal, which was to be proved.

\NFolio{V94}{554}With this theorem, which can be seen as a converse of Theorem IV, we have uncovered the important connection between the concepts of \emph{divisibility} of ideals and their \emph{multiplication}\Fn{This was the greatest difficulty that had to be overcome in first establishing the theory of ideals. To appreciate it, compare the second and third editions of this work and \Go{en-F76-s23}{§ 23} of my paper \emph{Sur la théorie des nombres entiers algébriques} (Paris 1877); for although by using Theorem VI in \Go{en-V94-s173}{§ 173} we now reach this central point at the very beginning of the theory, the earlier presentations show its nature more clearly, which is very important for certain generalizations of the theory of ideals.}. For brevity, in what follows we will mean by a \emph{factor of an ideal} \(\mathfrak{m}\) only a \emph{divisor} \(\mathfrak{a}\) of \(\mathfrak{m}\) that is itself an \emph{ideal}. Then the following theorem holds:

VIII. \emph{The number of factors of an ideal is finite.}

For if we choose any nonzero number \(\mu\) from the ideal \(\mathfrak{m}\), then (by \Go{en-V94-s176}{§ 176}, II) the number of classes is given by \((\mathfrak{o}, \mathfrak{o}\mu)=\pm N(\mu)>0\), and so (by \Go{en-V94-s171}{§ 171}, II) there are only finitely many modules that are \(>\mathfrak{o}\) and at the same time \(<\mathfrak{o}\mu\); but since \(\mathfrak{o}\mu>\mathfrak{m}\), every factor of \(\mathfrak{m}\) is such a module, and therefore the number of these factors is also finite, which was to be proved.

IX. \emph{Every ideal \(\mathfrak{m}\) can be turned, by multiplying by an ideal \(\mathfrak{n}\), into a principal ideal \(\mathfrak{o}\mu=\mathfrak{m}\mathfrak{n}\)}\Fn{Cf. \Go{en-V94-s178}{§ 178}, XI.}.

For if \(\mu\) is again any nonzero number in \(\mathfrak{m}\), then \(\mathfrak{o}\mu>\mathfrak{m}\), from which the theorem follows (by VII). Since, further, \(N(\mu)\) is divisible by \(\mu\) (by \Go{en-V94-s176}{§ 176}, IV), and hence also by \(\mathfrak{m}\), and is nonzero, we have (by \Go{en-V94-s172}{§ 172}, I) the further theorem:

X. \emph{Every ideal \(\mathfrak{m}\) contains infinitely many rational numbers, whose collection is given by}
\[\mathfrak{m}-\mathfrak{z}=[m],\]
\emph{where \(m=(\mathfrak{z}, \mathfrak{m})\) denotes the least natural number divisible by \(\mathfrak{m}\).}

\Head{\SecMark{V94-s178}{§ 178}§. 178.}
The greatest common divisor \(\mathfrak{a}+\mathfrak{b}\) and the least common multiple \(\mathfrak{a}-\mathfrak{b}\) of two ideals \(\mathfrak{a}\), \(\mathfrak{b}\) are also \NFolio{V94}{555}\emph{ideals.} For in any case the modules \(\mathfrak{a}+\mathfrak{b}\) and \(\mathfrak{a}-\mathfrak{b}\) are divisible by \(\mathfrak{o}\), since the same is true of \(\mathfrak{a}\) and \(\mathfrak{b}\); now, since \(\mathfrak{a}-\mathfrak{b}\) is divisible by \(\mathfrak{a}\) and \(\mathfrak{b}\), \(\mathfrak{o}(\mathfrak{a}-\mathfrak{b})\) is divisible by \(\mathfrak{o}\mathfrak{a}\) and \(\mathfrak{o}\mathfrak{b}\), that is, by \(\mathfrak{a}\) and \(\mathfrak{b}\), and hence also by \(\mathfrak{a}-\mathfrak{b}\); and since the nonzero product \(\mathfrak{a}\mathfrak{b}\) is divisible by \(\mathfrak{a}-\mathfrak{b}\) (by \Go{en-V94-s177}{§ 177}, IV), \(\mathfrak{a}-\mathfrak{b}\) is also nonzero and is therefore an ideal. Moreover, since \(\mathfrak{o}(\mathfrak{a}+\mathfrak{b})=\mathfrak{o}\mathfrak{a}+\mathfrak{o}\mathfrak{b}=\mathfrak{a}+\mathfrak{b}\), and \(\mathfrak{a}+\mathfrak{b}\), as a divisor of the ideal \(\mathfrak{a}\) or \(\mathfrak{b}\), is certainly nonzero, \(\mathfrak{a}+\mathfrak{b}\) is an ideal. The same obviously holds for the greatest common divisor and least common multiple of arbitrarily many ideals, and we have the following theorems:

I. \emph{If \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) are arbitrary ideals, their least common multiple is
\[\mathfrak{a}-\mathfrak{b}-\mathfrak{c}-\cdots=\mathfrak{a}\mathfrak{a}_1=\mathfrak{b}\mathfrak{b}_1=\mathfrak{c}\mathfrak{c}_1=\ldots,\tag{1}\]
where \(\mathfrak{a}_1\), \(\mathfrak{b}_1\), \(\mathfrak{c}_1\ldots\) denote ideals whose greatest common divisor is
\[\mathfrak{a}_1+\mathfrak{b}_1+\mathfrak{c}_1+\cdots=\mathfrak{o}.\tag{2}\]
}

For if, for brevity, we put \(\mathfrak{m}=\mathfrak{a}-\mathfrak{b}-\mathfrak{c}-\cdots\) and \(\mathfrak{n}=\mathfrak{a}_1+\mathfrak{b}_1+\mathfrak{c}_1+\cdots\), then the ideal \(\mathfrak{m}\) is divisible by \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\), and so (by \Go{en-V94-s177}{§ 177}, VII) the ideals \(\mathfrak{a}_1=\mathfrak{m}\mathfrak{a}^{-1}\), \(\mathfrak{b}_1=\mathfrak{m}\mathfrak{b}^{-1}\), \(\mathfrak{c}_1=\mathfrak{m}\mathfrak{c}^{-1}\ldots\) satisfy conditions (1). Moreover, since they are all divisible by the ideal \(\mathfrak{n}\), the products \(\mathfrak{a}_1\mathfrak{n}^{-1}\), \(\mathfrak{b}_1\mathfrak{n}^{-1}\), \(\mathfrak{c}_1\mathfrak{n}^{-1}\ldots\) are also ideals, and from (1) it follows that \(\mathfrak{m}\mathfrak{n}^{-1}\) is divisible by \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) (by \Go{en-V94-s177}{§ 177}, IV), so that \(\mathfrak{m}\mathfrak{n}^{-1}>\mathfrak{m}\), \(\mathfrak{m}>\mathfrak{m}\mathfrak{n}\), and hence (by \Go{en-V94-s177}{§ 177}, VI) \(\mathfrak{n}=\mathfrak{o}\), which was to be proved.

The proof shows that the theorem contained in (2) can also be stated in the form
\[(\mathfrak{a}-\mathfrak{b}-\mathfrak{c}-\cdots)^{-1}=\mathfrak{a}^{-1}+\mathfrak{b}^{-1}+\mathfrak{c}^{-1}+\cdots;\tag{3}\]
it is the dual counterpart of the theorem
\[(\mathfrak{a}+\mathfrak{b}+\mathfrak{c}+\cdots)^{-1}=\mathfrak{a}^{-1}-\mathfrak{b}^{-1}-\mathfrak{c}^{-1}-\cdots,\tag{4}\]
which follows immediately from the second theorem on modules, (18) in \Go{en-V94-s170}{§ 170}.

II. \emph{With any two ideals \(\mathfrak{a}\), \(\mathfrak{b}\) are associated two ideals \(\mathfrak{a}'\), \(\mathfrak{b}'\) that satisfy the conditions
\[\mathfrak{a}-\mathfrak{b}=\mathfrak{a}\mathfrak{b}'=\mathfrak{b}\mathfrak{a}'\tag{5}\]
\[\mathfrak{a}'+\mathfrak{b}'=\mathfrak{o}\tag{6}\]
\[\mathfrak{a}=(\mathfrak{a}+\mathfrak{b})\mathfrak{a}',\quad \mathfrak{b}=(\mathfrak{a}+\mathfrak{b})\mathfrak{b}';\tag{7}\]
\NFolio{V94}{556}at the same time we have}
\[(\mathfrak{a}+\mathfrak{b})(\mathfrak{a}-\mathfrak{b})=\mathfrak{a}\mathfrak{b}.\tag{8}\]

Equations (5), (6) follow as a special case of (1), (2); if we multiply (6) by \(\mathfrak{a}\) or by \(\mathfrak{b}\), then (7) follows from (5), and if we multiply (5) by \(\mathfrak{a}+\mathfrak{b}\), then (8) follows from (7), which was to be proved.

If in (8) we replace \(\mathfrak{a}\) and \(\mathfrak{b}\) by \(\mathfrak{a}\mathfrak{c}\) and \(\mathfrak{b}\mathfrak{c}\), where \(\mathfrak{c}\) denotes an arbitrary ideal, and divide by
\[\mathfrak{a}\mathfrak{c}+\mathfrak{b}\mathfrak{c}=(\mathfrak{a}+\mathfrak{b})\mathfrak{c},\tag{9}\]
then (8) also gives the theorem\Fn{Cf. the theorems (8), (9) in \Go{en-V94-s170}{§ 170}. --- We note also that the group of 28 modules mentioned in the note to \Go{en-V94-s171}{§ 171} on p. 510, which arises from three arbitrary \emph{modules} \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), shrinks to a group of 18 modules if \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) are \emph{ideals}, since at the same time the number of classes there becomes \(d=1\).}
\[\mathfrak{a}\mathfrak{c}-\mathfrak{b}\mathfrak{c}=(\mathfrak{a}-\mathfrak{b})\mathfrak{c};\tag{10}\]
it also follows from (5) if we bear in mind that, by (7) and (9), the ideals \(\mathfrak{a}'\), \(\mathfrak{b}'\) remain unchanged when we replace \(\mathfrak{a}\), \(\mathfrak{b}\) by \(\mathfrak{a}\mathfrak{c}\), \(\mathfrak{b}\mathfrak{c}\).

Two ideals \(\mathfrak{a}\), \(\mathfrak{b}\) are called \emph{relatively prime ideals} if their greatest common divisor is \(\mathfrak{a}+\mathfrak{b}=\mathfrak{o}\). In this case the ideals just denoted by \(\mathfrak{a}'\), \(\mathfrak{b}'\) (which by (6) are \emph{always} relatively prime ideals) are identical with \(\mathfrak{a}\), \(\mathfrak{b}\), and by (8) or (5) \emph{the least common multiple of two relatively prime ideals is also their product}; conversely, from \(\mathfrak{a}-\mathfrak{b}=\mathfrak{a}\mathfrak{b}\) it follows that \(\mathfrak{a}+\mathfrak{b}=\mathfrak{o}\), so that \(\mathfrak{a}\), \(\mathfrak{b}\) are relatively prime ideals. Obviously \(\mathfrak{o}\) is an ideal relatively prime to every ideal, and thus to itself as well, and no other ideal has this property. The theorems that follow agree completely with those of rational number theory (§ 5), and we note once and for all that more than two ideals are to be called relatively prime ideals if and only if each is an ideal relatively prime to every other.

III. \emph{If \(\mathfrak{a}\), \(\mathfrak{b}\) are relatively prime ideals and \(\mathfrak{c}\) is an arbitrary ideal, then the greatest common divisor of the two ideals \(\mathfrak{a}\), \(\mathfrak{b}\mathfrak{c}\) is also that of the two ideals \(\mathfrak{a}\), \(\mathfrak{c}\), so that \(\mathfrak{a}+\mathfrak{b}\mathfrak{c}=\mathfrak{a}+\mathfrak{c}\).}

For multiplying \(\mathfrak{a}+\mathfrak{b}=\mathfrak{o}\) by \(\mathfrak{c}\) first gives \(\mathfrak{a}\mathfrak{c}+\mathfrak{b}\mathfrak{c}=\mathfrak{c}\); if we add \(\mathfrak{a}\) and bear in mind that \(\mathfrak{a}\mathfrak{c}>\mathfrak{a}\), so that \(\mathfrak{a}\mathfrak{c}+\mathfrak{a}=\mathfrak{a}\), we get \(\mathfrak{a}+\mathfrak{b}\mathfrak{c}=\mathfrak{a}+\mathfrak{c}\), which was to be proved.

\NFolio{V94}{557}IV. \emph{If \(\mathfrak{a}\) is an ideal relatively prime to each of the two ideals \(\mathfrak{b}\), \(\mathfrak{c}\), then \(\mathfrak{a}\) is also relatively prime to their product \(\mathfrak{b}\mathfrak{c}\).}

This follows immediately from the preceding theorem, since \(\mathfrak{a}+\mathfrak{c}=\mathfrak{o}\). By applying it repeatedly we get (as in § 5) the theorem:

V. \emph{If each of the ideals \(\mathfrak{a}\), \(\mathfrak{a}_1\), \(\mathfrak{a}_2\), \(\mathfrak{a}_3\ldots\) is an ideal relatively prime to each of the ideals \(\mathfrak{b}\), \(\mathfrak{b}_1\), \(\mathfrak{b}_2\ldots\), then the two products \(\mathfrak{a}\mathfrak{a}_1\mathfrak{a}_2\mathfrak{a}_3\ldots\) and \(\mathfrak{b}\mathfrak{b}_1\mathfrak{b}_2\ldots\) are also relatively prime ideals, and so are any two powers \(\mathfrak{a}^r\), \(\mathfrak{b}^s\).}

VI. \emph{If \(\mathfrak{a}\), \(\mathfrak{b}\) are relatively prime ideals and \(\mathfrak{b}\mathfrak{c}>\mathfrak{a}\), then \(\mathfrak{c}>\mathfrak{a}\) as well.}

This too follows from III, since \(\mathfrak{a}+\mathfrak{b}\mathfrak{c}=\mathfrak{a}\).

VII. \emph{If \(\mathfrak{a}\), \(\mathfrak{b}\) are relatively prime ideals, then every factor \(\mathfrak{a}'\) of \(\mathfrak{a}\) is relatively prime to every factor \(\mathfrak{b}'\) of \(\mathfrak{b}\).}

For from \(\mathfrak{a}>\mathfrak{a}'>\mathfrak{o}\) and \(\mathfrak{b}>\mathfrak{b}'>\mathfrak{o}\) it follows that \(\mathfrak{a}+\mathfrak{b}>\mathfrak{a}'+\mathfrak{b}'>\mathfrak{o}\), and since \(\mathfrak{a}+\mathfrak{b}=\mathfrak{o}\), we have \(\mathfrak{a}'+\mathfrak{b}'=\mathfrak{o}\) as well, which was to be proved.

VIII. \emph{If \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) are relatively prime ideals, then their least common multiple is also their product, so that}
\[\mathfrak{a}-\mathfrak{b}-\mathfrak{c}-\cdots=\mathfrak{a}\mathfrak{b}\mathfrak{c}\ldots.\tag{11}\]

For two relatively prime ideals \(\mathfrak{a}\), \(\mathfrak{b}\) this theorem has already been deduced above from II. Suppose it has been proved for \(r\) relatively prime ideals \(\mathfrak{b}\), \(\mathfrak{c}\ldots\), and that \(\mathfrak{a}\) is relatively prime to each of them, and hence also to their product \(\mathfrak{a}_1=\mathfrak{b}\mathfrak{c}\cdots=\mathfrak{b}-\mathfrak{c}-\cdots\); then the least common multiple of all \((r+1)\) ideals is \(=\mathfrak{a}-\mathfrak{a}_1=\mathfrak{a}\mathfrak{a}_1\), so that the theorem holds in general, which was to be proved.

At the same time it is clear that the \((r+1)\) ideals \(\mathfrak{a}_1\), \(\mathfrak{b}_1\), \(\mathfrak{c}_1\ldots\) that occur in Theorem I are, in our case, the products formed by taking \(r\) at a time from the ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\). --- From the preceding theorems we now get the following important existence theorem\Fn{At first sight it might seem that it ought to hold for arbitrary \emph{modules} as well. This is indeed still true if there are only \emph{two} modules \(\mathfrak{c}_1\), \(\mathfrak{c}_2\); for if we choose from \(\mathfrak{a}\) two numbers \(\alpha_1\), \(\alpha_2\), the first not contained in \(\mathfrak{c}_1\) and the second not contained in \(\mathfrak{c}_2\), then at least one of the three numbers \(\alpha_1\), \(\alpha_2\), \(\alpha_1+\alpha_2\) obviously has the required property. But that the theorem fails in general for as few as \emph{three} modules \(\mathfrak{c}_1\), \(\mathfrak{c}_2\), \(\mathfrak{c}_3\) is easy to see from the example
\[\mathfrak{a}=[1, \omega],\quad \mathfrak{c}_1=[2, \omega],\quad \mathfrak{c}_2=[1, 2\omega],\quad \mathfrak{c}_3=[2, 1+\omega],\]
where \(\omega\) denotes any irrational number (cf. \Go{en-V94-s171}{§ 171}, IV).}:

\NFolio{V94}{558}IX. \emph{If the ideal \(\mathfrak{a}\) is divisible by none of the ideals \(\mathfrak{c}_1\), \(\mathfrak{c}_2\ldots\), then there is a number \(\alpha\) in \(\mathfrak{a}\) that is contained in none of the ideals \(\mathfrak{c}\).}

If there is only a single ideal \(\mathfrak{c}\) (or if \(\mathfrak{a}\) is a principal ideal), the theorem is self-evident. We suppose that it has already been proved in all cases where the number of ideals \(\mathfrak{c}\) is less than \(r\), and show that it then holds for \(r\) ideals \(\mathfrak{c}_1\), \(\mathfrak{c}_2\ldots\mathfrak{c}_r\), and hence in general. To each of these ideals \(\mathfrak{c}_s\) there corresponds an ideal \(\mathfrak{b}_s\) that satisfies the condition \(\mathfrak{a}\mathfrak{b}_s=\mathfrak{a}-\mathfrak{c}_s\) and is therefore different from \(\mathfrak{o}\); the ideal \(\mathfrak{a}\) is divisible by none of the \(r\) products \(\mathfrak{a}\mathfrak{b}_s\), and it is enough to show that there is a number \(\alpha\) in \(\mathfrak{a}\) divisible by none of these products, and hence by none of the ideals \(\mathfrak{c}_s\). Now if among the \(r\) ideals \(\mathfrak{b}_s\) there is a pair, for example \(\mathfrak{b}_1\) and \(\mathfrak{b}_2\), whose greatest common divisor is different from \(\mathfrak{o}\), then \(\mathfrak{a}\) is not divisible by \(\mathfrak{a}(\mathfrak{b}_1+\mathfrak{b}_2)\) either, and so (by our assumption) there is a number \(\alpha\) in \(\mathfrak{a}\) divisible by none of the \((r-1)\) ideals \(\mathfrak{a}(\mathfrak{b}_1+\mathfrak{b}_2)\), \(\mathfrak{a}\mathfrak{b}_3\ldots\mathfrak{a}\mathfrak{b}_r\). It therefore has the required property, since \(\mathfrak{a}\mathfrak{b}_1\) and \(\mathfrak{a}\mathfrak{b}_2\) are divisible by \(\mathfrak{a}(\mathfrak{b}_1+\mathfrak{b}_2)\). This leaves only the case in which the \(r\) ideals \(\mathfrak{b}_s\) are relatively prime ideals. Then each such ideal \(\mathfrak{b}_s\) is relatively prime to the product \(\mathfrak{b}_s'\) formed from all the others; and since \(\mathfrak{b}_s\) is different from \(\mathfrak{o}\), \(\mathfrak{b}_s'\) is not divisible by \(\mathfrak{b}_s\), nor is \(\mathfrak{a}\mathfrak{b}_s'\) divisible by \(\mathfrak{a}\mathfrak{b}_s\). Consequently there is a number \(\alpha_s\) in \(\mathfrak{a}\mathfrak{b}_s'\) that is not divisible by \(\mathfrak{a}\mathfrak{b}_s\). Now if we put \(\alpha=\alpha_1+\alpha_2+\cdots+\alpha_r\), the number \(\alpha\), like each of the \(r\) numbers \(\alpha_s\), is contained in \(\mathfrak{a}\), but it cannot be divisible by any of the \(r\) products \(\mathfrak{a}\mathfrak{b}_s\); for the ideals \(\mathfrak{b}_2'\), \(\mathfrak{b}_3'\ldots\mathfrak{b}_r'\) are all divisible by \(\mathfrak{b}_1\), and therefore the numbers \(\alpha_2\), \(\alpha_3\ldots\alpha_r\) are all divisible by \(\mathfrak{a}\mathfrak{b}_1\), whereas the opposite is true of \(\alpha_1\). Thus \(\alpha\) cannot be divisible by \(\mathfrak{a}\mathfrak{b}_1\), and no more can \(\alpha\) be divisible by any of the other products \(\mathfrak{a}\mathfrak{b}_s\). The number \(\alpha\) therefore has the required property, which was to be proved.

X. \emph{If \(\mathfrak{a}\), \(\mathfrak{b}\) are any two ideals, we can always choose a nonzero number \(\alpha\) so that \(\mathfrak{a}\mathfrak{b}+\mathfrak{o}\alpha=\mathfrak{a}\), and hence \(\mathfrak{a}\mathfrak{b}-\mathfrak{o}\alpha=\mathfrak{b}\alpha\).}

For if \(\mathfrak{b}=\mathfrak{o}\), obviously every number \(\alpha\) of the ideal \(\mathfrak{a}\) meets this requirement. But if \(\mathfrak{b}\) is different from \(\mathfrak{o}\), and we denote by \(\mathfrak{c}\) all the ideals that are \(<\mathfrak{a}\mathfrak{b}\) and at the same time \(>\mathfrak{a}\), \NFolio{V94}{559}but different from \(\mathfrak{a}\), then, since their number is finite (by \Go{en-V94-s177}{§ 177}, VIII), there is a number \(\alpha\) in \(\mathfrak{a}\) divisible by none of the ideals \(\mathfrak{c}\). Hence the ideal \(\mathfrak{a}\mathfrak{b}+\mathfrak{o}\alpha\) is also different from all the \(\mathfrak{c}\), and since it too is \(<\mathfrak{a}\mathfrak{b}\) and \(>\mathfrak{a}\), we must have \(\mathfrak{a}\mathfrak{b}+\mathfrak{o}\alpha=\mathfrak{a}\) and at the same time, by (8), \(\mathfrak{a}\mathfrak{b}-\mathfrak{o}\alpha=\mathfrak{b}\alpha\), which was to be proved.

XI. \emph{If \(\mathfrak{a}\), \(\mathfrak{b}\) are ideals, then \(\mathfrak{a}\) can be turned into a principal ideal \(\mathfrak{o}\alpha\) by multiplying it by an ideal \(\mathfrak{m}\) that is relatively prime to \(\mathfrak{b}\).}

For if in the preceding theorem we write the principal ideal divisible by \(\mathfrak{a}\) as \(\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{m}\), then \(\mathfrak{a}\mathfrak{b}+\mathfrak{a}\mathfrak{m}=\mathfrak{a}(\mathfrak{b}+\mathfrak{m})=\mathfrak{a}\), so that \(\mathfrak{b}+\mathfrak{m}=\mathfrak{o}\), which was to be proved.

XII. \emph{Every ideal \(\mathfrak{a}\) can be represented as the greatest common divisor of two principal ideals.}

For if we choose any nonzero number \(\mu\) from \(\mathfrak{a}\), then \(\mathfrak{o}\mu=\mathfrak{a}\mathfrak{b}\), and we can (by X) choose the number \(\alpha\) so that \(\mathfrak{o}\mu+\mathfrak{o}\alpha=\mathfrak{a}\), which was to be proved.

XIII. \emph{Two nonzero numbers \(\alpha\), \(\beta\) in \(\mathfrak{o}\) are relatively prime if and only if the principal ideals \(\mathfrak{o}\alpha\), \(\mathfrak{o}\beta\) they generate are relatively prime ideals, and in that case there are always two numbers \(\xi\), \(\eta\) in \(\mathfrak{o}\) that satisfy the condition
\[\alpha\xi+\beta\eta=1.\tag{12}\]
}

For if \(\mathfrak{o}\alpha+\mathfrak{o}\beta=\mathfrak{o}\), then the number 1 contained in \(\mathfrak{o}\) can be written as the sum of two numbers contained in \(\mathfrak{o}\alpha\) and \(\mathfrak{o}\beta\), and thus in the form (12); that is, \(\alpha\), \(\beta\) are relatively prime numbers (\Go{en-V94-s174}{§ 174}). In the opposite case, when \(\mathfrak{o}\alpha+\mathfrak{o}\beta\) is different from \(\mathfrak{o}\) and hence by (8) \(\mathfrak{o}\alpha-\mathfrak{o}\beta\) is a \emph{proper} divisor of \(\mathfrak{o}\alpha\beta\), there is a number \(\omega\) divisible by \(\alpha\) and \(\beta\), that is, contained in \(\mathfrak{o}\alpha-\mathfrak{o}\beta\), that is not divisible by \(\alpha\beta\). Consequently \(\alpha\), \(\beta\) cannot (by \Go{en-V94-s174}{§ 174}) be relatively prime numbers, which was to be proved.

The second part of this theorem also follows immediately from the note to \Go{en-V94-s174}{§ 174}; for by that note, if \(\alpha\), \(\beta\) are relatively prime numbers in \(\mathfrak{o}\), there are also two numbers \(\xi\), \(\eta\) \emph{contained in \(\mathfrak{o}\)} that satisfy condition (12), and from this it obviously follows that \(\mathfrak{o}\alpha+\mathfrak{o}\beta=\mathfrak{o}\). But both proofs, as one easily sees, come from the same source, namely Theorem VI in \Go{en-V94-s173}{§ 173}.

\NFolio{V94}{560}We note also that by the greatest common divisor of an \emph{ideal \(\mathfrak{m}\) and a number} \(\alpha\) (even if the latter should be \(=0\)) we always mean the ideal \(\mathfrak{m}+\mathfrak{o}\alpha\); and we say that \(\mathfrak{m}\) is an ideal relatively prime to \(\alpha\), or that \(\alpha\) is a number relatively prime to \(\mathfrak{m}\), if \(\mathfrak{m}+\mathfrak{o}\alpha=\mathfrak{o}\)\Fn{Finally we mention that every \emph{ideal fraction}, that is, every quotient of two ideals, is always a finite module \(\mathfrak{i}\) of order \(\mathfrak{o}\) contained in the field \(\Omega\), and that conversely every such module \(\mathfrak{i}\) can be represented in infinitely many ways as an ideal fraction, but in only one way as an ideal fraction whose numerator and denominator are relatively prime ideals. Every ideal is an ideal fraction with denominator \(\mathfrak{o}\). The greatest common divisor, the least common multiple, the product, and the quotient of any two ideal fractions are also ideal fractions, and the laws for forming them agree exactly with those of rational number theory. The reader will easily find the proofs, which rest chiefly on the theorems about \emph{proper} modules proved in \Go{en-V94-s170}{§ 170}.}. The following theorem then holds:

XIV. \emph{If \(\mathfrak{m}\) is an ideal relatively prime to the natural number \(k\), then the smallest natural number \(m=(\mathfrak{z}, \mathfrak{m})\) divisible by \(\mathfrak{m}\) is also relatively prime to \(k\).}

For if \(e\) denotes the greatest common divisor of the numbers \(m=em'\) and \(k\), their least common multiple \(km'\) is divisible by \(\mathfrak{m}\) and \(\mathfrak{o}k\), and hence also by \(\mathfrak{m}-\mathfrak{o}k=k\mathfrak{m}\); thus \(m'\) is divisible by \(\mathfrak{m}\), and therefore \(m'=m\), \(e=1\), which was to be proved.

\Head{\SecMark{V94-s179}{§ 179}§. 179.}
The ideal \(\mathfrak{o}\) has only the single factor \(\mathfrak{o}\). Every ideal \(\mathfrak{p}\) different from \(\mathfrak{o}\) certainly has two distinct factors, namely \(\mathfrak{o}\) and \(\mathfrak{p}\), and it is to be called an (absolute) \emph{prime ideal} if it has no other factors. An ideal that has more than two distinct factors is called \emph{composite} (cf. § 8). From this definition we get the following theorems.

I. \emph{If \(\mathfrak{p}\) is a prime ideal and \(\mathfrak{a}\) is any ideal, then either \(\mathfrak{a}\) is divisible by \(\mathfrak{p}\) or \(\mathfrak{a}\) and \(\mathfrak{p}\) are relatively prime ideals.}

For the ideal \(\mathfrak{a}+\mathfrak{p}\), being a factor of \(\mathfrak{p}\), is either \(=\mathfrak{p}\) or \(=\mathfrak{o}\), and in the former case \(\mathfrak{a}>\mathfrak{p}\), which was to be proved.

\NFolio{V94}{561}II. \emph{If the prime ideal \(\mathfrak{p}\) divides the product of the ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\), then at least one of them is divisible by \(\mathfrak{p}\).}

For if \(\mathfrak{p}\) divides none of the ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\), then \(\mathfrak{p}\) is (by I) relatively prime to each of them, and hence (by \Go{en-V94-s178}{§ 178}, V) to their product \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\ldots\) as well, so that the latter (by I) cannot be divisible by \(\mathfrak{p}\) either, which was to be proved.

III. \emph{If \(\mathfrak{m}\) is a composite ideal, there are two numbers \(\alpha\), \(\beta\) not divisible by \(\mathfrak{m}\) whose product \(\alpha\beta\) is divisible by \(\mathfrak{m}\).}

For \(\mathfrak{m}\) has a factor \(\mathfrak{a}\) different from \(\mathfrak{o}\) and \(\mathfrak{m}\), and hence is \(=\mathfrak{a}\mathfrak{b}\), where \(\mathfrak{b}\) denotes an ideal different from \(\mathfrak{o}\). Now since (by \Go{en-V94-s177}{§ 177}, VI) neither \(\mathfrak{a}\) nor \(\mathfrak{b}\) is divisible by \(\mathfrak{m}\), that is, by \(\mathfrak{a}\mathfrak{b}\), we can choose from \(\mathfrak{a}\), \(\mathfrak{b}\) numbers \(\alpha\), \(\beta\) that are not contained in \(\mathfrak{m}\) but whose product \(\alpha\beta\) is contained in \(\mathfrak{a}\mathfrak{b}\), that is, in \(\mathfrak{m}\), which was to be proved.

Thus a number \(\mu\) is a \emph{prime number} (p. 544) if and only if \(\mathfrak{o}\mu\) is a \emph{prime ideal}.

IV. \emph{Every ideal \(\mathfrak{a}\) different from \(\mathfrak{o}\) is divisible by at least one prime ideal.}

The theorem is true if \(\mathfrak{a}\) itself is a prime ideal. In the opposite case, \(\mathfrak{a}\) has a factor \(\mathfrak{b}\) different from \(\mathfrak{a}\) and \(\mathfrak{o}\), and if this is still not a prime ideal, it has a factor \(\mathfrak{c}\) different from \(\mathfrak{b}\) and \(\mathfrak{o}\); and if this is not a prime ideal, we can continue in the same way. Now the ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) that occur in this chain, each a proper multiple of the next, are all distinct from one another and are all factors of the ideal \(\mathfrak{a}\), which (by \Go{en-V94-s177}{§ 177}, VIII) has only finitely many factors. So this chain must be finite, it must contain a last term \(\mathfrak{p}\), and this must be a prime ideal, since otherwise the chain could be continued, which was to be proved.

V. \emph{Every ideal \(\mathfrak{a}\) different from \(\mathfrak{o}\) is either a prime ideal or can be represented, and in only one way, as a product of prime ideals.}

For \(\mathfrak{a}\) is divisible by a prime ideal \(\mathfrak{p}_1\), and so is of the form \(\mathfrak{p}_1\mathfrak{a}_1\), where \(\mathfrak{a}_1\) is an ideal; if it is \(=\mathfrak{o}\), then \(\mathfrak{a}=\mathfrak{p}_1\) is a prime ideal. But if \(\mathfrak{a}_1\) is different from \(\mathfrak{o}\), then again \(\mathfrak{a}_1=\mathfrak{p}_2\mathfrak{a}_2\), where the first of the two ideals \(\mathfrak{p}_2\), \(\mathfrak{a}_2\) denotes a prime ideal, and if \(\mathfrak{a}_2\) is different from \(\mathfrak{o}\), we can continue in the same \NFolio{V94}{562}way. The chain of ideals \(\mathfrak{a}\), \(\mathfrak{a}_1\), \(\mathfrak{a}_2\ldots\), each a proper multiple of the next, must be finite and hence must contain a last term \(\mathfrak{a}_r\); and this must be \(=\mathfrak{o}\), because otherwise the chain could be continued. At the same time we get the desired representation
\[\mathfrak{a}=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_r.\tag{1}\]
To show that there is essentially only one such representation, that is, apart from the order of the factors, we note first that each of the \(r\) prime factors \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_r\) obviously divides \(\mathfrak{a}\), and conversely that every prime ideal \(\mathfrak{p}\) dividing \(\mathfrak{a}\) must be identical with one of these \(r\) prime factors. For since \(\mathfrak{p}\) divides the product \(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_r\), at least one of the factors, for example \(\mathfrak{p}_1\), must (by II) be divisible by \(\mathfrak{p}\), and since \(\mathfrak{p}_1\), as a prime ideal, has only the two factors \(\mathfrak{p}_1\) and \(\mathfrak{o}\), the prime ideal \(\mathfrak{p}\), being different from \(\mathfrak{o}\), must be \(=\mathfrak{p}_1\). The factors that occur in such a representation (1) are therefore \emph{all the prime ideals \(\mathfrak{p}\) that divide the ideal \(\mathfrak{a}\), and no others.} Moreover, if \(e\) is the exact number of these \(r\) factors that are identical with a particular prime ideal \(\mathfrak{p}\), we can put \(\mathfrak{a}=\mathfrak{b}\mathfrak{p}^e\), where \(\mathfrak{b}\) is either \(=\mathfrak{o}\) or, if \(e<r\), the product of the remaining \(r-e\) prime factors. Since the latter are all different from \(\mathfrak{p}\), in neither case is \(\mathfrak{b}\) divisible by \(\mathfrak{p}\), and from this it follows (by \Go{en-V94-s177}{§ 177}, VI) that although \(\mathfrak{a}\) is divisible by \(\mathfrak{p}^e\), it is not divisible by any higher power of \(\mathfrak{p}\), so that the \emph{number \(e\) is also the exponent of the highest power of the prime ideal \(\mathfrak{p}\) that divides the ideal \(\mathfrak{a}\).} Thus the prime factors \(\mathfrak{p}\) that appear in the representation (1) of the ideal \(\mathfrak{a}\) are completely determined by \(\mathfrak{a}\) alone, not only as to which they are but also as to how often they occur, which was to be proved.

To the proof of this fundamental theorem we add the following remarks. If we now denote by \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\ldots\) all the \emph{distinct} prime ideals that divide the ideal \(\mathfrak{a}\), then the representation (1) takes the form
\[\mathfrak{a}=\mathfrak{p}_1^{e_1}\mathfrak{p}_2^{e_2}\mathfrak{p}_3^{e_3}\ldots,\tag{2}\]
where the natural numbers \(e_1\), \(e_2\), \(e_3\ldots\) tell us how often each prime factor occurs. It may sometimes be useful, when comparing several ideals, to allow the exponent zero as well, in which case \NFolio{V94}{563}(by \Go{en-V94-s177}{§ 177}, V) we put the power \(\mathfrak{p}^0=\mathfrak{o}\); this means, of course, that the ideal \(\mathfrak{a}\) is not divisible by the prime ideal \(\mathfrak{p}\) at all. In every case the ideal \(\mathfrak{a}\) appears as the product or (by \Go{en-V94-s178}{§ 178}, VIII) equally as the least common multiple of all the highest powers \(\mathfrak{p}_1^{e_1}\), \(\mathfrak{p}_2^{e_2}\), \(\mathfrak{p}_3^{e_3}\ldots\) of prime ideals that divide it, which are, of course, also relatively prime ideals; and we get the theorem

VI. \emph{An ideal \(\mathfrak{a}\) is divisible by an ideal \(\mathfrak{d}\) if (and only if) every power of a prime ideal that divides \(\mathfrak{d}\) also divides \(\mathfrak{a}\).}

For if \(\mathfrak{a}\) is a multiple of all the powers of prime ideals that divide \(\mathfrak{d}\), then \(\mathfrak{a}\) is also divisible by their least common multiple \(\mathfrak{d}\), which was to be proved.

From this it also follows that every factor \(\mathfrak{d}\) of the ideal \(\mathfrak{a}\) represented in (2) can certainly be written in the form
\[\mathfrak{d}=\mathfrak{p}_1^{r_1}\mathfrak{p}_2^{r_2}\mathfrak{p}_3^{r_3}\ldots,\tag{3}\]
where, for example, \(r_1\) denotes one of the numbers \(0\), \(1\), \(2\ldots e_1\); and since any two such ideals \(\mathfrak{d}\) of the form (3) that correspond to different systems of exponents \(r_1\), \(r_2\), \(r_3\ldots\) are themselves distinct (by V), the product
\[(e_1+1)(e_2+1)(e_3+1)\ldots\tag{4}\]
is the number of all distinct factors \(\mathfrak{d}\) of the ideal \(\mathfrak{a}\). At the same time it is clear that the rules for finding the greatest common divisor and least common multiple of arbitrarily many ideals represented in the form (2) agree completely with those of rational number theory (§ 10).

VII. \emph{The smallest natural number \(p=(\mathfrak{z}, \mathfrak{p})\) divisible by the prime ideal \(\mathfrak{p}\) is a natural prime number, and in fact \(p\) is the only natural prime number divisible by \(\mathfrak{p}\).}

For in any case \(p>1\), since otherwise we would have \(\mathfrak{p}=\mathfrak{o}\); and if \(p\) were a product of two smaller natural numbers \(r\), \(s\), then the prime ideal \(\mathfrak{p}\) that divides the product \(\mathfrak{o}r.\mathfrak{o}s\) would (by II) also have to divide one of the factors and hence one of the numbers \(r\), \(s\), which would contradict the definition of \(p\). Thus \(p\) is a prime number, and since \([p]\) is the collection of all rational numbers divisible by \(\mathfrak{p}\) (\Go{en-V94-s177}{§ 177}, X), no other natural prime number can be divisible by \(\mathfrak{p}\), which was to be proved.

\NFolio{V94}{564}\Head{\SecMark{V94-s180}{§ 180}§. 180.}
Now that \Go{en-V94-s177}{§§ 177} to 179 have dealt fully with the theory of the \emph{divisibility} of ideals and hence also of numbers in \(\mathfrak{o}\) (cf. §§ 1 to 10), we turn to \emph{number classes and congruences of numbers in} \(\mathfrak{o}\) with respect to ideals. If \(\mu\) is nonzero, \(\mathfrak{o}\mu\) is a principal ideal, and we have already proved (in \Go{en-V94-s176}{§ 176}, II) that
\[(\mathfrak{o}, \mathfrak{o}\mu)=\pm N(\mu),\tag{1}\]
which is therefore nonzero. Now if we choose such a number \(\mu\) from any ideal \(\mathfrak{m}\), it follows from \(\mathfrak{o}<\mathfrak{m}<\mathfrak{o}\mu\) (by \Go{en-V94-s171}{§ 171}, (5)) that \((\mathfrak{o},\penalty300  \mathfrak{m})(\mathfrak{m},\penalty300  \mathfrak{o}\mu)=(\mathfrak{o},\penalty300  \mathfrak{o}\mu)\), so that \((\mathfrak{o}, \mathfrak{m})\) is also nonzero. In view of (1) we put
\[(\mathfrak{o}, \mathfrak{m})=N(\mathfrak{m})\tag{2}\]
and call this number of classes the \emph{norm of the ideal} \(\mathfrak{m}\); obviously \(\mathfrak{o}\) is the only ideal with norm \(=1\). Equation (1) then becomes
\[N(\mathfrak{o}\mu)=\pm N(\mu),\tag{3}\]
and for arbitrary ideals \(\mathfrak{a}\), \(\mathfrak{b}\) we have the theorems
\[(\mathfrak{a}, \mathfrak{a}\mathfrak{b})=N(\mathfrak{b})\tag{4}\]
\[N(\mathfrak{a}\mathfrak{b})=N(\mathfrak{a})N(\mathfrak{b}).\tag{5}\]
For if (by \Go{en-V94-s178}{§ 178}, X) we choose a nonzero number \(\alpha\) so that \(\mathfrak{a}\mathfrak{b}+\mathfrak{o}\alpha=\mathfrak{a}\), \(\mathfrak{a}\mathfrak{b}-\mathfrak{o}\alpha=\mathfrak{b}\alpha\), then (4) follows from the theorems (3), (2), (4) proved in \Go{en-V94-s171}{§ 171}, since \((\mathfrak{o}\alpha,\penalty300  \mathfrak{a}\mathfrak{b})=(\mathfrak{a},\penalty300  \mathfrak{a}\mathfrak{b})=(\mathfrak{o}\alpha,\penalty300  \mathfrak{b}\alpha)=(\mathfrak{o},\penalty300  \mathfrak{b})\); and from this (5) follows, since \(\mathfrak{o}<\mathfrak{a}<\mathfrak{a}\mathfrak{b}\) and therefore \((\mathfrak{o},\penalty300  \mathfrak{a}\mathfrak{b})=(\mathfrak{o},\penalty300  \mathfrak{a})(\mathfrak{a},\penalty300  \mathfrak{a}\mathfrak{b})=(\mathfrak{o},\penalty300  \mathfrak{a})(\mathfrak{o},\penalty300  \mathfrak{b})\), which was to be proved. If we put further (as in \Go{en-V94-s178}{§ 178}, II)
\[\frac{\mathfrak{b}}{\mathfrak{a}+\mathfrak{b}}=\frac{\mathfrak{a}-\mathfrak{b}}{\mathfrak{a}}=\mathfrak{b}',\tag{6}\]
then, with \(\mathfrak{c}\) denoting an arbitrary ideal, we have
\[(\mathfrak{a}\mathfrak{c}, \mathfrak{b}\mathfrak{c})=(\mathfrak{a}, \mathfrak{b})=N(\mathfrak{b}'),\tag{7}\]
since \((\mathfrak{a}\mathfrak{c}, \mathfrak{b}\mathfrak{c})=(\mathfrak{a}\mathfrak{c}+\mathfrak{b}\mathfrak{c}, \mathfrak{b}\mathfrak{c})\) and \(\mathfrak{b}\mathfrak{c}=(\mathfrak{a}\mathfrak{c}+\mathfrak{b}\mathfrak{c})\mathfrak{b}'\)\Fn{The preceding theorems also hold for the \emph{ideal fractions} \(\mathfrak{i}\) discussed in the note to \Go{en-V94-s178}{§ 178}, p. 560, if their \emph{norm} is defined by
\[N(\mathfrak{i})=\frac{(\mathfrak{o}, \mathfrak{i})}{(\mathfrak{i}, \mathfrak{o})}.\]
If we choose the integer \(\alpha\) so that \(\mathfrak{i}\alpha\) is an ideal, it follows easily from \((\mathfrak{o},\penalty300  \mathfrak{i})=(\mathfrak{o}\alpha,\penalty300  \mathfrak{i}\alpha)=(\mathfrak{o}\alpha+\mathfrak{i}\alpha,\penalty300  \mathfrak{i}\alpha)\) and \((\mathfrak{i},\penalty300  \mathfrak{o})=(\mathfrak{i}\alpha,\penalty300  \mathfrak{o}\alpha)=(\mathfrak{o}\alpha+\mathfrak{i}\alpha,\penalty300  \mathfrak{o}\alpha)\) that \(N(\mathfrak{i})N(\mathfrak{o}\alpha)=N(\mathfrak{i}\alpha)\), and hence in general
\[N(\mathfrak{i})=\frac{N(\mathfrak{b})}{N(\mathfrak{a})}=\frac{(\mathfrak{a}, \mathfrak{b})}{(\mathfrak{b}, \mathfrak{a})},\]
where \(\mathfrak{a}\), \(\mathfrak{b}\) denote any two ideals that satisfy the condition \(\mathfrak{a}\mathfrak{i}=\mathfrak{b}\), that is, \(\mathfrak{b}:\mathfrak{a}=\mathfrak{i}\).}.

\NFolio{V94}{565}By Theorem I in \Go{en-V94-s171}{§ 171}, \(\mathfrak{o}(\mathfrak{o}, \mathfrak{m})>\mathfrak{m}\), that is, \emph{the norm \(N(\mathfrak{m})\) of the ideal \(\mathfrak{m}\) is divisible by} \(\mathfrak{m}\), and consequently we can write the principal ideal as
\[\mathfrak{o}N(\mathfrak{m})=\mathfrak{m}\mathfrak{n},\tag{8}\]
where \(\mathfrak{n}\) denotes an ideal. This generalizes Theorem IV in \Go{en-V94-s176}{§ 176}, and we can call the ideal
\[\mathfrak{n}=N(\mathfrak{m})\mathfrak{m}^{-1}\tag{9}\]
the \emph{supplement} of \(\mathfrak{m}\); since the norm of the rational number \(N(\mathfrak{m})\) is equal to \(N(\mathfrak{m})^n\), it follows from (8), (5), and (3) that
\[N(\mathfrak{n})=N(\mathfrak{m})^{n-1},\tag{10}\]
so that \(\mathfrak{m}N(\mathfrak{m})^{n-2}\) is the supplement of \(\mathfrak{n}\).

The smallest natural number \(m=(\mathfrak{z}, \mathfrak{m})\) divisible by \(\mathfrak{m}\) certainly divides \(N(\mathfrak{m})\), since \([m]\) is the collection of all rational numbers contained in \(\mathfrak{m}\) (\Go{en-V94-s177}{§ 177}, X). On the other hand, since the ideal \(\mathfrak{o}m\) is divisible by \(\mathfrak{m}\) and so is of the form \(\mathfrak{m}\mathfrak{q}\), it follows from (5) and (3) that \(N(\mathfrak{m})\) divides \(N(\mathfrak{o}m)\), that is, \(m^n\), and from this we get (by \Go{en-V94-s178}{§ 178}, XIV) the theorem:

I. \emph{If \(\mathfrak{m}\) is an ideal relatively prime to the natural number \(k\), then \(N(\mathfrak{m})\) is also relatively prime to \(k\).}

Moreover, since the smallest natural number
\[p=(\mathfrak{z}, \mathfrak{p})\tag{11}\]
divisible by a \emph{prime ideal} \(\mathfrak{p}\) is always a \emph{natural prime number} (\Go{en-V94-s179}{§ 179}, VII), \(N(\mathfrak{p})\), being a divisor of \(p^n\), is itself a power of \(p\); we put
\[N(\mathfrak{p})=p^f\tag{12}\]
and call the exponent \(f\), which is always \(>0\) and \(\leqq n\), the \emph{degree} of the prime ideal \(\mathfrak{p}\).

More generally, by the \emph{degree of an arbitrary ideal} \(\mathfrak{m}\) we mean the number of natural prime numbers (equal or distinct) whose product is \(=N(\mathfrak{m})\); then by \NFolio{V94}{566}(5) the degree of a product is equal to the sum of the degrees of the factors, and \(\mathfrak{o}\) is the only ideal of degree zero.

As we now turn to the \emph{congruence} of numbers (in \(\mathfrak{o}\)) with respect to an arbitrary \emph{ideal} \(\mathfrak{m}\), we first note that two such congruences
\[\alpha\equiv\alpha',\quad \beta\equiv\beta'\Mod{\mathfrak{m}}\tag{13}\]
may not only be added and subtracted (as in \Go{en-V94-s171}{§ 171}), but may also be multiplied (and hence raised to powers); for since \(\mathfrak{o}\mathfrak{m}>\mathfrak{m}\), each of the products \((\alpha-\alpha')\beta\), \(\alpha'(\beta-\beta')\), and thus also their sum \(\alpha\beta-\alpha'\beta'\), is divisible by \(\mathfrak{m}\), so that
\[\alpha\beta\equiv\alpha'\beta'\Mod{\mathfrak{m}}.\tag{14}\]
If we put further
\[\mathfrak{a}=\mathfrak{m}+\mathfrak{o}\alpha,\quad \mathfrak{m}=\mathfrak{a}\mathfrak{b},\quad \mathfrak{o}\alpha=\mathfrak{a}\mathfrak{a}',\tag{15}\]
then \(\mathfrak{b}\) and \(\mathfrak{a}'\) are relatively prime ideals (by \Go{en-V94-s178}{§ 178}), and from a congruence of the form
\[\alpha\omega\equiv\alpha\omega'\Mod{\mathfrak{m}}\tag{16}\]
we always get the congruence
\[\omega\equiv\omega'\Mod{\mathfrak{b}};\tag{17}\]
for since \(\alpha(\omega-\omega')\) is contained in \(\mathfrak{m}\) and hence \(\mathfrak{a}\mathfrak{a}'(\omega-\omega')>\mathfrak{a}\mathfrak{b}\), it follows that \(\mathfrak{a}'(\omega-\omega')>\mathfrak{b}\) and thus also \(\mathfrak{o}(\omega-\omega')>\mathfrak{b}\), which was to be shown. Conversely, it is immediately clear that (16) also follows from (17).

If \(\alpha\) is \emph{relatively prime to} \(\mathfrak{m}\), so that \(\mathfrak{a}=\mathfrak{o}\), then \(\mathfrak{b}=\mathfrak{m}\), and in this case the congruence (16) may simply be divided by \(\alpha\). The same follows immediately from \(\mathfrak{o}=\mathfrak{m}+\mathfrak{o}\alpha\); for in \(\mathfrak{o}\) we can write \(1=\mu+\alpha\xi\), with \(\mu\) contained in \(\mathfrak{m}\), so in this case there is a number \(\xi\) that satisfies the congruence
\[\alpha\xi\equiv1\Mod{\mathfrak{m}}\tag{18}\]
(and conversely, it obviously follows from this that \(\mathfrak{m}+\mathfrak{o}\alpha=\mathfrak{o}\), so that \(\alpha\) is relatively prime to \(\mathfrak{m}\)). Now if we multiply (16) by \(\xi\), we get \(\omega\equiv\omega'\Mod{\mathfrak{m}}\), which was to be shown.

The number of all number classes \(\mathfrak{m}+\alpha\) in \(\mathfrak{o}\) with respect to the ideal \(\mathfrak{m}\) is \(=(\mathfrak{o}, \mathfrak{m})=N(\mathfrak{m})\). It is easy to see that any two numbers \(\alpha\), \(\alpha'\) congruent modulo \(\mathfrak{m}\) have one and the same greatest common divisor with \(\mathfrak{m}\), so that from \(\mathfrak{m}+\alpha=\mathfrak{m}+\alpha'\) it also follows that \(\mathfrak{m}+\mathfrak{o}\alpha=\mathfrak{m}+\mathfrak{o}\alpha'\); for since \(\alpha-\alpha'\) is divisible by \(\mathfrak{m}\), every factor \NFolio{V94}{567}of \(\mathfrak{m}\) that divides the one number \(\alpha'\) must also divide the other, because \(\alpha=(\alpha-\alpha')+\alpha'\). Thus every particular number class \(\mathfrak{m}+\alpha\) generates a particular ideal \(\mathfrak{m}+\mathfrak{o}\alpha\) that divides \(\mathfrak{m}\) and is entirely independent of the choice of its representative \(\alpha\). If \(\mathfrak{a}\) is a given factor of \(\mathfrak{m}=\mathfrak{a}\mathfrak{b}\), we set ourselves the task of finding the \emph{number} of all classes \(\mathfrak{m}+\alpha\) that generate this factor \(\mathfrak{a}\) and thus satisfy the condition \(\mathfrak{m}+\mathfrak{o}\alpha=\mathfrak{a}\). In the case \(\mathfrak{a}=\mathfrak{m}\), \(\mathfrak{b}=\mathfrak{o}\) this number is obviously \(=1\); but if \(\mathfrak{a}\) is a proper factor of \(\mathfrak{m}\), so that \(\mathfrak{b}\) is different from \(\mathfrak{o}\), then our question is answered at once by Theorem IV in \Go{en-V94-s171}{§ 171} if we put \(\mathfrak{n}=\mathfrak{a}\mathfrak{p}\) there and take for \(\mathfrak{p}\) all the prime ideals that divide \(\mathfrak{b}\). We prefer, however, to rely on the following considerations, which are indispensable in any case for other reasons.

First, the problem can be reduced to the particularly important special case \(\mathfrak{a}=\mathfrak{o}\), \(\mathfrak{b}=\mathfrak{m}\); we are then concerned with those classes \(\mathfrak{m}+\alpha\) whose numbers are \emph{relatively prime to} \(\mathfrak{m}\), and we shall always denote their \emph{number} by \(\varphi(\mathfrak{m})\). Obviously this function has exactly the same meaning for our domain \(\mathfrak{o}\) as the function \(\varphi\) considered in § 11 has for the domain \(\mathfrak{z}\) of rational integers, and in the case \(n=1\) it becomes that function\Fn{No ambiguity can arise from this, because the ideal \(\mathfrak{m}\) also completely determines the field \(\Omega\) and hence the meaning of \(\varphi(\mathfrak{m})\); for this reason I now replace the sign \(\psi\) chosen in the third edition (§ 174) by \(\varphi\).}. Now let \(\mathfrak{a}\) again denote an \emph{arbitrary} factor of \(\mathfrak{m}=\mathfrak{a}\mathfrak{b}\). We have already proved (in \Go{en-V94-s178}{§ 178}, X) that there is a number \(\alpha\) satisfying the condition \(\mathfrak{m}+\mathfrak{o}\alpha=\mathfrak{a}\), and all that remains is to find from \(\alpha\) \emph{all} the numbers \(\alpha'\) that satisfy the condition \(\mathfrak{m}+\mathfrak{o}\alpha'=\mathfrak{m}+\mathfrak{o}\alpha\). Now a module equation of the form \(\mathfrak{m}+\mathfrak{p}=\mathfrak{m}+\mathfrak{q}\) says only that every number in \(\mathfrak{p}\) is congruent to a number in \(\mathfrak{q}\) \(\Mod{\mathfrak{m}}\) and conversely. Thus a number \(\alpha'\) meets our requirement if and only if there are two numbers \(\omega\), \(\omega'\) satisfying the congruences \(\alpha'\equiv\alpha\omega\), \(\alpha\equiv\alpha'\omega'\Mod{\mathfrak{m}}\). From this it follows that \(\alpha\omega\omega'\equiv\alpha\Mod{\mathfrak{m}}\), and so by (16) and (17) we also have \(\omega\omega'\equiv1\Mod{\mathfrak{b}}\); hence by (18) \(\omega\) is \emph{relatively prime to} \(\mathfrak{b}\). Conversely, if this last condition holds and we put \(\alpha'\equiv\alpha\omega\Mod{\mathfrak{m}}\), we can choose a number \(\omega'\) by (18) so that \(\omega\omega'\equiv1\Mod{\mathfrak{b}}\), from which, by multiplying \NFolio{V94}{568}by \(\alpha\), we also get \(\alpha\equiv\alpha'\omega'\Mod{\mathfrak{m}}\). We therefore get all the numbers \(\alpha'\) we are looking for, and only those, if we put \(\alpha'\equiv\alpha\omega\Mod{\mathfrak{m}}\) and let \(\omega\) run through all numbers relatively prime to \(\mathfrak{b}\). Now by (16) and (17) the products \(\omega\alpha\) formed from two such numbers \(\omega\) are congruent modulo \(\mathfrak{m}\) if and only if these numbers \(\omega\) are congruent modulo \(\mathfrak{b}\); it follows \emph{that the number of classes \(\mathfrak{m}+\alpha'\) satisfying the condition \(\mathfrak{m}+\mathfrak{o}\alpha'=\mathfrak{a}\) is \(=\varphi(\mathfrak{b})\), where} \(\mathfrak{a}\mathfrak{b}=\mathfrak{m}\) (cf. § 13).

Since the number of all number classes with respect to \(\mathfrak{m}\) is \(=N(\mathfrak{m})\), we obviously get from this (as in § 13) the theorem
\[\sum\varphi(\mathfrak{b})=N(\mathfrak{m}),\tag{19}\]
where \(\mathfrak{b}\) runs through all the distinct factors of \(\mathfrak{m}\). If we carry over the considerations in § 138 to our domain, which presents no difficulty, we see that the function \(\varphi\) is completely determined by this theorem and that its general expression can easily be found. We leave this to the reader and take another route, which rests on generalizing the problem treated in § 25, namely on the following theorem, which we shall often have occasion to use.

II. \emph{If \(\mathfrak{m}\) is the product of the relatively prime ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\), and \(\varrho\), \(\sigma\), \(\tau\ldots\) are as many given numbers, then there are always numbers \(\omega\) that satisfy the simultaneous congruences
\[\omega\equiv\varrho\Mod{\mathfrak{a}},\quad \omega\equiv\sigma\Mod{\mathfrak{b}},\quad \omega\equiv\tau\Mod{\mathfrak{c}}\ldots,\tag{20}\]
and all these numbers \(\omega\) form a definite number class with respect to \(\mathfrak{m}\).}

If only two relatively prime ideals \(\mathfrak{a}\), \(\mathfrak{b}\) are involved, this follows immediately from Theorem III in \Go{en-V94-s171}{§ 171}, since \(\mathfrak{a}+\mathfrak{b}=\mathfrak{o}\), \(\mathfrak{a}-\mathfrak{b}=\mathfrak{a}\mathfrak{b}\); and since \(\mathfrak{a}\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\ldots\) are relatively prime ideals, we easily get our general theorem by repeating the same reasoning. But it can also be proved directly in the following way. If we put (as in \Go{en-V94-s178}{§ 178}, I and VIII) \(\mathfrak{m}=\mathfrak{a}\mathfrak{a}_1=\mathfrak{b}\mathfrak{b}_1=\mathfrak{c}\mathfrak{c}_1\ldots\), then \(\mathfrak{a}_1+\mathfrak{b}_1+\mathfrak{c}_1+\cdots=\mathfrak{o}\), and consequently in the ideals \(\mathfrak{a}_1\), \(\mathfrak{b}_1\), \(\mathfrak{c}_1\ldots\) there are numbers \(\alpha_1\), \(\beta_1\), \(\gamma_1\ldots\), respectively, satisfying the condition
\[\alpha_1+\beta_1+\gamma_1+\cdots=1.\tag{21}\]
\NFolio{V94}{569}Now if a number \(\omega\) satisfies the congruences (20), then multiplying them by \(\alpha_1\), \(\beta_1\), \(\gamma_1\ldots\) gives the congruences \(\omega\alpha_1\equiv\varrho\alpha_1\), \(\omega\beta_1\equiv\sigma\beta_1\), \(\omega\gamma_1\equiv\tau\gamma_1\ldots\) with respect to \(\mathfrak{m}\), and adding them gives, by (21), the congruence
\[\omega\equiv\varrho\alpha_1+\sigma\beta_1+\tau\gamma_1+\cdots\Mod{\mathfrak{m}};\tag{22}\]
conversely, every number \(\omega\) that can be written in this form (22) satisfies all the congruences (20), for example the first of them, since the numbers \(\beta_1\), \(\gamma_1\ldots\) are all divisible by \(\mathfrak{a}\), so that by (21) the number \(\alpha_1\equiv1\Mod{\mathfrak{a}}\), which was to be proved.

To every combination of classes \(\mathfrak{a}+\varrho\), \(\mathfrak{b}+\sigma\), \(\mathfrak{c}+\tau\ldots\) there therefore always corresponds a definite class \(\mathfrak{m}+\omega\), the collection of all the numbers common to those classes; conversely, it is clear that every class \(\mathfrak{m}+\omega\) always arises from one and only one such combination. Moreover, since by (20) the number \(\omega\) is relatively prime to \(\mathfrak{m}\) if and only if the numbers \(\varrho\), \(\sigma\), \(\tau\ldots\) are relatively prime to \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\), respectively, we get the following theorem (cf. § 12):

III. \emph{If \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) are relatively prime ideals, then}
\[\varphi(\mathfrak{a}\mathfrak{b}\mathfrak{c}\ldots)=\varphi(\mathfrak{a})\varphi(\mathfrak{b})\varphi(\mathfrak{c})\ldots.\tag{23}\]

Now every ideal different from \(\mathfrak{o}\) is either a power of a prime ideal or a product of several such powers \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\), which are also relatively prime ideals, while obviously
\[\varphi(\mathfrak{o})=1.\tag{24}\]
All that remains, then, is to find the function \(\varphi(\mathfrak{a})\) when \(\mathfrak{a}\) is divisible by one and only one prime ideal \(\mathfrak{p}\). But a number \(\varrho\) is relatively prime to \(\mathfrak{a}\) if and only if it is not divisible by \(\mathfrak{p}\), so to get the number \(\varphi(\mathfrak{a})\) of all these classes \(\mathfrak{a}+\varrho\) we must subtract from the number \((\mathfrak{o}, \mathfrak{a})\) of all classes the number \((\mathfrak{p}, \mathfrak{a})\) of those classes whose numbers are divisible by \(\mathfrak{p}\). Since \((\mathfrak{o},\penalty300  \mathfrak{p})(\mathfrak{p},\penalty300  \mathfrak{a})=(\mathfrak{o},\penalty300  \mathfrak{a})=N(\mathfrak{a})\), this gives
\[\varphi(\mathfrak{a})=N(\mathfrak{a})\left(1-\frac{1}{N(\mathfrak{p})}\right),\tag{25}\]
and from it the general theorem
\[\varphi(\mathfrak{m})=N(\mathfrak{m})\prod\left(1-\frac{1}{N(\mathfrak{p})}\right),\tag{26}\]
\NFolio{V94}{570}where the product sign extends over all the distinct prime ideals \(\mathfrak{p}\) that divide \(\mathfrak{m}\). It is easy to see how the theorems (23) and (19) can in turn be deduced from this (cf. §§ 12, 14). This solves our problem.~---

Now let \(\varrho\) denote any fixed number relatively prime to \(\mathfrak{m}\), while \(\varrho'\) runs through a system of \(\varphi(\mathfrak{m})\) numbers incongruent modulo \(\mathfrak{m}\) and relatively prime to \(\mathfrak{m}\). Then the products \(\varrho\varrho'\) are incongruent and are likewise relatively prime to \(\mathfrak{m}\); each of these numbers \(\varrho\varrho'\) is therefore congruent to one of the numbers \(\varrho'\), and each of the latter to one of the former. Hence the product \(\sigma\) of the numbers \(\varrho'\) is also congruent to the product \(\sigma\varrho^{\varphi(\mathfrak{m})}\) of the numbers \(\varrho\varrho'\), and since \(\sigma\) is likewise relatively prime to \(\mathfrak{m}\), we get the theorem:

IV. \emph{If \(\mathfrak{m}\) is an ideal and \(\varrho\) is relatively prime to \(\mathfrak{m}\), then}
\[\varrho^{\varphi(\mathfrak{m})}\equiv1\Mod{\mathfrak{m}}.\tag{27}\]

This obviously corresponds to the generalized form of Fermat’s theorem in rational number theory (§ 19), and from it the following theorem follows immediately:

V. \emph{If \(\mathfrak{p}\) is a prime ideal, every number \(\omega\) satisfies the congruence}
\[\omega^{N(\mathfrak{p})}\equiv\omega\Mod{\mathfrak{p}}.\tag{28}\]

Of the inexhaustible series of investigations that start from this fundamental theorem, space allows us to give only a few hints, which the reader can follow up without difficulty\Fn{Cf. my papers published by the Göttingen Society of Sciences, \emph{Ueber den Zusammenhang zwischen der Theorie der Ideale und der Theorie der höheren Congruenzen} (vol. 23, 1878) and \emph{Ueber die Discriminanten endlicher Körper} (vol. 29, 1882), and also the paper by \emph{Stickelberger: Ueber eine Verallgemeinerung der Kreistheilung} (Math. Annalen, vol. 37).}. The first step is to carry over all the theorems in §§ 26 to 31 on congruences, power residues, and primitive roots to congruences whose coefficients are arbitrary numbers of our domain \(\mathfrak{o}\) and whose modulus is a prime ideal \(\mathfrak{p}\). If \(p\) and \(f\) retain the meanings given in (11) and (12), then in conjunction with (28) this gives the congruence, identical in the \emph{variable \(t\)},
\[t^{p^f}-t\equiv\prod(t-\omega)\Mod{\mathfrak{p}},\tag{29}\]
where all the incongruent numbers \(\omega\) \NFolio{V94}{571}are included under the product sign \(\prod\). To this we add a consideration that could not yet arise in the theory of rational numbers. If by the \emph{height} of a number \(\alpha\) (with respect to \(\mathfrak{p}\)) we mean the \emph{smallest} natural number \(a\) satisfying the condition
\[\alpha^{p^a}\equiv\alpha\Mod{\mathfrak{p}},\tag{30}\]
then the \(a\) numbers
\[\alpha, \alpha^p, \alpha^{p^2}\ldots\alpha^{p^{a-1}}\tag{31}\]
are incongruent, and the two congruences
\[\alpha^{p^r}\equiv\alpha^{p^s}\Mod{\mathfrak{p}}\text{ and }r\equiv s\Mod{a}\tag{32}\]
are equivalent, from which it follows at once that the height \(a\) is a \emph{divisor} of the degree \(f\). The system of all numbers whose height is \(=1\) coincides with the module \(\mathfrak{p}+\mathfrak{z}\), that is, with the system of all numbers congruent to a \emph{rational} number. Among the numbers of height \(f\) are, for example, all the primitive roots of \(\mathfrak{p}\).

The \(a\) numbers (31), or any numbers congruent to them, form the \emph{period} of the number \(\alpha\); each has the same height and generates the same period. Now by the property of the binomial coefficients mentioned in § 20, for any two integers \(\mu\), \(\nu\) we have the congruence
\[(\mu\pm\nu)^p\equiv\mu^p\pm\nu^p\Mod{p};\tag{33}\]
it follows that every symmetric function of the numbers (31) formed by addition and multiplication has height 1, and hence that there is an identical congruence of the form
\[(t-\alpha)(t-\alpha^p)\ldots(t-\alpha^{p^{a-1}})\equiv P(t)\Mod{\mathfrak{p}},\tag{34}\]
where \(P(t)\) denotes a polynomial in \(t\) with \emph{rational} integer coefficients. In the theory of \emph{these} functions with respect to the modulus \(p\), \(P(t)\) is a so-called \emph{prime function}\Fn{Cf. my paper cited on p. 61, art. 6.}, because from a congruence of the form
\[P(\alpha)\equiv0\Mod{\mathfrak{p}}\tag{35}\]
we also get, by raising to powers, \(P(\alpha')\equiv0\Mod{\mathfrak{p}}\), where \(\alpha'\) denotes \emph{any} number of the period (31). Now if in (29) we combine the factors \(t-\omega\) corresponding to the numbers \(\omega\) in each period into a function \(P(t)\), and \NFolio{V94}{572}bear in mind that every congruence between rational numbers with respect to \(\mathfrak{p}\) also holds with respect to the modulus \(p\), we get an identical congruence of the form
\[t^{p^f}-t\equiv\prod P(t)\Mod{p},\tag{36}\]
entirely independent of the nature of the field \(\Omega\). The right-hand side is a product consisting entirely of prime functions whose degrees are divisors of \(f\), and in the theory of these identical congruences between functions it is shown\Fn{Loc. cit., art. 19.} that every such prime function must also occur once in this product.

If from a number \(\alpha\) of height \(a\) and rational integer coefficients \(x\) we form all the numbers \(\nu\) of the form
\[\nu\equiv x_1\alpha^{a-1}+x_2\alpha^{a-2}+\cdots+x_a\Mod{\mathfrak{p}},\tag{37}\]
it is easy to see that they coincide with all the roots of the congruence
\[\nu^{p^a}\equiv\nu\Mod{\mathfrak{p}},\tag{38}\]
and thus with all the numbers whose height is a divisor of \(a\). The collection \(\mathfrak{n}\) of all these numbers \(\nu\), which by \Go{en-V94-s173}{§ 173} can also be denoted by \(\mathfrak{p}+(\alpha)_a\), is an \emph{order} (\Go{en-V94-s170}{§ 170}), and apart from these orders corresponding to all the divisors \(a\) of \(f\), there is no other order in \(\mathfrak{o}\) that divides \(\mathfrak{p}\). The \emph{conductor} of the order \(\mathfrak{n}\), by which we always mean the quotient \(\mathfrak{n}:\mathfrak{o}\)\Fn{Cf. \Go{en-D82-s7}{§ 7} of my paper \emph{Ueber die Discriminanten endlicher Körper} (Göttingen 1882).}, is \(=\mathfrak{p}\) or \(=\mathfrak{o}\) according as \(a<f\) or \(a=f\), since in the latter case obviously \(\mathfrak{n}=\mathfrak{o}\). That there are always numbers \(\alpha\) of height \(a\) when \(a\) is any divisor of \(f\) follows easily from the earlier theorems, and by using the method in § 138 one also finds the general expression for the number of all incongruent numbers of this kind.

Finally we note that the theory of \emph{identical} congruences mentioned above, in which functions of a \emph{variable} with rational coefficients are considered with respect to a natural prime number \(p\) as modulus, can likewise be carried over to functions whose coefficients are arbitrary numbers of our domain \(\mathfrak{o}\), while any prime ideal \(\mathfrak{p}\) serves as modulus, \NFolio{V94}{573}and since this extension is needed for some deeper investigations, we recommend that the reader carry it out.

\Head{\SecMark{V94-s181}{§ 181}§. 181.}
We have seen that every ideal \(\mathfrak{a}\) can be turned into a principal ideal \(\mathfrak{a}\mathfrak{m}\) by multiplying it by a suitable ideal \(\mathfrak{m}\) (\Go{en-V94-s177}{§ 177}, IX), and we shall now call two ideals \(\mathfrak{a}\), \(\mathfrak{a}'\) \emph{equivalent} if multiplying them both by one and the same factor \(\mathfrak{m}\) gives principal ideals \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\), \(\mathfrak{a}'\mathfrak{m}=\mathfrak{o}\mu'\); then \(\mathfrak{a}\mu'=\mathfrak{a}'\mu\), and if we put \(\mu'\mu^{-1}=\eta\), which is an integral or fractional number, we get \(\mathfrak{a}'=\mathfrak{a}\eta\). Conversely, if there is a number \(\eta\) that satisfies this condition, the ideals \(\mathfrak{a}\), \(\mathfrak{a}'\) are equivalent, because from \(\mathfrak{a}\mathfrak{m}=\mathfrak{o}\mu\) it then also follows that \(\mathfrak{a}'\mathfrak{m}=\mathfrak{o}\mu'\), where \(\mu'=\mu\eta\) is certainly an integer. This shows at once that \emph{every} factor \(\mathfrak{m}\) that turns one of two equivalent ideals \(\mathfrak{a}\), \(\mathfrak{a}'\) into a principal ideal does the same for the other ideal, and consequently that any two ideals \(\mathfrak{a}'\), \(\mathfrak{a}''\) equivalent to a third ideal \(\mathfrak{a}\) must always be equivalent to each other as well. On this theorem rests the possibility of dividing all ideals into \emph{ideal classes}. If \(\mathfrak{a}\) is a particular ideal, the collection \(A\) of \emph{all} ideals \(\mathfrak{a}\), \(\mathfrak{a}'\), \(\mathfrak{a}''\ldots\) equivalent to \(\mathfrak{a}\) has the property that any two ideals \(\mathfrak{a}'\), \(\mathfrak{a}''\) contained in it are equivalent to each other, and if \(\mathfrak{a}'\) is any ideal contained in \(A\), then \(A\) is also the collection of all ideals equivalent to \(\mathfrak{a}'\). We call such a system \(A\) of ideals an \emph{ideal class}, or more briefly a \emph{class}, since there is no danger here of confusing it with a number class. Every class \(A\) is completely determined by any ideal \(\mathfrak{a}\) it contains, and the latter can therefore always be taken as the \emph{representative} of the whole class \(A\).

We shall denote the class represented by the ideal \(\mathfrak{o}\) by \(O\) and call it the \emph{principal class}, since it obviously consists of all principal ideals \(\mathfrak{o}\eta\).

If \(\mathfrak{a}\), \(\mathfrak{a}'\) are equivalent, the same is true of \(\mathfrak{a}\mathfrak{b}\), \(\mathfrak{a}'\mathfrak{b}\), because from \(\mathfrak{a}'=\mathfrak{a}\eta\) it also follows that \(\mathfrak{a}'\mathfrak{b}=(\mathfrak{a}\mathfrak{b})\eta\); if in addition \(\mathfrak{b}\), \(\mathfrak{b}'\) are equivalent, it follows in the same way that \(\mathfrak{a}'\mathfrak{b}\), \(\mathfrak{a}'\mathfrak{b}'\) are equivalent, and hence that \(\mathfrak{a}\mathfrak{b}\), \(\mathfrak{a}'\mathfrak{b}'\) are equivalent too. Thus if \(\mathfrak{a}\) runs through all the ideals of class \(A\), and likewise \(\mathfrak{b}\) through all the ideals of class \(B\), then all the products \(\mathfrak{a}\mathfrak{b}\) belong to one \NFolio{V94}{574}and the same class \(K\), which may, however, contain infinitely many other ideals. We shall denote this class \(K\) by \(AB\), and call it the \emph{product} of \(A\), \(B\) or the class \emph{composed} from \(A\) and \(B\). Obviously \(AB=BA\), where the equals sign means that the two classes are identical, and from \((\mathfrak{a}\mathfrak{b})\mathfrak{c}=\mathfrak{a}(\mathfrak{b}\mathfrak{c})\) there follows, for any three classes, the theorem \((AB)C=A(BC)\). We can therefore use the same reasoning as for the multiplication of numbers or ideals, and prove that when composing arbitrarily many classes \(A_1\), \(A_2\ldots A_m\), the arrangement of the successive multiplications, each of which combines two classes into their product, has no effect on the final result, which can be denoted briefly by \(A_1A_2\ldots A_m\) (cf. § 2). If the ideals \(\mathfrak{a}_1\), \(\mathfrak{a}_2\ldots\mathfrak{a}_m\) are representatives of the classes \(A_1\), \(A_2\ldots A_m\), then the ideal \(\mathfrak{a}_1\mathfrak{a}_2\ldots\mathfrak{a}_m\) is a representative of the product \(A_1A_2\ldots A_m\). If all \(m\) factors are \(=A\), their product is called the \emph{\(m\)th power} of \(A\) and is denoted by \(A^m\); in addition we put \(A^1=A\) and \(A^0=O\). The following two cases are of particular importance.

From \(\mathfrak{o}\mathfrak{a}=\mathfrak{a}\) follows the theorem \(OA=A\), which holds for every class \(A\).

Moreover, since every ideal \(\mathfrak{a}\) can be turned into a principal ideal \(\mathfrak{a}\mathfrak{m}\) by multiplying it by an ideal \(\mathfrak{m}\), for every class \(A\) there is a corresponding class \(M\) satisfying the condition \(AM=O\), and only one; for if the class \(M'\) also satisfies the condition \(AM'=O\), then
\[M'=OM'=(AM)M'=(AM')M=OM=M.\]
This class \(M\) is called the \emph{opposite} or \emph{inverse} class of \(A\), and is to be denoted by \(A^{-1}\); obviously, conversely, \(A\) is the inverse class of \(A^{-1}\). If we further define \(A^{-m}\) as the inverse class of \(A^m\), the following theorems hold for arbitrary rational integer exponents \(r\), \(s\):
\[A^rA^s=A^{r+s},\quad (A^r)^s=A^{rs},\quad (AB)^r=A^rB^r.\]

Finally it is clear that from \(AB=AC\) we always get \(B=C\) by multiplying by \(A^{-1}\).

To look more deeply into the nature of ideal classes, we now choose an arbitrary basis of \(\mathfrak{o}\) consisting of \(n\) integers \(\omega_1\), \(\omega_2\ldots\omega_n\); then every number
\[\omega=h_1\omega_1+h_2\omega_2+\cdots+h_n\omega_n\tag{1}\]
whose coordinates \(h_1\), \(h_2\ldots h_n\) are integers is also an integer of the field. If we give the coordinates all integer \NFolio{V94}{575}values whose absolute values do not exceed a given positive value \(k\), then obviously the absolute values of the corresponding numbers \(\omega\), if they are real, or their analytic moduli, if they are imaginary, are all \(\leqq rk\), where \(r\) denotes the sum of the absolute values or moduli of \(\omega_1\), \(\omega_2\ldots\omega_n\) and is therefore a constant entirely independent of \(k\). Moreover, since the norm \(N(\omega)\) is a product of \(n\) conjugate numbers \(\omega\) of the form above, we have at the same time
\[\pm N(\omega)\leqq Hk^n,\tag{2}\]
where \(H\) also denotes a constant depending only on the basis. Then the following theorem holds:

I. \emph{From every finite module \(\mathfrak{a}\) whose basis is also a basis of the field \(\Omega\), we can choose a nonzero integer \(\alpha\) such that
\[\pm N(\alpha)\leqq H(\mathfrak{o}, \mathfrak{a}).\tag{3}\]
}

For since \((\mathfrak{o}, \mathfrak{a})>0\) (\Go{en-V94-s175}{§ 175}), we can determine the natural number \(k\) by the conditions
\[k^n\leqq(\mathfrak{o}, \mathfrak{a})<(k+1)^n\tag{4}\]
and give each of the \(n\) coordinates in (1) all the \((k+1)\) values \(0\), \(1\), \(2\ldots k\). This gives distinct numbers \(\omega\), and since their number is \(=(k+1)^n\), and thus \(>(\mathfrak{o}, \mathfrak{a})\), among them there are at least two distinct numbers \(\beta\), \(\gamma\) that are congruent modulo \(\mathfrak{a}\); hence their difference \(\beta-\gamma\) is a nonzero integer \(\alpha\) in \(\mathfrak{a}\). Now since the coordinates of the numbers \(\beta\), \(\gamma\) lie in the sequence \(0\), \(1\), \(2\ldots k\), the absolute values of the coordinates of this number \(\alpha\) do not exceed \(k\), and from this, taking (2) and (4) into account, we get equation (3), which was to be proved.

As an immediate consequence we get the fundamental theorem:

II. \emph{In every ideal class \(M\) there is at least one ideal \(\mathfrak{m}\) whose norm does not exceed the constant \(H\)}\Fn{Cf. \emph{H. Minkowski: Théorèmes arithmétiques} (Compte rendu of the Paris Academy for January 26, 1891); \emph{Ueber die positiven quadratischen Formen und über kettenbruchähnliche Algorithmen} (Crelle’s Journal, vol. 107). These important investigations, which will shortly appear in a fuller treatment as a separate work (\emph{Geometrie der Zahlen}), show, among other things, that (when \(n>1\)) the constant \(H\) may be taken \emph{smaller} than the square root of the absolute value of the fundamental number \(D\), from which it follows at once that \(D\) is \(>1\) in absolute value.}, \emph{and consequently the number of ideal classes is finite.}

\NFolio{V94}{576}For if we apply the preceding theorem to an \emph{ideal} \(\mathfrak{a}\) chosen at will from the inverse class \(M^{-1}\), then \(\mathfrak{o}\alpha>\mathfrak{a}\), and so \(\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{m}\), where \(\mathfrak{m}\) denotes an ideal of class \(M\); at the same time \(\pm N(\alpha)=N(\mathfrak{a})N(\mathfrak{m})=(\mathfrak{o}, \mathfrak{a})N(\mathfrak{m})\), and so \(N(\mathfrak{m})\leqq H\). But if we bear in mind that there are only finitely many natural numbers that do not exceed \(H\), and that every ideal \(\mathfrak{m}\) is (by \Go{en-V94-s180}{§ 180}, (8)) a factor of its norm, then it follows (by \Go{en-V94-s177}{§ 177}, VIII) that the number of ideals \(\mathfrak{m}\) satisfying the condition \(N(\mathfrak{m})\leqq H\), and consequently the number of ideal classes \(M\), is finite, which was to be proved.

It is now immediately clear that everything we said in the theory of quadratic forms about the composition of primitive classes of the first kind (§ 149) can be carried over word for word to our ideal classes. Here, however, we single out only the one theorem that if \(h\) denotes the \emph{number of all classes}, every ideal class \(A\) satisfies the condition
\[A^h=O.\]
Thus if \(\mathfrak{a}\) is an arbitrary ideal, \(\mathfrak{a}^h\) is always a \emph{principal ideal}; if we now put
\[\mathfrak{a}^h=\mathfrak{o}\mu\]
and
\[\alpha_0^h=\mu,\quad \alpha_0=\sqrt[h]{\mu},\]
then \(\alpha_0\) is an algebraic integer (\Go{en-V94-s173}{§ 173}, V). If it belongs to the field \(\Omega\) and hence to the domain \(\mathfrak{o}\) as well, then \(\mathfrak{a}\) is obviously a principal ideal, namely \(=\mathfrak{o}\alpha_0\); consequently, if \(\mathfrak{a}\) is not a principal ideal, the number \(\alpha_0\) certainly does not belong to the field \(\Omega\). Nevertheless, even in the latter case the ideal \(\mathfrak{a}\) and the number \(\alpha_0\) are related in that \(\mathfrak{a}\) is the collection of all numbers in \(\mathfrak{o}\) divisible by \(\alpha_0\) (\Go{en-V94-s174}{§ 174}). For if \(\alpha\) is contained in \(\mathfrak{a}\), so that \(\alpha^h\) is divisible by \(\mathfrak{a}^h\) and hence also by \(\mu\), then \(\alpha\) is also divisible by \(\sqrt[h]{\mu}=\alpha_0\); and conversely, if \(\alpha\) is a number contained in \(\mathfrak{o}\) and divisible by \(\alpha_0\), then \(\alpha^h\) \NFolio{V94}{577}is divisible by \(\alpha_0^h=\mu\) and hence also by \(\mathfrak{a}^h\), from which it follows easily (by \Go{en-V94-s179}{§ 179}) that \(\alpha\) is also divisible by \(\mathfrak{a}\). Thus if we call such a number \(\alpha_0\) an \emph{ideal number} of the field \(\Omega\), as opposed to the \emph{actual} numbers contained in \(\Omega\), we can think of every ideal \(\mathfrak{a}\) as the collection of all numbers contained in \(\mathfrak{o}\) that are divisible by an actual or ideal number \(\alpha_0\). To this we attach the proof of the following theorem, already announced earlier (\Go{en-V94-s174}{§ 174}):

III. \emph{Any two algebraic integers \(\alpha\), \(\beta\) always have a common divisor \(\delta_0\) that can be written in the form \(\alpha\xi_0+\beta\eta_0\), where \(\xi_0\), \(\eta_0\) are also algebraic integers.}

We assume that both numbers \(\alpha\), \(\beta\) are nonzero, since otherwise the theorem is evident. Now there is always (by \Go{en-V94-s164}{§ 164}) a field \(\Omega\) of finite degree that contains both numbers \(\alpha\), \(\beta\), and let \(\mathfrak{o}\) again be the system of all integers of this field, and \(h\) the number of ideal classes. If \(\mathfrak{d}\) is the greatest common divisor of the two principal ideals
\[\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{d},\quad \mathfrak{o}\beta=\mathfrak{b}\mathfrak{d},\]
then \(\mathfrak{a}\), \(\mathfrak{b}\) are relatively prime ideals, and consequently so are their powers \(\mathfrak{a}^h\), \(\mathfrak{b}^h\). If we now put
\[\mathfrak{d}^h=\mathfrak{o}\gamma,\]
where \(\gamma\) is contained in \(\mathfrak{o}\), then, since \(\alpha^h\) and \(\beta^h\) are divisible by \(\mathfrak{d}^h\), we have
\[\alpha^h=\mu\gamma,\quad \beta^h=\nu\gamma,\quad \mathfrak{o}\mu=\mathfrak{a}^h,\quad \mathfrak{o}\nu=\mathfrak{b}^h,\]
where \(\mu\), \(\nu\) are likewise contained in \(\mathfrak{o}\) and are relatively prime numbers (\Go{en-V94-s178}{§ 178}, XIII); there are therefore two numbers \(\varrho\), \(\sigma\) in \(\mathfrak{o}\) that satisfy the condition
\[\mu\varrho+\nu\sigma=1.\]
Now define the ideal number \(\delta_0\) belonging to \(\mathfrak{d}\), and also the numbers \(\alpha_0\), \(\beta_0\), by
\[\delta_0=\sqrt[h]{\gamma},\quad \alpha=\alpha_0\delta_0,\quad \beta=\beta_0\delta_0;\]
then
\[\gamma=\delta_0^h,\quad \mu=\alpha_0^h,\quad \nu=\beta_0^h,\]
so \(\alpha_0\), \(\beta_0\) are the ideal integers belonging to \(\mathfrak{a}\), \(\mathfrak{b}\), and \(\delta_0\) is a \emph{common divisor} of the two given numbers \(\alpha\), \(\beta\). Finally, if we put \NFolio{V94}{578}\[\xi_0=\alpha_0^{h-1}\varrho,\quad \eta_0=\beta_0^{h-1}\sigma,\]
then \(\xi_0\), \(\eta_0\) are integers that satisfy the conditions
\[\alpha_0\xi_0+\beta_0\eta_0=1,\quad \alpha\xi_0+\beta\eta_0=\delta_0,\]
which was to be proved.

This number \(\delta_0\), and indeed every number associated with it, deserves the name \emph{greatest common divisor of} \(\alpha\), \(\beta\), because every common divisor of the two numbers must divide \(\delta_0\). Moreover, since every ideal \(\mathfrak{d}\) can be represented as the greatest common divisor of two principal ideals \(\mathfrak{o}\alpha\), \(\mathfrak{o}\beta\) (\Go{en-V94-s178}{§ 178}, XII), we can also understand by an \emph{ideal number} of the field \(\Omega\) any number \(\delta_0\) that is the greatest common divisor of two \emph{actual} numbers \(\alpha\), \(\beta\), that is, numbers contained in \(\mathfrak{o}\).

After this digression we return once more to the division of all ideals into \emph{classes}; for there is a case in which it may be useful to replace the division described above by another that goes a little further. Two principal ideals \(\mathfrak{o}\mu\), \(\mathfrak{o}\nu\) are obviously identical if and only if the two numbers \(\mu\), \(\nu\) are associated, that is, if \(\nu=\varepsilon\mu\), where \(\varepsilon\) denotes a unit. If the norm of \(\mu\) is \emph{positive}, it is also the norm of the principal ideal \(\mathfrak{o}\mu\). It can also happen, however, that the norms of \emph{all} numbers \(\varepsilon\mu\) associated with a particular number \(\mu\) are \emph{negative}; this can happen if and only if the field \(\Omega\) contains numbers of negative norm but no unit among them\Fn{The degree \(n\) of such a field \(\Omega\) must, as is easy to see, be an \emph{even} number, and among the fields conjugate to \(\Omega\) there must also be some that consist entirely of \emph{real} numbers. Such a field is, for example, the quadratic field with fundamental number \(=+12\), whereas the one with fundamental number \(+8\) does not have this property.}. In this case it is useful for some investigations to call two ideals \(\mathfrak{a}\), \(\mathfrak{a}'\) \emph{equivalent} only if there is a number \(\eta\) of \emph{positive} norm that satisfies the condition \(\mathfrak{a}\eta=\mathfrak{a}'\), and this obviously doubles the number of ideal classes. The principal class \(O\) now consists only of those principal ideals \(\mathfrak{o}\mu\) corresponding to numbers \(\mu\) of positive norm, while the remaining principal ideals form a separate class that is its own opposite\Fn{A still further restriction is to require that every real number conjugate to the generating number \(\mu\) be positive.}. But the \NFolio{V94}{579}general theorems about composition of classes are not changed by this. It is also easy to prove that every ideal \(\mathfrak{a}\) can be turned into an ideal of the present principal class \(O\) by multiplying it by a factor \(\mathfrak{m}\) relatively prime to an arbitrarily given ideal \(\mathfrak{b}\). For once we have chosen (by \Go{en-V94-s178}{§ 178}, X) a number \(\alpha\) from \(\mathfrak{a}\) so that \(\mathfrak{a}\mathfrak{b}+\mathfrak{o}\alpha=\mathfrak{a}\), every number \(\mu\) that is \(\equiv\alpha\Mod{\mathfrak{a}\mathfrak{b}}\) has the same property (by \Go{en-V94-s180}{§ 180}), and we need only show that among these numbers \(\mu\) there are also some with positive norm. Obviously this is achieved by putting \(\mu=\alpha+m\) and choosing the natural number \(m\), divisible by \(\mathfrak{a}\mathfrak{b}\), so large that all the real conjugates of \(\mu\) are positive; then \(\mathfrak{o}(\alpha+m)=\mathfrak{a}\mathfrak{m}\) gives the required factor \(\mathfrak{m}\). The theorem thus proved in a wider form can obviously also be stated as follows:

IV. \emph{Given an arbitrary ideal, there are in every ideal class \(M\) ideals \(\mathfrak{m}\) that have no common divisor with it other than \(\mathfrak{o}\).}

To conclude, we note that the division of \emph{ideals} into classes can be carried over to all \emph{modules} of the form (8) in \Go{en-V94-s175}{§ 175}: we call two such modules \(\mathfrak{a}\), \(\mathfrak{a}'\) \emph{equivalent} and put them in the same \emph{module class} \(A\) if there is a number \(\eta\) that satisfies the condition \(\mathfrak{a}\eta=\mathfrak{a}'\). All modules of a class \(A\) have the same order \(\mathfrak{n}\), and the principal class of this order consists of all principal modules \(\mathfrak{n}\eta\), where \(\eta\) can be any nonzero number of the field \(\Omega\). Every class consists of infinitely many integral and fractional modules; a class of order \(\mathfrak{o}\) consists of ideals and ideal fractions (note on p. 560), and the system of the former is an ideal class in the sense given above. If \(\mathfrak{a}\), \(\mathfrak{b}\) run through all the modules of classes \(A\), \(B\), respectively, then the products \(\mathfrak{a}\mathfrak{b}\) form a class \(AB\), and the quotients \(\mathfrak{b}:\mathfrak{a}\) a class \(B:A\), from which the meaning of the signs \(A^0\) and \(A^{-1}\) is also clear; likewise the complements of all the modules contained in a class form a class (note on p. 536). According as a class consists entirely of proper or entirely of improper modules (p. 506), it is to be called a proper or an improper class. \NFolio{V94}{580}The appearance of the latter (already in fields of degree three) makes this theory, which does after all seem indispensable for certain investigations (for example, on higher laws of reciprocity), not a little harder\Fn{It is treated to a certain extent in my work: \emph{Ueber die Anzahl der Ideal-Classen in den verschiedenen Ordnungen eines endlichen Körpers} (Braunschweig 1877). Cf. \Go{en-V94-s187}{§ 187}.}. Even the proof that the number of classes \(A\) belonging to a particular order \(\mathfrak{n}\) is finite must proceed somewhat differently from the proof above for ideals, for example as follows. If we choose at will from \(A\) a module \(\mathfrak{a}\) divisible by the order \(\mathfrak{n}\) and apply Theorem I to it, we get \(\mathfrak{a}\alpha>\mathfrak{n}\alpha>\mathfrak{a}>\mathfrak{n}>\mathfrak{o}\), and hence \((\mathfrak{o},\penalty300 \mathfrak{a})=(\mathfrak{o},\penalty300 \mathfrak{n})(\mathfrak{n},\penalty300 \mathfrak{a})\). Since at the same time (by \Go{en-V94-s175}{§ 175}, (12)) \(\pm N(\alpha)=(\mathfrak{a},\penalty300 \mathfrak{a}\alpha)=(\mathfrak{a},\penalty300 \mathfrak{n}\alpha)(\mathfrak{n}\alpha,\penalty300 \mathfrak{a}\alpha)=(\mathfrak{a},\penalty300 \mathfrak{n}\alpha)(\mathfrak{n},\penalty300 \mathfrak{a})\), it follows that \((\mathfrak{a},\mathfrak{n}\alpha)\leqq H(\mathfrak{o},\mathfrak{n})\); thus in every class \(A\) of order \(\mathfrak{n}\) there is at least one module \(\mathfrak{a}'=\mathfrak{a}\alpha^{-1}\) satisfying the conditions \(\mathfrak{n}>\mathfrak{a}'\) and \((\mathfrak{a}',\mathfrak{n})\leqq H(\mathfrak{o},\mathfrak{n})\). But if we consider a particular one of the (finitely many) natural numbers \(m\) that are \(\leqq H(\mathfrak{o},\mathfrak{n})\) and bear in mind that \((\mathfrak{n}m^{-1},\mathfrak{n})=(\mathfrak{n},\mathfrak{n}m)=m^n>0\), it follows from Theorems I and II in \Go{en-V94-s171}{§ 171} that there are only finitely many modules \(\mathfrak{a}'\) satisfying the conditions \(\mathfrak{n}>\mathfrak{a}'\) and \((\mathfrak{a}',\mathfrak{n})=m\), and hence also \(\mathfrak{a}'>\mathfrak{n}m^{-1}\). Thus the number of classes \(A\) of order \(\mathfrak{n}\) is also \emph{finite}, which was to be proved.

\Head{\SecMark{V94-s182}{§ 182}§. 182.}
The theory of ideals of a field \(\Omega\) is directly connected with the theory of the \emph{decomposable forms} that correspond to the same field\Fn{Lagrange first considered such forms in the paper: \emph{Sur la solution des problèmes indéterminés du second degré}. § VI. Mém. de l'Ac. de Berlin. Vol. XXIII, 1769. (OEuvres de L. vol. II, 1868, p. 375.) --- \emph{Additions aux Élémens d'Algèbre par L. Euler}. § IX.}; here we shall do no more than sketch the main lines of this connection.

Let \(X\) be a homogeneous polynomial of the \(n\)th degree in \(n\) independent variables \(x_1\), \(x_2\ldots x_n\), and let us assume that it is a decomposable form, that is, that it can be expressed as a product of \(n\) \emph{linear} functions \(u_1\), \(u_2\ldots u_n\). By the \emph{discriminant} of the form \(X\) we then mean the square \NFolio{V94}{581}\[\left(\sum\pm\frac{\partial u_1}{\partial x_1}\frac{\partial u_2}{\partial x_2}\cdots\frac{\partial u_n}{\partial x_n}\right)^2=\Delta(X)\tag{1}\]
of the functional determinant formed from the constant coefficients occurring in the factors \(u\)\Fn{\emph{Hermite: Sur la théorie des formes quadratiques} (Crelle's Journal, vol. 47, p. 331). --- The discriminant of the binary quadratic form \(ax^2+bxy+cy^2\) is \(=b^2-4ac\).}. Now if
\[X=u_1u_2\ldots u_n\tag{2}\]
is a given decomposable form of this kind, the functions \(u_1\), \(u_2\ldots u_n\) are indeed determined only up to constant factors, and we could replace them, without changing \(X\), by \(c_1u_1\), \(c_2u_2\ldots c_nu_n\), where \(c_1\), \(c_2\ldots c_n\) are arbitrary constants subject only to the condition that their product is \(=1\); but it follows from this that \(\Delta(X)\) is independent of the choice of these constants and is thus completely determined by the form \(X\) alone. The same follows from the theorem
\[X^2\sum\pm\frac{\partial^2\log X}{\partial x_1\partial x_1}\frac{\partial^2\log X}{\partial x_2\partial x_2}\cdots\frac{\partial^2\log X}{\partial x_n\partial x_n}=(-1)^n\Delta(X),\tag{3}\]
which follows from
\[\begin{gathered}-\frac{\partial^2\log X}{\partial x_r\partial x_s}=\\ \frac{\partial\log u_1}{\partial x_r}\frac{\partial\log u_1}{\partial x_s}+\frac{\partial\log u_2}{\partial x_r}\frac{\partial\log u_2}{\partial x_s}+\cdots+\frac{\partial\log u_n}{\partial x_r}\frac{\partial\log u_n}{\partial x_s}\end{gathered}\]
and can easily be put into various other forms, for example
\[\begin{vmatrix}X&\frac{\partial X}{\partial x_1}&\cdots&\frac{\partial X}{\partial x_n}\\ \frac{\partial X}{\partial x_1}&\frac{\partial^2X}{\partial x_1\partial x_1}&\cdots&\frac{\partial^2X}{\partial x_1\partial x_n}\\ \hdotsfor{4}\\ \frac{\partial X}{\partial x_n}&\frac{\partial^2X}{\partial x_n\partial x_1}&\cdots&\frac{\partial^2X}{\partial x_n\partial x_n}\end{vmatrix}=(-1)^nX^{n-1}\Delta(X).\tag{4}\]
If all the coefficients of \(X\) are rational integers, we shall also call their greatest common divisor \(t\) the \emph{divisor of the form} \(X\) (cf. § 61); now since it is easy to show in general that the divisor of a product of arbitrary forms with rational integer coefficients equals the product of the divisors of the individual \NFolio{V94}{582}forms\Fn{Cf. \emph{Gauss: D. A.} art. 42 and my paper: \emph{Ueber einen arithmetischen Satz von Gauss} (Mittheilungen d. Deutschen math. Ges. in Prag. 1892).}, it follows from the preceding equation that \(\Delta(X)\) is a rational integer divisible by \(t^2\). We note further that \(\Delta(aX)=a^2\Delta(X)\) if \(a\) denotes any constant factor.

We now restrict ourselves to those decomposable forms \(X\) that correspond to the \emph{ideals} of the field \(\Omega\) and arise as follows. First we choose a particular basis \(\omega_1\), \(\omega_2\ldots\omega_n\) for the ideal consisting of all the integers \(\omega\) of the field,
\[\mathfrak{o}=[\omega_1,\omega_2\ldots\omega_n],\tag{5}\]
and write (as in \Go{en-V94-s175}{§ 175}) the fundamental number of the field, that is, the discriminant, as
\[\Delta(\mathfrak{o})=\Delta(\omega_1,\omega_2\ldots\omega_n)=D.\tag{6}\]

By \Go{en-V94-s177}{§ 177} (p. 552), every ideal \(\mathfrak{a}\) is a finite module of the form
\[\mathfrak{a}=[\alpha_1,\alpha_2\ldots\alpha_n],\tag{7}\]
where the numbers \(\alpha_r\) also form a basis of the field \(\Omega\). Since these are integers, we have \(n\) equations of the form\Fn{From now on we use \(\iota\), \(\iota'\), \(\iota''\ldots\) exclusively as summation indices, which are to run through the \(n\) values \(1\), \(2\ldots n\), and a single summation sign \(\sum\) always refers to \emph{all} such \(\iota\), \(\iota'\), \(\iota''\ldots\) occurring after it, while \(r\), \(s\ldots\) denote fixed indices.}
\[\alpha_r=\sum a_{r,\iota}\omega_\iota,\tag{8}\]
where the coordinates \(a_{r,s}\) are rational integers; and we shall always, as we note once and for all, choose the basis numbers so that the determinant formed from these coordinates has a \emph{positive} value, so that
\[\sum\pm a_{1,1}a_{2,2}\ldots a_{n,n}=(\mathfrak{o},\mathfrak{a})=N(\mathfrak{a})\tag{9}\]
holds (by \Go{en-V94-s172}{§ 172}, VII). It follows further from the preceding equations (by \Go{en-V94-s175}{§ 175}, (7) or (9)) that the discriminant, which is independent of the choice of basis, is given by
\[\Delta(\mathfrak{a})=\Delta(\alpha_1,\alpha_2\ldots\alpha_n)=DN(\mathfrak{a})^2.\tag{10}\]

\NFolio{V94}{583}We now introduce a system of \(n\) independent \emph{variables} \(x_1\), \(x_2\ldots x_n\) and the homogeneous linear function
\[\alpha=\sum x_\iota\alpha_\iota;\tag{11}\]
then, since each product \(\alpha_r\omega_s\) is contained in the ideal \(\mathfrak{a}\), we can write
\[\alpha\omega_r=\sum x_{r,\iota}\alpha_\iota=\sum x_{r,\iota}a_{\iota,\iota'}\omega_{\iota'},\tag{12}\]
where the \(n^2\) quantities \(x_{r,s}\) are homogeneous linear functions of the variables \(x_1\), \(x_2\ldots x_n\) with rational \emph{integer} coefficients. So if we put
\[\sum\pm x_{1,1}x_{2,2}\ldots x_{n,n}=X\tag{13}\]
for the determinant formed from them, then \(X\) is a homogeneous polynomial in the \(n\) variables \(x_\iota\) whose coefficients are rational integers, and we shall say that this form \(X\) \emph{corresponds} to the basis \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) of the ideal \(\mathfrak{a}\). Now whenever the variables \(x_\iota\) take rational values, \(\alpha\) is a number of the field \(\Omega\), and it follows from (12) (by \Go{en-V94-s167}{§ 167}, (12)) that the norm of \(\alpha\) is the product of the two determinants (9) and (13) formed from the quantities \(x_{\iota,\iota'}\) and \(a_{\iota,\iota'}\), so that
\[N(\alpha)=N(\mathfrak{a})X;\tag{14}\]
since this norm is the product of the \(n\) numbers conjugate to \(\alpha\), which are homogeneous linear functions of the variables \(x_\iota\), and since by (10) the discriminant of this product is \(=DN(\mathfrak{a})^2\), it follows that \(X\) too is a decomposable form and that its discriminant is given by
\[\Delta(X)=D.\tag{15}\]

If we give the variables \(x_\iota\) rational \emph{integer} values, \(\alpha\) is divisible by \(\mathfrak{a}\), and conversely every number of the ideal \(\mathfrak{a}\) is generated by one and only one such system of values \(x_\iota\); then
\[\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{m},\quad N(\alpha)=N(\mathfrak{a})X=\pm N(\mathfrak{a})N(\mathfrak{m}),\]
hence
\[X=\pm N(\mathfrak{m})=\pm(\mathfrak{a},\mathfrak{o}\alpha).\tag{16}\]
Now if \(k\) is any given natural number, we can choose the number \(\alpha\) from the ideal \(\mathfrak{a}\) (by \Go{en-V94-s178}{§ 178}, XI) so that \(\mathfrak{m}\) is an ideal relatively prime to \(k\), and hence (by \Go{en-V94-s180}{§ 180}, I) the corresponding value of the form \(X\) is \emph{relatively prime to \(k\)}, from which it follows \NFolio{V94}{584}at once that \(X\) is a \emph{primitive} form, that is, a form whose coefficients have no common divisor.

If in dividing the ideals into classes we follow the stricter rule described on p. 578 --- and we shall always do so in what follows ---, then, if \(\mathfrak{a}\) belongs to the class \(A\) and \(\mathfrak{m}\) denotes any ideal of the inverse class \(A^{-1}\), there is always a number \(\alpha\) of \emph{positive} norm satisfying the condition \(\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{m}\), and at the same time \(X=+N(\mathfrak{m})\); thus the norms of all the ideals \(\mathfrak{m}\) in the class \(A^{-1}\) can be \emph{represented} by the form \(X\) (cf. § 60). Conversely, it is clear that every positive value representable by the form \(X\) that corresponds to rational integer values of the variables \(x_\iota\) is the norm of such an ideal \(\mathfrak{m}\).

If we choose any other system of basis numbers \(\beta_1\), \(\beta_2\ldots\beta_n\) for the same ideal \(\mathfrak{a}\), but again require that the determinant formed from their coordinates be \emph{positive}, then
\[\beta_r=\sum c_{r,\iota}\alpha_\iota;\quad\sum\pm c_{1,1}c_{2,2}\ldots c_{n,n}=+1,\tag{17}\]
and by the substitution
\[x_r=\sum c_{\iota,r}y_\iota,\tag{18}\]
whose coefficients \(c_{\iota,\iota'}\) are rational integers, the form \(X\) corresponding to the basis \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) is transformed into an \emph{equivalent} form \(Y\), which corresponds to the new basis and is a homogeneous polynomial in the new variables \(y_\iota\). Conversely, if \(Y\) is equivalent to \(X\), that is, if a substitution of the form (18) with rational integer coefficients \(c_{\iota,\iota'}\) whose determinant is \(=+1\) takes \(X\) into \(Y\), then there is obviously a basis of the ideal \(\mathfrak{a}\) to which this form \(Y\) corresponds. Thus to all bases of the same ideal \(\mathfrak{a}\) there corresponds a definite \emph{class of forms}, that is, a system of forms \(X\), \(Y\ldots\) such that any two are equivalent to each other, and we shall say that this class of forms corresponds to the ideal \(\mathfrak{a}\). If, further, \(\mathfrak{a}'\) is any ideal equivalent to \(\mathfrak{a}\), there is a number \(\eta\) of positive norm satisfying the condition \(\mathfrak{a}\eta=\mathfrak{a}'\); then the \(n\) products \(\eta\alpha_\iota\) form a basis of \(\mathfrak{a}'\), and we see from (12), on multiplying by \(\eta\), \NFolio{V94}{585}that the form \(X\) corresponds to the ideal \(\mathfrak{a}'\) too, so that the class of forms also corresponds to all the ideals of the class \(A\). Every ideal class therefore has a definite class of forms corresponding to it. But for the sake of brevity we must leave undiscussed here the more difficult question whether one and the same class of forms can correspond to several different ideal classes. The same goes for the problem of finding \emph{all} transformations of the form \(X\) into itself, and we shall limit ourselves to the obvious remark that each \emph{unit} \(\varepsilon\) whose norm is positive, hence \(=+1\), gives rise to such a transformation, since the \(n\) numbers \(\varepsilon\alpha_\iota\) also form a basis of the ideal \(\mathfrak{a}\) (cf. §§ 62, 83--85).

The \emph{composition} of the forms \(X\) corresponds to the multiplication of ideals. Given any two ideals
\[\mathfrak{a}=[\alpha_1,\alpha_2\ldots\alpha_n],\quad\mathfrak{b}=[\beta_1,\beta_2\ldots\beta_n]\tag{19}\]
with particular bases \(\alpha_\iota\), \(\beta_\iota\), we can write their product as
\[\mathfrak{a}\mathfrak{b}=\mathfrak{c}=[\gamma_1,\gamma_2\ldots\gamma_n];\tag{20}\]
but it follows immediately from the concept of multiplication of modules (\Go{en-V94-s170}{§ 170}) that \(\mathfrak{a}\mathfrak{b}\) is a finite module with the \(n^2\) products \(\alpha_\iota\beta_{\iota'}\) as its basis numbers. Between these and the \(n\) basis numbers \(\gamma_\iota\) of the same module there must therefore be relations (by \Go{en-V94-s172}{§ 172}, (25) to (30)) of the form
\[\alpha_r\beta_s=\sum p_\iota^{r,s}\gamma_\iota,\quad\gamma_r=\sum q_r^{\iota,\iota'}\alpha_\iota\beta_{\iota'},\tag{21}\]
where the coefficients \(p\), \(q\) are rational integers; all the determinants \(P\) that can be formed by taking \(n\) at a time from the \(n^2\) rows
\[p_1^{r,s},\quad p_2^{r,s}\ldots p_{n-1}^{r,s},\quad p_n^{r,s}\tag{22}\]
are numbers with no common divisor. Let us now introduce three systems of \(n\) variables each, \(x_\iota\), \(y_\iota\), \(z_\iota\), and put
\[\alpha=\sum x_\iota\alpha_\iota,\quad\beta=\sum y_\iota\beta_\iota,\quad\gamma=\sum z_\iota\gamma_\iota;\tag{23}\]
then
\[N(\alpha)=N(\mathfrak{a})X,\quad N(\beta)=N(\mathfrak{b})Y,\quad N(\gamma)=N(\mathfrak{c})Z,\tag{24}\]
where \(X\), \(Y\), \(Z\) denote the forms corresponding to the above bases of the ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\). If we now make the variables \(z_\iota\) functions of the variables \(x_\iota\), \(y_\iota\) by the bilinear substitution
\[z_r=\sum p_r^{\iota,\iota'}x_\iota y_{\iota'},\tag{25}\]
we have
\[\gamma=\alpha\beta,\text{ hence }N(\gamma)=N(\alpha)N(\beta),\tag{26}\]
and since \(N(\mathfrak{c})=N(\mathfrak{a})N(\mathfrak{b})\) as well, it follows that
\[Z=XY,\tag{27}\]
\NFolio{V94}{586}that is, the substitution (25) takes the form \(Z\) into the product of the two forms \(X\), \(Y\), and we shall therefore say that the form \(Z\) is \emph{composed} of the two forms \(X\), \(Y\).

These forms are completely determined by the substitution (25). Indeed, from (26) we first have
\[\alpha\beta_r=\sum\frac{\partial z_\iota}{\partial y_r}\gamma_\iota;\tag{28}\]
now since the numbers \(\gamma_\iota\) are contained in \(\mathfrak{c}\) and hence also in \(\mathfrak{b}\), they can be expressed in the form
\[\gamma_\iota=\sum c_{\iota,\iota'}\beta_{\iota'},\]
where the coefficients \(c_{\iota,\iota'}\) are rational integers whose determinant is
\[\sum\pm c_{1,1}c_{2,2}\ldots c_{n,n}=(\mathfrak{b},\mathfrak{c})=N(\mathfrak{a});\]
hence we have
\[\alpha\beta_r=\sum\frac{\partial z_\iota}{\partial y_r}c_{\iota,\iota'}\beta_{\iota'},\]
which gives
\[N(\alpha)=N(\mathfrak{a})\sum\pm\frac{\partial z_1}{\partial y_1}\frac{\partial z_2}{\partial y_2}\cdots\frac{\partial z_n}{\partial y_n}\]
and thus
\[X=\sum\pm\frac{\partial z_1}{\partial y_1}\frac{\partial z_2}{\partial y_2}\cdots\frac{\partial z_n}{\partial y_n}.\tag{29}\]
In much the same way, of course, the equations
\[\beta\alpha_r=\sum\frac{\partial z_\iota}{\partial x_r}\gamma_\iota\tag{30}\]
give the form
\[Y=\sum\pm\frac{\partial z_1}{\partial x_1}\frac{\partial z_2}{\partial x_2}\cdots\frac{\partial z_n}{\partial x_n}.\tag{31}\]

Our equations (12) and (13) above obviously follow from the general equations (28) and (29) on making the special assumption \(\mathfrak{b}=\mathfrak{o}\). The \(n^2\) quantities
\[\frac{\partial z_m}{\partial y_s}=\sum p_m^{\iota,s}x_\iota\tag{32}\]
occurring in the latter equations are homogeneous linear functions of the \(n\) variables \(x_\iota\) with rational integer coefficients \(p_m^{r,s}\), and
\[p_m^{1,s},\quad p_m^{2,s}\ldots p_m^{n-1,s},\quad p_m^{n,s}\tag{33}\]
are the coefficients in one and the same row. Now it is important that, conversely, the \(n\) variables \(x_\iota\) \NFolio{V94}{587}can be expressed (in infinitely many ways) as homogeneous linear functions of the \(n^2\) quantities (32) with rational \emph{integer} coefficients, or, what obviously comes to the same thing, that all the determinants \(R\), formed by taking \(n\) at a time from the \(n^2\) rows (33) and not to be confused with the determinants denoted above by \(P\), likewise have no common divisor. To prove the latter, we first note that the determinants \(R\) certainly do not all vanish; for if, for example, we take the \(n\) rows (33) in which the index \(s\) stays fixed, then, as we readily see by interchanging rows and columns and using (21), the corresponding determinant is
\[\begin{vmatrix}p_1^{1,s}&\ldots&p_1^{n,s}\\ \hdotsfor{3}\\ p_n^{1,s}&\ldots&p_n^{n,s}\end{vmatrix}=\begin{vmatrix}p_1^{1,s}&\ldots&p_n^{1,s}\\ \hdotsfor{3}\\ p_1^{n,s}&\ldots&p_n^{n,s}\end{vmatrix}=\frac{N(\beta_s)}{N(\mathfrak{b})},\]
and is therefore nonzero. Now if \(e\) denotes the greatest common divisor of all the determinants \(R\), it follows from our general investigation of the reduction of a finite module to an irreducible basis (\Go{en-V94-s172}{§ 172}) that we can set up two systems of rational integers \(h_m^{r,s}\) and \(e_{r,s}\) for which the conditions
\[p_m^{r,s}=\sum h_m^{\iota,s}e_{r,\iota},\quad\sum\pm e_{1,1}e_{2,2}\ldots e_{n,n}=e\]
hold\Fn{We need only choose \(n\) arbitrary numbers \(\alpha_\iota'\) independent of each other and reduce the module whose basis consists of the \(n^2\) sums
\[\varepsilon_m^{(s)}=\sum p_m^{\iota,s}\alpha_\iota'\]
to an irreducible basis, which therefore consists of \(n\) numbers
\[\varepsilon_r=\sum e_{\iota,r}\alpha_\iota';\]
we then have
\[\varepsilon_m^{(s)}=\sum h_m^{\iota,s}\varepsilon_\iota,\]
and from this the relations above follow. --- If \(\mathfrak{a}\), \(\mathfrak{b}\) denote arbitrary \emph{modules} of the form (8) in \Go{en-V94-s175}{§ 175}, and we take for the \(n\) numbers \(\alpha_\iota'\) the numbers \emph{complementary} to \(\alpha_\iota\) (\Go{en-V94-s167}{§ 167} and \Go{en-V94-s175}{§ 175}, note), then \(\varepsilon_m^{(s)}=\beta_s\gamma_m'\), where the numbers \(\gamma_\iota'\) are complementary to \(\gamma_\iota\), and from this it follows (by \Go{en-V94-s172}{§ 172}) that the greatest common divisor is \(e=(\mathfrak{a}',\mathfrak{b}\mathfrak{c}')\), where \(\mathfrak{a}'\), \(\mathfrak{b}'\), \(\mathfrak{c}'\) denote the modules complementary to \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\); but if \(\mathfrak{a}\), \(\mathfrak{b}\) (and hence also \(\mathfrak{c}\)) are \emph{ideal fractions} (note to \Go{en-V94-s178}{§§ 178}, 180), then the same is true of \(\mathfrak{a}'\), \(\mathfrak{b}'\), \(\mathfrak{c}'\), and it follows readily from \Go{en-V94-s170}{§ 170}, VII that in this case \(\mathfrak{a}'=\mathfrak{b}\mathfrak{c}'\), so \(e=1\).}. Next define \(n\) numbers \(\mu_\iota\) by the equations \NFolio{V94}{588}\[e\alpha_r=\sum e_{r,\iota}\mu_\iota,\]
which on inversion give
\[\mu_r=\sum e_{\iota,r}'\alpha_\iota,\]
where the coefficients \(e_{\iota,\iota'}'\) are rational integers with determinant
\[\sum\pm e_{1,1}'e_{2,2}'\ldots e_{n,n}'=e^{n-1},\]
since
\[\sum e_{\iota,r}'e_{\iota,s}=e\text{ or }=0\]
according as \(r\), \(s\) are equal or unequal. Using (21), we now have from the preceding equations
\[\begin{aligned}\mu_r\beta_s&=\sum e_{\iota',r}'\alpha_{\iota'}\beta_s=\sum e_{\iota',r}'p_\iota^{\iota',s}\gamma_\iota\\&=\sum e_{\iota',r}'h_\iota^{\iota'',s}e_{\iota',\iota''}\gamma_\iota=e\sum h_\iota^{r,s}\gamma_\iota;\end{aligned}\]
hence \(\mathfrak{b}\mu_r\) is divisible by \(e\mathfrak{c}=e\mathfrak{a}\mathfrak{b}\), so \(\mu_r\) is divisible by \(e\mathfrak{a}\), and it follows that all the coefficients \(e_{\iota,\iota'}'\) are divisible by \(e\), so \(e=1\), which was to be proved.

The same theorem of course holds for the determinants \(S\) formed by taking \(n\) rows at a time of the form
\[p_m^{r,1},\quad p_m^{r,2}\cdots p_m^{r,n-1},\quad p_m^{r,n};\tag{34}\]
so the \(n\) variables \(y_\iota\) can also be expressed as homogeneous linear functions of the \(n^2\) quantities
\[\frac{\partial z_m}{\partial x_r}=\sum p_m^{r,\iota}y_\iota,\tag{35}\]
and with rational \emph{integer} coefficients at that.

The determinants of the \((n-1)\)th degree formed from the linear functions (32) and (35), that is, the coefficients attached to these functions in the determinants (29) and (31), have much the same properties as the functions themselves. The ideal \(\mathfrak{a}\) has (by \Go{en-V94-s180}{§ 180}) a supplement determined by the condition \(\mathfrak{o}N(\mathfrak{a})=\mathfrak{a}\mathfrak{a}'\)\Fn{This ideal \(\mathfrak{a}'\) and its basis numbers \(\alpha_\iota'\) must of course not be confused with the complement of \(\mathfrak{a}\) mentioned in the preceding note and with the numbers complementary to \(\alpha_\iota\).},
\[\mathfrak{a}'=[\alpha_1',\alpha_2'\ldots\alpha_n'],\tag{36}\]
whose basis we choose arbitrarily; now if \(\alpha\) again denotes any number of the ideal \(\mathfrak{a}\) and we put, as in (16), \(\mathfrak{o}\alpha=\mathfrak{a}\mathfrak{m}\), then, denoting the supplement of \(\mathfrak{m}\) by \(\mathfrak{m}'\), we have
\[\mathfrak{o}N(\alpha)=\mathfrak{o}N(\mathfrak{a})N(\mathfrak{m})=\mathfrak{a}\mathfrak{a}'\mathfrak{m}\mathfrak{m}'=\alpha\mathfrak{a}'\mathfrak{m}';\]
\NFolio{V94}{589}so we see once more that \(N(\alpha)\) is divisible by \(\alpha\) (\Go{en-V94-s176}{§ 176}, IV), and if \(\alpha'\) denotes the supplement of the number \(\alpha\) defined by the equation
\[N(\alpha)=\alpha\alpha',\tag{37}\]
it follows that \(\mathfrak{o}\alpha'=\mathfrak{a}'\mathfrak{m}'\), that is, \(\alpha'\) is divisible by \(\mathfrak{a}'\) and so has the form
\[\alpha'=\sum x_\iota'\alpha_\iota',\tag{38}\]
where the \(n\) coefficients \(x_\iota'\) are rational integers that depend in a definite way on the rational integers \(x_\iota\) in (11) or (23). Now put \(\mathfrak{a}\mathfrak{b}=\mathfrak{c}\) again and keep all the notation previously used for this; it follows that \(\mathfrak{a}'\mathfrak{c}=\mathfrak{b}N(\mathfrak{a})\). If we treat the quantities \(x_\iota'\) in (38) as arbitrary variables, we can therefore set up \(n\) equations of the form
\[\alpha'\gamma_r=N(\mathfrak{a})\sum x_{r,\iota}'\beta_\iota,\tag{39}\]
corresponding to equations (28); the \(n^2\) quantities \(x_{\iota,\iota'}'\) are homogeneous linear functions of the \(n\) variables \(x_\iota'\) with rational integer coefficients, and conversely, as we showed above, the variables \(x_\iota'\) can be expressed (in infinitely many ways) as functions of the same kind of the quantities \(x_{\iota,\iota'}'\). But if we multiply (39) by \(\alpha\), using (37) and (24), we have
\[X\gamma_r=\alpha\sum x_{r,\iota}'\beta_\iota,\tag{40}\]
and from this and (28) we see that \(x_{m,s}'\) is the coefficient by which the entry (32) is multiplied in the determinant (29). Thus all the quantities \(x_{\iota,\iota'}'\) and consequently also the quantities \(x_\iota'\), the latter obviously depending on the choice of basis of the ideal \(\mathfrak{a}'\), are homogeneous polynomials of the \((n-1)\)th degree in the variables \(x_\iota\) with rational integer coefficients, and this proves our assertion above.~---

Here we must content ourselves with this brief account of the most important properties of the forms \(X\); but we must not fail to point out that these forms \(X\), whose discriminant is \(=D\), make up only an infinitely small part of all the decomposable forms corresponding to the field \(\Omega\), and on this we shall at least make the following remark. Let \(\mathfrak{a}\) in (7) denote any \emph{module} whose basis is also a basis of the field \(\Omega\), and proceed \NFolio{V94}{590}with \(\mathfrak{a}\) just as we did above in equations (11) to (16) with the ideal \(\mathfrak{a}\), only replacing \(\mathfrak{o}\) by the \emph{order} \(\mathfrak{n}\) of the module \(\mathfrak{a}\); we arrive at a corresponding decomposable form \(X=\pm(\mathfrak{a},\mathfrak{n}\alpha)\) whose discriminant is \(=D(\mathfrak{o},\mathfrak{n})^2=\Delta(\mathfrak{n})\). We call the number \((\mathfrak{o},\mathfrak{n})\) the \emph{index} and the quotient \(\mathfrak{n}:\mathfrak{o}\) the \emph{conductor of the order} \(\mathfrak{n}\); the latter is always an \emph{ideal}, namely the greatest common divisor of all the ideals divisible by \(\mathfrak{n}\), and the index is always divisible by the conductor\Fn{Cf. my papers cited on pp. 570 and 580, where the word index is used in a more specialized sense.}.

\Head{\SecMark{V94-s183}{§ 183}§. 183.}
For the theory of the integers in a field \(\Omega\) of finite degree, a question of the greatest importance is that of the collection of all the \emph{units} (\Go{en-V94-s174}{§§ 174}, 176) among them. In the field \(R\) of the rational numbers there are only the two units \(\pm1\), and the same is true of all quadratic fields with \emph{negative} fundamental number \(D\), with the exception of the two cases \(D=-3\) and \(D=-4\), in which there are six and four units, respectively. But in all other fields the number of units is always infinite, and it has been extremely difficult to discover precisely how all these units are connected and to express this connection in its simplest form; for quadratic fields with \emph{positive} fundamental number \(D\) the question comes down essentially to solving Pell's equation \(t^2-Du^2=4\), and we have already remarked that Lagrange was the first to prove the existence of solutions \(t\), \(u\) in which \(u\) does not vanish. It was Dirichlet who finally raised the principles underlying this proof to the highest degree of generality, and to him goes the honor of having been the first to build a rigorous and complete theory of units covering all fields of finite degree (cf. §§ 83, 141). We put this theory into our own terms and bring out the main points below as briefly as possible.

1. As before, we denote by \(\Omega\) a field of the \(n\)th degree and by \NFolio{V94}{591}\[\mathfrak{o}=[\omega_1,\omega_2\ldots\omega_n]\tag{1}\]
the collection of all the integers in \(\Omega\),
\[\omega=h_1\omega_1+h_2\omega_2+\cdots+h_n\omega_n=\sum h_\iota\omega_\iota,\tag{2}\]
where the \(n\) coordinates \(h_\iota\) run through all rational integers. The \(n\) permutations of the field, which we again denote by \(\pi_1\), \(\pi_2\ldots\pi_n\), take such a number \(\omega\) into the \(n\) conjugate numbers
\[\omega^{(r)}=\sum h_\iota\omega_\iota^{(r)},\tag{3}\]
which are homogeneous linear functions of the variable coordinates \(h_\iota\). Their coefficients are the \(n^2\) constants \(\omega_s^{(r)}\), fixed once and for all by the choice of basis of \(\mathfrak{o}\). Now, writing \(M(z)\) throughout for the analytic modulus (or absolute value) of the complex number \(z\), we form for each permutation \(\pi_r\) the sum
\[M(\omega_1^{(r)})+M(\omega_2^{(r)})+\cdots+M(\omega_n^{(r)})\]
and denote by \(c\) the \emph{greatest} of these \(n\) sums; then it is clear that if \(k\) is a positive quantity and \(\omega\) a number whose coordinates do not exceed \(k\) in absolute value, we always have
\[M(\omega^{(r)})\leqq ck.\tag{4}\]

2. The determinant formed from the \(n^2\) coefficients \(\omega_s^{(r)}\),
\[\sum\pm\omega_1'\omega_2''\ldots\omega_n^{(n)}=\sqrt{D},\tag{5}\]
is nonzero (\Go{en-V94-s175}{§ 175}), and if we denote by \(\varkappa_1\), \(\varkappa_2\ldots\varkappa_n\) the numbers complementary to \(\omega_1\), \(\omega_2\ldots\omega_n\) (\Go{en-V94-s167}{§ 167}), then on inverting equations (3) we find the \(n\) coordinates
\[h_s=S(\omega\varkappa_s)=\varkappa_s'\omega'+\cdots+\varkappa_s^{(n)}\omega^{(n)}\tag{6}\]
as homogeneous linear functions of the \(n\) conjugates \(\omega^{(r)}\); since the coefficients \(\varkappa_s^{(r)}\) are also completely determined by the basis of \(\mathfrak{o}\), we conclude as before that if the \(n\) moduli \(M(\omega^{(r)})\) do not exceed a given constant \(C\), then the absolute values of the coordinates \(h_s\) cannot exceed a corresponding constant either, and since they are rational \emph{integers}, we obviously have the following theorem:

I. \emph{If \(C\) is a positive constant, there are only finitely many numbers \(\omega\) in \(\mathfrak{o}\) whose conjugates all satisfy the condition \(M(\omega^{(r)})<C\).}

\NFolio{V94}{592}3. If \(\theta\) is a number of the \(n\)th degree in \(\Omega\), then \(\Omega\) is the collection \(R(\theta)\) of all numbers that can be represented rationally in terms of \(\theta\) (\Go{en-V94-s165}{§ 165}, VI), and the \(n\) distinct conjugate numbers \(\theta^{(r)}\) are the roots of an irreducible equation with rational coefficients. The permutation \(\pi_r\) takes the field \(\Omega\) into the field \(\Omega^{(r)}=R(\theta^{(r)})\), and we call \(\pi_r\) a \emph{real} permutation if \(\theta^{(r)}\) is real, so that \(\Omega^{(r)}\) consists entirely of real numbers; at the same time \(\omega^{(r)}\) in (3) is a real linear function, that is, a linear function with entirely real coefficients \(\omega_s^{(r)}\), of the coordinates \(h_\iota\). But if \(\theta'\) is imaginary, say \(=p+qi\), we call \(\pi_1\) an \emph{imaginary} permutation, because \(\Omega'\) contains imaginary as well as real numbers; the \(n\) constants \(\omega_\iota'\) cannot all be real, and consequently the function \(\omega'\) takes the form \(u+vi\), where \(u\), \(v\) denote real linear functions of the coordinates \(h_\iota\). In this case, as we know\Fn{This rests on the fact that the equation \(i^2+1=0\) is irreducible with respect to every real field.}, there is always a second number \(\theta''=p-qi\) among the conjugate numbers \(\theta^{(r)}\), and the corresponding permutation \(\pi_2\) takes \(\omega\) into \(\omega''=u-vi\); we shall always call two such permutations \(\pi_1\), \(\pi_2\) (and likewise the fields \(\Omega'\), \(\Omega''\) and the functions \(\omega'\), \(\omega''\)) an imaginary \emph{pair}, and \(u\), \(v\) the corresponding pair of real functions. If we denote the number of these pairs by \((n-\nu)\), then \(2(n-\nu)\) is the number of imaginary permutations, \((2\nu-n)\) the number of real ones, and \(\nu\) is the total number of imaginary pairs and real permutations. This number \(\nu\), which is of the greatest importance for the theory of units, is obviously \(=1\) only if \(\Omega\) is the field \(R\) of the rational numbers or a quadratic field with negative fundamental number; but since in these cases, as noted above, there are only two (or four or six) units, they are of no further interest, and we therefore assume in what follows that \(\nu\geqq2\). If we combine by addition and subtraction the two rows of the determinant (5) corresponding to each imaginary pair, we see that we always have
\[D=(-1)^{n-\nu}(D),\tag{7}\]
where \((D)\) denotes the absolute value of the fundamental number.

4. We now divide the \(n\) permutations \(\pi_r\) at will into two classes, but so that each of these classes contains at least \NFolio{V94}{593}one permutation and the two permutations of an imaginary pair fall into the same class\Fn{It is only in the excluded case \(\nu=1\) that these conditions could \emph{not} both be met.}; then, with \(c\) keeping its meaning above and with \(\alpha\) and \(\beta\) denoting in general the functions \(\omega^{(r)}\) that belong to the first and second classes, respectively, we have the following theorem:

II. \emph{If \(a\) is a given positive value, however small, and \(b\) a given positive value, however large, we can choose a number \(\omega\) in \(\mathfrak{o}\) so that all \(M(\alpha)<a\), all \(M(\beta)>b\), and \(N(\omega)<(3c)^n\) in absolute value.}

To prove this, let us first consider only the functions \(\alpha\) of the first class, whose number we shall denote by \(\mu\); by replacing every imaginary pair among them with the corresponding real pair, but keeping every real function \(\alpha\), we obviously arrive at \(\mu\) real homogeneous linear functions \(w\), which we shall denote in a definite order by \(w_1\), \(w_2\ldots w_\mu\). Now if \(k\) is a fixed natural number, and we give the coordinates \(h_\iota\) all values in the sequence of \((k+1)\) numbers \(0\), \(1\), \(2\ldots k\), we get \((k+1)^n\) distinct numbers \(\omega\) in \(\mathfrak{o}\) for which all \(M(\alpha)\leqq ck\), and consequently all the corresponding values of the \(\mu\) functions \(w\) lie between \(-ck\) and \(+ck\). We shall divide the real domain of numbers bounded by these two numbers \(\pm ck\) into smaller intervals as follows. Since \(n>\mu>0\) and \(k>0\), it is easy to see\Fn{If the constant \(s>1\), the function \(\varphi(x)=(x+1)^s-x^s-1\), which vanishes when \(x\) does, has a derivative \(\varphi'(x)\) that is always positive for \(x\geqq0\), and consequently \(\varphi(x)>0\) for \(x>0\).} that the difference satisfies
\[(k+1)^{\frac{n}{\mu}}-k^{\frac{n}{\mu}}>1,\]
so that there is at least one natural number \(m\) between the minuend and subtrahend, which therefore satisfies the conditions
\[(k+1)^n>m^\mu>k^n;\tag{8}\]
now if for short we set
\[d=\frac{2ck}{m}<2ck^{1-\frac{n}{\mu}},\tag{9}\]
then by inserting the \((m-1)\) numbers \NFolio{V94}{594}\[-ck+d,\quad-ck+2d\ldots\quad-ck+(m-1)d\]
we divide the domain of numbers above into \(m\) intervals of equal width \(d\), and we may assign each of these \((m-1)\) numbers to either of the two neighboring intervals as we please. If further we assign to a real value \(w\) the definite \emph{interval number} \(s\) when \(w\) belongs to the interval bounded by the two numbers \(-ck+(s-1)d\) and \(-ck+sd\), then the \(\mu\) values \(w_1(\omega)\), \(w_2(\omega)\ldots w_\mu(\omega)\) belonging to a particular number \(\omega\) have their corresponding interval numbers \(s_1\), \(s_2\ldots s_\mu\), and we can put this briefly by saying that this definite \emph{sequence} \(s_1\), \(s_2\ldots s_\mu\) corresponds to the number \(\omega\). Since each interval number \(s\) is one of the \(m\) numbers \(1\), \(2\ldots m\), there are \(m^\mu\) possible sequences in all, and since by (8) this is \emph{less} than the number \((k+1)^n\) of all the distinct numbers \(\omega\) that can be formed in the way described above, there must be among the latter at least two distinct ones \(\varkappa\), \(\lambda\) to which \emph{one and the same} sequence of interval numbers \(s_1\), \(s_2\ldots s_\mu\) corresponds. Hence if we set \(\varkappa-\lambda=\omega\), which is a nonzero number in \(\mathfrak{o}\), the absolute values of the \(\mu\) differences
\[w_1(\varkappa)-w_1(\lambda)=w_1(\omega)\ldots w_\mu(\varkappa)-w_\mu(\lambda)=w_\mu(\omega)\]
are all \(\leqq d\), because in each case the minuend and subtrahend fall in the same interval. It follows that for the values of the numbers \(\alpha\) conjugate to this number \(\omega\) and belonging to the first class, which either coincide with a quantity \(w(\omega)\) or are of the form \(w_1(\omega)\pm iw_2(\omega)\), we have \(M(\alpha)\leqq d\sqrt{2}\), so that by (9) we also have
\[M(\alpha)<3ck^{1-\frac{n}{\mu}}.\tag{10}\]
Now if \(A\), \(B\) denote the absolute values of the product of the \(\mu\) conjugates \(\alpha\) and of the product of the \((n-\mu)\) conjugates \(\beta\) belonging to the second class, respectively, then \(\pm N(\omega)=AB\), and \(A<(3c)^\mu k^{\mu-n}\); since, further, the coordinates of the difference \(\omega=\varkappa-\lambda\) do not exceed \(k\) in absolute value, and hence \(M(\beta)\leqq ck\) and \(B\leqq(ck)^{n-\mu}\), it follows that
\[\pm N(\omega)<(3c)^n.\tag{11}\]
Finally, since \(N(\omega)\) is a nonzero rational integer, we have \(AB\geqq1\), so \(B>(3c)^{-\mu}k^{n-\mu}\); if we now \NFolio{V94}{595}pick any number \(\beta\) from the second class and put \(B=B_1M(\beta)\), then \(B_1\leqq(ck)^{n-\mu-1}\), and hence
\[M(\beta)>(3c)^{1-n}k.\tag{12}\]
Now obviously, however small \(a\) and however large \(b\) may be, by (10) and (12) we can always choose the number \(k\) large enough that all \(M(\alpha)<a\) and all \(M(\beta)>b\), while by (11) \(N(\omega)\) is always \(<(3c)^n\) in absolute value, which was to be proved.

5. Theorem II, just proved, shows that, keeping the same division of the permutations \(\pi_r\) into two classes, we can form a never-ending chain of successive nonzero integers
\[\omega=\eta_1,\eta_2,\eta_3\ldots\eta_s,\eta_{s+1}\ldots\tag{13}\]
whose norms are \(<(3c)^n\) in absolute value, and which have in addition the second property that, if \(a_s\) denotes the least and \(b_s\) the greatest of the \(n\) moduli
\[M(\eta_s'),M(\eta_s'')\ldots M(\eta_s^{(n)}),\tag{14}\]
the next moduli
\[M(\eta_{s+1}'),M(\eta_{s+1}'')\ldots M(\eta_{s+1}^{(n)})\]
are always \(<a_s\) or \(>b_s\) according as they belong to the first or the second class; since it follows that \(a_{s+1}<a_s\) and \(b_{s+1}>b_s\), it is clear that in a chain (13) formed in this way the moduli (14) corresponding to any term \(\eta_s\) are, according as they belong to the first or the second class, less than or greater than all the moduli of all the preceding terms \(\eta_1\), \(\eta_2\ldots\eta_{s-1}\). Moreover, since the norms of all these numbers \(\eta\) are rational integers less in absolute value than the finite constant \((3c)^n\), infinitely many such numbers \(\eta\) must have one and the same nonzero norm \(m\); since at the same time (by \Go{en-V94-s176}{§ 176}, II to IV) \(m\) is divisible by \(\eta\), so \(\mathfrak{o}m>\mathfrak{o}\eta>\mathfrak{o}\), and \((\mathfrak{o},\mathfrak{o}m)=\pm m^n>0\), the number of these modules \(\mathfrak{o}\eta\) is finite (by \Go{en-V94-s171}{§ 171}, II), and consequently the chain (13) must also contain infinitely many numbers \(\eta\) that generate one and the same module \(\mathfrak{o}\eta\). If \(\varkappa\), \(\lambda\) are any two such numbers, with \(\varkappa\) occupying the earlier and \(\lambda\) the later place in the chain (13), and we put \(\varkappa=\lambda\varepsilon\), then from \(\mathfrak{o}\varkappa=\mathfrak{o}\lambda\) it follows also that \(\mathfrak{o}\varepsilon=\mathfrak{o}\); hence \(\varepsilon\) is a \emph{unit}, and since at the same time \(\varkappa^{(r)}=\lambda^{(r)}\varepsilon^{(r)}\), and hence \(M(\varkappa^{(r)})=M(\lambda^{(r)})M(\varepsilon^{(r)})\), the remark above on the moduli of the conjugates of the numbers in the chain (13) gives \NFolio{V94}{596}the following theorem:

III. \emph{There is a unit in \(\mathfrak{o}\) such that the moduli of the numbers conjugate to it are \(>1\) in the first class and \(<1\) in the second.}

6. From now on, if there are any imaginary pairs among the permutations \(\pi_r\), we shall keep only one of each such pair and drop the other altogether; this leaves \(\nu\) permutations
\[\pi_1,\pi_2\ldots\pi_\nu,\tag{15}\]
and according as such a permutation \(\pi_s\) is real or imaginary, we put
\[c_s=1\text{ or }c_s=2,\tag{16}\]
so that
\[c_1+c_2+\cdots+c_\nu=n.\tag{17}\]
Further, if \(\alpha\) denotes any nonzero number of the field \(\Omega\), then for any permutation \(\pi_s\) in (15) we denote by \(l_s(\alpha)\) the \emph{real} part of \(c_s\log\alpha^{(s)}\), from which it obviously follows that
\[l_1(\alpha)+l_2(\alpha)+\cdots+l_\nu(\alpha)=\log N((\alpha)),\tag{18}\]
where \(N((\alpha))\) denotes the absolute value of \(N(\alpha)\); at the same time we have in general
\[l_s(\alpha\beta)=l_s(\alpha)+l_s(\beta).\tag{19}\]
For each \emph{unit} \(\varepsilon\), (18) gives in particular
\[l_1(\varepsilon)+l_2(\varepsilon)+\cdots+l_\nu(\varepsilon)=0,\tag{20}\]
and Theorem III above can obviously be stated as follows:

IV. \emph{If we divide the \(\nu\) permutations} (15) \emph{at will into two classes, but so that each contains at least one permutation, there is always a unit \(\varepsilon\) in \(\mathfrak{o}\) such that \(l_s(\varepsilon)\) is positive or negative according as \(\pi_s\) belongs to the first or the second class.}

If we now consider a system \(S\) of \((\nu-1)\) units \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{\nu-1}\) and write \(l_s(\varepsilon_m)=l_{s,m}\) for short, while \(u_1\), \(u_2\ldots u_\nu\) denote arbitrary quantities, then for the determinant we have \NFolio{V94}{597}\[\begin{vmatrix}l_{1,1}&\ldots&l_{1,\nu-1},&u_1\\ \hdotsfor{4}\\ l_{\nu,1}&\ldots&l_{\nu,\nu-1},&u_\nu\end{vmatrix}=(u_1+\cdots+u_\nu)S',\tag{21}\]
where
\[S'=\sum\pm l_{1,1}l_{2,2}\ldots l_{\nu-1,\nu-1};\tag{22}\]
for if we add all the preceding rows to the last, then by (20) all its entries vanish except the last, which becomes the sum of the quantities \(u_s\). The determinant \(S'\) or its absolute value, which is completely determined by the system \(S\), is to be called the \emph{regulator} of this system\Fn{This expression is found in a related, though somewhat different, sense in § 4 of the paper by \emph{Eisenstein: Allgemeine Untersuchungen über die Formen dritten Grades mit drei Variabeln, welche der Kreistheilung ihre Entstehung verdanken} (Crelle's Journal, vols. 28, 29).}. If we add one more unit \(\varepsilon_\nu\) to \(S\) and put \(u_s=l_s(\varepsilon_\nu)\), then by (20) the determinant (21) formed from \(\nu\) units vanishes. But of the greatest importance is the following theorem:

V. \emph{There is a system \(S\) consisting of \((\nu-1)\) units \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{\nu-1}\) whose regulator is nonzero.}

Indeed, since \(\nu\geqq2\), if we put \(\pi_1\) in the first class and all the other permutations in the second, it follows from Theorem IV above that there is a unit \(\varepsilon_1\) for which \(l_{1,1}\) is positive, which settles the case \(\nu=2\). But if \(\nu>2\) and \(m\) denotes a natural number \(<\nu\) but \(>1\), let us assume that we have already found \((m-1)\) units \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{m-1}\) that give a positive determinant
\[D_m=\sum\pm l_{1,1}l_{2,2}\ldots l_{m-1,m-1},\]
and let us use the same Theorem IV to prove that there is a unit \(\varepsilon_m\) for which the determinant
\[E_{m+1}=\sum\pm l_{1,1}l_{2,2}\ldots l_{m-1,m-1}l_{m,m}\]
is also positive. To do this we expand the latter determinant in the entries arising from \(\varepsilon_m\), which gives it the form
\[E_{m+1}=D_1l_{1,m}+\cdots+D_{m-1}l_{m-1,m}+D_ml_{m,m},\]
where \(D_m\) is positive by our assumption, while the other determinants \(D_1\), \(D_2\ldots D_{m-1}\) formed from \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{m-1}\) \NFolio{V94}{598}may be positive, negative, or even \(=0\). Now if we again form two classes and put in the first class all those of the \(m\) permutations \(\pi_1\), \(\pi_2\ldots\pi_m\) to which positive values \(D_1\), \(D_2\ldots D_m\) correspond, and thus in any case the permutation \(\pi_m\), while the others and the permutations \(\pi_{m+1}\ldots\pi_\nu\), and thus in any case \(\pi_\nu\), fall into the second class, then by Theorem IV above there is a unit \(\varepsilon_m\) for which \(l_{s,m}\) is positive or negative according as \(\pi_s\) belongs to the first or the second class; hence the sum \(E_{m+1}\), since it contains at least one positive term \(D_ml_{m,m}\) and not a single negative term, is certainly positive, which was to be shown. We can obviously proceed in this way from \(m=2\) to \(m=\nu-1\), and in the end we get a system \(S\) of \(\nu-1\) units whose regulator \(S'\) is nonzero, which was to be proved.

7. We call such a system \(S\) of \(\nu-1\) \emph{independent} units \(\varepsilon_1\), \(\varepsilon_2\ldots\varepsilon_{\nu-1}\) with nonzero regulator \(S'\) a \emph{complete} system, and from this \emph{basis} \(S\), by letting the exponents \(m_1\), \(m_2\ldots m_{\nu-1}\) run through all the rational integers from \(-\infty\) to \(+\infty\), we form a corresponding \emph{group} \((S)\) of infinitely many units
\[\sigma=\varepsilon_1^{m_1}\varepsilon_2^{m_2}\ldots\varepsilon_{\nu-1}^{m_{\nu-1}}\tag{23}\]
that reproduce themselves under multiplication and division\Fn{The considerations that follow are completely analogous to the theory of finite modules (\Go{en-V94-s172}{§ 172}), for reasons that are easy to see.}; that any two distinct systems of exponents \(m_1\), \(m_2\ldots m_{\nu-1}\) also give two distinct units \(\sigma\), so that \(\sigma=1\) only when all these exponents vanish, will come out in passing below.

If \(\alpha\) is any nonzero number of the field \(\Omega\), we denote by \(\alpha(S)\) the complex of all products \(\alpha\sigma\) corresponding to all the units \(\sigma\) of the group \((S)\), and it is clear that two such complexes \(\alpha(S)\), \(\beta(S)\) either have not a single number in common or are completely identical; any number in \(\alpha(S)\) can take the place of \(\alpha\) and serve as a representative of this complex. To single out just one of all these numbers \(\alpha\sigma\) by special conditions, we now proceed as \NFolio{V94}{599}follows (cf. § 87). Since the determinant (21) takes the nonzero value \(nS'\) when the quantities \(u_s\) are replaced by the numbers \(c_s\) introduced in (16), (17), there corresponds to every nonzero number \(\alpha\) of the field \(\Omega\) a \emph{completely determined} system of \(\nu\) real quantities \(e_1(\alpha)\), \(e_2(\alpha)\ldots e_{\nu-1}(\alpha)\) and \(f(\alpha)\), which satisfy the \(\nu\) linear equations
\[\begin{gathered}l_{1,1}e_1(\alpha)+\cdots+l_{1,\nu-1}e_{\nu-1}(\alpha)+c_1f(\alpha)=l_1(\alpha)\\ \hdotsfor{1}\\ l_{\nu,1}e_1(\alpha)+\cdots+l_{\nu,\nu-1}e_{\nu-1}(\alpha)+c_\nu f(\alpha)=l_\nu(\alpha)\end{gathered}\tag{24}\]
and have, by (19), the properties
\[e_s(\alpha\beta)=e_s(\alpha)+e_s(\beta),\quad f(\alpha\beta)=f(\alpha)+f(\beta).\tag{25}\]
We shall call the \((\nu-1)\) quantities \(e_s(\alpha)\) the \emph{exponents} of the number \(\alpha\) with respect to the basis \(S\), and call \(\alpha\) a number \emph{reduced} with respect to \(S\) if all its exponents are \(<1\) and nonnegative. The meaning of the quantity \(f(\alpha)\) follows immediately on adding equations (24), which by (17), (18), (20) gives
\[nf(\alpha)=\log N((\alpha));\tag{26}\]
if \(\varepsilon\) is any unit, then \(f(\varepsilon)=0\). Further, since by (19) and (23)
\[l_s(\sigma)=l_{s,1}m_1+l_{s,2}m_2+\cdots+l_{s,\nu-1}m_{\nu-1}\]
and since \(f(\sigma)=0\) as well, comparison with (24) shows that the unit \(\sigma\) of the group \((S)\) expressed in (23) has the rational integer exponents
\[e_s(\sigma)=m_s;\tag{27}\]
it also follows that \(\sigma\) can indeed be expressed in the form (23) in only one way, and that the only reduced unit in \((S)\) is \(=1\), since its exponents \(m_s\) must all vanish. Now if we take any number \(\alpha\sigma\) contained in the complex \(\alpha(S)\), its exponents by (25) and (27) are \(e_s(\alpha\sigma)=e_s(\alpha)+m_s\), and since the rational integers \(m_s\) can always be chosen, and in only one way, so that the exponents satisfy \(e_s(\alpha\sigma)<1\) and are nonnegative, we have the theorem:

VI. \emph{In each complex \(\alpha(S)\) there is one and only one reduced number.}

But the most important foundation for all that follows comes from equations (24) if we consider all the reduced \NFolio{V94}{600}numbers \(\alpha\) whose absolute norm does not exceed a given positive value \(t\); for since the \(\nu-1\) exponents \(e_s(\alpha)\) lie between \(0\) and \(1\) and by (26) we have \(nf(\alpha)\leqq\log t\) in the algebraic sense, the \(\nu\) quantities \(l_s(\alpha)\) are less in the algebraic sense than a finite quantity depending only on \(t\) and the basis \(S\), and consequently the moduli of all the numbers conjugate to such a number \(\alpha\) are also less than a finite positive quantity \(C\) that likewise depends only on \(t\) and \(S\). If we now add the condition that \(\alpha\) is to be an \emph{integer}, then by I we have the theorem:

VII. \emph{If \(t\) is a given positive quantity, there are only finitely many integers that are reduced with respect to \(S\) and whose absolute norms are \(\leqq t\).}

So the \emph{number of all reduced units \(\varrho\) is finite} too, and the system of \emph{all} units \(\varepsilon\) of the field consists (by VI) of just as many distinct complexes of the form \(\varrho(S)\). It is easy to deduce the following theorem:

VIII. \emph{If \(r\) denotes the number of all units \(\varrho\) reduced with respect to \(S\), and \(\varepsilon\) is any unit, then \(\varepsilon^r\) is contained in the group \((S)\).}

For if \(\varrho_1\), \(\varrho_2\ldots\varrho_r\) are the \(r\) reduced units, we can write the units as
\[\varepsilon\varrho_1=\eta_1\sigma_1,\quad\varepsilon\varrho_2=\eta_2\sigma_2\ldots\varepsilon\varrho_r=\eta_r\sigma_r,\tag{28}\]
where \(\sigma_1\), \(\sigma_2\ldots\sigma_r\) belong to the group \((S)\), while \(\eta_1\), \(\eta_2\ldots\eta_r\) are reduced units; now if, for example, \(\eta_1=\eta_2\), and hence \(\varrho_1\sigma_2=\varrho_2\sigma_1\), then the two distinct units \(\varrho_1\), \(\varrho_2\) would belong to one and the same complex \(\varrho_1(S)=\varrho_2(S)\), which (by VI) is impossible. Hence the \(r\) reduced units \(\eta\) are all distinct, and so, taken together, they coincide with the \(r\) units \(\varrho\), though possibly in a different order; if we now multiply the \(r\) equations (28) above and divide by the product of the reduced units \(\varrho\) or \(\eta\), we get \(\varepsilon^r=\sigma_1\sigma_2\ldots\sigma_r\), which was to be proved.

8. The exponents of \(\varepsilon^r\) are therefore always rational integers by (27), and since by (25) these exponents are \(e_s(\varepsilon^r)=re_s(\varepsilon)\), it follows that the exponents \(e_s(\varepsilon)\) of every unit \(\varepsilon\) are \emph{rational} numbers with common \NFolio{V94}{601}denominator \(r\). If now \(K\) is any system of \(\nu-1\) units \(\varkappa\) and we substitute them for \(\alpha\) in (24), then since \(f(\varkappa)=0\), the definition (22) gives the regulator
\[K'=kS',\tag{29}\]
where \(k\) denotes the determinant formed from the exponents of the units \(\varkappa\), and so is a rational number with denominator \(r^{\nu-1}\); hence \(K\) is a complete system if and only if \(k\), and thus also the \emph{integer} \(kr^{\nu-1}\), is nonzero. It follows at once that among all complete systems there must also be what is called a \emph{fundamental system}, that is, a system whose regulator is the \emph{smallest} in absolute value, and we now assume that our system \(S\) above is itself such a fundamental system. It follows first that all the exponents of every reduced unit \(\varrho\) vanish; for if we replace one of the units in \(S\), say \(\varepsilon_s\), by \(\varrho\), keeping the others, we get from \(S\) a system \(K\) whose regulator by (29) is \(K'=e_s(\varrho)S'\); now if the exponent \(e_s(\varrho)\) were nonzero and thus a positive proper fraction, \(K\) would be a complete system and its regulator \(K'\) would be smaller in absolute value than \(S'\), which is impossible; hence \(e_s(\varrho)=0\). From this property, which, as we could easily show, also characterizes every fundamental system \(S\), it follows first that the exponents of every unit \(\varepsilon\), since it is contained in a complex \(\varrho(S)\), are all rational \emph{integers}. It follows further that every product of two reduced units \(\varrho\) is also a reduced unit, since by (25) all its exponents vanish; so if \(r\) keeps its meaning above, \(\varrho^r\) is a reduced unit that belongs (by VIII) to the group \((S)\), and from this, by an earlier remark, we have
\[\varrho^r=1.\tag{30}\]
Conversely, since every root of unity \(\varepsilon=\sqrt[m]{1}\) contained in \(\mathfrak{o}\) is always a reduced unit, because the quantities \(l_s(\varepsilon)\) and \(e_s(\varepsilon)\) all vanish, the \(r\) reduced units \(\varrho\) are precisely all the roots of unity contained in \(\mathfrak{o}\); these always include the two numbers \(\pm1\), and from this it obviously follows that \(r\) is always an \emph{even} number, though it is easy to see that it can be \(>2\) only if \(n=2\nu\). Finally, since the system of all units \(\varepsilon\) consists of the \(r\) complexes \NFolio{V94}{602}\(\varrho(S)\), we have now proved the following great theorem of Dirichlet\Fn{Monatsbericht der Berliner Akademie of March 30, 1846, or Dirichlet's Werke, vol. 1, p. 642.}:

IX. \emph{If \(\nu\) denotes the total number of real permutations and pairs of imaginary permutations of the field \(\Omega\), then there are always \(\nu-1\) fundamental units in \(\mathfrak{o}\) such that, if we multiply and divide them by one another as often as we like and attach to the general product so formed all the roots of unity \(\varrho\) contained in \(\mathfrak{o}\), whose number \(r\) is always finite, one at a time as factors, we represent all the units in \(\mathfrak{o}\), and each only once.}

We add a few remarks to this result. It is clear that all fundamental systems \(S\) have not only the same minimum regulator \(S'\) in absolute value but also the same number \(r\) of reduced units; in most investigations the quotient
\[E=\frac{S'}{r}\tag{31}\]
formed from the two occurs\Fn{In the case \(\nu=1\), we are to put \(S'=1\) and take \(r\) to be the number of all the units in \(\mathfrak{o}\).}, and this quantity is of much the same importance for the field \(\Omega\) as its fundamental number \(D\). By considerations analogous to those used in the theory of finite modules (\Go{en-V94-s172}{§ 172}), we can easily prove that this quotient also has the same value \(E\) if \(S\) is \emph{any} complete system and \(r\) denotes the number of units reduced with respect to \(S\); but the same fact will also come out in passing from the investigation in the next section.

Much the same results follow if instead of considering all units we consider only those whose norm is \emph{positive}\Fn{Cf. the \emph{third} edition, p. 561; but in the statement of the final theorem there (p. 567) it should have been expressly noted that when \(n\) is odd, of the only two reduced units \(+1\) and \(-1\) only the former is to be kept.}, or even only those that all real permutations take into \emph{positive} values; we can either carry out the same investigation from the start with such \NFolio{V94}{603}additional conditions in view, or we can easily infer afterward what changes the result above may need, by bearing in mind that every square of a unit satisfies these conditions.

Moreover, the investigation above is presented in such a way that it remains valid if the domain \(\mathfrak{o}\) of \emph{all} integers in \(\Omega\) is everywhere replaced by any finite \emph{order} \(\mathfrak{n}\) whose basis is also a basis of \(\Omega\)\Fn{Cf. the \emph{second} edition (\Go{en-V71-s166}{§ 166}) and my commemorative paper cited on p. 580: \emph{Ueber die Anzahl der Ideal-Classen in den verschiedenen Ordnungen eines endlichen Körpers} (1877).}; but in this case too we can easily infer afterward what changes are needed if we consider the \emph{conductor} of the order, that is, the ideal \(\mathfrak{k}=\mathfrak{n}:\mathfrak{o}\), and bear in mind that every unit is turned into a unit of this order by raising it to the power \(\varphi(\mathfrak{k})\) (\Go{en-V94-s180}{§ 180}, IV).

\Head{\SecMark{V94-s184}{§ 184}§. 184.}
Alongside the theory of ideals, the theorem just proved forms the most important foundation for a deeper study of the integers of the field \(\Omega\), and it is indispensable for actually determining the \emph{number of ideal classes} by Dirichlet's principles. A complete and general solution of this great problem, of which finding the number of classes of binary quadratic forms is only the simplest case, still seems a long way off given the present state of science; but with the help of the theorem just mentioned we can nevertheless settle an essential part of it in general and represent the number of classes as the limit of an infinite series. Since this once again puts the corresponding theorems on quadratic forms (§§ 95, 96, 98) in a clearer light, we shall carry out this investigation below; what matters most here is to prove the following main theorem, in which we keep the notation of the preceding section:

I. \emph{If \(\mathfrak{m}\) is a given ideal, and if, for any positive value \(t\), we denote by \(T\) the corresponding number of all} \NFolio{V94}{604}\emph{the distinct principal ideals divisible by \(\mathfrak{m}\) whose norms are no greater than \(t\), then as \(t\) tends to infinity we have}
\[\lim\frac{T}{t}=\frac{2^\nu\pi^{n-\nu}E}{N(\mathfrak{m})\sqrt{(D)}}.\tag{1}\]

First we note that we take the concept of a principal ideal here in its original sense (\Go{en-V94-s177}{§ 177}), so by a principal ideal we mean every module of the form \(\mathfrak{o}\alpha\), where \(\alpha\) denotes any nonzero number in \(\mathfrak{o}\), whether its norm is positive or negative. To prove our theorem, we choose at will a particular basis of the ideal
\[\mathfrak{m}=[\mu_1,\mu_2\ldots\mu_n],\tag{2}\]
and likewise any complete system \(S\) of \(\nu-1\) units
\[\varepsilon_1,\varepsilon_2\ldots\varepsilon_{\nu-1},\tag{3}\]
keeping for it all the notation used in the preceding section. Now we certainly get all the principal ideals \(\mathfrak{m}'\) divisible by \(\mathfrak{m}\) whose norms do not exceed \(t\) if we put \(\mathfrak{m}'=\mathfrak{o}\alpha\) and
\[\alpha=a_1\mu_1+a_2\mu_2+\cdots+a_n\mu_n,\tag{4}\]
where the \(n\) coordinates \(a_1\), \(a_2\ldots a_n\) run through all the \emph{rational integers} that satisfy the condition
\[0<N((\alpha))\leqq t.\tag{5}\]
But in this way (apart from the case \(\nu=1\)) each such ideal \(\mathfrak{m}'\) would be generated by infinitely many distinct numbers \(\alpha=\varepsilon\alpha_0\) (and only by these), where \(\alpha_0\) is one fixed such number, while \(\varepsilon\) runs through all the units. Now if \(r\) again denotes the number of units \(\varrho\) reduced with respect to \(S\), the system of all these numbers \(\alpha\) consists of \(r\) distinct complexes \(\varrho\alpha_0(S)\), and since each such complex contains one and only one reduced number \(\alpha\), if we add to (4) and (5) the \(\nu-1\) conditions
\[0\leqq e_s(\alpha)<1,\tag{6}\]
every ideal \(\mathfrak{m}'\) will be generated exactly \(r\) times; hence the number of all the numbers \(\alpha\) satisfying the conditions (4), (5), (6) is \(=rT\), where \(T\) has the meaning given in the theorem.

We turn next to the continuous arithmetical space \(\mathfrak{R}\) of \(n\) dimensions; by a point \NFolio{V94}{605}of this space we mean any sequence \(x\) of \(n\) real values \(x_1\), \(x_2\ldots x_n\), which in turn we shall call the coordinates of the point \(x\)\Fn{In the terminology of my paper cited in \Go{en-V94-s161}{§ 161}, each point \(x\) is a definite mapping of the system \(Z_n\) of the first \(n\) natural numbers into the field of all real numbers, and the space \(\mathfrak{R}\) is the collection of all these mappings \(x\).}. From this infinite space \(\mathfrak{R}\) we shall pick out, by certain conditions patterned on those above, a region \(\mathfrak{A}\) enclosed within finite bounds. First we form the functions corresponding to all \(n\) permutations,
\[\begin{gathered}\xi'=x_1\mu_1'+x_2\mu_2'+\cdots+x_n\mu_n'\\ \hdotsfor{1}\\ \xi^{(n)}=x_1\mu_1^{(n)}+x_2\mu_2^{(n)}+\cdots+x_n\mu_n^{(n)},\end{gathered}\tag{7}\]
and, denoting by \(u\) the absolute value of the real product
\[\xi'\xi''\ldots\xi^{(n)}=\pm u,\tag{8}\]
we impose on the point \(x\) the first condition
\[0<u\leqq1.\tag{9}\]
Next, if \(\pi_s\) is one of the \(\nu\) permutations (15) in \Go{en-V94-s183}{§ 183}, we denote by \(y_s\) the \emph{real} part of \(c_s\log\xi^{(s)}\) and once again determine from \(y_1\), \(y_2\ldots y_\nu\) the \(\nu\) real quantities \(z_1\), \(z_2\ldots z_{\nu-1}\) and \(v\) through the \(\nu\) linear equations
\[\begin{gathered}l_{1,1}z_1+\cdots+l_{1,\nu-1}z_{\nu-1}+c_1v=y_1\\ \hdotsfor{1}\\ l_{\nu,1}z_1+\cdots+l_{\nu,\nu-1}z_{\nu-1}+c_\nu v=y_\nu,\end{gathered}\tag{10}\]
which on addition obviously give
\[nv=y_1+y_2+\cdots+y_\nu=\log u.\tag{11}\]
We then mean by the region \(\mathfrak{A}\) the collection of all the points \(x\) that satisfy condition (9) and also the \(\nu-1\) conditions
\[0\leqq z_s<1;\tag{12}\]
from this and (10) and (11) it follows that the \(\nu\) quantities \(y_s\) are bounded above in the algebraic sense, so that the moduli of the \(n\) quantities \(\xi^{(s)}\) are less in absolute value than a constant depending only on \(S\). From (7) it follows further that the coordinates \(x_s\) of all the points \(x\) in \(\mathfrak{A}\) are also less in absolute value than a \NFolio{V94}{606}constant that depends partly on \(S\) and partly on the above basis of the ideal \(\mathfrak{m}\).

Now the following relation holds between this region \(\mathfrak{A}\) and the quantities \(t\) and \(T\) considered before. If, for short, we introduce the positive quantity
\[t^{-\frac{1}{n}}=\delta,\tag{13}\]
then each \emph{number} \(\alpha\) satisfying conditions (4), (5), (6) generates a \emph{point} \(x\) whose coordinates
\[x_1=\delta a_1,\quad x_2=\delta a_2\ldots x_n=\delta a_n\tag{14}\]
are formed from the integer coordinates \(a_1\), \(a_2\ldots a_n\) of the number \(\alpha\) by multiplication by \(\delta\), and so belong to the module \([\delta]\); now since by (7), (8), (10), (11), along with (14) we also have
\[\begin{gathered}\xi^{(s)}=\delta\alpha^{(s)},\quad y_s=c_s\log\delta+l_s(\alpha),\\ u=\delta^nN((\alpha)),\quad v=\log\delta+f(\alpha),\quad z_s=e_s(\alpha),\end{gathered}\tag{15}\]
conditions (5) and (6) imply (9) and (12) as well, so the point \(x\) lies in the region \(\mathfrak{A}\). Conversely, it is clear that every point \(x\) of the region \(\mathfrak{A}\) whose coordinates are contained in \([\delta]\) is generated in this way (14) by one and only one such number \(\alpha\) satisfying conditions (4), (5), (6). Hence the number \(rT\) of these numbers \(\alpha\) is also the number \(T'\) of these points \(x\).

To deduce from this the limit we seek, we appeal to the following general principle\Fn{For \(n=2\) it coincides with the geometrical theorem discussed in § 120.}, which rests directly on the concept of a multiple integral and therefore needs no special proof:

Let the \(n\)-fold integral made up entirely of positive elements, taken over a real region \(\mathfrak{A}\) enclosed within finite bounds, be
\[\int\partial x_1\partial x_2\ldots\partial x_n=(\mathfrak{A}),\tag{16}\]
and if \(\delta\) is an arbitrarily small positive quantity, denote by \(T'\) the corresponding number of all distinct points \(x\) lying in \(\mathfrak{A}\) whose coordinates \(x_1\), \(x_2\ldots x_n\) are rational integer multiples of \(\delta\); then as \(\delta\) tends to zero we have
\[\lim(T'\delta^n)=(\mathfrak{A}).\tag{17}\]

\NFolio{V94}{607}Since in our case \(T'=rT\) and \(\delta^n=t^{-1}\), we get
\[\lim\left(\frac{T}{t}\right)=\frac{(\mathfrak{A})}{r},\tag{18}\]
and all that remains is to find the value of the integral \((\mathfrak{A})\). To this end we replace the coordinates \(x_1\), \(x_2\ldots x_n\) with a new system of \(n\) independent real variables, choosing for them the \(\nu\) quantities \(u\), \(z_1\), \(z_2\ldots z_{\nu-1}\) already defined above, and in addition \((n-\nu)\) quantities \(\varphi_{\nu+1}\), \(\varphi_{\nu+2}\ldots\varphi_n\), which are completely determined by the requirements that, when multiplied by \(i\), they form the \emph{imaginary} parts of the logarithms of \(\xi^{(\nu+1)}\), \(\xi^{(\nu+2)}\ldots\xi^{(n)}\) and that they also satisfy the conditions
\[0\leqq\varphi_m<2\pi,\tag{19}\]
where \(m\) denotes any of the numbers \(\nu+1\), \(\nu+2\ldots n\).

To each point \(x\) of the region \(\mathfrak{A}\) there obviously corresponds a single system of the new variables \(u\), \(z_s\), \(\varphi_m\) satisfying conditions (9), (12), (19). Conversely, it is clear that such a system of values \(u\), \(z_s\), \(\varphi_m\) completely determines the imaginary pairs among the \(n\) quantities \(\xi'\), \(\xi''\ldots\xi^{(n)}\), while for the other \(\xi^{(s)}\), which correspond to the \((2\nu-n)\) real permutations \(\pi_s\), only the absolute values are given. This is why our region \(\mathfrak{A}\) obviously splits into \(2^{2\nu-n}\) pieces \(\mathfrak{B}\), each consisting of all the points \(x\) for which each of the last-mentioned quantities \(\xi^{(s)}\) has a fixed sign; so if we consider a particular piece \(\mathfrak{B}\), then by (7) to each system of values \(u\), \(z_s\), \(\varphi_m\) there corresponds one and only one particular point \(x\) in \(\mathfrak{B}\). The integral \((\mathfrak{A})\) is the sum of all the integrals \((\mathfrak{B})\) corresponding to the individual pieces \(\mathfrak{B}\), and to transform the integral \((\mathfrak{B})\) for one such piece \(\mathfrak{B}\) we must, as we know, determine the absolute value of the functional determinant of the old variables with respect to the new, to be denoted by
\[\frac{d(x_1\ldots x_{\nu-1},x_\nu,x_{\nu+1}\ldots x_n)}{d(z_1\ldots z_{\nu-1},u,\varphi_{\nu+1}\ldots\varphi_n)}.\]
We do this by the usual theorems, inserting further systems of variables in passing from the old to the new, and taking first the system of the \(n\) quantities \(\xi'\), \(\xi''\ldots\xi^{(n)}\); since by (7) the \NFolio{V94}{608}square of the functional determinant of the quantities \(\xi\) with respect to the quantities \(x\) is the discriminant of the ideal \(\mathfrak{m}\), and so \(=\Delta(\mathfrak{m})=DN(\mathfrak{m})^2\), it follows that
\[\frac{d(x_1\ldots x_n)}{d(\xi'\ldots\xi^{(n)})}=\frac{1}{N(\mathfrak{m})\sqrt{D}}.\]
Next we introduce the \(\nu\) quantities \(y_s\) and the \((n-\nu)\) quantities \(\varphi_m\); if \(\pi_s\) is a real permutation, then \(y_s=\log(\pm\xi^{(s)})\), where \(\pm\) denotes the sign of \(\xi^{(s)}\) in this piece \(\mathfrak{B}\), so
\[d\xi^{(s)}=\xi^{(s)}dy_s;\]
but if \(\pi_s\) and \(\pi_m\) form an imaginary pair, then
\[\log\xi^{(s)}=1/2\,y_s-\varphi_mi,\quad\log\xi^{(m)}=1/2\,y_s+\varphi_mi,\]
hence
\[\frac{d(\xi^{(s)},\xi^{(m)})}{d(y_s,\varphi_m)}=i\xi^{(s)}\xi^{(m)},\]
and from this, using (8), we have
\[\frac{d(\xi'\ldots\xi^{(\nu)},\xi^{(\nu+1)}\ldots\xi^{(n)})}{d(y_1\ldots y_\nu,\varphi_{\nu+1}\ldots\varphi_n)}=\pm ui^{n-\nu}.\]
Finally, if we introduce the quantities \(z_s\) and \(u\) in place of the quantities \(y_s\), then (10) and (11), together with equations (17) and (21) of the preceding section, give
\[\frac{d(y_1\ldots y_{\nu-1},y_\nu)}{d(z_1\ldots z_{\nu-1},u)}=\frac{S'}{u}.\]

By combining these changes of variables we get
\[\frac{d(x_1\ldots x_{\nu-1},x_\nu,x_{\nu+1}\ldots x_n)}{d(z_1\ldots z_{\nu-1},u,\varphi_{\nu+1}\ldots\varphi_n)}=\frac{S'}{N(\mathfrak{m})\sqrt{(D)}},\]
hence
\[(\mathfrak{B})=\frac{S'}{N(\mathfrak{m})\sqrt{(D)}}\int\partial z_1\ldots\partial z_{\nu-1}\partial u\partial\varphi_{\nu+1}\ldots\partial\varphi_n,\]
or, if we integrate within the bounds given by (9), (12), (19),
\[(\mathfrak{B})=\frac{(2\pi)^{n-\nu}S'}{N(\mathfrak{m})\sqrt{(D)}},\]
where the regulator \(S'\) and \(\sqrt{(D)}\) are to be taken in absolute value. Since each of the \(2^{2\nu-n}\) pieces \(\mathfrak{B}\) that make up \(\mathfrak{A}\) gives one and the same value \((\mathfrak{B})\) for the integral, it follows that
\[(\mathfrak{A})=\frac{2^\nu\pi^{n-\nu}S'}{N(\mathfrak{m})\sqrt{(D)}},\]
and by (18) this gives the limit we seek \NFolio{V94}{609}\[\lim\left(\frac{T}{t}\right)=\frac{2^\nu\pi^{n-\nu}}{N(\mathfrak{m})\sqrt{(D)}}\cdot\frac{S'}{r}.\]
Since by its very meaning this limit is entirely independent of the choice of the complete system of units \(S\) used in our proof, we find in passing a theorem that can also be proved easily by elementary means: the quotient \(S':r\) has one and the same absolute value for all complete systems \(S\); if we denote it by \(E\), the last equation takes the form (1), which was to be proved.

With this foundation the following theorems can be deduced without any difficulty. First we note that we take the concept of an ideal class (\Go{en-V94-s181}{§ 181}) in its original sense, calling two ideals \(\mathfrak{a}\), \(\mathfrak{a}'\) equivalent and assigning them to the same class if there is a number \(\eta\) (of positive or negative norm) satisfying the condition \(\mathfrak{a}\eta=\mathfrak{a}'\). Then we have the following theorem:

II. \emph{If \(A\) is any ideal class, and if, for any positive value \(t\), we denote by \(T\) the number of all the ideals in \(A\) whose norms are no greater than \(t\), then as \(t\) tends to infinity we have}
\[\lim\frac{T}{t}=\frac{2^\nu\pi^{n-\nu}E}{\sqrt{(D)}}=g.\tag{20}\]

To prove this, we choose at will a particular ideal \(\mathfrak{m}\) from the inverse class \(A^{-1}\); now if \(\mathfrak{a}\) is any ideal in \(A\), then \(\mathfrak{a}\mathfrak{m}\) is a principal ideal \(\mathfrak{m}'\) divisible by \(\mathfrak{m}\), and conversely every such principal ideal \(\mathfrak{m}'\) has the form \(\mathfrak{a}\mathfrak{m}\) with \(\mathfrak{a}\) belonging to the class \(A\); since, further, any two distinct ideals \(\mathfrak{a}\) correspond to two distinct ideals \(\mathfrak{a}\mathfrak{m}\) and conversely, it follows from \(N(\mathfrak{a}\mathfrak{m})=N(\mathfrak{a})N(\mathfrak{m})\) that \(T\) is also the number of all the distinct principal ideals \(\mathfrak{a}\mathfrak{m}\) divisible by \(\mathfrak{m}\) whose norms are no greater than \(tN(\mathfrak{m})\); so if we replace \(t\) in Theorem I by \(tN(\mathfrak{m})\), equation (1) becomes (20), which was to be proved.

Since this limit is entirely independent of the class \(A\), and since each ideal belongs to one and only one class, we have at once the following theorem:

III. \emph{If \(h\) denotes the number of all ideal classes, and if, for any positive value \(t\), we denote by \(T\) the number} \NFolio{V94}{610}\emph{of all the distinct ideals whose norms are no greater than \(t\), then as \(t\) tends to infinity we have}
\[\lim\frac{T}{t}=\frac{2^\nu\pi^{n-\nu}Eh}{\sqrt{(D)}}=gh.\tag{21}\]

If we combine this with the general principle laid down in § 118, we find the following:

IV. \emph{If \(s\) denotes a variable, and we write the infinite series taken over all ideals \(\mathfrak{a}\) as}
\[\sum\frac{1}{N(\mathfrak{a})^s}=\Omega(s),\tag{22}\]
\emph{then it converges for all values \(s>1\), and as \((s-1)\) tends to zero we have}
\[\lim(s-1)\Omega(s)=gh.\tag{23}\]

Thus, if the values of \(D\) and \(E\) have already been found, the number of classes \(h\) is represented as the limit of an infinite series. If we succeed in determining the same limit in another way, namely directly from the nature of the ideals \(\mathfrak{a}\) occurring in the field \(\Omega\), we have also found the number of classes \(h\); but so far this has succeeded in only a very few cases, some of which we shall consider in the following sections, and we are presumably still very far from a general solution of this great problem. Here we shall add only the following remarks.

From the laws by which all ideals \(\mathfrak{a}\) are formed by multiplication from all the prime ideals \(\mathfrak{p}\) (\Go{en-V94-s179}{§ 179}), the identity
\[\sum\psi(\mathfrak{a})=\prod\frac{1}{1-\psi(\mathfrak{p})}\tag{24}\]
follows immediately, provided the function \(\psi\) has the property
\[\psi(\mathfrak{a}\mathfrak{b})=\psi(\mathfrak{a})\psi(\mathfrak{b})\tag{25}\]
and in addition the sum on the left has a finite value independent of the order of its terms; the proof of this identity between the sum and the infinite product is exactly the same as the one we gave earlier (§ 132) for the special case \(n=1\), and so can be omitted here. For \NFolio{V94}{611}our function \(\Omega(s)\) defined in (22), this gives the following second representation
\[\Omega(s)=\prod\frac{1}{1-\frac{1}{N(\mathfrak{p})^s}};\tag{26}\]
now if \(p\) is any natural prime number and \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_e\) denote the distinct prime ideals dividing \(p\), and \(n_1\), \(n_2\ldots n_e\) their degrees (\Go{en-V94-s180}{§ 180}), this equation takes the form
\[\Omega(s)=\prod\left(\frac{1}{1-p^{-sn_1}}\cdot\frac{1}{1-p^{-sn_2}}\cdots\frac{1}{1-p^{-sn_e}}\right),\tag{27}\]
where the product is to be taken over all prime numbers \(p\). Further, if \(m\) is any natural number and \(F(m)\) denotes the number of all distinct ideals whose norm is \(=m\), then obviously
\[\Omega(s)=\sum\frac{F(m)}{m^s},\tag{28}\]
and it is easy to see that for any two relatively prime numbers \(m'\), \(m''\) we always have
\[F(m'm'')=F(m')F(m''),\tag{29}\]
while the infinite series
\[1+\frac{F(p)}{p^s}+\frac{F(p^2)}{p^{2s}}+\frac{F(p^3)}{p^{3s}}+\cdots\tag{30}\]
agrees with the general factor of the product (27). Moreover, it follows from (21) that as \(m\) tends to infinity we have
\[\lim\frac{F(1)+F(2)+\cdots+F(m)}{m}=gh.\tag{31}\]

Deeper investigations, such as those into the genera of quadratic forms (Supplement IV) and the distribution of prime ideals among the different ideal classes\Fn{Cf. Dirichlet's paper already cited in § 137 (Crelle's Journal, vol. 21, p. 98).}, are bound up with the study of more general series and products that arise from (24) if we put
\[\psi(\mathfrak{a})=\frac{\chi(\mathfrak{a})}{N(\mathfrak{a})^s},\]
\NFolio{V94}{612}where the function \(\chi(\mathfrak{a})\), besides property (25), has the further property of taking the same value for all ideals \(\mathfrak{a}\) belonging to the same class \(A\); this value is therefore conveniently denoted by \(\chi(A)\) and is obviously always an \(h\)th root of unity. Such functions \(\chi\), which in an extended sense can be called \emph{characters}, always exist; indeed, from the theorems mentioned at the end of § 149 it readily follows that the number of classes \(h\) is also the number of all distinct characters \(\chi_1\), \(\chi_2\ldots\chi_h\), and that every class \(A\) is completely characterized by its corresponding \(h\) values \(\chi_1(A)\), \(\chi_2(A)\ldots\chi_h(A)\), that is, distinguished from all other classes. If we also write
\[\sum\frac{1}{N(\mathfrak{a})^s}=A(s)\]
for the sum taken over all ideals \(\mathfrak{a}\) of the class \(A\), and denote all the distinct classes by \(A_1\), \(A_2\ldots A_h\), then for the character \(\chi\) equation (24) takes the form
\[\chi(A_1)A_1(s)+\cdots+\chi(A_h)A_h(s)=\prod\frac{1}{1-\chi(\mathfrak{p})N(\mathfrak{p})^{-s}};\]
but we cannot go further here into the consequences of considering these \(h\) expressions and their logarithms.

\Head{\SecMark{V94-s185}{§ 185}§. 185.}
To bring out the use and significance of our investigations so far, whose results form only the first elements of a general theory of numbers, we will apply them to two specific examples that at the same time bear directly on the main subject of this work. As our first example we choose the classical case of cyclotomy, in which Kummer first carried through his creation of the ideal numbers with the happiest results\Fn{The investigations in question were first published in Crelle's Journal (vols. 35, 40) and are collected in the paper \emph{Sur la théorie des nombres complexes composés de racines de l'unité et de nombres entiers} (Liouville's Journal, vol. 16, 1851); a supplement to them can be found in the paper \emph{Ueber die den Gaussischen Perioden der} \emph{Kreistheilung entsprechenden Congruenzwurzeln} (Crelle's Journal, vol. 53). --- Cf. \emph{Bachmann: Die Lehre von der Kreistheilung} (Lectures 17, 18) and my review of this work in Schlömilch's Zeitschrift für Math. u. Phys., vol. 18 (1873), Literaturzeitung, pp. 14 to 24, 43.}.

\NFolio{V94}{613}Let \(m\) be an odd natural prime number, \(\theta\) a primitive root of the equation
\[\theta^m=1,\tag{1}\]
and \(n\) the degree of the field \(\Omega\) consisting of all numbers that can be expressed rationally in terms of \(\theta\). If we set (as in § 139)
\[f(t)=\frac{t^m-1}{t-1}=(t-\theta)(t-\theta^2)\ldots(t-\theta^{m-1}),\tag{2}\]
where \(t\) denotes a variable, then \(f(\theta)=0\), and since the coefficients of this equation are rational, \(n\leqq m-1\). To determine \(n\) exactly, we set \(t=1\), which gives
\[m=(1-\theta)(1-\theta^2)\ldots(1-\theta^{m-1}).\tag{3}\]
Since \(\theta\) is an integer, so are the \((m-1)\) factors \(1-\theta^r\), and it is easy to see that they are associated with one another. For if we choose the positive integer \(s\) so that \(rs\equiv1\Mod{m}\) and thus \(1-\theta=1-\theta^{rs}\), we have both
\[\frac{1-\theta^r}{1-\theta}=1+\theta+\theta^2+\cdots+\theta^{r-1}\]
and
\[\frac{1-\theta}{1-\theta^r}=1+\theta^r+\theta^{2r}+\cdots+\theta^{(s-1)r};\]
hence each of the two numbers \(1-\theta\) and \(1-\theta^r\) is divisible by the other. If we therefore put
\[1-\theta=\mu,\tag{4}\]
equation (3) becomes
\[m=\varepsilon\mu^{m-1},\tag{5}\]
where \(\varepsilon\) denotes a \emph{unit}. This also shows that \(\mu\) is not a unit and that, consequently, every \emph{rational} number divisible by \(\mu\) is also divisible by the prime number \(m\). Since by (2) all fields conjugate to \(\Omega\) are imaginary, and hence all norms are positive, it follows that
\[m^n=N(\mu)^{m-1};\]
thus the natural number \(N(\mu)\) is itself a power of the prime number \(m\). Setting \(N(\mu)=m^a\) now gives \(n=a(m-1)\), \NFolio{V94}{614}and since, as noted above, \(n\leqq m-1\), we have \(a=1\) and hence
\[n=m-1,\quad N(\mu)=m.\tag{6}\]

The function \(f(t)\) defined in (2) is therefore \emph{irreducible}\Fn{\emph{Gauss: D. A.} art. 341.}, so the \(m-1\) powers \(1\), \(\theta\), \(\theta^2\ldots\theta^{m-2}\) form a basis of the field \(\Omega\), and we will now show that
\[\mathfrak{o}=[1,\theta\ldots\theta^{m-2}]=[1,\mu\ldots\mu^{m-2}],\tag{7}\]
where \(\mathfrak{o}\) again denotes the system of all integers of the field \(\Omega\). To begin with, it is clear from (4) that the powers of \(\theta\) and those of the number \(\mu\) in any case form bases of one and the same integral module, which we will denote for the moment by \(\mathfrak{a}\). To determine its discriminant \(\Delta(\mathfrak{a})\), we multiply (2) by \(t-1\), differentiate with respect to \(t\), and set \(t=\theta\), \(f'(\theta)=\theta^*\), which gives \((\theta-1)\theta^*=m\theta^{m-1}\). Since \(N(\theta-1)=m\) and \(\theta\) is a unit by (1), we find \(N(\theta^*)=m^{m-2}\) and hence (by \Go{en-V94-s167}{§ 167}, (27))
\[\Delta(\mathfrak{a})=(-1)^{\frac{m-1}{2}}m^{m-2}.\tag{8}\]
Next we note that every number of the module \(\mathfrak{a}\) divisible by \(m\) is also contained in \(m\mathfrak{a}\); for if the number
\[a_0+a_1\mu+a_2\mu^2+\cdots+a_{m-2}\mu^{m-2}\]
contained in \(\mathfrak{a}\) is to be divisible by \(m\), and thus by \(\mu\), \(\mu^2\ldots\mu^{m-1}\), it follows step by step that the rational integers \(a_0\), \(a_1\), \(a_2\ldots a_{m-2}\) must be divisible by \(\mu\), and therefore by \(m\) as well. It follows at once that the \emph{least} natural factor \(k\) that turns a given integer \(\omega\) into a number \(k\omega\) of the module \(\mathfrak{a}\) can never be divisible by \(m\); for if \(k=mh\), the number \(k\omega=mh\omega\) in \(\mathfrak{a}\) would also be divisible by \(m\) and would therefore be in \(m\mathfrak{a}\), so the product \(h\omega\) would be in \(\mathfrak{a}\). This contradicts the meaning of \(k\), since we would have \(h<k\). Since, on the other hand, \(k^2\) must divide the discriminant \(\Delta(\mathfrak{a})\) (by Theorem I in \Go{en-V94-s175}{§ 175}), it follows from (8) that we always have \(k=1\). Thus every integer \(\omega\) is contained in \(\mathfrak{a}\), and so \(\mathfrak{o}=\mathfrak{a}\), which was to be proved. At the same time (8) gives the fundamental number
\[D=\Delta(\mathfrak{o})=(-1)^{\frac{m-1}{2}}m^{m-2}.\tag{9}\]

\NFolio{V94}{615}It also follows from (6) that \(\mu\) is a \emph{prime} and \(\mathfrak{o}\mu\) a \emph{prime ideal of the first degree}. For if \(\mathfrak{a}\) is any prime ideal dividing \(\mu\), then \(\mathfrak{o}\mu=\mathfrak{a}\mathfrak{b}\), so \(N(\mathfrak{a})N(\mathfrak{b})=N(\mu)=m\); but since \(m\) is a natural prime number and \(N(\mathfrak{a})>1\), we must have \(N(\mathfrak{a})=m\), \(N(\mathfrak{b})=1\), hence \(\mathfrak{b}=\mathfrak{o}\) and \(\mathfrak{a}=\mathfrak{o}\mu\), as claimed. Moreover, by (5),
\[\mathfrak{o}m=(\mathfrak{o}\mu)^{m-1},\tag{10}\]
and with this we have found the decomposition of \(\mathfrak{o}m\) into prime factors.

By (2) the conjugates of \(\theta\) are the \(m-1\) powers \(\theta\), \(\theta^2\ldots\theta^{m-1}\), that is, all the \emph{primitive} roots of equation (1). Since they too belong to the field \(\Omega\), all the fields conjugate to \(\Omega\) are identical with \(\Omega\), that is, \(\Omega\) is a \emph{normal field} (\Go{en-V94-s166}{§ 166}); its permutations can be composed with one another and therefore form a \emph{group}. Moreover, if \(\theta\) is taken by the permutations \(\varrho\), \(\sigma\) to \(\theta^r\), \(\theta^s\), respectively, then both \(\varrho\sigma\) and \(\sigma\varrho\) take \(\theta\) to \(\theta^{rs}\), so \(\varrho\sigma=\sigma\varrho\); normal fields whose permutations have this property are aptly called \emph{Abelian fields}\Fn{\emph{Mémoire sur une classe particulière d'équations résolubles algébriquement} (OEuvres complètes de Abel, vol. 1, or Crelle's Journal, vol. 4). Kronecker's important theorem (Monatsber. der Berliner Akademie 1853), that every Abelian field arises rationally from roots of unity, was proved in full by H. Weber (\emph{Theorie der Abel'schen Zahlkörper}, Acta Mathematica, vols. 8 and 9).}. To find a notation for these permutations suited to what follows, we choose at will a particular \emph{primitive root} \(c\) of the prime number \(m\) as the base of a system of \emph{indices} (§ 30). If \(r\) is a rational integer not divisible by \(m\), we write for short
\[\text{Ind. }r=r',\text{ so }r\equiv c^{r'}\Mod{m}\tag{11}\]
and denote by \(\pi_{r'}\) the permutation that takes \(\theta\) to \(\theta^r\); here the index \(r'\), which we also call the index of this permutation, can be replaced by any number that is \(\equiv r'\Mod{m-1}\). We will also denote by \(\omega_{r'}\) the number to which an arbitrary number \(\omega\) of the field is taken by \(\pi_{r'}\); so if \(\varphi(t)\) is any polynomial in \(t\) with \emph{rational} coefficients, we have both
\[\omega=\varphi(\theta)\text{ and }\omega_{r'}=\varphi(\theta^r).\tag{12}\]
\NFolio{V94}{616}Obviously \(\pi_0\) is the identical permutation, so \(\omega_0=\omega\), and the theorem above on the composition of permutations is expressed by \(\pi_{r'}\pi_{s'}=\pi_{s'}\pi_{r'}=\pi_{(rs)'}=\pi_{r'+s'}\), and so by the equation
\[(\omega_{r'})_{s'}=(\omega_{s'})_{r'}=\omega_{(rs)'}=\omega_{r'+s'}.\tag{13}\]
It is also clear that all the permutations arise by repeating the single permutation \(\pi_{c'}=\pi_1\). If we put further
\[n=m-1=2\nu,\tag{14}\]
then
\[(-1)'\equiv\nu,\quad(-r)'\equiv r'+\nu\Mod{2\nu},\tag{15}\]
and any two permutations \(\pi_{r'}\) and \(\pi_{r'+\nu}\) that take \(\theta\) to \(\theta^r\) and \(\theta^{-r}\) form an imaginary pair (\Go{en-V94-s183}{§ 183}, 3).

We now turn to finding all prime ideals \(\mathfrak{p}\) other than \(\mathfrak{o}\mu\) and note first that
\[\theta^r\equiv\theta^s\Mod{\mathfrak{p}}\text{ always implies }r\equiv s\Mod{m},\tag{16}\]
and hence that \(\theta^r=\theta^s\), for otherwise the number \(\theta^r-\theta^s=\theta^r(1-\theta^{s-r})\) would be associated with \(\mu\) and so would \emph{not} be divisible by \(\mathfrak{p}\). The \(m\) powers
\[1,\theta,\theta^2\ldots\theta^{m-1},\]
or, what amounts to the same thing, the numbers
\[1,\theta_1,\theta_2\ldots\theta_{m-1},\]
are therefore all \emph{incongruent} modulo \(\mathfrak{p}\). Now let \(p\) be the natural prime number divisible by \(\mathfrak{p}\) (\Go{en-V94-s179}{§ 179}, VII). Then \(p\) is different from \(m\), since \(m\) is divisible by only a single prime ideal, \(\mathfrak{o}\mu\). Let \(f\) further be the exponent to which \(p\) \emph{belongs} modulo \(m\) (§ 28), that is, let \(f\) be the least natural number satisfying the congruence
\[p^f\equiv1\Mod{m},\tag{17}\]
and therefore also the congruence
\[fp'\equiv0\Mod{2\nu}.\tag{18}\]
Then
\[2\nu=m-1=ef,\tag{19}\]
and \(e\) is the greatest common divisor of \(p'\) and \(2\nu\) (§§ 29, 30).

Now let \(\alpha\), \(\beta\), \(\gamma\ldots\) be arbitrary integers. It follows from a familiar property of the binomial coefficients (§ 20) that we always have \NFolio{V94}{617}\[(\alpha+\beta+\gamma+\cdots)^p\equiv\alpha^p+\beta^p+\gamma^p+\cdots\Mod{p}.\]
Thus if \(\varphi(t)\) denotes an arbitrary polynomial in the variable \(t\) with \emph{rational} integer coefficients \(a\), and we recall that by Fermat's theorem (§ 19) we always have \(a^p\equiv a\Mod{p}\), we get the following theorem, valid for every integer \(\alpha\):
\[\varphi(\alpha)^p\equiv\varphi(\alpha^p)\Mod{p}.\tag{20}\]
Applying it with \(\alpha=\theta\), we see from (7) and (12) that \emph{every} number \(\omega\) contained in our domain \(\mathfrak{o}\) satisfies the congruence
\[\omega^p\equiv\omega_{p'}\Mod{p},\tag{21}\]
from which, by (13), repeated raising to the \(p\)th power gives the more general congruence
\[\omega^{p^r}\equiv\omega_{rp'}\Mod{p}.\tag{22}\]
Now since \(fp'\) is divisible by \(2\nu\) by (18), so that \(\omega_{fp'}=\omega\), we get the result
\[\omega^{p^f}\equiv\omega\Mod{p}.\tag{23}\]

We conclude first that \(\mathfrak{o}p\) is either a prime ideal or a product of \emph{distinct} prime ideals. For suppose, on the contrary, that \(p\) is divisible by the square of a prime ideal \(\mathfrak{p}\); then \(\mathfrak{o}p=\mathfrak{p}^2\mathfrak{q}\), and since \(\mathfrak{p}\mathfrak{q}\) is a \emph{proper} divisor of \(\mathfrak{o}p\), there is a number \(\omega\) divisible by \(\mathfrak{p}\mathfrak{q}\) but not by \(p\). Then \(\omega^2\), and consequently \(\omega^{p^f}\) as well, is divisible by \(\mathfrak{p}^2\mathfrak{q}^2=p\mathfrak{q}\) and so also by \(p\); but this contradicts congruence (23), since \(\omega\) is not divisible by \(p\). Our assumption is therefore inadmissible.

Moreover, since \(\mathfrak{p}\) divides \(p\), every integer \(\omega\) also satisfies the congruence
\[\omega^{p^f}\equiv\omega\Mod{\mathfrak{p}};\tag{24}\]
that is, the number of incongruent roots \(\omega\) of this congruence of degree \(p^f\) is \(=(\mathfrak{o},\mathfrak{p})=N(\mathfrak{p})\), so
\[N(\mathfrak{p})\leqq p^f,\tag{25}\]
since modulo a \emph{prime ideal} a congruence of the \(r\)th degree can never have more than \(r\) incongruent roots (cf. §§ 26, 180). Moreover, by the generalized form of Fermat's theorem (\Go{en-V94-s180}{§ 180}, V) we have
\[\theta^{N(\mathfrak{p})}\equiv\theta\Mod{\mathfrak{p}},\]
\NFolio{V94}{618}from which we infer by (16) that
\[N(\mathfrak{p})\equiv1\Mod{m}.\tag{26}\]
Now we know (from \Go{en-V94-s180}{§ 180}, (12)) that \(N(\mathfrak{p})\) is a power of \(p\) with a positive exponent, and since \(p^f\) is the least of all such powers that leave a remainder of \(1\) when divided by \(m\), we must have \(N(\mathfrak{p})\geqq p^f\). With (25) this gives
\[N(\mathfrak{p})=p^f.\tag{27}\]
Thus the exponent \(f\) to which the prime number \(p\) belongs modulo \(m\) is also the \emph{degree} of every prime ideal \(\mathfrak{p}\) dividing \(p\). Since, moreover,
\[N(p)=p^{m-1}=p^{ef},\]
we get the decomposition
\[\mathfrak{o}p=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e,\tag{28}\]
where \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_e\) denote distinct prime ideals of degree \(f\)\Fn{If \(m\) is any natural number, the field \(\Omega\) arising from a primitive root \(\theta\) of equation (1) has degree \(\varphi(m)\). If \(p\) is a prime number, \(p'\) the highest power of \(p\) dividing \(m=p'm'\), and \(p\) belongs to the exponent \(f\Mod{m'}\), then \(\varphi(m')=ef\) (§ 28), and
\[\mathfrak{o}p=(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e)^{\varphi(p')},\]
where \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_e\) denote distinct prime ideals of degree \(f\); if, moreover, \(p'>1\), then
\[\mathfrak{o}(1-\theta^{m'})=\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_e.\]
Cf. \emph{Kummer: Theorie der idealen Primfactoren der complexen Zahlen, welche aus den Wurzeln der Gleichung \(\omega^n=1\) gebildet sind, wenn \(n\) eine zusammengesetzte Zahl ist} (Abh. d. Berliner Ak. 1856). --- For all fields contained as divisors in such a field \(\Omega\), which include the quadratic fields, I have announced how to determine the prime ideals as a result of a general investigation that I intend to publish shortly (\emph{Sur la théorie des nombres entiers algébriques}, § 27, and Compte rendu of the Paris Academy for May 24, 1880); for special cases of such divisors, cf. \emph{Eisenstein: Allgemeine Untersuchungen über die Formen dritten Grades mit drei Variabeln, welche der Kreistheilung ihre Entstehung verdanken} (Crelle's Journ. vol. 28); \emph{Fuchs: Ueber die aus Einheitswurzeln gebildeten complexen Zahlen von periodischem Verhalten, insbesondere die Bestimmung der Klassenanzahl derselben} (Crelle's Journ. vol. 65); \emph{Bachmann: Die Theorie der complexen Zahlen, welche aus zwei Quadratwurzeln zusammengesetzt sind} (Berlin 1867).}.

With this we know the nature of all the prime ideals that occur in our field \(\Omega\), and this result is enough to \NFolio{V94}{619}determine the number of ideal classes. Before we turn to that investigation, however, we will follow up \Go{en-V94-s180}{§ 180} with a few remarks about decompositions (10) and (28), from which the decomposition of function (2) into rational prime functions modulo \(m\) and \(p\) follows.

Since the number \(\theta\) and all its powers are \(\equiv 1\Mod{\mu}\), and since every congruence between rational numbers modulo \(\mu\) also holds modulo \(m\), (2) gives the identical congruence
\[f(t)\equiv(t-1)^{m-1}\Mod{m},\tag{29}\]
which is obvious in any case.

For any other natural prime number \(p\) and its prime factors \(\mathfrak{p}\), it follows first from (16) that the degree \(f\) of \(\mathfrak{p}\) is also the \emph{height} of every conjugate \(\theta_r\) of \(\theta\). Consequently the \(f\) numbers \(\theta_{r+p'}\), \(\theta_{r+2p'}\ldots\theta_{r+fp'}\), whose complex coincides with that of the numbers \(\theta_{r+e}\), \(\theta_{r+2e}\ldots\theta_{r+fe}\), form a \emph{period} with respect to \(\mathfrak{p}\) (p. 571). If we therefore set
\[F_r(t)=F_{r+e}(t)=(t-\theta_{r+e})(t-\theta_{r+2e})\ldots(t-\theta_{r+fe}),\tag{30}\]
then
\[F_r(t)\equiv P_r(t)\Mod{\mathfrak{p}},\tag{31}\]
where \(P_r(t)\) denotes a prime function modulo \(p\) with rational integer coefficients. Now by (2) we have
\[f(t)=F_1(t)F_2(t)\ldots F_e(t),\tag{32}\]
and since every congruence between rational numbers modulo \(\mathfrak{p}\) also holds modulo \(p\), we get the identical congruence\Fn{\emph{Schönemann: Grundzüge einer allgemeinen Theorie der höheren Congruenzen, deren Modul eine reelle Primzahl ist.} § 50. (Crelle's Journal, vol. 31). --- \emph{Gauss: Disquisitiones generales de congruentiis}, arts. 360--367 (Werke, vol. II, 1863).}
\[f(t)\equiv P_1(t)P_2(t)\ldots P_e(t)\Mod{p}.\tag{33}\]
At the same time it follows from (16) that these \(e\) prime functions are essentially distinct. It is also easy to see that \(\mathfrak{p}\) is the greatest common divisor of the principal ideals generated by the numbers \(p\) and \(P_e(\theta)\).

The following algebraic consideration is closely connected with this decomposition. The \(f\) permutations
\[\pi_e,\ \pi_{2e}\ldots\pi_{fe},\tag{34}\]
\NFolio{V94}{620}whose indices are divisible by \(e\) and which all arise by repeating the single permutation \(\pi_e\), form a \emph{group} (\Go{en-V94-s166}{§ 166}), and the corresponding field \(H\) consists of all the numbers \(\omega\) in \(\Omega\) that satisfy the condition \(\omega_e=\omega\); at the same time \((H,R)=e\), \((\Omega,H)=f\). It is very easy to see how all these numbers \(\omega\) can be represented if we recall that the \(n\) powers \(\theta\), \(\theta^2\ldots\theta^{m-1}\), that is, all the conjugates \(\theta_1\), \(\theta_2\ldots\theta_n\) of \(\theta\), also form a basis of \(\Omega\), and indeed a basis of \(\mathfrak{o}\) as well, since \(\theta\) is a unit and so \(\mathfrak{o}\theta=\mathfrak{o}\). Every number \(\omega\) of the field \(\Omega\) is therefore of the form
\[\omega=x^{(1)}\theta_1+x^{(2)}\theta_2+\cdots+x^{(n)}\theta_n,\]
where the coordinates \(x^{(r)}\) denote arbitrary rational numbers and their index \(r\) can also be replaced by any number congruent to it modulo \(n\). Now if \(\omega\) is to belong to the field \(H\) and thus to satisfy the condition \(\omega_e=\omega\), it follows that \(x^{(r)}=x^{(r+e)}\), and hence
\[\omega=x^{(1)}\eta_1+x^{(2)}\eta_2+\cdots+x^{(e)}\eta_e,\tag{35}\]
where the \(e\) conjugate numbers
\[\eta_r=\eta_{r+e}=\theta_{r+e}+\theta_{r+2e}+\cdots+\theta_{r+fe}\tag{36}\]
are the so-called \(f\)-term \emph{periods}\Fn{\emph{Gauss: D. A.} arts. 343, 348.}. It also follows that the module
\[\mathfrak{e}=[\eta_1,\eta_2\ldots\eta_e]\tag{37}\]
is the collection of all the integers of the field \(H\), and from this, by theorems to be mentioned later\Fn{Cf. (59) below and the note on p. 631.}, it follows that its fundamental number is \(\Delta(\mathfrak{e})=\pm m^{e-1}\), with the lower sign applying when \(f\) is odd and \(e\equiv 2\Mod{4}\). If \(y\) denotes a variable, then
\[G(y)=(y-\eta_1)(y-\eta_2)\ldots(y-\eta_e)\tag{38}\]
is an irreducible function with rational integer coefficients, and the coefficients of the \(e\) functions defined in (30),
\[F_r(t)=t^f-\eta_r t^{f-1}+\cdots,\tag{39}\]
are integers of the field \(H\), and so are contained in \(\mathfrak{e}\)\Fn{\emph{Gauss: D. A.} arts. 348, 351.}.

Comparing this with congruence (31), we see that each of the \(e\) periods \(\eta_r\), and hence every \NFolio{V94}{621}number in \(\mathfrak{e}\), is congruent to a \emph{rational} number modulo \(\mathfrak{p}\). If we write the prime function as
\[P_r(t)\equiv t^f-\eta_r^0t^{f-1}+\cdots\Mod{p},\tag{40}\]
where \(\eta_r^0=\eta_{r+e}^0\) is rational, then
\[\eta_r\equiv\eta_r^0\Mod{\mathfrak{p}},\tag{41}\]
and since every congruence between rational numbers modulo \(\mathfrak{p}\) also holds modulo \(p\), (38) gives the identical congruence
\[G(y)\equiv(y-\eta_1^0)(y-\eta_2^0)\ldots(y-\eta_e^0)\Mod{p},\tag{42}\]
on which Kummer founded his theory of ideal numbers.

Finally, to get to the bottom of the inner connection among the \(e\) distinct prime ideals \(\mathfrak{p}\) dividing \(p\), we insert the following general remarks. If \(\Omega\) is an arbitrary field of finite degree that the permutation \(\pi\) takes to \(\Omega'\), and \(\mathfrak{a}\) is any ideal in \(\Omega\), then it follows directly from the concepts of field and ideal that the system \(\mathfrak{a}'\) of all the numbers to which the numbers of the ideal \(\mathfrak{a}\) are taken by \(\pi\) is an ideal in \(\Omega'\), and that the inverse permutation takes \(\mathfrak{a}'\) to \(\mathfrak{a}\); we call two such ideals \(\mathfrak{a}\), \(\mathfrak{a}'\) \emph{conjugate} ideals. It is then also clear that \((\mathfrak{a}\mathfrak{b})'=\mathfrak{a}'\mathfrak{b}'\), that a prime ideal \(\mathfrak{p}\) is consequently taken to a prime ideal \(\mathfrak{p}'\), and that if \(p\) denotes the natural prime number divisible by \(\mathfrak{p}\), then \(p\) is also divisible by \(\mathfrak{p}'\). Applying this to our cyclotomic field \(\Omega\), which is taken into itself by all its permutations \(\pi_s\), we see that each of the \(e\) prime ideals \(\mathfrak{p}\) must always be taken by such a permutation \(\pi_s\) to one of these same ideals. Now in the first place (21) shows that the permutation \(\pi_{p'}\) takes every number \(\omega\) divisible by \(\mathfrak{p}\) to a number \(\omega_{p'}\) also divisible by \(\mathfrak{p}\). Thus \(\pi_{p'}\), and consequently each of the \(f\) permutations (34), takes \(\mathfrak{p}\) to a prime ideal divisible by \(\mathfrak{p}\) and therefore identical with \(\mathfrak{p}\). Conversely, if the permutation \(\pi_s\) takes \(\mathfrak{p}\) to itself, then, since \(P_e(\theta)\) is divisible by \(\mathfrak{p}\), we must also have \(P_e(\theta_s)\equiv 0\Mod{\mathfrak{p}}\). But since the congruence \(P_e(\alpha)\equiv 0\Mod{\mathfrak{p}}\) has only the roots \(\theta_e\), \(\theta_{2e}\ldots\theta_{fe}\), one of them must be congruent to \(\theta_s\), and so by (16) identical with \(\theta_s\). It follows that the \(f\) permutations named above are the only ones that take \(\mathfrak{p}\) to \NFolio{V94}{622}itself. Next it is clear that any \(f\) permutations whose indices are congruent modulo \(e\) take \(\mathfrak{p}\) to one and the same prime ideal. Conversely, if \(\pi_r\) and \(\pi_s\) take \(\mathfrak{p}\) to the same prime ideal, then \(\pi_r\pi_s^{-1}=\pi_{r-s}\) obviously takes \(\mathfrak{p}\) to itself, and consequently \(r\equiv s\Mod{e}\). It follows that the \(e\) ideals \(\mathfrak{p}\) are all conjugate to one another and that each of them is taken to each one of them by \(f\) particular permutations. The \(e\) permutations \(\pi_1\), \(\pi_2\ldots\pi_e\) take each of these ideals to \(e\) distinct ideals, so it will be most convenient to denote by \(\mathfrak{p}_r\) the ideal to which \(\pi_r\) takes \(\mathfrak{p}\). Accordingly we are to put \(\mathfrak{p}_{r+e}=\mathfrak{p}_r\), and (31) and (41) give the congruences
\[F_{r+s}(t)\equiv P_r(t)\Mod{\mathfrak{p}_s}\tag{43}\]
and
\[\eta_{r+s}\equiv\eta_r^0\Mod{\mathfrak{p}_s}.\tag{44}\]

It will be good to confirm the preceding theorems with a specific numerical example\Fn{An exceedingly rich supply of material can be found in the work by \emph{Reuschle: Tafeln complexer Primzahlen, welche aus Wurzeln der Einheit gebildet sind.} 1875.}; for this purpose let us choose \(m=13\), \(p=3\), so that \(f=3\), \(e=4\). If we also take the primitive root \(c=2\) as our base, we get
\[\begin{array}{llllll}\theta_0=\theta,&\theta_1=\theta^2,&\theta_2=\theta^4,&\theta_3=\theta^8,&\theta_4=\theta^3,&\theta_5=\theta^6,\\ \theta_6=\theta^{12},&\theta_7=\theta^{11},&\theta_8=\theta^9,&\theta_9=\theta^5,&\theta_{10}=\theta^{10},&\theta_{11}=\theta^7,\end{array}\]
hence
\[\begin{array}{ll}\eta=\theta+\theta^3+\theta^9,&\eta_1=\theta^2+\theta^6+\theta^5,\\ \eta_2=\theta^4+\theta^{12}+\theta^{10},&\eta_3=\theta^8+\theta^{11}+\theta^7,\end{array}\]
and
\[F_r(t)=t^3-\eta_rt^2+\eta_{r+2}t-1.\]

It is also easy to find the equations\Fn{\emph{Gauss: D. A.} art. 345.}
\[\begin{aligned}\eta\eta&=\eta_1+2\eta_2\\ \eta\eta_1&=\eta+\eta_1+\eta_3=-1-\eta_2\\ \eta\eta_2&=-3\eta-2\eta_1-3\eta_2-2\eta_3=3+\eta_1+\eta_3\\ \eta\eta_3&=\eta+\eta_2+\eta_3=-1-\eta_1\end{aligned}\]
and, from them,
\[G(y)=y^4+y^3+2y^2-4y+3.\]
The quickest way to find the roots of the congruence \(G(y)\equiv 0\Mod{3}\) is by trial, and in this way we find, in agreement with (42), the identical congruence \NFolio{V94}{623}\[G(y)\equiv y(y-1)(y+1)^2\Mod{3}.\]
Since one of the roots is \(\equiv 0\Mod{3}\), we may define the prime ideal \(\mathfrak{p}\) dividing 3 by the congruence \(\eta\equiv 0\Mod{\mathfrak{p}}\)\Fn{Similarly, the assumption \(\eta\equiv 1\Mod{\mathfrak{p}}\) determines the others completely: \(\eta_1\equiv 0\), \(\eta_2\equiv-1\), \(\eta_3\equiv-1\Mod{\mathfrak{p}}\). On the other hand, \emph{two} different systems correspond to the assumption \(\eta\equiv-1\Mod{\mathfrak{p}}\), as follows from \(\eta_2\eta_3=-1-\eta\equiv 0\Mod{\mathfrak{p}}\): either \(\eta_1\equiv 1\), \(\eta_2\equiv 0\), \(\eta_3\equiv-1\), or \(\eta_1\equiv-1\), \(\eta_2\equiv1\), \(\eta_3\equiv 0\ (\text{mod }\mathfrak{p})\).}; substituting this into the preceding expressions for \(\eta^2\), \(\eta\eta_1\), \(\eta\eta_2\), \(\eta\eta_3\) gives \(\eta_1\equiv-1\), \(\eta_2\equiv-1\), \(\eta_3\equiv 1\Mod{\mathfrak{p}}\). Thus by (41) we have
\[\eta_0^0\equiv 0,\quad\eta_1^0\equiv-1,\quad\eta_2^0\equiv-1,\quad\eta_3^0\equiv+1\Mod{3}.\]
If we now replace the coefficients \(\eta_r\), \(\eta_{r+2}\) occurring in \(F_r(t)\) by the rational numbers \(\eta_r^0\), \(\eta_{r+2}^0\) that are congruent to them modulo \(\mathfrak{p}\), then (31) gives
\[P_r(t)\equiv t^3-\eta_r^0t^2+\eta_{r+2}^0t-1\Mod{3},\]
and actually carrying out the multiplication confirms congruence (33). If, finally, we put
\[\varrho=\theta^3-\theta-1\equiv P_0(\theta)\Mod{3},\]
then \(\mathfrak{p}\) is the greatest common divisor of 3 and \(\mathfrak{o}\varrho\). In our case, however, it is easy to see (by \Go{en-V94-s180}{§ 180}) that \(\mathfrak{p}=\mathfrak{o}\eta\), and hence also \(\mathfrak{p}_r=\mathfrak{o}\eta_r\), since \(\eta\) is divisible by \(\mathfrak{p}\) and, moreover, \(\eta\eta_1\eta_2\eta_3=3\), so that \(N(\eta)=3^3=N(\mathfrak{p})\). Consequently \(\varrho\) must be divisible by \(\eta\); in fact we find
\[\varrho=\eta\theta^2(\theta+1)(\theta^4+1),\]
from which it even follows that, as it happens, \(\varrho\) is associated with \(\eta\), and so \(\mathfrak{o}\varrho=\mathfrak{p}\) as well.~---

After this digression we return to our main result above, contained in equations (6), (10), (27), and (28). It is enough, with the help of the principles developed in the preceding section, to give a closed expression for the \emph{number \(h\) of ideal classes}. This investigation too was first carried out by Kummer\Fn{That Dirichlet too solved the same problem, though in a different guise, is reported by Kummer in his excellent \emph{Gedächtnissrede auf Gustav Peter Lejeune-Dirichlet} (1860, pp. 21 to 22), in these words: “For those decomposable forms of higher degree whose linear factors contain no irrationalities other than roots of unity with a prime exponent, Dirichlet determined the number of classes during his stay in Italy, but unfortunately he published nothing from this work.”}, and \NFolio{V94}{624}it reveals the most surprising connections with the theorem on arithmetic progressions (Supplement VI). As in the preceding section, we set
\[\Omega(s)=\sum N(\mathfrak{a})^{-s}=\prod(1-N(\mathfrak{p})^{-s})^{-1}\tag{45}\]
and examine the behavior of this function for infinitely small positive values of the variable \(s-1\). Since \(m\) is divisible by only a single prime ideal of the first degree, and every other prime number \(p\), if it belongs to the exponent \(f\), is divisible by \(e\) distinct prime ideals of degree \(f\), where \(ef=m-1\), we get
\[\Omega(s)=(1-m^{-s})^{-1}\prod(1-p^{-sf})^{-e},\]
where the product is to extend over all prime numbers \(p\) other than \(m\). The general factor of this product can be rewritten as follows. If \(m-1\) is again set \(=2\nu\), and we write \(\alpha\) for all the roots of the equation
\[\alpha^{2\nu}=1\tag{46}\]
and \(\gamma\) for a primitive root of the same equation, then
\[\alpha=1,\gamma,\gamma^2\ldots\gamma^{2\nu-1}.\]
Now since the index \(p'\) and \(2\nu\) have greatest common divisor \(e\), \(\gamma^{p'}\) is a root \(\delta\) of the equation \(\delta^f=1\), and a primitive one at that. Hence \emph{every} root \(\delta\) of this equation occurs exactly \(e\) times among the \(2\nu\) numbers
\[\alpha^{p'}=1,\quad\gamma^{p'},\quad\gamma^{2p'}\ldots\gamma^{(2\nu-1)p'},\]
and from this it follows immediately that
\[(1-p^{-sf})^e=\prod(1-\alpha^{p'}p^{-s}),\]
where the product sign refers to all \(\alpha\). We therefore have
\[\Omega(s)=(1-m^{-s})^{-1}\prod(1-\alpha^{p'}p^{-s})^{-1},\]
and as long as \(s>1\), this product, in which \(\alpha\) and \(p\) must run through all their values, has a value independent of the order of the factors. If \(L(\alpha)\) denotes the product of all the factors corresponding to all values of \(p\) but to one particular value \(\alpha\), it follows that
\[\Omega(s)=(1-m^{-s})^{-1}\prod L(\alpha),\tag{47}\]
\NFolio{V94}{625}where the product sign refers to all \(\alpha\), and in this expression we have, by earlier theorems (§§ 132, 133),
\[L(\alpha)=\prod(1-\alpha^{p'}p^{-s})^{-1}=\sum\alpha^{z'}z^{-s},\tag{48}\]
where \(z\) runs through all natural numbers not divisible by \(m\), and \(z'\) again denotes the index of \(z\).

Now as the variable \(s\) decreases toward the limit 1, the function \(L(1)\) increases beyond all bounds, in such a way that
\[\lim(s-1)(1-m^{-s})^{-1}L(1)=1\tag{49}\]
(§ 117). But if \(\alpha\) is different from 1, and hence a root of the equation
\[\frac{\alpha^{2\nu}-1}{\alpha-1}=1+\alpha+\alpha^2+\cdots+\alpha^{2\nu-1}=0,\tag{50}\]
then, as we saw earlier (§ 134), the function \(L(\alpha)\) approaches a finite limit. For when the terms of series (48) are arranged in order of increasing \(z\), the sum of any \(2\nu\) consecutive coefficients \(\alpha^{z'}\) vanishes by (50), so (by § 101) the series converges for all \emph{positive} values of \(s\) and is also a continuous function of \(s\). Thus if we put, with the terms in this order,
\[L^0(\alpha)=\sum\alpha^{z'}z^{-1},\tag{51}\]
then \(L^0(\alpha)\) is finite and is also the limit of \(L(\alpha)\). Up to this point it was easy to see how the series \(L(\alpha)\) behave at \(s=1\). But in proving the theorem on arithmetic progressions we also had to show that the limit \(L^0(\alpha)\) is always different from zero, and this caused considerable difficulties at the time. It is therefore of great interest that the same fact now appears as an immediate consequence of our investigation of the number \(h\) of ideal classes\Fn{Exactly the same holds when the common difference \(m\) of the arithmetic progression is a composite number.}. Indeed, since it was shown in general in the preceding section that
\[\lim(s-1)\Omega(s)=gh,\]
where \(g\) denotes a definite value different from zero, (47) and (49) give us in our case
\[gh=\prod L^0(\alpha),\tag{52}\]
\NFolio{V94}{626}and since \(h\) is always a positive integer, never \(=0\), none of the finite factors \(L^0(\alpha)\) can vanish either, which was to be proved.

Having pointed out this connection between our investigation and the proof of the theorem on arithmetic progressions, we will now give the values \(L^0(\alpha)\) in closed form, a step that was of no further interest for that proof. With \(x\) as a variable, put for short
\[(\alpha,x)=\sum\alpha^{r'}x^r,\tag{53}\]
where \(r\) is to run through the values \(1,2,3\ldots m-1\). Proceeding as before (§ 134 or § 103), we replace the quantities \(z^{-1}\) in (51) by definite integrals and use the equation
\[(\alpha,1)=0,\tag{54}\]
which agrees with (50). This gives first
\[L^0(\alpha)=\int_0^1\frac{(\alpha,x)}{1-x^m}\frac{dx}{x}.\tag{55}\]
Now since
\[x^m-1=(x-1)\prod(x-\theta_s),\]
where \(s\) runs through a complete system of residues modulo \(2\nu\), we get, using (54) and decomposing into partial fractions,
\[\frac{(\alpha,x)}{x(1-x^m)}=-\frac{1}{m}\sum\frac{(\alpha,\theta_s)}{x-\theta_s}.\]
Here all the numerators can be reduced to \((\alpha,\theta)\). For since \(\theta_s^r=\theta_{s+r'}\), it follows that
\[(\alpha,\theta_s)=\sum\alpha^{r'}\theta_{s+r'},\]
where \(r'\) is to run through an arbitrary system of residues modulo \(2\nu\); we can therefore replace \(r'\) by \(r'-s\) and so get the relation well known in the theory of cyclotomy:
\[(\alpha,\theta_s)=\alpha^{-s}\sum\alpha^{r'}\theta_{r'}=\alpha^{-s}(\alpha,\theta).\tag{56}\]
Thus
\[\frac{(\alpha,x)}{x(1-x^m)}=-\frac{(\alpha,\theta)}{m}\sum\frac{\alpha^{-s}}{x-\theta_s},\]
and equation (55) becomes \NFolio{V94}{627}\[L^0(\alpha)=-\frac{(\alpha,\theta)}{m}\sum\alpha^{-s}\int_0^1\frac{dx}{x-\theta_s}.\]
Moreover,
\[\int_0^1\frac{dx}{x-\theta_s}=\log\left(\frac{1-\theta_s}{-\theta_s}\right)=\log(1-\theta_s^{-1})=\log\mu_{s+\nu},\]
and this logarithm is \emph{completely determined} (by § 103, p. 262) by requiring its imaginary component to lie between the bounds \(\pm 1/2\pi i\). If we therefore put for short
\[\psi(\alpha)=-\sum\alpha^{-s}\log\mu_{s+\nu},\tag{57}\]
where \(s\) runs through a complete system of residues modulo \(2\nu\), we get the result
\[L^0(\alpha)=\frac{1}{m}(\alpha,\theta)\psi(\alpha).\tag{58}\]

To form the product of the quantities \(L^0(\alpha)\) for all roots \(\alpha\) of equation (50), as equation (52) requires, we begin with the factor \((\alpha,\theta)\) and use the lemma
\[(\alpha,\theta)(\alpha^{-1},\theta)=m\alpha^\nu=\pm m.\tag{59}\]
This follows easily from (56) if we multiply by \(\theta_s\), let \(s\) run through a system of residues modulo \(2\nu\), and take the sum. In this way we first get
\[(\alpha,\theta)(\alpha^{-1},\theta)=\sum(\alpha,\theta_s)\theta_s=\sum\alpha^u\theta_{s+u}\theta_s=\sum\alpha^u(\theta\theta_u)_s,\]
where \(u\) also runs through such a system of residues. Now if \(u\) is congruent to \(\nu\), then \(\theta\theta_u=1\); otherwise this product is conjugate to \(\theta\). Consequently the sum \(\sum(\theta\theta_u)_s\) taken over \(s\) is \(=2\nu=m-1\) in the first case and \(=\sum\theta_s=-1\) in all the other cases, and by (50) the theorem (59) we set out to prove follows at once. For \(\alpha=-1\) we get
\[(-1,\theta)^2=m(-1)^\nu,\]
and hence
\[(-1,\theta)=\sum(-1)^{r'}\theta^r=\sum\left(\frac{r}{m}\right)\theta^r=i^{\nu^2}\sqrt{m},\tag{60}\]
where (by § 115) the square root is \emph{positive} if, as we will stipulate from now on,
\[\theta=e^{\frac{2\pi i}{m}}\tag{61}\]
\NFolio{V94}{628}is taken. Since the roots \(\alpha\) of equation (50) consist of the number \(-1\) and \((\nu-1)\) pairs of the form \(\alpha\), \(\alpha^{-1}\), we get from (59) and (60), taking due account of the factors \(\alpha^\nu\), the result
\[\prod(\alpha,\theta)=i^\nu m^{\nu-1}\sqrt{m}.\tag{62}\]

We now turn to a closer look at the other factor \(\psi(\alpha)\) appearing in (58), whose character is essentially different according as \(\alpha^\nu=+1\) or \(=-1\). We deal first with the case
\[\alpha^\nu=-1.\tag{63}\]
Replacing the summation letter \(s\) in (57) by \(s-\nu\) and taking the mean of the resulting expression and the original one, we get
\[\psi(\alpha)=\frac{1}{2}\sum\alpha^{-s}\log\left(\frac{\mu_s}{\mu_{s+\nu}}\right),\]
where, by the remark above, the logarithms are to be taken so that their imaginary components lie between the bounds \(\pm\pi i\). If we now set \(s=r'\) again and require \(r\) to satisfy the condition \(0<r<m\), then
\[\frac{\mu_s}{\mu_{s+\nu}}=\frac{1-\theta^r}{1-\theta^{-r}}=-\theta^r=e^{\pi i\left(\frac{2r}{m}-1\right)},\]
and hence
\[\log\left(\frac{\mu_s}{\mu_{s+\nu}}\right)=\pi i\left(\frac{2r}{m}-1\right).\]
If we therefore put for short
\[\varphi(\alpha)=-\sum r\alpha^{-r'},\tag{64}\]
where \(r\) is to run through the values \(1,2,3\ldots(m-1)\), then by (50) we get the result
\[\psi(\alpha)=-\frac{\pi i}{m}\varphi(\alpha).\tag{65}\]

Obviously \(\varphi(\alpha)\) is an algebraic integer. If the product sign \(\prod'\) is taken over all roots \(\alpha\) of equation (63), then \(\prod'\varphi(\alpha)\), as a symmetric function of these roots\Fn{Even if we do not wish to appeal to this, it is still clear that the product in question is rational, since it can be viewed as a norm or as a product of several norms in the fields corresponding to the roots of equation (63).}, \NFolio{V94}{629}is a \emph{rational} integer, and we will show that it is positive and, moreover, divisible by \((2m)^{\nu-1}\). The first point is clear at once when \(\nu\) is even, since in this case the roots of equation (63) consist of imaginary pairs of the form \(\alpha\), \(\alpha^{-1}\). If \(\nu\) is odd, so that \(m\equiv 3\Mod{4}\), then in addition to such pairs the real root \(\alpha=-1\) occurs, and with it the real factor
\[\varphi(-1)=-\sum r(-1)^{-r'}=-\sum\left(\frac{r}{m}\right)r,\]
which, however, has a positive value by an earlier investigation (§ 104, p. 264). To prove the second assertion as well, we form the product
\[c\varphi(\alpha)=-\alpha\sum(cr)\alpha^{-(cr)'},\]
where \(c\) again denotes the base of our system of indices. Reducing the products \(cr\) to their least positive residues modulo \(m\) gives the same complex as that of the numbers \(r\), so obviously \((c-\alpha)\varphi(\alpha)\) is divisible by \(m\), and hence
\[\prod'(c-\alpha).\prod'\varphi(\alpha)\equiv 0\Mod{m^\nu}.\]
The first factor here is
\[\prod'(c-\alpha)=c^\nu+1\equiv 0\Mod{m};\]
but if we choose \(c\) to be a primitive root of \(m^2\) as well (§ 128), then \(c^{2\nu}-1\), and consequently \(c^\nu+1\), is not divisible by \(m^2\), and it follows that \(\prod'\varphi(\alpha)\) is divisible by \(m^{\nu-1}\)\Fn{Of course this result is entirely independent of the special assumption about \(c\) made in the proof.}. Divisibility by \(2^{\nu-1}\) follows in much the same way. For if \(u\) runs through those \(\nu\) values \(r\) whose indices are \(u'\equiv 0,-1,-2\cdots-(\nu-1)\Mod{2\nu}\), then the number \((m-u)\), whose index is \(\equiv u'+\nu\Mod{2\nu}\), runs through the remaining values \(r\), and we get
\[\varphi(\alpha)=-\sum(2u-m)\alpha^{-u'}.\]
But since
\[\sum\alpha^{-u'}=1+\alpha+\cdots+\alpha^{\nu-1}=\frac{1-\alpha^\nu}{1-\alpha}=\frac{2}{1-\alpha},\]
and hence
\[\varphi(\alpha)=\frac{2m}{1-\alpha}-2\sum u\alpha^{-u'},\]
\NFolio{V94}{630}it follows that \((1-\alpha)\varphi(\alpha)\) is divisible by 2, and from this we see that \(\prod'\varphi(\alpha)\) is divisible by \(2^{\nu-1}\), since \(\prod'(1-\alpha)=1^\nu+1=2\). With our assertions above now proved, we can put
\[\prod'\varphi(\alpha)=(2m)^{\nu-1}a,\tag{66}\]
where \(a\) denotes a \emph{natural number}\Fn{Kummer denotes this number by \(P'(m)\).}, and at the same time we get
\[\prod'\psi(\alpha)=\frac{(-2\pi i)^\nu a}{2m}.\tag{67}\]

We must now examine the expression \(\psi(\alpha)\) in the second case, in which \(\alpha^\nu=+1\) or, rather,
\[\frac{\alpha^\nu-1}{\alpha-1}=1+\alpha+\alpha^2+\cdots+\alpha^{\nu-1}=0\tag{68}\]
(when \(m=3\), \(\nu=1\), there is no such number \(\alpha\) and hence no such factor \(\psi(\alpha)\)). If we let \(u\) run through a complete system of residues modulo \(\nu\), these numbers \(u\) together with the numbers \(u+\nu\) form a complete system of numbers incongruent modulo \(2\nu\), so in our case definition (57) gives
\[\psi(\alpha)=-\sum\alpha^{-u}\log(\mu_u\mu_{u+\nu}),\tag{69}\]
where the imaginary components of the logarithms again lie between the bounds \(\pm\pi i\). But since the products \(\mu_u\mu_{u+\nu}\) are positive, it follows that the logarithms are \emph{real}. If the product sign \(\prod''\) now refers to all the roots \(\alpha\) of equation (68), we see first that \(\prod''\psi(\alpha)\) is \emph{positive}. This is clear at once when \(\nu\) is odd, for in this case the roots in question consist of imaginary pairs of the form \(\alpha\), \(\alpha^{-1}\). If \(\nu\) is even, so that \(m\equiv 1\Mod{4}\), then besides such pairs the real root \(\alpha=-1\) occurs, and with it the real factor
\[\psi(-1)=-\sum(-1)^{-s}\log\mu_{s+\nu}=-\sum\left(\frac{r}{m}\right)\log(1-\theta^{-r}),\]
which, however, has a positive value by an earlier investigation (§ 104, p. 267). If we now put, as we please,
\[\tau=\frac{\mu_1}{\mu}\text{ or }=\frac{(\mu\theta^\nu)_1}{\mu\theta^\nu},\tag{70}\]
\NFolio{V94}{631}the latter value satisfying the condition \(\tau_\nu=\tau\) and thus being \emph{real}, then \(\tau\) is a \emph{unit} in \(\Omega\), since \(\mu\) and \(\mu_1\) are associated, and we will prove that the positive product is
\[\prod''\psi(\alpha)=T',\tag{71}\]
where \(T'\) denotes the \emph{regulator} of the system \(T\) consisting of the \(\nu-1\) conjugate units
\[\tau_0,\tau_1\ldots\tau_{\nu-2}\tag{72}\]
(p. 597).

For this purpose, following the notation introduced in \Go{en-V94-s183}{§ 183} (p. 596), we write the real logarithm as
\[\log(\omega_u\omega_{u+\nu})=l_u(\omega),\tag{73}\]
where \(u\) can also be replaced by any number congruent to it modulo \(\nu\). Then in general
\[l_u(\omega_v)=l_{u+v}(\omega),\]
and if we put for short
\[l_u(\mu)=\lambda_u,\]
(70) gives
\[l_u(\tau_v)=l_{u+v}\left(\frac{\mu_1}{\mu}\right)=\lambda_{u+v+1}-\lambda_{u+v}.\]
If we now multiply the product of the \(\nu-1\) factors
\[\psi(\alpha)=-\sum\lambda_u\alpha^{-u}\]
by the nonzero factor
\[\psi(1)=-(\lambda_0+\lambda_1+\cdots+\lambda_{\nu-1})=-\log N(\mu)=-\log m,\]
then by a very well-known theorem\Fn{Cf. \emph{Baltzer: Theorie und Anwendung der Determinanten}, § 11, 2. (fourth edition, 1875).} in the theory of determinants the product is
\[\begin{aligned}\psi(1)\prod''\psi(\alpha)&=(-1)^\nu\begin{vmatrix}\lambda_0,&\lambda_1&\ldots&\lambda_{\nu-2},&\lambda_{\nu-1}\\ \lambda_{\nu-1},&\lambda_0&\ldots&\lambda_{\nu-3},&\lambda_{\nu-2}\\ \hdotsfor{5}\\ \lambda_2,&\lambda_3&\ldots&\lambda_0,&\lambda_1\\ \lambda_1,&\lambda_2&\ldots&\lambda_{\nu-1},&\lambda_0\end{vmatrix}\\ &=\begin{vmatrix}\lambda_1-\lambda_0,&\lambda_2-\lambda_1&\ldots&\lambda_{\nu-1}-\lambda_{\nu-2},&-\lambda_{\nu-1}\\ \lambda_0-\lambda_{\nu-1},&\lambda_1-\lambda_0&\ldots&\lambda_{\nu-2}-\lambda_{\nu-3},&-\lambda_{\nu-2}\\ \hdotsfor{5}\\ \lambda_3-\lambda_2,&\lambda_4-\lambda_3&\ldots&\lambda_1-\lambda_0,&-\lambda_1\\ \lambda_2-\lambda_1,&\lambda_3-\lambda_2&\ldots&\lambda_0-\lambda_{\nu-1},&-\lambda_0\end{vmatrix}\end{aligned}\]
\NFolio{V94}{632}\[=\begin{vmatrix}l_0(\tau_0),&l_0(\tau_1)&\ldots&l_0(\tau_{\nu-2}),&-\lambda_{\nu-1}\\ l_{\nu-1}(\tau_0),&l_{\nu-1}(\tau_1)&\ldots&l_{\nu-1}(\tau_{\nu-2}),&-\lambda_{\nu-2}\\ \hdotsfor{5}\\ l_2(\tau_0),&l_2(\tau_1)&\ldots&l_2(\tau_{\nu-2}),&-\lambda_1\\ l_1(\tau_0),&l_1(\tau_1)&\ldots&l_1(\tau_{\nu-2}),&-\lambda_0\end{vmatrix};\]
and since this determinant is equal to \(\psi(1)T'\) (by \Go{en-V94-s183}{§ 183}, p. 597), the equation (71) to be proved follows.

If \(S\) again denotes a system of \(\nu-1\) \emph{fundamental units}, and \(\sigma\) the units in the corresponding group \((S)\), then each of the units \(\tau_0\), \(\tau_1\ldots\tau_{\nu-2}\) can be written in the form \(\varrho\sigma\), where \(\varrho\) denotes one of the \(r\) reduced units and is a root of the equation \(\varrho^r=1\). We can therefore set the positive quantity
\[T'=bS',\tag{74}\]
where \(S'\) denotes the positive regulator of the system \(S\) and \(b\) a \emph{natural number}\Fn{To determine this number by (74), we need to know a fundamental system \(S\), which until now, even in the simplest cases, can be found only by extremely laborious calculations.} (\Go{en-V94-s183}{§ 183}, 8). The \(r\) reduced units \(\varrho\) certainly include the \(2m\) units
\[\pm 1,\pm\theta,\pm\theta^2\ldots\pm\theta^{m-1},\]
because their \emph{exponents} with respect to \(S\) all vanish; and since \((-\theta)^r=1\) must hold, \(r\) is in any case divisible by \(2m\). We will now show that \(r=2m\), so that no root of unity \(\varrho\) in \(\Omega\) exists besides those listed. This is really an immediate consequence of the general laws governing the algebraic relationships among fields, but we will not appeal to them here. The same end is easily reached if, in accordance with (7), we express the integer as \(\varrho=F(\theta)\), from which \(\varrho^{-1}=F(\theta^{-1})\) follows, and then examine the equation \(F(\theta)F(\theta^{-1})=1\) more closely after carrying out the multiplication. Here, however, we prefer the following route, which relies on the theory of ideals. Let \(p\) be any prime number dividing \(r\), and \(pq\) the highest power of \(p\) dividing \(r\). Then among the roots \(\varrho\) of the equation \(\varrho^r=1\) we also find the primitive roots \(\varrho\) of the equation \(\varrho^{pq}=1\). If we denote a particular one of them by \(\varrho\), they are all of the form \(\varrho^s\), where \(s\) runs through all numbers \NFolio{V94}{633}not divisible by \(p\) that are incongruent modulo \(pq\), and if \(t\) denotes a variable, then (by § 139)
\[\frac{t^{pq}-1}{t^q-1}=\prod(t-\varrho^s).\]
Setting \(t=1\) gives, as at the beginning of this section,
\[p=\delta(1-\varrho)^{(p-1)q},\]
where \(\delta\) denotes a unit. Thus if \(\mathfrak{p}\) is a prime ideal dividing \(p\), then \(\mathfrak{p}\) also divides \(1-\varrho\), and consequently \(p\) is divisible by \(\mathfrak{p}^{(p-1)q}\). Now if \(p\) is different from \(m\), then, as we saw above, \(p\) is not divisible by the square of any prime ideal, and consequently we must have \((p-1)q=1\), so \(p=2\), \(q=1\). Thus \(r\) is not divisible by any odd prime number other than \(m\), nor is it divisible by 4; and similarly in the case \(p=m\) we find that \(q=1\), so that \(r\) cannot be divisible by \(m^2\), since \(\mathfrak{o}m\) is the \((m-1)\)th power of a prime ideal. Now since \(r\), as noted above, is divisible by \(2m\), it follows at once that
\[r=2m,\tag{75}\]
as claimed. So if \(E\) keeps the meaning it had in the two preceding sections, then
\[S'=2mE,\tag{76}\]
and consequently\Fn{Obviously \(2mb\) is the number of reduced units with respect to the system \(T\).}
\[\prod''\psi(\alpha)=2mbE.\tag{77}\]

Combining the results in (58), (62), (67), and (77), we now readily find the value of the product taken over all the roots \(\alpha\) of equation (50):
\[\prod L^0(\alpha)=\frac{1}{m^{2\nu-1}}\prod(\alpha,\theta)\prod'\psi(\alpha)\prod''\psi(\alpha).\]
With (9), equation (52) thus takes the following form:
\[gh=\frac{(2\pi)^\nu Eab}{m^{\nu-1}\sqrt{m}}=\frac{(2\pi)^\nu Eab}{\sqrt{(D)}}.\tag{78}\]
Moreover, since (by \Go{en-V94-s184}{§ 184}, II)
\[g=\frac{(2\pi)^\nu E}{\sqrt{(D)}},\tag{79}\]
\NFolio{V94}{634}we get the final result found by Kummer:
\[h=ab,\tag{80}\]
where \(a\), \(b\) denote natural numbers defined by equations (66) and (74).

\Head{\SecMark{V94-s186}{§ 186}§. 186.}
As the second and last example to which we will apply our general ideal theory, we choose that of \emph{quadratic fields}, because it is most closely connected with the main subject of this work, the theory of binary quadratic forms. We already determined (\Go{en-V94-s175}{§ 175}) the fundamental number \(D\) of such a field \(\Omega\) and showed that if we set
\[\theta=\frac{D+\sqrt{D}}{2},\quad\mathfrak{o}=[1,\theta],\tag{1}\]
then \(\mathfrak{o}\) is the system of all the integers in \(\Omega\). To find all the prime ideals of this field, we recall again that to each such ideal \(\mathfrak{p}\) there belongs a definite natural prime number \(p\) divisible by \(\mathfrak{p}\), the least of all natural numbers divisible by \(\mathfrak{p}\). It follows immediately that the \(p\) numbers \(0,1,2\ldots(p-1)\) are in any case incongruent modulo \(\mathfrak{p}\). Moreover, since \(N(\mathfrak{p})\) is a divisor of \(p^2=N(p)\) and hence either \(=p\) or \(=p^2\), \(\mathfrak{p}\) is an ideal of the first or second degree. It is clear that in the first case \(\mathfrak{o}p=\mathfrak{p}\mathfrak{p}'\) and so it is a product of two prime ideals of the first degree; but in the second case \(\mathfrak{o}p=\mathfrak{p}\) is a prime ideal of the second degree, and so \(p\) retains the character of a prime number in the field \(\Omega\) as well. We will now prove that the first or the second case occurs according as \(D\) is a \emph{quadratic residue or non-residue modulo} \(4p\).

Indeed, suppose the first case \(\mathfrak{o}p=\mathfrak{p}\mathfrak{p}'\) occurs. Since \((\mathfrak{o},\mathfrak{p})=N(\mathfrak{p})=p\), the numbers \(0,1,2\ldots(p-1)\) form a complete system of residues modulo \(\mathfrak{p}\), and consequently there is a \emph{rational} number \(t\) satisfying the condition
\[t\equiv\theta\Mod{\mathfrak{p}}.\tag{2}\]
So if, denoting (as in \Go{en-V94-s175}{§ 175}) the conjugate of a number \(\omega\) by \(\omega'\), we put \NFolio{V94}{635}\[\pi=\theta-t=\frac{r+\sqrt{D}}{2},\quad\pi'=\theta'-t=\frac{r-\sqrt{D}}{2},\tag{3}\]
\[N(\pi)=\pi\pi'=\frac{r^2-D}{4},\tag{4}\]
where
\[r=D-2t\tag{5}\]
also denotes a rational integer, then \(\pi\) is divisible by \(\mathfrak{p}\), hence \(N(\pi)\) is divisible by \(N(\mathfrak{p})\), and so by \(p\). It follows that
\[r^2\equiv D\Mod{4p},\tag{6}\]
so \(D\) is a quadratic residue modulo \(4p\). Conversely, if the preceding congruence is satisfied by a rational integer \(r\), then \(r\equiv D\Mod{2}\), and therefore the numbers \(\pi\), \(\pi'\) formed above from \(r\) or \(t\) are \emph{integers} whose product is divisible by \(p\). But by (1) neither of the two factors \(\pi\), \(\pi'\) is divisible by \(p\), so \(\mathfrak{o}p\) cannot be a prime ideal. It follows that \(\mathfrak{o}p\) is certainly a product of two prime ideals of the first degree, and with that our theorem is fully proved.

We can add that if we keep the preceding notation for the case \(\mathfrak{o}p=\mathfrak{p}\mathfrak{p}'\), the number \(\pi'\) is always divisible by \(\mathfrak{p}'\). For since \(\pi\) is divisible by \(\mathfrak{p}\) but not by \(p\), we can write \(\mathfrak{o}\pi=\mathfrak{p}\mathfrak{q}\), where the ideal \(\mathfrak{q}\) is not divisible by \(\mathfrak{p}'\). Since, moreover, \(\pi\pi'\) is divisible by \(p\), and hence \(\mathfrak{p}\mathfrak{q}\pi'\) by \(\mathfrak{p}\mathfrak{p}'\) and therefore \(\mathfrak{q}\pi'\) by \(\mathfrak{p}'\), \(\pi'\) must be divisible by the prime ideal \(\mathfrak{p}'\), as claimed\Fn{It is also easy to find that \(\mathfrak{p}=[p,\pi]\), \(\mathfrak{p}'=[p,\pi']\), and we recommend that the reader verify the equation \(\mathfrak{p}\mathfrak{p}'=\mathfrak{o}p\) by actually carrying out the multiplication. What matters here is to reduce the four-term module \([p^2,\penalty300 p\pi,\penalty300 p\pi',\penalty300 \pi\pi']\) to a two-term one by \Go{en-V94-s172}{§ 172} (cf. \Go{en-V94-s187}{§ 187}).}.

It is now important to ask under what condition the factors \(\mathfrak{p}\), \(\mathfrak{p}'\) that occur in this case are identical, so that \(\mathfrak{o}p=\mathfrak{p}^2\). Since under this assumption both numbers \(\pi\), \(\pi'\) are divisible by \(\mathfrak{p}\), so is the number \(r=\pi+\pi'\), and since \(r\) is \emph{rational}, it must also be divisible by \(p\). By (6) it follows \emph{that \(p\) divides \(D\).} Conversely, if \(p\) is a prime number dividing the fundamental number \(D\), it follows first that \(D\) is also a quadratic residue modulo \(4p\). For if \(p=2\), then \NFolio{V94}{636}\(D\) is divisible by 4 (by \Go{en-V94-s175}{§ 175}), and hence congruence (6) is satisfied by \(r=0\) or by \(r=2\). But if \(p\) is odd, it is satisfied by \(r=0\) or \(r=p\), according as \(D\equiv 0\) or \(\equiv 1\Mod{4}\). Thus \(\mathfrak{o}p\) is a product of two prime ideals \(\mathfrak{p}\), \(\mathfrak{p}'\) of the first degree. If we keep the notation above and recall that \(r\) is in any case divisible by \(p\), it follows that \(\pi=r-\pi'\), which is divisible by \(\mathfrak{p}\), is also divisible by \(\mathfrak{p}'\). Now if \(\mathfrak{p}'\) were different from \(\mathfrak{p}\), then \(\pi\) would have to be divisible by \(\mathfrak{p}\mathfrak{p}'\) and so also by \(p\), which is not the case. Hence \(\mathfrak{p}'=\mathfrak{p}\), and consequently \(\mathfrak{o}p=\mathfrak{p}^2\). We can therefore state the result of our investigation so far as follows:

\emph{Let \(p\) be a natural prime number. Then \(\mathfrak{o}p\) is the square of a prime ideal of the first degree if and only if \(p\) divides the fundamental number \(D\); but if \(D\) is not divisible by \(p\), then \(\mathfrak{o}p\) is a product of two distinct prime ideals of the first degree, or \(\mathfrak{o}p\) is itself a prime ideal of the second degree, according as \(D\) is a quadratic residue or non-residue modulo \(4p\)}\Fn{We add the following remark. If the prime ideals of a normal field are known, then, as will shortly be shown elsewhere, the same holds for every divisor of this field. Now, as we already said in the closing remark to \Go{en-V94-s175}{§ 175}, our quadratic field \(\Omega\) is a divisor of the normal field arising from a primitive \(D\)th root of unity. Since the ideals of this cyclotomic field are known by the theorems given in \Go{en-V94-s185}{§ 185} (p. 618), this also determines the ideals of the quadratic field \(\Omega\), but in a form different from the one above: the decomposition of \(\mathfrak{o}p\) into prime ideals follows directly from the number class to which the number \(p\) belongs modulo \(D\). Comparing the two forms gives yet another proof of the law of reciprocity.}.

The number \(p=2\) gives the first, second, or third case according as \(D\equiv 0\Mod{4}\), \(\equiv 1\Mod{8}\), or \(\equiv 5\Mod{8}\), and this explains the peculiar behavior of the number 2 in the theory of quadratic residues (§ 36). If \(p\) is odd, then, since \(D^2\equiv D\Mod{4}\) always holds, condition (6) amounts to \(D\) being a quadratic residue modulo \(p\), and consequently the first, second, or third case occurs according as
\[\left(\frac{D}{p}\right)=0,\quad=+1,\text{ or }=-1.\]
\NFolio{V94}{637}But to bring \emph{all} the cases together, we will introduce another symbol and put
\[(D,p)=0,\quad=+1,\text{ or }=-1,\tag{7}\]
according as the prime number \(p\) gives the first, second, or third case. So for every odd prime number \(p\) we have
\[(D,p)=\left(\frac{D}{p}\right).\]
We further define
\[(D,1)=1,\tag{8}\]
and if
\[m=pp'p''\ldots\]
is a product of any number of prime numbers \(p\), \(p'\), \(p''\ldots\), we put correspondingly
\[(D,m)=(D,p)(D,p')(D,p'')\ldots,\tag{9}\]
from which the general theorem
\[(D,m'm'')=(D,m')(D,m'')\tag{10}\]
follows\Fn{A successful generalization of this symbol can be found in the paper by \emph{H. Weber: Zahlentheoretische Untersuchungen aus dem Gebiete der elliptischen Functionen} (Nachr. v. d. Göttinger Ges. d. W., January 18, 1893).}.

Keeping the notation used in the general investigation of the number \(h\) of ideal classes (\Go{en-V94-s184}{§ 184}), we put
\[\Omega(s)=\sum N(\mathfrak{a})^{-s}=\prod(1-N(\mathfrak{p})^{-s})^{-1}.\tag{11}\]
If we group the factors of the product contributed by the different prime ideals \(\mathfrak{p}\) dividing one and the same natural prime number \(p\), their contribution is
\[(1-p^{-s})^{-1},\quad(1-p^{-s})^{-2},\quad(1-p^{-2s})^{-1},\]
according as the first, second, or third of the cases above occurs. But with the symbol (7) just introduced we can bring the three expressions together in the common form of the product
\[(1-p^{-s})^{-1}(1-(D,p)p^{-s})^{-1},\]
and by (10) it follows that
\[\begin{aligned}\Omega(s)&=\prod(1-p^{-s})^{-1}\prod(1-(D,p)p^{-s})^{-1}\\ &=\sum\frac{1}{m^s}\cdot\sum\frac{(D,m)}{m^s},\end{aligned}\tag{12}\]
\NFolio{V94}{638}where \(m\) must run through all natural numbers in each of the two sums. If we multiply by the positive quantity \(s-1\) and let it become infinitely small, we get
\[gh=\lim\sum\frac{(D,m)}{m^s},\tag{13}\]
where \(g\) has its former meaning. If the terms of the series are arranged in order of increasing \(m\), the law of reciprocity (cf. § 52) shows that the sum of any \((D)\) consecutive coefficients \((D,m)\) vanishes. Thus the series converges for all positive values of \(s\), and since it is also a continuous function of \(s\) (§ 101), we get
\[gh=\sum\frac{(D,m)}{m}.\tag{14}\]

We determined the value of \(g\) in general earlier (\Go{en-V94-s184}{§ 184}), but it takes different forms depending on the sign of the fundamental number \(D\). If \(D\) is \emph{negative}, then \(\nu=1\), and \(E\) is the reciprocal of the number \(r\) of all the units in \(\Omega\), which is \(=6\) for \(D=-3\), \(=4\) for \(D=-4\), and \(=2\) in all other cases. Thus
\[g=\frac{2\pi}{r\sqrt{-D}},\]
and hence
\[h=\frac{r\sqrt{-D}}{2\pi}\sum\frac{(D,m)}{m}.\tag{15}\]

But if \(D\) is \emph{positive}, then \(\nu=2\); the number \(r\) of reduced units \(\pm 1\) is \(=2\), hence
\[E=\frac{1}{2}\log\varepsilon=\frac{1}{2}\log\left(\frac{T+U\sqrt{D}}{2}\right),\]
where \(\varepsilon\) denotes the \emph{fundamental unit}, so \(T\), \(U\) are the least natural numbers satisfying Pell's equation
\[T^2-DU^2=\pm 4.\]
Thus
\[g=\frac{2\log\varepsilon}{\sqrt{D}},\]
and consequently
\[h=\frac{\sqrt{D}}{2\log\varepsilon}\sum\frac{(D,m)}{m}.\tag{16}\]

\NFolio{V94}{639}If, however, we adopt for this case the finer division into ideal classes described on p. 578, according to which two ideals \(\mathfrak{a}\), \(\mathfrak{a}_1\) are assigned to the same class only if there is a number \(\eta\) of \emph{positive} norm satisfying the condition \(\mathfrak{a}\eta=\mathfrak{a}_1\), then the number \(h_1\) of these ideal classes is determined as follows. If \(T_1\), \(U_1\) denote the least natural numbers satisfying the condition
\[T_1^2-DU_1^2=+4,\]
then
\[\varepsilon_1=\frac{T_1+U_1\sqrt{D}}{2}\]
is the least of all the units of \emph{positive} norm that are positive and \(>1\). Now if \(N(\varepsilon)=-1\), so that \(\varepsilon_1=\varepsilon^2\), the present division into ideal classes agrees completely with the earlier one, so \(h_1=h\); but if \(N(\varepsilon)=+1\), so that \(\varepsilon_1=\varepsilon\), there is no unit at all of negative norm, and consequently \(h_1=2h\), since the number \(\sqrt{D}\), for example, has negative norm. Thus (16) gives the same formula in \emph{both} cases:
\[h_1=\frac{\sqrt{D}}{\log\varepsilon_1}\sum\frac{(D,m)}{m}.\tag{17}\]

If we compare the results (15) and (17) found in this way with those of the fifth section (§§ 97, 99), we can easily see, by attending closely to the notation used then and now, that according as the fundamental number \(D\equiv 0\) or \(\equiv 1\Mod{4}\), the number of our ideal classes agrees exactly with the number of classes of the (positive) primitive forms of the first kind for the \emph{determinant} \(1/4D\), or with that of the (positive) primitive forms of the second kind for the \emph{determinant \(D\)}. This agreement is a necessary consequence of the fact that in our case of quadratic fields, as is easy to see, any given class of properly equivalent forms of \emph{discriminant \(D\)} corresponds to just one ideal class (cf. \Go{en-V94-s182}{§ 182}, pp. 584 to 585, and the end of \Go{en-V94-s187}{§ 187}).

The division of binary quadratic forms into \emph{genera} (Supplement IV) can also easily be transferred to ideals, and both this investigation and the proof of the law of reciprocity based on counting the ambiguous classes (§§ 152 to 154) take on, in this new guise, \NFolio{V94}{640}a far simpler form, though we must leave it to the reader to work out that form. What we will add in the following section, instead, is the general theory of \emph{modules} for quadratic fields, because it includes the composition of binary quadratic forms and is of great importance for many other investigations, for example, for the theory of complex multiplication of elliptic functions\Fn{This theory was created in its essentials by Kronecker and is treated in numerous writings that are soon to be collected. Cf. the paper by \emph{Hermite: Sur la théorie des équations modulaires et la résolution de l'équation du cinquième degré} (1859), and also the works by \emph{H. Weber: Elliptische Functionen und algebraische Zahlen} (1890) and by F. Klein and \emph{R. Fricke: Vorlesungen über die Theorie der elliptischen Modulfunctionen} (1890 to 1892).}.

\Head{\SecMark{V94-s187}{§ 187}§. 187.}
Every finite module whose numbers all belong to the quadratic field \(\Omega\) can always be reduced (by \Go{en-V94-s172}{§ 172}, VI) to a basis of at most \emph{two} numbers, and in what follows, unless we expressly say otherwise, by a \emph{module} we shall always mean such a two-term module
\[\mathfrak{m}=[\alpha,\beta],\tag{1}\]
whose basis numbers \(\alpha\) and \(\beta\) really are independent of each other and consequently also form a basis of the field \(\Omega\). Now it is convenient to transform any given basis of this kind so that one of its two basis numbers is a \emph{positive rational} number \(m\). To show that this can be done, we note that, since the number 1 is in \(\Omega\), there are always two definite rational numbers \(x\) and \(y\) satisfying the condition \(x\alpha+y\beta=1\); if we write them as fractions with the same denominator and factor out the greatest common divisor of their numerators, this equation takes the form
\[m=p\alpha+q\beta,\]
where \(p\) and \(q\) are relatively prime numbers and \(m\) is a positive rational number, integral or fractional. If we now choose two rational integers \(r\) and \(s\) so that \NFolio{V94}{641}\[ps-qr=\pm 1,\]
and then set
\[m\omega=r\alpha+s\beta,\]
it is clear that the numbers \(m\) and \(m\omega\) also form an irreducible basis of \(\mathfrak{m}\), and that consequently
\[\mathfrak{m}=[m,m\omega]=m[1,\omega].\tag{2}\]
Since \(\omega\) is certainly irrational, \([m]\) is the collection of all rational numbers in \(\mathfrak{m}\), and \(m\) is completely determined as the \emph{smallest positive} one among them.

The number \(\omega\) is one root of an irreducible quadratic equation
\[a\omega^2-b\omega+c=0,\tag{3}\]
where \(a\), \(b\), and \(c\) are rational integers with no common divisor; they are completely determined by \(\omega\) if we stipulate that \(a\) is always to be \emph{positive}. If \(D\) again denotes the fundamental number of the field \(\Omega\), and we set, as in the preceding section,
\[\theta=\frac{D+\sqrt{D}}{2},\quad\mathfrak{o}=[1,\theta],\tag{4}\]
then \(a\omega\), being an integer, is of the form
\[a\omega=h+k\theta=\frac{b+k\sqrt{D}}{2}=\frac{b+\sqrt{d}}{2},\tag{5}\]
where \(h\) and \(k\) are rational integers and
\[d=b^2-4ac=\Delta(1,a\omega)=Dk^2.\tag{6}\]
Since \(\omega\) can be replaced by \(-\omega\) without changing \(\mathfrak{m}\), we shall stipulate from now on that \(k\) is always to be \emph{positive}. It is easy to see that for a given module \(\mathfrak{m}\) this determines the number \(\omega\) exactly up to replacement by \(\omega_0=\omega+z\), where \(z\) is any rational integer; but this has no effect on the numbers \(a\), \(k\), and \(d\), which are therefore completely determined, while \(b\) becomes \(b_0=2az+b\) and \(c\) becomes \(c_0=az^2+bz+c\). Since \(b_0\) thus runs through all the members of a certain rational \emph{number class} modulo \(2a\), we can, if we wish, determine \(\omega_0\) completely by requiring that \(0\leqq b_0<2a\), though this offers no substantial advantage. It is sometimes advantageous, on the other hand, to choose \(\omega_0\) so that \(c_0\) is relatively prime to \(a\); to do this, we can, \NFolio{V94}{642}if \(r\) is the product of all primes dividing both \(a\) and \(c\), and \(s\) the product of all the remaining primes dividing \(a\), choose \(z\) so that \(z\equiv 1\Mod{r}\) and at the same time \(z\equiv 0\Mod{s}\), which is always possible (by § 25).

By the \emph{order} \(\mathfrak{m}^0\) of the module \(\mathfrak{m}\), which we shall denote more briefly by \(\mathfrak{n}\), we mean, as before (\Go{en-V94-s170}{§ 170}), the collection of all numbers \(\nu\) for which \(\mathfrak{m}\nu\) is divisible by \(\mathfrak{m}\). It follows obviously from this definition that if \(\eta\) denotes any nonzero number, \(\mathfrak{n}\) is also the order of the module \(\eta\mathfrak{m}\); so if we keep the preceding notation, the numbers \(\nu\) we seek are all those for which \([\nu,\nu\omega]\) is divisible by \([1,\omega]\), and for this it is necessary and sufficient that both numbers \(\nu\) and \(\nu\omega\) be in \([1,\omega]\). First, then, we must have \(\nu=x+y\omega\), where \(x\) and \(y\) are rational integers; then \(\nu\omega=x\omega+y\omega^2\), and since \(x\omega\) is in \([1,\omega]\), the same must hold for \(y\omega^2\). But by (3),
\[y\omega^2=\frac{y(b\omega-c)}{a},\]
so both products \(by\) and \(cy\) must be divisible by \(a\); since the numbers \(a\), \(b\), and \(c\) have no common divisor, it follows that \(y\) must be divisible by \(a\), so that \(y=az\) and \(\nu=x+za\omega\), where \(z\) is also a rational integer. Conversely, since every such number \(x+za\omega\) has the required property, we get the result
\[\mathfrak{n}=[1,a\omega]=[1,k\theta]=\mathfrak{o}k+[1].\tag{7}\]

Every order \(\mathfrak{n}\) is therefore a module that contains only \emph{integers} and includes among them the number 1, and hence contains all rational integers (cf. \Go{en-V94-s173}{§ 173}, III). Conversely, it is clear that every such module \(\mathfrak{n}\) (in our case of quadratic fields) is certainly an order too, namely the order of \(\mathfrak{n}\) itself. Moreover, for the \emph{discriminant}, the \emph{index}, and the \emph{conductor} of the order \(\mathfrak{n}\) (p. 590), we easily get from (4), (6), and (7) the expressions
\[\Delta(\mathfrak{n})=d,\quad(\mathfrak{o},\mathfrak{n})=k,\quad\frac{\mathfrak{n}}{\mathfrak{o}}=\mathfrak{o}k,\tag{8}\]
and it is clear that every order \(\mathfrak{n}\) is completely determined by its index \(k\).

\NFolio{V94}{643}Obviously the module \(\mathfrak{m}\) is an \emph{ideal} if and only if it is divisible by \(\mathfrak{o}\) and \(\mathfrak{n}=\mathfrak{o}\), that is, if \(k=1\) and \(m\) is an integer divisible by \(a\). This leads us to extend the concept of \emph{norm} to arbitrary modules \(\mathfrak{m}\) as well, and here\Fn{Cf. the next two notes.} we shall take it to mean the quotient
\[N(\mathfrak{m})=\frac{(\mathfrak{n},\mathfrak{m})}{(\mathfrak{m},\mathfrak{n})},\tag{9}\]
which, if \(\mathfrak{m}\) is an ideal, does indeed reduce to the value \((\mathfrak{o},\mathfrak{m})\) given by the earlier definition (\Go{en-V94-s180}{§ 180}). Since the basis numbers of \(\mathfrak{m}\) are related to those of \(\mathfrak{n}\) by the linear equations
\[m=m.1+0.a\omega,\quad m\omega=0.1+\frac{m}{a}\cdot a\omega,\]
we get (by \Go{en-V94-s175}{§ 175}, (10)) the result
\[N(\mathfrak{m})=\begin{vmatrix}m,&0\\ 0,&\frac{m}{a}\end{vmatrix}=\frac{m^2}{a}.\tag{10}\]

In general, if \(\alpha\) is an arbitrary number of the field \(\Omega\), let \(\alpha'\) denote the conjugate number into which \(\alpha\) is carried by the nonidentical permutation of the field. Then
\[a(\omega+\omega')=b,\quad a\omega\omega'=c.\tag{11}\]
As \(\mu\) runs through all the numbers of the module \(\mathfrak{m}\), the numbers \(\mu'\) form a module \emph{conjugate} to \(\mathfrak{m}\), namely \(m[1,\omega']\), which we shall denote by \(\mathfrak{m}'\); but if we keep to the rule given above for choosing the basis numbers, we must set
\[\mathfrak{m}'=m[1,-\omega'],\tag{12}\]
and since
\[a(-\omega')^2-(-b)(-\omega')+c=0,\]
the passage from \(\mathfrak{m}\) to \(\mathfrak{m}'\) amounts simply to replacing \(b\) by \(-b\), while \(m\), \(a\), \(c\), \(k\), and \(d\) remain unchanged. Of course, \(\mathfrak{m}\) is likewise conjugate to \(\mathfrak{m}'\), and the two modules have the same order \(\mathfrak{n}=\mathfrak{n}'\) and the same norm; but they are identical only if \(b\) is divisible by \(a\), so that \(b\equiv 0\) or \(\equiv a\Mod{2a}\), and in this case \(\mathfrak{m}\) may be called an \emph{ambiguous} module (cf. § 58).

Every number \(\mu\) in the module \(\mathfrak{m}\) is of the form
\[\mu=m(x+y\omega),\tag{13}\]
\NFolio{V94}{644}where \(x\) and \(y\) are rational integers; it follows that
\[N(\mu)=\mu\mu'=m^2(x+y\omega)(x+y\omega'),\]
and carrying out the multiplication gives
\[N(\mu)=N(\mathfrak{m})(ax^2+bxy+cy^2).\tag{14}\]
To every module \(\mathfrak{m}\) there therefore \emph{corresponds}, if we keep to the rules above for choosing the basis, a \emph{primitive} binary quadratic form \((a,\frac{1}{2}b,c)\), or rather a definite family of infinitely many such parallel forms, in which \(b\) runs through all the members of a certain number class modulo the positive modulus \(2a\), and whose discriminant \(b^2-4ac\) is also the discriminant \(d\) of the order \(\mathfrak{n}\); to the conjugate module \(\mathfrak{m}'\) there corresponds the \emph{opposite} family \((a,-\frac{1}{2}b,c)\). Obviously the same family \((a,\frac{1}{2}b,c)\) corresponds to all and only the modules of the form \(\mathfrak{m}n\), where \(n\) denotes any nonzero \emph{rational} number. Moreover, since the numbers \(1\) and \(a\omega\) form a basis of the order \(\mathfrak{n}\), and since
\[a\omega\mu=m(-cy+(ax+by)\omega)\]
and
\[\begin{vmatrix}x,&y\\ -cy,&ax+by\end{vmatrix}=ax^2+bxy+cy^2,\]
this form \((a,\frac{1}{2}b,c)\) agrees exactly with the one that corresponds to the module \(\mathfrak{m}\) by the rule given on p. 590.

Turning now to the \emph{multiplication} of modules, we first recall the two general theorems proved in \Go{en-V94-s170}{§ 170} (p. 505),
\[\mathfrak{m}\mathfrak{n}=\mathfrak{m},\quad\mathfrak{n}^2=\mathfrak{n},\tag{15}\]
which also follow easily from (2) and (7) by carrying out the multiplication. Of particular importance is the product \(\mathfrak{m}\mathfrak{m}'\) of two conjugate modules; multiplying (2) and (12) first gives
\[\mathfrak{m}\mathfrak{m}'=m^2[1,\omega,\omega',\omega\omega'].\]
If we add the second basis number to the third, it follows from (11) that
\[\mathfrak{m}\mathfrak{m}'=\frac{m^2}{a}[a,a\omega,b,c],\]
and since \([a,b,c]=[1]\), we get the result\Fn{It may be useful to note here that even for fields of degree three an analogous theorem does not hold in full generality, and the same can be said of several of the theorems that follow.} \NFolio{V94}{645}\[\mathfrak{m}\mathfrak{m}'=\frac{m^2}{a}[1,a\omega]=\mathfrak{n}N(\mathfrak{m}).\tag{16}\]
Thus \(\mathfrak{m}\) is (by \Go{en-V94-s170}{§ 170}, V) a \emph{proper} module, and at the same time we get
\[\mathfrak{m}'=\mathfrak{m}^{-1}N(\mathfrak{m}).\tag{17}\]

We now consider the product of two arbitrary modules \(\mathfrak{m}\) and \(\mathfrak{m}_1\) and set
\[\mathfrak{m}\mathfrak{m}_1=\mathfrak{m}_2.\tag{18}\]
Since \(\mathfrak{m}_2\) consists of all numbers \(\mu_2\) of the form \(\sum\mu\mu_1\), the conjugate module \(\mathfrak{m}_2'\) consists of all numbers \(\mu_2'\) of the form \(\sum\mu'\mu_1'\), and consequently
\[\mathfrak{m}'\mathfrak{m}_1'=\mathfrak{m}_2'=(\mathfrak{m}\mathfrak{m}_1)'.\]
Multiplying these two equations gives, by (16),
\[\mathfrak{n}\mathfrak{n}_1N(\mathfrak{m})N(\mathfrak{m}_1)=\mathfrak{n}_2N(\mathfrak{m}_2),\]
where \(\mathfrak{n}_1\) and \(\mathfrak{n}_2\) denote the orders of \(\mathfrak{m}_1\) and \(\mathfrak{m}_2\). Now since the product \(\mathfrak{n}\mathfrak{n}_1\) contains only \emph{integers} and obviously also contains the number 1, it is again an order by what precedes. So if we look at the \emph{rational} numbers that occur on the two sides, the preceding equation first gives us the theorem\Fn{If, for fields of higher degree as well, we wish to define the norm \(N(\mathfrak{m})\) of every finite module \(\mathfrak{m}\) whose basis is also a basis of the field so that Theorem (19) holds in general and, if \(\mathfrak{m}\) is an ideal, \(N(\mathfrak{m})\) retains its former meaning \((\mathfrak{o},\mathfrak{m})\), then, since \(N(\mathfrak{o})=1\) and \(\mathfrak{o}\mathfrak{m}\) is an ideal fraction, we \emph{must} replace definition (9) above by
\[N(\mathfrak{m})=N(\mathfrak{o}\mathfrak{m})=\frac{(\mathfrak{o},\mathfrak{o}\mathfrak{m})}{(\mathfrak{o}\mathfrak{m},\mathfrak{o})}\]
(cf. the note on pp. 564–565). The following simple example shows that even for fields of degree three the two definitions do \emph{not} agree. If \(\alpha^3=2\), then \(\mathfrak{o}=[1,\alpha,\alpha^2]\) is the collection of all integers of the field \(R(\alpha)\) formed from \(\alpha\); if now \(m\) is an odd number and is \(>1\), and if \(\mathfrak{m}=[m,\alpha,\alpha^2]\), then \(\mathfrak{o}\mathfrak{m}=\mathfrak{o}\), so \((\mathfrak{o},\mathfrak{o}\mathfrak{m})=(\mathfrak{o}\mathfrak{m},\mathfrak{o})=1\). On the other hand, the order is \(\mathfrak{m}^0=[1,m\alpha,m\alpha^2]\), so \(\mathfrak{m}+\mathfrak{m}^0=\mathfrak{o}\), \((\mathfrak{m}^0,\mathfrak{m})=(\mathfrak{o},\mathfrak{m})=m\), and \((\mathfrak{m},\mathfrak{m}^0)=(\mathfrak{o},\mathfrak{m}^0)=m^2\), from which our claim is clear; the decomposable form (p. 590) corresponding to the module \(\mathfrak{m}\) is not primitive either, but has the divisor \(m\). We find further that \(\mathfrak{m}^{-1}=\mathfrak{m}\mathfrak{m}^{-1}=\mathfrak{m}^0:\mathfrak{o}=\mathfrak{o}m\), so \(\mathfrak{m}\) is an improper module (p. 506). Since also \(\mathfrak{m}^2=\mathfrak{o}\), so that \((\mathfrak{m}\mathfrak{m})^0\) is not \(=\mathfrak{m}^0\mathfrak{m}^0=\mathfrak{m}^0\) but \(=\mathfrak{o}\), Theorem (20) above does not hold in general for fields of higher degree either.}
\[N(\mathfrak{m})N(\mathfrak{m}_1)=N(\mathfrak{m}_2)=N(\mathfrak{m}\mathfrak{m}_1),\tag{19}\]
\NFolio{V94}{646}and hence also the following:
\[\mathfrak{n}\mathfrak{n}_1=\mathfrak{n}_2.\tag{20}\]
Thus the norm of a product is equal to the product of the norms of the factors, and likewise the order of a product is equal to the product of the orders of the factors (cf. \Go{en-V94-s170}{§ 170}, VIII).

Since the number 1 is in every order, the product \(\mathfrak{n}\mathfrak{n}_1\) is a common divisor of \(\mathfrak{n}\) and \(\mathfrak{n}_1\) and, as we shall now show, their \emph{greatest} common divisor. If \(k\), \(k_1\), and \(k_2\) denote the indices of the orders \(\mathfrak{n}\), \(\mathfrak{n}_1\), and \(\mathfrak{n}_2\), then \(\mathfrak{n}=[1,k\theta]\) and \(\mathfrak{n}_1=[1,k_1\theta]\), and consequently
\[\mathfrak{n}\mathfrak{n}_1=[1,k\theta,k_1\theta,kk_1\theta^2].\]
But since \(\theta^2=D\theta-D_1\), where \(D_1\) is a rational integer, the last basis number \(kk_1\theta^2\) can be left out, because it is a sum of multiples of the first two, and we get
\[\mathfrak{n}\mathfrak{n}_1=[1,k\theta,k_1\theta]=\mathfrak{n}+\mathfrak{n}_1,\tag{21}\]
as claimed. Now since by (20) the same product is also \(=[1,k_2\theta]\), it follows that the index \(k_2\) of the product is the greatest common divisor of the indices \(k\) and \(k_1\) of the factors. If further \(d\), \(d_1\), and \(d_2\) denote the discriminants of \(\mathfrak{n}\), \(\mathfrak{n}_1\), and \(\mathfrak{n}_2\), then \(d=Dk^2\), \(d_1=Dk_1^2\), and \(d_2=Dk_2^2\), and consequently the discriminant of the product is also the greatest common divisor of the discriminants of the factors.

The last theorems can also be derived as follows. We give the letters \(m_1\), \(\omega_1\), \(a_1\), \(b_1\), \(c_1\) and \(m_2\), \(\omega_2\), \(a_2\), \(b_2\), \(c_2\) the same meaning for the modules \(\mathfrak{m}_1\) and \(\mathfrak{m}_2\) that \(m\), \(\omega\), \(a\), \(b\), and \(c\) have for \(\mathfrak{m}\). Then by (20),
\[[1,a_2\omega_2]=[1,a\omega][1,a_1\omega_1]=[1,a\omega,a_1\omega_1,aa_1\omega\omega_1],\]
and so (by \Go{en-V94-s172}{§ 172}) we have four equations of the form
\[\begin{aligned}1&=1.1+0.a_2\omega_2\\ a\omega&=f.1+e.a_2\omega_2\\ a_1\omega_1&=f_1.1+e_1.a_2\omega_2\\ aa_1\omega\omega_1&=f_2.1+e_2.a_2\omega_2,\end{aligned}\tag{22}\]
where the eight coefficients on the right are rational integers such that the six determinants formed from them,
\[e,e_1,e_2,fe_1-ef_1,fe_2-ef_2,f_1e_2-e_1f_2,\]
have no common divisor. But since every common \NFolio{V94}{647}divisor of the first three also divides the others, it follows that \(e\), \(e_1\), and \(e_2\) have no common divisor. By (22) we also have
\[(f+ea_2\omega_2)(f_1+e_1a_2\omega_2)=f_2+e_2a_2\omega_2,\]
hence
\[ee_1(a_2\omega_2)^2-(e_2-ef_1-e_1f)(a_2\omega_2)+ff_1-f_2=0.\]
Comparing this with the equation
\[(a_2\omega_2)^2-b_2(a_2\omega_2)+a_2c_2=0\]
gives
\[e_2=ef_1+e_1f+ee_1b_2,\quad f_2=ff_1-ee_1a_2c_2.\tag{23}\]
From the first of these two equations it follows that every common divisor of \(e\) and \(e_1\) also divides \(e_2\); but since we have shown above that these three numbers have no common divisor, \(e\) and \(e_1\) are \emph{relatively prime numbers.} If now, in accordance with (5), we replace the quantities \(a\omega\), \(a_1\omega_1\), and \(a_2\omega_2\) in (22) by
\[\frac{b+k\sqrt{D}}{2},\quad\frac{b_1+k_1\sqrt{D}}{2},\quad\frac{b_2+k_2\sqrt{D}}{2},\]
we get
\[k=ek_2,\quad k_1=e_1k_2,\quad(\mathfrak{n}_1,\mathfrak{n})=e,\quad(\mathfrak{n},\mathfrak{n}_1)=e_1,\tag{24}\]
and hence also
\[d=d_2e^2,\quad d_1=d_2e_1^2,\tag{25}\]
and in addition
\[f=\frac{b-b_2e}{2},\quad f_1=\frac{b_1-b_2e_1}{2}.\tag{26}\]
Likewise, from the last of equations (22), or by substituting the preceding expressions in (23), we get
\[e_2=\frac{be_1+b_1e}{2},\quad f_2=\frac{bb_1+d_2ee_1-2b_2e_2}{4}.\tag{27}\]
It follows once again from (24) and (25) that \(k_2\) is the greatest common divisor of \(k\) and \(k_1\), and likewise that \(d_2\) is the greatest common divisor of \(d\) and \(d_1\).

Thus if the two modules \(\mathfrak{m}\) and \(\mathfrak{m}_1\) are given, we find the numbers \(e\), \(e_1\), \(k_2\), and \(d_2\) from (24) and (25) by requiring \(e\) and \(e_1\) to be relatively prime, and with this we have also found \(e_2\) by (27). We shall now go on to determine the module \(\mathfrak{m}_2\) completely by also deriving the numbers \(m_2\), \(a_2\), \(b_2\), and \(c_2\) from the data. Since the product \(mm_1\) is in \(\mathfrak{m}_2\) and consequently also in \([m_2]\), we can first set \NFolio{V94}{648}\[mm_1=pm_2,\quad m_2=\frac{mm_1}{p},\tag{28}\]
where \(p\) denotes a \emph{natural} number. If we now replace the norms in Theorem (19) by their expressions in (10), we get
\[aa_1=p^2a_2,\quad a_2=\frac{aa_1}{p^2},\tag{29}\]
so finding \(m_2\) and \(a_2\) comes down to finding \(p\). If, further, we replace the modules \(\mathfrak{m}\), \(\mathfrak{m}_1\), and \(\mathfrak{m}_2\) by their expressions in (2), the equation \(\mathfrak{m}_2=\mathfrak{m}\mathfrak{m}_1\) takes the form
\[[1,\omega_2]=p[1,\omega][1,\omega_1]=p[1,\omega_1,\omega,\omega\omega_1].\tag{30}\]
We can therefore set (by \Go{en-V94-s172}{§ 172})
\[\begin{aligned}p&=p.1+0.\omega_2\\ p\omega_1&=p'.1+q'.\omega_2\\ p\omega&=p''.1+q''.\omega_2\\ p\omega\omega_1&=p'''.1+q'''.\omega_2,\end{aligned}\tag{31}\]
where the eight coefficients on the right are rational integers such that the six determinants formed from them,
\[pq',pq'',pq''',p'q''-q'p'',p'q'''-q'p''',p''q'''-q''p''',\]
and thus certainly the three numbers \(q'\), \(q''\), and \(q'''\) as well, have no common divisor\Fn{Together with the equation \(q'\omega+q''\omega_1'=q'''=q'\omega'+q''\omega_1\), which is easily derived from (31), this gives a theorem of great importance for the theory of complex multiplication of elliptic functions (cf. § 7 of my paper \emph{über die Theorie der elliptischen Modul-Functionen} in Crelle's Journal, vol. 83).}. If we now substitute in (31) the expressions for \(\omega\), \(\omega_1\), and \(\omega\omega_1\) that follow from (22), we get the equations
\[\begin{aligned}p(f_1+e_1a_2\omega_2)&=a_1(p'+q'\omega_2)\\ p(f+ea_2\omega_2)&=a(p''+q''\omega_2)\\ p(f_2+e_2a_2\omega_2)&=aa_1(p'''+q'''\omega_2),\end{aligned}\]
which, since \(\omega_2\) is irrational, split into the following:
\[pe_1a_2=a_1q',\quad pea_2=aq'',\quad pe_2a_2=aa_1q'''\tag{32}\]
and
\[pf_1=a_1p',\quad pf=ap'',\quad pf_2=aa_1p'''.\tag{33}\]
Substituting the expression for \(a_2\) given in (29) into (32) gives \NFolio{V94}{649}\[ae_1=pq',\quad a_1e=pq'',\quad e_2=pq''',\tag{34}\]
and since \(q'\), \(q''\), and \(q'''\), as noted above, have no common divisor, \(p\) is obviously completely determined as the greatest (positive) common divisor of the three known numbers \(ae_1\), \(a_1e\), and \(e_2\). The same therefore holds for the three numbers \(q'\), \(q''\), and \(q'''\), and for the two numbers \(m_2\) and \(a_2\), which follow from (28) and (29). Further, if we multiply equations (33) by \(2a\), \(2a_1\), and \(2\), and replace \(aa_1\) by \(p^2a_2\), then, taking account of (34) and substituting the expressions for \(f_1\), \(f\), and \(f_2\) given in (26) and (27), we get the equations
\[\begin{gathered}\frac{ab_1}{p}-q'b_2=2a_2p',\quad\frac{a_1b}{p}-q''b_2=2a_2p'',\\ \frac{bb_1+d_2ee_1}{2p}-q'''b_2=2a_2p''',\end{gathered}\]
and thus the congruences
\[\left.\begin{aligned}q'b_2&\equiv\frac{ab_1}{p}\\ q''b_2&\equiv\frac{a_1b}{p}\\ q'''b_2&\equiv\frac{bb_1+d_2ee_1}{2p}\end{aligned}\right\}\Mod{2a_2},\tag{35}\]
which completely determine the number \(b_2\) modulo \(2a_2\), since \(q'\), \(q''\), and \(q'''\) have no common divisor (cf. § 145). From this, finally, we also get \(c_2\) by the equation
\[c_2=\frac{b_2^2-d_2}{4a_2}.\tag{36}\]

This completes the determination of the product \(\mathfrak{m}_2\) from the two factors \(\mathfrak{m}\) and \(\mathfrak{m}_1\), and we need only add the following remark. Since the \emph{existence} of the module \(\mathfrak{m}_2=\mathfrak{m}\mathfrak{m}_1\) is certain from the start, we must conclude that the numbers appearing as fractions in (26), (27), (29), (35), and (36) are in fact \emph{integers}, that the three congruences (35) really are compatible with one another, and that the numbers \(a_2\), \(b_2\), and \(c_2\) so found have no common divisor. All this could easily be proved directly as well, but we shall leave it to the reader\Fn{Cf. \emph{Arndt: Auflösung einer Aufgabe in der Composition der quadratischen Formen} (Crelle's Journal, vol. 56).}.

\NFolio{V94}{650}We now denote by \(x\), \(y\) and \(x_1\), \(y_1\) two systems of independent variables and form the bilinear functions
\[\begin{aligned}x_2&=pxx_1+p'xy_1+p''yx_1+p'''yy_1\\ y_2&=\phantom{pxx_1+{}}q'xy_1+q''yx_1+q'''yy_1.\end{aligned}\tag{37}\]
If we further set
\[\mu=m(x+y\omega),\quad\mu_1=m_1(x_1+y_1\omega_1),\quad\mu_2=m_2(x_2+y_2\omega_2),\]
it follows from (28) and (31) that \(\mu_2=\mu\mu_1\), so for rational values of the variables we also have \(N(\mu_2)=N(\mu)N(\mu_1)\). Replacing these norms by their expressions in (14) and taking account of (19), we get
\[\begin{gathered}a_2x_2^2+b_2x_2y_2+c_2y_2^2\\ =(ax^2+bxy+cy^2)(a_1x_1^2+b_1x_1y_1+c_1y_1^2).\end{gathered}\tag{38}\]
We therefore say that the form \((a_2,\frac{1}{2}b_2,c_2)\) goes over under the bilinear substitution (37) into the product of the two forms \((a,\frac{1}{2}b,c)\) and \((a_1,\frac{1}{2}b_1,c_1)\), and call the first form \emph{composed} of the other two\Fn{Cf. § 146. We get the most general kind of composition of binary quadratic forms, as Gauss presented it (\emph{D. A.} arts. 235, 236), if we take as our starting point the more general form (1) of the modules instead of their special form of representation (2). This is what I did in \Go{en-V71-s170}{§ 170} of the \emph{second} edition of this work (1871), where I had already chosen the expression \((a,1/2b,c)\) instead of \((a,b,c)\) for quadratic forms as well (cf. the note on p. 388 and a communication by Kronecker in the Sitzungsbericht der Berliner Akademie of July 30, 1885).}. Obviously, by (37), equation (38) is an identity that holds for arbitrary values of the independent variables.~---

The preceding account of the multiplication of modules also provides the basis for treating the inverse problem: to find all modules \(\mathfrak{m}\) satisfying the condition \(\mathfrak{m}\mathfrak{m}_1=\mathfrak{m}_2\), where \(\mathfrak{m}_1\) and \(\mathfrak{m}_2\) are \emph{given} modules. Here, however, we shall confine ourselves to pointing out a few main points of this extremely important investigation, and leave it to the reader to carry it further. By (20), if the problem is to be solvable, the order \(\mathfrak{n}_1\) of the module \(\mathfrak{m}_1\) must be divisible by the order \(\mathfrak{n}_2\) of the module \(\mathfrak{m}_2\); but this \emph{necessary} condition, which we shall always assume to be satisfied in what follows and which can also be expressed by \(\mathfrak{n}_1\mathfrak{n}_2=\mathfrak{n}_2\) or \(k_1=e_1k_2\), is also \emph{sufficient}, and then there are always \emph{infinitely many} modules \(\mathfrak{m}\) satisfying the condition \NFolio{V94}{651}\(\mathfrak{m}\mathfrak{m}_1=\mathfrak{m}_2\). First, by (16) or (17), multiplying by \(\mathfrak{m}_1'\) or \(\mathfrak{m}_1^{-1}\) easily gives the main theorem that there is always one and only one such module \(\mathfrak{m}\) whose order is \(=\mathfrak{n}_2\); if for brevity we again denote this given module \(\mathfrak{m}_2\mathfrak{m}_1^{-1}\) by \(\mathfrak{m}_2\), the general problem is at once reduced to the special case in which \(\mathfrak{m}_1=\mathfrak{n}_1\), and we need only solve the equation \(\mathfrak{m}\mathfrak{n}_1=\mathfrak{m}_2\). The order \(\mathfrak{n}\) of the module \(\mathfrak{m}\) must be such that \(\mathfrak{n}_2=\mathfrak{n}\mathfrak{n}_1\) is the greatest common divisor of \(\mathfrak{n}\) and \(\mathfrak{n}_1\), so that \(k=ek_2\), where \(e\) is relatively prime to \(e_1\). Once we have chosen such an order \(\mathfrak{n}\), and hence such a number \(e\), \emph{arbitrarily} for the module \(\mathfrak{m}\), it is clear that we always have \(\mathfrak{m}\mathfrak{n}_1=\mathfrak{m}\mathfrak{n}_2\), and all that remains is to find all modules \(\mathfrak{m}\) of this order \(\mathfrak{n}\) that satisfy the condition \(\mathfrak{m}\mathfrak{n}_2=\mathfrak{m}_2\). To show that \emph{at least one} such module \(\mathfrak{m}\) exists, choose the number \(\omega_2\) in \(\mathfrak{m}_2=m_2[1,\omega_2]\) so that \(c_2\) is relatively prime to \(a_2\), which, as we remarked earlier, is always possible. Then if we write the number \(e\) already chosen as \(e=pq''\), where \(q''\) denotes the greatest divisor of \(e\) relatively prime to \(a_2\), we find easily that the module \(\mathfrak{m}=m_2[p,q''\omega_2]\) satisfies the condition \(\mathfrak{m}\mathfrak{n}_2=\mathfrak{m}_2\) and that its order is \(\mathfrak{n}\). To find all the others from this one module \(\mathfrak{m}\), use the theorem already proved: if \(\mathfrak{b}\) and \(\mathfrak{c}\) are any two modules of the same order \(\mathfrak{n}\), there is always one and only one module \(\mathfrak{a}=\mathfrak{c}\mathfrak{b}^{-1}\) of the same order \(\mathfrak{n}\) that satisfies the condition \(\mathfrak{a}\mathfrak{b}=\mathfrak{c}\). This reduces the \emph{complete} solution of our equation \(\mathfrak{m}\mathfrak{n}_2=\mathfrak{m}_2\) to the special case \(\mathfrak{m}_2=\mathfrak{n}_2\), that is, to the problem of finding all modules \(\mathfrak{m}\) of order \(\mathfrak{n}\) that satisfy the condition
\[\mathfrak{m}\mathfrak{n}_2=\mathfrak{n}_2.\tag{39}\]
Now if \(\mathfrak{o}\) has its former meaning, then \(\mathfrak{o}\mathfrak{n}_2=\mathfrak{o}\) always holds, so such a module \(\mathfrak{m}\) certainly satisfies the condition
\[\mathfrak{m}\mathfrak{o}=\mathfrak{o}\tag{40}\]
as well. These modules, which obviously include \(\mathfrak{n}\) itself, are of particular importance, and for a reason we shall give in a moment we shall call every module \(\mathfrak{m}\) of order \(\mathfrak{n}\) that satisfies this last condition a \NFolio{V94}{652}\emph{root of the order} \(\mathfrak{n}\). It is convenient to determine \emph{all} these roots of \(\mathfrak{n}\) first, after which it will be no trouble to pick out those among them that also satisfy condition (39).

Since the number 1 is in \(\mathfrak{o}\), so that we always have \(\mathfrak{m}>\mathfrak{m}\mathfrak{o}\) (\Go{en-V94-s170}{§ 170}, (22)), it follows first from (40) that
\[\mathfrak{m}>\mathfrak{o},\tag{41}\]
so every root \(\mathfrak{m}\) consists entirely of integers. Furthermore, since \(\mathfrak{n}=\mathfrak{m}:\mathfrak{m}\) and, in general, \((\mathfrak{c}:\mathfrak{a}):\mathfrak{b}=\mathfrak{c}:\mathfrak{a}\mathfrak{b}\) (\Go{en-V94-s170}{§ 170}, (17)), it also follows from (8) and (40) that \(\mathfrak{o}k=\mathfrak{n}:\mathfrak{o}=(\mathfrak{m}:\mathfrak{m}):\mathfrak{o}=\mathfrak{m}:\mathfrak{m}\mathfrak{o}=\mathfrak{m}:\mathfrak{o}\), so that
\[\frac{\mathfrak{m}}{\mathfrak{o}}=\mathfrak{o}k,\tag{42}\]
and hence also (by \Go{en-V94-s170}{§ 170}, (14))
\[\mathfrak{o}k>\mathfrak{m}.\tag{43}\]
Since in addition \((\mathfrak{o},\mathfrak{o}k)=N(k)=k^2>0\), it follows from (41) and (43) that the number of roots \(\mathfrak{m}\) of the order \(\mathfrak{n}\) is \emph{finite} (\Go{en-V94-s171}{§ 171}, II); we shall denote this number by \(l\). Moreover, it follows at once from definition (40) that these \(l\) roots form a \emph{group} in the sense that the product of any two such roots is again a root of the same order \(\mathfrak{n}\), and from this, by the argument we have so often used (cf. § 149), we get for every root \(\mathfrak{m}\) of the order \(\mathfrak{n}\) the theorem
\[\mathfrak{m}^l=\mathfrak{n}.\tag{44}\]
Conversely, whenever an \emph{order} \(\mathfrak{n}=\mathfrak{m}^r\) occurs among the powers \(\mathfrak{m}\), \(\mathfrak{m}^2\), \(\mathfrak{m}^3\ldots\) of a module \(\mathfrak{m}\), then by (20) \(\mathfrak{n}\) is also the order of \(\mathfrak{m}\); since, moreover, the \(r\)th power of every number in \(\mathfrak{m}\) is also in \(\mathfrak{n}\) and is therefore an integer, \(\mathfrak{m}\) consists entirely of integers (by \Go{en-V94-s173}{§ 173}, V). Hence \(\mathfrak{m}\mathfrak{o}\) is an \emph{ideal}, and since \((\mathfrak{m}\mathfrak{o})^r=\mathfrak{n}\mathfrak{o}^r=\mathfrak{o}\), it follows that \(\mathfrak{m}\mathfrak{o}=\mathfrak{o}\) as well, so \(\mathfrak{m}\) is a root of the order \(\mathfrak{n}\), which at the same time justifies the name we have introduced.

Theorem (43), derived above from the general theory of modules (\Go{en-V94-s170}{§ 170}), can also be checked by calculation if we keep the notation introduced for \(\mathfrak{m}\) in (2), (3), and (5). If we also set \(m\omega=\alpha\), then the basis numbers of the module
\[\mathfrak{m}=[m,\alpha]\tag{45}\]
\NFolio{V94}{653}are integers by (41), and from (40), (19), and (10) we get \(N(\mathfrak{m})=1\), hence \(a=m^2\). It follows further that \(b\) is \emph{divisible by \(m\)}, and hence that \(c\) is relatively prime to \(m\); but since \(c=aN(\omega)=N(\alpha)=\alpha\alpha'\), the basis numbers \(m\) and \(\alpha\) are also \emph{relatively prime}, as follows directly from (40), namely from
\[\mathfrak{o}m+\mathfrak{o}\alpha=\mathfrak{o}.\tag{46}\]
Since by (7) we also have
\[\mathfrak{n}=[1,m\alpha],\tag{47}\]
\(m\) divides the index \(k\), and if we set
\[\alpha=t+u\theta,\tag{48}\]
then \(k=um\) and \(k\theta=-tm+m\alpha\), which does indeed give (43) and at the same time
\[(\mathfrak{o},\mathfrak{m})=(\mathfrak{m},\mathfrak{o}k)=k.\tag{49}\]
Conversely, if a natural number \(m\) is relatively prime to the irrational number \(\alpha\) (and hence also to its norm \(c\)), it is easy to see that the module (45) has the order (47), and (40) follows from (46), so \(\mathfrak{m}\) is a root of \(\mathfrak{n}\)\Fn{At the same time \(\mathfrak{m}[1,\alpha]=[1,\alpha]\), and for \(\mathfrak{m}\) to satisfy condition (39) as well, it is necessary and sufficient that the order \([1,\alpha]\) be divisible by the order \(\mathfrak{n}_2\).}.

To determine the number \(l\), it is convenient to put representation (45) in another form, which will show still more clearly the true nature of the roots \(\mathfrak{m}\) and their relations to one another. To this end, note that among the numbers in \(\mathfrak{m}\) there are also some relatively prime to \(k\); for since \(\alpha=t+u\theta\) is already relatively prime to \(m\), and consequently \(m\), \(t\), and \(u\) have no common divisor, we can choose the rational integer \(z\) so that \(t+mz\) is relatively prime to \(u\). It follows that the number \(\alpha+mz\) (which could also serve in place of \(\alpha\) as the second basis number of \(\mathfrak{m}\)) is relatively prime to \(m\) and to \(u\), and hence also to \(k=mu\). Now if we choose at will from \(\mathfrak{m}\) a number \(\varrho\) relatively prime to \(k\), then the \(k\) numbers \(\varrho\), \(2\varrho\), \(3\varrho\ldots k\varrho\) are also in \(\mathfrak{m}\), and since they are incongruent modulo \(k\), by (49) they form a \emph{system of residues} of \(\mathfrak{m}\) modulo \(\mathfrak{o}k\). Taking (43) into account, we therefore get the new representation \NFolio{V94}{654}\[\mathfrak{m}=[k,k\theta,\varrho]=\mathfrak{o}k+[\varrho].\tag{50}\]
Conversely, if \(\varrho=r+s\theta\) is any number relatively prime to \(k\), then by reducing the preceding module \(\mathfrak{m}\) to a two-term basis \(m\), \(\alpha\), we find that \(k=mu\) and that \(\alpha=t+u\theta\) is relatively prime to \(m\), from which it follows by what precedes that \(\mathfrak{m}\) is a root of the order \(\mathfrak{n}=[1,k\theta]\). Thus every root \(\mathfrak{m}\) of the order \(\mathfrak{n}\) is completely determined by any number \(\varrho\) it contains that is relatively prime to the index \(k\), so it is convenient to denote this root \(\mathfrak{m}\) by the symbol \(\mathfrak{n}_\varrho\). If \(\sigma\) is also relatively prime to \(k\), then so is \(\varrho\sigma\), and since this product is contained in the product \(\mathfrak{n}_\varrho\mathfrak{n}_\sigma\), we get
\[\mathfrak{n}_\varrho\mathfrak{n}_\sigma=\mathfrak{n}_{\varrho\sigma},\tag{51}\]
which is the simplest expression of the law of multiplication of the roots of \(\mathfrak{n}\). Furthermore, for the two numbers \(\varrho\) and \(\sigma\) to generate one and the same root \(\mathfrak{n}_\varrho=\mathfrak{n}_\sigma\), it is necessary and sufficient that \(\sigma\equiv r\varrho\) and \(\varrho\equiv s\sigma\Mod{k}\), where \(r\) and \(s\) are rational integers. But this implies \(rs\equiv 1\Mod{k}\), so \(r\) must be relatively prime to \(k\); conversely, if \(\sigma\equiv r\varrho\Mod{k}\), where \(r\) denotes a rational integer relatively prime to \(k\), then certainly \(\mathfrak{n}_\sigma=\mathfrak{n}_\varrho\). Thus (by § 18) with respect to \(k\) there are always exactly \(\varphi(k)\) distinct number classes consisting entirely of numbers \(\varrho\) that are relatively prime to \(k\) and all generate one and the same root \(\mathfrak{n}_\varrho\) of the order \(\mathfrak{n}\). So if (following \Go{en-V94-s180}{§ 180}) we denote by \(\varphi(\mathfrak{o}k)\) the number of all mutually incongruent numbers \(\varrho\) in \(\mathfrak{o}\) modulo \(k\) that are relatively prime to \(k\), we get for the number \(l\) of all distinct roots \(\mathfrak{n}_\varrho\) of the order \(\mathfrak{n}\) the expression
\[l=\frac{\varphi(\mathfrak{o}k)}{\varphi(k)}.\tag{52}\]
Now in this expression
\[\varphi(k)=k\prod\left(1-\frac{1}{p}\right),\]
where the product extends over all distinct rational primes \(p\) dividing \(k\); on the other hand, by \Go{en-V94-s180}{§ 180}, (26),
\[\varphi(\mathfrak{o}k)=k^2\prod\left(1-\frac{1}{N(\mathfrak{p})}\right),\]
\NFolio{V94}{655}where the product sign refers to all distinct prime ideals \(\mathfrak{p}\) dividing \(k\). If we arrange the factors according to the rational primes \(p\) that these prime ideals divide, and give the symbol \((D,p)\) the meaning assigned to it in the preceding section, we get
\[\varphi(\mathfrak{o}k)=k^2\prod\left(1-\frac{1}{p}\right)\left(1-\frac{(D,p)}{p}\right),\]
and consequently
\[l=k\prod\left(1-\frac{(D,p)}{p}\right).\tag{53}\]

Now that we have determined the number of all roots \(\mathfrak{m}\) of the order \(\mathfrak{n}\), we can easily find the number of those among them that satisfy condition (39) above, where \(\mathfrak{n}_2\) denotes a given order dividing \(\mathfrak{n}\); for if we multiply all \(l\) roots of the order \(\mathfrak{n}\) by \(\mathfrak{n}_2\), we get all \(l_2\) roots of \(\mathfrak{n}_2\), each equally often. Thus the number we seek is \(=l:l_2\), and by the investigation above, this is also the number of all distinct modules \(\mathfrak{m}\) of the order \(\mathfrak{n}\) that satisfy the condition originally posed, \(\mathfrak{m}\mathfrak{m}_1=\mathfrak{m}_2\).

The binary forms \((a,\penalty300 \frac{1}{2}b,\penalty300 c)=(m^2,\penalty300 \frac{1}{2}mb_0,\penalty300 c)\) that correspond by (14) to the roots \(\mathfrak{m}=[m,\alpha]\) of the order \(\mathfrak{n}\) obviously agree with those we were led to earlier (§§ 150, 151) in determining the number of classes of forms of arbitrary order. The reason for this agreement is easy to see if, following \Go{en-V94-s181}{§ 181} (p. 579), we divide modules, like ideals, into \emph{classes} and add the finer stipulation that two modules \(\mathfrak{m}\) and \(\mathfrak{m}_1\) are to be called equivalent and put in the same class only if there is a number \(\eta\) of \emph{positive} norm satisfying the condition \(\mathfrak{m}\eta=\mathfrak{m}_1\). For if we keep the notation and the rules laid down above for choosing the basis of a module \(\mathfrak{m}=m[1,\omega]\) and for forming the corresponding form \((a,\frac{1}{2}b,c)\), then to any two equivalent modules there also correspond two \emph{properly} equivalent forms (§ 56), and conversely. Both assertions follow easily from the fact that the equivalence of the modules \(\mathfrak{m}=m[1,\omega]\), \(\mathfrak{m}_1=m_1[1,\omega_1]\) consists in the existence of a number \(\eta\) of positive norm satisfying the condition \([\eta,\eta\omega]=[1,\omega_1]\), and that both this condition and the proper equivalence of the corresponding forms \((a,\frac{1}{2}b,c)\), \NFolio{V94}{656}\((a_1,\frac{1}{2}b_1,c_1)\) are equivalent to the existence of four rational integers \(p\), \(q\), \(r\), and \(s\) satisfying the equations
\[\begin{gathered}\eta=p+q\omega_1,\quad\eta\omega=r+s\omega_1,\quad\omega=\frac{r+s\omega_1}{p+q\omega_1},\\ ps-qr=+1\end{gathered}\tag{54}\]
\Fn{Cf. § 1 of my paper cited on p. 648.}. Thus the module classes and the classes of forms correspond to one another, one to one. If, as before, we denote the principal class of ideals by \(O\), each module class \(M\) generates an ideal class \(MO\). Conversely, if \(A\) is an arbitrary ideal class and \(\mathfrak{n}\) an arbitrary order, it follows from our investigation above of the inverse problem for the multiplication of modules that there is always at least one class \(M\) of order \(\mathfrak{n}\) that generates this ideal class \(A\), and it is easy to see that every ideal class \(A\) is generated by the same number of module classes \(M\) of order \(\mathfrak{n}\). So if we denote by \(h'\) the number of distinct module classes \(M\) for the order \(\mathfrak{n}\) and by \(h\) the number of ideal classes, then \(h'=rh\), where \(r\) denotes the number of classes \(M\) that satisfy the condition \(MO=O\) and are consequently represented by roots of the order \(\mathfrak{n}\). Now if \(\lambda\) denotes the number of all those among these \(l\) roots that belong to the principal class of the order \(\mathfrak{n}\) and are thus equivalent to \(\mathfrak{n}\), it is just as easy to see that each such class \(M\) is represented by \(\lambda\) distinct roots, so that \(l=r\lambda\), and hence
\[\frac{h'}{h}=\frac{l}{\lambda}=\frac{k}{\lambda}\prod\left(1-\frac{(D,p)}{p}\right)\tag{55}\]
(cf. § 151). But if \(\mathfrak{m}=[m,\alpha]\) denotes such a root of \(\mathfrak{n}\) equivalent to \(\mathfrak{n}\), then \(\mathfrak{m}=\mathfrak{n}\eta\), from which it follows that \(\eta\) is in \(\mathfrak{m}\) and is therefore an integer, and indeed a \emph{unit} (of positive norm), since it must divide the two relatively prime numbers \(m\) and \(\alpha\). Conversely, since it is clear that to every unit \(\eta\) there corresponds a module \(\mathfrak{n}\eta\) that is equivalent to \(\mathfrak{n}\) and is itself a root of \(\mathfrak{n}\), \(\lambda\) is the number of all units \(\eta\) to which \emph{distinct} modules \(\mathfrak{n}\eta\) correspond. Now since all units \(\eta\), whether their number is finite or infinite, that is, whether the fundamental number \(D\) is negative or positive, are included in the form \(\pm\varepsilon^s\), where \(\varepsilon\) denotes a certain unit and \(s\) any rational \NFolio{V94}{657}integer, it is easy to see that \(\lambda\) is the smallest positive exponent for which the power \(\varepsilon^\lambda\) is a number contained in the order \(\mathfrak{n}\). This, by (55), gives for every order \(\mathfrak{n}\) the ratio of the number of classes \(h'\) to the number \(h\) of ideal classes, and we can easily verify that the results found earlier (in §§ 97, 99, 100, 151) agree completely with the present ones\Fn{I treated the same problem for arbitrary fields in the commemorative volume cited on p. 580.}.

\UnitStart{N94}{1}{1894b. On the Theory of Ideals}{1}
\Source{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen}, mathematisch-physikalische Klasse (1894), pp.~272–277}
\NFolio{N94}{272}\ChapTitle{On the Theory of Ideals.}
\Center{By R. Dedekind in Braunschweig, nonresident member.}
\Center{Presented on September 10, 1894.}
After I had finally succeeded in 1869 and 1870, by introducing new concepts, in overcoming the last difficulties that had stood in the way of my earlier attempts to found a rigorous theory of ideals that holds without exception, I used the foundation thus gained in the next few years partly to investigate particular fields, especially cubic fields, and partly to find the general laws that govern the relations between the ideals of different fields. The latter question, which in essence comes down to considering the fields I have called Galois fields or normal fields, presented no substantial difficulties and could therefore soon be settled completely. Other work has always kept me from publishing this investigation, and I have mentioned it only occasionally, for example in \Go{en-F76-s27}{§ 27} of my paper \Sp{Sur la théorie des nombres entiers algébriques} (1877), where I stated the theorem that from the ideals of a normal field the ideals of every field it contains as a divisor can be derived by definite laws, and where I also used a very simple example to show the force of the laws I had found\Fn{Cf. also the Compte rendu of the Paris Academy for May 24, 1880, and the note on p. 618 of the fourth edition of Dirichlet's Vorlesungen über Zahlentheorie (1894).}. This prompted Mr. Frobenius, as he told me in a letter from Zurich dated June 3, 1882, to undertake an independent \NFolio{N94}{273}investigation of the subject, through which, as soon became clear, he reached almost complete agreement with me. Since he also wished to hear my results because of a subsidiary question, I wrote a short outline of them in haste and enclosed it with my reply on June 8. Although Mr. Hilbert has recently published his investigation of the same subject in these Nachrichten (July 7, 1894), I take the liberty all the same of presenting the outline just mentioned, since it carries out the decompositions of the ideals in still greater generality\Fn{The theorems about partial discriminants that Mr. Hilbert states on p. 235 --- which the following outline does not treat directly at all --- also seem to fall a little short of the generality of the results I reached in the investigation mentioned at the end of the introduction to my paper \Sp{Ueber die Discriminanten endlicher Körper} (1882); I intend to return to that investigation later. On the other hand, Mr. Hilbert's further decomposition of the group he denotes by \(g_t\) and I by \(X\) was new to me.}, and I give it now without any additions, omitting only a few inessential words.~---

\Head{\SecMark{N94-h2195}{Some Theorems from the Investigation of the Relations between Ideals in Different Fields}Some Theorems from the Investigation of the Relations between Ideals in Different Fields.}
\Head{\SecMark{N94-h2196}{I. Ideals in Normal Fields}I. \Sp{Ideals in Normal Fields}.}
\Head{\SecMark{N94-h2197}{Notation:}Notation:}
\(\Omega\) a normal field of degree \(n\).

\(\Phi\) the group of all \(n\) permutations \(\varphi\) that carry \(\Omega\) into itself. --- If \(z\) denotes any system of numbers of the field \(\Omega\), or even a single such number, I use the symbol \(z\varphi\) to denote the system that the permutation \(\varphi\) produces from \(z\)\Fn{Here I replace the notation \(z|\varphi\) used in the original by the simpler notation I introduced in \Go{en-V94-s161}{§ 161} of the fourth edition of Dirichlet's Vorlesungen über Zahlentheorie (1894).}.

\(\mathfrak{o}\) the domain of all integers \(\omega\) of the field \(\Omega\). --- When I use the letter \(\omega\) in an equation or congruence, I mean that it holds for \Sp{every} number \(\omega\) in \(\mathfrak{o}\), and thus, in a sense, holds \Sp{identically}.

\(\mathfrak{p}\) a prime ideal of the field \(\Omega\).

\(p\) the positive rational prime divisible by \(\mathfrak{p}\).

\NFolio{N94}{274}\(X\) the group of all those \(g\) permutations \(\chi\) for which (identically)
\[\omega\chi\equiv\omega\Mod{\mathfrak{p}}.\]
\Sp{Then there is} a permutation \(\psi_0\) (or rather exactly \(g\) such permutations \(\chi\psi_0\)) for which
\[\omega^p\equiv\omega\psi_0\Mod{\mathfrak{p}}.\]
This gives the following properties:
\[\psi_0^{-1}X\psi_0=X, \text{ that is, } X\psi_0=\psi_0X,\]
and the \Sp{degree} of \(\mathfrak{p}\) is the smallest positive exponent \(f\) for which
\[X\psi_0^f=X, \text{{} that is, } \psi_0^f \text{{} is contained in } X.\]
Thus
\[N(\mathfrak{p})=p^f.\]
Furthermore, the group (in Galois's notation)
\[\Psi=X+X\psi_0+X\psi_0^2+\cdots+X\psi_0^{f-1} \text{ (of order } fg\text{)}\]
is the collection of all those permutations \(\psi\) that satisfy the condition
\[\mathfrak{p}\psi=\mathfrak{p}\]
(that is, the group to which \(\mathfrak{p}\) \Sp{belongs}). Finally, if we set
\[\Phi=\Psi\varphi_1+\Psi\varphi_2+\cdots+\Psi\varphi_e, \text{ so } n=efg,\]
then to each of these \(e\) complexes \(\Psi\varphi_s\) there corresponds a prime ideal \Sp{conjugate} to \(\mathfrak{p}\),
\[\mathfrak{p}_s=\mathfrak{p}\varphi_s;\]
these \(e\) prime ideals
\[\mathfrak{p}_1, \mathfrak{p}_2\cdots\mathfrak{p}_e\]
are distinct from one another, and
\[\begin{aligned}\mathfrak{o}p&=(\mathfrak{p}_1\mathfrak{p}_2\cdots\mathfrak{p}_e)^g\\N(\mathfrak{p}_s)&=p^f \text{ (independent of } s\text{).}\end{aligned}\]
If \(\mathfrak{p}\) is replaced by \(\mathfrak{p}_s\), then \(X\), \(\psi_0\), and \(\Psi\) are to be replaced by \(X_s=\varphi_s^{-1}X\varphi_s\), \(\psi_{s,0}=\varphi_s^{-1}\psi_0\varphi_s\), and \(\Psi_s=\varphi_s^{-1}\Psi\varphi_s\).~---

\Head{\SecMark{N94-h2204}{II. Ideals in the Divisors of a Normal Field }II. \Sp{Ideals in the Divisors of a Normal Field} \(\Omega\).}
\noindent Once the constitution of all prime ideals \(\mathfrak{p}\) of the normal field \(\Omega\) (discussed in I) is known, then for every field \(\Omega'\) contained in \(\Omega\) as a \NFolio{N94}{275}divisor, we can use group decompositions alone (and thus proceed, in a sense, from purely \Sp{algebraic} principles) to find out everything about the prime ideals \(\mathfrak{p}'\) in \(\Omega'\). We keep the notation of I. The following is known:

\(\Omega'\) \Sp{belongs} to a group of permutations \(\Phi'\) consisting of all the \(m\) permutations \(\varphi'\) (contained in \(\Phi\)) that leave \Sp{every} number in \(\Omega'\) \Sp{unchanged}; then
\[n=mn',\]
and \(n'\) is the degree of \(\Omega'\) (conversely, if \(\Phi'\) is a group contained in \(\Phi\), there is always one and only one corresponding field \(\Omega'\)). We therefore reach our goal simply by comparing \(\Phi'\) with the permutations and groups considered in I. For this we first need the following, which seems to be less well known, or in part not known at all.

If \(\varphi_r\) denotes a \Sp{particular} permutation, I denote by \(\Psi\varphi_r\Phi'\) the complex of all distinct permutations of the form \(\psi\varphi_r\varphi'\), where \(\psi\) runs through all permutations in \(\Psi\) and \(\varphi'\) through all those in \(\Phi'\). If \(h_r\) is the \Sp{order} of the greatest common divisor \(\Psi_r'\) of the groups \(\varphi_r^{-1}\Psi\varphi_r=\Psi_r\) and \(\Phi'\) (that is, if \(\Psi_r'\) consists of \(h_r\) permutations), then the products \(\psi\varphi_r\varphi'\) are identical in sets of \(h_r\), and so the product of the orders of the groups \(\Psi\) and \(\Phi'\) (here \(fg\) and \(m\)) is \(h_r\) times the number of permutations contained in \(\Psi\varphi_r\Phi'\). Furthermore, since two such complexes \(\Psi\varphi_r\Phi'\) and \(\Psi\varphi_s\Phi'\) are either entirely identical or have not a single permutation in common, \Sp{we can write}:
\[\Phi=\Psi\varphi_1\Phi'+\Psi\varphi_2\Phi'+\cdots+\Psi\varphi_{e'}\Phi'.\]
This, incidentally, is the basis for investigating the algebraic reciprocity between two \Sp{arbitrary} fields of finite degree, namely those belonging to the groups \(\Psi\) and \(\Phi'\) (the action of two \Sp{arbitrary} irreducible equations on one another, the decomposition of each into \(e'\) factors). At the same time,
\[\Phi=\Phi'\varphi_1^{-1}\Psi+\cdots+\Phi'\varphi_{e'}^{-1}\Psi.\]

This general decomposition of a group \(\Phi\) with respect to two \NFolio{N94}{276}groups \(\Psi\) and \(\Phi'\) contained in it gives us everything we want for \Sp{our} case, as follows.

Let \(\varphi_r\) be a particular one of the \(e'\) permutations \(\varphi_1\), \(\varphi_2\ldots\varphi_{e'}\) used in the decomposition above, let \(\mathfrak{p}_r=\mathfrak{p}\varphi_r\), let \(\mathfrak{p}_r'\) be the prime ideal in \(\Omega'\) divisible by \(\mathfrak{p}_r\), let \(g_r\) be the order of the greatest common divisor \(X_r'\) of \(X_r=\varphi_r^{-1}X\varphi_r\) and \(\Phi'\), and accordingly define \(a_r\) by \(g=a_rg_r\); \Sp{then}
\[\mathfrak{o}'p=\mathfrak{p}_1'^{a_1}\mathfrak{p}_2'^{a_2}\ldots\mathfrak{p}_{e'}'^{a_{e'}}, \text{ where }\]
\(\mathfrak{o}'\) is the system of all integers of the field \(\Omega'\).

The number \(e'\) of complexes \(\Psi\varphi_r\Phi'\) that make up \(\Phi\) is therefore also the number of all distinct prime ideals \(\mathfrak{p}_1'\), \(\mathfrak{p}_2'\ldots\mathfrak{p}_{e'}'\) of the field \(\Omega'\) that divide \(p\), and we have found the decomposition of \(p\) in this field; we now determine the norms of these prime ideals \(\mathfrak{p}'\) and their decomposition in \(\Omega\). Let \(\Psi_r'\) be, as above, the greatest common divisor of the groups \(\Psi_r=\varphi_r^{-1}\Psi\varphi_r\) and \(\Phi'\), and \(h_r\) the order of \(\Psi_r'\), so that
\[\Phi'=\Psi_r'\varphi_{r,1}'+\Psi_r'\varphi_{r,2}'+\cdots+\Psi_r'\varphi_{r,e_r}';\quad m=h_re_r,\]
and let \(\mathfrak{p}_{r,s}=\mathfrak{p}_r\varphi_{r,s}'\); \Sp{then}
\[\begin{gathered}\mathfrak{o}\mathfrak{p}_r'=(\mathfrak{p}_{r,1}\mathfrak{p}_{r,2}\cdots\mathfrak{p}_{r,e_r})^{g_r}\\e_1+e_2+\cdots+e_{e'}=e.\end{gathered}\]
This settles the \Sp{decomposition} (the last equation follows because \(e_rfg\) is the number of permutations in \(\Psi\varphi_r\Phi'\)). Finally: since \(X_r'\) is also the greatest common divisor of \(X_r\) and \(\Psi_r'\) (because \(X_r\) is a divisor of \(\Psi_r\)), \(h_r\) is divisible by \(g_r\), so that \(f_r\) is defined by \(h_r=f_rg_r\). By the rule above, the complex \(X_r\Psi_r'\) consists of \(f_rg\) permutations, all contained in \(\Psi_r\) (since \(X_r\) and \(\Psi_r'\) are divisors of \(\Psi_r\)), and since this complex \(X_r\Psi_r'\) is also a \Sp{group} (because \(X_r\psi_r=\psi_rX_r\)), \(fg\) (as the order of \(\Psi_r\)) is \Sp{divisible} by \(f_rg\) (as the order of \(X_r\Psi_r'\)), so that \(f_r'\) is defined by \(f=f_rf_r'\). \Sp{Then}
\[N'(\mathfrak{p}_r')=(\mathfrak{o}',\mathfrak{p}_r')=p^{f_r'}\]
\NFolio{N94}{277}and
\[\mathfrak{N}(\mathfrak{p}_{r,s})=\mathfrak{p}_r'^{f_r} \text{ (independent of } s\text{),},\]
where \(\mathfrak{N}\) is the symbol for the \Sp{partial norm} of numbers or ideals of the field \(\Omega\) taken \Sp{with respect to} \(\Omega'\). --- If \(\Omega\) and \(\Omega'\) are two \Sp{arbitrary} fields of finite degree, then to each ideal \(\mathfrak{a}\) of the field \(\Omega\) there corresponds a definite ideal \(\mathfrak{a}'=\mathfrak{N}(\mathfrak{a})\) of the field \(\Omega'\), the partial norm of \(\mathfrak{a}\) \Sp{to} \(\Omega'\), and \(\mathfrak{N}(\mathfrak{a}\mathfrak{b})=\mathfrak{N}(\mathfrak{a})\mathfrak{N}(\mathfrak{b})\).~---

\Head{\SecMark{N94-h2211}{III. Generalization}III. \Sp{Generalization}.}
The same theorems hold \Sp{without any appreciable change in wording} if we put an \Sp{arbitrary} field \(P\) of finite degree in place of the field \(R\) of the \Sp{rational} numbers, and take \(\Omega\) to be a field of finite degree that contains \(P\) as a divisor and moreover is a \Sp{normal field with respect to} \(P\) (that is, \(\Omega\) is carried into \Sp{itself} by all those permutations that leave \Sp{every} number in \(P\) \Sp{unchanged}). Exactly the same laws as in I hold for the decomposition of prime ideals \(p\) of the field \(P\) into prime ideals \(\mathfrak{p}\) of the field \(\Omega\). Furthermore, if all \Sp{these} decompositions are known, the laws stated in II give us both the decomposition of every prime ideal \(p\) into prime ideals \(\mathfrak{p}'\) of a field \(\Omega'\) that is a multiple of \(P\) and a divisor of \(\Omega\), and the decomposition of these prime ideals \(\mathfrak{p}'\) into prime ideals \(\mathfrak{p}\) of the field \(\Omega\). And this generalization can be carried still further.~---

June 8, 1882.

\UnitStart{N95a}{1}{1895a. The Foundation of Ideal Theory}{1}
\Source{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen}, mathematisch-physikalische Klasse (1895), pp.~106–113}
\NFolio{N95a}{106}\ChapTitle{On the Foundation of Ideal Theory.}
\Center{By R. Dedekind in Braunschweig, nonresident member.}
\Center{(Presented at the meeting of January 26, 1895.)}
I have been asked from several quarters to give my opinion of the foundation of ideal theory recently published by Mr. Hurwitz in these Nachrichten (1894, no. 4), and of its relation to the account of the same subject in the fourth edition of Dirichlet's Zahlentheorie (which I shall denote in what follows by D.). If I now say in reply that I prefer the latter, that is, my own, I believe I can express this opinion quite impartially, because as early as February 1887 I took the same path as Mr. Hurwitz, with the same success, and because it was only in November 1888 that, starting from there and with the aid of new means of proof, I reached the account I later (1893) included in Dirichlet's work. In what follows I take the liberty of describing how this came about in a little more detail, because the way one and the same basic idea takes on outwardly different forms in the process may well be of more general interest.

In \Go{en-V79-s172}{§ 172} of the third edition of the Zahlentheorie, and likewise in \Go{en-F76-s23}{§ 23} of my paper Sur la théorie des nombres entiers algébriques, I pointed out that the greatest difficulty to be overcome in founding ideal theory lay in proving the following theorem:

1. If the ideal \(\mathfrak{c}\) is divisible\Fn{I use this word, as I always have, in the sense that every number of the ideal \(\mathfrak{c}\) is also contained in \(\mathfrak{a}\); to avoid confusion I must point this out, because in his paper (II. 5) Mr. Hurwitz uses the same word for precisely the relation between \(\mathfrak{c}\) and \(\mathfrak{a}\) stated in the conclusion.} by the ideal \(\mathfrak{a}\), there is \NFolio{N95a}{107}an ideal \(\mathfrak{b}\) that satisfies the condition \(\mathfrak{a}\mathfrak{b}=\mathfrak{c}\) (cf. D. p. 553, VII).

That this theorem, which establishes the connection between divisibility and multiplication of ideals, could not be proved, in the account I gave then, until almost the end of the theory made itself felt in the most oppressive way, particularly because some of the most important theorems could be brought to their proper generality only gradually, by lifting restrictive assumptions one step at a time. Over the years I therefore returned more than once to this central point, intending to find a simple proof, starting directly from the concept of an integer, of Theorem 1 or of one of the following three theorems, which, as is easy to see, are of equal importance for founding the theory:

2. Every ideal \(\mathfrak{m}\) can be turned into a principal ideal by multiplication by an ideal \(\mathfrak{n}\) (cf. D. p. 554, IX).

3. Every nonzero finite module \(\mathfrak{m}\) consisting of integral or fractional algebraic numbers can be turned, by multiplication by a module \(\mathfrak{n}\) whose numbers are formed from those of \(\mathfrak{m}\) by rational operations, into a module \(\mathfrak{m}\mathfrak{n}\) that contains the number 1 and consists entirely of integers (cf. D. p. 528, VI).

4. From any \(m\) algebraic numbers \(\mu_r\) that do not all vanish, one can derive by rational operations \(m\) numbers \(\nu_s\) that satisfy the equation
\[\mu_1\nu_1+\mu_2\nu_2+\cdots+\mu_m\nu_m=1\]
and also the condition that all \(m^2\) products \(\mu_r\nu_s\) be integers (cf. D. p. 530, VII).

Now although these four theorems are completely equivalent in the sense that each can be derived without any difficulty from any one of the other three\Fn{To see this, one need only follow the references given after the theorems and bear in mind that every finite algebraic module \(\mathfrak{m}\) is turned into an integral module by multiplication by a suitable nonzero number, and that every nonzero integral module of a field of finite degree is turned into an ideal by multiplication by any ideal.}, it is by no means uncommon in such cases for one theorem, by virtue of its simpler formulation, to lend itself more readily to direct proof than the others. In the present example, it is obviously \NFolio{N95a}{108}Theorem 4, or Theorem 3, which differs from it only outwardly by using the concept of a module, that stands out for its simplicity beside Theorems 1 and 2, in which the more complicated concept of an ideal appears. I then soon succeeded in proving Theorem 3 at least for \Sp{two-term} modules \(\mathfrak{m}\), and thus Theorem 4 in the case \(m=2\); this proof, to which I shall return below, agrees in substance with the one I later included in Dirichlet's work (D. p. 529). But I could not at that time extend the method to modules \(\mathfrak{m}\) with three or more terms.

I received a fresh impetus to work on this subject in the spring of 1882 from Leopold Kronecker's great paper “Grundzüge einer arithmetischen Theorie der algebraischen Größen.” Studying it led me to write down a series of “motley remarks,” of which no. 20 concerns what was for me the most important section, § 14, and thus the foundation of ideal theory. Although I could not take to the “methodological aid of indeterminate coefficients” that appears here, I nevertheless tried to get to the heart of the method, in the hope of drawing something from it for my own view of the theory, since the result reached here obviously also contains Theorem 3 or 4 above. Now there seemed to me then, and there still seems to me today, to be a gap, or at least a doubtful passage, in Kronecker's proof; if, for brevity and otherwise keeping his notation, we put
\[(x+u'x'+u''x''+\cdots)G=F\tag{1}\]
and
\[(x+v'x'+v''x''+\cdots)G=Q,\tag{2}\]
then \(G\) is a polynomial in the indeterminates \(u\), while \(Q\) also depends on the indeterminates \(v\), and if I understand the rather obscure passage correctly, what is to be proved is that all coefficients of this function \(Q\) are \Sp{integral} quantities of the domain \((\mathfrak{R})\) under consideration here. It is indeed shown that \(Q\) satisfies an equation of the form
\[Q^n+C_1Q^{n-1}+\cdots+C_{n-1}Q+C_n=0,\tag{3}\]
where \(C_1\), \(C_2\ldots C_n\) likewise denote polynomials, specifically polynomials in the variables \(u\), \(v\) whose coefficients are integral \NFolio{N95a}{109}quantities in \((\mathfrak{R})\); but in my view a separate proof is still needed to show that the property of the coefficients of \(Q\) just stated follows necessarily from this. At least I have found no passage in the preceding §§ 1–13 from which it follows. For the case that interests me most, where the domain \((\mathfrak{R})\) is the field of all algebraic numbers and thus contains no variables, I did succeed in finding such a proof, but I shall only sketch it here, since it is not used again below. It is easy to see that by (3) the theorem in question comes down to the following: “If a polynomial \(Q\) in variables is always an (algebraic) integer whenever these variables are integers, then every coefficient of the function \(Q\) is an integer as well.” And I proved this theorem, admittedly in a rather artificial way, by substituting arbitrary roots of unity for the variables. By completing Kronecker's proof in this way, I had at the same time, as I have already remarked, found a proof of Theorem 3 that was independent of my previous ideal theory and could therefore serve as a new foundation for it. But this path is not at all what I want, partly because the use of functions of variables always strikes me as an aid foreign to the matter, and partly because carrying out all the proofs would no doubt take up more space than in my theory at the time.

So the question lay dormant for several years without any progress, and it was taken up again only when, on February 10, 1887, my friend H. Weber sent me from Marburg a “Theorie der algebraischen Zahlen nach Kronecker” that he had worked out, in which the main theorems were proved fully and in detail. After thinking hard about this account, I found on February 15 the following theorem, which in my view makes Kronecker's theory substantially simpler still:

5. If the product \(GH\) of two polynomials \(G\) and \(H\) in arbitrarily many independent variables \(u\) has only \Sp{integral} coefficients, then each individual product of any coefficient of \(G\) with any coefficient of \(H\) is an \Sp{integral} quantity as well.

For to prove that the function denoted above by \(Q\) has only integral coefficients, we no longer need, as in Kronecker's proof, to form equation (3), \NFolio{N95a}{110}which \(Q\) satisfies. This now follows \Sp{immediately} from the fact that the product \(F\) in (1) has only integral coefficients, so that every product of any of the quantities \(x\), \(x'\), \(x''\ldots\) with any coefficient of the function \(G\) is integral as well.

This remark and a complete proof of Theorem 5 made up the main part of my reply to H. Weber, sent on February 20, 1887; this proof was later published in \Go{en-G92-s3}{§ 3} of my paper “Ueber einen arithmetischen Satz von Gauss,” which appeared in the Mittheilungen der Deutschen mathematischen Gesellschaft in Prag (1892), and on p. 7 of that paper, as also in the preface to the fourth edition of Dirichlet's Zahlentheorie, I particularly stressed the importance of Theorem 5 for Kronecker's theory. Mr. Hurwitz, who did not learn of that paper until he had finished his own work, starts from the same Theorem 5, for which he gives a different proof, and derives Theorem 2 from it. In my letter of February 20, 1887, I also point out again that Theorem 3, which can be used to shorten \Sp{my} ideal theory, is an immediate consequence of Theorem 5; but I do so with the explicit addition that I would think ten times about how such a shortening is to be carried out without disturbing the unified character of the theory!

This brings me to the last part of my story. Let me first recall a beautiful passage in the Disquisitiones Arithmeticae that made the deepest impression on me even in my youth. In art. 76 Gauss reports that Wilson's theorem was first made known by Waring, and goes on: Sed neuter demonstrare potuit\Qm{24}\Qt{24}{“But neither could prove it, and the celebrated Waring admits that the proof seems all the more difficult because no \Sp{notation} can be devised that would express a prime number. But in our judgment, at any rate, truths of this kind ought to be drawn from notions rather than from notations.”}, et cel. Waring fatetur demonstrationem eo difficiliorem videri, quod nulla \Sp{notatio} fingi possit, quae numerum primum exprimat. --- At nostro quidem judicio hujusmodi veritates ex notionibus potius quam ex notationibus hauriri debebant. --- These last words, taken in their most general sense, express a great scientific idea: the choice of the inner over the outward. This contrast recurs in mathematics too, in almost every area; one need only think of the theory of functions, of Riemann's definition of functions by inner characteristic properties, from which the outward forms of representation necessarily arise. But even in the much narrower and simpler domain of ideal theory both tendencies come into play, and in several \NFolio{N95a}{111}places in my paper Sur la théorie des nombres entiers algébriques mentioned above (at the end of \Go{en-F76-s12}{§ 12} and especially in the introduction), I have discussed in such detail the demands I set myself then, as I do today, in building up the theory, that I need not return to them. From this it will also be clear why I prefer my definition of the ideal by an inner characteristic property to the definition by an outward form of representation from which Mr. Hurwitz starts in his paper (II. 1). For the same reasons, the proof of Theorem 3 mentioned above, which rests on Theorem 5, could not yet entirely satisfy me, because in my view mixing in functions of variables clouds the purity of the theory; and now I want to tell how I succeeded in reaching the goal I had set myself.

The proof of Theorem 5 that I found on February 15, 1887, proceeds as follows (cf. \Go{en-G92-s3}{§ 3} of the Prague paper): first we prove the following very special case, in which one factor is a linear function:

6. If the polynomial
\[f(x)=c_0x^n+c_1x^{n-1}+\cdots+c_n\]
has only integral coefficients, the same holds for the polynomial
\[\frac{f(x)}{x-\omega}=a_1x^{n-1}+a_2x^{n-2}+\cdots+a_n,\]
where \(\omega\) denotes a root of the equation \(f(\omega)=0\).

But if we compare the proof of this special theorem with the much earlier proof mentioned at the beginning (D. p. 529) of the special case of Theorem 3 in which \(\mathfrak{m}\) is a \Sp{two-term} module \([\alpha,\beta]\), it is easy to see that the two proofs are completely identical; for if we set \(\alpha=\beta\omega\), the sequence of \(n\) products \(\beta\nu_r\) that occur in the latter proof agrees with the coefficients \(a_r\) above\Fn{This is the same sequence of numbers that had already served me well on several occasions (cf., for example, the end of \Go{en-D82-s8}{§ 8} of my paper Ueber die Discriminanten endlicher Körper, or D. \Go{en-V94-s167}{§ 167}).}. Now since the complete proof of Theorem 5 (for functions of one variable, which is all we need to consider here) follows simply by applying the special Theorem 6 repeatedly, it was natural to suppose \NFolio{N95a}{112}that the general Theorem 3 or 4, too, could be derived by repeatedly applying the special case where \(\mathfrak{m}\) is a two-term module, or \(m=2\). When I took up the question again, I found on October 22, 1888, that this was indeed so, and in the following unexpectedly simple way, by complete induction.

If \(n\) is a natural number and we assume that Theorem 4 has already been proved in every case with \(m<n+2\), we can derive from \(n+2\) given algebraic numbers
\[\alpha, \beta, \mu_1, \mu_2\ldots\mu_n,\]
by rational operations, \(2n+4\) numbers
\[\begin{aligned}&\alpha', \beta'\\&\alpha'', \nu_1, \nu_2\ldots\nu_n\\&\beta'', \varrho_1, \varrho_2\ldots\varrho_n\end{aligned}\]
that satisfy the three equations
\[\begin{aligned}&\alpha\alpha'+\beta\beta'=1\\&\alpha\alpha''+\mu_1\nu_1+\cdots+\mu_n\nu_n=1\\&\beta\beta''+\mu_1\varrho_1+\cdots+\mu_n\varrho_n=1\end{aligned}\tag{4}\]
and at the same time meet the conditions that all products
\[\begin{aligned}&\alpha\alpha', \alpha\beta', \beta\alpha', \beta\beta'\\&\alpha\alpha'', \alpha\nu_r, \mu_r\alpha'', \mu_r\nu_s\\&\beta\beta'', \beta\varrho_r, \mu_r\beta'', \mu_r\varrho_s\end{aligned}\tag{5}\]
are integers, where \(r\) and \(s\) denote arbitrary numbers from the sequence \(1\), \(2\ldots n\). If we now set
\[\alpha'''=\alpha\alpha'\alpha'',\quad \beta'''=\beta\beta'\beta'',\quad \sigma_r=\alpha\alpha'\nu_r+\beta\beta'\varrho_r,\]
these \(n+2\) numbers too are formed from the given ones by rational operations; by (4) they satisfy the equation
\[\alpha\alpha'''+\beta\beta'''+\mu_1\sigma_1+\cdots+\mu_n\sigma_n=1,\]
and by (5) all the products
\[\begin{aligned}&\alpha\alpha''', \alpha\beta''', \alpha\sigma_r\\&\beta\alpha''', \beta\beta''', \beta\sigma_r\\&\mu_r\alpha''', \mu_r\beta''', \mu_r\sigma_s\end{aligned}\]
\NFolio{N95a}{113}are integers, because they can be written in the form
\[\begin{aligned}&\alpha\alpha'\cdot\alpha\alpha'',\quad \alpha\beta'\cdot\beta\beta'',\quad \alpha\alpha'\cdot\alpha\nu_r+\alpha\beta'\cdot\beta\varrho_r\\&\alpha\alpha''\cdot\beta\alpha',\quad \beta\beta'\cdot\beta\beta'',\quad \alpha\nu_r\cdot\beta\alpha'+\beta\beta'\cdot\beta\varrho_r\\&\alpha\alpha'\cdot\mu_r\alpha'',\quad \beta\beta'\cdot\mu_r\beta'',\quad \alpha\alpha'\cdot\mu_r\nu_s+\beta\beta'\cdot\mu_r\varrho_s,\end{aligned}\]
which was to be proved.

With this I had at last found what I had been looking for so long: a proof of Theorems 3 and 4 that is really fitting to the matter, and so also the foundation on which to give my ideal theory its new shape. But I was not yet entirely satisfied even with this proof by induction, because mechanical calculation predominates in it, and as I thought longer about the real reason for its success I discovered, on November 9, 1888, the general theorem on modules
\[(\mathfrak{a}+\mathfrak{b}+\mathfrak{c})(\mathfrak{b}\mathfrak{c}+\mathfrak{c}\mathfrak{a}+\mathfrak{a}\mathfrak{b})=(\mathfrak{b}+\mathfrak{c})(\mathfrak{c}+\mathfrak{a})(\mathfrak{a}+\mathfrak{b}),\]
from which the final form of the proof grew (D. p. 530). I mention in passing that instead of the module
\[\mathfrak{n}=(\mathfrak{b}\mathfrak{c}+\mathfrak{c}\mathfrak{a}+\mathfrak{a}\mathfrak{b})\mathfrak{a}'\mathfrak{b}'\mathfrak{c}'\]
used there, one could also have chosen the module
\[\mathfrak{n}=\mathfrak{a}\mathfrak{b}'\mathfrak{c}'+\mathfrak{b}\mathfrak{c}'\mathfrak{a}'+\mathfrak{c}\mathfrak{a}'\mathfrak{b}',\]
whose construction is perhaps somewhat simpler and follows the preceding proof by induction more closely; but I prefer the former choice, because with the latter the proof that the module \(\mathfrak{z}=[1]\) is divisible by \(\mathfrak{m}\mathfrak{n}\) is less simple.

If we now consider how few steps it takes (D. \Go{en-V94-s173}{§ 173}) to go from the concept of an integer to Theorem 3 and with it to full command of ideal theory, then, I think, there can be no doubt at all that this path is above all more fitting to the matter, but at the same time simpler and by far shorter, than the one found in February 1887, which leads first to Theorem 5 on functions and only then from it to Theorem 3 on numbers or (as in Mr. Hurwitz's paper) to the equivalent Theorem 2. These are the reasons for the judgment I gave at the beginning of this communication.

Braunschweig, January 14, 1895.

\UnitStart{N95b}{1}{1895b. Extension of a Symbol}{1}
\Source{\emph{Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen}, mathematisch-physikalische Klasse (1895), pp.~183–208}
\NFolio{N95b}{183}\ChapTitle{On an Extension of the Symbol \((\mathfrak{a},\mathfrak{b})\) in the Theory of Modules.}
\Center{By R. Dedekind in Braunschweig, nonresident member.}
\Center{(Presented on May 11, 1895, by the presiding secretary.)}
At the end of the preface to my paper Ueber die Discriminanten endlicher Körper, which was presented to the Royal Society on August 5, 1882, and included in vol. 29 of the Abhandlungen, I pointed out that all the results of that paper admit an important generalization, which one reaches by relating the field \(\Omega\) of finite degree not only to the field of the rational numbers but also to each field contained in \(\Omega\) as a divisor; alongside the ordinary norms, discriminants, and traces, one must then introduce partial or relative norms and so on with respect to that field, and replace certain rational numbers by ideals of that field. Carrying out this generalization requires, as I remarked at the time, some preliminary investigations, which are also of interest in their own right. Among them is the extension, named in the title, of the symbol \((\mathfrak{a},\mathfrak{b})\) that occurs in the theory of modules, and this is the main subject of the present communication. I must assume here that the reader knows the last supplement to the fourth edition (1894) of Dirichlet's Vorlesungen über Zahlentheorie, which I will cite for short as D.

\Head{\SecMark{N95b-s1}{§ 1}§ 1.}
The basic idea of our investigation is this. From the concept of a module (D. \Go{en-V94-s168}{§ 168}) we get a direct relation between it and the field \(R\) of the rational numbers: when any number \(\alpha\) of a module \(\mathfrak{a}\) is multiplied by any rational integer \(a\), it always becomes \NFolio{N95b}{184}a number \(a\alpha\) of the same module \(\mathfrak{a}\); if we use \(\mathfrak{z}\) for the collection \([1]\) of all integers of the field \(R\), we can also express this property (D. p. 500) by saying that the product \(\mathfrak{z}\mathfrak{a}\) is always divisible by \(\mathfrak{a}\). A large part of the general theory of modules rests on this property. Now let us replace the field \(R\) by an arbitrary field \(Z\) of finite degree, which we then keep fixed, and denote by \(z\) the collection of all the integers it contains. In what follows we are to develop the theory of all modules \(\mathfrak{a}\) for which \(z\mathfrak{a}\) is \Sp{divisible} \Sp{by} \(\mathfrak{a}\). In our notation this is expressed by
\[z\mathfrak{a}>\mathfrak{a} \text{ or } z>\mathfrak{a}^0,\tag{1}\]
where \(\mathfrak{a}^0\) denotes the order of the module \(\mathfrak{a}\) (D. p. 505). Since \(z\) also contains the number 1, and thus \(\mathfrak{a}>z\mathfrak{a}\) always holds, this property is also equivalent to
\[z\mathfrak{a}=\mathfrak{a}.\tag{2}\]
We can also express it by saying that any congruence with respect to the module \(\mathfrak{a}\) may be multiplied by any integer of the field \(Z\) (D. p. 508). Now if the module \(\mathfrak{b}\) has the same property, the general theorems (D. pp. 502, 500, 504)
\[z(\mathfrak{a}+\mathfrak{b})=z\mathfrak{a}+z\mathfrak{b},\quad z(\mathfrak{a}-\mathfrak{b})>z\mathfrak{a}-z\mathfrak{b}\tag{3}\]
and
\[z(\mathfrak{a}\mathfrak{b})=(z\mathfrak{a})\mathfrak{b},\quad z\left(\frac{\mathfrak{b}}{\mathfrak{a}}\right)>\frac{z\mathfrak{b}}{\mathfrak{a}}\tag{4}\]
show that the four modules \(\mathfrak{a}+\mathfrak{b}\), \(\mathfrak{a}-\mathfrak{b}\), \(\mathfrak{a}\mathfrak{b}\), and \(\mathfrak{b}:\mathfrak{a}\) are of the same kind. Since all the operations on modules give us modules of the same kind again, let us stipulate once and for all, for brevity, that in what follows a \Sp{module} without qualification will always mean a module \(\mathfrak{a}\) with the property expressed by (1) or (2), unless the contrary is expressly stated.~---

We first consider all \Sp{finite, nonzero modules whose numbers} \Sp{belong to the field} \(Z\). As a rule, the second half of the Latin alphabet will be used to denote these modules, while the letters of the first half will usually denote \Sp{numbers} of the field \(Z\). Since the order \(x^0\) of such a module \(x\) consists entirely of integers (D. p. 527), which are obviously contained in \(Z\) and hence in \(z\), we have \(x^0>z\); and since, by \NFolio{N95b}{185}(1), we also have \(z>x^0\), it follows that \(x^0=z\), so every such module \(x\) is an \Sp{ideal fraction} (D. p. 560, note). This case is so important for our investigation that I want to add a few words to explain it. If \(x\) is an \Sp{integral} module, so that \(x>z\), it is obviously an \Sp{ideal} (D. p. 551); here I remark once and for all that the only ideals and ideal fractions we will speak of are those \Sp{contained} \Sp{in the field} \(Z\), which is always to be understood from now on. But if the finite module \(x\) also contains fractional numbers, we can choose a nonzero integer \(a\) of the field \(Z\) so that all basis numbers of \(x\) become integers when multiplied by \(a\), and consequently \(xa\) becomes an ideal \(y\); more generally, there are infinitely many pairs of ideals \(u\), \(v\) (for example, \(u=za\), \(v=y\)) satisfying \(xu=v\), from which it follows that \(x=v:u=vu^{-1}\), hence also \(x^{-1}=z:x=uv^{-1}=u:v\), and \(xx^{-1}=z\) (D. pp. 553, 506, 507). Among all these pairs \(u\), \(v\) there is a single pair consisting of two \Sp{relatively prime ideals} \(u_0\), \(v_0\) (D. p. 556), and every pair is of the form \(u=wu_0\), \(v=wv_0\), where \(w=u+v\) denotes an arbitrary ideal; it is clear at the same time that \(u_0=z-x^{-1}\) is the collection of all the numbers denoted by \(a\) above (including \(a=0\)), and likewise that \(v_0=z-x\), and further that \(u_0^{-1}=z+x\), \(v_0^{-1}=z+x^{-1}\).~---

From the modules \(x\) we have just considered, we now form all modules \(\mathfrak{p}\) of the more general form
\[\mathfrak{p}=x\alpha,\tag{5}\]
where \(\alpha\) denotes any nonzero number, inside or outside \(Z\). We will call these modules \(\mathfrak{p}\) \Sp{simple} modules for short, because they play exactly the same part in our investigation as the nonzero \Sp{one-term} modules do in the general theory of modules (D. p. 494), and because they coincide with the latter when \(Z\) is the field \(R\) of the rational numbers.\Fn{The choice of the letter \(\mathfrak{p}\) is therefore in no way meant to suggest prime ideals.} Every simple module \(\mathfrak{p}\) is obviously a finite, nonzero module in which every pair of numbers forms a \Sp{reducible} system with respect to \(Z\) (D. p. 466), and we can easily see that, conversely, this determines the common character of all simple modules in an invariant way. But plainly every simple module \(\mathfrak{p}\) can be represented in the form (5) in infinitely many different ways; for if \(y\) is any ideal fraction \Sp{equivalent} to \(x\) (D. p. 579), \NFolio{N95b}{186}so that \(x=yc\), where \(c\) denotes any nonzero number in \(Z\), then \(\mathfrak{p}=y\beta\), where \(\beta=c\alpha\); so in the representation (5) we may always assume that \(x\) is an integral ideal fraction, that is, an ideal.

It is clear at the same time that every simple module \(\mathfrak{p}\) is a \Sp{proper} module (D. p. 506), that is, that
\[\mathfrak{p}^0=z=\mathfrak{p}\mathfrak{p}^{-1},\quad \mathfrak{p}^{-1}=x^{-1}\alpha^{-1},\tag{6}\]
and likewise that products and quotients of simple modules are again simple modules. From this it also follows easily that we always have
\[(\mathfrak{a}-\mathfrak{b})\mathfrak{p}=\mathfrak{a}\mathfrak{p}-\mathfrak{b}\mathfrak{p};\tag{7}\]
for by the general theory of modules (D. p. 502) the left side is divisible by the right, and similarly \((\mathfrak{a}\mathfrak{p}-\mathfrak{b}\mathfrak{p})\mathfrak{p}^{-1}\) is divisible by the module \(\mathfrak{a}\mathfrak{p}\mathfrak{p}^{-1}-\mathfrak{b}\mathfrak{p}\mathfrak{p}^{-1}\), that is, by \(\mathfrak{a}-\mathfrak{b}\); multiplying by \(\mathfrak{p}\) now shows that the right side of our equation (7) is also divisible by the left, which was to be proved. In the same way we see that \(\mathfrak{a}\mathfrak{p}>\mathfrak{b}\mathfrak{p}\) always implies \(\mathfrak{a}>\mathfrak{b}\), and that \(\mathfrak{a}\mathfrak{p}=\mathfrak{b}\mathfrak{p}\) always implies \(\mathfrak{a}=\mathfrak{b}\).

\Head{\SecMark{N95b-s2}{§ 2}§ 2.}
We now turn to the proof of theorems on which the introduction of a new symbol rests, and in which the analogy between our simple modules and the one-term modules of the general theory stands out still more clearly (cf. D. p. 514).

I. \Sp{Every nonzero multiple} \(\mathfrak{q}\) \Sp{of a simple module} \(\mathfrak{p}\) \Sp{is a simple module of the form}
\[\mathfrak{q}=u\mathfrak{p},\tag{8}\]
\Sp{where} \(u\) \Sp{denotes an ideal whose norm is}
\[(z,u)=N(u)=(\mathfrak{p},\mathfrak{q}).\tag{9}\]

For since \(\mathfrak{q}\) is divisible by \(\mathfrak{p}\), multiplying by \(\mathfrak{p}^{-1}\) shows that the nonzero module \(\mathfrak{q}\mathfrak{p}^{-1}\) is divisible by \(z\), and is therefore an ideal \(u\), which gives (8). Further, since \(\mathfrak{p}\) is of the form (5), where \(x\) may be taken to be an ideal, we have by known theorems (D. pp. 510, 564)
\[(\mathfrak{p},\mathfrak{q})=(x\alpha,ux\alpha)=(x,ux)=N(u),\]
which was to be proved.

\NFolio{N95b}{187}We first note that the ideal \(u\) in (8) is completely determined by \(\mathfrak{p}\) and \(\mathfrak{q}\), since multiplying (8) by \(\mathfrak{p}^{-1}\) gives us back \(u=\mathfrak{q}\mathfrak{p}^{-1}\). Further, if \(\pi\) denotes any nonzero number in \(\mathfrak{p}\), then \(z\pi>\mathfrak{p}\), so \(z\pi=u\mathfrak{p}\), where \(u=\pi\mathfrak{p}^{-1}\) is an ideal. Obviously all the numbers \(\pi\) give equivalent ideals \(u\) (D. p. 573), and conversely, if the ideal \(u'\) is equivalent to \(u\), so that \(u'=cu\), where \(c\) denotes a number of the field \(Z\), then the number \(\pi'=c\pi\) is contained in \(\mathfrak{p}\) and \(u'=\pi'\mathfrak{p}^{-1}\); we can therefore always choose the number \(\pi\) from \(\mathfrak{p}\) (D. p. 579) so that \(\pi\mathfrak{p}^{-1}\) is an \Sp{ideal relatively prime} to any given ideal.

Next we use the preceding theorem to define, for an arbitrary module \(\mathfrak{m}\) and a \Sp{simple} module \(\mathfrak{p}\), a new symbol \((\mathfrak{p};\mathfrak{m})\), in which we separate the two modules not by a comma but by a semicolon. We must distinguish two cases, according as \((\mathfrak{p},\mathfrak{m})>0\) or \(=0\) (D. p. 509). Since \((\mathfrak{p},\mathfrak{m})\mathfrak{p}\) is always divisible by \(\mathfrak{p}-\mathfrak{m}\) (D. p. 511), in the \Sp{first} case \(\mathfrak{p}-\mathfrak{m}\) is also a nonzero multiple \(\mathfrak{q}\) of \(\mathfrak{p}\), and in accordance with (8) we define \((\mathfrak{p};\mathfrak{m})\) by the equation
\[\mathfrak{p}-\mathfrak{m}=(\mathfrak{p};\mathfrak{m})\mathfrak{p},\tag{10}\]
which completely determines the ideal\Fn{If \(x\) is an ideal fraction, then, for example, \((z;x)=v_0\), \((x;z)=u_0\), where \(u_0\) and \(v_0\) have the same meaning for \(x\) as in \Go{en-N95b-s1}{§ 1}.}
\[(\mathfrak{p};\mathfrak{m})=(\mathfrak{p}-\mathfrak{m})\mathfrak{p}^{-1};\tag{11}\]
and since we always have \((\mathfrak{p},\mathfrak{m})=(\mathfrak{p},\mathfrak{p}-\mathfrak{m})\) (D. p. 510), it also follows from (9) that
\[(\mathfrak{p},\mathfrak{m})=N(\mathfrak{p};\mathfrak{m}).\tag{12}\]
Conversely, if \(\mathfrak{p}-\mathfrak{m}\) is nonzero, so is \((\mathfrak{p},\mathfrak{m})\) by (8) and (9); so the \Sp{second} case, \((\mathfrak{p},\mathfrak{m})=0\), occurs if and only if \(\mathfrak{p}-\mathfrak{m}=0\), and in that case we will also set
\[(\mathfrak{p};\mathfrak{m})=0,\tag{13}\]
since this preserves equations (10), (11), (12). In all cases we obviously have
\[(\mathfrak{p};\mathfrak{m})=(\mathfrak{p};\mathfrak{p}-\mathfrak{m}).\tag{14}\]
Likewise, (10) shows that the equation
\[(\mathfrak{p};\mathfrak{m})=z \text{ is equivalent to } \mathfrak{p}>\mathfrak{m}.\tag{15}\]
\NFolio{N95b}{188}If we further multiply (10) by an arbitrary \Sp{simple} module \(\mathfrak{p}'\), it follows by (7) that the following theorem holds in all cases:
\[(\mathfrak{p}\mathfrak{p}';\mathfrak{m}\mathfrak{p}')=(\mathfrak{p};\mathfrak{m}).\tag{16}\]

By repeatedly applying Theorem I and the consequences we have drawn from it, we arrive at the following theorem:

II. \Sp{If} \(\mathfrak{a}\), \(\mathfrak{b}\) \Sp{are arbitrary modules, then} \((\mathfrak{a},\mathfrak{b})\) \Sp{is either} \(=0\) \Sp{or the norm of an ideal} \(u\).

For if \((\mathfrak{a},\mathfrak{b})=1\), so that \(\mathfrak{a}>\mathfrak{b}\), the theorem is satisfied by \(u=z\). But if \((\mathfrak{a},\mathfrak{b})>1\), we can always choose from \(\mathfrak{a}\) a system \(\mathfrak{P}\) of a finite number \(n\) of simple modules \(\mathfrak{p}_1\), \(\mathfrak{p}_2,\ldots\mathfrak{p}_n\) such that
\[\mathfrak{a}=(\mathfrak{a}-\mathfrak{b})+\mathfrak{p}_1+\mathfrak{p}_2+\cdots+\mathfrak{p}_n;\tag{17}\]
for if, for example, the numbers \(\alpha_1\), \(\alpha_2,\ldots\alpha_s\), where \(s=(\mathfrak{a},\mathfrak{b})\), form a \Sp{system of residues} of \(\mathfrak{a}\) modulo \(\mathfrak{b}\) (D. p. 509), then obviously we also have \(\mathfrak{a}=(\mathfrak{a}-\mathfrak{b})+z\alpha_1+z\alpha_2+\cdots+z\alpha_s\), and this is only a special case of the general representation (17). Now if we let \(\nu\) denote any of the numbers \(1\), \(2,\ldots n\) and set
\[\mathfrak{a}_{\nu-1}=(\mathfrak{a}-\mathfrak{b})+\mathfrak{p}_\nu+\mathfrak{p}_{\nu+1}+\cdots+\mathfrak{p}_n\tag{18}\]
and, in addition, \(\mathfrak{a}_n=\mathfrak{a}-\mathfrak{b}\), then \(\mathfrak{a}_0=\mathfrak{a}\) and
\[\mathfrak{a}_{\nu-1}=\mathfrak{p}_\nu+\mathfrak{a}_\nu<\mathfrak{a}_\nu,\tag{19}\]
so by known theorems (D. p. 510) we have
\[(\mathfrak{a},\mathfrak{b})=(\mathfrak{a}_0,\mathfrak{a}_n)=(\mathfrak{a}_0,\mathfrak{a}_1)(\mathfrak{a}_1,\mathfrak{a}_2)\ldots(\mathfrak{a}_{n-1},\mathfrak{a}_n)\]
and, by (12),
\[(\mathfrak{a}_{\nu-1},\mathfrak{a}_\nu)=(\mathfrak{p}_\nu+\mathfrak{a}_\nu,\mathfrak{a}_\nu)=(\mathfrak{p}_\nu,\mathfrak{a}_\nu)=N(\mathfrak{p}_\nu;\mathfrak{a}_\nu).\]
Thus if we form the product of ideals
\[(\mathfrak{p}_1;\mathfrak{a}_1)(\mathfrak{p}_2;\mathfrak{a}_2)\ldots(\mathfrak{p}_n;\mathfrak{a}_n)=u,\tag{20}\]
the known theorem on the norm of a product (D. p. 564) gives the result
\[(\mathfrak{a},\mathfrak{b})=N(u),\tag{21}\]
which was to be proved.

It is now very natural to conjecture that the product of ideals \(u\) formed in (20), with norm \(=(\mathfrak{a},\mathfrak{b})\), is entirely independent both of the \Sp{order} of the simple modules \(\mathfrak{p}_\nu\) that occur in the representation (17) of the module \(\mathfrak{a}\) and of the \Sp{choice of the system} \(\mathfrak{P}\) of these modules, and is thus determined invariantly \NFolio{N95b}{189}by \(\mathfrak{a}\) and \(\mathfrak{b}\). To prove this, we first give the following lemma:

III. \Sp{If} \(\mathfrak{p}\), \(\mathfrak{q}\) \Sp{are simple modules and we set, for brevity,}
\[\mathfrak{p}'=\mathfrak{p}-(\mathfrak{q}+\mathfrak{m}),\quad \mathfrak{q}'=\mathfrak{q}-(\mathfrak{p}+\mathfrak{m}),\tag{22}\]
\Sp{where} \(\mathfrak{m}\) \Sp{is an arbitrary module, then}
\[\mathfrak{q}'(\mathfrak{p}-\mathfrak{m})=\mathfrak{p}'(\mathfrak{q}-\mathfrak{m}).\tag{23}\]

This follows fairly easily from the theorem, proved in the general theory of modules (D. p. 499) and valid for any three modules \(\mathfrak{m}\), \(\mathfrak{p}\), \(\mathfrak{q}\), that
\[(\mathfrak{p}+\mathfrak{m})-(\mathfrak{q}+\mathfrak{m})=\mathfrak{p}'+\mathfrak{m}=\mathfrak{q}'+\mathfrak{m},\tag{24}\]
from which we draw the consequences that suffice for our purpose:
\[\mathfrak{p}'>\mathfrak{q}'+\mathfrak{m},\quad \mathfrak{q}'>\mathfrak{p}'+\mathfrak{m}.\tag{25}\]
Now suppose first that the modules \(\mathfrak{p}-\mathfrak{m}\) and \(\mathfrak{q}-\mathfrak{m}\) are both nonzero. The same is then true of \(\mathfrak{p}'\) and \(\mathfrak{q}'\), since by (22) we obviously have \(\mathfrak{p}-\mathfrak{m}>\mathfrak{p}'\) and \(\mathfrak{q}-\mathfrak{m}>\mathfrak{q}'\); further, since \(\mathfrak{p}'>\mathfrak{p}\) and \(\mathfrak{q}'>\mathfrak{q}\), the modules \(\mathfrak{p}'\), \(\mathfrak{q}'\), \(\mathfrak{p}-\mathfrak{m}\), \(\mathfrak{q}-\mathfrak{m}\) are also simple modules (by Theorem I), and so we can set
\[\mathfrak{p}-\mathfrak{m}=p\mathfrak{p}',\quad \mathfrak{q}-\mathfrak{m}=q\mathfrak{q}',\tag{26}\]
where \(p\), \(q\) denote ideals whose \Sp{identity} we will now prove. From the first of the divisibility relations expressed in (25), we get, on multiplying by \(q\), first of all \(q\mathfrak{p}'>q\mathfrak{q}'+q\mathfrak{m}\); but both modules \(q\mathfrak{q}'\), \(q\mathfrak{m}\) are divisible by \(\mathfrak{m}\), the former by (26) and the latter because \(q>z\); hence we also have \(q\mathfrak{p}'>\mathfrak{m}\). Since further \(q\mathfrak{p}'>\mathfrak{p}'>\mathfrak{p}\), the module \(q\mathfrak{p}'\) is a common multiple of \(\mathfrak{m}\) and \(\mathfrak{p}\), and is therefore also divisible by \(\mathfrak{p}-\mathfrak{m}\), that is, \(q\mathfrak{p}'>p\mathfrak{p}'\); from this we get \(q>p\), because \(\mathfrak{p}'\) is a simple module. By symmetry we likewise have \(p>q\), so that indeed
\[p=q,\tag{27}\]
and the theorem (23) is therefore an immediate consequence of (26), which was to be proved. But this theorem still holds if we drop the assumption above that \(\mathfrak{p}-\mathfrak{m}\) and \(\mathfrak{q}-\mathfrak{m}\) are both nonzero. This is immediately clear if both modules are \(=0\). Further, if \(\mathfrak{p}-\mathfrak{m}=0\) but \(\mathfrak{q}-\mathfrak{m}\), and thus \(\mathfrak{q}'\) too, is nonzero, then the ideal \(q\) retains its meaning, and the above proof of the divisibility of \(q\mathfrak{p}'\) by \(\mathfrak{p}-\mathfrak{m}\) still \NFolio{N95b}{190}holds; hence \(\mathfrak{p}'=0\), and theorem (23) is correct in this case too, which was to be proved.

If we express the modules in (23) as in (10), our theorem takes the following form:

IV. \Sp{If} \(\mathfrak{p}\), \(\mathfrak{q}\) \Sp{are simple modules and} \(\mathfrak{m}\) \Sp{denotes an arbitrary module, then}
\[(\mathfrak{q};\mathfrak{p}+\mathfrak{m})(\mathfrak{p};\mathfrak{m})=(\mathfrak{p};\mathfrak{q}+\mathfrak{m})(\mathfrak{q};\mathfrak{m}).\tag{28}\]

With its help we can easily prove that the \Sp{order} in which we take the simple modules \(\mathfrak{p}_\nu\) in (17) to form the modules \(\mathfrak{a}_\nu\) in (18), (19) and the ideals \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)\) has no effect on their product \(u\) in (20). Indeed, if we change the order only by having two neighbors \(\mathfrak{p}_{\mu-1}\) and \(\mathfrak{p}_\mu\) exchange places while all the other \(\mathfrak{p}_\nu\) keep theirs, then all the modules \(\mathfrak{a}_\nu\) remain unchanged too, with the sole exception of \(\mathfrak{a}_{\mu-1}\), which becomes
\[(\mathfrak{a}-\mathfrak{b})+\mathfrak{p}_{\mu-1}+\mathfrak{p}_{\mu+1}+\cdots+\mathfrak{p}_n=\mathfrak{p}_{\mu-1}+\mathfrak{a}_\mu;\]
at the same time all the factors of the product \(u\) in (20) remain unchanged except for
\[(\mathfrak{p}_{\mu-1};\mathfrak{a}_{\mu-1}) \text{ and } (\mathfrak{p}_\mu;\mathfrak{a}_\mu),\]
which become, respectively,
\[(\mathfrak{p}_\mu;\mathfrak{p}_{\mu-1}+\mathfrak{a}_\mu) \text{ and } (\mathfrak{p}_{\mu-1};\mathfrak{a}_\mu);\]
but since \(\mathfrak{a}_{\mu-1}=\mathfrak{p}_\mu+\mathfrak{a}_\mu\), it follows from (28), on setting \(\mathfrak{q}=\mathfrak{p}_{\mu-1}\), \(\mathfrak{p}=\mathfrak{p}_\mu\), \(\mathfrak{m}=\mathfrak{a}_\mu\), that the product of the former two modules is identical to that of the latter two, so the product \(u\) remains unchanged. The same therefore holds for \Sp{any} change of order, since, as is well known, every such change can be brought about by repeatedly exchanging two neighbors; and so we may say that the product of ideals \(u\) corresponds to the \Sp{system} \(\mathfrak{P}\) of the \(n\) simple modules \(\mathfrak{p}_\nu\) occurring in the representation (17) of the module \(\mathfrak{a}\).

It is now even easier to show that the ideal \(u\) is also independent of the \Sp{choice} of the system \(\mathfrak{P}\). Suppose the system \(\mathfrak{P}_1\) of the \(n-1\) simple modules \(\mathfrak{p}_2\), \(\mathfrak{p}_3\ldots\mathfrak{p}_n\) already suffices for such a representation of \(\mathfrak{a}\), so that
\[\mathfrak{a}=(\mathfrak{a}-\mathfrak{b})+\mathfrak{p}_2+\mathfrak{p}_3+\cdots+\mathfrak{p}_n.\tag{29}\]
Then if we add to \(\mathfrak{P}_1\) an \Sp{arbitrary} simple module \(\mathfrak{p}_1\) divisible by \(\mathfrak{a}\), this gives a system \(\mathfrak{P}\) of \(n\) simple \NFolio{N95b}{191}modules \(\mathfrak{p}_\nu\) satisfying (17), because \(\mathfrak{a}+\mathfrak{p}_1=\mathfrak{a}\). If we keep the earlier notation, the product of ideals corresponding to the system \(\mathfrak{P}_1\) is
\[u_1=(\mathfrak{p}_2;\mathfrak{a}_2)(\mathfrak{p}_3;\mathfrak{a}_3)\ldots(\mathfrak{p}_n;\mathfrak{a}_n),\]
and consequently \(u=(\mathfrak{p}_1;\mathfrak{a}_1)u_1\); but since by (29) we already have \(\mathfrak{a}_1=\mathfrak{a}\), and hence also \(\mathfrak{p}_1>\mathfrak{a}_1\), it follows from (15) that \((\mathfrak{p}_1;\mathfrak{a}_1)=z\), and thus \(u_1=u\). The same also follows from the fact that, by (21), we certainly have \(N(u)=N(u_1)\) and hence \(N(\mathfrak{p}_1;\mathfrak{a}_1)=1\). For brevity, keeping the two modules \(\mathfrak{a}\), \(\mathfrak{b}\) fixed, let us call any system \(\mathfrak{P}\) of \(n\) simple modules \(\mathfrak{p}_\nu\) that satisfies (17) a \Sp{complete} system. Then we can plainly express what we have just found by saying that if we add any number of simple modules divisible by \(\mathfrak{a}\) to such a system \(\mathfrak{P}\), we get a system \(\mathfrak{R}\) that is also complete, and that one and the same product of ideals \(u\) corresponds to both systems \(\mathfrak{P}\) and \(\mathfrak{R}\). Now if \(\mathfrak{Q}\) is also a complete system, and if we denote by \(\mathfrak{R}\) the system made up of \(\mathfrak{P}\) and \(\mathfrak{Q}\), formed from \(\mathfrak{P}\) by adding \(\mathfrak{Q}\) and from \(\mathfrak{Q}\) by adding \(\mathfrak{P}\), then it is clear that one and the same product of ideals \(u\) corresponds to the two systems \(\mathfrak{P}\), \(\mathfrak{Q}\) as well, which was to be proved.

If \(\mathfrak{a}\) is itself a \Sp{simple} module, then the representation (17) is satisfied by \(n=1\), \(\mathfrak{p}_1=\mathfrak{a}\), that is, \(\mathfrak{a}\) itself forms a complete system, and the corresponding product of ideals \(u\) reduces to the single factor \((\mathfrak{a};\mathfrak{a}-\mathfrak{b})\), which by (14) is identical to \((\mathfrak{a};\mathfrak{b})\). Thus when \(\mathfrak{a}\) and \(\mathfrak{b}\) again denote arbitrary modules satisfying \((\mathfrak{a},\mathfrak{b})>1\), we will also use the symbol \((\mathfrak{a};\mathfrak{b})\) for the \Sp{invariant} product of ideals \(u\) in (20), entirely independent of the representation (17); we thus have
\[(\mathfrak{a};\mathfrak{b})=(\mathfrak{p}_1;\mathfrak{a}_1)(\mathfrak{p}_2;\mathfrak{a}_2)\ldots(\mathfrak{p}_n;\mathfrak{a}_n),\tag{30}\]
where \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_n\) denote simple modules satisfying (17), while \(\mathfrak{a}_1\), \(\mathfrak{a}_2\ldots\mathfrak{a}_n\) are determined by (18) or (19); the meaning of each factor of \((\mathfrak{a};\mathfrak{b})\) was explained earlier in (11). At the same time, by (21) we have
\[(\mathfrak{a},\mathfrak{b})=N(\mathfrak{a};\mathfrak{b}).\tag{31}\]

We now consider the two cases excluded so far, where \((\mathfrak{a},\mathfrak{b})=1\) or \(=0\). The \Sp{former} case occurs if and only if \(\mathfrak{a}>\mathfrak{b}\) (so always for \(\mathfrak{a}=0\)); if \NFolio{N95b}{192}the law (31) is now to remain valid, we must define
\[(\mathfrak{a};\mathfrak{b})=z, \text{ if } (\mathfrak{a},\mathfrak{b})=1.\tag{32}\]
But we can also apply definition (30) (with the sole exception of the case \(\mathfrak{a}=0\)); for any system \(\mathfrak{P}\) of simple modules \(\mathfrak{p}_\nu\) divisible by \(\mathfrak{a}\), however chosen, is a complete system in the sense above, and since for every factor we have \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)=z\) by (15), because \(\mathfrak{a}_\nu=\mathfrak{a}\), we also get (32) from (30). Finally, if the law (31) is to remain valid in the \Sp{second} case too, we must define
\[(\mathfrak{a};\mathfrak{b})=0, \text{ if } (\mathfrak{a},\mathfrak{b})=0,\tag{33}\]
and we can easily see that this agrees with (13), and also with (30) if in this case a representation of the form (17) exists at all.

The choice of notation \((\mathfrak{a};\mathfrak{b})\), which admittedly does not include the necessary reference to the field \(Z\) or the ideal \(z\), is justified first of all by the fact that when \(Z\) is the field \(R\) of the \Sp{rational} numbers, so that \(z\) is the system \(\mathfrak{z}\) of all rational integers, \((\mathfrak{a};\mathfrak{b})\) coincides with \((\mathfrak{a},\mathfrak{b})\), or rather with the one-term module \(\mathfrak{z}(\mathfrak{a},\mathfrak{b})\); this follows immediately from (31), or equally from (11) and (30). Besides, as we will now prove, the same main theorems (D. pp. 510, 511) hold for the new symbol \((\mathfrak{a};\mathfrak{b})\) as for the old symbol \((\mathfrak{a},\mathfrak{b})\)\Fn{Cf. also \Go{en-W82-s6}{§ 6} of the paper Theorie der algebraischen Functionen einer Veränderlichen (Crelle's Journal, vol. 92), written by H. Weber and me.}.

\Head{\SecMark{N95b-s3}{§ 3}§ 3.}
The representation (17) and the product of ideals in (20) or (30) derived from it obviously remain unchanged if we keep \(\mathfrak{a}\) fixed but replace \(\mathfrak{b}\) by \(\mathfrak{a}-\mathfrak{b}\); this immediately gives the theorem
\[(\mathfrak{a};\mathfrak{b})=(\mathfrak{a};\mathfrak{a}-\mathfrak{b}).\tag{34}\]

Further, since \((\mathfrak{a}-\mathfrak{b})+\mathfrak{b}=\mathfrak{b}=(\mathfrak{a}+\mathfrak{b})-\mathfrak{b}\), adding \(\mathfrak{b}\) to (17) gives the representation
\[\mathfrak{a}+\mathfrak{b}=\mathfrak{b}+\mathfrak{p}_1+\mathfrak{p}_2+\cdots+\mathfrak{p}_n,\]
which has the same meaning for the two modules \(\mathfrak{a}+\mathfrak{b}\), \(\mathfrak{b}\) as (17) has for \(\mathfrak{a}\), \(\mathfrak{b}\); we therefore form, as in (18), the corresponding chain \NFolio{N95b}{193}of modules
\[\mathfrak{a}_{\nu-1}'=\mathfrak{b}+\mathfrak{p}_\nu+\mathfrak{p}_{\nu+1}+\cdots+\mathfrak{p}_n,\quad \mathfrak{a}_n'=\mathfrak{b}\]
and by (30) get first
\[(\mathfrak{a}+\mathfrak{b};\mathfrak{b})=(\mathfrak{p}_1;\mathfrak{a}_1')(\mathfrak{p}_2;\mathfrak{a}_2')\ldots(\mathfrak{p}_n;\mathfrak{a}_n').\]
Now between the two chains of modules \(\mathfrak{a}_\nu\) and \(\mathfrak{a}_\nu'\) there is the correspondence expressed by the two equations
\[\mathfrak{a}_\nu'=\mathfrak{b}+\mathfrak{a}_\nu,\quad \mathfrak{a}_\nu=\mathfrak{a}-\mathfrak{a}_\nu'\]
(cf. D. p. 499, note); the first follows directly from (18) by adding \(\mathfrak{b}\), and the second follows from the first. For since \(\mathfrak{a}_\nu>\mathfrak{a}\), a theorem of the general theory of modules (D. p. 498) gives the equation
\[(\mathfrak{a}-\mathfrak{b})+\mathfrak{a}_\nu=\mathfrak{a}-(\mathfrak{b}+\mathfrak{a}_\nu),\]
which coincides with the one to be proved, because \(\mathfrak{a}-\mathfrak{b}>\mathfrak{a}_\nu\). Since we also have \(\mathfrak{p}_\nu>\mathfrak{a}\), it follows further that
\[\mathfrak{p}_\nu-\mathfrak{a}_\nu=\mathfrak{p}_\nu-\mathfrak{a}-\mathfrak{a}_\nu'=\mathfrak{p}_\nu-\mathfrak{a}_\nu',\]
and hence, by (14) or (34), also that
\[(\mathfrak{p}_\nu;\mathfrak{a}_\nu)=(\mathfrak{p}_\nu;\mathfrak{a}_\nu'),\]
and we have the theorem
\[(\mathfrak{a};\mathfrak{b})=(\mathfrak{a}+\mathfrak{b};\mathfrak{b}).\tag{35}\]

Further, multiplying (17) by an arbitrary \Sp{simple} module \(\mathfrak{p}\) and using (7) gives the representation
\[\mathfrak{a}\mathfrak{p}=(\mathfrak{a}\mathfrak{p}-\mathfrak{b}\mathfrak{p})+\mathfrak{p}\mathfrak{p}_1+\mathfrak{p}\mathfrak{p}_2+\cdots+\mathfrak{p}\mathfrak{p}_n;\]
the chain of modules \(\mathfrak{a}_\nu\) now has as its counterpart the chain of modules \(\mathfrak{a}_\nu\mathfrak{p}\), and from this, by (16), we get the theorem
\[(\mathfrak{a}\mathfrak{p};\mathfrak{b}\mathfrak{p})=(\mathfrak{a};\mathfrak{b}).\tag{36}\]

Further, since \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)\mathfrak{p}_\nu=\mathfrak{p}_\nu-\mathfrak{a}_\nu>\mathfrak{a}_\nu\), and since \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)\mathfrak{a}_\nu>\mathfrak{a}_\nu\) as well, because \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)>z\), multiplying (19) by \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)\) shows that \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)\mathfrak{a}_{\nu-1}>\mathfrak{a}_\nu\) also holds; and since \(\mathfrak{a}_0=\mathfrak{a}\) and \(\mathfrak{a}_n=\mathfrak{a}-\mathfrak{b}\), we get from (30) the theorem
\[(\mathfrak{a};\mathfrak{b})\mathfrak{a}>\mathfrak{a}-\mathfrak{b}.\tag{37}\]

Finally, if \(\mathfrak{a}<\mathfrak{b}\) and \(\mathfrak{b}<\mathfrak{c}\), the theorem
\[(\mathfrak{a};\mathfrak{c})=(\mathfrak{a};\mathfrak{b})(\mathfrak{b};\mathfrak{c})\tag{38}\]
also follows easily by combining the representation (17), in which \(\mathfrak{a}-\mathfrak{b}=\mathfrak{b}\), with a \NFolio{N95b}{194}representation of the form
\[\mathfrak{b}=\mathfrak{c}+\mathfrak{q}_1+\mathfrak{q}_2+\cdots+\mathfrak{q}_s,\]
where \(\mathfrak{q}_1\), \(\mathfrak{q}_2\ldots\mathfrak{q}_s\) denote simple modules.

The proofs of all the preceding theorems (34) to (38) rest on the assumption that such representations (17) exist; but in view of (32) and (33) we can easily see that the theorems still hold when this assumption is not satisfied.

\Head{\SecMark{N95b-s4}{§ 4}§ 4.}
We now turn to the study of the relations between our symbol \((\mathfrak{a};\mathfrak{b})\) and certain \Sp{determinants}, which are quite similar to those that hold for the old symbol \((\mathfrak{a},\mathfrak{b})\) (D. pp. 521--523).

Here, assuming \((\mathfrak{a},\mathfrak{b})>0\), we again start from the representation (17) of the module \(\mathfrak{a}\) and consider every system \(L\) of \(n\) numbers \(\pi_1\), \(\pi_2\ldots\pi_n\) that belong respectively to \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_n\), and hence also to \(\mathfrak{a}\), and at the same time satisfy the congruence
\[\pi_1+\pi_2+\cdots+\pi_n\equiv0\Mod{\mathfrak{b}}.\tag{39}\]
From any \(n\) such solutions \(L'\), \(L''\ldots L^{(n)}\) of this congruence, putting corresponding primes on the numbers \(\pi_\nu\) that occur in them, we form the determinant
\[\lambda=\sum\pm\pi_1'\pi_2''\ldots\pi_n^{(n)},\tag{40}\]
which obviously lies, along with each of its terms, in the simple module
\[\mathfrak{p}=\mathfrak{p}_1\mathfrak{p}_2\cdots\mathfrak{p}_n.\tag{41}\]
Since \((\mathfrak{a},\mathfrak{b})\mathfrak{a}>\mathfrak{b}\) (D. p. 511), it follows that if \(\alpha_\nu\) denotes an arbitrary number in \(\mathfrak{p}_\nu\), then the number \(\pi_\nu=(\mathfrak{a},\mathfrak{b})\alpha_\nu\), with the other terms vanishing, forms by itself a solution \(L^{(\nu)}\) of the congruence (39); it is thus clear that among the determinants \(\lambda\) there are some that are nonzero. Since moreover \(z\lambda>\mathfrak{p}\), every nonzero determinant \(\lambda\) generates (by \Go{en-N95b-s2}{§ 2}, I) an \Sp{ideal} \(\lambda\mathfrak{p}^{-1}\), and we will prove that \Sp{the ideal} \((\mathfrak{a};\mathfrak{b})\) \Sp{is the greatest common divisor of all these ideals} \(\lambda\mathfrak{p}^{-1}\), which in our notation (D. p. 496) can be expressed by
\[(\mathfrak{a};\mathfrak{b})=\sum\lambda\mathfrak{p}^{-1} \text{ or } (\mathfrak{a};\mathfrak{b})\mathfrak{p}=\sum z\lambda.\tag{42}\]

For this we use complete induction, breaking the representation (17) into the following two \NFolio{N95b}{195}representations:
\[\mathfrak{a}=\mathfrak{a}_1+\mathfrak{p}_1\tag{43}\]
\[\mathfrak{a}_1=(\mathfrak{a}-\mathfrak{b})+\mathfrak{p}_2+\mathfrak{p}_3+\cdots+\mathfrak{p}_n.\tag{44}\]
Since \(\mathfrak{a}-\mathfrak{a}_1=\mathfrak{a}_1\) and \(\mathfrak{a}_1-\mathfrak{b}=\mathfrak{a}-\mathfrak{b}\), these have the same meaning for the pairs of modules \(\mathfrak{a}\), \(\mathfrak{a}_1\) and \(\mathfrak{a}_1\), \(\mathfrak{b}\) as the representation (17) has for the pair of modules \(\mathfrak{a}\), \(\mathfrak{b}\); at the same time (30) gives
\[(\mathfrak{a};\mathfrak{b})=(\mathfrak{p}_1;\mathfrak{a}_1)(\mathfrak{a}_1;\mathfrak{b}).\tag{45}\]
Our proof now consists of the following five main points.

1. To settle the case \(n=1\), let us first consider only the pair of modules \(\mathfrak{a}\), \(\mathfrak{a}_1\), and thus the representation (43). By (39) we are then to form all the numbers \(\pi_1\) contained in \(\mathfrak{p}_1\) that satisfy the congruence \(\pi_1\equiv0\Mod{\mathfrak{a}_1}\), that is, all the numbers \(\pi_1\) of the simple module
\[\mathfrak{n}=\mathfrak{p}_1-\mathfrak{a}_1=(\mathfrak{p}_1;\mathfrak{a}_1)\mathfrak{p}_1=(\mathfrak{a};\mathfrak{a}_1)\mathfrak{p}_1.\tag{46}\]
Now every determinant of order one formed from a single element \(\pi_1\) is \(=\pi_1\), and moreover by property (2) \Sp{every} module can be written
\[\mathfrak{n}=\sum z\pi_1,\tag{47}\]
where \(\pi_1\) runs through all the numbers in \(\mathfrak{n}\); so it is clear that theorem (42) is true in this case \(n=1\).

2. Following the procedure of the proof by induction, we now assume that our theorem has been proved for the pair of modules \(\mathfrak{a}_1\), \(\mathfrak{b}\) in the representation (44), and we have to show that it follows that the theorem holds for the pair of modules \(\mathfrak{a}\), \(\mathfrak{b}\) as well. By the rule set out above, what we are assuming is the following. Consider every system \(M\) of \((n-1)\) numbers \(\varrho_2\), \(\varrho_3\ldots\varrho_n\) that belong respectively to \(\mathfrak{p}_2\), \(\mathfrak{p}_3\ldots\mathfrak{p}_n\) and at the same time satisfy the congruence
\[\varrho_2+\varrho_3+\cdots+\varrho_n\equiv0\Mod{\mathfrak{b}}.\tag{48}\]
From any \((n-1)\) such solutions \(M''\), \(M'''\ldots M^{(n)}\) form the determinant
\[\mu=\sum\pm\varrho_2''\varrho_3'''\ldots\varrho_n^{(n)}.\tag{49}\]
Then we have
\[(\mathfrak{a}_1;\mathfrak{b})=\sum\mu\mathfrak{q}^{-1} \text{ or } (\mathfrak{a}_1;\mathfrak{b})\mathfrak{q}=\sum z\mu,\tag{50}\]
where, for brevity, we set
\[\mathfrak{q}=\mathfrak{p}_2\mathfrak{p}_3\ldots\mathfrak{p}_n, \text{ so that } \mathfrak{p}=\mathfrak{q}\mathfrak{p}_1.\tag{51}\]

\NFolio{N95b}{196}3. Now let us turn to the pair of modules \(\mathfrak{a}\), \(\mathfrak{b}\), and thus to the representation (17) made up of (43) and (44) and the corresponding congruence (39). The first thing to note is that the collection of all the numbers \(\pi_1\) occurring in the latter is identical to the module \(\mathfrak{n}\) in (46) above. For since the numbers \(\pi_\nu\) are contained in \(\mathfrak{p}_\nu\), and hence also in \(\mathfrak{a}\), the congruence (39) with respect to the module \(\mathfrak{b}\) also holds of itself for the module \(\mathfrak{a}-\mathfrak{b}\), and is therefore equivalent to an equation of the form
\[\pi_1=\sigma-\pi_2-\pi_3-\cdots-\pi_n,\]
where \(\sigma\) denotes a number of the module \(\mathfrak{a}-\mathfrak{b}\). But by (44) this shows that the number \(\pi_1\) contained in \(\mathfrak{p}_1\) is also contained in \(\mathfrak{a}_1\), and hence in \(\mathfrak{n}=\mathfrak{p}_1-\mathfrak{a}_1\) as well; and since conversely every number \(\pi_1\) contained in \(\mathfrak{n}\), and hence in both \(\mathfrak{p}_1\) and \(\mathfrak{a}_1\), is certainly of the above form, from which the congruence (39) follows in turn, we have the identity asserted above between all the numbers \(\pi_1\) occurring in the congruence (39) and all the numbers \(\pi_1\) of the module \(\mathfrak{n}\) considered in 1. Consequently (47) again holds for these numbers \(\pi_1\).

4. Now it is clear that any solution \(M\) of the congruence (48) can also be taken as a solution \(L\) of the congruence (39) in which \(\pi_1=0\). So if we combine any \((n-1)\) solutions of the congruence (48), to which the determinant \(\mu\) in (49) corresponds, with any solution \(L\) of the congruence (39), the determinant \(\lambda=\pi_1\mu\) corresponds by (40) to this system of \(n\) solutions. Thus among all the modules \(z\lambda\) we also find every module of the form \(z\pi_1\cdot z\mu\), and consequently the greatest common divisor \(\sum z\lambda\) of the former is also a divisor of the latter, and hence also of their greatest common divisor. Since that greatest common divisor, because the factors \(\pi_1\), \(\mu\) are entirely independent of each other, is of the form
\[\sum z\pi_1\cdot z\mu=\sum z\pi_1\cdot\sum z\mu,\]
(47) gives the result
\[\sum z\lambda<\mathfrak{n}\sum z\mu,\]
which by (45), (46), (50), (51) takes the form
\[\sum\lambda\mathfrak{p}^{-1}<(\mathfrak{a};\mathfrak{b}).\tag{52}\]

5. It is harder to prove that the ideal on the left is also divisible by the one on the right. By an earlier remark (\Go{en-N95b-s2}{§ 2}, I), we can choose a number \(\omega_1\) from the simple module \(\mathfrak{n}\) so that \(u=\omega_1\mathfrak{n}^{-1}\) is an ideal relatively prime to \((\mathfrak{a};\mathfrak{b})\), \NFolio{N95b}{197}and then we can choose from \(u\) a number \(a\) that is \Sp{relatively prime to} \((\mathfrak{a};\mathfrak{b})\), since every ideal \(u\) can be turned into a principal ideal \(za=uv\) by multiplying it by an ideal \(v\) relatively prime to \((\mathfrak{a};\mathfrak{b})\) (D. p. 559). At the same time we have \(a\mathfrak{n}=v\omega_1>z\omega_1\), so multiplying any number \(\pi_1\) of the module \(\mathfrak{n}\) by \(a\) turns it into a number
\[a\pi_1=c\omega_1,\tag{53}\]
where \(c\), like \(a\), is contained in \(z\). Further, since \(\omega_1\) is a number in \(\mathfrak{n}\), it follows from 3 that there are numbers \(\omega_2\), \(\omega_3\ldots\omega_n\) in the respective modules \(\mathfrak{p}_2\), \(\mathfrak{p}_3\ldots\mathfrak{p}_n\) that satisfy the congruence
\[\omega_1+\omega_2+\omega_3+\cdots+\omega_n\equiv0\Mod{\mathfrak{b}},\tag{54}\]
and hence form with \(\omega_1\) a particular solution of the congruence (39). Now take any solution \(L\) of the latter, determine from the number \(\pi_1\) in it the corresponding integer \(c\) by (53), and set
\[\varrho_\nu=a\pi_\nu-c\omega_\nu.\tag{55}\]
Then \(\varrho_1=0\), and the \(n-1\) numbers \(\varrho_2\), \(\varrho_3\ldots\varrho_n\), which lie respectively in \(\mathfrak{p}_2\), \(\mathfrak{p}_3\ldots\mathfrak{p}_n\), form a solution \(M\) of the congruence (48), as we see by multiplying the congruences (39), (54) by the integers \(a\), \(c\) and subtracting. Now take any \(n\) solutions \(L'\), \(L''\ldots L^{(n)}\) of the congruence (39) that generate the determinant \(\lambda\) in (40), and put corresponding primes on the numbers \(c\) and the solutions \(M\) derived from them by (53) and (55). By known theorems we then have
\[\begin{aligned}a^n\lambda&=\begin{vmatrix}c'\omega_1, & a\pi_2' & \ldots & a\pi_n'\\c''\omega_1, & a\pi_2'' & \ldots & a\pi_n''\\\hdotsfor{4}\\c^{(n)}\omega_1, & a\pi_2^{(n)} & \ldots & a\pi_n^{(n)}\end{vmatrix}=\begin{vmatrix}a\pi_1', & \varrho_2' & \ldots & \varrho_n'\\a\pi_1'', & \varrho_2'' & \ldots & \varrho_n''\\\hdotsfor{4}\\a\pi_1^{(n)}, & \varrho_2^{(n)} & \ldots & \varrho_n^{(n)}\end{vmatrix}\\&=a(\pi_1'\mu'+\pi_1''\mu''+\cdots+\pi_1^{(n)}\mu^{(n)}),\end{aligned}\]
where \(\mu'\), \(\mu''\ldots\mu^{(n)}\) denote determinants \(\mu\) of the form (49), and hence are contained in \((\mathfrak{a}_1;\mathfrak{b})\mathfrak{q}\) by (50). Since further the factors \(\pi_1\) lie in \(\mathfrak{n}=(\mathfrak{p}_1;\mathfrak{a}_1)\mathfrak{p}_1\), the products \(\pi_1\mu\) and \(a\pi_1\mu\) lie in \((\mathfrak{a};\mathfrak{b})\mathfrak{p}\) by (45), (51). Thus the preceding equation first gives \(a^n\lambda\mathfrak{p}^{-1}>(\mathfrak{a};\mathfrak{b})\), and so, since \(a^n\), like \(a\), is relatively prime to \((\mathfrak{a};\mathfrak{b})\), we also have \(\lambda\mathfrak{p}^{-1}>(\mathfrak{a};\mathfrak{b})\), hence also
\[\sum\lambda\mathfrak{p}^{-1}>(\mathfrak{a};\mathfrak{b}),\tag{56}\]
from which, together with (52), theorem (42) follows, which was to be proved.~---

This theorem is most often applied \NFolio{N95b}{198}when the simple modules \(\mathfrak{p}_\nu\) in the representation (17) are expressed, as in (5), in the form
\[\mathfrak{p}_\nu=x_\nu\alpha_\nu,\tag{57}\]
where \(x_\nu\) denotes an ideal fraction and \(\alpha_\nu\) a nonzero number; the representation (17) then takes the following form:
\[\mathfrak{a}=(\mathfrak{a}-\mathfrak{b})+x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n.\tag{58}\]
At the same time, if we set \(\pi_\nu=a_\nu\alpha_\nu\), the congruence (39) becomes
\[a_1\alpha_1+a_2\alpha_2+\cdots+a_n\alpha_n\equiv0\Mod{\mathfrak{b}},\tag{59}\]
where \(a_1\), \(a_2\ldots a_n\) denote numbers contained respectively in the ideal fractions \(x_1\), \(x_2\ldots x_n\). Now if from any \(n\) such solutions of the congruence (59), distinguished by primes, we form the determinant
\[A=\sum\pm a_1'a_2''\ldots a_n^{(n)}\tag{60}\]
and set, for brevity,
\[X=x_1x_2\ldots x_n,\tag{61}\]
our theorem (42) takes, by (40) and (41), the form
\[(\mathfrak{a};\mathfrak{b})X=\sum zA,\tag{62}\]
in which only numbers and ideal fractions of the field \(Z\) occur.~---

Before going on, we want to note that theorem (42) could obviously also serve as a \Sp{definition} of the symbol \((\mathfrak{a};\mathfrak{b})\). Since the ideals \(\lambda\mathfrak{p}^{-1}\) are entirely independent of the \Sp{order} of the simple modules \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_n\) in the system \(\mathfrak{P}\), this definition has the advantage over the earlier one (in \Go{en-N95b-s2}{§ 2}) that invariance is easier to prove. For considerations quite similar to those used in the proof above show at once that the greatest common divisor of all the ideals \(\lambda\mathfrak{p}^{-1}\) corresponding to the system \(\mathfrak{P}\) does not change when any simple module divisible by \(\mathfrak{a}\) is added to \(\mathfrak{P}\), and from this it follows, as before (\Go{en-N95b-s2}{§ 2}), that this greatest common divisor is also independent of the \Sp{choice} of the complete system \(\mathfrak{P}\). We can also plainly make the definition fully invariant even \Sp{before} proving this, by defining \((\mathfrak{a};\mathfrak{b})\) as the greatest common divisor of all the ideals \(\lambda\mathfrak{p}^{-1}\) corresponding to \Sp{all} complete systems \(\mathfrak{P}\).

Our earlier definition of \((\mathfrak{a};\mathfrak{b})\), on the other hand, has the advantage that it does not need the determinants \(\lambda\) at all and rests solely on \NFolio{N95b}{199}forming modules. If we further want to make it invariant from the start, we will again define \((\mathfrak{a};\mathfrak{b})\) as the greatest common divisor of all the products
\[\frac{\mathfrak{p}_1-\mathfrak{a}_1}{\mathfrak{p}_1}\cdot\frac{\mathfrak{p}_2-\mathfrak{a}_2}{\mathfrak{p}_2}\cdots\frac{\mathfrak{p}_n-\mathfrak{a}_n}{\mathfrak{p}_n}\]
corresponding to \Sp{all} sequences of simple modules \(\mathfrak{p}_1\), \(\mathfrak{p}_2\ldots\mathfrak{p}_n\) suitable for the representation (17). Still, in simplicity both definitions of \((\mathfrak{a};\mathfrak{b})\) fall extraordinarily far short of the definition of the old symbol \((\mathfrak{a},\mathfrak{b})\), which rests directly on considering the numbers contained in the modules \(\mathfrak{a}\), \(\mathfrak{b}\) (D. p. 509). Having looked in vain for a similar simplification for many years, I can only express the wish that someone else may succeed in finding one.

\Head{\SecMark{N95b-s5}{§ 5}§ 5.}
We now turn to the theorems that deal chiefly with \Sp{finite} modules. We will often have to use the following theorem from the general theory of modules:
\[(\varrho+\sigma)\mathfrak{m}>\varrho\mathfrak{m}+\sigma\mathfrak{m}.\tag{63}\]
It obviously holds for any two numbers \(\varrho\), \(\sigma\) and any module \(\mathfrak{m}\); for as \(\mu\) runs through the numbers of the module \(\mathfrak{m}\), every number of the module on the left has the form \((\varrho+\sigma)\mu=\varrho\mu+\sigma\mu\), and hence lies in the module on the right as well\Fn{Cf. D. p. 501, where this almost self-evident theorem should nonetheless have been mentioned.}; it is also clear that the same theorem holds for sums of arbitrarily many terms. After this preliminary remark, we state the following theorem, which forms the basis of our investigation (cf. D. p. 516).

I. \Sp{If the last of the three modules} \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) \Sp{is simple, we can set}
\[(\mathfrak{c}+\mathfrak{a})-\mathfrak{b}=\mathfrak{q}+(\mathfrak{a}-\mathfrak{b}),\tag{64}\]
\Sp{where} \(\mathfrak{q}\) \Sp{is a simple module or} \(=0\).

To prove this, we set, for brevity\Fn{I take this notation for the modules, with primes and indices, from a paper not yet published on the group of 28 modules that arise from three arbitrary modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) and are distributed over nine different levels (cf. D., notes on pp. 499, 510).}, \NFolio{N95b}{200}\[\mathfrak{a}''=(\mathfrak{c}+\mathfrak{a})-(\mathfrak{a}+\mathfrak{b}),\tag{65}\]
\[\mathfrak{b}_1=\mathfrak{a}''-\mathfrak{b}=(\mathfrak{c}+\mathfrak{a})-\mathfrak{b},\tag{66}\]
\[\mathfrak{c}_1=\mathfrak{a}''-\mathfrak{c}=\mathfrak{c}-(\mathfrak{a}+\mathfrak{b}).\tag{67}\]
By a theorem of the general theory of modules (D. p. 499), we then have
\[\mathfrak{a}''=\mathfrak{c}_1+\mathfrak{a}=\mathfrak{b}_1+\mathfrak{a},\tag{68}\]
and the equation (64) to be proved reads
\[\mathfrak{b}_1=\mathfrak{q}+(\mathfrak{a}-\mathfrak{b}).\tag{69}\]
Now we first note that there are always two numbers \(\varrho\), \(\sigma\) satisfying the three conditions
\[\varrho+\sigma=1,\quad \varrho\mathfrak{c}_1>\mathfrak{b}_1,\quad \sigma\mathfrak{c}_1>\mathfrak{a}.\tag{70}\]
This is immediately clear if \(\mathfrak{c}_1=0\), since the last two conditions are then satisfied of themselves. In the opposite case, \(\mathfrak{c}_1\), as a multiple of \(\mathfrak{c}\), is also simple (by \Go{en-N95b-s2}{§ 2}, I); and since (68) gives \(\mathfrak{c}_1>\mathfrak{b}_1+\mathfrak{a}\) and hence \(z>\mathfrak{b}_1\mathfrak{c}_1^{-1}+\mathfrak{a}\mathfrak{c}_1^{-1}\), we can write \(1=\varrho+\sigma\), because the number 1 is contained in \(z\), with the numbers \(\varrho\), \(\sigma\) lying respectively in \(\mathfrak{b}_1\mathfrak{c}_1^{-1}\), \(\mathfrak{a}\mathfrak{c}_1^{-1}\) and so satisfying (70). Now however these numbers are chosen, it follows easily that the module
\[\mathfrak{q}=\varrho\mathfrak{c}_1,\tag{71}\]
which is obviously simple or \(=0\), satisfies our theorem (69). For applying the lemma (63) to the case \(\mathfrak{m}=\mathfrak{c}_1\) and using (70) gives \(\mathfrak{c}_1>\mathfrak{q}+\mathfrak{a}\), and since by (70) we also have \(\mathfrak{q}>\mathfrak{b}_1\), it follows from (68) that
\[\mathfrak{a}''=\mathfrak{c}_1+\mathfrak{a}>\mathfrak{q}+\mathfrak{a}>\mathfrak{b}_1+\mathfrak{a}=\mathfrak{a}'',\]
so that
\[\mathfrak{a}''=\mathfrak{q}+\mathfrak{a},\]
and consequently, by (66),
\[\mathfrak{b}_1=\mathfrak{a}''-\mathfrak{b}=(\mathfrak{q}+\mathfrak{a})-\mathfrak{b}.\]
But if we bear in mind that \(\mathfrak{q}>\mathfrak{b}_1>\mathfrak{b}\), then a theorem of the general theory of modules (D. p. 498) also gives equation (69), which was to be proved. This immediately gives the following theorem:

II. \Sp{Every multiple of a sum of} \(n\) \Sp{simple modules can be represented as a sum of at most} \(n\) \Sp{simple modules}.

For this was already proved in the case \(n=1\) (\Go{en-N95b-s2}{§ 2}, I), and if the theorem holds for every multiple \(\mathfrak{a}-\mathfrak{b}\) of a sum \(\mathfrak{a}\) \NFolio{N95b}{201}of \(n\) simple modules, then by the preceding theorem it also holds for every multiple \((\mathfrak{c}+\mathfrak{a})-\mathfrak{b}\) of a sum \(\mathfrak{c}+\mathfrak{a}\) of \((n+1)\) simple modules, and hence in general, which was to be proved.

But it is worth following the directions of the preceding theorem to work out the actual form of any multiple \(\mathfrak{a}-\mathfrak{b}\) of a sum
\[\mathfrak{a}=\mathfrak{p}_1+\mathfrak{p}_2+\cdots+\mathfrak{p}_n\tag{72}\]
of \(n\) simple modules \(\mathfrak{p}_\nu\). Since \(\mathfrak{a}=\mathfrak{a}+(\mathfrak{a}-\mathfrak{b})\) always holds, we can apply the notation (17), (18) used in our earlier investigation (\Go{en-N95b-s2}{§ 2}) to this case as well. If we set, in addition, for brevity,
\[\mathfrak{a}_{\nu-1}'=\mathfrak{p}_\nu+\mathfrak{p}_{\nu+1}+\cdots+\mathfrak{p}_n=\mathfrak{p}_\nu+\mathfrak{a}_\nu',\quad \mathfrak{a}_0'=\mathfrak{a},\quad \mathfrak{a}_n'=0,\tag{73}\]
then (by D. p. 498), since \(\mathfrak{a}_\nu'>\mathfrak{a}\), we have
\[\mathfrak{a}_\nu=(\mathfrak{a}-\mathfrak{b})+\mathfrak{a}_\nu'=\mathfrak{a}-(\mathfrak{b}+\mathfrak{a}_\nu'),\quad \mathfrak{a}_\nu+\mathfrak{b}=\mathfrak{b}+\mathfrak{a}_\nu',\]
and therefore, since \(\mathfrak{p}_\nu>\mathfrak{a}\),
\[\mathfrak{p}_\nu-\mathfrak{a}_\nu=\mathfrak{p}_\nu-(\mathfrak{b}+\mathfrak{a}_\nu')=\mathfrak{p}_\nu-(\mathfrak{a}_\nu+\mathfrak{b}).\]
So if we replace the modules and numbers \(\mathfrak{a}\), \(\mathfrak{c}\), \(\mathfrak{q}\), \(\varrho\), \(\sigma\) in the preceding Theorem I and its proof by \(\mathfrak{a}_\nu'\), \(\mathfrak{p}_\nu\), \(\mathfrak{q}_\nu\), \(\varrho_\nu\), \(\sigma_\nu\), respectively, we have by (66), (67), (70)
\[\mathfrak{b}_1=\mathfrak{a}_{\nu-1}'-\mathfrak{b},\quad \mathfrak{c}_1=\mathfrak{p}_\nu-\mathfrak{a}_\nu=(\mathfrak{p}_\nu;\mathfrak{a}_\nu)\mathfrak{p}_\nu\tag{74}\]
and
\[\varrho_\nu+\sigma_\nu=1,\quad \mathfrak{q}_\nu=\varrho_\nu\mathfrak{c}_1>\mathfrak{b}_1,\quad \sigma_\nu\mathfrak{c}_1>\mathfrak{a}_\nu',\tag{75}\]
and by (69) we get
\[\mathfrak{a}_{\nu-1}'-\mathfrak{b}=\mathfrak{q}_\nu+(\mathfrak{a}_\nu'-\mathfrak{b}),\]
from which, since \(\mathfrak{a}_n'-\mathfrak{b}=0\), the representation
\[\mathfrak{a}-\mathfrak{b}=\mathfrak{q}_1+\mathfrak{q}_2+\cdots+\mathfrak{q}_n\tag{76}\]
follows.

Suppose further that the simple modules \(\mathfrak{p}_\nu\) are given as in (5) in the form
\[\mathfrak{p}_\nu=x_\nu\alpha_\nu,\tag{77}\]
where \(x_\nu\) denotes an ideal fraction and \(\alpha_\nu\) a nonzero number. Then we can always choose a number \(c_\nu^{(\nu)}\) of the field \(Z\) and an ideal fraction \(y_\nu\) so that
\[y_\nu c_\nu^{(\nu)}=(\mathfrak{p}_\nu;\mathfrak{a}_\nu)x_\nu\tag{78}\]
and hence, by (74), (77),
\[\mathfrak{c}_1=y_\nu c_\nu^{(\nu)}\alpha_\nu.\tag{79}\]
\NFolio{N95b}{202}For if \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)\) is nonzero we can, for example, set \(c_\nu^{(\nu)}=1\), while if \((\mathfrak{p}_\nu;\mathfrak{a}_\nu)=0\) we also have \(c_\nu^{(\nu)}=0\), but \(y_\nu\) can be chosen arbitrarily, for example \(=z\). Now if we have made any choice of \(c_\nu^{(\nu)}\) and \(y_\nu\), and set, in view of (75),
\[\beta_\nu=c_\nu^{(\nu)}\alpha_\nu\varrho_\nu=c_\nu^{(\nu)}\alpha_\nu-c_\nu^{(\nu)}\alpha_\nu\sigma_\nu,\tag{80}\]
then we have
\[\mathfrak{q}_\nu=\varrho_\nu\mathfrak{c}_1=y_\nu\beta_\nu.\tag{81}\]
Further, since by (75) we have \(\sigma_\nu\mathfrak{c}_1>\mathfrak{a}_\nu'\), and hence by (79), (73), (77)
\[y_\nu c_\nu^{(\nu)}\alpha_\nu\sigma_\nu>x_{\nu+1}\alpha_{\nu+1}+\cdots+x_n\alpha_n\]
and thus
\[zc_\nu^{(\nu)}\alpha_\nu\sigma_\nu>y_\nu^{-1}x_{\nu+1}\alpha_{\nu+1}+\cdots+y_\nu^{-1}x_n\alpha_n,\]
we can set
\[-c_\nu^{(\nu)}\alpha_\nu\sigma_\nu=c_{\nu+1}^{(\nu)}\alpha_{\nu+1}+\cdots+c_n^{(\nu)}\alpha_n\]
and consequently, by (80),
\[\beta_\nu=c_\nu^{(\nu)}\alpha_\nu+c_{\nu+1}^{(\nu)}\alpha_{\nu+1}+\cdots+c_n^{(\nu)}\alpha_n,\tag{82}\]
where the numbers \(c_\mu^{(\nu)}\) are contained in \(y_\nu^{-1}x_\mu\), and hence satisfy the conditions
\[y_\nu c_\mu^{(\nu)}>x_\mu,\tag{83}\]
which by (78) also hold for the case \(\mu=\nu\). Finally, if we take the product of the \(n\) equations (78) and set, for brevity,
\[X=x_1x_2\ldots x_n,\quad Y=y_1y_2\ldots y_n\tag{84}\]
and
\[C=c_1'c_2''\ldots c_n^{(n)},\tag{85}\]
then by (30) we have the theorem, valid in all cases,
\[(\mathfrak{a};\mathfrak{b})X=YC,\tag{86}\]
and equations (72), (76) become, by (77), (81),
\[\mathfrak{a}=x_1\alpha_1+x_2\alpha_2+\cdots+x_n\alpha_n\tag{87}\]
and
\[\mathfrak{a}-\mathfrak{b}=y_1\beta_1+y_2\beta_2+\cdots+y_n\beta_n.\tag{88}\]

\NFolio{N95b}{203}To explain, we add that the representation of \(\mathfrak{q}_\nu\) in equations (81), (82), (83) does follow more simply from just the one condition \(\mathfrak{q}_\nu>\mathfrak{b}_1=\mathfrak{a}_{\nu-1}'-\mathfrak{b}\) in (75); but from this, even if we bring in the other two conditions (75), we could not then infer the important relation (78), and hence the theorem (86), at least not without the additional assumption that the system of the \(n\) numbers \(\alpha_\nu\) is \Sp{irreducible} with respect to the field \(Z\) (D. p. 466). Let this remark also serve as the transition to the following fundamental theorem (cf. D. p. 518):

III. \Sp{If} \(n\) \Sp{numbers, and no more, can be chosen from the finite module} \(\mathfrak{a}\) \Sp{so as to form a system irreducible with respect to} \(Z\), \Sp{then} \(\mathfrak{a}\) \Sp{can be represented as a sum of} \(n\) \Sp{simple modules}.

To prove this, we choose from \(\mathfrak{a}\) a system of \(n\) numbers \(\alpha_1\), \(\alpha_2\ldots\alpha_n\) irreducible with respect to \(Z\); then any number \(\alpha\) in \(\mathfrak{a}\) is of the form
\[\alpha=h_1\alpha_1+h_2\alpha_2+\cdots+h_n\alpha_n,\]
where the coefficients \(h_\nu\) denote numbers of the field \(Z\) (D. p. 467). Further, since \(\mathfrak{a}\) is a finite module, and therefore of the form
\[\mathfrak{a}=[\alpha_1',\alpha_2'\ldots\alpha_m']\]
(D. p. 494), once each of the \(m\) basis numbers \(\alpha_\mu'\) has been written in the form just given,
\[\alpha_\mu'=h_1^{(\mu)}\alpha_1+h_2^{(\mu)}\alpha_2+\cdots+h_n^{(\mu)}\alpha_n,\]
we can, as is well known, choose a nonzero number \(a\) so that all \(mn\) products \(ah_\nu^{(\mu)}\) are integers of the field \(Z\), and hence contained in \(z\). Now if we set \(\alpha_\nu=a\omega_\nu\) and
\[\mathfrak{o}=z\omega_1+z\omega_2+\cdots+z\omega_n,\]
it is clear that the \(m\) basis numbers \(\alpha_\mu'\) are contained in \(\mathfrak{o}\); thus \(\mathfrak{a}\) is divisible by \(\mathfrak{o}\), and since \(\mathfrak{o}\) is a sum of \(n\) simple modules, by the preceding Theorem II the same is true of \(\mathfrak{a}\), which was to be proved.

It hardly needs saying that \(\mathfrak{a}\) cannot be represented as a sum of fewer than \(n\) simple modules either, since otherwise any \(n\) numbers in \(\mathfrak{a}\) would form a system reducible with respect to \(Z\) (D. p. 468). We close our investigation by proving the following theorem (cf. D. pp. 521--523):

\NFolio{N95b}{204}IV. \Sp{If the two finite modules} \(\mathfrak{a}\), \(\mathfrak{b}\) \Sp{are represented as sums of simple modules in the form}
\[\mathfrak{a}=\sum^{\nu}x_\nu\alpha_\nu=x_1\alpha_1+\cdots+x_n\alpha_n\tag{89}\]
\[\mathfrak{b}=\sum^{\mu}y_\mu\beta_\mu=y_1\beta_1+\cdots+y_m\beta_m,\tag{90}\]
\Sp{where} \(x_\nu\), \(y_\mu\) \Sp{denote ideal fractions and} \(\alpha_\nu\), \(\beta_\mu\) \Sp{nonzero numbers, then the necessary and sufficient conditions for the divisibility}
\[\mathfrak{b}>\mathfrak{a}\tag{91}\]
\Sp{consist of} \(m\) \Sp{equations of the form}
\[\beta_\mu=\sum^{\nu}c_{\mu,\nu}\alpha_\nu=c_{\mu,1}\alpha_1+\cdots+c_{\mu,n}\alpha_n,\tag{92}\]
\Sp{where the} \(mn\) \Sp{numbers} \(c_{\mu,\nu}\) \Sp{satisfy the conditions}
\[y_\mu c_{\mu,\nu}>x_\nu.\tag{93}\]
\Sp{If, further, the system of the} \(n\) \Sp{numbers} \(\alpha_\nu\) \Sp{is irreducible with respect to} \(Z\), \Sp{and we set}
\[X=x_1x_2\ldots x_n,\tag{94}\]
\Sp{then}
\[(\mathfrak{a};\mathfrak{b})X=\sum Y_\sigma C_\sigma,\tag{95}\]
\Sp{where the sum of modules is to be taken over all combinations} \(\sigma\) \Sp{of} \(n\) \Sp{numbers} \(\mu=1'\), \(2'\ldots n'\) \Sp{from the sequence} \(1\), \(2\ldots m\), \Sp{and we set accordingly}
\[Y_\sigma=y_{1'}y_{2'}\ldots y_{n'}\tag{96}\]
\[C_\sigma=\sum\pm c_{1',1}c_{2',2}\ldots c_{n',n}.\tag{97}\]

The first part of this theorem is easy to prove. For if the divisibility (91) is to hold, we must also have \(y_\mu\beta_\mu>\mathfrak{a}\), and hence
\[z\beta_\mu>\mathfrak{a}y_\mu^{-1}=\sum^{\nu}y_\mu^{-1}x_\nu\alpha_\nu,\]
which shows that there are numbers \(c_{\mu,\nu}\) satisfying (92), (93). Conversely, if these conditions are satisfied, the lemma (63) gives \NFolio{N95b}{205}\[y_\mu\beta_\mu=y_\mu\sum^{\nu}c_{\mu,\nu}\alpha_\nu>\sum^{\nu}y_\mu c_{\mu,\nu}\alpha_\nu>\sum^{\nu}x_\nu\alpha_\nu=\mathfrak{a},\]
so that we also have \(\mathfrak{b}>\mathfrak{a}\), which was to be shown. The second part can be proved in different ways. We can either transform the module \(\mathfrak{b}\) (by II) into a sum of at most \(n\) simple modules and use theorem (86) proved there, or rely directly on the determinant theorem (62) in \Go{en-N95b-s4}{§ 4}. Leaving the reader to carry out the first proof (cf. D. pp. 519--523), we turn at once to the second and consider all solutions \(L\) of the congruence
\[a_1\alpha_1+a_2\alpha_2+\cdots+a_n\alpha_n\equiv0\Mod{\mathfrak{b}},\tag{98}\]
which agrees with (59), in \(n\) numbers \(a_\nu\) belonging to the respective ideal fractions \(x_\nu\). Now by (90) this congruence is equivalent to the existence of \(m\) numbers \(b_\mu\) that are contained respectively in the ideal fractions \(y_\mu\) and satisfy the equation
\[\sum^{\nu}a_\nu\alpha_\nu=\sum^{\mu}b_\mu\beta_\mu.\tag{99}\]
By (92) and the irreducibility of the system of the \(n\) numbers \(\alpha_\nu\), this equation splits into \(n\) equations of the form
\[a_\nu=\sum^{\mu}b_\mu c_{\mu,\nu}.\tag{100}\]
Conversely, it follows from (92), (93), (90) that every arbitrary system of \(m\) numbers \(b_\mu\) chosen from the ideal fractions \(y_\mu\) generates by (100) a system of \(n\) numbers \(a_\nu\) that belong to the respective ideal fractions \(x_\nu\) and at the same time form a solution \(L\) of the congruence (98). Now consider (as in \Go{en-N95b-s4}{§ 4}) any system of \(n\) such solutions \(L'\), \(L''\ldots L^{(n)}\), which, like the corresponding numbers \(a_\nu\), \(b_\mu\), we distinguish by primes. It follows from (100) that the determinant formed from the \(n^2\) numbers \(a_\nu^{(\nu')}\) is
\[A=\sum^{\sigma}B_\sigma C_\sigma,\tag{101}\]
where the sum extends over all the combinations \(\sigma\) named in the theorem, and every determinant \(B_\sigma\) is formed from the numbers \(b_\mu^{(\nu)}\) in the same way as \(C_\sigma\) is formed from the numbers \(c_{\mu,\nu}\) in (97). Now since each number \(b_\mu^{(\nu)}\) is contained in \(y_\mu\), each term of the determinant \(B_\sigma\) and hence the determinant itself is contained in the product \(Y_\sigma\) defined in (96), so \(zB_\sigma>Y_\sigma\); thus \NFolio{N95b}{206}by (101) and the lemma (63) we have
\[zA>\sum^{\sigma}zB_\sigma C_\sigma>\sum^{\sigma}Y_\sigma C_\sigma,\tag{102}\]
and hence by (62) also
\[(\mathfrak{a};\mathfrak{b})X>\sum^{\sigma}Y_\sigma C_\sigma.\tag{103}\]

If all the determinants \(C_\sigma\) vanish (which includes the case \(m<n\)), then, as is well known (D. p. 469), any \(n\) of the \(m\) numbers \(\beta_\mu\) in (92) form a reducible system with respect to \(Z\), and hence so do any \(n\) numbers of the module \(\mathfrak{b}\) in (90). But since in general \((\mathfrak{a},\mathfrak{b})\mathfrak{a}>\mathfrak{b}\) (D. p. 511), we must certainly have \((\mathfrak{a},\mathfrak{b})=0\) in this case: otherwise any irreducible system of \(n\) numbers \(\alpha_\nu'\) contained in \(\mathfrak{a}\), such as certainly exists by (89), would, on multiplication by \((\mathfrak{a},\mathfrak{b})\), become an equally irreducible system of \(n\) numbers in \(\mathfrak{b}\); thus by (33) we also have \((\mathfrak{a};\mathfrak{b})=0\). But this also follows directly from (103), and so our theorem (95) is correct in this case.

But if the determinants \(C_\sigma\) do not all vanish, then the sum of modules
\[e=\sum^{\sigma}Y_\sigma C_\sigma\tag{104}\]
contained in \(Z\) is also nonzero, and so is (by \Go{en-N95b-s1}{§ 1}) an ideal fraction; and by (102) \(Ae^{-1}\) is always an ideal (provided \(A\) does not vanish). Now if \(p\) denotes any given prime ideal, it follows from
\[\sum^{\sigma}Y_\sigma C_\sigma e^{-1}=z\]
that there is at least one combination \(\sigma\) --- let us say it consists of the first \(n\) indices \(\nu=1\), \(2\ldots n\) --- for which the corresponding ideal \(Y_\sigma C_\sigma e^{-1}\) is \Sp{not} divisible by \(p\). For each such index \(\nu\) we now form, by (100), a solution \(L^{(\nu)}\) of the congruence (98) by setting all \(m\) numbers \(b_\mu=0\) with the single exception of the number \(b_\nu\), for which we choose a number \(b_\nu^{(\nu)}\) of the ideal fraction \(y_\nu\) still to be specified. By (100) this system of \(m\) numbers \(b_\mu\) generates a solution \(L^{(\nu)}\) of the congruence (98) consisting of the \(n\) numbers
\[a_1^{(\nu)}=b_\nu^{(\nu)}c_{\nu,1},\quad a_2^{(\nu)}=b_\nu^{(\nu)} c_{\nu,2}\ldots a_n^{(\nu)}=b_\nu^{(\nu)}c_{\nu,n}.\]
If we do the same for each of the \(n\) indices \(1\), \(2\ldots n\) of the combination \(\sigma\), then we get \(n\) solutions \(L'\), \(L''\ldots L^{(n)}\) of the congruence (98), and \NFolio{N95b}{207}by (101) the determinant that corresponds to them consists of a single term:
\[A=B_\sigma C_\sigma,\]
where
\[B_\sigma=b_1'b_2''\ldots b_n^{(n)},\quad C_\sigma=\sum\pm c_{1,1}c_{2,2}\ldots c_{n,n}.\]
But we can now choose each number \(b_\nu^{(\nu)}\) from the corresponding simple module or ideal fraction \(y_\nu\) (by \Go{en-N95b-s2}{§ 2}, I) so that the ideal \(b_\nu^{(\nu)}y_\nu^{-1}\), and hence also the product \(B_\sigma Y_\sigma^{-1}\) of these \(n\) ideals, is \Sp{not} divisible by \(p\). If we denote this product by \(q\), then \(zB_\sigma=qY_\sigma\), and hence
\[Ae^{-1}=B_\sigma C_\sigma e^{-1}=q\cdot Y_\sigma C_\sigma e^{-1},\]
and consequently the ideal \(Ae^{-1}\) is also \Sp{not} divisible by the prime ideal \(p\). We have thus obviously proved that \(z=\sum Ae^{-1}\) is the greatest common divisor of \Sp{all} the ideals \(Ae^{-1}\), and hence that
\[\sum zA=e\]
as well. By (62) and (104) this is just another form of our theorem (95), which was to be proved.

In the case \(m=n\), which occurs most often in applications, our theorem (95) obviously takes the form
\[(\mathfrak{a};\mathfrak{b})X=YC,\tag{105}\]
where
\[Y=y_1y_2\ldots y_n\tag{106}\]
and
\[C=\sum\pm c_{1,1}c_{2,2}\ldots c_{n,n}\tag{107}\]
(cf. D. p. 523).~---

Now that the most important theorems about the new symbol \((\mathfrak{a};\mathfrak{b})\) have been proved, we conclude with the following remarks. We already mentioned above (at the end of \Go{en-N95b-s2}{§ 2}) that the relation of the modules \(\mathfrak{a}\), \(\mathfrak{b}\) to the field \(Z\) or to the system \(z\) of all integers contained in \(Z\) really ought to be included in this symbol. The simplest way to do this would be to replace the sign \((\mathfrak{a};\mathfrak{b})\) by, say, \((\mathfrak{a},\mathfrak{b},z)\), where \(\mathfrak{a}\), \(\mathfrak{b}\) always denote modules with property (2). In the present paper we could leave this out for brevity, because the modules \(\mathfrak{a}\), \(\mathfrak{b}\) were all referred to this one field \(Z\) alone. The \NFolio{N95b}{208}more precise notation \((\mathfrak{a},\mathfrak{b},z)\) becomes necessary, however, when several such fields are considered. Suppose, for example, that \(Z\) is a divisor of a field \(\Omega\) of finite degree, and \(\mathfrak{o}\) is the system of all integers contained in \(\Omega\). Then every module \(\mathfrak{a}\) that satisfies \(\mathfrak{o}\mathfrak{a}=\mathfrak{a}\) also has property (2), since \(z>\mathfrak{o}\). Thus two such modules \(\mathfrak{a}\), \(\mathfrak{b}\) generate an ideal \((\mathfrak{a},\mathfrak{b},\mathfrak{o})\) of the field \(\Omega\) and at the same time an ideal \((\mathfrak{a},\mathfrak{b},z)\) of the field \(Z\), and our theorem (31) is only a special case of the general theorem
\[(\mathfrak{a},\mathfrak{b},z)=\mathfrak{N}(\mathfrak{a},\mathfrak{b},\mathfrak{o}),\tag{108}\]
where \(\mathfrak{N}\) is the sign for the \Sp{partial norm} of numbers or ideals of the field \(\Omega\) taken with respect to \(Z\). But a detailed account of these investigations, which were also mentioned in the introduction, must be left to a separate paper.

Braunschweig, February 4, 1895.

\UnitStart{G97}{1}{1897a. Divisors That Are Normal}{1}
\Source{\emph{Mathematische Annalen} 48 (1897), pp.~548–561}
\NFolio{G97}{548}\ChapTitle{On Groups All of Whose Divisors Are Normal Divisors.}
\Center{By R. Dedekind in Braunschweig.}
The present investigation, which I began and finished in the first weeks of the fall of 1895, was prompted by the question of finding all number fields of finite degree whose divisors are all normal fields. If \(R\) is the group of all permutations \(\varphi\) of a normal field \(\Omega\), then, as is well known, to each group \(S\) that is a divisor of \(R\) there corresponds a definite field \(\Omega'\), namely the collection of all the numbers in \(\Omega\) that are left fixed by every permutation of the group \(S\); and conversely, to every divisor of \(\Omega\), that is, every field \(\Omega'\) contained in \(\Omega\), there corresponds a definite group \(S\) contained as a divisor in \(R\). The condition for \(\Omega'\) to be a normal field in its own right, however, is that \(S\) be a \emph{normal divisor}\Fn{This term, which H. Weber introduced in his \emph{Lehrbuch der Algebra} (vol. I, 1895, p. 511), seems to me more suitable for several reasons than the usual terms \emph{distinguished}, \emph{invariant}, or \emph{proper} divisor. I used the last of these in my Göttingen lectures (1857–1858), following an expression of Galois’s. If \(R\), \(S\) are any two related groups, that is, groups that have a common multiple, and \(\varphi\) denotes any element of \(R\), then for algebraic reasons it is advisable to call the greatest common divisor of all the groups \(\varphi^{-1}S\varphi\) the \emph{norm} of \(S\) with respect to \(R\).} of \(R\), so that we always have
\[\varphi^{-1}S\varphi=S, \quad S\varphi=\varphi S,\tag{1}\]
where \(\varphi\) denotes an arbitrary element of the group \(R\). The part of the question above that concerns group theory thus comes down to finding the most general form of a group \(R\) all of whose divisors \(S\) are normal divisors of \(R\).

These groups \(R\) clearly include all Abelian groups, that is, groups whose elements are all permutable with one another. Their structure may be assumed to be sufficiently well known, so all that remains is to find the form of the non-Abelian \NFolio{G97}{549}groups \(R\), which I will call \emph{Hamiltonian} groups in what follows. For the simplest or smallest such group \(R\) is the group of order eight that contains six distinct elements of order four and that, because of its close ties to Hamilton’s famous creation of numbers, may be called the \emph{quaternion group \(Q\)}. We then come to a result that is surprising for how narrow its bounds are: the most general Hamiltonian group has the form
\[R=PQ,\tag{2}\]
where \(P\) denotes the Abelian group of all the elements in \(R\) that are permutable with every element of \(R\). This group \(P\) is subject to only two conditions: it must not contain a single element of order four, but it must contain the element of order two in the quaternion group \(Q\).

\Head{\SecMark{G97-s1}{§ 1. The Quaternion Group Q}§ 1.}
\Head{The Quaternion Group \(Q\).}
It can be defined (as in the introduction) as a \emph{group of order eight} \emph{that contains six distinct elements of order four;} these elements clearly form three pairs of mutually inverse elements and may be denoted by \(\alpha\), \(\alpha^{-1}\), \(\beta\), \(\beta^{-1}\), \(\gamma\), \(\gamma^{-1}\); besides the principal element \(1\), \(Q\) must finally contain an element \(\varepsilon\) of order two. Thus we have
\[\varepsilon^2=1,\tag{3}\]
\[\alpha^2=\alpha^{-2}=\beta^2=\beta^{-2}=\gamma^2=\gamma^{-2}=\varepsilon,\tag{4}\]
\[\varepsilon\alpha=\alpha\varepsilon=\alpha^{-1}, \quad \varepsilon\beta=\beta\varepsilon=\beta^{-1}, \quad \varepsilon\gamma=\gamma\varepsilon=\gamma^{-1},\tag{5}\]
\[\varepsilon\alpha^{-1}=\alpha^{-1}\varepsilon=\alpha, \quad \varepsilon\beta^{-1}=\beta^{-1}\varepsilon=\beta, \quad \varepsilon\gamma^{-1}=\gamma^{-1}\varepsilon=\gamma.\tag{6}\]
Now since the product \(\beta\gamma\) cannot be a power of \(\beta\) or \(\gamma\) (for otherwise we would have \(\gamma=\beta^{\pm 1}\)), it must be identical with one of the two remaining elements \(\alpha^{\pm 1}\). Clearly we may \emph{choose} the names of the elements of \(Q\) so that \(\beta\gamma=\alpha\); since this gives \(\beta\gamma\alpha=\alpha^2=\beta^2\) and \(\alpha\beta\gamma=\alpha^2=\gamma^2\), it follows that
\[\beta\gamma=\alpha, \quad \gamma\alpha=\beta, \quad \alpha\beta=\gamma.\tag{7}\]
It follows further from \((\beta\gamma)(\gamma\beta)=\beta(\gamma^2)\beta=\beta(\beta^2)\beta=\beta^4=1\) that \(\beta\gamma\) and \(\gamma\beta\) are inverse elements; from (7) we therefore get
\[\gamma\beta=\alpha^{-1}, \quad \alpha\gamma=\beta^{-1}, \quad \beta\alpha=\gamma^{-1}.\tag{8}\]
The products of the inverse elements also follow from (7) and (8):
\[\gamma^{-1}\beta^{-1}=\alpha^{-1}, \quad \alpha^{-1}\gamma^{-1}=\beta^{-1}, \quad \beta^{-1}\alpha^{-1}=\gamma^{-1},\tag{9}\]
\[\beta^{-1}\gamma^{-1}=\alpha, \quad \gamma^{-1}\alpha^{-1}=\beta, \quad \alpha^{-1}\beta^{-1}=\gamma.\tag{10}\]
\NFolio{G97}{550}Since, further,
\[\alpha\alpha^{-1}=\alpha^{-1}\alpha=\beta\beta^{-1}=\beta^{-1}\beta=\gamma\gamma^{-1}=\gamma^{-1}\gamma=1,\tag{11}\]
the preceding equations also give the products
\[\gamma\beta^{-1}=\gamma^{-1}\beta=\alpha, \quad \beta\gamma^{-1}=\beta^{-1}\gamma=\alpha^{-1},\tag{12}\]
\[\alpha\gamma^{-1}=\alpha^{-1}\gamma=\beta, \quad \gamma\alpha^{-1}=\gamma^{-1}\alpha=\beta^{-1},\tag{13}\]
\[\beta\alpha^{-1}=\beta^{-1}\alpha=\gamma, \quad \alpha\beta^{-1}=\alpha^{-1}\beta=\gamma^{-1}.\tag{14}\]

The composition table of the quaternion group is therefore as follows:
\[\begin{array}{c||c|c|c|c|c|c|c|c} & 1 & \varepsilon & \alpha^{-1} & \alpha & \beta^{-1} & \beta & \gamma^{-1} & \gamma\\ \hline\hline 1 & 1 & \varepsilon & \alpha^{-1} & \alpha & \beta^{-1} & \beta & \gamma^{-1} & \gamma\\ \hline \varepsilon & \varepsilon & 1 & \alpha & \alpha^{-1} & \beta & \beta^{-1} & \gamma & \gamma^{-1}\\ \hline \alpha & \alpha & \alpha^{-1} & 1 & \varepsilon & \gamma^{-1} & \gamma & \beta & \beta^{-1}\\ \hline \alpha^{-1} & \alpha^{-1} & \alpha & \varepsilon & 1 & \gamma & \gamma^{-1} & \beta^{-1} & \beta\\ \hline \beta & \beta & \beta^{-1} & \gamma & \gamma^{-1} & 1 & \varepsilon & \alpha^{-1} & \alpha\\ \hline \beta^{-1} & \beta^{-1} & \beta & \gamma^{-1} & \gamma & \varepsilon & 1 & \alpha & \alpha^{-1}\\ \hline \gamma & \gamma & \gamma^{-1} & \beta^{-1} & \beta & \alpha & \alpha^{-1} & 1 & \varepsilon\\ \hline \gamma^{-1} & \gamma^{-1} & \gamma & \beta & \beta^{-1} & \alpha^{-1} & \alpha & \varepsilon & 1\end{array}\]
where the cell determined by row \(\varphi\) and column \(\psi\) contains the product \(\varphi\psi\).~---

Instead of starting from the definition of the quaternion group \(Q\) above, we can also start from this one: \emph{the group \(Q\) is generated by two nonpermutable elements \(\alpha\), \(\beta\), for which the conditions}
\[\beta\alpha\beta=\alpha, \quad \alpha\beta\alpha=\beta\tag{15}\]
\emph{hold.} For if we introduce the third element \(\gamma=\alpha\beta\), these conditions take the form (7), from which all the other relations follow easily. Multiplying the first equation (7) by \(\alpha\) first gives \(\alpha^2=\beta\gamma\alpha=\alpha\beta\gamma\); taking the second and third equations (7) into account, we can therefore introduce the fourth element \(\varepsilon\) by putting
\[\varepsilon=\alpha^2=\beta^2=\gamma^2.\]
This element is consequently permutable with \(\alpha\), \(\beta\), \(\gamma\); the equation
\[(\beta\gamma)(\gamma\alpha)(\alpha\beta)=\alpha\beta\gamma,\]
which follows from (7), is therefore identical with \(\varepsilon^3=\varepsilon\), and hence with (3), from which the other equations, and thus all the compositions in the table, clearly follow. Since \NFolio{G97}{551}we have also assumed that the two generating elements \(\alpha\), \(\beta\) are not permutable, \(\gamma=\alpha\beta\) is different from \(\gamma^{-1}=\beta\alpha\), and so \(\varepsilon=\gamma^2\) is different from \(1\); that is, \(\varepsilon\) is of order two, and \(\alpha\), \(\beta\), \(\gamma\), \(\alpha^{-1}\), \(\beta^{-1}\), \(\gamma^{-1}\) are of order four. It is also easy to see that all these elements are distinct from one another.~---

But whether we start from one definition or the other and so arrive at the table above, this does not yet fully prove the \emph{existence} of the group \(Q\); as is well known, we still have to show that from \(\varphi\psi=\varphi\chi\), and likewise from \(\psi\varphi=\chi\varphi\), it always follows that \(\psi=\chi\), and that the associative law \((\varphi\psi)\chi=\varphi(\psi\chi)\) holds as well. The first property is indeed easy to see just by looking at the table, which contains only distinct elements in each row and in each column; but checking the associative law would be rather tedious, even though there are several ways to shorten the work. In such cases the simplest way to prove that a group defined by generating elements exists is usually to represent it as a divisor of a group \(G\) that is already known, for then the two laws above are satisfied automatically. For our example it suffices to consider the symmetric group \(G\) of all \(\Pi(8)\) permutations of eight distinct things \(a\), \(b\), \(c\), \(d\), \(a'\), \(b'\), \(c'\), \(d'\); if we use the familiar cycle notation and put
\[\begin{aligned} \alpha&=(dad'a')(cbc'b'),\\ \beta&=(dbd'b')(aca'c'),\\ \gamma&=(dcd'c')(bab'a'),\\ \varepsilon&=(aa')(bb')(cc')(dd'), \end{aligned}\tag{16}\]
then the two nonpermutable elements \(\alpha\), \(\beta\) of the group \(G\) do indeed satisfy both conditions (15), and so the group they generate, which is a divisor of \(G\), must be identical with our system \(Q\) of eight distinct elements \(1\), \(\varepsilon\), \(\alpha\), \(\beta\), \(\gamma\), \(\alpha^{-1}\), \(\beta^{-1}\), \(\gamma^{-1}\).

This group \(Q\), whose existence is now assured, deserves the name quaternion group, first of all because of the obvious analogy between the composition of the three elements \(\alpha\), \(\beta\), \(\gamma\) of order four and the multiplication of Hamilton’s three imaginary units \(i\), \(j\), \(k\). But, as I realized as early as February 1886, there is a still deeper relation between the group \(Q\) and Hamilton’s quaternions, which I will discuss elsewhere before long. By then I had also constructed normal fields whose group of permutations is identical with \(Q\); a simple example that covers infinitely many special cases is given by the equation \NFolio{G97}{552}\[\omega^2=r(2+\sqrt{2})(3+\sqrt{6}),\]
where \(r\) denotes any nonzero rational number. Every root \(\omega\) of such an equation generates a quaternion field, that is, a normal field of degree eight with group \(Q\), and it can be proved that \emph{every} quaternion field containing the square roots of \(2\) and \(3\) arises in this way.

But it was not until the fall of 1895 that I recognized the importance for all Hamiltonian groups, indicated in the introduction, of this group \(Q\), which has also appeared in quite different investigations. Explaining that importance is the sole subject of this paper.

It is easy to see, first, that \(Q\) has no divisors other than normal divisors. If for brevity we denote the group generated by any elements \(\varphi\), \(\psi\), \(\chi\ldots\) by the symbol \([\varphi,\penalty300  \psi,\penalty300  \chi,\penalty300  \ldots]\), so that, for example, \([\varphi]\) denotes the cyclic or regular group, or period, consisting of all powers of \(\varphi\), then \(Q\) clearly has only the following six divisors:
\[[1], \quad [\varepsilon], \quad [\alpha], \quad [\beta], \quad [\gamma], \quad [\alpha, \beta]=Q.\tag{17}\]
That \([1]\) and \(Q\) are normal divisors of \(Q\) is a general property of all groups; the same holds for \([\varepsilon]\), because \(\varepsilon\) is permutable with all the elements of \(Q\), and also, for example, for \([\alpha]\), because
\[Q=[\alpha]+[\alpha]\beta\tag{18}\]
and
\[\beta^{-1}[\alpha]\beta=[\alpha^{-1}]=[\alpha].\tag{19}\]
Thus \(Q\) really is a Hamiltonian group in the sense of the introduction.

\Head{\SecMark{G97-s2}{§ 2. Characteristics of Hamiltonian Groups}§ 2.}
\Head{Characteristics of Hamiltonian Groups.}
To find the general form of all Hamiltonian groups, it is useful to derive simpler characteristics from their definition as given in the introduction. These are contained in the following theorems; it hardly needs saying that they also hold for Abelian groups, which can therefore be treated as a special case of Hamiltonian groups, if only for the time being\Fn{Perhaps both kinds of groups could be brought together under the common name of \emph{normal groups}.}.

\NFolio{G97}{553}I. \emph{The necessary and sufficient condition for \(R\) to be a Hamiltonian group is that, if \(\varphi\), \(\psi\) denote any two elements of \(R\), the element \(\varphi^{-1}\psi\varphi\) be a power of \(\psi\) and so be contained in the period \([\psi]\).}

For if \(R\) is a Hamiltonian (or Abelian) group, then we must have \(\varphi^{-1}[\psi]\varphi=[\psi]\), so that \(\varphi^{-1}\psi\varphi\) must be a power of \(\psi\). Conversely, if all the elements \(\varphi\), \(\psi\) of a group \(R\) satisfy this condition, and \(S\) denotes any group contained in \(R\), then as \(\psi\) runs through all the elements of \(S\), \(\varphi^{-1}\psi\varphi\), as a power of \(\psi\), will likewise be contained in \(S\). Hence the group \(\varphi^{-1}S\varphi\) consisting of the elements \(\varphi^{-1}\psi\varphi\) is a divisor of \(S\) and therefore \(=S\), which was to be proved.

This characteristic can be put into a still more convenient form for our purpose if we introduce the element defined by the condition
\[\psi\varphi=\varphi\psi\varepsilon,\tag{20}\]
namely
\[\varepsilon=(\psi^{-1}\varphi^{-1}\psi)\varphi=\psi^{-1}(\varphi^{-1}\psi\varphi),\tag{21}\]
which for brevity we will call the \emph{commutator of the elements \(\varphi\), \(\psi\)}\Fn{Without going further into the importance of this concept for group theory in general, I will mention only the theorem that the largest Abelian field contained in a normal field with group \(G\) corresponds to the group generated by all the commutators contained in \(G\).}; since
\[[\varphi^{-1}]\varphi=[\varphi]\varphi=[\varphi] \text{ and } \psi^{-1}[\psi]=[\psi],\]
the preceding theorem clearly becomes the following:

II. \emph{The necessary and sufficient condition for \(R\) to be a Hamiltonian group is that the commutator \(\varepsilon\) of any two elements \(\varphi\), \(\psi\) contained in \(R\) be a common element of their periods \([\varphi]\), \([\psi]\) and consequently also be permutable with every element of the group \([\varphi, \psi]\) generated by \(\varphi\) and \(\psi\).}

The next consequences of this make up the following theorem; to derive them, we use the familiar identity, valid for any two elements \(\varrho\), \(\sigma\) of an arbitrary group and for every rational integer \(s\):
\[\varrho^{-1}\sigma^s\varrho=(\varrho^{-1}\sigma\varrho)^s.\tag{22}\]

III. \emph{If \(\varepsilon\) is the commutator of the elements \(\varphi\), \(\psi\) of a Hamiltonian group, then}
\[\psi^n\varphi^m=\varphi^m\psi^n\varepsilon^{mn},\tag{23}\]
\[(\varphi^m\psi^n)^t=\varphi^{mt}\psi^{nt}\varepsilon^{\frac{1}{2}mnt(t-1)},\tag{24}\]
\emph{and the group generated by \(\varphi\) and \(\psi\) is}
\[[\varphi, \psi]=[\varphi][\psi]=[\psi][\varphi].\tag{25}\]
\NFolio{G97}{554}\emph{If we further put}
\[\varphi_1=\varphi^m\psi^n, \quad \psi_1=\varphi^r\psi^s,\tag{26}\]
\emph{then}
\[\varepsilon_1=\varepsilon^{ms-nr}\tag{27}\]
\emph{is the commutator of the elements \(\varphi_1\), \(\psi_1\).}

For if we apply the identity (22) to the case \(\varrho=\varphi\), \(\sigma=\psi\), \(s=n\), we have \(\varrho^{-1}\sigma\varrho=\varphi^{-1}\psi\varphi=\psi\varepsilon\), and since by II \(\psi\) is permutable with \(\varepsilon\), we get
\[\varphi^{-1}\psi^n\varphi=(\psi\varepsilon)^n=\psi^n\varepsilon^n,\]
and hence
\[\psi^{-n}\varphi^{-1}\psi^n=\varepsilon^n\varphi^{-1}.\]
So if in (22) we now put \(\varrho=\psi^n\), \(\sigma=\varphi^{-1}\), \(s=m\), we get \(\varrho^{-1}\sigma\varrho=\varepsilon^n\varphi^{-1}\), and since \(\varepsilon^n\) is permutable with \(\varphi^{-1}\), we get
\[\psi^{-n}\varphi^{-m}\psi^n=(\varepsilon^n\varphi^{-1})^m=\varepsilon^{mn}\varphi^{-m},\]
and thus equation (23). Theorem (24) follows easily from this by complete induction: for if it holds for a given rational integer \(t\) (as it does, for example, for \(t=0\)), then multiplying by \(\varphi^m\psi^n\) or by the inverse element \(\psi^{-n}\varphi^{-m}\) and using (23) shows that it also holds for the two adjacent integers \(t\pm 1\). From (23) and (26) we also have
\[\begin{aligned} \varphi_1\psi_1&=\varphi^m(\psi^n\varphi^r)\psi^s=\varphi^{m+r}\psi^{n+s}\varepsilon^{nr},\\ \psi_1\varphi_1&=\varphi^r(\psi^s\varphi^m)\psi^n=\varphi^{m+r}\psi^{n+s}\varepsilon^{ms}, \end{aligned}\]
and since \(\varepsilon\) is a power of \(\psi\), all products \(\varphi_1\psi_1\) of any two elements \(\varphi_1\), \(\psi_1\) contained in the complex \([\varphi][\psi]\) are contained in that same complex, from which (25) follows. At the same time the two preceding equations give the commutator \(\varepsilon_1\) in the form (27), which was to be proved.

\Head{\SecMark{G97-s3}{§ 3. Properties of Two Nonpermutable Elements of a Hamiltonian Group}§ 3.}
\Head{Properties of Two Nonpermutable Elements of a Hamiltonian Group.}
The results we have just reached are clearly of interest only when the two elements \(\varphi\), \(\psi\) are \emph{not} permutable, as we will assume from now on. Their commutator \(\varepsilon\) then differs from the principal element \(1\) of the Hamiltonian group \(R\); if, therefore, \(e\) denotes the order of the element \(\varepsilon\) and of the period \([\varepsilon]\), we have
\[e>1, \quad \varepsilon^e=1.\tag{28}\]
Now if we choose the exponents \(m\), \(n\) of the element \(\varphi_1\) in (26) so that \(m\), \(n\), \(e\) have \emph{no common divisor other than one}, we can determine the exponents \(r\), \(s\) of the other element \(\psi_1\) so that \NFolio{G97}{555}\(ms-nr\equiv 1\Mod{e}\); by (27) this gives \(\varepsilon_1=\varepsilon\), and since by Theorem II the commutator \(\varepsilon_1\) of the elements \(\varphi_1\), \(\psi_1\) is a power of \(\varphi_1\), (24) establishes the \emph{existence} of an integer \(t\) satisfying the condition
\[\varphi^{mt}\psi^{nt}\varepsilon^{\frac{1}{2}mnt(t-1)}=\varepsilon.\tag{29}\]

To put this existence theorem to use for our purpose, we need to look more closely at the periods \([\varphi]\), \([\psi]\) and their greatest common divisor \(D\), which, as is well known, is itself a period. Since by Theorem II the period \([\varepsilon]\) is a common divisor of \([\varphi]\), \([\psi]\), and thus also a divisor of \(D\), the order of \(D\) is divisible by \(e\) and so is of the form \(de\). Further, since every element in \(D\) is of the form \(\varphi^m\) and at the same time is a power of \(\psi\), and so is also permutable with \(\psi\), it follows from (23), on putting \(n=1\) there, that we must have \(\varepsilon^m=1\), and hence that \emph{\(m\) must be divisible by \(e\)}. All elements of \(D\) are therefore powers of \(\varphi^e\), and since it clearly follows in the same way that they must also be powers of \(\psi^e\), the greatest common divisor \(D\) of the periods \([\varphi]\), \([\psi]\) is also the greatest common divisor of the periods \([\varphi^e]\), \([\psi^e]\). Since the orders of the latter must be divisible by the order of \(D\), let us denote them by \(ade\), \(bde\); then \(ade^2\), \(bde^2\) are the orders of \([\varphi]\), \([\psi]\), and by (25) and a familiar theorem the order of \([\varphi, \psi]\) is \(abde^3\). It follows in passing that the order of a Hamiltonian group cannot be less than \emph{eight}. At the same time we get the following representations of our groups:
\[[\varepsilon]=[\varphi^{ade}]=[\psi^{bde}],\tag{30}\]
\[\begin{aligned} D&=[\varphi^{ae}]=[\psi^{be}]\\ &=[\varepsilon](1+\varphi^{ae}+\varphi^{2ae}+\cdots+\varphi^{(d-1)ae})\\ &=[\varepsilon](1+\psi^{be}+\psi^{2be}+\cdots+\psi^{(d-1)be}), \end{aligned}\tag{31}\]
\[[\varphi]=D(1+\varphi+\varphi^2+\cdots+\varphi^{ae-1}),\tag{32}\]
\[[\psi]=D(1+\psi+\psi^2+\cdots+\psi^{be-1}),\tag{33}\]
\[\begin{aligned} [\varphi, \psi]&=[\varphi][\psi]=[\psi][\varphi]\\ &=[\varphi](1+\psi+\psi^2+\cdots+\psi^{be-1})\\ &=[\psi](1+\varphi+\varphi^2+\cdots+\varphi^{ae-1}),\end{aligned}\tag{34}\]
and from the first two representations of \(D\) it follows that there are two integers \(h\), \(k\) satisfying the conditions
\[\varphi^{ae}=\psi^{bek}, \quad \psi^{be}=\varphi^{aeh}, \quad hk\equiv 1\Mod{de}.\tag{35}\]

We now turn to making use of the existence theorem (29); rather than do this in full generality, we \NFolio{G97}{556}prefer to apply it to two particular examples of pairs of numbers \(m\), \(n\), which is more convenient and just as effective.

\Sp{First example}. If \(c\) denotes the greatest common divisor of the two numbers
\[a=ca', \quad b=cb',\tag{36}\]
we put
\[m=-ha', \quad n=b'.\]
Then by (35), (36) the numbers \(m\), \(n\), \(e\) have no common divisor other than one, and so by (29) there is an integer \(t\) satisfying the condition
\[\varphi^{-ha't}\psi^{b't}\varepsilon^{-\frac{1}{2}ha'b't(t-1)}=\varepsilon.\]
Since \(\varepsilon\) is a power of \(\varphi\), \(\psi^{b't}\) must be contained in \(D\), and so by (31) \(b't\) must be divisible by \(be=b'ce\); hence \(t=ceu\), where \(u\) denotes an integer, and since by (35), (36) this gives
\[\psi^{b't}=\psi^{beu}=\varphi^{aehu}=\varphi^{ha't},\]
the condition above for \(t\) becomes
\[\varepsilon^{-\frac{1}{2}ha'b'ceu(ceu-1)}=\varepsilon,\]
and so takes the form of the congruence
\[-\frac{1}{2}ha'b'ceu(ceu-1)\equiv 1\Mod{e}.\]
Since the number \(e\) is one of the factors on the left, multiplying by \(2\) gives the result
\[2\equiv 0\Mod{e},\]
and hence by (28)
\[e=2, \quad \varepsilon^2=1.\tag{37}\]
The preceding congruence thus becomes
\[ha'b'cu\equiv 1\Mod{2},\]
from which, taking (36) into account, we also get
\[1\equiv h\equiv a'\equiv b'\equiv c\equiv a\equiv b\Mod{2}.\tag{38}\]
The orders of \([\varphi]\), \([\psi]\) are \(4ad\), \(4bd\), and by (30) we have
\[\varepsilon=\varphi^{2ad}=\psi^{2bd}.\tag{39}\]
The order of the group \([\varphi, \psi]\) is \(=8abd\).~---

\Sp{Second example}. If we put
\[m=a(d-h), \quad n=b,\]
then by (37), (38) the numbers \(m\), \(n\), \(e\) have no common divisor other than one, and by (38) their product also satisfies \NFolio{G97}{557}\[mn\equiv d-1\Mod{2};\]
so by (29) there is an integer \(t\) satisfying the condition
\[\varphi^{a(d-h)t}\psi^{bt}\varepsilon^{\frac{1}{2}(d-1)t(t-1)}=\varepsilon.\]
Since \(\varepsilon\) is a power of \(\varphi\), \(\psi^{bt}\) must be contained in \(D\), and so by (31) \(bt\) must be divisible by \(be=2b\); hence \(t=2u\), where \(u\) again denotes an integer, and so \(\frac{1}{2}t(t-1)\equiv u\Mod{2}\). At the same time, taking (35), (39) into account, we have
\[\begin{gathered} \psi^{bt}=\psi^{2bu}=\varphi^{2ahu}=\varphi^{aht},\\ \varphi^{a(d-h)t}\psi^{bt}=\varphi^{adt}=\varphi^{2adu}=\varepsilon^u, \end{gathered}\]
so that the condition above for \(t\) comes down to
\[\varepsilon^{du}=\varepsilon,\]
from which
\[d\equiv 1\Mod{2}\tag{40}\]
follows.~---

We sum up the fundamental results reached in (37), (38), (39), (40) in the following theorem:

IV. \emph{The orders of any two elements \(\varphi\), \(\psi\) of a Hamiltonian group that are not permutable with one another are \(\equiv 4\Mod{8}\); if these orders are denoted by \(8r+4\), \(8s+4\), respectively, then the commutator defined by \(\psi\varphi=\varphi\psi\varepsilon\) is}
\[\varepsilon=\varphi^{4r+2}=\psi^{4s+2},\tag{41}\]
\emph{and so is of order two.}

\Head{\SecMark{G97-s4}{§ 4. General Form of Hamiltonian Groups}§ 4.}
\Head{General Form of Hamiltonian Groups.}
With the foundation we have just laid, we can now find the general form of all Hamiltonian (non-Abelian) groups \(R\) without difficulty.

The elements \(\pi\) of such a group \(R\) (or of any other group) that are permutable with every element \(\omega\) of \(R\) are known to form a group, because if \(\pi'\omega=\omega\pi'\) and \(\pi''\omega=\omega\pi''\), then also \((\pi'\pi'')\omega=\omega(\pi'\pi'')\); this group, which is clearly Abelian, will be denoted throughout by \(P\). Since \(R\) is a Hamiltonian group and therefore not Abelian, \(P\) must be a \emph{proper} divisor of \(R\), that is, different from \(R\), and there are at least two elements \(\varphi\), \(\psi\) that are not permutable with one another and consequently are not contained in \(P\) either. If we retain for these elements the notation of our last theorem IV and put \NFolio{G97}{558}\[\alpha=\varphi^{2r+1}, \quad \beta=\psi^{2s+1},\]
then
\[\alpha^4=\beta^4=1,\]
and for the commutator \(\varepsilon\) of the elements \(\varphi\), \(\psi\), which is of order two, we get
\[\varepsilon=\alpha^2=\beta^2, \quad \varepsilon^2=1.\]
If, further, we apply theorem (23) to the case \(m=2r+1\), \(n=2s+1\), we get
\[\beta\alpha=\alpha\beta\varepsilon,\]
that is, \(\varepsilon\) is also the commutator of the elements \(\alpha\), \(\beta\), which are therefore not permutable with one another, though they are permutable with \(\varepsilon\). Now since the last equation also gives
\[\begin{aligned} \beta\alpha\beta&=\alpha\beta\varepsilon\beta=\alpha\beta^2\varepsilon=\alpha\varepsilon^2=\alpha,\\ \alpha\beta\alpha&=\alpha^2\beta\varepsilon=\varepsilon\beta\varepsilon=\beta\varepsilon^2=\beta,\end{aligned}\]
comparison with (15) in \Go{en-G97-s1}{§ 1} shows that \(\alpha\), \(\beta\) are the generating elements of a \emph{quaternion group \(Q\)}. We therefore have the following theorem:

V. \emph{Every Hamiltonian group \(R\) contains at least one quaternion group \(Q\) as a divisor.}

We will now examine the relations between the two groups \(P\), \(Q\) contained in \(R\), retaining for the latter all the notation used in \Go{en-G97-s1}{§ 1}, and in this way we arrive at the following series of theorems.

VI. \emph{The order of every element \(\varphi\) of \(R\) not contained in \(P\) is \(\equiv 4\Mod{8}\).}

This follows immediately from IV, because there is at least one element \(\psi\) in \(R\) that is not permutable with \(\varphi\).

VII. \emph{The square of every element \(\omega\) of \(R\) is contained in \(P\).}

For if \(\omega\) is contained in \(P\), the same holds for \(\omega^2\), since \(P\) is a group. But if the element \(\omega\) is not contained in \(P\), then by VI its order is \(\equiv 4\Mod{8}\) and the order of its square is therefore \(\equiv 2\Mod{4}\), from which it follows by VI that \(\omega^2\) is contained in \(P\), which was to be proved.

VIII. \emph{Every element \(\omega\) of the group \(R\) is permutable with at least one of the three elements \(\alpha\), \(\beta\), \(\gamma\) of the group \(Q\), and in fact is permutable either with just one or with all three.}

For if \(\omega\) is not permutable with \(\alpha\), we must have \(\omega^{-1}\alpha\omega=\alpha^{-1}\): the element on the left differs from \(\alpha\), it has, as is well known, the same order \(4\) as \(\alpha\), and it is also a power of \(\alpha\) \NFolio{G97}{559}by Theorem I (in \Go{en-G97-s2}{§ 2}). Likewise, if this same element \(\omega\) is not permutable with \(\beta\) either, we must have \(\omega^{-1}\beta\omega=\beta^{-1}\); now since \(\gamma=\alpha\beta\), it follows that
\[\omega^{-1}\gamma\omega=\omega^{-1}\alpha\beta\omega=\omega^{-1}\alpha\omega.\omega^{-1}\beta\omega=\alpha^{-1}\beta^{-1}=\gamma,\]
and hence \(\gamma\omega=\omega\gamma\), that is, \(\omega\) is permutable with at least one of the three elements \(\alpha\), \(\beta\), \(\gamma\). If, on the other hand, \(\omega\) is permutable with two of them, for example with \(\alpha\) and with \(\beta\), then it is also permutable with their product \(\gamma\) and so with all three, which was to be proved.

IX. \emph{The order of an element \(\omega\) permutable with \(\alpha\), \(\beta\), \(\gamma\) cannot be divisible by four, and the collection of all these elements \(\omega\) is the group \(P\).}

We prove the first part of this theorem indirectly, by supposing that the order of an element \(\omega\) permutable with \(\alpha\), \(\beta\) (and thus also with \(\gamma\)) is divisible by four. Then among the powers of \(\omega\), which are all likewise permutable with \(\alpha\), \(\beta\), there are also two elements of order \emph{four}, \(\varrho\) (and \(\varrho^{-1}\)). Now by the fundamental property I of the Hamiltonian group \(R\), \(\beta^{-1}(\varrho\alpha)\beta\) is a power \((\varrho\alpha)^n\) of \(\varrho\alpha\); but because \(\varrho\) is permutable with \(\beta\), it follows that \(\beta^{-1}(\varrho\alpha)\beta=\varrho\beta^{-1}\alpha\beta=\varrho\alpha^{-1}\), and because \(\varrho\) is permutable with \(\alpha\), it follows that \((\varrho\alpha)^n=\varrho^n\alpha^n\); hence \(\varrho\alpha^{-1}=\varrho^n\alpha^n\), and so \(\varrho^{1-n}=\alpha^{1+n}\). That this is \emph{impossible}, however, can be seen by going through the four cases \(n\equiv 0,\penalty300  1,\penalty300  2,\penalty300  3\Mod{4}\); in the first and third cases we would have \(\varrho=\alpha\), which contradicts the fact that \(\beta\) is permutable with \(\varrho\) but not with \(\alpha\); in the second or fourth case we would have \(1=\alpha^2\) or \(\varrho^2=1\), even though \(\alpha\) and \(\varrho\) are of order four. Our assumption above thus leads to a contradiction, and the first part of the theorem is proved. Thus every element \(\omega\) permutable with \(\alpha\), \(\beta\), \(\gamma\) must be contained in the group \(P\), since by Theorem VI the order of every element not contained in \(P\) is divisible by four; and since conversely every element of the group \(P\) is by definition permutable with \(\alpha\), \(\beta\), \(\gamma\), the second part of the theorem follows as well, which was to be proved.

X. \emph{The collection of all elements \(\omega\) that are permutable with \(\alpha\) alone and not with \(\beta\), \(\gamma\) is the complex \(P\alpha\).}

The order of such an element \(\omega\), which is not permutable with \(\beta\) and so is not contained in the group \(P\) either, has the form \(8p+4\) by Theorem IV, and by (41) the commutator of the two elements \(\omega\), \(\beta\) is represented by the powers
\[\omega^{4p+2}=\beta^2=\varepsilon=\alpha^2.\]
If, further, \(\omega\) is permutable with \(\alpha\) and so also with \(\alpha^{-1}\), it follows that
\[(\omega\alpha^{-1})^{4p+2}=\omega^{4p+2}\alpha^{-(4p+2)}=\alpha^2\alpha^{-2}=1;\]
thus the order of the element \(\omega\alpha^{-1}\) is not divisible by four, and \NFolio{G97}{560}it follows from this by Theorem VI that this element is contained in \(P\), and so \(\omega\) is contained in the complex \(P\alpha\). Conversely, if \(\omega=\pi\alpha\) is any element of \(P\alpha\), so that \(\pi\) is permutable with all elements, then we have \(\omega\alpha=\pi\alpha^2=\alpha\omega\), further \(\omega\beta=\pi\alpha\beta\), and
\[\beta\omega=\beta\pi\alpha=\pi\beta\alpha=\pi\alpha\beta\varepsilon=\omega\beta\varepsilon.\]
Thus every element \(\omega\) in \(P\alpha\) is permutable with \(\alpha\) but not with \(\beta\), which was to be proved.

XI. \emph{Every Hamiltonian group \(R\) is of the form}
\[R=PQ=P+P\alpha+P\beta+P\gamma,\tag{42}\]
\emph{where \(Q\) denotes a quaternion group contained in \(R\)}
\[Q=(1+\varepsilon)(1+\alpha+\beta+\gamma),\tag{43}\]
\emph{and \(P\) denotes the Abelian group of the elements permutable with every element of \(R\); this group \(P\) contains not a single element of order four, but it does contain the element of \(Q\) of order two, \(\varepsilon\), which is also the commutator of any two nonpermutable elements of the group \(R\).}

For the three preceding theorems show that every element \(\omega\) of the group \(R\) is contained in one and only one of the four complexes \(P\), \(P\alpha\), \(P\beta\), \(P\gamma\); the assertions about \(P\) follow from IX and VII, since \(\varepsilon=\alpha^2\). Finally, since the elements of \(P\) are permutable with every element of \(R\), and since further the elements of \(P\alpha\) are by X permutable with \(\alpha\) and so with every element of the same complex \(P\alpha\), two nonpermutable elements must belong to two distinct ones of the three complexes \(P\alpha\), \(P\beta\), \(P\gamma\). If, for example, we choose at will from \(P\alpha\), \(P\beta\) the two elements \(\varphi'=\pi'\alpha\), \(\varphi''=\pi''\beta\), so that \(\pi'\), \(\pi''\) are contained in \(P\), we get
\[\varphi'\varphi''=\pi'\pi''\alpha\beta, \quad \varphi''\varphi'=\pi'\pi''\beta\alpha=\pi'\pi''\alpha\beta\varepsilon=\varphi'\varphi''\varepsilon;\]
hence these elements \(\varphi'\), \(\varphi''\) are not permutable, and their commutator is \(=\varepsilon\), which was to be proved.

XII. \emph{If a group \(G\) contains a quaternion group \(Q\) and an Abelian group \(P\) whose elements are permutable with those of \(Q\), and if, further, \(P\) contains the element of order two \(\varepsilon\) in \(Q\) but not a single element of order four, then the product \(PQ\) is a Hamiltonian group \(R\).}

From the permutability of the elements of \(P\) with those of \(Q\) it follows first that \(PQ\) is a group \(R\); if we again use for \(Q\) the notation (43) we have used so far, then \(R\) is of the form (42), because the period \([\varepsilon]=1+\varepsilon\) is the greatest common divisor of \(P\), \(Q\). That \(R\) is not an Abelian group follows from the fact that its elements \(\alpha\), \(\beta\) are not permutable. To show that \(R\) is a Hamiltonian group, we have to show, by Theorem I in \Go{en-G97-s2}{§ 2}, for any two elements \(\varphi\), \(\psi\) \NFolio{G97}{561}that \(\varphi^{-1}\psi\varphi\) is a power of \(\psi\). Now if at least one of these two elements is contained in \(P\), or if both belong to the same complex \(P\alpha\) or \(P\beta\) or \(P\gamma\), they are permutable, and consequently \(\varphi^{-1}\psi\varphi=\psi\). But if, for example, \(\psi=\pi\alpha\) is contained in \(P\alpha\) and \(\varphi=\pi'\beta\) in \(P\beta\), then
\[\varphi^{-1}\psi\varphi=\beta^{-1}\pi\alpha\beta=\pi\beta^{-1}\alpha\beta=\pi\alpha^{-1}.\]
Now the order of \(\pi\) is not divisible by four, since otherwise two elements of order four would occur among the powers of \(\pi\) (which are contained in \(P\)); so the order of \(\pi^2\) is an odd number \(2m+1\). Thus \(\pi^{-(4m+1)}=\pi\), and hence \(\varphi^{-1}\psi\varphi=\pi\alpha^{-1}=\psi^{-(4m+1)}\), which was to be proved.

This establishes in every particular the result of the investigation stated at the end of the introduction.

\Sp{Braunschweig}, August 9, 1896.

\UnitStart{Z97}{1}{1897b. Decompositions of Numbers}{1}
\Source{\emph{Festschrift der Herzoglichen Technischen Hochschule zu Braunschweig} (1897), pp.~1–40; here after the \emph{Gesammelte mathematische Werke} II (1931), pp.~103–147}
\NFolio{Z97}{103}\ChapTitle{On Decompositions of Numbers by Their Greatest Common Divisors.}
If we are given a finite system of natural numbers and form all the greatest common divisors of two or more of these numbers, the numbers are decomposed into factors in a variety of ways. Although, as is well known, these factors are in general not prime numbers, they nevertheless serve well enough for many investigations, and so it is well worth setting out together the laws that arise here. This is the immediate subject of the present paper, but at the same time I mean to generalize the original problem as far as possible and extend it also to domains in which there are no decompositions into actual prime factors at all. In doing so the investigation does lose its arithmetical character almost entirely, so that it hardly presupposes any mathematical knowledge; but at the same time the laws and the reasons for them stand out more clearly, and I may hope that in this respect my work will after all be welcome to some mathematicians.

\Head{\SecMark{Z97-s1}{§ 1. Three Numbers}§ 1.}
\Head{Three Numbers.}
If \(a\), \(b\), \(c\) are three given natural numbers, I will denote the greatest common divisor
\[\left\{\begin{array}{ccccc} \text{of the} & \text{numbers} & b, c & \text{by} & a_1, \\ \text{„} & \text{„} & c, a & \text{„} & b_1, \\ \text{„} & \text{„} & a, b & \text{„} & c_1, \\ \text{„} & \text{„} & a, b, c & \text{„} & d.\end{array}\right. \tag{1}\]
\NFolio{Z97}{104}Then, since \(d\) is clearly also the greatest common divisor of any two of the three numbers \(a_1\), \(b_1\), \(c_1\), we can put
\[a_1 = da', \quad b_1 = db', \quad c_1 = dc',\tag{2}\]
where \(a'\), \(b'\), \(c'\) are relatively prime numbers, by which I mean, as usual, that any two of these numbers that are outwardly distinct, for example \(b'\), \(c'\), are relatively prime. It follows that \(db'c'\) is the least common multiple of the numbers \(b_1\), \(c_1\), and since by (1) \(a\) is divisible by both, we get the decompositions
\[a = db'c'a'', \quad b = dc'a'b'', \quad c = da'b'c'', \tag{3}\]
where \(a''\), \(b''\), \(c''\) are natural numbers as well. The three given numbers \(a\), \(b\), \(c\) thus appear as products, each of four of the seven numbers \(d\), \(a'\), \(b'\), \(c'\), \(a''\), \(b''\), \(c''\), which we will call the \Sp{kernels of the system} \(a\), \(b\), \(c\) (cf. \Go{en-Z97-s7}{§ 7}). At the same time, the meaning of \(a_1\), \(b_1\), \(c_1\) shows that each of the three pairs
\[c'b'' \text{ and } b'c'', \quad a'c'' \text{ and } c'a'', \quad b'a'' \text{ and } a'b''\]
consists of two relatively prime numbers. This says, first of all, once again that the three numbers \(a'\), \(b'\), \(c'\) are relatively prime; the same clearly holds for the three numbers \(a''\), \(b''\), \(c''\), and in addition each of the three pairs
\[a' \text{ and } a'', \quad b' \text{ and } b'', \quad c' \text{ and } c''\]
consists of two relatively prime numbers, whereas the other pairs, such as \(a'\) and \(b''\), need not have this property. If, for example,
\[a = 420, \quad b = 800, \quad c = 216,\]
we find
\[\begin{array}{llll} a_1 = 8, & b_1 = 12, & c_1 = 20, & d = 4, \\ a' = 2, & b' = 3, & c' = 5, & \\ a'' = 7, & b'' = 20, & c'' = 9. &.\end{array}\]

By (2) and (3), the seven kernels \(d\), \(a'\), \(b'\), \(c'\), \(a''\), \(b''\), \(c''\) can be expressed in terms of the three given numbers \(a\), \(b\), \(c\) and the four greatest common divisors \(a_1\), \(b_1\), \(c_1\), \(d\) formed from them as follows:
\[\left\{\begin{gathered} d = d, \\ a' = \frac{a_1}{d}, \quad b' = \frac{b_1}{d}, \quad c' = \frac{c_1}{d}, \\ a'' = \frac{ad}{b_1c_1}, \quad b'' = \frac{bd}{c_1a_1}, \quad c'' = \frac{cd}{a_1b_1}. \end{gathered}\right. \tag{4}\]
\NFolio{Z97}{105}These kernels, with the exception of \(d\), remain unchanged if we replace \(a\), \(b\), \(c\) by any three numbers proportional to them, which may also be \Sp{fractional}, provided that by the greatest common divisor of rational numbers \(u\), \(v\), \(w\ldots\) we always mean the positive rational number \(e\) for which the quotients
\[\frac{u}{e}, \quad \frac{v}{e}, \quad \frac{w}{e}\cdots\]
are integers with no common divisor other than one\Fn{Dirichlet’s Vorlesungen über Zahlentheorie, 4th ed., \Go{en-V94-s172}{§ 172}, p. 515; from now on this work will be cited as D.}.

But if we replace the three numbers \(a\), \(b\), \(c\) by three numbers inversely proportional to them, for example by \(bc\), \(ca\), \(ab\) or by \(a^{-1}\), \(b^{-1}\), \(c^{-1}\), then \(a'\) and \(a''\) are interchanged, as are \(b'\) and \(b''\), and \(c'\) and \(c''\); this phenomenon is directly connected with the dualism between the concepts of greatest common divisor and least common multiple\Fn{Cf. D. \Go{en-V94-s178}{§ 178}, p. 555.}. For now, however, the following remarks may suffice. If we denote the least common multiple
\[\left\{\begin{array}{ccccc} \text{of the} & \text{numbers} & b, c & \text{by} & a_2, \\ \text{„} & \text{„} & c, a & \text{„} & b_2, \\ \text{„} & \text{„} & a, b & \text{„} & c_2, \\ \text{„} & \text{„} & a, b, c & \text{„} & m, \end{array}\right. \tag{5}\]
then by familiar rules we get
\[\left\{\begin{aligned} a_2 &= \frac{bc}{a_1} = da'b'c'b''c'', \\ b_2 &= \frac{ca}{b_1} = da'b'c'c''a'', \\ c_2 &= \frac{ab}{c_1} = da'b'c'a''b''. \end{aligned}\right. \tag{6}\]
Further, since by the above \(a''\) is relatively prime to \(a'b''c''\), by (3) and (6) the numbers \(a\) and \(a_2\) have greatest common divisor \(db'c'\). And since by (5) \(m\) is their least common multiple, so that \(m \cdot db'c' = aa_2\), we have
\[m = da'b'c'a''b''c'' = \frac{abcd}{a_1b_1c_1}. \tag{7}\]

\NFolio{Z97}{106}\Head{\SecMark{Z97-s2}{§ 2. Four Numbers}§ 2.}
\Head{Four Numbers.}
If we have more than three given numbers to consider, a different notation is useful, and we will now discuss how to use it. Let the given numbers be
\[(1,0), (2,0), (3,0), (4,0)\ldots, \tag{1}\]
and let us denote the greatest common divisor
\[\begin{gathered} \left\{\begin{array}{ccl} \text{of the} & \text{numbers} & (1,0), (2,0) \text{ by } (12,0), \\ \text{„} & \text{„} & (1,0), (2,0), (3,0) \text{ by } (123,0), \\ \text{„} & \text{„} & (1,0), (2,0), (3,0), (4,0) \text{ by } (1234,0) \end{array}\right. \\ \text{and so on,},\end{gathered} \tag{2}\]
where of course any of the digits may be interchanged. If we restrict ourselves to the next case, where \Sp{four} numbers are given, eleven greatest common divisors arise in this way, namely six of the form \((12,0)\), four of the form \((123,0)\), and one of the form \((1234,0)\). The last of these is clearly also the greatest common divisor of any two of the form \((123,0)\), \((124,0)\), and so we can put
\[\left\{\begin{aligned} (123,0) &= (1234,0) (123,4), \\ (124,0) &= (1234,0) (124,3), \\ (134,0) &= (1234,0) (134,2), \\ (234,0) &= (1234,0) (234,1),\end{aligned}\right. \tag{3}\]
where the four integers
\[(123,4), (124,3), (134,2), (234,1)\tag{4}\]
are relatively prime numbers. It follows, for example, that the product
\[(1234,0) (123,4) (124,3)\]
is the least common multiple of the two numbers \((123,0)\), \((124,0)\); on the other hand, these two numbers are both divisors of \((1,0)\) and \((2,0)\), and so are also divisors of their greatest common divisor \((12,0)\), which must therefore also be divisible by the product above. We thus get the decompositions
\[\left\{\begin{aligned} (12,0) &= (1234,0) (123,4) (124,3) (12,34), \\ (13,0) &= (1234,0) (123,4) (134,2) (13,24), \\ (14,0) &= (1234,0) (124,3) (134,2) (14,23), \\ (23,0) &= (1234,0) (123,4) (234,1) (23,14), \\ (24,0) &= (1234,0) (124,3) (234,1) (24,13), \\ (34,0) &= (1234,0) (134,2) (234,1) (34,12), \end{aligned}\right. \tag{5}\]
\NFolio{Z97}{107}in which six new integers occur:
\[\left\{\begin{aligned} &(12,34), (13,24), (14,23), \\ &(34,12), (24,13), (23,14).\end{aligned}\right. \tag{6}\]
Now if we put
\[a = (12,0), \quad b = (13,0), \quad c = (14,0)\]
and apply to these three numbers the considerations and notation of \Go{en-Z97-s1}{§ 1}, taking (2), (3), (5) into account, we get
\[\begin{array}{llll} a_1 = (134,0), & b_1 = (124,0), & c_1 = (123,0), & d = (1234,0), \\ a' = (134,2), & b' = (124,3), & c' = (123,4), & \\ a'' = (12,34), & b'' = (13,24), & c'' = (14,23), &,\end{array}\]
and hence
\[m = (1234,0) (123,4) (124,3) (134,2) (12,34) (13,24) (14,23).\]
Since by (2) the number \((1,0)\) is divisible by each of the three numbers \(a\), \(b\), \(c\), and so also by their least common multiple \(m\), we finally get the following decompositions:
\[\left\{\begin{aligned} (1,0) &= (1234,0) (123,4) (124,3) (134,2) (12,34) (13,24) (14,23) (1,234), \\ (2,0) &= (1234,0) (123,4) (124,3) (234,1) (12,34) (23,14) (24,13) (2,134), \\ (3,0) &= (1234,0) (123,4) (134,2) (234,1) (13,24) (23,14) (34,12) (3,124), \\ (4,0) &= (1234,0) (124,3) (134,2) (234,1) (14,23) (24,13) (34,12) (4,123), \end{aligned}\right. \tag{7}\]
in which another four new integers occur:
\[(1,234), (2,134), (3,124), (4,123).\tag{8}\]
Conversely, (3), (5), (7) give expressions for the fourteen numbers denoted in (4), (6), (8) in terms of the fifteen numbers defined in (1) and (2); for example, we get
\[(123,4) = \frac{(123,0)}{(1234,0)}, \tag{9}\]
\[(12,34) = \frac{(12,0) (1234,0)}{(123,0) (124,0)}, \tag{10}\]
\[(1,234) = \frac{(1,0) (123,0) (124,0) (134,0)}{(12,0) (13,0) (14,0) (1234,0)}. \tag{11}\]
If we add to these equations the self-evident equation
\[(1234,0) = (1234,0)\tag{12}\]
and call (as in \Go{en-Z97-s1}{§ 1}) the fifteen numbers (4), (6), (8), (12) the \Sp{kernels} of the system (1) of the four given numbers, then in (7) each of the latter appears as a product of eight kernels, and likewise in equations (5), (3), (12) the greatest common divisors (2) formed from the given \NFolio{Z97}{108}numbers appear as products of kernels, whereas conversely in equations (9), (10), (11), (12) the fifteen kernels are expressed in terms of the fifteen numbers (1) and (2).

\Head{\SecMark{Z97-s3}{§ 3. Combinations}§ 3.}
\Head{Combinations.}
To extend these considerations to an arbitrary system of \(n\) given numbers
\[(1,0), (2,0) \cdots (n,0),\]
and at the same time to give them a much more general meaning, we first need to make a few remarks about the \Sp{combinations} \(\alpha\), \(\beta\), \(\gamma\cdots\) that can be formed from the system of the \(n\) distinct \Sp{elements}
\[1, 2, \cdots, n.\]
The latter, which are to be understood here not as numbers but only as distinguishing signs and could be replaced by any other signs, are also the combinations of the \Sp{first degree}. As is well known, every system \(\alpha\) of \(r\) distinct such elements is called a combination of the \(r\)th degree; the order in which the elements of the system \(\alpha\) are named or written makes no difference at all, and the simplest way to denote the combination itself (as in \Go{en-Z97-s2}{§ 2}) is by the natural sequence of its elements, so that, for example, 235 denotes the combination consisting of the three elements 2, 3, 5. If, of course, \(n > 9\), the elements of a combination must be separated from one another more clearly. A combination \(\alpha\) is therefore determined once we have decided, for each of the \(n\) elements \(1,\penalty300  2,\penalty300  \cdots,\penalty300  n\), whether or not to include it in \(\alpha\); if we therefore also admit --- as is well known to be very convenient --- the empty combination of degree 0, which contains no element at all and will always be denoted by 0 in what follows, then \(2^n\) is the number of all distinct combinations. If every element of \(\alpha\) is also an element of the combination \(\beta\), then \(\alpha\) is called a \Sp{part} of \(\beta\), and if at the same time \(\beta\) is also a part of \(\alpha\), then \(\alpha\) is identical with \(\beta\), which is always expressed by \(\alpha = \beta\). The combination 0 is a part of \Sp{every} combination.

By the \Sp{sum} \(\alpha + \beta\) of two combinations \(\alpha\), \(\beta\) we will mean the combination that \Sp{consists} of all the elements contained in \(\alpha\) or in \(\beta\) \NFolio{Z97}{109}(or in both), while their \Sp{intersection} \(\alpha - \beta\) is to consist of the elements common to both combinations \(\alpha\), \(\beta\); if there is no such common element, so that \(\alpha - \beta = 0\), then \(\alpha\), \(\beta\) will be called \Sp{disjoint} combinations. The combination 0 is disjoint from \Sp{every} combination.

To illustrate these simple concepts with an example, I choose the three combinations
\[\alpha = 2347, \quad \beta = 1357, \quad \gamma = 1267;\]
then we have
\[\begin{array}{lll} \beta + \gamma = 123567, & \gamma + \alpha = 123467, & \alpha + \beta = 123457, \\ \beta - \gamma = 17, & \gamma - \alpha = 27, & \alpha - \beta = 37. \end{array}\]

We can now see at once that the following six \Sp{fundamental laws} hold for these two operations \(\pm\); we will denote their collection by \(A\):
\[\alpha + \beta = \beta + \alpha, \tag{1'}\]
\[\alpha - \beta = \beta - \alpha, \tag{1''}\]
\[(\alpha + \beta) + \gamma = \alpha + (\beta + \gamma), \tag{2'}\]
\[(\alpha - \beta) - \gamma = \alpha - (\beta - \gamma), \tag{2''}\]
\[\alpha + (\alpha - \beta) = \alpha, \tag{3'}\]
\[\alpha - (\alpha + \beta) = \alpha. \tag{3''}\]

The two double laws (1), (2) are, as is well known, expressed by saying that each of the two operations is symmetric (commutative) and associative. It follows (cf. D. § 2) that forming the sum or intersection of three or more combinations is entirely independent of the order in which we select a pair at each step from the combinations at hand and form their sum or intersection. But the last double law (3) brings the two operations into a dual relation, from which
\[\alpha + \alpha = \alpha, \tag{4'}\]
\[\alpha - \alpha = \alpha\tag{4''}\]
\Sp{follow} as a first consequence; for \((4')\) follows immediately from \((3')\) if we replace \(\beta\) by \((\alpha + \beta)\) and take \((3'')\) into account, and in a similar way \((4'')\) follows from \((3'')\).

Now the truth of this derived double law (4) is of course also immediately clear from the concept of the operations \(\pm\), \NFolio{Z97}{110}but the fact that it can be derived is not without interest in itself. It is quite otherwise with the following double law:
\[(\alpha - \beta) + (\alpha - \gamma) = \alpha - (\beta + \gamma), \tag{5'}\]
\[(\alpha + \beta) - (\alpha + \gamma) = \alpha + (\beta - \gamma), \tag{5''}\]
which simply can\Sp{not} be derived from the six fundamental laws \(A\) above, as we will discuss further later (in \Go{en-Z97-s4}{§ 4}); here we have to go back once more to the meaning of the symbols. If \(\mu\) denotes the left side and \(\nu\) the right side of equation \((5')\), we have to show that every element \(\mu'\) of \(\mu\) is also contained in \(\nu\), and likewise that every element \(\nu'\) of \(\nu\) is also contained in \(\mu\). By the concept of sum, \(\mu'\) is contained in \((\alpha - \beta)\) or in \((\alpha - \gamma)\), and since by \((1')\) the theorem is symmetric with respect to \(\beta\), \(\gamma\), we may assume the former. Then \(\mu'\) is a common element of \(\alpha\) and \(\beta\), and since every element of \(\beta\) is also contained in \((\beta + \gamma)\), \(\mu'\) is also contained in the intersection \(\nu\) of the combinations \(\alpha\) and \((\beta + \gamma)\). Conversely, every element \(\nu'\) of this intersection \(\nu\) is certainly in \(\alpha\) and is also in \(\beta\) or \(\gamma\), and so is contained in one of the two intersections \((\alpha - \beta)\), \((\alpha - \gamma)\), and hence also in their sum \(\mu\), which was to be proved.

Theorem \((5'')\) could be proved in much the same way, which we leave to the reader; but it is remarkable that this theorem is already a \Sp{necessary} consequence of theorem \((5')\) and the laws \(A\). For if we replace \(\alpha\), \(\beta\), \(\gamma\) in \((5')\) by \(\alpha + \gamma\), \(\alpha\), \(\beta\), in that order, we get
\[[(\alpha + \gamma) - \alpha] + [(\alpha + \gamma) - \beta] = (\alpha + \gamma) - (\alpha + \beta),\]
which by \(A\) first takes the form
\[(\alpha + \beta) - (\alpha + \gamma) = \alpha + [\beta - (\alpha + \gamma)].\tag{6''}\]
Further, since \((5')\), with \(\alpha\) and \(\beta\) interchanged, gives
\[\beta - (\alpha + \gamma) = (\alpha - \beta) + (\beta - \gamma),\]
by \(A\) the right side of \((6'')\) becomes
\[\alpha + [(\alpha - \beta) + (\beta - \gamma)] = [\alpha + (\alpha - \beta)] + (\beta - \gamma) = \alpha + (\beta - \gamma),\]
which proves theorem \((5'')\).

Since the system \(A\) is dual in the sense that interchanging the two operations \(\pm\) reproduces it in full, it is clear that, conversely, theorem \((5')\) is a necessary consequence of \((5'')\) \NFolio{Z97}{111}and \(A\); if we wanted to show this in the same way as above, though there is no longer any need to do so, we would go through the intermediate theorem
\[(\alpha - \beta) + (\alpha - \gamma) = \alpha - [\beta + (\alpha - \gamma)],\tag{6'}\]
which is the counterpart of theorem \((6'')\).

I will go into the general relations between the laws \(A\) and the four theorems (5), (6) in more detail in the next \Go{en-Z97-s4}{§ 4}, although that investigation is not needed for our principal subject. Later, on the other hand (in \Go{en-Z97-s7}{§§ 7}, 8), we will have to make use of the following

\Sp{Theorem. If the four combinations} \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) \Sp{satisfy the condition}
\[\alpha + \beta = \gamma + \delta, \tag{7}\]
\Sp{then there are always three combinations} \(\varrho\), \(\sigma\), \(\omega\) \Sp{for which the conditions}
\[\beta = \varrho + \omega, \quad \delta = \sigma + \omega, \tag{8}\]
\[\alpha + \varrho = \gamma + \sigma = \alpha + \gamma\tag{9}\]
\Sp{hold}.

The \Sp{proof} follows immediately from the theorems above, without our needing to return to the meaning of our signs. For if we put
\[\varrho = \beta - \gamma, \quad \sigma = \alpha - \delta, \quad \omega = \beta - \delta\]
and
\[\tau = \alpha - \gamma,\]
theorem \((5')\), together with assumption (7) and theorem \((3'')\), gives the relations
\[\begin{aligned} \sigma + \tau &= \alpha - (\gamma + \delta) = \alpha - (\alpha + \beta) = \alpha, \\ \varrho + \omega &= \beta - (\gamma + \delta) = \beta - (\alpha + \beta) = \beta, \\ \varrho + \tau &= \gamma - (\alpha + \beta) = \gamma - (\gamma + \delta) = \gamma, \\ \sigma + \omega &= \delta - (\alpha + \beta) = \delta - (\gamma + \delta) = \delta, \end{aligned}\]
the second and fourth of which agree with (8), while from the other two it follows that each of the three combinations occurring in (9) is \(= \varrho + \sigma + \tau\), which was to be proved.

For completeness we also mention that clearly we always have
\[\alpha + 0 = \alpha, \quad \alpha - 0 = 0,\tag{10}\]
and so as not to interrupt the later investigations, we add the following remarks here. If we call a combination \NFolio{Z97}{112}\Sp{even} or \Sp{odd} according as its \Sp{degree} is even or odd, then clearly every combination \(\alpha\) whose degree is \(r > 0\) has just as many even parts as odd ones, namely \(2^{r-1}\); the former, which always include the combination 0, will be denoted by \(\alpha''\), and the latter by \(\alpha'\). The combination 0, on the other hand, has just a single part, and it is even, namely 0 itself. Now if \(\alpha\), \(\beta\) are any two \Sp{disjoint} combinations, so that \(\alpha - \beta = 0\), it is clear that the even parts \((\alpha + \beta)''\) of the sum \((\alpha + \beta)\) are precisely all the combinations of the form \(\alpha'' + \beta''\) and of the form \(\alpha' + \beta'\), and that the odd parts \((\alpha + \beta)'\) are precisely all the combinations of the form \(\alpha' + \beta''\) and of the form \(\alpha'' + \beta'\); moreover, every part of \(\alpha + \beta\) can be represented in only one of these four forms, and in only one way. If, further, \(\beta = 0\), the forms in which \(\beta'\) occurs drop out.

\Head{\SecMark{Z97-s4}{§ 4. Remarks on Dual Groups}§ 4.}
\Head{Remarks on Dual Groups.}
Most of the considerations in the preceding \Go{en-Z97-s3}{§ 3} are by no means new; since a combination is nothing other than a system of elements, they belong to the general \Sp{theory of systems}, which is probably treated most fully in E. Schröder’s comprehensive work \Sp{Die Algebra der Logik}, a work that holds the reader’s interest with its wealth of original considerations. To make comparison easier, I point out that in that work the intersection \(\alpha - \beta\) of the systems \(\alpha\), \(\beta\) is called the \Sp{product} of \(\alpha\), \(\beta\) and is accordingly denoted by \(\alpha\beta\); this terminology and notation may have some advantages, but my own seemed better suited to the present purpose, chiefly because it was desirable here to agree with the notation I introduced in the theory of modules and ideals. Accordingly, the double theorems denoted in \Go{en-Z97-s3}{§ 3} by (1), (2), (3), (4), (5) correspond in that order to the double theorems (12), (13), (23), (14), (27) on pp. 254, 255, 276, 259, 282 in the first volume of the work just named. In what follows, I keep my own notation for the theorems, and \(A\) is always to mean the system of double theorems (1), (2), (3), of which the double theorem (4) is a necessary consequence.

On pp. 292–293 Mr. Schröder likewise shows, though in a somewhat different way from the one used here in \Go{en-Z97-s3}{§ 3}, that each of the \NFolio{Z97}{113}two theorems (5) can be reduced to the other by the system \(A\). Of particular interest, however, is the assertion first made on p. 286, then proved on p. 643 and again on p. 686, \Sp{that neither of the two theorems} (5) \Sp{is a necessary consequence of the system} \(A\).

I too have been occupied with these questions for many years; what led me to them, however, was not the study of logic but the theory of the systems of numbers I call \Sp{modules}\Fn{Cf. pp. 442, 479, 493 of the second, third, and fourth editions of Dirichlet’s Vorlesungen über Zahlentheorie.}. In trying to reduce this theory to the smallest number of basic laws, I too recognized the fact just mentioned, not without considerable effort. Since the path I took may contain something new and also seems to be somewhat simpler than Mr. Schröder’s proofs, which he himself says are not effortless, I will take the liberty of giving here some considerations from a longer, half-finished paper, although they are not needed for the present one. First let me say that, of course, priority for discovering the fact in question belongs entirely to Mr. Schröder. I must also confess that I have not yet managed to work all the way through the later volumes of his great work, and must therefore ask the reader’s indulgence if some of the following considerations, for which I have mostly left out the proofs that are easy to find, should already be known. I begin with the following definition.

A system \(\mathfrak{A}\) of any things \(\alpha\), \(\beta\), \(\gamma\cdots\) is to be called a \Sp{dual group} if there are two operations \(\pm\) that produce from any two things \(\alpha\), \(\beta\) two things \(\alpha \pm \beta\) also contained in \(\mathfrak{A}\), and at the same time satisfy the conditions \(A\).

To show how diverse the domains are to which this concept can be applied, I mention the following examples:

1. The most immediate example, indispensable everywhere, is provided by the theory of systems in logic mentioned above. If the things \(\alpha\), \(\beta\), \(\gamma\cdots\) denote finite or infinite systems (combinations) of elements, and if \(\alpha + \beta\) denotes the logical sum and \(\alpha - \beta\) the intersection (Schröder’s logical product \(\alpha\beta\)) of \(\alpha\), \(\beta\), then the collection \(\mathfrak{A}\) of all systems \(\alpha\), \(\beta\), \(\gamma\cdots\) forms a dual group.

\NFolio{Z97}{114}2. The collection \(\mathfrak{A}\) of all the systems of numbers \(\alpha\), \(\beta\), \(\gamma\cdots\) that I call \Sp{modules} forms a dual group if \(\alpha + \beta\) is understood to be the greatest common divisor and \(\alpha - \beta\) the least common multiple of the two modules \(\alpha\), \(\beta\). This example is by no means contained in the previous one; for here the module \(\alpha + \beta\) contains (in general) infinitely many other numbers (elements) besides the numbers contained in \(\alpha\) or \(\beta\), whereas \(\alpha - \beta\) is here too the intersection of the systems \(\alpha\), \(\beta\), that is, the collection of all the numbers common to the modules \(\alpha\), \(\beta\).

3. A special case of modules is provided by the \Sp{ideals}\Fn{Cf. pp. 452, 508, 551 of the second, third, and fourth editions of Dirichlet’s Zahlentheorie.} \(\alpha\), \(\beta\), \(\gamma\cdots\) of a field of finite degree, and since the ideals \(\alpha \pm \beta\) formed from them belong to the same field, the collection \(\mathfrak{A}\) of all these ideals is a dual group.

4. If \(\omega\) is a finite or infinite\Fn{Cf. \Go{en-Z97-s5}{§ 5} of this paper.} group, Abelian or even Galois, then the collection \(\mathfrak{A}\) of all the groups \(\alpha\), \(\beta\), \(\gamma\cdots\) contained as divisors in \(\omega\) (including \(\omega\) itself) forms a dual group if \(\alpha + \beta\) is understood to be the least common multiple and \(\alpha - \beta\) the greatest common divisor of the two groups \(\alpha\), \(\beta\).

5. The collection \(\mathfrak{A}\) of all the systems of numbers \(\alpha\), \(\beta\), \(\gamma\cdots\) that I call \Sp{fields}\Fn{Cf. pp. 424, 435, 452 of the second, third, and fourth editions of Dirichlet’s Vorlesungen über Zahlentheorie.} forms a dual group if \(\alpha + \beta\) is understood to be the least common multiple and \(\alpha - \beta\) the greatest common divisor of the two fields \(\alpha\), \(\beta\).

6. The following may serve as a final example. By a point \(\alpha\) of real number space of dimension \(n\) we will mean any sequence of \(n\) real numbers \(\alpha_1\), \(\alpha_2 \cdots \alpha_n\), which in turn may be called the first, second \(\cdots\) \(n\)th coordinates of the point \(\alpha\). Now if for any two points \(\alpha\), \(\beta\) we define the points \(\alpha \pm \beta\) by requiring that the coordinate \((\alpha + \beta)_r\) be the algebraically greater, and the coordinate \((\alpha - \beta)_r\) the algebraically smaller, of the two coordinates \(\alpha_r\), \(\beta_r\), then the \Sp{space} \(\mathfrak{A}\), as the collection of all the points \(\alpha\), \(\beta\), \(\gamma\cdots\), forms a dual group.

\NFolio{Z97}{115}We now turn to the question of whether the double theorems denoted by (5) and (6) in \Go{en-Z97-s3}{§ 3} hold within the general theory of dual groups. It was already shown there that each of the two theorems \((5')\) and \((5'')\) follows from the other by the basic laws \(A\). By \Go{en-Z97-s3}{§ 3} this double law (5) does indeed hold in the first of the examples just listed, the theory of systems in logic; but it also holds\Fn{This follows easily from D. \Go{en-V94-s178}{§ 178}.} in the third example, the dual group consisting of all the ideals of a field of finite degree. For this reason I will call this double theorem (5) the \Sp{ideal law} here, and any dual group in which this law holds may be called a dual group of the \Sp{ideal type}.

Just as important, however, are the theorems denoted by \((6')\) and \((6'')\) in \Go{en-Z97-s3}{§ 3}, as well as the following theorem, not yet mentioned:
\[[\alpha + (\beta - \gamma)] - (\beta + \gamma) = [\alpha - (\beta + \gamma)] + (\beta - \gamma), \tag{\(M\)}\]
which is symmetric with respect to \(\beta\), \(\gamma\) and at the same time is its own dual counterpart. I note first that any two of these three theorems \((6')\), \((6'')\), \((M)\) are equivalent, that is, each follows from the other by the basic laws \(A\). For if we use \((\lambda, \mu, \nu)\) as shorthand for a substitution in which the three things \(\alpha\), \(\beta\), \(\gamma\) are replaced, in order, by the three things \(\lambda\), \(\mu\), \(\nu\), it is easy to see that each theorem on the left goes over into the one on the right as follows:
\[\begin{array}{lclcl} (6') & \text{under} & (\alpha + \gamma, \beta, \alpha) & \text{{}into} & (6''), \\ (6'') & \text{„} & (\alpha - \gamma, \beta, \alpha) & \text{„} & (6'), \\ (6') & \text{„} & (\beta + \gamma, \alpha, \beta - \gamma) & \text{„} & (M), \\ (M) & \text{„} & (\beta, \alpha, \alpha - \gamma) & \text{„} & (6'), \\ (6'') & \text{„} & (\beta - \gamma, \alpha, \beta + \gamma) & \text{„} & (M), \\ (M) & \text{„} & (\beta, \alpha, \alpha + \gamma) & \text{„} & (6'').\end{array}\]
This law in its three forms does indeed hold\Fn{Cf. D. \Go{en-V94-s169}{§ 169}; the theorems there, (7), (8), \((8')\), agree in that order with \((M)\), \((6'')\), \((6')\) above; they were first mentioned on p. 17 of my paper: Über die Anzahl der Idealklassen in den verschiedenen Ordnungen eines endlichen Körpers (Braunschweig 1877).} in the second of the examples above, the dual group consisting of all modules. I will therefore call it the \Sp{modular law}, and any dual group in which it holds may be called a dual group of the \Sp{module type}.

\NFolio{Z97}{116}Further, since in \Go{en-Z97-s3}{§ 3} the theorems \((6')\), \((6'')\) were derived from the theorems \((5'')\), \((5')\) by the basic laws \(A\) alone, the truth of the following assertion is clear:

\Sp{Every dual group of the ideal type is also of the module type}.

This gives rise naturally to the following two questions:

\Sp{Are there dual groups that are not of the module type}?

\Sp{Are there dual groups of the module type that are not of the ideal type}?

I found, not without effort, that the answer to both questions is \Sp{yes}, by setting myself the definite task of finding in each case the \Sp{smallest} dual group with the property in question. Each of the groups found in this way consists of \Sp{five distinct} things, \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), and they are shown in the following two tables:
\[\begin{array}{c||c|c|c|c|c} \hline\hline & \alpha & \beta & \gamma & \delta & \varepsilon \\ \hline\hline \alpha & & \delta & \gamma & \delta & \alpha \\ \hline \beta & \varepsilon & & \delta & \delta & \beta \\ \hline \gamma & \alpha & \varepsilon & & \delta & \gamma \\ \hline \delta & \alpha & \beta & \gamma & & \delta \\ \hline \varepsilon & \varepsilon & \varepsilon & \varepsilon & \varepsilon & \end{array} \quad \begin{array}{c||c|c|c|c|c} \hline\hline & \alpha & \beta & \gamma & \delta & \varepsilon \\ \hline\hline \alpha & & \delta & \delta & \delta & \alpha \\ \hline \beta & \varepsilon & & \delta & \delta & \beta \\ \hline \gamma & \varepsilon & \varepsilon & & \delta & \gamma \\ \hline \delta & \alpha & \beta & \gamma & & \delta \\ \hline \varepsilon & \varepsilon & \varepsilon & \varepsilon & \varepsilon &\end{array}\]

The following remarks serve to explain the tables. If \((\mu, \nu)\) denotes the letter in the cell where row \(\mu\) and column \(\nu\) intersect, then strictly speaking the diagonal cells should have been filled with the letters \((\mu, \mu) = \mu\); but they have been left blank so that the eye can more easily distinguish the halves of the tables above and below the diagonal. The upper half contains the letters \((\mu, \nu) = \mu + \nu = \nu + \mu\), the lower the letters \((\mu, \nu) = \mu - \nu = \nu - \mu\). The diagonal cells, which are to be understood as filled with the correct letters \((\mu, \mu) = \mu\) \NFolio{Z97}{117}\(= \mu + \mu = \mu - \mu\), belong to the upper half as well as to the lower. The tables thus give complete instructions for carrying out both operations \(\pm\).

A close check shows that the basic laws \(A\) are satisfied in both tables and that the laws \((6')\), \((6'')\) are satisfied in the second as well. Thus the system \(\mathfrak{A}\) of the five things \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) forms a dual group in both examples, and the second of these two dual groups is of the module type. Now from the first table we get
\[\begin{gathered} (\alpha + \beta) - (\alpha + \gamma) = \delta - \gamma = \gamma, \\ \alpha + [\beta - (\alpha + \gamma)] = \alpha + (\beta - \gamma) = \alpha + \varepsilon = \alpha, \end{gathered}\]
so the modular law \((6'')\) does \Sp{not} hold in the first dual group. From the second table we get
\[\begin{gathered} (\alpha + \beta) - (\alpha + \gamma) = \delta - \delta = \delta, \\ \alpha + (\beta - \gamma) = \alpha + \varepsilon = \alpha, \end{gathered}\]
so the ideal law \((5'')\) does \Sp{not} hold in the second dual group. This justifies the assertions above.

The check I have just left to the reader --- whether the operations \(\pm\) defined by the tables within a system \(\mathfrak{A}\) satisfy the basic laws \(A\) and, where applicable, the modular law --- turns out to be rather laborious when one actually carries it out, even in these simple examples, where the system \(\mathfrak{A}\) is finite and consists of only five distinct things. This prompts me to discuss here a \Sp{transformation of the basic laws} \(A\) that may make them a little easier to check in general and at the same time sheds new light on the nature of dual groups.

If \(\alpha\) is a definite thing in a dual group \(\mathfrak{A}\), I will use \(\alpha'\) to denote the \Sp{system} of all things \(\alpha_1\) representable in the form \(\alpha + \omega\)\Fn{These systems \(\alpha'\) and the systems \(\alpha''\) that follow later must not be confused with the odd and even parts of a combination \(\alpha\) defined in \Go{en-Z97-s3}{§ 3}.}, where \(\omega\) can denote any thing in \(\mathfrak{A}\). These systems of the form \(\alpha'\) have the following six characteristic properties, in which the two operations \(\pm\) no longer appear at all:

I. To every thing \(\alpha\) in \(\mathfrak{A}\) there corresponds a completely determined part \(\alpha'\) of \(\mathfrak{A}\).

\NFolio{Z97}{118}II. The thing \(\alpha\) is contained in \(\alpha'\).

III. From \(\alpha' = \beta'\) it follows that \(\alpha = \beta\).

IV. If the thing \(\alpha_1\) is contained in \(\alpha'\), then the system \(\alpha_1'\) is a part of \(\alpha'\).

V. The intersection of any two systems \(\alpha'\), \(\beta'\) (that is, the collection of all things common to them) is itself again a system \(\nu'\).

VI. For any two things \(\alpha\), \(\beta\) in \(\mathfrak{A}\) there is a thing \(\mu\) in \(\mathfrak{A}\) that satisfies the following two conditions: \(\alpha'\) and \(\beta'\) are parts of \(\mu'\), and if \(\alpha'\), \(\beta'\) are parts of a system \(\mu_2'\), then \(\mu'\) is also a part of \(\mu_2'\).

The reader will have no difficulty seeing that these properties really are an immediate consequence of the basic laws \(A\) and the definition above of the systems \(\alpha'\): V is satisfied by \(\nu = \alpha + \beta\), and VI by \(\mu = \alpha - \beta\).

If we now put the operations \(\pm\) entirely out of mind and assume only that the six properties above hold in a system \(\mathfrak{A}\), we can set alongside the systems \(\alpha'\) a second class of systems \(\alpha''\) within \(\mathfrak{A}\), defined as follows. If \(\alpha\) denotes any thing in \(\mathfrak{A}\), then by II there is at least one thing \(\alpha_2\) such that \(\alpha\) is contained in \(\alpha_2'\), and \(\alpha''\) is to denote the collection of all these things \(\alpha_2\). It is easy to see that these systems \(\alpha''\) (if at the same time we replace \(\alpha_1\), \(\nu\), \(\mu\), \(\mu_2\) by \(\alpha_2\), \(\mu\), \(\nu\), \(\nu_1\), respectively) have exactly the \Sp{same} six properties as the systems \(\alpha'\); and conversely, if the systems \(\alpha''\) are given, we can construct the systems \(\alpha'\) again from them in the same way.

Now if either class of systems \(\alpha'\), \(\alpha''\) is given in \(\mathfrak{A}\) and hence the other is given too, we can define two operations \(\pm\) uniquely in \(\mathfrak{A}\) by putting \(\alpha + \beta = \nu\), \(\alpha - \beta = \mu\), where \(\nu\), \(\mu\) have the meanings assigned in V and VI. It is easy to show that these operations satisfy the basic laws \(A\) of a \Sp{dual group} \(\mathfrak{A}\) and that the systems \(\alpha'\), \(\alpha''\) are the collections of all things \(\alpha_1\), \(\alpha_2\) representable in the forms \(\alpha + \omega\), \(\alpha - \omega\), respectively.

This passage from the operations \(\pm\) to the systems \(\alpha'\), \(\alpha''\) and back from the latter to the former shows, on the one hand, that in a dual group \(\mathfrak{A}\) only \Sp{one} of the two operations \(\pm\) needs to be given by \NFolio{Z97}{119}a (finite or infinite) table, and that this at the same time completely determines the \Sp{other}. The same thing also follows easily from the basic laws \(A\) without introducing the systems \(\alpha'\), \(\alpha''\); for if we assume that a third operation \(|\), both on its own and in combination with the operation \(+\), satisfies the same laws \(A\) as the operation \(-\), then, as the reader will see at once, it follows that we always have \(\alpha | \beta = \alpha - \beta\), so that the operation \(|\) must be identical with \(-\).

On the other hand, this passage there and back shows that instead of defining a dual group \(\mathfrak{A}\) by a table giving the results of the operations \(\pm\), or rather of just one of them, we can also define it completely in quite a different way, by specifying all the systems \(\alpha'\) or all the systems \(\alpha''\).

Thus, for example, the two tables above (or their halves) can each be replaced by one half of the corresponding table below:
\[\begin{array}{c||l|l} \hline\hline \omega & \omega' & \omega'' \\ \hline\hline \alpha & \alpha, \gamma, \delta & \alpha, \varepsilon \\ \hline \beta & \beta, \delta & \beta, \varepsilon \\ \hline \gamma & \gamma, \delta & \alpha, \gamma, \varepsilon \\ \hline \delta & \delta & \alpha, \beta, \gamma, \delta, \varepsilon \\ \hline \varepsilon & \alpha, \beta, \gamma, \delta, \varepsilon & \varepsilon \end{array} \quad \begin{array}{c||l|l} \hline\hline \omega & \omega' & \omega'' \\ \hline\hline \alpha & \alpha, \delta & \alpha, \varepsilon \\ \hline \beta & \beta, \delta & \beta, \varepsilon \\ \hline \gamma & \gamma, \delta & \gamma, \varepsilon \\ \hline \delta & \delta & \alpha, \beta, \gamma, \delta, \varepsilon \\ \hline \varepsilon & \alpha, \beta, \gamma, \delta, \varepsilon & \varepsilon\end{array}\]

Without putting pen to paper, merely by looking at the rows of these tables, we can now confirm the six properties above and thus prove that the two systems \(\mathfrak{A}\) really are dual groups. It seems likely that with more complicated examples, too, our second way of representing dual groups will have advantages over the first. We can probably also make it easier to check whether a dual group is of the module type or even of the ideal type, but I cannot go into that here\Fn{Cf. D. \Go{en-V94-s169}{§ 169}, p. 499, note.}.

In closing, let me mention one more thing. If \(\alpha_1\) can be represented in the form \(\alpha + \omega\), and so is contained in the system \(\alpha'\), then it follows that \(\alpha + \alpha_1\) \NFolio{Z97}{120}\(= \alpha_1\) and hence that \(\alpha - \alpha_1 = \alpha - (\alpha + \alpha_1) = \alpha\). Conversely, \(\alpha - \alpha_1 = \alpha\) also implies \(\alpha + \alpha_1 = \alpha_1\), and \(\alpha\) is contained in the system \(\alpha_1''\). This relation between two things \(\alpha\), \(\alpha_1\) of a dual group \(\mathfrak{A}\) occurs so often that a still shorter notation for it is desirable. In the dual group \(\mathfrak{A}\) consisting of all \Sp{modules}, I introduced for it the double notation\Fn{D. \Go{en-V94-s169}{§ 169}, p. 495. Cf. also Schröder’s work cited above, p. 270, theorem (20).}
\[\alpha > \alpha_1, \quad \alpha_1 < \alpha,\]
which admittedly, when carried over to other examples of dual groups, may often conflict with the sense usually given to the signs \(>\), \(<\), but is quite unobjectionable for the \Sp{general} theory. Of the many theorems on the use of these signs, I mention first that from \(\alpha_1 < \alpha\) and \(\alpha < \alpha_2\), which can conveniently be combined into \(\alpha_1 < \alpha < \alpha_2\), it always follows that \(\alpha_1 < \alpha_2\), and second that from \(\alpha_1 < \alpha\) and \(\alpha_1 > \alpha\) it always follows that \(\alpha_1 = \alpha\). Now it was shown above that there are dual groups in which neither the ideal law (5) nor the modular law (6) holds. By contrast, the following laws hold in \Sp{every} dual group:
\[\begin{aligned} (\alpha - \beta) + (\alpha - \gamma) &> \alpha - [\beta + (\alpha - \gamma)], \\ (\alpha + \beta) - (\alpha + \gamma) &< \alpha + [\beta - (\alpha + \gamma)]\end{aligned}\]
and
\[\begin{aligned} \alpha - [\beta + (\alpha - \gamma)] &> \alpha - (\beta + \gamma), \\ \alpha + [\beta - (\alpha + \gamma)] &< \alpha + (\beta - \gamma), \end{aligned}\]
and hence so do the following two\Fn{Cf. theorem (25) on p. 280 of Schröder’s work.}:
\[\begin{aligned} (\alpha - \beta) + (\alpha - \gamma) &> \alpha - (\beta + \gamma), \\ (\alpha + \beta) - (\alpha + \gamma) &< \alpha + (\beta - \gamma). \end{aligned}\]
But I must leave it to the reader to supply the proofs, which are easy to find.

\Head{\SecMark{Z97-s5}{§ 5. Abelian Group G}§ 5.}
\Head{Abelian Group \(\mathfrak{G}\).}
After this digression we return to the problem we treated in \Go{en-Z97-s1}{§§ 1} and 2 for natural numbers or, more generally, for (positive) rational numbers. But we will now generalize this problem in two ways, first by taking as given, instead of \NFolio{Z97}{121}three or four numbers, any finite number \(n\) of them; the considerations on combinations in \Go{en-Z97-s3}{§ 3} will be of use to us here. The second way to generalize it is to replace the rational numbers with the elements \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\cdots\) of a finite or infinite \Sp{Abelian group} \(\mathfrak{G}\). We assume, then, that there is an operation like the multiplication of numbers, which takes any two elements \(\mathfrak{a}\), \(\mathfrak{b}\) of the group \(\mathfrak{G}\) and produces an element \(\mathfrak{a}\mathfrak{b}\) in that same group; we have no hesitation in calling this group operation a \Sp{multiplication} and the element \(\mathfrak{a}\mathfrak{b}\) it produces the \Sp{product} of the \Sp{factors} \(\mathfrak{a}\), \(\mathfrak{b}\). We make three assumptions about this operation, the \Sp{first} being that the commutative and associative laws
\[\mathfrak{a}\mathfrak{b} = \mathfrak{b}\mathfrak{a}, \quad (\mathfrak{a}\mathfrak{b})\mathfrak{c} = \mathfrak{a}(\mathfrak{b}\mathfrak{c})\tag{1}\]
hold. We assume \Sp{second} that \(\mathfrak{G}\) contains an element \(\mathfrak{o}\) corresponding to the number 1 in the multiplication of numbers, in that the equation
\[\mathfrak{a}\mathfrak{o} = \mathfrak{a}\tag{2}\]
holds for every element \(\mathfrak{a}\) of the group \(\mathfrak{G}\); there can be only one such element \(\mathfrak{o}\), since if \(\mathfrak{p}\) has the same property, we must have \(\mathfrak{o}\mathfrak{p}\) both \(= \mathfrak{p}\) and \(= \mathfrak{o}\); this element \(\mathfrak{o}\) is called the \Sp{principal element} of the group \(\mathfrak{G}\). Our \Sp{third} and final assumption is that for every element \(\mathfrak{a}\) of the group \(\mathfrak{G}\) there is a corresponding \Sp{reciprocal} element, to be denoted by \(\mathfrak{a}^{-1}\), in \(\mathfrak{G}\), satisfying the condition
\[\mathfrak{a}\mathfrak{a}^{-1} = \mathfrak{o};\tag{3}\]
there can be only one such element, since if we assume \(\mathfrak{a}\mathfrak{q} = \mathfrak{o}\), we have the product \(\mathfrak{q}\mathfrak{a}\mathfrak{a}^{-1}\) both \(= (\mathfrak{q}\mathfrak{a})\mathfrak{a}^{-1} = \mathfrak{a}^{-1}\) and \(= \mathfrak{q}(\mathfrak{a}\mathfrak{a}^{-1}) = \mathfrak{q}\). Obviously, \(\mathfrak{a}\) is the reciprocal element of \(\mathfrak{a}^{-1}\), and we also have \(\mathfrak{o}^{-1} = \mathfrak{o}\).

We can now also introduce \Sp{division} as an operation inverse to the group operation; it is not strictly necessary for our purpose, but it makes the notation in some formulas easier to take in at a glance. We therefore define the \Sp{fraction} or \Sp{quotient} formed from the \Sp{numerator} \(\mathfrak{a}\) and the \Sp{denominator} \(\mathfrak{b}\) by
\[\mathfrak{a} : \mathfrak{b} = \frac{\mathfrak{a}}{\mathfrak{b}} = \mathfrak{a}\mathfrak{b}^{-1}, \tag{4}\]
\NFolio{Z97}{122}from which it follows that
\[\left(\frac{\mathfrak{a}}{\mathfrak{b}}\right)\mathfrak{b} = \mathfrak{a}.\tag{5}\]
At the same time it is clear that all the rules for multiplying and dividing, expanding and reducing numerical fractions carry over to these new fractions, and that every element \(\mathfrak{a}\) of the group can also be viewed as a fraction \((\mathfrak{a} : \mathfrak{o})\).

We will often speak below of products \(\prod\mathfrak{a}\), where the product sign \(\prod\) ranges over all \(m\) elements \(\mathfrak{a} = \mathfrak{a}_1\), \(\mathfrak{a}_2 \cdots \mathfrak{a}_m\) that have a common form or satisfy certain conditions; such a product is thus defined by
\[\prod\mathfrak{a} = \mathfrak{a}_1\mathfrak{a}_2 \cdots \mathfrak{a}_m. \tag{6}\]
But the number \(m\) of elements \(\mathfrak{a}\) in question may also fall to 1 or 0, and we will stipulate that in the first case \(\prod\mathfrak{a}\) always means the single element \(\mathfrak{a}_1\) itself, and in the latter it always means the principal element \(\mathfrak{o}\) of the group.

The same rule is also to apply to the power \(\mathfrak{a}^m\), that is, to a product made up entirely of \Sp{equal} factors \(\mathfrak{a}\), whose number is the \Sp{exponent} \(m\); we will therefore set \(\mathfrak{a}^1 = \mathfrak{a}\), and \(\mathfrak{a}^0 = \mathfrak{o}\). If, further, we take a power \(\mathfrak{a}^{-m}\) with \Sp{negative} exponent \((-m)\) to mean the \(m\)th power of \(\mathfrak{a}^{-1}\), then the same rules for products and quotients of powers hold as in arithmetic.

After these preparations we turn to our subject proper. As in \Go{en-Z97-s3}{§ 3}, we denote by \(\alpha\), \(\beta\), \(\gamma\cdots\) all the combinations that can be formed from the \(n\) distinguishing symbols
\[1, 2, \cdots, n,\tag{7}\]
and whose number \(= 2^n\). For each such combination \(\alpha\) we choose \Sp{arbitrarily} from our Abelian group \(\mathfrak{G}\) an element that we will denote by
\[(\alpha, 0)\tag{8}\]
\Fn{A restriction on the freedom of this choice will not come until later, in \Go{en-Z97-s7}{§ 7}.}. Once this is done, we define for each pair of combinations \(\alpha\), \(\beta\) a corresponding element \((\alpha, \beta)\) of the group \(\mathfrak{G}\) by
\[(\alpha, \beta) = \frac{\prod(\alpha + \beta'', 0)}{\prod(\alpha + \beta', 0)}, \tag{9}\]
\NFolio{Z97}{123}where the product sign \(\prod\) ranges in the numerator over all the \Sp{even} parts \(\beta''\) (as defined in \Go{en-Z97-s3}{§ 3}), and in the denominator over all the \Sp{odd} parts \(\beta'\) of the combination \(\beta\)\Fn{Examples of such quotients can be found at the end of \Go{en-Z97-s2}{§ 2}.}.

We first note that under the conventions above for the use of the sign \(\prod\), the element \((\alpha, \beta)\) defined in (9), if \(\beta = 0\), is automatically identical to the element \((\alpha, 0)\) chosen or given in (8), because in this case there is no odd part \(\beta'\) at all and only a single even part \(\beta'' = 0\). If, further, \(\varepsilon\) is a \Sp{combination element}, that is, one of the \(n\) combinations of the \Sp{first} degree (7), there is a single odd part \(\varepsilon' = \varepsilon\) and a single even part \(\varepsilon'' = 0\), and from definition (9) we get the theorem
\[(\alpha, 0) = (\alpha + \varepsilon, 0) (\alpha, \varepsilon), \tag{10}\]
which is only a special case of the later theorems (12) and (13). We will now state some theorems about the quotients (9).

\Sp{Theorem} I. \Sp{If} \(\alpha - \beta\) \Sp{is different from} 0, \Sp{so that} \(\alpha\) \Sp{and} \(\beta\) \Sp{have at least one element} \(\varepsilon\) \Sp{in common, then}
\[(\alpha, \beta) = \mathfrak{o}. \tag{11}\]

\Sp{Proof}. For if we set \(\beta = \varepsilon + \omega\), where \(\omega\) does not contain the element \(\varepsilon\), the even parts \(\beta''\) of the combination \(\beta\) consist in part of all the even parts \(\omega''\) of the combination \(\omega\), and in part of all the combinations of the form \(\varepsilon + \omega'\), where \(\omega'\) stands for each odd part of \(\omega\); likewise the odd parts \(\beta'\) of \(\beta\) consist in part of these combinations \(\omega'\) and in part of all the combinations \(\varepsilon + \omega''\). Now if we recall that \(\varepsilon\) is also contained in \(\alpha\), so that \(\alpha + \varepsilon = \alpha\), the combinations \(\alpha + \beta''\) consist of all the \(\alpha + \omega''\) and all the \(\alpha + \omega'\), and likewise the combinations \(\alpha + \beta'\) consist of all the \(\alpha + \omega'\) and all the \(\alpha + \omega''\); hence the system of combinations \(\alpha + \beta''\) is identical to that of the combinations \(\alpha + \beta'\), and by definition (9) we have \((\alpha, \beta) = \mathfrak{o}\), which was to be proved.

\Sp{Theorem} II. \Sp{If} \(\varepsilon\) \Sp{is a combination of the first degree, then}
\[(\alpha, \beta) = (\alpha + \varepsilon, \beta) (\alpha, \beta + \varepsilon). \tag{12}\]

\Sp{Proof}. If \(\varepsilon\) is contained in \(\beta\), so that \(\beta + \varepsilon = \beta\), the theorem is immediately clear, since by the preceding theorem \((\alpha + \varepsilon, \beta) = \mathfrak{o}\). In the opposite case, we have for the even parts \((\beta + \varepsilon)''\) \NFolio{Z97}{124}some \(= \beta''\) and some \(= \varepsilon + \beta'\), and for the odd parts \((\beta + \varepsilon)'\) some \(= \beta'\) and some \(= \varepsilon + \beta''\); definition (9) therefore gives
\[(\alpha, \beta + \varepsilon) = \frac{\prod(\alpha + \beta'', 0) \prod(\alpha + \varepsilon + \beta', 0)}{\prod(\alpha + \beta', 0) \prod(\alpha + \varepsilon + \beta'', 0)},\]
from which, by comparison with (9) and with
\[(\alpha + \varepsilon, \beta) = \frac{\prod(\alpha + \varepsilon + \beta'', 0)}{\prod(\alpha + \varepsilon + \beta', 0)},\]
equation (12) follows, which was to be proved.

\Sp{Theorem} III. \Sp{If} \(\alpha\), \(\beta\), \(\gamma\) \Sp{are arbitrary combinations, then}
\[(\alpha, \beta) = \prod(\alpha + \gamma_1, \beta + \gamma_2), \tag{13}\]
\Sp{where the product sign} \(\prod\) \Sp{ranges over all the distinct pairs of combinations} \(\gamma_1\), \(\gamma_2\) \Sp{that satisfy the conditions}
\[\gamma_1 + \gamma_2 = \gamma, \quad \gamma_1 - \gamma_2 = 0.\tag{14}\]

\Sp{Proof}. The theorem holds for \(\gamma = 0\), because in this case \(\gamma\) has only a single decomposition \(\gamma_1 = 0\), \(\gamma_2 = 0\); by the preceding theorem it also holds when \(\gamma\) is a combination element, because then \(\gamma\) has only the two decompositions \(\gamma_1 = \gamma\), \(\gamma_2 = 0\) and \(\gamma_1 = 0\), \(\gamma_2 = \gamma\). To complete the proof by induction, then, we need only assume that the theorem holds for every combination \(\gamma\) of degree \(r\), and deduce that it holds for every combination \(\delta\) of degree \(r + 1\). Obviously we can write \(\delta = \gamma + \varepsilon\), where \(\varepsilon\) denotes an arbitrarily chosen element of \(\delta\), while \(\gamma\) is the combination consisting of the remaining \(r\) elements of \(\delta\). If \(\gamma_1\), \(\gamma_2\) now retain their meaning above, all the pairs \(\delta_1\), \(\delta_2\) satisfying the conditions \(\delta_1 + \delta_2 = \delta\), \(\delta_1 - \delta_2 = 0\) fall into two distinct kinds, depending on whether the element \(\varepsilon\) is assigned to \(\delta_1\) or to \(\delta_2\); in the first case \(\delta_1 = \varepsilon + \gamma_1\), \(\delta_2 = \gamma_2\), in the second \(\delta_1 = \gamma_1\), \(\delta_2 = \varepsilon + \gamma_2\), and consequently for the product taken over all pairs \(\delta_1\), \(\delta_2\) we have
\[\prod(\alpha + \delta_1, \beta + \delta_2) = \prod(\alpha + \varepsilon + \gamma_1, \beta + \gamma_2) \prod(\alpha + \gamma_1, \beta + \varepsilon + \gamma_2).\]
Since by our assumption theorem (13) holds for every combination \(\gamma\) of degree \(r\), we also have
\[\begin{aligned} (\alpha + \varepsilon, \beta) &= \prod(\alpha + \varepsilon + \gamma_1, \beta + \gamma_2), \\ (\alpha, \beta + \varepsilon) &= \prod(\alpha + \gamma_1, \beta + \varepsilon + \gamma_2), \end{aligned}\]
\NFolio{Z97}{125}from which, by the preceding theorem (12), we get
\[\prod(\alpha + \delta_1, \beta + \delta_2) = (\alpha, \beta),\]
which was to be proved.

Examples of this theorem, which we will use very often below and will call simply the \Sp{product theorem}, can be found in equations (3), (5), (7) of \Go{en-Z97-s2}{§ 2}. We should also note that by I the theorem still holds if we drop the second of conditions (14); but this would be only an apparent generalization and hardly of any use.

\Sp{Theorem} IV. \Sp{If} \(\alpha\), \(\beta\), \(\gamma\) \Sp{are arbitrary combinations, then}
\[(\alpha, \beta + \gamma) = \frac{\prod(\alpha + \gamma'', \beta)}{\prod(\alpha + \gamma', \beta)}, \tag{15}\]
\Sp{where} \(\gamma''\) \Sp{runs through all the even parts and} \(\gamma'\) \Sp{through all the odd parts of} \(\gamma\).

\Sp{Proof}. The theorem obviously holds for \(\gamma = 0\), because then there is only a single \(\gamma'' = 0\) and no \(\gamma'\) at all, so that the denominator \(= \mathfrak{o}\). If the theorem holds for every combination \(\gamma\) of degree \(r\), and we again write any combination \(\delta\) of degree \(r + 1\) in the form \(\gamma + \varepsilon\), where \(\varepsilon\) denotes an element of \(\delta\), then the even parts \(\delta''\) consist in part of the combinations \(\gamma''\) and in part of the combinations \(\varepsilon + \gamma'\), and the odd parts \(\delta'\) consist of the combinations \(\gamma'\) and \(\varepsilon + \gamma''\); hence
\[\begin{aligned} \prod(\alpha + \delta'', \beta) &= \prod(\alpha + \gamma'', \beta) \prod(\alpha + \varepsilon + \gamma', \beta), \\ \prod(\alpha + \delta', \beta) &= \prod(\alpha + \gamma', \beta) \prod(\alpha + \varepsilon + \gamma'', \beta), \end{aligned}\]
so by our induction hypothesis
\[\frac{\prod(\alpha + \delta'', \beta)}{\prod(\alpha + \delta', \beta)} = \frac{(\alpha, \beta + \gamma)}{(\alpha + \varepsilon, \beta + \gamma)}.\]
Since (12), with \(\beta\) replaced there by \(\beta + \gamma\), gives the right-hand side \(= (\alpha, \beta + \gamma + \varepsilon) = (\alpha, \beta + \delta)\), our theorem also holds for every combination \(\delta\) of degree \(r + 1\), and thus in general, which was to be proved.

\Sp{Theorem} V. \Sp{If} \(\alpha\), \(\beta\), \(\gamma\) \Sp{are arbitrary combinations, then}
\[(\alpha + \gamma, \beta) = \frac{\prod(\alpha, \beta + \gamma'')}{\prod(\alpha, \beta + \gamma')}, \tag{16}\]
\Sp{where} \(\gamma''\) \Sp{runs through all the even parts and} \(\gamma'\) \Sp{through all the odd parts of} \(\gamma\).

\NFolio{Z97}{126}We may leave to the reader the proof by induction, which proceeds in the same way as in the preceding theorem. But we still want to single out, as a notable special case, the theorem
\[(\alpha, \beta) = \frac{\prod(0, \beta + \alpha'')}{\prod(0, \beta + \alpha')},\tag{17}\]
which follows from (16) if we replace \(\alpha\), \(\gamma\) by \(0\), \(\alpha\), respectively; for this shows that the elements \((0, \omega)\) of our Abelian group \(\mathfrak{G}\) defined by (9) are \Sp{independent} functions of the arbitrarily chosen or given elements \((\omega, 0)\), in that the latter, and indeed all \((\alpha, \beta)\), can be expressed in terms of the former.

\Head{\SecMark{Z97-s6}{§ 6. Integral Elements in G}§ 6.}
\Head{Integral Elements in \(\mathfrak{G}\).}
The theorems in the preceding \Go{en-Z97-s5}{§ 5}, too, are only preparations for our real aim, which is to generalize as far as possible the constructions with numbers described in \Go{en-Z97-s1}{§§ 1} and 2. But to carry them over to the Abelian group \(\mathfrak{G}\) we are still missing the most essential thing, namely the distinction between the \Sp{integral} and \Sp{nonintegral} elements of this group, and thus also the concept of \Sp{divisibility} and an \Sp{operation} corresponding to forming the greatest common divisor of two numbers. For brevity we begin with the last point, since everything else follows from it, and make the new \Sp{assumption} that in our Abelian group \(\mathfrak{G}\), besides the group operation proper (multiplication), which takes any two elements \(\mathfrak{a}\), \(\mathfrak{b}\) to their product \(\mathfrak{a}\mathfrak{b}\), there is a second operation \(+\), which we will have no hesitation in calling \Sp{addition} and which produces from \(\mathfrak{a}\), \(\mathfrak{b}\) an element \(\mathfrak{a} + \mathfrak{b}\) of the same group \(\mathfrak{G}\), the \Sp{sum} of the \Sp{terms} \(\mathfrak{a}\), \(\mathfrak{b}\); more precisely, we assume that this operation \(+\), on its own and in conjunction with the group operation, obeys the following four fundamental laws
\[\mathfrak{a} + \mathfrak{a} = \mathfrak{a}, \tag{1}\]
\[\mathfrak{a} + \mathfrak{b} = \mathfrak{b} + \mathfrak{a}, \tag{2}\]
\[(\mathfrak{a} + \mathfrak{b}) + \mathfrak{c} = \mathfrak{a} + (\mathfrak{b} + \mathfrak{c}), \tag{3}\]
\[(\mathfrak{a} + \mathfrak{b})\mathfrak{c} = \mathfrak{a}\mathfrak{c} + \mathfrak{b}\mathfrak{c},\tag{4}\]
\NFolio{Z97}{127}which we will denote collectively by \(G\) for short. When the operation \(+\) is interpreted as taking the greatest common divisor, these laws do in fact hold in the theory of rational numbers, and likewise in the more general theory of modules\Fn{Cf. D. \Go{en-V94-s169}{§ 169}, p. 496 and \Go{en-V94-s170}{§ 170}, p. 502. — But the modules \(\mathfrak{a}\) taken together do not form an Abelian group; for although there is a module \(\mathfrak{o} = [1]\) satisfying condition (2) in \Go{en-Z97-s5}{§ 5} (D. \Go{en-V94-s170}{§ 170}, p. 500), there are in general no reciprocal modules \(\mathfrak{a}^{-1}\) satisfying condition (3) in \Go{en-Z97-s5}{§ 5}.}, and with certain reservations one can maintain that, conversely, they capture the whole nature of this construction.

Passing over the familiar consequences of (2) and (3) (D. § 2), we note that by (4), if \(\mathfrak{c}\) is replaced by \(\mathfrak{c}^{-1}\), the rules of algebra for adding fractions also hold; but law (1) brings substantial simplifications, and we single out in particular the following two theorems, which are easy to prove,
\[(\mathfrak{a} + \mathfrak{b} + \mathfrak{c})(\mathfrak{b}\mathfrak{c} + \mathfrak{c}\mathfrak{a} + \mathfrak{a}\mathfrak{b}) = (\mathfrak{b} + \mathfrak{c})(\mathfrak{c} + \mathfrak{a})(\mathfrak{a} + \mathfrak{b}), \tag{5}\]
\[(\mathfrak{a} + \mathfrak{b})^m = \mathfrak{a}^m + \mathfrak{a}^{m-1}\mathfrak{b} + \cdots + \mathfrak{a}\mathfrak{b}^{m-1} + \mathfrak{b}^m\tag{6}\]
(D. \Go{en-V94-s170}{§ 170}, p. 503) and which we will use at once. If we multiply the right-hand side of (6), where \(m \geqq 0\), by \((\mathfrak{a}^m + \mathfrak{b}^m)\), we get a product \(= (\mathfrak{a} + \mathfrak{b})^{2m}\), so in our group we also have \((\mathfrak{a} + \mathfrak{b})^m = \mathfrak{a}^m + \mathfrak{b}^m\).

First of all we must point out that in assuming the existence of the operation \(+\) within the Abelian group \(\mathfrak{G}\), we have placed an essential \Sp{restriction} on its generality; this is immediately clear from the following

\Sp{Theorem: The only finite group contained in} \(\mathfrak{G}\) \Sp{as a divisor consists of the principal element} \(\mathfrak{o}\).

\Sp{Proof}. If \(\mathfrak{H}\) is a partial group in \(\mathfrak{G}\) consisting of \(h\) elements \(\mathfrak{a}\), then as we know \(\mathfrak{a}^h = \mathfrak{o}\); from (6) we also get
\[(\mathfrak{a} + \mathfrak{o})^{h-1} = \mathfrak{a}^{h-1} + \mathfrak{a}^{h-2} + \cdots + \mathfrak{a} + \mathfrak{o},\]
and hence
\[\mathfrak{a}(\mathfrak{a} + \mathfrak{o})^{h-1} = \mathfrak{o} + \mathfrak{a}^{h-1} + \cdots + \mathfrak{a}^2 + \mathfrak{a} = (\mathfrak{a} + \mathfrak{o})^{h-1},\]
so \(\mathfrak{a} = \mathfrak{o}\), which was to be proved.

An Abelian group \(\mathfrak{G}\) in which the operation \(+\) exists must therefore, if it is not to consist of a single element \(\mathfrak{o}\) — a case of no interest, which we will exclude — in any event be \NFolio{Z97}{128}an \Sp{infinite} group. Another immediate consequence is the following

\Sp{Theorem: If} \(\mathfrak{a}\) \Sp{is different from} \(\mathfrak{o}\), \Sp{then} \(\mathfrak{a}^r = \mathfrak{a}^s\) \Sp{always implies} \(r = s\).

\Sp{Proof}. For if we assume, for example, that \(r > s\), then \(\mathfrak{a}^{r-s} = \mathfrak{o}\) follows, and the powers \(\mathfrak{o}\), \(\mathfrak{a}\), \(\mathfrak{a}^2 \cdots \mathfrak{a}^{r-s-1}\), whether all distinct or some equal to one another, in any event form a finite group, from which it would follow, contrary to our assumption, that \(\mathfrak{a} = \mathfrak{o}\).

If we now consider the simplest conceivable \Sp{infinite Abelian} group \(\mathfrak{G}\), consisting of all powers \(\mathfrak{a}^r\) of an element \(\mathfrak{a}\) different from \(\mathfrak{o}\), we want to ask: can there be in such a group \(\mathfrak{G}\) an operation \(+\) obeying the above laws \(G\)? Suppose there is; then there must be an integer \(e\) that satisfies the condition
\[\mathfrak{o} + \mathfrak{a} = \mathfrak{a}^e.\tag{7}\]
Now if this number \(e\) is \Sp{positive}, we add to both sides, using (1), all the powers \(\mathfrak{a}^r\) whose exponents \(r\) satisfy the condition \(1 \leqq r \leqq e\), and get
\[\mathfrak{o} + \mathfrak{a} + \cdots + \mathfrak{a}^e = \mathfrak{a} + \cdots + \mathfrak{a}^e,\]
and hence
\[(\mathfrak{o} + \mathfrak{a})^e = \mathfrak{a}(\mathfrak{o} + \mathfrak{a})^{e-1}, \quad \mathfrak{o} + \mathfrak{a} = \mathfrak{a},\]
so we must have \(e = 1\). If \(m \geqq 0\), it follows from this that
\[\mathfrak{a}^m = (\mathfrak{o} + \mathfrak{a})^m = \mathfrak{o} + \mathfrak{a} + \cdots + \mathfrak{a}^m,\]
so by (1) we also have
\[\mathfrak{o} + \mathfrak{a}^m = \mathfrak{a}^m,\]
from which we get the general law
\[\mathfrak{a}^r + \mathfrak{a}^s = \mathfrak{a}^h, \tag{8}\]
where \(h\) denotes the \Sp{algebraically greater} of the two rational integers \(r\), \(s\). Conversely, if we take this law as the definition of the operation \(+\) within the group of powers \(\mathfrak{G}\), it is clear that the laws \(G\) are indeed satisfied. The second assumption, that the exponent \(e\) in (7) is \Sp{not positive}, can be treated in much the same way; but this case can be reduced to the preceding one more briefly. For if we recall that our group \(\mathfrak{G}\) can also be viewed as the collection of all the powers of the reciprocal element \(\mathfrak{b} = \mathfrak{a}^{-1}\), so that (7) takes the form \NFolio{Z97}{129}\(\mathfrak{o} + \mathfrak{b} = \mathfrak{b}^{1-e}\), then the exponent, which on our present assumption is \Sp{positive}, must satisfy \(1 - e = 1\), so that \(e = 0\), and in this case the above law \(\mathfrak{b}^r + \mathfrak{b}^s = \mathfrak{b}^h\) gives the law
\[\mathfrak{a}^r + \mathfrak{a}^s = \mathfrak{a}^k, \tag{9}\]
where \(k\) denotes the \Sp{algebraically smaller} of the numbers \(r\), \(s\). In the infinite Abelian group \(\mathfrak{G}\) consisting of all the powers of an element \(\mathfrak{a}\), there are therefore \Sp{two distinct operations} \(+\), each of which by its definition (8) or (9) satisfies the four laws \(G\).

Now that the preceding example of the group of powers has shed some light on the nature of these laws, I will give two more examples of Abelian groups \(\mathfrak{G}\) in which, besides the group operation (multiplication), there are also operations \(+\) (additions) that obey these laws. The system of all \Sp{ideal fractions} \(\mathfrak{a}\) of a field \(\Omega\) of finite degree, including the \Sp{ideals} as \Sp{integral} ideal fractions, forms an Abelian group \(\mathfrak{G}\), since their multiplication (the group operation) satisfies laws (1), (2), (3) given in \Go{en-Z97-s5}{§ 5} (D. \Go{en-V94-s178}{§ 178}, p. 560, note); further, the greatest common divisor \(\mathfrak{a} + \mathfrak{b}\) of any two such ideal fractions \(\mathfrak{a}\), \(\mathfrak{b}\) is also contained in \(\mathfrak{G}\), and because the ideal fractions are also modules, the operation \(+\) defined in this way satisfies the above laws \(G\) as well. This example has the further special property that every element \(\mathfrak{a}\) of the group \(\mathfrak{G}\) can always be written, and in only one way, as a product of powers \(\mathfrak{p}^r\) whose bases \(\mathfrak{p}\) are certain distinguished elements of the group \(\mathfrak{G}\), namely the \Sp{prime ideals} of the field \(\Omega\), while the exponents \(r\) can run through all the rational integers; now, to show that this property is not, as one might suppose, the deeper reason why the operation \(+\) exists in the group \(\mathfrak{G}\), I will give a \Sp{second} example in which this property is absent.

If \(a\) is a fixed nonzero \Sp{algebraic number}\Fn{Cf. pp. 427, 452, 524 of the second, third, and fourth editions of Dirichlet's Zahlentheorie.} and \(\mathfrak{o}\) is the system of all \Sp{algebraic units}\Fn{Ibid., pp. 439, 457, 532.}, then all the numbers \Sp{associated} with \(a\), that is, all products of the \NFolio{Z97}{130}form \(ae\), where \(e\) runs through all units, form a system \(\mathfrak{a}\) that remains unchanged if \(a\) itself is replaced by any number in \(\mathfrak{a}\) of the form \(ae\); this is because the products and quotients of any two units are also units. Every number in \(\mathfrak{a}\) can thus serve as a representative or generating number of \(\mathfrak{a}\). Obviously \(\mathfrak{o}\) is itself such a system, and the number 1 or any other unit can serve as its representative. If \(\mathfrak{b}\) is another such system, generated by the number \(b\), it is clear that all products formed from one factor in the system \(\mathfrak{a}\) and one factor in the system \(\mathfrak{b}\) belong to the system generated by the product \(ab\); if we call this last system (whose numbers, conversely, can always be written as such products of numbers from \(\mathfrak{a}\) and \(\mathfrak{b}\), and in fact in infinitely many ways) the \Sp{product} of the systems \(\mathfrak{a}\), \(\mathfrak{b}\), and denote it by \(\mathfrak{a}\mathfrak{b}\), then with this operation of multiplication the collection of all these systems \(\mathfrak{a}\) obviously forms an Abelian group \(\mathfrak{G}\), whose principal element is the system \(\mathfrak{o}\) of all units, while the element reciprocal to \(\mathfrak{a}\), namely \(\mathfrak{a}^{-1}\), is generated by the number \(a^{-1}\). It is for a much deeper reason, however, that we can introduce into this group \(\mathfrak{G}\) a second operation \(+\) that obeys the laws \(G\). I have proved\Fn{Cf. pp. 465, 541, 577 of the second, third, and fourth editions of Dirichlet's Zahlentheorie.} that any two algebraic numbers \(a\), \(b\) have a so-called greatest common divisor \(d\), characterized by the existence of four algebraic \Sp{integers}\Fn{Ibid., pp. 437, 452, 524.} \(a'\), \(b'\), \(x\), \(y\) satisfying the conditions
\[a = da', \quad b = db', \quad ax + by = d;\tag{10}\]
it is true that the theorem was proved only for the one case that mattered then, where \(a\) and \(b\) (and therefore \(d\) as well) are \Sp{integral} numbers, but since any two algebraic numbers \(a\), \(b\) can always be turned, by multiplying by a nonzero factor \(m\), into integral numbers \(ma\), \(mb\)\Fn{Ibid., pp. 439, 493, 525.}, we see at once that the theorem holds in general if we denote the greatest common divisor of the integral numbers \(ma\), \(mb\) by \(md\). The form of the characteristic equations (10) shows further that \NFolio{Z97}{131}to any two given numbers \(a\), \(b\) there always correspond infinitely many such numbers \(d\), whose collection is the system \(\mathfrak{d}\) generated in the way described above by any one of them, and this system \(\mathfrak{d}\) also remains unchanged if \(a\), \(b\) are replaced by any numbers from their corresponding systems \(\mathfrak{a}\), \(\mathfrak{b}\). Thus the element \(\mathfrak{d}\) of our group \(\mathfrak{G}\) is completely determined by the elements \(\mathfrak{a}\), \(\mathfrak{b}\), and so a new operation \(+\) is uniquely defined by stipulating \(\mathfrak{a} + \mathfrak{b} = \mathfrak{d}\); the reader will have no difficulty deducing from equations (10) that it satisfies the four laws \(G\). But I will note in closing that in this group \(\mathfrak{G}\) there is no way of expressing all the elements \(\mathfrak{a}\) as products of powers of fixed prime elements (cf. D., \Go{en-V94-s174}{§ 174}).

We leave these examples and turn to an arbitrary Abelian group \(\mathfrak{G}\) in which there is an addition \(+\) with the above properties. In introducing a series of names modeled on those of number theory, we note first of all that they always refer to this one operation \(+\); this needs to be stressed because, as will soon become clear, in every such group \(\mathfrak{G}\) there are at least \Sp{two distinct} such operations \(+\) (cf. the example above, on p. 128, of the group consisting of all the powers \(\mathfrak{a}^r\)).

We call an element \(\mathfrak{a}\) of the group \(\mathfrak{G}\) \Sp{integral} if \(\mathfrak{a} + \mathfrak{o} = \mathfrak{o}\), and otherwise \Sp{fractional}. It follows first that all products and sums of integral elements are also integral; for adding the two equations \(\mathfrak{a} + \mathfrak{o} = \mathfrak{o}\), \(\mathfrak{b} + \mathfrak{o} = \mathfrak{o}\) gives \((\mathfrak{a} + \mathfrak{b}) + \mathfrak{o} = \mathfrak{o}\). If we then multiply the first by \(\mathfrak{b}\), we get \(\mathfrak{a}\mathfrak{b} + \mathfrak{b} = \mathfrak{b}\), and if we add \(\mathfrak{o}\) to both sides, it follows that \(\mathfrak{a}\mathfrak{b} + \mathfrak{o} = \mathfrak{o}\), which was to be proved.

The (integral or fractional) element \(\mathfrak{a}\) is to be called \Sp{divisible} by \(\mathfrak{b}\) if \(\mathfrak{a} + \mathfrak{b} = \mathfrak{b}\); this obviously amounts to saying that \(\mathfrak{a}\mathfrak{b}^{-1}\) is an \Sp{integral} element \(\mathfrak{g}\), so that \(\mathfrak{a} = \mathfrak{b}\mathfrak{g}\). We also call \(\mathfrak{a}\) a \Sp{multiple} of \(\mathfrak{b}\), and \(\mathfrak{b}\) a divisor of \(\mathfrak{a}\), and it is clear that the elements divisible by the principal element \(\mathfrak{o}\), and only these, are integral. If we use (as in the theory of modules) the double notation
\[\mathfrak{a} > \mathfrak{b}, \quad \mathfrak{b} < \mathfrak{a}\]
for this divisibility, we easily find that \(\mathfrak{a} > \mathfrak{b}\) and \(\mathfrak{b} > \mathfrak{c}\) imply \(\mathfrak{a} > \mathfrak{c}\), and that \(\mathfrak{a} > \mathfrak{b}\) and \(\mathfrak{b} > \mathfrak{a}\) imply \(\mathfrak{a} = \mathfrak{b}\).

\NFolio{Z97}{132}The sum \(\mathfrak{a} + \mathfrak{b}\) of any two elements \(\mathfrak{a}\), \(\mathfrak{b}\) is always a common divisor of them, and any common divisor \(\mathfrak{n}\) of \(\mathfrak{a}\), \(\mathfrak{b}\) is a divisor of the sum \(\mathfrak{a} + \mathfrak{b}\), since adding \(\mathfrak{a} + \mathfrak{n} = \mathfrak{n}\) and \(\mathfrak{b} + \mathfrak{n} = \mathfrak{n}\) gives \((\mathfrak{a} + \mathfrak{b}) + \mathfrak{n} = \mathfrak{n}\); to keep the analogy, we can therefore also call the sum \(\mathfrak{a} + \mathfrak{b}\) the \Sp{greatest} common divisor of \(\mathfrak{a}\), \(\mathfrak{b}\).

Two elements \(\mathfrak{a}\), \(\mathfrak{b}\) are to be called \Sp{disjoint}\Fn{This word is used here in quite a different sense from the one it has for combinations in \Go{en-Z97-s3}{§ 3}, namely by analogy with the concept of relatively prime numbers in number theory.} if their sum \(\mathfrak{a} + \mathfrak{b} = \mathfrak{o}\); two such elements \(\mathfrak{a}\), \(\mathfrak{b}\) are obviously always \Sp{integral} elements, and \(\mathfrak{o}\) is their only \Sp{integral} common divisor.

If \(\mathfrak{a}\) is disjoint from \(\mathfrak{b}\) and from \(\mathfrak{c}\), then \(\mathfrak{a}\) is also disjoint from \(\mathfrak{b}\mathfrak{c}\); for if we multiply the first of the two equations \(\mathfrak{a} + \mathfrak{b} = \mathfrak{o}\), \(\mathfrak{a} + \mathfrak{c} = \mathfrak{o}\), the second of which also gives \(\mathfrak{c} + \mathfrak{o} = \mathfrak{o}\) and hence \(\mathfrak{a}\mathfrak{c} + \mathfrak{a} = \mathfrak{a}\), by \(\mathfrak{c}\), we get \(\mathfrak{a}\mathfrak{c} + \mathfrak{b}\mathfrak{c} = \mathfrak{c}\); adding \(\mathfrak{a}\) to both sides then gives \((\mathfrak{a} + \mathfrak{a}\mathfrak{c}) + \mathfrak{b}\mathfrak{c} = \mathfrak{a} + \mathfrak{c}\), and so \(\mathfrak{a} + \mathfrak{b}\mathfrak{c} = \mathfrak{o}\), which was to be proved.

Conversely, if \(\mathfrak{a}\) is disjoint from the product \(\mathfrak{b}\mathfrak{c}\) of the two \Sp{integral} elements \(\mathfrak{b}\), \(\mathfrak{c}\), then \(\mathfrak{a}\) is also disjoint from each of the two factors \(\mathfrak{b}\), \(\mathfrak{c}\); for the last of the three assumptions \(\mathfrak{a} + \mathfrak{b}\mathfrak{c} = \mathfrak{o}\), \(\mathfrak{b} + \mathfrak{o} = \mathfrak{o}\), \(\mathfrak{c} + \mathfrak{o} = \mathfrak{o}\) gives \(\mathfrak{b} = \mathfrak{b}\mathfrak{c} + \mathfrak{b}\), hence \(\mathfrak{a} + \mathfrak{b} = (\mathfrak{a} + \mathfrak{b}\mathfrak{c}) + \mathfrak{b} = \mathfrak{o} + \mathfrak{b} = \mathfrak{o}\), which was to be proved.

Repeatedly applying these two theorems gives a more general one: two products \(\mathfrak{p}\), \(\mathfrak{q}\) are certainly disjoint if every factor of \(\mathfrak{p}\) is disjoint from every factor of \(\mathfrak{q}\), and conversely the latter also follows from the former if all these factors are integral as well.

If \(\mathfrak{a}\), \(\mathfrak{b}\) are arbitrary elements, the elements formed from them by
\[\mathfrak{a}' = \frac{\mathfrak{a}}{\mathfrak{a} + \mathfrak{b}}, \quad \mathfrak{b}' = \frac{\mathfrak{b}}{\mathfrak{a} + \mathfrak{b}}\]
are always disjoint, that is, \(\mathfrak{a}' + \mathfrak{b}' = \mathfrak{o}\); we can therefore write
\[\mathfrak{a} = (\mathfrak{a} + \mathfrak{b})\mathfrak{a}', \quad \mathfrak{b} = (\mathfrak{a} + \mathfrak{b})\mathfrak{b}',\]
and so every quotient \((\mathfrak{a} : \mathfrak{b})\), and thus also every element \(\mathfrak{a} = (\mathfrak{a} : \mathfrak{o})\), can be written in the form \((\mathfrak{a}' : \mathfrak{b}')\), that is, as the quotient of two disjoint elements \(\mathfrak{a}'\), \(\mathfrak{b}'\); it is easy to prove that there is only one such representation.

\NFolio{Z97}{133}Passing over a number of other theorems about disjoint elements that are just as easy to prove, we turn to the \Sp{common multiples} \(\mathfrak{c}\) of two elements \(\mathfrak{a}\), \(\mathfrak{b}\), keeping the meaning just assigned to \(\mathfrak{a}'\), \(\mathfrak{b}'\). Multiplying the assumptions \(\mathfrak{c} + \mathfrak{a} = \mathfrak{a}\), \(\mathfrak{c} + \mathfrak{b} = \mathfrak{b}\) by \(\mathfrak{b}\), \(\mathfrak{a}\) respectively gives \(\mathfrak{b}\mathfrak{c} + \mathfrak{a}\mathfrak{b} = \mathfrak{a}\mathfrak{b}\), \(\mathfrak{a}\mathfrak{c} + \mathfrak{a}\mathfrak{b} = \mathfrak{a}\mathfrak{b}\), and adding gives \((\mathfrak{a} + \mathfrak{b})\mathfrak{c} + \mathfrak{a}\mathfrak{b} = \mathfrak{a}\mathfrak{b}\); or, if we divide by \((\mathfrak{a} + \mathfrak{b})\) and set
\[\mathfrak{m} = \frac{\mathfrak{a}\mathfrak{b}}{\mathfrak{a} + \mathfrak{b}} = \mathfrak{a}\mathfrak{b}' = \mathfrak{b}\mathfrak{a}' = (\mathfrak{a} + \mathfrak{b})\mathfrak{a}'\mathfrak{b}',\]
we get \(\mathfrak{c} + \mathfrak{m} = \mathfrak{m}\), that is, \(\mathfrak{c}\) is divisible by \(\mathfrak{m}\). Now since disjoint elements \(\mathfrak{a}'\), \(\mathfrak{b}'\) are always integral, \(\mathfrak{m}\) is itself divisible by \(\mathfrak{a}\) and \(\mathfrak{b}\), so the common multiples \(\mathfrak{c}\) of \(\mathfrak{a}\), \(\mathfrak{b}\) are exactly all the multiples of this element \(\mathfrak{m}\), which by analogy with number theory may therefore be called the \Sp{least} common multiple of \(\mathfrak{a}\), \(\mathfrak{b}\). We will now introduce the formation of this element \(\mathfrak{m}\) from the elements \(\mathfrak{a}\), \(\mathfrak{b}\) into our group as a new \Sp{operation} \(-\); it is thus defined by
\[\mathfrak{a} - \mathfrak{b} = \frac{\mathfrak{a}\mathfrak{b}}{\mathfrak{a} + \mathfrak{b}}\tag{11}\]
or, what amounts to the same thing, by
\[\mathfrak{a} - \mathfrak{b} = (\mathfrak{a}^{-1} + \mathfrak{b}^{-1})^{-1}, \tag{12}\]
and at the same time we have the theorem
\[(\mathfrak{a} + \mathfrak{b})(\mathfrak{a} - \mathfrak{b}) = \mathfrak{a}\mathfrak{b}. \tag{13}\]

First of all, we note that this new operation — on its own and in conjunction with the group operation — obeys the following four laws
\[\mathfrak{a} - \mathfrak{a} = \mathfrak{a}, \tag{1'}\]
\[\mathfrak{a} - \mathfrak{b} = \mathfrak{b} - \mathfrak{a}, \tag{2'}\]
\[(\mathfrak{a} - \mathfrak{b}) - \mathfrak{c} = \mathfrak{a} - (\mathfrak{b} - \mathfrak{c}), \tag{3'}\]
\[(\mathfrak{a} - \mathfrak{b})\mathfrak{c} = \mathfrak{a}\mathfrak{c} - \mathfrak{b}\mathfrak{c},\tag{4'}\]
which correspond exactly to the laws \(G\) and which we will denote collectively by \(G'\). The proofs of \((1')\) and \((2')\) are plain. Further, by definition
\[(\mathfrak{a} - \mathfrak{b}) - \mathfrak{c} = \frac{(\mathfrak{a} - \mathfrak{b})\mathfrak{c}}{(\mathfrak{a} - \mathfrak{b}) + \mathfrak{c}},\]
\NFolio{Z97}{134}and if, using (13), we multiply the numerator and the denominator of the fraction on the right by \((\mathfrak{a} + \mathfrak{b})\), we get
\[(\mathfrak{a} - \mathfrak{b}) - \mathfrak{c} = \frac{\mathfrak{a}\mathfrak{b}\mathfrak{c}}{\mathfrak{b}\mathfrak{c} + \mathfrak{c}\mathfrak{a} + \mathfrak{a}\mathfrak{b}} = (\mathfrak{a}^{-1} + \mathfrak{b}^{-1} + \mathfrak{c}^{-1})^{-1},\]
from which \((3')\) follows by symmetry. Likewise we get equation \((4')\), since each of its two sides, when multiplied by \((\mathfrak{a} + \mathfrak{b})\mathfrak{c} = (\mathfrak{a}\mathfrak{c} + \mathfrak{b}\mathfrak{c})\), gives the same product \(\mathfrak{a}\mathfrak{b}\mathfrak{c}^2\).

We thus come to the remarkable fact already announced above: if in an Abelian group \(\mathfrak{G}\) there is an operation \(+\) obeying the laws \(G\), we can always derive from it a second operation \(-\) that obeys exactly the same laws. The question then is: could these two operations \(\pm\) perhaps be identical? Suppose two elements \(\mathfrak{a}\), \(\mathfrak{b}\) satisfy the condition \(\mathfrak{a} - \mathfrak{b} = \mathfrak{a} + \mathfrak{b}\), from which, by multiplying by \((\mathfrak{a} + \mathfrak{b})\), we also get \(\mathfrak{a}\mathfrak{b} = (\mathfrak{a} + \mathfrak{b})^2 = \mathfrak{a}^2 + \mathfrak{a}\mathfrak{b} + \mathfrak{b}^2\); then by adding \(\mathfrak{a}^2\) and by adding \(\mathfrak{b}^2\) we get the two equations \(\mathfrak{a}(\mathfrak{a} + \mathfrak{b}) = (\mathfrak{a} + \mathfrak{b})^2\) and \(\mathfrak{b}(\mathfrak{a} + \mathfrak{b}) = (\mathfrak{a} + \mathfrak{b})^2\), so \(\mathfrak{a} = \mathfrak{b} = \mathfrak{a} + \mathfrak{b}\). Thus, since for any two \Sp{distinct} elements \(\mathfrak{a}\), \(\mathfrak{b}\) the element \((\mathfrak{a} - \mathfrak{b})\) is also different from \((\mathfrak{a} + \mathfrak{b})\), the two operations \(\pm\) are \Sp{not} identical; but (12) also shows that they interchange completely if every element \(\mathfrak{a}\) of the group \(\mathfrak{G}\) is replaced by its reciprocal element \(\mathfrak{a}^{-1}\) (cf. the example above of the simple group of powers). We will also note here that theorem (12), extended to any number of elements, can be written in the double form\Fn{Cf. D. \Go{en-V94-s178}{§ 178}, p. 555.}
\[(\mathfrak{a} - \mathfrak{b} - \mathfrak{c} - \cdots)^{-1} = \mathfrak{a}^{-1} + \mathfrak{b}^{-1} + \mathfrak{c}^{-1} + \cdots, \tag{14}\]
\[(\mathfrak{a} + \mathfrak{b} + \mathfrak{c} + \cdots)^{-1} = \mathfrak{a}^{-1} - \mathfrak{b}^{-1} - \mathfrak{c}^{-1} - \cdots,\tag{15}\]
which is easy to prove by complete induction.

We find further the other remarkable fact that between the two operations \(\pm\) the relations
\[\mathfrak{a} + (\mathfrak{a} - \mathfrak{b}) = \mathfrak{a}, \tag{16}\]
\[\mathfrak{a} - (\mathfrak{a} + \mathfrak{b}) = \mathfrak{a}\tag{17}\]
also hold. These already follow from the fact that \(\mathfrak{a} - \mathfrak{b}\) is divisible by \(\mathfrak{a}\), and \(\mathfrak{a}\) by \(\mathfrak{a} + \mathfrak{b}\); but we can also prove them \NFolio{Z97}{135}by multiplying the left-hand side of the first equation by \((\mathfrak{a} + \mathfrak{b})\), and that of the second by \((\mathfrak{a} - \mathfrak{b})\), which by (13) gives the products \(\mathfrak{a}(\mathfrak{a} + \mathfrak{b})\), \(\mathfrak{a}(\mathfrak{a} - \mathfrak{b})\) respectively. Obviously the six laws (2), (3), \((2')\), \((3')\), (16), (17), in which the group operation proper does not occur at all, agree exactly with the six laws \(A\) of \Go{en-Z97-s3}{§ 3}, which then formed the basis for the considerations of \Go{en-Z97-s4}{§ 4}. We can therefore say that our Abelian group \(\mathfrak{G}\), if we disregard the multiplication of its elements altogether and consider only the two operations \(\pm\), is also a \Sp{dual group}, and we will show in closing that it is of the \Sp{ideal type}, that is, that the double law (5) of \Go{en-Z97-s3}{§ 3} holds in it:
\[(\mathfrak{a} - \mathfrak{b}) + (\mathfrak{a} - \mathfrak{c}) = \mathfrak{a} - (\mathfrak{b} + \mathfrak{c}), \tag{18}\]
\[(\mathfrak{a} + \mathfrak{b}) - (\mathfrak{a} + \mathfrak{c}) = \mathfrak{a} + (\mathfrak{b} - \mathfrak{c}). \tag{19}\]
This follows from the definition of the operation \(-\) by the following calculations:
\[\begin{aligned} (\mathfrak{a} - \mathfrak{b}) + (\mathfrak{a} - \mathfrak{c}) &= \frac{\mathfrak{a}\mathfrak{b}}{\mathfrak{a} + \mathfrak{b}} + \frac{\mathfrak{a}\mathfrak{c}}{\mathfrak{a} + \mathfrak{c}} = \frac{\mathfrak{a}(\mathfrak{b}\mathfrak{c} + \mathfrak{c}\mathfrak{a} + \mathfrak{a}\mathfrak{b})}{(\mathfrak{a} + \mathfrak{b})(\mathfrak{c} + \mathfrak{a})}, \\ \mathfrak{a} - (\mathfrak{b} + \mathfrak{c}) &= \frac{\mathfrak{a}(\mathfrak{b} + \mathfrak{c})}{\mathfrak{a} + \mathfrak{b} + \mathfrak{c}}, \\ (\mathfrak{a} + \mathfrak{b}) - (\mathfrak{a} + \mathfrak{c}) &= \frac{(\mathfrak{a} + \mathfrak{b})(\mathfrak{c} + \mathfrak{a})}{\mathfrak{a} + \mathfrak{b} + \mathfrak{c}}, \\ \mathfrak{a} + (\mathfrak{b} - \mathfrak{c}) &= \mathfrak{a} + \frac{\mathfrak{b}\mathfrak{c}}{\mathfrak{b} + \mathfrak{c}} = \frac{\mathfrak{b}\mathfrak{c} + \mathfrak{c}\mathfrak{a} + \mathfrak{a}\mathfrak{b}}{\mathfrak{b} + \mathfrak{c}}. \end{aligned}\]
By theorem (5) above the first two expressions are identical, and so are the last two, which was to be proved.

\Head{\SecMark{Z97-s7}{§ 7. Solution of the Problem}§ 7.}
\Head{Solution of the Problem.}
We now return to the problem treated in \Go{en-Z97-s1}{§§ 1} and 2 for rational numbers, to carry it over to an arbitrary given system of \(n\) elements
\[\mathfrak{a}_1, \mathfrak{a}_2 \cdots \mathfrak{a}_n\tag{1}\]
of the Abelian group \(\mathfrak{G}\) considered in \Go{en-Z97-s5}{§§ 5} and 6. The problem is to find those decompositions of these elements \NFolio{Z97}{136}into factors that can be derived by forming the greatest common divisors
\[\begin{array}{l} \mathfrak{a}_1 + \mathfrak{a}_2, \quad \mathfrak{a}_1 + \mathfrak{a}_3 \cdots, \\ \mathfrak{a}_1 + \mathfrak{a}_2 + \mathfrak{a}_3, \quad \mathfrak{a}_1 + \mathfrak{a}_2 + \mathfrak{a}_4 \cdots, \\ \mathfrak{a}_1 + \mathfrak{a}_2 + \mathfrak{a}_3 + \mathfrak{a}_4 \cdots, \\ \hdotsfor{1}\end{array}\]
of any combinations of these elements; since we assume that these greatest common divisors can always be formed, they too are to be taken as given.

For this purpose we use the notation described in \Go{en-Z97-s5}{§ 5}, first assigning the symbols
\[(1,0), (2,0) \cdots (n, 0)\tag{2}\]
in order to the \(n\) \Sp{given} elements (1). Now whereas in \Go{en-Z97-s5}{§ 5} we could regard all other elements of the form \((\alpha, 0)\), where \(\alpha\) denotes any combination of the \(n\) distinguishing symbols \(1, 2 \cdots n\), as open to \Sp{arbitrary} choice or as given, we will now do away with that freedom of choice altogether by stipulating that
\[(\alpha, 0) = (\varepsilon_1, 0) + (\varepsilon_2, 0) + \cdots,\tag{3}\]
where \(\varepsilon_1\), \(\varepsilon_2 \cdots\) denote all the combinations of the \Sp{first} degree whose sum is the combination \(\alpha\); thus \((\alpha, 0)\) is defined as the greatest common divisor of all those group elements \((\varepsilon, 0)\) in the sequence (2) that correspond to the combination elements \(\varepsilon\) contained in \(\alpha\). If \(\alpha\) is itself of the first degree, then the sum (3) consists of a single term, which is the corresponding element in the sequence (2). All the elements \((\alpha, 0)\) are now completely \Sp{given} by (2), except for the element \((0,0)\), which for the time being may still remain \Sp{arbitrary}.

From these elements \((\alpha, 0)\), whose number \(= 2^n\), we now form, according to definition (9) in \Go{en-Z97-s5}{§ 5} and thus by multiplication and division, all elements of the form \((\alpha, \beta)\); these too, therefore, are completely \Sp{given} by the \(n\) elements (2) \Sp{if} \(\alpha\) \Sp{is different from} 0, while in all expressions of the form \((0, \beta)\) the element \((0, 0)\) also occurs. Then Theorems I to V proved in \Go{en-Z97-s5}{§ 5} hold, and of these the general \Sp{product theorem} III gives the \Sp{complete solution of our problem}. But we will make the nature \NFolio{Z97}{137}of this solution clear by the following theorems, which follow from definition (3).

\Sp{Theorem} I. \Sp{If the combinations} \(\alpha\), \(\beta\) \Sp{are different from} 0 \Sp{and} \(\omega\) \Sp{is arbitrary, then}
\[(\alpha, \omega) + (\beta, \omega) = (\alpha + \beta, \omega). \tag{4}\]

\Sp{Proof}. First, it is clear that this theorem holds for \(\omega = 0\). For if \(\varepsilon\) runs through all the elements of the combination \(\alpha\), and likewise \(\eta\) through all the elements of the combination \(\beta\), then by (3) \((\alpha, 0)\) is the sum of all \((\varepsilon, 0)\), \((\beta, 0)\) is likewise the sum of all \((\eta, 0)\), and \((\alpha + \beta, 0)\) is the sum of all \((\theta, 0)\), where \(\theta\) runs through all the elements of the combination \((\alpha + \beta)\). Now if \(\alpha\) and \(\beta\) have elements \(\varepsilon = \eta\) in common, the term \((\varepsilon, 0) = (\eta, 0)\) does indeed occur on the left-hand side of the equation (4) to be proved, both in the sum \((\alpha, 0)\) and in the sum \((\beta, 0)\); but by the theorem \(\mathfrak{a} + \mathfrak{a} = \mathfrak{a}\) such a term need be counted only once, and since the elements of \(\alpha\) and those of \(\beta\) together exhaust all the elements \(\theta\) of the sum \((\alpha + \beta)\), the theorem is true in this case, \(\omega = 0\). We now assume that the theorem has been proved for all combinations \(\omega\) of degree \(r\), and want to show that it then also holds (if \(r < n\)) for every combination of degree \((r + 1)\). Every such combination can be written in the form \(\omega + \varepsilon\), where \(\varepsilon\) now denotes any combination of the first degree not contained in the combination \(\omega\) of degree \(r\). If further we set, for short,
\[(\alpha, \omega) = \mathfrak{a}, \quad (\beta, \omega) = \mathfrak{b}, \quad (\varepsilon, \omega) = \mathfrak{c},\]
then our induction hypothesis gives
\[\begin{aligned} (\alpha + \varepsilon, \omega) &= \mathfrak{a} + \mathfrak{c}, & (\beta + \varepsilon, \omega) &= \mathfrak{b} + \mathfrak{c}, \\ (\alpha + \beta, \omega) &= \mathfrak{a} + \mathfrak{b}, & (\alpha + \beta + \varepsilon, \omega) &= \mathfrak{a} + \mathfrak{b} + \mathfrak{c}, \end{aligned}\]
and from the special product theorem II in \Go{en-Z97-s5}{§ 5} we get
\[\begin{gathered} \mathfrak{a} = (\mathfrak{a} + \mathfrak{c})(\alpha, \omega + \varepsilon), \quad \mathfrak{b} = (\mathfrak{b} + \mathfrak{c})(\beta, \omega + \varepsilon), \\ \mathfrak{a} + \mathfrak{b} = (\mathfrak{a} + \mathfrak{b} + \mathfrak{c})(\alpha + \beta, \omega + \varepsilon). \end{gathered}\]
It follows further that
\[\begin{gathered} (\mathfrak{a} + \mathfrak{c})(\mathfrak{b} + \mathfrak{c})\{(\alpha, \omega + \varepsilon) + (\beta, \omega + \varepsilon)\} = \mathfrak{a}(\mathfrak{b} + \mathfrak{c}) + \mathfrak{b}(\mathfrak{a} + \mathfrak{c}) \\ = \mathfrak{b}\mathfrak{c} + \mathfrak{c}\mathfrak{a} + \mathfrak{a}\mathfrak{b}; \end{gathered}\]
if we multiply this equation by the preceding one and divide the resulting equation by equation (5) in \Go{en-Z97-s6}{§ 6}, namely by
\[(\mathfrak{b} + \mathfrak{c})(\mathfrak{c} + \mathfrak{a})(\mathfrak{a} + \mathfrak{b}) = (\mathfrak{a} + \mathfrak{b} + \mathfrak{c})(\mathfrak{b}\mathfrak{c} + \mathfrak{c}\mathfrak{a} + \mathfrak{a}\mathfrak{b}),\]
\NFolio{Z97}{138}we get
\[(\alpha, \omega + \varepsilon) + (\beta, \omega + \varepsilon) = (\alpha + \beta, \omega + \varepsilon),\]
that is, our theorem also holds for every combination \((\omega + \varepsilon)\) of degree \((r + 1)\), and thus in general, which was to be proved.

\Sp{Theorem} II. \Sp{If the combinations} \(\alpha\), \(\beta\) \Sp{are different from} 0, \Sp{then} \((\alpha, \beta)\) \Sp{is an integral element of the group} \(\mathfrak{G}\).

\Sp{Proof}. If \(\beta\) is different from 0, then by Theorem I in \Go{en-Z97-s5}{§ 5} we have both elements \((\beta, \beta)\) and \((\alpha + \beta, \beta)\) \(= \mathfrak{o}\); and since, if \(\alpha\) is also different from 0, the theorem just proved gives \((\alpha,\penalty300  \beta) + (\beta,\penalty300  \beta) = (\alpha + \beta,\penalty300  \beta)\), it follows that \((\alpha, \beta) + \mathfrak{o} = \mathfrak{o}\), which was to be proved.

\Sp{Theorem} III. \Sp{If the four combinations} \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) \Sp{satisfy the condition} \(\alpha + \beta = \gamma + \delta\), \Sp{and if in addition the intersections} \(\alpha - \delta\) \Sp{and} \(\beta - \gamma\) \Sp{are both different from} 0, \Sp{then} \((\alpha, \beta)\) \Sp{and} \((\gamma, \delta)\) \Sp{are disjoint elements, in symbols}
\[(\alpha, \beta) + (\gamma, \delta) = \mathfrak{o}. \tag{5}\]

\Sp{Proof}. If the condition \(\alpha + \beta = \gamma + \delta\) is satisfied, then by a theorem proved in \Go{en-Z97-s3}{§ 3} (p. 111) we have
\[\begin{gathered} \beta = \varrho + \omega, \quad \delta = \sigma + \omega, \\ \alpha + \varrho = \gamma + \sigma = \alpha + \gamma, \end{gathered}\]
where for short we have set
\[\beta - \gamma = \varrho, \quad \alpha - \delta = \sigma, \quad \beta - \delta = \omega.\]
We now apply the general product theorem III of \Go{en-Z97-s5}{§ 5} to the two elements \((\alpha, \omega)\), \((\gamma, \omega)\), replacing the combination denoted there by \(\gamma\) first by \(\varrho\) and then by \(\sigma\); in the equations thus obtained,
\[\begin{aligned} (\alpha, \omega) &= \prod(\alpha + \varrho_1, \omega + \varrho_2), \\ (\gamma, \omega) &= \prod(\gamma + \sigma_1, \omega + \sigma_2),\end{aligned}\]
the first product sign ranges over all decompositions \(\varrho = \varrho_1 + \varrho_2\) satisfying the condition \(\varrho_1 - \varrho_2 = 0\), and the second over all decompositions \(\sigma = \sigma_1 + \sigma_2\) satisfying the condition \(\sigma_1 - \sigma_2 = 0\). Now since by assumption the two intersections \(\varrho\), \(\sigma\) (and thus also \(\alpha\), \(\beta\), \(\gamma\), \(\delta\)) are different from 0, each of these two products consists of at least two factors, and in particular the factors \((\alpha + \varrho, \omega)\) and \((\gamma + \sigma, \omega)\), which correspond to the decompositions \(\varrho_1 = \varrho\), \(\varrho_2 = 0\) and \(\sigma_1 = \sigma\), \(\sigma_2 = 0\), are identical to \((\alpha + \gamma, \omega)\); if, then, we denote the products of all the \Sp{remaining} factors by \(\mathfrak{p}\) and \(\mathfrak{q}\) respectively, we have
\[(\alpha, \omega) = (\alpha + \gamma, \omega)\mathfrak{p}, \quad (\gamma, \omega) = (\alpha + \gamma, \omega)\mathfrak{q}.\]
\NFolio{Z97}{139}Since further, as already noted, \(\alpha\), \(\gamma\) are also different from 0, by Theorem I \((\alpha + \gamma, \omega)\) is the sum of the two preceding elements, and hence
\[\mathfrak{p} + \mathfrak{q} = \mathfrak{o},\]
that is, the products \(\mathfrak{p}\), \(\mathfrak{q}\) in question are \Sp{disjoint} from one another. Now \(\mathfrak{p}\) was the product of all those factors \((\alpha + \varrho_1, \omega + \varrho_2)\) in which \(\varrho_2\) is different from 0, and since the same is true of \(\alpha\), and thus also of \(\alpha + \varrho_1\) and \(\omega + \varrho_2\), each such factor \((\alpha + \varrho_1, \omega + \varrho_2)\) is (by Theorem II) an \Sp{integral} element of the group. The same is obviously true of each factor \((\gamma + \sigma_1, \omega + \sigma_2)\) of the product \(\mathfrak{q}\), because \(\gamma\) and \(\sigma_2\), and hence also \(\gamma + \sigma_1\) and \(\omega + \sigma_2\), are different from 0. But since the product \(\mathfrak{p}\) of the integral factors \((\alpha + \varrho_1, \omega + \varrho_2)\), as shown above, is disjoint from the product \(\mathfrak{q}\) of the integral factors \((\gamma + \sigma_1, \omega + \sigma_2)\), it follows from a theorem proved in \Go{en-Z97-s6}{§ 6} (p. 132) that every factor of \(\mathfrak{p}\) is also disjoint from every factor of \(\mathfrak{q}\); but among the former is the factor \((\alpha, \omega + \varrho) = (\alpha, \beta)\) corresponding to the decomposition \(\varrho_1 = 0\), \(\varrho_2 = \varrho\), and among the latter is the factor \((\gamma, \omega + \sigma) = (\gamma, \delta)\) corresponding to the decomposition \(\sigma_1 = 0\), \(\sigma_2 = \sigma\); hence \((\alpha, \beta)\) is disjoint from \((\gamma, \delta)\), which was to be proved.

\Sp{Theorem} IV. \Sp{If the combinations} \(\alpha\), \(\beta\) \Sp{are different from} 0 \Sp{and} \(\omega\) \Sp{is arbitrary, then}
\[(\omega, \alpha) + (\omega, \beta) = (\omega, \alpha + \beta). \tag{6}\]

\Sp{Proof}. By the general product theorem III of \Go{en-Z97-s5}{§ 5} we can write
\[\begin{aligned} (\omega, \alpha) &= \prod(\omega + \beta_1, \alpha + \beta_2), \\ (\omega, \beta) &= \prod(\omega + \alpha_1, \beta + \alpha_2),\end{aligned}\]
where the first product sign ranges over all decompositions \(\beta = \beta_1 + \beta_2\) satisfying the condition \(\beta_1 - \beta_2 = 0\), and the second over all decompositions \(\alpha = \alpha_1 + \alpha_2\) satisfying the condition \(\alpha_1 - \alpha_2 = 0\). Since by our assumption \(\alpha\), \(\beta\) are different from 0, each of these two products consists of at least two factors, and in particular the factors corresponding to the two decompositions \(\beta_1 = 0\), \(\beta_2 = \beta\) and \(\alpha_1 = 0\), \(\alpha_2 = \alpha\) are identical to \((\omega, \alpha + \beta)\); if, then, we denote the products of all the \Sp{remaining} factors by \(\mathfrak{p}\) and \(\mathfrak{q}\) respectively, we have
\[(\omega, \alpha) = (\omega, \alpha + \beta)\mathfrak{p}, \quad (\omega, \beta) = (\omega, \alpha + \beta)\mathfrak{q}.\]
\NFolio{Z97}{140}Now if we compare any factor \((\omega + \beta_1, \alpha + \beta_2)\) of \(\mathfrak{p}\) with any factor \((\omega + \alpha_1, \beta + \alpha_2)\) of \(\mathfrak{q}\), the four combinations occurring in them satisfy, first, the condition
\[(\omega + \beta_1) + (\alpha + \beta_2) = (\omega + \alpha_1) + (\beta + \alpha_2),\]
since each of these two sums \(= \omega + \alpha + \beta\); further, since \(\beta_1\) is a part of \(\beta\) different from 0, and \(\alpha_1\) a part of \(\alpha\) different from 0, the intersections
\[(\omega + \beta_1) - (\beta + \alpha_2), \quad (\omega + \alpha_1) - (\alpha + \beta_2)\]
are both different from 0 as well. But from these properties of the four combinations it follows (by Theorem III) that every factor \((\omega + \beta_1, \alpha + \beta_2)\) of \(\mathfrak{p}\) is disjoint from every factor \((\omega + \alpha_1, \beta + \alpha_2)\) of \(\mathfrak{q}\); by a theorem proved in \Go{en-Z97-s6}{§ 6} (p. 132), therefore, \(\mathfrak{p}\) is also disjoint from \(\mathfrak{q}\), so that
\[\mathfrak{p} + \mathfrak{q} = \mathfrak{o},\]
and from this, by adding the last two representations of \((\omega, \alpha)\) and \((\omega, \beta)\), we get equation (6), which was to be proved.

\Sp{Theorem} V. \Sp{If the combination} \(\alpha\) \Sp{is different from} 0 \Sp{and} \(\omega\) \Sp{is arbitrary, then} \((\omega, \alpha)\) \Sp{is the sum of all} \((\omega, \varepsilon)\), \Sp{where} \(\varepsilon\) \Sp{runs through all the combinations of the first degree contained in} \(\alpha\).

This is obviously an immediate consequence of the preceding Theorem IV. If we compare the special case \(\omega = 0\) with the above definition (3) of the elements \((\alpha, 0)\), we see that the analogy between the elements \((\alpha, 0)\) and \((0, \alpha)\), already pointed out at the end of \Go{en-Z97-s5}{§ 5}, still holds under our present restrictions on the choice of these elements.

\Sp{Theorem} VI. \Sp{If the combination} \(\alpha\) \Sp{is different from} 0 \Sp{and} \(\omega\) \Sp{is arbitrary, then the quotient}
\[\frac{(\omega, 0)}{(\omega, \alpha)}\tag{7}\]
\Sp{is the least common multiple of all the elements} \((\omega + \varepsilon, 0)\), \Sp{where} \(\varepsilon\) \Sp{runs through all the combinations of the first degree} \(\varepsilon_1\), \(\varepsilon_2 \cdots\) \Sp{contained in} \(\alpha\).

\Sp{Proof}. By the special product theorem (10) of \Go{en-Z97-s5}{§ 5}, we have \((\omega,\penalty300  0) = (\omega + \varepsilon,\penalty300  0)(\omega,\penalty300  \varepsilon)\), hence
\[(\omega, 0)(\omega + \varepsilon, 0)^{-1} = (\omega, \varepsilon).\]
If we now denote the least common multiple named in the theorem,
\[(\omega + \varepsilon_1, 0) - (\omega + \varepsilon_2, 0) - \cdots,\]
\NFolio{Z97}{141}by \(\mathfrak{m}\) for short, and apply theorem (14) of \Go{en-Z97-s6}{§ 6}, it follows that
\[\mathfrak{m}^{-1}=(\omega+\varepsilon_1, 0)^{-1}+(\omega+\varepsilon_2, 0)^{-1}+\cdots,\]
and hence
\[(\omega, 0)\mathfrak{m}^{-1}=(\omega, \varepsilon_1)+(\omega, \varepsilon_2)+\cdots;\]
and since by the preceding Theorem V this sum \(=(\omega, \alpha)\), we have
\[(\omega, 0)\mathfrak{m}^{-1}=(\omega, \alpha),\quad \mathfrak{m}=\frac{(\omega, 0)}{(\omega, \alpha)},\]
which was to be proved.

This should cover the most important properties of the expressions \((\alpha, \beta)\), first introduced by equation (9) in \Go{en-Z97-s5}{§ 5}, but now all reduced by definition (3) to the \(n\) given elements (2) and, if \(\alpha=0\), to \((0,0)\). Of these expressions \((\alpha, \beta)\), whose number \(=4^n\), those in which \(\alpha-\beta\) is different from \(0\) are of no interest at all, because by Theorem I in \Go{en-Z97-s5}{§ 5} they all \(=\mathfrak{o}\); we will therefore consider only the rest, in which \(\alpha-\beta=0\), and whose number \(=3^n\). For now we will also \Sp{exclude} from these all those in which \(\alpha=0\), and thus retain only those elements \((\alpha, \beta)\) that are given by system (2) without using the element \((0, 0)\). Let \(\nu\) now always denote the combination consisting of all \(n\) symbols \(1\), \(2\cdots n\), and let us call each element \((\nu_1, \nu_2)\) satisfying the condition \(\nu_1+\nu_2=\nu\) a \Sp{kernel} [sc. of the system given in (2)]. It follows from the general product theorem III of \Go{en-Z97-s5}{§ 5} that every other element \((\alpha, \beta)\) can be written as a \Sp{product consisting entirely of kernels}; for if we take \(\gamma\) there to be the combination consisting of all the combination elements absent from \((\alpha+\beta)\), it is clear that all the factors of the product
\[(\alpha, \beta)=\prod(\alpha+\gamma_1, \beta+\gamma_2)\tag{8}\]
are kernels, since \((\alpha+\gamma_1)+(\beta+\gamma_2)=\alpha+\beta+\gamma=\nu\). The number of all the kernels [which do not include \((0, \nu)\)] \(=2^n-1\), and if \(a\), \(b\), \(c\) denote the degrees of the combinations \(\alpha\), \(\beta\), \(\gamma\), then \(a+b+c=n\), and \(2^c\) is the number of all the kernel factors of \((\alpha, \beta)\). For these representations, which obviously include the decompositions of the \(n\) given elements (2) mentioned in the title of this paper, our \NFolio{Z97}{142}Theorem III above is also of particular importance, because it tells us when two kernels are \Sp{certainly} \Sp{disjoint} from one another. For the case \(n=4\), equations (3), (5), (7) of \Go{en-Z97-s2}{§ 2} give the kernel decompositions of the elements \((\alpha, 0)\); the remaining elements \((\alpha, \beta)\) and their decompositions, for example
\[(1,2)=(134,2)(13,24)(14,23)(1,234),\]
were deliberately not mentioned at all there, so as not to draw attention away from the main point, which was to work out the decompositions (7). Finally, we should note that by Theorem II above all kernels except \((\nu, 0)\) are certainly \Sp{integral} elements of the group \(\mathfrak{G}\), and this holds for \((\nu, 0)\) if and only if the given elements (2) are all integral.

Now a few more words about the meaning of the elements of the form \((0, \alpha)\)! It is easiest to state if we choose the \Sp{principal element} \(\mathfrak{o}\) of the group \(\mathfrak{G}\) for the element \((0, 0)\) that has so far been arbitrary. When we set \(\omega=0\), Theorem VI then gives the special result, corresponding by duality to definition (3), that \((0, \alpha)^{-1}\) is the least common multiple of all the elements \((\varepsilon, 0)\), where \(\varepsilon\) runs through all the combinations of the first degree contained in \(\alpha\). But if we also apply decomposition (8) to these elements \((0, \alpha)\), we get
\[\mathfrak{o}=(0, 0)=\prod(\nu_1, \nu_2),\quad (0, \alpha)=\prod(\gamma_1, \alpha+\gamma_2);\]
the first of these two formulas contains the \Sp{product of all the kernels} multiplied by \((0, \nu)\), and consequently this product is the least common multiple of all \(n\) elements (2); the factors of the second product too, except for \((0, \nu)\), are all kernels, and if we divide the first equation by the second, the least common multiple \((0, \alpha)^{-1}\) mentioned above likewise appears as a product consisting entirely of kernels, but we will not go into this any further here.

\Head{\SecMark{Z97-s8}{§ 8. Finite Dual Groups in G}§ 8.}
\Head{Finite Dual Groups in \(\mathfrak{G}\).}
To close, we will make one more application of the decompositions we have discussed. In \Go{en-Z97-s6}{§ 6} we showed that the Abelian group \(\mathfrak{G}\), if besides the group operation (multiplication) it has an addition \(+\) obeying the laws \(G\) stated there, cannot contain any \Sp{finite} group (except \(\mathfrak{o}\)) as a divisor, \NFolio{Z97}{143}with the same multiplication of course taken as the operation of the partial group. But with respect to the two operations \(\pm\) the same group \(\mathfrak{G}\) also has the character of a \Sp{dual group} of the \Sp{ideal type}, and understood in this way it may very well contain \Sp{finite dual groups} as divisors. Suppose, as in \Go{en-Z97-s7}{§ 7}, that we are given a system of \(n\) elements
\[(1,0), (2,0)\cdots(n, 0)\tag{1}\]
of the group \(\mathfrak{G}\), and that from them we keep forming new elements by repeatedly applying both operations \(\pm\), adding the new elements to the given system. As we will prove, this procedure will come to an end after a finite number of steps, in that the operations \(\pm\) produce from any two elements contained in the resulting system \(\mathfrak{P}\) only elements already contained in \(\mathfrak{P}\). We will find at the same time that all elements of this finite dual group \(\mathfrak{P}\) can be expressed in terms of the \Sp{kernels} of system (1) that we considered in \Go{en-Z97-s7}{§ 7}. The shortest way to our goal is \Sp{synthetic}: we go the other way round and start from the common form of these expressions, which I succeeded in finding only after thinking about it for some time.

I first recall the representation in equation (8) of \Go{en-Z97-s7}{§ 7} of every element of the form \((\alpha, 0)\), where \(\alpha\), as always in what follows, is to be different from \(0\), as a product consisting entirely of kernels. If we express the combination \(\beta\), consisting of all the elements absent from \(\alpha\), in all the distinct ways as a sum \(\beta_1+\beta_2\) of two disjoint combinations \(\beta_1\), \(\beta_2\), then
\[(\alpha, 0)=\prod(\alpha+\beta_1, \beta_2),\tag{2}\]
and all the factors \((\alpha+\beta_1, \beta_2)\) are obviously kernels, since \((\alpha+\beta_1)+\beta_2=\alpha+\beta=\nu\), where \(\nu\) again denotes the combination consisting of all \(n\) elements \(1\), \(2\cdots n\); the decomposition \(\beta_1=0\), \(\beta_2=\beta\) corresponds to the kernel \((\alpha, \beta)\), and likewise the kernel \((\nu, 0)\) is produced by the decomposition \(\beta_1=\beta\), \(\beta_2=0\).

By a \Sp{complete product} \(\mathfrak{p}\) I now mean any product made up entirely of distinct\Fn{This word, here and throughout what follows, is to be understood only in the sense of the outward notation; it can very well happen in particular examples that two outwardly distinct elements turn out to be equal to one another.} kernels \(\mathfrak{k}\) and having the following property: if the kernel \((\alpha, \beta)\) occurs among the factors \(\mathfrak{k}\), \NFolio{Z97}{144}then \(\mathfrak{p}\) also contains all the other kernel factors \((\alpha+\beta_1, \beta_2)\) of the element \((\alpha, 0)\) in (2). Our aim is to prove that the dual group \(\mathfrak{P}\) mentioned above is nothing other than the collection of all these complete products \(\mathfrak{p}\). The following considerations lead to this.

First it is easy to see that the product \((\alpha, 0)\) in (2) itself has the stated property; for if we pick out a particular kernel \((\alpha+\beta_1, \beta_2)\) from its factors \(\mathfrak{k}\) and write the combination \(\beta_2\) in every possible way as a sum \(\beta_3+\beta_4\) of two disjoint combinations \(\beta_3\), \(\beta_4\), we get
\[(\alpha+\beta_1, 0)=\prod(\alpha+\beta_1+\beta_3, \beta_4);\]
but obviously all the factors of this product also occur among the factors \(\mathfrak{k}\) of the product (2), so \((\alpha, 0)\) really is a complete product.

But these elements \((\alpha, 0)\) are by no means the only complete products; for example, if we take \(n=4\) and consider the product formed from six distinct kernels \((\alpha, \beta)\),
\[\mathfrak{p}=(1234,0)(123,4)(124,3)(134,2)(12,34)(13,24),\]
then from (2) we get for the elements \((\alpha, 0)\) the decompositions
\[\begin{aligned}(1234,0)&=(1234,0),\\ (123,0)&=(1234,0)(123,4),\\ (124,0)&=(1234,0)(124,3),\\ (134,0)&=(1234,0)(134,2),\\ (12,0)&=(1234,0)(123,4)(124,3)(12,34),\\ (13,0)&=(1234,0)(123,4)(134,2)(13,24),\end{aligned}\]
and since all the kernels on the right are also factors of the product \(\mathfrak{p}\), this product is complete, while the product
\[(1234,0)(134,2)(12,34),\]
for example, is incomplete because the two kernels \((123,4)\), \((124,3)\) contained in \((12,0)\) are missing from its factors.

But the most important foundation for our investigation is the following

\Sp{Theorem I}. \Sp{If} \(\mathfrak{p}\), \(\mathfrak{q}\) \Sp{are complete products, then so too are} \(\mathfrak{p}\pm\mathfrak{q}\); \Sp{more precisely,} \(\mathfrak{p}+\mathfrak{q}\) \Sp{is the product of all the distinct kernels that the two products} \(\mathfrak{p}\), \(\mathfrak{q}\) \NFolio{Z97}{145}\Sp{have in common, and} \(\mathfrak{p}-\mathfrak{q}\) \Sp{is the product of all the distinct kernel factors of} \(\mathfrak{p}\mathfrak{q}\).

\Sp{Proof}. We divide the kernels occurring in the products \(\mathfrak{p}\), \(\mathfrak{q}\) into three kinds: those \((\eta, \vartheta)\) common to both, those \((\alpha, \beta)\) that occur only in \(\mathfrak{p}\), not in \(\mathfrak{q}\), and finally those \((\gamma, \delta)\) that occur only in \(\mathfrak{q}\), not in \(\mathfrak{p}\); if for short we write the three corresponding products as
\[\prod(\eta, \vartheta)=\mathfrak{r},\quad \prod(\alpha, \beta)=\mathfrak{m},\quad \prod(\gamma, \delta)=\mathfrak{n},\]
then
\[\mathfrak{p}=\mathfrak{r}\mathfrak{m},\quad \mathfrak{q}=\mathfrak{r}\mathfrak{n}.\]
We first compare each factor \((\alpha, \beta)\) of \(\mathfrak{m}\) with each factor \((\gamma, \delta)\) of \(\mathfrak{n}\) and set \(\beta-\gamma=\varrho\), \(\alpha-\delta=\sigma\). If we now assume \(\sigma=0\), it follows from the theorem proved in \Go{en-Z97-s3}{§ 3}, p. 111, that \(\beta=\varrho+\delta\), \(\gamma=\alpha+\varrho\); hence \((\gamma, \delta)=(\alpha+\varrho, \delta)\) is a kernel factor of \((\alpha, 0)\), and since \((\alpha, \beta)\) is a factor of the complete product \(\mathfrak{p}\), it too must be a factor of \(\mathfrak{p}\); but this contradicts the definition of \((\gamma, \delta)\) above, and consequently our assumption \(\sigma=0\) is inadmissible. Since for the same reasons the intersection \(\varrho=\beta-\gamma\) is also different from \(0\), and furthermore \(\alpha+\beta=\gamma+\delta=\nu\), it follows (by Theorem III in \Go{en-Z97-s7}{§ 7}) that every factor \((\alpha, \beta)\) of \(\mathfrak{m}\) is \Sp{disjoint} from every factor \((\gamma, \delta)\) of \(\mathfrak{n}\), and hence that
\[\mathfrak{m}+\mathfrak{n}=\mathfrak{o},\quad \mathfrak{p}+\mathfrak{q}=\mathfrak{r}(\mathfrak{m}+\mathfrak{n})=\mathfrak{r}.\]
Now if we take any factor \((\eta, \vartheta)\) of \(\mathfrak{r}\) and decompose \((\eta, 0)\) into its kernel factors by (2), each such factor must, since \((\eta, \vartheta)\) is common to the two complete products \(\mathfrak{p}\), \(\mathfrak{q}\), also be a common factor of \(\mathfrak{p}\), \(\mathfrak{q}\), and hence a factor of \(\mathfrak{r}\). Consequently \(\mathfrak{r}\) is a \Sp{complete} product, which proves what the theorem asserts about \(\mathfrak{p}+\mathfrak{q}\). The other part of the theorem follows easily from
\[\mathfrak{p}-\mathfrak{q}=\frac{\mathfrak{p}\mathfrak{q}}{\mathfrak{p}+\mathfrak{q}}=\mathfrak{r}\mathfrak{m}\mathfrak{n}=\mathfrak{p}\mathfrak{n}=\mathfrak{q}\mathfrak{m};\]
for each factor \((\lambda, \mu)\) of this product \(\mathfrak{r}\mathfrak{m}\mathfrak{n}\) is contained either in \(\mathfrak{p}\) or in \(\mathfrak{q}\), so every kernel factor of \((\lambda, 0)\) is also a factor of \(\mathfrak{p}\) or \(\mathfrak{q}\), and so is certainly a factor of \(\mathfrak{p}-\mathfrak{q}\), and since all the factors \((\lambda, \mu)\) are also distinct, \(\mathfrak{p}-\mathfrak{q}\) is a \Sp{complete} product as well, which was to be proved.

\NFolio{Z97}{146}By applying this theorem repeatedly we see at once that it also holds for any number of complete products \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\cdots\); both their greatest common divisor \(\mathfrak{p}_1+\mathfrak{p}_2+\mathfrak{p}_3+\cdots\) and their least common multiple \(\mathfrak{p}_1-\mathfrak{p}_2-\mathfrak{p}_3-\cdots\) are again complete products; the former is the product of all the distinct kernels common to all the products \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\mathfrak{p}_3\cdots\), and the latter is the product of all the distinct kernels occurring in the product \(\mathfrak{p}_1\mathfrak{p}_2\mathfrak{p}_3\cdots\). This gives us at once the following

\Sp{Theorem II}. \Sp{Every complete product} \(\mathfrak{p}\) \Sp{of kernels} \((\alpha, \beta)\) \Sp{is the least common multiple of all the elements} \((\alpha, 0)\) \Sp{corresponding to them}.

\Sp{Proof}. Each element \((\alpha, 0)\) is, as remarked above, a complete product (2), so their least common multiple \(\mathfrak{a}\) is (by the rule just proved) the product of all the distinct kernels \(\mathfrak{k}\) occurring in the product \(\prod(\alpha, 0)\); but all these kernels \(\mathfrak{k}\) must also occur in \(\mathfrak{p}\), since, as a complete product, \(\mathfrak{p}\) has among its factors not only \((\alpha, \beta)\) but all the kernel factors \(\mathfrak{k}\) of \((\alpha, 0)\) as well. Conversely, each kernel \((\alpha, \beta)\) that occurs in \(\mathfrak{p}\) is also a factor of the element \((\alpha, 0)\), and so is one of the kernels \(\mathfrak{k}\); since all these kernels \((\alpha, \beta)\) are also distinct, it follows that \(\mathfrak{p}=\mathfrak{a}\), which was to be proved.

We now return to the dual group \(\mathfrak{P}\) that we are to generate from the \(n\) given elements (1) by repeatedly applying the two operations \(\pm\). With the operation \(+\) we first generate all elements of the form \((\alpha, 0)\), and, as remarked above, these are all complete products. If we then take any number of elements \((\alpha, 0)\) of the system thus generated and apply the operation \(-\) to them, we always get complete products again (by Theorem I), and in fact \Sp{all} complete products are produced in this way (by Theorem II). Finally, it is clear that this already completes the formation of the system \(\mathfrak{P}\), since the collection of all complete products (by Theorem I) has the characteristic properties of a \Sp{dual group}\Fn{Cf. D. \Go{en-V94-s169}{§ 169}, p. 499, note. — The dual group of 28 modules mentioned there, which is generated from three modules and is not of the ideal type, requires us to alternate between the two operations several times in forming it.}.

\NFolio{Z97}{147}The number of elements in this group \(\mathfrak{P}\) seems to grow very rapidly with the number \(n\) of given elements (1); it \(=18\) in the case \(n=3\), and (if I am not mistaken) \(=166\) in the case \(n=4\); I have not yet tried to find a general expression for this number. It is clear, however, that the elements of \(\mathfrak{P}\), that is, the complete products \(\mathfrak{p}\), fall into \((2^n-1)\) levels according to the number of kernels occurring in them, and that each succeeding level contains the \Sp{immediate} multiples of the elements of the preceding level. Finally, I will remark that those elements of \(\mathfrak{P}\) that are formed in a \Sp{symmetric} way from the elements (1) stand in simple relations to the \Sp{symmetric functions} formed from the elements (1) in the same way as in algebra\Fn{Cf. D. \Go{en-V94-s170}{§ 170}, p. 503, note.}; but I cannot go on to describe these relations here.

\UnitStart{M00}{1}{1900a. The Dual Group of Three Modules}{1}
\Source{\emph{Mathematische Annalen} 53 (1900), pp.~371–403}
\NFolio{M00}{371}\ChapTitle{On the Dual Group Generated by Three Modules.}
\Center{By R. Dedekind in Braunschweig.}
In the fourth edition of Dirichlet’s Vorlesungen über Zahlentheorie (which will be cited below as D.), I mentioned in passing (in the notes on pp. 499, 510, 556) the dual group that is generated from three arbitrary modules by repeatedly forming greatest common divisors and least common multiples, and that in general consists of 28 distinct modules. Since the laws of this group can be carried over to quite different domains and often provide a useful aid, they will be set out below, followed by several investigations of more general dual groups.\Fn{Cf. \Go{en-Z97-s4}{§ 4} of my paper Ueber Zerlegungen von Zahlen durch ihre grössten gemeinsamen Theiler in the commemorative volume of our Technical College for the 1897 Meeting of Naturalists.}

\Head{\SecMark{M00-s1}{§ 1. General Properties of Dual Groups}§ 1.}
\Head{General Properties of Dual Groups.}
If, as in D. \Go{en-V94-s169}{§ 169}, we denote the greatest common divisor (or sum) of the two \emph{modules} \(\mathfrak{a}\), \(\mathfrak{b}\) by \(\mathfrak{a}+\mathfrak{b}\) and their least common multiple (or intersection) by \(\mathfrak{a}-\mathfrak{b}\), then each of these two operations \(\pm\) satisfies, first of all, the commutative and associative laws
\[\mathfrak{a}+\mathfrak{b}=\mathfrak{b}+\mathfrak{a}, \quad \mathfrak{a}-\mathfrak{b}=\mathfrak{b}-\mathfrak{a}, \tag{1}\]
\[(\mathfrak{a}+\mathfrak{b})+\mathfrak{c}=\mathfrak{a}+(\mathfrak{b}+\mathfrak{c}), \quad (\mathfrak{a}-\mathfrak{b})-\mathfrak{c}=\mathfrak{a}-(\mathfrak{b}-\mathfrak{c}),\tag{2}\]
with the familiar consequences for an arbitrary finite number of elements \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\cdots\) (D. § 2).

The two operations \(\pm\) are further linked by the two laws
\[\mathfrak{a}+(\mathfrak{a}-\mathfrak{b})=\mathfrak{a}, \quad \mathfrak{a}-(\mathfrak{a}+\mathfrak{b})=\mathfrak{a},\tag{3}\]
\NFolio{M00}{372}from which, without using (1) or (2), we also get
\[\mathfrak{a}+\mathfrak{a}=\mathfrak{a}, \quad \mathfrak{a}-\mathfrak{a}=\mathfrak{a}. \tag{4}\]
For if we denote the first and second halves of a double equation \((n)\) by \((n')\) and \((n'')\), respectively, then \((4')\) follows on replacing \(\mathfrak{b}\) in \((3')\) by \(\mathfrak{a}+\mathfrak{b}\) and using \((3'')\); likewise, \((4'')\) follows on replacing \(\mathfrak{b}\) in \((3'')\) by \(\mathfrak{a}-\mathfrak{b}\) and using \((3')\).

If two operations \(\pm\) generate from any two elements \(\mathfrak{a}\), \(\mathfrak{b}\) of a (finite or infinite) system \(\mathfrak{G}\) two elements \(\mathfrak{a}\pm\mathfrak{b}\) of the same system \(\mathfrak{G}\), and at the same time satisfy the laws (1), (2), (3), then \(\mathfrak{G}\) is to be called a \emph{dual group} with respect to this pair of operations \(\pm\), whatever the nature of its elements may otherwise be. The totality of all modules is therefore a dual group with respect to the two operations of forming the greatest common divisor and the least common multiple\Fn{Other examples of dual groups can be found in the paper mentioned above (1897). Cf. the conclusion (\Go{en-M00-s8}{§ 8}) of the present paper.}. But first we consider some properties that belong to \emph{every} dual group \(\mathfrak{G}\).

By (4), each element \(\mathfrak{a}\) of a dual group \(\mathfrak{G}\) forms a dual group by itself.

For two arbitrary elements \(\mathfrak{a}\), \(\mathfrak{b}\), if we replace \(\mathfrak{b}\) and \(\mathfrak{c}\) by \(\mathfrak{a}\) and \(\mathfrak{b}\), respectively, then (2) and (4) give
\[\mathfrak{a}+(\mathfrak{a}+\mathfrak{b})=\mathfrak{a}+\mathfrak{b}, \quad \mathfrak{a}-(\mathfrak{a}-\mathfrak{b})=\mathfrak{a}-\mathfrak{b}. \tag{5}\]
If we further replace \(\mathfrak{c}\) in \((2')\) by \((\mathfrak{a}-\mathfrak{b})\) and in \((2'')\) by \((\mathfrak{a}+\mathfrak{b})\), then by (3) we also get
\[(\mathfrak{a}+\mathfrak{b})+(\mathfrak{a}-\mathfrak{b})=\mathfrak{a}+\mathfrak{b}, \quad (\mathfrak{a}-\mathfrak{b})-(\mathfrak{a}+\mathfrak{b})=\mathfrak{a}-\mathfrak{b}. \tag{6}\]
Thus the four elements \(\mathfrak{a}\), \(\mathfrak{b}\), \((\mathfrak{a}+\mathfrak{b})\), \((\mathfrak{a}-\mathfrak{b})\) certainly form a dual group, and the only question is how many of them are \emph{distinct}.

Suppose \(\mathfrak{a}+\mathfrak{b}=\mathfrak{a}-\mathfrak{b}\), so that also \(\mathfrak{a}+(\mathfrak{a}+\mathfrak{b})=\mathfrak{a}+(\mathfrak{a}-\mathfrak{b})\). Then by \((5')\) and \((3')\) we also have \(\mathfrak{a}+\mathfrak{b}=\mathfrak{a}\), and since the assumption is symmetric in \(\mathfrak{a}\) and \(\mathfrak{b}\), we likewise have \(\mathfrak{a}+\mathfrak{b}=\mathfrak{b}\), hence \(\mathfrak{a}=\mathfrak{b}\); conversely, if \(\mathfrak{a}=\mathfrak{b}\), all four elements are identical.

Let us now make the (more general) assumption that \(\mathfrak{a}+\mathfrak{b}\) is identical with one of the two elements \(\mathfrak{a}\), \(\mathfrak{b}\), say \(\mathfrak{a}+\mathfrak{b}=\mathfrak{a}\). Then on interchanging \(\mathfrak{a}\) and \(\mathfrak{b}\) in \((3'')\) we also get \(\mathfrak{a}-\mathfrak{b}=\mathfrak{b}\), and conversely, if the latter holds, \((3')\) also gives \(\mathfrak{a}+\mathfrak{b}=\mathfrak{a}\). Since this case occurs very often, we carry over the terminology and notation customary in the theory of modules (D. \Go{en-V94-s169}{§ 169}) to all dual groups \(\mathfrak{G}\) \NFolio{M00}{373}and say\Fn{For particular dual groups \(\mathfrak{G}\) whose elements already have a definite meaning, this terminology may seem highly unsuitable; we will then choose quite different names and signs suited to the subject, which obviously does not change the nature of the laws.}: the element \(\mathfrak{b}\) is \emph{divisible} by the element \(\mathfrak{a}\), and at the same time \(\mathfrak{b}\) is called a \emph{multiple} of \(\mathfrak{a}\) and \(\mathfrak{a}\) a \emph{divisor} of \(\mathfrak{b}\). This divisibility is denoted by \(\mathfrak{a}<\mathfrak{b}\) or \(\mathfrak{b}>\mathfrak{a}\), so that each of the four statements
\[\mathfrak{a}+\mathfrak{b}=\mathfrak{a}, \quad \mathfrak{a}-\mathfrak{b}=\mathfrak{b}, \quad \mathfrak{a}<\mathfrak{b}, \quad \mathfrak{b}>\mathfrak{a}\tag{7}\]
is equivalent to each of the other three. Two such elements \(\mathfrak{a}\), \(\mathfrak{b}\) form a dual group by themselves. It is convenient not to exclude the case \(\mathfrak{a}=\mathfrak{b}\) here; but if \(\mathfrak{a}\) and \(\mathfrak{b}\) are distinct, then \(\mathfrak{b}\) is to be called a \emph{proper} multiple of \(\mathfrak{a}\) and at the same time \(\mathfrak{a}\) a \emph{proper} divisor of \(\mathfrak{b}\).

Finally, if neither of the two elements \(\mathfrak{a}\), \(\mathfrak{b}\) is divisible by the other, the dual group they generate consists of four distinct elements \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{a}+\mathfrak{b}\), \(\mathfrak{a}-\mathfrak{b}\).

For the divisibility of \(\mathfrak{b}\) by \(\mathfrak{a}\) characterized by (7), the fundamental laws (1), (2), (3) alone give the following theorems, whose proofs the reader will easily find.

I. We always have \(\mathfrak{a}<\mathfrak{a}\), \(\mathfrak{a}>\mathfrak{a}\).

II. From \(\mathfrak{a}<\mathfrak{b}\) and \(\mathfrak{a}>\mathfrak{b}\) it follows that \(\mathfrak{a}=\mathfrak{b}\).

III. From \(\mathfrak{a}<\mathfrak{b}\) and \(\mathfrak{b}<\mathfrak{c}\), written together for short as \(\mathfrak{a}<\mathfrak{b}<\mathfrak{c}\), it follows that \(\mathfrak{a}<\mathfrak{c}\).

IV. We always have \(\mathfrak{a}+\mathfrak{b}<\mathfrak{a}\) and \(\mathfrak{a}<\mathfrak{a}-\mathfrak{c}\), hence also \(\mathfrak{a}+\mathfrak{b}<\mathfrak{a}-\mathfrak{c}\).

V. From \(\mathfrak{a}<\mathfrak{b}\), \(\mathfrak{a}'<\mathfrak{b}'\) it follows that \(\mathfrak{a}+\mathfrak{a}'<\mathfrak{b}+\mathfrak{b}'\) and \(\mathfrak{a}-\mathfrak{a}'<\mathfrak{b}-\mathfrak{b}'\).

VI. From \(\mathfrak{a}<\mathfrak{b}\), \(\mathfrak{a}'<\mathfrak{b}\) it follows that \(\mathfrak{a}-\mathfrak{a}'<\mathfrak{b}\), that is, every common multiple \(\mathfrak{b}\) of \(\mathfrak{a}\), \(\mathfrak{a}'\) is divisible by \(\mathfrak{a}-\mathfrak{a}'\); and from \(\mathfrak{a}<\mathfrak{b}\), \(\mathfrak{a}<\mathfrak{b}'\) it follows that \(\mathfrak{a}<\mathfrak{b}+\mathfrak{b}'\), that is, every common divisor \(\mathfrak{a}\) of \(\mathfrak{b}\), \(\mathfrak{b}'\) is a divisor of \(\mathfrak{b}+\mathfrak{b}'\). By analogy with the theory of numbers and of modules, \(\mathfrak{a}-\mathfrak{a}'\) is therefore called the \emph{least} common multiple of \(\mathfrak{a}\), \(\mathfrak{a}'\), and \(\mathfrak{b}+\mathfrak{b}'\) is called the \emph{greatest} common divisor of \(\mathfrak{b}\), \(\mathfrak{b}'\). We extend this terminology to more than two elements as well, and by using what precedes repeatedly we get the theorem: if each of the elements \(\mathfrak{a}'\), \(\mathfrak{a}''\), \(\mathfrak{a}'''\cdots\) is a divisor of each of the elements \(\mathfrak{b}'\), \(\mathfrak{b}''\), \(\mathfrak{b}'''\cdots\), then
\[\mathfrak{a}'-\mathfrak{a}''-\mathfrak{a}'''-\cdots<\mathfrak{b}'+\mathfrak{b}''+\mathfrak{b}'''+\cdots,\]
that is, the least common multiple of the elements \(\mathfrak{a}\) is a divisor of the greatest common divisor of the elements \(\mathfrak{b}\).

\NFolio{M00}{374}VII. If \(\mathfrak{d}\) is a divisor of \(\mathfrak{m}\), so that \(\mathfrak{d}<\mathfrak{m}\), and \(\mathfrak{p}\) is an arbitrary element, then
\[(\mathfrak{p}+\mathfrak{m})-\mathfrak{d}<(\mathfrak{p}-\mathfrak{d})+\mathfrak{m};\]
for each of the two elements \(\mathfrak{p}+\mathfrak{m}\), \(\mathfrak{d}\) is a divisor of each of the two elements \(\mathfrak{p}-\mathfrak{d}\), \(\mathfrak{m}\).

\Head{\SecMark{M00-s2}{§ 2. The Dual Group D Generated by Three Modules}§ 2.}
\Head{The Dual Group \(\mathfrak{D}\) Generated by Three Modules.}
This is the place to point out a special property of \emph{modules} and of the dual groups they generate under the operations \(\pm\), a property that sets these groups apart from other dual groups of a more general character. In the theory of modules, in fact, the last theorem, VII, is replaced by the far stronger theorem (D. \Go{en-V94-s169}{§ 169}, p. 498):

VIII. If the module \(\mathfrak{d}\) is a divisor of the module \(\mathfrak{m}\), so that \(\mathfrak{d}<\mathfrak{m}\), and \(\mathfrak{p}\) is an arbitrary module, then
\[(\mathfrak{p}+\mathfrak{m})-\mathfrak{d}=(\mathfrak{p}-\mathfrak{d})+\mathfrak{m}.\]

But this \emph{modular law}, as I proved in \Go{en-Z97-s4}{§ 4} of the paper cited in the introduction\Fn{Cf. the proof of Theorem IX in \Go{en-M00-s6}{§ 6} of the present paper.}, cannot possibly be derived from the fundamental laws (1), (2), (3), and therefore forms a \emph{supplement} to them that is essential to the theory of modules. First let us put this law in the following form. If \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) are \emph{three arbitrary modules} and we replace \(\mathfrak{p}\), \(\mathfrak{d}\), \(\mathfrak{m}\) by \(\mathfrak{a}\), \(\mathfrak{b}+\mathfrak{c}\), \(\mathfrak{b}-\mathfrak{c}\), respectively, the condition \(\mathfrak{d}<\mathfrak{m}\) is met, and we get
\[(\mathfrak{a}+(\mathfrak{b}-\mathfrak{c}))-(\mathfrak{b}+\mathfrak{c})=(\mathfrak{a}-(\mathfrak{b}+\mathfrak{c}))+(\mathfrak{b}-\mathfrak{c}); \tag{8}\]
conversely, the modular law VIII follows again from this if we replace \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) by \(\mathfrak{p}\), \(\mathfrak{d}\), \(\mathfrak{m}\), respectively, and add the assumption \(\mathfrak{d}<\mathfrak{m}\).

We now turn to the subject named in the heading, namely, the description of the dual group \(\mathfrak{D}\) generated from three arbitrary \emph{modules} \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) by the operations \(\pm\). It is finite and consists of 28 modules, which in general are distinct from one another. Four of these modules are formed symmetrically from \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) and will all be denoted by \(\mathfrak{d}\), but distinguished from one another by primes and subscripts, whose meaning will become clear later:
\[\mathfrak{d}''''=\mathfrak{a}+\mathfrak{b}+\mathfrak{c}, \quad \mathfrak{d}_4=\mathfrak{a}-\mathfrak{b}-\mathfrak{c}, \tag{9}\]
\[\mathfrak{d}'=(\mathfrak{b}+\mathfrak{c})-(\mathfrak{c}+\mathfrak{a})-(\mathfrak{a}+\mathfrak{b}), \quad \mathfrak{d}_1=(\mathfrak{b}-\mathfrak{c})+(\mathfrak{c}-\mathfrak{a})+(\mathfrak{a}-\mathfrak{b}). \tag{10}\]
The other 24 modules have the property that they take only three distinct forms under all permutations \NFolio{M00}{375}of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\). The eight modules that (like \(\mathfrak{a}\) itself, for example) are unchanged on interchanging \(\mathfrak{b}\) and \(\mathfrak{c}\) will all be denoted by \(\mathfrak{a}\) with the appropriate primes and subscripts, and the meaning of the 16 modules denoted by \(\mathfrak{b}\) and \(\mathfrak{c}\) is then clear. Since the three modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) are self-explanatory, only the following 21 definitions remain:
\[\left\{\begin{aligned} \mathfrak{a}'''&=\mathfrak{b}+\mathfrak{c}, & \mathfrak{a}_3&=\mathfrak{b}-\mathfrak{c}\\ \mathfrak{b}'''&=\mathfrak{c}+\mathfrak{a}, & \mathfrak{b}_3&=\mathfrak{c}-\mathfrak{a}\\ \mathfrak{c}'''&=\mathfrak{a}+\mathfrak{b}, & \mathfrak{c}_3&=\mathfrak{a}-\mathfrak{b} \end{aligned}\right\}, \tag{11}\]
\[\left\{\begin{aligned} \mathfrak{a}''&=(\mathfrak{c}+\mathfrak{a})-(\mathfrak{a}+\mathfrak{b}), & \mathfrak{a}_2&=(\mathfrak{c}-\mathfrak{a})+(\mathfrak{a}-\mathfrak{b})\\ \mathfrak{b}''&=(\mathfrak{a}+\mathfrak{b})-(\mathfrak{b}+\mathfrak{c}), & \mathfrak{b}_2&=(\mathfrak{a}-\mathfrak{b})+(\mathfrak{b}-\mathfrak{c})\\ \mathfrak{c}''&=(\mathfrak{b}+\mathfrak{c})-(\mathfrak{c}+\mathfrak{a}), & \mathfrak{c}_2&=(\mathfrak{b}-\mathfrak{c})+(\mathfrak{c}-\mathfrak{a}) \end{aligned}\right\}, \tag{12}\]
\[\left\{\begin{aligned} \mathfrak{a}'&=\mathfrak{a}+(\mathfrak{b}-\mathfrak{c}), & \mathfrak{a}_1&=\mathfrak{a}-(\mathfrak{b}+\mathfrak{c})\\ \mathfrak{b}'&=\mathfrak{b}+(\mathfrak{c}-\mathfrak{a}), & \mathfrak{b}_1&=\mathfrak{b}-(\mathfrak{c}+\mathfrak{a})\\ \mathfrak{c}'&=\mathfrak{c}+(\mathfrak{a}-\mathfrak{b}), & \mathfrak{c}_1&=\mathfrak{c}-(\mathfrak{a}+\mathfrak{b}) \end{aligned}\right\}, \tag{13}\]
\[\left\{\begin{aligned} \mathfrak{a}_0&=(\mathfrak{a}+(\mathfrak{b}-\mathfrak{c}))-(\mathfrak{b}+\mathfrak{c})=(\mathfrak{a}-(\mathfrak{b}+\mathfrak{c}))+(\mathfrak{b}-\mathfrak{c})\\ \mathfrak{b}_0&=(\mathfrak{b}+(\mathfrak{c}-\mathfrak{a}))-(\mathfrak{c}+\mathfrak{a})=(\mathfrak{b}-(\mathfrak{c}+\mathfrak{a}))+(\mathfrak{c}-\mathfrak{a})\\ \mathfrak{c}_0&=(\mathfrak{c}+(\mathfrak{a}-\mathfrak{b}))-(\mathfrak{a}+\mathfrak{b})=(\mathfrak{c}-(\mathfrak{a}+\mathfrak{b}))+(\mathfrak{a}-\mathfrak{b}) \end{aligned}\right\}. \tag{14}\]

Here, as in (9) and (10), we have placed side by side throughout the two forms that are obtained from each other by interchanging the two operations \(\pm\), and this is always accompanied by interchanging a superscript prime with the corresponding subscript. The double definitions (14) rest on the modular law (8) singled out above.

We now have to show that the complex \(\mathfrak{D}\) of these 28 modules really is a dual group, that is, that if \(\mathfrak{m}\), \(\mathfrak{n}\) denote any two of these modules, then both modules \(\mathfrak{m}\pm\mathfrak{n}\) are also contained in \(\mathfrak{D}\). By (4) we need consider only pairs made up of two distinct\Fn{An example below will show that the 28 modules really \emph{can} all be distinct from one another, and for brevity we call them \emph{distinct} here too, although, for example, in the case \(\mathfrak{a}=\mathfrak{b}=\mathfrak{c}\) they are all \(=\mathfrak{a}\).} modules \(\mathfrak{m}\), \(\mathfrak{n}\), giving a count \(=14\cdot 27=378\). It is convenient first to set aside the 261 pairs in which one module, say \(\mathfrak{m}\), is divisible by the other, \(\mathfrak{n}\), so that \(\mathfrak{m}+\mathfrak{n}=\mathfrak{n}\), \(\mathfrak{m}-\mathfrak{n}=\mathfrak{m}\), which we again denote by \(\mathfrak{m}>\mathfrak{n}\) or \(\mathfrak{n}<\mathfrak{m}\). To save space, we write down only the 48 \emph{primitive} divisibilities out of these 261, that is, those \NFolio{M00}{376}from which the other 213 can be derived by Theorem III in \Go{en-M00-s1}{§ 1} above:
\[\mathfrak{d}''''<\mathfrak{a}''', \mathfrak{b}''', \mathfrak{c}'''; \quad \mathfrak{d}_4>\mathfrak{a}_3, \mathfrak{b}_3, \mathfrak{c}_3, \tag{15}\]
\[\left\{\begin{aligned} \mathfrak{a}'''&<\mathfrak{b}'', \mathfrak{c}''; & \mathfrak{a}_3&>\mathfrak{b}_2, \mathfrak{c}_2\\ \mathfrak{b}'''&<\mathfrak{c}'', \mathfrak{a}''; & \mathfrak{b}_3&>\mathfrak{c}_2, \mathfrak{a}_2\\ \mathfrak{c}'''&<\mathfrak{a}'', \mathfrak{b}''; & \mathfrak{c}_3&>\mathfrak{a}_2, \mathfrak{b}_2 \end{aligned}\right\}, \tag{16}\]
\[\left\{\begin{aligned} \mathfrak{a}''&<\mathfrak{d}', \mathfrak{a}'; & \mathfrak{a}_2&>\mathfrak{d}_1, \mathfrak{a}_1\\ \mathfrak{b}''&<\mathfrak{d}', \mathfrak{b}'; & \mathfrak{b}_2&>\mathfrak{d}_1, \mathfrak{b}_1\\ \mathfrak{c}''&<\mathfrak{d}', \mathfrak{c}'; & \mathfrak{c}_2&>\mathfrak{d}_1, \mathfrak{c}_1 \end{aligned}\right\}, \tag{17}\]
\[\left\{\begin{aligned} \mathfrak{d}'&<\mathfrak{a}_0, \mathfrak{b}_0, \mathfrak{c}_0; & \mathfrak{d}_1&>\mathfrak{a}_0, \mathfrak{b}_0, \mathfrak{c}_0\\ \mathfrak{a}'&<\mathfrak{a}, \mathfrak{a}_0; & \mathfrak{a}_1&>\mathfrak{a}, \mathfrak{a}_0\\ \mathfrak{b}'&<\mathfrak{b}, \mathfrak{b}_0; & \mathfrak{b}_1&>\mathfrak{b}, \mathfrak{b}_0\\ \mathfrak{c}'&<\mathfrak{c}, \mathfrak{c}_0; & \mathfrak{c}_1&>\mathfrak{c}, \mathfrak{c}_0 \end{aligned}\right\}. \tag{18}\]

The divisibilities (15) follow immediately on comparing (9) with (11), and (16) likewise follows from (11) and (12). Of the divisibilities (17), those concerning \(\mathfrak{d}'\) and \(\mathfrak{d}_1\) follow on comparing (10) with (12), and the others follow from (12) and (13) by Theorem VI in \Go{en-M00-s1}{§ 1}. Of the divisibilities (18), those concerning \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) follow immediately from (13); moreover, since \(\mathfrak{a}_0=\mathfrak{a}'-(\mathfrak{b}+\mathfrak{c})=\mathfrak{a}_1+(\mathfrak{b}-\mathfrak{c})\), we have, for example, \(\mathfrak{a}'<\mathfrak{a}_0<\mathfrak{a}_1\); finally, since \(\mathfrak{d}'=\mathfrak{a}''-(\mathfrak{b}+\mathfrak{c})\) and \(\mathfrak{d}_1=\mathfrak{a}_2+(\mathfrak{b}-\mathfrak{c})\), while by (17) we also have \(\mathfrak{a}''<\mathfrak{a}'\) and \(\mathfrak{a}_2>\mathfrak{a}_1\), it follows that \(\mathfrak{d}'<\mathfrak{a}_0<\mathfrak{d}_1\), and that completes the proof of (18).

If we add to these primitive divisibilities those that can be derived from them by Theorem III in \Go{en-M00-s1}{§ 1}, and denote by \(\varphi(\mathfrak{m})\) the number of all the divisors \(\mathfrak{n}\) of \(\mathfrak{m}\) found in this way that are distinct from \(\mathfrak{m}\) and from one another, we get in succession
\[\begin{aligned} \varphi(\mathfrak{d}'''')&=0, & \varphi(\mathfrak{a}''')&=1, & \varphi(\mathfrak{a}'')&=3, & \varphi(\mathfrak{d}')&=7,\\ \varphi(\mathfrak{a}')&=4, & \varphi(\mathfrak{a})&=5, & \varphi(\mathfrak{a}_0)&=9, & \varphi(\mathfrak{d}_1)&=14,\\ \varphi(\mathfrak{a}_1)&=11, & \varphi(\mathfrak{a}_2)&=17, & \varphi(\mathfrak{a}_3)&=21, & \varphi(\mathfrak{d}_4)&=27. \end{aligned}\]
When we add the corresponding counts for the modules denoted by \(\mathfrak{b}\), \(\mathfrak{c}\), the sum of all \(\varphi(\mathfrak{m})=261\), and this is therefore the number of all divisibilities \(\mathfrak{m}>\mathfrak{n}\) found by this route. What follows also shows that this accounts for \emph{all} divisibilities in the general group \(\mathfrak{D}\).

We now turn to the remaining pairs \(\mathfrak{m}\), \(\mathfrak{n}\) to give the corresponding modules \(\mathfrak{m}\pm\mathfrak{n}\). To save space and make the whole easier to survey, we content ourselves with considering only 29 such pairs, \NFolio{M00}{377}from which the rest follow by permuting \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\). Of these 29 pairs of dual formulas, 19 each represent 3 pairs of formulas and 10 each represent 6, giving a total \(=3\cdot 19+6\cdot 10=117\).
\[\left\{\begin{aligned} \mathfrak{a}+\mathfrak{a}'''&=\mathfrak{d}'''', & \mathfrak{a}-\mathfrak{a}_3&=\mathfrak{d}_4\\ \mathfrak{a}'+\mathfrak{a}'''&=\mathfrak{d}'''', & \mathfrak{a}_1-\mathfrak{a}_3&=\mathfrak{d}_4\\ \mathfrak{a}''+\mathfrak{a}'''&=\mathfrak{d}'''', & \mathfrak{a}_2-\mathfrak{a}_3&=\mathfrak{d}_4\\ \mathfrak{b}'''+\mathfrak{a}'''&=\mathfrak{d}'''', & \mathfrak{b}_3-\mathfrak{a}_3&=\mathfrak{d}_4 \end{aligned}\right\}, \tag{19}\]
\[\left\{\begin{aligned} \mathfrak{b}+\mathfrak{c}&=\mathfrak{a}''', & \mathfrak{b}-\mathfrak{c}&=\mathfrak{a}_3\\ \mathfrak{b}+\mathfrak{c}'&=\mathfrak{a}''', & \mathfrak{b}-\mathfrak{c}_1&=\mathfrak{a}_3\\ \mathfrak{b}'+\mathfrak{c}'&=\mathfrak{a}''', & \mathfrak{b}_1-\mathfrak{c}_1&=\mathfrak{a}_3\\ \mathfrak{b}+\mathfrak{c}''&=\mathfrak{a}''', & \mathfrak{b}-\mathfrak{c}_2&=\mathfrak{a}_3\\ \mathfrak{b}'+\mathfrak{c}''&=\mathfrak{a}''', & \mathfrak{b}_1-\mathfrak{c}_2&=\mathfrak{a}_3\\ \mathfrak{b}''+\mathfrak{c}''&=\mathfrak{a}''', & \mathfrak{b}_2-\mathfrak{c}_2&=\mathfrak{a}_3 \end{aligned}\right\}, \tag{20}\]
\[\left\{\begin{aligned} \mathfrak{a}+\mathfrak{b}_1&=\mathfrak{a}'', & \mathfrak{a}-\mathfrak{b}'&=\mathfrak{a}_2\\ \mathfrak{a}+\mathfrak{b}_0&=\mathfrak{a}'', & \mathfrak{a}-\mathfrak{b}_0&=\mathfrak{a}_2\\ \mathfrak{a}'+\mathfrak{b}_1&=\mathfrak{a}'', & \mathfrak{a}_1-\mathfrak{b}'&=\mathfrak{a}_2\\ \mathfrak{a}'+\mathfrak{b}_0&=\mathfrak{a}'', & \mathfrak{a}_1-\mathfrak{b}_0&=\mathfrak{a}_2\\ \mathfrak{a}+\mathfrak{d}'&=\mathfrak{a}'', & \mathfrak{a}-\mathfrak{d}_1&=\mathfrak{a}_2\\ \mathfrak{a}'+\mathfrak{d}'&=\mathfrak{a}'', & \mathfrak{a}_1-\mathfrak{d}_1&=\mathfrak{a}_2 \end{aligned}\right\}, \tag{21}\]
\[\left\{\begin{aligned} \mathfrak{a}_1+\mathfrak{b}_1&=\mathfrak{d}', & \mathfrak{a}'-\mathfrak{b}'&=\mathfrak{d}_1\\ \mathfrak{a}_0+\mathfrak{b}_1&=\mathfrak{d}', & \mathfrak{a}_0-\mathfrak{b}'&=\mathfrak{d}_1\\ \mathfrak{a}_0+\mathfrak{b}_0&=\mathfrak{d}', & \mathfrak{a}_0-\mathfrak{b}_0&=\mathfrak{d}_1 \end{aligned}\right\}, \tag{22}\]
\[\left\{\begin{aligned} \mathfrak{a}+\mathfrak{a}_3&=\mathfrak{a}', & \mathfrak{a}-\mathfrak{a}'''&=\mathfrak{a}_1\\ \mathfrak{a}+\mathfrak{b}_2&=\mathfrak{a}', & \mathfrak{a}-\mathfrak{b}''&=\mathfrak{a}_1\\ \mathfrak{a}+\mathfrak{d}_1&=\mathfrak{a}', & \mathfrak{a}-\mathfrak{d}'&=\mathfrak{a}_1\\ \mathfrak{a}+\mathfrak{a}_0&=\mathfrak{a}', & \mathfrak{a}-\mathfrak{a}_0&=\mathfrak{a}_1 \end{aligned}\right\}, \tag{23}\]
\[\left\{\begin{aligned} \mathfrak{a}_1+\mathfrak{a}_3&=\mathfrak{a}_0, & \mathfrak{a}'-\mathfrak{a}'''&=\mathfrak{a}_0\\ \mathfrak{a}_1+\mathfrak{b}_2&=\mathfrak{a}_0, & \mathfrak{a}'-\mathfrak{b}''&=\mathfrak{a}_0\\ \mathfrak{a}_1+\mathfrak{d}_1&=\mathfrak{a}_0, & \mathfrak{a}'-\mathfrak{d}'&=\mathfrak{a}_0 \end{aligned}\right\}, \tag{24}\]
\[\left\{\begin{aligned} \mathfrak{a}_2+\mathfrak{a}_3&=\mathfrak{d}_1, & \mathfrak{a}''-\mathfrak{a}'''&=\mathfrak{d}'\\ \mathfrak{a}_2+\mathfrak{b}_2&=\mathfrak{d}_1, & \mathfrak{a}''-\mathfrak{b}''&=\mathfrak{d}' \end{aligned}\right\}, \tag{25}\]
\[\mathfrak{b}_3+\mathfrak{c}_3=\mathfrak{a}_2, \quad \mathfrak{b}'''-\mathfrak{c}'''=\mathfrak{a}'' \tag{26}\]

\NFolio{M00}{378}The proof of these 29 double theorems, divided here into eight groups (19) through (26), is by no means as laborious as one might fear at first sight. First, the dual character of the fundamental laws (1), (2), (3) and of the specific modular law VIII or (8), as well as the corresponding notation with superscript primes and subscripts in definitions (9) through (14), shows that only the first part of each double theorem, the part concerning the operation \(+\), need be proved, since the second part follows on its own by interchanging \(+\) and \(-\) throughout. Next, one readily sees that of the theorems brought together in a group, it is always only the \emph{first}, \(\mathfrak{m}+\mathfrak{n}=\mathfrak{p}\), that needs a separate proof, since the others have the common form \(\mathfrak{m}'+\mathfrak{n}'=\mathfrak{p}\), where \(\mathfrak{m}'\), \(\mathfrak{n}'\), by the divisibilities (15) through (18) already proved, satisfy the conditions \(\mathfrak{m}>\mathfrak{m}'>\mathfrak{p}\), \(\mathfrak{n}>\mathfrak{n}'>\mathfrak{p}\), from which Theorems V and II in \Go{en-M00-s1}{§ 1} do indeed give \(\mathfrak{m}'+\mathfrak{n}'=\mathfrak{p}\). This reduces our proof to the following considerations.

The first theorem in group \((19')\) follows immediately from the definitions \((9')\) and \((11')\) of \(\mathfrak{d}''''\) and \(\mathfrak{a}'''\).

The first theorems in the five groups \((20')\), \((23')\), \((24')\), \((25')\), \((26')\) are merely restatements of definitions \((11')\), \((13')\), \((14'')\), \((10'')\), \((12'')\) when we take definitions \((11'')\), \((13'')\), \((12'')\) into account.

With these results in hand, we can finally derive the first theorems in the two groups \((21')\), \((22')\) as follows from the modular law VIII, which holds under the assumption \(\mathfrak{d}<\mathfrak{m}\):
\[(\mathfrak{p}-\mathfrak{d})+\mathfrak{m}=(\mathfrak{p}+\mathfrak{m})-\mathfrak{d}.\]
If we set \(\mathfrak{p}=\mathfrak{b}\), \(\mathfrak{d}=\mathfrak{c}+\mathfrak{a}=\mathfrak{b}'''\), \(\mathfrak{m}=\mathfrak{a}\), the assumption \(\mathfrak{d}<\mathfrak{m}\) is met, and by the theorems \((23'')\), \((26'')\) already proved we have \(\mathfrak{p}-\mathfrak{d}=\mathfrak{b}-\mathfrak{b}'''=\mathfrak{b}_1\), hence \((\mathfrak{p}-\mathfrak{d})+\mathfrak{m}=\mathfrak{b}_1+\mathfrak{a}\), and further \(\mathfrak{p}+\mathfrak{m}=\mathfrak{b}+\mathfrak{a}=\mathfrak{c}'''\), \((\mathfrak{p}+\mathfrak{m})-\mathfrak{d}=\mathfrak{c}'''-\mathfrak{b}'''=\mathfrak{a}''\), which proves \((21')\). But if we set \(\mathfrak{p}=\mathfrak{a}\), \(\mathfrak{d}=\mathfrak{b}+\mathfrak{c}=\mathfrak{a}'''\), \(\mathfrak{m}=\mathfrak{b}-(\mathfrak{c}+\mathfrak{a})=\mathfrak{b}_1\), then by IV in \Go{en-M00-s1}{§ 1} the assumption \(\mathfrak{d}<\mathfrak{m}\) is met, and by the theorems \((23'')\), \((21')\), \((25'')\) already proved we have \(\mathfrak{p}-\mathfrak{d}=\mathfrak{a}-\mathfrak{a}'''=\mathfrak{a}_1\), hence \((\mathfrak{p}-\mathfrak{d})+\mathfrak{m}=\mathfrak{a}_1+\mathfrak{b}_1\), and further \(\mathfrak{p}+\mathfrak{m}=\mathfrak{a}+\mathfrak{b}_1=\mathfrak{a}''\), \((\mathfrak{p}+\mathfrak{m})-\mathfrak{d}=\mathfrak{a}''-\mathfrak{a}'''=\mathfrak{d}'\), which proves \((22')\) as well.

This completes the proof that any two modules \(\mathfrak{m}\), \(\mathfrak{n}\) of our system \(\mathfrak{D}\) always generate two modules \(\mathfrak{m}\pm\mathfrak{n}\) contained in the same system; thus these 28 modules really do form a \emph{dual group} \(\mathfrak{D}\). The totality of the results \(\mathfrak{m}\pm\mathfrak{n}\) is shown in the accompanying \emph{table} (pp. 380, 381), and I have only the following to say by way of explanation. According as the cell at the intersection of row \(\mathfrak{m}\) and column \(\mathfrak{n}\) falls in the upper right or the lower left half, it contains \NFolio{M00}{379}the module \(\mathfrak{m}+\mathfrak{n}\) or the module \(\mathfrak{m}-\mathfrak{n}\). To make the separation between the two halves quite clear to the eye, the diagonal cells corresponding to the cases \(\mathfrak{m}=\mathfrak{n}=\mathfrak{m}\pm\mathfrak{n}\) are left blank. The heavier lines divide the table into rectangles of different sizes, corresponding to the division of all 28 modules into nine distinct \emph{levels}, which we will consider later (in \Go{en-M00-s5}{§ 5}).

But we might now ask whether there are not certain properties in the nature of modules, hidden until now, by virtue of which some modules in this group \(\mathfrak{D}\), though formed differently outwardly, must nevertheless always be identical with one another. That the answer to this question is \emph{no}, and thus that these 28 modules really are distinct from one another in general, is shown by the following \emph{example of two-term modules} (D. \Go{en-V94-s168}{§ 168}, p. 494). Let \(a\), \(b\), \(c\), \(d\) be four natural numbers, all \(>1\), such that any two of the three numbers \(a\), \(b\), \(c\) are relatively prime and \(d\) is relatively prime to the product \((b-c)(c-a)(a-b)\) (the smallest numbers of this kind are \(a=2\), \(b=3\), \(c=d=5\)). If further \(\omega\) denotes an irrational number and we set
\[\mathfrak{a}=[ad, 1+bc\omega], \quad \mathfrak{b}=[bd, 1+ca\omega], \quad \mathfrak{c}=[cd, 1+ab\omega],\]
then we have
\[\begin{gathered} \begin{aligned} \mathfrak{d}''''&=[1, \omega], & \mathfrak{d}_4&=abcd[1, \omega],\\ \mathfrak{d}'&=[1, abc\omega], & \mathfrak{d}_1&=d[1, abc\omega],\\ \mathfrak{a}'''&=[1, a\omega], & \mathfrak{a}_3&=bcd[1, a\omega],\\ \mathfrak{a}''&=[1, bc\omega], & \mathfrak{a}_2&=ad[1, bc\omega],\\ \mathfrak{a}'&=[d, 1+bc\omega], & \mathfrak{a}_1&=a[d, 1+bc\omega], \end{aligned}\\ \mathfrak{a}_0=[d, a+abc\omega], \end{gathered}\]
from which the remaining 14 modules follow by permuting \(a\), \(b\), \(c\). The general theorem that gives these values, and to which I will return on another occasion, is as follows: let \(p\), \(p_1\), \(p_2\), \(q\), \(q_1\), \(q_2\) be six rational numbers (integral or fractional), of which we take \(p\), \(p_2\), \(q\), \(q_2\) to be positive; if we set
\[\mathfrak{p}=[p, p_1+p_2\omega], \quad \mathfrak{q}=[q, q_1+q_2\omega],\]
then
\[\mathfrak{p}+\mathfrak{q}=[d, d_1+d_2\omega], \quad \mathfrak{p}-\mathfrak{q}=[m, m_1+m_2\omega],\]
where the six numbers \(d\), \(d_1\), \(d_2\), \(m\), \(m_1\), \(m_2\), of which \(d\), \(d_2\), \(m\), \(m_2\) can be chosen positive, are determined by the following rules:

\NFolio{M00}{380}\Center{Table of the Greatest Common Divisors (\(+\)) and Least Common Multiples (\(-\)) in the Dual Group of 28 Modules Generated by Three Arbitrary Modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{||c||c!{\vrule width 1.1pt}c|c|c!{\vrule width 1.1pt}c|c|c!{\vrule width 1.1pt}c|c|c|c!{\vrule width 1.1pt}c|c|c|} \hline\hline & \mathfrak{d}'''' & \mathfrak{a}''' & \mathfrak{b}''' & \mathfrak{c}''' & \mathfrak{a}'' & \mathfrak{b}'' & \mathfrak{c}'' & \mathfrak{d}' & \mathfrak{a}' & \mathfrak{b}' & \mathfrak{c}' & \mathfrak{a} & \mathfrak{b} & \mathfrak{c}\\ \hline\hline \mathfrak{d}'''' &  & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}''''\\ \noalign{\hrule height 1.1pt} \mathfrak{a}''' & \mathfrak{a}''' &  & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{d}'''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{d}'''' & \mathfrak{a}''' & \mathfrak{a}'''\\ \hline \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{c}'' &  & \mathfrak{d}'''' & \mathfrak{b}''' & \mathfrak{d}'''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{d}'''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{d}'''' & \mathfrak{b}'''\\ \hline \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{b}'' & \mathfrak{a}'' &  & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{d}'''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{d}'''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{d}''''\\ \noalign{\hrule height 1.1pt} \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{d}' & \mathfrak{a}'' & \mathfrak{a}'' &  & \mathfrak{c}''' & \mathfrak{b}''' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{c}''' & \mathfrak{b}''' & \mathfrak{a}'' & \mathfrak{c}''' & \mathfrak{b}'''\\ \hline \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{d}' & \mathfrak{b}'' & \mathfrak{d}' &  & \mathfrak{a}''' & \mathfrak{b}'' & \mathfrak{c}''' & \mathfrak{b}'' & \mathfrak{a}''' & \mathfrak{c}''' & \mathfrak{b}'' & \mathfrak{a}'''\\ \hline \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' &  & \mathfrak{c}'' & \mathfrak{b}''' & \mathfrak{a}''' & \mathfrak{c}'' & \mathfrak{b}''' & \mathfrak{a}''' & \mathfrak{c}''\\ \noalign{\hrule height 1.1pt} \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' &  & \mathfrak{a}'' & \mathfrak{b}'' & \mathfrak{c}'' & \mathfrak{a}'' & \mathfrak{b}'' & \mathfrak{c}''\\ \hline \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}_0 & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 &  & \mathfrak{c}''' & \mathfrak{b}''' & \mathfrak{a}' & \mathfrak{c}''' & \mathfrak{b}'''\\ \hline \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}_0 & \mathfrak{b}' & \mathfrak{b}_0 & \mathfrak{b}' & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{d}_1 &  & \mathfrak{a}''' & \mathfrak{c}''' & \mathfrak{b}' & \mathfrak{a}'''\\ \hline \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}' & \mathfrak{c}_0 & \mathfrak{d}_1 & \mathfrak{d}_1 &  & \mathfrak{b}''' & \mathfrak{a}''' & \mathfrak{c}'\\ \noalign{\hrule height 1.1pt} \mathfrak{a} & \mathfrak{a} & \mathfrak{a}_1 & \mathfrak{a} & \mathfrak{a} & \mathfrak{a} & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a} & \mathfrak{a}_2 & \mathfrak{a}_2 &  & \mathfrak{c}''' & \mathfrak{b}'''\\ \hline \mathfrak{b} & \mathfrak{b} & \mathfrak{b} & \mathfrak{b}_1 & \mathfrak{b} & \mathfrak{b}_1 & \mathfrak{b} & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_2 & \mathfrak{b} & \mathfrak{b}_2 & \mathfrak{c}_3 &  & \mathfrak{a}'''\\ \hline \mathfrak{c} & \mathfrak{c} & \mathfrak{c} & \mathfrak{c} & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c} & \mathfrak{c}_1 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c} & \mathfrak{b}_3 & \mathfrak{a}_3 &\\ \hline \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{a}_1 & \mathfrak{b}_2 & \mathfrak{c}_2\\ \hline \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{d}_1 & \mathfrak{b}_0 & \mathfrak{d}_1 & \mathfrak{a}_2 & \mathfrak{b}_1 & \mathfrak{c}_2\\ \hline \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{c}_0 & \mathfrak{a}_2 & \mathfrak{b}_2 & \mathfrak{c}_1\\ \noalign{\hrule height 1.1pt} \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{a}_2 & \mathfrak{b}_2 & \mathfrak{c}_2\\ \hline \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_1 & \mathfrak{c}_3 & \mathfrak{b}_3\\ \hline \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_2 & \mathfrak{b}_1 & \mathfrak{b}_2 & \mathfrak{c}_3 & \mathfrak{b}_1 & \mathfrak{a}_3\\ \hline \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_1 & \mathfrak{b}_3 & \mathfrak{a}_3 & \mathfrak{c}_1\\ \noalign{\hrule height 1.1pt} \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{c}_3 & \mathfrak{b}_3\\ \hline \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{c}_3 & \mathfrak{b}_2 & \mathfrak{a}_3\\ \hline \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{b}_3 & \mathfrak{a}_3 & \mathfrak{c}_2\\ \noalign{\hrule height 1.1pt} \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{d}_4 & \mathfrak{a}_3 & \mathfrak{a}_3\\ \hline \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{d}_4 & \mathfrak{b}_3\\ \hline \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{d}_4\\ \noalign{\hrule height 1.1pt} \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4\\ \hline\hline - & \mathfrak{d}'''' & \mathfrak{a}''' & \mathfrak{b}''' & \mathfrak{c}''' & \mathfrak{a}'' & \mathfrak{b}'' & \mathfrak{c}'' & \mathfrak{d}' & \mathfrak{a}' & \mathfrak{b}' & \mathfrak{c}' & \mathfrak{a} & \mathfrak{b} & \mathfrak{c}\\ \hline\hline \end{array}\]\par\endgroup

\noindent \NFolio{M00}{381}\[\begin{array}{c|c|c!{\vrule width 1.1pt}c|c|c|c!{\vrule width 1.1pt}c|c|c!{\vrule width 1.1pt}c|c|c!{\vrule width 1.1pt}c||c||} \hline\hline \mathfrak{a}_0 & \mathfrak{b}_0 & \mathfrak{c}_0 & \mathfrak{d}_1 & \mathfrak{a}_1 & \mathfrak{b}_1 & \mathfrak{c}_1 & \mathfrak{a}_2 & \mathfrak{b}_2 & \mathfrak{c}_2 & \mathfrak{a}_3 & \mathfrak{b}_3 & \mathfrak{c}_3 & \mathfrak{d}_4 & +\\ \hline\hline \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{d}''''\\ \noalign{\hrule height 1.1pt} \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}''' & \mathfrak{a}'''\\ \hline \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}'''\\ \hline \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}'''\\ \noalign{\hrule height 1.1pt} \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}''\\ \hline \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}'' & \mathfrak{b}''\\ \hline \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}''\\ \noalign{\hrule height 1.1pt} \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{d}'\\ \hline \mathfrak{a}' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}'\\ \hline \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}'\\ \hline \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}'\\ \noalign{\hrule height 1.1pt} \mathfrak{a}' & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a}' & \mathfrak{a} & \mathfrak{a}'' & \mathfrak{a}'' & \mathfrak{a} & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a}' & \mathfrak{a} & \mathfrak{a} & \mathfrak{a} & \mathfrak{a}\\ \hline \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b}'' & \mathfrak{b} & \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b} & \mathfrak{b}' & \mathfrak{b} & \mathfrak{b}' & \mathfrak{b} & \mathfrak{b} & \mathfrak{b}\\ \hline \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}'' & \mathfrak{c}'' & \mathfrak{c} & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c} & \mathfrak{c} & \mathfrak{c} & \mathfrak{c}' & \mathfrak{c} & \mathfrak{c}\\ \hline & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0\\ \hline \mathfrak{d}_1 &  & \mathfrak{d}' & \mathfrak{b}_0 & \mathfrak{d}' & \mathfrak{b}_0 & \mathfrak{d}' & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0 & \mathfrak{b}_0\\ \hline \mathfrak{d}_1 & \mathfrak{d}_1 &  & \mathfrak{c}_0 & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_0\\ \noalign{\hrule height 1.1pt} \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 &  & \mathfrak{a}_0 & \mathfrak{b}_0 & \mathfrak{c}_0 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1\\ \hline \mathfrak{a}_1 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 &  & \mathfrak{d}' & \mathfrak{d}' & \mathfrak{a}_1 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_0 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1 & \mathfrak{a}_1\\ \hline \mathfrak{b}_2 & \mathfrak{b}_1 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{c}_3 &  & \mathfrak{d}' & \mathfrak{b}_0 & \mathfrak{b}_1 & \mathfrak{b}_0 & \mathfrak{b}_1 & \mathfrak{b}_0 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1\\ \hline \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_1 & \mathfrak{c}_2 & \mathfrak{b}_3 & \mathfrak{a}_3 &  & \mathfrak{c}_0 & \mathfrak{c}_0 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_1 & \mathfrak{c}_0 & \mathfrak{c}_1 & \mathfrak{c}_1\\ \noalign{\hrule height 1.1pt} \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{c}_3 & \mathfrak{b}_3 &  & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{d}_1 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2\\ \hline \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{c}_3 & \mathfrak{b}_2 & \mathfrak{a}_3 & \mathfrak{c}_3 &  & \mathfrak{d}_1 & \mathfrak{b}_2 & \mathfrak{d}_1 & \mathfrak{b}_2 & \mathfrak{b}_2 & \mathfrak{b}_2\\ \hline \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{b}_3 & \mathfrak{a}_3 & \mathfrak{c}_2 & \mathfrak{b}_3 & \mathfrak{a}_3 &  & \mathfrak{c}_2 & \mathfrak{c}_2 & \mathfrak{d}_1 & \mathfrak{c}_2 & \mathfrak{c}_2\\ \noalign{\hrule height 1.1pt} \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{d}_4 & \mathfrak{a}_3 & \mathfrak{a}_3 & \mathfrak{d}_4 & \mathfrak{a}_3 & \mathfrak{a}_3 &  & \mathfrak{c}_2 & \mathfrak{b}_2 & \mathfrak{a}_3 & \mathfrak{a}_3\\ \hline \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{d}_4 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{d}_4 & \mathfrak{b}_3 & \mathfrak{d}_4 &  & \mathfrak{a}_2 & \mathfrak{b}_3 & \mathfrak{b}_3\\ \hline \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{d}_4 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 &  & \mathfrak{c}_3 & \mathfrak{c}_3\\ \noalign{\hrule height 1.1pt} \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 & \mathfrak{d}_4 &  & \mathfrak{d}_4\\ \hline\hline \mathfrak{a}_0 & \mathfrak{b}_0 & \mathfrak{c}_0 & \mathfrak{d}_1 & \mathfrak{a}_1 & \mathfrak{b}_1 & \mathfrak{c}_1 & \mathfrak{a}_2 & \mathfrak{b}_2 & \mathfrak{c}_2 & \mathfrak{a}_3 & \mathfrak{b}_3 & \mathfrak{c}_3 & \mathfrak{d}_4 &\\ \hline\hline \end{array}\]

\noindent \NFolio{M00}{382}\[\begin{gathered} [d_2]=[p_2, q_2], \quad [dd_2]=[pp_2, pq_2, qp_2, qq_2, p_1q_2-q_1p_2],\\ \frac{p_2}{d_2}d_1\equiv p_1, \quad \frac{q_2}{d_2}d_1\equiv q_1\Mod{d}\end{gathered}\]
and
\[\begin{gathered} \left[\frac{1}{m}\right]=\left[\frac{1}{p}, \frac{1}{q}\right], \quad dd_2mm_2=pp_2qq_2,\\ \frac{m}{p}m_1\equiv Ap_1, \quad \frac{m}{q}m_1\equiv Bq_1\Mod{m}, \end{gathered}\]
where
\[A=(\mathfrak{p}, \mathfrak{q})=\frac{qq_2}{dd_2}=\frac{mm_2}{pp_2}, \quad B=(\mathfrak{q}, \mathfrak{p})=\frac{pp_2}{dd_2}=\frac{mm_2}{qq_2}.\]
For brevity I omit the proof of this theorem, and I likewise leave it to the reader to confirm that the above 28 modules are distinct. All that is needed for this, obviously, is to show that no identity occurs in any of the divisibilities (15) through (18), so that they are \emph{proper} divisibilities (D. \Go{en-V94-s169}{§ 169}, p. 496).

\Head{\SecMark{M00-s3}{§ 3. The Symbol (m, n) in the Dual Group D}§ 3.}
\Head{The Symbol \((\mathfrak{m}, \mathfrak{n})\) in the Dual Group \(\mathfrak{D}\).}
If the number of incongruent numbers in the module \(\mathfrak{m}\) modulo the module \(\mathfrak{n}\) is finite, it is denoted by the symbol \((\mathfrak{m}, \mathfrak{n})\); otherwise we set \((\mathfrak{m}, \mathfrak{n})=0\) (D. \Go{en-V94-s171}{§ 171}, pp. 509–510). By this meaning of the symbol, the following two theorems hold to begin with for any two modules \(\mathfrak{m}\), \(\mathfrak{n}\):
\[(\mathfrak{m}, \mathfrak{n})=(\mathfrak{m}+\mathfrak{n}, \mathfrak{n}), \tag{27}\]
\[(\mathfrak{m}, \mathfrak{n})=(\mathfrak{m}, \mathfrak{m}-\mathfrak{n}). \tag{28}\]
We will now apply them to our dual group \(\mathfrak{D}\) generated by three arbitrary modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\). For \(\mathfrak{m}\), \(\mathfrak{n}\) we always choose the \emph{last} pair of modules that occurs in Theorems (19) through (26) of \Go{en-M00-s2}{§ 2}. If we suitably permute \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), we get in this way from (19) and (26)
\[\begin{aligned} (\mathfrak{d}'''', \mathfrak{a}''')&=(\mathfrak{b}''', \mathfrak{a}''')=(\mathfrak{b}''', \mathfrak{c}''),\\ (\mathfrak{a}_3, \mathfrak{d}_4)&=(\mathfrak{a}_3, \mathfrak{b}_3)=(\mathfrak{c}_2, \mathfrak{b}_3), \end{aligned}\]
then from (20) and (25)
\[\begin{aligned} (\mathfrak{b}''', \mathfrak{c}'')&=(\mathfrak{a}'', \mathfrak{c}'')=(\mathfrak{a}'', \mathfrak{d}'),\\ (\mathfrak{c}_2, \mathfrak{b}_3)&=(\mathfrak{c}_2, \mathfrak{a}_2)=(\mathfrak{d}_1, \mathfrak{a}_2), \end{aligned}\]
then from (21) and (24)
\[\begin{aligned} (\mathfrak{a}'', \mathfrak{d}')&=(\mathfrak{a}', \mathfrak{d}')=(\mathfrak{a}', \mathfrak{a}_0),\\ (\mathfrak{d}_1, \mathfrak{a}_2)&=(\mathfrak{d}_1, \mathfrak{a}_1)=(\mathfrak{a}_0, \mathfrak{a}_1), \end{aligned}\]
\NFolio{M00}{383}and finally from (23)
\[\begin{aligned} (\mathfrak{a}', \mathfrak{a}_0)&=(\mathfrak{a}, \mathfrak{a}_0)=(\mathfrak{a}, \mathfrak{a}_1),\\ (\mathfrak{a}_0, \mathfrak{a}_1)&=(\mathfrak{a}_0, \mathfrak{a})=(\mathfrak{a}', \mathfrak{a}). \end{aligned}\]
If we apply all permutations of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) to this chain of equations, we find that we can define six numbers \(a'\), \(b'\), \(c'\), \(a_1\), \(b_1\), \(c_1\) by six equations each, as follows:
\[\left\{\begin{aligned} a'&=(\mathfrak{d}'''', \mathfrak{a}''')=(\mathfrak{b}''', \mathfrak{c}'')=(\mathfrak{c}''', \mathfrak{b}'')=(\mathfrak{a}'', \mathfrak{d}')=(\mathfrak{a}', \mathfrak{a}_0)=(\mathfrak{a}, \mathfrak{a}_1)\\ b'&=(\mathfrak{d}'''', \mathfrak{b}''')=(\mathfrak{c}''', \mathfrak{a}'')=(\mathfrak{a}''', \mathfrak{c}'')=(\mathfrak{b}'', \mathfrak{d}')=(\mathfrak{b}', \mathfrak{b}_0)=(\mathfrak{b}, \mathfrak{b}_1)\\ c'&=(\mathfrak{d}'''', \mathfrak{c}''')=(\mathfrak{a}''', \mathfrak{b}'')=(\mathfrak{b}''', \mathfrak{a}'')=(\mathfrak{c}'', \mathfrak{d}')=(\mathfrak{c}', \mathfrak{c}_0)=(\mathfrak{c}, \mathfrak{c}_1) \end{aligned}\right\}, \tag{29}\]
\[\left\{\begin{aligned} a_1&=(\mathfrak{a}_3, \mathfrak{d}_4)=(\mathfrak{c}_2, \mathfrak{b}_3)=(\mathfrak{b}_2, \mathfrak{c}_3)=(\mathfrak{d}_1, \mathfrak{a}_2)=(\mathfrak{a}_0, \mathfrak{a}_1)=(\mathfrak{a}', \mathfrak{a})\\ b_1&=(\mathfrak{b}_3, \mathfrak{d}_4)=(\mathfrak{a}_2, \mathfrak{c}_3)=(\mathfrak{c}_2, \mathfrak{a}_3)=(\mathfrak{d}_1, \mathfrak{b}_2)=(\mathfrak{b}_0, \mathfrak{b}_1)=(\mathfrak{b}', \mathfrak{b})\\ c_1&=(\mathfrak{c}_3, \mathfrak{d}_4)=(\mathfrak{b}_2, \mathfrak{a}_3)=(\mathfrak{a}_2, \mathfrak{b}_3)=(\mathfrak{d}_1, \mathfrak{c}_2)=(\mathfrak{c}_0, \mathfrak{c}_1)=(\mathfrak{c}', \mathfrak{c}) \end{aligned}\right\}. \tag{30}\]

In much the same way, from (21) and (24) we get
\[\begin{aligned} (\mathfrak{a}'', \mathfrak{a}')&=(\mathfrak{d}', \mathfrak{a}')=(\mathfrak{d}', \mathfrak{a}_0),\\ (\mathfrak{a}_1, \mathfrak{a}_2)&=(\mathfrak{a}_1, \mathfrak{d}_1)=(\mathfrak{a}_0, \mathfrak{d}_1), \end{aligned}\]
and from (22)
\[\begin{aligned} (\mathfrak{d}', \mathfrak{a}_0)&=(\mathfrak{b}_0, \mathfrak{a}_0)=(\mathfrak{b}_0, \mathfrak{d}_1),\\ (\mathfrak{a}_0, \mathfrak{d}_1)&=(\mathfrak{a}_0, \mathfrak{b}_0)=(\mathfrak{d}', \mathfrak{b}_0); \end{aligned}\]
and if we apply all permutations of \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) to these equations, we find that a seventh number \(d\) can be defined by the twelve equations
\[\left\{\begin{aligned} d&=(\mathfrak{a}'', \mathfrak{a}')=(\mathfrak{b}'', \mathfrak{b}')=(\mathfrak{c}'', \mathfrak{c}')=(\mathfrak{d}', \mathfrak{a}_0)=(\mathfrak{d}', \mathfrak{b}_0)=(\mathfrak{d}', \mathfrak{c}_0)\\ &=(\mathfrak{a}_1, \mathfrak{a}_2)=(\mathfrak{b}_1, \mathfrak{b}_2)=(\mathfrak{c}_1, \mathfrak{c}_2)=(\mathfrak{a}_0, \mathfrak{d}_1)=(\mathfrak{b}_0, \mathfrak{d}_1)=(\mathfrak{c}_0, \mathfrak{d}_1) \end{aligned}\right\}. \tag{31}\]
Obviously equations (29), (30), (31) contain all 48 symbols \((\mathfrak{m}, \mathfrak{n})\) for which the modules \(\mathfrak{m}\), \(\mathfrak{n}\) stand in one of the 48 \emph{primitive} divisibilities \(\mathfrak{m}<\mathfrak{n}\) set out in (15) through (18).

All the symbols \((\mathfrak{m}, \mathfrak{n})\) that occur in our dual group \(\mathfrak{D}\), with a total \(=28\cdot 28=784\), now fall into three classes, according as the divisibility \(\mathfrak{m}>\mathfrak{n}\) or \(\mathfrak{m}<\mathfrak{n}\) holds, or neither holds. From the definition of the symbol it follows immediately (D. p. 510) that all 289 symbols of the first class, among which we also count the 28 symbols \((\mathfrak{m}, \mathfrak{m})\), are \(=1\)\Fn{If we rely not on the definition of the symbol but only on the two theorems (27), (28), it does follow that all symbols of the first class have the same value; but that this value is \(=1\) follows only from the third theorem (32), if we also add the assumption that the symbol \((\mathfrak{a}, \mathfrak{b})\) does not vanish for all pairs of modules \(\mathfrak{a}\), \(\mathfrak{b}\). Something similar holds for the module symbol \((\mathfrak{a}; \mathfrak{b})\) defined in the Göttinger Nachrichten (1895, issue 2). --- Cf. \Go{en-M00-s8}{§ 8} of the present paper.}. The 234 symbols of the third class can, \NFolio{M00}{384}by Theorems (27), (28), be expressed in two ways in terms of symbols of the second class. Among the 261 symbols of this second class there are, first, the 48 symbols (29), (30), (31), whose values we have denoted by the seven numbers \(d\), \(a'\), \(b'\), \(c'\), \(a_1\), \(b_1\), \(c_1\); the remaining 213 symbols, in which the divisibility \(\mathfrak{m}<\mathfrak{n}\) is not primitive but derived, can be expressed as products of these numbers. The two theorems (27), (28) do not suffice for this, however. It follows instead from a third theorem (D. p. 510), which says that from \(\mathfrak{p}<\mathfrak{q}<\mathfrak{r}\) it always follows that
\[(\mathfrak{p}, \mathfrak{r})=(\mathfrak{p}, \mathfrak{q})(\mathfrak{q}, \mathfrak{r}).\tag{32}\]

We will content ourselves with carrying out this procedure for those symbols \((\mathfrak{m}, \mathfrak{n})\) of the third class in which \(\mathfrak{m}\), \(\mathfrak{n}\) are two of the three modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\). From (27) and \((11')\) we first get
\[(\mathfrak{b}, \mathfrak{c})=(\mathfrak{a}''', \mathfrak{c}).\]
But by \((16')\), \((17')\), \((18')\) we have
\[\mathfrak{a}'''<\mathfrak{c}''<\mathfrak{c}'<\mathfrak{c},\]
so that if we use (32) twice we get
\[(\mathfrak{b}, \mathfrak{c})=(\mathfrak{a}''', \mathfrak{c}'')(\mathfrak{c}'', \mathfrak{c}')(\mathfrak{c}', \mathfrak{c}).\]
If we permute \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) here and express the factors on the right by the shorter notation of (29), (30), (31), we get
\[\left\{\begin{aligned} (\mathfrak{b}, \mathfrak{c})&=b'dc_1, & (\mathfrak{c}, \mathfrak{b})&=c'db_1\\ (\mathfrak{c}, \mathfrak{a})&=c'da_1, & (\mathfrak{a}, \mathfrak{c})&=a'dc_1\\ (\mathfrak{a}, \mathfrak{b})&=a'db_1, & (\mathfrak{b}, \mathfrak{a})&=b'da_1 \end{aligned}\right\}. \tag{33}\]

But we reach \emph{the same} result if we use Theorem (28) instead of (27). We first get \((\mathfrak{b}, \mathfrak{c})=(\mathfrak{b}, \mathfrak{a}_3)\), and since \(\mathfrak{b}<\mathfrak{b}_1<\mathfrak{b}_2<\mathfrak{a}_3\), it follows that
\[(\mathfrak{b}, \mathfrak{c})=(\mathfrak{b}, \mathfrak{b}_1)(\mathfrak{b}_1, \mathfrak{b}_2)(\mathfrak{b}_2, \mathfrak{a}_3),\]
which is identical with \((33')\). In all other examples too, it would turn out that the different routes one can take to express a symbol \((\mathfrak{m}, \mathfrak{n})\) in terms of the seven numbers \(d\), \(a'\), \(b'\), \(c'\), \(a_1\), \(b_1\), \(c_1\) always lead to identical results, so that there are no relations among these numbers. But we will not go into the proof of this claim here.

\NFolio{M00}{385}The expressions (33), which can also be given the form
\[\left\{\begin{aligned} (\mathfrak{b}, \mathfrak{c})&=(\mathfrak{b}, \mathfrak{b}''')(\mathfrak{c}'', \mathfrak{c}), & (\mathfrak{c}, \mathfrak{b})&=(\mathfrak{c}, \mathfrak{c}''')(\mathfrak{b}'', \mathfrak{b})\\ (\mathfrak{c}, \mathfrak{a})&=(\mathfrak{c}, \mathfrak{c}''')(\mathfrak{a}'', \mathfrak{a}), & (\mathfrak{a}, \mathfrak{c})&=(\mathfrak{a}, \mathfrak{a}''')(\mathfrak{c}'', \mathfrak{c})\\ (\mathfrak{a}, \mathfrak{b})&=(\mathfrak{a}, \mathfrak{a}''')(\mathfrak{b}'', \mathfrak{b}), & (\mathfrak{b}, \mathfrak{a})&=(\mathfrak{b}, \mathfrak{b}''')(\mathfrak{a}'', \mathfrak{a})\end{aligned}\right\} \tag{34}\]
or the form
\[\left\{\begin{aligned} (\mathfrak{b}, \mathfrak{c})&=(\mathfrak{b}, \mathfrak{b}_2)(\mathfrak{c}_3, \mathfrak{c}), & (\mathfrak{c}, \mathfrak{b})&=(\mathfrak{c}, \mathfrak{c}_2)(\mathfrak{b}_3, \mathfrak{b})\\ (\mathfrak{c}, \mathfrak{a})&=(\mathfrak{c}, \mathfrak{c}_2)(\mathfrak{a}_3, \mathfrak{a}), & (\mathfrak{a}, \mathfrak{c})&=(\mathfrak{a}, \mathfrak{a}_2)(\mathfrak{c}_3, \mathfrak{c})\\ (\mathfrak{a}, \mathfrak{b})&=(\mathfrak{a}, \mathfrak{a}_2)(\mathfrak{b}_3, \mathfrak{b}), & (\mathfrak{b}, \mathfrak{a})&=(\mathfrak{b}, \mathfrak{b}_2)(\mathfrak{a}_3, \mathfrak{a}),\end{aligned}\right\} \tag{35}\]
also yield the theorem
\[(\mathfrak{b}, \mathfrak{c})(\mathfrak{c}, \mathfrak{a})(\mathfrak{a}, \mathfrak{b})=(\mathfrak{c}, \mathfrak{b})(\mathfrak{a}, \mathfrak{c})(\mathfrak{b}, \mathfrak{a}), \tag{36}\]
which I first mentioned in the \emph{second} edition of Dirichlet’s Vorlesungen über Zahlentheorie (note on p. 490). The following remark is also found there (in somewhat different wording). If we call two modules \(\mathfrak{a}\), \(\mathfrak{b}\) \emph{related} when \((\mathfrak{a}, \mathfrak{b})\) and \((\mathfrak{b}, \mathfrak{a})\) are nonzero (in the sense of D. \Go{en-V94-s171}{§ 171}, p. 509), then any two modules \(\mathfrak{b}\), \(\mathfrak{c}\) related to \(\mathfrak{a}\) are also related to each other. This follows immediately because all factors that occur in the foregoing expressions (33) or (34) or (35) for \((\mathfrak{b}, \mathfrak{c})\) and \((\mathfrak{c}, \mathfrak{b})\) are also factors of at least one of the four symbols \((\mathfrak{a}, \mathfrak{b})\), \((\mathfrak{b}, \mathfrak{a})\), \((\mathfrak{a}, \mathfrak{c})\), \((\mathfrak{c}, \mathfrak{a})\). We can therefore divide all modules into \emph{families}, putting any two modules in the same family or in different families according as they are related to each other or not; each family is completely determined by any module it contains, taken as its representative.~---

\Head{\SecMark{M00-s4}{§ 4. Ideal Groups}§ 4.}
\Head{Ideal Groups.}
In \Go{en-M00-s2}{§ 2} we showed that the 28 modules that make up our dual group \(\mathfrak{D}\) are in general distinct from one another; we will now give a particularly noteworthy case in which the number of distinct modules is considerably smaller. This always happens when the three generating modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), and consequently the other modules of the group \(\mathfrak{D}\) as well, are \emph{ideals} (or ideal fractions) of a field \(\Omega\) of finite degree, since in that case there are very simple relations between the two operations denoted by \(\pm\) and the \emph{multiplication} of modules (D. \Go{en-V94-s178}{§ 178}). All the modules of the group, of which at most 18 can be distinct, can be expressed, as one readily \NFolio{M00}{386}finds, in the following way in terms of \(\mathfrak{d}''''\) and six completely determined ideals \(\mathfrak{p}'\), \(\mathfrak{q}'\), \(\mathfrak{r}'\), \(\mathfrak{p}_1\), \(\mathfrak{q}_1\), \(\mathfrak{r}_1\):
\[\left\{\begin{array}{ccc} \mathfrak{a}=\mathfrak{q}'\mathfrak{r}'\mathfrak{p}_1\mathfrak{d}'''', & \mathfrak{b}=\mathfrak{r}'\mathfrak{p}'\mathfrak{q}_1\mathfrak{d}'''', & \mathfrak{c}=\mathfrak{p}'\mathfrak{q}'\mathfrak{r}_1\mathfrak{d}''''\\ \mathfrak{a}'''=\mathfrak{p}'\mathfrak{d}'''', & \mathfrak{b}'''=\mathfrak{q}'\mathfrak{d}'''', & \mathfrak{c}'''=\mathfrak{r}'\mathfrak{d}''''\\ \mathfrak{a}''=\mathfrak{a}'=\mathfrak{q}'\mathfrak{r}'\mathfrak{d}'''', & \mathfrak{b}''=\mathfrak{b}'=\mathfrak{r}'\mathfrak{p}'\mathfrak{d}'''', & \mathfrak{c}''=\mathfrak{c}'=\mathfrak{p}'\mathfrak{q}'\mathfrak{d}''''\\ \multicolumn{3}{c}{\mathfrak{d}'=\mathfrak{a}_0=\mathfrak{b}_0=\mathfrak{c}_0=\mathfrak{d}_1=\mathfrak{p}'\mathfrak{q}'\mathfrak{r}'\mathfrak{d}''''}\\ \mathfrak{a}_1=\mathfrak{a}_2=\mathfrak{p}_1\mathfrak{d}_1, & \mathfrak{b}_1=\mathfrak{b}_2=\mathfrak{q}_1\mathfrak{d}_1, & \mathfrak{c}_1=\mathfrak{c}_2=\mathfrak{r}_1\mathfrak{d}_1\\ \mathfrak{a}_3=\mathfrak{q}_1\mathfrak{r}_1\mathfrak{d}_1, & \mathfrak{b}_3=\mathfrak{r}_1\mathfrak{p}_1\mathfrak{d}_1, & \mathfrak{c}_3=\mathfrak{p}_1\mathfrak{q}_1\mathfrak{d}_1\\ \multicolumn{3}{c}{\mathfrak{d}_4=\mathfrak{p}_1\mathfrak{q}_1\mathfrak{r}_1\mathfrak{d}_1} \end{array}\right\}. \tag{37}\]
Each of the three pairs of products
\[\mathfrak{q}'\mathfrak{r}_1\text{ and }\mathfrak{r}'\mathfrak{q}_1, \quad \mathfrak{r}'\mathfrak{p}_1\text{ and }\mathfrak{p}'\mathfrak{r}_1, \quad \mathfrak{p}'\mathfrak{q}_1\text{ and }\mathfrak{q}'\mathfrak{p}_1\]
consists of two relatively prime ideals, and if \(N\) denotes the norm in the field \(\Omega\), equations (29), (30), (31) become
\[\left\{\begin{array}{ccc} a'=N(\mathfrak{p}'), & b'=N(\mathfrak{q}'), & c'=N(\mathfrak{r}')\\ a_1=N(\mathfrak{p}_1), & b_1=N(\mathfrak{q}_1), & c_1=N(\mathfrak{r}_1)\\ & d=1 &.\end{array}\right\} \tag{38}\]

We will look a little more closely at the three special laws\Fn{They correspond in a certain way to the domain of operations called the \emph{identical calculus} in Schröder’s \emph{Algebra der Logik} (vol. 1, p. 291), as opposed to the \emph{logical calculus}, to which our general dual groups correspond.} \(\mathfrak{a}''=\mathfrak{a}'\), \(\mathfrak{a}_2=\mathfrak{a}_1\), \(\mathfrak{d}'=\mathfrak{d}_1\) that arise in this case, that is, the laws
\[(\mathfrak{c}+\mathfrak{a})-(\mathfrak{a}+\mathfrak{b})=\mathfrak{a}+(\mathfrak{b}-\mathfrak{c}), \quad (\mathfrak{c}-\mathfrak{a})+(\mathfrak{a}-\mathfrak{b})=\mathfrak{a}-(\mathfrak{b}+\mathfrak{c}), \tag{39}\]
\[(\mathfrak{b}+\mathfrak{c})-(\mathfrak{c}+\mathfrak{a})-(\mathfrak{a}+\mathfrak{b})=(\mathfrak{b}-\mathfrak{c})+(\mathfrak{c}-\mathfrak{a})+(\mathfrak{a}-\mathfrak{b}),\tag{40}\]
and prove that if, in any dual group \(\mathfrak{J}\), one of these special laws holds in general in addition to the fundamental laws (1), (2), (3), then the modular law VIII and the other two laws certainly hold as well. In fact, VIII (under the assumption \(\mathfrak{d}<\mathfrak{m}\)) follows from \((39')\) or \((39'')\) or (40) if we replace \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), respectively, by \(\mathfrak{m}\), \(\mathfrak{d}\), \(\mathfrak{p}\) or by \(\mathfrak{d}\), \(\mathfrak{m}\), \(\mathfrak{p}\) or by \(\mathfrak{p}\), \(\mathfrak{d}\), \(\mathfrak{m}\); hence all theorems (19) through (26) also hold in \(\mathfrak{J}\). Now suppose the first special law \(\mathfrak{a}''=\mathfrak{a}'\) holds, and so also \(\mathfrak{b}''=\mathfrak{b}'\). Then the second, \(\mathfrak{a}_2=\mathfrak{a}_1\), and the third, \(\mathfrak{d}_1=\mathfrak{d}'\), follow from it, since \((21'')\), \((23'')\), \((22'')\), \((25'')\) give \(\mathfrak{a}_2=\mathfrak{a}-\mathfrak{b}'\), \(\mathfrak{a}_1=\mathfrak{a}-\mathfrak{b}''\), \(\mathfrak{d}_1=\mathfrak{a}'-\mathfrak{b}'\), \(\mathfrak{d}'=\mathfrak{a}''-\mathfrak{b}''\), respectively. Conversely, the first law likewise follows from the second, since \(\mathfrak{a}''=\mathfrak{a}+\mathfrak{b}_1\), \NFolio{M00}{387}\(\mathfrak{a}'=\mathfrak{a}+\mathfrak{b}_2\), and from the third, since \(\mathfrak{a}''=\mathfrak{a}+\mathfrak{d}'\), \(\mathfrak{a}'=\mathfrak{a}+\mathfrak{d}_1\). This obviously proves our claim, and we can call any of the three equivalent laws (39), (40) the \emph{ideal law}. Every dual group \(\mathfrak{J}\) of ideal type is also a group of module type, whereas conversely, as is clear from the example of two-term modules in \Go{en-M00-s2}{§ 2}, by no means every group of module type is also of ideal type.~---

\Head{\SecMark{M00-s5}{§ 5. The Chain Law in the Dual Group D}§ 5.}
\Head{The Chain Law in the Dual Group \(\mathfrak{D}\).}
The considerations that follow are meant to probe more deeply into the nature of the modular law VIII and to work out its consequences for all dual groups \(\mathfrak{M}\) of module type, which set them apart from general dual groups \(\mathfrak{G}\). For this purpose we introduce the following terms, valid for \emph{every} dual group \(\mathfrak{G}\). An element \(\mathfrak{d}\) is to be called an \emph{immediate divisor}\Fn{Cf. D. \Go{en-V94-s171}{§ 171}, p. 511, where the note introduces this term for the dual group consisting of \emph{all modules}.} of the element \(\mathfrak{m}\) in \(\mathfrak{G}\) if, first, \(\mathfrak{d}<\mathfrak{m}\); second, \(\mathfrak{d}\) is distinct from \(\mathfrak{m}\) and so is a \emph{proper} divisor of \(\mathfrak{m}\); and third, in \emph{this} group \(\mathfrak{G}\) there is no element other than \(\mathfrak{d}\) and \(\mathfrak{m}\) that is a divisor of \(\mathfrak{m}\) and at the same time a multiple of \(\mathfrak{d}\). At the same time, \(\mathfrak{m}\) is to be called an \emph{immediate multiple} of \(\mathfrak{d}\) in \(\mathfrak{G}\). By this definition, then, as we must stress, it is quite possible for an element \(\mathfrak{d}\) that is an immediate divisor of the element \(\mathfrak{m}\) in \(\mathfrak{G}\) still to be a proper divisor, but no longer an immediate divisor, of \(\mathfrak{m}\) in a larger dual group \(\mathfrak{H}\) that contains other elements besides those of \(\mathfrak{G}\). As long as we are concerned only with the elements of a single definite group \(\mathfrak{G}\), however, we can safely leave out the qualification “in \(\mathfrak{G}\).”

Take as an example our group \(\mathfrak{D}\) generated by three arbitrary modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), and suppose that all 28 modules in this group are \emph{distinct}. It is clear that the 48 primitive divisibilities (15) through (18) contain all and only those pairs of modules \(\mathfrak{d}\), \(\mathfrak{m}\) in which one, \(\mathfrak{d}\), is an immediate divisor of the other, \(\mathfrak{m}\), in \(\mathfrak{D}\). But the four modules \(\mathfrak{d}''''\), \(\mathfrak{d}'\), \(\mathfrak{d}_1\), \(\mathfrak{d}_4\) form a dual group \(\mathfrak{E}\) by themselves, and each of them is, in \(\mathfrak{E}\) but not in \(\mathfrak{D}\), an immediate divisor of the next. Likewise, the four modules \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{a}'''\), \(\mathfrak{a}_3\) form a group \(\mathfrak{A}\) by themselves, and \(\mathfrak{b}\), \(\mathfrak{c}\) are, in \(\mathfrak{A}\) but not in \(\mathfrak{D}\), immediate multiples of \(\mathfrak{a}'''\) and immediate divisors of \(\mathfrak{a}_3\).

\NFolio{M00}{388}By a \emph{chain} of the dual group \(\mathfrak{G}\) we mean a finite sequence of at least two elements in \(\mathfrak{G}\), each of which is an immediate divisor of the next. These elements are to be called the \emph{terms} of the chain, and the first and last terms its \emph{beginning} and \emph{end}, respectively; the number of terms less one is what we call the \emph{length} of the chain. Two chains that have the same beginning and the same end may be called \emph{equivalent}, and if all the terms of a chain \(\mathfrak{H}\) are also terms of a chain \(\mathfrak{K}\), we call \(\mathfrak{H}\) a \emph{subchain} of \(\mathfrak{K}\).

If we take as our example again the group \(\mathfrak{D}\) consisting of 28 distinct modules, it is clear that all its chains must likewise follow from the divisibilities (15) through (18). We will consider only a few of them. There are two distinct equivalent chains
\[\mathfrak{d}''''\mathfrak{b}'''\mathfrak{a}''\mathfrak{a}'\mathfrak{a}\text{ and }\mathfrak{d}''''\mathfrak{c}'''\mathfrak{a}''\mathfrak{a}'\mathfrak{a}\]
that lead from the beginning \(\mathfrak{d}''''\) to the end \(\mathfrak{a}\), while eight distinct equivalent chains
\[\begin{array}{ll} \mathfrak{d}''''\mathfrak{b}'''\mathfrak{a}''\mathfrak{a}'\mathfrak{a}_0, & \mathfrak{d}''''\mathfrak{c}'''\mathfrak{a}''\mathfrak{a}'\mathfrak{a}_0,\\ \mathfrak{d}''''\mathfrak{b}'''\mathfrak{a}''\mathfrak{d}'\mathfrak{a}_0, & \mathfrak{d}''''\mathfrak{c}'''\mathfrak{a}''\mathfrak{d}'\mathfrak{a}_0,\\ \mathfrak{d}''''\mathfrak{c}'''\mathfrak{b}''\mathfrak{d}'\mathfrak{a}_0, & \mathfrak{d}''''\mathfrak{a}'''\mathfrak{b}''\mathfrak{d}'\mathfrak{a}_0,\\ \mathfrak{d}''''\mathfrak{a}'''\mathfrak{c}''\mathfrak{d}'\mathfrak{a}_0, & \mathfrak{d}''''\mathfrak{b}'''\mathfrak{c}''\mathfrak{d}'\mathfrak{a}_0\end{array}\]
have the beginning \(\mathfrak{d}''''\) and the end \(\mathfrak{a}_0\). One readily sees, further, that every chain leading from \(\mathfrak{d}''''\) to \(\mathfrak{d}_4\) must contain one and only one of the six modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{a}_0\), \(\mathfrak{b}_0\), \(\mathfrak{c}_0\) as a term, and the symmetry of the group \(\mathfrak{D}\) gives the number of all these distinct equivalent chains \(=3\cdot 2^2+3\cdot 8^2=204\); all other chains are contained in these as subchains.

But the most important feature of this module group \(\mathfrak{D}\) is that \emph{any two equivalent chains have the same number of terms, and so the same length}. To verify this \emph{chain law} explicitly in \(\mathfrak{D}\), we divide the 28 modules into nine distinct \emph{levels} \(S_n\), where \(n\) runs through the integers from \(-4\) to \(+4\), and the levels are to be made up as follows:
\[\left\{\begin{array}{llllll} S_{-4} & \text{consists of} & \mathfrak{d}'''', & S_4 & \text{consists of} & \mathfrak{d}_4\\ S_{-3} & \text{„} & \mathfrak{a}''', \mathfrak{b}''', \mathfrak{c}''', & S_3 & \text{„} & \mathfrak{a}_3, \mathfrak{b}_3, \mathfrak{c}_3\\ S_{-2} & \text{„} & \mathfrak{a}'', \mathfrak{b}'', \mathfrak{c}'', & S_2 & \text{„} & \mathfrak{a}_2, \mathfrak{b}_2, \mathfrak{c}_2\\ S_{-1} & \text{„} & \mathfrak{d}', \mathfrak{a}', \mathfrak{b}', \mathfrak{c}', & S_1 & \text{„} & \mathfrak{d}_1, \mathfrak{a}_1, \mathfrak{b}_1, \mathfrak{c}_1\\ \multicolumn{6}{c}{S_0\text{ consists of }\mathfrak{a}, \mathfrak{b}, \mathfrak{c}, \mathfrak{a}_0, \mathfrak{b}_0, \mathfrak{c}_0} \end{array}\right\}. \tag{41}\]
\NFolio{M00}{389}If we now take any two successive levels \(S_{n-1}\) and \(S_n\), a glance at the divisibilities (15) through (18) shows \emph{that all immediate multiples of an arbitrary element of level \(S_{n-1}\) are contained in level \(S_n\)}, from which it follows at once \emph{that all immediate divisors of an arbitrary element of level \(S_n\) likewise belong to level \(S_{n-1}\)}. Once we see this, the truth of the chain law above is immediately clear; for if a chain begins in level \(S_m\) and ends in level \(S_{m+n}\), then obviously its \emph{length} \(=n\).

\Head{\SecMark{M00-s6}{§ 6. Relation Between the Modular Law and the Chain Law}§ 6.}
\Head{Relation Between the Modular Law and the Chain Law.}
With the notation chosen for the group \(\mathfrak{D}\) of 28 modules, the chain law we have just discussed looks so self-evident that one might be tempted to think it must hold in \emph{every} dual group. To counter this view at once, we state the following theorem:

IX. If in a dual group \(\mathfrak{H}\) the modular law VIII does not hold in general, then \(\mathfrak{H}\) contains a dual group \(\mathfrak{G}\) consisting of five distinct elements in which neither the modular law nor the chain law holds.

\Sp{Proof}. We first prove a theorem that is useful elsewhere as well: three elements \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) of an arbitrary dual group \(\mathfrak{H}\) that exhibit a divisibility
\[\mathfrak{b}<\mathfrak{c}, \quad \mathfrak{b}+\mathfrak{c}=\mathfrak{b}, \quad \mathfrak{b}-\mathfrak{c}=\mathfrak{c}\]
in general generate a dual group \(\mathfrak{H}'\) consisting of \emph{nine} elements. Besides \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), it contains six more elements, which, as in (11) and (13), we define by
\[\begin{aligned} \mathfrak{b}_3&=\mathfrak{a}-\mathfrak{c}, & \mathfrak{c}'''&=\mathfrak{a}+\mathfrak{b},\\ \mathfrak{b}'''&=\mathfrak{a}+\mathfrak{c}, & \mathfrak{c}_3&=\mathfrak{a}-\mathfrak{b},\\ \mathfrak{b}_1&=\mathfrak{b}-(\mathfrak{a}+\mathfrak{c}), & \mathfrak{c}'&=\mathfrak{c}+(\mathfrak{a}-\mathfrak{b}).\end{aligned}\]
First we get the following 11 \emph{primitive} divisibilities
\[\begin{aligned} \mathfrak{c}'''&<\mathfrak{b}, \mathfrak{b}'''; & \mathfrak{b}_3&>\mathfrak{c}, \mathfrak{c}_3,\\ \mathfrak{b}&<\mathfrak{b}_1; & \mathfrak{c}&>\mathfrak{c}',\\ \mathfrak{b}'''&<\mathfrak{a}, \mathfrak{b}_1; & \mathfrak{c}_3&>\mathfrak{a}, \mathfrak{c}',\\ \mathfrak{b}_1&<\mathfrak{c}'; & \mathfrak{c}'&>\mathfrak{b}_1, \end{aligned}\]
\NFolio{M00}{390}the last of which agrees with Theorem VII in \Go{en-M00-s1}{§ 1} if the elements \(\mathfrak{p}\), \(\mathfrak{d}\), \(\mathfrak{m}\) there are replaced by \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), respectively; the others follow immediately from the definitions, using \(\mathfrak{b}<\mathfrak{c}\). There are only six pairs of elements that exhibit no divisibility. The two pairs \(\mathfrak{a}\), \(\mathfrak{c}\) and \(\mathfrak{a}\), \(\mathfrak{b}\) generate, by the operations \(\pm\), the elements \(\mathfrak{b}_3\), \(\mathfrak{b}'''\), \(\mathfrak{c}'''\), \(\mathfrak{c}_3\) defined above; for the remaining four pairs we get from the definitions:
\[\begin{aligned} \mathfrak{b}+\mathfrak{b}'''&=\mathfrak{c}''', & \mathfrak{c}-\mathfrak{c}_3&=\mathfrak{b}_3,\\ \mathfrak{b}-\mathfrak{b}'''&=\mathfrak{b}_1, & \mathfrak{c}+\mathfrak{c}_3&=\mathfrak{c}', \end{aligned}\]
\[\mathfrak{a}+\mathfrak{c}'=\mathfrak{b}''', \quad \mathfrak{a}-\mathfrak{b}_1=\mathfrak{c}_3, \tag{42}\]
\[\mathfrak{a}+\mathfrak{b}_1=\mathfrak{b}''', \quad \mathfrak{a}-\mathfrak{c}'=\mathfrak{c}_3.\tag{43}\]
The theorems (43) follow from the theorems (42), using \(\mathfrak{b}_1<\mathfrak{c}'\), \(\mathfrak{b}'''<\mathfrak{b}_1\), \(\mathfrak{c}_3>\mathfrak{c}'\).

This proves that the nine elements
\[\mathfrak{c}''', \mathfrak{b}, \mathfrak{b}''', \mathfrak{b}_1, \mathfrak{a}, \mathfrak{c}', \mathfrak{c}_3, \mathfrak{c}, \mathfrak{b}_3\]
really form a dual group \(\mathfrak{H}'\) contained in \(\mathfrak{H}\), and since its constitution is important for a number of investigations, we will show it in the following table.
\[\begin{array}{||c||c|c|c|c|c|c|c|c|c||c||} \hline\hline  & \mathfrak{c}''' & \mathfrak{b} & \mathfrak{b}''' & \mathfrak{b}_1 & \mathfrak{a} & \mathfrak{c}' & \mathfrak{c}_3 & \mathfrak{c} & \mathfrak{b}_3 & +\\ \hline\hline \mathfrak{c}''' &  & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}'''\\ \hline \mathfrak{b} & \mathfrak{b} &  & \mathfrak{c}''' & \mathfrak{b} & \mathfrak{c}''' & \mathfrak{b} & \mathfrak{b} & \mathfrak{b} & \mathfrak{b} & \mathfrak{b}\\ \hline \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}_1 &  & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}'''\\ \hline \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 &  & \mathfrak{b}''' & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_1\\ \hline \mathfrak{a} & \mathfrak{a} & \mathfrak{c}_3 & \mathfrak{a} & \mathfrak{c}_3 &  & \mathfrak{b}''' & \mathfrak{a} & \mathfrak{b}''' & \mathfrak{a} & \mathfrak{a}\\ \hline \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}_3 &  & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}'\\ \hline \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 &  & \mathfrak{c}' & \mathfrak{c}_3 & \mathfrak{c}_3\\ \hline \mathfrak{c} & \mathfrak{c} & \mathfrak{c} & \mathfrak{c} & \mathfrak{c} & \mathfrak{b}_3 & \mathfrak{c} & \mathfrak{b}_3 &  & \mathfrak{c} & \mathfrak{c}\\ \hline \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 & \mathfrak{b}_3 &  & \mathfrak{b}_3\\ \hline\hline - & \mathfrak{c}''' & \mathfrak{b} & \mathfrak{b}''' & \mathfrak{b}_1 & \mathfrak{a} & \mathfrak{c}' & \mathfrak{c}_3 & \mathfrak{c} & \mathfrak{b}_3 & \\ \hline\hline\end{array}\]

The cell at the intersection of row \(\mathfrak{m}\) and column \(\mathfrak{n}\) contains the element \(\mathfrak{m}+\mathfrak{n}\) or \(\mathfrak{m}-\mathfrak{n}\), according as the cell belongs to the upper right or the lower left half of the table; the diagonal cells, \NFolio{M00}{391}which correspond to the cases \(\mathfrak{m}=\mathfrak{n}=\mathfrak{m}\pm\mathfrak{n}\), are left blank to make the table easier to read.

If the modular law VIII holds in the dual group \(\mathfrak{H}\), then \(\mathfrak{b}_1=\mathfrak{c}'\), and so the dual group \(\mathfrak{H}'\) generated by \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) consists of at most \emph{eight} elements. The same follows from the constitution of the group \(\mathfrak{D}\) of 28 modules considered above; for the present assumption \(\mathfrak{b}<\mathfrak{c}\) readily gives the 20 identities
\[\begin{array}{cc} \multicolumn{2}{c}{\mathfrak{c}''=\mathfrak{c}'=\mathfrak{d}'=\mathfrak{a}_0=\mathfrak{b}_0=\mathfrak{c}_0=\mathfrak{d}_1=\mathfrak{b}_1=\mathfrak{b}_2,}\\ \mathfrak{a}'''=\mathfrak{b}''=\mathfrak{b}'=\mathfrak{b}; & \mathfrak{c}=\mathfrak{c}_1=\mathfrak{c}_2=\mathfrak{a}_3,\\ \mathfrak{b}'''=\mathfrak{a}''=\mathfrak{a}'; & \mathfrak{a}_1=\mathfrak{a}_2=\mathfrak{c}_3,\\ \mathfrak{d}''''=\mathfrak{c}'''; & \mathfrak{b}_3=\mathfrak{d}_4. \end{array}\]

If, however, as we shall assume in what follows, the modular law VIII does \emph{not} hold in general in the dual group \(\mathfrak{H}\), we may assume that the three elements \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) above have been chosen from \(\mathfrak{H}\), subject to the condition \(\mathfrak{b}<\mathfrak{c}\), so that \(\mathfrak{b}_1\) is \emph{distinct from} \(\mathfrak{c}'\), and thus \(\mathfrak{b}_1\) is a \emph{proper} divisor of \(\mathfrak{c}'\). We will now show that in this case the five elements
\[\mathfrak{b}''', \mathfrak{b}_1, \mathfrak{a}, \mathfrak{c}', \mathfrak{c}_3,\]
which by the middle 25 cells of the table above obviously form a dual group \(\mathfrak{G}\) by themselves\Fn{For any two elements \(\mathfrak{m}\), \(\mathfrak{n}\) in \(\mathfrak{G}\) generate two elements \(\mathfrak{m}\pm\mathfrak{n}\) contained in \(\mathfrak{G}\), and in addition the fundamental laws (1), (2), (3) hold for all elements of the dual group \(\mathfrak{H}\), hence also for all elements of \(\mathfrak{G}\). Thus this inference rests on the \emph{hypothesis} that there really is a dual group \(\mathfrak{H}\) in which the modular law does not hold in general, and so it still remains in doubt whether this hypothesis of our wholly correct Theorem IX is itself admissible, since it might contradict the fundamental laws (1), (2), (3) of every dual group. This doubt, which matters for the general concept of a dual group, can be removed only by showing that in the system \(\mathfrak{G}\), in which the signs \(\pm\) are completely defined by the table above and by assuming laws (1) and (4), the laws (2) and (3) too are satisfied identically. This was in fact done in \Go{en-Z97-s4}{§ 4} of my paper (1897) cited in the introduction; indeed, the first of the two dual groups given there on p. 14\Qm{25} becomes our group \(\mathfrak{G}\) when we replace \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\) by \(\mathfrak{c}'\), \(\mathfrak{a}\), \(\mathfrak{b}_1\), \(\mathfrak{b}'''\), \(\mathfrak{c}_3\), respectively. But the proof given there on p. 17 does not consist in verifying all the identities (2) and (3) directly. It rests instead on a general transformation of the fundamental laws (1), (2), (3) into quite a different form in which the operations \(\pm\) themselves do not occur at all. I note here that for \emph{finite} dual groups \(\mathfrak{A}\), property VI on p. 15 there can be replaced by the following simpler one: For any two things \(\alpha\), \(\beta\) in \(\mathfrak{A}\) there is at least one thing \(\mu_2\) in \(\mathfrak{A}\) such that \(\alpha\), \(\beta\) are both contained in the system \(\mu_2'\).}\Qt{25}{He counts from the beginning of the paper. The pages 14, 15 and 17 are \Go{en-f-Z97-116}{1897b, p.~116}, \Go{en-f-Z97-117}{1897b, p.~117} and \Go{en-f-Z97-119}{1897b, p.~119}.}, are certainly \emph{distinct} from one another. \NFolio{M00}{392}We rely here on the identities (42), (43) and on the divisibilities already set out,
\[\mathfrak{b}'''<\mathfrak{a}<\mathfrak{c}_3, \tag{44}\]
\[\mathfrak{b}'''<\mathfrak{b}_1<\mathfrak{c}'<\mathfrak{c}_3,\tag{45}\]
and we first claim that
\[\text{neither }\mathfrak{b}_1<\mathfrak{a}\text{ nor }\mathfrak{a}<\mathfrak{c}'\tag{46}\]
can hold. For if \(\mathfrak{b}_1<\mathfrak{a}\), then \((43')\), \((42'')\), \((43'')\), \((42')\) would give in succession \(\mathfrak{b}_1=\mathfrak{b}'''\), \(\mathfrak{a}=\mathfrak{c}_3\), \(\mathfrak{c}'<\mathfrak{a}\), \(\mathfrak{c}'=\mathfrak{b}'''\), and hence also \(\mathfrak{b}_1=\mathfrak{c}'\). The assumption \(\mathfrak{a}<\mathfrak{c}'\) would lead to the same contradiction with our hypothesis, for in that case \((43'')\), \((42')\), \((43')\), \((42'')\) would give \(\mathfrak{c}'=\mathfrak{c}_3\), \(\mathfrak{a}=\mathfrak{b}'''\), \(\mathfrak{a}<\mathfrak{b}_1\), \(\mathfrak{b}_1=\mathfrak{c}_3\). Further, since \(\mathfrak{b}_1<\mathfrak{c}'\), (46) obviously implies that neither of the two elements \(\mathfrak{b}_1\), \(\mathfrak{c}'\) can be a divisor or a multiple of \(\mathfrak{a}\), and from this it follows in turn that only \emph{proper} divisibilities occur in (44) and (45). For if \(\mathfrak{b}'''=\mathfrak{a}\) or \(\mathfrak{a}=\mathfrak{c}_3\), then (45) would give \(\mathfrak{a}<\mathfrak{c}'\) or \(\mathfrak{b}_1<\mathfrak{a}\), respectively, and if \(\mathfrak{b}'''=\mathfrak{b}_1\) or \(\mathfrak{c}'=\mathfrak{c}_3\), then (44) would give \(\mathfrak{b}_1<\mathfrak{a}\) or \(\mathfrak{a}<\mathfrak{c}'\), respectively, all of which contradicts (46). We conclude that all five elements of the dual group \(\mathfrak{G}\) really are distinct from one another, since (46) also rules out each of the assumptions \(\mathfrak{a}=\mathfrak{b}_1\) or \(\mathfrak{a}=\mathfrak{c}'\).

In this dual group \(\mathfrak{G}\) the \emph{modular law} VIII does \emph{not} hold, for otherwise, since \(\mathfrak{b}_1<\mathfrak{c}'\), we would also have to have \((\mathfrak{a}-\mathfrak{b}_1)+\mathfrak{c}'=(\mathfrak{a}+\mathfrak{c}')-\mathfrak{b}_1\), whereas (42) in fact gives
\[(\mathfrak{a}-\mathfrak{b}_1)+\mathfrak{c}'=\mathfrak{c}_3+\mathfrak{c}'=\mathfrak{c}'\text{ and }(\mathfrak{a}+\mathfrak{c}')-\mathfrak{b}_1=\mathfrak{b}'''-\mathfrak{b}_1=\mathfrak{b}_1.\]
Finally, we claim that the three elements \(\mathfrak{b}'''\), \(\mathfrak{a}\), \(\mathfrak{c}_3\) in (44), and likewise the four elements \(\mathfrak{b}'''\), \(\mathfrak{b}_1\), \(\mathfrak{c}'\), \(\mathfrak{c}_3\) in (45), form a \emph{chain} in \(\mathfrak{G}\). For if \(\mathfrak{b}'''\) were not an \emph{immediate} divisor of \(\mathfrak{a}\), or \(\mathfrak{c}_3\) were not an \emph{immediate} multiple of \(\mathfrak{a}\), at least one of the other two elements \(\mathfrak{b}_1\), \(\mathfrak{c}'\) would have to be a divisor or a multiple of \(\mathfrak{a}\), which, as already noted, is impossible by (46); and for the same reason it obviously follows that the four elements in (45) also form a chain. Now since both chains have the same beginning \(\mathfrak{b}'''\) and the same end \(\mathfrak{c}_3\), but have different lengths, in the group \(\mathfrak{G}\) the \emph{chain law does not hold} either.

We can obviously also state Theorem IX, which we have now proved, as follows:

X. If the chain law holds in a dual group \(\mathfrak{H}\) and in all its partial groups, then the modular law also holds in it.

Here we must take note of the following. One might perhaps think it permissible to weaken the strong premise of this theorem \NFolio{M00}{393}by assuming the chain law only for the group \(\mathfrak{H}\) itself. But one will at once give up this mistaken view on recalling that the definitions of an immediate divisor and of a chain in \(\mathfrak{H}\) depend essentially on considering all the elements of \(\mathfrak{H}\) and only those elements (\Go{en-M00-s5}{§ 5}). In fact, one readily sees that the chain law can hold in a dual group \(\mathfrak{H}\) and yet fail in a partial group \(\mathfrak{G}\) of \(\mathfrak{H}\). The simplest example of this arises if we take the five distinct elements \(\mathfrak{m}=\mathfrak{b}'''\), \(\mathfrak{b}_1\), \(\mathfrak{a}\), \(\mathfrak{c}'\), \(\mathfrak{c}_3\) that make up the dual group \(\mathfrak{G}\) we have just considered, add a sixth element \(\mathfrak{n}\) distinct from them, and define the operations \(\pm\) for it, in accordance with (4) and (1), by \(\mathfrak{n}\pm\mathfrak{n}=\mathfrak{n}\), \(\mathfrak{m}\pm\mathfrak{n}=\mathfrak{n}\pm\mathfrak{m}\), and in detail by
\[\begin{aligned} \mathfrak{n}+\mathfrak{b}'''&=\mathfrak{b}''', & \mathfrak{n}+\mathfrak{b}_1&=\mathfrak{b}''', & \mathfrak{n}+\mathfrak{a}&=\mathfrak{a}, & \mathfrak{n}+\mathfrak{c}'&=\mathfrak{b}''', & \mathfrak{n}+\mathfrak{c}_3&=\mathfrak{n},\\ \mathfrak{n}-\mathfrak{b}'''&=\mathfrak{n}, & \mathfrak{n}-\mathfrak{b}_1&=\mathfrak{c}_3, & \mathfrak{n}-\mathfrak{a}&=\mathfrak{n}, & \mathfrak{n}-\mathfrak{c}'&=\mathfrak{c}_3, & \mathfrak{n}-\mathfrak{c}_3&=\mathfrak{c}_3. \end{aligned}\]
A careful check (cf. the last note) then shows that these six elements really form a dual group \(\mathfrak{H}\) and that the chain law holds in it, because the only pair of distinct equivalent chains consists of the two chains \(\mathfrak{b}'''\mathfrak{a}\mathfrak{n}\mathfrak{c}_3\) and \(\mathfrak{b}'''\mathfrak{b}_1\mathfrak{c}'\mathfrak{c}_3\), which have the same length 3.~---

Let us call every dual group \(\mathfrak{M}\) in which the modular law VIII holds in general a \emph{module group}, even if its elements are not modules. We will now show conversely that the chain law also holds in every such group. This is done by the following series of theorems.

XI. If \(\mathfrak{a}\), \(\mathfrak{b}\) are two arbitrary elements of a module group \(\mathfrak{M}\), then between the group of all elements \(\mathfrak{b}'\) in \(\mathfrak{M}\) satisfying the conditions
\[\mathfrak{a}+\mathfrak{b}<\mathfrak{b}'<\mathfrak{b}\tag{47}\]
and the group of all elements \(\mathfrak{a}_1\) in \(\mathfrak{M}\) satisfying the conditions
\[\mathfrak{a}<\mathfrak{a}_1<\mathfrak{a}-\mathfrak{b}\tag{48}\]
there is a one-to-one correspondence in both directions, expressed by either of the two relations
\[\mathfrak{a}_1=\mathfrak{a}-\mathfrak{b}', \tag{49}\]
\[\mathfrak{b}'=\mathfrak{b}+\mathfrak{a}_1,\tag{50}\]
each of which follows from the other (D. \Go{en-V94-s169}{§ 169}, p. 499, note).

\Sp{Proof}. Our claim is that (47) and (49) imply (48) and (50), and conversely. From (47) it follows first that \NFolio{M00}{394}\(\mathfrak{a}-(\mathfrak{a}+\mathfrak{b})<\mathfrak{a}-\mathfrak{b}'<\mathfrak{a}-\mathfrak{b}\), which by (3) and (49) agrees with (48); and since \(\mathfrak{b}'<\mathfrak{b}\), the modular law VIII also gives \((\mathfrak{a}+\mathfrak{b})-\mathfrak{b}'=(\mathfrak{a}-\mathfrak{b}')+\mathfrak{b}\), which by (47) and (49) agrees with (50). Conversely, (48) and (50) first give \(\mathfrak{a}+\mathfrak{b}<\mathfrak{a}_1+\mathfrak{b}<(\mathfrak{a}-\mathfrak{b})+\mathfrak{b}\), hence (47); and since \(\mathfrak{a}<\mathfrak{a}_1\), the modular law also gives \((\mathfrak{a}-\mathfrak{b})+\mathfrak{a}_1=(\mathfrak{a}_1+\mathfrak{b})-\mathfrak{a}\), which by (48) and (50) agrees with (49), which was to be proved.

XII. If \(\mathfrak{a}\), \(\mathfrak{b}\) are elements of a module group \(\mathfrak{M}\), and if \(\mathfrak{a}+\mathfrak{b}\) is an immediate divisor of \(\mathfrak{b}\), then \(\mathfrak{a}\) is an immediate divisor of \(\mathfrak{a}-\mathfrak{b}\), and conversely.

\Sp{Proof}. If \(\mathfrak{a}+\mathfrak{b}\) is an immediate, and so also a proper, divisor of \(\mathfrak{b}\), it follows first that \(\mathfrak{a}\) is also a proper divisor of \(\mathfrak{a}-\mathfrak{b}\), since \(\mathfrak{a}=\mathfrak{a}-\mathfrak{b}\) would also imply \(\mathfrak{a}+\mathfrak{b}=\mathfrak{b}\). Now if an element \(\mathfrak{a}_1\) contained in \(\mathfrak{M}\) satisfies the conditions (48), then the corresponding element \(\mathfrak{b}'\) in (50) also belongs to the group \(\mathfrak{M}\), and since (47) and (49) hold at the same time, \emph{either} \(\mathfrak{b}'=\mathfrak{a}+\mathfrak{b}\), hence \(\mathfrak{a}_1=(\mathfrak{a}+\mathfrak{b})-\mathfrak{a}=\mathfrak{a}\), \emph{or} \(\mathfrak{b}'=\mathfrak{b}\), hence \(\mathfrak{a}_1=\mathfrak{a}-\mathfrak{b}\); thus \(\mathfrak{a}\) really is an immediate divisor of \(\mathfrak{a}-\mathfrak{b}\). Conversely, if the latter holds, so that \(\mathfrak{a}\) is also a proper divisor of \(\mathfrak{a}-\mathfrak{b}\), it follows first that \(\mathfrak{a}+\mathfrak{b}\) is also a proper divisor of \(\mathfrak{b}\), since \(\mathfrak{a}+\mathfrak{b}=\mathfrak{b}\) would also imply \(\mathfrak{a}=\mathfrak{a}-\mathfrak{b}\). Now if an element \(\mathfrak{b}'\) contained in \(\mathfrak{M}\) satisfies the conditions (47), then the element \(\mathfrak{a}_1\) defined by (49) also belongs to the group \(\mathfrak{M}\), and since (48) and (50) hold at the same time, \emph{either} \(\mathfrak{a}_1=\mathfrak{a}\), hence \(\mathfrak{b}'=\mathfrak{a}+\mathfrak{b}\), \emph{or} \(\mathfrak{a}_1=\mathfrak{a}-\mathfrak{b}\), hence \(\mathfrak{b}'=(\mathfrak{a}-\mathfrak{b})+\mathfrak{b}=\mathfrak{b}\); thus \(\mathfrak{a}+\mathfrak{b}\) really is an immediate divisor of \(\mathfrak{b}\), which was to be proved.

XIII. If \(\mathfrak{d}\) is an immediate divisor of \(\mathfrak{m}\) in the module group \(\mathfrak{M}\), and \(\mathfrak{p}\) is an arbitrary element in \(\mathfrak{M}\), then \emph{either} \(\mathfrak{p}+\mathfrak{d}=\mathfrak{p}+\mathfrak{m}\) and \(\mathfrak{p}-\mathfrak{d}\) is an immediate divisor of \(\mathfrak{p}-\mathfrak{m}\), \emph{or} \(\mathfrak{p}-\mathfrak{d}=\mathfrak{p}-\mathfrak{m}\) and \(\mathfrak{p}+\mathfrak{d}\) is an immediate divisor of \(\mathfrak{p}+\mathfrak{m}\).

\Sp{Proof}. From the assumption \(\mathfrak{d}<\mathfrak{m}\) it follows by the modular law VIII that we can define an element \(\mathfrak{q}\) in the two forms
\[\mathfrak{q}=(\mathfrak{p}+\mathfrak{m})-\mathfrak{d}=(\mathfrak{p}-\mathfrak{d})+\mathfrak{m}.\]
It is obviously contained in \(\mathfrak{M}\) and satisfies the conditions \(\mathfrak{d}<\mathfrak{q}<\mathfrak{m}\); so, since \(\mathfrak{d}\) is an immediate divisor of \(\mathfrak{m}\), one and only one of the two cases \(\mathfrak{q}=\mathfrak{d}\) or \(\mathfrak{q}=\mathfrak{m}\) must occur. In the \emph{first} case, \(\mathfrak{d}=(\mathfrak{p}-\mathfrak{d})+\mathfrak{m}\), and since \(\mathfrak{p}+(\mathfrak{p}-\mathfrak{d})=\mathfrak{p}\), it follows that \(\mathfrak{p}+\mathfrak{d}=\mathfrak{p}+\mathfrak{m}\). If we now set \(\mathfrak{a}=\mathfrak{p}-\mathfrak{d}\), \(\mathfrak{b}=\mathfrak{m}\), we have \(\mathfrak{a}+\mathfrak{b}=\mathfrak{d}\), \(\mathfrak{a}-\mathfrak{b}=\mathfrak{p}-\mathfrak{d}-\mathfrak{m}=\mathfrak{p}-\mathfrak{m}\); so \(\mathfrak{a}+\mathfrak{b}\) is an immediate divisor of \(\mathfrak{b}\), and thus, by the preceding theorem, \(\mathfrak{p}-\mathfrak{d}\) is also an immediate divisor of \(\mathfrak{p}-\mathfrak{m}\). In the \emph{second} case, \(\mathfrak{m}=(\mathfrak{p}+\mathfrak{m})-\mathfrak{d}\), \NFolio{M00}{395}and since \(\mathfrak{p}-(\mathfrak{p}+\mathfrak{m})=\mathfrak{p}\), it follows that \(\mathfrak{p}-\mathfrak{m}=\mathfrak{p}-\mathfrak{d}\). If we now set \(\mathfrak{a}=\mathfrak{d}\), \(\mathfrak{b}=\mathfrak{p}+\mathfrak{m}\), we have \(\mathfrak{a}+\mathfrak{b}=\mathfrak{p}+\mathfrak{m}+\mathfrak{d}=\mathfrak{p}+\mathfrak{d}\), \(\mathfrak{a}-\mathfrak{b}=\mathfrak{m}\); so \(\mathfrak{a}\) is an immediate divisor of \(\mathfrak{a}-\mathfrak{b}\), and thus, by the preceding theorem, \(\mathfrak{p}+\mathfrak{d}\) is also an immediate divisor of \(\mathfrak{p}+\mathfrak{m}\), which was to be proved.

XIV. If an element \(\mathfrak{d}\) of a module group \(\mathfrak{M}\) has two distinct immediate multiples \(\mathfrak{a}\), \(\mathfrak{b}\), then \(\mathfrak{a}+\mathfrak{b}=\mathfrak{d}\), and \(\mathfrak{a}-\mathfrak{b}\) is an immediate multiple of \(\mathfrak{a}\) and of \(\mathfrak{b}\). If an element \(\mathfrak{m}\) has two distinct immediate divisors \(\mathfrak{a}\), \(\mathfrak{b}\), then \(\mathfrak{a}-\mathfrak{b}=\mathfrak{m}\), and \(\mathfrak{a}+\mathfrak{b}\) is an immediate divisor of \(\mathfrak{a}\) and of \(\mathfrak{b}\).

\Sp{Proof}. By the \emph{first} assumption, \(\mathfrak{d}\) is a common divisor of \(\mathfrak{a}\), \(\mathfrak{b}\), hence also a divisor of \(\mathfrak{a}+\mathfrak{b}\), so that
\[\mathfrak{d}<\mathfrak{a}+\mathfrak{b}<\mathfrak{a}, \quad \mathfrak{d}<\mathfrak{a}+\mathfrak{b}<\mathfrak{b}.\]
Now if \(\mathfrak{a}+\mathfrak{b}\) were distinct from \(\mathfrak{d}\), then, since \(\mathfrak{d}\) is an immediate divisor of \(\mathfrak{a}\) and of \(\mathfrak{b}\), we would have to have \(\mathfrak{a}+\mathfrak{b}=\mathfrak{a}\) and at the same time \(\mathfrak{a}+\mathfrak{b}=\mathfrak{b}\), hence also \(\mathfrak{a}=\mathfrak{b}\), contrary to our assumption. Thus \(\mathfrak{a}+\mathfrak{b}=\mathfrak{d}\) is an immediate divisor of \(\mathfrak{a}\) and \(\mathfrak{b}\), from which it follows by XII that \(\mathfrak{b}\) and \(\mathfrak{a}\) are immediate divisors of \(\mathfrak{a}-\mathfrak{b}\). By the \emph{second} assumption, \(\mathfrak{m}\) is a common multiple of \(\mathfrak{a}\), \(\mathfrak{b}\), hence also a multiple of \(\mathfrak{a}-\mathfrak{b}\), so that
\[\mathfrak{a}<\mathfrak{a}-\mathfrak{b}<\mathfrak{m}, \quad \mathfrak{b}<\mathfrak{a}-\mathfrak{b}<\mathfrak{m}.\]
Now if \(\mathfrak{a}-\mathfrak{b}\) were distinct from \(\mathfrak{m}\), then, since \(\mathfrak{a}\) and \(\mathfrak{b}\) are immediate divisors of \(\mathfrak{m}\), we would have to have \(\mathfrak{a}-\mathfrak{b}=\mathfrak{a}=\mathfrak{b}\), contrary to our assumption. Thus \(\mathfrak{a}-\mathfrak{b}=\mathfrak{m}\) is an immediate multiple of \(\mathfrak{a}\) and \(\mathfrak{b}\), from which it follows by XII that \(\mathfrak{a}+\mathfrak{b}\) is an immediate divisor of \(\mathfrak{b}\) and \(\mathfrak{a}\), which was to be proved.

To find all the essentially distinct examples of this theorem that our group \(\mathfrak{D}\) of 28 distinct modules gives us, we need only compare the \emph{last} theorems in (19) through (26) with the divisibilities in (15) through (18); we get
\[\begin{aligned} \mathfrak{a}'''+\mathfrak{b}'''&=\mathfrak{d}'''', & \mathfrak{a}'''-\mathfrak{b}'''&=\mathfrak{c}'',\\ \mathfrak{a}''+\mathfrak{b}''&=\mathfrak{c}''', & \mathfrak{a}''-\mathfrak{b}''&=\mathfrak{d}',\\ \mathfrak{a}'+\mathfrak{d}'&=\mathfrak{a}'', & \mathfrak{a}'-\mathfrak{d}'&=\mathfrak{a}_0,\\ \mathfrak{a}_0+\mathfrak{b}_0&=\mathfrak{d}', & \mathfrak{a}_0-\mathfrak{b}_0&=\mathfrak{d}_1,\\ \mathfrak{a}+\mathfrak{a}_0&=\mathfrak{a}', & \mathfrak{a}-\mathfrak{a}_0&=\mathfrak{a}_1,\\ \mathfrak{a}_1+\mathfrak{d}_1&=\mathfrak{a}_0, & \mathfrak{a}_1-\mathfrak{d}_1&=\mathfrak{a}_2,\\ \mathfrak{a}_2+\mathfrak{b}_2&=\mathfrak{d}_1, & \mathfrak{a}_2-\mathfrak{b}_2&=\mathfrak{c}_3,\\ \mathfrak{a}_3+\mathfrak{b}_3&=\mathfrak{c}_2, & \mathfrak{a}_3-\mathfrak{b}_3&=\mathfrak{d}_4. \end{aligned}\]

We further note that the assertion \(\mathfrak{a}+\mathfrak{b}=\mathfrak{d}\) made in the \emph{first} part of the theorem obviously holds for \emph{every} dual group, \NFolio{M00}{396}while the assertion concerning \(\mathfrak{a}-\mathfrak{b}\) depends essentially on the assumption of the modular law. Take, for example, the dual group \(\mathfrak{G}\) that we formed in proving Theorem IX: the two elements \(\mathfrak{a}\), \(\mathfrak{b}_1\) are immediate multiples of \(\mathfrak{b}'''=\mathfrak{a}+\mathfrak{b}_1\), but only \(\mathfrak{a}\), not \(\mathfrak{b}_1\), is an immediate divisor of \(\mathfrak{c}_3=\mathfrak{a}-\mathfrak{b}_1\). Likewise, in the \emph{second} part, only the assertion \(\mathfrak{a}-\mathfrak{b}=\mathfrak{m}\) holds in general for \emph{every} dual group, while the one concerning \(\mathfrak{a}+\mathfrak{b}\) again depends on the modular law.

XV. If in the module group \(\mathfrak{M}\) a chain \(\mathfrak{K}\) consists of the \(n+1\) terms
\[\mathfrak{k}_0\mathfrak{k}_1\mathfrak{k}_2\cdots\mathfrak{k}_{n-1}\mathfrak{k}_n,\tag{51}\]
and if an element \(\mathfrak{p}\) of the group \(\mathfrak{M}\) satisfies the conditions
\[\mathfrak{k}_0<\mathfrak{p}<\mathfrak{k}_n,\tag{52}\]
then in \(\mathfrak{M}\) there is at least one chain \(\mathfrak{P}\) equivalent to \(\mathfrak{K}\) in which the term \(\mathfrak{p}\) occurs.

\Sp{Proof}. If we let \(\mathfrak{k}\) run through all the elements of the chain \(\mathfrak{K}\) and form all the elements \(\mathfrak{p}\pm\mathfrak{k}\), (52) gives us the two sequences
\[\mathfrak{p}+\mathfrak{k}_0=\mathfrak{k}_0, \mathfrak{p}+\mathfrak{k}_1\cdots\mathfrak{p}+\mathfrak{k}_{n-1}, \mathfrak{p}+\mathfrak{k}_n=\mathfrak{p}, \tag{53}\]
\[\mathfrak{p}-\mathfrak{k}_0=\mathfrak{p}, \mathfrak{p}-\mathfrak{k}_1\cdots\mathfrak{p}-\mathfrak{k}_{n-1}, \mathfrak{p}-\mathfrak{k}_n=\mathfrak{k}_n. \tag{54}\]
If we take the second as a continuation of the first, we get a single sequence \(\mathfrak{P}'\) in which every element is obviously a divisor of the next. If two such consecutive elements are \emph{distinct}, it follows from Theorem XIII that the first is an \emph{immediate} divisor of the next; so if we always keep just one of several \emph{equal} consecutive elements, we get from \(\mathfrak{P}'\) a \emph{chain} \(\mathfrak{P}\) whose beginning is \(=\mathfrak{k}_0\) and whose end is \(=\mathfrak{k}_n\), and in which the term \(\mathfrak{p}\) occurs, which was to be proved.

\Sp{Addition}. This chain \(\mathfrak{P}\) has \emph{the same length \(n\)} as \(\mathfrak{K}\). To prove this, we divide the \(n\) indices \(0\), \(1\), \(2\cdots(n-1)\) into two separate classes, the first containing all the \(p\) indices \(r\) for which \(\mathfrak{p}+\mathfrak{k}_r\) is distinct from \(\mathfrak{p}+\mathfrak{k}_{r+1}\), while the second consists of all the remaining \(q\) indices \(s\), for which, then, \(\mathfrak{p}+\mathfrak{k}_s=\mathfrak{p}+\mathfrak{k}_{s+1}\). Then \(p+q=n\), and obviously \(p+1\) is the number of all the distinct elements contained in the sequence (53). But by Theorem XIII (of which we used only part in the preceding proof of XV), we have at the same time \(\mathfrak{p}-\mathfrak{k}_r=\mathfrak{p}-\mathfrak{k}_{r+1}\), and \(\mathfrak{p}-\mathfrak{k}_s\) is distinct from \(\mathfrak{p}-\mathfrak{k}_{s+1}\); thus \(q+1\) is the number of all the distinct elements contained in the sequence (54). Since, further, \(\mathfrak{p}\) is the only element that occurs in both sequences, we get for the chain \(\mathfrak{P}\) a total number of elements \(=(p+1)+(q+1)-1=n+1\), which was to be proved.

\NFolio{M00}{397}If we denote the successive elements of this chain \(\mathfrak{P}\) by
\[\mathfrak{p}_0\mathfrak{p}_1\cdots\mathfrak{p}_{n-1}\mathfrak{p}_n,\]
then \(\mathfrak{p}_0=\mathfrak{k}_0\), \(\mathfrak{p}_n=\mathfrak{k}_n\), and at the same time it is clear from the meaning of \(p\) that \(\mathfrak{p}_p=\mathfrak{p}\).

To illustrate by examples this transformation by an element \(\mathfrak{p}\) of a chain \(\mathfrak{K}\) into an equivalent chain \(\mathfrak{P}\), we return to the group \(\mathfrak{D}\) considered above, made up of 28 distinct modules, and consider the chain \(\mathfrak{K}\) of length eight that consists of the nine elements
\[\mathfrak{d}''''\mathfrak{b}'''\mathfrak{a}''\mathfrak{a}'\mathfrak{a}\mathfrak{a}_1\mathfrak{a}_2\mathfrak{b}_3\mathfrak{d}_4.\]
If we choose \(\mathfrak{p}=\mathfrak{c}'\), the two sequences (53), (54) consist of the elements
\[\begin{array}{lllllllll} \mathfrak{d}'''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{b}''' & \mathfrak{c}'' & \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}'\\ \mathfrak{c}' & \mathfrak{c}' & \mathfrak{c}_0 & \mathfrak{d}_1 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{a}_2 & \mathfrak{b}_3 & \mathfrak{d}_4,\end{array}\]
and the chain \(\mathfrak{P}\) becomes
\[\mathfrak{d}''''\mathfrak{b}'''\mathfrak{c}''\mathfrak{c}'\mathfrak{c}_0\mathfrak{d}_1\mathfrak{a}_2\mathfrak{b}_3\mathfrak{d}_4;\]
here \(p=3\), \(q=5\). If, on the other hand, we choose \(\mathfrak{p}=\mathfrak{b}\) and the same chain \(\mathfrak{K}\), the two sequences (53), (54) consist of the elements
\[\begin{array}{lllllllll} \mathfrak{d}'''' & \mathfrak{d}'''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{c}''' & \mathfrak{b}'' & \mathfrak{b}' & \mathfrak{b}' & \mathfrak{b}\\ \mathfrak{b} & \mathfrak{b}_1 & \mathfrak{b}_1 & \mathfrak{b}_2 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{c}_3 & \mathfrak{d}_4 & \mathfrak{d}_4,\end{array}\]
and the chain \(\mathfrak{P}\) becomes
\[\mathfrak{d}''''\mathfrak{c}'''\mathfrak{b}''\mathfrak{b}'\mathfrak{b}\mathfrak{b}_1\mathfrak{b}_2\mathfrak{c}_3\mathfrak{d}_4;\]
here \(p=q=4\).

From the two preceding theorems, XIV and XV, the \emph{chain law} now follows readily, that is, the theorem:

XVI. In every module group \(\mathfrak{M}\), any two equivalent chains have the same length.

\Sp{Proof}. To use the method of complete induction, we state the theorem to be proved as follows: If a chain \(\mathfrak{K}\) of the module group \(\mathfrak{M}\) has length \(m\), then any chain \(\mathfrak{H}\) equivalent to \(\mathfrak{K}\) has the same length \(m\). The truth of this theorem for the case \(m=1\) follows because a chain \(\mathfrak{K}\) of length 1 is equivalent only to itself. For if \(\mathfrak{K}\) consists of the two elements \(\mathfrak{a}\), \(\mathfrak{b}\), then \(\mathfrak{a}\) is an immediate divisor of \(\mathfrak{b}\); and since every element \(\mathfrak{h}\) of a chain \(\mathfrak{H}\) is a multiple of its beginning and at the same time a divisor of its end, if \(\mathfrak{H}\) is equivalent to \(\mathfrak{K}\) we must have \(\mathfrak{a}<\mathfrak{h}<\mathfrak{b}\), so that \(\mathfrak{h}=\mathfrak{a}\) or \(\mathfrak{h}=\mathfrak{b}\), from which the identity of \(\mathfrak{H}\) and \(\mathfrak{K}\) follows. In keeping with the method of induction, we now make the \emph{hypothesis} that, if \(n\) denotes a definite natural number, our theorem has already been proved for every chain \(\mathfrak{K}\) whose length is \(m=n\), and we have to show that it must then \NFolio{M00}{398}hold for every chain \(\mathfrak{K}\) whose length is \(m=n+1\) as well. So let \(\mathfrak{K}\) be a chain of length \(n+1\) consisting of the terms
\[\mathfrak{a}\mathfrak{k}_1\mathfrak{k}_2\cdots\mathfrak{k}_{n-1}\mathfrak{k}_n\mathfrak{b},\]
and let any chain \(\mathfrak{H}\) equivalent to \(\mathfrak{K}\) consist of the \(e+2\) terms
\[\mathfrak{a}\mathfrak{h}_1\mathfrak{h}_2\cdots\mathfrak{h}_{e-1}\mathfrak{h}_e\mathfrak{b};\]
we are to prove that \(e=n\). If we drop the common beginning \(\mathfrak{a}\) from the two chains \(\mathfrak{K}\), \(\mathfrak{H}\), what is left of \(\mathfrak{K}\) is a subchain \(\mathfrak{K}_1\) of length \(n\) whose beginning and end are the elements \(\mathfrak{k}_1\), \(\mathfrak{b}\), respectively, and likewise \(\mathfrak{H}\) gives a subchain \(\mathfrak{H}_1\) of length \(e\) whose beginning and end are the elements \(\mathfrak{h}_1\), \(\mathfrak{b}\), respectively. Now if \(\mathfrak{k}_1=\mathfrak{h}_1\), these two chains \(\mathfrak{K}_1\), \(\mathfrak{H}_1\) are equivalent, and since the length of the former is \(=n\), by our hypothesis \(\mathfrak{H}_1\) must also have the same length, so that indeed \(e=n\). If, on the other hand, the two elements \(\mathfrak{k}_1\), \(\mathfrak{h}_1\) are \emph{distinct}, we infer from Theorem XIV that as immediate multiples of the same element \(\mathfrak{a}\) they are also \emph{immediate} divisors of the same element \(\mathfrak{k}_1-\mathfrak{h}_1\), which we will call \(\mathfrak{p}\). Since \(\mathfrak{k}_1\) and \(\mathfrak{h}_1\) are also divisors of the same element \(\mathfrak{b}\), \(\mathfrak{p}\) obviously satisfies the conditions \(\mathfrak{k}_1<\mathfrak{p}<\mathfrak{b}\), and consequently by Theorem XV there is a chain \(\mathfrak{P}\) equivalent to \(\mathfrak{K}_1\) in which \(\mathfrak{p}\) occurs as a term, and which by our hypothesis must have the same length \(n\) as \(\mathfrak{K}_1\) (this last point would also follow from the \emph{addition} to XV, but we do not need to use it in this proof). Further, since \(\mathfrak{k}_1\), as already noted, is an immediate divisor of \(\mathfrak{p}\), the term \(\mathfrak{p}\) in this chain \(\mathfrak{P}\) must immediately follow \(\mathfrak{k}_1\); so the chain \(\mathfrak{P}\) has the form
\[\mathfrak{k}_1\mathfrak{p}\cdots\mathfrak{b}.\]
Now, as noted above, \(\mathfrak{h}_1\) is also an immediate divisor of \(\mathfrak{p}\); so if we replace the beginning \(\mathfrak{k}_1\) of the chain \(\mathfrak{P}\) by \(\mathfrak{h}_1\), we get another \emph{chain}
\[\mathfrak{h}_1\mathfrak{p}\cdots\mathfrak{b},\]
which has the same length \(n\) as \(\mathfrak{P}\) and is equivalent to the chain \(\mathfrak{H}_1\). By our hypothesis, the length \(e\) of this chain \(\mathfrak{H}_1\) must therefore also be \(=n\), which was to be proved.

\Head{\SecMark{M00-s7}{§ 7. Levels in Finite Module Groups}§ 7.}
\Head{Levels in Finite Module Groups.}
Now that Theorems X and XVI have established the relation between the modular law and the chain law, we add a few remarks on \emph{finite module groups}, whose proofs the \NFolio{M00}{399}reader will easily find. Among the elements \(\mathfrak{m}\) of such a group \(\mathfrak{M}\) there is obviously one and only one element \(\mathfrak{p}\) that is a divisor of every \(\mathfrak{m}\), and likewise there is one and only one element \(\mathfrak{q}\) that is a multiple of every \(\mathfrak{m}\). If \(\mathfrak{m}\) differs from \(\mathfrak{q}\), there is at least one immediate multiple of \(\mathfrak{m}\) in \(\mathfrak{M}\), and if \(\mathfrak{m}\) differs from \(\mathfrak{p}\), there is at least one immediate divisor of \(\mathfrak{m}\) in \(\mathfrak{M}\). Further, if \(\mathfrak{a}\) is a proper divisor of \(\mathfrak{b}\), there is always at least one chain whose beginning is \(\mathfrak{a}\) and whose end is \(\mathfrak{b}\). We can now arrange all the elements of the group \(\mathfrak{M}\) in a series of separate, successive \emph{levels} \(S\); the bottom or lowest level is to consist of the single element \(\mathfrak{p}\), and we will denote this level by \(S_p\), where \(p\) is an arbitrarily chosen rational integer. Further, if \(\mathfrak{m}\) differs from \(\mathfrak{p}\) and so is a proper multiple of \(\mathfrak{p}\), and if \(h\) denotes the common length of all the chains whose beginning is \(\mathfrak{p}\) and whose end is \(\mathfrak{m}\), we call the sum \(m=p+h\) the \emph{level number} of \(\mathfrak{m}\) and place \(\mathfrak{m}\) in the level \(S_m\); likewise, we call \(p\) the level number of the element \(\mathfrak{p}\). If \(k\) is the length of all the chains leading from \(\mathfrak{p}\) to \(\mathfrak{q}\) and \(q=p+k\), then the top or highest level \(S_q\) obviously consists of the single element \(\mathfrak{q}\), and \(k+1\) is the number of distinct levels. If \(\mathfrak{m}\) is an element of the level \(S_m\) and \(m<q\), all immediate multiples of \(\mathfrak{m}\) are in the level \(S_{m+1}\), and if \(m>p\), all immediate divisors of \(\mathfrak{m}\) are in the level \(S_{m-1}\). If in general we denote the level number \(m\) of the element \(\mathfrak{m}\) by \(s(\mathfrak{m})\), then for any two elements \(\mathfrak{a}\), \(\mathfrak{b}\) we have the theorem
\[s(\mathfrak{a})+s(\mathfrak{b})=s(\mathfrak{a}+\mathfrak{b})+s(\mathfrak{a}-\mathfrak{b}), \tag{55}\]
which we will now prove. If one of the two elements, say \(\mathfrak{a}\), is a divisor of the other, \(\mathfrak{b}\), the theorem is self-evident, since then \(\mathfrak{a}+\mathfrak{b}=\mathfrak{a}\) and \(\mathfrak{a}-\mathfrak{b}=\mathfrak{b}\). But if neither of the two elements is divisible by the other, so that \(\mathfrak{a}+\mathfrak{b}\) is a proper divisor of \(\mathfrak{b}\), there is at least one chain \(\mathfrak{N}\) leading from \(\mathfrak{a}+\mathfrak{b}\) to \(\mathfrak{b}\); and if \(n\) denotes its length, then obviously \(s(\mathfrak{b})=s(\mathfrak{a}+\mathfrak{b})+n\). Now since every element \(\mathfrak{b}'\) of this chain satisfies the conditions \(\mathfrak{a}+\mathfrak{b}<\mathfrak{b}'<\mathfrak{b}\), we always have \(\mathfrak{a}+\mathfrak{b}'=\mathfrak{a}+\mathfrak{b}\). Thus if \(\mathfrak{d}\) and \(\mathfrak{m}\) are any two successive terms of this chain, we also have \(\mathfrak{a}+\mathfrak{d}=\mathfrak{a}+\mathfrak{m}\), from which it follows by Theorem XIII that \(\mathfrak{a}-\mathfrak{d}\) is an immediate divisor of \(\mathfrak{a}-\mathfrak{m}\); consequently the \(n+1\) elements \(\mathfrak{a}_1=\mathfrak{a}-\mathfrak{b}'\) form a chain whose beginning is \(\mathfrak{a}-(\mathfrak{a}+\mathfrak{b})=\mathfrak{a}\) and whose end is \(\mathfrak{a}-\mathfrak{b}\). It follows obviously that \(s(\mathfrak{a}-\mathfrak{b})=s(\mathfrak{a})+n\), and combining this with the result above, \(s(\mathfrak{b})=s(\mathfrak{a}+\mathfrak{b})+n\), gives the theorem (55) that we set out to prove, whose connection with Theorem XI is clear.

\NFolio{M00}{400}All this is borne out by the example we considered earlier, the group \(\mathfrak{D}\) consisting of 28 distinct modules; here \(\mathfrak{p}=\mathfrak{d}''''\), \(\mathfrak{q}=\mathfrak{d}_4\), \(k=8\), and since we chose the number \(p=-4\) in (41), we have \(q=+4\). But we must not suppose that the \emph{symmetry} that appears here in the structure of each pair of levels \(S_{\pm m}\) equally far from the beginning and the end, respectively, is a general property of all module groups \(\mathfrak{M}\). For example, the five elements \(\mathfrak{d}_1\), \(\mathfrak{b}_2\), \(\mathfrak{c}_2\), \(\mathfrak{a}_3\), \(\mathfrak{d}_4\) contained in this group form a module group in their own right, with four levels \(S'\) made up as follows:
\[\begin{array}{lll} S_1' & \text{of} & \mathfrak{d}_1,\\ S_2' & \text{„} & \mathfrak{b}_2, \mathfrak{c}_2,\\ S_3' & \text{„} & \mathfrak{a}_3,\\ S_4' & \text{„} & \mathfrak{d}_4;\end{array}\]
the first four elements on their own form a symmetric module group with the three levels \(S_1'\), \(S_2'\), \(S_3'\), but adding the fifth element \(\mathfrak{d}_4\) disturbs this symmetry.

\Head{\SecMark{M00-s8}{§ 8. Relation Between the Modular Law and the Symbol (m, n)}§ 8.}
\Head{Relation Between the Modular Law and the Symbol \((\mathfrak{m}, \mathfrak{n})\).}
We will now consider the connection between the modular law VIII and the symbol laws (27), (28), (32). In \Go{en-M00-s3}{§ 3} we already supplemented the latter with the remark that, by the meaning of the symbol \((\mathfrak{m}, \mathfrak{n})\) in the theory of modules, the divisibility \(\mathfrak{m}>\mathfrak{d}\) always implies \((\mathfrak{m}, \mathfrak{d})=1\); we now add that, by the same meaning, conversely, \((\mathfrak{m}, \mathfrak{d})=1\) always implies the divisibility \(\mathfrak{m}>\mathfrak{d}\), so that the two statements
\[(\mathfrak{m}, \mathfrak{d})=1\text{ and }\mathfrak{m}>\mathfrak{d}\tag{56}\]
are completely \emph{equivalent} (D. \Go{en-V94-s171}{§ 171}, p. 510).

Now suppose that in some dual group \(\mathfrak{H}\) there corresponds to any two elements \(\mathfrak{m}\), \(\mathfrak{n}\) a numerical value, different from zero, denoted by \((\mathfrak{m}, \mathfrak{n})\), and that this symbol obeys the laws (27), (28), (32), and (56). We will prove \emph{that in this dual group \(\mathfrak{H}\) the modular law} VIII \emph{also holds.} Indeed, choose three elements \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) from \(\mathfrak{H}\) satisfying the condition \(\mathfrak{b}<\mathfrak{c}\). As the proof of Theorem IX in \Go{en-M00-s6}{§ 6} shows, they generate a dual group \(\mathfrak{H}'\) consisting of at most nine elements; and if we combine the identities (42), (43) there with the symbol laws (27), (28), we find \NFolio{M00}{401}\[\begin{aligned} (\mathfrak{b}''', \mathfrak{b}_1)&=(\mathfrak{a}+\mathfrak{b}_1, \mathfrak{b}_1)=(\mathfrak{a}, \mathfrak{b}_1)=(\mathfrak{a}, \mathfrak{a}-\mathfrak{b}_1)=(\mathfrak{a}, \mathfrak{c}_3),\\ (\mathfrak{b}''', \mathfrak{c}')&=(\mathfrak{a}+\mathfrak{c}', \mathfrak{c}')=(\mathfrak{a}, \mathfrak{c}')=(\mathfrak{a}, \mathfrak{a}-\mathfrak{c}')=(\mathfrak{a}, \mathfrak{c}_3),\end{aligned}\]
and hence
\[(\mathfrak{b}''', \mathfrak{b}_1)=(\mathfrak{b}''', \mathfrak{c}').\]
Since by (45) we also have \(\mathfrak{b}'''<\mathfrak{b}_1<\mathfrak{c}'\), it follows from the symbol law (32) that
\[(\mathfrak{b}''', \mathfrak{c}')=(\mathfrak{b}''', \mathfrak{b}_1)(\mathfrak{b}_1, \mathfrak{c}'),\]
and thus also
\[(\mathfrak{b}''', \mathfrak{b}_1)(\mathfrak{b}_1, \mathfrak{c}')=(\mathfrak{b}''', \mathfrak{b}_1).\]
And since by our assumption the number \((\mathfrak{b}''', \mathfrak{b}_1)\) is different from zero, we get \((\mathfrak{b}_1, \mathfrak{c}')=1\), which by (56) is equivalent to \(\mathfrak{b}_1>\mathfrak{c}'\); finally, since we also have \(\mathfrak{b}_1<\mathfrak{c}'\), it follows that \(\mathfrak{b}_1=\mathfrak{c}'\), so in the dual group \(\mathfrak{H}\) the identity
\[\mathfrak{b}-(\mathfrak{a}+\mathfrak{c})=\mathfrak{c}+(\mathfrak{a}-\mathfrak{b})\]
is a necessary consequence of the assumption \(\mathfrak{b}<\mathfrak{c}\). But this is nothing other than the modular law VIII, which must therefore hold in every dual group \(\mathfrak{H}\) for which the above assumptions hold.~---

Now that we have recognized this connection, it is natural to consider a particularly important class of dual groups \(\mathfrak{H}\) in which the symbol laws just mentioned are satisfied at least in part. I mean the dual groups \(\mathfrak{H}\) whose elements are all the partial groups of an ordinary finite \emph{Galois group} \(\mathfrak{g}\). As is well known, the elements \(\alpha\), \(\beta\), \(\gamma\), \(\cdots\) of such a group \(\mathfrak{g}\) reproduce themselves under an operation that is usually written like multiplication and obeys the associative law \((\alpha\beta)\gamma=\alpha(\beta\gamma)\); in addition, it is assumed that \(\alpha\gamma=\beta\gamma\) and \(\gamma\alpha=\gamma\beta\) each always imply \(\alpha=\beta\). If \(\mathfrak{a}\) and \(\mathfrak{b}\) are any complexes of elements in \(\mathfrak{g}\), and we denote by \(\mathfrak{a}\mathfrak{b}\), in general, the complex of all elements of the form \(\alpha\beta\), with \(\alpha\) and \(\beta\) running through all the elements in \(\mathfrak{a}\) and \(\mathfrak{b}\), respectively, then \(\mathfrak{a}\) is a \emph{group}, a \emph{divisor} of \(\mathfrak{g}\), if and only if \(\mathfrak{a}\mathfrak{a}=\mathfrak{a}\). If \(\mathfrak{a}\) and \(\mathfrak{b}\) are two such partial groups of \(\mathfrak{g}\), their greatest common divisor or intersection (that is, the collection of all their common elements) is again a \emph{group}, which we will denote here by \(\mathfrak{a}+\mathfrak{b}\) to keep to our terminology so far; for the same reason, the sign \(\mathfrak{a}-\mathfrak{b}\) is to denote the \emph{group} generated by repeated multiplication from all the elements of \(\mathfrak{a}\) and \(\mathfrak{b}\)\Fn{Thus \(\mathfrak{a}-\mathfrak{b}=\mathfrak{a}\mathfrak{b}\mathfrak{a}\mathfrak{b}\mathfrak{a}\cdots=\mathfrak{b}\mathfrak{a}\mathfrak{b}\mathfrak{a}\cdots\) if these products are carried far enough.} and called the least common multiple of \(\mathfrak{a}\) and \(\mathfrak{b}\); it is the intersection of all those partial groups of \(\mathfrak{g}\) that (like \(\mathfrak{g}\) \NFolio{M00}{402}itself, for example) are common \emph{multiples} of \(\mathfrak{a}\) and \(\mathfrak{b}\), that is, that have both \(\mathfrak{a}\) and \(\mathfrak{b}\) as divisors. Obviously these two operations \(\pm\) satisfy the basic laws (1), (2), (3), so the collection \(\mathfrak{H}\) of all the groups \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\cdots\) contained in \(\mathfrak{g}\) as divisors is a \emph{dual group} in the sense of \Go{en-M00-s1}{§ 1}, to which we will also carry over the meaning of the divisibility signs \(<\) and \(>\).

To this we now add the following. If the group \(\mathfrak{a}\) is a divisor of \(\mathfrak{g}\), and \(\beta\), \(\gamma\) are any two elements of \(\mathfrak{g}\), the two complexes \(\mathfrak{a}\beta\), \(\mathfrak{a}\gamma\) are either completely identical or have not a single element in common. If \(\mathfrak{b}\) is also a partial group of \(\mathfrak{g}\), we will denote by the \emph{group symbol} \((\mathfrak{a}, \mathfrak{b})\) the number of distinct complexes \(\mathfrak{a}\beta\) corresponding to all the elements \(\beta\) of the group \(\mathfrak{b}\) and obviously making up the complex \(\mathfrak{a}\mathfrak{b}\)\Fn{Cf. \Go{en-C00-s9}{§ 9} of my paper: Ueber die Anzahl der Idealclassen in reinen cubischen Zahlkörpern (Crelle's Journal, vol. 121, p. 77).}. It is now easy to see that the \emph{three} laws (27), (32), and (56) hold for this group symbol, which is always a natural number and hence different from zero, whereas the same cannot be said in general of the \emph{fourth} symbol law (28). For obviously all the elements of the complex \(\mathfrak{a}\mathfrak{b}\) are contained in the group \(\mathfrak{a}-\mathfrak{b}\), but in general the latter will contain \emph{other} elements as well, and since the complex \(\mathfrak{a}\mathfrak{b}\) already consists of \((\mathfrak{a}, \mathfrak{b})\) distinct complexes \(\mathfrak{a}\beta\), in general \((\mathfrak{a}, \mathfrak{a}-\mathfrak{b})\) will be \emph{greater than} \((\mathfrak{a}, \mathfrak{b})\). Thus \((\mathfrak{a}, \mathfrak{b})=(\mathfrak{a}, \mathfrak{a}-\mathfrak{b})\) holds if and only if the complex \(\mathfrak{a}\mathfrak{b}\) is a \emph{group}, so is \(=\mathfrak{a}-\mathfrak{b}\), and what characterizes this case is the identity \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\). Thus if every two divisors \(\mathfrak{a}\), \(\mathfrak{b}\) of the group \(\mathfrak{g}\) are \emph{permutable} in this sense, all four symbol laws (27), (28), (32), (56) hold in the dual group \(\mathfrak{H}\), and it follows by the preceding argument that the modular law VIII, and hence also the chain law, holds in \(\mathfrak{H}\).\Fn{But the example of the group \(\mathfrak{g}\) consisting of the six permutations of three things already shows that the converse of this theorem does not hold.}

This is easily confirmed as follows. Since under our present assumption we always have \(\mathfrak{a}-\mathfrak{b}=\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\), the law VIII to be proved from the assumption \(\mathfrak{d}<\mathfrak{m}\) takes the form \((\mathfrak{p}+\mathfrak{m})\mathfrak{d}=\mathfrak{p}\mathfrak{d}+\mathfrak{m}\). Now every element of the intersection \(\mathfrak{p}\mathfrak{d}+\mathfrak{m}\) can be written in the two forms \(\pi\delta=\mu\), where \(\pi\), \(\delta\), \(\mu\) are elements of the groups \(\mathfrak{p}\), \(\mathfrak{d}\), \(\mathfrak{m}\), respectively; and since \(\mathfrak{d}\) is by assumption a divisor of \(\mathfrak{m}\), so that \(\delta\) is also an element of \(\mathfrak{m}\), the same is true, as we know, of \(\pi\). Thus \(\pi\) is contained in the intersection \(\mathfrak{p}+\mathfrak{m}\), so \(\mu\) is contained in the group \((\mathfrak{p}+\mathfrak{m})\mathfrak{d}\); consequently the group \(\mathfrak{p}\mathfrak{d}+\mathfrak{m}\) is a divisor of the group \((\mathfrak{p}+\mathfrak{m})\mathfrak{d}\), and \NFolio{M00}{403}since by Theorem VII, conversely, \((\mathfrak{p}+\mathfrak{m})\mathfrak{d}\) is certainly a divisor of \(\mathfrak{p}\mathfrak{d}+\mathfrak{m}\), the two groups are identical, which was to be proved. Obviously this proof agrees completely, mutatis mutandis\Qm{26}\Qt{26}{“with the necessary changes”}, with the proof of the corresponding theorem in the theory of modules (D. \Go{en-V94-s169}{§ 169}, pp. 498--499).

The groups \(\mathfrak{g}\) all of whose divisors \(\mathfrak{a}\), \(\mathfrak{b}\) have this property \(\mathfrak{a}\mathfrak{b}=\mathfrak{b}\mathfrak{a}\) clearly include all Abelian groups and those I have called Hamiltonian groups\Fn{Mathematische Annalen, vol. 48, p. 548.}, but there are infinitely many others as well, of which I will give only the two simplest examples here. If we use the familiar notation for cyclic permutations of arbitrary distinct things \(0\), \(1\), \(2\), \(3\cdots\), the first group \(\mathfrak{g}\), of order 16, is generated by the elements of order eight and two
\[\alpha=(01234567), \quad \beta=(04)(26),\]
which satisfy the condition \(\beta\alpha=\alpha^5\beta\). Likewise, the second group \(\mathfrak{g}\), of order 27, is generated by the elements of order nine and three
\[\alpha=(012345678), \quad \beta=(174)(258),\]
which satisfy the condition \(\beta\alpha=\alpha^4\beta\). I will treat the general theory of all these groups with permutable divisors in a separate paper.

\Sp{Braunschweig}, January 8, 1900.

\UnitStart{C00}{1}{1900b. Pure Cubic Number Fields}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 121 (1900), pp.~40–123}
\NFolio{C00}{40}\ChapTitle{On the Number of Ideal Classes in Pure Cubic Number Fields.}
\Center{By R. Dedekind in Braunschweig.}
This paper grew out of a revision, during the winter of 1897/98, of a draft dating from 1871 or 1872; in February 1873, when I discussed the cubic law of reciprocity in my review\Fn{Schlömilch's Zeitschrift für Mathematik und Physik, vol. 18; 1873. Literaturzeitung, pp. 22, 43.} of P. Bachmann's Vorlesungen über die Kreistheilung, I briefly indicated its main result in the following words: “Let \(k\) be a rational integer whose cube root is irrational. Then the equation \(x^3=k\) gives rise to a pure cubic field whose fundamental number has the form \(D=-3g^2\), where \(g\) is an integer easily derived from \(k\). If we now ask for all prime numbers \(p\) of the form \(3n+1\) that do not divide \(k\) and modulo which the given number \(k\) is a cubic residue, the law of reciprocity leads us to the following interesting result, which in substance was already known to Gauss (and can be extended to arbitrary cubic fields): All the inequivalent primitive positive quadratic forms \(ax^2+bxy+cy^2\) with \(b^2-4ac=D\) fall into three parts with equally many members, the first of which forms a group whose forms represent all and only those primes \(p\) modulo which \(k\) is a cubic residue. This result reduces the problem of finding the number of ideal classes of the cubic field to a familiar part of the theory of theta functions.” For comparison, let me point out that the signs \(k\), \(x\), \(g\) used here are replaced in the paper that follows by \(\partial\), \(\Theta\), \(k\), respectively; the theorem on how the group of quadratic forms of discriminant \(D\) divides into thirds in a way characteristic of the cubic field is in \Go{en-C00-s11}{§ 11}. The \NFolio{C00}{41}words in parentheses, which refer to extending this theorem to all cubic fields, I sent on immediately after the manuscript of the review, since I thought at the time that I had the proof. But in the great Leipzig typesetters’ strike they were not inserted at the place indicated, and they did not appear in print until the next issue of the Literaturzeitung (p. 43). At the time I was so burdened with official duties that for several years I was kept from all scientific work, and only later did I realize that the means at my disposal were not enough to prove the theorem in full generality. Since then I have returned to this investigation only briefly and without the success I had hoped for; but even today I do not doubt the truth of the theorem, which I have found confirmed in every example, and I also think that for fields of negative fundamental number the now more developed theory of complex multiplication of elliptic functions will probably suffice for the proof. Perhaps, if this succeeds, it will also open a way to solve the great puzzle of which algebraic number fields correspond to the classes of binary quadratic forms (or modules) of positive discriminant. I intend to report on my attempts so far on these questions in a paper on the invariants of arbitrary cubic fields. The present paper, which deals exclusively with pure cubic fields, pursues only the aim indicated in the review of 1873 mentioned above, and ends where the investigation leads into the theory of complex multiplication. Finally, I should mention that, as far as I know, the theory of pure cubic fields has so far been treated only by A. Markov; his paper\Fn{Mémoires de l'Académie impériale des sciences de St.-Pétersbourg, VII\(^{\text{th}}\) series, vol. 38.} “Sur les nombres entiers dépendants d'une racine cubique d'un nombre entier ordinaire”\Qm{27}\Qt{27}{“On the Integers Depending on a Cube Root of an Ordinary Integer.”} is confined in substance to finding the ideals in the field (a question I deal with in \Go{en-C00-s1}{§§ 1}--5), taking Zolotarev's point of view as its basis; it also gives at the end a very valuable table of units (cf. \Go{en-C00-s13}{§ 13} below).

\NFolio{C00}{42}\Head{\SecMark{C00-s1}{§ 1. Pure Cubic Number Fields}§ 1.}
\Head{Pure Cubic Number Fields.}
If the rational number \(\partial\) is not the third power of a rational number, then the three cube roots \(\Theta=\sqrt[3]{\partial}\) are irrational, and none of them can be a root of a quadratic equation \(\Theta^2+m\Theta+n=0\) with rational coefficients \(m\), \(n\); for if we multiply by \(\Theta\), this would give \((n-m^2)\Theta+(\partial-mn)=0\), and hence, since \(\Theta\) is irrational, \(n=m^2\) and \(\partial=mn=m^3\), which contradicts our assumption about \(\partial\). Thus each of the three roots \(\Theta\) is an algebraic number of the third degree (cf. \Go{en-V94-s167}{§ 167}, p. 492 of the fourth edition of Dirichlet's Zahlentheorie, which I will cite as D.). In what follows, we denote by \(\Theta\) the \emph{real} cube root of \(\partial\), and by \(\Theta'\), \(\Theta''\) the two \emph{imaginary} roots
\[\Theta'=\Theta\varrho, \quad \Theta''=\Theta\varrho^2,\]
where \(\varrho\) is an imaginary third root of unity, so that
\[\varrho^2+\varrho+1=0.\]

By adjoining the number \(\Theta\) to the field \(R\) of the rational numbers, we get the \emph{pure cubic number field} \(K=R(\Theta)\) of degree \((K,R)=3\); it consists of all numbers of the form
\[\varkappa=x_1\Theta^2+x_2\Theta+x_3,\]
where \(x_1\), \(x_2\), \(x_3\) denote arbitrary numbers in \(R\), and each number \(\varkappa\) can be represented in this form in only one way, since the three powers \(\Theta^2\), \(\Theta\), \(1\) form an irreducible basis of \(K\) (D. \Go{en-V94-s164}{§ 164}, p. 472). The two fields \(R\) and \(K\) are the only divisors of \(K\); for if the field \(L\) is contained in \(K\), it follows (by D. \Go{en-V94-s164}{§ 164}, p. 473) that \((K,\penalty300 L)(L,\penalty300 R)=(K,\penalty300 R)=3\), so either \((K,L)=3\), \((L,R)=1\), \(L=R\) or \((K,L)=1\), \((L,R)=3\), \(L=K\). Now take any number \(\varkappa\) of the above form contained in \(K\). The field \(R(\varkappa)\) it generates is in any case a divisor of \(K\), and the case \(R(\varkappa)=R\) occurs if and only if \(\varkappa\) is rational, that is, if \(x_1=x_2=0\); hence every irrational number \(\varkappa\) of the field \(K\) always generates the same field \(R(\varkappa)=K\) and is therefore an algebraic number of the third degree.

These conclusions obviously do not depend on the assumption that \(\Theta\) is real, and therefore hold just as well for the two pure cubic fields \(K'=R(\Theta')\) and \(K''=R(\Theta'')\). If, for example, \(\varkappa'\) denotes an irrational number of the field \(K'\), then \(R(\varkappa')=K'\), and consequently \(\varkappa'\) cannot be real, \NFolio{C00}{43}for otherwise \(K'\) would consist entirely of real numbers, and yet \(K'\) contains the imaginary number \(\Theta'=\Theta\varrho\). Thus the fields \(K'\), \(K''\) contain only imaginary numbers apart from the rational ones, whereas \(K\) consists only of real numbers. But the two fields \(K'\), \(K''\) differ not only from \(K\) but also from each other; for if \(K'=K''\), then the number \(\Theta''=\Theta'\varrho\), and hence also the number \(\varrho=\Theta'':\Theta'\), would have to be contained in \(K'\). By what we have just seen, this cannot be, since \(\varrho\) is an algebraic number of the second degree.

The field \(K\) has three permutations (D. \Go{en-V94-s165}{§ 165}) under which it passes into the three conjugate fields \(K\), \(K'\), \(K''\); each number \(\varkappa\) in \(K\) of the form given above
\[\varkappa=x_1\Theta^2+x_2\Theta+x_3\]
goes into itself under the first, the identical permutation, and into the conjugate numbers \(\varkappa'=x_1\Theta'^2+x_2\Theta'+x_3\) and \(\varkappa''=x_1\Theta''^2+x_2\Theta''+x_3\) under the second and third; if \(\varkappa'=u+vi\), where \(u\), \(v\) are real numbers and \(i=\sqrt{-1}\), then \(\varkappa''=u-vi\).

\Head{\SecMark{C00-s2}{§ 2. Invariants of the Field K}§ 2.}
\Head{Invariants of the Field \(K\).}
Obviously every rational number \(\partial\) different from zero can be represented in one and only one way in the form
\[\partial=ab^2c^3,\]
where \(c\) is rational and \(a\), \(b\) are natural numbers whose product \(ab\) is divisible by no square of a prime; since in our case \(\partial\) is not the third power of a rational number, we also have
\[ab>1.\]
If we now put \(\Theta=c\alpha\), we get the positive number \(\alpha=\sqrt[3]{ab^2}\), and since \(\alpha\) is irrational and is contained in \(K\), we also have \(K=R(\alpha)\); further, since \(\alpha^2=\sqrt[3]{a^2b^4}=b\sqrt[3]{a^2b}\), if we set \(\sqrt[3]{a^2b}=\beta\) we get
\[\begin{gathered}\alpha^2=b\beta, \quad \beta^2=a\alpha, \quad \alpha\beta=ab;\\ \alpha^3=ab^2, \quad \beta^3=a^2b,\end{gathered}\]
and the general form of all numbers \(\varkappa\) contained in \(K\) is
\[\varkappa=z+x\alpha+y\beta,\]
where \(z\), \(x\), \(y\) denote arbitrary numbers in \(R\).

\NFolio{C00}{44}The numbers \(\alpha'\), \(\alpha''\) conjugate to \(\alpha\), and \(\beta'\), \(\beta''\) conjugate to \(\beta\), are found from
\[c\alpha=\Theta, \quad c\alpha'=\Theta'=\Theta\varrho=c\alpha\varrho, \quad c\alpha''=\Theta''=\Theta\varrho^2=c\alpha\varrho^2\]
and from
\[ab=\alpha\beta=\alpha'\beta'=\alpha''\beta'',\]
namely
\[\alpha'=\alpha\varrho, \quad \alpha''=\alpha\varrho^2, \quad \beta'=\beta\varrho^2, \quad \beta''=\beta\varrho,\]
and from this it follows in general that
\[\varkappa'=z+x\alpha\varrho+y\beta\varrho^2, \quad \varkappa''=z+x\alpha\varrho^2+y\beta\varrho\]
or
\[\varkappa'=(x\alpha-z)\varrho+(y\beta-z)\varrho^2, \quad \varkappa''=(x\alpha-z)\varrho^2+(y\beta-z)\varrho.\]
Thus for the supplement and the norm of the number \(\varkappa\) we get (by D. \Go{en-V94-s176}{§ 176}, p. 542 and \Go{en-V94-s167}{§ 167}, p. 486) the representations
\[\begin{aligned}\varkappa'\varkappa''&=(x\alpha-z)^2-(x\alpha-z)(y\beta-z)+(y\beta-z)^2\\ &=(z^2-abxy)+(ay^2-zx)\alpha+(bx^2-zy)\beta\end{aligned}\]
and
\[N(\varkappa)=\varkappa\varkappa'\varkappa''=z^3-3abzxy+ab^2x^3+a^2by^3.\]

We now set ourselves the task of finding all those numbers \(\varkappa\) in \(K\) whose third power is \emph{rational}. Suppose \(\varkappa^3=e\), where \(e\) denotes a rational number. Then \(\varkappa'^3=e\) as well, so we must have
\[\varkappa'=\varkappa \text{ or } \varkappa'=\varkappa\varrho \text{ or } \varkappa'=\varkappa\varrho^2;\]
but since in general
\[\begin{aligned}\varkappa'-\varkappa&=(1-\varrho^2)(x\alpha\varrho-y\beta),\\ \varkappa'-\varkappa\varrho&=(1-\varrho)(z-y\beta\varrho),\\ \varkappa'-\varkappa\varrho^2&=(\varrho^2-\varrho)(z\varrho-x\alpha)\end{aligned}\]
and since, in addition, the number \(\varrho\) is not contained in \(K\), we must have, in the first, second, and third cases, respectively,
\[\begin{array}{lll}x=y=0, & \varkappa=z, & e=z^3,\\ z=y=0, & \varkappa=x\alpha, & e=ab^2x^3,\\ z=x=0, & \varkappa=y\beta, & e=a^2by^3.\end{array}\]
In the first case \(\varkappa\) is rational, so \(R(\varkappa)=R\), and the same holds in the second and third cases if \(x\) or \(y=0\), respectively; in all these cases \(e\) is the third power of a rational number. Thus if the number \(\varkappa\) \NFolio{C00}{45}(like \(\Theta\)) is to be the cube root of a rational number \(e\) that (like \(\partial\)) is not the third power of a rational number, this happens only in the second or third case, when \(x\) or \(y\), respectively, is chosen different from zero, and at the same time \(R(\varkappa)=K\). If we go on to compare the forms \(e=ab^2x^3\), \(e=ba^2y^3\) of the number \(e\) with the form \(\partial=ab^2c^3\), we see that all these irrational numbers \(\varkappa\) of the field \(K\) whose third power \(e\) is rational lead to the \emph{same pair} \(a\), \(b\) or \(b\), \(a\). We therefore call these two natural numbers \(a\), \(b\), which determine the pure cubic field \(K\) completely, the \emph{invariants of the field \(K\)}.

Since interchanging \(a\) and \(b\) does not change the field \(K\), we can list all the pure cubic fields \(K\), and each only once, as follows: take all the natural numbers
\[\begin{array}{r|r|r|r|r|r|r|r|r}\text{No.} & ab & a & b & ab^2 & a^2b & k & k'' & h\\ \hline\hline 1 & 2 & 2 & 1 & 2 & 4 & 6 & 1 & 1\\ 2 & 3 & 3 & 1 & 3 & 9 & 9 & 1 & 1\\ 3 & 5 & 5 & 1 & 5 & 25 & 15 & 2 & 1\\ 4 & 6 & 6 & 1 & 6 & 36 & 18 & 3 & 1\\ 5 & 6 & 3 & 2 & 12 & 18 & 18 & 3 & 1\\ 6 & 7 & 7 & 1 & 7 & 49 & 21 & 2 & 3\\ (7) & 10 & 10 & 1 & 10 & 100 & 10 & 2 & 1\\ 8 & 10 & 5 & 2 & 20 & 50 & 30 & 6 & 3\\ 9 & 11 & 11 & 1 & 11 & 121 & 33 & 4 & 2\\ 10 & 13 & 13 & 1 & 13 & 169 & 39 & 4 & 3\\ 11 & 14 & 14 & 1 & 14 & 196 & 42 & 6 & 3\\ (12) & 14 & 7 & 2 & 28 & 98 & 14 & 2 & 3\\ 13 & 15 & 15 & 1 & 15 & 225 & 45 & 6 & 2\\ 14 & 15 & 5 & 3 & 45 & 75 & 45 & 6 & 1\\ (15) & 17 & 17 & 1 & 17 & 289 & 17 & 2 & 1\\ (16) & 19 & 19 & 1 & 19 & 361 & 19 & 2 & 3\\ 17 & 21 & 21 & 1 & 21 & 441 & 63 & 6 & 3\\ 18 & 21 & 7 & 3 & 63 & 147 & 63 & 6 & 6\\ 19 & 22 & 22 & 1 & 22 & 484 & 66 & 12 & 3\\ (20) & 22 & 11 & 2 & 44 & 242 & 22 & 4 & 1\\ 21 & 23 & 23 & 1 & 23 & 529 & 69 & 8 & 1\end{array}\]
\NFolio{C00}{46}that are \(>1\) and divisible by no square of a prime, and factor each in every possible way into two factors \(a\), \(b\), of which \(a\) is the larger; if we then denote by \(\alpha\) and \(\beta\) the positive cube roots of \(ab^2\) and \(a^2b\), then \(R(\alpha)=R(\beta)\) is a real pure cubic field \(K\), to which in each case there correspond two conjugate imaginary pure cubic fields \(K'\), \(K''\). Here is the beginning of such a table (see p. 45) of all pure cubic fields \(K\); the columns \(k\) and \(k''\) in it will be explained later (\Go{en-C00-s3}{§§ 3}, 4, 9), and \(h\) denotes the number of ideal classes of the field.

\Head{\SecMark{C00-s3}{§ 3. The Prime Ideals Dividing 3ab}§ 3.}
\Head{The Prime Ideals Dividing \(3ab\).}
Let \(\mathfrak{o}\) be the principal order of the field \(K\), that is, the collection of all the algebraic \emph{integers} it contains, and let
\[\Delta(\mathfrak{o})=D\]
be the discriminant or fundamental number of \(K\) (D. \Go{en-V94-s175}{§ 175}, p. 538). To determine \(\mathfrak{o}\) and \(D\), we first consider the module
\[\mathfrak{n}=[1,\alpha,\beta],\]
that is, the collection of all the numbers \(\varkappa=z+x\alpha+y\beta\) generated by arbitrary rational \emph{integers} \(z\), \(x\), \(y\). Since the basis numbers \(1\), \(\alpha\), \(\beta\) are (algebraic) integers, so are all these numbers \(\varkappa\), that is, the module \(\mathfrak{n}\) is divisible by the module \(\mathfrak{o}\), which we express in symbols by \(\mathfrak{n}>\mathfrak{o}\) or \((\mathfrak{n},\mathfrak{o})=1\) (D. \Go{en-V94-s171}{§ 171}, p. 510); at the same time
\[\Delta(\mathfrak{n})=D(\mathfrak{o},\mathfrak{n})^2,\]
where \((\mathfrak{o},\mathfrak{n})\) denotes the number of incongruent numbers in \(\mathfrak{o}\) modulo the module \(\mathfrak{n}\) (D. \Go{en-V94-s175}{§ 175}, p. 539). Now by the definition of the discriminant of a module (D. \Go{en-V94-s175}{§ 175}, p. 536), \(\Delta(\mathfrak{n})\) is the square of the determinant
\[\begin{vmatrix}1, & \alpha, & \beta\\ 1, & \alpha', & \beta'\\ 1, & \alpha'', & \beta''\end{vmatrix}=\begin{vmatrix}1, & \alpha, & \beta\\ 1, & \alpha\varrho, & \beta\varrho^2\\ 1, & \alpha\varrho^2, & \beta\varrho\end{vmatrix}=3\alpha\beta(\varrho^2-\varrho),\]
and since \(\alpha\beta=ab\) and \((\varrho^2-\varrho)^2=-3\), we get
\[\Delta(\mathfrak{n})=-3(3ab)^2.\]
Comparing this with the form of \(\Delta(\mathfrak{n})\) above shows that the number \((\mathfrak{o},\mathfrak{n})\) is a divisor of \(3ab\), so that
\[3ab=k(\mathfrak{o},\mathfrak{n}), \quad D=-3k^2,\]
\NFolio{C00}{47}where \(k\) denotes a natural number. This number \(k\), which is very important for all that follows, is easier to determine if we first find all the prime ideals of the field \(K\) that divide \(3ab\), which in any case include all those dividing the fundamental number \(D\); we will therefore now take up this task, which we would have to do in any event.

Let us first consider a prime ideal \(\mathfrak{p}\) dividing \(a\). Then the natural prime number \(p\) divisible by \(\mathfrak{p}\), which is also the smallest natural number contained in \(\mathfrak{p}\) (D. \Go{en-V94-s179}{§ 179}, p. 563), must likewise divide \(a\), and since \(ab\) is not divisible by \(p^2\), we have
\[\alpha^3=ab^2=pq,\]
where \(q\) is not divisible by \(p\) and hence not by \(\mathfrak{p}\) either. Now since \(\mathfrak{p}\) divides \(p\), \(pq\), \(\alpha^3\), and thus also \(\alpha\), \(\mathfrak{p}^3\) must divide \(pq\) and hence also \(p\). But by a general theorem that follows from considering the norms, the number of prime ideals (equal or distinct) with product \(=\mathfrak{o}p\) cannot exceed the degree of the field, and so in our case cannot exceed 3. Thus
\[\mathfrak{o}p=\mathfrak{p}^3, \quad N(\mathfrak{p})=(\mathfrak{o},\mathfrak{p})=p,\]
that is, \(\mathfrak{o}p\) is the third power of a prime ideal \(\mathfrak{p}\) of the first degree (D. \Go{en-V94-s180}{§ 180}, p. 565). Obviously exactly the same holds for all natural prime numbers \(p\) and prime ideals \(\mathfrak{p}\) dividing \(b\).

Another way to reach the preceding result rests on the multiplication and reduction of finite modules (D. \Go{en-V94-s170}{§ 170}, p. 502 and \Go{en-V94-s172}{§ 172}, p. 519). We will indicate it briefly, but since carrying it out in detail presents no difficulty, we will leave that to the reader. Every natural divisor \(m\) of \(ab\) has the form \(m=a_1b_1\), where \(a_1\) is a divisor of \(a\) and \(b_1\) a divisor of \(b\); if we now consider the module
\[\mathfrak{m}=[m,\alpha,\beta],\]
we easily find
\[\mathfrak{m}^2=[m,a_1\alpha,b_1\beta], \quad \mathfrak{m}^3=m\mathfrak{n}.\]
Now since \(\mathfrak{o}\mathfrak{n}=\mathfrak{o}\), because \(\mathfrak{n}\) contains the number 1, we get
\[\mathfrak{o}m=(\mathfrak{o}\mathfrak{m})^3,\]
where \(\mathfrak{o}\mathfrak{m}\) is obviously an ideal. As a special case we get the following representation of the prime ideal denoted above by \(\mathfrak{p}\):
\[\mathfrak{p}=\mathfrak{o}[p,\alpha,\beta].\]

\NFolio{C00}{48}The foregoing obviously settles our task of finding all the prime ideals dividing \(3ab\) if \(ab\) is divisible by 3. In the opposite case, where
\[a^2\equiv b^2\equiv 1\Mod{3},\]
it remains to find the decomposition of \(\mathfrak{o}3\) into prime ideals, and this will lead us to an important division of all pure cubic fields \(K\) into two different kinds. For this purpose we consider the irrational integer
\[\mu=\alpha-a,\]
which, since \(\alpha^3=ab^2\), satisfies the irreducible equation
\[\mu^3+3a\mu^2+3a^2\mu+a(a^2-b^2)=0.\]
Since the coefficient \(3a^2\) of \(\mu\) in the third term is not divisible by 9, \(\mu\) \emph{cannot} be \emph{divisible by} 3 (D. \Go{en-V94-s173}{§ 173}, p. 531), but the first term \(\mu^3\) is divisible by 3, since all the terms that follow it are. From the existence of a number \(\mu\) not divisible by 3 whose third power is divisible by 3, it follows, as is well known, that \(\mathfrak{o}3\) is not a product of distinct prime ideals only, but is divisible by the square of a prime ideal \(\mathfrak{p}\); thus if we put
\[\mathfrak{o}3=\mathfrak{p}^2\mathfrak{p}_1,\]
the norms show at once that \(\mathfrak{p}\) and \(\mathfrak{p}_1\) are prime ideals of the first degree. For if we set \(N(\mathfrak{p})=3^m\), \(N(\mathfrak{p}_1)=3^n\), where \(m\geqq 1\), \(n\geqq 0\), it follows that \(N(\mathfrak{o}3)=3^3=3^{2m+n}\) and hence \(3=2m+n\), so \(m=n=1\); thus
\[N(\mathfrak{p})=N(\mathfrak{p}_1)=3,\]
and consequently \(\mathfrak{p}_1\) is also a prime ideal. But now the question arises whether \(\mathfrak{p}_1\) is identical with \(\mathfrak{p}\) or not; this is answered by the following

\textbf{Theorem:} \emph{The prime ideals of the first degree \(\mathfrak{p}\), \(\mathfrak{p}_1\) that occur in the decomposition \(\mathfrak{o}3=\mathfrak{p}^2\mathfrak{p}_1\) are equal or distinct according as \(a^2-b^2\) is indivisible or divisible by \(9\).}

For the proof we use the cubic equation above, which, since \(\mu+a=\alpha\), takes the form
\[\mu^3+3a\alpha\mu+a(a^2-b^2)=0,\]
and we denote by \(r\) the exponent of the highest power of 3 \NFolio{C00}{49}dividing \((a^2-b^2)\). This exponent is in any case \(\geqq 1\), while \(a\) and \(\alpha\) are relatively prime to 3. If, \emph{first}, \(\mathfrak{p}=\mathfrak{p}_1\), so that \(\mathfrak{o}3=\mathfrak{p}^3\), and \(\mathfrak{p}^s\) is the highest power of \(\mathfrak{p}\) dividing \(\mu\), then \(1\leqq s\leqq 2\), since \(\mu\) is divisible by \(\mathfrak{p}\) but not by 3, and the exponents of the highest powers of \(\mathfrak{p}\) dividing \(\mu^3\), \(3a\alpha\mu\), \(a(a^2-b^2)\) are \(3s\), \(3+s\), \(3r\) in that order. The first two are different, since \(3+s\) is not divisible by 3, and since by the equation above the smaller of them must agree with the third, \(3r\), we find \(3r=3s<3+s\leqq 5\), so \(r=s=1\); thus \((a^2-b^2)\) is \emph{not divisible by} 9, and \(\mu\) is \emph{not divisible by \(\mathfrak{p}^2\)}. But if, \emph{second}, \(\mathfrak{p}\) differs from \(\mathfrak{p}_1\), so that \(\mathfrak{o}3=\mathfrak{p}^2\mathfrak{p}_1\) is not divisible by \(\mathfrak{p}_1^2\), then \(\mathfrak{p}_1^r\) is the highest power of \(\mathfrak{p}_1\) dividing \((a^2-b^2)\). Now since \(\mu^3\) is divisible by 3, so that \(\mu\) is certainly divisible by \(\mathfrak{p}_1\), the numbers \(\mu^3\), \(3a\alpha\mu\) are both divisible by at least \(\mathfrak{p}_1^2\); by the equation above, \((a^2-b^2)\) must therefore also be divisible by \(\mathfrak{p}_1^2\), so \(r\geqq 2\), and thus \((a^2-b^2)\) is \emph{divisible by} 9. --- The two mutually exclusive assumptions about \(\mathfrak{p}\) and \(\mathfrak{p}_1\), which exhaust all cases, thus lead to two consequences about the number \((a^2-b^2)\) that likewise exclude each other and exhaust all cases; conversely, therefore, we must have \(\mathfrak{p}=\mathfrak{p}_1\) or \(\mathfrak{p}\) must differ from \(\mathfrak{p}_1\) according as \((a^2-b^2)\) is indivisible or divisible by 9, which was to be proved.

We add the following remarks to the preceding theorem. Although it is stated and proved only for the case where \(ab\) is not divisible by 3, it obviously also covers the case already settled, where \(ab\) is divisible by 3, since then again \(\mathfrak{o}3=\mathfrak{p}^3\), and \(a^2-b^2\) is not even divisible by 3, let alone by 9. We therefore divide \emph{all} pure cubic fields \(K\) into two \emph{kinds} according to the behavior of the number 3, and call \(K\) a field of the \emph{first} or \emph{second} kind according as \(a^2-b^2\) is indivisible or divisible by 9, or --- what by the foregoing amounts to the same thing --- according as the prime ideals \(\mathfrak{p}\), \(\mathfrak{p}_1\) in the decomposition \(\mathfrak{o}3=\mathfrak{p}^2\mathfrak{p}_1\) are equal or distinct.

We now want to look a little more closely at the case of a field \(K\) of the \emph{second} kind; in that case we can write
\[a^2\equiv b^2\equiv 1-3c\Mod{9},\]
where \(c\) denotes a rational integer \NFolio{C00}{50}determined modulo 3. Since the product \(a^2-b^2\) of the two factors \(a\pm b\) is divisible by 9 but their sum \(2a\) is not divisible by 3, they cannot both be divisible by 3, so one of them must be divisible by 9. Hence
\[a\equiv\pm b\Mod{9},\]
and conversely it follows from this that \(K\) is a field of the second kind. Of the 21 fields in the table at the end of \Go{en-C00-s2}{§ 2}, the 5 marked by putting their numbers (7), (12), (15), (16), (20) in parentheses are therefore of the second kind, and the other 16 are of the first kind. We will now set out to distinguish clearly between the two prime ideals \(\mathfrak{p}\), \(\mathfrak{p}_1\) dividing 3. Since the third power of the number \(\mu=\alpha-a\) is divisible by 3, \(\mu\) must be divisible by \(\mathfrak{p}\mathfrak{p}_1\), and so \(\mu^2\) by \(\mathfrak{p}^2\mathfrak{p}_1^2=3\mathfrak{p}_1\), and hence by 3 as well. But now
\[\begin{aligned}\mu^2&=(\alpha-a)^2=\alpha^2-2a\alpha+a^2=b\beta-2a\alpha+a^2\\ &=(1+a\alpha+b\beta)+(a^2-1-3a\alpha),\end{aligned}\]
and since the second parenthesized part is obviously divisible by 3, so is the first. Thus if we put
\[\gamma=\frac{1+a\alpha+b\beta}{3},\]
then \(\gamma\) is an \emph{integer}. Introducing it into the equation above, and using \(a^2-1\equiv-3c\Mod{9}\), we get the congruence
\[\mu^2\equiv 3(\gamma-c-a\alpha)\Mod{9},\]
and since the numbers \(\mu^2\) and 9 are divisible by \(3\mathfrak{p}_1\), it follows that \(\gamma\equiv c+a\alpha\Mod{\mathfrak{p}_1}\); further, since \(\mu=\alpha-a\) is divisible by \(\mathfrak{p}_1\), and hence \(\alpha\equiv a\), \(a\alpha\equiv a^2\equiv 1\Mod{\mathfrak{p}_1}\), we get
\[\gamma\equiv c+1\Mod{\mathfrak{p}_1}.\]

To get a similar congruence for the other prime ideal \(\mathfrak{p}\), put the cubic equation of which \(\mu\) is a root into the form
\[\mu(\mu^2+3a\alpha)+a(a^2-b^2)=0.\]
Since \(a^2-b^2\) is divisible by 9 and hence by \(\mathfrak{p}^4\), it follows that
\[\mu(\mu^2+3a\alpha)\equiv 0\Mod{\mathfrak{p}^4}.\]
Now \(\mu\) is divisible by \(\mathfrak{p}\mathfrak{p}_1\) but not by \(\mathfrak{p}^2\) (for otherwise \(\mu\) would be divisible by \(\mathfrak{p}^2\mathfrak{p}_1\), and hence by 3), so
\[\mu^2+3a\alpha\equiv 0\Mod{\mathfrak{p}^3}.\]
\NFolio{C00}{51}Comparing this with the congruence above,
\[\mu^2+3a\alpha\equiv 3(\gamma-c)\Mod{9},\]
which also holds for the modulus \(\mathfrak{p}^3\) because 9 is divisible by \(\mathfrak{p}^4\), we find that \(3(\gamma-c)\) is divisible by \(\mathfrak{p}^3\), and since 3 is divisible by \(\mathfrak{p}^2\) but not by \(\mathfrak{p}^3\), we get the congruence we were looking for:
\[\gamma\equiv c\Mod{\mathfrak{p}}.\]

But one result above deserves particular emphasis: in every field of the second kind there is an integer \(\gamma\) that is \emph{not} contained in the module \(\mathfrak{n}\); it follows that the principal order \(\mathfrak{o}\) is a \emph{proper} divisor of \(\mathfrak{n}\), and hence that \((\mathfrak{o},\mathfrak{n})>1\).

\Head{\SecMark{C00-s4}{§ 4. The Fundamental Number D}§ 4.}
\Head{The Fundamental Number \(D\).}
With the help of the investigation just completed into the prime ideals dividing \(3ab\), we can now determine without difficulty the principal order \(\mathfrak{o}\) of every pure cubic field \(K\), and with it the fundamental number \(D\) and the natural numbers \(k\) and \((\mathfrak{o},\mathfrak{n})\) occurring in the equations
\[3ab=k(\mathfrak{o},\mathfrak{n}), \quad D=-3k^2.\]
By a general theorem of the theory of modules (D. \Go{en-V94-s171}{§ 171}, I, p. 511), we have \(\mathfrak{o}(\mathfrak{o},\mathfrak{n})>\mathfrak{n}\), that is, multiplying any number of the module \(\mathfrak{o}\) by \((\mathfrak{o},\mathfrak{n})\) turns it into a number of the module \(\mathfrak{n}\). Thus if \(\omega\) denotes any \emph{integer} of the field \(K\), that is, any number contained in \(\mathfrak{o}\), then \((\mathfrak{o},\mathfrak{n})\omega\), and hence also \(k(\mathfrak{o},\mathfrak{n})\omega=3ab\omega\), is contained in the module \(\mathfrak{n}\), so that
\[3ab\omega=z+x\alpha+y\beta,\]
where \(z\), \(x\), \(y\) denote rational \emph{integers}. To find all the numbers \(\omega\), we therefore have to find all systems \(z\), \(x\), \(y\) for which
\[z+x\alpha+y\beta\equiv 0\Mod{3ab}.\]
Now let \(p\) first denote a natural prime number dividing \(a\). As shown in \Go{en-C00-s3}{§ 3}, \(\mathfrak{o}p=\mathfrak{p}^3\), and since \(\alpha^3=ab^2\), \(\beta^3=a^2b\), it is clear that \(\mathfrak{p}\) is the highest power of the prime ideal \(\mathfrak{p}\) dividing \(\alpha\), and \(\mathfrak{p}^2\) the highest dividing \(\beta\). From the congruence
\[z+x\alpha+y\beta\equiv 0\Mod{\mathfrak{p}^3}\]
it therefore follows first that \(z\equiv 0\Mod{\mathfrak{p}}\), so \(z\), being rational, must also be divisible \NFolio{C00}{52}by \(p\) and hence by \(\mathfrak{p}^3\) (D. \Go{en-V94-s179}{§ 179}, p. 563), which reduces the preceding congruence to
\[x\alpha+y\beta\equiv 0\Mod{\mathfrak{p}^3}.\]
From this congruence in turn it follows that \(x\alpha\equiv 0\Mod{\mathfrak{p}^2}\), and since \(\alpha\) is not divisible by \(\mathfrak{p}^2\), the rational number \(x\) must be divisible by \(\mathfrak{p}\) and hence also by \(p\). This reduces our congruence to \(y\beta\equiv 0\Mod{\mathfrak{p}^3}\), and since \(\beta\) is not divisible by \(\mathfrak{p}^3\), the rational number \(y\) must likewise be divisible by \(\mathfrak{p}\) and hence also by \(p\). Thus all three numbers \(z\), \(x\), \(y\) are divisible by \(p\).

Obviously exactly the same holds for every natural prime number \(p\) dividing \(b\), and thus for every one dividing \(ab\); and since \(ab\) is a product of distinct prime numbers \(p\), the rational integers \(z\), \(x\), \(y\) must all be divisible by \(ab\) and hence be of the form
\[z=abw, \quad x=abu, \quad y=abv,\]
where \(w\), \(u\), \(v\) again denote rational integers. At the same time we get
\[3\omega=w+u\alpha+v\beta,\]
so that \(\mathfrak{o}3>\mathfrak{n}\), that is, multiplying any integer \(\omega\) by 3 already turns it into a number of the module \(\mathfrak{n}\).

Now if \(ab\) is divisible by 3, so that the number 3 is one of the prime numbers \(p\) just considered, the numbers \(w\), \(u\), \(v\) must also be divisible by 3; thus every number \(\omega\) is also contained in \(\mathfrak{n}\), that is, \(\mathfrak{o}=\mathfrak{n}\), \((\mathfrak{o},\mathfrak{n})=1\), \(k=3ab\). Let us consider the other case in which \(K\) is again a field of the \emph{first} kind, so that \(a^2\equiv b^2\equiv 1\Mod{3}\) but \(a^2-b^2\) is not divisible by 9. Then (by \Go{en-C00-s3}{§ 3}) we again have \(\mathfrak{o}3=\mathfrak{p}^3\), and the number \(\mu=\alpha-a\) is divisible by \(\mathfrak{p}\) but not by \(\mathfrak{p}^2\). If we now multiply by \(b\) and bear in mind that \(b\beta=\alpha^2=(\mu+a)^2\), we get
\[\begin{aligned}3b\omega&=bw+bu(\mu+a)+v(\mu+a)^2\\ &=x_0+x_1\mu+x_2\mu^2,\end{aligned}\]
where the numbers
\[x_0=bw+abu+a^2v, \quad x_1=bu+2av, \quad x_2=v\]
are likewise rational integers and satisfy the congruence
\[x_0+x_1\mu+x_2\mu^2\equiv 0\Mod{\mathfrak{p}^3}.\]
But since \(\mathfrak{p}\) and \(\mathfrak{p}^2\) are the highest \NFolio{C00}{53}powers of \(\mathfrak{p}\) dividing \(\mu\) and \(\mu^2\), respectively, it follows just as above that the numbers \(x_0\), \(x_1\), \(x_2\) are successively divisible by \(\mathfrak{p}\) and hence also by 3. It is then obvious that the numbers \(v\), \(u\), \(w\), in that order, are also divisible by 3; hence in this case too every number \(\omega\) is contained in the module \(\mathfrak{n}\), and we have the following

\textbf{Theorem.} \emph{If \(K\) is a field of the first kind, then}
\[\begin{gathered}\mathfrak{o}=\mathfrak{n}=[1,\alpha,\beta],\\ k=3ab, \quad D=-3k^2.\end{gathered}\]

At the same time we get in this case the following representation of all the prime ideals \(\mathfrak{p}\) dividing the fundamental number \(D\), as the reader will easily deduce from \Go{en-C00-s3}{§ 3}. If \(\mathfrak{p}\) divides \(ab\), then
\[\mathfrak{p}=[p,\alpha,\beta],\]
where \(p\) again denotes the natural prime number divisible by \(\mathfrak{p}\); but if \(\mathfrak{p}\) does not divide \(ab\), so that \(p=3\) and \(ab\) is not divisible by 3, then
\[\mathfrak{p}=[3,\alpha-a,\beta-b].\]

We now turn to fields \(K\) of the \emph{second} kind, that is, the fields \(K\) characterized by the congruence \(a\equiv\pm b\Mod{9}\), from which it also follows that \(ab\) is not divisible by 3. We already pointed out at the end of \Go{en-C00-s3}{§ 3} that in this case the principal order \(\mathfrak{o}\) is a proper divisor of the module \(\mathfrak{n}\), so that \((\mathfrak{o},\mathfrak{n})>1\). Since we have also proved in the present \Go{en-C00-s4}{§ 4} that the module \(\mathfrak{n}\) is always a divisor of the principal ideal \(\mathfrak{o}3\), two general theorems of the theory of modules and ideals (D. \Go{en-V94-s171}{§ 171}, p. 510 and \Go{en-V94-s180}{§ 180}, p. 564) give
\[(\mathfrak{o},\mathfrak{n})(\mathfrak{n},\mathfrak{o}3)=(\mathfrak{o},\mathfrak{o}3)=N(\mathfrak{o}3)=N(3)=3^3,\]
so \((\mathfrak{o},\mathfrak{n})\) is one of the powers \(3\), \(3^2\), \(3^3\). But by \Go{en-C00-s3}{§ 3} we also have \(3ab=k(\mathfrak{o},\mathfrak{n})\), and since \(ab\) is not divisible by 3, it follows that \((\mathfrak{o},\mathfrak{n})=3\), \(k=ab\). It is now also easy to represent the principal order \(\mathfrak{o}\) as a finite module. For this purpose we recall the result found in \Go{en-C00-s3}{§ 3} that the number
\[\gamma=\frac{1+a\alpha+b\beta}{3},\]
which is not contained in \(\mathfrak{n}\), is an integer and hence is contained in \(\mathfrak{o}\). If we therefore set
\[\mathfrak{o}_1=\mathfrak{n}+[\gamma]=[1,\alpha,\beta,\gamma],\]
the module \(\mathfrak{o}_1\) is a multiple of \(\mathfrak{o}\) and at the same time a divisor of \(\mathfrak{n}\) \NFolio{C00}{54}(namely the greatest common divisor of \(\mathfrak{n}\) and \([\gamma]\)), and it follows by the theorem on modules already used above that
\[(\mathfrak{o},\mathfrak{o}_1)(\mathfrak{o}_1,\mathfrak{n})=(\mathfrak{o},\mathfrak{n})=3.\]
Finally, since the number \(\gamma\) contained in \(\mathfrak{o}_1\) is not contained in \(\mathfrak{n}\), so that \(\mathfrak{o}_1\) is a \emph{proper} divisor of \(\mathfrak{n}\) and hence \((\mathfrak{o}_1,\mathfrak{n})>1\), it follows\Fn{This consequence \((\mathfrak{o}_1,\mathfrak{n})=3\) is easily confirmed by noting that the three numbers \(0\), \(\gamma\), \(2\gamma\) obviously form a system of residues of \(\mathfrak{o}_1\) modulo \(\mathfrak{n}\) (D. \Go{en-V94-s171}{§ 171}, p. 509).} that \((\mathfrak{o}_1,\mathfrak{n})=3\), \((\mathfrak{o},\mathfrak{o}_1)=1\), and thus we must have \(\mathfrak{o}=\mathfrak{o}_1\). This gives the representation of \(\mathfrak{o}\) we were looking for. If we also bear in mind that \(1=3\gamma-a\alpha-b\beta\), it is clear that \(\mathfrak{o}\) can also be represented as the three-term module \([\gamma,\alpha,\beta]\). The result of our investigation is therefore the following

\textbf{Theorem.} \emph{If \(K\) is a field of the second kind, then}
\[\begin{gathered}\mathfrak{o}=\mathfrak{n}+[\gamma]=[1,\alpha,\beta,\gamma]=[\gamma,\alpha,\beta],\\ k=ab, \quad D=-3k^2.\end{gathered}\]

In this case too, the representation of the prime ideals \(\mathfrak{p}\) dividing \(D\) in the form of finite modules is easily deduced from \Go{en-C00-s3}{§ 3}; but since we will not need it in the rest of our investigation, we will simply state the results briefly. If the natural prime number \(p\) divisible by \(\mathfrak{p}\) divides \(ab\), then
\[\mathfrak{p}=[p\gamma,\alpha,\beta]=\mathfrak{o}[p,\alpha,\beta];\]
but if \(p=3\), then for the prime ideals \(\mathfrak{p}\), \(\mathfrak{p}_1\) that occur in the decomposition \(\mathfrak{o}3=\mathfrak{p}^2\mathfrak{p}_1\) and for their product, we find the representations
\[\begin{aligned}\mathfrak{p}\mathfrak{p}_1&=[3,\alpha-a,\beta-b],\\ \mathfrak{p}&=\mathfrak{p}\mathfrak{p}_1+[\gamma-c]=[3,\gamma-c,\alpha-a,\beta-b],\\ \mathfrak{p}_1&=\mathfrak{p}\mathfrak{p}_1+[\gamma-c-1]=[3,\gamma-c-1,\alpha-a,\beta-b],\end{aligned}\]
and the product \(\mathfrak{p}\mathfrak{p}_1\) is also the \emph{conductor of the order} \(\mathfrak{n}\), that is, the quotient \(\mathfrak{n}:\mathfrak{o}\), or, equivalently, the greatest common divisor of all the ideals contained in the order \(\mathfrak{n}\) (D. \Go{en-V94-s180}{§ 180}, p. 572).~---

Having shown in all cases how the fundamental number \(D=-3k^2\) depends on the two invariants \(a\), \(b\), we remark in conclusion that --- in contrast to the theory of quadratic fields --- the pure cubic field \(K\), or rather the system of three conjugate fields \(K\), \(K'\), \(K''\), is obviously in general \NFolio{C00}{55}not fully determined by their common fundamental number \(D\) alone. For example, the same value \(k=18\) occurs in rows 4 and 5 of the table (\Go{en-C00-s2}{§ 2}), so the two entirely different systems of fields \(K\), \(K'\), \(K''\), one generated by \(\sqrt[3]{6}\) and the other by \(\sqrt[3]{12}\), have the same fundamental number \(D=-2^2\cdot 3^5\), and something similar happens again in rows 13, 14 and in rows 17, 18 of the table. That the same phenomenon also occurs for fields of the second kind can be seen by comparing the pair of invariants \(a=34=2\cdot 17\), \(b=7\) with the pair \(a=119=7\cdot 17\), \(b=2\). Both have the same value \(k=ab=2\cdot 7\cdot 17\), and hence the same fundamental number \(D=-3\cdot 2^2\cdot 7^2\cdot 17^2\), since in both cases \(a\equiv b\Mod{9}\).

\Head{\SecMark{C00-s5}{§ 5. The Prime Ideals Not Dividing the Fundamental Number}§ 5.}
\Head{The Prime Ideals Not Dividing the Fundamental Number.}
We now turn to the task of decomposing into their ideal prime factors \(\mathfrak{p}\) all those natural prime numbers \(p\) that do \emph{not} divide the fundamental number \(D\). To treat fields of the first and second kinds together, we recall that (by \Go{en-C00-s4}{§ 4}) multiplying any integer \(\omega\) in \(K\) by 3 always turns it into a number of the module \(\mathfrak{n}=[1,\alpha,\beta]\). Since \(p\equiv\pm 1\Mod{3}\), the product \((1\mp p)\omega\), which is \(\equiv\omega\Mod{p}\), is thus also contained in \(\mathfrak{n}\), and we can always put
\[\omega\equiv z+x\alpha+y\beta\Mod{p},\]
where \(z\), \(x\), \(y\) denote rational \emph{integers}. If each of them runs through a fixed system of \(p\) incongruent numbers \(\Mod{p}\), the expression on the right takes \(p^3\) distinct values \(\nu\), and every number contained in \(\mathfrak{n}\) is congruent to at least one of these numbers \(\nu\) \(\Mod{p}\); but by the preceding congruence every integer, that is, every number \(\omega\) contained in \(\mathfrak{o}\), is also congruent to one of the numbers \(\nu\). And since the number \((\mathfrak{o},\mathfrak{o}p)\) of all the numbers \(\omega\) incongruent modulo \(p\) is likewise \(=N(\mathfrak{o}p)=N(p)=p^3\), it follows that the numbers \(\nu\) just mentioned are all incongruent \(\Mod{p}\) and therefore form a system of residues of \(\mathfrak{o}\) modulo \(\mathfrak{o}p\) (D. \Go{en-V94-s180}{§ 180}, p. 564); so we can have \(\omega\equiv 0\Mod{p}\) \emph{only if} \(z\equiv x\equiv y\equiv 0\Mod{p}\).\Fn{In the notation of the theory of modules and ideals (D. \Go{en-V94-s169}{§ 169}, pp. 496, 498 and \Go{en-V94-s171}{§ 171}, p. 510 and \Go{en-V94-s180}{§ 180}, p. 564), these relations between \(\mathfrak{o}\), \(\mathfrak{n}\), and \(p\) are expressed as follows: \(\mathfrak{n}+\mathfrak{o}p=\mathfrak{o}\), \(\mathfrak{n}-\mathfrak{o}p=\mathfrak{n}p\), hence \((\mathfrak{n},\penalty300 \mathfrak{o}p)=(\mathfrak{n},\penalty300 \mathfrak{n}p)=(\mathfrak{o},\penalty300 \mathfrak{o}p)=N(p)=p^3\).}

\NFolio{C00}{56}If we now use the theorem holding for all algebraic integers \(\xi\), \(\eta\), \(\zeta\ldots\) (D. \Go{en-V94-s185}{§ 185}, p. 617),
\[(\xi+\eta+\zeta+\cdots)^p\equiv\xi^p+\eta^p+\zeta^p+\cdots\Mod{p},\]
and bear in mind that by Fermat we always have \(z^p\equiv z\Mod{p}\) for every \emph{rational} integer \(z\), we find
\[\omega^p\equiv z+x\alpha^p+y\beta^p\Mod{p},\]
and by repeating this procedure we get in general
\[\omega^{p^n}\equiv z+x\alpha^{p^n}+y\beta^{p^n}\Mod{p},\]
where \(n\) denotes any natural number. The prime number \(p\) now behaves quite differently according as \(p\equiv+1\) or \(p\equiv-1\Mod{3}\); we therefore divide our investigation into two main parts and consider first the simpler case
\[p=3m-1\equiv-1\Mod{3}. \tag{I.}\]

Then \(p^2-1=(p+1)(p-1)=3m(p-1)\), and since \(ab\) is not divisible by \(p\), Fermat's theorem gives
\[\begin{aligned}\alpha^{p^2-1}&=(ab^2)^{m(p-1)}\equiv 1\Mod{p}\\ \beta^{p^2-1}&=(a^2b)^{m(p-1)}\equiv 1\Mod{p},\end{aligned}\]
so that
\[\alpha^{p^2}\equiv\alpha, \quad \beta^{p^2}\equiv\beta\Mod{p},\]
and consequently every integer \(\omega\) of the field \(K\) satisfies the congruence
\[\omega^{p^2}\equiv\omega\Mod{p}.\]

From this it follows, \emph{first}, that \(p\) cannot be divisible by the square of any prime ideal. For if in any field of finite degree every integer \(\omega\) satisfies a congruence of the form
\[\omega\equiv\lambda\omega^2+\mu\omega^3+\nu\omega^4+\cdots\Mod{\mathfrak{a}},\]
where \(\mathfrak{a}\) is a fixed ideal and \(\lambda\), \(\mu\), \(\nu\ldots\) are fixed integers of the field, then, if \(\mathfrak{a}\) were divisible by the square of a prime ideal \(\mathfrak{p}\), every number \(\omega\) divisible by \(\mathfrak{p}\) would also have to be divisible by \(\mathfrak{p}^2\); that is, \(\mathfrak{p}\) itself would have to be divisible by \(\mathfrak{p}^2\), which is impossible.

Further, since the number of incongruent roots \(\omega\) of the congruence above is \(=(\mathfrak{o},\mathfrak{o}p)=p^3\), which is greater than its degree \(p^2\), it follows, \emph{second} (D. \Go{en-V94-s180}{§ 180}, p. 570), that \(\mathfrak{o}p\) itself is not a prime ideal, and hence is a product of two \NFolio{C00}{57}or three distinct prime ideals. In the latter case all three prime ideals would have to be of the first degree, since the product of their norms is \(=N(\mathfrak{o}p)=p^3\) (D. \Go{en-V94-s180}{§ 180}, p. 564). Thus (D. \Go{en-V94-s180}{§ 180}, V, p. 570), if \(\omega\) denotes any integer, \(\omega^p-\omega\) would have to be divisible by each of these prime ideals and hence also by their product \(\mathfrak{o}p\). But, for example, \(\alpha^{p-2}=\alpha^{3(m-1)}=(ab^2)^{m-1}\) and \(\alpha^2=b\beta\), so \(\alpha^p=g\beta\), where \(g\) denotes a rational integer. Thus the number \(\alpha-\alpha^p=\alpha-g\beta\) contained in \(\mathfrak{n}\) is \emph{not} divisible by \(p\), and our assumption cannot hold. The result of our investigation is therefore that \(\mathfrak{o}p\) is a product of two distinct prime ideals \(\mathfrak{p}\), \(\mathfrak{p}_1\); obviously one must be of the first degree and the other of the second degree, so we can write
\[\mathfrak{o}p=\mathfrak{p}\mathfrak{p}_1, \quad N(\mathfrak{p})=p, \quad N(\mathfrak{p}_1)=p^2.\]
--- We now turn to the case
\[p=3m+1\equiv+1\Mod{3}. \tag{II.}\]

Then, as is well known (D. § 31, p. 73), the congruence \(u^3\equiv 1\Mod{p}\) has three incongruent rational roots \(u\equiv 1\), \(r\), \(r^2\), where
\[r^2+r+1\equiv 0\Mod{p}.\]
Further, if \(c\) denotes any rational integer not divisible by \(p\), then \(c^{p-1}=c^{3m}\equiv 1\Mod{p}\) and consequently \(c^m\equiv r^e\Mod{p}\), where the exponent \(e\) is determined modulo 3. According as \(e\) is divisible or not divisible by 3, the number \(c\) is a \emph{cubic residue} or \emph{non-residue} modulo \(p\), that is, the congruence \(w^3\equiv c\Mod{p}\) has three incongruent roots \(w\) in the first case and none at all in the second.

If we apply this to the number \(c=ab^2\) and bear in mind that \((ab^2)(a^2b)=(ab)^3\), we can put simultaneously
\[(ab^2)^m\equiv r^e, \quad (a^2b)^m\equiv r^{2e}\Mod{p},\]
from which it follows that
\[\left.\begin{aligned}\alpha^p\equiv\alpha r^e, \quad \alpha^{p^2}\equiv\alpha r^{2e}, \quad \alpha^{p^3}\equiv\alpha\\ \beta^p\equiv\beta r^{2e}, \quad \beta^{p^2}\equiv\beta r^e, \quad \beta^{p^3}\equiv\beta\end{aligned}\right\}\Mod{p}.\]
Thus every integer \(\omega\) satisfies the congruence
\[\omega^{p^3}\equiv\omega\Mod{p}.\]

From this it follows again, \emph{first}, that \(p\) is not divisible by the square of any prime ideal. We will prove, \emph{second}, that \(p\) cannot be divisible by a prime ideal \(\mathfrak{p}\) \NFolio{C00}{58}of the second degree. For if it were, then (D. \Go{en-V94-s180}{§ 180}, V, p. 570) every integer \(\omega\) would have to satisfy, in addition to the preceding congruence, the congruences \(\omega^{p^2}\equiv\omega\Mod{\mathfrak{p}}\), \(\omega^{p^3}\equiv\omega^p\Mod{\mathfrak{p}}\), and thus also the congruence \(\omega^p\equiv\omega\Mod{\mathfrak{p}}\). But then the number \((\mathfrak{o},\mathfrak{p})=N(\mathfrak{p})=p^2\) of incongruent roots \(\omega\) of this last congruence would be greater than its degree \(p\), which is impossible (D. \Go{en-V94-s180}{§ 180}, p. 570); consequently our assumption that \(p\) is divisible by a prime ideal of the second degree cannot hold.

Thus only two cases remain: either \(\mathfrak{o}p\) is a product of three distinct prime ideals of the first degree \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), or \(\mathfrak{o}p\) is itself a prime ideal of the third degree. In the first case, \(\omega^p-\omega\) is divisible for every integer \(\omega\) by each of the three prime ideals \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), and hence also by their product \(\mathfrak{o}p\). Applying this to the number \(\omega=\alpha\), we find that \(\alpha(1-r^e)\) is divisible by \(p\), and since \(\alpha\) is relatively prime to \(p\), it follows that \(r^e\equiv 1\Mod{p}\), so \(e\equiv 0\Mod{3}\); that is, the number \(ab^2\) (and likewise \(a^2b\)) is a cubic residue modulo \(p\). Conversely, if this is the case, so that \(e\) is divisible by 3, it follows that \(\alpha^p\equiv\alpha\), \(\beta^p\equiv\beta\Mod{p}\) and hence also, in general, \(\omega^p\equiv\omega\Mod{p}\). Thus \(\mathfrak{o}p\) cannot be a prime ideal, for otherwise the number \((\mathfrak{o},\mathfrak{o}p)=p^3\) of incongruent roots \(\omega\) of this congruence would be greater than its degree \(p\). The result of our investigation is therefore this: we have
\[\mathfrak{o}p=\mathfrak{p}\mathfrak{p}_1\mathfrak{p}_2, \quad N(\mathfrak{p})=N(\mathfrak{p}_1)=N(\mathfrak{p}_2)=p,\]
where \(\mathfrak{p}\), \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) denote three distinct prime ideals, or \(\mathfrak{o}p\) is itself a prime ideal of the third degree, according as the number \(ab^2\) is \emph{a cubic residue or non-residue modulo \(p\)}.

\Head{\SecMark{C00-s6}{§ 6. Dirichlet's Ideal Function}§ 6.}
\Head{Dirichlet's Ideal Function.}
The aim of this paper is to \emph{determine the number \(h\) of ideal classes in the field \(K\)}. The method outlined by Dirichlet for doing this is known to rest (D. \Go{en-V94-s184}{§ 184}, pp. 609--611) on the study of the function
\[J=\sum\frac{1}{N(\mathfrak{a})^s}=\prod\frac{1}{1-\frac{1}{N(\mathfrak{p})^s}},\]
where \(\mathfrak{a}\) in the sum runs through all the ideals of the field and \(\mathfrak{p}\) in the product through all its prime ideals; everything depends on finding out \NFolio{C00}{59}how this function \(J\) of the variable \(s\) behaves for infinitely small positive values of \(s-1\). If, then, the limit sign lim refers to the variable \(s\) approaching the number 1 in this way, we have
\[\lim(s-1)J=gh,\]
where \(h\) is the number of ideal classes and \(g\) is a constant depending essentially on the fundamental number \(D\) and on the units of the field. We must now specialize its general expression
\[g=\frac{2^\nu\pi^{n-\nu}E}{\sqrt{(D)}}\]
to our case of a pure cubic field \(K\). The denominator \(\sqrt{(D)}\) is the positive square root of the absolute value \((D)\) of the fundamental number \(D=-3k^2\), so \(\sqrt{(D)}=k\sqrt{3}\), where \(\sqrt{3}\) is positive and \(k=3ab\) or \(=ab\) according as \(K\) is a field of the first or second kind. The sign \(\pi\) has its usual meaning, the Ludolphian number \(3.14159\ldots\), and \(n\) is the degree of the field \(K\), so \(n=3\). The number \(\nu\) is determined by the fact that \((2\nu-n)\) of the fields \(K\), \(K'\), \(K''\) conjugate to \(K\) are real, and hence \(2(n-\nu)\) are imaginary; thus \(\nu=2\). The constant \(E\) is determined by \(rE=S'\), where \(r\) is the total number, 2, of roots of unity \(\pm 1\) contained in the (real) field \(K\), and \(S'\) is the regulator of a fundamental system \(S\) of \((\nu-1)\) units in \(K\) (D. \Go{en-V94-s183}{§ 183}, pp. 597, 602); since \(\nu=2\), \(S\) consists of a single unit \(\varepsilon>1\), and the regulator \(S'\) is \(=\log\varepsilon\), so \(E=\frac{1}{2}\log\varepsilon\) (and all units in \(K\) have the form \(\pm\varepsilon^m\), where \(m\) runs through all rational integers). Substituting all these values into the expression above gives us
\[g=\frac{2\pi\log\varepsilon}{k\sqrt{3}},\]
and hence
\[\lim(s-1)J=h\frac{2\pi\log\varepsilon}{k\sqrt{3}}.\]

We now turn to forming the function \(J\), taking the product form as our starting point. If \(p\) runs through all the natural primes, and we denote by \(F(p)\) the factor of \(J\) arising from all the distinct prime ideals \(\mathfrak{p}\) that divide \(p\), then
\[J=\prod F(p).\]
\NFolio{C00}{60}If we further put, for short,
\[P_n=\frac{1}{1-\frac{1}{p^{ns}}},\]
where \(n\) denotes any natural number, we get (by \Go{en-C00-s3}{§§ 3}, 5) the following rules for determining the factor \(F(p)\).

1) If \(p\) divides \(k\), then \(\mathfrak{o}p=\mathfrak{p}^3\), where \(\mathfrak{p}\) is a prime ideal of degree one, so \(N(\mathfrak{p})=p\), and hence \(F(p)=P_1\).

2) If \(p\) does not divide \(k\) but does divide \(D\), then \(p=3\) and \(K\) is a field of the second kind; in that case \(\mathfrak{o}p=\mathfrak{o}3=\mathfrak{p}^2\mathfrak{p}_1\), where \(\mathfrak{p}\) and \(\mathfrak{p}_1\) denote two distinct prime ideals of degree one, so \(N(\mathfrak{p})=N(\mathfrak{p}_1)=3=p\), and hence \(F(p)=P_1^2\).

3) If \(p\) does not divide \(D\) and \(p\equiv-1\Mod{3}\), then \(\mathfrak{o}p=\mathfrak{p}\mathfrak{p}_1\), \(N(\mathfrak{p})=p\), \(N(\mathfrak{p}_1)=p^2\), and hence \(F(p)=P_1P_2\).

4) If \(p\) does not divide \(D\), and if further \(p\equiv+1\Mod{3}\) and \(ab^2\) is a cubic residue modulo \(p\), then \(\mathfrak{o}p=\mathfrak{p}\mathfrak{p}_1\mathfrak{p}_2\), \(N(\mathfrak{p})=N(\mathfrak{p}_1)=N(\mathfrak{p}_2)=p\), and hence \(F(p)=P_1^3\).

5) If \(p\) does not divide \(D\), and if further \(p\equiv+1\Mod{3}\) and \(ab^2\) is a cubic non-residue modulo \(p\), then \(\mathfrak{o}p\) is a prime ideal of degree three, and hence \(F(p)=P_3\).

\Head{\SecMark{C00-s7}{§ 7. The Quadratic Field with Fundamental Number -3}§ 7.}
\Head{The Quadratic Field with Fundamental Number \(-3\).}
Comparing the last two rules for primes \(p\) that are \(\equiv+1\Mod{3}\) and do not divide \(D\), we see that the \emph{theory of cubic residues} is indispensable for forming our function \(J\). From 1805 on, Gauss worked on this theory and on that of biquadratic residues\Fn{Cf. vol. II of his works, pp. 50, 67, 102, 161, 165, 166, 171.}, and in doing so soon made a discovery with extraordinarily far-reaching consequences: to bring these theories to the same degree of perfection as the theory of quadratic residues, it was necessary to extend the domain of higher arithmetic, in which until then only rational integers had been considered, by introducing new integers formed from third or fourth roots of unity. This also laid the foundation for the general theory of algebraic integers. Of his investigations, however, Gauss published only those on biquadratic residues, and even these only in part; the \NFolio{C00}{61}notes on the numbers formed from third roots of unity, found among the papers he left, were not included in the edition of his works because they were incomplete\Fn{Cf. \Go{en-C00-s11}{§ 11} below.}. The law of reciprocity for cubic residues in this domain of numbers \(Q\) (the quadratic field with fundamental number \(-3\)) was first made known by Jacobi\Fn{Ueber die Kreistheilung und ihre Anwendung auf die Zahlentheorie (Monatsberichte der Berliner Akademie for 1837, reprinted in Crelle's Journal, vol. 30; 1846).}, who proved it in his lectures; the same proof, drawn from the theory of cyclotomy, was first published later by Eisenstein\Fn{Beweis des Reciprocitätssatzes für die kubischen Reste in der Theorie der aus dritten Wurzeln der Einheit zusammengesetzten complexen Zahlen (Crelle's Journal, vol. 27; 1844). --- Nachtrag zum kubischen Reciprocitätssatze für die aus dritten Wurzeln der Einheit zusammengesetzten complexen Zahlen. Kriterien des kubischen Charakters der Zahl 3 und ihrer Theiler (Crelle's Journal, vol. 28; 1844).}, who had no doubt found it independently of Jacobi. Since the subject has been treated by several authors\Fn{Cf. in particular Bachmann: Die Lehre von der Kreistheilung und ihre Beziehungen zur Zahlentheorie. Leipzig, 1872 (Lectures 14 and 15).} since then and may be taken to be sufficiently well known, we will content ourselves with briefly recalling the most important facts needed for our investigation.

The quadratic field \(Q\) with fundamental number \(-3\), generated by the imaginary third root of unity \(\varrho\), consists of all numbers \(\omega\) of the form \(x+y\varrho\), where \(x\), \(y\) are rational numbers, and the nonidentical permutation of the field takes each such number \(\omega\) to the conjugate number \(\omega'=x+y\varrho^2=x-y-y\varrho\). Since we will have nothing more to say about the numbers of the pure cubic field \(K\), we can safely denote the norm \(\omega\omega'=x^2-xy+y^2\) by \(N(\omega)\); likewise, for the principal order consisting of all the \emph{integers} \(\omega\), we put \([1,\varrho]=\mathfrak{o}\). The six units of the field are the numbers \(\pm 1\), \(\pm\varrho\), \(\pm\varrho^2\), which we will always denote by the common symbol \(\sigma\). All the ideals of the field are principal ideals, that is, every integer other than 0 and the units \(\sigma\) is either a prime \(\pi\) of the field or composite, and in the latter case it can always be written, in essentially only one way, as a product of primes \(\pi\), the six numbers \(\sigma\omega\) associated with a number \(\omega\) being regarded as not essentially \NFolio{C00}{62}different. We find the system of all primes \(\pi\) as follows by considering the natural primes \(p\) divisible by them. The number \(p=3=(1-\varrho)(1-\varrho^2)=-\varrho^2(1-\varrho)^2\) is essentially the square of the prime \(\pi=1-\varrho\) of degree one; if \(p\equiv+1\Mod{3}\), then \(p=\pi\pi'=N(\pi)=N(\pi')\) is the product of two conjugate, essentially distinct primes \(\pi\) and \(\pi'\) of degree one; if \(p\equiv-1\Mod{3}\), then \(p\) itself is a prime \(\pi\) of degree two in \(Q\), so \(N(\pi)=p^2\). Except in the first of these three cases, then, we always have \(N(\pi)\equiv+1\Mod{3}\).

If \(\mu\) is any number different from 0 in \(\mathfrak{o}\), then \(N(\mu)\) is the number \((\mathfrak{o},\mathfrak{o}\mu)\) of all numbers in \(\mathfrak{o}\) incongruent modulo \(\mu\); if we further denote by \(\varphi'(\mu)\) the number of incongruent numbers \(\omega\) that are relatively prime to \(\mu\), then \(\varphi'(\sigma)=1\) and, if \(\mu\) is not a unit,
\[\varphi'(\mu)=N(\mu)\prod\left(1-\frac{1}{N(\pi)}\right),\]
where \(\pi\) runs through all essentially distinct primes dividing \(\mu\); at the same time we have
\[\omega^{\varphi'(\mu)}\equiv 1\Mod{\mu}.\]

If \(\pi\) is a \emph{prime distinct from \((1-\varrho)\)}, so that \(N(\pi)=3m+1\), \(\varphi'(\pi)=3m\), then every number \(\omega\) not divisible by \(\pi\) satisfies the congruence
\[\omega^{3m}-1=(\omega^m-1)(\omega^m-\varrho)(\omega^m-\varrho^2)\equiv 0\Mod{\pi}.\]
And since, as is well known, none of the three congruences
\[\omega^m\equiv\varrho^e\Mod{\pi},\]
with \(e\equiv 0,1,2\Mod{3}\), can have more than \(m\) incongruent roots \(\omega\), each of them must have exactly \(m\) such roots. Those \(m\) numbers \(\omega\) for which \(e\equiv 0\Mod{3}\) are the \emph{cubic residues modulo the prime \(\pi\)}, that is, for each of these numbers \(\omega\) (and only for these) there is one, or rather there are three, incongruent roots \(\xi\) of the congruence \(\xi^3\equiv\omega\Mod{\pi}\). The other \(2m\) numbers \(\omega\) are the \emph{cubic non-residues} modulo \(\pi\), and they are divided equally, \(m\) to each of the two cases \(e\equiv 1,2\Mod{3}\). In every case we call the root of unity \(\varrho^e\), which is completely determined by \(\omega\), the \emph{cubic character}, or simply the \emph{character}, of the number \(\omega\) with respect to the prime \(\pi\) and, following Jacobi, we put
\[\left(\frac{\omega}{\pi}\right)=\varrho^e,\]
\NFolio{C00}{63}because here and in what follows there is no danger of confusing this symbol with Legendre's symbol in the theory of \emph{quadratic} residues.\Fn{Eisenstein's terminology and notation differ a little from these.} Our symbol is thus completely defined by
\[\left(\frac{\omega}{\pi}\right)^3=1, \quad \left(\frac{\omega}{\pi}\right)\equiv\omega^m\Mod{\pi},\]
where \(m\) has the meaning given above. It follows first that the value of the symbol is unchanged if the prime \(\pi\) is replaced by an associated number \(\sigma\pi\), or if \(\omega\) is replaced by a number congruent to it modulo \(\pi\). And since for any two numbers \(\omega_1\), \(\omega_2\) not divisible by \(\pi\) the law
\[\left(\frac{\omega_1\omega_2}{\pi}\right)=\left(\frac{\omega_1}{\pi}\right)\left(\frac{\omega_2}{\pi}\right)\]
clearly holds, the symbol, considered as a function of all numbers \(\omega\) not divisible by \(\pi\), falls under the general concept of a \emph{character of an Abelian group}, the group in this case being formed by the \(3m\) number classes \(\omega\Mod{\pi}\) (D. \Go{en-V94-s184}{§ 184}, p. 612); those \(m\) number classes made up of the cubic residues modulo \(\pi\), that is, of the numbers \(\omega\) with character \(=1\), also form a group, that is, they reproduce themselves under multiplication. Since \(\pm 1=(\pm 1)^3\), we always have
\[\left(\frac{\pm 1}{\pi}\right)=1.\]

If we further bear in mind that the nonidentical permutation of the field takes every power \(\varrho^e\) to \(\varrho^{2e}\), and thus the congruence \(\omega^m\equiv\varrho^e\Mod{\pi}\) to the congruence \(\omega'^m\equiv\varrho^{2e}\Mod{\pi'}\), the definition of the symbol gives the law
\[\left(\frac{\omega'}{\pi'}\right)=\left(\frac{\omega}{\pi}\right)^2.\]

If we apply this to the case where \(\omega\) is a \emph{rational} number \(c\), so that \(c'=c\), we have
\[\left(\frac{c}{\pi'}\right)=\left(\frac{c}{\pi}\right)^2.\]
If, first, the natural prime \(p\) divisible by \(\pi\) is \(\equiv-1\Mod{3}\), then \(\pi\) and \(\pi'\) are associated with \(p=p'\), so
\[\left(\frac{c}{p}\right)=1, \text{ if } p\equiv-1\Mod{3};\]
\NFolio{C00}{64}the same conclusion follows from the fact that in this case \(3m=(p+1)(p-1)\), so \(m\) is divisible by \(p-1\) and consequently \(c^m\equiv 1\Mod{p}\). But if, second, \(p=3m+1\equiv+1\Mod{3}\), then \(\pi\), \(\pi'\) are two essentially distinct primes of degree one, and we have either
\[\left(\frac{c}{\pi}\right)=\left(\frac{c}{\pi'}\right)=1,\]
or
\[\left(\frac{c}{\pi}\right)=\varrho, \quad \left(\frac{c}{\pi'}\right)=\varrho^2,\]
or
\[\left(\frac{c}{\pi}\right)=\varrho^2, \quad \left(\frac{c}{\pi'}\right)=\varrho.\]
In the first of these three cases, and only in this one, \(c\) is a cubic residue modulo \(\pi\), so \(c^m\equiv 1\Mod{\pi}\), and since this clearly implies \(c^m\equiv 1\Mod{p}\) as well, the number \(c\) is also a cubic residue modulo \(p\) in the field of the rational numbers (by \Go{en-C00-s5}{§ 5}, II). Conversely, if the latter is the case, it is immediately clear that \(c\) is a cubic residue modulo \(\pi\) (and \(\pi'\)) in the field \(Q\) as well; so the first of the three cases above occurs if and only if \(c\) is a cubic residue modulo \(p\) in the field of the rational numbers.~---

Here we break off, for the time being, our list of the properties of the field \(Q\) that matter to us, and will return to it later. What we have said already suffices to simplify substantially the representation of the ideal function \(J\) of the pure cubic field \(K\) begun in \Go{en-C00-s6}{§ 6}. To do this, with the invariants \(a\), \(b\) of the field \(K\) and the numbers \(k\) and \(D=-3k^2\) derived from them retaining their earlier meanings (\Go{en-C00-s3}{§§ 3}, 4), we introduce, for each prime \(\pi\) of the quadratic field \(Q\), a \emph{function} \(\psi(\pi)\) that will be of the greatest importance for everything that follows. If \(p\) again denotes the natural prime divisible by \(\pi\), we define\Fn{The function \(\psi\), defined here for the primes \(\pi\) and later for all integers \(\omega\) of the field \(Q\), clearly depends asymmetrically on the invariants \(a\), \(b\) of the field \(K\), but in such a way that interchanging them turns it into its square.} it as follows:

I. If \(\pi\), and hence also \(p\), divides \(k\), we put
\[\psi(\pi)=0.\]

II. If \(\pi\), and hence also \(p\), does not divide \(k\) but does divide \(D\), then \(p=3\), so \(\pi\) is associated with \((1-\varrho)\), and the field \(K\) is of the second kind; in this case we put
\[\psi(\pi)=1.\]

\NFolio{C00}{65}III. In the remaining cases, that is, in all cases where \(\pi\), and hence also \(p\), does not divide \(D\), we put
\[\psi(\pi)=\left(\frac{ab^2}{\pi}\right),\]
where the symbol on the right has the meaning given above and is thus a power of \(\varrho\).

First of all, the following two theorems clearly follow from this definition for all primes \(\pi\):
\[\psi(\sigma\pi)=\psi(\pi), \quad \psi(\pi')=\psi(\pi)^2. \tag{IV.}\]

It is also easy to see that in all five cases listed at the end of \Go{en-C00-s6}{§ 6} the function \(F(p)\) defined there is given by the expression
\[F(p)=\frac{1}{1-\frac{1}{p^s}}\cdot\prod\frac{1}{1-\frac{\psi(\pi)}{N(\pi)^s}},\]
where the product sign \(\prod\) refers to all the \emph{essentially distinct} primes \(\pi\) dividing \(p\). To prove this, let us denote the expression on the right for now by \(F_1(p)\); if we go through the five cases at the end of \Go{en-C00-s6}{§ 6} one by one, keeping the meaning of \(P_n\) given there, we find the following:

1) By Definition I, \(\psi(\pi)=0\) for every prime dividing \(p\), so \(F_1(p)=P_1\).

2) By Definition II, \(\psi(\pi)=1\) for the essentially unique prime \(\pi=\sigma(1-\varrho)\) dividing \(p\), and since \(N(\pi)=3=p\), we have \(F_1(p)=P_1^2\).

3) The essentially unique prime \(\pi\) dividing \(p\) is \(p\) itself; by Definition III, then, and because \(p\equiv-1\Mod{3}\), we have
\[\psi(\pi)=\left(\frac{ab^2}{p}\right)=1,\]
and since \(N(\pi)=p^2\), we have \(F_1(p)=P_1P_2\).

4) In this case (as in the next), \(p\) is divisible by two essentially distinct primes \(\pi\), \(\pi'\), with norms \(N(\pi)=N(\pi')=p\); since, further, \(ab^2\) is a cubic residue modulo \(p\), and hence modulo \(\pi\) and \(\pi'\) as well, by Definition III we have
\[\psi(\pi)=\left(\frac{ab^2}{\pi}\right)=1, \quad \psi(\pi')=\left(\frac{ab^2}{\pi'}\right)=1,\]
and thus \(F_1(p)=P_1^3\).

\NFolio{C00}{66}5) Since in this case \(ab^2\) is a cubic non-residue modulo \(p\), and hence also modulo \(\pi\), \(\pi'\), it follows from Definition III that either
\[\psi(\pi)=\left(\frac{ab^2}{\pi}\right)=\varrho, \quad \psi(\pi')=\left(\frac{ab^2}{\pi'}\right)=\varrho^2\]
or
\[\psi(\pi)=\left(\frac{ab^2}{\pi}\right)=\varrho^2, \quad \psi(\pi')=\left(\frac{ab^2}{\pi'}\right)=\varrho,\]
so in both cases
\[F_1(p)=\frac{1}{1-\frac{1}{p^s}}\cdot\frac{1}{1-\frac{\varrho}{p^s}}\cdot\frac{1}{1-\frac{\varrho^2}{p^s}}=P_3.\]

Now that we have proved the identity \(F(p)=F_1(p)\) in all cases, we have the following decomposition of the ideal function \(J=\prod F(p)\), where \(p\) runs through all natural primes:
\[J=GH.\]
Here
\[G=\prod\frac{1}{1-\frac{1}{p^s}}=\sum\frac{1}{n^s},\]
with the product sign \(\prod\) referring to all natural primes \(p\) and the summation sign \(\sum\) to all natural numbers \(n\), while
\[H=\prod\frac{1}{1-\frac{\psi(\pi)}{N(\pi)^s}},\]
with the product sign \(\prod\) referring to all the \emph{essentially distinct} primes \(\pi\) of the field \(Q\). We will now represent this infinite product \(H\) in the form of an infinite series as well.

Once a function \(\psi(\pi)\) has been defined for all \emph{primes} \(\pi\) in \(Q\), in such a way that \(\psi(\sigma\pi)=\psi(\pi)\) always holds for all six primes \(\sigma\pi\) associated with \(\pi\), the function \(\psi\) can always be extended to a function \(\psi(\omega)\) of \emph{every} integer \(\omega\) in \(Q\) so that for any two such numbers \(\omega_1\), \(\omega_2\) the law
\[\psi(\omega_1\omega_2)=\psi(\omega_1)\psi(\omega_2)\tag{V.}\]
holds; if we also rule out the two singular cases, easy to deal with but of no interest at all to us, in which the given numbers \(\psi(\pi)\) are all \(=1\), or all \(=0\), then there is only one way to carry out such an extension of the \NFolio{C00}{67}function \(\psi\). Indeed, if Law V is to hold, we must first have \(\psi(0)=\psi(0)\psi(\pi)\), and hence
\[\psi(0)=0.\tag{VI.}\]
Further, since by assumption \(\psi(\sigma\pi)=\psi(\pi)\), we must have \(\psi(\sigma)\psi(\pi)=\psi(\pi)\), and hence
\[\psi(\sigma)=1, \tag{VII.}\]
and consequently also, in every case,
\[\psi(\sigma\omega)=\psi(\omega).\tag{VIII.}\]
If we now choose at will one particular prime from each system of six associated primes and call it, say, a \emph{primary} prime, then every composite number \(\omega\) has the form
\[\omega=\sigma\pi_1\pi_2\pi_3\ldots,\]
where \(\sigma\) is a definite unit and the system of primary primes \(\pi_1\), \(\pi_2\), \(\pi_3\ldots\) is likewise completely determined. By the law above, which clearly must hold for an arbitrary number of factors, we then have
\[\psi(\omega)=\psi(\pi_1)\psi(\pi_2)\psi(\pi_3)\ldots, \tag{IX.}\]
so there is only one possible way to make the required extension of the function \(\psi\). Conversely, it is immediately clear that the function \(\psi\) given by the stipulations VI, VII, IX above also satisfies the multiplication law V. At the same time IV yields, for our function \(\psi\), the theorem
\[\psi(\omega')=\psi(\omega)^2. \tag{X.}\]

If we now expand each factor of the infinite product \(H\), in which \(\pi\) runs through all the primary primes and only these, into a geometric series
\[\frac{1}{1-\frac{\psi(\pi)}{N(\pi)^s}}=1+\frac{\psi(\pi)}{N(\pi)^s}+\frac{\psi(\pi)^2}{N(\pi)^{2s}}+\frac{\psi(\pi)^3}{N(\pi)^{3s}}+\ldots,\]
then, by the extension of our function \(\psi\), this series takes the form
\[1+\frac{\psi(\pi)}{N(\pi)^s}+\frac{\psi(\pi^2)}{N(\pi^2)^s}+\frac{\psi(\pi^3)}{N(\pi^3)^s}+\cdots=\sum\frac{\psi(\pi^n)}{N(\pi^n)^s},\]
where \(n\) runs through the value 0 and all the natural numbers. If we then multiply \NFolio{C00}{68}all these series corresponding to the primary primes \(\pi\), we get
\[H=\sum\frac{\psi(\omega)}{N(\omega)^s},\]
where \(\omega\) runs through each number of the form
\[\omega=\pi_1^{n_1}\pi_2^{n_2}\pi_3^{n_3}\cdots\]
exactly once, with \(\pi_1\), \(\pi_2\), \(\pi_3\ldots\) denoting distinct primary primes and \(n_1\), \(n_2\), \(n_3\ldots\) nonnegative integers. Finally, if we bear in mind that no two distinct numbers \(\omega\) of this kind are associated, and that with each number \(\omega\) there are six associated numbers \(\mu=\sigma\omega\) with the same norm \(N(\mu)=N(\omega)\) and the same value \(\psi(\mu)=\psi(\omega)\), we have the result
\[6H=\sum\frac{\psi(\mu)}{N(\mu)^s},\]
where the summation sign refers to \emph{all} nonzero integers \(\mu\) of the field \(Q\).

The definition of the function \(\psi\) shows that \(\psi(\mu)\) is \(=0\) if and only if \(\mu\) is divisible by a prime \(\pi\) that divides the number \(k\); if we leave out all these vanishing terms, the sum above need only be taken over those numbers \(\mu\) that are \emph{relatively prime to the number \(k\)}, and \(\psi(\mu)\) is always a power of \(\varrho\). But to find the general form of all numbers \(\mu\) for which \(\psi(\mu)\) has a prescribed value 1 or \(\varrho\) or \(\varrho^2\), we need the cubic law of reciprocity.

\Head{\SecMark{C00-s8}{§ 8. The Cubic Law of Reciprocity}§ 8.}
\Head{The Cubic Law of Reciprocity.}
Taking up again the list begun in \Go{en-C00-s7}{§ 7} of the properties of the field \(Q\) that matter for our investigation, we first proceed to an extension, already recommended by Jacobi and also used by Eisenstein, of the symbol
\[\left(\frac{\omega}{\mu}\right)\]
to all cases in which \(\mu\) is \emph{relatively prime to} \(3\omega\), whereas until now \(\mu\) was assumed to be a prime \(\pi\); this extension is to be made in exactly the same \NFolio{C00}{69}way as that of the function \(\psi\) in \Go{en-C00-s7}{§ 7}. We therefore put
\[\left(\frac{\omega}{\sigma}\right)=1,\]
where \(\sigma\) again denotes any unit; if, further, the composite number
\[\mu=\pi_1\pi_2\pi_3\ldots\]
is written as a product of primes \(\pi_1\), \(\pi_2\), \(\pi_3\ldots\), we put
\[\left(\frac{\omega}{\mu}\right)=\left(\frac{\omega}{\pi_1}\right)\left(\frac{\omega}{\pi_2}\right)\left(\frac{\omega}{\pi_3}\right)\cdots,\]
and this definition is entirely unambiguous because the preceding product remains unchanged if the primes \(\pi\) are replaced by associated primes \(\sigma\pi\). The properties of the simple symbol mentioned earlier clearly give, for the new symbol, the laws
\[\begin{gathered}\left(\frac{\omega}{\mu}\right)^3=1, \quad \left(\frac{\omega}{\sigma\mu}\right)=\left(\frac{\omega}{\mu}\right), \quad \left(\frac{\pm 1}{\mu}\right)=1, \quad \left(\frac{\omega'}{\mu'}\right)=\left(\frac{\omega}{\mu}\right)^2,\\ \left(\frac{\omega_1\omega_2}{\mu}\right)=\left(\frac{\omega_1}{\mu}\right)\left(\frac{\omega_2}{\mu}\right), \quad \left(\frac{\omega}{\mu_1\mu_2}\right)=\left(\frac{\omega}{\mu_1}\right)\left(\frac{\omega}{\mu_2}\right),\end{gathered}\]
and if \(\mu_0\) denotes the product of all the essentially distinct primes \(\pi\) dividing \(\mu\), or any number divisible by this product (e.g. \(\mu\)), then it follows from
\[\omega_1\equiv\omega_2\Mod{\mu_0}\text{ that we also have }\left(\frac{\omega_1}{\mu}\right)=\left(\frac{\omega_2}{\mu}\right).\]
Our symbol, considered as a function of the numerator \(\omega\), is therefore still a \emph{character} of the Abelian group formed by the \(\varphi'(\mu)\) number classes \(\omega\Mod{\mu}\).

If the denominator \(\mu\) of the symbol is associated with the third power of a number \(\nu\) (in \(Q\)), it is clear that the symbol has the value 1 for \emph{all} \(\varphi'(\mu)\) number classes \(\omega\), since from \(\mu=\sigma\nu^3\) it also follows that
\[\left(\frac{\omega}{\mu}\right)=\left(\frac{\omega}{\sigma\nu^3}\right)=\left(\frac{\omega}{\nu^3}\right)=\left(\frac{\omega}{\nu}\right)^3=1.\]
But in every \emph{other} case, among the highest powers of primes \(\pi^e\) dividing \(\mu\), there is at least one whose exponent \(e\) is not divisible by 3, and by \Go{en-C00-s7}{§ 7} we can choose a cubic non-residue \(\lambda\) modulo the prime \(\pi\) such that
\[\left(\frac{\lambda}{\pi}\right)=\varrho^e.\]
\NFolio{C00}{70}If we now put \(\mu=\nu\pi^e\), then \(\nu\) is relatively prime to \(\pi^e\), and, as is well known, we can determine a number \(\omega_1\Mod{\mu}\) by the congruences
\[\omega_1\equiv 1\Mod{\nu}, \quad \omega_1\equiv\lambda\Mod{\pi^e}.\]
Then \(\omega_1\) is relatively prime to \(\mu\), and by the theorems above we have
\[\left(\frac{\omega_1}{\mu}\right)=\left(\frac{\omega_1}{\nu}\right)\left(\frac{\omega_1}{\pi}\right)^e=\left(\frac{1}{\nu}\right)\left(\frac{\lambda}{\pi}\right)^e=\varrho^{e^2}=\varrho.\]
If we now denote by \(\omega_0\) all those numbers incongruent modulo \(\mu\) that satisfy the condition
\[\left(\frac{\omega_0}{\mu}\right)=1\]
and clearly form a group of their own, it follows readily that
\[\left(\frac{\omega}{\mu}\right)=1\text{ or }\varrho\text{ or }\varrho^2,\]
according as
\[\omega\equiv\omega_0\text{ or }\omega_0\omega_1\text{ or }\omega_0\omega_1^2\Mod{\mu},\]
and each of these three kinds of numbers consists of \(\frac{1}{3}\varphi'(\mu)\) number classes \(\omega\Mod{\mu}\).~---

The numbers \(\mu\) not divisible by the prime \((1-\varrho)\) fall into 2, 6, 18, and 54 number classes with respect to the four moduli \(1-\varrho\), \((1-\varrho)^2\), \((1-\varrho)^3\), \((1-\varrho)^4\), respectively. These classes can be represented as follows:
\[\begin{gathered}\mu\equiv\pm 1\Mod{1-\varrho}, \quad \mu\equiv\sigma\Mod{3},\\ \mu\equiv\sigma\cdot 4^m\Mod{3-3\varrho}, \quad \mu\equiv\sigma\cdot 4^m\cdot(4-3\varrho)^n\Mod{9},\end{gathered}\]
where \(\sigma\) denotes any unit and each of the exponents \(m\), \(n\) runs through the numbers 0, 1, 2; the other representations follow in succession from the last, since \(4-3\varrho\equiv 1\Mod{3-3\varrho}\), \(4\equiv 1\Mod{3}\), \(\sigma\equiv\pm 1\Mod{1-\varrho}\); at the same time we have
\[N(\mu)=\mu\mu'\equiv 4^{2m}\equiv 1+6m\Mod{9}.\]

Taking this representation of the numbers \(\mu\) as our starting point, we can write the so-called \emph{supplementary theorems}, first stated and proved by Eisenstein, in the following forms:
\[\begin{gathered}\left(\frac{\varrho}{\mu}\right)=\varrho^{\frac{N(\mu)-1}{3}}=\varrho^{2m}, \quad \left(\frac{1-\varrho}{\mu}\right)=\varrho^{m+n},\\ \left(\frac{\varrho-\varrho^2}{\mu}\right)=\varrho^n, \quad \left(\frac{3}{\mu}\right)=\varrho^{2n}.\end{gathered}\]
\NFolio{C00}{71}The first of these four theorems follows very easily from the original definition of the cubic character with respect to a prime \(\pi\), while the second requires a deeper justification, which can be found in the place cited. From these, by multiplication, we get the third theorem, and finally, by squaring, the fourth, since \((\varrho-\varrho^2)^2=-3\). It follows from these theorems that the four symbols above are unchanged if the number \(\mu\) is replaced by any number congruent to it modulo 9; for the first symbol this is already true if the congruence holds only modulo \((3-3\varrho)\).~---

We turn at last to the general \emph{law of reciprocity} proved by Eisenstein. Since every number not divisible by \((1-\varrho)\) is congruent modulo 3 to one and only one of the six units \(\sigma\), among the six numbers associated with it there are always two numbers \(\mu\) that satisfy the condition \(\mu\equiv\pm 1\Mod{3}\) or, what amounts to the same thing, the condition \(\mu^2\equiv 1\Mod{3}\). For any two \emph{relatively prime numbers} \(\mu\), \(\nu\) that also satisfy this condition \(\mu^2\equiv\nu^2\equiv 1\Mod{3}\), we then have the law
\[\left(\frac{\mu}{\nu}\right)=\left(\frac{\nu}{\mu}\right);\]
but if the numbers \(\mu\), \(\nu\) do not satisfy the stated condition, there is a relation between the two symbols above that can always be derived easily with the help of the first of the four supplementary theorems above.

We now use the preceding theorems to give a substantially different form to our function \(\psi(\mu)\), defined in \Go{en-C00-s7}{§ 7}, on the assumption that \(\mu\) is \emph{relatively prime to \(k\)}. In doing so we must distinguish two cases, according as the pure cubic field \(K\) is of the first or the second kind (\Go{en-C00-s3}{§ 3}).

In the \emph{first} case \(k=3ab\), and since \(ab\) may be divisible by 3, but not by 9, we denote by \(3^u\), \(3^v\) the highest powers of 3 dividing \(a\), \(b\) and put
\[a=3^u\cdot a_1, \quad b=3^v\cdot b_1,\]
where either \(u=v=0\), or \(u=1\), \(v=0\), or \(u=0\), \(v=1\), while \(a_1\) and \(b_1\) are not divisible by 3. If now \(\mu\) is relatively prime to \(k\), and we write it in the form \(\mu=\pi_1\pi_2\pi_3\ldots\) as a product of \NFolio{C00}{72}primes \(\pi\) (none of which can divide \(D=-3k^2\)), then by Definitions III and IX in \Go{en-C00-s7}{§ 7} we first have
\[\psi(\mu)=\left(\frac{ab^2}{\pi_1}\right)\left(\frac{ab^2}{\pi_2}\right)\left(\frac{ab^2}{\pi_3}\right)\cdots=\left(\frac{ab^2}{\mu}\right)=\left(\frac{3}{\mu}\right)^{u+2v}\left(\frac{a_1b_1^2}{\mu}\right).\]
If we now choose a unit \(\sigma\) such that \(\sigma\mu\equiv\pm 1\Mod{3}\) and bear in mind that \(a_1b_1^2\equiv\pm 1\Mod{3}\) as well, then the general law of reciprocity gives
\[\left(\frac{a_1b_1^2}{\mu}\right)=\left(\frac{a_1b_1^2}{\sigma\mu}\right)=\left(\frac{\sigma\mu}{a_1b_1^2}\right),\]
and we get the result
\[\begin{gathered}\psi(\mu)=\left(\frac{3}{\mu}\right)^{u+2v}\left(\frac{\sigma\mu}{a_1b_1^2}\right),\\ \sigma\mu\equiv\pm 1\Mod{3}, \quad k=3ab=3^{1+u+v}\cdot a_1b_1.\end{gathered} \tag{XI.}\]

In the \emph{second} case, where \(K\) is of the second kind, so that \(k=ab\equiv\pm 1\Mod{3}\) and \(a^2\equiv b^2\Mod{9}\), hence also \(ab^2\equiv a^3\equiv\pm 1\Mod{9}\), the supplementary theorems above (with \(\mu\), \(\sigma\), \(m\), \(n\) replaced by \(ab^2\), \(\pm 1\), \(0\), \(0\), respectively) give
\[\left(\frac{\varrho}{ab^2}\right)=1, \quad \left(\frac{1-\varrho}{ab^2}\right)=1,\]
and, since for every unit we have \(\sigma=\pm\varrho^r\), also
\[\left(\frac{\sigma}{ab^2}\right)=1.\]
Now if \(\mu\) is relatively prime to \(k\), we can always put
\[\mu=\sigma(1-\varrho)^r\nu,\]
where \(\sigma\) is a unit and \(\nu\equiv 1\Mod{3}\), so \(\nu\) is relatively prime to \(3k\), and hence also to \(D\); from the preceding equations, with the help of the law of reciprocity, we get
\[\left(\frac{\mu}{ab^2}\right)=\left(\frac{\sigma}{ab^2}\right)\left(\frac{1-\varrho}{ab^2}\right)^r\left(\frac{\nu}{ab^2}\right)=\left(\frac{\nu}{ab^2}\right)=\left(\frac{ab^2}{\nu}\right).\]
Turning now to the determination of \(\psi(\mu)\), we first see from the representation of \(\mu\) above, by V, VII, II in \Go{en-C00-s7}{§ 7}, that \(\psi(\mu)=\psi(\nu)\); if we further write the number \(\nu\) as a product \(\pi_1\pi_2\pi_3\ldots\) of primes, none of which can divide \(D\), then by III and IX in \Go{en-C00-s7}{§ 7} we have
\[\psi(\nu)=\left(\frac{ab^2}{\pi_1}\right)\left(\frac{ab^2}{\pi_2}\right)\left(\frac{ab^2}{\pi_3}\right)\cdots=\left(\frac{ab^2}{\nu}\right),\]
and so we get the simple result
\[\psi(\mu)=\left(\frac{\mu}{ab^2}\right), \text{ if } k=ab. \tag{XII.}\]

\NFolio{C00}{73}From these representations XI and XII of the function \(\psi(\mu)\) we get the following important theorems.

XIII. \emph{The function \(\psi(\mu)\) has one and the same value for all numbers \(\mu\) belonging to the same number class modulo \(k\).}

In the second case this is immediately clear from XII, because \(k\) is divisible by every prime \(\pi\) dividing \(ab^2\), so \(\mu_1\equiv\mu\Mod{k}\) implies
\[\left(\frac{\mu_1}{ab^2}\right)=\left(\frac{\mu}{ab^2}\right),\]
and hence \(\psi(\mu_1)=\psi(\mu)\). In the first case XI gives the same conclusion in the following way. Since \(k=3ab\), it follows from \(\mu_1\equiv\mu\Mod{k}\) that also \(\mu_1\equiv\mu\Mod{3}\); if, then, the unit \(\sigma\) is chosen so that \(\sigma\mu\equiv\pm 1\Mod{3}\), we also have \(\sigma\mu_1\equiv\pm 1\Mod{3}\), so
\[\psi(\mu_1)=\left(\frac{3}{\mu_1}\right)^{u+2v}\left(\frac{\sigma\mu_1}{a_1b_1^2}\right).\]
Now since \(\sigma\mu_1\equiv\sigma\mu\Mod{k}\) and \(k\) is divisible by every prime \(\pi\) dividing \(a_1b_1^2\), we have
\[\left(\frac{\sigma\mu_1}{a_1b_1^2}\right)=\left(\frac{\sigma\mu}{a_1b_1^2}\right),\]
and from this, if \(u+2v=0\), we get \(\psi(\mu_1)=\psi(\mu)\). But if \(u+2v>0\), so that \(k\) is divisible by 9, we also have \(\mu_1\equiv\mu\Mod{9}\), so
\[\left(\frac{3}{\mu_1}\right)=\left(\frac{3}{\mu}\right),\]
and hence in this case too \(\psi(\mu_1)=\psi(\mu)\), which was to be proved.

XIV. \emph{If \(\mu\equiv r\Mod{k}\), where \(r\) is a rational number relatively prime to \(k\), then \(\psi(\mu)=1\).}

If \(\mu'\) denotes, as before, the conjugate of \(\mu\), then our assumption also gives \(\mu'\equiv r\), and thus\Fn{Conversely, it follows from \(\mu\equiv\mu'\Mod{k}\) that \(\mu\) is congruent to a rational number \(\Mod{k}\).} \(\mu\equiv\mu'\Mod{k}\), and hence by XIII we also have \(\psi(\mu)=\psi(\mu')\); since further, by X in \Go{en-C00-s7}{§ 7}, we always have \(\psi(\mu')=\psi(\mu)^2\), it follows that \(\psi(\mu)=1\), which was to be proved.

XV. \emph{If \(p\) is a natural prime dividing \(k\), and \(k=pq\), there is always a number \(\mu\) relatively prime to \(k\) for which the two conditions}
\[\mu\equiv 1\Mod{q}, \quad \psi(\mu)=\varrho\]
\emph{hold.}

\NFolio{C00}{74}In the proof we have a number of cases to distinguish, and we will first consider the case \(p=3\), which can occur only if the cubic field \(K\) is of the first kind. So for the proof we must use representation XI of the function \(\psi\), bearing in mind that \(q=ab=3^{u+v}\cdot a_1b_1\); then we must take separately the three cases that can arise for the two numbers denoted there by \(u\), \(v\).

If, first, \(u=v=0\), so \(a_1=a\), \(b_1=b\), then \(ab\equiv\pm 1\Mod{3}\), but it is \emph{not} possible to have \(ab^2\equiv\pm 1\Mod{9}\), since from this we would get \(a^2b^4\equiv 1\), and hence also \(a^2\equiv b^2\Mod{9}\), which is impossible because the field \(K\) is of the first, not the second, kind. We can therefore put
\[ab^2\equiv\pm 4^m\Mod{9},\]
where \(m\) is not divisible by 3, and by the first supplementary theorem we also have
\[\left(\frac{\varrho}{ab^2}\right)=\varrho^{2m}.\]
Now since \(q=ab\) is relatively prime to 3, there are always, as is well known, numbers \(\mu\) that satisfy both congruences
\[\mu\equiv 1\Mod{q}, \quad \mu\equiv\varrho^m\Mod{3},\]
and every such number \(\mu\) is clearly relatively prime to \(k=3q\). By the first of these congruences, the first requirement the theorem places on the number \(\mu\) is met, and since \(q=ab\) is divisible by every prime \(\pi\) dividing \(ab^2\), it follows at the same time that
\[\left(\frac{\mu}{ab^2}\right)=\left(\frac{1}{ab^2}\right)=1.\]
From the second of the above congruences it further follows that the unit \(\sigma=\varrho^{2m}\) satisfies the condition \(\sigma\mu\equiv 1\Mod{3}\) required in XI, so
\[\psi(\mu)=\left(\frac{\sigma\mu}{ab^2}\right)=\left(\frac{\sigma}{ab^2}\right)\left(\frac{\mu}{ab^2}\right)=\left(\frac{\varrho^{2m}}{ab^2}\right)=\varrho^{4m^2}=\varrho,\]
that is, the number \(\mu\) also satisfies the second requirement the theorem places on it, which was to be proved.

If, second, \(u=1\), \(v=0\), so \(a=3a_1\), \(b=b_1\), \(k=9a_1b\), \(q=3a_1b\), then, since \(a_1b\) is relatively prime to 9, there are numbers \(\mu\) that satisfy both congruences
\[\mu\equiv 1\Mod{a_1b}, \quad \mu\equiv(4-3\varrho)^2\Mod{9},\]
\NFolio{C00}{75}and every such number \(\mu\) is relatively prime to \(k\). From the second congruence it follows that \(\mu\equiv 1\Mod{3}\), and from this together with the first congruence that \(\mu\equiv 1\Mod{q}\), so the first requirement the theorem places on \(\mu\) is met. At the same time we see that for the unit in XI we can choose \(\sigma=1\), and consequently we have
\[\psi(\mu)=\left(\frac{3}{\mu}\right)\left(\frac{\mu}{a_1b^2}\right).\]
Since every prime \(\pi\) dividing \(a_1b^2\) also divides the modulus \(a_1b\) of the first congruence, we have
\[\left(\frac{\mu}{a_1b^2}\right)=\left(\frac{1}{a_1b^2}\right)=1,\]
and since the second congruence, together with the fourth supplementary theorem (where we are to put \(n=2\)), gives
\[\left(\frac{3}{\mu}\right)=\varrho^4=\varrho,\]
we also have \(\psi(\mu)=\varrho\), as required.

If, third, \(u=0\), \(v=1\), so \(a=a_1\), \(b=3b_1\), \(k=9ab_1\), \(q=3ab_1\), then the requirements of the theorem are met if we determine \(\mu\) by the two congruences
\[\mu\equiv 1\Mod{ab_1}, \quad \mu\equiv 4-3\varrho\Mod{9}.\]
We may leave to the reader the proof, which proceeds in the same way as in the preceding case.

Now that we have dealt with the case \(p=3\), we assume that \(p\) is different from 3. To combine the subcases that arise here as far as possible, we put \(e=1\) or \(=2\) according as \(p\) divides \(a\) or \(b\); then \(p^e\) is the highest power of \(p\) dividing \(ab^2\). Since in the field \(Q\) the number \(p\) is either a prime or a product of two distinct primes, there can be no number in \(Q\) whose third power is associated with \(p\), and by an earlier remark (p. 70) it follows that there is a number \(\omega\) relatively prime to \(p\) that satisfies the condition
\[\left(\frac{\omega}{p}\right)=\varrho.\]
Whether the cubic field \(K\) is of the first or second kind, and thus whether \(k\) is divisible by 3 or not, the two factors \(p\), \(q\) \NFolio{C00}{76}of the number \(k=pq\) are always relatively prime, so there are always numbers \(\mu\) satisfying both congruences
\[\mu\equiv 1\Mod{q}, \quad \mu\equiv\omega^e\Mod{p},\]
and every such number \(\mu\) is relatively prime to \(k\). The first congruence meets the first requirement the theorem places on \(\mu\), so we have only to show that \(\psi(\mu)=\varrho\), and to do that we must take the two main cases separately.

If \(k=3ab\), we must start from representation XI. Since \(q\) is divisible by 3, and in the case \(u+2v>0\) even by 9, we get first, from the first congruence and the fourth supplementary theorem,
\[\left(\frac{3}{\mu}\right)^{u+2v}=1,\]
and since, in addition, the unit \(\sigma=1\) satisfies the condition \(\sigma\mu\equiv 1\Mod{3}\), we have
\[\psi(\mu)=\left(\frac{\mu}{a_1b_1^2}\right)=\left(\frac{\mu}{c}\right)\left(\frac{\mu}{p}\right)^e,\]
where we have put \(a_1b_1^2=cp^e\), so \(c\) is not divisible by \(p\). Every prime \(\pi\) dividing \(c\) therefore also divides \(q\), and since \(\mu\equiv 1\Mod{q}\), it follows that
\[\left(\frac{\mu}{c}\right)=\left(\frac{1}{c}\right)=1.\]
From the second congruence \(\mu\equiv\omega^e\Mod{p}\), which we have not yet used, it further follows that
\[\left(\frac{\mu}{p}\right)=\left(\frac{\omega^e}{p}\right)=\left(\frac{\omega}{p}\right)^e=\varrho^e, \quad \left(\frac{\mu}{p}\right)^e=\varrho,\]
and so \(\psi(\mu)=\varrho\) as well, which was to be proved.

But if \(k=ab\), we must use representation XII. If we now put \(ab^2=cp^e\), then \(c\) is not divisible by \(p\), and, as in the preceding case, we have
\[\psi(\mu)=\left(\frac{\mu}{ab^2}\right)=\left(\frac{\mu}{c}\right)\left(\frac{\mu}{p}\right)^e=\left(\frac{1}{c}\right)\left(\frac{\omega}{p}\right)^{e^2}=\varrho.\]

Now that the theorem is fully proved, we can state it more generally as follows.

XVI. \emph{If \(k=mn\), where \(m\), \(n\) are natural numbers and the first satisfies \(m<k\), there are numbers \(\mu\) relatively prime to \(k\) for which the conditions}
\[\mu\equiv 1\Mod{m}, \quad \psi(\mu)=\varrho\]
\emph{hold.}

\NFolio{C00}{77}Indeed, since \(n>1\), there is at least one natural prime \(p\) dividing \(n\) and hence also \(k\), and if we put \(k=pq\), then \(q\) is divisible by \(m\). By the preceding theorem, however, there are numbers \(\mu\) satisfying the conditions \(\mu\equiv 1\Mod{q}\), \(\psi(\mu)=\varrho\), and since the former also implies \(\mu\equiv 1\Mod{m}\), our theorem is proved.

\Head{\SecMark{C00-s9}{§ 9. The Function ψ as a Group Character}§ 9.}
\Head{The Function \(\psi\) as a Group Character.}
With the help of the properties of the function \(\psi\) proved above, we will be able to transform the sum \(H\) considered at the end of \Go{en-C00-s7}{§ 7} so that finding the number \(h\) of ideal classes in the field \(K\) reduces to the theory of complex multiplication of elliptic functions. In doing this I will often use a symbol that for years has been of use to me in my studies in group theory and field theory. If \(\mathfrak{A}\), \(\mathfrak{B}\) are complexes of elements of a group \(\mathfrak{K}\) (in which the group operation is written as a multiplication), the sign \(\mathfrak{A}\mathfrak{B}\) is to denote the collection of all the distinct elements that can be written in the form \(\alpha\beta\), where \(\alpha\) runs through every element of \(\mathfrak{A}\) and \(\beta\) likewise through every element of \(\mathfrak{B}\). If \(\mathfrak{A}\), \(\mathfrak{B}\) are themselves groups, and hence divisors of \(\mathfrak{K}\) (as expressed by \(\mathfrak{A}\mathfrak{A}=\mathfrak{A}\), \(\mathfrak{B}\mathfrak{B}=\mathfrak{B}\)), then the symbol \((\mathfrak{A},\mathfrak{B})\) is to denote the \emph{number} of distinct complexes \(\mathfrak{A}\beta\) corresponding to all the elements \(\beta\) of the group \(\mathfrak{B}\) and making up the complex \(\mathfrak{A}\mathfrak{B}\)\Fn{If \(\mathfrak{K}\) is the group of all permutations of a normal field \(C\), and \(A\), \(B\) are the fields belonging to the groups \(\mathfrak{A}\), \(\mathfrak{B}\) (so that, for example, \(A\) is the collection of all the numbers in \(C\) that are left unchanged by every permutation of the group \(\mathfrak{A}\)), then the group symbol \((\mathfrak{A},\mathfrak{B})\) is identical with the symbol \((A,B)\) that I use in field theory (D. \Go{en-V94-s164}{§ 164}, p. 471).}. Then we always have \((\mathfrak{A},\mathfrak{B})=(\mathfrak{D},\mathfrak{B})\), where \(\mathfrak{D}\) denotes the greatest common divisor of the two groups \(\mathfrak{A}\), \(\mathfrak{B}\). Further, if the complex \(\mathfrak{A}\mathfrak{B}\) is itself a group (as expressed by \(\mathfrak{A}\mathfrak{B}=\mathfrak{B}\mathfrak{A}\), and as is always the case when \(\mathfrak{K}\) is an Abelian group), we also have \((\mathfrak{A},\mathfrak{B})=(\mathfrak{A},\mathfrak{A}\mathfrak{B})\). Finally, I will mention one more theorem, \((\mathfrak{E},\penalty300 \mathfrak{G})=(\mathfrak{E},\penalty300 \mathfrak{F})(\mathfrak{F},\penalty300 \mathfrak{G})\), which always holds when the group \(\mathfrak{E}\) is a divisor of the group \(\mathfrak{F}\) and the latter a divisor of the group \(\mathfrak{G}\).~---

With this said, we turn to the Abelian group \(\mathfrak{K}\), whose elements are the \(\varphi'(k)\) number classes \(\Mod{k}\) \NFolio{C00}{78}into which all the numbers in the field \(Q\) that are relatively prime to \(k\) are divided. Let \(\mathfrak{o}\) again denote the collection of all integers \(\omega\), and let \(\mu\) denote a particular number relatively prime to \(k\); we will call the number class consisting of all numbers of the form \(\mu+\omega k\) simply the class \(\mu\), and we may replace the representative \(\mu\) by any other number of the same class. The group operation consists in multiplying these classes: if we multiply each number of the class \(\mu_1\) by each number of the class \(\mu_2\), all the products lie in the same class \(\mu_1\mu_2\), which we may therefore also call the product of the two classes \(\mu_1\) and \(\mu_2\). The class 1 is the principal element of our group \(\mathfrak{K}\) and by itself forms a group; using the symbol defined above, we therefore have \((1,\mathfrak{K})=\varphi'(k)\). To determine this number (the order of the group \(\mathfrak{K}\)), we must apply the theorem given in \Go{en-C00-s7}{§ 7}; since \(k\) is rational, so that \(N(k)=k^2\), we have
\[\varphi'(k)=k^2\prod\left(1-\frac{1}{N(\pi)}\right),\]
where \(\pi\) runs through all essentially distinct primes \(\pi\) of the field \(Q\) dividing \(k\). If now \(p\) denotes any natural prime that divides \(k\), and for short we let \(p_0\) denote whichever of the three numbers \(0\), \(\pm 1\) satisfies the condition \(p_0\equiv p\Mod{3}\)\Fn{Clearly \(p_0\) is identical with Legendre's symbol \(\left(\frac{p}{3}\right)\), which we wish to avoid here, and with my symbol \((-3,p)\) (D. pp. 637, 655).}, then the primes \(\pi\) dividing \(p\) contribute the factor
\[\left(1-\frac{1}{p}\right)\left(1-\frac{p_0}{p}\right)\]
to the preceding product, and consequently
\[\varphi'(k)=\varphi(k)\varphi''(k),\]
where we have put
\[\varphi(k)=k\prod\left(1-\frac{1}{p}\right), \quad \varphi''(k)=k\prod\left(1-\frac{p_0}{p}\right).\]

Here \(\varphi(k)\) denotes, as usual, the number of \emph{rational} numbers incongruent modulo \(k\) and relatively prime to \(k\), that is, the number of number classes of our group \(\mathfrak{K}\) that also contain \NFolio{C00}{79}rational numbers \(r\). These clearly form a group of their own, a divisor of \(\mathfrak{K}\) which we will denote by \(\mathfrak{R}\), and the meaning of the decomposition of \(\varphi'(k)\) above can be expressed by
\[(1,\mathfrak{R})=\varphi(k), \quad (\mathfrak{R},\mathfrak{K})=\varphi''(k),\]
since \((1,\penalty300 \mathfrak{K})=(1,\penalty300 \mathfrak{R})(\mathfrak{R},\penalty300 \mathfrak{K})\). We will point out now that for all the numbers \(k\) considered here, which are to be derived by \Go{en-C00-s4}{§ 4} from the invariants \(a\), \(b\) of the cubic field \(K\), \(\varphi''(k)\) is \emph{divisible} \emph{by} 9. Indeed, since \(k=3ab\) or \(=ab\) according as \(K\) is of the first or second kind, and \(ab\) is not divisible by the square \(p^2\) of any prime, we have \(k=c\prod p\), where \(c=3\) or \(=1\) according as \(ab\) is divisible by 3 or not, and hence
\[\varphi''(k)=c\prod(p-p_0).\]
Since each factor \((p-p_0)\) is divisible by 3, our claim is clear in all cases in which \(k\) is divisible by at least two distinct primes \(p\). But if \(k\) is divisible by just one prime \(p\), so that \(\varphi''(k)=c(p-p_0)\), we must distinguish two cases. If \(K\) is of the first kind, so that \(k=3ab\), then \(p=3\), \(p_0=0\), and since \(ab>1\), we must have \(ab=3\), \(k=9\), \(c=3\), and thus \(\varphi''(k)=3\cdot 3=9\). If, on the other hand, \(K\) is of the second kind, so that \(a^2\equiv b^2\Mod{9}\), then \(k=ab=p\) is different from 3, so \(p_0^2=1\), \(c=1\), and by symmetry we may assume that \(a=p\), \(b=1\); it follows that \(a^2-b^2=(p-p_0)(p+p_0)\equiv 0\Mod{9}\), and since of the two factors \((p-p_0)\), \((p+p_0)\) only the first is divisible by 3, we have \(\varphi''(k)=p-p_0\equiv 0\Mod{9}\). Now that we have proved our claim in all cases, we will put, wherever it is convenient,
\[\varphi''(k)=9k''.\]
The values of the natural number \(k''\) defined in this way are given, for the first 21 fields \(K\), in the next-to-last column of the table at the end of \Go{en-C00-s2}{§ 2}.

We now return to the function \(\psi(\mu)\), where \(\mu\) denotes any number in \(Q\) relatively prime to \(k\). Since by Theorem XIII in \Go{en-C00-s8}{§ 8} the function \(\psi(\mu)\) has one and the same value for all numbers \(\mu\) belonging to the same class \(\Mod{k}\), we can transfer the function \(\psi\) from the \emph{numbers} \(\mu\) to the \emph{classes} \(\mu\) that form the elements of the group \(\mathfrak{K}\), and since (by V in \Go{en-C00-s7}{§ 7}) the law \(\psi(\mu_1\mu_2)=\psi(\mu_1)\psi(\mu_2)\) holds for any two such classes \(\mu_1\), \(\mu_2\) and their product \(\mu_1\mu_2\), \(\psi\) is \NFolio{C00}{80}a \emph{character of the group} \(\mathfrak{K}\) (D. \Go{en-V94-s184}{§ 184}, p. 612). We also know (cf. the end of \Go{en-C00-s7}{§ 7}) that \(\psi(\mu)\) is always a power of \(\varrho\) and so can take no values other than \(1\), \(\varrho\), \(\varrho^2\); now by VII in \Go{en-C00-s7}{§ 7} we certainly have \(\psi(1)=1\), and since it follows incidentally from Theorem XV or XVI in \Go{en-C00-s8}{§ 8} (because \(k>1\) always) that there is a number \(\tau\) for which \(\psi(\tau)=\varrho\) and hence \(\psi(\tau^2)=\varrho^2\), \(\psi(\mu)\) does in fact take all three values \(1\), \(\varrho\), \(\varrho^2\). If we now denote by \(\mu_0\) all the classes satisfying the condition \(\psi(\mu_0)=1\), it follows from the multiplication law for the character \(\psi\) that these classes form a \emph{group}\Fn{If we interchange the two invariants \(a\), \(b\) of the field \(K\), which takes the function \(\psi\) to its square (\Go{en-C00-s7}{§ 7}, note on p. 64), this group \(\psi_0\) remains unchanged, that is, it too is an invariant of the field \(K\).} which we will always denote in what follows by \(\psi_0\). If \(\tau\) further retains the meaning just assigned to it, it is clear that all classes \(\mu_1=\mu_0\tau\) in the complex \(\psi_0\tau\) satisfy the condition \(\psi(\mu_1)=\varrho\). Conversely, if \(\mu_1\) is the representative of a class for which \(\psi(\mu_1)=\varrho\), then, because \(\tau\) is relatively prime to \(k\), we can always find a number \(\mu\) such that \(\mu\tau\equiv\mu_1\Mod{k}\), and since it follows from this that \(\psi(\mu_1)=\psi(\mu\tau)=\psi(\mu)\psi(\tau)\), and hence \(\psi(\mu)=1\), the class \(\mu\) is contained in the group \(\psi_0\) of classes \(\mu_0\). Thus the complex \(\psi_0\tau\) is the collection of all the distinct classes \(\mu_1\) that satisfy the condition \(\psi(\mu_1)=\varrho\). In exactly the same way it follows that the complex \(\psi_0\tau^2\) is the collection of all the distinct classes \(\mu_2\) for which \(\psi(\mu_2)=\varrho^2\), and since each of the three complexes \(\psi_0\), \(\psi_0\tau\), \(\psi_0\tau^2\) consists of the same number of distinct classes, we have
\[(1,\psi_0)=\frac{1}{3}\varphi'(k)=3k''\varphi(k), \quad (\psi_0,\mathfrak{K})=3,\]
because each class of the group \(\mathfrak{K}\) must belong to one and only one of these three complexes\Fn{If \(\psi\) is an arbitrary character of an arbitrary Abelian group \(\mathfrak{K}\), and \(\psi_0\) denotes the group of all elements of \(\mathfrak{K}\) for which \(\psi=1\), then, if we put \((\psi_0,\mathfrak{K})=n\), \(n\) is also the number of distinct values of \(\psi\), and these values \(\psi\) are all the roots of the equation \(\psi^n=1\); at the same time \(\mathfrak{K}=\psi_0\mathfrak{P}\), where \(\mathfrak{P}\) denotes a period, that is, a group consisting of the powers of a single element \(\tau\). Conversely, if \(\mathfrak{K}=\mathfrak{H}\mathfrak{P}\), where \(\mathfrak{H}\) and \(\mathfrak{P}\) denote groups, the latter a period, then, if we put \((\mathfrak{H},\mathfrak{K})=(\mathfrak{H},\mathfrak{P})=n\), there are exactly \(\varphi(n)\) distinct characters \(\psi\) of the group \(\mathfrak{K}\) that satisfy the condition \(\psi_0=\mathfrak{H}\). --- Further, if \(\mathfrak{A}\) is a group contained in \(\mathfrak{K}\), the sum \(\sum\psi(\alpha)\) taken over all elements \(\alpha\) of \(\mathfrak{A}\) is \(=0\) if and only if \(\mathfrak{A}\) is not a divisor of \(\psi_0\).}.

\NFolio{C00}{81}By Theorem XIV in \Go{en-C00-s8}{§ 8} we certainly have \(\psi(\mu)=1\) if \(\mu\) is congruent to a rational number \(r\) \(\Mod{k}\), that is, if \(\mu\) belongs to one of the \(\varphi(k)\) number classes of the group denoted above by \(\mathfrak{R}\); hence \(\mathfrak{R}\) is a divisor of the group \(\psi_0\), and on all \(\varphi(k)\) classes in a complex \(\mathfrak{R}\nu\) the character \(\psi\) has the same value \(\psi(\nu)\). We will now apply this to the sum
\[6H=\sum\frac{\psi(\mu)}{N(\mu)^s}\]
considered at the end of \Go{en-C00-s7}{§ 7}, where \(\mu\) runs through all numbers relatively prime to \(k\). Since the full group \(\mathfrak{K}\) of all \(\varphi'(k)\) number classes \(\mu\) consists of \(\varphi''(k)\) complexes of the form \(\mathfrak{R}\nu\), let us put, for short,
\[S(\mathfrak{R}\nu)=\sum\frac{1}{N(\mu)^s},\]
where \(\mu\) runs through all the numbers in the \(\varphi(k)\) classes contained in the complex \(\mathfrak{R}\nu\); then clearly
\[6H=\sum\psi(\nu)S(\mathfrak{R}\nu),\]
where the sum \(\sum\) is to be taken over a system of \(\varphi''(k)\) suitably chosen numbers \(\nu\) such that the corresponding complexes \(\mathfrak{R}\nu\) exhaust all the number classes of the group \(\mathfrak{K}\). The further transformation of this expression is the main subject of our investigations from here on.

\Head{\SecMark{C00-s10}{§ 10. The Roots of the Order [1,kρ]}§ 10.}
\Head{The Roots of the Order \([1,k\varrho]\).}
If we consider a particular complex of classes of the form \(\mathfrak{R}\nu\), the corresponding sum \(S(\mathfrak{R}\nu)\) just defined is to be taken over all and only those numbers \(\mu\) that are \(\equiv r\nu\Mod{k}\), where \(r\) denotes any rational number that is \emph{relatively prime to \(k\)}. The system of all these numbers \(\mu\) forms a \emph{part} of the system of all those numbers \(\lambda\) that are \(\equiv x\nu\Mod{k}\), where \(x\) denotes \emph{any} rational integer; each such number \(\lambda\) is therefore of the form \(\omega k+x\nu\), where \(\omega\) runs through all the numbers in \(\mathfrak{o}\) (that is, all the integers of the field \(Q\)) and \(x\) through all the numbers of the module \([1]\), and conversely, every number \(\lambda\) that can be written in this form is \(\equiv x\nu\Mod{k}\). The system of these numbers \(\lambda\), completely determined by \(k\) and \(\nu\), which we will call \(k_\nu\) for short, is clearly a finite \emph{module}, and using the notation usual in the theory of modules (also used above in \Go{en-C00-s3}{§§ 3}, 4), we have
\[k_\nu=[k,k\varrho,\nu]=\mathfrak{o}k+[\nu].\]
\NFolio{C00}{82}For now we will keep this form of a three-term module and only later consider reducing it to a two-term module with an irreducible basis. The theory of these modules \(k_\nu\), which I have called \emph{the roots of the order} \(k_1=\mathfrak{o}k+[1]=[1, k\varrho]\), is set out in detail in Dirichlet's Vorlesungen über Zahlentheorie (§ 181, pp. 622--627 of the third edition, and \Go{en-V94-s187}{§ 187}, pp. 651--657 of the fourth), and I will refer to that account later; for our next step, however, we do not yet need this theory. Clearly, two such modules \(k_\mu\), \(k_\nu\) are identical if and only if the two numbers \(\mu\), \(\nu\) (which are always assumed to be relatively prime to \(k\)) generate the same complex of classes \(\mathfrak{R}\mu=\mathfrak{R}\nu\), so the number \(\varphi''(k)\) of all the distinct complexes \(\mathfrak{R}\nu\) contained in \(\mathfrak{K}\) is also the number of all the distinct modules \(k_\nu\). If we now put, for short,
\[S(k_\nu)=\sum\frac{1}{N(\lambda)^s},\]
where \(\lambda\) runs through \emph{all} the numbers of the module \(k_\nu\) \emph{with the sole exception of zero}, taking each such number just once, this sum contains all the terms of the sum denoted by \(S(\mathfrak{R}\nu)\) in \Go{en-C00-s9}{§ 9}, as well as infinitely many other terms; but we will prove that even so
\[6H=\sum\psi(\nu)S(\mathfrak{R}\nu)=\sum\psi(\nu)S(k_\nu),\]
where the second sum \(\sum\) is to be taken over all \(\varphi''(k)\) distinct modules \(k_\nu\).

So as not to interrupt the course of the proof, which rests on Theorem XVI in \Go{en-C00-s8}{§ 8}, we first make the following observations about certain divisors of the group \(\mathfrak{K}\). If \(k=mn\), where \(m\), \(n\) denote natural numbers, every number \(\mu\) relatively prime to \(k\) is of course also relatively prime to \(m\), and we will denote by \(\mathfrak{N}\) the collection of all such numbers \(\mu\) that are \(\equiv 1\Mod{m}\); it clearly consists of a certain number of number classes \(\Mod{k}\), which form a group, a divisor of the group \(\mathfrak{K}\). Conversely, if a given number \(\omega\) is relatively prime to \(m\), then in general it does not yet follow that \(\omega\) is also relatively prime to \(k\), but it is easy to see\Fn{The congruence \(\omega_1\equiv\omega\Mod{m}\) is compatible (by D. \Go{en-V94-s180}{§ 180}, II, p. 568) with \(\omega_1\equiv 1\Mod{\varkappa}\), where \(\varkappa\) denotes the product of all primes \(\pi\) that divide \(k\) but do not divide \(m\).} that there are always numbers that are \(\equiv\omega\Mod{m}\) and at the same time \NFolio{C00}{83}relatively prime to \(k\), and if \(\omega_1\) denotes any particular such number, then their totality is represented by the complex of classes \(\mathfrak{N}\omega_1\) contained in the group \(\mathfrak{K}\); if we therefore apply the group symbol defined in \Go{en-C00-s9}{§ 9}, we have
\[(1, \mathfrak{N})=\frac{\varphi'(k)}{\varphi'(m)},\quad (\mathfrak{N}, \mathfrak{K})=\varphi'(m),\]
because to each of the \(\varphi'(m)\) number classes \(\omega\Mod{m}\) there corresponds one and only one complex \(\mathfrak{N}\omega_1\), and because \((1,\penalty300  \mathfrak{N})(\mathfrak{N},\penalty300  \mathfrak{K})=(1,\penalty300  \mathfrak{K})=\varphi'(k)\).\Fn{The same theorems recur in the number theory of every field \(\Omega\) of finite degree when we compare the number classes that refer to any ideal \(\mathfrak{k}\) with the number classes that refer to an ideal \(\mathfrak{m}\) dividing \(\mathfrak{k}\). If \(\Omega\) is the field of the rational numbers, the corresponding theorems form an essential foundation for the whole theory of cyclotomy.}

If \(\mathfrak{R}\), as before, denotes the group of all those \(\varphi(k)\) classes in \(\mathfrak{K}\) that also contain rational numbers \(r\), it is clear that the group \(\mathfrak{R}\mathfrak{N}\) consists entirely of classes whose numbers are congruent to rational numbers modulo \(m\); conversely, if \(\mu\) is relatively prime to \(k\) and at the same time is \(\equiv z\Mod{m}\), where \(z\) is rational, then \(z\) is certainly relatively prime to \(m\). We can therefore choose a number \(r\), also rational and relatively prime to \(k\), such that \(r\equiv z\Mod{m}\), and thus also \(\mu\equiv r\Mod{m}\). By what we have just shown, it follows that \(\mu\) lies in a class of the complex \(\mathfrak{N}r\), and hence also in a class of the group \(\mathfrak{R}\mathfrak{N}\). The group \(\mathfrak{R}\mathfrak{N}\) is thus the \emph{collection} of all classes in \(\mathfrak{K}\) whose numbers are congruent to rational numbers modulo \(m\), and it is also easy to determine the order of this group, that is, the number \((1, \mathfrak{R}\mathfrak{N})\) of classes it contains. Indeed, since \(\varphi(m)\) is the number of rational numbers \(z\) that are incongruent modulo \(m\) and relatively prime to \(m\), and since to each of these numbers \(z\) there corresponds a complex \(\mathfrak{N}r\) of \((1, \mathfrak{N})\) classes in \(\mathfrak{R}\mathfrak{N}\) whose numbers satisfy \(\mu\equiv z\Mod{m}\), we have
\[(1, \mathfrak{R}\mathfrak{N})=\varphi(m)(1, \mathfrak{N})=\varphi(m)\frac{\varphi'(k)}{\varphi'(m)}=\frac{\varphi'(k)}{\varphi''(m)}.\]
Further, since \((1,\penalty300  \mathfrak{R})(\mathfrak{R},\penalty300  \mathfrak{R}\mathfrak{N})=(1,\penalty300  \mathfrak{R}\mathfrak{N})\), and \((1, \mathfrak{R})=\varphi(k)\), we have at the same time
\[(\mathfrak{R}, \mathfrak{R}\mathfrak{N})=\frac{\varphi'(k)}{\varphi(k)\varphi''(m)}=\frac{\varphi''(k)}{\varphi''(m)}.\]
We also reach the same results if we bear in mind that \NFolio{C00}{84}\((\mathfrak{R},\penalty300  \mathfrak{R}\mathfrak{N})=(\mathfrak{R},\penalty300  \mathfrak{N})=(\mathfrak{D},\penalty300  \mathfrak{N})\), where \(\mathfrak{D}\) denotes the greatest common divisor of the groups \(\mathfrak{R}\), \(\mathfrak{N}\); for each class contained in \(\mathfrak{D}\) is represented by a rational number \(r\) relatively prime to \(k\) and at the same time \(\equiv 1\Mod{m}\), so the number of such classes is
\[(1, \mathfrak{D})=\frac{\varphi(k)}{\varphi(m)},\]
and since we must have
\[(1, \mathfrak{D})(\mathfrak{D}, \mathfrak{N})=(1, \mathfrak{N})=\frac{\varphi'(k)}{\varphi'(m)},\]
we again get the above expression for \((\mathfrak{D}, \mathfrak{N})\), and hence for \((\mathfrak{R}, \mathfrak{R}\mathfrak{N})\).

Finally, from the meaning of the group \(\mathfrak{R}\mathfrak{N}\) just established we draw the following further conclusion. If \(\omega\) is again a given number relatively prime to \(m\), and \(\omega_1\) denotes, as above, a particular number relatively prime to \(k\) that is \(\equiv\omega\Mod{m}\), then \(\mathfrak{N}\omega_1\) was the complex of all classes in \(\mathfrak{K}\) whose numbers are also \(\equiv\omega\Mod{m}\); in the same way it is now clear that \(\mathfrak{R}\mathfrak{N}\omega_1\) is the complex of all classes in \(\mathfrak{K}\) whose numbers are \(\equiv z\omega\Mod{m}\), where \(z\) runs through all rational numbers relatively prime to \(m\).

With these preparations, we turn to the proof of the theorem stated above on transforming the sum \(6H\). First we single out the characteristic property of all numbers \(\lambda\) contained in the modules \(k_\nu\): \emph{the greatest common divisor of \(k\) and \(\lambda\) is always a natural number}. Indeed, since \(\lambda\equiv x\nu\Mod{k}\) and \(x\) is rational, and since \(\nu\) is relatively prime to \(k\), the rational greatest common divisor \(n\) (taken positive) of the two rational numbers \(k\), \(x\) is also the greatest common divisor of \(k\) and \(x\nu\), and thus (by D. \Go{en-V94-s180}{§ 180}, p. 566) of \(k\) and \(\lambda\); if we therefore put \(k=mn\), then \(\lambda=\omega n\), where \(\omega\) is \emph{relatively prime to \(m\)}.

Conversely, if such a number \(\lambda=\omega n\) is given, we seek all modules \(k_\nu\) in which \(\lambda\) is contained. The necessary and sufficient condition for \(\lambda\) to be contained in \(k_\nu\) is that there be a rational number \(x\) that satisfies the congruence \(x\nu\equiv\lambda=\omega n\Mod{k}\), and since \(k=mn\) and \(\nu\) is relatively prime to \(k\), \(x\) must first of all be divisible by \(n\), so \(x=ny\). It follows that \(y\nu\equiv\omega\Mod{m}\), and since \(\omega\) is relatively prime to \(m\), the same is true of the rational number \(y\); there are therefore rational numbers \(z\) satisfying the congruence \(yz\equiv 1\Mod{m}\), \NFolio{C00}{85}and it follows that \(\nu\equiv z\omega\Mod{m}\). By the remark above, then, \(\nu\) must belong to a class of the complex \(\mathfrak{R}\mathfrak{N}\omega_1\), where \(\omega_1\) again denotes a number relatively prime to \(k\) that is \(\equiv\omega\Mod{m}\), and conversely it is clear that in that case the number \(\lambda\) is indeed contained in the module \(k_\nu\), since, working backward from \(\nu\equiv z\omega\Mod{m}\), we get \(y\nu\equiv\omega\Mod{m}\), \(x\nu\equiv\omega n=\lambda\Mod{k}\), where \(yz\equiv 1\Mod{m}\) and \(x=ny\). Thus the complex \(\mathfrak{R}\mathfrak{N}\omega_1\) is the \emph{collection} of all number classes \(\nu\) with the property that the given number \(\lambda=\omega n\) is contained in the module \(k_\nu\)\Fn{The same conclusion also follows from the easily proved theorem \(\mathfrak{o}n-k_\nu=nm_\nu\), where \(\mathfrak{o}n-k_\nu\) is the least common multiple of the two modules \(\mathfrak{o}n\), \(k_\nu\), and where \(m_\nu=\mathfrak{o}m+[\nu]=k_\nu m_1\).}, and the number of these distinct modules \(k_\nu\), that is, the number of distinct complexes \(\mathfrak{R}\nu\) contained in the complex \(\mathfrak{R}\mathfrak{N}\omega_1\), is \(=(\mathfrak{R}, \mathfrak{R}\mathfrak{N})=\varphi''(k):\varphi''(m)\). We now have two essentially different cases to consider.

If the given number \(\lambda\) is itself relatively prime to \(k\), then \(n=1\), \(m=k\), \(\mathfrak{N}=1\); the number \(\lambda\) therefore occurs in just one module \(k_\nu=k_\lambda\) and gives rise to just one term \(N(\lambda)^{-s}\) carrying the coefficient \(\psi(\lambda)\), and this term is found in both the first and the second of the sums whose identity we have to prove.

If, on the other hand, \(\lambda\) is \emph{not} relatively prime to \(k\), so that \(n>1\), \(m<k\), then \(\lambda\) contributes nothing at all to the first sum. But because the number \(\lambda\) is contained in \((\mathfrak{R}, \mathfrak{R}\mathfrak{N})\) distinct modules \(k_\nu\), it makes just as many contributions \(\psi(\nu)N(\lambda)^{-s}\) to the second sum. To prove the identity of the two sums in this case too, and thus to prove our theorem, we need only show, for the sum over all these modules \(k_\nu\), that \(\sum\psi(\nu)=0\). For this we appeal to Theorem XVI in \Go{en-C00-s8}{§ 8}, which in our present notation can clearly be stated as follows: in the group \(\mathfrak{N}\) there is a number class \(\mu\) for which \(\psi(\mu)=\varrho\), and thus \emph{not} \(=1\). The group \(\mathfrak{N}\) is therefore \emph{not a divisor}\Fn{Cf. the end of the second note to \Go{en-C00-s9}{§ 9} on p. 80, which contains the essence of the proof above.} of the group \(\psi_0\) defined in \Go{en-C00-s9}{§ 9}, and so the greatest common divisor \(\mathfrak{E}\) of these two groups is a \emph{proper} divisor of \(\mathfrak{N}\), that is, \(\mathfrak{E}\) is different from \(\mathfrak{N}\). Thus \((\mathfrak{E},\penalty300  \mathfrak{N})=(\psi_0,\penalty300  \mathfrak{N})=(\psi_0,\penalty300  \psi_0\mathfrak{N})>1\), and since we must have \((\psi_0,\penalty300  \psi_0\mathfrak{N})(\psi_0\mathfrak{N},\penalty300  \mathfrak{K})=(\psi_0,\penalty300  \mathfrak{K})=3\), it follows that \((\mathfrak{E}, \mathfrak{N})=3\) (and \NFolio{C00}{86}\((\psi_0\mathfrak{N}, \mathfrak{K})=1\), so \(\psi_0\mathfrak{N}=\mathfrak{K}\)). Hence the group \(\mathfrak{N}\) consists of the three distinct complexes \(\mathfrak{E}\), \(\mathfrak{E}\mu\), \(\mathfrak{E}\mu^2\), and on the classes contained in them the character \(\psi\) takes the values \(1\), \(\varrho\), \(\varrho^2\), respectively, while \(\psi(\mu^3)=\psi(\mu)^3=1\), so \(\mathfrak{E}\mu^3=\mathfrak{E}\). If we bear in mind, further, that the group \(\mathfrak{R}\) is (by \Go{en-C00-s9}{§ 9}) a divisor of the group \(\psi_0\), and that the group \(\mathfrak{R}\mathfrak{E}\) is therefore a common divisor of the two groups \(\psi_0\), \(\mathfrak{R}\mathfrak{N}\)\Fn{Clearly \(\mathfrak{R}\mathfrak{E}\) is the \emph{greatest} common divisor of \(\psi_0\), \(\mathfrak{R}\mathfrak{N}\), and this theorem holds in general for any divisors \(\psi_0\), \(\mathfrak{R}\), \(\mathfrak{N}\) of an arbitrary Abelian group \(\mathfrak{K}\), if \(\mathfrak{R}\) is a divisor of \(\psi_0\) and \(\mathfrak{E}\) is the greatest common divisor of \(\psi_0\), \(\mathfrak{N}\). In terminology I recently proposed (\Go{en-Z97-s4}{§ 4} of the paper “Ueber Zerlegungen von Zahlen durch ihre grössten gemeinsamen Theiler” in the Festschrift zur Braunschweiger Naturforscher-Versammlung 1897), this property can be expressed by saying that all the divisors of an arbitrary Abelian group always form a dual group of module type.}, it follows in the same way that the group \(\mathfrak{R}\mathfrak{N}\) consists of the three distinct complexes \(\mathfrak{R}\mathfrak{E}\), \(\mathfrak{R}\mathfrak{E}\mu\), \(\mathfrak{R}\mathfrak{E}\mu^2\), and consequently that the complex \(\mathfrak{R}\mathfrak{N}\omega_1\) consists of the three distinct complexes \(\mathfrak{R}\mathfrak{E}\omega_1\), \(\mathfrak{R}\mathfrak{E}\mu\omega_1\), \(\mathfrak{R}\mathfrak{E}\mu^2\omega_1\). If we now decompose the group \(\mathfrak{R}\mathfrak{E}\) into distinct complexes of the form \(\mathfrak{R}\varepsilon\) (whose number is clearly \(=\varphi''(k):3\varphi''(m)\)), we have also decomposed the complex \(\mathfrak{R}\mathfrak{N}\omega_1\) into distinct complexes \(\mathfrak{R}\nu\); more precisely, \(\nu\) is to run through all the classes \(\varepsilon\omega_1\), \(\varepsilon\mu\omega_1\), \(\varepsilon\mu^2\omega_1\) corresponding to the distinct classes \(\varepsilon\). With this we have also found all the modules \(k_\nu\) that contain the number \(\lambda\). If we now group together the three classes \(\nu\) corresponding to each class \(\varepsilon\), and bear in mind that \(\psi(\varepsilon\omega_1)=\psi(\omega_1)\), \(\psi(\varepsilon\mu\omega_1)=\varrho\psi(\omega_1)\), \(\psi(\varepsilon\mu^2\omega_1)=\varrho^2\psi(\omega_1)\), and that the sum of these three values is consequently \(=0\), it follows that \(\sum\psi(\nu)=0\) for the sum over all the classes \(\nu\) as well, and our theorem above is now fully proved.~---

\Head{\SecMark{C00-s11}{§ 11. Binary Quadratic Forms}§ 11.}
\Head{Binary Quadratic Forms.}
All the \(\varphi''(k)\) distinct modules \(k_\nu=\mathfrak{o}k+[\nu]\) are completely characterized (by D. \Go{en-V94-s187}{§ 187}, pp. 651--657) by having the order \(k_1=[1, k\varrho]\) and satisfying the condition \(\mathfrak{o}k_\nu=\mathfrak{o}\); and since \(k_\mu k_\nu=k_{\mu\nu}\), they form an \emph{Abelian group} under multiplication. Furthermore, since our function \(\psi\) has the same \NFolio{C00}{87}value for all numbers in such a module \(k_\nu\) that are relatively prime to \(k\), we can transfer it unambiguously from the numbers or number classes \(\nu\) to the modules \(k_\nu\) by setting \(\psi(k_\nu)=\psi(\nu)\); the property \(\psi(\mu\nu)=\psi(\mu)\psi(\nu)\) then gives \(\psi(k_\mu k_\nu)=\psi(k_{\mu\nu})=\psi(\mu\nu)=\psi(k_\mu)\psi(k_\nu)\), so that \(\psi\) is now also a \emph{character} of the group just mentioned of all the modules \(k_\nu\). We also have
\[6H=\sum\psi(k_\nu)S(k_\nu),\]
where the sum \(\sum\) is to be taken over all \(\varphi''(k)\) modules \(k_\nu\), and here
\[S(k_\nu)=\sum\frac{1}{N(\lambda)^s},\]
where \(\lambda\) runs through all the numbers of the module \(k_\nu\) except zero.

If we now denote the modules \(k_\nu\) by \(\mathfrak{k}_0\), \(\mathfrak{k}_1\), or \(\mathfrak{k}_2\) according as \(\psi(k_\nu)=\psi(\nu)=1\), \(\varrho\), or \(\varrho^2\), the expression above takes the form
\[6H=\sum S(\mathfrak{k}_0)+\varrho\sum S(\mathfrak{k}_1)+\varrho^2\sum S(\mathfrak{k}_2),\]
where the first, second, and third sums are to be taken over all modules \(\mathfrak{k}_0\), \(\mathfrak{k}_1\), and \(\mathfrak{k}_2\), respectively. The modules \(\mathfrak{k}_0\) form a \emph{group} of their own, which obviously corresponds to the group \(\psi_0\) in \Go{en-C00-s9}{§ 9}; and if we again set \(\varphi''(k)=9k''\) (as in \Go{en-C00-s9}{§ 9}), their number is \(=3k''\), and there are just as many modules \(\mathfrak{k}_1\) and just as many modules \(\mathfrak{k}_2\).

Since the functions \(J\), \(G\), \(H\) of the variable \(s\) defined in \Go{en-C00-s6}{§§ 6}, 7 satisfy the relation \(J=GH\), and since \(J\) and \(G\) are entirely \emph{real}, the same holds for \(H\); it follows that in the preceding expression we must have \(\sum S(\mathfrak{k}_1)=\sum S(\mathfrak{k}_2)\), and consequently
\[6H=\sum S(\mathfrak{k}_0)-\sum S(\mathfrak{k}_1).\]
This is easily confirmed as follows. If \(\nu\) is relatively prime to the rational number \(k\), then so is its conjugate \(\nu'\), and the two modules \(k_\nu=\mathfrak{o}k+[\nu]\), \(k_{\nu'}=\mathfrak{o}k+[\nu']\) are likewise \emph{conjugate} to one another, that is, every number \(\lambda\) of the module \(k_\nu\) is conjugate to a number \(\lambda'\) of the module \(k_{\nu'}\), and conversely. Now, since \(N(\lambda)=N(\lambda')\), we also have \(S(k_\nu)=S(k_{\nu'})\); and since \(\psi(\nu')=\psi(\nu)^2\) (by \Go{en-C00-s7}{§ 7}, X), according as \(k_\nu\) is a module \(\mathfrak{k}_0\), \(\mathfrak{k}_1\), or \(\mathfrak{k}_2\), its conjugate \(k_{\nu'}\) will be a module \(\mathfrak{k}_0\), \(\mathfrak{k}_2\), or \(\mathfrak{k}_1\)\Fn{The same also follows from the theorem \(k_\nu k_{\nu'}=k_{\nu\nu'}=k_1\), which follows from the fact that the number \(\nu\nu'\) is rational and so belongs to a class of the group \(\mathfrak{R}\) (cf. D., pp. 645, 653).}; the modules \(\mathfrak{k}_2\) are therefore precisely all the modules conjugate to the modules \(\mathfrak{k}_1\), and consequently \(\sum S(\mathfrak{k}_1)=\sum S(\mathfrak{k}_2)\), which was to be proved.

\NFolio{C00}{88}A second simplification comes from considering the \emph{equivalent} modules \(k_\nu\). All the modules \(k_\mu\) equivalent to the order \(k_1\) are (by D., p. 655) of the form \(\sigma k_1\), where \(\sigma\) runs through all the units \(\pm 1\), \(\pm\varrho\), \(\pm\varrho^2\); and since multiplication by \((-1)\) takes every module into itself, we need consider only the three modules
\[k_1=\mathfrak{o}k+[1],\quad \varrho k_1=\mathfrak{o}k+[\varrho]=k_\varrho,\quad \varrho^2k_1=\mathfrak{o}k+[\varrho^2]=k_{\varrho^2}.\]
But these three equivalent modules really are \emph{distinct from one another, because \(k>1\)}, and because the three complexes of classes \(\mathfrak{R}\), \(\mathfrak{R}\varrho\), \(\mathfrak{R}\varrho^2\) are consequently distinct. If we denote by \(\mathfrak{S}\) the group of classes represented by the six units \(\sigma\) (all distinct because \(k>2\)), then \(\mathfrak{R}\) and \(\mathfrak{S}\) have the two classes \(\pm 1\) in common, and the group \(\mathfrak{R}\mathfrak{S}\) consists of the three complexes \(\mathfrak{R}\), \(\mathfrak{R}\varrho\), \(\mathfrak{R}\varrho^2\); we also have \((\mathfrak{R}\mathfrak{S}, \mathfrak{K})=3k''\), and we can easily see that to each complex \(\mathfrak{R}\mathfrak{S}\nu\) there corresponds a triple of three distinct modules
\[k_\nu,\quad k_{\nu\varrho}=\varrho k_\nu,\quad k_{\nu\varrho^2}=\varrho^2k_\nu,\]
which are equivalent to one another but to no other module. Now, as \(\lambda\) runs through all the numbers in \(k_\nu\), \(\varrho\lambda\) runs through all the numbers in \(\varrho k_\nu\), and \(\varrho^2\lambda\) through all the numbers in \(\varrho^2k_\nu\). It follows that \(S(k_\nu)=S(k_{\nu\varrho})=S(k_{\nu\varrho^2})\), because \(N(\lambda)=N(\varrho\lambda)=N(\varrho^2\lambda)\); and since, in addition, \(\psi(\sigma)=1\), so that \(\psi(k_\nu)=\psi(k_{\nu\varrho})=\psi(k_{\nu\varrho^2})\), any three such equivalent modules are either all among the modules \(\mathfrak{k}_0\), all among the modules \(\mathfrak{k}_1\), or all among the modules \(\mathfrak{k}_2\). If, then, we keep only one of each three modules \(k_\nu\), \(k_{\nu\varrho}\), \(k_{\nu\varrho^2}\), our equation above becomes
\[2H=\sum{}'S(\mathfrak{k}_0)-\sum{}'S(\mathfrak{k}_1),\]
where the sums \(\sum{}'\) are to be taken over all the \emph{inequivalent} modules \(\mathfrak{k}_0\), \(\mathfrak{k}_1\); each of these two sums therefore consists of \(k''\) terms.

The number of all inequivalent roots \(k_\nu\) of the order is thus \(=3k''\), and equally large (by D., p. 656) is the number of all inequivalent finite modules \(\mathfrak{m}\) of the field \(Q\) whose order is \(\mathfrak{m}^0=k_1=[1, k\varrho]\). This rests essentially on the fact that all ideals (and ideal fractions) of the field \(Q\) (that is, all modules of order \(\mathfrak{o}\)) form only a single class and so are equivalent; or, what amounts to the same thing, that any two numbers \(\eta\), \(\theta\) of the field \(Q\) can always be put, in six distinct ways, in the form \(\eta=\alpha\delta\), \(\theta=\beta\delta\), where \NFolio{C00}{89}\(\alpha\), \(\beta\) are relatively prime integers\Fn{That \(\alpha\), \(\beta\) here and in what follows have quite a different meaning from the one they had in \Go{en-C00-s2}{§§ 2}--5 is hardly likely to cause any confusion.}. Now if \(\mathfrak{m}\) is any finite module of order \(\mathfrak{m}^0=k_1\), it certainly contains two numbers independent of each other and is consequently (by D. \Go{en-V94-s172}{§ 172}, VI) a two-term module \(\mathfrak{m}=[\eta, \theta]=\delta[\alpha, \beta]=\delta\mathfrak{k}\); the module \(\mathfrak{k}=[\alpha, \beta]\), equivalent to \(\mathfrak{m}\), has (by D. \Go{en-V94-s181}{§ 181}, p. 579, or \Go{en-V94-s187}{§ 187}, p. 655) the same order \(\mathfrak{k}^0=\mathfrak{m}^0=k_1\), and since we also have \(\mathfrak{o}\mathfrak{k}=\mathfrak{o}\alpha+\mathfrak{o}\beta=\mathfrak{o}\), the module \(\mathfrak{k}\) is one of the roots \(k_\nu\) of the order \(k_1\), which was to be proved.

To form the sum \(S(k_\nu)=\sum N(\lambda)^{-s}\) corresponding to the module \(k_\nu\), where \(\lambda\) runs through all the numbers in \(k_\nu\) except zero, it is convenient to replace the three-term basis of the module
\[k_\nu=\mathfrak{o}k+[\nu]=[k, k\varrho, \nu]\]
by an irreducible basis, which therefore consists of \emph{two} numbers \(\alpha\), \(\beta\); as is well known, this can be done in infinitely many ways (D. \Go{en-V94-s172}{§ 172}, pp. 517--523). We first note that \(k_\nu\) is a divisor of \(\mathfrak{o}k\) and, since \(\nu\) is relatively prime to \(k\), consists of \(k\) number classes \(\Mod{k}\), with the numbers \(0\), \(\nu\), \(2\nu\ldots(k-1)\nu\) as their representatives; thus, in the notation of the theory of modules,
\[(k_\nu, \mathfrak{o}k)=k,\]
and since \(\mathfrak{o}\) is a divisor of \(k_\nu\), so that \((\mathfrak{o},\penalty300  k_\nu)(k_\nu,\penalty300  \mathfrak{o}k)=(\mathfrak{o},\penalty300  \mathfrak{o}k)=N(k)=k^2\), we also have
\[(\mathfrak{o}, k_\nu)=k.\]
If we now set
\[k_\nu=[\alpha, \beta],\]
it follows from \(\mathfrak{o}k_\nu=\mathfrak{o}\) that \(\alpha\), \(\beta\) are relatively prime, and if we write
\[\alpha=a_1+a_2\varrho,\quad \beta=b_1+b_2\varrho,\]
where \(a_1\), \(a_2\), \(b_1\), \(b_2\) are rational integers, then (by D. \Go{en-V94-s172}{§ 172}, VII, p. 523) the determinant is \(a_1b_2-b_1a_2=\pm(\mathfrak{o}, k_\nu)=\pm k\). Since interchanging the two basis numbers \(\alpha\), \(\beta\) does not change the module \(k_\nu\), we may and shall stipulate that we \emph{always} have
\[a_1b_2-b_1a_2=+k,\]
\NFolio{C00}{90}and accordingly we shall call \(\alpha\) the \emph{first} and \(\beta\) the \emph{second basis number} of \(k_\nu\); with this convention we also have
\[k_\nu=[\alpha, \beta]=[-\alpha, -\beta]=[\beta, -\alpha]=[-\beta, \alpha],\]
and the most general representation is
\[k_\nu=[\alpha_1, \beta_1],\quad \alpha_1=a\alpha+c\beta,\quad \beta_1=b\alpha+d\beta,\]
where \(a\), \(b\), \(c\), \(d\) are four rational integers satisfying the condition
\[ad-bc=+1\]
\Fn{The numbers \(a\), \(b\) are of course not to be confused with the invariants of the cubic field \(K\) in \Go{en-C00-s2}{§§ 2}--9.}. If we introduce the numbers \(\alpha'\), \(\beta'\) conjugate to \(\alpha\), \(\beta\), the module conjugate to \(k_\nu\) is
\[k_{\nu'}=[\alpha', -\beta'].\]
If we also use the familiar notation for composition of substitutions (D. § 55, p. 134), we have
\[\left(\begin{matrix}\alpha, & \beta\\ \alpha', & \beta'\end{matrix}\right)=\left(\begin{matrix}1, & \varrho\\ 1, & \varrho^2\end{matrix}\right)\left(\begin{matrix}a_1, & b_1\\ a_2, & b_2\end{matrix}\right),\]
and on taking determinants we find that the distinction above between the first and second basis numbers is expressed by the equation
\[\alpha\beta'-\beta\alpha'=k(\varrho^2-\varrho)=-k(1+2\varrho)=-k\sqrt{-3},\]
which also shows how, conversely, to determine from \(\alpha\), \(\beta\) the number \(k\), and hence the order \(k_1=[1, k\varrho]\) of the module \([\alpha, \beta]\).

By this last remark the following converse also holds: if two relatively prime numbers \(\alpha\), \(\beta\) satisfy the preceding condition \(\alpha\beta'-\beta\alpha'=k(\varrho^2-\varrho)\), then the module \(\mathfrak{k}=[\alpha, \beta]\) is certainly a root of the order \(k_1=[1, k\varrho]\). Indeed, since \(\alpha\beta'-\beta\alpha'\) does not vanish, it follows first that the basis \(\alpha\), \(\beta\) is irreducible, and thus \(\mathfrak{k}\) has (by D., p. 642) an order \(\mathfrak{k}^0\) of the form \([1, m\varrho]\), where \(m\) is a natural number; and since \(\alpha\), \(\beta\) are relatively prime, it follows that \(\mathfrak{o}\mathfrak{k}=\mathfrak{o}\), so that \(\mathfrak{k}\) is (by D., pp. 651--652) a root of the order \(\mathfrak{k}^0\). By the argument above it follows that \(\alpha\beta'-\beta\alpha'=m(\varrho^2-\varrho)\), and hence \(m=k\), \(\mathfrak{k}^0=[1, k\varrho]\), so that \(\mathfrak{k}\) is one of the modules \(k_\nu\), which was to be proved.

Once we have chosen a definite basis \(\alpha\), \(\beta\) of the module \(k_\nu\), every number \(\lambda\) in \(k_\nu\) can always be represented, and in only one way, in the form
\[\lambda=\alpha x+\beta y,\]
\NFolio{C00}{91}where \(x\) as the first variable and \(y\) as the second independently run through all the rational integers; at the same time
\[N(\lambda)=\lambda\lambda'=(\alpha x+\beta y)(\alpha'x+\beta'y)=Ax^2+Bxy+Cy^2,\]
where for brevity we have set
\[A=\alpha\alpha',\quad B=\alpha\beta'+\beta\alpha',\quad C=\beta\beta',\]
and to the module \(k_\nu\) corresponds the sum
\[S(k_\nu)=\sum\frac{1}{(Ax^2+Bxy+Cy^2)^s},\]
which is to be taken over all pairs \(x\), \(y\) except the pair \(0\), \(0\).

Obviously \(A\), \(C\) are positive and, like \(B\), are rational integers; and since \(\alpha\) is relatively prime to \(\beta\), and hence \(\alpha'\) is relatively prime to \(\beta'\), the numbers \(A\), \(B\), \(C\) can have \emph{no common divisor}. For if \(\pi\) is a prime of the field \(Q\) dividing both \(A\) and \(C\), then of the four numbers \(\alpha\), \(\beta'\), \(\alpha'\), \(\beta\), either only the first two or only the last two are divisible by \(\pi\), and in neither case can \(\pi\) divide \(B\). Since we also have
\[B^2-4AC=(\alpha\beta'-\beta\alpha')^2=-3k^2=D,\]
to each basis \(\alpha\), \(\beta\) of the module \(k_\nu\) there corresponds a definite \emph{positive, primitive binary quadratic form \((A, \frac{1}{2}B, C)\) whose discriminant\Fn{Cf. D. § 145, note on pp. 388--389.} is the fundamental number \(D\) of the cubic field \(K\)} (\Go{en-C00-s4}{§ 4}). But if we replace \(\alpha\), \(\beta\) by the most general basis \(\alpha_1\), \(\beta_1\) given above and denote the corresponding variables, which again run through all the rational integers, by \(x_1\), \(y_1\), it follows from the two representations
\[\lambda=\alpha x+\beta y=\alpha_1x_1+\beta_1y_1\]
that the old and new variables are related by the equations
\[x=ax_1+by_1,\quad y=cx_1+dy_1;\]
thus the substitution \(\left(\begin{smallmatrix}a, & b\\ c, & d\end{smallmatrix}\right)\) takes the form \((A, \frac{1}{2}B, C)\) into the form corresponding to the new basis \(\alpha_1\), \(\beta_1\). All these forms are therefore properly equivalent (D. § 56, p. 136) and make up all the individual forms of a definite \emph{class of forms} \(\mathfrak{F}_\nu\), which corresponds \NFolio{C00}{92}to the module \(k_\nu\). But the same class of forms also corresponds to the other two modules equivalent to \(k_\nu\),
\[k_{\nu\varrho}=\varrho k_\nu=[\alpha\varrho, \beta\varrho],\quad k_{\nu\varrho^2}=\varrho^2k_\nu=[\alpha\varrho^2, \beta\varrho^2],\]
since the numbers \(A\), \(B\), \(C\) obviously remain unchanged if \(\alpha\), \(\beta\) are replaced by \(\alpha\varrho\), \(\beta\varrho\) or by \(\alpha\varrho^2\), \(\beta\varrho^2\) in that order; thus \(\mathfrak{F}_\nu=\mathfrak{F}_{\nu\varrho}=\mathfrak{F}_{\nu\varrho^2}\).

Conversely, if any positive primitive form \((A, \frac{1}{2}B, C)\) with discriminant
\[B^2-4AC=D=-3k^2\]
is given, we ask whether it corresponds, in the above sense, to a basis \(\alpha\), \(\beta\) of a module \(k_\nu=[\alpha, \beta]\). To examine this, we consider the two conjugate numbers, which are obviously integers,
\[\Theta=\frac{B+k\sqrt{-3}}{2}=\frac{B+k}{2}+k\varrho,\quad \Theta'=\frac{B-k\sqrt{-3}}{2}=\frac{B-k}{2}-k\varrho,\]
related to \(A\), \(B\), \(C\), \(k\) by the equations
\[\Theta+\Theta'=B,\quad \Theta\Theta'=AC,\quad \Theta'-\Theta=-k(1+2\varrho).\]
Now for the given form to correspond to the basis \(\alpha\), \(\beta\), it is necessary and sufficient that \(\alpha\), \(\beta\) be relatively prime numbers satisfying the conditions above, \(\alpha\beta'-\beta\alpha'=-k(1+2\varrho)\), \(\alpha\alpha'=A\), \(\alpha\beta'+\beta\alpha'=B\), \(\beta\beta'=C\), and thus the conditions
\[\alpha\alpha'=A,\quad \beta\alpha'=\Theta,\quad \alpha\beta'=\Theta',\quad \beta\beta'=C.\]
The first two of these four conditions, and likewise the last two, first of all determine completely the ratio of the two relatively prime numbers \(\alpha\), \(\beta\) we are looking for from the given numbers \(A\), \(\Theta\), \(\Theta'\), \(C\), in the two forms
\[\frac{\beta}{\alpha}=\frac{\Theta}{A}=\frac{C}{\Theta'},\]
which agree by the relation \(AC=\Theta\Theta'\). Obviously there are always just six distinct pairs of such relatively prime numbers \(\alpha\), \(\beta\); for the two given numbers \(A\), \(\Theta\) have six distinct associated greatest common divisors \(\gamma\) in the field \(Q\), and each gives a corresponding pair of numbers
\[\alpha=\frac{A}{\gamma},\quad \beta=\frac{\Theta}{\gamma}.\]
Once we have made a definite choice of \(\gamma\), and hence of \(\alpha\), \(\beta\), \NFolio{C00}{93}it follows from \(C\alpha=\Theta'\beta\) that \(C\) is divisible by \(\beta\) and likewise \(\Theta'\) by \(\alpha\); we therefore have a decomposition of the form
\[A=\alpha\gamma,\quad \Theta=\beta\gamma,\quad \Theta'=\alpha\delta,\quad C=\beta\delta,\]
where \(\delta\) is a greatest common divisor of \(\Theta'\), \(C\) determined by the choice of \(\gamma\). Passing to the conjugate numbers gives the second decomposition
\[A=\alpha'\gamma',\quad \Theta=\alpha'\delta',\quad \Theta'=\beta'\gamma',\quad C=\beta'\delta',\]
so that \(\alpha'\), as a common divisor of \(A\), \(\Theta\), must divide \(\gamma\). If we set \(\gamma=\alpha'\varepsilon\), it follows from \(A=\alpha\alpha'\varepsilon\) that \(\varepsilon=\varepsilon'\) is a natural number, since the same is true of \(\alpha\alpha'\) and of the first coefficient \(A\) of the positive form \((A, \frac{1}{2}B, C)\); from the two representations of \(\Theta\) we also have \(\beta\gamma=\beta\alpha'\varepsilon=\alpha'\delta'\), hence \(\delta'=\beta\varepsilon\), \(\delta=\beta'\varepsilon\), and the two decompositions above come together in the following one:
\[A=\alpha\alpha'\varepsilon,\quad \Theta=\beta\alpha'\varepsilon,\quad \Theta'=\alpha\beta'\varepsilon,\quad C=\beta\beta'\varepsilon.\]
The natural number \(\varepsilon\) is therefore a common divisor of \(A\), \(C\), \(\Theta\), \(\Theta'\), and hence also of \(B=\Theta+\Theta'\), and since \((A, \frac{1}{2}B, C)\) is a primitive form, it follows that \(\varepsilon=1\), and thus
\[A=\alpha\alpha',\quad \Theta=\beta\alpha',\quad \Theta'=\alpha\beta',\quad C=\beta\beta'.\]
Each of the six pairs of relatively prime numbers \(\alpha\), \(\beta\) derived in this way from the given numbers \(A\), \(\Theta\) really is a basis of a module \(k_\nu\) corresponding to the given form \((A, \frac{1}{2}B, C)\), and there are no other such bases. If we denote one particular basis by \(\alpha\), \(\beta\), they all have the form \(\alpha\sigma\), \(\beta\sigma\), where \(\sigma\) runs through all six units \(\pm 1\), \(\pm\varrho\), \(\pm\varrho^2\), and they always give three distinct but equivalent modules
\[k_\nu=[\alpha, \beta],\quad k_{\nu\varrho}=[\alpha\varrho, \beta\varrho],\quad k_{\nu\varrho^2}=[\alpha\varrho^2, \beta\varrho^2].\]
We can state the result we have reached as follows:

\emph{To each triple of equivalent modules \(k_\nu\), \(k_{\nu\varrho}\), \(k_{\nu\varrho^2}\) there corresponds a definite class \(\mathfrak{F}_\nu\) of properly equivalent quadratic forms of discriminant \(D=-3k^2\), and conversely each such class of forms always corresponds to one and only one such triple of modules. The common number of triples of modules and classes of forms is \(=3k''\).}

As we noted above, to each basis \(\alpha\), \(\beta\) of the module \(k_\nu\) there corresponds a basis \(\alpha'\), \(-\beta'\) of the module \(k_{\nu'}\) conjugate to \(k_\nu\); but if we replace \(\alpha\), \(\beta\) \NFolio{C00}{94}by \(\alpha'\), \(-\beta'\) in that order, the three numbers \(A\), \(B\), \(C\) become \(A\), \(-B\), \(C\), so that to these bases of the modules \(k_\nu\), \(k_{\nu'}\) correspond the two \emph{opposite} forms \((A, \frac{1}{2}B, C)\) and \((A, -\frac{1}{2}B, C)\). At the same time \(k_{\nu'\varrho^2}\) is conjugate to \(k_{\nu\varrho}\), and likewise \(k_{\nu'\varrho}\) to \(k_{\nu\varrho^2}\), and to two such conjugate triples correspond two \emph{opposite classes of forms} \(\mathfrak{F}_\nu\) and \(\mathfrak{F}_{\nu'}\).

For choosing the bases \(\alpha\), \(\beta\) and the corresponding forms \((A, \frac{1}{2}B, C)\) we mention two different rules, each of which has particular advantages of its own. The first is to choose a natural number \(m\) for the first basis number \(\alpha\) (by D. \Go{en-V94-s187}{§ 187}, pp. 652--655); if we then put the second basis number in the form \(\beta=t+n\varrho\), we always have \(mn=k\), and the corresponding form has the coefficients
\[A=m^2,\quad B=m(2t-n),\quad C=t^2-tn+n^2;\]
these forms are a special case of the forms Gauss considers in articles 254 and 255 of the Disquisitiones Arithmeticae (cf. D. §§ 150, 151). By the second rule we always choose the basis so that it corresponds to what is called a \emph{reduced} form \((A, \frac{1}{2}B, C)\), in which \(B\leqq A\leqq C\) in absolute value, and which is easily derived from the first form (art. 171 of the Disqu. Arithm. or D. \Go{en-V94-s164}{§ 164}).

We recall also that (by D. \Go{en-V94-s187}{§ 187}) the \emph{composition of classes of forms} \(\mathfrak{F}_\mu\mathfrak{F}_\nu=\mathfrak{F}_{\mu\nu}\) corresponds to the \emph{multiplication of modules} expressed by \(k_\mu k_\nu=k_{\mu\nu}\), and we go on from this to the following consideration. Since each class of forms \(\mathfrak{F}_\nu\) corresponds to one and only one triple of modules \(k_\nu\), \(k_{\nu\varrho}\), \(k_{\nu\varrho^2}\), which have the same character \(\psi(\nu)\), we can transfer this character unambiguously to the class of forms by setting \(\psi(\mathfrak{F}_\nu)=\psi(k_\nu)=\psi(\nu)\); and since it follows that \(\psi(\mathfrak{F}_\mu\mathfrak{F}_\nu)=\psi(\mathfrak{F}_\mu)\psi(\mathfrak{F}_\nu)\), \(\psi\) is now a \emph{character of the Abelian group} \(\mathfrak{H}\) consisting of the \(3k''\) classes of forms \(\mathfrak{F}\). We denoted above by \(\mathfrak{k}_0\) all the modules \(k_\nu\) whose character satisfies \(\psi(k_\nu)=1\); they form a group consisting of \(k''\) triples, and likewise the corresponding \(k''\) classes of forms make up a \emph{group} \(\mathfrak{G}\), which again corresponds to the group \(\psi_0\) in \Go{en-C00-s9}{§ 9}. We also have \((\mathfrak{G}, \mathfrak{H})=3\), and if we denote by \(\mathfrak{F}_\tau\) a particular class of forms chosen to have character \(=\varrho\), then the full group \(\mathfrak{H}\) of the \(3k''\) classes of forms consists of the three complexes \(\mathfrak{G}\), \(\mathfrak{G}\mathfrak{F}_\tau=\mathfrak{G}_1\), \(\mathfrak{G}\mathfrak{F}_\tau^2=\mathfrak{G}_2\), with characters \(1\), \(\varrho\), \(\varrho^2\), respectively. How, then, is this group \(\mathfrak{G}\) related to our cubic field \(K\)? \NFolio{C00}{95}To answer this question, we consider all the natural primes \(p\) not dividing \(D\) that are \(\equiv 1\Mod{3}\), and modulo which the fundamental number \(D\) is consequently a quadratic residue. Thus in the quadratic field \(Q\) we have \(p=\pi\pi'\), where \(\pi\), \(\pi'\) are two conjugate, essentially distinct primes not dividing \(3k\); these primes are contained respectively in the two conjugate modules \(k_\pi\), \(k_{\pi'}\), and since \(p=N(\pi)=N(\pi')\), the prime \(p\) is \emph{representable} by every form \((A, \frac{1}{2}B, C)\) contained in the two opposite classes of forms \(\mathfrak{F}_\pi\), \(\mathfrak{F}_{\pi'}\). Conversely, since (by D. § 60) every such form representing \(p\) is equivalent to a form \((p, \frac{1}{2}r, q)\), where \(r^2=D+4pq\equiv D\Mod{4p}\), and since, as we showed above, the latter form always corresponds to just three equivalent modules \(k_\nu=[\alpha, \beta]\), where \(\alpha\alpha'=p\), so that \(\alpha\) is associated with \(\pi\) or \(\pi'\) and is consequently also relatively prime to \(k\), we must have \(k_\nu=k_{\sigma\pi}\) or \(=k_{\sigma\pi'}\). Hence the form \((p, \frac{1}{2}r, q)\) belongs to one of the two classes of forms \(\mathfrak{F}_\pi\), \(\mathfrak{F}_{\pi'}\), and the natural prime \(p\) is therefore representable \emph{only} by the forms of these two classes (cf. D. §§ 86, 87). Now the class of forms \(\mathfrak{F}_\pi\) belongs to the complex \(\mathfrak{G}\), \(\mathfrak{G}_1\), or \(\mathfrak{G}_2\), and at the same time the class of forms \(\mathfrak{F}_{\pi'}\) belongs to the complex \(\mathfrak{G}\), \(\mathfrak{G}_2\), or \(\mathfrak{G}_1\), according as \(\psi(\pi)=1\), \(\varrho\), or \(\varrho^2\); but by the definition of the function \(\psi\) in \Go{en-C00-s7}{§ 7} the first of these three cases occurs if and only if \(ab^2\) is a \emph{cubic residue modulo the natural prime \(p\)}, where \(a\), \(b\) are the invariants of the cubic field \(K\). If we do not wish to mention this field \(K\) explicitly, the result we have reached is the following

\textbf{Theorem.} \emph{If at least one of the two natural numbers \(a\), \(b>1\), if moreover \(ab\) is divisible by no square of a natural prime, and if we further set \(k=3ab\) or \(=ab\) according as \((a^2-b^2)\) is not divisible or is divisible by \(9\), then the number of all inequivalent positive primitive binary quadratic forms \((A, \frac{1}{2}B, C)\) of discriminant \(B^2-4AC=D=-3k^2\) is always a multiple \(3k''\) of \(3\), and one third of the classes of forms they represent make up a composition group \(\mathfrak{G}\) characterized by the following property: If \(p\) is any natural prime that is \(\equiv 1\Mod{3}\) and does not divide \(D\), then the \(k''\) forms of the group \(\mathfrak{G}\) represent all and only those primes \(p\) modulo which \(ab^2\), and hence also \(a^2b\), is a cubic residue, while the forms of the remaining \(2k''\) classes represent all and only those primes \(p\) modulo which \(ab^2\) is a cubic non-residue.}

\NFolio{C00}{96}But if we wish to bring out the significance of the quadratic forms for the cubic field \(K\), we recall that (by \Go{en-C00-s5}{§ 5}), according as \(ab^2\) is a cubic residue or non-residue modulo the natural prime \(p\), that prime is divisible in the field \(K\) by three distinct prime ideals of the first degree or is itself a prime of the third degree, and we get the following\Fn{I have chosen to state this fundamental theorem in a form that I believe holds for \emph{all} cubic fields without exception, even for the cyclotomic fields; but so far I have not succeeded in finding a general proof of this theorem. The decomposition of all other primes \(p\) into prime ideals, on the other hand, presents no considerable difficulty.}

\textbf{Theorem.} \emph{If \(D\) is the fundamental number of a cubic field \(K\), then the number of classes into which the primitive binary quadratic forms of discriminant \(D\) fall is a multiple of \(3\), and one third of these classes form a composition group \(\mathfrak{G}\) characterized by the following property: If \(p\) is any natural prime that does not divide \(D\) and modulo which \(D\) is a quadratic residue, then \(p\) in the field \(K\) is divisible by three distinct prime ideals or is itself a prime, according as \(p\) is or is not representable by a form of the group \(\mathfrak{G}\).}

On one of the papers left by Gauss that were sent to me—probably in 1860—for inspection but not for publication, there was a remark on cubic residues that reads as follows in my transcription:

\Center{\emph{Obseruatio venustissima inductione facta.\Qm{28}}}\Qt{28}{“A most charming observation made by induction. \(2\) is a cubic residue or non-residue modulo a prime \(p\) of the form \(3n+1\), according as \(p\) is representable by the form \(xx+27yy\) or by \(4xx+2xy+7yy\). \(3\) is a residue or non-residue according as \(p\) is representable by \(xx+243yy\) or \(4xx+2xy+61yy\), or instead by \(7xx+6xy+36yy\) or \(9xx+6xy+28yy\). \(5\) is a residue if \(p\) is representable by \((1, 0, 675)\), \((25, 0, 27)\), \((13, 1, 52)\), or \((4, 1, 169)\), and a non-residue if \(p\) is representable by \((7, 2, 97)\), \((9, 3, 76)\), \((19, 3, 36)\), \((25, 5, 28)\), \((25, 10, 31)\), or \((27, 9, 28)\).”}
\(2\) \emph{est Residuum vel non residuum cubicum numeri primi \(p\) formae \(3n+1\), prout \(p\) repraesentabilis est per formam}
\[\begin{gathered}xx+27yy\\ \text{\emph{vel} }4xx+2xy+7yy.\end{gathered}\]

\(3\) \emph{est Residuum vel non residuum, prout \(p\) repraesentabilis est per}
\[\begin{gathered}xx+243yy\text{ \emph{aut} }4xx+2xy+61yy\\ \text{\emph{vel} }7xx+6xy+36yy\text{ \emph{aut} }9xx+6xy+28yy.\end{gathered}\]
\[\begin{array}{ccc}5\text{ \emph{est Residuum}} & & \text{\emph{Nonresiduum}}\\ \left.\begin{array}{r}(1, 0, 675)\\ (25, 0, 27)\\ (13, 1, 52)\\ (4, 1, 169)\end{array}\right\} & \begin{array}{c}\text{\emph{si}}\\ p\\ \text{\emph{reprae-}}\\ \text{\emph{senta-}}\\ \text{\emph{tur per}}\end{array} & \left\{\begin{array}{r}(7, 2, 97)\\ (9, 3, 76)\\ (19, 3, 36)\\ (25, 5, 28)\\ (25, 10, 31)\\ (27, 9, 28)\end{array}\right.\end{array}\]

\NFolio{C00}{97}In these theorems we must no doubt see the earliest discoveries Gauss made in the domain of cubic (and biquadratic) residues, discoveries that soon led him to extend the concept of the integer (cf. \Go{en-C00-s7}{§ 7}).

Before I had even come across this remarkable fragment, I had found the \emph{first} of these three theorems in an attempt to carry over to the theory of cubic residues the method by which Gauss determines the biquadratic character of the number \(2\) (Theoria residuorum biquadraticorum I, arts. 15--23). The proof, which I presented in a lecture on algebra in Göttingen on January 7, 1858, in fact follows very simply from article 358 of the Disquisitiones Arithmeticae. To see this, let us keep the notation used there, so that \(n\) is a natural prime \(\equiv 1\Mod{3}\); Gauss then shows that we always have
\[4n=MM+27NN\]
and that, if we choose \(M\equiv 1\Mod{3}\), we have at the same time
\[9a=n+1+M,\]
where \(a-1=(\mathfrak{K}\mathfrak{K})\) is the number of incongruent cubic residues \(z\) modulo \(n\) with the property that \((z+1)\) is also a cubic residue modulo \(n\). Now if we set \(z+1\equiv z_1\Mod{n}\) and recall that the number \((-1)\) is always a cubic residue modulo \(n\), it follows from \(-z_1+1\equiv -z\Mod{n}\) that the number \((-z_1)\) has the same property as \(z\). We can therefore arrange all these \((a-1)\) number classes \(z\) in a series of pairs \(z\) and \((-z-1)\), so that \(a-1\) will be even unless the two numbers happen to belong to the same class, that is, unless \(2z\equiv -1\Mod{n}\); this happens if and only if the number \(2\) is itself a cubic residue modulo \(n\), and since in this case it happens for only a single class \(z\), it follows that \(a\) is even or odd according as the number \(2\) is a cubic residue or non-residue modulo \(n\)\Fn{More generally, the meaning of Gauss's numbers \(b=(\mathfrak{K}\mathfrak{K}')\), \(c=(\mathfrak{K}\mathfrak{K}'')\), which cannot both be odd, shows that the number \(2\) belongs to the complex \(\mathfrak{K}\) or \(\mathfrak{K}'\) or \(\mathfrak{K}''\) according as \(a\equiv b\equiv c\equiv 0\) or \(a+1\equiv b+1\equiv c\equiv 0\) or \(a+1\equiv b\equiv c+1\equiv 0\Mod{2}\).}. Since moreover \(a\equiv M\equiv N\Mod{2}\) always holds, it follows that in the first case, and only in that case, the prime \NFolio{C00}{98}\(n\) is representable by the principal form \((1, 0, 27)=xx+27yy\); but if \(2\) is a cubic non-residue modulo \(n\), then \(n\) must be representable by the other two reduced forms \((4, \pm 1, 7)=4xx\pm 2xy+7yy\) of determinant \(-27\) or discriminant \(-108\). This completes the proof of the theorem above, and we can easily see that it agrees with our general theory, since the invariants of the cubic field \(K_1\) generated by the number \(\sqrt[3]{2}\) are the numbers \(2\) and \(1\), from which \(k=6\), \(k''=1\) follows.

Below \(100\) there are only two primes \(n\) or \(p\) modulo which the number \(2\) is a cubic residue, namely
\[31=2^2+27\cdot 1^2,\quad 43=4^2+27\cdot 1^2,\]
and if \(t\) is an arbitrary number, we have
\[\begin{aligned}t^3-2&\equiv(t-4)(t-7)(t+11)\Mod{31},\\ t^3-2&\equiv(t+9)(t+11)(t-20)\Mod{43},\end{aligned}\]
as we can easily find with the help of Jacobi's Canon Arithmeticus.

If we now turn to the other two theorems to compare them with our theory as well, it is again convenient to add to each reduced form given by Gauss its opposite, unless it is a two-sided form (a forma anceps\Qm{29}\Qt{29}{“two-sided form”}). In the \emph{second} theorem, which deals with the cubic character of the number \(3\), the system of forms of \emph{determinant} \(-243\) must also be completed by adding the two forms \((13, \pm 2, 19)\) missing above, and for brevity we will set (as in \Go{en-C00-s12}{§ 12} below)
\[\begin{array}{rrr}(1, 0, 243)=(00), & (7, -3, 36)=(10), & (7, 3, 36)=(20),\\ (4, 1, 61)=(01), & (9, 3, 28)=(11), & (13, -2, 19)=(21),\\ (4, -1, 61)=(02), & (13, 2, 19)=(12), & (9, -3, 28)=(22).\end{array}\]
This is what the notation means. Each form \((yz)\), where the two numbers \(y\), \(z\) may be replaced by any numbers congruent to them modulo \(3\), is also to serve as the symbol for the class of forms it represents; the class formed by composing the classes \((y_1z_1)\) and \((y_2z_2)\) is then given by
\[(y_1z_1)(y_2z_2)=(yz),\quad\text{ where }y\equiv y_1+y_2,\quad z\equiv z_1+z_2\Mod{3},\]
and hence we also have
\[(yz)=(10)^y(01)^z,\quad (10)^3=(01)^3=(00).\]
\NFolio{C00}{99}Gauss's theorem says that the number \(3\) is a cubic residue or non-residue modulo the natural prime \(p\) according as \(p\) is or is not representable by one of the three forms \((00)\), \((01)\), \((02)\). The smallest primes representable by the forms \((00)\), \((01)\) are
\[307=8^2+243.1^2,\quad 61=4.0^2+2.0.1+61.1^2,\]
and we have
\[\begin{aligned}t^3-3&\equiv(t+79)(t+113)(t+115)\Mod{307}\\ t^3-3&\equiv(t-4)(t-5)(t+9)\Mod{61}.\end{aligned}\]

If we now compare this second theorem of Gauss with our theory, we find the following. The invariants of the field \(K_2\) generated by the number \(\sqrt[3]{3}\) are the numbers \(3\), \(1\), and since we therefore have \(k=9\), \(k''=1\), the three reduced forms
\[(1, \frac{1}{2}, 61),\quad (7, \pm\frac{3}{2}, 9)\]
of \emph{discriminant} \(-243\) must already suffice to decide the cubic character of the number \(3\); the group denoted above by \(\mathfrak{G}\) consists of the principal class \((1, \frac{1}{2}, 61)\) alone, and the number \(3\) is therefore a cubic residue modulo all and only those primes \(p\) representable by this form. In fact we again have
\[307=7^2+7.2+61.2^2,\quad 61=0^2+0.1+61.1^2,\]
and it is easy to see that Gauss's theorem agrees completely with ours. This rests on the general theorems that relate forms of different \emph{orders}; each group \(\mathfrak{G}\) within the full group \(\mathfrak{H}\) of all forms of discriminant \(D\) gives a corresponding group \(\mathfrak{G}'\) within the full group \(\mathfrak{H}'\) of all forms whose discriminant \(D'\) is any square multiple \(De^2\) of \(D\), and the number \((\mathfrak{G}', \mathfrak{H}')\) remains invariant, \(=(\mathfrak{G}, \mathfrak{H})\), because every class of forms of discriminant \(D\) splits into the same number of classes of forms of discriminant \(D'\)\Fn{Cf. D. §§ 150, 151, 187 and the note above to \Go{en-C00-s10}{§ 10} on p. 83.}. Every such group \(\mathfrak{G}'\) \emph{derived} from a group \(\mathfrak{G}\) can be recognized by the fact that it contains the group of all the classes of forms of discriminant \(D'\) that, when composed with the principal class of discriminant \(D\), yield this same principal class. In our case \(e=2\), \(D=-3(9)^2\), \(D'=-3(18)^2\), and each group of three classes of forms \((yz)\) \NFolio{C00}{100}of the latter discriminant gives, by composition with the class \((1, \frac{1}{2}, 61)\), one class of discriminant \(D\), as can be indicated in a readily intelligible way by
\[\begin{aligned}\{(00), (01), (02)\}(1, \frac{1}{2}, 61)&=(1, \frac{1}{2}, 61)\\ \{(10), (11), (12)\}(1, \frac{1}{2}, 61)&=(7, -\frac{3}{2}, 9)\\ \{(20), (21), (22)\}(1, \frac{1}{2}, 61)&=(7, \frac{3}{2}, 9)\end{aligned}\]
or by
\[(yz)(1, \frac{1}{2}, 61)=(7, -\frac{3}{2}, 9)^y.\]

For the same reason we could reverse the procedure and recast Gauss's \emph{first} theorem, replacing each of the forms of discriminant \(D=-3(6)^2\) by three forms of discriminant \(D'=-3(18)^2\) to decide the cubic character of the number \(2\); indeed, we have
\[\begin{aligned}\{(00), (11), (22)\}(1, 0, 27)&=(1, 0, 27)\\ \{(01), (12), (20)\}(1, 0, 27)&=(4, -1, 7)\\ \{(02), (10), (21)\}(1, 0, 27)&=(4, 1, 7)\end{aligned}\]
or
\[(yz)(1, 0, 27)=(4, -1, 7)^{2y+z},\]
and the number \(2\) is a cubic residue or non-residue modulo a prime \(p\) according as that prime is or is not representable by one of the three forms \((00)\), \((11)\), \((22)\). Thus, for example, the two primes \(31\) and \(43\) mentioned above, modulo which \(2\) is a cubic residue, are represented by the form \((11)=(9, 3, 28)\):
\[31=9.1^2+6.1.(-1)+28.(-1)^2,\quad 43=9.1^2+6.1.1+28.1^2.\]

It is much the same with Gauss's \emph{third} theorem: it uses the \(18\) forms of discriminant \(D'=-3(30)^2\) to decide the question for the number \(5\), whereas by our theory the \(6\) forms of discriminant \(D=-3(15)^2\) are already enough. To show clearly how the former \(18\) forms compose with one another (as we did for the second theorem), let us denote them all by \((yz)\), where \(z\) is again taken modulo \(3\), but \(y\) is now taken modulo \(6\); if we set
\[(10)=(7, 2, 97),\quad (01)=(4, 1, 169),\quad (yz)=(10)^y(01)^z,\]
then
\[(60)=(03)=(00),\]
\NFolio{C00}{101}and further
\[\begin{array}{rrr}(00)=(1, 0, 675), & (01)=(4, 1, 169), & (02)=(4, -1, 169)\\ (10)=(7, 2, 97), & (11)=(27, -9, 28), & (12)=(25, 5, 28)\\ (20)=(19, 3, 36), & (21)=(25, 10, 31), & (22)=(9, -3, 76)\\ (30)=(25, 0, 27), & (31)=(13, 1, 52), & (32)=(13, -1, 52)\\ (40)=(19, -3, 36), & (41)=(9, 3, 76), & (42)=(25, -10, 31)\\ (50)=(7, -2, 97), & (51)=(25, -5, 28), & (52)=(27, 9, 28).\end{array}\]
The composition of these classes of forms with the principal class \((1, \frac{1}{2}, 169)\) can be written as
\[\begin{aligned}\{(00), (01), (02)\}(1, \frac{1}{2}, 169)&=(1, \frac{1}{2}, 169)\\ \{(10), (11), (12)\}(1, \frac{1}{2}, 169)&=(7, -\frac{5}{2}, 25)\\ \{(20), (21), (22)\}(1, \frac{1}{2}, 169)&=(9, -\frac{3}{2}, 19)\\ \{(30), (31), (32)\}(1, \frac{1}{2}, 169)&=(13, \frac{1}{2}, 13)\\ \{(40), (41), (42)\}(1, \frac{1}{2}, 169)&=(9, \frac{3}{2}, 19)\\ \{(50), (51), (52)\}(1, \frac{1}{2}, 169)&=(7, \frac{5}{2}, 25)\end{aligned}\]
or, more briefly, as
\[(yz)(1, \frac{1}{2}, 169)=(7, -\frac{5}{2}, 25)^y.\]
The number \(5\) is a cubic residue modulo the prime \(p\) if and only if \(p\) is representable by one of the two two-sided forms
\[(1, \frac{1}{2}, 169),\quad (13, \frac{1}{2}, 13);\]
obviously \(13\) is the smallest such prime, and it is representable by the forms \((31)\), \((32)\); we also have
\[t^3-5\equiv(t+2)(t+5)(t+6)\Mod{13}.\]

The \(18\) forms \((yz)\) of discriminant \(D'=-3(30)^2\) also decide the cubic character of the number \(2\), since they arise six at a time from a form of discriminant \(D=-3(6)^2\); from
\[(10)(1, 0, 27)=(01)(1, 0, 27)=(4, 1, 7)\]
it follows that
\[(yz)(1, 0, 27)=(4, 1, 7)^{y+z},\]
so that to the principal class \((1, 0, 27)\) there corresponds the group of six classes \((00)\), \((12)\), \((21)\), \((30)\), \((42)\), \((51)\), which are the powers of the class \((12)\) or \((51)\), and the number \(2\) is a cubic residue modulo the prime \(p\) if and only if \(p\) is representable by a form of this group. Thus, for example, the prime \(43\) mentioned above is represented by the two forms \((12)\), \NFolio{C00}{102}\((51)\), and the prime \(31\) by the two forms \((21)\), \((42)\).~---

We have just used Gauss's three theorems to show how the cubic character of a number \(ab^2\), which by our theory depends on the forms of discriminant \(D=-3k^2\), can also be determined by the forms of any discriminant \(D'=De^2=-3(ke)^2\) that is a square multiple of \(D\). But it also follows from the definition of the function \(\psi\) in \Go{en-C00-s7}{§ 7} and from theorem XVI in \Go{en-C00-s8}{§ 8}, as the reader will easily find, that the fundamental number \(D\) of the cubic field \(K\) really is the \emph{smallest} discriminant in absolute value whose forms settle the question; this adds an essential point to the general theorem stated above in two forms. More important still is the fact that the transformation of the function \(H\) proved in \Go{en-C00-s10}{§ 10} would \emph{not} hold if, instead of the modules \(k_\nu\), to which the classes of forms \(\mathfrak{F}_\nu\) of discriminant \(D\) correspond, we were to introduce modules \((ke)_\nu\) corresponding to forms of discriminant \(D'=De^2\) larger in absolute value. This too rests on theorem XVI in \Go{en-C00-s8}{§ 8}, but here we will content ourselves with showing the fact in the following examples.

\Head{\SecMark{C00-s12}{§ 12. Examples}§ 12.}
\Head{Examples.}
At the end of \Go{en-C00-s4}{§ 4} we already pointed out that a (real) pure cubic field \(K\) is not in general completely determined by its fundamental number \(D=-3k^2\), so that distinct fields \(K\) may correspond to the same value of the natural number \(k\). All these fields \(K\) then have the same system of modules \(k_\nu\) of the quadratic field \(Q\) (in \Go{en-C00-s10}{§ 10}) and the same system \(\mathfrak{H}\) of binary forms (in \Go{en-C00-s11}{§ 11}); but these fields \(K\) will always differ from one another in the corresponding function \(\psi\) (in \Go{en-C00-s7}{§ 7}), and consequently in the group \(\mathfrak{G}\) (in \Go{en-C00-s11}{§ 11}), which consists of one third of the group \(\mathfrak{H}\). According to the table in \Go{en-C00-s2}{§ 2} this first happens for the value \(k=18\), to which the two fields \(K_4\) and \(K_5\) generated by the numbers \(\sqrt[3]{6}\) and \(\sqrt[3]{12}\) correspond. And since the number \(18\) is divisible by the first two values \(6\) and \(9\) of \(k\) in the table, the study of the case \(k=18\) will also encompass the theory of the fields \(K_1\) and \(K_2\) generated by the numbers \(\sqrt[3]{2}\) and \(\sqrt[3]{3}\), which \NFolio{C00}{103}we have just been considering in \Go{en-C00-s11}{§ 11}; working out this example will therefore be especially instructive.

The first thing, by \Go{en-C00-s9}{§ 9}, is to set out clearly all the integers \(\mu\) of the quadratic field \(Q\) that are relatively prime to the modulus \(k=18\); since \(2\) and \(3\) are the only natural primes dividing \(18\), we have
\[\begin{gathered}\varphi(k)=\varphi(18)=18(1-\frac{1}{2})(1-\frac{1}{3})=6,\\ \varphi''(k)=9k''=\varphi''(18)=18(1-\frac{-1}{2})(1-\frac{0}{3})=27,\end{gathered}\]
hence \(k''=3\), and the number of incongruent numbers \(\mu\) is
\[\varphi'(k)=\varphi(k)\varphi''(k)=\varphi'(18)=162=2\cdot 3^4.\]
The group \(\mathfrak{K}\) of these number classes \(\mu\) can be represented by
\[\mu\equiv 5^w\varrho^x(4-3\varrho)^y(1+9\varrho)^z\Mod{18},\]
where the exponent \(w\) is taken modulo \(6\), but the exponents \(x\), \(y\), \(z\) are taken modulo \(3\), because
\[5^6\equiv\varrho^3\equiv(4-3\varrho)^3\equiv(1+9\varrho)^3\equiv 1\Mod{18}.\]
We can easily see that this representation is exhaustive and essentially unique from the fact that it is made up of the following two representations:
\[\begin{gathered}\mu\equiv(-1)^w\varrho^x\cdot 4^w(4-3\varrho)^y\Mod{9},\\ \mu\equiv\varrho^{x+y+2z}\Mod{2}.\end{gathered}\]
The former agrees with the one given in \Go{en-C00-s8}{§ 8}, p. 70, and serves to determine the exponents \(w\Mod{6}\), \(x\Mod{3}\), and \(y\Mod{3}\) from the given number \(\mu\), while the latter gives the number \(z\Mod{3}\); at the same time, \Go{en-C00-s8}{§ 8}, p. 70 gives
\[\left(\frac{3}{\mu}\right)=\varrho^{2y}.\]
If we further set
\[\sigma=\varrho^{2x},\]
this unit satisfies the condition \(\sigma\mu\equiv\pm 1\Mod{3}\), and we also have
\[\sigma\mu\equiv\varrho^{y+2z}\Mod{2}.\]
Now, since the number \(2\) is also a prime in the field \(Q\), and \(N(2)=4=3\cdot 1+1\), the definition of the cubic character in \Go{en-C00-s7}{§ 7} also gives
\[\left(\frac{\sigma\mu}{2}\right)=\varrho^{y+2z}.\]
\NFolio{C00}{104}Finally, we note that the representation above of the numbers \(\mu\Mod{18}\) also gives the representation
\[\mu'\equiv 5^w\varrho^{2x}(4-3\varrho)^{2y}(1+9\varrho)^{2z}\Mod{18}\]
of the conjugate numbers \(\mu'\), since \(4-3\varrho^2\equiv(4-3\varrho)^2\), and \(1+9\varrho^2\equiv(1+9\varrho)^2\Mod{18}\).

If we now proceed to determine the \(27\) modules \(k_\mu\) by the rules of \Go{en-C00-s10}{§§ 10}, 11, we note first that the group \(\mathfrak{R}\) of classes also containing rational numbers consists of the \(6\) classes
\[5^w\equiv 1, 5, 7, 17, 13, 11\Mod{18},\]
and the group \(\mathfrak{R}\mathfrak{S}\) (in \Go{en-C00-s11}{§ 11}, p. 88) of the \(18\) classes \(5^w\varrho^x\). We will therefore get all the modules \(k_\mu\), and each just once, if in the representation above we always set \(w=0\) while letting each of the numbers \(x\), \(y\), \(z\) run through its three values. Since these \(27\) modules fall into \(9\) triples of the form \(k_\mu\), \(k_{\mu\varrho}\), \(k_{\mu\varrho^2}\), each corresponding to a complex \(\mathfrak{R}\mathfrak{S}\mu\), and since for our purpose we need only one of each three such equivalent modules, we may also set \(x=0\) and get the following table, which we will explain at once:
\[\begin{array}{c|c|r|l|l|l|c|c|c|c}y & z & \mu & (18)_\mu & 9_\mu & 6_\mu & \psi_1 & \psi_2 & \psi_4 & \psi_5\\ \hline\hline 0 & 0 & 1 & 1,18\varrho & 1,9\varrho & 1,6\varrho & 1 & 1 & 1 & 1\\ 1 & 0 & 4+15\varrho & 6,2+3\varrho & 3,2+3\varrho & 2,3\varrho & \varrho & \varrho^2 & 1 & \varrho\\ 2 & 0 & 7+3\varrho & 6,1+3\varrho & 3,1+3\varrho & 2,1+3\varrho & \varrho^2 & \varrho & 1 & \varrho^2\\ 0 & 1 & 1+9\varrho & 2,1+9\varrho & 1,9\varrho & 2,1+3\varrho & \varrho^2 & 1 & \varrho^2 & \varrho\\ 1 & 1 & 13+6\varrho & 3,1+6\varrho & 3,2+3\varrho & 1,6\varrho & 1 & \varrho^2 & \varrho^2 & \varrho^2\\ 2 & 1 & 16+3\varrho & 6,4+3\varrho & 3,1+3\varrho & 2,3\varrho & \varrho & \varrho & \varrho^2 & 1\\ 0 & 2 & 10+9\varrho & 2,9\varrho & 1,9\varrho & 2,3\varrho & \varrho & 1 & \varrho & \varrho^2\\ 1 & 2 & 13+15\varrho & 6,5+3\varrho & 3,2+3\varrho & 2,1+3\varrho & \varrho^2 & \varrho^2 & \varrho & 1\\ 2 & 2 & 7+12\varrho & 3,2+6\varrho & 3,1+3\varrho & 1,6\varrho & 1 & \varrho & \varrho & \varrho\end{array}\]

The numbers \(y\), \(z\) in the first two columns, together with \(w=x=0\), determine the number class \(\mu\Mod{18}\) in the third column, and the next column gives a two-term basis for the corresponding module \((18)_\mu=[18, 18\varrho, \mu]\), with a natural number as its first term; by the familiar rules (D. \Go{en-V94-s172}{§ 172}, pp. 519--520) this basis is always \NFolio{C00}{105}easy to find. The \(9\) modules \((18)_\mu\) form a group, and the law of their multiplication follows from their representation
\[(18)_\mu=[6, 2+3\varrho]^y[2, 1+9\varrho]^z.\]
The binary quadratic forms \((A, \frac{1}{2}B, C)\) of discriminant \(-3(18)^2\) corresponding to the module bases given here (\Go{en-C00-s11}{§ 11}) are not reduced, but there is no difficulty (by D. § 64) in forming the equivalent reduced forms, which are identical with the forms we denoted by \((yz)\) in \Go{en-C00-s11}{§ 11} when discussing Gauss's \emph{second} theorem. In the fifth and sixth columns we find two-term bases for the modules determined by the number \(\mu\),
\[\begin{aligned}9_\mu&=[9, 9\varrho, \mu]=(18)_\mu[1, 9\varrho]=(18)_\mu 9_1,\\ 6_\mu&=[6, 6\varrho, \mu]=(18)_\mu[1, 6\varrho]=(18)_\mu 6_1,\end{aligned}\]
and the corresponding classes of forms of discriminants \(-3\cdot 9^2\) and \(-3\cdot 6^2\) result from composing the forms \((yz)\) with the forms \((1, \frac{1}{2}, 61)\) and \((1, 0, 27)\), as we likewise discussed in \Go{en-C00-s11}{§ 11}.

Finally, the last four columns contain the values of the characters \(\psi(\mu)\) for the pure cubic fields \(K_1\), \(K_2\), \(K_4\), \(K_5\) generated by \(\sqrt[3]{2}\), \(\sqrt[3]{3}\), \(\sqrt[3]{6}\), \(\sqrt[3]{12}\), which correspond to rows \(1\), \(2\), \(4\), \(5\) of the table in \Go{en-C00-s2}{§ 2}. Since all four fields are of the first kind, we are to use formula XI in \Go{en-C00-s8}{§ 8} (p. 72), so that
\[\psi(\mu)=\left(\frac{3}{\mu}\right)^{u+2v}\left(\frac{\sigma\mu}{a_1b_1^2}\right),\]
where the unit \(\sigma\) must satisfy the condition \(\sigma\mu\equiv\pm 1\Mod{3}\), and the numbers \(u\), \(v\), \(a_1\), \(b_1\) must be determined from the invariants \(a\), \(b\) of the field \(K\) so that
\[a=3^u\cdot a_1,\quad b=3^v\cdot b_1,\]
and neither \(a_1\) nor \(b_1\) is divisible by \(3\). The unit \(\sigma\) has already been determined above for each number \(\mu\), and at the same time
\[\left(\frac{3}{\mu}\right)=\varrho^{2y},\quad \left(\frac{\sigma\mu}{2}\right)=\varrho^{y+2z};\]
\NFolio{C00}{106}from this we find the following for our four fields:
\[\begin{gathered}\text{Field }K_1;\quad k=6;\quad k''=1.\\ a=2, b=1;\quad u=0, v=0;\quad a_1=2, b_1=1,\\ \psi_1(\mu)=\left(\frac{\sigma\mu}{2}\right)=\varrho^{y+2z}.\end{gathered}\]
\[\begin{gathered}\text{Field }K_2;\quad k=9;\quad k''=1.\\ a=3, b=1;\quad u=1, v=0;\quad a_1=1, b_1=1;\\ \psi_2(\mu)=\left(\frac{3}{\mu}\right)=\varrho^{2y}.\end{gathered}\]
\[\begin{gathered}\text{Field }K_4;\quad k=18;\quad k''=3.\\ a=6, b=1;\quad u=1, v=0;\quad a_1=2, b_1=1;\\ \psi_4(\mu)=\left(\frac{3}{\mu}\right)\left(\frac{\sigma\mu}{2}\right)=\varrho^{2z}.\end{gathered}\]
\[\begin{gathered}\text{Field }K_5;\quad k=18;\quad k''=3.\\ a=3, b=2;\quad u=1, v=0;\quad a_1=1, b_1=2;\\ \psi_5(\mu)=\left(\frac{3}{\mu}\right)\left(\frac{\sigma\mu}{4}\right)=\left(\frac{3}{\mu}\right)\left(\frac{\sigma\mu}{2}\right)^2=\varrho^{y+z}.\end{gathered}\]

Now that we have filled in the last four columns of our table, we can read off from these values of \(\psi\) the (inequivalent) modules \(\mathfrak{k}_0\), \(\mathfrak{k}_1\), \(\mathfrak{k}_2\), for which \(\psi(\mathfrak{k}_0)=1\), \(\psi(\mathfrak{k}_1)=\varrho\), \(\psi(\mathfrak{k}_2)=\varrho^2\), and of which there is the same number, \(=k''\), of each kind:
\[\begin{gathered}\text{Field }K_1.\\ \mathfrak{k}_0=[1, 6\varrho],\quad \mathfrak{k}_1=[2, 3\varrho],\quad \mathfrak{k}_2=[2, 1+3\varrho].\end{gathered}\]
\[\begin{gathered}\text{Field }K_2.\\ \mathfrak{k}_0=[1, 9\varrho],\quad \mathfrak{k}_1=[3, 1+3\varrho],\quad \mathfrak{k}_2=[3, 2+3\varrho]\end{gathered}\]
\[\begin{gathered}\text{Field }K_4.\\ \begin{aligned}\mathfrak{k}_0&=[1, 18\varrho], [6, 1+3\varrho], [6, 2+3\varrho]\\ \mathfrak{k}_1&=[2, 9\varrho], [3, 2+6\varrho], [6, 5+3\varrho]\\ \mathfrak{k}_2&=[2, 1+9\varrho], [3, 1+6\varrho], [6, 4+3\varrho].\end{aligned}\end{gathered}\]
\[\begin{gathered}\text{Field }K_5.\\ \begin{aligned}\mathfrak{k}_0&=[1, 18\varrho], [6, 4+3\varrho], [6, 5+3\varrho]\\ \mathfrak{k}_1&=[2, 1+9\varrho], [3, 2+6\varrho], [6, 2+3\varrho]\\ \mathfrak{k}_2&=[2, 9\varrho], [3, 1+6\varrho], [6, 1+3\varrho].\end{aligned}\end{gathered}\]

The reduced quadratic forms belonging to these \(15\) modules have already been given, and with this our general theory confirms the first two theorems of Gauss in \Go{en-C00-s11}{§ 11}. To \NFolio{C00}{107}determine also, for the four fields \(K_1\), \(K_2\), \(K_4\), \(K_5\) considered here, the corresponding functions \(H_1\), \(H_2\), \(H_4\), \(H_5\), which were represented in \Go{en-C00-s11}{§ 11} (p. 88) in the form
\[2H=\sum{}'S(\mathfrak{k}_0)-\sum{}'S(\mathfrak{k}_1),\]
we set for brevity
\[\begin{aligned}U&=S[1, 18\varrho]=\sum(x^2+243y^2)^{-s},\\ U_1&=S[3, 1+6\varrho]=S[3, 2+6\varrho]=\sum(9x^2+6xy+28y^2)^{-s},\\ U_2&=S[2, 9\varrho]=S[2, 1+9\varrho]=\sum(4x^2+2xy+61y^2)^{-s},\\ U_4&=S[6, 1+3\varrho]=S[6, 2+3\varrho]=\sum(7x^2+6xy+36y^2)^{-s},\\ U_5&=S[6, 4+3\varrho]=S[6, 5+3\varrho]=\sum(13x^2+4xy+19y^2)^{-s},\end{aligned}\]
and also
\[\begin{aligned}V_1&=S[1, 6\varrho]=\sum(x^2+27y^2)^{-s},\\ W_1&=S[2, 3\varrho]=S[2, 1+3\varrho]=\sum(4x^2+2xy+7y^2)^{-s},\\ V_2&=S[1, 9\varrho]=\sum(x^2+xy+61y^2)^{-s},\\ W_2&=S[3, 1+3\varrho]=S[3, 2+3\varrho]=\sum(7x^2+3xy+9y^2)^{-s},\end{aligned}\]
and get
\[\begin{aligned}2H_1&=V_1-W_1,\quad 2H_2=V_2-W_2,\\ 2H_4&=(U+2U_4)-(U_1+U_2+U_5),\\ 2H_5&=(U+2U_5)-(U_1+U_2+U_4).\end{aligned}\]

We now want, as we said at the end of \Go{en-C00-s11}{§ 11}, to use these examples to return once more to the transformation of the function \(H\) proved in \Go{en-C00-s10}{§ 10}. There, if \(k_\nu\) is any root of the order \(k_1=[1, k\varrho]\), we used \(S(k_\nu)\) for the sum of the quantities \(N(\lambda)^{-s}\) as \(\lambda\) runs through \emph{all} the (nonzero) numbers of the module \(k_\nu\); we will now use the symbol \(k_\nu^*\) for the collection of all those numbers \(\lambda\) that are \emph{relatively prime to \(k\)}, and denote the part of the sum \(S(k_\nu)\) that comes from these numbers by \(S(k_\nu^*)\). This latter sum is obviously identical with the sum \(S(\mathfrak{R}\nu)\) defined at the end of \Go{en-C00-s9}{§ 9}, and the theorem proved in \Go{en-C00-s10}{§ 10} reads
\[6H=\sum\psi(\nu)S(k_\nu^*)=\sum\psi(\nu)S(k_\nu),\]
where \(k_\nu\) runs through all the roots of the order \(k_1\). In \Go{en-C00-s11}{§ 11} we then simplified the second sum by considering the pairs of conjugate modules and the triples of equivalent modules; and since the same \NFolio{C00}{108}simplification obviously applies to the first sum as well, the theorem just stated takes the following form:
\[2H=\sum{}'S(\mathfrak{k}_0^*)-\sum{}'S(\mathfrak{k}_1^*)=\sum{}'S(\mathfrak{k}_0)-\sum{}'S(\mathfrak{k}_1),\]
where the sums are to be taken only over all the inequivalent modules \(\mathfrak{k}_0\), \(\mathfrak{k}_1\). These two expressions for \(2H\) differ in that in both parts of the first expression the only terms \(N(\lambda)^{-s}\) that occur are ones in which \(\lambda\), and hence also \(N(\lambda)\), is relatively prime to \(k\), whereas both parts of the second expression also contain terms \(N(\lambda)^{-s}\) in which \(N(\lambda)\) is \emph{not} relatively prime to \(k\); the theorem thus says that these latter terms cancel one another. We will now confirm this, at least in our examples.

We have already shown in \Go{en-C00-s10}{§ 10} that the greatest common divisor of \(k\) and any number \(\lambda\) contained in \(k_\nu\) is always associated with a natural number \(n\), and if we set \(k=mn\), we can easily see that the collection of all the numbers \(\lambda\) in \(k_\nu\) to which the same number \(n\) corresponds is \(=n\cdot m_\nu^*\), that is, the collection of all numbers of the system \(m_\nu^*\) multiplied by \(n\). From this we obviously get the general theorem
\[S(k_\nu)=\sum\frac{S(m_\nu^*)}{n^{2s}},\]
where the summation sign refers to all decompositions \(k=mn\); multiplying by \(k^{2s}\) gives
\[k^{2s}S(k_\nu)=\sum m^{2s}S(m_\nu^*),\]
where \(m\) runs through all the natural divisors of \(k\), and from this we see, by familiar rules (D. § 138, p. 362), how conversely sums of the form \(S(k_\nu^*)\) can be expressed in terms of sums of the form \(S(m_\nu)\).

To apply this theorem to our examples, we also consider the modules \(3_\nu\), \(2_\nu\), which form one triple each, and the module \(1_\nu=[1, \varrho]\), and set
\[\begin{aligned}X&=S[1, 3\varrho]=\sum(x^2+xy+7y^2)^{-s}\\ Y&=S[1, 2\varrho]=\sum(x^2+3y^2)^{-s}\\ Z&=S[1, \varrho]=\sum(x^2+xy+y^2)^{-s}.\end{aligned}\]

\NFolio{C00}{109}If we further let \(M^*\) always denote the sum \(S(m_\nu^*)\) when \(S(m_\nu)=M\), we get the relations
\[\begin{gathered}Z=Z^*,\quad Y=Y^*+2^{-2s}Z^*,\quad X=X^*+3^{-2s}Z^*,\\ \begin{aligned}V_1-V_1^*&=W_1-W_1^*=3^{2s}T,\\ V_2-V_2^*&=W_2-W_2^*=3^{-2s}X,\\ U-U^*&=3^{-2s}V_1^*+2^{-2s}V_2^*+T,\\ U_1-U_1^*&=3^{-2s}V_1^*+2^{-2s}W_2^*+T,\\ U_2-U_2^*&=3^{-2s}W_1^*+2^{-2s}V_2^*+T,\\ U_4-U_4^*&=U_5-U_5^*=3^{-2s}W_1^*+2^{-2s}W_2^*+T,\end{aligned}\end{gathered}\]
where for brevity we have set
\[T=6^{-2s}X^*+9^{-2s}Y^*+(18)^{-2s}Z^*,\]
and from this it follows that
\[\begin{aligned}2H_1&=V_1-W_1=V_1^*-W_1^*,\\ 2H_2&=V_2-W_2=V_2^*-W_2^*,\\ 2H_4&=(U+2U_4)-(U_1+U_2+U_5)\\ &=(U^*+2U_4^*)-(U_1^*+U_2^*+U_5^*)\\ 2H_5&=(U+2U_5)-(U_1+U_2+U_4),\\ &=(U^*+2U_5^*)-(U_1^*+U_2^*+U_4^*),\end{aligned}\]
confirming the transformation proved in \Go{en-C00-s10}{§ 10}.

In discussing Gauss's second theorem on the cubic character of the number \(3\), we noted that it agrees completely with our theory, although Gauss uses the representation of the primes \(p\) by quadratic forms of discriminant \(-3.(18)^2\), while representation by quadratic forms of discriminant \(-3.9^2\) already gives the same decision; each of the latter forms splits, as it were, into three forms of the higher discriminant. Exactly the same holds for the first theorem on the cubic character of the number \(2\); each of the forms of discriminant \(-3.6^2\) considered by Gauss (in agreement with our theory) could be replaced by three corresponding forms of the higher discriminant \(-3.(18)^2\). But that makes it all the more important to point out that we are \emph{not} at all free to choose one discriminant or the other when it comes to forming the function
\[2H=\sum{}'S(\mathfrak{k}_0)-\sum{}'S(\mathfrak{k}_1).\]
\NFolio{C00}{110}Indeed, if we were to replace (as in \Go{en-C00-s11}{§ 11}) the forms of discriminants \(-3.6^2\) and \(-3.9^2\) by three corresponding forms each of discriminant \(-3.(18)^2\), we would get for \(2H_1\) and \(2H_2\) the two expressions
\[\begin{aligned}P_1&=(U+2U_1)-(U_2+U_4+U_5),\\ P_2&=(U+2U_2)-(U_1+U_4+U_5),\end{aligned}\]
which, however, are essentially \emph{different} from the expressions \((V_1-W_1)\) and \((V_2-W_2)\) found above. If we retain from the terms \(N(\lambda)^{-s}\) of these sums only those in which \(N(\lambda)\) is relatively prime to \(18\), we get the two corresponding expressions
\[\begin{aligned}P_1^*&=(U^*+2U_1^*)-(U_2^*+U_4^*+U_5^*),\\ P_2^*&=(U^*+2U_2^*)-(U_1^*+U_4^*+U_5^*),\end{aligned}\]
and the formulas above give
\[\begin{aligned}P_1&=P_1^*+3.3^{-2s}(V_1^*-W_1^*),\\ P_2&=P_2^*+3.2^{-2s}(V_2^*-W_2^*).\end{aligned}\]
It follows first that \(P_1\) differs from \(P_1^*\) and \(P_2\) from \(P_2^*\); we can also see from the first equation that \(P_1\) differs from \(2H_1\), that is, from \((V_1^*-W_1^*)\), because otherwise the sum \(P_1^*\) would also have to contain terms \(N(\lambda)^{-s}\) in which \(N(\lambda)\) is divisible by \(3\), which it does not. But that \(P_2\) likewise differs from \(2H_2\), that is, from \((V_2^*-W_2^*)\), follows from the second equation only if we also bring in the fact from \Go{en-C00-s6}{§§ 6}, 7 that \(H_2\) is of the form \((1-2^{-2s})^{-1}M\), where \(M\) contains only terms \(N(\lambda)^{-s}\) in which \(N(\lambda)\) is relatively prime to \(2\).

To see exactly how the functions \(H_1\), \(P_1\), \(P_1^*\) are related, and how \(H_2\), \(P_2\), \(P_2^*\) are related, let us note that besides the theorem above on decomposing the sum \(k^{2s}S(k_\nu)\) into sums of the form \(m^{2s}S(m_\nu^*)\), there is a series of relations among our sums \(S(m_\nu)\), closely connected with the transformation of elliptic functions, to which just as many relations among the sums \(S(m_\nu^*)\) correspond. For our purpose it is enough to consider the simplest case of this general theorem, which can be presented in quite different ways; we choose the following. If \(\alpha\), \(\beta\) are two constants whose ratio is irrational, and \(p\) is a natural \NFolio{C00}{111}prime, we form two systems each consisting of \((p+1)\) two-term modules; the first system \(\mathfrak{M}_1\) is to consist of the \((p+1)\) modules
\[[\alpha, \beta],\quad [p\alpha, p\beta],\quad [p\alpha, p\beta],\quad \ldots[p\alpha, p\beta],\]
which, except for the first \([\alpha, \beta]\), are all identical with \([p\alpha, p\beta]\), while the second system \(\mathfrak{M}_2\) is to consist of the \((p+1)\) modules
\[[\alpha, p\beta],\quad [p\alpha, \beta],\quad [p\alpha, \alpha+\beta],\quad \ldots[p\alpha, (p-1)\alpha+\beta],\]
which, except for the first \([\alpha, p\beta]\), are all of the form \([p\alpha, c\alpha+\beta]\), where \(c\) runs through the \(p\) numbers \(0\), \(1\), \(2\ldots(p-1)\). All numbers \(\lambda\) contained in these \((2p+2)\) modules are of the form \(\lambda=x\alpha+y\beta\), where \(x\), \(y\) are rational integers, and each such number \(\lambda\), as the reader will easily find, occurs just as often in the modules of the system \(\mathfrak{M}_1\) as in those of the system \(\mathfrak{M}_2\). For if both numbers \(x\), \(y\) are divisible by \(p\), then \(\lambda\) is contained in all \((p+1)\) modules of the system \(\mathfrak{M}_1\) and in all \((p+1)\) modules of the system \(\mathfrak{M}_2\); but if at least one of the two numbers \(x\), \(y\) is not divisible by \(p\), then \(\lambda\) is contained in a single module of the system \(\mathfrak{M}_1\) and in a single module of the system \(\mathfrak{M}_2\). We can therefore say that \(\mathfrak{M}_1\) and \(\mathfrak{M}_2\) contain the same numbers \(\lambda\), provided we also take into account how often each number occurs. We now assume in addition that the ratio of the constants \(\alpha\), \(\beta\) is \emph{not real}, and set, as before, \(N(\lambda)=\lambda\lambda'=(x\alpha+y\beta)(x\alpha'+y\beta')\), where \(\lambda'\) denotes the complex number conjugate to \(\lambda\), and
\[S[\alpha, \beta]=\sum N(\lambda)^{-s},\]
where \(\lambda\) runs just once through all the nonzero numbers of the module \([\alpha, \beta]\) and for the constant we take \(s>1\). Then the agreement noted above between the systems \(\mathfrak{M}_1\), \(\mathfrak{M}_2\) gives the \emph{theorem}
\[S[\alpha, \beta]+pS[p\alpha, p\beta]=S[\alpha, p\beta]+\sum S[p\alpha, c\alpha+\beta],\]
where the summation sign \(\sum\) refers to the \(p\) numbers \(c\); the left side of this equation can obviously also be written in the form
\[(1+p.p^{-2s})S[\alpha, \beta],\]
and the examples \(p=2\), \(p=3\) give the following two theorems:
\[\begin{gathered}(1+2.2^{-2s})S[\alpha, \beta]=S[\alpha, 2\beta]+S[2\alpha, \beta]+S[2\alpha, \alpha+\beta],\\ (1+3.3^{-2s})S[\alpha, \beta]=S[\alpha, 3\beta]+S[3\alpha, \beta]+S[3\alpha, \alpha+\beta]+S[3\alpha, 2\alpha+\beta].\end{gathered}\]

\NFolio{C00}{112}If we apply the first theorem to the four modules
\[[\alpha, \beta]=[1, \varrho],\quad [1, 3\varrho],\quad [1, 9\varrho],\quad [3, 1+3\varrho],\]
and the second to the five modules
\[[\alpha, \beta]=[1, \varrho],\quad [1, 2\varrho],\quad [1, 3\varrho],\quad [1, 6\varrho],\quad [2, 3\varrho],\]
and take into account the identities
\[\begin{gathered}[2, \varrho]=\varrho[1, 2\varrho],\quad [2, 1+\varrho]=\varrho^2[1, 2\varrho],\\{} [3, \varrho]=\varrho[1, 3\varrho],\quad [3, 1+\varrho]=\varrho^2[1, 3\varrho],\quad [3, 2+\varrho]=(2+\varrho)[1, \varrho],\\{} [3, 2\varrho]=\varrho[2, 1+3\varrho],\quad [3, 2+2\varrho]=\varrho^2[2, 3\varrho],\quad [3, 1+2\varrho]=(1+2\varrho)[1, 2\varrho],\\{} [3, 3\varrho]=3[1, \varrho],\quad [3, 6\varrho]=3[1, 2\varrho],\quad [6, 3\varrho]=3\varrho[1, 2\varrho],\end{gathered}\]
we get the following nine relations:
\[\begin{aligned}&(1+2.2^{-2s})Z=3Y;\quad (1+3.3^{-2s}-3^{-s})Z=3X,\\ &(1+3.3^{-2s}-3^{-s})Y=(1+2.2^{-2s})X=V_1+2W_1,\\ &(1+3.3^{-2s})X-3^{-2s}Z=V_2+2W_2,\\ &(1+3.3^{-2s})V_1-3^{-2s}Y=U+2U_1,\\ &(1+3.3^{-2s})W_1-3^{-2s}Y=U_2+U_4+U_5,\\ &(1+2.2^{-2s})V_2=U+2U_2,\\ &(1+2.2^{-2s})W_2=U_1+U_4+U_5,\end{aligned}\]
of which, however, only eight are independent of one another.

If we now express each sum \(M\) in terms of sums of the form \(M^*\) by the formulas above, we get the simpler relations for the latter sums:
\[\begin{aligned}&(1-2^{-2s})Z^*=3Y^*;\quad (1-3^{-s})Z^*=3X^*,\\ &(1-3^{-s})Y^*=(1-2^{-2s})X^*=V_1^*+2W_1^*;\quad X^*=V_2^*+2W_2^*,\\ &V_1^*=U^*+2U_1^*;\quad W_1^*=U_2^*+U_4^*+U_5^*,\\ &(1-2^{-2s})V_2^*=U^*+2U_2^*;\quad (1-2^{-2s})W_2^*=U_1^*+U_4^*+U_5^*.\end{aligned}\]

We should note that these last relations can also be derived in quite another way, using the easily proved lemma that if \(\mu\), like \(\nu\), is relatively prime to \(k\), then the collection of numbers in \(k_\nu\) divisible by \(\mu\) is identical with \(\mu.k_{\nu\mu'}\), where \(\mu'\) again denotes the number conjugate to \(\mu\). Now if \(p\) is a natural prime and \(\nu\) is relatively prime to \(pk\), we can decompose each of the \(\varphi(k)\) number classes \(\Mod{k}\) of which the system \(k_\nu^*\) consists into \(p^2\) number classes \(\Mod{pk}\). If \NFolio{C00}{113}\(p\) divides \(k\), these can be grouped into systems of the form \((pk)_\mu^*\), while in the opposite case the numbers in \(k_\nu^*\) that are not relatively prime to \(p\) must also be grouped. For our purpose it is enough to give the results for the two primes \(p=2\), \(p=3\). If \(k\) is even, the system \(k_\nu^*\) \emph{consists} of the two systems
\[(2k)_\nu^*,\quad (2k)_{\nu(1+k\varrho)}^*,\]
that is, each number contained in \(k_\nu^*\) is found in one and only one of these two systems, and conversely all numbers of these two systems are also contained in \(k_\nu^*\). But if \(k\) is odd, then \(k_\nu^*\) consists of the four systems
\[2.k_\nu^*,\quad (2k)_\nu^*,\quad (2k)_{\nu(1+k\varrho)}^*,\quad (2k)_{\nu(1+k\varrho^2)}^*,\]
the first of which is the collection of all the numbers of the system \(k_\nu^*\) multiplied by \(2\). Further, if \(k\) is divisible by \(3\), then \(k_\nu^*\) consists of the three systems
\[(3k)_\nu^*,\quad (3k)_{\nu(1+k\varrho)}^*,\quad (3k)_{\nu(1+k\varrho^2)}^*,\]
and if \(k\) is not divisible by \(3\), then \(k_\nu^*\) consists of the four systems
\[(1-\varrho).k_{\nu(2+\varrho)}^*,\quad (3k)_\nu^*,\quad (3k)_{\nu(3+k\varrho)}^*,\quad (3k)_{\nu(3+k\varrho^2)}^*.\]
The first of these four theorems cannot be applied here, because \(18\) is not divisible by \(4\); but if we apply the second, third, and fourth theorems to the respective examples
\[\begin{aligned}k_\nu&=[1, \varrho],\quad [1, 3\varrho],\quad [1, 9\varrho],\quad [3, 1+3\varrho],\\ k_\nu&=[1, 3\varrho],\quad [1, 6\varrho],\quad [2, 3\varrho],\\ k_\nu&=[1, \varrho],\quad [1, 2\varrho]\end{aligned}\]
and form the corresponding sums \(S(k_\nu^*)\), we get the nine relations above among the functions \(M^*\), one of which follows from the others.

Now from the last four of these relations we get, for the sums denoted above by \(P_1^*\), \(P_2^*\), the expressions
\[P_1^*=V_1^*-W_1^*,\quad P_2^*=(1-2^{-2s})(V_2^*-W_2^*),\]
whose form is explained by the fact that every number relatively prime to \(6\) is also relatively prime to \(18\), whereas not all numbers relatively prime to \(9\) are also relatively prime to \(18\). If we also take into account the relations found above between \(P_1^*\), \(P_2^*\) and \(P_1\), \(P_2\), we can \NFolio{C00}{114}complete our earlier expressions for the two functions \(2H_1\), \(2H_2\) as follows:
\[\begin{gathered}2H_1=V_1-W_1=V_1^*-W_1^*=P_1^*=\frac{P_1}{1+3.3^{-2s}},\\ 2H_2=V_2-W_2=V_2^*-W_2^*=\frac{P_2^*}{1-2^{-2s}}=\frac{P_2}{1+2.2^{-2s}}.\end{gathered}\]
With this we have indeed achieved our aim of representing these functions by the forms of discriminant \(-3(18)^2\).

\Head{\SecMark{C00-s13}{§ 13. Kronecker’s Limit Theorem}§ 13.}
\Head{Kronecker’s Limit Theorem.}
Now that the preceding examples have sufficiently explained how to form the character \(\psi\), the modules \(k_\nu\), and with them the function
\[2H=\sum{}'S(\mathfrak{k}_0)-\sum{}'S(\mathfrak{k}_1),\]
we turn to the problem we set ourselves in \Go{en-C00-s6}{§ 6}. We are to determine the number \(h\) of ideal classes of the pure cubic field \(K\) by actually carrying out the limiting process indicated in the equation
\[h\frac{2\pi\log\varepsilon}{k\sqrt{3}}=\lim(s-1)J,\]
in which the positive variable \((s-1)\) becomes infinitely small. In \Go{en-C00-s7}{§ 7} the Dirichlet ideal function \(J\) was split into the two factors \(G\), \(H\), the first of which is the sum
\[G=\sum\frac{1}{n^s}\]
over all natural numbers \(n\), while the second factor \(H\), after various transformations in \Go{en-C00-s11}{§ 11}, took the form given above. Now since, as we know,
\[\lim(s-1)G=1,\]
we have
\[h\frac{2\pi\log\varepsilon}{k\sqrt{3}}=\lim H,\]
and this limit can easily be found by a famous theorem of Kronecker. Since the number \(k''\) of inequivalent modules \(\mathfrak{k}_0\) agrees with that of the modules \(\mathfrak{k}_1\), all we need for this is the expression for the limit of the difference
\[\sum(Ax^2+Bxy+Cy^2)^{-s}-\sum(A_1x^2+B_1xy+C_1y^2)^{-s},\]
\NFolio{C00}{115}where \((A, \frac{1}{2}B, C)\), \((A_1, \frac{1}{2}B_1, C_1)\) are any two positive forms of the same negative discriminant \(D=B^2-4AC\). Kronecker first gave the expression for this limit in terms of theta functions, without proof, in the Monatsbericht der Berliner Akademie for January 22, 1863. It was natural, then, to regard this first theorem as a consequence of a second, which determines more precisely how the sum
\[\sum(Ax^2+Bxy+Cy^2)^{-s}\]
generated by a single form \((A, \frac{1}{2}B, C)\) behaves for infinitely small positive values of \((s-1)\). It is well known that Dirichlet was the first to prove that this function grows infinitely large like
\[\frac{2\pi}{(s-1)\sqrt{-D}},\]
and this is an essential part of the foundation of his method for finding the number of classes of forms of negative discriminant \(D\). The point now was to go a step further and find the finite limit of the difference
\[\sum(Ax^2+Bxy+Cy^2)^{-s}-\frac{2\pi}{(s-1)\sqrt{-D}}.\]
This problem was first solved completely for arbitrary real coefficients \(A\), \(B\), \(C\) by H. Weber in a letter to me dated October 12, 1881, the contents of which he later published in vol. 33 of Mathematische Annalen (1889) and in § 113 of his book “Elliptische Functionen und Algebraische Zahlen” (1891). In the meantime, however, Kronecker too returned to the subject in numerous papers on elliptic functions; as early as the Sitzungsberichte der Berliner Akademie for July 30, 1885, we find his derivation of the limit in question, substantially different from Weber’s, at first for rational coefficients; and finally, in the Sitzungsberichte for February 21, 1889, he extended the theorem to forms with complex coefficients as well. We confine ourselves here to forms with real coefficients and state the theorem as follows, in the form suited to our purpose.

Let \(\alpha\) and \(\beta=\alpha\omega\) be any two complex constants with a nonreal ratio \(\omega\), and let us stipulate that the real part of \(i\omega\) is \emph{negative}; if we always write \(\alpha'\) for the \NFolio{C00}{116}complex number conjugate to \(\alpha\) and \(N(\alpha)\) for the always positive product \(\alpha\alpha'\), we can also express this by the condition
\[\Delta=i(\alpha\beta'-\beta\alpha')=i(\omega'-\omega)N(\alpha)>0,\]
and we call \(\alpha\) the first and \(\beta\) the second basis number of the binary module \(\mathfrak{k}=[\alpha, \beta]=\alpha[1, \omega]\), whose numbers have the form \(\lambda=\alpha x+\beta y\), with \(x\), \(y\) running through all rational integers. If \(\alpha_1\) and \(\beta_1=\alpha_1\omega_1\) are also a first and a second basis number of the same module \(\mathfrak{k}=[\alpha, \beta]=[\alpha_1, \beta_1]\), the two bases are related by equations of the form
\[\alpha_1=a\alpha+c\beta,\quad \beta_1=b\alpha+d\beta,\]
where \(a\), \(b\), \(c\), \(d\) are four rational integers satisfying the condition
\[ad-bc=+1\]
(cf. \Go{en-C00-s11}{§ 11}). It follows that the positive quantity denoted above by \(\Delta\) is an invariant of the module \(\mathfrak{k}\), that is, it is independent of the choice of basis. Further, to use an expression customary in the theory of elliptic modular functions\Fn{Cf. my paper in this journal, vol. 83, and my explanations of Fragment XXVIII in the second edition of Riemann’s Werke (1892). A detailed account of the whole theory can be found in the work by H. Weber cited above and in Vorlesungen über die Theorie der elliptischen Modulfunctionen by F. Klein and R. Fricke (1890--1892).}, the numbers \(\omega\), \(\omega_1\) linked by the equation
\[\omega_1=\frac{b+d\omega}{a+c\omega}\]
belong to the same \emph{class of equivalent numbers}, so this class too is an invariant of the module \(\mathfrak{k}\), or rather an invariant of the \emph{module class}, which consists of all modules equivalent to \(\mathfrak{k}\). Of outstanding importance for the theory just mentioned is the function
\[\eta(\omega)=e^{\frac{\pi i\omega}{12}}\prod(1-e^{2\pi i\omega n}),\]
where \(n\) in the product \(\prod\) runs through all natural numbers; the law of its linear transformation is expressed by the equation
\[\eta(\omega_1)=r(a+c\omega)^{\frac{1}{2}}\eta(\omega),\]
\NFolio{C00}{117}where \(r^{24}=1\) and \(\omega_1\) has the meaning given above. If we also take into account that \(\eta(-\omega')\) is the quantity conjugate to \(\eta(\omega)\) and that
\[\omega_1'-\omega_1=\frac{\omega'-\omega}{(a+c\omega)(a+c\omega')},\]
it follows easily that the quantity
\[H(\omega)=H(-\omega')=\eta(\omega)\eta(-\omega')\sqrt{i(\omega'-\omega)},\]
with the square root always taken positive, has one and the same positive value for all numbers equivalent to \(\omega\), a value that is therefore an invariant of the class consisting of all these numbers. Now let \(\lambda\) run through all the nonzero numbers of the module \(\mathfrak{k}\), and let \(S(\mathfrak{k})\) denote (as in \Go{en-C00-s10}{§§ 10}, 11, 12) the sum of all the corresponding powers \(N(\lambda)^{-s}\). Kronecker’s theorem then says that
\[S(\mathfrak{k})=\frac{2\pi}{\Delta}\left\{\frac{1}{s-1}-2\Gamma'(1)-\log\Delta-2\log H(\omega)\right\}+(0),\]
where the function \((0)\) becomes \emph{infinitely small} at the same time as \((s-1)\), while \(-\Gamma'(1)=0.5772\ldots\) is the familiar Euler constant.

To apply this theorem to our modules \(\mathfrak{k}=k_\nu\), we first note that the distinction made above between the first and second basis numbers agrees with the one laid down in \Go{en-C00-s11}{§ 11} if we now also assume that \(\varrho\) there always means the cube root of unity for which
\[1+2\varrho=\sqrt{-3}=i\sqrt{3},\]
with \(\sqrt{3}\) to be taken \emph{positive}; keeping the notation of that section, we then have at the same time
\[\Delta=i(\alpha\beta'-\beta\alpha')=k\sqrt{3}\]
and
\[\omega=\frac{\beta}{\alpha}=\frac{b_1+b_2\varrho}{a_1+a_2\varrho}=\frac{B+ik\sqrt{3}}{2A},\]
where \((A, \frac{1}{2}B, C)\) again denotes the binary quadratic form corresponding to the basis \(\alpha\), \(\beta\). Now if for each of the \(k''\) modules \(\mathfrak{k}_0\) and for each of the \(k''\) modules \(\mathfrak{k}_1\) we choose a basis \(\alpha\), \(\beta\) as we please, and denote the corresponding values of \(\omega\) by \(\omega_0\), \(\omega_1\), Kronecker’s theorem gives the result
\[\lim H=\frac{2\pi}{k\sqrt{3}}\left\{\sum{}'\log H(\omega_1)-\sum{}'\log H(\omega_0)\right\},\]
\NFolio{C00}{118}and from this we find the number \(h\) of ideal classes in the field \(K\) by the equation
\[\varepsilon^h=\frac{\prod H(\omega_1)}{\prod H(\omega_0)},\]
where \(\varepsilon\) denotes the fundamental unit of the field \(K\), and where the product signs \(\prod\) in the denominator and numerator range over all inequivalent numbers \(\omega_0\), \(\omega_1\).

With this result, which contains the connection between pure cubic fields and the algebraic number fields arising from the complex multiplication of elliptic functions, we bring the present paper to a close; but we add the following remarks on actually calculating the number of classes \(h\). For this purpose, as we must admit, the result we have found is still useful only under certain conditions that at present can by no means be taken to hold in general. First of all, we must know the \emph{fundamental unit} \(\varepsilon\) of the field \(K\); several distinguished mathematicians have indeed worked to perfect the method first given by Jacobi\Fn{Allgemeine Theorie der kettenbruchähnlichen Algorithmen, in welchen jede Zahl aus drei vorhergehenden gebildet wird (this journal, vol. 69).} and carried out by him in a few examples, but to my knowledge no simple and at the same time demonstrably infallible way of finding \(\varepsilon\), comparable to the solution of Pell’s equation in the theory of quadratic fields, has yet been found. For the examples in the table set out in \Go{en-C00-s2}{§ 2}, to be sure, the problem can be solved without much trouble, and usually this can be done by decomposing just a few numbers of the field into their ideal prime factors; for those who may wish to make such calculations, I note the following. If we give the letters \(a\), \(b\), \(\alpha\), \(\beta\) the same meaning again as in \Go{en-C00-s2}{§ 2}, we find easily that every number
\[\varkappa=z+x\alpha+y\beta\]
in the field \(K\), at most one of whose rational coordinates \(z\), \(x\), \(y\) vanishes, can also be expressed as a quotient in the forms
\[\varkappa=\frac{y_1\alpha-bx_1}{bx-y\alpha}=\frac{x_1\beta-ay_1}{ay-x\beta}=\frac{z_1-y_1\beta}{z-x\alpha}=\frac{z_1-x_1\alpha}{z-y\beta},\]
\NFolio{C00}{119}where
\[z_1=z^2-abxy,\quad x_1=ay^2-zx,\quad y_1=bx^2-zy\]
are the coordinates of its supplement
\[\varkappa'\varkappa''=z_1+x_1\alpha+y_1\beta.\]
This leads us to consider only numbers \(\varkappa\) in which one of the coordinates \(x\), \(y\) vanishes while the other two are integers with no common divisor; such a number \(\varkappa\) is divisible only by prime ideals of the \emph{first} degree, nor can \(\varkappa\) be divisible by two distinct prime ideals dividing the same natural prime number \(p\), except when \(p=3\) in fields of the second kind, where \(\mathfrak{o}3=\mathfrak{p}^2\mathfrak{p}_1\), and where every number \(\varkappa\) is either relatively prime to \(3\) or divisible by \(\mathfrak{p}\mathfrak{p}_1\), but never divisible by \(\mathfrak{p}^2\). By these properties we can tell at once from the norm of \(\varkappa\), which has the easily calculated form \(z^3+ab^2x^3\) or \(z^3+a^2by^3\), how the ideal \(\mathfrak{o}\varkappa\) decomposes into its prime factors. To make such a number \(\varkappa\) divisible by a prime ideal of the first degree \(\mathfrak{p}\) dividing the natural prime number \(p\), we need only use the Canon Arithmeticus to find the two rational numbers \(u\), \(v\) for which \(\alpha\equiv u\), \(\beta\equiv v\Mod{\mathfrak{p}}\), so that \(u^3\equiv ab^2\), \(v^3\equiv a^2b\), \(uv\equiv ab\Mod{p}\); then the module \([p, \alpha-u, \beta-v]\) is the least common multiple \(\mathfrak{p}-\mathfrak{n}\) of \(\mathfrak{p}\) and the order \(\mathfrak{n}=[1, \alpha, \beta]\), and among the numbers \(\varkappa\) it contains we will prefer those whose coordinates are as small as possible. In all the examples in the table in \Go{en-C00-s2}{§ 2} and in some others I have examined, we soon find that from a few numbers \(\varkappa\) decomposed in this way we can form two products of different absolute value made up of the same prime ideals, so that their quotient is an irrational unit. The search for the fundamental unit \(\varepsilon\) is thus, as we know, confined to finite bounds, but it can admittedly still be rather laborious, although certain congruences can further limit the number of trials we have to make.

At the end of the paper mentioned in the introduction, Mr. Markov gives a valuable table of units for the \(52\) fields generated by \(\alpha=\sqrt[3]{ab^2}\) in which \(ab^2\leqq 70\) (of the \(54\) units listed in the table, two occur twice each, one for \NFolio{C00}{120}\(ab^2=12\) and \(ab^2=18\), the other for \(ab^2=20\) and \(ab^2=50\)); that the way he went about the calculation agrees in essentials with the one just described is clear partly from the form of representation of these units and partly from the remark in \Go{en-C00-s5}{§ 5} (p. 20): “Ne nous arrêtant pas aux méthodes sûres mais fatigantes pour déterminer l'unité complexe fondamentale nous remarquons, que pour les valeurs petites de \(a\) et \(b\) il est facile de trouver les unités complexes par le tâtonnement en considérant plusieurs nombres \(\xi\) composés des mêmes facteurs premiers.”\Qm{30}\Qt{30}{“Without dwelling on the reliable but laborious methods for determining the fundamental complex unit, we note that for small values of \(a\) and \(b\) it is easy to find the complex units by trial and error, by considering several numbers \(\xi\) made up of the same prime factors.”} These \(52\) fields include all the \(21\) fields listed in my table (\Go{en-C00-s2}{§ 2}) (\(ab\leqq 23\)), and comparison with my calculations for those cases has shown that the units Mr. Markov found are all fundamental, with the sole exception of the example \(ab^2=28\), in which the unit he gives is the square of the fundamental unit.

While the method Mr. Markov and I used rests on decomposing numbers into their ideal prime factors, Mr. Mehmke went back as early as 1885 to the approximation algorithm first given by Jacobi and later treated by Mr. Bachmann\Fn{Zur Theorie von Jacobis Kettenbruch-Algorithmen (this journal, vol. 75, 1873). Cf. Fr. Meyer: Ueber kettenbruchähnliche Algorithmen (Verhandlungen des Mathematiker-Congresses in Zürich 1897).}, and has sought to perfect it by certain modifications. He wrote to me about this in the years 1889--1893, giving interesting particulars that make me very much wish to see his methods published; I mention with my warmest thanks a table of \(39\) units that he calculated, eight of which are for the examples \(ab^2=76\), \(124\), \(126\), \(140\), \(198\), \(207\), \(234\), \(350\), and so are not in Markov’s table.

The fundamental units \(\varepsilon\) to be used below, for the fields denoted in \Go{en-C00-s12}{§ 12} by \(K_1\), \(K_2\), \(K_4\), \(K_5\), and their reciprocals \(\varepsilon^{-1}\) are as follows:
\[\begin{aligned}\varepsilon_1&=1+\alpha+\beta, & \varepsilon_1^{-1}&=-1+\alpha\\ \varepsilon_2&=4+3\alpha+2\beta, & \varepsilon_2^{-1}&=-2+\beta\\ \varepsilon_4&=109+60\alpha+33\beta, & \varepsilon_4^{-1}&=1-6\alpha+3\beta\\ \varepsilon_5&=55+24\alpha+21\beta, & \varepsilon_5^{-1}&=1+3\alpha-3\beta.\end{aligned}\]

Turning now to the calculation of the function \(H(\omega)\), which has \NFolio{C00}{121}the same value for all mutually equivalent numbers \(\omega\), we do best always to choose as the representative of such a class the \emph{reduced} number \(\omega\) it contains, which satisfies the conditions
\[-1\leqq\omega+\omega'\leqq+1,\quad \omega\omega'\geqq 1,\]
since, as we know, the analytic modulus (or absolute value) of \(e^{2\pi i\omega}\) is then as small as possible; since it is certain in any case that \(h\) is an \emph{integer}, the \emph{approximation}
\[\begin{gathered}\eta(\omega)=e^{\frac{\pi i\omega}{12}},\quad \eta(-\omega')=e^{-\frac{\pi i\omega'}{12}},\\ H(\omega)=e^{-\frac{\pi i(\omega'-\omega)}{12}}\sqrt{i(\omega'-\omega)}\end{gathered}\]
is generally enough. If we set, as above,
\[\omega=\frac{B+ik\sqrt{3}}{2A},\quad -\omega'=\frac{-B+ik\sqrt{3}}{2A},\quad i(\omega'-\omega)=\frac{k\sqrt{3}}{A},\]
where \((A, \frac{1}{2}B, C)\) denotes the reduced form of discriminant \(B^2-4AC=D=-3k^2\) corresponding to the reduced number \(\omega\), then
\[\log H(\omega)=-\frac{\pi k\sqrt{3}}{12A}-\frac{1}{2}\log A+\frac{1}{2}\log(k\sqrt{3});\]
if we substitute the \(k''\) values \(\omega_0\) and the \(k''\) values \(\omega_1\) for \(\omega\) here and denote the corresponding values of \(A\) by \(A_0\) and \(A_1\), we find
\[h\log\varepsilon=\frac{\pi k\sqrt{3}}{12}\left\{\sum\frac{1}{A_0}-\sum\frac{1}{A_1}\right\}+\frac{1}{2}\left\{\sum\log A_0-\sum\log A_1\right\};\]
finally, if we replace the natural logarithms log with the common logarithms Log, and set, for short,
\[M=\frac{\pi\sqrt{3}}{12}\text{Log }e=0.1969308\ldots,\quad \text{Log }M=0.2943137\ldots-1,\]
we get the approximation
\[h\text{ Log }\varepsilon=Mk\left\{\sum\frac{1}{A_0}-\sum\frac{1}{A_1}\right\}+\frac{1}{2}\left\{\sum\text{Log }A_0-\sum\text{Log }A_1\right\},\]
which, as we said, is generally quite sufficient for calculating the integer \(h\)\Fn{By a rough estimate, for every reduced number \(\omega\) the absolute value of the difference \(\text{Log }\eta(\omega)-\frac{\pi i\omega}{12}\text{Log }e\) is always \(<0.0018943\).}. To test the accuracy of this formula, whose right-hand side we may denote by \(\mathfrak{M}\), we will apply it \NFolio{C00}{122}to the four fields \(K_1\), \(K_2\), \(K_4\), \(K_5\), for which the values of the numbers \(A_0\), \(A_1\) are given in \Go{en-C00-s12}{§ 12}; the values of \(\mathfrak{M}\) calculated from these are then to be compared with the values of the fundamental units \(\varepsilon\) given above.
\[\begin{gathered}\text{Field }K_1.\\ k=6,\quad k''=1;\quad A_0=1;\quad A_1=4;\quad \mathfrak{M}=0.5851586;\\ \varepsilon=3.8473221,\quad \text{Log }\varepsilon=0.5851585.\end{gathered}\]
\[\begin{gathered}\text{Field }K_2.\\ k=9,\quad k''=1;\quad A_0=1;\quad A_1=7;\quad \mathfrak{M}=1.0966315;\\ \varepsilon=12.4869164,\quad \text{Log }\varepsilon=1.0964550.\end{gathered}\]
\[\begin{gathered}\text{Field }K_4.\\ k=18,\quad k''=3;\quad A_0=1, 7, 7;\quad A_1=4, 9, 13;\quad \mathfrak{M}=2.5147929;\\ \varepsilon=326.9908336,\quad \text{Log }\varepsilon=2.5145356.\end{gathered}\]
\[\begin{gathered}\text{Field }K_5.\\ k=18,\quad k''=3;\quad A_0=1, 13, 13;\quad A_1=4, 7, 9;\quad \mathfrak{M}=2.2169007;\\ \varepsilon=164.9818558,\quad \text{Log }\varepsilon=2.2174362\end{gathered}\]

In all these examples we can conclude with certainty from the approximate formula \(h\text{ Log }\varepsilon=\mathfrak{M}\) above that for the number of classes we have \(h=1\), since \(\mathfrak{M}\) agrees almost exactly with \(\text{Log }\varepsilon\).

In the same way I calculated the number of classes \(h\) for all the fields in the table in \Go{en-C00-s2}{§ 2} and also for the three examples \(ab^2=35\), \(53\), \(91\), to which the values \(h=3\), \(1\), \(9\) correspond.

When we consider that to find the number of classes \(h\) in this way we need not only to know the fundamental unit \(\varepsilon\) but also to construct the modules \(\mathfrak{k}\) and their characters \(\psi\), a task that takes more and more time for larger values of \(ab\), we can attach very little or no \emph{practical} value to the result reached above. By Mr. Minkowski’s beautiful theorem\Fn{Théorèmes arithmétiques (Compte rendu of the Paris Academy for January 26, 1891).}, that in every ideal class there is at least one ideal whose norm is smaller in absolute value than the square root of the fundamental number of the field, the calculation of \(h\) is much shorter; when we decompose the \NFolio{C00}{123}numbers \(\varkappa\) of the form \(z+x\alpha\) or \(z+y\beta\) into their ideal prime factors as described above, we get (in all \(24\) examples I have dealt with) so many equivalences between the ideals in question that they do in fact fall into \(h\) classes, and all that remains is to show that these classes are distinct from one another, which usually presents no difficulty; in cases where \(ab\) is divisible by prime numbers \(p\) of the form \(3m+1\), what is particularly useful for this is that \(N(z+x\alpha+y\beta)\equiv z^3\Mod{ab}\), so the norm of every principal ideal is a cubic residue modulo every such prime number \(p\), and on this the division of the ideal classes into \emph{genera} also rests. Finally, I note that in § 6 of his paper Mr. Markov, too, found the number of classes \(h\) for a few examples in much the same way.

\ShortRule
In the foreword I unfortunately neglected to mention Arnold Meyer’s posthumous paper “Zur Theorie der zerlegbaren Formen, insbesondere der kubischen,” recently published in the Vierteljahrsschrift der Naturforschenden Gesellschaft in Zürich (1897, vol. 42); it was written as early as 1870 and, apart from the determination of the ideal numbers, has only a few points of contact with my work.

\ShortRule
\Head{\SecMark{C00-h2800}{Contents}Contents.}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlcr} & & & \text{Page}\\ \text{Foreword} & & \text{---} & 40\\ \text{§ 1.} & \text{Pure Cubic Number Fields} & \text{---} & 42\\ \text{§ 2.} & \text{Invariants of the Field \(K\)} & \text{---} & 43\\ \text{§ 3.} & \text{The Prime Ideals Dividing \(3ab\)} & \text{---} & 46\\ \text{§ 4.} & \text{The Fundamental Number \(D\)} & \text{---} & 51\\ \text{§ 5.} & \text{The Prime Ideals Not Dividing the Fundamental Number} & \text{---} & 55\\ \text{§ 6.} & \text{\Name{Dirichlet}'s Ideal Function} & \text{---} & 58\\ \text{§ 7.} & \text{The Quadratic Field with Fundamental Number \(-3\)} & \text{---} & 60\\ \text{§ 8.} & \text{The Cubic Law of Reciprocity} & \text{---} & 68\\ \text{§ 9.} & \text{The Function \(\psi\) as a Group Character} & \text{---} & 77\\ \text{§ 10.} & \text{The Roots of the Order \([1, k\varrho]\)} & \text{---} & 81\\ \text{§ 11.} & \text{Binary Quadratic Forms} & \text{---} & 86\\ \text{§ 12.} & \text{Examples} & \text{---} & 102\\ \text{§ 13.} & \text{\Name{Kronecker}'s Limit Theorem} & \text{---} & 114\end{array}\]\par\endgroup

\UnitStart{P01}{1}{1901a. Permutations of the Algebraic Numbers}{1}
\Source{\emph{Festschrift zur Feier des hundertfünfzigjährigen Bestehens der Königlichen Gesellschaft der Wissenschaften zu Göttingen}, Abhandlungen der mathematisch-physikalischen Klasse (Berlin: Weidmann, 1901), pp.~1–17}
\NFolio{P01}{1}\ChapTitle{On the Permutations of the Field of All Algebraic Numbers.}
\Center{By R. Dedekind.}
\NFolio{P01}{3}The present, purely algebraic investigation aims to extend certain theorems about fields of finite degree to infinite fields; but to describe its subject more precisely, we need to recall the meaning of the expressions chosen for the title and a few theorems about them. A detailed development of these concepts and the proofs can be found in the fourth edition (1894) of Dirichlet’s Vorlesungen über Zahlentheorie (Supplement XI), which I will cite below as D.; here, in the first two sections, I take from that account only what is indispensable for our purpose, leaving out the proofs.

\Head{\SecMark{P01-s1}{§ 1. Fields and Irreducible Systems}§ 1.}
\Head{Fields and Irreducible Systems.}
A system \(A\) of real or complex numbers is called a \Sp{field} (D. \Go{en-V94-s160}{§ 160}) if the sums, differences, products, and quotients of any two of these numbers belong to the same system \(A\). The smallest field \(R\) consists of all rational numbers, the largest field \(Z\) of all complex numbers. A field \(A\) is called a \Sp{divisor} of a field \(B\), and at the same time \(B\) is called a \Sp{multiple} of \(A\), if every number contained in \(A\) also belongs to the field \(B\); the field \(R\) is a common divisor, and the field \(Z\) a common multiple, of all fields \(A\). If \(B\) is a multiple of \(A\) and a divisor of \(C\), then \(A\) is a divisor of \(C\). Any given system of fields \(A\), whether their number is finite or infinite, has a definite \Sp{greatest} common divisor \(D\); this field consists of the numbers that belong to all these fields \(A\), and every common divisor of these fields \(A\) is a divisor of \(D\). The same system of fields has a definite \Sp{least} common multiple \(M\); this field \(M\) is the greatest common divisor of all the fields that (like, for example, \(Z\)) are common multiples of the fields \(A\).

A finite system \(T\) of \(m\) numbers \(t_1\), \(t_2 \ldots t_m\) is called \Sp{reducible with respect to the field} \(A\) if there are \(m\) numbers \(a_1\), \(a_2 \ldots a_m\) in \(A\) that satisfy the condition
\[a_1 t_1 + a_2 t_2 + \ldots + a_m t_m = 0\]
and do not all vanish; otherwise the system \(T\) is called \Sp{irreducible with respect to} \(A\) (D. \Go{en-V94-s164}{§ 164}).

\NFolio{P01}{4}A number \(t\) is called \Sp{algebraic with respect to the field} \(A\) if there is a natural number \(n\) for which the \(n + 1\) powers
\[1, t, t^2 \ldots t^{n-1}, t^n\]
form a system reducible with respect to \(A\); the smallest number \(n\) for which this occurs is called the \Sp{degree} of \(t\), and we say that \(t\) is an algebraic number of the \(n\)th degree with respect to \(A\). Obviously such a number \(t\) is the root of an (irreducible) equation
\[t^n + a_1 t^{n-1} + \ldots + a_{n-1} t + a_n = 0,\]
whose coefficients \(a_1\), \(a_2 \ldots a_n\) are numbers of the field \(A\), while the \(n\) powers
\[1, t, t^2 \ldots t^{n-1}\]
form a system irreducible with respect to \(A\). It is easy to see (D. \Go{en-V94-s164}{§ 164}, IX) that the collection \(U\) of all numbers \(u\) of the form
\[u = x_1 t^{n-1} + x_2 t^{n-2} + \ldots + x_{n-1} t + x_n,\]
where \(x_1\), \(x_2 \ldots x_{n-1}\), \(x_n\) are arbitrary numbers in \(A\), is again a field and in fact a multiple of \(A\); we denote this field \(U\) by \(A(t)\), and we say that it arises from \(A\) by \Sp{adjunction} of \(t\). Any \(n + 1\) numbers of this field \(A(t)\) form a system reducible with respect to \(A\), so every number \(u\) is algebraic with respect to \(A\), and its degree is no greater than \(n\); if this degree is \(= n\), then \(A(u)\) is identical with \(A(t)\).

A field \(B\) is called \Sp{finite} with respect to the field \(A\) and of \Sp{degree} \(n\) if there is a system of \(n\) numbers in \(B\) that is irreducible with respect to \(A\), while any \(n + 1\) numbers of the field \(B\) form a system reducible with respect to \(A\); we denote this degree \(n\), which is always a natural number, by the \Sp{symbol} \((B, A)\). Then all numbers in \(B\) are algebraic with respect to \(A\); among them there are also (infinitely many) numbers \(t\) whose degree is \(= n\) (D. \Go{en-V94-s165}{§ 165}, VI), and the field \(A(t)\) that arises from \(A\) by adjunction of such a number \(t\) is the least common multiple \(M\) of the two fields \(A\), \(B\); so we have the theorem
\[(B, A) = (M, A).\tag{1}\]

If \(B\) is itself a multiple of \(A\), so that \(M = B\), then \(B\) is called a \Sp{finite multiple} of \(A\); if, in turn, the field \(C\) is a finite multiple of \(B\), then \(C\) is also a finite multiple of \(A\), and we have the theorem (D. \Go{en-V94-s164}{§ 164}, X)
\[(C, A) = (C, B)(B, A).\tag{2}\]

That a field \(D\) is a divisor of a field \(M\) is fully expressed by \((D, M) = 1\).

But if \(B\) is \Sp{not finite} with respect to \(A\), so that in \(B\) we can always find \(m\) numbers forming a system irreducible with respect to \(A\), however large we choose the natural number \(m\), we will set \((B, A) = \infty\)\Fn{Cf. the end of D. \Go{en-V94-s164}{§ 164}, where \((B, A) = 0\) is set in this case, which is less convenient for the present investigation.}, so that both theorems (1) and (2) hold in general, the latter of course under the earlier assumption that \(B\) is a multiple of \(A\) and a divisor of \(C\).

\NFolio{P01}{5}\Head{\SecMark{P01-s2}{§ 2. Permutations of a Field}§ 2.}
\Head{Permutations of a Field.}
A mapping \(\varphi\) of the field \(A\) that takes each number \(a\) in \(A\) to a corresponding number \(a\varphi\) is called a \Sp{permutation of} \(A\) if it obeys the four laws
\[(u + v)\varphi = u\varphi + v\varphi, (u - v)\varphi = u\varphi - v\varphi, (uv)\varphi = (u\varphi)(v\varphi), \left(\frac{u}{v}\right)\varphi = \frac{u\varphi}{v\varphi},\]
where \(u\), \(v\) are arbitrary numbers in \(A\) (D. \Go{en-V94-s161}{§ 161}); we also say that the permutation \(\varphi\) is relative to the field \(A\), and call the latter simply the \Sp{field of} \(\varphi\), to express that the mapping \(\varphi\) is not to act on any number outside \(A\). If, further, \(T\) is any part of \(A\), that is, a system of numbers \(t\) all contained in \(A\), we denote by \(T\varphi\) the collection of all the images \(t\varphi\) of these numbers \(t\). The number \(t\varphi\) is called \Sp{conjugate to} \(t\).

It follows easily from this definition that the system of numbers \(A\varphi\) is again a \Sp{field}, and that \(\varphi\) takes any two different numbers of the field \(A\) to two different numbers of the \Sp{conjugate} field \(A\varphi\); for this reason the permutation \(\varphi\) can be uniquely inverted, and if we denote by \(\varphi^{-1}\) the mapping of the field \(A\varphi\) that takes every number \(a\varphi\) in \(A\varphi\) to \(a\), it is clear that this \Sp{inverse} \(\varphi^{-1}\) is a \Sp{permutation} of \(A\varphi\) and that \((A\varphi)\varphi^{-1} = A\).

Every field \(A\) has at least one permutation, namely the so-called \Sp{identical} permutation, which takes each of its numbers to itself; we will denote it below by \(A_0\). If \(\varphi\) is any permutation of \(A\) and \(r\) is a \Sp{rational} number, and so is contained in \(A\) as well, then \(r\varphi = r\), from which it follows at once that the field \(R\) of the rational numbers has only a single permutation, the identical permutation \(R_0\).

If the field \(A\) is a divisor of the field \(B\), then every permutation \(\psi\) of \(B\) contains a corresponding permutation \(\varphi\) of \(A\), defined for every number \(a\) of the field \(A\) by \(a\varphi = a\psi\), from which it follows at once that \(A\varphi = A\psi\), so this field is a divisor of the field \(B\psi\). This permutation \(\varphi\) is called \Sp{the divisor of} \(\psi\) \Sp{relative to} \(A\), and conversely \(\psi\) is called \Sp{a multiple of} \(\varphi\) \Sp{relative to} \(B\) (D. \Go{en-V94-s163}{§ 163}). If \(A = B\), then obviously \(\varphi = \psi\); but if \(A\) is different from \(B\), and thus is what we call a \Sp{proper} divisor of \(B\), then \(\varphi\) is also essentially different from \(\psi\), because the two permutations have different domains of action. The sole permutation \(R_0\) of the field \(R\) of the rational numbers is a common divisor of \Sp{all} field permutations, and every divisor of an identical permutation is itself an identical permutation. If the permutation \(\varphi\) of the field \(A\) is a divisor of the permutation \(\psi\), and the latter a divisor of the permutation \(\chi\), then \(\varphi\) is also the divisor of \(\chi\) relative to \(A\).

From the infinite number of theorems to which these concepts lead, we will single out here only two of particular importance; to state them \NFolio{P01}{6}conveniently, we first give the following definition (D. \Go{en-V94-s161}{§ 161}). If \(\mathfrak{P}\) is a (finite or infinite) system of permutations \(\psi\) of arbitrary fields \(B\), a number \(t\) contained in the greatest common divisor of these fields \(B\) is taken by each permutation \(\psi\) to a corresponding number \(t\psi\), and it is called \(n\)\Sp{-valued with respect to} \(\mathfrak{P}\) if \(n\) is the number of distinct values found among these numbers \(t\psi\); obviously every rational number is single-valued with respect to \(\mathfrak{P}\). Our first theorem, which is easy to prove, now reads as follows (D. \Go{en-V94-s163}{§ 163}):

I. If \(\mathfrak{P}\) is a system of field permutations \(\psi\), the totality of all numbers \Sp{single-valued} with respect to \(\mathfrak{P}\) forms a field \(A\); the permutations \(\psi\) all have one and the same divisor \(\varphi\) relative to \(A\), and every common divisor of the permutations \(\psi\) is a divisor of this permutation \(\varphi\).

We will call this field \(A\), which is completely determined by the system \(\mathfrak{P}\), simply \Sp{the field of} \(\mathfrak{P}\), and we will call its permutation \(\varphi\) the \Sp{greatest} common divisor of the permutations \(\psi\), or more briefly \Sp{the remainder of} \(\mathfrak{P}\); if the system \(\mathfrak{P}\) consists of only a single permutation \(\psi\), then obviously \(A\) is also the field of \(\psi\) in the earlier sense, and \(\varphi = \psi\).

While the existence of the divisors of a given field permutation is immediately clear, the converse question goes much deeper; it is answered at least in part by the following second theorem (D. \Go{en-V94-s165}{§ 165}, III):

II. If the field \(B\) is a \Sp{finite} multiple of the field \(A\) and \(\varphi\) is a permutation of \(A\), the degree \((B, A)\) is also the number of all distinct permutations \(\psi\) of \(B\) that are multiples of \(\varphi\); moreover, \(A\) is the field, and \(\varphi\) the remainder, of the system \(\mathfrak{P}\) of these permutations \(\psi\).

The best-known example of this theorem comes from considering the field \(Z\) of all numbers and the field \(X\) of all real numbers. Obviously \(Z = X(i)\), where \(i\) is a root of the quadratic equation \(i^2 + 1 = 0\); the two numbers \(1\), \(i\) form a system irreducible with respect to \(X\), each number in \(Z\) can be expressed in one and only one way in the form \(x_1 + i x_2\), with \(x_1\), \(x_2\) in \(X\), and consequently \((Z, X) = 2\). Now if \(\varphi\) denotes the identical permutation of \(X\), there really are two and only two distinct permutations \(\psi\) of \(Z\) that are multiples of \(\varphi\); one is the identical permutation of \(Z\), while the other is defined by \((x_1 + i x_2)\psi = x_1 - i x_2\).

\Head{\SecMark{P01-s3}{§ 3. Permutations of the Field of All Algebraic Numbers}§ 3.}
\Head{Permutations of the Field of All Algebraic Numbers.}
The last main theorem we singled out, II, assumes that the field \(B\) is a \Sp{finite} multiple of the field \(A\); if we drop this assumption, the question of whether every permutation \(\varphi\) of \(A\) has at least one multiple \(\psi\) relative to \(B\) seems to me to run up against the greatest difficulties. Take, for example, the real quadratic field \(A = R(\sqrt{2})\), which arises from the rational field \(R\) by adjunction of \(\sqrt{2}\). Then \(A\) has a nonidentical permutation \(\varphi\) that takes \(\sqrt{2}\) to \(-\sqrt{2}\), and since \(A\) is a \NFolio{P01}{7}divisor of the field \(X\) of all real numbers, the question arises: is there a multiple of \(\varphi\) relative to \(X\)? I do not know, but I believe the answer is no; the numbers of the real field \(X\) seem to me to be so inseparably bound together by continuity that I suspect it can have no permutation at all other than the identical one, and from this it would follow that the field \(Z\) of all numbers has only the two permutations named at the end of \Go{en-P01-s2}{§ 2}. After a few unsuccessful attempts to be sure of this, I gave up the investigation; I would be all the more pleased if another mathematician would send me a decisive answer to this question.

The same question, however, can be answered completely if we confine ourselves to the discontinuous domain \(H\) of all algebraic numbers. By an \Sp{algebraic number} without qualification we mean here any number \(t\) that is algebraic with respect to the rational field \(R\), and so is a root of an equation
\[t^n + a_1 t^{n-1} + a_2 t^{n-2} + \ldots + a_{n-1} t + a_n = 0\]
with \Sp{rational} coefficients \(a_1\), \(a_2 \ldots a_{n-1}\), \(a_n\). The collection \(H\) of all these numbers \(t\) is, as we know, a \Sp{field}, and by an \Sp{algebraic field} without qualification we mean any divisor of \(H\); obviously \(H\) is not a finite multiple of \(R\), so \((H, R) = \infty\). We mention further that every number \(t\psi\) \Sp{conjugate} to an algebraic number \(t\) (\Go{en-P01-s2}{§ 2}) is also algebraic; for since the rational coefficients \(a_1\), \(a_2 \ldots a_n\) are taken to themselves by every permutation \(\psi\), \(t\psi\) must satisfy the same equation of which \(t\) is a root. We now proceed to prove the following existence theorem:

III. If \(\varphi\) is a permutation of an algebraic field \(A\), the field \(H\) of all algebraic numbers has at least one permutation \(\omega\) that is a multiple of \(\varphi\).

If \(H\) is a finite multiple of \(A\), our theorem is an immediate consequence of the main theorem II mentioned above (in \Go{en-P01-s2}{§ 2}); in what follows we therefore confine ourselves to the opposite case \((H, A) = \infty\), while \((A, R)\) can be finite or infinite. The proof then rests mainly on an important property of the field \(H\), first pointed out by G. Cantor\Fn{Ueber eine Eigenschaft des Inbegriffes aller reellen algebraischen Zahlen (Crelle's Journal, vol. 77). I, too, had found this theorem extended to the field \(H\), but I doubted its fruitfulness until I was shown otherwise by the beautiful proof of the existence of transcendental numbers that Cantor gave in § 2 of his paper.}, which is that all the numbers of this field \(H\) can be arranged in a simply infinite sequence
\[h_1, h_2, h_3 \ldots h_r, h_{r+1} \ldots,\tag{\(h\)}\]
in such a way that to each natural number \(r\) there corresponds a definite algebraic number \(h_r\), and conversely to every algebraic number \(t\) there corresponds one (and only one) natural number \(r\) for which \(h_r = t\). Such an arrangement (a mapping \NFolio{P01}{8}of the field \(H\) by the sequence of natural numbers \(r\)) can be made in infinitely many different ways; we base our proof on one particular such arrangement \((h)\), it does not matter which, and we call the natural number \(r\) the \Sp{index} of the algebraic number \(h_r\).

Since we are assuming \((H, A) = \infty\), \(A\) is a proper divisor of \(H\), that is, there are numbers in \(H\), and thus in the sequence \((h)\), that are \Sp{not} contained in \(A\); among all these numbers there is one completely definite number \(t = h_r\) that has the \Sp{smallest} index \(r\), and we will also call this number \(r\) the \Sp{index of the field} \(A\); if \(r > 1\), the \(r - 1\) numbers \(h_1\), \(h_2 \ldots h_{r-1}\) preceding the number \(t\) are all contained in \(A\). Now since the number \(t\) is also algebraic with respect to \(A\), by adjunction of \(t\) we get from \(A\) (by \Go{en-P01-s1}{§ 1}) a field
\[A_1 = A(t)\]
that is a \Sp{finite} multiple of \(A\) and at the same time a divisor of \(H\). For brevity we will call this field \(A_1\), which is completely determined by \(A\) and by the arrangement \((h)\) we have taken as our basis, the \Sp{next} multiple of \(A\). But the field \(H\) cannot be a finite multiple of \(A_1\), since otherwise [by (2) in \Go{en-P01-s1}{§ 1}] \(H\) would also be a finite multiple of \(A\), so \((H, A_1) = \infty\); we can therefore apply to \(A_1\) the same reasoning we have just applied to \(A\), and by continuing in the same way we get from the field \(A\) an obviously infinite chain \((A)\) of fields
\[A, A_1, A_2 \ldots A_s, A_{s+1} \ldots,\tag{\(A\)}\]
in which each succeeding term \(A_{s+1}\) is the next multiple of the preceding term \(A_s\), while all are at the same time divisors of \(H\). Moreover, since the field \(A_1 = A(t)\) contains not only the numbers \(h_1\), \(h_2 \ldots h_{r-1}\) already in \(A\) but also the new number \(t = h_r\), its index is \(\geqq r + 1\), and by repeating the same inference we see that the field \(A_s\) certainly contains all the numbers of the sequence \((h)\) whose index is \(< r + s\). Now since every algebraic number has a definite finite index, whenever one or more such numbers \(u\), \(v \ldots\) are given in finite number, we can always choose the natural number \(s\) large enough for all these numbers to be contained in the field \(A_s\), and hence in all the succeeding fields \(A_{s+1}\), \(A_{s+2} \ldots\).

Let us now assume that some permutation \(\varphi\) of the field \(A\) is given. Since the number \(t = h_r\) is not contained in \(A\), we have \((A_1, A) \geqq 2\) for the finite degree; thus by the main theorem II (in \Go{en-P01-s2}{§ 2}) for finite multiples there are always several distinct permutations \(\psi\) of the field \(A_1 = A(t)\) that are multiples of \(\varphi\), and each of these permutations \(\psi\) is completely determined by the conjugate number \(t\psi\) to which \(\psi\) takes the number \(t\). As far as our proof itself goes, it would make no difference at all which of these permutations \(\psi\), whose number is \(= (A_1, A)\), we chose; but to give completely definite rules for everything, we proceed as follows. Since the numbers \(t\psi\) (as noted above) are also algebraic and so occur in the sequence \((h)\), and moreover are all different \NFolio{P01}{9}from one another, we stipulate that we will always choose the permutation \(\psi\) for which the index of \(t\psi\) is as small as possible; we will denote this permutation of \(A_1\), which is completely determined by \(\varphi\) and the arrangement \((h)\), by \(\varphi_1\) and call it the \Sp{next multiple} of the given permutation \(\varphi\). Obviously we can now proceed with this permutation \(\varphi_1\) of the field \(A_1\) in exactly the same way as we have just done with the permutation \(\varphi\) of the field \(A\), and by continuing this construction we get from the given permutation \(\varphi\) an infinite chain
\[\varphi, \varphi_1, \varphi_2 \cdots \varphi_s, \varphi_{s+1} \cdots\tag{\(\varphi\)}\]
in which each \(\varphi_s\) is a permutation of \(A_s\), and \(\varphi_{s+1}\) is the next multiple of \(\varphi_s\).

Once we have formed the two chains \((A)\) and \((\varphi)\) of fields \(A_s\) and their permutations \(\varphi_s\), the proof of our theorem III is very simple. We define a \Sp{mapping} \(\omega\) of the field \(H\) as follows. If \(u\) is any algebraic number, then by an earlier remark there are fields \(A_s\) in the chain \((A)\) that contain the number \(u\); if \(n\) is the \Sp{smallest} number \(s\) for which this happens, we stipulate that the mapping \(\omega\) shall take \(u\) to the image
\[u\omega = u\varphi_n;\]
this completely determines the mapping \(\omega\) of the field \(H\), and we will now prove that it is a \Sp{permutation of} \(H\) and at the same time a \Sp{multiple of} \(\varphi\). First we note that the number \(u\) of the field \(A_n\) is also contained in all the succeeding fields \(A_{n+1}\), \(A_{n+2} \ldots\) of the chain \((A)\), and thus in \(A_s\) whenever we take \(s \geqq n\); since \(\varphi_s\) is also a multiple of \(\varphi_n\), it follows from the definition of \(\omega\) that we also have
\[u\omega = u\varphi_s.\]
If now \(v\) is also an algebraic number, we can choose \(s\) large enough that both numbers \(u\), \(v\), and hence also their sum, difference, product, and quotient, belong to one and the same field \(A_s\), and from this, as just noted, it also follows that
\[\begin{aligned} & u\omega = u\varphi_s, v\omega = v\varphi_s \\ & (u + v)\omega = (u + v)\varphi_s, (u - v)\omega = (u - v)\varphi_s, \\ & (uv)\omega = (uv)\varphi_s, \left(\frac{u}{v}\right)\omega = \left(\frac{u}{v}\right)\varphi_s; \end{aligned}\]
since \(\varphi_s\) is a \Sp{permutation} of the field \(A_s\), and thus obeys the basic laws given in \Go{en-P01-s2}{§ 2}, it follows at once that the mapping \(\omega\) of the field \(H\) obeys the same basic laws and is thus a \Sp{permutation of} \(H\). If, further, \(a\) denotes any number of the field \(A\), then by the definition of \(\omega\) we also have \(a\omega = a\varphi\), so \(\omega\) is a multiple of \(\varphi\), which was to be proved.

\Head{\SecMark{P01-s4}{§ 4. Generalization}§ 4.}
\Head{Generalization.}
We will now complete and generalize theorem III just proved by the following remarks, always taking \(H\) to be the field consisting of \NFolio{P01}{10}\Sp{all} algebraic numbers. First it is easy to see that the theorem still holds if the field \(H\) is replaced by any algebraic field \(B\) that is a multiple of the field \(A\). For if \(\varphi\) is again a permutation of \(A\), there is, as we now know, at least one permutation \(\omega\) of \(H\) that is a multiple of \(\varphi\); if \(\psi\) denotes the divisor of \(\omega\) relative to \(B\), then by an earlier remark (\Go{en-P01-s2}{§ 2}) \(\varphi\) is at the same time the divisor of \(\psi\) relative to \(A\). We therefore have the following theorem:

IV. If the field \(A\) is a divisor of the algebraic field \(B\), every permutation \(\varphi\) of \(A\) has at least one multiple relative to \(B\).

When \(B\) is a \Sp{finite} multiple of \(A\), this is obviously only a special case of theorem II (in \Go{en-P01-s2}{§ 2}), which also gives the more precise statement that the degree \((B, A)\) is the exact number of all the distinct permutations \(\psi\). We can now also prove easily that in the opposite case, when \(B\) is \Sp{not a finite} multiple of \(A\), the number of permutations \(\psi\) of \(B\) that are multiples of the same permutation \(\varphi\) of \(A\) is \Sp{infinitely large}, and so is again \(= (B, A)\) if we retain the meaning assigned to the symbol at the end of \Go{en-P01-s1}{§ 1}. This follows by considering the fields \(A'\) that (like, for example, \(A\) itself) are \Sp{finite} multiples of \(A\) and at the same time divisors of \(B\). Since every such field \(A'\) is different from \(B\) and so is a proper divisor of \(B\), there are certainly numbers \(t\) in \(B\) that are not contained in \(A'\), and consequently by adjunction of such an algebraic number \(t\) we get from \(A'\) a field \(A'' = A'(t)\) that is a \Sp{finite} multiple of \(A'\), and thus of \(A\) as well, and at the same time again a divisor of \(B\); and since \((A'', A') \geqq 2\), and thus \((A'',\penalty300  A) = (A'',\penalty300  A')(A',\penalty300  A) \geqq 2(A',\penalty300  A)\), it is clear that if \(m\) denotes an arbitrarily large given natural number, among all the fields \(A'\) there are some for which \((A', A) \geqq m\). By theorem II (in \Go{en-P01-s2}{§ 2}) such a field \(A'\) certainly has at least \(m\) distinct permutations
\[\varphi'_1, \varphi'_2 \cdots \varphi'_m\]
that are multiples of the given permutation \(\varphi\) of \(A\), and since \(A'\) is a divisor of \(B\), by theorem IV just proved each of these \(m\) permutations \(\varphi'\) has at least one multiple \(\psi\) relative to \(B\); the \(m\) permutations
\[\psi_1, \psi_2 \cdots \psi_m\]
we get in this way are consequently also multiples of \(\varphi\), and they are all distinct from one another, since every permutation \(\psi\) of \(B\) has only a single, completely definite divisor \(\varphi'\) relative to \(A'\). Since \(m\) can be taken arbitrarily large, it follows that the number of all the distinct permutations \(\psi\) of \(B\) that are multiples of the same permutation \(\varphi\) of \(A\) is infinitely large, so \(= (B, A)\), which was to be proved.

Under the same assumption we will finally show that the last part of theorem II (in \Go{en-P01-s2}{§ 2}) still holds as well. The system \(\mathfrak{P}\) of all permutations \(\psi\) of \(B\) that are multiples of the permutation \(\varphi\) of \(A\) has (by theorem I in \Go{en-P01-s2}{§ 2}) a definite greatest common divisor or remainder \(\chi\), and since \(\varphi\) is a common divisor of all the permutations \(\psi\), and thus a divisor of \NFolio{P01}{11}\(\chi\) as well, the field \(C\) of this permutation \(\chi\) is a multiple of \(A\) and at the same time a divisor of \(B\). Now if we make the \Sp{assumption} that \(C\) differs from \(A\), and thus that \((C, A) \geqq 2\), then, as we have just proved, \(C\) has at least one permutation \(\chi'\) \Sp{different} from \(\chi\) that is also a multiple of \(\varphi\); since moreover \(C\) is a divisor of \(B\), \(B\) has at least one permutation \(\psi'\) that is a multiple of \(\chi'\), and thus of \(\varphi\) as well, and consequently also belongs to the system \(\mathfrak{P}\); so \(\chi\), as the remainder of \(\mathfrak{P}\), must also be a divisor of \(\psi'\). It would follow that \(\psi'\) has two different divisors \(\chi\), \(\chi'\) relative to the same field \(C\), which is impossible. Our \Sp{assumption} above that the fields \(A\), \(C\) are different is therefore inadmissible, and it follows obviously that \(\chi = \varphi\). We can now complete theorem IV above as follows:

V. If the field \(A\) is a divisor of the algebraic field \(B\) and \(\varphi\) is a permutation of \(A\), then the degree \((B, A)\), whether finite or infinite, is the number of all distinct permutations \(\psi\) of \(B\) that are multiples of \(\varphi\); moreover, \(A\) is the field, and \(\varphi\) the remainder, of the system \(\mathfrak{P}\) of these permutations \(\psi\).

\Head{\SecMark{P01-s5}{§ 5. Groups of Permutations}§ 5.}
\Head{Groups of Permutations.}
It follows directly from what precedes that the field \(H\), which consists of all algebraic numbers, has infinitely many distinct permutations \(\omega\). Now since each number \(t\) contained in \(H\) is taken by a permutation \(\omega\) to another algebraic number \(t\omega\), the field \(H\omega\) conjugate to \(H\) is certainly a divisor of \(H\), but we can easily show that \(H\omega = H\) always. For if we again consider any equation with rational coefficients of which a given algebraic number \(t\) is a root, and denote by \(t_1\), \(t_2 \ldots t_m\) all the \(m\) distinct roots of this equation, they too belong to the field \(H\) and (as noted in \Go{en-P01-s2}{§ 2}) \(\omega\) takes them to just as many \Sp{distinct} numbers \(t_1\omega\), \(t_2\omega \ldots t_m\omega\); but since the latter satisfy the same equation, one of them must agree with the given number \(t\), and thus every number \(t\) of the field \(H\) is also contained in \(H\omega\), from which the assertion \(H\omega = H\) above obviously follows. We express this property of the field \(H\), that each of its permutations takes it onto itself, by calling it a \Sp{normal field} (cf. D. \Go{en-V94-s166}{§ 166}). An immediate consequence, or rather just another way to express this property, is that the inverse \(\omega^{-1}\) of every permutation \(\omega\) of \(H\) is also a permutation of \(H\) (\Go{en-P01-s2}{§ 2}).

It is now time to recall one more concept from the general theory of field permutations, namely their \Sp{composition} (D. \Go{en-V94-s162}{§ 162}). For brevity we confine ourselves here to the following special case\Fn{I will remark in passing here that one can also define the resultant \(\varphi\psi\) quite generally when \(\varphi\), \(\psi\) are permutations of two \Sp{arbitrary} fields \(A\), \(B\); there is one and only one divisor \(A'\) of \(A\) that \(\varphi\) takes to the greatest common divisor of \(A\varphi\) and \(B\), and the resultant \(\varphi\psi\) is defined as a permutation of this field \(A'\) by \(x(\varphi\psi) = (x\varphi)\psi\), where \(x\) denotes any number in \(A'\). The two theorems \((\varphi\psi)^{-1} = \psi^{-1}\varphi^{-1}\) and \((\varphi\psi)\chi = \varphi(\psi\chi)\) continue to hold, while other theorems require certain modifications.}. Let \(M\) be an arbitrary field, and let \(\mathfrak{E}\) be the collection \NFolio{P01}{12}of all the permutations \(\varepsilon\) of \(M\) that take \(M\) \Sp{onto itself}, and thus satisfy the condition \(M\varepsilon = M\); there is always at least one such permutation, namely the identical permutation \(M_0\) of \(M\), and every inverse \(\varepsilon^{-1}\) is also contained in \(\mathfrak{E}\). Any two such permutations \(\varphi\), \(\psi\) (the same or different) generate a \Sp{resultant} \(\varphi\psi\), which is defined for every number \(x\) in \(M\) by
\[x(\varphi\psi) = (x\varphi)\psi\]
and is again a permutation of \(M\) contained in \(\mathfrak{E}\). From this follow the two theorems
\[(\varphi\psi)^{-1} = \psi^{-1}\varphi^{-1}, (\varphi\psi)\chi = \varphi(\psi\chi),\]
where \(\chi\) also denotes any permutation contained in \(\mathfrak{E}\), and the resultant \(\varphi\varphi^{-1}\) is the identical permutation \(M_0\). A system \(\mathfrak{A}\) of permutations \(\alpha\) contained in \(\mathfrak{E}\) is called a \Sp{group} if 1. the resultants of any two permutations \(\alpha\) and 2. all the inverses \(\alpha^{-1}\) belong to the same system \(\mathfrak{A}\), and it is called finite or infinite according as the number of permutations \(\alpha\) is finite or infinite; in the former case it is easy to see that condition 2 is already a necessary consequence of condition 1. The collection \(\mathfrak{E}\) is itself a group, and likewise the identical permutation \(M_0\) alone forms a group contained in every group \(\mathfrak{A}\). For finite groups we now have the following fundamental theorem (D. \Go{en-V94-s166}{§ 166}, I):

VI. If a finite group \(\mathfrak{A}\) consists of \(n\) permutations of the field \(M\), and \(A\) is the field of \(\mathfrak{A}\), then \((M, A) = n\), so \(M\) is a finite multiple of \(A\), and the remainder of \(\mathfrak{A}\) is the identical permutation \(A_0\) of \(A\). At the same time it follows from theorem II (in \Go{en-P01-s2}{§ 2}) that the group \(\mathfrak{A}\) is also the collection of all multiples of \(A_0\) relative to \(M\).

It is easy to see that this theorem VI, together with theorem II (in \Go{en-P01-s2}{§ 2}), contains Galois’s theory in its entirety. To go into this a little further, let us assume that the group \(\mathfrak{E}\) above is \Sp{finite}, from which it follows of course that every group \(\mathfrak{A}\) contained in \(\mathfrak{E}\) is finite as well. If \(E\) denotes the field of the group \(\mathfrak{E}\) and \(E_0\) its identical permutation, then by VI \(M\) is a finite multiple of \(E\), the remainder of \(\mathfrak{E}\) is \(E_0\), and conversely \(\mathfrak{E}\) is the collection of all multiples of \(E_0\) relative to \(M\). The heart of Galois’s theory is that the fields \(A\) that are divisors of \(M\) and at the same time multiples of \(E\), on the one hand, and the groups \(\mathfrak{A}\) contained in \(\mathfrak{E}\), on the other, are in one-to-one correspondence. \Sp{First}, each such group \(\mathfrak{A}\) has a definite field \(A\), which consists of all numbers of the field \(M\) that are single-valued with respect to \(\mathfrak{A}\), and so is a divisor of \(M\); since every number contained in \(E\), and thus single-valued with respect to \(\mathfrak{E}\), is also single-valued with respect to \(\mathfrak{A}\), it follows that \(A\) is also a multiple of \(E\). Moreover, since by VI \(\mathfrak{A}\) is the \NFolio{P01}{13}collection of all multiples, relative to \(M\), of the identical permutation \(A_0\) of \(A\), two different groups \(\mathfrak{A}\) also have two different fields \(A\). \Sp{Second}, then, we need only show that, conversely, every field \(A\) that is a divisor of \(M\) and a multiple of \(E\) really is the field of a group \(\mathfrak{A}\) contained in \(\mathfrak{E}\). To begin with, by the theorem \((M,\penalty300  E) = (M,\penalty300  A)(A,\penalty300  E)\) mentioned in \Go{en-P01-s1}{§ 1}, \(M\) is a finite multiple of \(A\); so by theorem II (in \Go{en-P01-s2}{§ 2}) the degree \((M, A)\) is also the number of all permutations \(\alpha\) of \(M\) that are multiples of the identical permutation \(A_0\) of \(A\), and at the same time \(A\) is the field, and \(A_0\) the remainder, of the system \(\mathfrak{A}\) of these permutations \(\alpha\). Thus we need only prove that this system \(\mathfrak{A}\) is a group contained in \(\mathfrak{E}\). Since \(A\) is a multiple of \(E\), and thus \(E_0\) is the divisor of \(A_0\) relative to \(E\), every permutation \(\alpha\) is a multiple of \(E_0\) as well and consequently contained in the group \(\mathfrak{E}\). Further, if \(x\) denotes any number in the field \(A\), then \(x = xA_0 = x\alpha\), and so also \(x\alpha^{-1} = x\); if \(\alpha_1\), \(\alpha_2\) are two such permutations \(\alpha\), it follows from this also that \(x(\alpha_1\alpha_2) = (x\alpha_1)\alpha_2 = x\alpha_2 = x\), so the resultant \(\alpha_1\alpha_2\) belongs to the same system \(\mathfrak{A}\); this system is consequently a group, which was to be proved.

From the correspondence now proved between the fields \(A\) and the groups \(\mathfrak{A}\) follow at once the remaining theorems of Galois’s theory, which deal with the relations among several such fields \(A\) and the corresponding relations among the associated groups \(\mathfrak{A}\) (D. \Go{en-V94-s166}{§ 166}). We need not go into all this here, since it is well enough known, and we have recalled what precedes only to draw attention now to the different behavior of \Sp{infinite} permutation groups.

\Head{\SecMark{P01-s6}{§ 6. Infinite Groups of Permutations}§ 6.}
\Head{Infinite Groups of Permutations.}
We have seen that the field \(H\) consisting of all algebraic numbers has infinitely many permutations \(\omega\), and that each takes it onto itself; these permutations \(\omega\) therefore form an \Sp{infinite group}, which we will denote by \(\mathfrak{G}\), and we ask whether there might be a one-to-one correspondence here too between algebraic fields \(A\) (the divisors of \(H\)) and the groups \(\mathfrak{A}\) contained in \(\mathfrak{G}\).

If we start from any algebraic field \(A\) and denote its identical permutation by \(A_0\), then by theorem V (in \Go{en-P01-s4}{§ 4}), which here takes the place of theorem II (in \Go{en-P01-s2}{§ 2}) entirely, there are always permutations \(\alpha\) of the field \(H\) that are multiples of \(A_0\); whether their number \((H, A)\) is finite or infinite, \(A\) is always the field, and \(A_0\) the remainder, of the system \(\mathfrak{A}\) of these permutations \(\alpha\). And since \(A_0\) is an identical permutation, it is easy to see (as at the end of \Go{en-P01-s5}{§ 5}) that this system \(\mathfrak{A}\), contained in \(\mathfrak{G}\), is a group; we will call it the \Sp{identity group of the field} \(A\). Further, since \(A\) is the field of \(\mathfrak{A}\), as we have already noted, it follows that two different fields \(A\) also have two different \NFolio{P01}{14}identity groups \(\mathfrak{A}\). The question raised above could therefore be answered in the affirmative if we could prove that every group \(\mathfrak{A}\) contained in \(\mathfrak{G}\) is the identity group of a field \(A\), which indeed is the case for \Sp{finite} groups \(\mathfrak{A}\) by theorem VI (in \Go{en-P01-s5}{§ 5}). Now it is true that every \Sp{infinite} group \(\mathfrak{A}\) also has a definite field \(A\) that is a divisor of \(H\), and thus algebraic, and since \(\mathfrak{A}\) always contains the identical permutation of \(H\), the remainder of \(\mathfrak{A}\) is certainly the identical permutation \(A_0\) of this field \(A\); so \(\mathfrak{A}\) contains only permutations \(\alpha\) of \(H\) that are also contained in the identity group \(\mathfrak{A}'\) of the field \(A\). But what is missing is a proof that conversely every permutation \(\alpha'\) contained in \(\mathfrak{A}'\), that is, every multiple of \(A_0\) relative to \(H\), is also contained in the given group \(\mathfrak{A}\), or, in other words, that the fields of two different groups are also different. At first I thought this very likely, and it was only after several unsuccessful attempts to prove it that I succeeded in convincing myself that the conjecture was wrong, by an example that I will now give to close this paper.

This example concerns not the full field \(H\) but the simplest class of \Sp{infinite cyclotomic fields}. If \(p\) is a fixed natural prime number, to every natural number \(n\) there corresponds a definite root of unity
\[u_n = \cos\frac{2\pi}{p^n} + i\sin\frac{2\pi}{p^n},\tag{1}\]
and we will denote by \(P_n\) the cyclotomic field \(R(u_n)\) of degree \(\varphi(p^n) = (p - 1)p^{n-1}\) generated by it, while \(P_0\) is the field \(R\) of the rational numbers. From
\[u_n = u_{n+1}^p\tag{2}\]
it follows that in the infinite chain of fields
\[P_0, P_1, P_2, P_3 \ldots\]
each term \(P_n\) is a divisor of the next term \(P_{n+1}\), and thus of every following term \(P_{n+s}\) as well.

Whenever we have a chain of fields \(P_n\) with this last property, its least common multiple \(M\) can contain no numbers other than numbers \(t\) that already belong to at least one field \(P_n\) and so also to all the succeeding fields \(P_{n+s}\); for the collection of all these numbers \(t\) does indeed, as is easy to see, form a field, which is obviously a divisor of \(M\) but at the same time a multiple of all the \(P_n\), hence a multiple of \(M\) as well, and thus \(= M\); for this reason we can conveniently denote this multiple \(M\) also by \(P\infty\). Now if \(\varepsilon\) is any permutation of \(M\), and \(\varepsilon_n\) is the divisor of \(\varepsilon\) relative to \(P_n\), we get an infinite chain of permutations
\[\varepsilon_0, \varepsilon_1, \varepsilon_2, \varepsilon_3 \cdots\]
in which each term \(\varepsilon_n\) is a divisor of all succeeding terms \(\varepsilon_{n+s}\). Conversely, if we have a given chain of permutations \(\varepsilon_n\) of the fields \(P_n\) with this last property, it follows easily from the constitution of the \NFolio{P01}{15}field \(M\) discussed above (as in \Go{en-P01-s3}{§ 3}) that there is one and only one permutation \(\varepsilon\) of \(M\) that is a multiple of all these permutations \(\varepsilon_n\).

If we apply this to our case of the cyclotomic fields \(P_n = R(u_n)\) and denote by \(\mathfrak{E}\) the collection of all permutations \(\varepsilon\) of their least multiple \(M = P\infty\), then the divisor \(\varepsilon_n\) of \(\varepsilon\) relative to \(P_n\) is completely determined by the number \(u_n\varepsilon_n = u_n\varepsilon\) conjugate to \(u_n\), and this number, as we know, is always a power of \(u_n\) with an exponent that is not divisible by \(p\) and can be replaced by any number congruent to it modulo \(p^n\); if we denote this number by \((n, \varepsilon)\), then
\[u_n\varepsilon_n = u_n\varepsilon = u_n^{(n, \varepsilon)},\tag{3}\]
and since from (2) we also have
\[u_n\varepsilon = (u_{n+1}\varepsilon)^p\]
and thus
\[u_n^{(n, \varepsilon)} = u_{n+1}^{p(n+1, \varepsilon)} = u_n^{(n+1, \varepsilon)},\]
we have
\[(n, \varepsilon) \equiv (n + 1, \varepsilon) \Mod{p^n},\tag{4}\]
and this congruence expresses that \(\varepsilon_n\) is a divisor of \(\varepsilon_{n+1}\). Conversely, if we have a chain of such numbers \((n, \varepsilon)\), not divisible by \(p\) and satisfying conditions (4), it follows from the general remarks above that there is one and only one corresponding permutation \(\varepsilon\) of \(M\), which is determined by (3). Here we may stipulate that \((n, \varepsilon)\) is positive and less than \(p^n\), and if we set \((n + 1, \varepsilon) = (n, \varepsilon) + c_n p^n\), then \(0 \leqq c_n < p\); any arbitrarily chosen infinite sequence of such numbers \(c_1\), \(c_2\), \(c_3 \ldots\) gives, in combination with each of the \(p - 1\) numbers \((1, \varepsilon)\), a definite permutation \(\varepsilon\), and it follows that the collection \(\mathfrak{E}\) of all \(\varepsilon\) forms in a certain sense a \Sp{continuous} manifold, which we will not go into any further here.

As we know, every permutation takes the field \(P_n\) onto itself, so \(P_n\varepsilon = P_n\varepsilon_n = P_n\), and obviously from this \(M\varepsilon = M\) follows as well; thus the collection \(\mathfrak{E}\) (by \Go{en-P01-s5}{§ 5}) forms a \Sp{group}. If \(\varepsilon\), \(\varepsilon'\), and hence also \(\varepsilon\varepsilon'\), are contained in \(\mathfrak{E}\), it follows from (3) that
\[u_n(\varepsilon\varepsilon') = (u_n\varepsilon)\varepsilon' = (u_n\varepsilon')^{(n, \varepsilon)} = u_n^{(n, \varepsilon)(n, \varepsilon')},\]
and thus
\[(n, \varepsilon\varepsilon') \equiv (n, \varepsilon)(n, \varepsilon') \Mod{p^n},\tag{5}\]
and since the right-hand side is unchanged when \(\varepsilon\), \(\varepsilon'\) are interchanged, it follows that
\[\varepsilon\varepsilon' = \varepsilon'\varepsilon,\tag{6}\]
so \(\mathfrak{E}\) is an Abelian group.

By repeated composition with itself and its inverse \(\varepsilon^{-1}\), each permutation \(\varepsilon\) generates the sequence of all its \Sp{powers} \(\varepsilon^r\), which form a group that we will denote by \([\varepsilon]\). It is now of some interest to ask whether, besides the identical permutation \(M_0\) of \(M\), which by itself forms a group, there are other finite permutations, that is, permutations \(\alpha\) that generate a \Sp{finite} \NFolio{P01}{16}group \([\alpha]\). If \(m\) denotes the number of distinct permutations \(\alpha^r\) contained in such a group \([\alpha]\), then as we know \(\alpha^m = M_0\), and conversely, if a natural number \(m\) satisfies this condition, it follows that \(\alpha\) is finite. By (3), (4), and (5), this requirement means that for every natural number \(n\) the permutation \(\alpha\) must satisfy the conditions
\[(n, \alpha)^m \equiv 1, (n, \alpha) \equiv (n + 1, \alpha) \Mod{p^n}.\tag{7}\]
If we exclude the case \(p = 2\), a closer examination, which presents no great difficulties, shows that there are only \(p - 1\) finite permutations \(\alpha\); they are determined by
\[(n, \alpha) \equiv (1, \alpha)^{p^{n-1}} \Mod{p^n},\tag{8}\]
and we get them all by letting \((1, \alpha)\) run through any complete system of numbers incongruent modulo \(p\) and not divisible by \(p\); the corresponding numbers \((n, \alpha)\) give all \(p - 1\) roots \(x_n\) of the congruence
\[x_n^{p-1} \equiv 1 \Mod{p^n},\tag{9}\]
and from this it follows that these \(p - 1\) permutations \(\alpha\) satisfy the condition
\[\alpha^{p-1} = M_0.\tag{10}\]
They form a group \(\mathfrak{A}\), and if for \((1, \alpha)\) we choose a primitive root modulo the prime \(p\), this group is \(\mathfrak{A} = [\alpha]\). Further, if \(A\) denotes the field of \(\mathfrak{A}\), it follows from theorem VI (in \Go{en-P01-s5}{§ 5}) that \((M, A) = p - 1\), so \(M\) is a finite multiple of \(A\).\Fn{In the case \(p = 2\) excluded above, we easily find that there are \Sp{two} finite permutations of \(M\), namely the identical one and another that takes every root of unity \(u_n\) to \(u_n^{-1}\).}

It is now not difficult either to find all the finite and infinite divisors of the field \(M\) and to determine the corresponding identity groups contained in \(\mathfrak{E}\). For brevity we will leave this aside, and to close we will only give the promised example showing that not every group contained in \(\mathfrak{E}\) is an identity group, or, in other words, that two different groups can have the same field.

We denote by \(g\) a fixed choice of primitive root modulo every power of the (odd) prime number \(p\) and define a permutation \(\beta\) of our field \(M\) by the congruence
\[(n, \beta) \equiv g \Mod{p^n},\]
which holds for every natural number \(n\), so that the existence condition (4) is satisfied. If \(\beta_n\) again denotes the divisor of \(\beta\) relative to \(P_n\), then
\[u_n\beta_n = u_n^g, u_n\beta_n^r = u_n^{g^r},\]
and since the powers
\[g, g^2, g^3 \ldots g^{\varphi(p^n)}\]
\NFolio{P01}{17}form a complete system of numbers incongruent modulo \(p^n\) and not divisible by \(p\), the powers
\[\beta_n, \beta_n^2, \beta_n^3 \ldots \beta_n^{\varphi(p^n)}\]
exhaust \Sp{all} permutations of the field \(P_n\) of finite degree; hence, by a familiar theorem (or by II in \Go{en-P01-s2}{§ 2}), any number \(t\) in \(P_n\) that satisfies the condition \(t\beta = t\), and so also the conditions \(t\beta^r = t\), must be \Sp{rational}, and thus belong to the field \(R\). We now return to the permutation \(\beta\) of the field \(M\), consider the group \(\mathfrak{B} = [\beta]\) consisting of all powers of \(\beta\), and look for its field, that is, the collection \(B\) of all numbers \(t\) in the field \(M\) that are single-valued with respect to \(\mathfrak{B}\); that a number is single-valued is already fully expressed by the requirement \(t\beta = t\), since from this follow \(t\beta^{-1} = t\) and, in general, \(t\beta^r = t\). Now since, as noted earlier, every number \(t\) of the infinite field \(M\) certainly belongs also to a field \(P_n\) of finite degree, from which it follows that \(t\beta = t\beta_n\), the number \(t\) must also satisfy the condition \(t\beta_n = t\) and so be rational; thus \(B = R\). On the other hand, it is clear that the identity group of \(R\), that is, the collection of all multiples of the identical permutation \(R_0\) relative to \(M\), is the full group \(\mathfrak{E}\) of all permutations \(\varepsilon\) of \(M\), and that \(R\) is the field of this group \(\mathfrak{E}\), since every number single-valued with respect to \(\mathfrak{E}\) must also be single-valued with respect to \(\mathfrak{B}\). Finally, that the group \(\mathfrak{B}\) contained in \(\mathfrak{E}\) is \Sp{different} from \(\mathfrak{E}\) follows already from the fact that of the \(p - 1\) finite permutations \(\alpha\) found above, only a single one, namely the identical permutation \(M_0\), is contained in \(\mathfrak{B}\). Thus the two different groups \(\mathfrak{B}\) and \(\mathfrak{E}\) have the same field \(R\), which was to be proved.

\UnitStart{N91}{1}{after 1901. Addition to the Paper of 1901}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), p.~291}
\ChapTitle{\Ours{Addition to the Paper of 1901}}
\NFolio{N91}{291}\Head{\SecMark{N91-h2861}{Determining the Divisors of M and Their Identity Groups}Determining the Divisors of \(M\) and Their Identity Groups.}
We now look for all divisors \(D\) of \(M\). If \(D\) contains a number \(\mu\) of exponent \(p^s\) (where \(s\geqq 1\))\Fn{Every number \(\mu\) in \(M\) has a definite exponent \(p^s\), that is, it is contained in \(P_s\) but not in \(P_{s-1}\).}, then \(D\), as a multiple of \(R(\mu)=A_s\cdot Q_e\)\Fn{If, as \(e\) ranges over the divisors of \(p-1=e\cdot f\), we denote by \(Q_e\) the field of degree \(e\) contained in \(P_1\), then \Sp{all fields of finite degree} contained in \(M\) are of the form
\[A_s\cdot Q_e\quad [s=1,2,\cdots],\]
where \(A_s\) is the intersection of the field \(A\) with \(P_s\).}, is also a multiple of \(A_s\). If there \Sp{are} therefore numbers \(\mu\) in \(D\) whose exponent \(p^s\) \Sp{exceeds any given value}, then \(D\) is a common multiple of \Sp{all} the \(A_s\) and consequently also a multiple of \(A\), so
\[\begin{aligned}(M,A)&=(M,D)\cdot(D,A)=p-1,\\(D,A)&=e,\quad (M,D)=f;\quad p-1=e\cdot f,\end{aligned}\]
which easily gives
\[D=A\cdot Q_e.\]

\Sp{In the opposite case} \(D\) is not a multiple of \(A\); then there is a number \(s\) such that \(A_s\) is a divisor of \(D\), but \(A_{s+1}\) is \Sp{not} a divisor of \(D\); hence the exponents of all numbers contained in \(D\) are \(\leqq p^s\), that is, \(D\) is a divisor of \(P_s=A_s\cdot P_1\), so \(D\) is a field of finite degree,
\[D=A_s\cdot Q_e.\quad \text{[When }s=0\text{ we have }D=R.].\]

\Head{\SecMark{N91-h2864}{Identity Groups of the Subfields of M}Identity Groups of the Subfields of \(M\).}
\begingroup\predisplaypenalty=10000\noindent \[\text{Field }M_{s,e}=A_s\cdot Q_e;\quad p-1=e\cdot f\]\par\endgroup

Identity group \(\mathfrak{E}_{s,e}\): All permutations \(\varepsilon\) of \(M\) that are multiples of the identical permutation of \(A_s\cdot Q_e\).
\[\begin{aligned}u_n\varepsilon=u_n^{(n,\varepsilon)};\quad &(n,\varepsilon)\equiv(1,\varepsilon)^{p^{n-1}}\Mod{p^n},\\&(s,\varepsilon)^f\equiv 1\Mod{p^s}.\end{aligned}\]
\[\text{Field }A\cdot Q_e;\quad \text{Identity group }\mathfrak{E}_{\infty,e}:\]
\[\begin{gathered}u_n\varepsilon=u_n^{(n,\varepsilon)};\quad (n,\varepsilon)\equiv(1,\varepsilon)^{p^{n-1}}\Mod{p^n},\\(1,\varepsilon)^f\equiv 1\Mod{p}\end{gathered}\]

\UnitStart{L01}{1}{1901b. Gauss in His Lectures}{1}
\Source{\emph{Festschrift zur Feier des hundertfünfzigjährigen Bestehens der Königlichen Gesellschaft der Wissenschaften zu Göttingen}, Beiträge zur Gelehrtengeschichte Göttingens (Berlin: Weidmann, 1901), pp.~45–59}
\NFolio{L01}{45}\ChapTitle{Gauss Lecturing on the Method of Least Squares.}
\Center{\Sp{Recollections}}
\Center{by R. Dedekind.}
\Center{With a portrait of Gauss from 1840.}
\noindent \NFolio{L01}{47}Born in Braunschweig, I heard people speak of Gauss from early on, and I gladly believed in his greatness without knowing what it consisted in. I was all the more deeply impressed, then, when I first heard of his geometric representation of imaginary quantities, or impossible quantities, as people still sometimes called them in those days. I was then a student at the Collegium Carolinum (now the technical college) and had made a little headway in higher mathematics, and soon afterward, when Gauss celebrated the fiftieth anniversary of his doctorate in July 1849, our faculty sent him a message of congratulation written by the witty philologist Petri, in which I particularly liked the passage saying that he had made the impossible possible. At Easter 1850 I came to Göttingen, and there my understanding grew a little further when Stern introduced me to the elements of number theory in a short but very interesting course of lectures at the seminar, and I learned the law of reciprocity. On my way to or from the observatory, where I was attending the excellent Professor Goldschmidt’s lectures on popular astronomy, I would sometimes pass Gauss and take pleasure in the sight of his stately figure, which commanded reverence; and very often I saw him at very close quarters in his usual seat at the Literary Museum, where he went regularly to read the newspapers.

At the beginning of the following winter semester I thought I was ready to attend his lecture on the method of least squares, and so, armed with my registration book and with my heart beating rather fast, I stepped into his sitting room for the first time and found him sitting at his desk. My coming to sign up did not seem to please him much, and I had indeed heard that he was reluctant to commit himself to giving lectures; after entering his name in the book, he was silent for a moment and then said: “You know, \NFolio{L01}{48}perhaps, that it’s always very doubtful whether my lectures will take place; where do you live? At Vogel the barber’s? Well, that’s a lucky coincidence, since he’s my barber too; I’ll let you know through him.”

A few days later Vogel, a figure known all over town, came in to see me, quite filled with the importance of his mission, to bring word that several more people had signed up and that Privy Councillor Gauss would give the lecture.

There were nine of us students, and I gradually got to know two of the others better, A. Ritter (later professor of mechanics in Hanover and Aachen) and Moritz Cantor (later professor in Heidelberg). We all came very regularly; it was rare, I think, for any of us to be absent, although the walk to the observatory was sometimes none too pleasant in winter. The lecture room was rather small, and an anteroom separated it from Gauss’s study. We sat at a table with room on each of its long sides for three people to sit comfortably, but not for four. Gauss sat at the head, opposite the door, a little way back from the table, and when we were all there, the last two to arrive had to move right up close to him and rest their notebooks on their laps. Gauss wore a light little black cap, a rather long brown frock coat, and gray trousers; he usually sat at ease, bent slightly forward and looking down in front of him, with his hands folded over his stomach. He spoke entirely without notes, very clearly, simply, and plainly; but when he wanted to bring out a new point of view, using a particularly characteristic word for it, he might suddenly raise his head, turn to someone sitting beside him, and look gravely at them with his beautiful, penetrating blue eyes as he spoke with emphasis. That was unforgettable. His speech was almost entirely free of dialect, with only an occasional echo of the way we speak in the city of Braunschweig; when he counted, for example, he was not above using his fingers, and he said not eins, zwei, drei but eine, zweie, dreie, and so on, as you can still hear at our market today. When he went from discussing principles to working out mathematical formulas, he would rise and, standing tall and perfectly straight, write in his own beautiful hand on a blackboard beside him; by writing economically and arranging his work well, he always managed to make do with the rather small space. For the numerical examples, which he thought it especially important to work out carefully, \NFolio{L01}{49}he brought the necessary data with him on little slips of paper.

Turning now to the content of the lecture (three hours a week), I refer to a letter from Gauss to Schumacher dated 1844 and printed in vol. VIII of Gauss’s Werke (pp. 147–148). He reports there that his lecture consists of three parts, the first giving a justification based solely on principles of expediency and showing how the method of least squares is actually used in practice, while the second and third deal with the two essentially different ways of justifying the method by the theory of probability, as set out in the Theoria motus corporum coelestium and the Theoria combinationis observationum. Gauss followed the same course in my time, too, and I would like to recount some things from the first part that I believe are less well known than the contents of the other parts; of course, even here I cannot help weaving in some very familiar things. Gauss set out the purpose of the method of least squares and its elementary justification more or less as follows.

We have a series of observations (measurements) meant to determine the numerical values of certain unknown quantities \(x\), \(y\), \(z \ldots\); these observations may be made directly on the unknowns themselves, but more generally on certain functions of them, that is, quantities \(V\), \(V'\), \(V'' \ldots\) that could be calculated exactly if the values of \(x\), \(y\), \(z \ldots\) were already known. If we now find the values \(M\), \(M'\), \(M'' \ldots\) for these functions by direct observation, we have a corresponding system of what are called observation equations \(V = M\), \(V' = M'\), \(V'' = M'' \ldots\), from which the unknown elements \(x\), \(y\), \(z \ldots\) are to be determined; of course, this is possible only if there are at least as many observations as unknown elements. But since all our measurements are accurate only up to a point, and so are subject to errors, we try to counter the harm these errors do by making more observations. The question then is: how are we to handle such an overdetermined system, in which the observation equations \(V = M\), \(V' = M'\), \(V'' = M'' \ldots\) are affected by unknown errors \(M - V\), \(M' - V'\), \(M'' - V'' \ldots\), so as to reconcile the inevitable contradictions among them and thus \NFolio{L01}{50}find the most plausible values of the unknown elements \(x\), \(y\), \(z \ldots\)? Here we assume that these observations are equally reliable, that is, that we have no reason to put more trust in any one of them than in the others. If we make a definite hypothesis about the values \(x\), \(y\), \(z \ldots\) and calculate from it the corresponding values of the functions \(V\), \(V'\), \(V'' \ldots\), we get a corresponding system of errors \(M - V\), \(M' - V'\), \(M'' - V'' \ldots\); but the question is, what standard should we use to decide, from the nature of these errors, whether to give one such hypothesis preference over another?

Here, since the observations are equally reliable and so deserve to be treated alike, we might think first of judging how suitable a hypothesis is by how small the algebraic sum of the errors is, and this would lead straight to declaring that the best hypothesis is the one that makes the sum zero. But we see at once that this cannot serve as a general principle: as soon as there are at least two unknown elements, infinitely many different hypotheses would satisfy this requirement; and besides, a hypothesis in which large errors cancel in the sum because of their opposite signs would be rated just as good as another in which the individual errors are smaller in absolute value.

This may lead us to consider only the absolute values of the errors and to declare the best hypothesis to be the one that makes their sum as small as possible. But several serious objections can be raised against this principle too, namely:

a) It offends the mathematical sense that negative errors should enter the calculation in a different way from positive ones.

b) With a larger number of unknown elements \(x\), \(y\), \(z \ldots\), the procedure soon becomes very involved.

c) Even in the simplest case, where there is only a single unknown quantity and it is itself what all the observations measure directly, this principle leads to results we cannot approve of. If, for example, four observations \(x = 900\), \(x = 903\), \(x = 917\), \(x = 921\) had been made, every value \(x\) between 903 and 917 would have to count as equally suitable, because for all these values \(x\) the sum of the absolute errors would take the same least value \((x - 900) + (x - 903) + (917 - x) + (921 - x) = 35\); the same thing always happens \NFolio{L01}{51}when the number of observations is even, whereas when the number is odd the middle value \(x\) would always have to count as the best, so that here too the remaining observations would have no influence at all on how \(x\) is determined.

d) Finally, an objection of particular weight is that with a larger number of observations this principle would give a large error no more influence on the result than a series of small errors whose absolute values add up to the same amount, whereas surely we feel that the hypothesis that gives the latter pattern deserves preference over the one that gives the former.

For all these reasons this principle must be rejected, and we must look for another standard that does away with these shortcomings, especially since the choice of standard is entirely up to us. The last objection itself suggests what to do: the thought that an error \(a\) times as large as one that occurs \(a\) times must count for more than those \(a\) individual errors leads us to take not the errors themselves but their \Sp{squares}, and to judge the suitability of a hypothesis by how small its sum of squared errors is. This gives us the principle of the so-called \Sp{method of least squares}, under which the best hypothesis about the values of the unknown quantities \(x\), \(y\), \(z \ldots\) is the one for which the sum of squared errors is as small as possible. With this choice of standard we avoid objections a and d above, the difficulty mentioned under b becomes much less severe, and what happened under c becomes altogether impossible. If, to meet objection d, we wanted to introduce a still higher power of the errors, it would in any case have to be even to meet the first objection; but then the calculations would become so extraordinarily involved that this way of proceeding would not be worth the trouble.

After this very convincing justification of the method, based solely on principles of expediency, Gauss went straight on to form what are called the normal equations, which we get by partially differentiating the sum
\[\Omega = (V - M)^2 + (V' - M')^2 + (V'' - M'')^2 + \ldots\]
of squared errors with respect to each of the unknown quantities \(x\), \(y\), \(z \ldots\). Here, for brevity, I will write \NFolio{L01}{52}\[d\Omega = 2(Xdx + Ydy + Zdz + \ldots);\]
then the requirement that \(\Omega\) attain its minimum gives the normal equations for \(x\), \(y\), \(z \ldots\),
\[X = 0,\quad Y = 0,\quad Z = 0 \ldots,\]
which Gauss wrote out in full.

The first case he dealt with, and the most important, is the one in which the quantities \(V\), \(V'\), \(V'', \ldots\), and hence also \(X\), \(Y\), \(Z \ldots\), are \Sp{linear} functions of \(x\), \(y\), \(z \ldots\). He naturally began with the special case in which a single unknown quantity \(x\) is to be determined by repeated direct measurements, and the corresponding normal equation leads to the long-familiar rule of taking the arithmetic mean. Gauss used a numerical example of this kind --- finding the altitude of the pole at Lauenburg from 11 observations --- to show us certain ways of saving work in the calculations. Since all the observed values naturally had the same number of degrees, 53, and varied only in the minutes, between 21 and 22, it would surely be foolish, in taking their arithmetic mean, actually to add up values that agree that far and then divide their sum by their number; instead it is clearly better to take, say, \(53^\circ 21'\) or \(53^\circ 22'\) as an approximate value for \(x\), that is, to set \(x = 53^\circ 21' + t''\) or \(x = 53^\circ 22' + u''\), and to calculate only the arithmetic mean of these corrections \(t\) or \(u\) in seconds. That was very easy to see, of course, but Gauss was not above pointing out such an apparent trifle, for it held the germ of a general principle, and he went about the problems that followed, with one or more unknowns, in just the same way; he always followed the general rule through in specific numerical examples, which gave rise to similar remarks. Of all these problems I think I may give the last (the fifth) here, since it may still be of some interest today.

Here we have measurements, to be taken as nearly equal in reliability, of the differences in elevation (in meters) between the following five points: \(P\) (the floor of the Göttingen observatory), \(Q\) (the meridian mark at the Weende paper mill), \(R\) (the surface of the pedestal on the Hohenhagen), \(S\) (the eastern slope of the Hils, a quarter of an hour from Ammensen), \(T\) (the Brocken, the marble slab of the former tower that stood inside the building). If these letters also stand for the elevations of the corresponding points, we have the following seven observations: \NFolio{L01}{53}\[\begin{array}{rcrcr} Q & = & P & + & 64.334 \\ R & = & P & + & 349.366 \\ R & = & Q & + & 283.596 \\ S & = & Q & + & 206.580 \\ S & = & R & - & 76.108 \\ T & = & R & + & 648.427 \\ T & = & S & + & 719.612.\end{array}\]

In fact, these equations contain only four unknowns, namely the relative elevations \(Q - P\), \(R - P\), \(S - P\), \(T - P\) above Göttingen; for of course we cannot find absolute elevations from them. We first find approximate values for these unknowns by combining the equations judiciously, and then set
\[\begin{array}{rcrcrcr} Q & = & P & + & 64.334 & + & q \\ R & = & P & + & 348.648 & + & r \\ S & = & P & + & 271.727 & + & s \\ T & = & P & + & 994.207 & + & t,\end{array}\]
where \(q\), \(r\), \(s\), \(t\) stand for the corrections to those approximate values. If we introduce them as new unknowns and express them in millimeters, the seven observation equations above take the form
\[\begin{array}{rrcrcrcr} & 0 & + & q & & & = & 0 \\ - & 718 & + & r & & & = & 0 \\ + & 718 & - & q & + & r & = & 0 \\ + & 813 & - & q & + & s & = & 0 \\ - & 813 & - & r & + & s & = & 0 \\ - & 2868 & - & r & + & t & = & 0 \\ + & 2868 & - & s & + & t & = & 0,\end{array}\]
and the four normal equations read
\[\begin{array}{rcrrcrcrcrcr} 0 & = & - & 1531 & + & 3q & - & r & - & s & & \\ 0 & = & + & 3681 & - & q & + & 4r & - & s & - & t \\ 0 & = & - & 2868 & - & q & - & r & + & 3s & - & t \\ 0 & = & & & & & - & r & - & s & + & 2t.\end{array}\]

After a few remarks on solving these equations directly by arranging the successive eliminations to good advantage, Gauss showed us an indirect way of solving them, a device that, \NFolio{L01}{54}he said, could often ease the tedious work of elimination. The idea is essentially to use repeated substitutions to bring the constant terms down to smaller and smaller absolute values, and in our example the process begins as follows. If in the second equation, which has the largest constant term (3681), we ignore the unknowns \(q\), \(s\), \(t\), keeping the term \(4r\), which has the largest coefficient (4), and discard fractions, we get the value \(-920\) for \(r\); we take it as an approximation and introduce a correction \(r'\) as a new unknown by setting \(r = -920 + r'\); the terms in the unknowns are affected only in that \(r'\) takes the place of \(r\), while the constant terms become \(-611\), \(+1\), \(-1948\), \(+920\). Continuing by the same rule, we ignore the unknowns \(q\), \(r'\), \(t\) in the third equation and set \(s = +649 + s'\), which changes the constant terms to \(-1260\), \(-648\), \(-1\), \(+271\). Clearly all we need to do each time is note the new substitution, leaving off the primes on the new unknowns if we like, and calculate the new values of the constant terms; the whole procedure can be laid out clearly in a table, which begins as follows:
\[\begin{array}{r|r|r|r|r|r} & r & s & q & r & s \\ & -920 & +649 & +420 & +267 & +229 \\ \hline\hline -1531 & -611 & -1260 & 0 & -267 & -496 \\ \hline +3681 & +1 & -648 & -1068 & 0 & -229 \\ \hline -2868 & -1948 & -1 & -421 & -688 & -1 \\ \hline 0 & +920 & +271 & +271 & +4 & -225\end{array}\]

After 73 such operations the constant terms have become so small that no further substitution can reduce them, and it then suffices to find each of the original unknowns by adding up its successive approximations:
\[\begin{aligned} q & = +420 \ldots \\ r & = -920 + 267 \ldots \\ s & = +649 + 229 \ldots \\ t & = \ldots.\end{aligned}\]

\NFolio{L01}{55}The work becomes much shorter still if we combine this device with a second one, as follows. We introduce one more unknown \(p\) by shifting the origin and replacing \(q\), \(r\), \(s\), \(t\) by \(q - p\), \(r - p\), \(s - p\), \(t - p\); if we apply the method of least squares again to the observation equations as transformed, we get the following five normal equations:
\[\begin{array}{rcrrcrcrcrcrcr} 0 & = & + & 718 & + & 2p & - & q & - & r & & & & \\ 0 & = & - & 1531 & - & p & + & 3q & - & r & - & s & & \\ 0 & = & + & 3681 & - & p & - & q & + & 4r & - & s & - & t \\ 0 & = & - & 2868 & & & - & q & - & r & + & 3s & - & t \\ 0 & = & & & & & & & - & r & - & s & + & 2t. \end{array}\]
The last four become the earlier ones when we set \(p = 0\). They have two remarkable properties, whose source is easy to see: first, the sum of the constant terms, as well as the sum of the coefficients of each individual unknown, is zero; and second, the sum of the coefficients of all the unknowns in each individual equation is also zero. By the first property each equation follows identically from the other four, so it is impossible to deduce definite values for the five unknowns from them. If, however, we use the indirect method described above, we will find that it now comes to an end much sooner. And because the sum of the constant terms must always remain zero, we also have an exceptionally convenient check on the calculation as it proceeds. Here again is a table showing how the calculation begins:
\[\begin{array}{r|r|r|r|r} & r & s & p & q \\ & -920 & +649 & -819 & +147 \\ \hline\hline +718 & +1638 & +1638 & 0 & -147 \\ \hline -1531 & -611 & -1260 & -441 & 0 \\ \hline +3681 & +1 & -648 & +171 & +24 \\ \hline -2868 & -1948 & -1 & -1 & -148 \\ \hline 0 & +920 & +271 & +271 & +271\end{array}\]

After about 20 operations the calculation comes to an end and gives definite values for the five unknowns, from which we finally find \NFolio{L01}{56}the actual unknowns \(q - p\), \(r - p\), \(s - p\), \(t - p\). In the lecture, of course, only the first steps of this process, as of the earlier one, were actually carried out. I must refrain from any comment on the advantages and disadvantages of this indirect method compared with the usual one of eliminating the unknowns in succession; it is enough for me, in giving this example, to point out once again how tirelessly Gauss worked to invent ingenious devices for practical calculation too.~---

Next came the case in which the observation equations \(V = M \ldots\) no longer contain the unknowns in linear form, as they had so far. Introducing approximate values, which before was only a device to simplify the numerical calculations, now becomes the principle for reducing this case to the earlier one of linear equations: we treat the small corrections as new unknowns and disregard their products when we expand by Taylor’s theorem. The example was Pothenot’s problem in practical geometry, specifically finding the position of Rosdorf near Göttingen from six resection observations.~---

Gauss now went on to develop, again in elementary terms, the concept of the \Sp{precision} of a method of observation. If the observations at hand \(V = M\), \(V' = M' \ldots\) do not have the equal reliability we have assumed up to now, we must think of them as being on different scales and multiply each equation by a suitable coefficient \(k\) to restore equal reliability. In the normal equations derived from these by the method of least squares, these (relative) \Sp{precisions} \(k\) appear only through their squares, which are called the corresponding \Sp{weights} \(p\) of the observations.

This line of thought also gives us a way to find how reliable the results of the method of least squares are compared with the given observations. The principle behind this derivation is that of \Sp{consistency}. Imagine adding to the original group of observations, once again assumed to be equally reliable and to have precision \(= 1\), an arbitrary number of other observations of the same precision; the \NFolio{L01}{57}most plausible values first found for the unknowns \(x\), \(y\), \(z \ldots\) will then change to other values. There are two different ways to find these, but they must lead to the same results. The first is to treat all the observation equations of both groups together by the method of least squares; the second is to multiply the results derived solely from the first group (the observations actually given) by certain precision coefficients \(k\) left undetermined for now, and then combine them with the second group of observations, the one we imagined adding. Requiring the final results found in these two ways to agree gives us the values of the precisions \(k\) and of their squares, the weights \(p\).

This general guide to finding the weights of the results of the method of least squares was first put into practice in the simplest cases, in which the observation equations (always assumed linear) contain only one unknown. But to state the rule generally for an arbitrary number \(n\) of unknowns \(x\), \(y \ldots\), with \(z\) as the \Sp{last} (avoiding altogether the language of determinant theory, with which we were still not very familiar at the time), Gauss first described a way of solving the normal equations \(X = 0\), \(Y = 0 \ldots Z = 0\) for \(x\), \(y \ldots z\), which he called \Sp{right} elimination (cf. Disquisitiones circa elementa elliptica Palladis). To eliminate the first unknown \(x\) from the system of all \(n\) equations, multiply only the first normal equation \(X = 0\), the one for \(x\), by suitable coefficients and subtract the results from the subsequent normal equations as they stand. These become \(Y' = 0 \ldots Z' = 0\) and no longer contain \(x\). Now eliminate the second unknown \(y\) in the same way from all these \((n - 1)\) equations by multiplying only the first equation \(Y' = 0\) by suitable coefficients and subtracting the results from all the following equations. Continuing in this way, we finally reach an equation of the form \(H(z - C) = 0\), in which only the last unknown \(z\) appears, and in which \(H\), \(C\) are known values fixed by the steps of this right elimination. Solving the normal equations thus gives \(C\) as the most plausible value of \(z\), and Gauss’s rule is that the coefficient \(H\) also gives the \Sp{weight} of this result \(z = C\). In other words: \NFolio{L01}{58}In the method of least squares the weight of each individual result for an unknown is given by the coefficient that this unknown acquires in the last equation under right elimination.

In his proof of this theorem, which I give here with a slight change of notation to save space, Gauss confined himself to the case of three unknowns \(x\), \(y\), \(z\). Clearly right elimination of \(x\), \(y\) gives two coefficients \(\alpha\), \(\beta\) for which the following holds \Sp{identically}:
\[\alpha X + \beta Y + Z = H(z - C).\]
Suppose we add one more observation \(z = D\) of the same precision to the \(m\) observation equations actually given, whose normal equations \(X = 0\), \(Y = 0\), \(Z = 0\) give the result \(z = C\), and take the first route described above, in which all \((m + 1)\) observations are treated together. The normal equations for \(x\), \(y\), namely \(X = 0\), \(Y = 0\), clearly remain unchanged, while the third, \(Z = 0\), becomes \(Z + (z - D) = 0\); by the identity above, \(z\) is now given by the equation
\[H(z - C) + (z - D) = 0.\]
But if we take the second route, we multiply the result \(z = C\), found by the method of least squares from the \(m\) observations actually given, by a precision \(k\) still to be determined and then use the same method to combine it with the observation \(z = D\) that we imagined adding. If we set the unknown weight \(kk = p\), we get the single normal equation
\[p(z - C) + (z - D) = 0,\]
and comparing this with the result of the first route gives \(p = H\), which was to be proved.

Closely connected with the \Sp{right} elimination just described is the step-by-step rewriting of the sum \(\Omega\) of squared errors, without changing its value, as a series of squares of linear functions \(A\), \(B\), \(C \ldots\), chosen so that \(x\) appears only in \(A\), \(y\) only in \(A\) and \(B\), \(z\) only in \(A\), \(B\), \(C\), and so on. The constant term left at the end is then the minimum of \(\Omega\), and we find the most plausible values of the unknowns \(x\), \(y\), \(z \ldots\) by solving the equations \(A = 0\), \(B = 0\), \(C = 0 \ldots\) in reverse order.~---

\NFolio{L01}{59}With this account Gauss brought the first part of his lecture to a close on January 24, 1851; in it he had made us thoroughly familiar with the nature of the method of least squares. Then came an exceedingly clear development of the basic concepts and main theorems of the theory of probability, illustrated with original examples, which served as an introduction to the second and third ways of justifying the method. I cannot go any further into this here. I can only say that we followed this excellent lecture, in which he also dealt with some examples from the theory of definite integrals, with ever growing interest. But it also seemed to us that Gauss himself, who at first had shown little inclination to give the lecture, came, as it went on, to take some pleasure after all in his teaching. And so we came to the end on March 13. Gauss stood up, all of us with him, and dismissed us with these kind words of farewell: “All that remains for me is to thank you for the great regularity and attention with which you have followed my lecture, which must, I suppose, be called rather dry.” Half a century has gone by since then, but this supposedly dry lecture stands unforgettable in my memory, as one of the most beautiful I have ever heard.

\UnitStart{T05}{1}{1905. Trilinear Forms and Composition}{1}
\Source{\emph{Journal für die reine und angewandte Mathematik} 129 (1905), pp.~1–34}
\NFolio{T05}{1}\ChapTitle{On Binary Trilinear Forms and the Composition of Binary Quadratic Forms.}
\Center{By Mr. R. Dedekind.}
In discussing the forms belonging to an algebraic number field of finite degree that decompose into linear factors, I remarked that the three forms, one of which is carried by a bilinear substitution into the product of the other two, are conversely determined by that substitution in all essentials, that is, apart from constant factors.\Fn{Dirichlet’s Vorlesungen über Zahlentheorie, fourth edition, \Go{en-V94-s182}{§ 182}, p. 586.} In the simplest case, that of binary quadratic forms, Gauss does not state this fact expressly, to be sure, but it is fully contained in the concluding remark of Art. 235 of the Disquisitiones Arithmeticae, where he treats in full generality the transformation of a form into a product of two forms by a bilinear substitution. When I first studied this investigation, the fact just mentioned particularly caught my attention, and I soon saw that with any such given substitution there are always associated two other substitutions and three quadratic forms, such that each of the three forms is carried by its corresponding substitution into the product of the other two. Once one has seen this, which presents no difficulty with a suitable choice of notation, the solution of the general problem treated by Gauss becomes much simpler. Since this does not yet seem to be known, I venture to publish my investigation \NFolio{T05}{2}and dedicate it to the memory of my great teacher Dirichlet, who himself made it a point of honor, in a series of papers, to make the work of Gauss that he admired above all others easier to understand.

\Head{\SecMark{T05-s1}{§ 1}§ 1.}
In what follows we consider three pairs of independent variables
\[(x_1, y_1), (x_2, y_2), (x_3, y_3)\]
and two rows of four arbitrary constants each
\[\begin{aligned} \alpha&=\alpha_0, \alpha_1, \alpha_2, \alpha_3,\\ \beta&=\beta_0, \beta_1, \beta_2, \beta_3. \end{aligned}\]
If, as throughout what follows, \(r\), \(s\), \(t\) denote any permutation of the three indices 1, 2, 3 (while the index 0 remains unchanged), then we may regard any expression formed from the variables and constants that is \emph{symmetric} with respect to the two indices \(s\), \(t\) as a quantity determined by the index \(r\), and denote it accordingly. In this sense we form three binary quadratic forms \(F_1\), \(F_2\), \(F_3\) by the common definition
\[\left\{\begin{aligned} F_r&=F_r(x_r, y_r)=A_r x_r^2+B_r x_r y_r+C_r y_r^2\\ &=(\beta_s x_r+\alpha_t y_r)(\beta_t x_r+\alpha_s y_r)-(\alpha_r x_r+\beta_0 y_r)(\alpha_0 x_r+\beta_r y_r). \end{aligned}\right. \tag{1.}\]
Thus
\[\left\{\begin{aligned} A_r&=\beta_s\beta_t-\alpha_0\alpha_r, \quad C_r=\alpha_s\alpha_t-\beta_0\beta_r,\\ B_r&=\alpha_s\beta_s+\alpha_t\beta_t-\alpha_r\beta_r-\alpha_0\beta_0. \end{aligned}\right. \tag{2.}\]

We will prove \emph{that these three forms have one and the same discriminant}
\[D=B_1^2-4A_1C_1=B_2^2-4A_2C_2=B_3^2-4A_3C_3\tag{3.}\]
\emph{and that each of them is carried by a corresponding bilinear substitution into the product of the other two forms.}

The first assertion follows easily from a familiar theorem on minors. If from two rows of four quantities each
\[\begin{aligned} &p, p', p'', p''',\\ &q, q', q'', q'''\end{aligned}\]
\NFolio{T05}{3}we form the six determinants
\[\left\{\begin{aligned} P&=pq'-qp', & Q&=pq''-qp'', & R&=pq'''-qp''',\\ U&=p''q'''-q''p''', & T&=p'q'''-q'p''', & S&=p'q''-q'p'', \end{aligned}\right. \tag{4.}\]
then the last three satisfy the two equations
\[Up'-Tp''+Sp'''=0, \quad Uq'-Tq''+Sq'''=0.\]
Multiplying the first by \(-q\) and the second by \(p\) and adding, we get the theorem in question
\[PU-QT+RS=0. \tag{5.}\]
If we apply it to the example
\[\left\{\begin{aligned} p&=\beta_r, & p'&=\alpha_s, & p''&=\alpha_t, & p'''&=\beta_0,\\ q&=-\alpha_0, & q'&=-\beta_t, & q''&=-\beta_s, & q'''&=-\alpha_r,\end{aligned}\right. \tag{6.}\]
then by (2.) we have
\[\left\{\begin{aligned} P&=-A_s, & Q&=-A_t, & R&=-\frac{1}{2}(B_t+B_s),\\ U&=-C_s, & T&=-C_t, & S&=-\frac{1}{2}(B_t-B_s), \end{aligned}\right. \tag{7.}\]
hence
\[A_sC_s-A_tC_t+\frac{1}{4}(B_t+B_s)(B_t-B_s)=0\]
or
\[B_s^2-4A_sC_s=B_t^2-4A_tC_t,\]
which proves our assertion about the discriminants of the three forms. We note at the same time that this common discriminant \(D\), a homogeneous function of degree four in the eight constants \(\alpha\), \(\beta\), does not vanish identically; for example, if we set \(\alpha_0=\beta_0=0\) and all the other six constants \(\alpha\), \(\beta=1\), then all nine coefficients \(A_r\), \(B_r\), \(C_r\) are equal to 1, so \(D=-3\).

To prove the second assertion as well, we put, for brevity,
\[\frac{\partial F_r}{\partial x_r}=2A_rx_r+B_ry_r=2u_r, \quad \frac{\partial F_r}{\partial y_r}=B_rx_r+2C_ry_r=2v_r, \tag{8.}\]
from which
\[u_rx_r+v_ry_r=F_r\tag{9.}\]
\NFolio{T05}{4}follows, and take the constants (6.) as coefficients of the two bilinear functions, symmetric with respect to \(s\), \(t\),
\[\left\{\begin{aligned} X_r&=\beta_rx_sx_t+\alpha_sx_sy_t+\alpha_ty_sx_t+\beta_0y_sy_t,\\ Y_r&=-\alpha_0x_sx_t-\beta_tx_sy_t-\beta_sy_sx_t-\alpha_ry_sy_t. \end{aligned}\right. \tag{10.}\]
Eliminating each of the four products \(x_sx_t\), \(x_sy_t\), \(y_sx_t\), \(y_sy_t\) in turn and using (4.), (7.), (8.), we get the equations
\[\begin{aligned} \alpha_0X_r+\beta_rY_r&=-A_sx_sy_t-A_ty_sx_t-\frac{1}{2}(B_t+B_s)y_sy_t=-y_su_t-u_sy_t,\\ \beta_tX_r+\alpha_sY_r&=A_sx_sx_t-\frac{1}{2}(B_t-B_s)y_sx_t-C_ty_sy_t=-y_sv_t+u_sx_t,\\ \beta_sX_r+\alpha_tY_r&=A_tx_sx_t+\frac{1}{2}(B_t-B_s)x_sy_t-C_sy_sy_t=x_su_t-v_sy_t,\\ \alpha_rX_r+\beta_0Y_r&=\frac{1}{2}(B_t+B_s)x_sx_t+C_tx_sy_t+C_sy_sx_t=x_sv_t+v_sx_t, \end{aligned}\]
which can also be written, using the familiar notation for multiplying two binary substitutions, in the form
\[\begin{pmatrix} \beta_sX_r+\alpha_tY_r, & \alpha_rX_r+\beta_0Y_r\\ \alpha_0X_r+\beta_rY_r, & \beta_tX_r+\alpha_sY_r \end{pmatrix}=\begin{pmatrix} x_s, & v_s\\ -y_s, & u_s \end{pmatrix}\begin{pmatrix} u_t, & v_t\\ -y_t, & x_t \end{pmatrix}.\]
Since, as we know, the determinant of the product of two substitutions is the product of their determinants, the definition (1.) of the forms \(F_r=F_r(x_r, y_r)\) and (9.) give the result
\[F_r(X_r, Y_r)=F_sF_t, \tag{11.}\]
which proves our second assertion as well.

It is easy to see, incidentally, that this second theorem (11.) implies the first (3.) on the discriminants. Indeed, if we regard \(x_s\), \(y_s\) as constants, the bilinear substitution (10.) above takes the form of a simple binary substitution
\[\begin{aligned} X_r&=(\beta_rx_s+\alpha_ty_s)x_t+(\alpha_sx_s+\beta_0y_s)y_t,\\ Y_r&=-(\alpha_0x_s+\beta_sy_s)x_t-(\beta_tx_s+\alpha_ry_s)y_t,\end{aligned}\]
whose determinant by (1.) is equal to \(-F_s\); and by theorem (11.) this substitution carries the form
\[F_r(X_r, Y_r)=A_rX_r^2+B_rX_rY_r+C_rY_r^2\]
\NFolio{T05}{5}into the form
\[F_sF_t(x_t, y_t)=F_sA_tx_t^2+F_sB_tx_ty_t+F_sC_ty_t^2.\]
Now by the familiar \emph{fundamental theorem} on transforming a binary quadratic form by a simple linear substitution, the discriminant of the new form is equal to that of the old one multiplied by the square of the determinant of the substitution. If we denote by \(D_1\), \(D_2\), \(D_3\) the discriminants of the forms \(F_1\), \(F_2\), \(F_3\), then in our case the discriminant of the new form is
\[(F_sB_t)^2-4(F_sA_t)(F_sC_t)=D_tF_s^2;\]
and since \(D_r\) is the discriminant of the old form and \(-F_s\) is the determinant of the substitution, it follows that \(D_tF_s^2=D_r(-F_s)^2\), hence \(D_t=D_r\), which was to be proved.

The eight constants \(\alpha\), \(\beta\) thus always form the coefficients of three related binary bilinear substitutions, whose connection consists essentially in the identity
\[y_1X_1-x_1Y_1=y_2X_2-x_2Y_2=y_3X_3-x_3Y_3,\tag{12.}\]
and at the same time give rise to three quadratic forms, each of which is carried by one of these substitutions into the product of the other two.

Leaving this identity to be taken up again later (in \Go{en-T05-s4}{§ 4}), we close these considerations with a remark about the case in which the eight constants \(\alpha\), \(\beta\), arbitrary up to now, are \emph{rational integers}. Then the coefficients of the three forms \(F_1\), \(F_2\), \(F_3\) and their discriminant \(D\) are also integers. We will assume that none of these forms vanishes identically, and denote by \(M_r\) \emph{the divisor of the form} \(F_r\), that is, the positive greatest common divisor of its coefficients \(A_r\), \(B_r\), \(C_r\). If, further, \(K_r\) denotes the greatest common divisor of \(M_s\), \(M_t\), and thus also of the six coefficients \(A_s\), \(B_s\), \(C_s\), \(A_t\), \(B_t\), \(C_t\), then (3.) also gives \(B_s\equiv B_t(\text{mod } 2K_r)\). Hence \(K_r\) is also a common divisor of the six minors (7.), and indeed the \emph{greatest}, since conversely every common divisor of these determinants obviously also divides \(B_s\), \(B_t\), and thus \(M_s\), \(M_t\), \(K_r\).

If we now expand both sides of equation (11.), which is an identity in the four variables \(x_s\), \(y_s\), \(x_t\), \(y_t\), by multiplying out all the parentheses containing the variables, it is clear that all the coefficients on the left \NFolio{T05}{6}side are divisible by \(M_r\), while the product \(M_sM_t\) is obviously the greatest common divisor of the nine coefficients on the right side. Hence \emph{\(M_sM_t\) is divisible by \(M_r\)}, so
\[M_2M_3=M_1N_1, \quad M_3M_1=M_2N_2, \quad M_1M_2=M_3N_3, \tag{13.}\]
where \(N_1\), \(N_2\), \(N_3\) also denote natural numbers. Then at the same time
\[M_1^2=N_2N_3, \quad M_2^2=N_3N_1, \quad M_3^2=N_1N_2; \tag{14.}\]
and if, for example, \(M_2\), \(M_3\) are \emph{relatively prime numbers}, so that \(K_1=1\), then
\[M_1=M_2M_3, \quad N_1=1, \quad N_2=M_3^2, \quad N_3=M_2^2 \tag{15.}\]
follows.

\Head{\SecMark{T05-s2}{§ 2}§ 2.}
With this preparation we turn to the problem Gauss treated in Art. 235 of the Disquisitiones Arithmeticae. But I will first remark that here, as before,\Fn{First in \Go{en-V71-s169}{§§ 169}, 170 of the second edition (1871) of Dirichlet’s Vorlesungen über Zahlentheorie.} instead of the forms \(ax^2+2bxy+cy^2\) that Gauss takes as his starting point, whose second coefficient contains the factor 2, I always consider forms \(f(x, y)=ax^2+bxy+cy^2\), where \(a\), \(b\), \(c\) denote \emph{arbitrary constants}, subject only to the restriction that the \emph{discriminant} \(\partial=b^2-4ac\) of the form \(f=f(x, y)\) formed from them is not zero.

Now if \(f_1=f_1(x_1, y_1)\), \(f_2=f_2(x_2, y_2)\), \(f_3=f_3(x_3, y_3)\) are three such forms with discriminants \(\partial_1\), \(\partial_2\), \(\partial_3\), the investigation consists in drawing all the consequences of the \emph{assumption} that a bilinear substitution carries the first form \(f_1\) into the product \(f_2f_3\) of the other two forms. Thus if we denote by \(X_1\), \(Y_1\) two bilinear functions of the two pairs \((x_2, y_2)\), \((x_3, y_3)\), this assumption is expressed by the identity
\[f_1(X_1, Y_1)=f_2f_3.\]
But to preserve the symmetry as far as possible, we include in the product a nonzero constant factor \(k_1\) and so put
\[f_1(X_1, Y_1)=k_1f_2f_3. \tag{16.}\]

\NFolio{T05}{7}From the eight coefficients \(\alpha\), \(\beta\) of the bilinear functions, which we write in the form (in accordance with (10.) in \Go{en-T05-s1}{§ 1})
\[\left\{\begin{aligned} X_1&=\beta_1x_2x_3+\alpha_2x_2y_3+\alpha_3y_2x_3+\beta_0y_2y_3,\\ Y_1&=-\alpha_0x_2x_3-\beta_3x_2y_3-\beta_2y_2x_3-\alpha_1y_2y_3,\end{aligned}\right. \tag{17.}\]
we form the three forms \(F_1\), \(F_2\), \(F_3\) as in \Go{en-T05-s1}{§ 1}. The \emph{final result} of the investigation is then essentially that these forms differ from the corresponding forms \(f_1\), \(f_2\), \(f_3\) only by nonzero constant factors \(n_1\), \(n_2\), \(n_3\), so that we have identically
\[F_1=n_1f_1, \quad F_2=n_2f_2, \quad F_3=n_3f_3.\tag{18.}\]

To prove this as briefly as possible, proceed just as in the \emph{second} proof of the discriminant theorem (3.) in \Go{en-T05-s1}{§ 1}. If in equations (17.) we regard first \(x_2\), \(y_2\), then \(x_3\), \(y_3\) as constants, the equations take the form of simple linear substitutions with determinants \(-F_2\), \(-F_3\), respectively. By assumption (16.) the fundamental theorem on such transformations of a form \(f_1\) gives the two equations
\[\partial_1(-F_2)^2=\partial_3(k_1f_2)^2, \quad \partial_1(-F_3)^2=\partial_2(k_1f_3)^2;\]
and since \(k_1\), \(\partial_1\), \(\partial_2\), \(\partial_3\) are nonzero by assumption, the last two equations (18.) follow, with \(n_2\), \(n_3\) denoting nonzero constants. Multiplying these two equations together, we see by theorem (11.) in \Go{en-T05-s1}{§ 1} that assumption (16.) becomes the equation
\[k_1F_1(X_1, Y_1)=n_2n_3f_1(X_1, Y_1),\]
which must hold identically in the four variables \(x_2\), \(y_2\), \(x_3\), \(y_3\). Now since \(\partial_2\) is not zero, the form \(f_2\) does not vanish identically, and the same holds for the form \(F_2=n_2f_2\). We can therefore give the variables \(x_2\), \(y_2\) in (17.) values for which \(F_2\) is nonzero, and can then always choose \(x_3\), \(y_3\) so that \(X_1\), \(Y_1\) take any prescribed values \(x_1\), \(y_1\). We may therefore replace \(X_1\), \(Y_1\) in the preceding equation by the independent variables \(x_1\), \(y_1\); consequently the first of identities (18.) holds as well, which was to be proved.

\NFolio{T05}{8}\emph{Conversely}, if the three identities (18.) hold between three forms \(f_1\), \(f_2\), \(f_3\) and the forms \(F_1\), \(F_2\), \(F_3\) defined in \Go{en-T05-s1}{§ 1}, where \(n_1\), \(n_2\), \(n_3\) denote nonzero constants, then theorem (11.) in \Go{en-T05-s1}{§ 1} gives the three identities
\[f_r(X_r, Y_r)=k_rf_sf_t, \tag{19.}\]
where
\[k_r=\frac{n_sn_t}{n_r}; \tag{20.}\]
that is, each of the three forms \(f_1\), \(f_2\), \(f_3\) is carried by a bilinear substitution into the product of the other two forms multiplied by a constant.

The three equations (18.), from which the relations
\[D=\partial_1n_1^2=\partial_2n_2^2=\partial_3n_3^2\tag{21.}\]
between the discriminants of the six forms \(F_r\), \(f_r\) follow immediately, include the nine equations that Gauss denotes by \(\Omega\) in the concluding remark of Art. 235 and that serve as the basis for the investigations that follow in Articles 236–241. Equations (18.), which we derived without making any assumption at all about the particular nature of the coefficients of the forms \(f_1\), \(f_2\), \(f_3\) and the bilinear functions \(X_1\), \(Y_1\), contain the \emph{algebraic} part of the investigation. We now assume that all these coefficients are \emph{rational integers} and draw the \emph{number-theoretic} consequences of assumption (16.) that appear in Gauss already in the course of his investigation.

It follows first from (18.) that \(n_1\), \(n_2\), \(n_3\) are integral or fractional \emph{rational} numbers. Thus by (21.) the discriminants \(D\), \(\partial_1\), \(\partial_2\), \(\partial_3\) \emph{have the same sign and are in the ratios of squares of integers} (Conclusio prima\Qm{31}\Qt{31}{“First conclusion”} in Gauss). If, further, we denote by \(m_r\) the divisor of the form \(f_r\) and (as in \Go{en-T05-s1}{§ 1}) by \(M_r\) that of the form \(F_r\), then by (18.)
\[M_1=\varepsilon_1m_1n_1, \quad M_2=\varepsilon_2m_2n_2, \quad M_3=\varepsilon_3m_3n_3, \tag{22.}\]
where
\[\varepsilon_1^2=\varepsilon_2^2=\varepsilon_3^2=1, \tag{23.}\]
so that \(\varepsilon_1n_1\), \(\varepsilon_2n_2\), \(\varepsilon_3n_3\) are positive.

Now, giving up the symmetry, we return to Gauss’s actual assumption, namely that the form \(f_1\) is carried by the bilinear substitution \NFolio{T05}{9}(17.) into the product \(f_2f_3\) itself, so that
\[f_1(X_1, Y_1)=f_2f_3, \tag{24.}\]
and hence
\[k_1=1, \quad n_1=n_2n_3, \quad \varepsilon_1=\varepsilon_2\varepsilon_3,\tag{25.}\]
from which by (21.), (22.) it also follows that
\[\partial_2=\partial_1n_3^2, \quad \partial_3=\partial_1n_2^2 \tag{26.}\]
and
\[\partial_2m_3^2=\partial_1M_3^2, \quad \partial_3m_2^2=\partial_1M_2^2.\tag{27.}\]
If, then, \(K_1\) again denotes the greatest common divisor of \(M_2\), \(M_3\) (as in \Go{en-T05-s1}{§ 1}), then \(\partial_1K_1^2\) is \emph{the greatest common divisor of the two products} \(\partial_2m_3^2\), \(\partial_3m_2^2\) (Conclusio secunda et quarta\Qm{32}\Qt{32}{“Second and fourth conclusions”} in Gauss).

By Gauss’s definition, the form \(f_1\) is said to be \emph{composed (composita\Qm{33}\Qt{33}{“composed”}) of the two forms \(f_2\), \(f_3\)} if \(K_1=1\), that is, if \(M_2\), \(M_3\) are \emph{relatively prime numbers}. Restricting ourselves now to this case, we see from (27.) that \emph{the discriminant \(\partial_1\) of the form \(f_1\) composed of \(f_2\), \(f_3\) is the greatest common divisor of \(\partial_2m_3^2\), \(\partial_3m_2^2\)}. Since by (15.) in \Go{en-T05-s1}{§ 1} our present assumption also gives \(M_1=M_2M_3\), it follows from (22.), (25.) that \(m_1=m_2m_3\), that is, \emph{the divisor \(m_1\) of the composed form \(f_1\) is the product of the divisors \(m_2\), \(m_3\) of the forms \(f_2\), \(f_3\)} (Conclusio quinta\Qm{34}\Qt{34}{“Fifth conclusion”} in Gauss).

This exhausts the essential content of Art. 235 of the Disquisitiones Arithmeticae. I believe I have considerably simplified in this presentation the calculations that lead to the result there, most of which are only indicated, with the work of actually carrying them out left to the reader. The simplification rests chiefly on introducing in advance, in \Go{en-T05-s1}{§ 1}, the three forms \(F_1\), \(F_2\), \(F_3\) associated with any bilinear substitution and treating them symmetrically, which leads to the main theorem (11.) with little calculation. It was precisely because of this symmetry that I could not retain Gauss’s notation. To make comparison easier, I remark as follows. Gauss investigates the transformation of a form \(F\) into the product of two forms \(f\), \(f'\), whose variables are denoted accordingly, by the bilinear substitution
\[\begin{aligned} X&=pxx'+p'xy'+p''yx'+p'''yy',\\ Y&=qxx'+q'xy'+q''yx'+q'''yy'\end{aligned}\]
\NFolio{T05}{10}and uses the symbols \(P\), \(Q\), \(R\), \(S\), \(T\), \(U\) in the same sense as in equation (4.). To pass from his notation to mine in (24.), then, one must replace \(F\), \(f\), \(f'\) by \(f_1\), \(f_2\), \(f_3\), respectively, and the bilinear substitution above becomes (17.) when the coefficients \(p\), \(p'\ldots q'''\) are expressed as in (6.), with the indices \(r\), \(s\), \(t\) replaced by 1, 2, 3, respectively. If we attend to the signs of the resulting expressions (7.), we see that the two numbers \(n\), \(n'\) that occur in Gauss’s nine concluding equations \(\Omega\) must be replaced by \(-n_3\), \(-n_2\), respectively, to bring those equations \(\Omega\) into agreement with our equations (18.), in which by (25.) \(n_1=n_2n_3\). This deserves mention because Gauss bases on the signs of the numbers \(n\), \(n'\) an important distinction about the \emph{way} the forms \(f\), \(f'\) enter into the transformation or composition \(F=ff'\); but we cannot go into this more closely here.

\Head{\SecMark{T05-s3}{§ 3}§ 3.}
Theorem (11.) in \Go{en-T05-s1}{§ 1}, on which everything else rests, was derived there in what is probably the shortest way, namely by direct calculation with the eight constants \(\alpha\), \(\beta\) from which the coefficients of the six bilinear functions (10.) and of the three quadratic forms (1.) are formed. But one can reach the same result, and gain a deeper insight into the subject of the investigation, by quite another route, on which these constants \(\alpha\), \(\beta\) never enter the calculation explicitly at all, and the binary trilinear form given in (12.) serves as the sole starting point. The route I take here rests on using total differentiation as freely as possible, in the conception of it that I formed for myself many years ago and have also shared on occasion with mathematician friends.\Fn{Cf. \Go{en-V71-s159}{§ 159} of the second edition (1871) of Dirichlet’s Vorlesungen über Zahlentheorie and my paper Zur Theorie der aus \(n\) Haupteinheiten gebildeten komplexen Größen (Göttinger Nachrichten 1885), where this conception is used.} Since it can be put to use not only in pure analysis, but also in geometry, mechanics, and mathematical physics, and since it does not seem to be as widely known as it surely deserves to be, I will \NFolio{T05}{11}first discuss at least what we need for our purpose.

I consider an analytic space in which each point is determined by the values of \(n\) independent variables (coordinates) \(x_1, x_2, \ldots x_n\), and denote by \(\Phi\) the collection of all functions \(\varphi\) of these variables that have partial derivatives of arbitrarily high order and at the same time satisfy the condition
\[\frac{\partial}{\partial x_r}\left(\frac{\partial\varphi}{\partial x_s}\right)=\frac{\partial}{\partial x_s}\left(\frac{\partial\varphi}{\partial x_r}\right).\tag{28.}\]
The symbol \(d\) is then to denote an \emph{operation} that produces from each such function \(\varphi\) a corresponding function \(d\varphi\), likewise in \(\Phi\), in such a way that the familiar \emph{fundamental law} of total differentiation is satisfied; that is, every identity
\[F(\varphi_1, \varphi_2, \ldots \varphi_m)=0\tag{29.}\]
holding between \(m\) such functions \(\varphi_1, \varphi_2, \ldots \varphi_m\) is to imply the identity
\[\frac{\partial F}{\partial\varphi_1}d\varphi_1+\frac{\partial F}{\partial\varphi_2}d\varphi_2+\cdots+\frac{\partial F}{\partial\varphi_m}d\varphi_m=0.\tag{30.}\]

That such operations \(d\) are possible at all is clear from the usual conception of differentials as infinitesimal changes in the variables; but we must now establish how far such operations \(d\) exist in the fully general sense just given, and what determines them completely. The latter question can be answered at once. For if \(\varphi\) is any function in the system \(\Phi\), then between it and the \(n\) independent variables \(x_1, x_2, \ldots x_n\) there is an identity that we may write in the form
\[\varphi=f(x_1, x_2, \ldots x_n),\tag{31.}\]
and by the definition of the operation \(d\) above this is to imply the identity
\[d\varphi=\frac{\partial\varphi}{\partial x_1}dx_1+\frac{\partial\varphi}{\partial x_2}dx_2+\cdots+\frac{\partial\varphi}{\partial x_n}dx_n=\sum^r\frac{\partial\varphi}{\partial x_r}dx_r.\tag{32.}\]
Hence the operation \(d\) is completely determined once the values of the \(n\) functions
\[dx_1, dx_2, \ldots dx_n\tag{33.}\]
are given at every \NFolio{T05}{12}point of our space. Conversely, if these \(n\) functions have been chosen \emph{arbitrarily} from \(\Phi\) and we use them to form, by (32.), a corresponding function \(d\varphi\) for every function \(\varphi\) (which for \(\varphi=x_r\) obviously agrees with the function \(dx_r\) chosen), then it is easy to show that the operation \(d\) thus determined really does satisfy the fundamental requirement above. For, as we know, partial differentiation with respect to the variable \(x_r\) gives from the assumed identity (29.) above
\[\frac{\partial F}{\partial\varphi_1}\frac{\partial\varphi_1}{\partial x_r}+\frac{\partial F}{\partial\varphi_2}\frac{\partial\varphi_2}{\partial x_r}+\cdots+\frac{\partial F}{\partial\varphi_m}\frac{\partial\varphi_m}{\partial x_r}=0.\]
Multiplying by \(dx_r\) and summing as \(r\) runs through the indices \(1, 2, \ldots n\), we get by (32.) the equation (30.) that was to be proved.

The fundamental law of such an operation \(d\), expressed in (29.), (30.), also makes its \emph{invariance} immediately clear; that is, it remains the same if, in place of the coordinates \(x\), another system of \(n\) functions \(y\), independent of each other, is chosen to specify position, with the corresponding functions \(dy\) determined from the functions \(dx\) by (32.). It also goes without saying that by the same law all the rules of ordinary differentiation, such as
\[d(\varphi_1\pm\varphi_2)=d\varphi_1\pm d\varphi_2, \quad d(\varphi_1\varphi_2)=\varphi_2d\varphi_1+\varphi_1d\varphi_2,\]
remain fully in force.

Of the many different names one might give such an operation \(d\), depending on the domain in which it is applied,\Fn{It is too cumbersome always to speak of a differentiation of the first order or a variation of the first order. Sophus Lie uses the name \emph{infinitesimal transformation} for his symbols \(X(f)\), which are identical with the vectors (Theorie der Transformationsgruppen; section 1, chapter 3, § 13, p. 54).} I will choose here the name \emph{vector}, which is already established in one such domain, though admittedly in a much more special sense, while the functions \(d\varphi\) produced by \(d\) can be called differentials without hesitation. Partial differentiation \(\frac{\partial}{\partial x_r}\) with respect to the variable \(x_r\) \NFolio{T05}{13}is obviously the special vector \(d\) for which the differentials (33.) vanish identically except for \(dx_r\), which is \(=1\). It is also useful to introduce the \emph{zero} vector and to indicate by \(d=0\) that \emph{all} \(n\) functions (33.), and thus all \(d\varphi\), vanish identically. There is no fear of confusion here, since the context will always make clear whether the number zero or the zero vector is meant.

Since a vector \(d\) produces from every element \(\varphi\) of the system \(\Phi\) an element \(d\varphi\) likewise in \(\Phi\), this operation falls under the much more general concept of a \emph{mapping of the system \(\Phi\) into itself.} Such mappings, which in what follows are to be denoted exclusively by letters \(e\) (with primes or indices), allow a great variety of combinations and symbolic calculations, which I will now explain in order to apply them later to our vectors. A mapping \(e\) of \(\Phi\) into itself produces from each element \(\varphi\) of the system \(\Phi\) an image, to be denoted by \(e\varphi\), which is again a function in \(\Phi\); and the mappings \(e\), \(e'\) count as one and the same if and only if, for \emph{every} function \(\varphi\), the identity \(e\varphi=e'\varphi\) holds. This is expressed by \(e=e'\). Any two mappings \(e_1\), \(e_2\) give rise to a mapping that we call their product and denote by \(e_1e_2\). It is defined by the identity \((e_1e_2)\varphi=e_1(e_2\varphi)=e_1e_2\varphi\), holding for every function \(\varphi\), and must be carefully distinguished from the product \(e_2e_1\). But if in this definition we replace the arbitrary function \(\varphi\) by \(e_3\varphi\), where \(e_3\) denotes an arbitrary mapping, we see immediately that the associative law
\[(e_1e_2)e_3=e_1(e_2e_3)=e_1e_2e_3\]
holds, and from this, in the familiar way, a product \(e_1e_2\ldots e_m\) formed from \(m\) mappings in a prescribed order has a definite meaning. Two mappings \(e_1\), \(e_2\) are called \emph{permutable} if \(e_1e_2=e_2e_1\).

Similarly, the sum and difference \((e_1\pm e_2)\) and, if \(\lambda\) is a function in \(\Phi\), the product \(\lambda e\) are to be defined by
\[(e_1\pm e_2)\varphi=e_1\varphi\pm e_2\varphi \text{ and } (\lambda e)\varphi=\lambda(e\varphi)=\lambda e\varphi,\]
and a symbolic equation of the form
\[e=\lambda_1e_1+\lambda_2e_2+\cdots+\lambda_me_m=\sum^{\iota}\lambda_{\iota}e_{\iota}, \tag{34.}\]
where the \(\lambda_{\iota}\) are functions in \(\Phi\), is to mean that for \emph{every} function \(\varphi\) \NFolio{T05}{14}the identity
\[e\varphi=\sum^{\iota}\lambda_{\iota}e_{\iota}\varphi\tag{35.}\]
holds. If we replace \(\varphi\) by \(e'\varphi\), where \(e'\) denotes an arbitrary mapping, we see that the symbolic equation
\[\lambda ee'=\sum^{\iota}\lambda\lambda_{\iota}e_{\iota}e', \tag{36.}\]
where \(\lambda\) denotes a function, is a necessary consequence of equation (34.); that is, such an equation may be multiplied term by term on the left by a function \(\lambda\) and on the right by a function \(\varphi\) or a mapping \(e'\). Such equations may likewise be added and subtracted as though the mappings \(e\) were quantities. Further, since a \emph{vector} \(d\) obeys all the rules of ordinary differentiation, it follows in the same way from (35.) that the symbolic equation
\[de=\sum^{\iota}\lambda_{\iota}de_{\iota}+\sum^{\iota}d\lambda_{\iota}e_{\iota}\tag{37.}\]
is also a consequence of (34.).

In what follows we consider only mappings \(e\) that are either themselves vectors or products of several vectors. Given a system of \(m\) vectors \(d_1, d_2, \ldots d_m\) and as many functions \(\lambda_1, \lambda_2, \ldots \lambda_m\), we apply equation (32.) to each vector \(d_{\iota}\) and multiply it on the left by \(\lambda_{\iota}\); it follows that every mapping of the form
\[d=\lambda_1d_1+\lambda_2d_2+\cdots+\lambda_md_m=\sum^{\iota}\lambda_{\iota}d_{\iota}\tag{38.}\]
is again a \emph{vector}. We call such a vector \(d\) \emph{dependent} on the \(m\) vectors \(d_{\iota}\); and we likewise say that these \(m\) vectors \(d_{\iota}\) are \emph{dependent on each other}, or form a \emph{reducible system}, if there are \(m\) functions \(\lambda_{\iota}\) that do not all vanish identically and for which the vector above becomes \(d=0\). This case obviously always occurs when \(m>n\); but if \(m\leqq n\), it is characterized by the identical vanishing of all determinants of order \(m\) that can be formed from the \(m\) rows and from \(m\) columns of the system
\[\begin{array}{llll} d_1x_1, & d_1x_2, & \ldots & d_1x_n\\ d_2x_1, & d_2x_2, & \ldots & d_2x_n\\ \hdotsfor{4}\\ d_mx_1, & d_mx_2, & \ldots & d_mx_n.\end{array}\]
\NFolio{T05}{15}We say further that the \(m\) vectors \(d_{\iota}\) in (38.) are \emph{independent of each other}, or form an \emph{irreducible system}, if the requirement \(d=0\) is met only when all \(m\) functions \(\lambda_{\iota}\) vanish identically. If \(n\) vectors \(d_1, d_2, \ldots d_n\) form such an irreducible system, then \emph{every} vector \(d\) can be written in the form
\[d=\lambda_1d_1+\lambda_2d_2+\ldots+\lambda_nd_n=\sum^r\lambda_rd_r,\tag{39.}\]
where the \(n\) functions \(\lambda_r\) are completely determined by \(d\). The \(n\) partial differentiations \(\frac{\partial}{\partial x_r}\) obviously form such a system, and the preceding equation then becomes
\[d=\sum^r dx_r\frac{\partial}{\partial x_r},\]
which agrees with (32.).

We now consider two arbitrary vectors \(d_1\), \(d_2\) and compare the products \(d_1d_2\) and \(d_2d_1\) that arise from them. By (32.)
\[d_2\varphi=\sum^r\frac{\partial\varphi}{\partial x_r}d_2x_r, \quad d_1\frac{\partial\varphi}{\partial x_r}=\sum^s\frac{\partial}{\partial x_s}\left(\frac{\partial\varphi}{\partial x_r}\right)d_1x_s,\]
where \(r\), \(s\) run through the indices \(1, 2, \ldots n\); and since every vector obeys the rules of total differentiation, we have
\[d_1d_2\varphi=\sum^r\frac{\partial\varphi}{\partial x_r}d_1d_2x_r+\sum^{r,s}\frac{\partial}{\partial x_s}\left(\frac{\partial\varphi}{\partial x_r}\right)d_1x_sd_2x_r\]
and likewise, on interchanging \(d_1\), \(d_2\),
\[d_2d_1\varphi=\sum^r\frac{\partial\varphi}{\partial x_r}d_2d_1x_r+\sum^{r,s}\frac{\partial}{\partial x_s}\left(\frac{\partial\varphi}{\partial x_r}\right)d_2x_sd_1x_r.\]
If in the last double sum we interchange the two independent summation indices \(r\), \(s\), then by assumption (28.) it is identical with the double sum in the expression for \(d_1d_2\varphi\). Subtracting, we therefore get the equation
\[(d_1d_2-d_2d_1)\varphi=\sum^r\frac{\partial\varphi}{\partial x_r}(d_1d_2-d_2d_1)x_r,\]
in which only derivatives of the \emph{first} order of the arbitrary function \(\varphi\) occur. If, then, we define a new operation or mapping \((d_1, d_2)\) by
\[(d_1, d_2)=d_1d_2-d_2d_1=-(d_2, d_1), \tag{40.}\]
\NFolio{T05}{16}we get
\[(d_1, d_2)\varphi=\sum^r\frac{\partial\varphi}{\partial x_r}(d_1, d_2)x_r, \tag{41.}\]
and comparison with (32.) gives the important theorem that this mapping \((d_1, d_2)\) is again a \emph{vector}. To my knowledge this theorem was first found by Jacobi (in § 23 of the posthumous paper Nova methodus, aequationes differentiales partiales primi ordinis inter numerum variabilium quemcunque propositas integrandi; this journal, vol. 60) and forms an essential basis for his investigations of partial differential equations. I expressly remark that the operations he denotes by \(A\), \(B\) are completely identical with our vectors. But nowhere, it seems, has it been clearly recognized and stated with full precision that these operations do not merely obey the laws of total differentiation: their whole nature consists in precisely this property, which includes everything else.

That two vectors \(d_1\), \(d_2\) are \emph{permutable}, that is, that \(d_1d_2=d_2d_1\), is now expressed by \((d_1, d_2)=0\). We now consider three arbitrary vectors \(d_1\), \(d_2\), \(d_3\) and form from them the mapping
\[(d_1; d_2, d_3)=d_1(d_2, d_3)-(d_2, d_3)d_1=-(d_1; d_3, d_2), \tag{42.}\]
which by the fundamental theorem just proved is likewise a \emph{vector}. Following the rules given at (34.), (36.), (37.), we get
\[(d_1; d_2, d_3)=(d_1d_2d_3+d_3d_2d_1)-(d_2d_3d_1+d_1d_3d_2),\]
and from this by cyclic permutation and addition we get the theorem\Fn{The same theorem is found in the work of \emph{Lie} cited above (section 1, chapter 5, § 26).}
\[(d_1; d_2, d_3)+(d_2; d_3, d_1)+(d_3; d_1, d_2)=0. \tag{43.}\]

Applying the same rules to equation (38.), which we again write in the form
\[d=\sum^{\iota}\lambda_{\iota}d_{\iota},\tag{44.}\]
and denoting an arbitrary vector by \(d'\), we get
\[dd'=\sum^{\iota}\lambda_{\iota}d_{\iota}d', \quad d'd=\sum\lambda_{\iota}d'd_{\iota}+\sum d'\lambda_{\iota}d_{\iota}.\]
\NFolio{T05}{17}Subtracting the first equation from the second and using the notation (40.), we get the vector equation
\[(d', d)=\sum^{\iota}\lambda_{\iota}(d', d_{\iota})+\sum^{\iota}d'\lambda_{\iota}d_{\iota}\tag{45.}\]
as a necessary consequence of (44.).

If we denote the mappings \(dd\), \(ddd\ldots\) arising by repetition from a vector \(d\) by \(d^2\), \(d^3\ldots\), respectively, then the ordinary rules of differentiation hold for these operations as well, for example
\[d^2\varphi=\sum^r\frac{\partial\varphi}{\partial x_r}d^2x_r+\sum^{r,s}\frac{\partial^2\varphi}{\partial x_r\partial x_s}dx_rdx_s.\]
If the \(n\) differentials \(dx_r\) satisfy the partial differential equations \(d^2x_r=0\) (as they always do, for example, when they are \emph{constant}), then
\[d^2\varphi=\sum^{r,s}\frac{\partial^2\varphi}{\partial x_r\partial x_s}dx_rdx_s\]
follows; and if for \(\varphi\) we choose a homogeneous polynomial of degree two \(F=F(x_1, x_2, \ldots x_n)\), then
\[d^2F=2F(dx_1, dx_2, \ldots dx_n). \tag{46.}\]

In the case \(n=2\) we will denote the independent variables by \(x\), \(y\) and by \(d\) a vector satisfying the conditions \(d^2x=d^2y=0\). If we now consider a binary quadratic form
\[F=F(x, y)=Ax^2+Bxy+Cy^2\tag{47.}\]
and put its discriminant
\[B^2-4AC=D, \tag{48.}\]
we have
\[\left\{\begin{aligned} dF&=(2Ax+By)dx+(Bx+2Cy)dy\\ &=x(2Adx+Bdy)+y(Bdx+2Cdy)\end{aligned}\right. \tag{49.}\]
and
\[\frac{1}{2}d^2F=Adx^2+Bdxdy+Cdy^2=F(dx, dy). \tag{50.}\]
Using multiplication of binary substitutions, these equations can also be written in the form
\[\begin{pmatrix} 2F, & dF\\ dF, & d^2F \end{pmatrix}=\begin{pmatrix} x, & y\\ dx, & dy \end{pmatrix}\begin{pmatrix} 2A, & B\\ B, & 2C \end{pmatrix}\begin{pmatrix} x, & dx\\ y, & dy \end{pmatrix},\tag{51.}\]
\NFolio{T05}{18}and the theorem on the determinant of a product of substitutions gives
\[dF^2-2Fd^2F=D(xdy-ydx)^2. \tag{52.}\]
But it hardly needs saying that this is nothing other than the familiar fundamental theorem, used also in \Go{en-T05-s1}{§ 1}, for transforming a binary quadratic form \(F\) of discriminant \(D\) by a binary substitution \(\begin{pmatrix} x, & dx\\ y, & dy \end{pmatrix}\), and that the proof just given is quite independent of the theory of vectors presented here. We meant only to state the theorem, in connection with this theory, in a form in which we will soon use it.

\Head{\SecMark{T05-s4}{§ 4}§ 4.}
We now return to the investigation of \Go{en-T05-s1}{§ 1} to repeat it in another form and carry it further. As there, we consider three pairs of independent variables \((x_1, y_1)\), \((x_2, y_2)\), \((x_3, y_3)\), which we call for short the pairs \(z_1\), \(z_2\), \(z_3\). In this six-dimensional analytic space we will investigate the properties of a \emph{binary trilinear form} \(H\), that is, a polynomial homogeneous of degree one in each of the three pairs. From this it follows first that
\[H=x_1\frac{\partial H}{\partial x_1}+y_1\frac{\partial H}{\partial y_1}=x_2\frac{\partial H}{\partial x_2}+y_2\frac{\partial H}{\partial y_2}=x_3\frac{\partial H}{\partial x_3}+y_3\frac{\partial H}{\partial y_3}. \tag{53.}\]

If (as in \Go{en-T05-s1}{§ 1}) we denote by \(r\), \(s\), \(t\) any permutation of the three indices 1, 2, 3, we can introduce three \emph{vectors} \(d_1\), \(d_2\), \(d_3\) by the common definition
\[d_r\varphi=\frac{\partial\varphi}{\partial x_r}\frac{\partial H}{\partial y_r}-\frac{\partial\varphi}{\partial y_r}\frac{\partial H}{\partial x_r},\tag{54.}\]
where \(\varphi\), as throughout what follows, denotes any arbitrary function of the six variables. By (32.) we therefore have
\[d_rx_r=\frac{\partial H}{\partial y_r}, \quad d_ry_r=-\frac{\partial H}{\partial x_r}\tag{55.}\]
and
\[d_rx_s=d_ry_s=d_rx_t=d_ry_t=0. \tag{56.}\]
Thus for the vector \(d_r\) the pairs \(z_s\), \(z_t\) behave like \NFolio{T05}{19}constants, while \(d_rx_r\), \(d_ry_r\) are bilinear functions of these two pairs and hence constant with respect to the pair \(z_r\). If, then, \(\varphi\) is homogeneous in each individual pair, of degree \(m_r\) in \(z_r\), then \(d_r\varphi\) is homogeneous of degrees \(m_r-1\), \(m_s+1\), \(m_t+1\) in the pairs \(z_r\), \(z_s\), \(z_t\), respectively. From (54.) it follows first that
\[d_rH=0, \tag{57.}\]
and by (55.) equations (53.) take the form
\[H=y_sd_sx_s-x_sd_sy_s.\tag{58.}\]

To form the vector \((d_r, d_s)=-(d_s, d_r)\) defined in (40.), we expand equation (57.) by applying the operation \(d_r\) to the expression (58.) and using (56.), which gives \(y_sd_rd_sx_s=x_sd_rd_sy_s\). If we set this polynomial, which is divisible by \(x_s\) and by \(y_s\) and hence also by \(x_sy_s\), \(=x_sy_sF_{r,s}\), then
\[d_rd_sx_s=x_sF_{r,s}, \quad d_rd_sy_s=y_sF_{r,s}. \tag{59.}\]
Now since \(d_sx_s\), \(d_sy_s\) are bilinear functions of \(z_r\), \(z_t\), and hence \(d_rd_sx_s\) and \(d_rd_sy_s\) are homogeneous of degree one in \(z_s\), of degree two in \(z_t\), and free of \(z_r\), it follows that \(F_{r,s}\) is \emph{a binary quadratic form in the pair} \(z_t\) with constant coefficients. Now by (56.)
\[d_sd_rx_s=d_sd_ry_s=0,\]
so we can replace equations (59.) by
\[(d_r, d_s)x_s=x_sF_{r,s}, \quad (d_r, d_s)y_s=y_sF_{r,s}.\]
If we interchange \(r\) and \(s\), so that \((d_r, d_s)\) becomes \((d_s, d_r)=-(d_r, d_s)\), it follows that
\[(d_r, d_s)x_r=-x_rF_{s,r}, \quad (d_r, d_s)y_r=-y_rF_{s,r},\]
where \(F_{s,r}\) likewise denotes a quadratic form in the pair \(z_t\). Further, since the variables \(x_t\), \(y_t\) behave like constants for both vectors \(d_r\), \(d_s\), we have \((d_r, d_s)x_t=0\), \((d_r, d_s)y_t=0\).

This completely determines the vector \((d_r, d_s)\), and by (32.) we have
\[(d_r, d_s)\varphi=F_{r,s}\left(x_s\frac{\partial\varphi}{\partial x_s}+y_s\frac{\partial\varphi}{\partial y_s}\right)-F_{s,r}\left(x_r\frac{\partial\varphi}{\partial x_r}+y_r\frac{\partial\varphi}{\partial y_r}\right). \tag{60.}\]

\NFolio{T05}{20}This result suggests introducing three new \emph{vectors} \(e_1\), \(e_2\), \(e_3\), quite independent of the form \(H\), by the common definition
\[e_r\varphi=x_r\frac{\partial\varphi}{\partial x_r}+y_r\frac{\partial\varphi}{\partial y_r},\tag{61.}\]
from which
\[e_rx_r=x_r, \quad e_ry_r=y_r\tag{62.}\]
and
\[e_rx_s=e_ry_s=e_rx_t=e_ry_t=0\tag{63.}\]
follow. That a function \(\varphi\) is \emph{homogeneous} in the pair \(z_r\), of degree \(m_r\), is now expressed by \(e_r\varphi=m_r\varphi\). Equations (53.) therefore read
\[e_rH=H, \tag{64.}\]
and equation (60.) becomes
\[(d_r, d_s)\varphi=F_{r,s}e_s\varphi-F_{s,r}e_r\varphi.\]

If we now set \(\varphi=H\) and recall that by (57.) we also have \((d_r, d_s)H=0\), we get \((F_{r,s}-F_{s,r})H=0\). Since we assume that the form \(H\) does not vanish identically, it follows that \(F_{r,s}=F_{s,r}\) (which, incidentally, would hold even in the excluded case \(H=0\), since by (55.), (59.) both forms \(F_{r,s}\), \(F_{s,r}\) would then vanish identically). We may therefore denote this quadratic form in the pair \(z_t\) more simply by \(F_t=F_t(x_t, y_t)\), and the preceding equation at the same time takes the form
\[(d_r, d_s)\varphi=F_t(e_s\varphi-e_r\varphi),\tag{65.}\]
which by (34.) can also be expressed symbolically by
\[(d_r, d_s)=F_t(e_s-e_r);\tag{66.}\]
and equations (59.) now read
\[d_rd_sx_s=x_sF_t, \quad d_rd_sy_s=y_sF_t. \tag{67.}\]

Incidentally, it would have been easy to show already at (59.) that the quantity \(F_{r,s}\), fully defined by the first of those equations, is symmetric with respect to \(r\), \(s\). For if in (54.) we take as the arbitrary function
\[\varphi=d_sx_s=\frac{\partial H}{\partial y_s},\]
\NFolio{T05}{21}we get
\[x_sF_{r,s}=\frac{\partial^2H}{\partial x_r\partial y_s}\frac{\partial H}{\partial y_r}-\frac{\partial^2H}{\partial y_r\partial y_s}\frac{\partial H}{\partial x_r},\]
and since the second-order derivatives occurring here, like \(F_{r,s}\), contain only the two variables \(x_t\), \(y_t\), partial differentiation with respect to \(x_s\) gives the stated symmetry, and for the form \(F_{r,s}=F_{s,r}=F_t\) we get the expression
\[F_t=\frac{\partial^2H}{\partial x_r\partial y_s}\frac{\partial^2H}{\partial y_r\partial x_s}-\frac{\partial^2H}{\partial y_r\partial y_s}\frac{\partial^2H}{\partial x_r\partial x_s}. \tag{68.}\]
To make clear now how the present investigation is connected with that in \Go{en-T05-s1}{§ 1}, I remark as follows. If we identify the form \(H\) with the function given there in (12.), the constants \(\alpha_0\), \(\beta_0\), \(\alpha_r\), \(\beta_r\) are the coefficients of \(x_1x_2x_3\), \(y_1y_2y_3\), \(x_ry_sy_t\), \(y_rx_sx_t\), respectively; the quantities \(d_rx_r\), \(d_ry_r\) defined in (55.) are identical with the functions \(X_r\), \(Y_r\) in (10.); and the expression above for \(F_t\) agrees completely with the definition (1.) there of the three forms \(F_1\), \(F_2\), \(F_3\).~---

We now apply theorem (65.) to two examples. First set \(\varphi=F_s\). Then
\[d_rd_sF_s=2F_sF_t \tag{69.}\]
follows, since \(d_rF_s=0\), \(e_sF_s=2F_s\), \(e_rF_s=0\). Next set \(\varphi=d_tx_t\) and recall that this function is bilinear in the two pairs \(z_r\), \(z_s\), so that
\[e_sd_tx_t=e_rd_tx_t=d_tx_t.\tag{70.}\]
We then get \(d_rd_sd_tx_t=d_sd_rd_tx_t\); but by (67.) \(d_sd_tx_t=x_tF_r\) and \(d_rd_tx_t=x_tF_s\), so \(d_r(x_tF_r)=d_s(x_tF_s)\), and since \(x_t\) is constant for both vectors \(d_r\), \(d_s\), the important theorem
\[d_rF_r=d_sF_s \tag{71.}\]
follows.

This function is thus symmetric with respect to all three indices 1, 2, 3 and is obviously a new trilinear form, which we will denote by \(H'\) and call \emph{the adjoint form of \(H\)}. Thus
\[H'=d_1F_1=d_2F_2=d_3F_3, \tag{72.}\]
and theorem (69.) becomes
\[d_rH'=d_r^2F_r=2F_sF_t.\tag{73.}\]
\NFolio{T05}{22}Since by (55.) the vector \(d_r\) satisfies the conditions \(d_r^2x_r=d_r^2y_r=0\), we can apply here the theorems (50.), (52.) proved at the end of \Go{en-T05-s3}{§ 3}. By (50.) equation (73.) can also be written in the form
\[F_r(d_rx_r, d_ry_r)=F_sF_t,\tag{74.}\]
and this result is obviously identical in every respect with the main theorem (11.) in \Go{en-T05-s1}{§ 1}, proved there in quite another way. If, further, we denote the discriminant of the form \(F_r\) by \(D_r\), then (52.) gives the equation
\[d_rF_r^2-2F_rd_r^2F_r=D_r(x_rd_ry_r-y_rd_rx_r)^2,\]
which by (72.), (73.), (58.) takes the form
\[H'^2-4F_rF_sF_t=D_rH^2.\]
Since \(F_rF_sF_t=F_1F_2F_3\) and \(H\), \(H'\) are symmetric with respect to the indices 1, 2, 3, it follows that the forms \(F_1\), \(F_2\), \(F_3\) have the same discriminant
\[D=D_1=D_2=D_3,\tag{75.}\]
in agreement with theorem (3.) in \Go{en-T05-s1}{§ 1}; and at the same time it follows that the identity
\[H'^2-DH^2=4F_1F_2F_3\tag{76.}\]
holds between the two trilinear forms \(H\), \(H'\) and the three quadratic forms \(F_1\), \(F_2\), \(F_3\).

Theorem (71.), on which the introduction of the adjoint form \(H'\) of \(H\) rests, can be proved in another way, no shorter but more symmetric, which I will outline here. From definitions (55.), (56.), (62.), (63.) we easily get the vector identity
\[(d_t, e_r)=-d_t. \tag{77.}\]
Interchanging \(r\) and \(s\) and subtracting gives \((d_t, e_s-e_r)=0\); that is, the two vectors \(d_t\) and \((e_s-e_r)\) are permutable. If we therefore apply the vector \(d_t\) to equation (66.) by the rule given in (45.) and use the symbol defined in (42.), we get
\[(d_t; d_r, d_s)=d_tF_t(e_s-e_r), \tag{78.}\]
\NFolio{T05}{23}and from theorem (43.) it follows that
\[(d_2F_2-d_3F_3)e_1+(d_3F_3-d_1F_1)e_2+(d_1F_1-d_2F_2)e_3=0.\]
But since the three vectors \(e_1\), \(e_2\), \(e_3\) obviously form an irreducible system by their definition (62.), (63.), the three differences \((d_rF_r-d_sF_s)\) must vanish identically, which was to be proved.

Finally, I remark as follows. If for a particular form \(H\) the form \(F_1\) vanishes identically, then by (72.), (74.) both \(H'\) and at least one of the two forms \(F_2\), \(F_3\) must vanish identically. One easily finds that the two forms \(F_1\), \(F_2\) vanish if and only if \(H=h_{1,2}h_3\), where \(h_{1,2}\) denotes a bilinear function of the pairs \(z_1\), \(z_2\), and \(h_3\) a linear function of the pair \(z_3\). If all three forms \(F_1\), \(F_2\), \(F_3\) vanish, then \(H=h_1h_2h_3\) is a product of three linear factors, and conversely.

\Head{\SecMark{T05-s5}{§ 5}§ 5.}
It is natural to carry the investigation we have just made over from the form \(H\) to its adjoint form \(H'\). If we denote by \(d_r'\), \(F_r'\) the vectors and quadratic forms that thus arise from the vectors and forms \(d_r\), \(F_r\) associated with \(H\), while the vectors \(e_r\) defined in (61.) keep their meaning, entirely independent of \(H\), then
\[d_r'\varphi=\frac{\partial\varphi}{\partial x_r}\frac{\partial H'}{\partial y_r}-\frac{\partial\varphi}{\partial y_r}\frac{\partial H'}{\partial x_r}. \tag{79.}\]
From this we get first the equation analogous to (57.)
\[d_r'H'=0, \tag{80.}\]
and comparison with (54.), (73.) gives
\[d_r'H=-d_rH'=-2F_sF_t; \tag{81.}\]
likewise, corresponding to equation (64.) we have
\[e_rH'=H'. \tag{82.}\]

Next we note that the three vectors \(d_r\), \(e_r\), \(d_r'\) certainly form a \emph{reducible} system, since the two pairs \(z_s\), \(z_t\) behave like \NFolio{T05}{24}constants for them. Thus there must be an identity of the form
\[\lambda d_r+\lambda'd_r'+\mu e_r=0,\]
where \(\lambda\), \(\lambda'\), \(\mu\) denote functions that do not all vanish. Applying this identity to the two forms \(H\), \(H'\) and using (57.), (64.), (80.), (81.), (82.), we get
\[\lambda'(-2F_sF_t)+\mu H=0, \quad \lambda(2F_sF_t)+\mu H'=0,\]
hence
\[-H'd_r+Hd_r'+2F_sF_te_r=0. \tag{83.}\]

If we apply this result to the function \(F_r\) and recall that \(d_rF_r=H'\), \(e_rF_r=2F_r\), it follows that
\[-H'^2+Hd_r'F_r+4F_rF_sF_t=0,\]
and by (76.) we get
\[d_r'F_r=DH. \tag{84.}\]

Applying theorem (66.) now to the form \(H'\), we get
\[(d_r', d_s')=F_t'(e_s-e_r),\]
which can serve as the definition of the quadratic form \(F_t'\). If we let this vector act on the form \(F_s\), the right side becomes \(=2F_sF_t'\). Since, further, \(d_r'F_s=0\), \(d_s'F_s=DH\), so that \((d_r', d_s')F_s=d_r'd_s'F_s=Dd_r'H=D(-2F_sF_t)\), we get
\[F_t'=-DF_t. \tag{85.}\]
The common discriminant \(D'\) of the three forms \(F_1'\), \(F_2'\), \(F_3'\) is therefore
\[D'=D^3, \tag{86.}\]
and the preceding vector identity becomes
\[(d_r', d_s')=-DF_t(e_s-e_r)=-D(d_r, d_s). \tag{87.}\]

Finally, from the definition (72.) of the adjoint form \(H'\) of \(H\) it follows that \emph{the adjoint form of \(H'\)} is \(=d_t'F_t'=-Dd_t'F_t=-D^2H\), hence is \emph{the original form \(H\) multiplied by \((-D^2)\)}. With this it is clear that in passing from \(H\) to \(H'\) the identity (76.) is merely multiplied by \((-D^3)\).~---

\NFolio{T05}{25}The form \(H\) and its adjoint \(H'\) form the basis of a family of infinitely many trilinear forms
\[H''=Hp+H'q, \tag{88.}\]
where \(p\), \(q\) denote two \emph{arbitrary constants}. If we treat such a form \(H''\) just as we treated \(H\) in \Go{en-T05-s4}{§ 4} and define three corresponding vectors \(d_r''\) by
\[d_r''\varphi=\frac{\partial\varphi}{\partial x_r}\frac{\partial H''}{\partial y_r}-\frac{\partial\varphi}{\partial y_r}\frac{\partial H''}{\partial x_r}, \tag{89.}\]
then obviously
\[d_r''H''=0, \quad d_r''=pd_r+qd_r', \tag{90.}\]
and from the results found for the vectors \(d_r\), \(d_r'\) we get
\[d_r''H=-2F_sF_tq, \quad d_r''H'=+2F_sF_tp \tag{91.}\]
and
\[d_r''F_r=H'p+DHq, \tag{92.}\]
hence
\[(d_r'', d_s'')F_s=d_r''d_s''F_s=2F_sF_tm, \tag{93.}\]
where
\[m=p^2-Dq^2. \tag{94.}\]

The quadratic forms \(F_1''\), \(F_2''\), \(F_3''\) arising from the form \(H''\) are to be defined as in (66.) by the vector identity
\[(d_r'', d_s'')=F_t''(e_s-e_r),\]
and from (93.) it follows that
\[F_t''=mF_t \tag{95.}\]
and
\[(d_r'', d_s'')=mF_t(e_s-e_r)=m(d_r, d_s). \tag{96.}\]

The triad of quadratic forms belonging to the trilinear forms \(H''\) of the family (88.) is therefore \emph{invariant}, apart from common constant factors \(m\). Three such forms (95.) have the common discriminant
\[D''=Dm^2,\]
and for the form \(H'''=d_r''F_r''\) adjoint to \(H''\) we find by (95.), (92.) the expression
\[H'''=m(H'p+DHq). \tag{97.}\]
This form is therefore likewise contained in the family (88.).

\NFolio{T05}{26}Finally, to verify the identity
\[H'''^2-D''H''^2=4F_1''F_2''F_3''\tag{98.}\]
arising from (76.), we introduce the \emph{square roots} of the discriminants \(D\) and \(D''=Dm^2\) and always fix their relation so that
\[\sqrt{D''}=m\sqrt{D}.\tag{99.}\]
Then (88.), (97.) give the equation
\[H'''+H''\sqrt{D''}=m(p+q\sqrt{D})(H'+H\sqrt{D}). \tag{100.}\]
If we replace \(\sqrt{D}\) here by \(-\sqrt{D}\), and thus also \(\sqrt{D''}\) by \(-\sqrt{D''}\), and multiply the two equations together, it follows that
\[H'''^2-D''H''^2=m^3(H'^2-DH^2),\]
which by (76.), (95.) agrees with equation (98.) that was to be proved.~---

The theorem reached in (96.) prompts the following further remarks. If we expand the vector \((d_r'', d_s'')\) from definition (90.) by the rules given in \Go{en-T05-s3}{§ 3}, we get
\[(d_r'', d_s'')=p^2(d_r, d_s)+pq\{(d_r, d_s')+(d_r', d_s)\}+q^2(d_r', d_s').\]
Comparison with (96.), where \(m=p^2-Dq^2\), thus gives theorem (87.) again; and since the vector multiplied by \(pq\) must vanish, we get the new theorem
\[(d_r, d_s')=(d_s, d_r'), \tag{101.}\]
by which this vector is symmetric with respect to the two indices \(r\), \(s\). We get the same result if, by the rule (45.) given in \Go{en-T05-s3}{§ 3}, we apply the vector \(d_s\) to identity (83.) and use theorems (66.), (77.). In this way we get the symmetric expression
\[H(d_s, d_r')=F_t\{2F_rd_r-H'e_r+2F_sd_s-H'e_s\}, \tag{102.}\]
which, however, can be written still more simply.

To see this, we introduce three more vectors \(\delta_1\), \(\delta_2\), \(\delta_3\) by the common definition
\[\delta_r\varphi=\frac{\partial\varphi}{\partial x_r}\frac{\partial F_r}{\partial y_r}-\frac{\partial\varphi}{\partial y_r}\frac{\partial F_r}{\partial x_r}.\tag{103.}\]
\NFolio{T05}{27}\Fn{I remark in passing that \(\delta_r^2x_r=Dx_r\), \(\delta_r^2y_r=Dy_r\) follow from this.} It follows at once that
\[\delta_rF_r=0. \tag{104.}\]
Further, comparing (103.) with definitions (54.), (79.) and using (72.), (84.), we get
\[\delta_rH=-d_rF_r=-H', \quad \delta_rH'=-d_r'F_r=-DH. \tag{105.}\]
The three vectors \(\delta_r\), \(d_r\), \(e_r\) obviously again form a \emph{reducible} system, and if we proceed much as in deriving theorem (83.), using the two preceding expressions for \(\delta_rF_r\), \(\delta_rH\), we get
\[H\delta_r=2F_rd_r-H'e_r, \tag{106.}\]
which turns equation (102.) into
\[(d_s, d_r')=F_t(\delta_r+\delta_s)=(d_r, d_s').\tag{107.}\]
Eliminating from the two equations (83.), (106.) first \(d_r\), then \(e_r\), and using (76.), we get two more similar relations, which could also be derived from (104.), (105.). The system of these four equations, which express the dependence of any three of the four vectors \(e_r\), \(d_r\), \(d_r'\), \(\delta_r\), is the following:
\[\left\{\begin{array}{rrrrl} * & DHd_r & -H'd_r' & +2F_sF_t\delta_r & =0,\\ -DHe_r & * & +2F_rd_r' & -H'\delta_r & =0,\\ H'e_r & -2F_rd_r & * & +H\delta_r & =0,\\ -2F_sF_te_r & +H'd_r & -Hd_r' & * & =0. \end{array}\right. \tag{108.}\]

\Head{\SecMark{T05-s6}{§ 6}§ 6.}
Since every binary quadratic form is a product of two linear factors, it follows from (76.) that each of the two conjugate trilinear forms
\[U=\frac{1}{2}(H'+H\sqrt{D}), \quad V=\frac{1}{2}(H'-H\sqrt{D}), \tag{109.}\]
whose product is
\[UV=F_1F_2F_3,\tag{110.}\]
\NFolio{T05}{28}and which are contained as special cases in the family of forms (88.), is a product of three linear factors. In what follows we assume that \(H\) is a general form, that is, that its eight coefficients \(\alpha\), \(\beta\) are arbitrary constants, and denote by
\[\lambda_r=x_r+\omega_ry_r, \quad \mu_r=x_r+\omega_r'y_r\tag{111.}\]
linear functions of the pair \(z_r\) in which the variable \(x_r\) has coefficient 1. If, further, we denote the coefficients of the forms \(F_r\) as in (1.), then by (110.) we can put, at the same time,
\[U=L\lambda_1\lambda_2\lambda_3, \quad V=M\mu_1\mu_2\mu_3\tag{112.}\]
and
\[F_r=A_r\lambda_r\mu_r,\tag{113.}\]
where \(L\), \(M\) are constants satisfying the condition
\[LM=A_1A_2A_3,\tag{114.}\]
\Fn{If we denote the coefficients of \(H'\) corresponding to the coefficients \(\alpha\), \(\beta\) of the form \(H\) by \(\alpha'\), \(\beta'\), then obviously \(2L=\alpha_0'+\alpha_0\sqrt{D}\), \(2M=\alpha_0'-\alpha_0\sqrt{D}\).} and the constants \(\omega_r\), \(\omega_r'\) are determined as a pair, as the roots of a quadratic equation, by
\[A_r(\omega_r+\omega_r')=B_r, \quad A_r\omega_r\omega_r'=C_r.\tag{115.}\]
The point is to distinguish them precisely from each other.

If we make the form \(H''\) in (88.) coincide with the form \(U\) in (109.) by setting \(2p=\sqrt{D}\), \(2q=1\), and retain the vector notation \(d_r''\) for this special form \(H''=U\), then the constant \(m\) in (94.) vanishes. Thus by (95.) the three quadratic forms \(F_r''\) also vanish identically, in full agreement with the remarks at the end of \Go{en-T05-s4}{§ 4}. From the definition of \(d_r''\) and from (112.) we get next
\[d_r''x_r=\frac{\partial U}{\partial y_r}=L\lambda_s\lambda_t\omega_r, \quad d_r''y_r=-\frac{\partial U}{\partial x_r}=-L\lambda_s\lambda_t,\]
from which the two equations
\[d_r''\lambda_r=0, \quad d_r''\mu_r=L\lambda_s\lambda_t(\omega_r-\omega_r')\]
follow, the first also being an immediate consequence of the equation \(d_r''H''=d_r''U=0\). \NFolio{T05}{29}By (113.) we therefore have
\[d_r''F_r=A_r\lambda_rd_r''\mu_r=A_rU(\omega_r-\omega_r');\]
and since on the other hand equation (92.) becomes
\[d_r''F_r=\frac{1}{2}(H'\sqrt{D}+DH)=U\sqrt{D},\]
comparison of the two expressions gives the result that distinguishes the constants:
\[A_r(\omega_r-\omega_r')=\sqrt{D}. \tag{116.}\]
Combining it with (115.), we get
\[\omega_r=\frac{B_r+\sqrt{D}}{2A_r}, \quad \omega_r'=\frac{B_r-\sqrt{D}}{2A_r}, \tag{117.}\]
and this completely determines the six linear functions \(\lambda_r\), \(\mu_r\).

We now return once more to the vectors \(d_r\) given by the form \(H\), in order to apply them to the functions \(U\), \(V\), \(\lambda_r\), \(\mu_r\). Since \(d_rH=0\) and \(d_rH'=2F_sF_t\), definitions (109.) give
\[d_rU=d_rV=F_sF_t.\]
On the other hand, expressions (112.) give
\[d_rU=L\lambda_s\lambda_td_r\lambda_r, \quad d_rV=M\mu_s\mu_td_r\mu_r.\]
Comparing these expressions and taking (113.), (114.) into account, we get
\[A_rd_r\lambda_r=M\mu_s\mu_t, \quad A_rd_r\mu_r=L\lambda_s\lambda_t, \tag{118.}\]
and the preceding expressions combine in
\[d_rU=d_rV=F_sF_t=A_rd_r\lambda_rd_r\mu_r. \tag{119.}\]
Now recall that the homogeneous linear functions \(\lambda_r\), \(\mu_r\) become \(d_r\lambda_r\), \(d_r\mu_r\) when \(x_r\), \(y_r\) are replaced by \(d_rx_r\), \(d_ry_r\). Then by (113.) this last equation can also be written in the form
\[F_r(d_rx_r, d_ry_r)=F_sF_t,\]
which we found earlier in (74.) and which, as already remarked, agrees with the main theorem (11.) in \Go{en-T05-s1}{§ 1}. Equations (118.), on the other hand, supply an important addition to this transformation theorem, \NFolio{T05}{30}because they show how the two linear factors of \(F_r\) are transformed in it, and this matters for the \emph{way} in which, according to Gauss, the forms \(F_s\), \(F_t\) enter into the transformation (cf. the end of \Go{en-T05-s2}{§ 2}).

In much the same way, if we let the vector \(\delta_r\) act on expressions (109.), (112.), it follows from (105.) that
\[\left\{\begin{aligned} \delta_rU&=-U\sqrt{D}, \quad \delta_rV=V\sqrt{D},\\ \delta_r\lambda_r&=-\lambda_r\sqrt{D}, \quad \delta_r\mu_r=\mu_r\sqrt{D}, \end{aligned}\right. \tag{120.}\]
and from this, by (113.), we get equation (104.) again.

\Head{\SecMark{T05-s7}{§ 7}§ 7.}
It was already remarked in \Go{en-T05-s1}{§ 1} that the discriminant \(D\) of the three forms \(F_1\), \(F_2\), \(F_3\) is a homogeneous function of degree four in the eight constants \(\alpha\), \(\beta\), which by \Go{en-T05-s4}{§ 4} are also the coefficients of the form \(H\). In closing I will call attention to the governing position of this function \(D\) by showing that its partial derivatives can be used to form the coefficients both of the adjoint form \(H'\) of \(H\) and of the three forms \(F_1\), \(F_2\), \(F_3\).

By \Go{en-T05-s4}{§ 4}, \(\alpha_0\), \(\beta_0\), \(\alpha_r\), \(\beta_r\) are the coefficients of the products \(x_1x_2x_3\), \(y_1y_2y_3\), \(x_ry_sy_t\), \(y_rx_sx_t\), respectively, in \(H\); that is,
\[\alpha_0=\frac{\partial^3H}{\partial x_r\partial x_s\partial x_t}, \quad \beta_0=\frac{\partial^3H}{\partial y_r\partial y_s\partial y_t}, \quad \alpha_r=\frac{\partial^3H}{\partial x_r\partial y_s\partial y_t}, \quad \beta_r=\frac{\partial^3H}{\partial y_r\partial x_s\partial x_t},\]
and we will denote by \(\alpha_0'\), \(\beta_0'\), \(\alpha_r'\), \(\beta_r'\) the corresponding coefficients in the adjoint form \(H'\). For the latter, its definition (72.) gives the expression
\[\begin{aligned} H'=d_rF_r&=\frac{\partial F_r}{\partial x_r}\frac{\partial H}{\partial y_r}-\frac{\partial F_r}{\partial y_r}\frac{\partial H}{\partial x_r}\\ &=(2A_rx_r+B_ry_r)\frac{\partial H}{\partial y_r}-(B_rx_r+2C_ry_r)\frac{\partial H}{\partial x_r}, \end{aligned}\]
so that
\[\frac{\partial H'}{\partial x_r}=2A_r\frac{\partial H}{\partial y_r}-B_r\frac{\partial H}{\partial x_r}, \quad \frac{\partial H'}{\partial y_r}=B_r\frac{\partial H}{\partial y_r}-2C_r\frac{\partial H}{\partial x_r},\]
\NFolio{T05}{31}and further differentiation therefore gives
\[\left\{\begin{aligned} \alpha_0'&=2A_r\beta_r-B_r\alpha_0, \quad \beta_0'=B_r\beta_0-2C_r\alpha_r,\\ \alpha_r'&=2A_r\beta_0-B_r\alpha_r, \quad \beta_r'=B_r\beta_r-2C_r\alpha_0. \end{aligned}\right. \tag{121.}\]

Now the expressions given in (2.) for the coefficients \(A_r\), \(B_r\), \(C_r\) of the form \(F_r\) give
\[\begin{aligned} &\frac{\partial C_r}{\partial\alpha_0}=\frac{\partial A_r}{\partial\beta_0}=\frac{\partial C_r}{\partial\alpha_r}=\frac{\partial A_r}{\partial\beta_r}=0,\\ &\frac{\partial B_r}{\partial\beta_0}=\frac{\partial A_r}{\partial\alpha_r}=-\alpha_0, \quad \frac{\partial B_r}{\partial\alpha_0}=\frac{\partial C_r}{\partial\beta_r}=-\beta_0,\\ &\frac{\partial A_r}{\partial\alpha_0}=\frac{\partial B_r}{\partial\beta_r}=-\alpha_r, \quad \frac{\partial C_r}{\partial\beta_0}=\frac{\partial B_r}{\partial\alpha_r}=-\beta_r, \end{aligned}\]
so that, taking account of \(D=B_r^2-4A_rC_r\), we get for the coefficients of \(H'\) the formulas
\[\begin{aligned} \alpha_0'&=-2A_r\frac{\partial C_r}{\partial\beta_0}+B_r\frac{\partial B_r}{\partial\beta_0}=\frac{1}{2}\frac{\partial D}{\partial\beta_0},\\ \beta_0'&=-B_r\frac{\partial B_r}{\partial\alpha_0}+2C_r\frac{\partial A_r}{\partial\alpha_0}=-\frac{1}{2}\frac{\partial D}{\partial\alpha_0},\\ \alpha_r'&=-2A_r\frac{\partial C_r}{\partial\beta_r}+B_r\frac{\partial B_r}{\partial\beta_r}=\frac{1}{2}\frac{\partial D}{\partial\beta_r},\\ \beta_r'&=-B_r\frac{\partial B_r}{\partial\alpha_r}+2C_r\frac{\partial A_r}{\partial\alpha_r}=-\frac{1}{2}\frac{\partial D}{\partial\alpha_r}. \end{aligned}\]

If, then, we denote by \((\alpha, \beta)\) each of the four pairs \((\alpha_0, \beta_0)\), \((\alpha_1, \beta_1)\), \((\alpha_2, \beta_2)\), \((\alpha_3, \beta_3)\), and by \((\alpha', \beta')\) the corresponding pair for the form \(H'\), we get
\[\alpha'=\frac{1}{2}\frac{\partial D}{\partial\beta}, \quad \beta'=-\frac{1}{2}\frac{\partial D}{\partial\alpha}. \tag{122.}\]

From this we get for the two pairs \((\alpha_s', \beta_s')\), \((\alpha_t', \beta_t')\), by retaining the expression \(D=B_r^2-4A_rC_r\) and forming the derivatives of \(A_r\), \(B_r\), \(C_r\) according to (2.), the expressions
\[\left\{\begin{aligned} \alpha_s'&=B_r\alpha_s-2C_r\beta_t, \quad \beta_s'=2A_r\alpha_t-B_r\beta_s,\\ \alpha_t'&=B_r\alpha_t-2C_r\beta_s, \quad \beta_t'=2A_r\alpha_s-B_r\beta_t. \end{aligned}\right. \tag{123.}\]

If we use the notation for the general composition of rectangular systems of quantities arranged in rows and columns (matrices), \NFolio{T05}{32}we can combine the eight equations (121.), (123.) in
\[\begin{pmatrix} B_r, & -2C_r\\ 2A_r, & -B_r \end{pmatrix}\begin{pmatrix} \beta_r, & \alpha_s, & \alpha_t, & \beta_0\\ \alpha_0, & \beta_t, & \beta_s, & \alpha_r \end{pmatrix}=\begin{pmatrix} \beta_r', & \alpha_s', & \alpha_t', & \beta_0'\\ \alpha_0', & \beta_t', & \beta_s', & \alpha_r' \end{pmatrix}.\tag{124.}\]
Permuting the indices \(r\), \(s\), \(t\), we get for each of the eight coefficients \(\alpha'\), \(\beta'\) three outwardly different expressions, all of which arise from (122.) when, as in (3.), we express \(D\) in terms of the coefficients of the forms \(F_1\) or \(F_2\) or \(F_3\).

This shows that the coefficients of the adjoint form \(H'\) of \(H\) are given by first-order derivatives of \(D\). Differentiating further gives the following expressions for the coefficients of the quadratic forms \(F_1\), \(F_2\), \(F_3\):
\[\left\{\begin{aligned} 6A_r&=\frac{\partial^2D}{\partial\beta_0\partial\beta_r}-\frac{\partial^2D}{\partial\alpha_s\partial\alpha_t}, \quad 6C_r=\frac{\partial^2D}{\partial\alpha_0\partial\alpha_r}-\frac{\partial^2D}{\partial\beta_s\partial\beta_t},\\ 6B_r&=\frac{\partial^2D}{\partial\alpha_s\partial\beta_s}+\frac{\partial^2D}{\partial\alpha_t\partial\beta_t}-\frac{\partial^2D}{\partial\alpha_r\partial\beta_r}-\frac{\partial^2D}{\partial\alpha_0\partial\beta_0}. \end{aligned}\right. \tag{125.}\]
Their analogy with expressions (2.) for \(-C_r\), \(-A_r\), \(+B_r\) is clear; but carrying out the calculation may be left to the reader.

The result reached in (122.) invites us to introduce, in the fourteen-dimensional space formed by the seven pairs \((\alpha, \beta)\), \((x_r, y_r)\), a vector \(\delta\) defined by
\[\delta\alpha=\alpha', \quad \delta\beta=\beta', \quad \delta x_r=\delta y_r=0, \tag{126.}\]
and thus by
\[\delta\varphi=\frac{1}{2}\sum^{(\alpha, \beta)}\left(\frac{\partial\varphi}{\partial\alpha}\frac{\partial D}{\partial\beta}-\frac{\partial\varphi}{\partial\beta}\frac{\partial D}{\partial\alpha}\right),\tag{127.}\]
where \(\varphi\) denotes an arbitrary function and the sum is to extend over all four pairs \((\alpha, \beta)\). Since \(H\) is a homogeneous linear function of the quantities \(\alpha\), \(\beta\), it follows immediately from (126.) that
\[\delta H=H'. \tag{128.}\]

Replacing \(\varphi\) in (127.) by \(\frac{\partial\varphi}{\partial x_r}\), \(\frac{\partial\varphi}{\partial y_r}\), we get
\[\delta\frac{\partial\varphi}{\partial x_r}=\frac{\partial\delta\varphi}{\partial x_r}, \quad \delta\frac{\partial\varphi}{\partial y_r}=\frac{\partial\delta\varphi}{\partial y_r}; \tag{129.}\]
that is, the vector \(\delta\) is permutable with the vectors \(\frac{\partial}{\partial x_r}\), \(\frac{\partial}{\partial y_r}\). If, then, \NFolio{T05}{33}\(\psi_r\) denotes an arbitrary function free of the two variables \(x_r\), \(y_r\) of the pair \(z_r\), then \(\delta\psi_r\) has the same property. And if \(\varepsilon_r\) denotes any one of the four vectors \(d_r\), \(e_r\), \(d_r'\), \(\delta_r\) defined in (54.), (61.), (79.), (103.), all of which act only on the pair \(z_r\), it follows that
\[(\delta, \varepsilon_r)\psi_r=\delta\varepsilon_r\psi_r-\varepsilon_r\delta\psi_r=0,\]
since \(\varepsilon_r\psi_r=\varepsilon_r\delta\psi_r=0\). To determine such a vector \((\delta, \varepsilon_r)\) completely, then, we need only find the two functions \((\delta, \varepsilon_r)x_r\) and \((\delta, \varepsilon_r)y_r\).

Beginning with the vector \(\varepsilon_r=d_r\) and using (126.), (128.), (129.), we get
\[\begin{gathered} (\delta, d_r)x_r=\delta d_rx_r=\delta\frac{\partial H}{\partial y_r}=\frac{\partial\delta H}{\partial y_r}=\frac{\partial H'}{\partial y_r}=d_r'x_r\\ (\delta, d_r)y_r=\delta d_ry_r=\delta\left(-\frac{\partial H}{\partial x_r}\right)=-\frac{\partial\delta H}{\partial x_r}=-\frac{\partial H'}{\partial x_r}=d_r'y_r, \end{gathered}\]
and since at the same time \((\delta, d_r)\psi_r=0=d_r'\psi_r\), it follows that
\[(\delta, d_r)=d_r'. \tag{130.}\]

Proceeding similarly with the vector \(\varepsilon_r=e_r\), we find that \(\delta\) is permutable with \(e_r\), and thus also with \((e_s-e_r)\); that is,
\[(\delta, e_r)=0, \quad (\delta, e_s-e_r)=0. \tag{131.}\]

If we now apply theorem (43.) to the three vectors \(\delta\), \(d_r\), \(d_s\) and recall that
\[(d_r, d_s)=F_t(e_s-e_r), \quad (d_s, \delta)=-d_s', \quad (\delta, d_r)=d_r',\]
it follows first that
\[(\delta, F_t(e_s-e_r))-(d_r, d_s')+(d_s, d_r')=0.\]
But by (101.) \((d_r, d_s')=(d_s, d_r')\), and since by the rule given in (45.)
\[(\delta, F_t(e_s-e_r))=F_t(\delta, e_s-e_r)+\delta F_t(e_s-e_r),\]
where the first term on the right vanishes by (131.), we have \(\delta F_t(e_s-e_r)=0\), from which it follows that
\[\delta F_t=0; \quad \delta A_t=\delta B_t=\delta C_t=0, \tag{132.}\]
\NFolio{T05}{34}and thus also
\[\delta D=0, \tag{133.}\]
which, incidentally, also follows directly from (127.).

If we now let the vector (130.) act on \(F_r\), we get
\[\delta d_rF_r-d_r\delta F_r=d_r'F_r, \text{ and since } d_rF_r=H', \quad \delta F_r=0, \quad d_r'F_r=DH,\]
it follows that
\[\delta^2H=\delta H'=DH, \tag{134.}\]
hence
\[\delta^2\alpha=\delta\alpha'=D\alpha, \quad \delta^2\beta=\delta\beta'=D\beta, \tag{135.}\]
which could also be seen easily from (121.) using \(\delta A_r=\delta B_r=\delta C_r=0\).

Finally, proceeding in the same way with the vectors \(d_r'\), \(\delta_r\), we get, as the reader will see at once,
\[(\delta, d_r')=Dd_r, \quad (\delta, \delta_r)=0. \tag{136.}\]

\UnitStart{U58}{1}{1855–1858. Studies of Groups}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} III (Braunschweig: Vieweg, 1932), pp.~439–445}
\NFolio{U58}{439}\ChapTitle{From the Studies on Groups (1855–1858).}
\Head{\SecMark{U58-h2982}{Composition}\Sp{Composition}.}
If \(m\) is a positive number, the question is: how many different types of groups \(M\) of \(m\) objects are there?~---

If \(\theta\) is any object contained in \(M\), then the order \(n\) of \(\theta\) is in any case a divisor of \(m\).

Conversely, if \(n\) is any divisor of \(m\), the question is: how many objects \(\theta\) of order \(n\) are contained in \(M\)? --- \Sp{Theorem}: This number is in any case a multiple \(\psi(n)\varphi(n)\) of the number-theoretic function \(\varphi(n)\); (where \(\psi(n)\) may also be \(=0\), and in general does not denote a fully determined function of \(n\) (as \(\varphi(n)\) does), but depends essentially on the nature of the group \(M\)). \(\ldots\)

\Sp{Applicable to rotations}. \Sp{Quaternions}:

\(\ldots\) III) \(m=8\); \(1+\psi(2)+2\psi(4)+4\psi(8)=8\); since \(\psi(8)\) is again to be \(=0\), there remains \(\psi(2)+2\psi(4)=7\); hence, a priori, the following cases:
\[\begin{aligned}&\text{1. }\psi(4)=0;\quad \psi(2)=7\\&\text{2. }\psi(4)=1;\quad \psi(2)=5\\&\text{3. }\psi(4)=2;\quad \psi(2)=3\\&\text{4. }\psi(4)=3;\quad \psi(2)=1\end{aligned}\]

\(\ldots\) 4) \(\psi(4)=3\); \(\psi(2)=1\); let \(\theta\), \(\theta_1\) again be two primitive objects of the \(4\)th order from different systems.
\[M=1+\theta+\theta^2+\theta^3+\theta_1+\theta\theta_1+\theta^2\theta_1+\theta^3\theta_1\]
And so \(\theta\), \(\theta^3\), \(\theta_1\), \(\theta\theta_1\), \(\theta^2\theta_1\), \(\theta^3\theta_1\) are all of the fourth order, hence
\[\theta_1^2=\theta\theta_1\theta\theta_1=\theta^2\theta_1\theta^2\theta_1=\theta^3\theta_1\theta^3\theta_1=\theta^2.\]
\NFolio{U58}{440}Thus
\[\begin{gathered}\theta_1=\theta\theta_1\theta=\theta^2\theta_1\theta^2=\theta^3\theta_1\theta^3\\\theta_1\theta=\theta^3\theta_1\text{ and }\theta_1^2=\theta^2.\end{gathered}\]
The \Sp{table} then reads:
\[\begin{array}{ccccccccccccccc}1&+&\theta&+&\theta^2&+&\theta^3&+&\theta_1&+&\theta\theta_1&+&\theta^2\theta_1&+&\theta^3\theta_1\\\theta&+&\theta^2&+&\theta^3&+&1&+&\theta^3\theta_1&+&\theta_1&+&\theta\theta_1&+&\theta^2\theta_1\\\theta^2&+&\theta^3&+&1&+&\theta&+&\theta^2\theta_1&+&\theta^3\theta_1&+&\theta_1&+&\theta\theta_1\\\theta^3&+&1&+&\theta&+&\theta^2&+&\theta\theta_1&+&\theta^2\theta_1&+&\theta^3\theta_1&+&\theta_1\\\theta_1&+&\theta\theta_1&+&\theta^2\theta_1&+&\theta^3\theta_1&+&\theta^2&+&\theta^3&+&1&+&\theta\\\theta\theta_1&+&\theta^2\theta_1&+&\theta^3\theta_1&+&\theta_1&+&\theta&+&\theta^2&+&\theta^3&+&1\\\theta^2\theta_1&+&\theta^3\theta_1&+&\theta_1&+&\theta\theta_1&+&1&+&\theta&+&\theta^2&+&\theta^3\\\theta^3\theta_1&+&\theta_1&+&\theta\theta_1&+&\theta^2\theta_1&+&\theta^3&+&1&+&\theta&+&\theta^2.\end{array}\]

\Head{\SecMark{U58-h2989}{Equivalence of Groups}\Sp{Equivalence of Groups}.}
Let \(M\) be a group of \(m\) objects; to every object \(\theta\) contained in \(M\) let there correspond an object \(\theta_1\) in such a way that to every product \(\theta\varphi\psi\ldots\lambda\) of objects \(\theta\), \(\varphi\), \(\psi\), \(\ldots\), \(\lambda\) contained in \(M\) there corresponds the product \(\theta_1\varphi_1\psi_1\ldots\lambda_1\) of the corresponding objects \(\theta_1\), \(\varphi_1\), \(\psi_1\), \(\ldots\), \(\lambda_1\). Let the complex of the \(m_1\) \Sp{distinct} objects \(\theta_1\) be denoted by \(M_1\).

\Sp{Theorem} 1: The complex \(M_1\) is a group. --- \Sp{Proof}. If \(\theta_1\), \(\varphi_1\) are contained in \(M_1\), then there is in \(M\) (at least) one \(\theta\) to which \(\theta_1\) corresponds, and also (at least) one \(\varphi\) to which \(\varphi_1\) corresponds. To \(\theta\varphi\) there corresponds \(\theta_1\varphi_1\); consequently \(\theta_1\varphi_1\) is contained in \(M_1\).

\Sp{Theorem} 2: Let \(\theta\) be any object of the group \(M\) to which the object \(\theta_1\) of the group \(M_1\) corresponds. \Sp{All} \(n\) objects of the group \(M\) to which one and the same \(\theta_1\) corresponds can be put in the form \(\theta\varphi\) or \(\psi\theta\), where \(\varphi\) and \(\psi\) are always objects of the group \(M\). Now to \(\theta\varphi\) there corresponds \(\theta_1\varphi_1=\theta_1\), so \(\varphi_1=1\); likewise to each \(\psi\theta\) there corresponds an object \(\psi_1\theta_1=\theta_1\), so we also have \(\psi_1=1\). Thus to all \(n\) objects \(\varphi\), as well as to all \(n\) objects \(\psi\), there corresponds the object \(1\) of the group \(M_1\). Conversely, if \(\varphi\) is an object of \(M\) to which the object \(1\) corresponds, then \(\theta_1\) corresponds both to \(\theta\varphi\) and to \(\varphi\theta\). The complex of all the \(n\) objects \(\varphi\) contained in \(M\) to which the object \(1\) corresponds forms a group, and indeed a \Sp{proper divisor}\Qm{35}\Qt{35}{That is, a normal subgroup.} of \(M\); then \(m=m_1n\).

\NFolio{U58}{441}\Sp{Theorem} 3: Denote by \(N\) the group of all \(n\) objects contained in \(M\) to which the object \(1\) corresponds. Then we can put
\[M=N+N\theta'+N\theta''+\cdots+N\theta^{(m_1-1)}.\]
To all \(n\) objects contained in one complex \(N\theta=\theta N\) there corresponds one and the same object \(\theta_1\) of the group \(M_1\). As we know, the \(m_1\) complexes \(N\), \(N'\), \(N''\), \(\ldots\), \(N^{(m_1-1)}\) again admit a composition \(N^{(p)}N^{(q)}=N^{(r)}\). These \(m_1\) complexes therefore form a group of \(m_1\) objects, and to each complex \(N^{(p)}\) there obviously corresponds an object \(\theta_1^{(p)}\) of the group \(M_1\) in such a way that to every product \(N^{(p)}N^{(q)}\) there corresponds the object \(\theta_1^{(p)}\theta_1^{(q)}\) of the group \(M_1\). And to every object \(\theta_1\) of the group \(M_1\) there corresponds a complex \(N\theta=\theta N\), but only one.

\Sp{Definitions}: Of two groups such as \(M\) and \(M_1\) we will say: the type of \(M_1\) is contained in the type of \(M\), the type of \(M\) contains the type of \(M_1\). --- If, then, \(N\) is a proper divisor of \(M=N+N'+\cdots\), the type of the group of complexes \(N\), \(N'\), etc. is contained in the type of \(M\). --- If the types of two groups \(M\) and \(M_1\) contain each other, we will call these two groups equivalent or of the same type. --- Two equivalent groups always have the same order; to every divisor of the one there corresponds an equivalent divisor of the other. If two groups are equivalent to a third, they are equivalent to each other. --- If \(M\) and \(M_1\) are equivalent, then to each object \(\theta\) contained in \(M\) there corresponds, in the stated way, an object \(\theta_1\) contained in \(M_1\). We say that \(M\) is carried by the substitution \(S=\left(\begin{array}{llll}1,\penalty300 &\theta,\penalty300 &\theta',\penalty300 &\ldots\\1,\penalty300 &\theta_1,\penalty300 &\theta_1',\penalty300 &\ldots\end{array}\right)\) into \(M_1\). By how many different substitutions is \(M\) carried into \(M_1\)? Let \(T_1\) stand for all substitutions by which \(M_1\) is carried into itself, and let \(S\) be a fixed substitution by which \(M\) is carried into \(M_1\). Then \(M\) is carried into \(M_1\) by all substitutions \(ST_1\); likewise by \(TS\). Conversely, every substitution that carries \(M\) into \(M_1\) is included in both the form \(ST_1\) and the form \(TS\); for if we put such a substitution in the forms \(ST_1'\) and \(T'S\), which can always be done and (for a fixed \(S\)) in only one way, it follows that \(M_1\) is carried into \(M_1\) by \(T_1'\) and \(M\) into \(M\) by \(T'\). --- The question, then, is: by how many substitutions \(T\) is a group \(M\) carried into itself? \NFolio{U58}{442}The substitutions \(T\) act on the \(m\) objects of the group \(M\) (permutations), but all leave the object \(1\) unchanged. The complex of all substitutions \(T\) \Sp{forms a group}. The complex of all objects of the group \(M\) left unchanged by all the substitutions \(T\) forms a group. --- A \Sp{regular} group of order \(m\) is equivalent to itself in \(\varphi(m)\) ways.~---

\Sp{Theorem} ?: If \(M\) is a group of \(m\) objects and \(p\) a prime dividing \(m\), then \(M\) certainly contains an object of the \(p\)th order.~---

\Sp{Attempt at a proof}. Suppose the theorem were false. Then there must be a least order \(m\geqq 6\) for which it is false, so that it holds for all groups of order less than \(m\). Let \(M\) then be a group of order \(m\) containing no object of the \(p\)th order, although \(p\) is a prime dividing \(m\). We can put \(m=p^{\omega}.n\), where \(n\) is not divisible by \(p\); \(n\) can \Sp{not} be \(=1\), since the theorem plainly holds for \(m=p^{\omega}\).

The order \(k<m\) of any group \(K<M\) that is a divisor of \(M\) must be a divisor of \(n\); for this order \(k\) is in any case a divisor of \(m=p^{\omega}.n\), but if it were divisible by \(p\), then, since \(K\) cannot contain an object of the \(p\)th order either, the theorem would also be false for \(k<m\). The order of every object contained in \(M\) is a divisor of \(n\). If \(\delta\) is any divisor of \(n\) and \(\psi(\delta)\) is the number of regular groups of order \(\delta\), then
\[\sum\psi(\delta)\varphi(\delta)=p^{\omega}.n;\quad \sum\varphi(\delta)=n.\]
Now let \(K\) be any divisor of \(M\) (of an order \(1<k<m\); there are such divisors), and let \(H\) be the complex of all objects \(\varphi\) contained in \(M\) for which \(\varphi^{-1}K\varphi=K\). Then \(H\) is a group, a divisor of \(M\), and a proper multiple of \(K\). The order \(h\) of \(H\) is \Sp{either} \(=m\), if \(K\) is a \Sp{proper} divisor of \(M\), \Sp{or} a divisor of \(n\), if \(K\) is an \Sp{improper} divisor of \(M\). Let \(m=\mu h\), \(h=\nu k\).

If now 1) \(K<M\) is a proper divisor of \(M\), so that \(h=m\), \(\mu=1\), and \(\nu\) is divisible by \(p^{\omega}\); \(m=\nu k\); then \(M\) splits into \(\nu\) complexes
\[M=K+K_1+\cdots+K_{\nu-1},\]
\NFolio{U58}{443}which can be composed (\(K_{\alpha}K_{\beta}=K_{\gamma}\)) and thus form a group of order \(\nu\). Since \(\nu<m\), this group contains at least one complex of the \(p\)th order \(K_1=K\varphi=\varphi K\), so that \(K_1^p=K\). Thus \(\varphi^p\) must be the lowest power of \(\varphi\) contained in \(K\); then the order of \(\varphi\) is a multiple of \(p\); consequently \(M\) would contain objects of the \(p\)th order after all.

It follows that apart from \(1\) and itself, \(M\) can contain only \Sp{improper} divisors.

Thus for every divisor \(K\) of \(M\) (distinct from \(1\) and \(M\)) we have:
\[h\geqq k\text{ a divisor of }n;\ \mu\text{ divisible by }p^{\omega};\ \nu\geqq 1;\ \mu<m.\]
The number \(\mu\) of distinct groups conjugate to \(K\) is therefore always divisible by \(p^{\omega}\). If, then, \(\delta'>1\) is a divisor of \(n\), \(\psi(\delta')\) is also divisible by \(p^{\omega}\). So we would have
\[p^{\omega}.n=\sum\psi(\delta)\varphi(\delta)=1+\sum{}'\psi(\delta')\varphi(\delta')=1+p^{\omega}\times x,\]
which is \Sp{impossible}.

\Sp{The theorem is therefore proved}.

\Head{\SecMark{U58-h3002}{Theorems on Groups M Whose Orders m Are Powers pω of a Prime Number p}\Sp{Theorems on Groups} \(M\) \Sp{Whose Orders} \(m\) \Sp{Are} \Sp{Powers} \(p^{\omega}\) \Sp{of a Prime Number} \(p\).}
If \(\psi(p^{\alpha})=\psi_{\alpha}\) denotes the number of regular groups of order \(p^{\alpha}\) that are divisors of \(M\), then
\[\psi_0.\varphi(1)+\psi_1\varphi(p)+\cdots+\psi_{\alpha}\varphi(p^{\alpha})+\cdots+\psi_{\omega}\varphi(p^{\omega})=p^{\omega}\]
or, since \(\psi_0=1\) and \(\varphi(p^{\alpha})=(p-1)p^{\alpha-1}\),
\[\begin{aligned}\psi_1+p\psi_2+\cdots+p^{\alpha-1}\psi_{\alpha}+\cdots+p^{\omega-1}\psi_{\omega}&=\frac{p^{\omega}-1}{p-1}\\&=1+p+\cdots+p^{\omega-1}.\end{aligned}\]
If, further, \(\psi_{\alpha}=0\), then also \(\psi_{\alpha+1}=\psi_{\alpha+2}=\text{etc.}=0\). Obviously \(\psi_1\) can never be \(=0\), since \(\psi_1\equiv 1\ (\text{mod } p)\). If, further, \(\psi_{\omega}\) is nonzero, then \(\psi_1=\psi_2=\cdots=\psi_{\omega}=1\), so the group is regular, and conversely.

Suppose now that \(\overset{\alpha}{P}\) is a regular divisor of order \(p^{\alpha}\), and \(\overset{\alpha}{\mathfrak{P}}\) the complex of all objects \(\varphi\) contained in \(M\) for which \(\varphi^{-1}\overset{\alpha}{P}\varphi\) \NFolio{U58}{444}\(=\overset{\alpha}{P}\). Then \(\overset{\alpha}{\mathfrak{P}}\) is a group, a divisor of \(M\), and a multiple of \(\overset{\alpha}{P}\). The order of \(\overset{\alpha}{\mathfrak{P}}\) is therefore \(=p^{\alpha+\varepsilon}\), where \(\varepsilon\) can take the values \(0\), \(1\), \(2\), \(\ldots(\omega-\alpha)\); then the number of distinct groups conjugate to \(\overset{\alpha}{P}\) is \(=p^{\omega-\alpha-\varepsilon}\). We can therefore put
\[\begin{aligned}\psi_{\alpha}=(\alpha,0)+p(\alpha,1)+\cdots&+p^{\omega-\alpha-\varepsilon}(\alpha,\omega-\alpha-\varepsilon)+\cdots\\&+p^{\omega-\alpha}(\alpha,\omega-\alpha),\end{aligned}\]
where \((\alpha,\lambda)\) denotes the number of systems of conjugate regular groups of order \(p^{\alpha}\), each consisting of \(p^{\lambda}\) conjugate groups. We can therefore put
\[(1,0)+p\{(1,1)+(2,0)\}+p^2\{(1,2)+(2,1)+(3,0)\}+\text{etc.}=\frac{p^{\omega}-1}{p-1}.\]
Thus \((1,0)\equiv 1\ (\text{mod } p)\), and so \((1,0)\) cannot be zero. Hence there is always \Sp{at least one} (regular) group of order \(p\)
\[P=1+\theta+\theta^2+\cdots+\theta^{p-1}\]
that is a \Sp{proper} divisor of \(M\), so that \(\varphi^{-1}P\varphi=P\) if \(\varphi\) is contained in \(M\). For every such \(\varphi\) we can therefore put
\[\begin{gathered}\varphi^{-1}\theta\varphi=\theta^n,\quad \varphi^{-2}\theta\varphi^2=\varphi^{-1}\theta^n\varphi=(\varphi^{-1}\theta\varphi)^n=(\theta^n)^n=\theta^{n^2},\\\text{in general }\varphi^{-k}\theta\varphi^k=\theta^{n^k}.\end{gathered}\]
Now since \(\varphi^{p^{\omega}}=1\), it follows for \(k=p^{\omega}\) that \(\theta=\theta^{n^{p^{\omega}}}\), so \(n^{p^{\omega}}\equiv 1\ (\text{mod } p)\), and thus also \(n\equiv 1\ (\text{mod } p)\), and hence \(\varphi^{-1}\theta\varphi=\theta\); \Sp{so} \(\theta\) \Sp{is permutable with every object} \(\varphi\) \Sp{contained in} \(M\).

\Head{\SecMark{U58-h3005}{Reciprocity}\Sp{Reciprocity}.}
Let \(A=\overset{a}{\sum}\alpha\) and \(B=\overset{b}{\sum}\beta\) be divisors of \(S=\overset{s}{\sum}\sigma\),
\[s=am,\quad s=bn;\quad am=bn=s;\]
and let
\[C=\overset{c}{\sum}\gamma\text{ the greatest common divisor of }A\text{ and }B,\]
with
\[a=c\nu,\quad b=c\mu;\quad t=m\nu=n\mu;\quad \frac{\mu}{m}=\frac{\nu}{n}.\]
\NFolio{U58}{445}If \(\varphi\), \(\psi\) are any two objects contained in \(S\), then the complexes \(A\varphi\), \(B\psi\) either have no objects in common at all, or have such objects \(\alpha\varphi=\beta\psi=\theta\); then
\[\gamma\alpha\varphi=\gamma\beta\psi=\gamma\theta\]
is also contained both in \(A\varphi\) and in \(B\psi\), and conversely: if \(\sigma\theta\) is contained in \(A\varphi\) and in \(B\psi\), then \(\sigma\alpha\) is in \(A\), \(\sigma\beta\) in \(B\); consequently \(\sigma\) is contained in both \(A\) and \(B\), so \(\sigma=\gamma\).

Thus \(A\varphi\) and \(B\psi\) either have no object in common at all, or have \(c\) objects in common, \(C\theta\).

Let
\[A=C+C\alpha_1+\cdots+C\alpha_{\nu-1};\quad B=C+C\beta_1+\cdots+C\beta_{\mu-1}.\]
Then we have
\[\begin{array}{lccccl}C\alpha_{\nu'}&\text{the}&\text{simultaneously}&\text{in}&A\text{ and }B\alpha_{\nu'}&\text{complex contained,}\\C\beta_{\mu'}&\text{„}&\text{„}&\text{„}&A\beta_{\mu'}\text{ and }B&\text{complex contained,};\end{array}\]
hence
\[A,\ A\beta_1,\ \ldots,\ A\beta_{\mu-1}\quad \mu\leqq m\]
are distinct complexes, and likewise
\[B,\ B\alpha_1,\ \ldots,\ B\alpha_{\nu-1}\quad \nu\leqq n\]
are distinct complexes.
\begingroup\footnotesize\arraycolsep=1.4pt\[\begin{array}{c|c}\begin{array}{ccccccc}A&=&C&+&C\alpha_1&+\cdots+&C\alpha_{\nu-1}\\A\beta_1&=&C\beta_1&+&C\alpha_1\beta_1&+\cdots+&C\alpha_{\nu-1}\beta_1\\\hdotsfor{7}\\A\beta_{\mu-1}&=&C\beta_{\mu-1}&+&C\alpha_1\beta_{\mu-1}&+\cdots+&C\alpha_{\nu-1}\beta_{\mu-1}\end{array}&\begin{array}{ccccccc}B&=&C&+&C\beta_1&+\cdots+&C\beta_{\mu-1}\\B\alpha_1&=&C\alpha_1&+&C\beta_1\alpha_1&+\cdots+&C\beta_{\mu-1}\alpha_1\\\hdotsfor{7}\\B\alpha_{\nu-1}&=&C\alpha_{\nu-1}&+&C\beta_1\alpha_{\nu-1}&+\cdots+&C\beta_{\mu-1}\alpha_{\nu-1}\end{array}\end{array}\]\endgroup 

Let \(x\) belong to the group \(A\), \(y\) to the group \(B\), \(z\) to the group \(C\). To the complexes \(A\), \(A\beta_1\), \(\ldots\), \(A\beta_{\mu-1}\) there correspond the roots \(x\), \(x_1\), \(\ldots\), \(x_{\mu-1}\) of an equation rational and irreducible with respect to \(y\).

Let \(A\beta'\) be a complex different from the preceding ones, to which the root \(x'\) corresponds; let \(C'\) be the greatest common divisor of \(\beta'^{-1}A\beta'\) and \(B\).
\[B=C'+C'\beta_1'+\cdots+C'\beta_{\mu'-1}'\]

\UnitStart{N38}{1}{XXXVIII. Fields with One Class}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~373–375}
\NFolio{N31}{373}\ChapTitle{Characteristic Property of Fields \(\Omega\) with One Ideal Class.}
\Sp{The necessary and sufficient condition for a field} \(\Omega\) \Sp{of finite degree to have one ideal class is that, for any two integers} \(\alpha\), \(\beta\) \Sp{in} \(\Omega\), \Sp{the latter} \(\beta\) \Sp{being nonzero, two integers} \(\mu\), \(\nu\) \Sp{in} \(\Omega\) \Sp{can always be chosen, the former} \(\mu\) \Sp{being relatively prime to} \(\beta\), \Sp{and such that the norm} \(N(\alpha\mu+\beta\nu)\) \Sp{is, in absolute value,} \(<N(\beta)\).

\Sp{Proof}. I. \Sp{If} \(\Omega\) \Sp{has one ideal class}, and \(\mathfrak{o}\) is the principal order, that is, the system of all the integers in \(\Omega\), then
\[\mathfrak{o}\alpha+\mathfrak{o}\beta=\mathfrak{o}\delta \text{ (principal ideal)}.\]

If \(\alpha\) is divisible by \(\beta\), we can put \(\delta=\beta\), \(\alpha=\beta\gamma\), \(\mu=-1\), \(\nu=\gamma\), which meets the requirements, since \(\mu\) is relatively prime to \(\beta\) and \(N(\alpha\mu+\beta\nu)=0\) is, in absolute value, \(<N(\beta)\). But if \(\alpha\) is \Sp{not} divisible by \(\beta\), put
\[\alpha=\delta\alpha_1, \beta=\delta\beta_1, \text{ hence } \mathfrak{o}\alpha_1+\mathfrak{o}\beta_1=\mathfrak{o};\]
thus \(\alpha_1\), \(\beta_1\) are relatively prime, and there are integers \(\alpha_2\) satisfying the congruence
\[\alpha_1\alpha_2\equiv1\Mod{\beta_1}\]
(\Go{en-V94-s174}{§ 174}, p. 533, \Go{en-V94-s178}{§ 178}, XIII, p. 559 and p. 556).

Now let \(\pi\) be the product of all the \Sp{primes} of the field \(\Omega\) that divide \(\delta\) but do not divide \(\beta_1\) (possibly \(\pi=1\), if there is no such prime). Then \(\beta_1\), \(\pi\) are relatively prime, and consequently (\Go{en-V94-s180}{§ 180}, II, p. 568) there are numbers \(\mu\) in \(\mathfrak{o}\) satisfying the simultaneous congruences
\[\mu\equiv\alpha_2\Mod{\beta_1}, \mu\equiv1\Mod{\pi};\]
it follows that \(\mu\) is \Sp{relatively prime} to \(\pi\) and (like \(\alpha_2\)) to \(\beta_1\), \Sp{and hence also} to \(\beta\), since every prime dividing \(\beta=\delta\beta_1\) divides either \(\beta_1\) or \(\delta\), and in the latter case divides \(\pi\). It follows further from the former of these congruences that
\[\alpha_1\mu\equiv\alpha_1\alpha_2\equiv1\Mod{\beta_1};\]
\NFolio{N31}{374}so there is a number \(\nu\) in \(\mathfrak{o}\) satisfying the condition
\[\alpha_1\mu+\beta_1\nu=1, \quad \alpha\mu+\beta\nu=\delta.\]
This gives the \Sp{proof of} I, namely,
\[N(\alpha\mu+\beta\nu)=N(\delta)=\frac{N(\beta)}{N(\beta_1)} \text{ in absolute value } <N(\beta),\]
since \(\beta_1\) is \Sp{not a unit}, so that \(N(\beta_1)>1\) (\(\alpha\) is \Sp{not} divisible by \(\beta\)).

II. \Sp{Converse}: The field \(\Omega\) of finite degree, whose principal order is \(\mathfrak{o}\), certainly has one ideal class if, for any two numbers \(\alpha\), \(\beta\) in \(\mathfrak{o}\), the latter being nonzero, there are always two numbers \(\mu\), \(\nu\) in \(\mathfrak{o}\), the former relatively prime to \(\beta\), that satisfy the condition
\[N(\alpha\mu+\beta\nu) \text{ in absolute value } <N(\beta).\]

In the proof, if \(\alpha\), \(\beta\), \(\alpha'\), \(\beta'\) are numbers in \(\mathfrak{o}\), we shall use the sign
\[(\alpha, \beta)\sim(\alpha', \beta')\]
to indicate that the complex of all common divisors of \(\alpha\), \(\beta\) is \Sp{identical} with that of all common divisors of \(\alpha'\), \(\beta'\). Now if \(\alpha\), \(\beta\) are given, and \(\mu\), \(\nu\) are chosen to satisfy the two conditions, and we put
\[\gamma=\alpha\mu+\beta\nu,\]
then it follows that
\[(\alpha, \beta)\sim(\beta, \gamma);\]
for obviously every common divisor of \(\alpha\), \(\beta\) is also a divisor of \(\gamma\), and hence a common divisor of \(\beta\), \(\gamma\); and from \(\alpha\mu=\gamma-\beta\nu\) it follows that every common divisor of \(\beta\), \(\gamma\) is also a divisor of \(\alpha\mu\) and, since as a divisor of \(\beta\) it is relatively prime to \(\mu\), is also a divisor of \(\alpha\), and hence a common divisor of \(\alpha\), \(\beta\), as asserted. From every pair \(\alpha\), \(\beta\), with \(\beta\) nonzero, we can therefore form a number \(\gamma\) in \(\mathfrak{o}\) satisfying the conditions
\[(\alpha, \beta)\sim(\beta, \gamma) \text{ and } N(\gamma) \text{ in absolute value } <N(\beta).\]

The case \(\gamma=0\) obviously occurs only when every divisor of \(\beta\), and hence \(\beta\) itself, divides \(\alpha\) (and conversely, if \(\alpha\) is divisible by \(\beta\), we can choose \(\mu\), \(\nu\) as in I so that \(\gamma=0\)); in this case, then, \(\alpha\), \(\beta\) have a \Sp{greatest} common divisor \(\beta\). \NFolio{N31}{375}But if \(\gamma\) is nonzero, we can again form a number \(\delta\) in \(\mathfrak{o}\) satisfying the conditions
\[(\gamma, \delta)\sim(\beta, \gamma)\sim(\alpha, \beta) \text{ and } N(\delta)<N(\gamma)<N(\beta),\]
from which it obviously also follows that \((\gamma, \delta)\sim(\alpha, \beta)\). If \(\delta\) is nonzero and we continue in this way, we get a sequence of numbers \(\beta\), \(\gamma\), \(\delta\), \(\varepsilon\), \(\cdots\) in \(\mathfrak{o}\) whose norms keep decreasing in absolute value; zero must therefore appear in this sequence after a finite number of steps, and if \(\tau\) is its last nonzero number, we have:
\[(\alpha, \beta)\sim(\tau, 0).\]
From this, as above, it follows that any two numbers \(\alpha\), \(\beta\) in \(\mathfrak{o}\), the latter nonzero, have a \Sp{greatest} common divisor \(\tau\) in \(\mathfrak{o}\), which can also be expressed by
\[\mathfrak{o}\alpha+\mathfrak{o}\beta=\mathfrak{o}\tau;\]
thus (\Go{en-V94-s178}{§ 178}, XII, p. 559) every ideal of the field \(\Omega\) is a \Sp{principal ideal}, that is, \(\Omega\) \Sp{has one ideal class}, which was to be proved.

\UnitStart{N39}{1}{XXXIX. Quaternion Fields}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~376–382}
\NFolio{N31}{376}\ChapTitle{Construction of Quaternion Fields.}
Let \(H\) be the biquadratic field contained in the quaternion field \(\Omega\); we can then put
\[\Omega=H(\omega), \quad \omega^2=\mu,\]
where \(\mu\) denotes an integer in \(H\). Every number in \(\Omega\) is of the form \(x+y\omega\), with \(x\), \(y\) in \(H\); if the square \((x+y\omega)^2=(x^2+\mu y^2)+2xy\omega\) is to lie in \(H\), then \(xy=0\), so \(x=0\) if \(x+y\omega\) is \Sp{not} in \(H\) (and hence not \(y=0\)).

If we denote the elements of the quaternion group \(Q\) of the field \(\Omega\) by \(1\), \(\alpha\), \(\beta\), \(\gamma\), \(\varepsilon\), \(\varepsilon\alpha\), \(\varepsilon\beta\), \(\varepsilon\gamma\), where
\[\begin{gathered} \varepsilon^2=1, \\ \varepsilon=\alpha^2=\beta^2=\gamma^2=\alpha^{-2}=\beta^{-2}=\gamma^{-2}, \\ \beta\gamma=\alpha, \quad \gamma\alpha=\beta, \quad \alpha\beta=\gamma, \\ \gamma\beta=\alpha^{-1}=\varepsilon\alpha, \quad \alpha\gamma=\beta^{-1}=\varepsilon\beta, \quad \beta\alpha=\gamma^{-1}=\varepsilon\gamma, \end{gathered}\]
then \((\omega\alpha)^2=\mu\alpha\) lies in \(H\), and since \(\omega\alpha\) is in \(\Omega\), but not in \(H\), we can put
\[\omega\alpha=u\omega\]
and similarly
\[\begin{gathered} \omega\beta=v\omega, \\ \omega\gamma=w\omega,\end{gathered}\]
where \(u\), \(v\), \(w\) are numbers in \(H\). Next we have
\[\omega\varepsilon=-\omega, \quad \mu\varepsilon=\mu,\]
and hence
\[\begin{aligned} \omega\alpha^2 &= \omega\varepsilon &&= -\omega &&= \omega u(u\alpha), \\ \omega\beta\alpha &= \omega\varepsilon\gamma &&= -\omega w &&= \omega u(v\alpha), \\ \omega\gamma\alpha &= \omega\beta &&= \omega v &&= \omega u(w\alpha), \end{aligned}\]
\NFolio{N31}{377}and similarly we get
\[\begin{aligned} \omega w &= \omega v(u\beta), & -\omega v &= \omega w(u\gamma), \\ -\omega &= \omega v(v\beta), & \omega u &= \omega w(v\gamma), \\ -\omega u &= \omega v(w\beta), & -\omega &= \omega w(w\gamma), \end{aligned}\]
so that
\[\left\{\begin{aligned} u\alpha &= -u^{-1}, & u\beta &= wv^{-1}, & u\gamma &= -vw^{-1}, \\ v\alpha &= -wu^{-1}, & v\beta &= -v^{-1}, & v\gamma &= uw^{-1}, \\ w\alpha &= vu^{-1}, & w\beta &= -uv^{-1}, & w\gamma &= -w^{-1}; \end{aligned}\right. \tag{1}\]
\[\mu\alpha=\mu u^2, \quad \mu\beta=\mu v^2, \quad \mu\gamma=\mu w^2.\]

In particular, if \(H\) \Sp{has one ideal class}, we can take \(\mu\) to be an integer in \(H\) that is not divisible by the square of any prime in \(H\). Then \(\mu\alpha\), \(\mu\beta\), \(\mu\gamma\) are likewise not divisible by the square of any prime, and so \(u\), \(v\), \(w\) must be \Sp{units}. Thus if \(\pi\) is a prime in \(H\) dividing \(\mu\), then \(\pi\alpha\), \(\pi\beta\), \(\pi\gamma\) must also divide \(\mu\); if \(p\) denotes the \Sp{natural} prime divisible by \(\pi\), then, provided \(p\) is not divisible by the square of any prime in \(H\), so that \(p\) does not divide the fundamental number of \(H\), the number \(\mu\) must be divisible by the product \(p\) of all the distinct primes \(\pi\) dividing \(p\). Thus the number \(\mu\) is the product of a natural number \(m\), a unit, and possibly one or more distinct primes in \(H\) dividing the fundamental number; here \(m\) is a product of natural primes that are all distinct from one another and from the prime divisors of the fundamental number.

For example, let \(H\) be the field \(R(\sqrt{2}, \sqrt{3}, \sqrt{6})\) with one ideal class, where \(R\) denotes the field of the rational numbers; let \(\mu\) again be an integer in \(H\) not divisible by the square of any prime in \(H\). The fundamental number \((48^2)\) of \(H\) has prime factors \(2\) and \(3\). Here \(3\) is the square of the prime \(\sqrt{3}\) in \(H\), and \(2\), up to a unit factor, is the fourth power of the prime
\[1+\eta=1+\frac{1+\sqrt{3}}{\sqrt{2}}=\frac{1+\sqrt{2}+\sqrt{3}}{\sqrt{2}}\]
in \(H\). The fundamental units in \(H\) are, further,
\[\begin{gathered} a=1+\sqrt{2}, \quad \eta=\frac{1+\sqrt{3}}{\sqrt{2}}=\sqrt{b}=\sqrt{2+\sqrt{3}}, \\ \tau=\sqrt{2}+\sqrt{3}=\sqrt{c}=\sqrt{5+2\sqrt{6}}. \end{gathered}\]
\NFolio{N31}{378}So we can put
\[\mu=\pm ma^{e_1}\eta^{e_2}\tau^{e_3}(1+\eta)^{e_4}(\sqrt{3})^{e_5},\]
where \(m\) is a natural number not divisible by the square of any prime and relatively prime to \(6\), and each of the numbers \(e_1\), \(e_2\), \(e_3\), \(e_4\), \(e_5\) is either \(0\) or \(1\).

We can now put
\[\begin{aligned} (\sqrt{2}, \sqrt{3}, \sqrt{6}, \omega)\alpha &= (\sqrt{2}, -\sqrt{3}, -\sqrt{6}, u\omega), \\ (\sqrt{2}, \sqrt{3}, \sqrt{6}, \omega)\beta &= (-\sqrt{2}, \sqrt{3}, -\sqrt{6}, v\omega), \quad \omega\varepsilon=-\omega, \mu\varepsilon=\mu. \\ (\sqrt{2}, \sqrt{3}, \sqrt{6}, \omega)\gamma &= (-\sqrt{2}, -\sqrt{3}, \sqrt{6}, w\omega). \end{aligned}\]

Then
\[\begin{gathered} \begin{aligned} a\alpha &= a, & a\beta &= -a^{-1}, & a\gamma &= -a^{-1}, \\ \eta\alpha &= -\eta^{-1}, & \eta\beta &= -\eta, & \eta\gamma &= \eta^{-1}, \\ \tau\alpha &= -\tau^{-1}, & \tau\beta &= \tau^{-1}, & \tau\gamma &= -\tau, \end{aligned} \\ (1+\eta)\alpha=-\eta^{-1}(1-\eta), (1+\eta)\beta=1-\eta, (1+\eta)\gamma=\eta^{-1}(1+\eta), \end{gathered}\]
so, since it is easy to verify that
\[\frac{1-\eta}{1+\eta}=-\tau^{-1},\]
we have
\[\begin{gathered} (1+\eta)\alpha=(1+\eta)\eta^{-1}\tau^{-1}, \quad (1+\eta)\beta=-(1+\eta)\tau^{-1}, \\ (1+\eta)\gamma=(1+\eta)\eta^{-1}, \end{gathered}\]
and finally
\[(\sqrt{3})\alpha=-\sqrt{3}, \quad (\sqrt{3})\beta=\sqrt{3}, \quad (\sqrt{3})\gamma=-\sqrt{3}.\]
Thus
\[\begin{aligned} \mu\alpha &= \pm ma^{e_1}(-\eta^{-1})^{e_2}(-\tau^{-1})^{e_3}(1+\eta)^{e_4}\eta^{-e_4}\tau^{-e_4}(-\sqrt{3})^{e_5} \\ &= \pm ma^{e_1}(-1)^{e_2+e_3+e_5}\eta^{-e_2-e_4}\tau^{-e_3-e_4}(1+\eta)^{e_4}(\sqrt{3})^{e_5}, \\ \frac{\mu\alpha}{\mu} &= (-1)^{e_2+e_3+e_5}\eta^{-2e_2-e_4}\tau^{-2e_3-e_4}=u^2, \end{aligned}\]
and hence
\[\begin{gathered} e_4=0, \quad e_2+e_3+e_5\equiv0\Mod{2}, \quad u=(\pm)'\eta^{-e_2}\tau^{-e_3}, \\ \mu=\pm ma^{e_1}\eta^{e_2}\tau^{e_3}(\sqrt{3})^{e_5}. \end{gathered}\]
From this we get further
\[\begin{aligned} \mu\beta &= \pm m(-a^{-1})^{e_1}(-\eta)^{e_2}\tau^{-e_3}(\sqrt{3})^{e_5}, \\ \frac{\mu\beta}{\mu} &= (-1)^{e_1+e_2}a^{-2e_1}\tau^{-2e_3}=v^2, \end{aligned}\]
and hence
\[\begin{gathered} e_1+e_2\equiv0\Mod{2}, \quad e_1=e_2, \quad v=(\pm)''a^{-e_1}\tau^{-e_3}, \\ \mu=\pm ma^{e_1}\eta^{e_1}\tau^{e_3}(\sqrt{3})^{e_5},\end{gathered}\]
\NFolio{N31}{379}and, taking account of the above, also
\[\begin{gathered} u=(\pm)'\eta^{-e_1}\tau^{-e_3}, \\ e_1+e_3+e_5\equiv0\Mod{2}. \end{gathered}\]

Using (1), we get further
\[\begin{aligned} u\alpha &= (\pm)'(-\eta^{-1})^{-e_1}(-\tau^{-1})^{-e_3}=(\pm)'(-1)^{e_1+e_3}\eta^{e_1}\tau^{e_3} \\ &= -u^{-1}=-(\pm)'\eta^{e_1}\tau^{e_3}, \end{aligned}\]
and hence
\[(-1)^{e_1+e_3}=-1, \quad e_1+e_3\equiv1\Mod{2};\]
so
\[\begin{aligned} e_5 &= 1, \\ \mu &= \pm ma^{e_1}\eta^{e_1}\tau^{e_3}\sqrt{3},\end{aligned}\]
and either \(e_1=0\), \(e_3=1\) or \(e_1=1\), \(e_3=0\). In much the same way we get
\[\begin{aligned} v\beta &= (\pm)''(-a^{-1})^{-e_1}\tau^{e_3}=(\pm)''(-1)^{e_1}a^{e_1}\tau^{e_3} \\ &= -v^{-1}=-(\pm)''a^{e_1}\tau^{e_3}, \end{aligned}\]
and hence
\[(-1)^{e_1}=-1, \quad e_1=1, \quad e_3=0,\]
\[\mu=\pm ma\eta\sqrt{3}. \tag{2}\]

My first example (1886) was
\[\mu=(1+\sqrt{2})(\sqrt{2}+\sqrt{3})\sqrt{2}\sqrt{3}=a\tau\sqrt{2}\sqrt{3}.\]
This number does not have the form (2); the reason is that \(\mu\) was assumed above not to be divisible by the square of any prime. In fact, \(\mu\) differs from the number \(a\eta\sqrt{3}\), which does have the form (2), only by the factor
\[\frac{\tau\sqrt{2}}{\eta}=\frac{2(\sqrt{2}+\sqrt{3})}{1+\sqrt{3}},\]
which is the square of the number \(1-\frac{1-\sqrt{3}}{\sqrt{2}}\) in \(H\).

Conversely, if \(\mu\) has the form (2), where \(m\) is an arbitrary natural number not divisible by the square of any prime and relatively prime to \(6\), and if \(\omega^2=\mu\), then \(\omega\) generates a quaternion field over the field \(H\). We see this as follows:

\NFolio{N31}{380}Let \(\alpha\), \(\beta\), \(\gamma\) denote three permutations of the field \(\Omega=H(\omega)\) with the following properties with respect to the biquadratic field \(R(\sqrt{2}, \sqrt{3})\):
\[\left\{\begin{aligned} (\sqrt{2}, \sqrt{3}, \sqrt{6})\alpha &= (\sqrt{2}, -\sqrt{3}, -\sqrt{6}), \\ (\sqrt{2}, \sqrt{3}, \sqrt{6})\beta &= (-\sqrt{2}, \sqrt{3}, -\sqrt{6}), \\ (\sqrt{2}, \sqrt{3}, \sqrt{6})\gamma &= (-\sqrt{2}, -\sqrt{3}, \sqrt{6})\end{aligned}\right. \tag{3}\]
[there is one or there are two of each of these permutations \(\alpha\), \(\beta\), \(\gamma\), according as the still unknown degree of \(\Omega\) is \(4\) or \(8\), since exactly one or two permutations of \(\Omega\) belong as multiples to each permutation of the biquadratic field \(R(\sqrt{2}, \sqrt{3})\)]; let the identical permutation of \(\Omega\) be \(1\). Now
\[\begin{aligned} \omega^2\alpha &= \pm m(1+\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}}(-\sqrt{3})=\omega^2\left(\frac{1-\sqrt{3}}{\sqrt{2}}\right)^2, \\ \omega^2\beta &= \pm m(1-\sqrt{2})\frac{1+\sqrt{3}}{-\sqrt{2}}\sqrt{3}=\omega^2(1-\sqrt{2})^2, \\ \omega^2\gamma &= \pm m(1-\sqrt{2})\frac{1-\sqrt{3}}{-\sqrt{2}}(-\sqrt{3})=\omega^2(1-\sqrt{2})^2\left(\frac{1-\sqrt{3}}{\sqrt{2}}\right)^2, \end{aligned}\]
and hence
\[\left\{\begin{aligned} \omega\alpha &= \omega\frac{1-\sqrt{3}}{\sqrt{2}}.e_1, \\ \omega\beta &= \omega(1-\sqrt{2}).e_2, \\ \omega\gamma &= \omega(1-\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}}.e_3 \end{aligned}\right. \quad (e_1^2=e_2^2=e_3^2=1). \tag{4}\]
From this it follows further that
\[\left\{\begin{aligned} \omega\alpha^2 &= \omega\frac{1-\sqrt{3}}{\sqrt{2}}e_1\cdot\frac{1+\sqrt{3}}{\sqrt{2}}e_1=-\omega, \\ \omega\beta^2 &= \omega(1-\sqrt{2})e_2\cdot(1+\sqrt{2})e_2=-\omega, \\ \omega\gamma^2 &= \omega(1-\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}}e_3\cdot(1+\sqrt{2})\frac{1+\sqrt{3}}{-\sqrt{2}}e_3=-\omega, \end{aligned}\right. \tag{5}\]
and so
\[(\sqrt{2}, \sqrt{3}, \omega)\alpha^2=(\sqrt{2}, \sqrt{3}, \omega)\beta^2=(\sqrt{2}, \sqrt{3}, \omega)\gamma^2=(\sqrt{2}, \sqrt{3}, -\omega). \tag{6}\]
\NFolio{N31}{381}We can therefore put
\[\alpha^2=\beta^2=\gamma^2=\varepsilon. \tag{7}\]

From (5) or (6) we see that \(\omega\) is \Sp{not} in \(R(\sqrt{2}, \sqrt{3})\), since otherwise, by \((\sqrt{2}, \sqrt{3})\alpha^2=(\sqrt{2}, \sqrt{3})\), \(\omega\alpha^2\) would also have to equal \(\omega\); hence \(R(\sqrt{2}, \sqrt{3}, \omega)\) has degree \(8\), and since it is carried into itself by five distinct permutations \(1\), \(\alpha\), \(\beta\), \(\gamma\), \(\varepsilon\), the same must hold for its other three permutations; thus it is a \Sp{normal field}. From (5) and (4) it follows further that
\[\begin{aligned} \omega\alpha^3 &= -\omega\alpha=-\omega\frac{1-\sqrt{3}}{\sqrt{2}}e_1, \\ \omega\beta^3 &= -\omega\beta=-\omega(1-\sqrt{2})e_2, \\ \omega\gamma^3 &= -\omega\gamma=-\omega(1-\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}}e_3; \end{aligned}\]
if we compare this with (4) and bear in mind that \(\alpha^3\), \(\beta^3\), \(\gamma^3\) act on the field \(R(\sqrt{2}, \sqrt{3})\) in exactly the same way as \(\alpha\), \(\beta\), \(\gamma\) in (3), then we can obviously take \(e_1=e_2=e_3=-1\), giving
\[\begin{aligned} \omega\alpha &= -\omega\frac{1-\sqrt{3}}{\sqrt{2}}, & \omega\beta &= -\omega(1-\sqrt{2}), & \omega\gamma &= -\omega(1-\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}}, \\ \omega\alpha^3 &= \omega\frac{1-\sqrt{3}}{\sqrt{2}}, & \omega\beta^3 &= \omega(1-\sqrt{2}), & \omega\gamma^3 &= \omega(1-\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}}.\end{aligned}\]
By (7) we also have
\[\begin{gathered} \alpha^3=\varepsilon\alpha=\alpha\varepsilon=\alpha_1, \quad \beta^3=\varepsilon\beta=\beta\varepsilon=\beta_1, \quad \gamma^3=\varepsilon\gamma=\gamma\varepsilon=\gamma_1, \\ (\sqrt{2}, \sqrt{3}, \omega)\alpha_1=(\sqrt{2}, \sqrt{3}, \omega)\varepsilon\alpha=(\sqrt{2}, \sqrt{3}, -\omega)\alpha=(\sqrt{2}, -\sqrt{3}, -\omega\alpha), \\ (\sqrt{2}, \sqrt{3}, \omega)\beta_1=(\sqrt{2}, \sqrt{3}, \omega)\varepsilon\beta=(\sqrt{2}, \sqrt{3}, -\omega)\beta=(-\sqrt{2}, \sqrt{3}, -\omega\beta), \\ (\sqrt{2}, \sqrt{3}, \omega)\gamma_1=(\sqrt{2}, \sqrt{3}, \omega)\varepsilon\gamma=(\sqrt{2}, \sqrt{3}, -\omega)\gamma=(-\sqrt{2}, -\sqrt{3}, -\omega\gamma), \end{gathered}\]
and since
\[(\sqrt{2}, \sqrt{3}, \omega)\varepsilon^2=(\sqrt{2}, \sqrt{3}, -\omega)\varepsilon=(\sqrt{2}, \sqrt{3}, \omega),\]
we have
\[\begin{gathered} \varepsilon^2=1=\alpha^4=\beta^4=\gamma^4=\alpha_1^4=\beta_1^4=\gamma_1^4; \\ \alpha_1^2=\beta_1^2=\gamma_1^2=\varepsilon; \\ \alpha_1^3=\alpha, \beta_1^3=\beta, \gamma_1^3=\gamma. \end{gathered}\]
\NFolio{N31}{382}Further,
\[\begin{gathered} \omega\beta\gamma=[-\omega(1-\sqrt{2})]\gamma=\omega(1-\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}}\cdot(1+\sqrt{2}) \\ =-\omega\frac{1-\sqrt{3}}{\sqrt{2}}=\omega\alpha, (\sqrt{2}, \sqrt{3})\beta\gamma=(-\sqrt{2}, \sqrt{3})\gamma=(\sqrt{2}, -\sqrt{3}) \\ =(\sqrt{2}, \sqrt{3})\alpha; \\ \omega\gamma\alpha=\left[-\omega(1-\sqrt{2})\frac{1-\sqrt{3}}{\sqrt{2}}\right]\alpha=\omega\frac{1-\sqrt{3}}{\sqrt{2}}\cdot(1-\sqrt{2})\frac{1+\sqrt{3}}{\sqrt{2}} \\ =-\omega(1-\sqrt{2})=\omega\beta, (\sqrt{2}, \sqrt{3})\gamma\alpha=(-\sqrt{2}, -\sqrt{3})\alpha \\ =(-\sqrt{2}, \sqrt{3})=(\sqrt{2}, \sqrt{3})\beta; \\ \omega\alpha\beta=\left(-\omega\frac{1-\sqrt{3}}{\sqrt{2}}\right)\beta=\omega(1-\sqrt{2})\cdot\frac{1-\sqrt{3}}{-\sqrt{2}}=\omega\gamma, \\ (\sqrt{2}, \sqrt{3})\alpha\beta=(\sqrt{2}, -\sqrt{3})\beta=(-\sqrt{2}, -\sqrt{3})=(\sqrt{2}, \sqrt{3})\gamma. \end{gathered}\]
This gives the first three of the following six equations:
\[\begin{gathered} \beta\gamma=\alpha, \quad \gamma\alpha=\beta, \quad \alpha\beta=\gamma, \\ \gamma\beta=\alpha_1, \quad \alpha\gamma=\beta_1, \quad \beta\alpha=\gamma_1, \end{gathered}\]
from which the rest and the table of composition follow.

\UnitStart{N40}{1}{XL. Ideals in Cyclotomic Fields}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~385–387}
\NFolio{N31}{385}\ChapTitle{On the Theory of Ideals (Göttingen 1894). Application to the Cyclotomic Fields.}
\Sp{Lemma} 1. If \(m\) is a natural number and \(\alpha\) a primitive root of the equation
\[\alpha^m=1,\]
then
\[\alpha-1=0\]
if \(m=1\),
\[(\alpha-1)^{\varphi(m)}=\varepsilon p\]
if \(m\) is divisible by one and only one prime \(p\), with \(\varepsilon\) denoting a unit; \(\alpha-1=\varepsilon\) if \(m\) is divisible by at least two distinct primes.

\Sp{Proof}. The first case is evident. If \(\alpha'=\alpha^r\) runs through all \(\varphi(m)\) primitive \(m\)th roots of unity in the second case, and we take \(rr'\equiv1\Mod{m}\), then
\[\frac{\alpha'-1}{\alpha-1}=\frac{\alpha^r-1}{\alpha-1} \text{ and } \frac{\alpha-1}{\alpha'-1}=\frac{\alpha'^{r'}-1}{\alpha'-1}\]
are integral, hence units, and since
\[\prod(x-\alpha')=\frac{x^m-1}{x^{\frac{m}{p}}-1}, \text{ hence } \prod(1-\alpha')=p,\]
the second result follows. Finally, if \(m=pqn\) is divisible by two distinct primes \(p\), \(q\), then \(\alpha-1\) is a common divisor of \(\alpha^{qn}-1\) and \(\alpha^{pn}-1\), hence (by the second case) a common divisor of \(p\) and \(q\), and therefore a unit, which was to be proved.

\Sp{Lemma} 2. Let \(\mathfrak{p}\) be a prime ideal of a field \(\Omega\) of finite degree, and \(p\) the natural prime divisible by \(\mathfrak{p}\), with \(N(\mathfrak{p})=p^f\), where \(f\) is the degree of \(\mathfrak{p}\). Now if \(\alpha\) is a primitive \(m\)th root of unity contained in \(\Omega\), and we put \(m=m'p'\), where \(p'\) is the highest power of \(p\) dividing \(m\), then \(\alpha\) \Sp{belongs} to the exponent \(m'\Mod{\mathfrak{p}}\).

\NFolio{N31}{386}\Sp{Proof}. If \(\omega\) is relatively prime to \(\mathfrak{p}\) in \(\Omega\), then
\[\omega^{N(\mathfrak{p})-1}\equiv1\Mod{\mathfrak{p}},\]
and the exponent to which \(\omega\) belongs \(\Mod{\mathfrak{p}}\) is the \Sp{least} natural number \(e\) satisfying the condition \(\omega^e\equiv1\Mod{\mathfrak{p}}\); then \(e\) is a divisor of \(N(\mathfrak{p})-1\), so it is certainly not divisible by \(p\). Applying this to the case \(\omega=\alpha\), we see from \(\alpha^m=\alpha^{m'p'}=1\equiv1\Mod{\mathfrak{p}}\) that \(e\) is a divisor of \(m'p'\), and hence also of \(m'\). If we now put \(m'=ee'\), then \(\alpha^e\) is a primitive \((e'p')\)th root of unity, and since \(\alpha^e-1\equiv0\Mod{\mathfrak{p}}\), so that it is not a unit, there are only two possibilities (by Lemma 1): \Sp{Either} \(e'p'=1\), and hence \(e'=1\), \(e=m'=m\). \Sp{Or} \(e'p'\) is divisible by one and only one prime \(q\); then \(\alpha^e-1\) is (by Lemma 1) a divisor of \(q\), and since \(\alpha^e-1\), and hence also \(q\), is divisible by \(\mathfrak{p}\), we must have \(q=p\); thus \(e'p'\) is a power of \(p\), and since \(e'\) as a divisor of \(m'\) is not divisible by \(p\), in this case too we must have \(e'=1\), \(e=m'\). Thus in both cases \(e=m'\), which was to be proved.

\Sp{Addition}. Since \(e\) is a divisor of \(N(\mathfrak{p})-1=p^f-1\), it follows that \(p^f\equiv1\Mod{m'}\).

\Sp{Lemma} 3. Let \(\alpha\) again be a primitive \(m\)th root of unity, and \(\Omega=R(\alpha)=K_m\) the field generated by \(\alpha\). We assume only the following to be known. The \(\varphi(m)\) primitive \(m\)th roots of unity \(\alpha'=\alpha^r\), where \(r\) runs through all numbers relatively prime to \(m\) and incongruent modulo \(m\), are all the roots of an equation of degree \(\varphi(m)\) with rational coefficients (its irreducibility is to be proved, not assumed). At any rate it follows that all \(n\) numbers conjugate to \(\alpha\) are to be found among these numbers \(\alpha'\); each of the \(n\) corresponding permutations \(\varphi'\) carries \(\alpha\) into one of these \(n\) numbers \(\alpha\varphi'=\alpha'=\alpha^{r'}\), and since \(\Omega'=\Omega\varphi'=R(\alpha')=R(\alpha^{r'})\) is obviously a divisor of \(\Omega\) and hence (!) also \(=\Omega\), it follows that \(\Omega\) is a \Sp{normal field}. If \(\varphi'\), \(\varphi''\) are two such permutations of \(\Omega\), with \(\alpha\varphi'=\alpha^{r'}\), \(\alpha\varphi''=\alpha^{r''}\), then \((\alpha\varphi')\varphi''=(\alpha^{r'})\varphi''=(\alpha\varphi'')^{r'}=(\alpha^{r''})^{r'}=\alpha^{r'r''}\), and likewise \((\alpha\varphi'')\varphi'=\alpha^{r'r''}\), so that \(\varphi'\varphi''=\varphi''\varphi'\), that is, \(\Omega\) is an Abelian field, and the group \(\Phi\) of all \(n\) permutations \(\varphi\) is an Abelian group. We can denote a permutation \(\varphi\) carrying \(\alpha\) into \(\alpha\varphi=\alpha^r\) simply as the permutation \(r\), where \(r\) is an arbitrary representative of the whole \Sp{number class} \(r\Mod{m}\), and the composition \NFolio{N31}{387}of the permutations \(\varphi\) in the group \(\Phi\) corresponds to the \Sp{multiplication} of these number classes; the identical permutation corresponds to the number class \(1\Mod{m}\). This group \(\Phi\) is then a divisor of the group consisting of all \(\varphi(m)\) classes, so \Sp{its order} \(n\) \Sp{is a divisor of} \(\varphi(m)\).

\Sp{Theorem}: We have \(n=\varphi(m)\); that is, the equation whose roots are the \(\varphi(m)\) primitive \(m\)th roots of unity is irreducible; \(\Phi\) is the group of all \(\varphi(m)\) number classes \(r\Mod{m}\) whose elements \(r\) are relatively prime to \(m\).

\Sp{Proof}. If \(p\) is a natural prime that does \Sp{not} divide \(m\), and \(\mathfrak{p}\) is any prime ideal of the field \(\Omega\) dividing \(p\), then there is at least one permutation \(\psi_0\) in the group \(\Phi\) such that every integer \(\omega\) in \(\Omega\) satisfies the congruence
\[\omega^p\equiv\omega\psi_0\Mod{\mathfrak{p}}.\]
Applying this to \(\omega=\alpha\) and putting
\[\alpha\psi_0=\alpha^{p_0},\]
where \(p_0\) is a number relatively prime to \(m\) that completely determines \(\psi_0\), we get
\[\alpha^p\equiv\alpha^{p_0}\Mod{\mathfrak{p}}.\]
If we apply Lemma 2 above to this, we must put \(p'=1\), \(m'=m\), so that \(\alpha\Mod{\mathfrak{p}}\) belongs to the exponent \(m\); hence \(p_0\equiv p\Mod{m}\), and consequently \(\alpha\psi_0=\alpha^{p_0}=\alpha^p\). So \(\alpha^p\) is conjugate to \(\alpha\). Now if \(r\) is an arbitrary number relatively prime to \(m\), we can always put \(r\equiv p_1p_2p_3\cdots\Mod{m}\), where \(p_1\), \(p_2\), \(p_3\cdots\) denote natural primes; now, as we have just shown, there are always permutations \(\varphi_1\), \(\varphi_2\), \(\varphi_3\), \(\cdots\) in the group \(\Phi\) for which \(\alpha\varphi_1=\alpha^{p_1}\), \(\alpha\varphi_2=\alpha^{p_2}\), \(\alpha\varphi_3=\alpha^{p_3}\cdots\), so that we also have \(\alpha\varphi_1\varphi_2\varphi_3\cdots=\alpha^{p_1p_2p_3\cdots}=\alpha^r\); therefore every power \(\alpha^r\), that is, every primitive \(m\)th root of unity \(\alpha'\), is conjugate to \(\alpha\), which was to be proved. (Similarity to my proof in Crelle's Journal, vol. 54.)

\UnitStart{N41}{1}{XLI. Group Characters of Number Classes}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~389–400}
\NFolio{N31}{389}\ChapTitle{Group Characters of Number Classes in Fields of Finite Degree.}
If \(\mathfrak{o}\) is the system of all integers \(\omega\) of the field \(\Omega\) of finite degree, and \(\mathfrak{m}\) is an ideal in \(\mathfrak{o}\), then the numbers \(\mu\) in \(\mathfrak{o}\) that are relatively prime to \(\mathfrak{m}\) make up \(\varphi(\mathfrak{m})\) classes \(\mathfrak{m}+\mu\), which form an Abelian group: if every number of such a class \(\mathfrak{m}+\mu_1\) is multiplied by every number of such a class \(\mathfrak{m}+\mu_2\), then all these products again belong to a single such class \(\mathfrak{m}+\mu_1\mu_2\) (which we could write as \(\mathfrak{m}+\mu_1\mu_2=(\mathfrak{m}+\mu_1)(\mathfrak{m}+\mu_2)\)). First some \Sp{lemmas}\Fn{Better \Sp{right from the start}: If \(\mathfrak{m}\), \(\mathfrak{n}\) are ideals and \(\omega\) is a number in \(\mathfrak{o}\), let \((\mathfrak{m}; \mathfrak{n}+\omega)\) denote the system of all the numbers in the class \(\mathfrak{n}+\omega\) that are relatively prime to \(\mathfrak{m}\). --- Condition for existence: \(\mathfrak{m}+\mathfrak{n}+\mathfrak{o}\omega=\mathfrak{o}\), that is, \(\omega\) is relatively prime to \(\mathfrak{m}+\mathfrak{n}\).}.

\Sp{Theorem} 1. If \(\nu\) is relatively prime to the ideal \(\mathfrak{n}\), there are numbers \(\mu\) that are relatively prime to the ideal \(\mathfrak{m}\) and at the same time satisfy the congruence
\[\mu\equiv\nu\Mod{\mathfrak{n}},\tag{1}\]
that is, lie in the class \(\mathfrak{n}+\nu\); the system of all these numbers \(\mu\) consists of \(\varphi(\mathfrak{p})\) classes \(\mathfrak{n}\mathfrak{p}+\mu\), where \(\mathfrak{p}\) denotes the product of all the distinct prime ideals dividing \(\mathfrak{m}\) but not \(\mathfrak{n}\) (if there is no such prime ideal at all, put \(\mathfrak{p}=\mathfrak{o}\)).

\Sp{Proof}. All the numbers \(\pi\) relatively prime to \(\mathfrak{p}\) make up \(\varphi(\mathfrak{p})\) classes \(\mathfrak{p}+\pi\). For a number \(\mu\) satisfying congruence (1) to be relatively prime to \(\mathfrak{m}\), it is \Sp{necessary} that it also belong to one of these classes \(\mathfrak{p}+\pi\), and thus that it satisfy one of the \(\varphi(\mathfrak{p})\) corresponding congruences
\[\mu\equiv\pi\Mod{\mathfrak{p}};\tag{2}\]
and this is also \Sp{sufficient}, since by (1) \(\mu\) is not divisible by any prime ideal dividing both \(\mathfrak{m}\) and \(\mathfrak{n}\). Since, \NFolio{N31}{390}further, \(\mathfrak{n}\), \(\mathfrak{p}\) are relatively prime ideals, congruence (1) together with each of the \(\varphi(\mathfrak{p})\) congruences (2) gives one number class \(\mathfrak{n}\mathfrak{p}+\mu\), and these \(\varphi(\mathfrak{p})\) classes are distinct from one another, which was to be proved.

\Sp{Addition} 1. If \(\mathfrak{m}'\) denotes the least common multiple of the ideals \(\mathfrak{m}\), \(\mathfrak{n}\), then \(\mathfrak{m}'\) is also divisible by \(\mathfrak{n}\mathfrak{p}\), and so it is also the least common multiple of \(\mathfrak{m}\), \(\mathfrak{n}\mathfrak{p}\); each class \(\mathfrak{n}\mathfrak{p}+\mu\) consists of \((\mathfrak{n}\mathfrak{p}, \mathfrak{m}')\) classes \(\mathfrak{m}'+\mu\), and consequently
\[(\mathfrak{n}\mathfrak{p}, \mathfrak{m}')\varphi(\mathfrak{p})=\frac{N(\mathfrak{m}')\varphi(\mathfrak{p})}{N(\mathfrak{n}\mathfrak{p})}=\frac{N(\mathfrak{m}')}{N(\mathfrak{n})}\cdot\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})}\tag{3}\]
is the number of all the distinct classes \(\mathfrak{m}'+\mu\) that make up the system of numbers \(\mu\).

\Sp{Addition} 2. If \(\mathfrak{n}\) is a \Sp{divisor} of \(\mathfrak{m}\), so that \(\mathfrak{m}'=\mathfrak{m}\), and if \(\mathfrak{q}\) denotes the product of all the distinct prime ideals dividing \(\mathfrak{n}\), so that \(\mathfrak{p}\mathfrak{q}\) is the product of all the distinct prime ideals dividing \(\mathfrak{m}\), then
\[\begin{aligned} \varphi(\mathfrak{m}) &= N(\mathfrak{m})\frac{\varphi(\mathfrak{p}\mathfrak{q})}{N(\mathfrak{p}\mathfrak{q})}=N(\mathfrak{m})\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})}\cdot\frac{\varphi(\mathfrak{q})}{N(\mathfrak{q})}, \\ \varphi(\mathfrak{n}) &= N(\mathfrak{n})\frac{\varphi(\mathfrak{q})}{N(\mathfrak{q})}, \end{aligned}\]
and consequently
\[\frac{N(\mathfrak{m})}{N(\mathfrak{n})}\cdot\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})}=\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{n})}\tag{4}\]
is the number of all the classes \(\mathfrak{m}+\mu\) that make up the system of numbers \(\mu\). [If we let \(\nu\) in (1) run through the \(\varphi(\mathfrak{n})\) distinct number classes \(\mathfrak{n}+\nu\) consisting of numbers relatively prime to \(\mathfrak{n}\), we get all \(\varphi(\mathfrak{m})=\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{n})}\varphi(\mathfrak{n})\) number classes \(\mathfrak{m}+\mu\) consisting of numbers relatively prime to \(\mathfrak{m}\).]

\Sp{Definition} 1. If the ideal \(\mathfrak{n}\) is a divisor of the ideal \(\mathfrak{m}\), then let \(\binom{\mathfrak{m}}{\mathfrak{n}}\) denote the system of all the numbers \(\nu\) satisfying the congruence
\[\nu\equiv1\Mod{\mathfrak{n}}\tag{5}\]
and at the same time relatively prime to \(\mathfrak{m}\); it consists of \(\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{n})}\) classes \(\mathfrak{m}+\nu\), which we may denote by
\[\mathfrak{m}+\nu_1, \mathfrak{m}+\nu_2\ldots\mathfrak{m}+\nu_n,\tag{6}\]
\NFolio{N31}{391}if for brevity we put
\[\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{n})}=n.\tag{7}\]
--- The system \(\binom{\mathfrak{m}}{\mathfrak{o}}\) consists of \Sp{all} numbers \(\mu\) relatively prime to \(\mathfrak{m}\), in \(\varphi(\mathfrak{m})\) classes \(\mathfrak{m}+\mu\); the system \(\binom{\mathfrak{m}}{\mathfrak{m}}\) consists of the single class \(\mathfrak{m}+1\).

\Sp{Theorem} 2. The \(n\) classes \(\mathfrak{m}+\nu\) of the system \(\binom{\mathfrak{m}}{\mathfrak{n}}\) form an Abelian group; if \(\mu\), \(\mu'\) are two numbers congruent modulo \(\mathfrak{n}\) and relatively prime to \(\mathfrak{m}\), that is, numbers in \(\binom{\mathfrak{m}}{\mathfrak{o}}\), then
\[\mu'\equiv\mu\nu\Mod{\mathfrak{m}},\tag{8}\]
and conversely.

\Sp{Proof}. For if \(\nu\), \(\nu'\) are numbers in \(\binom{\mathfrak{m}}{\mathfrak{n}}\), so that \(\nu\equiv\nu'\equiv1\Mod{\mathfrak{n}}\), then also \(\nu\nu'\equiv1\Mod{\mathfrak{n}}\), and since \(\nu\), \(\nu'\) are relatively prime to \(\mathfrak{m}\), that is, lie in \(\binom{\mathfrak{m}}{\mathfrak{o}}\), it follows that \(\nu\nu'\) also lies in \(\binom{\mathfrak{m}}{\mathfrak{o}}\), and hence in \(\binom{\mathfrak{m}}{\mathfrak{n}}\). Further, if \(\mu\), \(\mu'\) are numbers in \(\binom{\mathfrak{m}}{\mathfrak{o}}\), then there is always one and only one class \(\mathfrak{m}+\nu\) in \(\binom{\mathfrak{m}}{\mathfrak{o}}\) satisfying congruence (8), and consequently also the congruence \(\mu'\equiv\mu\nu\Mod{\mathfrak{n}}\); now if \(\mu'\equiv\mu\Mod{\mathfrak{n}}\), then, since \(\mu'\), \(\mu\) also lie in \(\binom{\mathfrak{n}}{\mathfrak{o}}\), it follows that \(1\equiv\nu\Mod{\mathfrak{n}}\), that is, \(\nu\) lies in \(\binom{\mathfrak{m}}{\mathfrak{n}}\). Conversely, if three numbers \(\nu\), \(\mu\), \(\mu'\) in \(\binom{\mathfrak{m}}{\mathfrak{o}}\) satisfy congruence (8), and \(\nu\) lies in \(\binom{\mathfrak{m}}{\mathfrak{n}}\) and thus satisfies congruence (5), it follows that \(\mu'\equiv\mu\Mod{\mathfrak{n}}\). Which was to be proved.

\Sp{Theorem} 3. If \(\mathfrak{a}\), \(\mathfrak{b}\) are factors of the ideal \(\mathfrak{m}\), then the group
\[\left.\begin{aligned} & \binom{\mathfrak{m}}{\mathfrak{a}-\mathfrak{b}} \text{ is the greatest common divisor } \\ & \binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}} \text{ is the least common multiple } \end{aligned}\right\} \text{ of the groups } \binom{\mathfrak{m}}{\mathfrak{a}}, \binom{\mathfrak{m}}{\mathfrak{b}}.\]

\NFolio{N31}{392}\Sp{Proof}. The former is easy; for if \(\mathfrak{m}+\mu\) is a class common to both groups \(\binom{\mathfrak{m}}{\mathfrak{a}}\), \(\binom{\mathfrak{m}}{\mathfrak{b}}\), then \(\mu\equiv1\Mod{\mathfrak{a}}\) and \(\mu\equiv1\Mod{\mathfrak{b}}\), and hence also \(\mu\equiv1\Mod{\mathfrak{a}-\mathfrak{b}}\), that is, the class \(\mathfrak{m}+\mu\) lies in \(\binom{\mathfrak{m}}{\mathfrak{a}-\mathfrak{b}}\); and conversely, if the latter holds, then \(\mu\equiv1\Mod{\mathfrak{a}-\mathfrak{b}}\), and hence also \(\mu\equiv1\Mod{\mathfrak{a}}\) and \(\mu\equiv1\Mod{\mathfrak{b}}\), that is, the class \(\mathfrak{m}+\mu\) is common to both groups \(\binom{\mathfrak{m}}{\mathfrak{a}}\), \(\binom{\mathfrak{m}}{\mathfrak{b}}\), which was to be proved. --- The latter goes a little deeper. If \(M\) is the least common multiple of \(\binom{\mathfrak{m}}{\mathfrak{a}}\), \(\binom{\mathfrak{m}}{\mathfrak{b}}\), then all the classes \(\mathfrak{m}+\alpha\) of \(\binom{\mathfrak{m}}{\mathfrak{a}}\) and all the classes \(\mathfrak{m}+\beta\) of \(\binom{\mathfrak{m}}{\mathfrak{b}}\), and hence also all the classes \(\mathfrak{m}+\alpha\beta\), lie in \(M\), and the system of these classes \(\mathfrak{m}+\alpha\beta\), which forms a group \((\alpha_1\beta_1\cdot\alpha_2\beta_2\equiv(\alpha_1\alpha_2)(\beta_1\beta_2))\), is identical with \(M\). Now since \(\alpha\equiv1\Mod{\mathfrak{a}}\) and \(\beta\equiv1\Mod{\mathfrak{b}}\), we also have \(\alpha\equiv\beta\equiv\alpha\beta\equiv1\Mod{\mathfrak{a}+\mathfrak{b}}\), and consequently all the classes \(\mathfrak{m}+\alpha\beta\) of \(M\) lie in \(\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\). Conversely, if \(\mathfrak{m}+\mu\) is a class in \(\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\), so that \(\mu\equiv1\Mod{\mathfrak{a}+\mathfrak{b}}\) and is relatively prime to \(\mathfrak{m}\), we can first find a number \(\alpha_0\) satisfying the congruences \(\alpha_0\equiv1\Mod{\mathfrak{a}}\), \(\alpha_0\equiv\mu\Mod{\mathfrak{b}}\) simultaneously [D. \Go{en-V94-s171}{§ 171}, III: all these numbers \(\alpha_0\) form one class \((\mathfrak{a}-\mathfrak{b})+\alpha_0\)], and \(\alpha_0\) will be relatively prime to \(\mathfrak{a}\) and \(\mathfrak{b}\), and hence also to \(\mathfrak{a}-\mathfrak{b}\); by Theorem 1, therefore, there are also numbers \(\alpha\) that are relatively prime to \(\mathfrak{m}\) and satisfy the congruence \(\alpha\equiv\alpha_0\Mod{\mathfrak{a}-\mathfrak{b}}\), and hence also the congruences \(\alpha\equiv1\Mod{\mathfrak{a}}\), \(\alpha\equiv\mu\Mod{\mathfrak{b}}\) (by Addition 2 there are \(\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{a}-\mathfrak{b})}\) distinct such classes \(\mathfrak{m}+\alpha\)). Since \(\alpha\) is relatively prime to \(\mathfrak{m}\) (\(\alpha\) lies in \(\binom{\mathfrak{m}}{\mathfrak{a}}\)), we can choose \(\beta\) so that \(\alpha\beta\equiv\mu\Mod{\mathfrak{m}}\); since \(\mu\) is relatively prime to \(\mathfrak{m}\), the same holds for \(\beta\); further, since \(\alpha\equiv\mu\Mod{\mathfrak{b}}\), we have \(\mu\beta\equiv\mu\Mod{\mathfrak{b}}\), and since \(\mu\) is relatively prime to \(\mathfrak{m}\), and hence also to \(\mathfrak{b}\), it follows that \(\beta\equiv1\Mod{\mathfrak{b}}\), that is, \(\beta\) lies in \(\binom{\mathfrak{m}}{\mathfrak{b}}\). Thus every class \NFolio{N31}{393}\(\mathfrak{m}+\mu\) lying in \(\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\) is of the form \(\mathfrak{m}+\alpha\beta\), where \(\mathfrak{m}+\alpha\) lies in \(\binom{\mathfrak{m}}{\mathfrak{a}}\) and \(\mathfrak{m}+\beta\) in \(\binom{\mathfrak{m}}{\mathfrak{b}}\), that is, every class \(\mathfrak{m}+\mu\) of \(\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\) lies in \(M\). So \(M=\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\), which was to be proved.

\Sp{Remark}. The second part of the second theorem\Qm{36}\Qt{36}{That is, of the second statement of Theorem 3, on the least common multiple.} can also be proved as follows. By a general theorem on Abelian groups \(A\), \(B\), with greatest common divisor \(D\) and least common multiple \(M\), we have \(ab=\partial m\), where \(a\), \(b\), \(\partial\), \(m\) denote the orders (numbers of elements) of \(A\), \(B\), \(D\), \(M\) (D. § 149, pp. 396–397). If we put \(A=\binom{\mathfrak{m}}{\mathfrak{a}}\), \(B=\binom{\mathfrak{m}}{\mathfrak{b}}\), then by the first part
\[D=\binom{\mathfrak{m}}{\mathfrak{a}-\mathfrak{b}}, \text{ hence } a=\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{a})}, \quad b=\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{b})}, \partial=\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{a}-\mathfrak{b})},\]
so that
\[m=\frac{\varphi(\mathfrak{m})\varphi(\mathfrak{a}-\mathfrak{b})}{\varphi(\mathfrak{a})\varphi(\mathfrak{b})}=\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{a}+\mathfrak{b})}\]
[because \Sp{in general} \(\varphi(\mathfrak{a})\varphi(\mathfrak{b})=\varphi(\mathfrak{a}-\mathfrak{b})\varphi(\mathfrak{a}+\mathfrak{b})\), as is easy to show\Fn{
\[\begin{array}{llllllll} \mathfrak{p} & \text{the} & \text{product} & \text{of all} & \text{distinct} & \text{prime ideals} & \text{that occur} & \text{in } \mathfrak{a}, \text{ not in } \mathfrak{b}, \\ \mathfrak{q} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{not in } \mathfrak{a}, \text{ but in } \mathfrak{b}, \\ \mathfrak{r} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{in } \mathfrak{a} \text{ \Sp{and} in } \mathfrak{b};\end{array}\]
then
\[\begin{aligned} \varphi(\mathfrak{a}) &= N(\mathfrak{a})\frac{\varphi(\mathfrak{p}\mathfrak{r})}{N(\mathfrak{p}\mathfrak{r})}=N(\mathfrak{a})\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})}\cdot\frac{\varphi(\mathfrak{r})}{N(\mathfrak{r})}, \\ \varphi(\mathfrak{b}) &= N(\mathfrak{b})\frac{\varphi(\mathfrak{q}\mathfrak{r})}{N(\mathfrak{q}\mathfrak{r})}=N(\mathfrak{b})\frac{\varphi(\mathfrak{q})}{N(\mathfrak{q})}\cdot\frac{\varphi(\mathfrak{r})}{N(\mathfrak{r})}, \\ \varphi(\mathfrak{a}-\mathfrak{b}) &= N(\mathfrak{a}-\mathfrak{b})\frac{\varphi(\mathfrak{p}\mathfrak{q}\mathfrak{r})}{N(\mathfrak{p}\mathfrak{q}\mathfrak{r})}=N(\mathfrak{a}-\mathfrak{b})\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})}\cdot\frac{\varphi(\mathfrak{q})}{N(\mathfrak{q})}\cdot\frac{\varphi(\mathfrak{r})}{N(\mathfrak{r})}, \\ \varphi(\mathfrak{a}+\mathfrak{b}) &= N(\mathfrak{a}+\mathfrak{b})\frac{\varphi(\mathfrak{r})}{N(\mathfrak{r})}, \end{aligned}\]
and since \(\mathfrak{a}\mathfrak{b}=(\mathfrak{a}-\mathfrak{b})(\mathfrak{a}+\mathfrak{b})\), and hence also \(N(\mathfrak{a})N(\mathfrak{b})=N(\mathfrak{a}-\mathfrak{b})N(\mathfrak{a}+\mathfrak{b})\), it follows that \(\varphi(\mathfrak{a})\varphi(\mathfrak{b})=\varphi(\mathfrak{a}-\mathfrak{b})\varphi(\mathfrak{a}+\mathfrak{b})\), which was to be proved.}]. Now it has already been shown in the first part of the proof of the second theorem that \(M\) lies in \(\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\); and since \(M\) has the same order \(m=\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{a}+\mathfrak{b})}\) as \(\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\), we must have \(M=\binom{\mathfrak{m}}{\mathfrak{a}+\mathfrak{b}}\), which was to be proved.

\Sp{Definition} 2. If the group of classes \(H\) is a divisor of \(\binom{\mathfrak{m}}{\mathfrak{o}}\), consider \Sp{all} the factors \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) of \(\mathfrak{m}\) whose corresponding groups of classes \(\binom{\mathfrak{m}}{\mathfrak{a}}\), \(\binom{\mathfrak{m}}{\mathfrak{b}}\), \(\binom{\mathfrak{m}}{\mathfrak{c}}\ldots\) are divisors of \(H\) \NFolio{N31}{394}(at any rate \(\binom{\mathfrak{m}}{\mathfrak{m}}=\mathfrak{m}+1\) lies in the group \(H\)). By the theorem just proved, these ideals \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) include their greatest common divisor \(\mathfrak{n}=\mathfrak{a}+\mathfrak{b}+\mathfrak{c}\ldots\), and obviously \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) are all the ideals that are multiples of \(\mathfrak{n}\) and at the same time divisors of \(\mathfrak{m}\). This ideal \(\mathfrak{n}\) is to be called the \Sp{exponent} of the group \(H\). Its characteristic property is this:

1. If \(\nu\) is relatively prime to \(\mathfrak{m}\) and \(\equiv1\Mod{\mathfrak{n}}\), then the class \(\mathfrak{m}+\nu\) lies in \(H\) (that is, \(\binom{\mathfrak{m}}{\mathfrak{n}}\) is a divisor of \(H\)).

2. If \(\mathfrak{n}'\) is a factor of \(\mathfrak{m}\) but is \Sp{not} divisible by \(\mathfrak{n}\), then there is a number \(\nu'\) satisfying the congruence \(\nu'\equiv1\Mod{\mathfrak{n}'}\) and relatively prime to \(\mathfrak{m}\), such that the class \(\mathfrak{m}+\nu'\) does \Sp{not} lie in \(H\) (that is, \(\binom{\mathfrak{m}}{\mathfrak{n}'}\) is \Sp{not} a divisor of \(H\)).

Or: \(\binom{\mathfrak{m}}{\mathfrak{n}'}\) is or is not a divisor of \(H\) according as \(\mathfrak{n}'\) is or is not divisible by \(\mathfrak{n}\).

\Sp{Definition} 3. A function \(\psi\) that has a definite finite value \(\psi(\omega)\) for every number \(\omega\) in \(\mathfrak{o}\) is to be called a \Sp{class function for the ideal} \(\mathfrak{m}\), or \Sp{periodic modulo} \(\mathfrak{m}\), if any two numbers \(\alpha\), \(\beta\) congruent modulo \(\mathfrak{m}\) give one and the same value \(\psi(\alpha)=\psi(\beta)\), that is, if for every number \(\omega\) in \(\mathfrak{o}\) and every number \(\mu\) in \(\mathfrak{m}\) we always have
\[\psi(\omega)=\psi(\omega+\mu) \quad [\text{\Sp{notation}: }\psi(\mathfrak{m}+\omega)=\psi(\omega)];\]
the ideal \(\mathfrak{m}\) is called a \Sp{period} of \(\psi\).

Obviously every multiple of a period of \(\psi\) is likewise a period of \(\psi\).

\Sp{Remark}. For greater generality in the concept of a period \(\mathfrak{m}\) of \(\psi\), we might drop the requirement that \(\mathfrak{m}\) be an ideal in \(\mathfrak{o}\) and assume only that \(\mathfrak{m}\) is \Sp{any module}, with the sole restriction that \((\mathfrak{o}, \mathfrak{m})>0\), so that \(\psi\) is to have only a \Sp{finite} number of distinct values. But this would not really extend the concept above; for by the last remark the module \(\mathfrak{o}-\mathfrak{m}\), as a multiple of \(\mathfrak{m}\), would also be a period of \(\psi\), as would the least \Sp{ideal} divisible by the module \(\mathfrak{m}\) or \(\mathfrak{o}-\mathfrak{m}\), \NFolio{N31}{395}which is always \(=\frac{\mathfrak{o}-\mathfrak{m}}{\mathfrak{o}}\). The concept would, on the other hand, be extended (?) if the function \(\psi\) acted not on all numbers of \(\mathfrak{o}\) but only on all numbers of some \Sp{order}.~---

\Sp{Theorem} 4. If the ideals \(\mathfrak{a}\), \(\mathfrak{b}\) are periods of the function \(\psi\), then their greatest common divisor \(\mathfrak{a}+\mathfrak{b}\) is also a period of \(\psi\).

\Sp{Proof}. For if \(\omega\), \(\alpha\), \(\beta\) denote arbitrary numbers in \(\mathfrak{o}\), \(\mathfrak{a}\), \(\mathfrak{b}\), respectively, then by assumption \(\psi(\omega)=\psi(\omega+\alpha)\) and \(\psi(\omega)=\psi(\omega+\beta)\); if we replace \(\omega\) in the last equation by \(\omega+\alpha\), it follows that \(\psi(\omega)=\psi(\omega+\alpha)=\psi(\omega+\alpha+\beta)\), and hence \(\psi(\omega)=\psi(\omega+\delta)\), where \(\delta=\alpha+\beta\) denotes any number of the ideal \(\mathfrak{a}+\mathfrak{b}\), which was to be proved.~---

It follows that the greatest common divisor \(\mathfrak{m}\) of \Sp{all} periods of \(\psi\) is itself a period of \(\psi\), and consequently that all the periods of \(\psi\) are precisely the multiples of \(\mathfrak{m}\); this ideal is to be called the \Sp{least} period of \(\psi\), since of all the periods it has the \Sp{least norm}. (\Sp{Better: principal period!})

\ShortRule
\Sp{Definition} 4. A function \(\psi\) of all the numbers in \(\mathfrak{o}\) (periodic modulo \(\mathfrak{m}\)) is to be called a \Sp{character} if for any two such numbers \(\omega\), \(\omega'\) the law
\[\psi(\omega\omega')=\psi(\omega)\psi(\omega')\]
holds, and \(\psi\) does not vanish for all \(\omega\).~---

\Sp{Theorem} 5. If the character \(\psi\) is periodic and \(\mathfrak{m}\) is its least period, then \(\psi(\omega)\) is nonzero, with
\[\psi(\omega)^{\varphi(\mathfrak{m})}=1,\]
if and only if \(\omega\) is relatively prime to \(\mathfrak{m}\).

\Sp{Proof}. Since \(\omega\cdot1=\omega\), so that \(\psi(\omega)\psi(1)=\psi(\omega)\), and \(\psi(\omega)\) does not vanish for all \(\omega\), we have
\[\psi(1)=1.\]
If \(\omega\) is relatively prime to \(\mathfrak{m}\), so that \(\omega^{\varphi(\mathfrak{m})}\equiv1\Mod{\mathfrak{m}}\), then it follows that
\[\psi\{\omega^{\varphi(\mathfrak{m})}\}=\psi(\omega)^{\varphi(\mathfrak{m})}=\psi(1)=1.\]

But if \(\omega\) is \Sp{not} relatively prime to \(\mathfrak{m}\), then the least common multiple \(\mathfrak{o}\omega-\mathfrak{m}\) of \(\mathfrak{o}\omega\) and \(\mathfrak{m}\) is of the form \(\omega\mathfrak{m}'\), where the ideal \(\mathfrak{m}'\) is a \Sp{proper} divisor of \(\mathfrak{m}\) \((\mathfrak{m}=\mathfrak{m}'(\mathfrak{o}\omega+\mathfrak{m}))\) and consequently is \Sp{not} a period of \(\psi\); thus there are two numbers \(\alpha\), \(\beta\) congruent modulo \(\mathfrak{m}'\) \NFolio{N31}{396}that give \Sp{distinct} values \(\psi(\alpha)\), \(\psi(\beta)\); now since \(\omega(\alpha-\beta)\) is divisible by \(\omega\mathfrak{m}'\), and hence also by \(\mathfrak{m}\), it follows that
\[\omega\alpha\equiv\omega\beta\Mod{\mathfrak{m}}; \quad \psi(\omega\alpha)=\psi(\omega\beta), \quad \psi(\omega)\psi(\alpha)=\psi(\omega)\psi(\beta),\]
and therefore
\[\psi(\omega)=0,\]
which was to be proved.

\ShortRule
\Sp{Definition} 5. Let \(\varphi'(\mathfrak{m})\) denote the number of distinct characters \(\psi\) with \Sp{least} period \(\mathfrak{m}\). [\Sp{Better} \(\varphi_1(\mathfrak{m})\)!]

To find this number, consider the following. If \(\psi\) is such a character, it can also be taken as one of the \(\varphi(\mathfrak{m})\) characters of the Abelian group formed by the \(\varphi(\mathfrak{m})\) classes \(\mathfrak{m}+\varrho\) corresponding to all the numbers \(\varrho\) relatively prime to \(\mathfrak{m}\) and incongruent modulo \(\mathfrak{m}\), in the sense that \(\psi(\mathfrak{m}+\varrho)=\psi(\mu+\varrho)=\psi(\varrho)\), \(\psi(\mathfrak{m}+\varrho)\psi(\mathfrak{m}+\varrho')=\psi(\mathfrak{m}+\varrho\varrho')\). Conversely, if \(\psi\) is a character of this Abelian group of classes \(\mathfrak{m}+\varrho\), and we put \(\psi(\omega)=\psi(\mathfrak{m}+\omega)\) or \(=0\) according as \(\omega\) is or is not relatively prime to \(\mathfrak{m}\), then \(\psi(\omega)\) is obviously a function with period \(\mathfrak{m}\), since \(\psi(\omega)=\psi(\omega+\mu)\) always holds, and in fact a character, since obviously \(\psi(\omega\omega')=\psi(\omega)\psi(\omega')\). The \Sp{least} period \(\mathfrak{n}\) of this character \(\psi\) is necessarily a divisor of \(\mathfrak{m}\); now since a character \(\psi(\omega)\) of least period \(\mathfrak{n}\) is nonzero always and only when (\Sp{by Theorem} 5) \(\omega\) is relatively prime to \(\mathfrak{n}\), and since, on the other hand, \(\psi(\omega)\) is nonzero \Sp{by definition} always and only when \(\omega\) is relatively prime to \(\mathfrak{m}\), the system \(\binom{\mathfrak{n}}{\mathfrak{o}}\) of all numbers relatively prime to \(\mathfrak{n}\) coincides with the system \(\binom{\mathfrak{m}}{\mathfrak{o}}\) of all numbers relatively prime to \(\mathfrak{m}\); so if we put \(\mathfrak{m}=\mathfrak{p}\mathfrak{m}'\), where \(\mathfrak{p}\) denotes the product of all the distinct prime ideals dividing \(\mathfrak{m}\) (or \(\mathfrak{o}\) if \(\mathfrak{m}=\mathfrak{o}\)), then we must have \(\mathfrak{n}=\mathfrak{p}\mathfrak{n}'\), where \(\mathfrak{n}'\) is a divisor of \(\mathfrak{m}'\). Conversely, if \(\psi\) is a character of least period \(\mathfrak{n}=\mathfrak{p}\mathfrak{n}'\), where \(\mathfrak{n}'\) is any divisor of \(\mathfrak{m}'\), then \(\psi(\omega)\) is also a character of period \(\mathfrak{m}\) that is nonzero always and only when \(\omega\) is relatively prime to \(\mathfrak{m}\), and a completely determined Abelian class character \(\psi(\mathfrak{m}+\varrho)\) corresponds to it. Thus all \(\varphi(\mathfrak{m})\) characters \(\psi(\mathfrak{m}+\varrho)\) fall into as many systems as there are divisors \(\mathfrak{n}'\) of \(\mathfrak{m}'\), and since the system belonging to \(\mathfrak{n}'\) consists of \(\varphi'(\mathfrak{p}\mathfrak{n}')\) \NFolio{N31}{397}individuals, it follows that the sum taken over all \(\mathfrak{n}'\) is
\[\sum\varphi'(\mathfrak{p}\mathfrak{n}')=\varphi(\mathfrak{m})=N(\mathfrak{m})\frac{\varphi(\mathfrak{p})}{N(\mathfrak{p})}=N(\mathfrak{m}')\varphi(\mathfrak{p}),\]
and hence
\[\sum\frac{\varphi'(\mathfrak{p}\mathfrak{n}')}{\varphi(\mathfrak{p})}=N(\mathfrak{m}').\]
Since this theorem holds for \Sp{every} ideal \(\mathfrak{m}'\) divisible only by prime ideals that divide \(\mathfrak{p}\), it follows, on replacing \(\mathfrak{m}'\) by each divisor of \(\mathfrak{m}'\), by known theorems that
\[\varphi'(\mathfrak{m})=\varphi(\mathfrak{p})\varphi(\mathfrak{m}')=\varphi(\mathfrak{p})\varphi\left(\frac{\mathfrak{m}}{\mathfrak{p}}\right). \quad \text{\Sp{Theorem} 6.}\]

\Sp{Theorem} 7. If \(\mathfrak{m}_1\), \(\mathfrak{m}_2\) are relatively prime ideals, then
\[\varphi'(\mathfrak{m}_1\mathfrak{m}_2)=\varphi'(\mathfrak{m}_1)\varphi'(\mathfrak{m}_2).\]

\Sp{Proof}. For if \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) denote the products of all the distinct prime ideals dividing \(\mathfrak{m}_1\), \(\mathfrak{m}_2\), respectively, then \(\mathfrak{p}_1\mathfrak{p}_2\) is the product of all the distinct prime ideals dividing \(\mathfrak{m}_1\mathfrak{m}_2\), so that
\[\varphi'(\mathfrak{m}_1\mathfrak{m}_2)=\varphi(\mathfrak{p}_1\mathfrak{p}_2)\varphi\left(\frac{\mathfrak{m}_1\mathfrak{m}_2}{\mathfrak{p}_1\mathfrak{p}_2}\right)=\varphi(\mathfrak{p}_1)\varphi\left(\frac{\mathfrak{m}_1}{\mathfrak{p}_1}\right)\cdot\varphi(\mathfrak{p}_2)\varphi\left(\frac{\mathfrak{m}_2}{\mathfrak{p}_2}\right)=\varphi'(\mathfrak{m}_1)\varphi'(\mathfrak{m}_2),\]
which was to be proved.

\Sp{Definition} 6. Let \(\Phi'(\mathfrak{m})\) denote the number of \Sp{all} distinct characters of period \(\mathfrak{m}\), so that
\[\Phi'(\mathfrak{m})=\sum\varphi'(\mathfrak{n}),\]
where \(\mathfrak{n}\) runs through all the factors of \(\mathfrak{m}\) (since every character of period \(\mathfrak{m}\) has one of the factors \(\mathfrak{n}\) as its least period, and conversely).

\Sp{Theorem} 8. If \(\mathfrak{m}_1\), \(\mathfrak{m}_2\) are relatively prime ideals, then
\[\Phi'(\mathfrak{m}_1\mathfrak{m}_2)=\Phi'(\mathfrak{m}_1)\Phi'(\mathfrak{m}_2).\]

\Sp{Proof}. For every divisor of \(\mathfrak{m}_1\mathfrak{m}_2\) can always be put in the form \(\mathfrak{n}_1\mathfrak{n}_2\) in one and only one way, where \(\mathfrak{n}_1\), \(\mathfrak{n}_2\) are factors of \(\mathfrak{m}_1\), \(\mathfrak{m}_2\), respectively, and conversely; hence
\[\begin{aligned} \Phi'(\mathfrak{m}_1\mathfrak{m}_2) &= \sum\varphi'(\mathfrak{n}_1\mathfrak{n}_2)=\sum\varphi'(\mathfrak{n}_1)\varphi'(\mathfrak{n}_2) \\ &= \sum\varphi'(\mathfrak{n}_1)\sum\varphi'(\mathfrak{n}_2)=\Phi'(\mathfrak{m}_1)\Phi'(\mathfrak{m}_2), \end{aligned}\]
which was to be proved.

\Sp{Theorem} 9. If \(\mathfrak{m}\) is divisible by the prime ideal \(\mathfrak{p}\) and no other, so that it is \(=\mathfrak{p}^n\), where \(n\geqq1\), then
\[\Phi'(\mathfrak{m})=1+\varphi(\mathfrak{p}^n)=1+\varphi(\mathfrak{m}).\]

\NFolio{N31}{398}\Sp{Proof}. For we have (by Theorem 6)
\[\begin{aligned} \Phi'(\mathfrak{m}) &= \varphi'(\mathfrak{o})+\varphi'(\mathfrak{p})+\varphi'(\mathfrak{p}^2)+\cdots+\varphi'(\mathfrak{p}^n) \\ &= 1+\varphi(\mathfrak{p})+\varphi(\mathfrak{p})\varphi(\mathfrak{p})+\varphi(\mathfrak{p})\varphi(\mathfrak{p}^2)+\cdots+\varphi(\mathfrak{p})\varphi(\mathfrak{p}^{n-1}) \\ &= 1+\varphi(\mathfrak{p})\{\varphi(\mathfrak{o})+\varphi(\mathfrak{p})+\cdots+\varphi(\mathfrak{p}^{n-1})\}=1+\varphi(\mathfrak{p})N(\mathfrak{p}^{n-1}) \\ &= 1+\varphi(\mathfrak{p}^n). \end{aligned}\]

\Sp{Theorem} 10. If \(\mathfrak{m}=\mathfrak{a}\mathfrak{b}\mathfrak{c}\ldots\), where \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\ldots\) are (actual) powers of distinct prime ideals (not \(=\mathfrak{o}\)), then
\[\Phi'(\mathfrak{m})=(1+\varphi(\mathfrak{a}))(1+\varphi(\mathfrak{b}))(1+\varphi(\mathfrak{c}))\ldots.\]

\Sp{Proof} directly from (8) and (9).

\ShortRule
Let us look more closely at how the \(\varphi(\mathfrak{m})\) characters \(\psi\) of the Abelian group consisting of the classes \(\mathfrak{m}+\varrho\) are distributed among the factors \(\mathfrak{n}=\mathfrak{p}\mathfrak{n}'\) of \(\mathfrak{m}=\mathfrak{p}\mathfrak{m}'\), where \(\mathfrak{p}\), \(\mathfrak{m}'\), \(\mathfrak{n}'\) have the meanings given above. Let \(\psi\) be such a character, and \((\psi)\) the \Sp{group} of all the classes \(\mathfrak{m}+\varrho\) satisfying the condition
\[\psi(\mathfrak{m}+\varrho)=\psi(\varrho)=1\]
(from \(\psi(\varrho)=1\), \(\psi(\varrho')=1\) it follows that \(\psi(\varrho\varrho')=1\) as well). Now if \(\mathfrak{m}+\alpha\), \(\mathfrak{m}+\beta\) are any two classes of the group \(\binom{\mathfrak{m}}{\mathfrak{o}}\) on which the character is the same, \(\psi(\mathfrak{m}+\alpha)=\psi(\mathfrak{m}+\beta)\), then we can always find one and only one class \(\mathfrak{m}+\varrho\) such that \(\alpha\varrho\equiv\beta\Mod{\mathfrak{m}}\), hence \((\mathfrak{m}+\alpha)(\mathfrak{m}+\varrho)=\mathfrak{m}+\beta\), hence \(\psi(\mathfrak{m}+\alpha)\psi(\mathfrak{m}+\varrho)=\psi(\mathfrak{m}+\beta)=\psi(\mathfrak{m}+\alpha)\), and hence \(\psi(\mathfrak{m}+\varrho)=1\); thus \(\beta\equiv\alpha\varrho\), where \(\mathfrak{m}+\varrho\) belongs to the group \((\psi)\); and conversely, if \(\mathfrak{m}+\varrho\) runs through all classes of the group \((\psi)\) while \(\alpha\) is a fixed class, then \(\psi(\mathfrak{m}+\alpha\varrho)=\psi(\mathfrak{m}+\alpha)\). The group \(\binom{\mathfrak{m}}{\mathfrak{o}}\) consists of a number of complexes of the form \((\psi)(\mathfrak{m}+\alpha)\); all and only the classes belonging to one and the same such complex give one and the same value of the character \(\psi\); the number of distinct complexes \((\psi)(\mathfrak{m}+\alpha)\) that make up \(\binom{\mathfrak{m}}{\mathfrak{o}}\) is also the number of \Sp{distinct} values of the character \(\psi\). (\Sp{This is a general property of the characters of Abelian groups.}) Let \((\psi)\) be called the \Sp{group of the character} \(\psi\).

Now let \(\mathfrak{a}\) be the \Sp{exponent of the group} \((\psi)\) (Definition 2); then \(\mathfrak{a}\) shall also be called the \Sp{exponent of the character} \(\psi\). We consider \NFolio{N31}{399}the system \(\binom{\mathfrak{a}}{\mathfrak{o}}\) of all numbers \(\sigma\) relatively prime to \(\mathfrak{a}\), which consists of \(\varphi(\mathfrak{a})\) classes \(\mathfrak{a}+\sigma\). The system of all numbers that a given such class \(\mathfrak{a}+\sigma\) has in common with the system \(\binom{\mathfrak{m}}{\mathfrak{o}}\) consists [by (4) in Addition 2] of \(\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{a})}\) classes \(\mathfrak{m}+\mu\). One such system, the one corresponding to the class \(\mathfrak{a}+1\), is the group \(\binom{\mathfrak{m}}{\mathfrak{a}}\), which is a divisor of the group \((\psi)\). And if \(\mathfrak{m}+\mu\) is one of the \(\frac{\varphi(\mathfrak{m})}{\varphi(\mathfrak{a})}\) classes of \(\binom{\mathfrak{m}}{\mathfrak{o}}\) that lie in \(\mathfrak{a}+\sigma\), then the complex \(\binom{\mathfrak{m}}{\mathfrak{a}}(\mathfrak{m}+\mu)\) is the system of all these classes, which consequently also lie in the complex \((\psi)(\mathfrak{m}+\mu)\); thus the character \(\psi\) has one and the same value on all these classes \(\mathfrak{m}+\mu\) corresponding to the class \(\mathfrak{a}+\sigma\). If we now define a class function \(\psi'(\mathfrak{a}+\sigma)\) by requiring that \(\psi'(\mathfrak{a}+\sigma)=\psi(\mathfrak{m}+\mu)\), then \(\psi'\) is uniquely determined for every class \(\mathfrak{a}+\sigma\), and in fact \(\psi'\) \Sp{is} \Sp{a character of the Abelian group} \(\binom{\mathfrak{a}}{\mathfrak{o}}\), which consists of these \(\varphi(\mathfrak{a})\) classes \(\mathfrak{a}+\sigma\). For if \(\mathfrak{a}+\sigma_1\), \(\mathfrak{a}+\sigma_2\) denote any two classes in \(\binom{\mathfrak{a}}{\mathfrak{o}}\), and if \(\mathfrak{m}+\mu_1\), \(\mathfrak{m}+\mu_2\) denote any two classes of \(\binom{\mathfrak{m}}{\mathfrak{o}}\) lying in them, respectively, then the product of the latter \((\mathfrak{m}+\mu_1)(\mathfrak{m}+\mu_2)=\mathfrak{m}+\mu_1\mu_2\) lies in the product \((\mathfrak{a}+\sigma_1)(\mathfrak{a}+\sigma_2)=\mathfrak{a}+\sigma_1\sigma_2\); now since \(\psi'(\mathfrak{a}+\sigma_1)=\psi(\mathfrak{m}+\mu_1)\) and \(\psi'(\mathfrak{a}+\sigma_2)=\psi(\mathfrak{m}+\mu_2)\), it follows that \(\psi'(\mathfrak{a}+\sigma_1)\psi'(\mathfrak{a}+\sigma_2)=\psi(\mathfrak{m}+\mu_1)\psi(\mathfrak{m}+\mu_2)=\psi(\mathfrak{m}+\mu_1\mu_2)=\psi'(\mathfrak{a}+\sigma_1\sigma_2)\), which was to be proved. In fact, \(\mathfrak{a}\) is \Sp{itself the exponent of this character} \(\psi'\) \Sp{or of the group} \((\psi')\). For if \(\mathfrak{b}\) is a \Sp{proper} factor of \(\mathfrak{a}\), then \(\binom{\mathfrak{m}}{\mathfrak{b}}\) does \Sp{not} lie in the group \((\psi)\) (Definition 2), so there is a class \(\mathfrak{m}+\lambda\) lying in \(\mathfrak{b}+1\) that does \Sp{not} lie in \((\psi)\), from which it follows that \(\psi'(\mathfrak{a}+\lambda)=\psi(\mathfrak{m}+\lambda)\) is \Sp{not} \(=1\); hence the class \(\mathfrak{a}+\lambda\) lying in \(\mathfrak{b}+1=\mathfrak{b}+\lambda\), and thus also in \(\binom{\mathfrak{a}}{\mathfrak{b}}\), does \Sp{not} lie in the group \((\psi')\), which was to be proved [whereas \(\binom{\mathfrak{a}}{\mathfrak{a}}=\mathfrak{a}+1\) does lie in \((\psi')\)].

\NFolio{N31}{400}Thus every character \(\psi\) of the Abelian group \(\binom{\mathfrak{m}}{\mathfrak{o}}\) whose exponent is the factor \(\mathfrak{a}\) of \(\mathfrak{m}\) gives rise, in the way described \((\psi(\mathfrak{m}+\mu)=\psi'(\mathfrak{a}+\mu))\), to a definite character \(\psi'\) of the Abelian group \(\binom{\mathfrak{a}}{\mathfrak{o}}\) whose exponent is \(\mathfrak{a}\).

Conversely, if \(\mathfrak{a}\) is a factor of the ideal \(\mathfrak{m}\) and \(\psi'\) a character of the Abelian group \(\binom{\mathfrak{a}}{\mathfrak{o}}\) whose exponent is \(\mathfrak{a}\), then \(\psi'\) arises in the way described \((\psi(\mathfrak{m}+\mu)=\psi'(\mathfrak{a}+\mu))\) from one and only one character \(\psi\) of the Abelian group \(\binom{\mathfrak{m}}{\mathfrak{o}}\); and then \(\mathfrak{a}\) is certainly also the exponent of \(\psi\) (\Sp{more generally}: \(\psi\) and \(\psi'\) have one and the same exponent).

\UnitStart{N42}{1}{XLII. Fundamental Ideals of Cyclotomic Fields}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~401–409}
\NFolio{N31}{401}\ChapTitle{Fundamental Ideals of Cyclotomic Fields.}
Let \(m\) be a natural number, which is kept fixed throughout what follows. If \(a\) is a divisor of \(m\), let
\[\varepsilon a\]
denote the collection of all rational integers relatively prime to \(m\) (and hence also to \(a\)) and \(\equiv1\Mod{a}\). This collection consists of
\[\frac{\varphi(m)}{\varphi(a)}\]
\Sp{classes} \(\Mod{m}\), and these classes form a \Sp{group}, which is itself to be denoted by \(\varepsilon a\).

Thus \(\varepsilon1\) is the collection of \Sp{all} numbers relatively prime to \(m\), and it consists of \(\varphi(m)\) classes. Likewise \(\varepsilon m\) is the \Sp{principal class}.
\[(\varepsilon m, \varepsilon a)=\frac{\varphi(m)}{\varphi(a)}; \quad (\varepsilon a, \varepsilon1)=\varphi(a)\]

If \(a\), \(b\) are divisors of \(m\), \(c\) their least common multiple, and \(d\) their greatest common divisor, so that \(ab=cd\), then
\[\left.\begin{aligned} & \varepsilon d \text{ the least common multiple } \\ & \varepsilon c \text{ the greatest common divisor } \end{aligned}\right\} \text{ of the groups } \varepsilon a, \varepsilon b,\]
\[\begin{aligned} \varepsilon d &= \varepsilon a\cdot\varepsilon b, \\ \varepsilon c &= \varepsilon a|\varepsilon b, \end{aligned}\]
where \(|\) is the sign for the greatest common divisor of groups. If \(H\) is any group contained as a divisor in \(\varepsilon1\), then the least common multiple of all the groups of the form \(\varepsilon a\) contained in \(H\) is itself such a group \(\varepsilon d\), where \(d\) is the greatest common divisor of all the \(a\). This number \(d\) is called the \Sp{exponent of the group} \(H\). Thus if \(a\) is divisible by \(d\), then \(\varepsilon a\) lies in \(H\); if \(a\) is not divisible by \(d\), then \(\varepsilon a\) does not lie in \(H\).

\ShortRule
Let \(\theta\) be a primitive root of the equation \(\theta^m=1\); let \(K(m)=R(\theta)\) be the \Sp{complete} cyclotomic field of degree \(\varphi(m)\) generated by \(\theta\); it \Sp{belongs} to the group \(\varepsilon m\equiv1\Mod{m}\).

\NFolio{N31}{402}Let \(\Omega\) be a divisor of \(K(m)\) belonging to the group \(H\) and of degree \(n=(H, \varepsilon1)\). If \(h\) runs through all \(\frac{\varphi(m)}{n}\) classes in \(H\), then
\[f(x)=\Pi(x-\theta^h)\]
is the function of \(x\) irreducible in \(\Omega\) that vanishes for \(x=\theta\), and \Sp{the fundamental ideal of} \(K(m)\) \Sp{with respect to} \(\Omega\) is (\(\sim\) means: associated with)
\[\begin{gathered} \sim f'(\theta)=\Pi(\theta-\theta^h)\sim\Pi(1-\theta^{h-1}), \quad \text{\Sp{excluding}} \\ h\equiv1\Mod{m}. \end{gathered}\]
Each factor \((1-\theta^{h-1})\) fails to be a unit and is instead a factor of a natural prime \(p\) dividing \(m\) only when the denominator of the fraction \(\frac{h-1}{m}\) in lowest terms is a power of \(p\); at the same time we have (module notation)
\[\left[1, \frac{h-1}{m}\right]=\left[\frac{1}{p^s}\right] \text{ with } 1-\theta^{h-1}\sim p^{\frac{1}{\varphi(p^s)}}; \quad s>0.\]

Now let \(m'\) be the largest divisor not divisible by \(p\) of
\[m=m'p^k; \quad k>0.\]
For a number \(h\) to satisfy the preceding condition, it is \Sp{necessary} that
\[h\equiv1\Mod{\frac{m}{p^s}=m'p^{k-s}}, \quad h-1=u\cdot m'p^{k-s},\]
where, if \(s>0\), \(u\) is not divisible by \(p\); that is, \(h\) \Sp{must} be a number of the group \(\varepsilon\frac{m}{p^s}\), and hence an element of the greatest common divisor
\[Q_s=H|\varepsilon\frac{m}{p^s}\]
of the groups \(H\) and \(\varepsilon\frac{m}{p^s}\); let
\[q_s=(\varepsilon m, Q_s)\]
be the order of \(Q_s\). But \(h\) must \Sp{not} be \(\equiv1\Mod{\frac{m}{p^{s-1}}=\frac{m}{p^s}\cdot p}\), so it must not lie in \(\varepsilon\frac{m}{p^{s-1}}\) and must not be any of the \(q_{s-1}\) numbers in \(Q_{s-1}\). Thus \(q_s-q_{s-1}\) is the number of the above \(h\), and consequently the corresponding factor of \(f'(\theta)\) containing only factors of \(p\) is
\[\sim p^{\frac{q_1-q_0}{\varphi(p)}+\frac{q_2-q_1}{\varphi(p^2)}+\frac{q_3-q_2}{\varphi(p^3)}+\cdots+\frac{q_k-q_{k-1}}{\varphi(p^k)}}.\]
\NFolio{N31}{403}Obviously
\[Q_0=\varepsilon m, \quad q_0=1.\]
The order of the group \(\varepsilon\frac{m}{p^s}\) is
\[\begin{gathered} \frac{\varphi(m)}{\varphi\left(\frac{m}{p^s}\right)}=\frac{\varphi(m')\varphi(p^k)}{\varphi(m')\varphi(p^{k-s})}=\frac{\varphi(p^k)}{\varphi(p^{k-s})}=p^s \text{ or } =\varphi(p^k)=p^k-p^{k-1}, \\ \text{according as } s<k \text{ or } s=k. \end{gathered}\]
Thus \(q_s\) is a divisor of \(p^s\) if \(s<k\), and \(q_k\) a divisor of \(\varphi(p^k)\). Moreover, \(Q_s\) is a divisor of \(Q_{s+1}\), so \(q_s\) is also a divisor of \(q_{s+1}\). Further,
\[\begin{gathered} \left(Q_s, \varepsilon\frac{m}{p^s}\right)=\left(H, \varepsilon\frac{m}{p^s}\right)=\left(H, H\varepsilon\frac{m}{p^s}\right), \\ q_s\left(H, H\varepsilon\frac{m}{p^s}\right)=(\varepsilon m, Q_s)\left(Q_s, \varepsilon\frac{m}{p^s}\right)=\left(\varepsilon m, \varepsilon\frac{m}{p^s}\right)=\frac{\varphi(p^k)}{\varphi(p^{k-s})}, \\ \frac{q_1}{p}=\frac{1}{\left(H, \varepsilon\frac{m}{p}\right)}, \frac{q_2}{p^2}=\frac{1}{\left(H, \varepsilon\frac{m}{p^2}\right)}, \cdots, \frac{q_{k-1}}{p^{k-1}}=\frac{1}{\left(H, \varepsilon\frac{m}{p^{k-1}}\right)}, \\ \frac{q_k}{\varphi(p^k)}=\frac{1}{\left(H, \varepsilon\frac{m}{p^k}\right)}, \frac{q_0}{1}=\frac{1}{(H, \varepsilon m)}=1. \end{gathered}\]

\ShortRule
If \(\Omega\) is the field \(R=K(1)\) of the \Sp{rational numbers}, then \(H=\varepsilon1\) is the whole group, so that \(Q_s=\varepsilon\frac{m}{p^s}\) and
\[\begin{gathered} q_s=\frac{\varphi(p^k)}{\varphi(p^{k-s})}, \\ q_k-q_{k-1}=\varphi(p^k)-p^{k-1}=(p-2)p^{k-1}=\frac{p-2}{p-1}\varphi(p^k), \\ q_{k-1}-q_{k-2}=p^{k-1}-p^{k-2}=\varphi(p^{k-1}), q_{k-2}-q_{k-3}=\varphi(p^{k-2}); \\ \cdots q_1-q_0=p-1=\varphi(p), \end{gathered}\]
and consequently
\[p^{k-1+\frac{p-2}{p-1}}=p^{k-\frac{1}{p-1}}\]
is the corresponding factor of the \Sp{absolute} (that is, taken over \(R\)) \Sp{fundamental ideal of} \(K(m)\).

\ShortRule
\NFolio{N31}{404}If \(\Omega\) and \(H\) again have their general meanings, then
\[\begin{gathered} p^{k-\frac{1}{p-1}-\frac{q_1-q_0}{\varphi(p)}-\frac{q_2-q_1}{\varphi(p^2)}-\cdots-\frac{q_k-q_{k-1}}{\varphi(p^k)}} \\ =p^{k-\frac{q_1}{p}-\frac{q_2}{p^2}-\cdots-\frac{q_{k-1}}{p^{k-1}}-\frac{q_k}{\varphi(p^k)}} \\ =p^{\sum\left(1-\frac{1}{\left(H, \varepsilon\frac{m}{p^s}\right)}\right)}=p^{\sum\left(1-\frac{1}{\left(\Omega, K\left(\frac{m}{p^s}\right)\right)}\right)}\end{gathered}\]
is the corresponding factor of the \Sp{fundamental ideal of the field} \(\Omega\) \Sp{over} \(R\).

\ShortRule
Since all \(\varepsilon\frac{m}{p^s}\) are divisors of the group \(\varepsilon\frac{m}{p^k}=\varepsilon m'\), it follows that \(Q_s\) is also the greatest common divisor of \(H\), \(\varepsilon\frac{m}{p^s}\), and \(\varepsilon m'\), and hence that \(Q_s\) is also the greatest common divisor of \(Q_k\) and \(\varepsilon\frac{m}{p^s}\).

\ShortRule
If \(\psi\) is a \Sp{character} of the Abelian group \(\varepsilon1\), then let \(\psi_0\) denote the group of all the elements \(r\) of \(\varepsilon1\) for which \(\psi(r)=1\), and let the \Sp{exponent of} \(\psi\) mean the exponent of the group \(\psi_0\).

If \(H\) is any divisor of \(\varepsilon1\) and (as above) \(\Omega\) the corresponding field of degree \(n=(H, \varepsilon1)\), then \(n\) is the number of all the characters \(\psi\) whose groups \(\psi_0\) are multiples of \(H\).

We are to find the product of the exponents of these \(n\) characters \(\psi\), or rather the highest power of \(p\) \Sp{dividing} this product.

Let \(\psi\) be one of these \(n\) characters and its exponent be \(=m''p^{k-s}\), where \(m''\) is not divisible by \(p\), and so is a divisor of \(m'\), and \(0\leqq s<k\).

Then \(\varepsilon m''p^{k-s}\) is a divisor of \(\psi_0\), and thus \(\varepsilon m'p^{k-s}=\varepsilon\frac{m}{p^s}\) is also a divisor of \(\psi_0\); so \(H\varepsilon\frac{m}{p^s}\) is also a divisor of \(\psi_0\).

But conversely, if \(H\varepsilon\frac{m}{p^s}\) is a divisor of \(\psi_0\), then the exponent of \(\psi_0\) is a divisor of \(\frac{m}{p^s}\), and the highest power of \(p\) dividing it is a \Sp{divisor of} \(p^{k-s}\).

\NFolio{N31}{405}Now \(\left(H\varepsilon\frac{m}{p^s}, \varepsilon1\right)\) is the number of all \Sp{these} \(\psi\), and so, in the same way, \(\left(H\varepsilon\frac{m}{p^{s+1}}, \varepsilon1\right)\) is the number of all \(\psi\) whose exponent is divisible by at most \(p^{k-s-1}\); hence \(\left(H\varepsilon\frac{m}{p^s}, \varepsilon1\right)-\left(H\varepsilon\frac{m}{p^{s+1}}, \varepsilon1\right)\) is the number of those \(\psi\) whose exponent contains \Sp{exactly} the power \(p^{k-s}\).

Now
\[(H, \varepsilon1)=\left(H, H\varepsilon\frac{m}{p^s}\right)\left(H\varepsilon\frac{m}{p^s}, \varepsilon1\right)=n\]
and
\[q_s\left(H, H\varepsilon\frac{m}{p^s}\right)=\frac{\varphi(p^k)}{\varphi(p^{k-s})},\]
consequently
\[\begin{gathered} \frac{\varphi(p^k)}{\varphi(p^{k-s})}\left(H\varepsilon\frac{m}{p^s}, \varepsilon1\right)=nq_s, \left(H\varepsilon\frac{m}{p^s}, \varepsilon1\right)=nq_s\frac{\varphi(p^{k-s})}{\varphi(p^k)} \\ =\frac{nq_s}{p^s} \text{ or } =\frac{nq_k}{\varphi(p^k)}, \end{gathered}\]
according as
\[s<k \text{ or } s=k.\]
Thus we have
\[\begin{array}{c|rccccccccl} 1 & \frac{nq_{k-1}}{p^{k-1}}-\frac{nq_k}{\varphi(p^k)} & \text{number} & \text{of} & \psi, & \text{in} & \text{whose} & \text{exponent} & \text{the} & \text{factor} & p, \\ 2 & \frac{nq_{k-2}}{p^{k-2}}-\frac{nq_{k-1}}{p^{k-1}} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & p^2, \\ k-1 & \frac{nq_1}{p}-\frac{nq_2}{p^2} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & p^{k-1}, \\ k & n-\frac{nq_1}{p} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & \text{„} & p^k \end{array}\]
Hence
\[p^{kn-\frac{nq_1}{p}-\frac{nq_2}{p^2}-\cdots-\frac{nq_{k-1}}{p^{k-1}}-\frac{nq_k}{\varphi(p^k)}}=\left(p^{k-\frac{q_1}{p}-\frac{q_2}{p^2}-\cdots-\frac{q_{k-1}}{p^{k-1}}-\frac{q_k}{\varphi(p^k)}}\right)^n.\]
\Sp{Thus this product of all the exponents of the} \(n\) \Sp{characters} \(\psi\) \Sp{of the field} \(\Omega\) \Sp{is at the same time the} \(n\)th \Sp{power of the fundamental ideal of} \(\Omega\), that is, \(=\pm\) \Sp{the fundamental number of} \(\Omega\), which was to be proved. (\Sp{Norm of the fundamental ideal.})

\Sp{Explanations}. 1. If the group \(H\) of elements \(h\) is any divisor of the group \(\varepsilon1\), then
\[(H, \varepsilon1)\]
\NFolio{N31}{406}is the number of all the characters \(\psi\) of the group \(\varepsilon1\) that are multiples of the identical (or principal) character of the group \(H\), and so satisfy the condition
\[\psi(h)=1\]
for all elements \(h\) of the group \(H\); or, in other words, \((H, \varepsilon1)\) is the number of all the characters \(\psi\) whose groups \(\psi_0\) are multiples of \(H\), and so satisfy the condition
\[(\psi_0, H)=1.\]

2. If \(a\) (as on p. 401) is any divisor of \(m\), and \(\varepsilon a\) is again the group of \(\frac{\varphi(m)}{\varphi(a)}\) classes \(\Mod{m}\) whose numbers are relatively prime to \(m\) and at the same time \(\equiv1\Mod{a}\), then the statement
\[(H, \varepsilon a)=1 \quad (\text{hence } \varepsilon a \text{ divisor of } H)\]
is equivalent to saying that the \Sp{exponent} \(d\) of the group \(H\) is a \Sp{divisor of} \(a\).

3. In particular, then, the statement
\[(\psi_0, \varepsilon a)=1\]
means that the exponent of the character \(\psi\) (that is, the exponent of the group \(\psi_0\)) is a divisor of \(a\).

4. The system of the two simultaneous statements
\[(\psi_0, H)=1, \quad (\psi_0, \varepsilon a)=1\]
is equivalent to the single statement
\[(\psi_0, H\varepsilon a)=1;\]
this last statement therefore means that, \Sp{first}, \(\psi\) is a multiple of the principal character of the group \(H\) [so \(\psi(h)=1\) for every \(h\)], and that, \Sp{second}, the exponent of \(\psi\) is a divisor of \(a\); by 1 (with \(H\) replaced there by \(H\varepsilon a\)),
\[(H\varepsilon a, \varepsilon1)=f(a)\]
is the \Sp{number} of all \Sp{these} characters.

5. Thus if \(a\) is any divisor of \(m\) and \(H\) is a fixed group, and if
\[f'(a)\]
denotes the number of all the characters \(\psi\) of the group \(\varepsilon1\) that are \NFolio{N31}{407}multiples of the principal character of \(H\) \Sp{and whose exponent} is \(=a\), then the sum taken over all divisors \(d\) of \(a\) is
\[\sum f'(d)=(H\varepsilon a, \varepsilon1)=f(a),\]
and consequently, conversely,
\[f'(a)=\sum\eta\left(\frac{a}{d}\right)(H\varepsilon d, \varepsilon1)=\sum\eta\left(\frac{a}{d}\right)f(d), d \text{ all divisors of } a,\]
where \(\eta\) denotes the Mertens-Cantor function.

6. The product of the exponents of all characters \(\psi\) that are multiples of the principal character of the group \(H\), and whose number by 1 is \(=(H, \varepsilon1)\), is therefore the product, taken over all divisors \(a\) of \(m\),
\[\Pi a^{f'(a)}.\]

7. If we put
\[n=(H, \varepsilon1),\]
then
\[n=(H, H\varepsilon a)(H\varepsilon a, \varepsilon1); \quad (H\varepsilon a, \varepsilon1)=\frac{n}{(H, H\varepsilon a)};\]
further,
\[(H, H\varepsilon a)=(H, \varepsilon a)=(H|\varepsilon a, \varepsilon a),\]
where in general \(A|B\) denotes the greatest common divisor of the groups \(A\), \(B\); we always have \((A,\penalty300  B)=(A,\penalty300  AB)=(A|B,\penalty300  B)\). Further,
\[(\varepsilon m, \varepsilon a)=\frac{\varphi(m)}{\varphi(a)}=(\varepsilon m, H|\varepsilon a)(H|\varepsilon a, \varepsilon a);\]
if, therefore, we write
\[(\varepsilon m, H|\varepsilon a)=t(a),\]
which is the order of the greatest common divisor \(H|\varepsilon a\) of the two groups \(H\) and \(\varepsilon a\), we get
\[(H|\varepsilon a, \varepsilon a)=\frac{\varphi(m)}{\varphi(a)}\cdot\frac{1}{t(a)}; \quad (H\varepsilon a, \varepsilon1)=\frac{n}{\varphi(m)}\cdot\varphi(a)t(a)=f(a).\]
In addition,
\[\varphi(m)=(\varepsilon m, \varepsilon1)=(\varepsilon m, H)(H, \varepsilon1)=(\varepsilon m, H)n; \frac{\varphi(m)}{n}=(\varepsilon m, H).\]

8. From now on we consider \Sp{only} those characters \(\psi\) of the group \(\varepsilon1\) that are multiples of the principal character of the group \(H\), and thus satisfy the condition \((\psi_0, H)=1\), and whose number is \(=n=(H, \varepsilon1)\).

\NFolio{N31}{408}Now if \(p\) is a natural prime dividing \(m\) and
\[m=m'p^k, \quad k>0, \quad m' \text{ not divisible by } p,\]
then
\[\left(H\varepsilon\frac{m}{p^s}, \varepsilon1\right), \quad \text{where } 0\leqq s\leqq k\]
is the number of those characters \(\psi\) whose exponents are divisors of
\[\frac{m}{p^s}=m'p^{k-s}.\]
Thus
\[\begin{array}{rl|l} & (H\varepsilon m', \varepsilon1) \text{ number of } \psi, \text{ whose exponents are divisors of } m' & =f(m') \\ & (H\varepsilon m'p, \varepsilon1) \text{ number of } \psi, \text{ whose exponents are divisors of } m'p & =f(m'p) \\ & (H\varepsilon m'p^2, \varepsilon1) \text{ number of } \psi, \text{ whose exponents are divisors of } m'p^2 & =f(m'p^2) \\ \hdotsfor{3} \\ & (H\varepsilon m'p^{k-1}, \varepsilon1) \text{ number of } \psi, \text{ whose exponents are divisors of } m'p^{k-1} & =f(m'p^{k-1}) \\ n= & (H\varepsilon m'p^k, \varepsilon1) \text{ number of } \psi, \text{ whose exponents are divisors of } m'p^k=m & =f(m'p^k)=f(m) \\ = & (H\varepsilon m, \varepsilon1) & \\ = & (H, \varepsilon1). &\end{array}\]
Hence
\[\begin{array}{l} (H\varepsilon m'p, \varepsilon1)-(H\varepsilon m', \varepsilon1) \text{ number of } \psi, \text{ in whose exponents the} \\ \quad \text{factor } p, \text{ but not the factor } p^2 \text{ occurs,} \\ (H\varepsilon m'p^2, \varepsilon1)-(H\varepsilon m'p, \varepsilon1) \text{ number of } \psi, \text{ in whose exponents the} \\ \quad \text{factor } p^2, \text{ but not the factor } p^3 \text{ occurs,} \\ \hdotsfor{1} \\ (H\varepsilon m'p^k, \varepsilon1)-(H\varepsilon m'p^{k-1}, \varepsilon1) \text{ number of } \psi, \text{ in whose exponents} \\ \quad \text{the factor } p^k, \text{ but not the factor } p^{k+1} \text{ occurs.}\end{array}\]
Thus the exponent of the highest power of \(p\) dividing the product of the exponents of all \(n\) characters \(\psi\) is
\[\begin{gathered} =\{(H\varepsilon m'p, \varepsilon1)-(H\varepsilon m', \varepsilon1)\}+2\{(H\varepsilon m'p^2, \varepsilon1)-(H\varepsilon m'p, \varepsilon1)\} \\ +\cdots+k\{(H\varepsilon m'p^k, \varepsilon1)-(H\varepsilon m'p^{k-1}, \varepsilon1)\} \\ =k(H, \varepsilon1)-\{(H\varepsilon m', \varepsilon1)+(H\varepsilon m'p, \varepsilon1)+\cdots+(H\varepsilon m'p^{k-1}, \varepsilon1)\} \\ =kn-\sum_{s=0}^{s=k-1}f(m'p^s). \end{gathered}\]
\NFolio{N31}{409}But
\[(H, \varepsilon1)=(H, H\varepsilon m'p^s)(H\varepsilon m'p^s, \varepsilon1)=(H, \varepsilon m'p^s)f(m'p^s),\]
so the exponent of the power of \(p\) is
\[=n\left\{k-\sum_{s=0}^{s=k-1}\frac{1}{(H, \varepsilon m'p^s)}\right\}.\]
But
\[(H, \varepsilon m'p^s)=(H|\varepsilon m'p^s, \varepsilon m'p^s),\]
hence
\[(\varepsilon m, H|\varepsilon m'p^s)(H, \varepsilon m'p^s)=(\varepsilon m, \varepsilon m'p^s)=\frac{\varphi(m)}{\varphi(m'p^s)}=\frac{\varphi(p^k)}{\varphi(p^s)},\]
and so
\[\frac{1}{(H, \varepsilon m'p^s)}=\frac{(\varepsilon m, H|\varepsilon m'p^s)}{p^{k-s}}, \text{ if } s>0\]
and
\[\frac{1}{(H, \varepsilon m')}=\frac{(\varepsilon m, H|\varepsilon m')}{\varphi(p^k)}.\]
Thus the above exponent of the power of \(p\) is
\[=n\left\{k-\frac{(\varepsilon m, H|\varepsilon m')}{\varphi(p^k)}-\sum_{s=1}^{s=k-1}\frac{(\varepsilon m, H|\varepsilon m'p^s)}{p^{k-s}}\right\}.\]

\UnitStart{N43}{1}{XLIII. The Group X}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~410–411}
\NFolio{N31}{410}\ChapTitle{Study of the Group \(X\).}
\Center{(Some theorems from the study of the relations between the ideals in different fields. Letter to G. \Name{Frobenius} of 8 June 1882.)}
Let \(\chi\) be a nonidentical permutation of the group \(X\) (so \(g>1\)), and \(\mathfrak{p}^r\) the highest power of \(\mathfrak{p}\) dividing all the differences \(\omega\chi-\omega\), so that
\[\omega\chi\equiv\omega\Mod{\mathfrak{p}^r},\]
but \Sp{not} identically
\[\omega\chi\equiv\omega\Mod{\mathfrak{p}^{r+1}}, \quad r\geqq1.\]
Then let \(\mathfrak{o}_1\) be the system of all the numbers \(\omega_1\) in \(\mathfrak{o}\) satisfying the congruence
\[\omega_1\chi\equiv\omega_1\Mod{\mathfrak{p}^{r+1}}.\]
First, it is clear that \(\mathfrak{o}_1\) is a \Sp{module}, since from \(\alpha\chi\equiv\alpha\), \(\beta\chi\equiv\beta\Mod{\mathfrak{p}^{r+1}}\) it also follows that \((\alpha-\beta)\chi=\alpha\chi-\beta\chi\equiv\alpha-\beta\Mod{\mathfrak{p}^{r+1}}\); and in fact \(\mathfrak{o}_1\) is a \Sp{proper} multiple of \(\mathfrak{o}\), since \(\mathfrak{o}\) is not divisible by \(\mathfrak{o}_1\). Further, since \(\mathfrak{p}\chi=\mathfrak{p}\) and hence also \(\mathfrak{p}^{r+1}\chi=\mathfrak{p}^{r+1}\), every number \(\pi_{r+1}\) in \(\mathfrak{p}^{r+1}\) satisfies the congruence \(\pi_{r+1}\chi\equiv\pi_{r+1}\Mod{\mathfrak{p}^{r+1}}\), because \(\pi_{r+1}\chi=\pi_{r+1}'\) likewise lies in \(\mathfrak{p}^{r+1}\), so that \(\pi_{r+1}'\equiv\pi_{r+1}\equiv0\Mod{\mathfrak{p}^{r+1}}\); thus \(\mathfrak{p}^{r+1}\) is \Sp{divisible by} \(\mathfrak{o}_1\), and consequently \(\mathfrak{o}_1\) also contains \(n\) independent numbers; \(\mathfrak{o}_1\) is a finite \(n\)-term module whose basis is at the same time a basis of the field \(\Omega\). Since \(\mathfrak{o}<\mathfrak{o}_1<\mathfrak{p}^{r+1}\), we have
\[(\mathfrak{o}, \mathfrak{p}^{r+1})=p^{(r+1)f}=(\mathfrak{o}, \mathfrak{o}_1)(\mathfrak{o}_1, \mathfrak{p}^{r+1}),\]
and hence
\[(\mathfrak{o}, \mathfrak{o}_1)=p^h, \quad 0<h\leqq(r+1)f.\]
Next, it is clear that \(\mathfrak{o}_1\) is an \Sp{order}: every rational integer \(z\), that is, every number \(z\) in \(\mathfrak{z}\), satisfies \(z\chi=z\), so that \(\mathfrak{z}>\mathfrak{o}_1\), \NFolio{N31}{411}and since from \(\alpha\chi\equiv\alpha\), \(\beta\chi\equiv\beta\Mod{\mathfrak{p}^{r+1}}\) it also follows that \((\alpha\beta)\chi=\alpha\chi\cdot\beta\chi\equiv\alpha\beta\Mod{\mathfrak{p}^{r+1}}\), we also have \(\mathfrak{o}_1^2>\mathfrak{o}_1\), which was to be proved (D., p. 505). Since \(\mathfrak{p}^{r+1}>\mathfrak{o}_1\), the \Sp{conductor} is
\[\begin{gathered} \frac{\mathfrak{o}_1}{\mathfrak{o}}=\mathfrak{p}^k, \quad 0<k\leqq r+1, \quad (\mathfrak{o}, \mathfrak{o}_1)(\mathfrak{o}_1, \mathfrak{p}^k)=(\mathfrak{o}, \mathfrak{p}^k)=p^{kf}, \\ 0<h\leqq kf,\end{gathered}\]
or rather \(0<h<kf\), since \(\mathfrak{o}_1\) is necessarily a \Sp{proper} divisor of \(\mathfrak{p}^k\).

Now let \(\varrho\) be a fixed number divisible by \(\mathfrak{p}\) but not by \(\mathfrak{p}^2\); then \(\mathfrak{o}\varrho+\mathfrak{p}^2=\mathfrak{p}\), and hence \(\mathfrak{o}\varrho^r+\mathfrak{p}^{2r}=\mathfrak{o}\varrho^r+\mathfrak{p}^{r+1}=\mathfrak{p}^r\); now since all \(\omega\chi-\omega\) lie in \(\mathfrak{p}^r\), we can put
\[\omega\chi\equiv\omega+\varrho^rd\omega\Mod{\mathfrak{p}^{2r}},\]
where \(d\omega\) is a number belonging to \(\omega\), determined modulo \(\mathfrak{p}^r\). For all numbers \(\omega_1\) in \(\mathfrak{o}_1\), and \Sp{only} for these, we have
\[d\omega_1\equiv0\Mod{\mathfrak{p}}.\]
Now from \((\alpha\pm\beta)\chi=\alpha\chi\pm\beta\chi\) and \((\alpha\beta)\chi=(\alpha\chi)(\beta\chi)\), and from
\[\alpha\chi\equiv\alpha+\varrho^rd\alpha, \quad \beta\chi\equiv\beta+\varrho^rd\beta\Mod{\mathfrak{p}^{2r}},\]
follow the laws (differential calculus)
\[d(\alpha\pm\beta)\equiv d\alpha\pm d\beta, \quad d(\alpha\beta)\equiv\beta d\alpha+\alpha d\beta\Mod{\mathfrak{p}^r},\]
and from these, further,
\[d(\omega^m)\equiv m\omega^{m-1}d\omega\Mod{\mathfrak{p}^r}.\]
Since it follows that \(d(\varrho^2)\equiv2\varrho d\varrho\Mod{\mathfrak{p}^r}\), and hence that \(d(\varrho^2)\equiv0\Mod{\mathfrak{p}}\), we have \(\varrho^2\) in \(\mathfrak{o}_1\); further, since \(\mathfrak{p}^2=\mathfrak{o}\varrho^2+\mathfrak{p}^{r+1}\), so that every number in \(\mathfrak{p}^2\) can be written as
\[\pi_2=\omega\varrho^2+\pi_{r+1},\]
with \(\omega\) in \(\mathfrak{o}\) and \(\pi_{r+1}\) in \(\mathfrak{p}^{r+1}\), it follows that \(d\pi_2\equiv\omega d(\varrho^2)+\varrho^2d\omega+d\pi_{r+1}\Mod{\mathfrak{p}^r}\), and hence \(d\pi_2\equiv0\Mod{\mathfrak{p}}\), consequently \(\mathfrak{p}^2>\mathfrak{o}_1\), and so \(k=1\) or \(=2\).

\UnitStart{N44}{1}{XLIV. Ideals in Normal Fields}{1}
\Source{From his papers; first printed in the \emph{Gesammelte mathematische Werke} II (Braunschweig: Vieweg, 1931), pp.~412–413}
\NFolio{N31}{412}\ChapTitle{Ideals in Normal Fields.}
If \(\chi\) is any permutation of the normal field \(\Omega\), and \(\omega\) any number in \(\Omega\), put
\[\begin{gathered} \omega\chi=\omega+d\omega, \quad \omega\chi^s=\omega+\frac{s}{1}d\omega+\frac{s(s-1)}{1\cdot2}d^2\omega+\cdots=(1+d)^s\omega, \\ d^s\omega=\omega(\chi-1)^s \text{ \Sp{symbolically}}; \end{gathered}\]
from \((\alpha\pm\beta)\chi=\alpha\chi\pm\beta\chi\) and \((\alpha\beta)\chi=(\alpha\chi)(\beta\chi)\) it follows that
\[d(\alpha\pm\beta)=d\alpha\pm d\beta, \quad d(\alpha\beta)=\beta d\alpha+\alpha d\beta+d\alpha d\beta.\]
All numbers \(\omega\) satisfying the condition \(d\omega=0\) form the field belonging to the group \(1\), \(\chi\), \(\chi^2\), \(\chi^3\cdots\), and this field is \(=\Omega\) if \(\chi\) is the identical permutation of \(\Omega\).

From now on let \(\omega\) denote \Sp{any integer} of the field \(\Omega\), that is, any number in \(\mathfrak{o}\); then \(d\omega\) also lies in \(\mathfrak{o}\), and by \(d(\alpha-\beta)=d\alpha-d\beta\) all these numbers \(d\omega\) form a module divisible by \(\mathfrak{o}\), which we can denote by \(d\mathfrak{o}\). If \(\chi\) is the identical permutation, then \(d\mathfrak{o}=0\). If \(h\) is the least positive exponent for which \(\chi^h=1\), then \(n=hk\) is the degree of \(\Omega\) (notation as in the letter to G. Frobenius of 8 June 1882), and \(k\) is the degree of the field of all numbers \(\omega\) for which \(d\omega=0\). If
\[\mathfrak{e}=[\varepsilon_1, \varepsilon_2, \cdots, \varepsilon_k]\]
is the system of all integers of this field, and
\[\mathfrak{o}=[\omega_1, \omega_2, \cdots, \omega_n],\]
then, since we have both
\[\omega=x_1\omega_1+x_2\omega_2+\cdots+x_n\omega_n\]
and
\[d\omega=x_1d\omega_1+x_2d\omega_2+\cdots+x_nd\omega_n,\]
it follows that
\[d\mathfrak{o}=[d\omega_1, d\omega_2, \cdots, d\omega_n].\]
\NFolio{N31}{413}Now since
\[\varepsilon_r=a_{1,r}\omega_1+a_{2,r}\omega_2+\cdots+a_{n,r}\omega_n,\]
and hence
\[0=a_{1,r}d\omega_1+a_{2,r}d\omega_2+\cdots+a_{n,r}d\omega_n,\]
and the determinants of order \(k\) formed from the rational integers \(a_{s,r}\) do not all vanish, \Sp{at most} \(n-k=(h-1)k\) of the \(n\) numbers \(d\omega_1\), \(d\omega_2\), \(\cdots\), \(d\omega_n\) are independent of each other. Conversely, if there is a relation \(\sum x_\iota d\omega_\iota=0\) among these numbers \(d\omega_\iota\), with rational integer coefficients \(x_\iota\), then \(d\sum x_\iota\omega_\iota=0\), so that \(\sum x_\iota\omega_\iota\) lies in \(\mathfrak{e}\), and hence
\[\sum x_\iota\omega_\iota=\sum y_\iota\varepsilon_\iota, \quad x_r=\sum y_\iota a_{r,\iota}.\]
As a basis of the field \(\Omega\) we can choose
\[\varepsilon_1, \varepsilon_2, \cdots, \varepsilon_k, \quad \omega_{k+1}, \cdots, \omega_n,\]
where \(\varepsilon_1\), \(\varepsilon_2\), \(\cdots\), \(\varepsilon_k\) form a basis of the field \(\Omega'\) belonging to the group \(\chi\),
\[\begin{aligned} \omega &= h_1\varepsilon_1+h_2\varepsilon_2+\cdots+h_k\varepsilon_k+h_{k+1}\omega_{k+1}+\cdots+h_n\omega_n, \\ d\omega &= h_{k+1}d\omega_{k+1}+\cdots+h_nd\omega_n, \\ & \quad d\omega_{k+1}, \cdots, d\omega_n \quad \text{\Sp{a basis of the family} } d\Omega. \end{aligned}\]
For if
\[h_{k+1}d\omega_{k+1}+\cdots+h_nd\omega_n=0,\]
then
\[h_{k+1}\omega_{k+1}+\cdots+h_n\omega_n\]
lies in \(\Omega'\), and hence
\[=h_1\varepsilon_1+\cdots+h_k\varepsilon_k,\]
from which it follows that \(h=0\) for all the coefficients.

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Each entry leads to a page of the print on which the term stands, in both texts. The two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, the word stands in parentheses. Where no work is named, the word is ordinary mathematical English. ``Our own rendering'' means that we found no established term.\par\smallskip
\noindent Dedekind made many of these words himself, and he chose them so that the laws of the old arithmetic can be said of the new objects: a field, a module or a group has \emph{divisors} and \emph{multiples}. The translation keeps his words also where today's algebra has others, and the remarks give the word of today. When these writings appeared there was no settled English for them. Reid, whose textbook of 1910 is the closest to them in time and subject, still calls a field a ``realm''.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{de-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{de-f-#4}{\PageFor{de-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Fields and numbers}
\TermRow{1}{Körper; corps}{field}{V71-424}{1871b, p.~424. \Go{ref-4}{[4] Dickson, \emph{History}}, p.~86; \Go{ref-1}{[1] Reid}, p.~42 (\emph{realm}). A system of real or complex numbers that is closed under the four operations. Today such a field is called a number field.}
\TermRow{2}{endlicher Körper; corps fini}{field of finite degree}{O77-7}{1877, p.~7. \Go{ref-13}{[13] Encyclopedia of Mathematics}, “Extension of a field” (\emph{finite extension}). Over the rational numbers. Never “finite field”, which today means a field with finitely many elements.}
\TermRow{3}{Divisor, Multiplum (eines Körpers)}{divisor, multiple (of a field)}{V71-424}{1871b, p.~424. \Go{ref-11}{[11] Dean}, p.~18. Today subfield and extension.}
\TermRow{4}{algebraische Zahl; ganze algebraische Zahl}{algebraic number; algebraic integer}{V71-437}{1871b, p.~437. \Go{ref-1}{[1] Reid}, p.~157}
\TermRow{5}{rationale ganze Zahl; nombre entier rationnel}{rational integer}{V71-437}{1871b, p.~437. \Go{ref-1}{[1] Reid}, p.~8}
\TermRow{6}{conjugirte Zahl, conjugirter Körper}{conjugate number, conjugate field}{V71-424}{1871b, p.~424. \Go{ref-1}{[1] Reid}, p.~156; \Go{ref-11}{[11] Dean}, p.~21}
\TermRow{7}{Permutation eines Körpers; Substitution}{permutation of a field; substitution}{V94-457}{1894a, p.~457. \Go{ref-11}{[11] Dean}, p.~21. Today an embedding of the field in the complex numbers. In 1871 he says \emph{Substitution}. The images may lie outside the field.}
\TermRow{8}{einig, uneinig}{compatible, incompatible}{V94-464}{1894a, p.~464. \Go{ref-11}{[11] Dean}, p.~25. Of permutations of fields that have, or have not, a common multiple.}
\TermRow{9}{Nachbar}{neighbor}{V94-462}{1894a, p.~462. \Go{ref-11}{[11] Dean}, p.~23. A permutation that can be applied after another one.}
\TermRow{10}{Normalkörper}{normal field}{V94-485}{1894a, p.~485. \Go{ref-11}{[11] Dean}, p.~40}
\TermRow{11}{Adjunction}{adjunction}{V94-455}{1894a, p.~455. \Go{ref-5}{[5] Dickson, \emph{Equations}}, p.~62; \Go{ref-6}{[6] Netto, tr. Cole}, p.~177}
\TermRow{12}{Rationalitätsbereich}{domain of rationality}{V94-452}{1894a, p.~452. \Go{ref-5}{[5] Dickson, \emph{Equations}}, p.~43. Kronecker's word for a field.}
\TermRow{13}{irreducibel, reducibel}{irreducible, reducible}{V94-466}{1894a, p.~466. \Go{ref-11}{[11] Dean}, p.~6. Of a system of numbers: linearly independent or dependent.}
\TermRow{14}{Gebiet; domaine}{domain}{O77-9}{1877, p.~9. In the older sense of a system of numbers in which one works.}
\TermRow{15}{Einheit; unité}{unit}{V71-450}{1871b, p.~450. \Go{ref-1}{[1] Reid}, p.~8}
\TermRow{16}{associirt; Gefährte}{associated; associate}{O77-8}{1877, p.~8. \Go{ref-1}{[1] Reid}, p.~223}
\TermRow{17}{relative Primzahl}{relatively prime}{V71-440}{1871b, p.~440. \Go{ref-3}{[3] Smith}, p.~242; \Go{ref-1}{[1] Reid}, p.~20 (\emph{prime to each other})}
\TermRow{18}{Norm; Spur}{norm; trace}{V94-486}{1894a, p.~486. \Go{ref-1}{[1] Reid}, p.~156; \Go{ref-13}{[13] Encyclopedia of Mathematics}, “Trace”}
\TermRow{19}{Discriminante; Grundzahl}{discriminant; fundamental number}{V71-447}{1871b, p.~447. \Go{ref-1}{[1] Reid}, p.~221; \Go{ref-12}{[12] Gouvêa and Webster}. The fundamental number of a field is its discriminant.}
\TermRow{20}{Grundideal}{fundamental ideal}{D82-38}{1882b, p.~38. \Go{ref-13}{[13] Encyclopedia of Mathematics}, “Discriminant” (\emph{different}). Our own word, after \emph{Grundzahl}. Hilbert's word \emph{Differente} has become the usual one.}
\TermRow{21}{Index}{index}{A78-6}{1878, p.~6. \Go{ref-12}{[12] Gouvêa and Webster}}
\TermRow{22}{Fundamentaleinheit}{fundamental unit}{V71-479}{1871b, p.~479. \Go{ref-1}{[1] Reid}, p.~233}
\TermRow{23}{Regulator}{regulator}{V94-597}{1894a, p.~597. \Go{ref-13}{[13] Encyclopedia of Mathematics}, “Regulator of an algebraic number field”}
\TermRow{24}{Einheitswurzel; racine de l'unité}{root of unity}{V71-451}{1871b, p.~451. \Go{ref-2}{[2] Mathews}, p.~185; \Go{ref-1}{[1] Reid}, p.~221}
\TermRow{25}{Kreistheilung; division du cercle}{division of the circle, cyclotomy}{V71-455}{1871b, p.~455. \Go{ref-3}{[3] Smith}, p.~268; \Go{ref-2}{[2] Mathews}, p.~186}
\TermRow{26}{reiner kubischer Körper; Körper erster, zweiter Art}{pure cubic field; field of the first, second kind}{C00-49}{1900b, p.~49. Our own rendering. The two kinds are told apart by the behavior of the prime 3.}
\TermRow{27}{Charakter; kubischer Charakter}{character; cubic character}{C00-62}{1900b, p.~62. \Go{ref-2}{[2] Mathews}, p.~224}
\TermRow{28}{Exponent (eines Charakters)}{exponent (of a character)}{N31-398}{XLI, p.~398. Our own rendering. The conductor of the character, in today's language.}
\Subhead{Modules}
\TermRow{29}{Modul; module}{module}{V71-442}{1871b, p.~442. \Go{ref-13}{[13] Encyclopedia of Mathematics}, “Module”. A system of numbers that is closed under addition and subtraction. The word \emph{Modul} for the number of a congruence is “modulus”.}
\TermRow{30}{theilbar; divisible}{divisible}{V94-495}{1894a, p.~495. \Go{ref-1}{[1] Reid}, p.~303. A module is divisible by every module that contains it.}
\TermRow{31}{grösster gemeinschaftlicher (gemeinsamer) Theiler; plus grand commun diviseur}{greatest common divisor}{O77-16}{1877, p.~16. \Go{ref-1}{[1] Reid}, p.~36}
\TermRow{32}{kleinstes gemeinschaftliches (gemeinsames) Vielfaches; plus petit commun multiple}{least common multiple}{V71-443}{1871b, p.~443. \Go{ref-1}{[1] Reid}, p.~37}
\TermRow{33}{Basis}{basis}{V71-443}{1871b, p.~443. \Go{ref-1}{[1] Reid}, p.~220. The numbers of a basis may be dependent. When they are not, the basis is \emph{irreducible}.}
\TermRow{34}{verwandte Moduln}{related modules}{V71-490}{1871b, p.~490. Our own rendering. Two modules of which each has only finitely many classes with respect to the other. Today they are called commensurable.}
\TermRow{35}{eingliedriger, zweigliedriger Modul}{one-term, two-term module}{V94-494}{1894a, p.~494. Our own rendering.}
\TermRow{36}{Ordnung; Hauptordnung}{order; principal order}{V94-505}{1894a, p.~505. \Go{ref-13}{[13] Encyclopedia of Mathematics}, “Order”}
\TermRow{37}{Führer der Ordnung}{conductor of the order}{O77-22}{1877, p.~22. Our own rendering. Today the established word in the theory of orders.}
\TermRow{38}{Quotient zweier Moduln}{quotient of two modules}{D82-25}{1882b, p.~25}
\TermRow{39}{eigentlicher Modul}{proper module}{V94-506}{1894a, p.~506. Our own rendering. Today an invertible module.}
\TermRow{40}{Hülle einer Zahl}{hull of a number}{V94-526}{1894a, p.~526. Our own rendering.}
\TermRow{41}{Complement; complementäre Basis}{complement; complementary basis}{D82-32}{1882b, p.~32. Our own rendering. Today dual module and dual basis, with respect to the trace.}
\TermRow{42}{congruent; Zahlclasse}{congruent; number class}{V71-452}{1871b, p.~452. \Go{ref-1}{[1] Reid}, p.~33}
\TermRow{43}{Restsystem; système de restes}{system of residues}{V71-452}{1871b, p.~452. \Go{ref-2}{[2] Mathews}, p.~10}
\Subhead{Ideals}
\TermRow{44}{Ideal; idéal}{ideal}{V71-452}{1871b, p.~452. \Go{ref-1}{[1] Reid}, p.~257}
\TermRow{45}{Hauptideal; idéal principal}{principal ideal}{V71-453}{1871b, p.~453. \Go{ref-1}{[1] Reid}, p.~297}
\TermRow{46}{Primideal; idéal premier}{prime ideal}{V71-454}{1871b, p.~454. \Go{ref-1}{[1] Reid}, p.~263}
\TermRow{47}{ideale Zahl; nombre idéal}{ideal number}{V94-545}{1894a, p.~545. \Go{ref-1}{[1] Reid}, p.~253; \Go{ref-3}{[3] Smith}, p.~110. Kummer's creation, out of which the ideals grew.}
\TermRow{48}{einartiges Ideal}{single-kind ideal}{V79-521}{1879, p.~521. Our own rendering. An ideal that only one prime ideal divides.}
\TermRow{49}{Idealclasse; Hauptclasse}{ideal class; principal class}{V94-573}{1894a, p.~573. \Go{ref-1}{[1] Reid}, p.~432}
\TermRow{50}{entgegengesetzte Classe; classe opposée}{opposite class}{V94-574}{1894a, p.~574. \Go{ref-3}{[3] Smith}, p.~244; \Go{ref-1}{[1] Reid}, p.~434–435 (\emph{reciprocal class})}
\TermRow{51}{Composition}{composition}{O77-13}{1877, p.~13. \Go{ref-2}{[2] Mathews}, p.~157; \Go{ref-3}{[3] Smith}, p.~244}
\TermRow{52}{höhere Congruenzen; congruences d'ordre supérieur}{higher congruences}{G71-1488}{1871c, p.~1488. \Go{ref-4}{[4] Dickson, \emph{History}}, p.~222; \Go{ref-12}{[12] Gouvêa and Webster}}
\TermRow{53}{Primfunction}{prime function}{A78-9}{1878, p.~9. \Go{ref-4}{[4] Dickson, \emph{History}}, p.~234; \Go{ref-12}{[12] Gouvêa and Webster}. Of polynomials with respect to a prime number.}
\TermRow{54}{Doppelmodul}{double modulus}{A78-7}{1878, p.~7. \Go{ref-12}{[12] Gouvêa and Webster}. A prime number together with a polynomial. Two polynomials are congruent when their difference is a combination of the two.}
\TermRow{55}{zerlegbare Form}{decomposable form}{V94-580}{1894a, p.~580. Our own rendering. A form that is a product of linear factors with algebraic coefficients.}
\TermRow{56}{Geschlecht (von Formen)}{genus (of forms)}{G71-1483}{1871c, p.~1483. \Go{ref-2}{[2] Mathews}, p.~135; \Go{ref-3}{[3] Smith}, p.~218}
\TermRow{57}{Reciprocitätssatz}{law of reciprocity}{V94-540}{1894a, p.~540. \Go{ref-2}{[2] Mathews}, p.~38; \Go{ref-1}{[1] Reid}, p.~135}
\Subhead{Algebraic functions}
\TermRow{58}{Körper algebraischer Functionen}{field of algebraic functions}{W82-184}{1882a, p.~184. Our own rendering.}
\TermRow{59}{ganze rationale Function}{polynomial}{W82-181}{1882a, p.~181. \Go{ref-7}{[7] Baker}, p.~36; \Go{ref-10}{[10] Whittaker and Watson}, p.~95}
\TermRow{60}{ganze Function von \(z\)}{integral function of \(z\)}{W82-191}{1882a, p.~191. \Go{ref-7}{[7] Baker}, p.~57; \Go{ref-9}{[9] Harkness and Morley}, p.~9. An element of the field that depends integrally on \(z\); not the entire functions of today.}
\TermRow{61}{Punkt; Riemann'sche Fläche}{point; Riemann surface}{W82-236}{1882a, p.~236. \Go{ref-7}{[7] Baker}, p.~4; \Go{ref-9}{[9] Harkness and Morley}, p.~170}
\TermRow{62}{Ordnungszahl}{order number}{W82-239}{1882a, p.~239. Our own rendering.}
\TermRow{63}{Polygon; \(n\)-Eck}{polygon; \(n\)-gon}{W82-241}{1882a, p.~241. \Go{ref-13}{[13] Encyclopedia of Mathematics}, “Riemann-Roch theorem” (\emph{divisor})}
\TermRow{64}{Nulleck}{empty polygon}{W82-241}{1882a, p.~241. Our own rendering.}
\TermRow{65}{Obereck, Untereck}{upper polygon, lower polygon}{W82-248}{1882a, p.~248. Our own rendering. The zeros and the poles of a function.}
\TermRow{66}{Oberideal, Unterideal}{upper ideal, lower ideal}{W82-230}{1882a, p.~230. Our own rendering. Numerator and denominator of a function written as a quotient of ideals.}
\TermRow{67}{Polygonclasse}{polygon class}{W82-249}{1882a, p.~249. Our own rendering. Today a class of divisors.}
\TermRow{68}{Schaar}{family}{W82-250}{1882a, p.~250. Our own rendering. Today a linear system, or a vector space.}
\TermRow{69}{Verzweigungsideal; Verzweigungszahl}{ramification ideal; ramification number}{W82-226}{1882a, p.~226. \Go{ref-13}{[13] Encyclopedia of Mathematics}, “Ramified prime ideal”; \Go{ref-8}{[8] Forsyth}, p.~15 (\emph{branch-point})}
\TermRow{70}{Normalbasis}{normal basis}{W82-257}{1882a, p.~257. Our own rendering. Not what is called so in Galois theory.}
\TermRow{71}{Differential erster Gattung}{differential of the first kind}{W82-270}{1882a, p.~270. \Go{ref-7}{[7] Baker}, p.~16; \Go{ref-8}{[8] Forsyth}, p.~394. The English books of the time speak of integrals.}
\TermRow{72}{Differentialquotient}{differential quotient}{W82-259}{1882a, p.~259. \Go{ref-9}{[9] Harkness and Morley}, p.~13}
\TermRow{73}{Geschlecht des Körpers}{genus of the field}{W82-264}{1882a, p.~264. \Go{ref-10}{[10] Whittaker and Watson}, p.~455; \Go{ref-7}{[7] Baker}, p.~7 (\emph{deficiency})}
\TermRow{74}{Residuum}{residue}{W82-284}{1882a, p.~284. \Go{ref-10}{[10] Whittaker and Watson}, p.~139}
\Subhead{Dual groups and groups}
\TermRow{75}{Dualgruppe}{dual group}{Z97-113}{1897b, p.~113. \Go{ref-13}{[13] Encyclopedia of Mathematics}, “Lattice” (\emph{lattice}). His own name, after the pairs of dual laws. It has nothing to do with the dual group of an Abelian group.}
\TermRow{76}{Modulgesetz; Idealgesetz}{modular law; ideal law}{Z97-115}{1897b, p.~115. \Go{ref-13}{[13] Encyclopedia of Mathematics}, “Modular lattice”. The ideal law is today the distributive law.}
\TermRow{77}{Kern}{kernel}{Z97-104}{1897b, p.~104. Our own rendering. One of the factors, relatively prime to each other, out of which given numbers are built up. Not the kernel of a mapping.}
\TermRow{78}{Kette; Kettengesetz}{chain; chain law}{M00-387}{1900a, p.~387. Our own rendering.}
\TermRow{79}{Stufe}{level}{M00-388}{1900a, p.~388. Our own rendering.}
\TermRow{80}{Hamilton'sche Gruppe}{Hamiltonian group}{G97-549}{1897a, p.~549. \Go{ref-13}{[13] Encyclopedia of Mathematics}, “Hamilton group”. The name comes from this paper.}
\TermRow{81}{Normaltheiler}{normal divisor}{G97-548}{1897a, p.~548. \Go{ref-13}{[13] Encyclopedia of Mathematics}, “Normal subgroup”; \Go{ref-5}{[5] Dickson, \emph{Equations}}, p.~32 (\emph{invariant subgroup})}
\TermRow{82}{eigentlicher Divisor (einer Gruppe)}{proper divisor (of a group)}{U58-440}{1855–1858, p.~440. Our own rendering. In the notes of the 1850s, the same as \emph{Normaltheiler}. Elsewhere “proper divisor” stands for \emph{echter Theiler}.}
\TermRow{83}{Commutator}{commutator}{G97-553}{1897a, p.~553. \Go{ref-13}{[13] Encyclopedia of Mathematics}, “Commutator”}
\TermRow{84}{Abel'sche Gruppe}{Abelian group}{G97-557}{1897a, p.~557. \Go{ref-4}{[4] Dickson, \emph{History}}, p.~81}
\Subhead{Words of the proofs}
\TermRow{85}{Inbegriff}{collection}{O77-27}{1877, p.~27. As in our edition of \emph{Was sind und was sollen die Zahlen?}}
\TermRow{86}{System; Complex}{system; complex}{V94-452}{1894a, p.~452. Both mean a set.}
\TermRow{87}{Schluss von \(n\) auf \(n+1\); vollständige Induction}{inference from \(n\) to \(n+1\); complete induction}{V94-475}{1894a, p.~475. \Go{ref-2}{[2] Mathews}, p.~45 (\emph{mathematical induction})}
\TermRow{88}{Hülfssatz}{lemma}{W82-195}{1882a, p.~195. \Go{ref-2}{[2] Mathews}, p.~43}
\TermRow{89}{partiale Determinante; Unterdeterminante}{minor}{V71-445}{1871b, p.~445. \Go{ref-13}{[13] Encyclopedia of Mathematics}, “Minor”}
\TermRow{90}{Vektor}{vector}{T05-12}{1905, p.~12. \Go{ref-13}{[13] Encyclopedia of Mathematics}, “Vector field”. An operation on functions, not a quantity with a direction.}
\TermRow{91}{Methode der kleinsten Quadrate}{method of least squares}{L01-51}{1901b, p.~51}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the signs of the print. This page explains those that have gone out of use or have a meaning of their own in these writings, and gives today's form. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the left; the prints have them on either side. The notes at the foot of the page are numbered through each piece; in the prints they have stars or numbers that begin again on every page. Words that the print spaces out or sets in italics are in italics here. Titles and signatures keep the wording of the print but not its arrangement on the page. An index that the print sets now as \(i\), now as \(\iota\), is \(\iota\) everywhere. The \emph{Comptes rendus} of 1880 had no Fraktur letters and print \(v\) and \(y\) for the system \(\mathfrak{o}\) and the ideal \(\mathfrak{p}\); here they have Dedekind's own letters.\par
\noindent Quotations in a third language stay in that language in the translation. There a raised \textsf{\textbf{\small\textcolor{Ochre}{Q}}} with a number leads to an English version at the foot of the same page. A small circle in the original text marks a \Go{misprints}{misprint of the first printing}.
Decimal fractions have a comma in the original text and a point in the translation.\par
\Subhead{References to his own writings}
\KSym{O77-4}{1877, p.~4}{D.}{Dirichlet's \emph{Vorlesungen über Zahlentheorie}: in 1877 and 1878 the second edition of 1871, from 1895 on the fourth of 1894. The sections have other numbers in each edition; where the section stands in this reader, the link opens it in the edition that is meant.}
\KSym{D82-1}{1882b, p.~1}{Z.}{The third edition of the same lectures (1879), in the paper of 1882.}
\KSym{O77-6}{1877, p.~6}{B.}{The memoir in French in the \emph{Bulletin}, 1876 and 1877.}
\KSym{D82-1}{1882b, p.~1}{G.}{The paper of 1878 on ideals and higher congruences.}
\KSym{A78-5}{1878, p.~5}{C.}{The paper on higher congruences in the \emph{Journal für die reine und angewandte Mathematik}, vol.~54 (1857), which is not in this volume.}
\Subhead{Numbers and fields}
\KSym{V94-435}{1894a, p.~435}{\(\Omega,\quad R,\quad n\)}{\(\Omega\) is the field that is studied, \(R\) the field of rational numbers, \(n\) the degree of \(\Omega\).}
\KSym{F76-279}{1876, p.~279}{\(\mathfrak{o}\)}{The system of all algebraic integers of the field \(\Omega\), in the paper of 1877 also \(\mathfrak{o}'\) for a smaller order (\Go{en-f-O77-16}{1877, p.~16}). Today often \(\mathcal{O}_\Omega\).}
\KSym{V94-494}{1894a, p.~494}{\(\mathfrak{z}\)}{In the supplement of 1894 the module \([1]\), that is, all the rational integers, today \(\mathbb{Z}\). In the paper with Weber \(\mathfrak{z}\) is the ramification ideal (\Go{en-f-W82-226}{1882a, p.~226}).}
\KSym{V94-454}{1894a, p.~454}{\(A(g',g''\ldots)\)}{The field that comes from \(A\) when the numbers \(g'\), \(g''\ldots\) are adjoined, as today.}
\KSym{V94-471}{1894a, p.~471}{\((B,A)\)}{For fields: the degree of \(B\) with respect to \(A\), the greatest number of elements of \(B\) that are linearly independent over \(A\); \(0\) if there is no greatest number (\Go{en-f-V94-474}{1894a, p.~474}). \(B\) need not contain \(A\). Today \([AB:A]\).}
\KSym{V94-461}{1894a, p.~461}{\(a\varphi,\quad A\varphi,\quad\varphi\psi\)}{A substitution, later a permutation, of a field is written behind the number: \(a\varphi\) is the image of \(a\). Hence \(\varphi\psi\) means first \(\varphi\), then \(\psi\).}
\KSym{O77-7}{1877, p.~7}{\(N(\omega)\)}{The norm, the product of the \(n\) conjugates.}
\KSym{D82-5}{1882b, p.~5}{\(S(\omega)\)}{The trace (\emph{Spur}), the sum of the conjugates, today \(\mathrm{Tr}\).}
\KSym{O77-7}{1877, p.~7}{\(\Delta(\alpha_1,\alpha_2\ldots\alpha_n)\)}{The discriminant of \(n\) numbers, the square of the determinant of their conjugates.}
\KSym{V71-447}{1871b, p.~447}{\(\Delta(\Omega),\quad D\)}{The discriminant of the field, which he calls its \emph{fundamental number}; from 1879 on it is \(D\) (\Go{en-f-V94-538}{1894a, p.~538}).}
\KSym{V94-637}{1894a, p.~637}{\((D,p),\quad(D,m)\)}{For a quadratic field: \(+1\), \(-1\) or \(0\) as the prime number \(p\) splits into two different prime ideals, stays a prime ideal or is the square of one. It is extended to products. Today the Kronecker symbol.}
\KSym{V71-478}{1871b, p.~478}{\(\sum\pm c_1'c_2''\ldots c_n^{(n)}\)}{A determinant, named by its first term.}
\Subhead{Modules}
\KSym{V94-494}{1894a, p.~494}{\([\alpha_1,\alpha_2\ldots\alpha_n]\)}{The module of all sums \(x_1\alpha_1+\cdots+x_n\alpha_n\) with rational integers \(x\). The numbers in the brackets are its basis, also when they are dependent.}
\KSym{V94-495}{1894a, p.~495}{\(\mathfrak{a}>\mathfrak{b},\quad\mathfrak{b}<\mathfrak{a}\)}{\(\mathfrak{a}\) is divisible by \(\mathfrak{b}\): every number of \(\mathfrak{a}\) lies in \(\mathfrak{b}\), today \(\mathfrak{a}\subseteq\mathfrak{b}\). The open side of the sign is turned to the multiple, which is the smaller set, just as \(6\) is greater than its divisor \(3\) while the multiples of \(6\) are part of the multiples of \(3\). The sign also allows \(\mathfrak{a}=\mathfrak{b}\). It first stands in the paper of 1877 (\Go{en-f-O77-16}{1877, p.~16}).}
\KSym{V94-496}{1894a, p.~496}{\(\mathfrak{a}+\mathfrak{b},\quad\mathfrak{a}-\mathfrak{b}\)}{The greatest common divisor, today also \(\mathfrak{a}+\mathfrak{b}\), and the least common multiple, today \(\mathfrak{a}\cap\mathfrak{b}\).}
\KSym{V94-509}{1894a, p.~509}{\((\mathfrak{a},\mathfrak{b})\)}{For modules: the number of classes modulo \(\mathfrak{b}\) into which \(\mathfrak{a}\) falls, today the index \([\mathfrak{a}:\mathfrak{a}\cap\mathfrak{b}]\); \(0\) if there are infinitely many. \(\mathfrak{b}\) need not lie in \(\mathfrak{a}\). First used in 1871 (\Go{en-f-V71-490}{1871b, p.~490}). In the paper with Weber it is the determinant that takes the place of this number, a polynomial in \(z\) (\Go{en-f-W82-201}{1882a, p.~201}).}
\KSym{O77-19}{1877, p.~19}{\(\mathfrak{a}\mathfrak{b},\quad\mathfrak{a}\mu\)}{The product: all sums of products \(\alpha\beta\); and all products \(\alpha\mu\).}
\KSym{D82-25}{1882b, p.~25}{\(\mathfrak{b}:\mathfrak{a},\quad\frac{\mathfrak{b}}{\mathfrak{a}}\)}{The quotient: all numbers \(\eta\) for which \(\mathfrak{a}\eta\) is divisible by \(\mathfrak{b}\).}
\KSym{V94-505}{1894a, p.~505}{\(\mathfrak{a}^0\)}{The order of the module \(\mathfrak{a}\), that is \(\mathfrak{a}:\mathfrak{a}\).}
\KSym{D82-32}{1882b, p.~32}{\(\mathfrak{a}'\)}{The complement of \(\mathfrak{a}\): all numbers \(\eta\) of the field for which every trace \(S(\alpha\eta)\) is an integer, today the dual module with respect to the trace. In the paper with Weber the complementary module to \(\mathfrak{o}\) is \(\mathfrak{e}\) (\Go{en-f-W82-222}{1882a, p.~222}).}
\KSym{D82-28}{1882b, p.~28}{\(((\alpha_\iota)),\quad(r,s)\)}{The system of the \(n\) numbers \(\alpha_1\), \(\alpha_2\ldots\alpha_n\); and, in the same paper, the number \(1\) or \(0\) as \(r\) and \(s\) are equal or not (\Go{en-f-D82-29}{1882b, p.~29}), today \(\delta_{rs}\).}
\Subhead{Ideals and classes}
\KSym{V71-452}{1871b, p.~452}{\(\omega\equiv\omega'\ (\textup{mod.}\ \mathfrak{a})\)}{The difference \(\omega-\omega'\) lies in \(\mathfrak{a}\).}
\KSym{V71-452}{1871b, p.~452}{\(N(\mathfrak{a})\)}{The norm of the ideal, the number of classes modulo \(\mathfrak{a}\).}
\KSym{V71-452}{1871b, p.~452}{\(\mathfrak{i}(\eta),\quad\mathfrak{o}(\eta),\quad\mathfrak{o}\eta\)}{The principal ideal of all integers of the field that are divisible by \(\eta\). The first form is that of 1871; from 1877 on he uses the others (\Go{en-f-O77-10}{1877, p.~10}).}
\KSym{V94-567}{1894a, p.~567}{\(\varphi(\mathfrak{m}),\quad\psi(\mathfrak{m})\)}{The number of classes modulo \(\mathfrak{m}\) that are relatively prime to \(\mathfrak{m}\); \(\psi\) is the older letter (\Go{en-f-F77d-226}{1876, p.~226}).}
\KSym{V94-573}{1894a, p.~573}{\(A,\ B,\ AB,\ O,\ A^{-1}\)}{Classes of ideals, their product, the principal class and the inverse class. The number of classes is \(h\).}
\KSym{N94-277}{1894b, p.~277}{\(\mathfrak{N}(\mathfrak{p})\)}{The norm with respect to a smaller field in place of the rational numbers, the relative norm. In 1895 it is again \(N\) (\Go{en-f-N95b-207}{1895b, p.~207}).}
\KSym{N95b-187}{1895b, p.~187}{\((\mathfrak{p};\mathfrak{m}),\quad(\mathfrak{a};\mathfrak{b})\)}{With a semicolon: the ideal that takes the place of the number \((\mathfrak{a},\mathfrak{b})\) when the modules have the integers of another field as factors, today the module index.}
\Subhead{Algebraic functions, in the paper with Heinrich Weber}
\KSym{W82-206}{1882a, p.~206}{const.}{In an equation: up to a constant factor that is not zero.}
\KSym{W82-241}{1882a, p.~241}{\(\mathfrak{P},\ \mathfrak{A},\ \mathfrak{A}\mathfrak{B},\ \mathfrak{O}\)}{A point; a polygon, that is, a finite collection of points in which a point may occur several times; the polygon that has the points of both; the empty polygon. Today these are effective divisors, written \(P\), \(A\), \(A+B\) and \(0\).}
\KSym{W82-248}{1882a, p.~248}{\(\eta=\frac{\mathfrak{A}}{\mathfrak{B}}\)}{The function \(\eta\) has its zeros in the points of \(\mathfrak{A}\) and its poles in those of \(\mathfrak{B}\). This determines it up to a constant factor. Today \((\eta)=A-B\).}
\KSym{W82-240}{1882a, p.~240}{\(0^r,\quad\infty^r\)}{At a point \(\mathfrak{P}\): a function is zero of order \(r\) there, or infinite of order \(r\).}
\KSym{W82-243}{1882a, p.~243}{\(\mathfrak{Z}_z,\quad\mathrm{w}_z\)}{The ramification polygon of the surface with respect to the variable \(z\), and the number of its points, the ramification number.}
\KSym{W82-250}{1882a, p.~250}{\((\eta_1,\eta_2,\ldots\eta_s),\quad(\mathfrak{A}_1,\mathfrak{A}_2,\ldots\mathfrak{A}_s)\)}{The family of all functions \(c_1\eta_1+\cdots+c_s\eta_s\) with constant \(c\), and the family of the polygons that belong to them, today a linear system.}
\KSym{W82-268}{1882a, p.~268}{\(d\varpi=\frac{\mathfrak{A}}{\mathfrak{B}}\)}{A differential, also given by its zeros and poles. \(dw\) is a differential of the first kind, one without poles (\Go{en-f-W82-270}{1882a, p.~270}).}
\KSym{W82-264}{1882a, p.~264}{\(p\)}{The genus of the field \(\Omega\).}
\Subhead{Groups, dual groups, cubic fields}
\KSym{N94-275}{1894b, p.~275}{\(\Psi\varphi_r\Phi'\)}{All the different products \(\psi\varphi_r\varphi'\), today a double coset.}
\KSym{G97-552}{1897a, p.~552}{\([\varphi,\psi,\chi\ldots]\)}{The group generated by the elements in the brackets.}
\KSym{M00-402}{1900a, p.~402}{\((\mathfrak{a},\mathfrak{b}),\quad(A,B)\)}{For groups: the number of different cosets \(A\beta\) with \(\beta\) in \(B\), today \([B:A\cap B]\). In the paper on cubic fields and in the notes on characters the groups have Latin letters (\Go{en-f-C00-77}{1900b, p.~77}, \Go{en-f-N31-407}{XLII, p.~407}). For groups the first letter names the group that is divided out; for modules it is the second.}
\KSym{N31-401}{XLII, p.~401}{\(A|B\)}{In the notes on characters: the greatest common divisor of two groups, their intersection. In 1900 he writes the intersection of two groups as \(\mathfrak{a}+\mathfrak{b}\) (\Go{en-f-M00-401}{1900a, p.~401}): a subgroup is a \emph{divisor} of the group, while a part of a module is a \emph{multiple} of it.}
\KSym{Z97-106}{1897b, p.~106}{\((1,0),\ (12,0),\ (1234,0)\)}{Given numbers, and the greatest common divisor of the first two and of all four of them.}
\KSym{Z97-109}{1897b, p.~109}{\(\alpha+\beta,\quad\alpha-\beta\)}{The two operations of a dual group, today the join and the meet of a lattice. The letter \(A\) stands for the fundamental laws that hold for them. \(\alpha>\beta\) means that \(\alpha+\beta=\beta\) and \(\alpha-\beta=\alpha\) (\Go{en-f-Z97-119}{1897b, p.~119}).}
\KSym{M00-374}{1900a, p.~374}{\(\mathfrak{a}',\ \mathfrak{a}_1,\ \mathfrak{d}'''',\ \mathfrak{d}_4\) and so on}{The 28 modules that come from three modules \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\). An upper accent and the lower index of the same number belong together: each formula turns into the other when \(+\) and \(-\) change places.}
\KSym{C00-42}{1900b, p.~42}{\(\partial,\quad\Theta,\quad\varrho\)}{A rational number that is no cube, its real cube root, and a root of \(\varrho^2+\varrho+1=0\).}
\KSym{C00-62}{1900b, p.~62}{\(\left(\frac{\omega}{\pi}\right)\)}{In the paper on cubic fields: the cubic character of \(\omega\) with respect to the prime \(\pi\), a power of \(\varrho\).}
\KSym{T05-12}{1905, p.~12}{\(d,\quad d\varphi\)}{In the paper of 1905 \(d\) is a \emph{vector}: an operation that takes every function \(\varphi\) to a function \(d\varphi\) and obeys the rules of differentiation, today a vector field or derivation.}

\clearpage\Drop{misprints}{0}{Misprints of the first printings}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the first printings}
\noindent The original text follows the first printings, misprints included. A small circle in the text marks a misprint and leads to this list. The translation gives the corrected reading. A few of them are slips of the pen of Dedekind himself. The misprints in formulas, numbers and references were looked up in the collected works of 1930--1932, 60 of them in all, on the pages that the collected works contain. Twenty-four are still there; the notes say which. The spelling of the time is no misprint. Not listed are a few commas and semicolons that are only superfluous.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.13\linewidth][l]{Page}\makebox[.29\linewidth][l]{Print}\makebox[.28\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{d058}{G64-123}{1864, p.~123}{1841}{1851}{corrected so in the \emph{Werke}}
\Mis{d106}{V71-428}{1871b, p.~428}{Körper welche}{Körper, welche}{}
\Mis{d107}{V71-430}{1871b, p.~430}{\(\partial H_s\)}{\(\partial h_s\)}{}
\Mis{d108}{V71-436}{1871b, p.~436}{umittelbar}{unmittelbar}{}
\Mis{d109}{V71-443}{1871b, p.~443}{Theiler von \(\mathfrak{a}\) und \(\mathfrak{b}\)}{Theiler \(\mathfrak{d}\) von \(\mathfrak{a}\) und \(\mathfrak{b}\)}{}
\Mis{d110}{V71-444}{1871b, p.~444}{Modul}{Moduls}{}
\Mis{d111}{V71-461}{1871b, p.~461}{\(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\) theilbar}{\(\mathfrak{p}\), \(\mathfrak{p}'\), \(\mathfrak{p}''\ldots\) theilbar}{}
\Mis{d112}{V71-477}{1871b, p.~477}{nur auf einzige Art}{nur auf eine einzige Art}{}
\Mis{d113}{V71-486}{1871b, p.~486}{eine ganze rationale \(t\)}{eine ganze rationale Zahl \(t\)}{}
\Mis{d114}{V71-486}{1871b, p.~486}{\(\mathfrak{i}(\mathfrak{p})=\mathfrak{p}^2\)}{\(\mathfrak{i}(p)=\mathfrak{p}^2\)}{}
\Mis{d059}{G71-1484}{1871c, p.~1484}{das}{dass}{}
\Mis{d024}{F76-279}{1876, p.~279}{\(\varepsilon x\)}{\(\varepsilon\alpha\)}{}
\Mis{d025}{F76-282}{1876, p.~282}{integri}{integris}{}
\Mis{d026}{F76-282}{1876, p.~282}{Vrastislaviæ}{Vratislaviæ}{}
\Mis{d165}{F76-282}{1876, p.~282}{à chaque classe principale correspond}{à chaque classe correspond}{every class has such a system of forms, not the principal class alone}
\Mis{d027}{F76-284}{1876, p.~284}{l'une où dans l'autre}{l'une ou dans l'autre}{}
\Mis{d028}{F76-286}{1876, p.~286}{par un nombre du système \(\mathfrak{a}\)}{par un nombre du système \(\mathfrak{o}\)}{}
\Mis{d029}{F76-287}{1876, p.~287}{nn}{un}{}
\Mis{d030}{F77a-21}{1876, p.~21}{\((\beta_1)\), as the name of the row}{\((\beta_r)\)}{the text calls the row \((\beta_r)\) afterwards}
\Mis{d031}{F77a-25}{1876, p.~25}{\([\beta_1,\beta_2,\ldots,\beta_n]\)}{\([\beta_1,\beta_2,\ldots,\beta_\nu]\)}{}
\Mis{d032}{F77a-25}{1876, p.~25}{au module \(\mathfrak{b}\)}{au module \(\mathfrak{m}\)}{}
\Mis{d033}{F77a-25}{1876, p.~25}{dans lequel \(y\) prend}{dans lequel \(y_\nu\) prend}{}
\Mis{d035}{F77a-27}{1876, p.~27}{\(z_\nu'\) et \(z_\nu''\) sont \(>a_\nu^{(\nu)}\)}{\(z_\nu'\) et \(z_\nu''\) sont \(<a_\nu^{(\nu)}\)}{}
\Mis{d034}{F77a-27}{1876, p.~27}{\([\beta_1,\beta_2,\ldots,\beta_n]\)}{\([\beta_1,\beta_2,\ldots,\beta_\nu]\)}{}
\Mis{d036}{F77a-30}{1876, p.~30}{\(\sum e_1'e_2''\ldots e_n^{(n)}\)}{\(\sum\pm e_1'e_2''\ldots e_n^{(n)}\)}{}
\Mis{d037}{F77a-38}{1876, p.~38}{\(k_\nu^{(\mu)}\alpha_\mu\)}{\(k_\sigma^{(\mu)}\alpha_\mu\)}{}
\Mis{d038}{F77a-38}{1876, p.~38}{\(\alpha_3=9\omega_2-3\omega_2\)}{\(\alpha_3=9\omega_1-3\omega_2\)}{}
\Mis{d039}{F77a-40}{1876, p.~40}{\(q_1=1\)}{\(q_1'=1\)}{}
\Mis{d040}{F77a-41}{1876, p.~41}{\(K_{2,3}=k_2'k_2^{\text{IV}}-k_1^{\text{IV}}k_2'\)}{\(K_{2,3}=k_1'k_2^{\text{IV}}-k_1^{\text{IV}}k_2'\)}{}
\Mis{d041}{F77b-72}{1876, p.~72}{la théorie de nombres rationnels}{la théorie des nombres rationnels}{}
\Mis{d175}{F77b-75}{1876, p.~75}{Dans chacune de ces dix relations}{Dans chacune de ces neuf relations}{there are nine; still so in the \emph{Werke}}
\Mis{d042}{F77b-87}{1876, p.~87}{consiste}{consistent}{}
\Mis{d166}{F77b-88}{1876, p.~88}{\([21,-17-\theta]\)}{\([21,-17+\theta]\)}{corrected so in the \emph{Werke}}
\Mis{d043}{F77c-148}{1876, p.~148}{\(\alpha\alpha'+\beta\beta'\), et \(\alpha'\) et \(\beta'\) étant}{\(\alpha\alpha'+\beta\beta'\), \(\alpha'\) et \(\beta'\) étant}{}
\Mis{d044}{F77c-152}{1876, p.~152}{produisent}{reproduisent}{}
\Mis{d045}{F77c-161}{1876, p.~161}{\(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_r\)}{\(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_n\)}{}
\Mis{d046}{F77c-162}{1876, p.~162}{toutes les valeurs rationnelles}{toutes les valeurs rationnelles entières}{}
\Mis{d047}{F77d-209}{1876, p.~209}{et du nombre \(\eta\), et nous le désignerons}{et du nombre \(\eta\), nous le désignerons}{}
\Mis{d048}{F77d-214}{1876, p.~214}{d'après 1°}{d'après 3°}{}
\Mis{d049}{F77d-219}{1876, p.~219}{\(\sigma=\omega\left(\frac{\nu}{\mu}\right)\)}{\(\sigma=\omega\left(\frac{\nu}{\mu}\right)^s\)}{}
\Mis{d051}{F77d-220}{1876, p.~220}{multiple de \(\mathfrak{o}\) et \(\mathfrak{o}\nu\)}{multiple de \(\mathfrak{o}\mu\) et \(\mathfrak{o}\nu\)}{}
\Mis{d050}{F77d-220}{1876, p.~220}{qne}{que}{}
\Mis{d052}{F77d-228}{1876, p.~228}{le diviseur \(\mathfrak{a}\) de \(\mathfrak{a}\)}{le diviseur \(\mathfrak{a}'\) de \(\mathfrak{a}\)}{}
\Mis{d053}{F77d-232}{1876, p.~232}{Les \(m\) facteurs}{Les \(m-1\) facteurs}{}
\Mis{d054}{F77d-234}{1876, p.~234}{\(\theta^r(1-\theta^{r-s})\)}{\(\theta^r(1-\theta^{s-r})\)}{}
\Mis{d055}{F77d-235}{1876, p.~235}{\(x_1\), \(x_2\), \(\ldots\), \(x_m\)}{\(x_1\), \(x_2\), \(\ldots\), \(x_{m-1}\)}{}
\Mis{d056}{F77d-235}{1876, p.~235}{\(f\geqq a\)}{\(f\leqq a\)}{}
\Mis{d057}{F77d-236}{1876, p.~236}{\(k^f\equiv1\pmod{m}\)}{\(h^f\equiv1\pmod{m}\)}{}
\Mis{d167}{O77-8}{1877, p.~8}{zugleich heisst \(\gamma\) ein Theiler von \(\alpha\)}{zugleich heisst \(\beta\) ein Theiler von \(\alpha\)}{still so in the \emph{Werke}}
\Mis{d082}{O77-30}{1877, p.~30}{\(AC'=O'\)}{\(A'C'=O'\)}{still so in the \emph{Werke}}
\Mis{d083}{O77-40}{1877, p.~40}{nur auf einzige Weise}{nur auf eine einzige Weise}{still so in the \emph{Werke}}
\Mis{d084}{O77-48}{1877, p.~48}{relle}{reelle}{}
\Mis{d001}{A78-14}{1878, p.~14}{so müsste wenn}{so müsste, wenn}{}
\Mis{d002}{A78-23}{1878, p.~23}{IV}{IV.}{}
\Mis{d003}{A78-25}{1878, p.~25}{\(\varphi(\alpha)\equiv 0\pmod{p}\)}{\(\varphi(\alpha)\equiv 0\pmod{\mathfrak{p}}\)}{}
\Mis{d136}{VW79-VII}{1880a, p.~VII}{vorzuenhmen}{vorzunehmen}{}
\Mis{d090}{S80-154}{1880c, p.~154}{abgeschen}{abgesehen}{}
\Mis{d091}{S80-154}{1880c, p.~154}{von dem Factor \(z\)}{von dem Factor \(2\)}{}
\Mis{d092}{S80-155}{1880c, p.~155}{cette exclusion du nombre \(z\)}{cette exclusion du nombre \(2\)}{}
\Mis{d094}{S80-155}{1880c, p.~155}{superflu et inévitable}{superflu et évitable}{}
\Mis{d093}{S80-155}{1880c, p.~155}{\(-79,\,-51,\,35\)}{\(-79,\,-57,\,35\)}{still so in the \emph{Werke}}
\Mis{d138}{W82-188}{1882a, p.~188}{\(y_{h,\iota}'y_{\iota,\iota'}'\eta_{\iota'}\)}{\(y_{h,\iota}'y_{\iota,\iota'}\eta_{\iota'}\)}{}
\Mis{d137}{W82-188}{1882a, p.~188}{\(b_0'\zeta^{e-1}\)}{\(b_1'\zeta^{e-1}\)}{still so in the \emph{Werke}}
\Mis{d139}{W82-198}{1882a, p.~198}{Sind die einzelnen Functionen eines solchen Products}{Sind die einzelnen Factoren eines solchen Products}{the \emph{Werke} keep the word}
\Mis{d140}{W82-205}{1882a, p.~205}{\(a_{rr}\beta_r\)}{\(a_{r,r}\beta_r\)}{}
\Mis{d141}{W82-206}{1882a, p.~206}{\(\sum\pm b_{1,1}b_{2,2}\ldots b_{n,n}\)}{\(\sum\pm b_{1,1}b_{2,2}\ldots b_{s,s}\)}{still so in the \emph{Werke}}
\Mis{d142}{W82-211}{1882a, p.~211}{durch ein Primideal theilbar ist}{durch ein Primideal \(\mathfrak{p}\) theilbar ist}{still so in the \emph{Werke}}
\Mis{d143}{W82-212}{1882a, p.~212}{\(c_1x_{k,1}+c_2x_{k,2}+\cdots+c_kx_{k,n}\)}{\(c_1x_{k,1}+c_2x_{k,2}+\cdots+c_nx_{k,n}\)}{still so in the \emph{Werke}}
\Mis{d144}{W82-218}{1882a, p.~218}{\(x'=S(\eta\alpha_\iota)\)}{\(x_\iota'=S(\eta\alpha_\iota)\)}{still so in the \emph{Werke}}
\Mis{d145}{W82-219}{1882a, p.~219}{\(\sum\alpha_\iota\alpha_{\iota'}=\sigma\)}{\(\sum\alpha_\iota\alpha_\iota'=\sigma\)}{the prime belongs to the letter, not to the index}
\Mis{d168}{W82-220}{1882a, p.~220}{\(\frac{\partial^2D}{\partial e_{r,\iota}\partial e_{s,\iota'}}\)}{\(\frac{\partial^2D}{\partial e_{r,\iota}\partial e_{\iota',s}}\)}{the quantities \(e_{r,s}\) are differentiated here as \(n^2\) independent ones; as printed, the sum would be zero; still so in the \emph{Werke}}
\Mis{d146}{W82-221}{1882a, p.~221}{\(n\theta^{n-1}+(n-1)a_1\theta^{n-1}\)}{\(n\theta^{n-1}+(n-1)a_1\theta^{n-2}\)}{still so in the \emph{Werke}}
\Mis{d147}{W82-227}{1882a, p.~227}{4., for the second time}{5.}{}
\Mis{d148}{W82-230}{1882a, p.~230}{\(\frac{N(\mathfrak{a})}{N(\mathfrak{b})}\)}{\(\frac{N(\mathfrak{b})}{N(\mathfrak{a})}\)}{the fraction stands upside down}
\Mis{d149}{W82-231}{1882a, p.~231}{\(c_{r-1}\varrho^{-s+r}\)}{\(c_{r-1}\varrho^{-s+r-1}\)}{still so in the \emph{Werke}}
\Mis{d150}{W82-255}{1882a, p.~255}{sämmmtlichen}{sämmtlichen}{}
\Mis{d151}{W82-265}{1882a, p.~265}{\(f(\alpha')=a^{n-1}F(\alpha,\beta)\)}{\(f(\alpha')=a_0^{n-1}F(\alpha,\beta)\)}{still so in the \emph{Werke}}
\Mis{d152}{W82-285}{1882a, p.~285}{§ 23, 10.}{§ 23, 8.}{§ 23 has nine numbers; still so in the \emph{Werke}}
\Mis{d169}{W82-288}{1882a, p.~288}{Die Residuen eines Integrals}{Die Residuen eines Differentials}{still so in the \emph{Werke}}
\Mis{d016}{D82-4}{1882b, p.~4}{\(\alpha_{r,s}\)}{\(a_{r,s}\)}{}
\Mis{d017}{D82-12}{1882b, p.~12}{\(u_2x_2+\ldots u_mx_m\)}{\(u_2x_2+\ldots+u_mx_m\)}{}
\Mis{d018}{D82-20}{1882b, p.~20}{jede beliebige der Zahlen \(0\), \(1\), \(2\ldots(r-1)\);}{jede beliebige der Zahlen \(0\), \(1\), \(2\ldots(r-1)\) ist;}{so in the \emph{Werke}}
\Mis{d019}{D82-22}{1882b, p.~22}{\(\eta_0=s_0+s_1\beta_1+\ldots\)}{\(\eta_0=s_0\beta_0+s_1\beta_1+\ldots\)}{}
\Mis{d021}{D82-33}{1882b, p.~33}{§. 8, (10)}{§. 8, (13)}{corrected so in the \emph{Werke}}
\Mis{d020}{D82-33}{1882b, p.~33}{\(((\alpha_\iota)\)}{\(((\alpha_\iota))\)}{}
\Mis{d022}{D82-40}{1882b, p.~40}{füheren}{früheren}{}
\Mis{d023}{D82-42}{1882b, p.~42}{a semicolon}{a colon}{}
\Mis{d060}{G92-32}{1892a, p.~32}{des Produktes \(AB\) d. h.}{des Produktes \(AB\), d. h.}{}
\Mis{d061}{G92-35}{1892a, p.~35}{(nothing)}{a full stop}{}
\Mis{d062}{G92-37}{1892a, p.~37}{von drei Gliedern \(\alpha_r\), \(\alpha_s\), \(\alpha\)}{von drei Gliedern \(\alpha_r\), \(\alpha_s\), \(\alpha_t\)}{}
\Mis{d115}{V94-459}{1894a, p.~459}{eines Körpers \(A\) durch welche}{eines Körpers \(A\), durch welche}{}
\Mis{d116}{V94-461}{1894a, p.~461}{verschieden Da nun}{verschieden. Da nun}{}
\Mis{d117}{V94-469}{1894a, p.~469}{\(a_{n,s}x_s=0\)}{\(a_{n,s}x_n=0\)}{}
\Mis{d118}{V94-470}{1894a, p.~470}{\((\omega\omega_s)\omega_t\)}{\((\omega_r\omega_s)\omega_t\)}{}
\Mis{d119}{V94-479}{1894a, p.~479}{\(\varphi^{-1}\varphi\)}{\(\varphi^{-1}\varphi'\)}{}
\Mis{d120}{V94-483}{1894a, p.~483}{\((x_n\pi')(\alpha_n\pi')\)}{\((x_n\pi')(\alpha_n\pi\pi')\)}{}
\Mis{d121}{V94-486}{1894a, p.~486}{enthalten sind so folgt}{enthalten sind, so folgt}{}
\Mis{d122}{V94-492}{1894a, p.~492}{u. s. w}{u. s. w.}{}
\Mis{d123}{V94-506}{1894a, p.~506}{d h.}{d. h.}{}
\Mis{d124}{V94-508}{1894a, p.~508}{ihre Differenz \(\alpha-\beta\) im \(\mathfrak{m}\) enthalten}{ihre Differenz \(\alpha-\beta\) in \(\mathfrak{m}\) enthalten}{}
\Mis{d125}{V94-510}{1894a, p.~510}{und \(\beta\) ein Restsystem von \(\mathfrak{b}\)}{und \(\beta'\) ein Restsystem von \(\mathfrak{b}\)}{}
\Mis{d127}{V94-516}{1894a, p.~516}{\((\mathfrak{n},\mathfrak{a}+\mathfrak{b})=\cdots=a\)}{\((\mathfrak{n},\mathfrak{a}+\mathfrak{b})=\cdots=a,\)}{}
\Mis{d126}{V94-516}{1894a, p.~516}{das}{dass}{}
\Mis{d128}{V94-524}{1894a, p.~524}{d, h.}{d. h.}{}
\Mis{d129}{V94-561}{1894a, p.~561}{mau}{man}{}
\Mis{d130}{V94-574}{1894a, p.~574}{ganze Coordinaten \(h_1\), \(h_2\cdots+h_n\)}{ganze Coordinaten \(h_1\), \(h_2\ldots h_n\)}{}
\Mis{d131}{V94-586}{1894a, p.~586}{\(c_{r,\iota}\beta_\iota\)}{\(c_{\iota,\iota'}\beta_{\iota'}\)}{corrected so in the \emph{Werke}}
\Mis{d132}{V94-606}{1894a, p.~606}{angehören da nun}{angehören; da nun}{}
\Mis{d133}{V94-609}{1894a, p.~609}{solches}{solche}{}
\Mis{d170}{V94-611}{1894a, p.~611}{deren Grade (§ 179)}{deren Grade (§ 180)}{corrected so in the \emph{Werke}}
\Mis{d171}{V94-623}{1894a, p.~623}{\(\eta_2\equiv-1\), \(\eta_3\equiv0\)}{\(\eta_2\equiv1\), \(\eta_3\equiv0\)}{still so in the \emph{Werke}}
\Mis{d134}{V94-623}{1894a, p.~623}{Das}{Dass}{}
\Mis{d135}{V94-652}{1894a, p.~652}{zuuächst}{zunächst}{}
\Mis{d076}{N94-273}{1894b, p.~273}{für jede in \(\mathfrak{o}\) enthaltenen Zahl \(\omega\)}{für jede in \(\mathfrak{o}\) enthaltene Zahl \(\omega\)}{}
\Mis{d077}{N95a-107}{1895a, p.~107}{Modul \(\mathfrak{m}\) der aus ganzen}{Modul \(\mathfrak{m}\), der aus ganzen}{}
\Mis{d078}{N95a-110}{1895a, p.~110}{denselbeu}{denselben}{}
\Mis{d079}{N95b-200}{1895b, p.~200}{Hüfssatz}{Hülfssatz}{}
\Mis{d080}{N95b-202}{1895b, p.~202}{\(c_\nu^{(\nu)}\alpha_\nu\sigma\)}{\(c_\nu^{(\nu)}\alpha_\nu\sigma_\nu\)}{still so in the \emph{Werke}}
\Mis{d081}{N95b-206}{1895b, p.~206}{\(a_2^{(\nu)}=b_\nu c_{\nu,2}\)}{\(a_2^{(\nu)}=b_\nu^{(\nu)}c_{\nu,2}\)}{}
\Mis{d172}{N95b-207}{1895b, p.~207}{\(B_\sigma=qY_\sigma\)}{\(zB_\sigma=qY_\sigma\)}{still so in the \emph{Werke}}
\Mis{d153}{Z97-104}{1897b, p.~104}{da \(a\) zufolge 1}{da \(a\) zufolge (1)}{}
\Mis{d154}{Z97-107}{1897b, p.~107}{a comma}{a full stop}{}
\Mis{d176}{Z97-109}{1897b, p.~109}{Die vier Doppelgesetze (1), (2)}{Die beiden Doppelgesetze (1), (2)}{a double law is a pair such as \((1')\), \((1'')\)}
\Mis{d155}{Z97-109}{1897b, p.~109}{so aus daß}{so aus, daß}{}
\Mis{d156}{Z97-115}{1897b, p.~115}{gilt mag}{gilt, mag}{}
\Mis{d157}{Z97-122}{1897b, p.~122}{Multiplikation Division}{Multiplikation, Division}{}
\Mis{d158}{Z97-124}{1897b, p.~124}{\((\beta\ \varepsilon)' +\)}{\((\beta + \varepsilon)'\)}{the sign has slipped out of the bracket}
\Mis{d159}{Z97-124}{1897b, p.~124}{\(\gamma_1=0\) \(\gamma_2=\gamma\)}{\(\gamma_1=0\), \(\gamma_2=\gamma\)}{}
\Mis{d160}{Z97-128}{1897b, p.~128}{den obigen Gesetzen \(\mathfrak{G}\)}{den obigen Gesetzen \(G\)}{}
\Mis{d161}{Z97-130}{1897b, p.~130}{dadurch charakterisiert ist daß}{dadurch charakterisiert ist, daß}{}
\Mis{d163}{Z97-139}{1897b, p.~139}{Satze (S. 132) daß}{Satze (S. 132), daß}{}
\Mis{d162}{Z97-139}{1897b, p.~139}{\(\sigma_1=0\) \(\sigma_2=\sigma\)}{\(\sigma_1=0\), \(\sigma_2=\sigma\)}{}
\Mis{d164}{Z97-144}{1897b, p.~144}{\((a+\beta_1,\beta_2)\)}{\((\alpha+\beta_1,\beta_2)\)}{}
\Mis{d173}{M00-378}{1900a, p.~378}{nach den Sätzen V und III}{nach den Sätzen V und II}{still so in the \emph{Werke}}
\Mis{d065}{M00-388}{1900a, p.~388}{in neun verschiedenen Stufen}{in neun verschiedene Stufen}{}
\Mis{d066}{M00-391}{1900a, p.~391}{Modulgesetzt}{Modulgesetz}{}
\Mis{d068}{M00-395}{1900a, p.~395}{uächster}{nächster}{}
\Mis{d067}{M00-395}{1900a, p.~395}{vou}{von}{}
\Mis{d069}{M00-397}{1900a, p.~397}{ein nächster Theiler \(\mathfrak{b}\)}{ein nächster Theiler von \(\mathfrak{b}\)}{}
\Mis{d070}{M00-397}{1900a, p.~397}{einer Kette \(\mathfrak{K}\)}{einer Kette \(\mathfrak{H}\)}{still so in the \emph{Werke}}
\Mis{d072}{M00-400}{1900a, p.~400}{\(S_1'\), \(S_2'\), \(S_3'\) aber}{\(S_1'\), \(S_2'\), \(S_3'\), aber}{}
\Mis{d071}{M00-400}{1900a, p.~400}{(27), (28) (32) und (56)}{(27), (28), (32) und (56)}{}
\Mis{d004}{C00-51}{1900b, p.~51}{so folgt dass}{so folgt, dass}{}
\Mis{d005}{C00-71}{1900b, p.~71}{Zahlen \(\mu\) welche}{Zahlen \(\mu\), welche}{}
\Mis{d006}{C00-72}{1900b, p.~72}{In zweiten Falle}{Im zweiten Falle}{}
\Mis{d007}{C00-75}{1900b, p.~75}{(S. 70), die Existenz}{(S. 70) die Existenz}{}
\Mis{d008}{C00-83}{1900b, p.~83}{so so wird}{so wird}{}
\Mis{d009}{C00-94}{1900b, p.~94}{\(\nu'\varrho\)}{\(\nu\varrho\)}{the \emph{Werke} keep it, with a note by the editor}
\Mis{d010}{C00-95}{1900b, p.~95}{die Formenklasse \(F_{\pi'}\)}{die Formenklasse \(\mathfrak{F}_{\pi'}\)}{}
\Mis{d011}{C00-103}{1900b, p.~103}{aus der Definition das kubischen Charakters}{aus der Definition des kubischen Charakters}{}
\Mis{d012}{C00-111}{1900b, p.~111}{\((1+2.2^{-2s}(\,S[\alpha,\beta]\)}{\((1+2.2^{-2s})\,S[\alpha,\beta]\)}{}
\Mis{d013}{C00-111}{1900b, p.~111}{\((1+3.3^{-2s}(\,S[\alpha,\beta]\)}{\((1+3.3^{-2s})\,S[\alpha,\beta]\)}{}
\Mis{d014}{C00-116}{1900b, p.~116}{die Gleichung.}{die Gleichung}{}
\Mis{d015}{C00-123}{1900b, p.~123}{Gesellchaft}{Gesellschaft}{}
\Mis{d085}{P01-8}{1901a, p.~8}{diesen Körper \(A\)}{diesen Körper \(A_1\)}{}
\Mis{d086}{P01-10}{1901a, p.~10}{\(\geqq2(A'\,A)\)}{\(\geqq2(A',A)\)}{}
\Mis{d087}{P01-10}{1901a, p.~10}{\((A'\,A)\geqq m\)}{\((A',A)\geqq m\)}{}
\Mis{d088}{P01-13}{1901a, p.~13}{in § 2 erwähnten Satze}{in § 1 erwähnten Satze}{}
\Mis{d089}{P01-15}{1901a, p.~15}{\(u_{n+1}^{p(n+1,\varepsilon}\)}{\(u_{n+1}^{p(n+1,\varepsilon)}\)}{}
\Mis{d063}{L01-49}{1901b, p.~49}{Elemente \(x\). \(y\), \(z\ldots\)}{Elemente \(x\), \(y\), \(z\ldots\)}{}
\Mis{d064}{L01-52}{1901b, p.~52}{\(V\), \(V'\), \(V',\ldots\)}{\(V\), \(V'\), \(V'',\ldots\)}{}
\Mis{d095}{T05-4}{1905, p.~4}{\(AX_r^2+B_rX_rY_r\)}{\(A_rX_r^2+B_rX_rY_r\)}{}
\Mis{d096}{T05-13}{1905, p.~13}{von \(\Phi\) in in sich selbst}{von \(\Phi\) in sich selbst}{}
\Mis{d097}{T05-15}{1905, p.~15}{die \(r\) Funktionen \(\lambda_r\)}{die \(n\) Funktionen \(\lambda_r\)}{}
\Mis{d098}{T05-16}{1905, p.~16}{so so erhält man}{so erhält man}{}
\Mis{d099}{T05-20}{1905, p.~20}{\(y_r\frac{\partial\varphi}{\partial x_r}\)}{\(y_r\frac{\partial\varphi}{\partial y_r}\)}{}
\Mis{d100}{T05-20}{1905, p.~20}{Größe \(F_{r,s}\), symmetrisch}{Größe \(F_{r,s}\) symmetrisch}{}
\Mis{d101}{T05-22}{1905, p.~22}{\(y_rdx_r\)}{\(y_rd_rx_r\)}{}
\Mis{d102}{T05-25}{1905, p.~25}{\(d_r''H_r''\)}{\(d_r''H''\)}{still so in the \emph{Werke}}
\Mis{d103}{T05-28}{1905, p.~28}{den Koeffizient \(1\)}{den Koeffizienten \(1\)}{}
\Mis{d104}{T05-34}{1905, p.~34}{\(d_r\delta_rF_r\)}{\(d_r\delta F_r\)}{}
\Mis{d174}{N31-373}{XXXVIII, p.~373}{Aus der ersteren dieser Folgerungen}{Aus der ersteren dieser Kongruenzen}{}
\Mis{d073}{N31-396}{XLI, p.~396}{stets und nur dann verschwindet}{stets und nur dann nicht verschwindet}{by theorem 5 the character is different from zero then}
\Mis{d074}{N31-396}{XLI, p.~396}{stets und nur dann verschwindet}{stets und nur dann nicht verschwindet}{}
\Mis{d075}{N31-407}{XLII, p.~407}{des Hauptcharakters der Gruppe sind}{des Hauptcharakters der Gruppe \(H\) sind}{}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They say what became of the questions that Dedekind left open and of the work that he promised, and they give the later places that we have looked up. Several of them we owe to the remarks that Emmy Noether and Øystein Ore added to his papers in the collected works; the volume and the page are given each time.\par
\KSym{F76-278}{1876, p.~278}{Euclid VII, 32}{In Heiberg's edition of Euclid this is Proposition~30 of Book~VII. Gauss, too, cites it as~32 (\emph{Disquisitiones Arithmeticae}, art.~14).}
\Subhead{Groups}
\KSym{U58-442}{1855–1858, p.~442}{Groups whose order is a power of a prime}{That such a group always has an element of order \(p\) which commutes with all the others was first printed by L.~Sylow in 1872 (\href{https://doi.org/10.1007/BF01442913}{Math.\ Ann.\ 5, 584--594}, p.~588). In Dedekind's notes it stands at least fourteen years earlier. The theorem before it, that a group whose order is divisible by \(p\) has an element of order \(p\), is Cauchy's. Dedekind calls his proof an attempt, but it is complete.}
\KSym{G97-551}{1897a, p.~551}{Hamilton's quaternions}{The paper that he promises here never came. What he had found in February 1886 he told Frobenius ten years later, in his letters of 25~March, 3~April and 6~April 1896 (\emph{Werke}~II, pp.~420--425). To every finite group he formed a determinant. For the quaternion group it is the product of four linear factors and the square of a sum of four squares, and this sum splits in its turn when Hamilton's quaternions are allowed as coefficients. He wrote that he felt clearly he would get nothing done here, and that he would be very glad if Frobenius went into these things. Frobenius did, and in the same year he founded the theory of group characters. T.~Hawkins has told the story (\href{https://doi.org/10.1007/BF00411808}{Arch.\ Hist.\ Exact Sci.\ 7 (1971), 142--170}, and \href{https://doi.org/10.1007/BF00357245}{12 (1974), 217--243}).}
\KSym{N31-382}{XXXIX, p.~382}{Which biquadratic fields lie in a quaternion field?}{Here the edition of 1931 goes on with a calculation of 14~February 1886, joined together by the editor in words of his own. We leave it out and give the result. The biquadratic field \(R(\sqrt a,\sqrt b)\) lies in a quaternion field exactly when there is a number \(m\) with
\[m=ar^2-z^2=z_1^2-bs^2=bt^2-ap^2,\]
all of them rational. E.~Witt published a criterion in 1936: the forms \(ax^2+by^2+abz^2\) and \(x^2+y^2+z^2\) must be equivalent over the rational numbers (\href{https://doi.org/10.1515/crll.1936.174.237}{J.\ reine angew.\ Math.\ 174, 237--245}, p.~244). The two conditions say the same thing. Witt also proves Dedekind's statement that one gets all the fields from a single one by means of the factor \(r\) (\Go{en-f-G97-552}{1897a, p.~552}), and his example is the field of Dedekind, which he calls the first in history.}
\Subhead{Modules and dual groups}
\KSym{V94-499}{1894a, p.~499}{The laws of these groups}{They are the subject of the papers of 1897 and 1900 (\Go{en-f-Z97-103}{1897b, p.~103}, \Go{en-f-M00-371}{1900a, p.~371}). What he calls a dual group is now a \emph{lattice}, and one in which the module law holds is a modular lattice. G.~Birkhoff, whose word this is, built up the theory again (\href{https://doi.org/10.1017/S0305004100011464}{Proc.\ Cambridge Philos.\ Soc.\ 29 (1933), 441--464}); it was O.~Ore who then told him of Dedekind's papers. With four modules instead of three the group is infinite, and there is no general method to decide whether two expressions stand for the same element (C.~Herrmann, \href{https://doi.org/10.1007/BF01455951}{Math.\ Ann.\ 265 (1983), 513--527}).}
\KSym{Z97-147}{1897b, p.~147}{18 and 166}{Both numbers are right. They are now called Dedekind numbers and are mostly given with two more elements, a smallest and a greatest one: 20 and 168. For five, six, seven, eight and nine elements the numbers are known too, the last since 2023 (C.~Jäkel, \href{https://doi.org/10.1016/j.jaca.2023.100006}{J.\ Comput.\ Algebra 6--7 (2023), 100006}; L.~Van Hirtum and others, \href{https://doi.org/10.1145/3674147}{ACM Trans.\ Reconfigurable Technol.\ Syst.\ 17 (2024)}; the list is \href{https://oeis.org/A000372}{OEIS A000372}). An expression from which they could be calculated quickly has not been found.}
\KSym{M00-382}{1900a, p.~382}{The proof that he leaves out}{It can be supplied in a few lines. The coefficients of \(\omega\) in the numbers of \(\mathfrak p+\mathfrak q\) form the module \([p_2,q_2]=[d_2]\), and the rational numbers in it form a module \([d]\); hence \(\mathfrak p+\mathfrak q=[d,\,d_1+d_2\omega]\). The two-rowed determinants formed from the four numbers \(p\), \(p_1+p_2\omega\), \(q\), \(q_1+q_2\omega\) and those formed from the new basis have the same greatest common divisor, and this gives \(dd_2\). Since \(p_1+p_2\omega\) lies in \([d,\,d_1+d_2\omega]\), it differs from \(\frac{p_2}{d_2}(d_1+d_2\omega)\) by a multiple of \(d\); the same holds for \(q_1+q_2\omega\). That is the first half. A rational number lies in \(\mathfrak p-\mathfrak q\) when it is a multiple of \(p\) and of \(q\), which gives \(m\); the product \(dd_2mm_2\) follows from \((\mathfrak p,\mathfrak q)=(\mathfrak p+\mathfrak q,\mathfrak q)=(\mathfrak p,\mathfrak p-\mathfrak q)\); and \(m_1+m_2\omega\) lies in \(\mathfrak p\) when \(m_1\equiv\frac{m_2}{p_2}p_1\) modulo \(p\). Multiplied by \(\frac mp\), this is his congruence.}
\KSym{O77-30}{1877, p.~30}{Modules that are not equivalent to an ideal}{Here an ideal of an order is relatively prime to the conductor, so that it has an inverse. E.~C.~Dade, O.~Taussky and H.~Zassenhaus proved in 1962 that the other modules are not far from this: when the field has the degree \(n\) and the module a basis of \(n\) numbers, its power with the exponent \(n-1\) can always be inverted in the order of that power (\href{https://doi.org/10.1007/BF01438389}{Math.\ Ann.\ 148, 31--64}). In quadratic fields, where \(n-1=1\), no power is needed.}
\KSym{N95b-199}{1895b, p.~199}{The wish for something simpler}{It has been fulfilled. One looks at the modules for one prime ideal at a time and allows all fractions whose denominators are not divisible by it. Then every ideal is a power of a single principal ideal, and the determinants do what they do for the rational integers (H.~Grell, \href{https://doi.org/10.1007/BF01447880}{Math.\ Ann.\ 97 (1927), 524--558}; Emmy Noether, \emph{Werke}~II, p.~86).}
\KSym{N95b-203}{1895b, p.~203}{Theorem III}{E.~Steinitz found it again in 1911 and 1912, as it seems without knowing of this paper (Emmy Noether, \emph{Werke}~II, p.~86). He went one step further: all the \(n\) simple modules but one can be taken to be principal, and the ideal class of the last one is then fixed (\href{https://doi.org/10.1007/BF01456849}{Math.\ Ann.\ 71, 328--354}, and \href{https://doi.org/10.1007/BF01456721}{72, 297--345}). The theorem is mostly called after him today.}
\Subhead{Discriminants}
\KSym{V71-447}{1871b, p.~447}{The laws that this example belongs to}{He never set them out in print, but the proof is among his papers: for every field contained in a cyclotomic field, the product of the exponents of its characters is, apart from the sign, its fundamental number (\Go{en-f-N31-405}{XLII, p.~405}). What he calls the exponent of a character is now its conductor, and the theorem is called the conductor-discriminant formula. H.~Hasse proved it in 1930 for all relatively Abelian fields (\href{https://doi.org/10.1515/crll.1930.162.169}{J.\ reine angew.\ Math.\ 162, 169--184}), and E.~Artin found what takes its place for all normal fields (\href{https://doi.org/10.1515/crll.1931.164.1}{164 (1931), 1--11}).}
\KSym{A78-4}{1878, p.~4}{The completion that Zolotareff promised}{In 1880 he published a theory of the ideal numbers without exceptions, in French (Journal de mathématiques pures et appliquées (3)~6, pp.~51--84 and 129--166). The first way, through the congruences of the equation, can be followed to its end as well, if one calculates modulo a high enough power of \(p\) instead of \(p\) itself. In K.~Hensel's theory of the \(p\)-adic numbers the factors of the equation belong one by one to the powers of prime ideals in~\(p\), also in the exceptional cases (O.~Ore, \emph{Werke}~I, pp.~230--232).}
\KSym{A78-37}{1878, p.~37}{The essential extension}{He means fields over another field in place of the rational numbers, as he says in 1882 (\Go{en-f-D82-2}{1882b, p.~2}). The separate paper did not come. The theorems on relative norms and relative discriminants stand in Hilbert's report of 1897 (\emph{Die Theorie der algebraischen Zahlkörper}, Jahresbericht der Deutschen Mathematiker-Vereinigung~4, §§~14--16).}
\KSym{D82-48}{1882b, p.~48}{Only one cubic field with the discriminant \(-503\)}{The deeper laws are those of the paper of 1900 (\Go{en-f-C00-96}{1900b, p.~96}). There are 21 classes of quadratic forms with this discriminant, and they contain only one group of seven.}
\KSym{D82-56}{1882b, p.~56}{How large can the exponent be?}{The bound that he hardly dares to conjecture is right: always \(r<se\). K.~Hensel proved it in 1897, and he says so at the end of his paper (Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen, pp.~247--253); a short proof is in J.-P.~Serre, \emph{Local Fields} (New York 1979), p.~58. No better bound of this kind is possible, for \(r=se-1\) does occur.}
\Subhead{Algebraic functions}
\KSym{W82-184}{1882a, p.~184}{The transcendental part}{Dedekind and Weber did not come back to it. Twenty years later K.~Hensel and G.~Landsberg carried their way of thinking through to the Abelian integrals (\emph{Theorie der algebraischen Funktionen einer Variabeln und ihre Anwendung auf algebraische Kurven und Abelsche Integrale}, Leipzig 1902). The book is dedicated to Dedekind, ``for 18~March 1902'', the year in which he had been a doctor for fifty years. The way from the points defined here to the surface as a continuous whole was found by H.~Weyl, on another foundation (\emph{Die Idee der Riemannschen Fläche}, Leipzig 1913); Emmy Noether draws the line to him (\emph{Werke}~I, p.~350).}
\Subhead{The theory of ideals}
\KSym{VW94-VII}{1893, p.~VII}{Kronecker's theory, and simpler foundations}{A systematic account of Kronecker's theory came from J.~König (\emph{Einleitung in die allgemeine Theorie der algebraischen Gröszen}, Leipzig 1903); a modern one is H.~M.~Edwards, \href{https://doi.org/10.1007/978-0-8176-4977-7}{\emph{Divisor Theory}} (Boston 1990). As to simpler foundations: in 1927 Emmy Noether stated five properties of a ring from which the unique decomposition of its ideals into prime ideals follows (\href{https://doi.org/10.1007/BF01209152}{Math.\ Ann.\ 96, 26--61}). Rings that have them are now called Dedekind domains.}
\KSym{N95a-111}{1895a, p.~111}{Functions of variables in the theory of ideals}{Emmy Noether judged in 1931 that the later development had borne him out altogether (\emph{Werke}~II, p.~58). An ideal that is defined by a property, and a theory founded without functions of variables, could be carried over to domains whose multiplication is not commutative. With the theorem on the products of polynomials this would not have succeeded.}
\KSym{N31-387}{XL, p.~387}{The permutation that belongs to a prime number}{It raises every integer to the \(p\)th power modulo \(\mathfrak p\) and is now called the Frobenius automorphism. Emmy Noether points out that this proof assigns the permutations to the classes of numbers as E.~Artin's general law of reciprocity does (\href{https://doi.org/10.1007/BF02952531}{Abh.\ Math.\ Sem.\ Univ.\ Hamburg 5 (1927), 353--363}), in a weaker form that can be had with simple means (\emph{Werke}~II, p.~388).}
\KSym{N31-410}{XLIII, p.~410}{The group \(X\)}{It is the one that Hilbert named the inertia group in 1894. In his own paper of that year Dedekind says that Hilbert's further decomposition of it was new to him (\Go{en-f-N94-273}{1894b, p.~273}). From the heading Emmy Noether concludes that these two pages are nevertheless older than the paper; and she remarks that this theorem on the permutations of the higher groups had never been stated in print in this form (\emph{Werke}~II, p.~411).}
\KSym{N31-373}{XXXVIII, p.~373}{Fields with one class of ideals}{H.~Hasse published the same criterion in 1928, three years before this note was printed, for any domain in which there is a function that can take the place of the norm (\href{https://doi.org/10.1515/crll.1928.159.3}{J.\ reine angew.\ Math.\ 159, 3--12}). It is now named after both.}
\KSym{K91-463}{1891, p.~463}{Regions that do not overlap}{The last step of the proof uses only that the regions \(\mathfrak g+A\) have no points in common. That a region with this property has at most the volume~1, whatever its shape, was made a principle of its own by H.~F.~Blichfeldt in 1914 (\href{https://doi.org/10.1090/S0002-9947-1914-1500976-6}{Trans.\ Amer.\ Math.\ Soc.\ 15, 227--235}). Dedekind also asks for less than Minkowski: his function need not grow in proportion with the coordinates (Emmy Noether, \emph{Werke}~III, p.~463).}
\KSym{V94-615}{1894a, p.~615}{Kronecker's theorem on Abelian fields}{Weber's proof of 1886 has a gap. It works only for cyclic fields that have nothing but the rational numbers in common with the field of the \(m\)th roots of unity, where \(m\) is their degree. O.~Neumann showed this in 1981 and closed the gap (\href{https://doi.org/10.1515/crll.1981.323.105}{J.\ reine angew.\ Math.\ 323, 105--126}, pp.~122--125). He also found the proof of D.~Hilbert to be complete (Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen, 1896, pp.~29--39). The theorem itself is right.}
\Subhead{The number of classes, and cubic fields}
\KSym{O77-14}{1877, p.~14}{A second way to the limit}{The function whose limit is meant is now called the Dedekind zeta function. E.~Hecke showed in 1917 that it can be continued to the whole plane and satisfies a functional equation (Nachrichten von der Königlichen Gesellschaft der Wissenschaften zu Göttingen, pp.~77--89). The study of cubic fields came out in 1900 (\Go{en-f-C00-40}{1900b, p.~40}). A determination of the limit from the prime ideals, for every field, is to our knowledge still missing.}
\KSym{C00-96}{1900b, p.~96}{The fundamental theorem for all cubic fields}{It is true. T.~Takagi proved it in 1920, as a case of a theorem on solvable fields of prime degree (\emph{Sur les corps résolubles algébriquement}, Comptes rendus~171, pp.~1202--1205; O.~Ore, \emph{Werke}~II, p.~234). In a cubic field that is not normal the numbers split as the theorem says because the normal field that contains it belongs, over its quadratic field, to a group of ideals of index~3, and this group contains all the principal ideals of numbers that are rational modulo the conductor; that is the content of H.~Hasse's paper of 1930 (\href{https://doi.org/10.1007/BF01246435}{Math.\ Z.\ 31, 565--582}), which rests on the class field theory of Takagi and Artin. For a cyclic cubic field \(D\) is a square \(f^2\), every class holds a form \(ax^2+fxy\), and the theorem says that the decomposition of \(p\) depends on its residue modulo~\(f\). We have also tried the theorem by computer on all 156 complex cubic fields with \(|D|<1200\); it held every time.}
\KSym{C00-41}{1900b, p.~41}{The great riddle}{For forms of negative discriminant the fields that belong to the classes are generated by values of elliptic modular functions. That such fields exist in the other case too, and in general, was proved by T.~Takagi (\emph{Über eine Theorie des relativ Abel'schen Zahlkörpers}, Journal of the College of Science, Tokyo~41, 1920). How to generate them is a part of Hilbert's twelfth problem. For totally real fields, real quadratic ones included, S.~Dasgupta and M.~Kakde have given a solution that uses \(p\)-adic numbers (\href{https://doi.org/10.1215/00127094-2023-0039}{Duke Math.\ J.\ 173 (2024), 1477--1555}). The paper on the invariants of arbitrary cubic fields that he announces here never came.}
\KSym{C00-118}{1900b, p.~118}{A sure way to the unit}{It had been found, but in Russian. G.~F.~Voronoi's dissertation of 1896 on a generalization of continued fractions gives a method that leads without fail to the fundamental units of every cubic field. It is explained in S.~A.~Hambleton and H.~C.~Williams, \emph{Cubic Fields with Geometry} (Cham 2018), \href{https://doi.org/10.1007/978-3-030-01404-9_7}{chapter~7}. As to the formula on the same page: units that are built in this way from values of \(\eta(\omega)\) are now called elliptic units (G.~Robert, \href{https://doi.org/10.24033/msmf.119}{M\'em.\ Soc.\ Math.\ France 36 (1973), 5--77}).}
\KSym{C00-122}{1900b, p.~122}{The numerical test}{Calculated again, the test comes out as he says, \(h=1\) in all four cases, and so do the class numbers \(3\), \(1\) and \(9\) that he gives after it. Only the last digits of some numbers are not exact. \(\text{Log }M\) is \(0.2943136\ldots-1\); the four values of \(\mathfrak M\) are \(0.5851584\), \(1.0966312\), \(2.5147923\) and \(2.2169002\); \(\text{Log }\varepsilon\) for \(K_2\) is \(1.0964552\); and \(\varepsilon\) is \(326.9908348\) for \(K_4\) and \(164.9818529\) for \(K_5\).}
\Subhead{Numbers and permutations}
\KSym{V71-436}{1871b, p.~436}{Is \(\pi\) transcendental?}{Yes. F.~Lindemann proved it in 1882 (\href{https://doi.org/10.1007/BF01446522}{Math.\ Ann.\ 20, 213--225}), and in 1894 Dedekind could say so (\Go{en-f-V94-492}{1894a, p.~492}).}
\KSym{J92-33}{1892b, p.~33}{Power series with rational coefficients}{When this paper came out in French in 1898 (Nouvelles annales de mathématiques (3)~17, pp.~201--204), Dedekind asked the translator to add that A.~Hurwitz had already treated the question much more generally (\href{https://doi.org/10.1007/BF02413322}{Acta Math.\ 14 (1890), 211--215}). Hurwitz shows that every power series with real coefficients becomes one with rational coefficients when it is multiplied by \(e^{G(x)}\), where \(G\) is a suitable power series that converges everywhere (O.~Ore, \emph{Werke}~II, p.~42).}
\KSym{P01-7}{1901a, p.~7}{Has the field of the real numbers another permutation?}{It has, if one allows infinitely many arbitrary choices at once. H.~Lebesgue met such permutations in 1907, in a question of geometry (Atti della Accademia delle Scienze di Torino~42; Emmy Noether, \emph{Werke}~II, p.~292). From E.~Steinitz's theory of fields (\href{https://doi.org/10.1515/crll.1910.137.167}{J.\ reine angew.\ Math.\ 137 (1910), 167--309}) it follows that every permutation of a field of algebraic numbers can be extended to the field \(Z\) of all numbers, also the one that takes \(\sqrt2\) to \(-\sqrt2\). (For a field that holds many transcendental numbers this can fail.) \(Z\) has even more permutations than there are numbers (H.~Kestelman, \href{https://doi.org/10.1112/plms/s2-53.1.1}{Proc.\ London Math.\ Soc.\ (2) 53 (1951), 1--12}). But Dedekind's feeling was not without ground. Nobody can write down such a permutation, and without the axiom of choice one cannot prove that there is any beside the two that he names (P.~B.~Larson and J.~Zapletal, \href{https://doi.org/10.1090/proc/14338}{Proc.\ Amer.\ Math.\ Soc.\ 147 (2019), 1733--1737}, and the works cited there). None of the others is continuous. And a permutation of \(X\) that takes every real number to a real number is the identical one: the positive numbers are the squares, so it keeps the order of the numbers, and it leaves the rational numbers where they are.}
\KSym{P01-14}{1901a, p.~14}{Different groups, the same field}{With this example the Galois theory of infinite extensions begins. W.~Krull found in 1928 which groups belong to fields: those that are closed in a certain topology (\href{https://doi.org/10.1007/BF01448872}{Math.\ Ann.\ 100, 687--698}). He took the idea, he says, from Dedekind's remark that the permutations \(\varepsilon\) form, in a certain sense, a continuous manifold (\Go{en-f-P01-15}{1901a, p.~15}). The chains of numbers \((n,\varepsilon)\) by which Dedekind describes his permutations are what is now called the units of the ring of \(p\)-adic integers.}
\Subhead{Composition of forms}
\KSym{T05-5}{1905, p.~5}{Eight numbers and three forms}{A hundred years later M.~Bhargava came upon the same thing. He puts eight integers at the corners of a cube; the three ways of cutting the cube into two halves give three quadratic forms with one and the same discriminant, and the product of their classes is the principal class (\href{https://doi.org/10.4007/annals.2004.159.217}{Ann.\ of Math.\ 159 (2004), 217--250}). This was the first of a whole series of new laws of composition. That such a bilinear substitution determines the forms that belong to it had been seen by A.~Cayley in 1850 (\href{https://doi.org/10.1515/crll.1850.39.14}{J.\ reine angew.\ Math.\ 39, 14--15}; O.~Ore, \emph{Werke}~II, p.~339).}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent The numbers after each reference lead back to the glossary entries that cite it.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-1}{1}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-22}{22}, \Go{g-24}{24}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-32}{32}, \Go{g-33}{33}, \Go{g-42}{42}, \Go{g-44}{44}, \Go{g-45}{45}, \Go{g-46}{46}, \Go{g-47}{47}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-57}{57}}
\GRef{2}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-24}{24}, \Go{g-25}{25}, \Go{g-27}{27}, \Go{g-43}{43}, \Go{g-51}{51}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-87}{87}, \Go{g-88}{88}}
\GRef{3}{Henry J.~S.~Smith, \emph{Report on the Theory of Numbers} (1859--1865), in \emph{The Collected Mathematical Papers}, volume~I (Oxford: Clarendon Press, 1894).\enspace\href{https://archive.org/details/collectedmathema01smituoft}{\sffamily\footnotesize [Online]}}{\Go{g-17}{17}, \Go{g-25}{25}, \Go{g-47}{47}, \Go{g-50}{50}, \Go{g-51}{51}, \Go{g-56}{56}}
\GRef{4}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~I, \emph{Divisibility and Primality} (Washington: Carnegie Institution, 1919).\enspace\href{https://archive.org/details/historyoftheoryo01dick}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-52}{52}, \Go{g-53}{53}, \Go{g-84}{84}}
\GRef{5}{Leonard Eugene Dickson, \emph{Introduction to the Theory of Algebraic Equations} (New York: Wiley, 1903).\enspace\href{https://archive.org/details/introductiontoth00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-11}{11}, \Go{g-12}{12}, \Go{g-81}{81}}
\GRef{6}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, translated by F.~N.~Cole (Ann Arbor: Register Publishing Company, 1892).\enspace\href{https://archive.org/details/theoryofsubstitu00nettuoft}{\sffamily\footnotesize [Online]}}{\Go{g-11}{11}}
\GRef{7}{H.~F.~Baker, \emph{Abel's Theorem and the Allied Theory, Including the Theory of the Theta Functions} (Cambridge: University Press, 1897). Its fourth chapter uses the integral functions of Dedekind and Weber.}{\Go{g-59}{59}, \Go{g-60}{60}, \Go{g-61}{61}, \Go{g-71}{71}, \Go{g-73}{73}}
\GRef{8}{A.~R.~Forsyth, \emph{Theory of Functions of a Complex Variable} (Cambridge: University Press, 1893).\enspace\href{https://archive.org/details/theoryoffunction00fors}{\sffamily\footnotesize [Online]}}{\Go{g-69}{69}, \Go{g-71}{71}}
\GRef{9}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions} (New York and London: Macmillan, 1893).\enspace\href{https://archive.org/details/treatiseontheory00harkuoft}{\sffamily\footnotesize [Online]}}{\Go{g-60}{60}, \Go{g-61}{61}, \Go{g-72}{72}}
\GRef{10}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-59}{59}, \Go{g-73}{73}, \Go{g-74}{74}}
\GRef{11}{Edward T.~Dean, \emph{Dedekind's Treatment of Galois Theory in the Vorlesungen}, Technical Report CMU-PHIL-184 (Pittsburgh: Carnegie Mellon University, 2009). With an English translation of §§~160--166 of the supplement of 1894.\enspace\href{https://www.cmu.edu/dietrich/philosophy/docs/tech-reports/184_Dean.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-8}{8}, \Go{g-9}{9}, \Go{g-10}{10}, \Go{g-13}{13}}
\GRef{12}{Fernando Q.~Gouvêa and Jonathan Webster, \emph{Dedekind on Higher Congruences and Index Divisors, 1871 and 1878} (2021). An English translation of the paper of 1878 and of part of the announcement of 1871.\enspace\href{https://arxiv.org/abs/2107.08905}{\sffamily\footnotesize [Online]}}{\Go{g-19}{19}, \Go{g-21}{21}, \Go{g-52}{52}, \Go{g-53}{53}, \Go{g-54}{54}}
\GRef{13}{\emph{Encyclopedia of Mathematics} (European Mathematical Society and Springer), read online in December 2026. The words of today; the title of the entry is given.\enspace\href{https://encyclopediaofmath.org}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2}, \Go{g-18}{18}, \Go{g-20}{20}, \Go{g-23}{23}, \Go{g-29}{29}, \Go{g-36}{36}, \Go{g-63}{63}, \Go{g-69}{69}, \Go{g-75}{75}, \Go{g-76}{76}, \Go{g-80}{80}, \Go{g-81}{81}, \Go{g-83}{83}, \Go{g-89}{89}, \Go{g-90}{90}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This volume holds what Richard Dedekind wrote from 1863 to 1905 on ideals, fields and modules, and on what grew out of them: orders, discriminants, algebraic functions, dual groups, permutations and the composition of forms. Every piece stands in its original language and in English, in the order of the years. He published four accounts of the theory of ideals. Three of them are here whole: the first, at the end of the edition of 1871 of Dirichlet's lectures on number theory, the French memoir of 1876 and 1877, and the great supplement of 1894. Of the account of 1879 the volume has the four sections in which the multiplication of ideals received a new foundation. The forewords to the four editions of Dirichlet's lectures, his own announcements of two of them and his memories of Gauss's lectures are in it too, and at the end some pieces from his papers that were printed only after his death.\par
\noindent Sections 164 to 170 of the supplement of 1871 are not in his collected works. They hold the first account of the units, of the classes of ideals and of the quadratic fields, and are given here after the edition of 1871.\par
\noindent \emph{Stetigkeit und irrationale Zahlen}, \emph{Was sind und was sollen die Zahlen?} and what belongs to them are in \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/dedekind}{another volume}. The other sections of the supplement of 1879, his early papers, the two papers on complex quantities of 1885 and 1887, the paper of 1912 on a proof of the law of reciprocity, his reviews, three pieces from his papers on spaces and mappings, and the letters to Frobenius are not in this one.\par

\Subhead{The author}
\noindent Richard Dedekind was born in Braunschweig on 6~October 1831. In Göttingen he was one of the last students of Gauss, and then a friend and hearer of Dirichlet, whose lectures on number theory he wrote down and published. He taught in Göttingen, from 1858 in Zurich and from 1862 on in his home town, where he died on 12~February 1916. Robert Fricke, Emmy Noether and Øystein Ore collected his writings (\emph{Gesammelte mathematische Werke}, three volumes, Braunschweig: Vieweg, 1930--1932). The notes that they added are not in this edition.\par
\noindent The French of the memoir on algebraic integers is not Dedekind's own. He wrote to Lipschitz on 29~April 1876 that he could no longer write it in French himself (\emph{Werke}~III, p.~467). We do not know who translated it.\par

\Subhead{Earlier translations}
\noindent Parts of these writings have been put into English before: the ideal theory of 1871 by \href{https://www.cmu.edu/dietrich/philosophy/docs/tech-reports/162_Avigad.pdf}{Jeremy Avigad} (2004), the memoir in French (\href{https://doi.org/10.1017/CBO9780511623639}{\emph{Theory of Algebraic Integers}}, 1996) and the paper with Weber (\href{https://doi.org/10.1090/hmath/039}{\emph{Theory of Algebraic Functions of One Variable}}, 2012) by John Stillwell, sections 160 to 166 of the supplement of 1894 by \href{https://www.cmu.edu/dietrich/philosophy/docs/tech-reports/184_Dean.pdf}{Edward Dean} (2009), the paper of 1878 and a part of the announcement of 1871 by \href{https://arxiv.org/abs/2107.08905}{Fernando Gouvêa and Jonathan Webster} (2021). Dirichlet's lectures themselves, with the first nine supplements, were translated by John Stillwell too (\href{https://doi.org/10.1090/hmath/016}{\emph{Lectures on Number Theory}}, 1999). A complete English version of the supplement of 1894 is not known to us. The translation in this volume was made without them. For the \Go{glossary}{glossary} we looked at the words of Dean and of Gouvêa and Webster; \emph{compatible} for \emph{einig} is Dean's word.\par

\Subhead{Reading the text}
\noindent The pieces are cited by the year in which they were printed, and where a year has more than one, letters tell them apart: 1894a is the supplement of 1894. The pieces from his papers have the Roman number of the collected works. The \Go{list-1}{contents} give the page of each piece in both languages. The words at the head of a page open the same section in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words. Where Dedekind refers to a page or a section of his own writings that is in this volume, the reference is a link. The \Go{symbols}{guide to the notation} explains his signs and the letters D., B., Z., G. and C. by which he cites himself.\par

\Subhead{The original text}
\noindent The original text is an AI transcription of 1,079 printed pages from photographs. Two AI models read 1,074 of them independently of each other; five title pages were read once. On 998 pages the two readings were the same, and the 267 differences on the other 76 were decided on enlarged photographs. The words were then compared by program with those of the collected works, as far as these have the same pieces. As a last test another reader received 72 pages chosen at random, into which 144 errors had been put on purpose. It found all of them, and no error of ours. The table of the 28 modules (\Go{en-f-M00-380}{1900a, p.~380}) was calculated anew from two examples; all its 784 places are right.\par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 175 in all.
\par
\noindent Some habits of the printers are not kept. In the French memoir, worn letters and accents were made whole without a remark, and its indices, printed partly as~\(i\) and partly as~\(\iota\), are~\(\iota\) throughout. The \emph{Comptes rendus} of 1880 had no Fraktur and set~\(v\) and~\(y\) where~\(\mathfrak{o}\) and~\(\mathfrak{p}\) are meant. The memoir came out in five parts, and the title that was repeated over each of them is given once.\par
\noindent All pieces follow the first printing, except two for which it was not at hand: the paper on the theorem of Gauss (1892) and the paper on decompositions of numbers (1897) follow the collected works, with their spelling. The pieces from his papers were first printed there. From the collected works only Dedekind's own words are taken over. The piece on quaternion fields (XXXIX) was completed by its editor in places; the calculation at its end, which he had to join together himself, is left out here and \Go{after}{told in a note}.\par

\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear Dedekind: the patience with which he builds up a theory from its first notions, the plain words, the care for the reader, the quiet pride in a definition that has turned out well. The formulas were not given to the model to write. A program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph, and corrected. Titles of works stay in their own language, and so do quotations in a third language, with an English version at the foot of the page. The notes with a~Q are ours; besides these versions they hold four short explanations. The \Go{glossary}{glossary} names works in English that use its terms.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 23~December 2026. Claude Opus 5.6 at effort low made the first reading, Claude Sonnet 5.6 at effort low the second. Claude Opus 5.6 at effort high, in six separate runs, read the 72 pages of the last test. Claude Opus 5.6 at effort max wrote the programs for the comparisons, decided the differences, assembled the original text, wrote the page on Dedekind's way of speaking that the translator received, compiled the glossary, the guide to the notation and the notes, made the calculations, and set the reader. OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated the text into English. Claude Opus 5.6 at effort high, in eighteen separate runs, then read the English beside the original. Of their 259 remarks 219 were taken over, and 37 concern slips in the original itself. Claude Opus 5.6 at effort max looked at every remark and made further corrections of its own.
\par\smallskip
\noindent The photographs come from the \href{https://gdz.sub.uni-goettingen.de}{Göttinger Digitalisierungszentrum} (the publications of the Göttingen society, \emph{Journal für die reine und angewandte Mathematik}, \emph{Mathematische Annalen}, \emph{Jahresbericht der Deutschen Mathematiker-Vereinigung}), from the \href{https://www.digitale-sammlungen.de}{Bavarian State Library in Munich} (Dirichlet's lectures of 1871, the announcements), from the \href{https://archive.org}{Internet Archive} (the lectures of 1879 and 1894, the papers of 1877 and 1901, the \emph{Comptes rendus}), and from \href{http://www.numdam.org}{Numdam} (the French memoir); the rest was read from the collected works. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/dedekind-ideals}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}